%% file: main.tex
\documentclass[11pt,oneside,openany]{book}
\usepackage[paperwidth=7.4in,paperheight=10.4in,margin=.75in,headheight=20pt]{geometry}
\usepackage[LGR,T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[latin,german,ngerman,english]{babel}
\usepackage{textalpha}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usepackage{array}
\usepackage{ragged2e}
\usepackage{newunicodechar}
\usepackage{environ}
\usepackage{yfonts}
\usepackage{adjustbox}
\makeatletter\@ifpackageloaded{microtype}{\microtypesetup{expansion=false}}{}\makeatother
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=-1,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage]{zref}
\makeatletter\newcommand{\DepositEntry}[3]{\par\begingroup\parindent=0pt\rightskip=2.6em plus 1fil\parfillskip=-\rightskip\hangindent=1.6em\hangafter=1\ifnum#1<0 \medskip\leftskip=0pt\textbf{\hyperlink{#3}{#2}}\else\leftskip=1.6em\hyperlink{#3}{#2}\fi\nobreak\leaders\hbox{$\m@th\mkern4.5mu\hbox{.}\mkern4.5mu$}\hfill\nobreak\hb@xt@2.6em{\hss\zref[abspage]{#3}}\par\endgroup}\makeatother
\hypersetup{pdftitle={Carl Friedrich Gauss, Collected Works (Werke), Volume XI, Part 1 (1927): Supplements to Physics, Chronology and Astronomy, original German and Latin text with English and modern German AI translations},pdfauthor={Carl Friedrich Gauss}}
\newcommand{\EdPrefix}{}
\makeatletter\NewCommandCopy\Gauss@pdfbookmark*{\pdfbookmark}[3][0]{\begingroup\def\ {-}\def~{-}\let\protect\@empty\edef\x{\endgroup\noexpand\Gauss@pdfbookmark[#1]{\unexpanded{#2}}{#3}}\x}\makeatother
\makeatletter\newcommand{\GaussNewcommand}{\@ifstar{\Gauss@nc{*}}{\Gauss@nc{}}}\def\Gauss@nc#1#2{\let#2\@undefined\newcommand#1{#2}}\makeatother

\makeatletter\@ifpackageloaded{graphicx}{}{\usepackage{graphicx}}\@ifpackageloaded{microtype}{}{\usepackage{microtype}}\@ifpackageloaded{adjustbox}{}{\usepackage{adjustbox}}\@ifpackageloaded{environ}{}{\usepackage{environ}}\makeatother
\providecommand{\addfontfeatures}[1]{\lsstyle}\providecommand{\addfontfeature}[1]{\lsstyle}
\providecommand{\OtherRightsOmittedText}[1]{[\textit{A passage by #1 is left out of this deposit: its rights belong to its author or heirs. It is in our edition on GitHub.}]}
\newif\ifOmitOtherRights\OmitOtherRightstrue
\NewEnviron{OtherRights}[1]{\ifOmitOtherRights\par\noindent\OtherRightsOmittedText{#1}\par\else\par\BODY\par\fi}
\providecommand{\OtherRightsInput}[2]{\ifOmitOtherRights\par\noindent\OtherRightsOmittedText{#1}\par\else\input{#2}\fi}
\RequirePackage[normalem]{ulem}
\newsavebox{\GaussFitBox}
\newif\ifGaussFitTables
\NewCommandCopy{\GaussOrigTabular}{\tabular}
\NewCommandCopy{\GaussOrigEndtabular}{\endtabular}
\renewenvironment{tabular}
  {\ifGaussFitTables\begin{lrbox}{\GaussFitBox}\fi\GaussOrigTabular}
  {\GaussOrigEndtabular\ifGaussFitTables\end{lrbox}\GaussPutFit{\linewidth}\fi}
\newcommand{\GaussPutFit}[1]{\ifdim\wd\GaussFitBox>#1\relax\resizebox{#1}{!}{\usebox{\GaussFitBox}}\else\usebox{\GaussFitBox}\fi}
\AtBeginDocument{\NewCommandCopy{\GaussOrigLBr}{\[}\NewCommandCopy{\GaussOrigRBr}{\]}}
\def\GaussFitDisplay#1\]{\GaussOrigLBr\sbox{\GaussFitBox}{$\displaystyle #1$}\GaussPutFit{\displaywidth}\GaussOrigRBr}
\NewCommandCopy{\GaussOrigUnderline}{\underline}
\newcommand{\GaussBreakUnderline}[1]{\ifmmode\GaussOrigUnderline{#1}\else\uline{#1}\fi}
\makeatletter
\newcommand{\GaussContentsRow}[5]{\par\begingroup\leftskip=#1\relax\rightskip=5em plus 1fil\relax\parfillskip=-\rightskip
  \parindent=0pt\hangindent=1.5em\hangafter=1\relax #2\nobreak\hskip.4em\leaders\hbox{$\m@th\mkern4.5mu\hbox{.}\mkern4.5mu$}\hfill
  \nobreak\hb@xt@5em{\hss\mbox{#4\quad #5}}\par\endgroup}
\makeatother
\DeclareFontFamily{U}{wasy}{}
\DeclareFontShape{U}{wasy}{m}{n}{<-5.5> wasy5 <5.5-6.5> wasy6 <6.5-7.5> wasy7 <7.5-8.5> wasy8 <8.5-9.5> wasy9 <9.5-> wasy10}{}
\DeclareFontShape{U}{wasy}{b}{n}{<-> ssub * wasy/m/n}{}
\DeclareFontShape{U}{wasy}{bx}{n}{<-> ssub * wasy/m/n}{}
\newcommand{\GaussWasy}[1]{{\usefont{U}{wasy}{m}{n}\char#1\relax}}
\input{glyphtounicode}\input{gauss_wasy_tounicode}\pdfgentounicode=1
\newcommand{\GaussGlyph}[2]{\leavevmode\pdfliteral page{/Span<</ActualText<FEFF#1>>>BDC}%
\ifnum\pdfstrcmp{#1}{03D0}=0 \raisebox{-0.0100em}{\includegraphics[height=0.7260em]{#2}}%
\else\raisebox{-0.1255em}{\includegraphics[height=0.8569em]{#2}}\fi\pdfliteral page{EMC}}
\newcommand{\GaussActual}[2]{\leavevmode\pdfliteral page{/Span<</ActualText<FEFF#1>>>BDC}#2\pdfliteral page{EMC}}
\newcommand{\GaussLbBar}{\GaussActual{2114}{\mbox{l\kern-.02em b\llap{\rule[.56em]{.42em}{.045em}\kern.35em}}}}
\newcommand{\GaussResponse}{\GaussActual{211F}{\mbox{R\llap{\raisebox{-.2em}{/}\kern.04em}}}}
\makeatletter
\newcommand{\GaussSignCode}[1]{\ifcsname Gauss@sign@#1\endcsname\csname Gauss@sign@#1\endcsname\else\PackageError{hexform}{no pdfLaTeX form for the sign U+#1}{}\fi}
\@namedef{Gauss@sign@2609}{\GaussActual{2609}{\ensuremath{\odot}}}
\@namedef{Gauss@sign@263D}{\GaussWasy{37}}
\@namedef{Gauss@sign@263E}{\GaussWasy{36}}
\@namedef{Gauss@sign@263F}{\GaussWasy{39}}
\@namedef{Gauss@sign@2640}{\raisebox{.2ex}{\GaussWasy{25}}}
\@namedef{Gauss@sign@2641}{\GaussWasy{38}}
\@namedef{Gauss@sign@2642}{\raisebox{-.2ex}{\GaussWasy{26}}}
\@namedef{Gauss@sign@2643}{\GaussWasy{88}}
\@namedef{Gauss@sign@2644}{\GaussWasy{89}}
\@namedef{Gauss@sign@2645}{\GaussWasy{90}}
\@namedef{Gauss@sign@260A}{\GaussWasy{19}}
\@namedef{Gauss@sign@260B}{\GaussWasy{20}}
\@namedef{Gauss@sign@260C}{\GaussWasy{86}}
\@namedef{Gauss@sign@260D}{\GaussWasy{87}}
\@namedef{Gauss@sign@2648}{\GaussWasy{23}}
\@namedef{Gauss@sign@26B3}{\GaussGlyph{26B3}{GaussCeres.pdf}}
\@namedef{Gauss@sign@26B4}{\GaussGlyph{26B4}{GaussPallas.pdf}}
\@namedef{Gauss@sign@26B5}{\GaussGlyph{26B5}{GaussJuno.pdf}}
\makeatother
\providecommand{\AstroFont}{}\providecommand{\GreekFont}{}\providecommand{\SignSerif}{}
\providecommand{\CyrFont}{\fontencoding{OT2}\fontfamily{wncyr}\selectfont}
\DeclareUnicodeCharacter{2114}{\GaussLbBar}\DeclareUnicodeCharacter{211F}{\GaussResponse}
\DeclareUnicodeCharacter{03D0}{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}
\usetikzlibrary{calc}
\newunicodechar{☉}{\AstroSign{2609}}
\newunicodechar{☽}{\AstroSign{263D}}
\newunicodechar{☾}{\AstroSign{263E}}
\newunicodechar{☿}{\AstroSign{263F}}
\newunicodechar{♀}{\AstroSign{2640}}
\newunicodechar{♁}{\AstroSign{2641}}
\newunicodechar{♂}{\AstroSign{2642}}
\newunicodechar{♃}{\AstroSign{2643}}
\newunicodechar{♄}{\AstroSign{2644}}
\newunicodechar{♅}{\AstroSign{2645}}
\newunicodechar{⚳}{\AstroSign{26B3}}
\newunicodechar{⚴}{\AstroSign{26B4}}
\newunicodechar{⚵}{\AstroSign{26B5}}
\newunicodechar{⚶}{\AstroSign{26B6}}
\newunicodechar{☊}{\AstroSign{260A}}
\newunicodechar{☋}{\AstroSign{260B}}
\newunicodechar{☌}{\AstroSign{260C}}
\newunicodechar{☍}{\AstroSign{260D}}
\newunicodechar{♈}{\AstroSign{2648}}
\newunicodechar{☛}{\AstroSign{261B}}
\newunicodechar{☞}{\AstroSign{261E}}
\ifdefined\GaussDrawFigures
  \def\GaussFigure#1{}
\else
  \input{gauss_werke_11_1_figures}
  \long\def\GaussFigure#1#2{\expandafter\expandafter\expandafter\GaussPlaceFigure\csname GaussFig:#1\endcsname}
  \def\GaussPlaceFigure#1#2#3#4#5#6{\leavevmode\raisebox{0pt}[#4sp][#5sp]{\makebox[#3sp][l]{\kern-3276800sp\raisebox{-#6sp}[0pt][0pt]{\includegraphics[page=#2]{gauss_werke_11_1_figures_#1.pdf}}}}}
\fi
\begin{document}
\frontmatter
\pdfbookmark[-1]{About this deposit}{deposit-about}
\input{gauss_werke_11_1_about}
\clearpage
\markboth{}{}
\pagenumbering{arabic}
\renewcommand{\EdPrefix}{orig-}
\pdfbookmark[-1]{Part I. Original text}{orig-edition}
\hypertarget{part-orig}{}\zlabel{part-orig}
\begingroup
\input{gauss_werke_11_1_original}

\clearpage
\endgroup
\clearpage
\markboth{}{}
\pagenumbering{arabic}
\renewcommand{\EdPrefix}{en-}
\pdfbookmark[-1]{Part II. English translation}{en-edition}
\hypertarget{part-en}{}\zlabel{part-en}
\begingroup
\input{gauss_werke_11_1_english}

\clearpage
\endgroup
\clearpage
\markboth{}{}
\pagenumbering{arabic}
\renewcommand{\EdPrefix}{de-}
\pdfbookmark[-1]{Part III. Modern German translation}{de-edition}
\hypertarget{part-de}{}\zlabel{part-de}
\begingroup
\input{gauss_werke_11_1_german}

\clearpage
\endgroup
\end{document}

%% file: gauss_wasy_tounicode.tex
\pdfglyphtounicode{tfm:wasy5/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy5/descnode}{260B}
\pdfglyphtounicode{tfm:wasy5/aries}{2648}
\pdfglyphtounicode{tfm:wasy5/female}{2640}
\pdfglyphtounicode{tfm:wasy5/male}{2642}
\pdfglyphtounicode{tfm:wasy5/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy5/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy5/earth}{2641}
\pdfglyphtounicode{tfm:wasy5/mercury}{263F}
\pdfglyphtounicode{tfm:wasy5/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy5/opposition}{260D}
\pdfglyphtounicode{tfm:wasy5/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy5/saturn}{2644}
\pdfglyphtounicode{tfm:wasy5/uranus}{2645}
\pdfglyphtounicode{tfm:wasy6/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy6/descnode}{260B}
\pdfglyphtounicode{tfm:wasy6/aries}{2648}
\pdfglyphtounicode{tfm:wasy6/female}{2640}
\pdfglyphtounicode{tfm:wasy6/male}{2642}
\pdfglyphtounicode{tfm:wasy6/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy6/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy6/earth}{2641}
\pdfglyphtounicode{tfm:wasy6/mercury}{263F}
\pdfglyphtounicode{tfm:wasy6/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy6/opposition}{260D}
\pdfglyphtounicode{tfm:wasy6/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy6/saturn}{2644}
\pdfglyphtounicode{tfm:wasy6/uranus}{2645}
\pdfglyphtounicode{tfm:wasy7/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy7/descnode}{260B}
\pdfglyphtounicode{tfm:wasy7/aries}{2648}
\pdfglyphtounicode{tfm:wasy7/female}{2640}
\pdfglyphtounicode{tfm:wasy7/male}{2642}
\pdfglyphtounicode{tfm:wasy7/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy7/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy7/earth}{2641}
\pdfglyphtounicode{tfm:wasy7/mercury}{263F}
\pdfglyphtounicode{tfm:wasy7/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy7/opposition}{260D}
\pdfglyphtounicode{tfm:wasy7/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy7/saturn}{2644}
\pdfglyphtounicode{tfm:wasy7/uranus}{2645}
\pdfglyphtounicode{tfm:wasy8/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy8/descnode}{260B}
\pdfglyphtounicode{tfm:wasy8/aries}{2648}
\pdfglyphtounicode{tfm:wasy8/female}{2640}
\pdfglyphtounicode{tfm:wasy8/male}{2642}
\pdfglyphtounicode{tfm:wasy8/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy8/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy8/earth}{2641}
\pdfglyphtounicode{tfm:wasy8/mercury}{263F}
\pdfglyphtounicode{tfm:wasy8/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy8/opposition}{260D}
\pdfglyphtounicode{tfm:wasy8/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy8/saturn}{2644}
\pdfglyphtounicode{tfm:wasy8/uranus}{2645}
\pdfglyphtounicode{tfm:wasy9/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy9/descnode}{260B}
\pdfglyphtounicode{tfm:wasy9/aries}{2648}
\pdfglyphtounicode{tfm:wasy9/female}{2640}
\pdfglyphtounicode{tfm:wasy9/male}{2642}
\pdfglyphtounicode{tfm:wasy9/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy9/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy9/earth}{2641}
\pdfglyphtounicode{tfm:wasy9/mercury}{263F}
\pdfglyphtounicode{tfm:wasy9/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy9/opposition}{260D}
\pdfglyphtounicode{tfm:wasy9/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy9/saturn}{2644}
\pdfglyphtounicode{tfm:wasy9/uranus}{2645}
\pdfglyphtounicode{tfm:wasy10/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy10/descnode}{260B}
\pdfglyphtounicode{tfm:wasy10/aries}{2648}
\pdfglyphtounicode{tfm:wasy10/female}{2640}
\pdfglyphtounicode{tfm:wasy10/male}{2642}
\pdfglyphtounicode{tfm:wasy10/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy10/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy10/earth}{2641}
\pdfglyphtounicode{tfm:wasy10/mercury}{263F}
\pdfglyphtounicode{tfm:wasy10/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy10/opposition}{260D}
\pdfglyphtounicode{tfm:wasy10/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy10/saturn}{2644}
\pdfglyphtounicode{tfm:wasy10/uranus}{2645}

%% file: gauss_werke_11_1_figures.tex
\expandafter\def\csname GaussFig:o-001\endcsname{{original}{1}{16301720}{11017876}{0}{3276800}}
\expandafter\def\csname GaussFig:o-002\endcsname{{original}{2}{5051488}{2903710}{0}{3276800}}
\expandafter\def\csname GaussFig:o-003\endcsname{{original}{3}{13472331}{3408756}{0}{3276800}}
\expandafter\def\csname GaussFig:o-004\endcsname{{original}{4}{2764044}{5732108}{0}{3276800}}
\expandafter\def\csname GaussFig:o-005\endcsname{{original}{5}{4958884}{9181166}{0}{3276800}}
\expandafter\def\csname GaussFig:o-006\endcsname{{original}{6}{2273653}{3951881}{0}{3276800}}
\expandafter\def\csname GaussFig:o-007\endcsname{{original}{7}{7818542}{6491641}{0}{3276800}}
\expandafter\def\csname GaussFig:o-008\endcsname{{original}{8}{2348346}{0}{1996521}{5273321}}
\expandafter\def\csname GaussFig:o-009\endcsname{{original}{9}{15155102}{6866728}{0}{3276800}}
\expandafter\def\csname GaussFig:o-010\endcsname{{original}{10}{13404059}{9848494}{0}{3276800}}
\expandafter\def\csname GaussFig:o-011\endcsname{{original}{11}{6515826}{3304938}{0}{3276800}}
\expandafter\def\csname GaussFig:o-012\endcsname{{original}{12}{20960324}{4203122}{0}{3276800}}
\expandafter\def\csname GaussFig:o-013\endcsname{{original}{13}{720940}{524288}{209760}{3486560}}
\expandafter\def\csname GaussFig:o-014\endcsname{{original}{14}{6104754}{7486936}{0}{3276800}}
\expandafter\def\csname GaussFig:o-015\endcsname{{original}{15}{21730827}{6979940}{0}{3276800}}
\expandafter\def\csname GaussFig:o-016\endcsname{{original}{16}{3875945}{5634754}{0}{3276800}}
\expandafter\def\csname GaussFig:o-017\endcsname{{original}{17}{658610}{491520}{201495}{3478295}}
\expandafter\def\csname GaussFig:o-018\endcsname{{original}{18}{5150044}{3870028}{0}{3276800}}
\expandafter\def\csname GaussFig:o-019\endcsname{{original}{19}{775533}{720896}{120175}{3396975}}
\expandafter\def\csname GaussFig:o-020\endcsname{{original}{20}{764610}{720896}{109252}{3386052}}
\expandafter\def\csname GaussFig:o-024\endcsname{{original}{21}{737280}{720896}{90112}{3366912}}
\expandafter\def\csname GaussFig:o-025\endcsname{{original}{22}{26541675}{11580360}{0}{3276800}}
\expandafter\def\csname GaussFig:o-026\endcsname{{original}{23}{26607210}{10210640}{0}{3276800}}
\expandafter\def\csname GaussFig:o-027\endcsname{{original}{24}{19866528}{7106820}{0}{3276800}}
\expandafter\def\csname GaussFig:o-028\endcsname{{original}{25}{737280}{655360}{139264}{3416064}}
\expandafter\def\csname GaussFig:o-029\endcsname{{original}{26}{20634820}{5522397}{0}{3276800}}
\expandafter\def\csname GaussFig:o-030\endcsname{{original}{27}{639000}{655360}{102920}{3379720}}
\expandafter\def\csname GaussFig:o-031\endcsname{{original}{28}{471840}{524288}{73376}{3350176}}
\expandafter\def\csname GaussFig:o-032\endcsname{{original}{29}{23378744}{5156398}{0}{3276800}}
\expandafter\def\csname GaussFig:o-033\endcsname{{original}{30}{11522444}{2869938}{0}{3276800}}
\expandafter\def\csname GaussFig:o-034\endcsname{{original}{31}{6842138}{2646582}{0}{3276800}}
\expandafter\def\csname GaussFig:o-035\endcsname{{original}{32}{12490766}{5547209}{0}{3276800}}
\expandafter\def\csname GaussFig:o-036\endcsname{{original}{33}{11777866}{6473626}{0}{3276800}}
\expandafter\def\csname GaussFig:o-039\endcsname{{original}{34}{25465726}{11979479}{0}{3276800}}
\expandafter\def\csname GaussFig:o-040\endcsname{{original}{35}{3942227}{6273512}{0}{3276800}}
\expandafter\def\csname GaussFig:o-041\endcsname{{original}{36}{4138362}{4138362}{0}{3276800}}
\expandafter\def\csname GaussFig:o-042\endcsname{{original}{37}{7537538}{1889662}{0}{3276800}}
\expandafter\def\csname GaussFig:o-044\endcsname{{original}{38}{7978104}{2851240}{0}{3276800}}
\expandafter\def\csname GaussFig:o-045\endcsname{{original}{39}{18810796}{6322589}{0}{3276800}}
\expandafter\def\csname GaussFig:o-046\endcsname{{original}{40}{18568600}{8877564}{0}{3276800}}
\expandafter\def\csname GaussFig:o-047\endcsname{{original}{41}{5649944}{5705940}{0}{3276800}}
\expandafter\def\csname GaussFig:o-048\endcsname{{original}{42}{9763373}{5570836}{0}{3276800}}
\expandafter\def\csname GaussFig:o-049\endcsname{{original}{43}{3724946}{8680993}{0}{3276800}}
\expandafter\def\csname GaussFig:o-050\endcsname{{original}{44}{10201159}{6517651}{0}{3276800}}
\expandafter\def\csname GaussFig:o-051\endcsname{{original}{45}{9903564}{3946594}{3946594}{7223394}}
\expandafter\def\csname GaussFig:o-052\endcsname{{original}{46}{7785366}{6331907}{0}{3276800}}
\expandafter\def\csname GaussFig:o-053\endcsname{{original}{47}{6093450}{7546474}{0}{3276800}}
\expandafter\def\csname GaussFig:o-054\endcsname{{original}{48}{5108654}{6516161}{0}{3276800}}
\expandafter\def\csname GaussFig:o-055\endcsname{{original}{49}{24902100}{24701801}{0}{3276800}}
\expandafter\def\csname GaussFig:o-056\endcsname{{original}{50}{24910028}{23623896}{0}{3276800}}
\expandafter\def\csname GaussFig:o-057\endcsname{{original}{51}{13052114}{7679500}{0}{3276800}}
\expandafter\def\csname GaussFig:o-058\endcsname{{original}{52}{10731257}{10988310}{0}{3276800}}
\expandafter\def\csname GaussFig:o-059\endcsname{{original}{53}{10641042}{8005232}{0}{3276800}}
\expandafter\def\csname GaussFig:o-060\endcsname{{original}{54}{5219461}{5322120}{0}{3276800}}
\expandafter\def\csname GaussFig:o-061\endcsname{{original}{55}{10713316}{10209346}{0}{3276800}}
\expandafter\def\csname GaussFig:o-062\endcsname{{original}{56}{13372644}{4674150}{0}{3276800}}
\expandafter\def\csname GaussFig:o-063\endcsname{{original}{57}{27443255}{16263715}{0}{3276800}}
\expandafter\def\csname GaussFig:o-064\endcsname{{original}{58}{9850774}{7885601}{0}{3276800}}
\expandafter\def\csname GaussFig:e-001\endcsname{{english}{1}{16301720}{11017876}{0}{3276800}}
\expandafter\def\csname GaussFig:e-002\endcsname{{english}{2}{5051488}{2903710}{0}{3276800}}
\expandafter\def\csname GaussFig:e-003\endcsname{{english}{3}{13472331}{3408756}{0}{3276800}}
\expandafter\def\csname GaussFig:e-004\endcsname{{english}{4}{2764044}{5732108}{0}{3276800}}
\expandafter\def\csname GaussFig:e-005\endcsname{{english}{5}{4958884}{9181166}{0}{3276800}}
\expandafter\def\csname GaussFig:e-006\endcsname{{english}{6}{2273653}{3951881}{0}{3276800}}
\expandafter\def\csname GaussFig:e-007\endcsname{{english}{7}{7818542}{6491641}{0}{3276800}}
\expandafter\def\csname GaussFig:e-008\endcsname{{english}{8}{2348346}{0}{1996521}{5273321}}
\expandafter\def\csname GaussFig:e-009\endcsname{{english}{9}{15155102}{6866728}{0}{3276800}}
\expandafter\def\csname GaussFig:e-010\endcsname{{english}{10}{13404059}{9848494}{0}{3276800}}
\expandafter\def\csname GaussFig:e-011\endcsname{{english}{11}{6515826}{3304938}{0}{3276800}}
\expandafter\def\csname GaussFig:e-012\endcsname{{english}{12}{20960324}{4203122}{0}{3276800}}
\expandafter\def\csname GaussFig:e-013\endcsname{{english}{13}{720940}{524288}{209760}{3486560}}
\expandafter\def\csname GaussFig:e-014\endcsname{{english}{14}{6104754}{7486936}{0}{3276800}}
\expandafter\def\csname GaussFig:e-015\endcsname{{english}{15}{21730827}{6979940}{0}{3276800}}
\expandafter\def\csname GaussFig:e-016\endcsname{{english}{16}{3875945}{5634754}{0}{3276800}}
\expandafter\def\csname GaussFig:e-017\endcsname{{english}{17}{658610}{491520}{201495}{3478295}}
\expandafter\def\csname GaussFig:e-018\endcsname{{english}{18}{5150044}{3870028}{0}{3276800}}
\expandafter\def\csname GaussFig:e-019\endcsname{{english}{19}{775533}{720896}{120175}{3396975}}
\expandafter\def\csname GaussFig:e-020\endcsname{{english}{20}{764610}{720896}{109252}{3386052}}
\expandafter\def\csname GaussFig:e-024\endcsname{{english}{21}{737280}{720896}{90112}{3366912}}
\expandafter\def\csname GaussFig:e-025\endcsname{{english}{22}{26541675}{11580360}{0}{3276800}}
\expandafter\def\csname GaussFig:e-026\endcsname{{english}{23}{26607210}{10210640}{0}{3276800}}
\expandafter\def\csname GaussFig:e-027\endcsname{{english}{24}{19866528}{7106820}{0}{3276800}}
\expandafter\def\csname GaussFig:e-028\endcsname{{english}{25}{737280}{655360}{139264}{3416064}}
\expandafter\def\csname GaussFig:e-029\endcsname{{english}{26}{21074832}{5522397}{0}{3276800}}
\expandafter\def\csname GaussFig:e-030\endcsname{{english}{27}{639000}{655360}{102920}{3379720}}
\expandafter\def\csname GaussFig:e-031\endcsname{{english}{28}{471840}{524288}{73376}{3350176}}
\expandafter\def\csname GaussFig:e-032\endcsname{{english}{29}{23378744}{5156398}{0}{3276800}}
\expandafter\def\csname GaussFig:e-033\endcsname{{english}{30}{11522444}{2869938}{0}{3276800}}
\expandafter\def\csname GaussFig:e-034\endcsname{{english}{31}{6842138}{2646582}{0}{3276800}}
\expandafter\def\csname GaussFig:e-035\endcsname{{english}{32}{13017033}{5547209}{0}{3276800}}
\expandafter\def\csname GaussFig:e-036\endcsname{{english}{33}{11777866}{6473626}{0}{3276800}}
\expandafter\def\csname GaussFig:e-039\endcsname{{english}{34}{25465726}{11979479}{0}{3276800}}
\expandafter\def\csname GaussFig:e-040\endcsname{{english}{35}{3942227}{6273512}{0}{3276800}}
\expandafter\def\csname GaussFig:e-041\endcsname{{english}{36}{4138362}{4138362}{0}{3276800}}
\expandafter\def\csname GaussFig:e-042\endcsname{{english}{37}{7537538}{1889662}{0}{3276800}}
\expandafter\def\csname GaussFig:e-044\endcsname{{english}{38}{7978104}{2851240}{0}{3276800}}
\expandafter\def\csname GaussFig:e-045\endcsname{{english}{39}{18810796}{6322589}{0}{3276800}}
\expandafter\def\csname GaussFig:e-046\endcsname{{english}{40}{18568600}{8877564}{0}{3276800}}
\expandafter\def\csname GaussFig:e-047\endcsname{{english}{41}{5649944}{5705940}{0}{3276800}}
\expandafter\def\csname GaussFig:e-048\endcsname{{english}{42}{9763373}{5570836}{0}{3276800}}
\expandafter\def\csname GaussFig:e-049\endcsname{{english}{43}{3724946}{8680993}{0}{3276800}}
\expandafter\def\csname GaussFig:e-050\endcsname{{english}{44}{10079165}{6517651}{0}{3276800}}
\expandafter\def\csname GaussFig:e-051\endcsname{{english}{45}{9903564}{3946594}{3946594}{7223394}}
\expandafter\def\csname GaussFig:e-052\endcsname{{english}{46}{7785366}{6331907}{0}{3276800}}
\expandafter\def\csname GaussFig:e-053\endcsname{{english}{47}{6093450}{7546474}{0}{3276800}}
\expandafter\def\csname GaussFig:e-054\endcsname{{english}{48}{5108654}{6516161}{0}{3276800}}
\expandafter\def\csname GaussFig:e-055\endcsname{{english}{49}{24902100}{24701801}{0}{3276800}}
\expandafter\def\csname GaussFig:e-056\endcsname{{english}{50}{24910028}{23578668}{0}{3276800}}
\expandafter\def\csname GaussFig:e-057\endcsname{{english}{51}{13052114}{7679500}{0}{3276800}}
\expandafter\def\csname GaussFig:e-058\endcsname{{english}{52}{10937467}{10945505}{0}{3276800}}
\expandafter\def\csname GaussFig:e-059\endcsname{{english}{53}{10628347}{7636413}{0}{3276800}}
\expandafter\def\csname GaussFig:e-060\endcsname{{english}{54}{5219461}{5322120}{0}{3276800}}
\expandafter\def\csname GaussFig:e-061\endcsname{{english}{55}{10713316}{10209342}{0}{3276800}}
\expandafter\def\csname GaussFig:e-062\endcsname{{english}{56}{13044964}{4674150}{0}{3276800}}
\expandafter\def\csname GaussFig:e-063\endcsname{{english}{57}{27443255}{16263715}{0}{3276800}}
\expandafter\def\csname GaussFig:e-064\endcsname{{english}{58}{9850774}{7885601}{0}{3276800}}
\expandafter\def\csname GaussFig:g-001\endcsname{{german}{1}{16301720}{10890446}{0}{3276800}}
\expandafter\def\csname GaussFig:g-002\endcsname{{german}{2}{5051488}{2903710}{0}{3276800}}
\expandafter\def\csname GaussFig:g-003\endcsname{{german}{3}{13472331}{3408756}{0}{3276800}}
\expandafter\def\csname GaussFig:g-004\endcsname{{german}{4}{2764044}{5732108}{0}{3276800}}
\expandafter\def\csname GaussFig:g-005\endcsname{{german}{5}{4958884}{9181166}{0}{3276800}}
\expandafter\def\csname GaussFig:g-006\endcsname{{german}{6}{2273653}{3951881}{0}{3276800}}
\expandafter\def\csname GaussFig:g-007\endcsname{{german}{7}{7818542}{6491641}{0}{3276800}}
\expandafter\def\csname GaussFig:g-008\endcsname{{german}{8}{2348346}{0}{1996521}{5273321}}
\expandafter\def\csname GaussFig:g-009\endcsname{{german}{9}{15155102}{6866728}{0}{3276800}}
\expandafter\def\csname GaussFig:g-010\endcsname{{german}{10}{13404059}{9848494}{0}{3276800}}
\expandafter\def\csname GaussFig:g-011\endcsname{{german}{11}{6515826}{3304938}{0}{3276800}}
\expandafter\def\csname GaussFig:g-012\endcsname{{german}{12}{20960324}{4203122}{0}{3276800}}
\expandafter\def\csname GaussFig:g-013\endcsname{{german}{13}{720940}{524288}{209760}{3486560}}
\expandafter\def\csname GaussFig:g-014\endcsname{{german}{14}{6104754}{7486936}{0}{3276800}}
\expandafter\def\csname GaussFig:g-015\endcsname{{german}{15}{21730827}{6979940}{0}{3276800}}
\expandafter\def\csname GaussFig:g-016\endcsname{{german}{16}{3875945}{5634754}{0}{3276800}}
\expandafter\def\csname GaussFig:g-017\endcsname{{german}{17}{658610}{491520}{201495}{3478295}}
\expandafter\def\csname GaussFig:g-018\endcsname{{german}{18}{5150044}{3870028}{0}{3276800}}
\expandafter\def\csname GaussFig:g-019\endcsname{{german}{19}{775533}{720896}{120175}{3396975}}
\expandafter\def\csname GaussFig:g-020\endcsname{{german}{20}{764610}{720896}{109252}{3386052}}
\expandafter\def\csname GaussFig:g-024\endcsname{{german}{21}{737280}{720896}{90112}{3366912}}
\expandafter\def\csname GaussFig:g-025\endcsname{{german}{22}{26541675}{11580360}{0}{3276800}}
\expandafter\def\csname GaussFig:g-026\endcsname{{german}{23}{26607210}{10210640}{0}{3276800}}
\expandafter\def\csname GaussFig:g-027\endcsname{{german}{24}{19866528}{7106820}{0}{3276800}}
\expandafter\def\csname GaussFig:g-028\endcsname{{german}{25}{737280}{655360}{139264}{3416064}}
\expandafter\def\csname GaussFig:g-029\endcsname{{german}{26}{20634820}{5522397}{0}{3276800}}
\expandafter\def\csname GaussFig:g-030\endcsname{{german}{27}{639000}{655360}{102920}{3379720}}
\expandafter\def\csname GaussFig:g-031\endcsname{{german}{28}{471840}{524288}{73376}{3350176}}
\expandafter\def\csname GaussFig:g-032\endcsname{{german}{29}{23378744}{5156398}{0}{3276800}}
\expandafter\def\csname GaussFig:g-033\endcsname{{german}{30}{11522444}{2869938}{0}{3276800}}
\expandafter\def\csname GaussFig:g-034\endcsname{{german}{31}{6842138}{2646582}{0}{3276800}}
\expandafter\def\csname GaussFig:g-035\endcsname{{german}{32}{12601996}{5547209}{0}{3276800}}
\expandafter\def\csname GaussFig:g-036\endcsname{{german}{33}{11777866}{6473626}{0}{3276800}}
\expandafter\def\csname GaussFig:g-039\endcsname{{german}{34}{25465726}{11979479}{0}{3276800}}
\expandafter\def\csname GaussFig:g-040\endcsname{{german}{35}{3942227}{6273512}{0}{3276800}}
\expandafter\def\csname GaussFig:g-041\endcsname{{german}{36}{4138362}{4138362}{0}{3276800}}
\expandafter\def\csname GaussFig:g-042\endcsname{{german}{37}{7537538}{1889662}{0}{3276800}}
\expandafter\def\csname GaussFig:g-044\endcsname{{german}{38}{7978104}{2851240}{0}{3276800}}
\expandafter\def\csname GaussFig:g-045\endcsname{{german}{39}{18810796}{6322589}{0}{3276800}}
\expandafter\def\csname GaussFig:g-046\endcsname{{german}{40}{18568600}{8877564}{0}{3276800}}
\expandafter\def\csname GaussFig:g-047\endcsname{{german}{41}{5649944}{5705940}{0}{3276800}}
\expandafter\def\csname GaussFig:g-048\endcsname{{german}{42}{9763373}{5570836}{0}{3276800}}
\expandafter\def\csname GaussFig:g-049\endcsname{{german}{43}{3724946}{8680993}{0}{3276800}}
\expandafter\def\csname GaussFig:g-050\endcsname{{german}{44}{10201159}{6517651}{0}{3276800}}
\expandafter\def\csname GaussFig:g-051\endcsname{{german}{45}{9903564}{3946594}{3946594}{7223394}}
\expandafter\def\csname GaussFig:g-052\endcsname{{german}{46}{7785366}{6331907}{0}{3276800}}
\expandafter\def\csname GaussFig:g-053\endcsname{{german}{47}{6093450}{7546474}{0}{3276800}}
\expandafter\def\csname GaussFig:g-054\endcsname{{german}{48}{5108654}{6516161}{0}{3276800}}
\expandafter\def\csname GaussFig:g-055\endcsname{{german}{49}{24902100}{24701801}{0}{3276800}}
\expandafter\def\csname GaussFig:g-056\endcsname{{german}{50}{24910028}{23623896}{0}{3276800}}
\expandafter\def\csname GaussFig:g-057\endcsname{{german}{51}{13052114}{7679500}{0}{3276800}}
\expandafter\def\csname GaussFig:g-058\endcsname{{german}{52}{10731257}{10988310}{0}{3276800}}
\expandafter\def\csname GaussFig:g-059\endcsname{{german}{53}{10739166}{8005232}{0}{3276800}}
\expandafter\def\csname GaussFig:g-060\endcsname{{german}{54}{5219461}{5322120}{0}{3276800}}
\expandafter\def\csname GaussFig:g-061\endcsname{{german}{55}{10713316}{10209346}{0}{3276800}}
\expandafter\def\csname GaussFig:g-062\endcsname{{german}{56}{13372644}{4674150}{0}{3276800}}
\expandafter\def\csname GaussFig:g-063\endcsname{{german}{57}{27443255}{16263715}{0}{3276800}}
\expandafter\def\csname GaussFig:g-064\endcsname{{german}{58}{9850774}{7885601}{0}{3276800}}

%% file: gauss_werke_11_1_about.tex
\begin{titlepage}
\centering
\vspace*{2.2cm}
{\Large Carl Friedrich Gauss\par}
\vspace{1.2em}
{\Huge Collected Works\par}
\vspace{0.4em}
{\large (Werke)\par}
\vspace{1.4em}
{\LARGE Volume XI, Part 1\par}
\vspace{0.6em}
{\large G\"ottingen, 1927\par}
\vspace{2em}
{\large Supplements to physics, chronology and astronomy: mechanics, measures\\ and weights; magnetism and galvanism; dioptrics; chronology; orbit\\ determination, observations and instruments; the motion of the solar system\par}
\vspace{2.5em}
{\large \hyperlink{part-orig}{Part I. Original text (German and Latin)}\par\medskip \hyperlink{part-en}{Part II. English translation}\par\medskip \hyperlink{part-de}{Part III. Modern German translation}\par}
\vfill
{\small \textbf{AI-transcribed original; AI-translated English and modern German, under the coordination of Floris Alderliefste.}\par\medskip
Original transcription, editable drawings and typesetting: OpenAI GPT-6 Astra, reasoning effort max (scan leaves up to 342); the leaves added on 9~December 2026: Claude Opus~5.5 (Anthropic), effort high (transcription) and effort max (assembly, typesetting, checks). Translations: OpenAI GPT-6.2 Sol and GPT-6.1 Sol, reasoning effort max, 8~December 2026; the remaining part files: Claude Opus~5.5 (Anthropic), effort high, 15~December 2026. This one-document form: Claude Opus~5.5 (Anthropic), effort max, 15~December 2026.\par\medskip
Clemens Schaefer's remarks and footnotes, whose rights are not ours, are left out of this deposit; the complete editions are on GitHub. The other historical texts are in the public domain. Where any rights exist in the AI-produced transcription, translations, corrections and typesetting, they are dedicated to the public domain under CC0~1.0.\par}
\end{titlepage}

\chapter*{Contents}
\markboth{Contents}{Contents}
\noindent\emph{Page numbers here count the pages of this PDF; each part keeps its own page numbers inside.}\par\medskip
\DepositEntry{0}{About this deposit}{deposit-about}
\DepositEntry{-1}{Part I. Original text}{part-orig}
\DepositEntry{0}{PHYSIK. NACHTRÄGE ZUM BANDE V.}{orig-div-6-0}
\DepositEntry{0}{[MECHANIK, MASS UND MESSEN.]}{orig-div-8-0}
\DepositEntry{0}{[MAGNETISMUS UND GALVANISMUS.]}{orig-div-60-0}
\DepositEntry{0}{[DIOPTRIK.]}{orig-div-122-0}
\DepositEntry{0}{VERMISCHTES ZUR PHYSIK.}{orig-div-176-0}
\DepositEntry{0}{CHRONOLOGIE. NACHTRÄGE ZU BAND VI.}{orig-div-202-0}
\DepositEntry{0}{THEORETISCHE ASTRONOMIE. NACHTRÄGE ZU DEN BÄNDEN VI UND VII.}{orig-div-224-0}
\DepositEntry{0}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. NACHTRÄGE ZU BAND VI.}{orig-div-264-0}
\DepositEntry{0}{BEWEGUNG DES SONNENSYSTEMS.}{orig-div-410-0}
\DepositEntry{0}{BERICHTIGUNGEN UND ERGÄNZUNGEN.}{orig-div-512-0}
\DepositEntry{0}{BEMERKUNGEN ZUR ERSTEN ABTEILUNG DES ELFTEN BANDES.}{orig-div-514-0}
\DepositEntry{0}{INHALT.}{orig-div-515-0}
\DepositEntry{0}{Zur digitalen Ausgabe}{orig-notice}
\DepositEntry{-1}{Part II. English translation}{part-en}
\DepositEntry{0}{PHYSICS. SUPPLEMENTS TO VOLUME V.}{en-div-6-0}
\DepositEntry{0}{[MECHANICS, MEASURE AND MEASUREMENT.]}{en-div-8-0}
\DepositEntry{0}{[MAGNETISM AND GALVANISM.]}{en-div-60-0}
\DepositEntry{0}{[DIOPTRICS.]}{en-div-122-0}
\DepositEntry{0}{MISCELLANY ON PHYSICS.}{en-div-176-0}
\DepositEntry{0}{CHRONOLOGY. SUPPLEMENTS TO VOLUME VI.}{en-div-202-0}
\DepositEntry{0}{THEORETICAL ASTRONOMY. SUPPLEMENTS TO VOLUMES VI AND VII.}{en-div-224-0}
\DepositEntry{0}{PRACTICAL AND SPHERICAL ASTRONOMY. SUPPLEMENTS TO VOLUME VI.}{en-div-264-0}
\DepositEntry{0}{MOTION OF THE SOLAR SYSTEM.}{en-div-410-0}
\DepositEntry{0}{CORRECTIONS AND ADDITIONS.}{en-div-512-0}
\DepositEntry{0}{REMARKS ON THE FIRST PART OF THE ELEVENTH VOLUME.}{en-div-514-0}
\DepositEntry{0}{CONTENTS.}{en-div-515-0}
\DepositEntry{0}{About this translation}{en-translation-notice}
\DepositEntry{-1}{Part III. Modern German translation}{part-de}
\DepositEntry{0}{PHYSIK. NACHTRÄGE ZU BAND V.}{de-div-6-0}
\DepositEntry{0}{[MECHANIK, MASS UND MESSEN.]}{de-div-8-0}
\DepositEntry{0}{[MAGNETISMUS UND GALVANISMUS.]}{de-div-60-0}
\DepositEntry{0}{[DIOPTRIK.]}{de-div-122-0}
\DepositEntry{0}{VERMISCHTES ZUR PHYSIK.}{de-div-176-0}
\DepositEntry{0}{CHRONOLOGIE. NACHTRÄGE ZU BAND VI.}{de-div-202-0}
\DepositEntry{0}{THEORETISCHE ASTRONOMIE. NACHTRÄGE ZU DEN BÄNDEN VI UND VII.}{de-div-224-0}
\DepositEntry{0}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. NACHTRÄGE ZU BAND VI.}{de-div-264-0}
\DepositEntry{0}{BEWEGUNG DES SONNENSYSTEMS.}{de-div-410-0}
\DepositEntry{0}{BERICHTIGUNGEN UND ERGÄNZUNGEN.}{de-div-512-0}
\DepositEntry{0}{BEMERKUNGEN ZUR ERSTEN ABTEILUNG DES ELFTEN BANDES.}{de-div-514-0}
\DepositEntry{0}{INHALT.}{de-div-515-0}
\DepositEntry{0}{Zu dieser Übersetzung}{de-translation-notice}

\chapter*{About this deposit}\hypertarget{deposit-about}{}\zlabel{deposit-about}
\markboth{About this deposit}{About this deposit}

\section*{This volume}
The first part of Volume~XI of Gauss's collected works (\emph{Carl Friedrich Gauss Werke, Elften Bandes erste Abteilung}, Gesellschaft der Wissenschaften zu G\"ottingen, in Kommission bei Julius Springer in Berlin, 1927), headed \emph{Nachtr\"age zur Physik, Chronologie und Astronomie} in its contents, holds supplements to Gauss's work in physics, chronology and astronomy: the official reports on the Hannover standard foot and pound and the letters on mechanics, measures and weights and the proof of the earth's rotation; the report on a building for magnetic observations, the notes on the calculation of magnetic forces and the magnetic correspondence; the notes and letters on dioptrics; miscellaneous pieces on physics, among them the letters to Wilhelm Weber and the reduction of the interactions of galvanic currents and magnetism to absolute measures; the papers and notes on chronology, among them the rule for the date of Easter; orbit determination, the observations of the Brunswick years and in G\"ottingen, the circular micrometer, the heliometer, the instruments of the G\"ottingen observatory, the diameter of the sun, the Reichenbach meridian circle and pieces on spherical and practical astronomy; and the motion of the solar system. The editors' remarks stand with each piece, and the volume ends with its corrections and contents. This deposit gives the volume three times, in this order:
\begin{itemize}
\item Part I, the original text, German and Latin, transcribed from the scan;
\item Part II, an English translation;
\item Part III, a modern German translation.
\end{itemize}
Each part keeps its own title pages and page numbers. The contents page links to each part, to the divisions of the volume in it, under that part's own headings, and to its edition notice; the PDF opens with its bookmarks, which lead to the same places. The editions set no bookmarks inside the volume; these were added for this deposit at the first page of each division. The volume's own contents stand at the end of each part. Marks of the form \emph{native-NNN} in the source files record where a page of the scan begins.

\section*{Source}
The text follows the copy of the 1927 volume at the G\"ottinger Digitalisierungszentrum, PPN236020595 (\url{https://gdz.sub.uni-goettingen.de/id/PPN236020595}), scan leaves 2--4, 6, 8--200, 202, 204--224, 226--262, 264, 266--406 and 410--524 (leaves 407--409 are blank). The copy held by the Hong Kong University of Science and Technology Library (\url{https://lbezone.hkust.edu.hk/obj/4/o/b761099/v11,1/pg00011.jpg}) was consulted where the principal scan is cut off or unclear, as the original-language edition's notice describes place by place.

\section*{Who made it}
The transcription, the translations, the corrections and the typesetting are AI-produced:
\begin{itemize}
\item the original-language transcription up to scan leaf 342, its editable drawings and its typesetting: OpenAI GPT-6 Astra at reasoning effort max, as the repository's credits for the original-language editions give it (October--November 2026); the edition's own notice says that text, formulas and figures were transcribed into editable LaTeX and typeset by an AI;
\item leaf 4 (the general title with the portrait) and leaves 343--406 and 410--524, added on 9~December 2026: transcribed on 8~December 2026 by Claude Opus~5.5 (Anthropic) at effort high over the Message Batches API, one request per scan leaf; assembled, typeset and checked against the scan on single leaves on 9~December 2026 by Claude Opus~5.5 at effort max;
\item the English translation: OpenAI GPT-6.2 Sol at reasoning effort max, 118 of its 205 part files, and OpenAI GPT-6.1 Sol at reasoning effort max, 16 part files, over the OpenAI Batch API on 8~December 2026 (1 further part file has passages by both); Claude Opus~5.5 (Anthropic), the other 70 part files, over the Anthropic Message Batches API on 15~December 2026, 69 at effort high and 1 with passages at effort high and xhigh;
\item the modern German translation: OpenAI GPT-6.2 Sol at reasoning effort max, 168 of its 205 part files, over the OpenAI Batch API on 8~December 2026; Claude Opus~5.5 (Anthropic) at effort high, the other 37, over the Anthropic Message Batches API on 15~December 2026;
\item this one-document form for Hexagon, which accepts pdfLaTeX sources only: Claude Opus~5.5 (Anthropic) at effort max, 15~December 2026. The three editions were typeset as separate books with XeLaTeX; here they are set with pdfLaTeX in Latin Modern, on the editions' own page size, with the editions' words unchanged. The astronomical signs, which the editions take from a system font, are set from the wasy fonts of the TeX distribution, and the curled beta from a one-glyph PDF of the series that carries it as text; the pound sign (\,{\small\GaussLbBar}\,) is made of the letters l and b with a bar, as no font of the TeX distribution has it; each copies as its Unicode character.
\end{itemize}
\nolinkurl{TRANSLATED_BY.tsv} in each translated edition names the model and its setting for every part file.

\section*{How the editions were made}
\emph{Transcription.} The original-language edition is editable LaTeX throughout: prose, formulas, tables, historical notes and the drawings, which are TikZ code; the engraved portrait of the general title is the one image. Original spellings, punctuation and mathematical irregularities are kept, and the readings that stay doubtful are described in the edition's notice or marked in the source.

\emph{Translations.} They follow the original-language edition of 9~December 2026 line for line: every line of every part file has its line, and every formula, table, figure and page mark stands as it stands there. Gauss's original-language text remains the mathematical source. The German translation renders the historical German in modern German and translates the Latin, with the historical originals in Part~I.

\section*{Check state}
The original-language edition's notice records where the second scan was used and the readings that remain doubtful. Of the leaves added on 9~December 2026, eighteen were checked against the scan (\nolinkurl{CHECKED_PAGES.tsv}): six line by line, and twelve more looked at whole where an automatic comparison with a reading by OCR had singled them out; their uncertain readings are marked in the source, with the more likely reading printed, and listed with the other readings the scan allows in \nolinkurl{DOUBTS.tsv}. This deposit follows the edition as it stood on 9~December 2026. The translations were checked by script: every translated line keeps the LaTeX commands, dollar signs, braces, footnote marks and numbers of its source line, no line with words in the source is empty, and no text is replaced by a bracketed note; in 7 lines of the English and 14 of the German translation of 8~December, a line-end command, a row of dots or a paragraph opening that the translation had lost was restored from the source line on 15~December. No second model has read the translations against the source for meaning. The translations are drafts, as their notices say, because the transcription they follow has not yet been read a second time against the scans. Corrections are welcome.

\section*{Human work used}
The volume's editors and the authors of its remarks keep their attributions: Clemens Schaefer, with the contributions of H.~Boegehold that he credits, for physics; Alfred Loewy for chronology; M.~Brendel for astronomy; O.~Birck for the motion of the solar system; and L.~Schlesinger. So do the correspondents whose letters the volume prints, among them Gerling, Olbers, Bessel, Schumacher, Encke, M\"obius, Alexander von Humboldt and Wilhelm Weber. Our translations are not attributed to them.

\section*{Rights}
The texts of Gauss and of the historical editors and authors who died in 1955 or earlier and whose texts were first published in 1930 or earlier are in the public domain in the European Union and the United States. The AI-produced transcription, translations, corrections and typesetting are dedicated to the public domain under CC0~1.0 (\url{https://creativecommons.org/publicdomain/zero/1.0/}).

The remarks of Clemens Schaefer, with the contributions of H.~Boegehold that he credits, are texts of later scholars whose rights belong to them or their heirs. This deposit leaves them out, in the original and in both translations, and prints one line in the place of each. The complete editions, with these remarks and Schaefer's footnotes, are in the repository named below. Left out (the pages are those of the 1927 volume):
\begin{itemize}
\item Schaefer's remark on the two official reports on the Hannover standard foot and pound (page 15);
\item Schaefer's closing remark on the letters on the proof of the earth's rotation, after Gauss's letter to Alexander von Humboldt (page 45);
\item Schaefer's remarks on the notes on the calculation of magnetic forces [2.], [3.], [5.], [6.] and [7.], [8.], [9.], [11.] and [12.] (pages 61--71);
\item the explanations of the dioptrical notes [I.] to [III.], by Schaefer with Boegehold's contributions (pages 128--130);
\item Schaefer's explanations of [IV.], \emph{Aufgabe aus der Dioptrik} (pages 132--134);
\item Schaefer's explanations of [V.], \emph{Achromatische Doppelobjective, ohne R\"ucksicht auf Dicke und Abstand}, based on a written communication from Boegehold (pages 138--142);
\item Schaefer's explanations of [VI.], \emph{Reflexion von der hintern Fl\"ache einer Linse} (page 144);
\item Schaefer's remark on the reduction of the interactions of galvanic currents and magnetism to absolute measures (page 195);
\item Schaefer's footnotes in square brackets in the physics part (pages 1--195), 106 in all, with their marks, and the star signs by which one of them marks two passages of the manuscript (page 71); no line stands in their place, and Gauss's own footnotes stay.
\end{itemize}

\section*{The XeLaTeX editions}
The three editions as separate books with their PDFs, together with the other volumes, are at \url{https://github.com/KokunoYumeto/gauss-collected-works}.

%% file: gauss_werke_11_1_original.tex
\selectlanguage{german}
\setlength{\parindent}{1.2em}
\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\pagestyle{fancy}\fancyhf{}\fancyfoot[C]{\thepage}
\GaussNewcommand{\headrulewidth}{0pt}\raggedbottom
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}\label{\EdPrefix native-#1}}
\GaussNewcommand{\NoSourceHead}{\fancyhead{}\fancyfoot[L]{}\fancyfoot[R]{}}
\GaussNewcommand{\HistoricalHead}[3]{\NoSourceHead\fancyhead[#2]{\small #1}\fancyhead[C]{\fontsize{7.5}{9}\selectfont #3}}
\GaussNewcommand{\HistoricalFoot}[2]{\fancyfoot[L]{\small #1}\fancyfoot[R]{\small #2}}

\providecommand{\SourceUncertain}[2]{#1}
\providecommand{\AstroFont}{}
\providecommand{\GreekFont}{}
\providecommand{\CyrFont}{}
\providecommand{\SignSerif}{}
\GaussNewcommand{\AstroSign}[1]{\ensuremath{\mathord{\text{\GaussSignCode{#1}}}}}
\providecommand{\Sun}{\AstroSign{2609}}\providecommand{\SunSign}{\AstroSign{2609}}\providecommand{\SignSun}{\AstroSign{2609}}
\providecommand{\Sunsign}{\AstroSign{2609}}\providecommand{\AstroSun}{\AstroSign{2609}}
\providecommand{\MoonSign}{\AstroSign{263E}}\providecommand{\Moon}{\AstroSign{263E}}\providecommand{\SignMoon}{\AstroSign{263E}}
\providecommand{\AstroMoon}{\AstroSign{263E}}
\providecommand{\SignEarth}{\AstroSign{2641}}\providecommand{\AstroEarth}{\AstroSign{2641}}
\providecommand{\Mercury}{\AstroSign{263F}}\providecommand{\PlanetMercury}{\AstroSign{263F}}
\providecommand{\Venus}{\AstroSign{2640}}\providecommand{\PlanetVenus}{\AstroSign{2640}}
\providecommand{\Mars}{\AstroSign{2642}}\providecommand{\PlanetMars}{\AstroSign{2642}}\providecommand{\mars}{\AstroSign{2642}}
\providecommand{\Jupiter}{\AstroSign{2643}}\providecommand{\PlanetJupiter}{\AstroSign{2643}}\providecommand{\jupiter}{\AstroSign{2643}}
\providecommand{\Saturn}{\AstroSign{2644}}\providecommand{\PlanetSaturn}{\AstroSign{2644}}\providecommand{\Saturnsign}{\AstroSign{2644}}
\providecommand{\Uranus}{\AstroSign{2645}}
\providecommand{\Ceres}{\AstroSign{26B3}}\providecommand{\Pallas}{\AstroSign{26B4}}\providecommand{\PallasSign}{\AstroSign{26B4}}
\providecommand{\PlanetPallas}{\AstroSign{26B4}}\providecommand{\Juno}{\AstroSign{26B5}}\providecommand{\Vesta}{\AstroSign{26B6}}
\providecommand{\AscNode}{\AstroSign{260A}}\providecommand{\AscendingNode}{\AstroSign{260A}}\providecommand{\Node}{\AstroSign{260A}}
\providecommand{\Knoten}{\AstroSign{260A}}\providecommand{\DescNode}{\AstroSign{260B}}
\providecommand{\Conjunction}{\AstroSign{260C}}\providecommand{\Opposition}{\AstroSign{260D}}
\providecommand{\VernalEquinox}{\AstroSign{2648}}
\providecommand{\PointingHand}{\AstroSign{261B}}
\providecommand{\Thaler}{{\GaussResponse}}
\providecommand{\Reichsthaler}{\raisebox{.3ex}{\scriptsize.}\kern-.05em\textit{\textflorin{}}}
\providecommand{\ThalerSign}{\raisebox{.3ex}{\scriptsize.}\kern-.05em\textit{\textflorin{}}}
\providecommand{\UprightNeq}{\mathrel{\ooalign{$=$\cr\hidewidth$\vert$\hidewidth\cr}}}
\providecommand{\varbeta}{\text{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}}
\providecommand{\GreekText}[1]{{\GreekFont #1}}
\providecommand{\CyrText}[1]{{\CyrFont #1}}
\providecommand{\cyrillicfont}{\CyrFont}
\providecommand{\TextFraktur}[1]{\textfrak{#1}}
\providecommand{\SourcePlate}[2]{\begin{center}\includegraphics[width=\linewidth]{#1}\end{center}}

\providecommand{\OtherRightsOmittedText}[1]{[\textit{A passage by #1 is left out of this deposit: its rights belong to its author or
  heirs. It is in our edition on GitHub.}]}
\ifcsname OtherRights\endcsname\expandafter\RenewEnviron\else\expandafter\NewEnviron\fi{OtherRights}[1]{%
  \ifOmitOtherRights\par\noindent\OtherRightsOmittedText{#1}\par
  \else\par\BODY\par\fi}
\GaussNewcommand{\SourceScope}{2--4, 6, 8--200, 202, 204--224, 226--262, 264, 266--406, 410--524}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}
\OmitOtherRightstrue


\clearpage\begingroup\NoSourceHead\SourceLeaf{2}
\begin{center}
\vspace*{.65in}
{\Large CARL FRIEDRICH GAUSS}\\[.4in]
{\Huge WERKE}\\[.5in]
{\large ELFTEN BANDES ERSTE ABTEILUNG}\\[.55in]
{\small HERAUSGEGEBEN}\\[.3in]
{\small VON DER}\\[.3in]
GESELLSCHAFT DER WISSENSCHAFTEN\\[.3in]
{\small ZU}\\[.3in]
{\Large\textls[120]{GÖTTINGEN}}
\vfill
IN KOMMISSION BEI JULIUS SPRINGER IN BERLIN\\[.15in]
1927.
\end{center}
\clearpage\SourceLeaf{3}\NoSourceHead
\begin{center}
\vspace*{2.3in}
{\Large CARL FRIEDRICH GAUSS WERKE}\\[.5in]
{\large BAND XI\,{\normalsize 1}.}
\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{4}\NoSourceHead
\begin{center}
{\Huge CARL FRIEDRICH GAUSS}\\[.45in]
{\fontsize{40}{46}\selectfont\bfseries WERKE}\\[.6in]
{\large \textls[100]{ELFTEN BANDES ERSTE ABTEILUNG.}}\\[.6in]
\includegraphics[width=2.1in]{orig_XI1_s0004_portrait.png}\\[.7in]
{\footnotesize HERAUSGEGEBEN}\\[.12in]
{\scriptsize VON DER}\\[.12in]
{\large GESELLSCHAFT DER WISSENSCHAFTEN}\\[.12in]
{\scriptsize ZU}\\[.12in]
{\Large \textls[400]{GÖTTINGEN.}}\\[.15in]
{\large IN KOMMISSION BEI JULIUS SPRINGER IN BERLIN.}\\[.15in]
{\large 1927.}
\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\pdfbookmark[0]{PHYSIK. NACHTRÄGE ZUM BANDE V.}{orig-div-6-0}\hypertarget{orig-div-6-0}{}\zlabel{orig-div-6-0}\SourceLeaf{6}
\begin{center}
\vspace*{2.5in}
{\Large PHYSIK.}\\[.45in]
{\large NACHTRÄGE ZUM BANDE V.}
\end{center}
\HistoricalFoot{XI.}{1}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\pdfbookmark[0]{[MECHANIK, MASS UND MESSEN.]}{orig-div-8-0}\hypertarget{orig-div-8-0}{}\zlabel{orig-div-8-0}\SourceLeaf{8}
\begin{center}
{\Large [MECHANIK, MASS UND MESSEN.]}\\[1.3em]
{\large [AMTLICHE BERICHTE.]}\\[1.3em]
[I.]\\[.7em]
BERICHT ÜBER DIE DARSTELLUNG DER HANNOVERSCHEN\\
NORMALFUSSE.
\end{center}
\noindent\hspace*{\parindent}Da ein einfacher Fuss eine gar zu kleine Länge ist, um sich zu einem
Normal-Maasse zu eignen, so habe ich vorgezogen, die Länge von zwei Fuss
darzustellen, wobei zugleich der Umstand, dass diese Länge nach der gesetzlichen
Bestimmung genau 23 englischen Zollen gleich sein soll, eine nicht
unbedeutende Erleichterung gewährte.

Das englische Maass war gegeben durch einen von \textsc{Dollond} in London
1828 aus geschlagenem Messing verfertigen Yard, mit 6 überzähligen Zollen,
also zusammen \(3\frac{1}{2}\) englische Fuss haltend. Vor der Ablieferung war dieser
Maassstab durch den Capitaine \textsc{Kater} mit dem englischen Standard-Yard
verglichen, welcher bekanntlich seitdem in dem Brande des englischen Parlamentshauses
vernichtet ist, von welchem aber mehrere in grösster Schärfe
verglichene Copien noch vorhanden sind. Jene Vergleichung bezog sich aber
nur auf die ganze Länge des Yard auf dem \textsc{Dollond}schen Maassstabe, d. i. auf
das Stück zwischen dem 0 Strich und dem 36 Zoll-Strich, welches Stück
um \(\frac{27}{100{,}000}\) des englischen Zolls kleiner gefunden wurde, als der Standard-Yard.
In solchen Einhunderttausend-Theilen des englischen Zolls werde ich
auch alle in gegenwärtigem Berichte vorkommenden Angaben ausdrücken.
\HistoricalFoot{}{1\textsuperscript{*}}

\clearpage\SourceLeaf{9}\HistoricalHead{4}{L}{PHYSIK, AMTLICHE BERICHTE.}
In Beziehung auf den erwähnten Unterschied von 27 Theilen wird es
nöthig sein, hier noch eine Erläuterung beizufügen. Er beträgt etwa die Dicke
eines feinen Spinnefadens und bezeichnet zugleich ungefähr den Grad von
Genauigkeit, womit ein geschickter Künstler vermittelst des Reisserwerks ein
gegebenes Maass zu copiren vermag, während die nachherige \textls[120]{Prüfung}, oder
was dasselbe ist, die Vergleichung zweier fertig vorliegender Maasse, vermittelst
eines guten Comparators allerdings einer bedeutend grösseren Schärfe
fähig ist, ohne jedoch jemals \textls[120]{Einen einzelnen Theil} verbürgen zu können.
Bei dem \textls[120]{ersteren} Geschäfte hingegen (der mechanischen Arbeit) kann der
Künstler nur dadurch eine grössere Schärfe erreichen, dass er nicht ermüdet,
die noch nicht genügend genau befundenen Endstriche so lange wieder wegzuschleifen
und durch neue Versuche zu ersetzen, bis endlich ein Versuch
zur Zufriedenheit gelingt: allein der grosse Zeitaufwand, welchen eben die
jedesmahligen Prüfungen selbst kosten, muss natürlich hierbei eine Grenze
setzen, zumahl da in Beziehung auf die gewöhnlichen Zwecke dergleichen
kleine Unterschiede für Nichts zu achten sind, in Beziehung auf die allerfeinsten
Bedürfnisse hingegen die genaue \textls[120]{Kenntniss der Grösse} des zurückgebliebenen
Unterschiedes eben so gut ist, wie eine ganz vollkommene Gleichheit.

Wären nun die einzelnen Zölle, in welche der \textsc{Dollond}sche Yard eingetheilt
ist, unter sich vollkommen gleich, so würde zur Darstellung des genauen
Hannoverschen Doppelfusses nichts weiter erforderlich gewesen sein, als ihn
um \(17\frac{1}{4}\) Theile grösser zu machen, als die Länge von 23 solcher Zollabtheilungen,
und mir selbst würde dann bloss die Beaufsichtigung der erwähnten
Prüfungen vermittelst des Comparators obgelegen haben. Da aber jene vollkommene
Gleichheit eine ganz unzulässige Voraussetzung war, so musste ich
zuvor mich der langwierigen Arbeit unterziehen, die stattfindenden Ungleichheiten
in den einzelnen Zollen mit möglichster Schärfe auszumitteln, deren
Hauptresultate ich hierhersetze.

1. Die Entfernung zwischen dem 0 Strich und dem 4 Zoll-Strich fand
sich 25,5 Theile kleiner, die Entfernung zwischen dem 32 Zoll-Strich hingegen
und dem Endstrich, oder dem 36 Zoll-Strich, um 13,6 Theile grösser
als der neunte Theil des ganzen Yard von 0 bis 36 Zoll.

2. Der Abstand zwischen dem 0 Strich und dem 9 Zoll-Strich fand
sich 19,1 Theile kleiner, hingegen der Abstand zwischen dem 27 Zoll-Strich
\clearpage\SourceLeaf{10}\HistoricalHead{5}{R}{ÜBER DIE HANNOVERSCHEN NORMALFUSSE.}
\noindent und dem Endstrich um 11,5 Theile grösser, als der vierte Theil des ganzen
Yard.

Hieraus ergibt sich die Folge, dass

1. der Abstand zwischen dem 4 Zoll-Strich und dem 27 Zoll-Strich um
14 Theile,

2. der Abstand zwischen dem 9 Zoll-Strich und dem 32 Zoll-Strich um
5,5 Theile grösser ist, als \(\frac{23}{36}\) vom ganzen Yard, oder als 23 Zoll desselben
sein würden, wenn alle 36 vollkommen gleich wären.

Es muss mithin der wahre Hannoversche Doppelfuss um 3,25 Theile
grösser gemacht werden, als der erste Abstand (von 4\textsuperscript{z}—27\textsuperscript{z}) oder um 11,75
Theile grösser, als der zweite Abstand (von 9\textsuperscript{z}—32\textsuperscript{z}).

Diese beiden Arten, unter denen man die Wahl hatte, oder auch beide
zugleich bei den Prüfungen benutzen konnte, sind die einfachsten unter allen
den Combinationen, welche sich sonst noch hätten machen lassen.

Der Mechanikus \textsc{Meyerstein} unternahm hierauf die Anfertigung der Normal-Maassstäbe,
zuerst aus gegossenem Messing; es mussten aber dieselben
wieder cassirt werden, da sich ergab, dass sie auf ihrer Oberfläche keine so
feine Arbeit verstatteten, wie hier erforderlich war. Es wurden daher andere
aus geschlagenem Messing angefertigt, die, weil solches in der zu einem Maassstabe
nöthigen Dicke nicht vorkommt, in stärkere Stücke aus gegossenem
Messing mit einer Nuth eingefügt werden mussten; diese Einrichtung, welche
durch den Augenschein deutlicher erkannt wird, als durch eine Beschreibung,
ist übrigens ganz eben so bei dem \textsc{Dollond}schen Yard, und gewährte daher
auch den Vortheil, dass die Ausdehnung durch die Wärme bei allen drei
Maassstäben wie verhältnissmässig gleich betrachtet werden durfte, wenn man
nur gehörig dafür sorgte, dass jene bei allen Operationen sich immer in
gleicher Temperatur erhielten. Ohne diesen Umstand sorgfältigst zu berücksichtigen,
würde an harmonische Resultate bei diesen delicaten Operationen
gar nicht zu denken gewesen sein.

Der Mechanikus \textsc{Meyerstein} bemühte sich nun, obigen Bedingungen bei
der Fixirung der Endstriche so genau zu entsprechen, wie es die mechanische
Kunst vermag, und nach mehreren noch nicht ganz genügend befundenen Versuchen
gelang endlich bei jedem Maassstabe einer so genau, dass ich glaubte, dabei
stehen bleiben zu müssen. Die nachmaligen definitiven, bei jedem der beiden
\clearpage\SourceLeaf{11}\HistoricalHead{6}{L}{PHYSIK, AMTLICHE BERICHTE.}
\noindent Maassstäbe auf 40—50 Vergleichungen beruhenden Prüfungen ergaben, dass
der als zur Absendung nach Hannover bestimmte und deshalb \textls[120]{schon vorher}
mit No. I bezeichnete um 5 Theile, der andere, zur Hinterlegung bei der
Societät bestimmte und im voraus mit No. II bezeichnete um \(2\frac{1}{2}\) Theile
zu gross gerathen ist, Unterschiede, welche nach dem, was oben bemerkt
ist, als ganz verschwindend betrachtet werden dürfen. Wäre die Numerirung
nicht schon im voraus gravirt gewesen, so würde ich, da zufällig der zweite
noch etwas genauer gerathen ist, die Bestimmungen vertauscht haben. Es ist
mir übrigens kein Beispiel bekannt, wo ein Künstler bei einer ähnlichen Arbeit
eine grössere oder nur eine eben so grosse Uebereinstimmung erreicht
hätte.

Schliesslich ist noch zu bemerken, dass auf die Halbirungen und auf die
Unterabtheilung des ersten Fusses in einfache Zolle eine eben so grosse Sorgfalt
von dem Mechanikus \textsc{Meyerstein} verwandt ist,

und dass bei dem Hannoverschen Normalmaasse eben so wie bei dem
englischen die Temperatur von \(62^{0}\) \textsc{Fahrenheit} oder \(13\frac{1}{3}^{0}\) \textsc{Reaumur} als die
Normaltemperatur zu betrachten ist, d. i., dass unter dem Hannoverschen Fuss
die Hälfte derjenigen Länge verstanden wird, welche der materielle Maassstab
in jener Temperatur darstellt.

\medskip\noindent\hspace*{\parindent}Göttingen 27. Januar 1841.\hfill /: unterz. :/\quad C. F. \textsc{Gauss}.

\bigskip\noindent\hfill\begin{minipage}{.66\linewidth}
\small\setlength{\parindent}{1.2em}
\indent Die Uebereinstimmung dieser Abschrift mit dem Original
wird hiermit bescheinigt.

Hannover, den 13. April 1841.

\begin{center}gez. \textsc{Bening}, Kanzleirath.\end{center}
\end{minipage}
\vspace{2em}
\begin{center}\rule{1.25in}{.3pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\SourceLeaf{12}
\begin{center}
[II.]\\[.7em]
BERICHT ÜBER DIE ART, WIE DIE HANNOVERSCHEN NORMAL-\\
PFUNDE DARGESTELLT SIND.\\[1em]
\textbf{Allgemeine Vorerinnerung.}
\end{center}
\noindent\hspace*{\parindent}Zwei Gewichtsstücke sind nur insofern als gleich zu betrachten, als sie
gleiche Quantitäten ponderabler Masse enthalten; wäre es thunlich, Abwägungen
im leeren Raume auszuführen, so würden dann zwei gleiche Gewichtsstücke
auf der Waage einander das Gleichgewicht halten. Bei der
Wägung in der Luft, wo bekanntlich jeder Körper soviel am Gewicht verliert,
als er Luft verdrängt, würde dieser Gewichtsverlust auf das Gleichgewicht
keinen Einfluss haben, wenn jedes der beiden Gewichtsstücke gleichviel verlöre.
Allein da dieser Gewichtsverlust von dem Raumvolumen, welches jeder
Körper einnimmt, mithin bei gleichem Masseninhalt von der specifischen
Schwere abhängt, so \textls[120]{erscheinen} wirklich gleiche aber an specifischer Schwere
ungleiche Körper auf der Waage als ungleich; und umgekehrt, aus dem Gleichgewicht
auf der Waage folgt noch nicht die Gleichheit der Gewichte, oder
vielmehr, es folgt daraus die Ungleichheit der Gewichte, wenn man weiss,
dass sie von verschiedener specifischer Schwere sind. Es erhellt daraus, dass
alle Wägungsvergleichungen, wobei eine grosse Schärfe verlangt wird, erst
einer \textls[120]{Reduction} auf den leeren Raum bedürfen, wozu die Kenntniss der
specifischen Schweren der gewogenen Körper das erste Erforderniss ist; auch
muss, wo es irgend genau genommen werden soll, der jedesmalige Dichtigkeitszustand
der Luft, nach Barometer- und Thermometer-Stand gehörig berücksichtigt
werden.

Für die Bedürfnisse des gewöhnlichen Verkehrs sind zwar diese Unterschiede
\clearpage\SourceLeaf{13}\HistoricalHead{8}{L}{PHYSIK, AMTLICHE BERICHTE.}
\noindent als ganz unerheblich zu betrachten: allein für feinere wissenschaftliche
Zwecke, oder für Darstellung von Normal-Gewichten darf von einer Ignorirung
dieser Unterschiede nicht die Rede sein: sie müssen, so scharf wie es die zu
Gebote stehenden Hülfsmittel verstatten, berücksichtigt werden. Zwei an
Masseninhalt ganz gleiche Pfunde, eines aus Platin, das andere aus Messing,
müssen auf der Waage in der Luft als ungleich erscheinen, das erstere um
40—45 Milligramme schwerer als das letztere: umgekehrt, ein Platinpfund,
welches einem Messingpfunde auf der Waage genau das Gleichgewicht hält,
ist der Wahrheit nach um 40—45 Milligramme leichter; ja, es ist klar, dass
dasselbe Platinpfund, welches in Luft von einer bestimmten Dichtigkeit dem
Messingpfunde gleich erschien, diesem ungleich erscheinen wird, wenn die
Wägung in Luft von einer anderen Dichtigkeit geschieht. Die Waage für
sich allein, ohne Reduction auf den leeren Raum, gibt also, wenn die gewogenen
Körper von ungleicher specifischer Schwere sind, ungleiche Resultate,
andere an einem höhern, andere an einem tiefer liegenden Orte u.s.w., und
jene Reduction auf den leeren Raum wird daher allgemein, wo auf Schärfe
Anspruch gemacht wird, wie eine sich von selbst verstehende Bedingung betrachtet.
Dies gilt aber natürlich nicht bloss, wenn von Gewichtsstücken aus
ungleichem Metall, sondern auch, wenngleich in geringerem Maasse, wenn von
solchen die Rede ist, die aus einerlei oder vielmehr aus gleichnamigem Metall
bestehen. Messing z. B. variirt in der specifischen Schwere so sehr, dass zwei
Messingpfunde von gleichem Gewichtsinhalt auf der Waage um 5 Milligramme
verschieden erscheinen können. Bei Messing ist dies desto weniger auffallend,
da es eine Mischung aus zwei Metallen ist; ähnliches zeigt aber die Erfahrung
auch bei Gewichtsstücken aus Platin, vermuthlich nur in Folge der ungleichen
chemischen Reinheit.

Wenn demnach zu einer genauen Copirung eines gegebenen Gewichtsstückes
nach seinem wahren Masseninhalt, oder zu einer genauen Vergleichung
zweier Gewichtsstücke untereinander, die Reduction der gemachten Wägungen
auf den leeren Raum durch Calcül nothwendig ist, so ist klar, dass dazu
eine genaue Kenntniss der specifischen Schwere unumgänglich erfordert wird;
zur Gewinnung dieser Kenntniss ist das Abwägen in destillirtem Wasser das
einzige Mittel, welches nur unter selten vorkommenden Bedingungen durch
ein anderes Verfahren theilweise ersetzt werden kann.

\clearpage\SourceLeaf{14}\HistoricalHead{9}{R}{ÜBER DIE HANNOVERSCHEN NORMALPFUNDE.}
Es darf nun hier nicht verschwiegen werden, dass in dieser Beziehung
sowohl der französischen Commission, die das französische, als der preussischen,
die das preussische Gewichts-System regulirt hat, der Vorwurf zur Last fällt,
dass sie versäumt haben, von denjenigen Gewichtsstücken, die als die gesetzlichen
Normal-Einheiten deponirt sind, vorher die specifische Schwere direct
und scharf zu bestimmen. Hinterher ist dies nicht mehr zulässig wegen der
Besorgniss, dass diese Urgewichte durch Abwägen im Wasser eine wenn auch
geringe dauernde Veränderung erleiden könnten: man hätte dieses \textls[120]{vorher}
thun sollen, ehe sie fertig regulirt und ihnen ein gesetzlicher Charakter beigelegt
war. Als eine Entschuldigung mag angesehen werden, dass man in
jener Zeit, wo das französische Maass- und Gewicht-System regulirt wurde,
noch nicht ganz so hohe Anforderungen stellte, wie gegenwärtig: dass die
Waagen, die man in Paris und Berlin gebrauchte, das einzelne Milligramm
schwerlich mit \textls[120]{Zuverlässigkeit} ergaben, und dass man sich dabei beruhigte,
Platin sei Platin, und Messing Messing. Es entstehen aber aus jenem Umstande
gegenwärtig eigenthümliche Schwierigkeiten für denjenigen, der ganz
dem heutigen Zustande der Hülfsmittel Genüge leisten will, Schwierigkeiten,
die mir selbst erst im Fortgange des Geschäfts ganz fühlbar geworden sind,
während es mir gelang, der dabei gebrauchten an sich schon vortrefflichen
\textsc{Repsold}schen Waage durch eigenthümliche Verbesserungen und eigenthümliche
Behandlungsart eine Vollkommenheit zu geben, wobei selbst kleine
Bruchtheile des Milligramms noch mit Zuverlässigkeit festgestellt werden.

In dem nachfolgenden Bericht über die Darstellung der Hannoverschen
Normalpfunde habe ich zur Abkürzung, und um Verwirrung zu vermeiden,
die verschiedenen darin erwähnten Gewichtsstücke mit Buchstaben bezeichnet,
die ich hier in Einer Uebersicht zusammenstelle.
\begin{list}{}{\setlength{\leftmargin}{2.4em}\setlength{\labelwidth}{1.6em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[A.] das französische gesetzliche Normalkilogramm aus Platin, welches seit
22. Junius 1799 im Reichsarchiv unter vier Schlössern aufbewahrt
und nur in ganz ausserordentlichen Fällen zugänglich gemacht wird.
Hiervon stammen alle andern Kilogramme als Copien, oder Copien
von Copien, oder in noch mehreren gar nicht mehr nachzuweisenden
Zwischenstufen, ab; mittelbarer Weise auch das preussische Pfund.
\item[B.] ein Kilogramm aus Platin von \textsc{Gambey} verfertigt, im Besitz des Conferenzraths
\textsc{Schumacher} in Altona. Diess ist, wie weiter unten erwähnt
\HistoricalFoot{XI.}{2}
\clearpage\SourceLeaf{15}\HistoricalHead{10}{L}{PHYSIK, AMTLICHE BERICHTE.}
\noindent werden wird, die zuverlässigste Copie, die in der ganzen Welt
existirt.
\item[C.] ein Kilogramm aus Messing (in zwei Halbkilogrammenstücken), welches
ich durch \textsc{Repsold} in Hamburg nach B habe machen lassen.
\item[D.] das preussische Urpfund, welches, wenn ich nicht irre, bei dem Ministerium
des Handels und der Finanzen aufbewahrt wird.
\item[E.] eine Copie von D, welche ich 1836 durch den Oberbergrath \textsc{Schaffrinsky}
in Berlin habe machen lassen.
\item[F.] ein preussisch-hannoversches Pfund von \textsc{Repsold} im Besitz des Conferenzrathes
\textsc{Schumacher}.
\item[G.] und H. die beiden von \textsc{Meyerstein} angefertigten Normalpfunde, und
zwar H dasjenige, welches jetzt nach Hannover abgesandt wird, G das
andere, welches in Göttingen verbleiben und früherer Bestimmung
zufolge bei der Societät der Wissenschaften hinterlegt werden soll.
\end{list}
\HistoricalHead{10}{L}{PHYSIK, AMTLICHE BERICHTE.}
\noindent\hspace*{\parindent}Die Gewichte D—H sind alle von Messing und vergoldet.

Mit denselben Buchstaben sind diese Gewichte in den Kostenrechnungen,
soweit sie darin vorkommen, bezeichnet.
\begin{center}\rule{1.35in}{.35pt}\end{center}
\noindent\hspace*{\parindent}Das preussische Urpfund D ist nach dem ausführlichen von \textsc{Eytelwein}
in den Abhandlungen der Berliner Akademie der Wissenschaften für 1825 gegebenen
Berichte\ so angefertigt, dass man, so genau es mit den vorhandenen
Hülfsmitteln möglich war, 467711 Milligramme, d. i. Milliontheile der französischen
Gewichtseinheit darzustellen sich bestrebt hat. Es waren dazu zwei
Kilogramme, eines aus Platin, das andere aus Messing, benutzt, zwischen
denen sich (nach Reduction der Wägungen auf den leeren Raum) eine Differenz
von einem Milligramm fand; der Berichterstatter erklärt selbst, dass die
in Paris gemachten Vergleichungen zwischen jenen beiden Copien und dem
Original ein einzelnes Milligramm verbürgende Schärfe nicht gehabt haben
möchten. Jener Werth von 467711 Milligrammen für das ganze, oder von
\(238855\frac{1}{2}\) Milligrammen für das halbe preussische Pfund (die cölnische Münzmark)
ist als officiell zu betrachten.
\par\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{16}\HistoricalHead{11}{R}{ÜBER DIE HANNOVERSCHEN NORMALPFUNDE.}
Ich hatte also die Wahl unter zwei Wegen, um das Hannoversche Normalpfund
darzustellen; entweder es so genau wie möglich dem preussischen Urpfunde
D an Masseninhalt gleich zu machen, oder so genau wie möglich
467711 Milliontheile der Grundeinheit A darzustellen.

Um zuvörderst den \textls[120]{ersten} Weg zu versuchen, hatte ich durch den Oberbergrath
\textsc{Schaffrinsky} in Berlin das Pfund E anfertigen lassen, welches vor
der Absendung von jenem und dem Professor \textsc{Encke} vermittelst wiederholter
Wägungen am 21. und 23. März 1836 mit dem preussischen Urpfunde D verglichen
[wurde]; das Resultat davon war, dass im Mittel E auf der Waage um
ein halbes Milligramm schwerer erschien als D. Obgleich die mir in extenso
mitgetheilten Protokolle auch den Barometer- und Thermometerstand während
der Wägungen enthielten, so fehlten doch nun noch die wesentlichern Elemente
behufs der Reduction auf den leeren Raum, nemlich die specifischen
Gewichte von D und E. Das letztere konnte ich nun freilich durch Abwägen
im Wasser selbst bestimmen, sobald mir die nöthigen Hülfsmittel zu Gebote
standen, und es ist diess auch später zu wiederholten mahlen geschehen.
Allein in Beziehung auf das preussische Urpfund D erfuhr ich nun erst mit
Bestimmtheit, dass dessen specifische Schwere gar nicht durch Versuche ausgemittelt,
also genau zu reden, dass sie \textls[120]{unbekannt} ist. Es folgt daraus, dass
unter diesen Umständen unmöglich ist, von D eine Copie zu machen, bei
welcher nicht eine Ungewissheit über die Gleichheit des wahren Inhalts zurückbleibt,
die bis auf 5 Milligramme gehen kann. Ich musste folglich entweder
auf eine grössere Schärfe Verzicht leisten, oder auf dem zweiten Wege zur
ersten Quelle zurückgehen.

Bei dem französischen Kilogramm A tritt nun zwar, wie schon oben bemerkt
ist, dieselbe ursprüngliche Unbestimmtheit des specifischen Gewichts ein: allein
diesem Uebelstande hat der Conferenzrath \textsc{Schumacher}, welcher sich mehr als
irgend ein anderer Gelehrte mit der schärfsten Vergleichung der verschiedenen
Normalgewichte beschäftigt hat, durch eine schätzbare Arbeit abgeholfen.
Sein eigenes Kilogramm B wurde in Paris, wohin zu dem Ende zweimahl
eine Reise unternommen ist, mit dem Originalkilogramm auf das sorgfältigste
verglichen, und zwar nicht bloss nach dem Gewichte auf der Waage, sondern
zugleich nach dem Raumvolumen\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{*}) Die Anwendbarkeit dieses Verfahrens beruht auf dem Umstande, dass die Kilogramme A und B sehr nahe vollkommene Cylinder sind, und fällt ganz weg bei Gewichtsstücken, die wie das preussische Urpfund D keine so einfache Gestalt haben.}\endgroup\ vermittelst eines künstlichen besonders
\HistoricalFoot{}{2\textsuperscript{*}}
\clearpage\SourceLeaf{17}\HistoricalHead{12}{L}{PHYSIK, AMTLICHE BERICHTE.}
\noindent dazu verfertigten Apparats. Durch diese zum Theil in \textsc{Schumachers} Jahrbuch
für 1836 beschriebenen Arbeiten\ ist nun sowohl das bis dahin unbekannt
gewesene specifische Gewicht des französischen Normalkilogramms A, als das
Verhältniss von \textsc{Schumachers} Kilogramm B zu jenem auf das schärfste ausgemittelt.

Ich liess durch \textsc{Repsold} in Hamburg zwei Halbkilogramme C aus Messing
anfertigen, welche der Conferenzrath \textsc{Schumacher} die Gefälligkeit hatte, vor
der Absendung durch eine grosse Anzahl von Wägungen mit seinem Kilogramm
B zu vergleichen, und mir die Protokolle darüber in extenso mitzutheilen.

Es ist leicht zu erachten, dass die bei der Wahl des zweiten Weges zu
lösende Aufgabe, nemlich]

ein Gewichtsstück so zu reguliren, dass es nach seinem wahren Inhalte
\(\frac{467711}{1000000}\) von einem andern gegebenen werde, viel schwieriger und zeitraubender
ist, als die, wo es bloss darauf ankommt, ein Gewicht einem andern gleich
zu machen. Den grössten Zeitaufwand erfordern bei der ersten Aufgabe die
Vorbereitungen, insofern man erst sich selbst ein ganzes System von Hülfsgewichten
bilden und diese sämmtlich, vom grössten bis zum kleinsten herab,
mit einem viel grössern Grade von Schärfe bestimmen muss, als bei irgendwelchen
andern Gelegenheiten nöthig ist.

Meine auf jenen Zweck bezüglichen Arbeiten, die mich während des
Herbstes 1836 beschäftigt hatten, musste ich, ehe ich noch zu definitiven
Resultaten gelangt war, abbrechen, um zunächst meine ganze Zeit auf diejenigen
Arbeiten zu wenden, die sich auf die Darstellung der Hohlmaasse,
imgleichen auf die Darstellung der Medicinal- und Juweelengewichte bezogen.
Diese Umstände, nachher vielfache andere Arbeiten, endlich auch die Erwägung,
dass es angemessen sei, die Bildung der Normalgewichte bis zuletzt
ausstehen zu lassen, um dabei auch alle inzwischen eingesammelten Erfahrungen
benutzen zu können — war die Ursache, dass jene Arbeiten erst im Sommer
1839 wieder aufgenommen werden konnten. Es ergab sich dann aber bald
\clearpage\SourceLeaf{18}\HistoricalHead{13}{R}{ÜBER DIE HANNOVERSCHEN NORMALPFUNDE.}
\noindent das eben so unerwartete als unangenehme Resultat, dass die Halbkilogramme
C (obwohl stets unter Verschluss auf das sorgfältigste aufbewahrt und auch
im äussern Ansehen gar keine Veränderung zeigend) an ihrem Gewichtsinhalt
\textls[120]{Veränderungen} in den \(2\frac{1}{2}\) Jahren erlitten hatten, die zwar in jeder sonstigen
praktischen Beziehung als unerheblich gelten möchten, aber den hier
in Rede stehenden delicaten Zweck insofern vereitelten, als sie mich nöthigten,
die Arbeit vom Herbst 1836 ganz zu cassiren. Die Ursache jener Erscheinung
kann übrigens nur in dem Umstande gesucht werden, dass jene
Halbkilogramme C nicht vergoldet sind; eben deswegen aber konnte ich mich
nun auch auf die völlige Unveränderlichkeit des Systems von Hülfsgewichten,
welches ich 1836 gebildet hatte, nicht mehr verlassen, weil auch diese Hülfsgewichte
von Messing und unvergoldet waren, und so war ich gezwungen, mir
erst wieder ein neues Hülfssystem zu formiren.

Es bleibt mir nun noch übrig, die Art und Weise, wie ich durch die
vom August-November 1839 ausgeführten Arbeiten die Hannoverschen Normalpfunde
definitiv dargestellt habe, zu berichten. Das Kilogramm C hätte unter
den erwähnten Umständen, um als Zwischenglied zu dienen, erst von neuem
mit dem Kilogramm B verglichen werden müssen; anstatt dessen zog ich vor,
nunmehr das Pfund F als Zwischenglied zu gebrauchen. Für den Conferenzrath
\textsc{Schumacher} war die Arbeit ziemlich dieselbe, ob er C von neuem mit
B vergleichen, oder F in Bruchtheilen von C bestimmen sollte, da er im Besitz
eines von ihm selbst mit grösster Sorgfalt gebildeten Systems von Hülfsgewichten
ist, welches aus Platin verfertigt ist, also die möglich grösste Unveränderlichkeit
verbürgt. Ich selbst gewann aber dadurch den Vortheil, dass
ich das, wie eben erwähnt, neu gebildete System messingner Hülfsgewichte
nur behufs meiner Abwägungen im destillirten Wasser anzuwenden nöthig
hatte.

Zuerst wurde also vermittelst wiederholter Abwägungen in destillirtem
Wasser die specifische Schwere der verschiedenen hier zur Vergleichung kommenden
Gewichtsstücke bestimmt, und solche gefunden
\begin{center}
\begin{tabular}{@{}rlcl@{}}
für & E & .\quad.\quad. & 8,401109\\
    & F & .\quad.\quad. & 8,074584\\
    & G & .\quad.\quad. & 8,085009\\
    & H & .\quad.\quad. & 8,057088.
\end{tabular}
\end{center}

\clearpage\SourceLeaf{19}\HistoricalHead{14}{L}{PHYSIK, AMTLICHE BERICHTE.}
Hiernächst wurden diese vier Pfundstücke durch eine sehr grosse Anzahl
von Wägungen unter einander verglichen, und dann F nach Altona gesandt,
wo der Conferenzrath \textsc{Schumacher} dessen Gewichtsinhalt in Theilen des Kilogramms
B gleichfalls durch zahlreiche Wägungen auf das schärfste bestimmte.
Um nun aber alle Zweifel zu heben, ob nicht der Transport den Gewichtsinhalt
von F irgend wie verändern könne, wurde die Versendung mehreremale
wiederholt, und neue eben so zahlreiche Wägungen sowohl in Göttingen wie
in Altona angestellt; auf diese Weise hat das Pfund F die Reise zwischen
beiden Orten sechsmal gemacht und ist in drei verschiedenen Zeitperioden in
Göttingen mit E, G und H und eben so oft in Altona mit B verglichen.

Das Resultat aus 158 Wägungen in Göttingen war, dass (im leeren Raume)
\[
\left.\begin{array}{@{}lrl l@{}}
\text{E um}&0{,}025&\text{Milligramm}&\text{leichter}\\
\text{G um}&1{,}483&\text{»}&\text{leichter}\\
\text{H um}&2{,}989&\text{»}&\text{schwerer}
\end{array}\right\}\ \text{ist als F.}
\]
\noindent Dagegen war das Resultat der Wägungen in Altona, nach allen Reductionen,
dass das wahre Gewicht F 467706,310 Milliontheile des französischen Urkilogramms
A beträgt. Die wahren Gewichte von E, G, H sind folglich
\begin{center}
\begin{tabular}{@{}lrlr@{}}
E & 467706,285 & Milligramme & ,\\
G & 467704,827 & » & ,\\
H & 467709,299 & » & .
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Durch Hineinlegen sorgfältig abgeglichener Drahtstückchen, die respective
6,173 und 1,701 Milligramme betragen, sind endlich G und H auf den gesetzlichen
Inhalt von 467711 Milligrammen gebracht, so genau also normirt,
wie es heut zu Tage die Kunst vermag. Es wird natürlich vorausgesetzt, dass
künftig die Köpfe nicht wieder abgeschraubt werden. Um eine anschauliche
Vorstellung von der Kleinheit der letzten Correction zu geben, welche das
nach Hannover geschickte Pfund H erhalten hat, habe ich meinem Bericht
ein eben so grosses also 1,701 [Milligramm] schweres Drahtstückchen beigelegt

Es wird nicht ohne Interesse sein, hier noch anzuführen, was sich über
das Verhältniss der Hannoverschen beschriebenermaassen corrigirten Normalpfunde
zu dem preussischen Urpfunde D sagen lässt. Das Pfund E ist zwar,
nach seinem wahren Inhalt um 4,715 Milligramme leichter als G oder H
(nach der Correction durch die Drahtstücke): allein wegen seiner bedeutend
grössern specifischen oben angeführten Schwere verliert es beim Wägen in der
\clearpage\SourceLeaf{20}\HistoricalHead{15}{R}{ÜBER DIE HANNOVERSCHEN NORMALPFUNDE.}
\noindent Luft weniger als jene, und zwar im Durchschnitt aus allen vorgekommenen
Wägungen E um 4,027 Milligramme weniger als G und 4,397 Milligramme
weniger als H; oder mit andern Worten, bei einem mittleren Zustande der
Atmosphäre \textls[120]{erscheint} auf der Waage E um 0,688 Milligramm leichter als
G und um 0,318 Milligramm leichter als H. Da nun E um 0,5 Milligramm
schwerer auf der Waage erschien als D, so kann man, so weit man sich auf
die in Berlin gemachte Abwägung verlassen und absolute Unveränderlichkeit
von E seit fast 5 Jahren voraussetzen kann, schliessen, dass auf der Waage
G etwa um 1,2 und H etwa 0,8 Milligramm schwerer erscheinen würde,
als das Berliner Urpfund D. Also auch von dieser Seite ist die Uebereinstimmung
so gross, wie sie nur gewünscht oder erwartet werden dürfte.

\medskip
\noindent\hspace*{\parindent}Göttingen 27. Januar 1841.\hfill /: unterz. :/\quad C. F. \textsc{Gauss}.
\par\bigskip
\begin{flushright}\begin{minipage}{.66\textwidth}\small
\setlength{\parindent}{1.2em}
Die Uebereinstimmung dieser Abschrift mit dem Original wird hiermit bescheinigt.

\medskip Hannover, den 13. April 1841.
\begin{center}gez. \textsc{Bening}, Kanzleirath.\end{center}
\end{minipage}\end{flushright}
\bigskip
\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}
\begin{center}\rule{1.35in}{.35pt}\end{center}
\par\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\SourceLeaf{21}
\begin{center}
{\Large\textls[150]{BRIEFWECHSEL.}}\\[1.5em]
[A.]\\[.8em]
[PRINZIPIEN DER MECHANIK.]\\[1.2em]
[1.]\\[.7em]
\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 27. Januar 1834.
\end{center}
\noindent .\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.
\par\noindent\hspace*{\parindent}Meine Ansicht ist stets gewesen:
\begin{list}{}{\setlength{\leftmargin}{1.5em}\setlength{\labelwidth}{1.2em}\setlength{\labelsep}{.3em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[1)] Dass durch das Ausgehen von \textsc{d’Alemberts} Grundprincip alle Dunkelheit
vollkommen wegfällt.
\item[2)] Dass ohne dieses Grundprincip genügende Klarheit überall nicht zu erhalten
steht.
\end{list}
\noindent Das Grundprincip selbst lässt sich aber wohl treffender einkleiden, als in den
mechanischen Lehrbüchern gewöhnlich geschieht. Ich würde es etwa so aussprechen:
»Wenn ein System von Kräften einem andern System von Kräften
in Beziehung auf ein wie immer verknüpftes System von Materiellem \textls[120]{statisch}
aequivalent ist, so ist es ebendemselben, in derselben Beziehung, auch \textls[120]{mechanisch}
aequivalent«.
\par\noindent .\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.
\par\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{22}\HistoricalHead{17}{R}{GAUSS AN MÖBIUS.}
\begin{center}
[2.]\\[.7em]
\textsc{Gauss} an \textsc{Möbius}.
\par\medskip\rule{\textwidth}{.35pt}\par
{\small [Berichte der mathematisch\,-\,physischen Classe der Königl. Sächsischen Gesellschaft der Wissenschaften zu Leipzig \textbf{31}, 1879, S. 61—64.]}\par
\rule{\textwidth}{.35pt}
\end{center}
\noindent\hspace*{.2\textwidth}Hochgeschätztester Freund!
\par\noindent\hspace*{\parindent}Für Ihr so schätzbares Werk über die Statik, sowie für Ihr gütiges
Schreiben sage ich Ihnen meinen verbindlichsten Dank. Unter den ununterbrochenen
Zerstreuungen unserer Festwoche habe ich gar keine, und in den
nächstfolgenden Tagen habe ich nur erst wenige Stunden frei gehabt, und
Ihr Werk eigentlich nur erst ein wenig durchblättern können. Indessen genug,
um Ihre gewohnte Gründlichkeit und Gediegenheit zu erkennen; mich
verlangt nach der Zeit, wo ich es mit Musse werde lesen können.

Anmerkungen \textls[120]{über Ihr Werk} kann ich Ihnen demnach jetzt noch gar
keine geben. Ich will jedoch, Ihnen mein Interesse an dem Gegenstande
selbst zu zeigen, eine kleine Bemerkung über das Princip der virtuellen Geschwindigkeiten,
oder wie ich lieber spreche, das Princip der virtuellen Bewegungen
beifügen, welcher Sie aber das Flüchtige und Ungeordnete der
Einkleidung nachsehen müssen.

Ich kann nicht leugnen, dass ich mit der Art, wie dieses Princip gewöhnlich
dargestellt wird, nicht ganz zufrieden bin; selbst der Begriff der
virtuellen Geschwindigkeiten oder besser der virtuellen Bewegungen, scheint
mir nicht alle zu wünschende Präcision und Rundung zu haben.

Ich habe ein Paarmahl Veranlassung genommen, das herrliche Princip
in derjenigen Gestalt, wie ich es wohl bei mündlichen Vorträgen darzustellen
pflege, auszusprechen, z. B. im ersten Artikel meiner \textit{Theoria generalis figurae
fluidorum}. Es scheint dies aber wenig beachtet zu sein, vermuthlich, weil
es nur so beiläufig vorkommt, ohne das Unterscheidende besonders hervorzuheben
oder umständlich zu motiviren. Nur einmal erinnere ich, mit Herrn
Prof. \textsc{Dirksen} aus Berlin über \textls[120]{meine} Fassung gesprochen zu haben, wobei
\HistoricalFoot{XI{\scriptsize 1}.}{3}
\clearpage\SourceLeaf{23}\HistoricalHead{18}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent ich die Satisfaction hatte ihn zu überzeugen, was freilich durch eine mündliche
Discussion leichter geschieht, als durch ein Paar in der Eile geschriebene
Zeilen.

Der Name \textls[120]{virtuelle} Bewegung scheint mir etwas ungeschickt gewählt
zu sein; indessen ist er einmal recipirt. Am a. O. finden Sie meine scharfe
Bestimmung des Begriffs. Wäre der Name nicht einmal da, so wäre vielleicht
\textls[120]{facultative} Bewegungen ein schicklicherer, und das \textls[120]{worauf es eigentlich
ankommt}, bestimmter bezeichnender. Doch in \textls[120]{verbis simus faciles}.

Wichtiger aber erscheint mir, dass alle Schriftsteller, auch \textsc{Lagrange}, das
Princip enger gefasst haben als nöthig ist. Allen Schriftstellern sieht man
die Fessel anhängen, die sie in den engern Raum festbannt, wo nur von
solchen Fällen die Rede ist, die Einer analytischen Formel vollständig unterworfen
sind.

Dies aber ist nicht die Erschöpfung der Fälle der \textls[120]{Natur}. Diese bietet
ebenso oft Fälle dar, wo die Eine analytische Formel [nicht] ausreicht. Ist
es dann nicht ein grosser Gewinn, wenn man das höchste Princip der Statik
\textls[120]{so} ausspricht, dass es die wirklichen Fälle der Natur in Einem Schlage unter
sich hat?

Ich erkläre mich etwas deutlicher.

Unter den Bedingungen, denen die facultative Bewegung eines Systems
materieller Punkte unterworfen ist, führt man z. B. wohl an, dass einer der
materiellen Punkte sich nur in einer bestimmten Fläche bewegen kann, setzt
dies in Gleichung u.s.w. Allein in der Natur ist dies fast nie so; vielmehr
gewöhnlich so, dass die Fläche \textls[120]{quaest.} nur die Oberfläche eines materiellen
Solidum ist, dessen Impenetrabilität den materiellen Punkt \textls[120]{nur} hindert, \textls[120]{in}
das Solidum einzudringen, aber nicht, sich davon zu entfernen.

Ein zweites Beispiel wäre, dass zwei materielle Punkte eine unveränderliche
Distanz von einander behalten müssen. Aber in der Natur ist es
äusserst häufig nur so (wenn z. B. die Verbindung durch einen biegsamen
Faden geschieht), dass die Distanz nicht grösser werden kann, während nichts
sie hindert, dass sie kleiner werde.

Es liessen sich noch andere Beispiele aufführen, wobei ich mich aber
nicht aufhalten will.

Die gewöhnliche Einkleidung schliesst nun, für sich betrachtet, alle solche
\clearpage\SourceLeaf{24}\HistoricalHead{19}{R}{GAUSS AN MÖBIUS.}
\noindent in der Natur so häufigen Fälle aus; \textls[120]{meine} Einkleidung umfasst sie auf einmal
alle mit.

Ich muss mich heute auf diese wenigen \textls[120]{Andeutungen} beschränken, aber
\textls[120]{sapienti sat}.

Es liessen sich noch mehrere andere Umstände, betreffend die ersten
Gründe der Statik und Bewegungslehre namhaft machen, die mir bei den
üblichen Behandlungen nicht tief genug aufgefasst zu sein scheinen. Allerdings
muss man dabei aber immer bedenken, für welchen Zweck und für
welche Leser geschrieben ist, und dass wo die Leser, für welche man schreibt,
keinen Anstoss nehmen, es vielleicht gar nicht wohlgethan wäre, tiefer einzudringen,
als ihnen frommt.

Aber für diejenigen, die gern Alles aus dem höchsten und allgemeinsten
Gesichtspunkt betrachten, scheint mir in allen Schriften zu wenig auf die
Unterscheidung der absoluten und der relativen Räume eingegangen zu werden.
Man hält sich von vornherein immer nur an die Phänomene auf unserer als
ruhend betrachtet werdenden kleinen Erde, ohne sich darüber zu rechtfertigen.
Ich gebe übrigens gern zu, dass es nicht ganz leicht ist, \textls[120]{gleich von vornherein}
Alles aus dem höheren Standpunkt eines über der materiellen Welt
stehenden Geistes darzustellen, und dass die Hülfe, welche die Haarspaltereien
der sogenannten Metaphysiker geben, nur eine sehr ungenügende sein möchte.

Sehen Sie alles Dieses nur so an, dass ich eine mit Mühe herausgerissene
halbe Stunde habe verwenden wollen, mich mit Ihnen über einige Ideenanregungen
etwas zu besprechen, wofür so wenige Menschen nur den Sinn
haben.

Unser Septembertermin wird morgen oder übermorgen wie gewöhnlich
abgewartet werden. Aber der nächste Novembertermin soll, da ich Herrn
\textsc{von Humboldt} damit einen Gefallen zu thun glaube, etwas versetzt und etwas
früher gehalten werden, etwa vom 13.—14. November oder 14.—15. November,
um zu sehen, ob in den berüchtigten Sternschnuppenzeiten bedeutende Magnetische
Bewegungen vorkommen. Die \textls[120]{genaue} Bestimmung des Tages (übrigens
nach gewöhnlicher Art 0\textsuperscript{h} bis 24\textsuperscript{h} Göttinger M. Z.) habe ich Herrn
\textsc{von Humboldt} \textls[120]{überlassen}, der sie nächstens durch die \textls[120]{Zeitungen} publiciren
wird. \textls[120]{In omnem eventum} wird es auch noch besonders brieflich den
Cooperatoren angezeigt werden.
\HistoricalFoot{}{3\textsuperscript{*}}

\clearpage\SourceLeaf{25}\HistoricalHead{20}{L}{PHYSIK. BRIEFWECHSEL.}
Erhalten Sie Ihr freundliches Andenken
\begin{flushright}Ihrem ergebensten\\C. F. \textsc{Gauss}.\end{flushright}
Göttingen den 29. September 1837.
\par\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{25b}\HistoricalHead{20}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[3.]\\[.7em]
\textsc{Gauss} an \textsc{Olbers}. Göttingen, 31. Januar 1829.
\par\medskip\rule{\textwidth}{.35pt}\par
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, 1910, S. 517 ff.]}\par
\rule{\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad Ich bin dabei auf die Theorie der Capillaraction
zurückgekommen, zu deren Behandlung aus einem neuen Gesichtspunkte sich
mir schon vor mehrern Jahren eigenthümliche Ideen dargeboten hatten. Die
Theorie scheint mir dadurch an Einfachheit bedeutend zu gewinnen und die
Mangelhaftigkeit der \textsc{Laplace}schen Theorie gehoben zu werden. Letztere
ist uns den Beweis des Hauptsatzes, dass der Berührungswinkel der Flüssigkeit
an der Wand des Gefässes constant [ist], d. i. bloss von dem Verhältnisse
der Anziehungskraft, die die Theile des Gefässes auf die Flüssigkeit ausüben,
zu der Anziehungskraft der erstern gegen einander abhängt, schuldig
geblieben.

Von der erwähnten Eigenschaft habe ich schon seit Jahr und Tag einen
Gebrauch in der praktischen Astronomie gemacht. Sie wissen, dass ich schon
seit mehrern Jahren den Nullpunkt des Meridiankreises durch Einrichten auf
das Nadir bestimme, wo das Bild des Fadennetzes von einer Quecksilberfläche
reflectirt gesehen wird. Ist hier das Gefäss kleiner als das Objectiv, so geht
offenbar ein Theil des Lichts schon deshalb verloren, allein ein noch grösserer
Theil dadurch, dass vermöge der Capillaraction das Quecksilber selbst in einer
bedeutenden Entfernung vom Rande merklich von der Plangestalt abweicht
(Figur 1 [auf S. 21]). Ich vermeide diess, indem ich mich eines Gefässes bediene,
dessen innere Fläche oben conisch, nach oben zu sich verengend, ich
habe ausdrehen lassen, ungefähr unter einem Winkel von \(45^{0}\).

In diesem Gefäss ist die Oberfläche des Quecksilbers ohne die geringste
merkliche Convexität. Man könnte von dieser Idee auch in manchen anderen
Fällen vortheilhaften Gebrauch machen. Man kann übrigens jenen Zweck
\clearpage\SourceLeaf{26}\HistoricalHead{21}{R}{GAUSS AN OLBERS.}
\noindent auch ziemlich erreichen, wenn man das Quecksilber in eine sehr flache goldene
Schale schüttet, oder in eine andere anquickungsfähige.
\begin{center}
\GaussFigure{o-001}{\begin{tikzpicture}[x=.0075cm,y=-.0075cm,line width=.55pt,line cap=round,line join=round]
\draw (123,490)--(136,26)--(147,38)--(164,52)--(178,50)--(193,66)--(210,95)--(227,120)--(238,127)--(250,118)--(263,132)--(274,144)--(295,126)--(318,105)--(334,90)--(343,94)--(369,81)--(391,71)--(402,63)--(412,77)--(432,64)--(449,56)--(460,64)--(489,40)--(479,503);
\draw (142,333)..controls (243,369) and (348,380)..(466,345)--(462,439)..controls (349,408) and (238,412)..(138,437)--cycle;
\draw (138,458)..controls (251,428) and (353,433)..(463,463)--(461,496)..controls (338,534) and (244,515)..(138,487)--cycle;
\begin{scope}
\clip (79,605)..controls (220,555) and (350,555)..(522,611)--(501,676)--(91,667)--cycle;
\foreach \y in {574,594,614,634,654,674}{\foreach \x in {65,87,...,535}{\draw[line width=.35pt] (\x,\y)--++(12,-11);}}
\end{scope}
\draw (79,605)..controls (220,555) and (350,555)..(522,611);
\draw (78,681)--(58,583)..controls (55,572) and (68,567)..(74,579)--(91,667)--(501,676)--(527,592)..controls (531,580) and (543,580)..(543,592)--(515,692)--cycle;
\begin{scope}
\clip (745,681)--(745,638)..controls (745,622) and (753,614)..(761,605)--(1182,605)..controls (1197,615) and (1204,629)..(1205,643)--(1205,681)--cycle;
\foreach \y in {614,634,654,674,694}{\foreach \x in {731,753,...,1220}{\draw[line width=.35pt] (\x,\y)--++(12,-11);}}
\end{scope}
\draw (761,605)--(1182,605);
\draw (731,695)--(730,642)..controls (730,613) and (744,600)..(764,583)..controls (774,577) and (780,585)..(772,594)--(755,613)..controls (745,625) and (745,632)..(745,643)--(745,681)--(1205,681)--(1205,643)..controls (1204,626) and (1192,613)..(1173,594)..controls (1164,585) and (1175,575)..(1184,584)..controls (1207,605) and (1217,617)..(1217,646)--(1217,695)--cycle;
\node[font=\small,anchor=north] at (300,735) {Fig. 1.};
\node[font=\small,anchor=north] at (975,735) {Fig. 2.};
\end{tikzpicture}}
\end{center}
\noindent\hspace*{\parindent}Bei Gelegenheit jener Untersuchungen, die nicht wohl einen Auszug hier
zulassen, bin ich neulich auf ein neues mechanisches Grundprincip gekommen,
welches ich Ihnen doch anzeigen will. Bekanntlich verwandelt zwar schon
das Princip der virtuellen Geschwindigkeiten die ganze Statik in eine mathematische
Aufgabe, und durch d’\textsc{Alemberts} Princip für die Mechanik ist diese
wieder auf die Statik zurückgeführt. Es liegt daher in der Natur der Sache,
dass es kein neues Grundprincip geben kann, das nicht der Materie nach in
jenen beiden enthalten und aus ihnen abzuleiten wäre. Inzwischen scheint
mir doch durch diesen Umstand nicht jedes neue Grundprincip werthlos zu
werden. Das Princip der virtuellen Geschwindigkeiten ist allerdings unschätzbar,
allein mir deucht, es hat das Eigenthümliche, dass es sich den Beifall
erst bei näherer Bekanntschaft erwirbt, und dass es jedem, wenn er es zum
\textls[120]{erstemahl kennen lernt}, den Eindruck von Verwunderung macht, dass die
Natur sich ein Gesetz aufgelegt hat, an dem man sein Creditiv gewiss
nicht gleich erkennt. Zweitens ist es zwar allerdings dem natürlichen historischen
Gange der Ausbildung der Wissenschaft selbst und der Ausbildung
des Individuums (Anfängers) ganz angemessen, dass die Statik der Mechanik
vorangehe, und diese auf jene begründet werde; aber aus einem \textls[120]{höhern}
Standpunkte betrachtet sollte es, meine ich, doch gerade umgekehrt sein,
indem die Statik nichts ist als ein ganz specieller Fall der Mechanik.

Ich finde nun, dass alles sich in ein höchst einfaches Gesetz zusammen-\clearpage\SourceLeaf{27}\HistoricalHead{22}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent fassen lässt, oder wenn Sie lieber wollen in zwei, indem ich Ein triviales
vorausschicke:
\par\noindent\hspace*{\parindent}1) Die Bewegung eines \textls[120]{freien} materiellen Punktes in jedem unendlich
kleinen Zeittheilchen ist aus den einzelnen Bewegungen, die er theils in Folge
der Trägheit nach seiner im Anfang des Zeittheilchens Statt findenden Geschwindigkeit
und Richtung, theils in Folge der einzelnen auf ihn einwirkenden
Kräfte haben wird, zusammengesetzt.
\par\noindent\hspace*{\parindent}2) Wenn die Bewegung eines Systems von materiellen Punkten nicht
frei, sondern durch gegenseitige Relationen oder durch äussere Hindernisse
beschränkt ist, so liegen die Plätze, wo sie nach einem unendlich kleinen
Zeittheilchen wirklich sich befinden, denen, wo sie [sich] in Folge einer freien
Bewegung befinden müssten, \textls[120]{so nahe wie möglich}. Dies so nahe wie
möglich ist gerade eben so zu verstehen, wie bei der Darstellung von Erfahrungen,
die zufällige Fehler involviren. Nemlich: Es sein \(m,m',m''\) u.s.w.
die materiellen Punkte; \(p,p',p''\) u.s.w. die Plätze des Raums, wo sie zu Anfang
eines unendlichkleinen Zeitraums sich befinden; \(q,q',q''\) u.s.w. die Plätze,
wo sie sich am Ende des Zeitraums befinden würden, falls sie sich alle frei
bewegen könnten; \(r,r',r''\) u.s.w. die Plätze, wo sie sich am Ende des Zeitraums
wirklich befinden; \(R,R',R''\) u.s.w. \textls[120]{indefinite} Plätze, wo sie sich
unbeschadet der beschränkenden Bedingungen gleichzeitig befinden können
(so dass \(p,p',p''\) u.s.w. wie auch \(r,r',r''\) u.s.w. sich unter dem allgemeinen
\(R,R',R''\) u.s.w. befinden, nicht aber \(q,q',q''\) u.s.w.); dann ist das Aggregat
\[
 m(qr)^2+m'(q'r')^2+m''(q''r'')^2+\text{u.s.w.}
\]
\noindent ein Minimum, d. i. das kleinste aus allen
\[
 m(qR)^2+m'(q'R')^2+m''(q''R'')^2+\text{u.s.w.}
\]

Dieser vollkommene Parallelismus zwischen den Auswegen, welche einerseits
die Natur und andererseits der rechnende Geometer — jedes bei seinem
eigenthümlichen Geschäft — in Collisionsfällen einschlagen, hat mir viel Vergnügen
gemacht. Es bedarf keiner Bemerkung, dass im Fall des Gleichgewichts
\[
 m(qp)^2+m'(q'p')^2+m''(q''p'')^2+\text{u.s.w.}
\]
\noindent selbst das Minimum ist.
\par\noindent\makebox[\textwidth][s]{.\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .}
\begin{center}\rule{.25\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{28}\NoSourceHead
\begin{center}
[B.]\\[.8em]
[MAASS UND MESSEN.]\\[1.3em]
[1.]\\[.7em]
\textsc{Gauss} an \textsc{Olbers}. [Göttingen, 8. Dezember 1817].
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II, 1, 1900, S. 674, 675.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Gleichfalls sehr interessant ist mir die Aussicht einer vielleicht allgemeinen
Einführung des französischen Maasssystems. Höchst bequem finde
ich dieses System und ich bediene mich desselben gern überall, und glaube,
dass alles oder das Meiste, was man gegen allgemeine Einführung gesagt hat,
auf Vorurtheilen beruhet. Nur bei den allerfeinsten Messungen, glaube ich,
entstehen grosse Inconvenienzen aus der Einführung eines \textls[120]{natürlichen} Maasssystems,
und man muss daneben immer irgend ein Maassindividuum haben.
Wenn z. B. im Jahr 1900 in irgend einem Welttheile eine neue Gradmessung
ausgeführt wird, so darf man den Werth des Grades nicht nach Meters angeben,
weil jede Gradmessung direct oder indirect den Zweck hat, den Meter
zu suchen; giebt man ihn nach Meters an, so bedeutet der Meter nicht
\(\frac{1}{10000000}\) Erdquadrant, sondern die Länge desjenigen Stückes Eisen, bei der
und der Temperatur, welche man im Jahr NN dafür hielt, und an dem Ort
NN in dieser Meinung deponirte. Es ist also ein nie aufhörendes Schwanken.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{29}\HistoricalHead{24}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[2.]\\[.7em]
\textsc{Gauss} an \textsc{Bessel}. Göttingen, 1. April 1827.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Berlin 1880, S. 470.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Mit ungemein grossem Interesse habe ich die mir mitgetheilten Nachrichten
über Ihre Pendelversuche gelesen. Wie gross ist doch die Schwierigkeit,
sich der absoluten Grösse einer Constante, die die Naturphaenomene
enthalten, zu versichern! Solange wir dies nicht können, nemlich nicht mit
derselben Schärfe können, scheint es mir höchst unpassend, ein Naturmaass
\textls[120]{ins Leben einführen zu wollen}, und \textls[120]{so lange müssen} alle unsere Maasse
von einem Irgendwo deponirten Individuum abhängig bleiben. Der \textls[120]{französische}
Meter \textls[120]{sollte} ein Naturmaass seyn; allein er hörte auf, es zu seyn,
sobald man festsetzte, er solle \(493^{\mathrm{l}}{,}296\) etc. seyn; von dem Augenblick an
war er ein eben so willkürliches Maass, wie jedes andere, man hat dadurch
die Zahl der willkürlichen Maasse bloss um eins vermehrt, und man hätte
voraussehen können, dass die Zeit kommen würde (wie in \textsc{Puissant} \textit{Instruction
sur l’usage des tables de projection}, 1821, pag. 47), der Erdquadrant sey \textls[120]{nicht}
10000000 Meter sondern 10000724 Meter. Um so grössere Sorgfalt sollte
man aber auf die Conservation der gebrauchten Maasse bei Gradmessungen
und Pendellängen wenden.
\par\noindent .\ .\ .\ .\ .\hspace{.75em} .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{29b}\HistoricalHead{24}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[3.]\\[.7em]
\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 23. April 1836.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, III, Altona 1860, S. 51.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Da Sie selbst an Ihrer Waage keine Libelle angebracht haben (auch
nach Ihren Mittheilungen in der That keiner bedürfen), so ist Ihnen vielleicht
nicht uninteressant, wenn ich auf einen, wie mir deucht, wesentlichen Umstand,
in Beziehung auf Verbindung der Libelle mit der Waage, aufmerksam
\clearpage\SourceLeaf{30}\HistoricalHead{25}{R}{GAUSS AN SCHUMACHER.}
\noindent mache. Sollten Sie denselben schon früher in Erwägung genommen haben,
so bitte ich das folgende zu überschlagen und zu entschuldigen.

Findet eine solche Verbindung Statt, und entspricht also einer auch nur
äusserst wenig veränderten Neigung des Waagbalkens eine \textls[120]{vergleichungsweise}
beträchtliche Verrückung der Blase, so entsteht dadurch eine \textls[120]{erhebliche
Veränderung des Moments}; die Waage bekommt dadurch also
selbst eine vergrösserte Empfindlichkeit, die leicht so sehr vergrössert werden
kann, dass sie ganz umschlägt, oder gar kein stabiles Gleichgewicht mehr
möglich ist. Natürlich werden Sie mir nicht entgegensetzen, dass bei dem
so geringen Gewicht der Luftblase eine Veränderung ihres Moments ganz
unmerklich sein müsse; denn genau betrachtet ist es nicht das Moment des
Luftkörpers, sondern eines gleich grossen Spiritusvolumens, von dem hier die
Rede ist.

\noindent\begin{minipage}[t]{.69\textwidth}\setlength{\parindent}{1.2em}\indent
Wenn nemlich die Blase von \(A\) nach \(B\) fortgerückt
ist, so ist nicht das Product \(AB\times\) Gewicht der Luft
in der Blase das worauf es ankommt, sondern dieses
\end{minipage}\hfill
\begin{minipage}[t]{.28\textwidth}\vspace{-1.4ex}\centering
\GaussFigure{o-002}{\begin{tikzpicture}[x=.0048cm,y=-.0048cm,line width=.5pt,line cap=round]
\begin{scope}
\clip (32,72)--(115,72)..controls (138,128) and (214,128)..(245,72)--(376,72)..controls (407,128) and (468,128)..(499,72)--(592,72)--(592,283)--(32,283)--cycle;
\foreach \y in {76,96,...,296}{\foreach \x in {22,44,...,616}{\draw[line width=.3pt] (\x,\y)--++(12,-11);}}
\end{scope}
\draw (32,72) rectangle (592,283);
\draw (115,72)..controls (138,128) and (214,128)..(245,72);
\draw (376,72)..controls (407,128) and (468,128)..(499,72);
\node[anchor=south,font=\small] at (180,66) {\(A\)};
\node[anchor=south,font=\small] at (438,66) {\(B\)};
\end{tikzpicture}}
\end{minipage}\par\noindent
Gewicht mag man ganz ignoriren und nur bedenken, dass durch jene Veränderung
so viel Spiritus als vorher in \(B\) war, nach \(A\) gekommen ist. Eine solche
Momentsveränderung ist aber wie gesagt vergleichungsweise etwas sehr beträchtliches.
Es wird dadurch ceteris paribus um so leichter das Umschlagen
(also völlige Unbrauchbarkeit der Waage in diesem Zustande) erfolgen,
\par\noindent\hspace*{\parindent}1) je empfindlicher die Waage ohne Libelle für sich war,
\par\noindent\hspace*{\parindent}2) je kleiner ihre Belastung,
\par\noindent\hspace*{\parindent}3) je empfindlicher (kleinkrümmiger) die Libelle,
\par\noindent\hspace*{\parindent}4) je grösser die Blase.
\par\noindent\hspace*{\parindent}Es folgt hieraus, dass jenes Mittel zwar bei Waagen für grosse Belastung
(z. B. à 50 {℔}) herrliche Dienste thun kann. Soll aber eine Libelle bei einer
Waage für geringe Belastungen angewandt werden, so darf jene nicht sehr
empfindlich sein, muss eine kleine Blase haben, und die übrige Einrichtung
der Waage muss so sein, dass sie vor Anbringung der Libelle nur sehr geringe
Empfindlichkeit hat. Bei meiner eignen Waage, obgleich gerade ihre
Empfindlichkeit zu klein ist, bringt\ doch das Anbringen der kleinsten und
\HistoricalFoot{XI{\scriptsize 1}.}{4}
\clearpage\SourceLeaf{31}\HistoricalHead{26}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent am wenigsten empfindlichen Libellenröhre, über die ich disponiren kann, und
trotz der sehr kleinen Blase, noch selbst bei Belastung mit 500 Grammen in
jeder Schale die Waage zum Ueberschlagen. (Ich hatte die Libelle unter
dem Waagbalken angebracht; \textls[120]{darüber}, ist natürlich das Umschlagen noch
\textls[120]{leichter}.) Da nun ohnehin die Blase durch Temperaturveränderung im Lauf
des Geschäfts sich ändern kann, und jede Aenderung der Blase auch den
Ausschlagswerth ändern muss, so ist mir noch zweifelhaft, ob bei Waagen
für mässige Belastung das Anbringen einer Libelle überhaupt zu rathen ist.
Jedenfalls würde es sehr schwierig sein, die Einrichtung so zu treffen, dass
man die Waage à deux mains, heute mit, morgen ohne Libelle brauchen
könnte.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{31b}\HistoricalHead{26}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[4.]\\[.7em]
\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 14. Mai 1836.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1860, S. 57, 58.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Kann ich es demnächst möglich machen, so würde es mir sehr erwünscht
sein, wenn die Waage ganz hier bleiben könnte, obwohl ich in diesem Augenblick
hierüber noch nichts bestimmt sagen kann. Sehr lieb würde es mir
aber in diesem Fall sein, wenn die Waagebalken eine Eintheilung, wenn auch
nicht in einzelne Millimeter, doch etwa von 5 zu 5, oder von 10 zu 10 Millimeter
hätten. Würden solche durch die Art der Striche kenntlich gemacht,
z. B. dass etwa von 50 zu 50 Millimeter in die Augen fallende Unterschiede
das Zählen erleichtern, so könnten gravirte Zahlen wegbleiben, die ohnehin
sich wohl nicht mehr gut anbringen lassen. Der Vortheil, eine Eintheilung
zu besitzen, ist besonders, dass man von dem Besitz sehr scharfer ganz kleiner
Gewichtssätze unabhängig wird. Herr Prof. \textsc{Weber} hat in diesen Tagen
einen nur sehr rohen Versuch an einem hölzernen Waagbalken gemacht, den
er auf einer Theilmaschine getheilt, an die Theilungsstellen Nadeln eingefügt
hat, worüber mit Coconfäden ein etwa \(\frac{1}{3}\) Gramm schweres Laufgewicht gehängt,
und die Ausschläge wurden nach dem Reflexionsprincip (wie bei meinen
Magnetometern) mit einem Fernrohr an dem Spiegelbilde einer verticalen Scale
\clearpage\SourceLeaf{32}\HistoricalHead{27}{R}{GAUSS AN SCHUMACHER.}
\noindent aus einem Spiegel, der am Waagbalken befestigt war, beobachtet. Hier zeigte
sich die Wirkung des veränderten Moments, je nachdem das Laufgewicht von
einer oder von einer andern Nadel hing etc., mit äusserster Regelmässigkeit
fortschreitend, so dass Veränderungen, die (bei Belastung von \(\frac{1}{2}\) Kilogramm
in jeder Schale) nur dem Auflegen eines kleinen Bruchs eines Milligramms
in der Schale äquivalirten, mit Sicherheit zu erkennen waren, obgleich das
Ganze noch gar nicht einmal gegen Luftzug durch einen Kasten geschützt
war, sondern frei hing.

Ohne Herrn \textsc{Repsolds} Waage gesehen zu haben, kann ich freilich nicht
beurtheilen, welche Schwierigkeiten der Anbringung einer Eintheilung etwa
im Wege stehen können. Schwerlich wird der Waagebalken Metall für Eine
einzige gerade Linie darbieten, dann würde man freilich zufrieden sein müssen
\begin{center}
\GaussFigure{o-003}{\begin{tikzpicture}[x=.008cm,y=-.008cm,line width=.6pt,line cap=round]
\draw (195,712)--(339,604)--(491,713)--(340,826)--cycle;
\draw (188,705)--(204,717) (219,680)--(234,692) (248,660)--(263,672) (276,639)--(291,651) (304,617)--(319,629);
\draw (358,628)--(374,616) (387,648)--(403,636) (414,668)--(430,656) (444,690)--(460,678) (472,712)--(488,700);
\node at (640,713) {oder besser};
\draw (789,713)--(934,600)--(1089,708)--(942,825)--cycle;
\draw (805,737)--(821,725) (833,758)--(849,746) (860,779)--(876,767) (887,800)--(903,788) (914,821)--(930,809);
\draw (949,809)--(965,821) (977,787)--(993,799) (1006,765)--(1022,777) (1034,742)--(1050,754) (1062,720)--(1078,732);
\end{tikzpicture}}
\end{center}
\noindent zwei gebrochene gerade Linien zu haben, wo man dann suchen muss den
stumpfen Winkel zwischen beiden Linien anderweitig auszumitteln. Ist aber
Anbringung einer brauchbaren Theilung nicht praktikabel, so muss ich freilich
darauf (i. e. auf die Theilung) renonciren, und sehen, wie ich mir auf andere
Weise helfe, etwa durch Anbringung einer Scale auf einem polirten Glasstreifen
hinter der Waage.\quad .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{32b}\HistoricalHead{27}{R}{GAUSS AN SCHUMACHER.}
\begin{center}
[5.]\\[.7em]
\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 1. Julius 1836.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1860, S. 83, 84.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent\hspace*{\parindent}Bei \textsc{Olufsens} Wägungen in Ihrem J[ahr] B[uch, 1836, S. 244 ff.] habe ich
den M[ittleren] F[ehler] Einer Wägung \(=0^{\mathrm{P}}{,}119=0^{\mathrm{mgr.}}{,}565\); die gegen-\HistoricalFoot{}{4\textsuperscript{*}}
\clearpage\SourceLeaf{33}\HistoricalHead{28}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent wärtigen 6 würden, obgleich die Belastung nicht einmal halb so gross ist,
etwa \(0^{\mathrm{mgr.}}{,}8\) geben! Ist nun die Pariser Waage so viel besser\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{*}) Ich setze jedoch nicht in Abrede, dass der M. F. aus so wenigen Wägungen gar nicht mit Sicherheit bestimmt werden kann.}\endgroup, oder handelt
es sich um einen mir noch entgangenen Umstand in der Behandlung? Ich
brauche wohl nicht zu sagen, dass ich die Operation mit äusserster Vorsicht
mache, namentlich
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\labelwidth}{1.3em}\setlength{\labelsep}{.4em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[1)] wird die Waage, oder der Tisch, worauf sie steht, gar nicht von der
Sonne beschienen, oder von irgend einer unregelmässigen Wärmequelle
benachbart.
\item[2)] Abheben und Aufsetzen der Gewichte geschieht sehr vorsichtig mit
einer Gabel, während die Waage gestützt ist.
\item[3)] Hinauf- und Herunterschrauben der Stütze mache ich \textls[120]{sehr} langsam.
\item[4)] Thüren, sowohl der Waage als des Zimmers, natürlich auch Fenster
sind verschlossen.
\item[5)] Ich beobachte in einem \textls[120]{andern} Zimmer mit Fernrohr, wozu ich mir
eine ganz bequeme Einrichtung getroffen habe (Entfernung etwa 20
p[ariser] Fuss).
\end{list}
\par\noindent\hspace*{\parindent}Bis jetzt sehe ich nun keinen andern Erklärungsgrund als folgende:
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\labelwidth}{1.3em}\setlength{\labelsep}{.4em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[1)] Die nach der Aushebung wieder gesenkte Waage kommt nicht in absoluter
Schärfe wieder auf die nämliche Stelle der Agatplatte; dies
kann freilich nur insofern einen Unterschied machen, als die Agatfläche
kein \textls[120]{vollkommenes Planum} ist (selbst eine Inclination,
wenn jene wirklich ein Planum ist, könnte \textls[120]{keinen} Unterschied
machen), und \textls[120]{vollkommen} ist freilich kein Menschenwerk.
\item[2)] Mehr Wahrscheinlichkeit hat aber wohl eine zweite Ursache: die
beiden Tragstücke setzen sich beim Niederlassen nicht in absoluter
Schärfe wieder auf die nemlichen Stellen der beiden äussern Schneiden.
Dies macht aber einen Unterschied, wenn die Schneiden nicht absolut
genau gerade, mit der mittlern Schneide parallele Linien sind, und
selbst eine \textls[120]{sehr kleine} Abweichung in dieser Beziehung könnte doch
wohl im vorliegenden Fall merklich werden. Das Mittel, welches (wie
schon gesagt, nach \textsc{Webers} Autorität) die Künstler zu diesem Zweck
\clearpage\SourceLeaf{34}\HistoricalHead{29}{R}{GAUSS AN SCHUMACHER.}
\noindent anwenden, ist doch wahrlich nur ein sehr rohes, und man muss sich
daher fast wundern, dass demungeachtet die Waagen noch so viel
leisten. Ich habe mir die Sache etwas hin und her überlegt, und
möchte für das durchschlagendste Prüfungsmittel halten, wenn man
die Einrichtung träfe, dass jene Drahtstücke \textls[120]{behuf der Prüfung}
zuerst einen beträchtlichen Spielraum längs der Schneide hätten, indem
man sie z. B. \textls[120]{einmahl} weit nach vorne, und dann auch weit nach
hinten zu aufliegen lassen könnte, und so lange corrigirte, bis bei
beiden Auflagen kein merklich verschiedenes Resultat käme, nachher
aber, für den wirklichen Gebrauch, den Spielraum in sehr enge
Grenzen einschlösse. Was ist Ihre Meinung darüber?\quad .\ .\ .\ .\ .\ .\ .\ .\ .
\end{list}
\HistoricalHead{29}{R}{GAUSS AN SCHUMACHER.}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{34b}\HistoricalHead{29}{R}{GAUSS AN SCHUMACHER.}
\begin{center}
[6.]\\[.7em]
\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 12. Julius 1836.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1860, S. 87.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Hätte ich übrigens eine neue Waage machen zu lassen, so würde ich
wie eine Verbesserung betrachten, wenn die Tragstücke (woran die Schalen,
oder genauer die Haken mit den Schalen hängen) in ihrem unteren Oehr
eine ziemlich scharfe (dem Waagebalken parallele) \textls[120]{Schneide} hätten, während
sie jetzt abgerundet sind. Dies würde bewirken, dass die beiden äussern
Schneiden immer an denselben Stellen trügen. So wie die Sache jetzt ist,
wird bei einiger Drehung der Schalen mit den Haken, zuweilen eine etwas
mehr nach vorne, zuweilen eine etwas mehr nach hinten liegende Stelle als
wahrer Tragepunkt zu betrachten sein, was insofern relevant ist, als man
nicht darauf rechnen kann, dass die drei Schneiden \textls[120]{genau} parallel und senkrecht
gegen den Waagebalken sind.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{35}\HistoricalHead{30}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[7.]\\[.7em]
\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 24. Julius 1836.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1860, S. 100.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Eine Hauptabweichung bei meiner Wägungsart von der gewöhnlichen
ist, dass ich \textsc{Bordas} Manier habe fahren lassen. Ich begreife in der That
nicht, warum man sich an diese gehalten hat, in den Fällen, wo man die
grösste Genauigkeit verlangt, also \textls[120]{oft} wiederholte Wägungen macht. Es ist
sehr klar, dass wenn Sie gar nicht tariren, sondern die beiden zu vergleichenden
Gewichte auf den Schalen umtauschen, ihre Ungleichheit einen doppelt
so grossen Ausschlag gibt, wie bei \textsc{Bordas} Art, und dass man also mit einer
gegebenen Waage bei meiner Wägungsart mit 20 Wägungen gerade eben so
weit kommt, wie mit 80 Wägungen nach \textsc{Bordas} Art (eine doppelt so scharfe
Operation hat nemlich bekanntlich das 4fache Gewicht). Welch enormer Gewinn!
Freilich müssen noch einige Nebenumstände dabei berücksichtigt werden
(die zu erwähnen hier zu. weitläuftig sein würde), die aber nicht die geringste
Schwierigkeit haben. Bei 32 Wägungen des {℔}, die ich nach \textls[120]{dieser} Art
gemacht habe, war der mittlere Fehler \textls[120]{Einer} Wägung nur 0,2 Milligramm,
und es ist mir noch keine einzige vorgekommen, die ein halbes Milligramm
vom Mittel differirt hätte.\quad .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{35b}\HistoricalHead{30}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[8.]\\[.7em]
\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 4. Februar 1837.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1860, S. 142, 143.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}In Beziehung auf die Waagen von der gewöhnlichen Einrichtung mit drei
Schneiden, möchte ich mir wohl noch Ihre und eventuell Herrn \textsc{Repsolds}
Belehrung über einen Umstand ausbitten, den ich geneigt bin für sehr wichtig,
und wie eine Hauptursache [anzusehen], warum bei sonst vortrefflichen Waagen
die \textls[120]{wiederholten} Wägungen oft viel grössere Unterschiede geben, als man
\clearpage\SourceLeaf{36}\HistoricalHead{31}{R}{GAUSS AN SCHUMACHER.}
\noindent nach den regelmässigen Schwingungen und der Schärfe, womit sich jedesmal
deren Mittel bestimmen lässt, erwarten sollte.

Diese ist der \textls[120]{Parallelismus der Schneiden}. Fehlt daran etwas, so
wird daraus, dass nach dem Auslösen das Tragstück\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\begin{minipage}{.94\linewidth}\noindent\begin{minipage}[t]{.80\linewidth}\vspace{0pt}\textsuperscript{*}) So nenne ich die Stahlplatte, die auf der Schneide schwebt. Hat
dieses Stück einen bei den Künstlern recipirten Namen, so verbinden Sie
mich \textls[120]{sehr} durch Anzeige desselben.\end{minipage}\hfill
\begin{minipage}[t]{.17\linewidth}\vspace{0pt}\centering
\GaussFigure{o-004}{\begin{tikzpicture}[x=.0023in,y=-.0023in,line width=.55pt,line cap=round,line join=round]
\draw (30,30)--(280,37)--(280,75)--(50,68)--(50,190)
 .. controls (52,252) and (88,279) .. (128,306)
 .. controls (171,334) and (215,355) .. (220,398)
 --(204,400)
 .. controls (201,369) and (157,345) .. (119,320)
 .. controls (68,291) and (31,248) .. (30,188)--cycle;
\draw (221,73)--(205,134)--(238,134)--cycle;
\draw (212,408) circle [radius=10];
\draw (189,421) .. controls (192,402) and (215,389) .. (228,409)
 .. controls (248,433) and (217,453) .. (203,471)
 .. controls (188,496) and (200,503) .. (215,498)
 .. controls (226,513) and (235,503) .. (239,486);
\draw (192,547)--(205,507)
 .. controls (212,482) and (223,493) .. (225,518)--(233,552);
\end{tikzpicture}}\end{minipage}\end{minipage}}\endgroup\ sich nie wieder \textls[120]{genau
so} wie vorher, auflegt, ein abgeändertes Moment, also ein anderes Resultat
erfolgen.

Die \textls[120]{gewöhnlichen} Mittel, womit die Mechanici solchen Parallelismus
prüfen, sind aber meiner Meinung nach sehr roh. \textsc{Weber} und \textsc{Meierstein}
sagen mir, dass sie bloss längs den Schneiden nach Einem entfernten Object
visiren, und daraus auf etwaige Divergenz schliessen. Ich würde dem Augenmaass
keinen Vorwurf machen, wenn man bei einem so rohen Verfahren über
einen Grad fehlte.

Es ist mir so, als hätten Sie mir schon voriges Jahr einmahl über diesen
Umstand geschrieben und gesagt, dass \textsc{Repsold} diesen Parallelismus durch
Messung der Distanzen der Schneiden prüfte. Ich habe alle Ihre aufbewahrten
Briefe vom vorigen Jahre wieder durchgemustert, kann aber die betreffende
Stelle nicht wieder finden. Vielleicht ist der Brief bei mir verlegt oder verloren.
Jedenfalls verstehe ich die Art, wie die Messungen, und mit welchen
Mitteln sie gemacht sind, so noch nicht. Ich bitte recht dringend, mir
darüber vollständigen Aufschluss zu geben.

Ich bin nemlich vor 8 Tagen auf eine eigenthümliche Methode gekommen,
solchen Parallelismus zu prüfen. Um sie \textls[120]{genau} auszuführen, muss ich erst
einiges dazu machen lassen. Ein roher Versuch gab mir aber an \textsc{Repsolds}
Waage eine Divergenz von \(\tfrac{1}{4}\) Grad zwischen der mittlern und linken Schneide.
Unter Anwendung der gehörigen Vorkehrungen glaube ich diese Grösse auf
einen kleinen Bruchtheil Einer Minute bestimmen zu können.

Ich würde gern geneigt sein mein Verfahren, sobald ich etwas reifere
\clearpage\SourceLeaf{37}\HistoricalHead{32}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent Versuche damit gemacht habe, in unsern g[elehrten] A[nzeigen] bekannt zu
machen. In der Societät habe ich vor 8 Tagen, bei Gelegenheit einer Vorlesung
von \textsc{Weber} über Waagen von verschiedenen neuen Einrichtungen, einen
Vortrag gehalten. Allein ich möchte gern vorher die Mittel, deren \textsc{Repsold}
sich bedient, vollständig kennen.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{38}\NoSourceHead
\begin{center}
[C.]\\[.8em]
[NACHWEIS DER ERDROTATION.]\\[1.2em]
[1.]\\[.7em]
\textsc{Gerling} an \textsc{Gauss}. Marburg, 31. December 1851.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{Der zweite Gegenstand waren die Pendel-Beobachtungen hinsichtlich der
\textsc{Foucault}schen Beobachtungen. Die Thatsache an sich war hier an meinem
langen Pendel natürlich gleich constatirt, und ich ärgerte mich nur, dass ich
nicht schon 1842 gleich zwei Visire angebracht hatte; damals, wo ich viele
präparatorische Versuche (mit \textsc{Börsch}, der dann gleich abging) machte, liess
ich das Pendel im Meridian schwingen und beobachtete im ersten Vertical.
Hätte ich zugleich ein Visir im Meridian angebracht, so würde ich die fragliche
Abweichung damals schon bemerkt haben (die ja auch vor 150 Jahren
im Fallen schon in Italien gesehen ist, ohne dass jemand den Grund angab).

Nun habe ich mit \textsc{Knoblauch} zusammen zwar eine Menge von Beobachtungen
gemacht in meinem Verliess (während \textsc{Knobl.} in einer Kirche
noch ein zweites Pendel vorgerichtet, dem Publicum gezeigt und grösstentheils
durch seinen Bedienten hat beobachten lassen). Ich habe aber zu
dieser Art von Beobachtungen, wo man so nahe dabei ist, nie ein rechtes
Zutrauen gehabt, und habe deshalb nichts dagegen, diese Art von Beobachtung
aufzugeben, wozu \textsc{Knobl.} Lust zu haben scheint, weil er seit Ende August
nie mehr mit in den Keller gewollt, und wiederholt geklagt hat, dass das
jetzt Beobachtungen geworden, mit denen sich jedermann schon abgegeben.
\HistoricalFoot{XI1.}{5}
\clearpage\SourceLeaf{39}\HistoricalHead{34}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent Dagegen habe ich eine andere, meine ursprüngliche Beobachtungsweise für
die bessere Jahreszeit, und für den zu hoffenden Fall, dass ich unter meinen
Zuhörern einen tauglichen Helfer finde, oder dass endlich mein 10jähriges
Sollicitiren um einen verpflichteten Gehülfen erhört wird, vorbereitet. — Ich
habe nämlich in dem oberen Zimmer (etwa die Mitte der Länge) zwei Visire
und genaue Maassstäbe an den Wänden angebracht, wodurch also Gestalt
und Lage der Ellipse, sogar noch mit einer Controle für die Güte der Beobachtungen
sich ergeben muss. Dass nämlich die Ellipse hier \textls[120]{regelmässig}
entstehen muss, scheint mir klar schon aus meinen bisherigen Beobachtungen.
Dass sie gegen den Sinn der täglichen Bewegung regelmässig \textls[120]{gehen muss},
scheint mir auch klar. Inwiefern sich aber dies letztere durch Beobachtungen
nachweisen lässt, ist mir noch nicht deutlich. — Ebenso behauptet \textsc{Möbius}
\textls[120]{gesehen} zu haben, dass die Bewegung eine andere gewesen, wenn die erste
Anregung im Meridian gewesen, eine andere, wenn im ersten Vertical angeregt
war. \textsc{Knoblauch} behauptet, immer dasselbe \textls[120]{gesehen} zu haben, also das
Gegentheil von \textsc{Möbius}. — Möglich also, dass Nebenumstände sich dabei der
Haupterscheinung beimengen, und deshalb scheinen mir fernere Beobachtungen,
die aber erst zu Worte kommen, wenn die jetzigen tumultuarischen sich ausgetobt
haben, allerdings noch immer nützlich. — Ich habe m[eines] W[issens]
ziemlich fleissig gelesen, was darüber in den Zeitschriften vorgekommen, und
hat mir noch am meisten Befriedigung gewährt, was \textsc{Coombe} im Philosophical
magazine Juni II 1851\ sagt; auch \textsc{Dufour}\ scheint zu glauben, dass
solide Beobachtungen noch fehlen. Von \textsc{Secchi}s Beobachtungen habe ich seit
jener Notiz in den Astron. Nachr.\ nichts mehr gelesen. Aber bei allem
scheint mir noch immer eine klare Definition dessen zu fehlen, was bei der
s[o] g[enannten] Pendel-Ebene das eigentlich \textls[120]{bleibende} ist.\}
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{40}\HistoricalHead{35}{R}{GAUSS AN GERLING.}
\begin{center}
[2.]\\[.7em]
\textsc{Gauss} an \textsc{Gerling}. Göttingen, 17. Januar 1852.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Es würde mich sehr freuen, wenn Sie Ihre Pendelschwingungsbeobb.
irgendwo ausführlich bekannt machen und dann zugleich eine historisch literarische
Zusammenstellung von allem \textls[120]{erheblichen}, was bisher darüber gearbeitet
ist, geben wollten. Ich habe nur hie und da einige dürftige Notizen
gesehen, bin also in der Sache nur wenig bekannt, und scheue die Mühe des
Zusammensuchens, oder vielmehr, es ist mir unmöglich, auf solches Zusammensuchen
Zeit zu verwenden. Es wollte mir scheinen, dass jede theoretische
Behandlung durchaus unbefriedigend sein müsse, wo nicht \textls[120]{der Hergang an
der Aufhängungsstelle} gründlich mit berücksichtigt wird, was nicht leicht
sein möchte, ausgenommen den einfachsten Fall, wo das Pendel oben mit
einer conischen Spitze auf einer harten Unterlage aufsitzt. Eine solche Spitze
ist aber im streng mathem[atischen] Sinn durch die Kunst nicht herzustellen.
Nehmen Sie zunächst anstatt der Spitze eine prismatische Schneide, so ist kein
Zweifel, dass wenn dieselbe eine gewisse Länge hat, die Schwingungen unverändert
in Einer unveränderl[ichen] Azimutalebene geschehen werden. Fragt
sich nur, wenn man die Länge der Schneide immer kürzer nimmt, bei welcher
Länge derselben die Rotation der Erde die Wirkung haben wird, dass diese
Schneide an einem Ende sich in die Höhe hebt, so dass das Pendel eine
Zeitlang bloss auf dem andern Endpunkte der Schneide ruht?\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{*}) Denn eine Azimuthaländerung der Schwingung kann nur entweder auf diese Weise oder durch eine mit Reibung verbundene Schiebung der Schneide möglich werden. Es ist daher auch die Frage zu beantworten, oder vielmehr es ist die Hauptfrage, bei welcher Schneidenlänge die zur Schiebung nöthige Ueberwindung der Reibung möglich wird.}\endgroup\ Mir scheinen
die damit zusammenhängenden Probleme nicht ganz leicht, wenigstens ihre
Erledigung eines Zeitaufwandes bedürftig, welchen ich ihnen jetzt nicht widmen
kann.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\HistoricalFoot{}{5\textsuperscript{*}}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{41}\HistoricalHead{36}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[3.]\\[.7em]
\textsc{Gerling} an \textsc{Gauss}. Marburg, 15. Februar 1852.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{Wegen des Pendels schreibe ich ein andermal, so Gott will, weitläuftiger.
Vor der Hand will ich nur die \textls[120]{sichere Thatsache} bemerken, dass ein \textls[120]{gehörig}
eingeklemmter Metalldraht die Kugel durch seine Torsion immer so
dreht, dass ihre eigenen Verticalkreise immer in ihren ursprünglichen Azimuthen
bleiben. Ich habe dieses in allen Azimuthen der Schwingungs-Ebene,
die sich mitunter 20, ja 30 Grad während der Versuche änderte, bewährt
gefunden.\}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{41b}\HistoricalHead{36}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[4.]\\[.7em]
\textsc{Gauss} an \textsc{Gerling}. Göttingen, 28. Februar 1852.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Die mathematische Behandlung der Pendelschwingungen auf der rotirenden
Erde ist, wie Sie aus den A. N. wissen werden, von der Danziger Naturf. Gesellschaft
zum Gegenstande einer Preisfrage gemacht. Mir will das Programm
nicht recht gefallen. Erstlich ist die Frist zu kurz. Nicht jeder, der etwa
befähigt wäre, ist in solchem Maasse Herr seiner Zeit, um eine in keiner
Weise mechanische Arbeit so schnell zu vollenden, dass sie schon vor Ende
September d. J. eingesandt sein kann. Dann sieht man nicht bestimmt genug,
wieviel eigentlich gefordert wird. Wenn nur eine Behandlung, wie die \textsc{Lagrange}sche,
bloss unter Zusatz der Wirkungen der Erdrotation gefordert wird,
so lässt schon die \textsc{Plana}sche Arbeit nichts zu wünschen übrig, und enthält
so feine Mathematik, dass es leicht möglich wäre, dass ein gekrönter Bewerber,
der erst hinterher die \textsc{Plana}sche Arbeit kennen lernte, nur den
bittersten Aerger fühlte. Die \textsc{Plana}sche Abhandlung ist im 13. Bande der
\clearpage\SourceLeaf{42}\HistoricalHead{37}{R}{GAUSS AN GERLING.}
\noindent Turiner Denkschriften 2. Serie enthalten. Ich habe \textsc{Weber} gebeten,
\textsc{Poggendorff} zu einer möglichst baldigen Uebersetzung für seine Annalen zu
veranlassen.

In Beziehung auf die Anstellung der Versuche habe ich auf eine andere
Methode gedacht, wobei das Reflexionsprincip benutzt werden kann. Ich bin
aber nach genauerer Ueberlegung davon zurückgekommen, das Pendel mit
einer konischen Spitze auf einer harten Fläche \(S\) aufsitzen zu lassen.

\noindent\begin{minipage}[t]{.74\textwidth}\vspace{0pt}\setlength{\parindent}{1.2em}\hspace*{\parindent}Ich denke mir, das Pendel hängt an einem eingeklemmten
Draht, der aber nur etwa 1 Zoll lang und an
seinem untern Ende in eine steife Stange encastrirt ist.
Diese Stange, von mässiger Stärke und Länge, trägt unten
das Gewicht, eine Kugel oder vielleicht noch besser eine
Linse mit horizontalem Aequator. Oben an der Stange ist
ein Planspiegel, dessen Ebene im Augenblick des freien Herabhängens
des Pendels vertical ist, und um die Ideen zu
fixiren im Meridian gedacht werden mag, die reflektirende
Fläche nach Ost gerichtet. Als eine Verbesserung würde
ich noch ansehen, den Spiegel nicht unmittelbar an der
\end{minipage}\hfill\begin{minipage}[t]{.23\textwidth}\vspace{0pt}\centering
\GaussFigure{o-005}{\begin{tikzpicture}[x=.004in,y=-.004in,line width=.55pt,line cap=round,line join=round]
\draw (113,353)--(112,276)
 .. controls (111,213) and (83,178) .. (49,155)
 .. controls (13,130) and (7,94) .. (24,56)
 .. controls (53,-2) and (196,-3) .. (231,49)
 .. controls (267,96) and (246,133) .. (213,157)
 .. controls (178,184) and (153,218) .. (151,277)
 --(150,357)--(144,347)--(139,350)--(136,330)--(128,345)--(122,339)--cycle;
\draw (132,242)
 .. controls (121,196) and (98,169) .. (65,144)
 .. controls (32,119) and (34,88) .. (49,65)
 .. controls (72,32) and (117,39) .. (132,82)
 .. controls (147,39) and (191,35) .. (212,65)
 .. controls (237,99) and (226,125) .. (199,148)
 .. controls (166,176) and (145,204) .. (132,242);
\draw (132,82)--(132,85);
\draw (108,85) rectangle (158,111);
\begin{scope}\clip (108,85) rectangle (158,111);
\foreach \x in {100,110,120,130,140,150,160}{\draw (\x,111)--(\x+22,85);}
\end{scope}
\draw (114,441)--(114,400)--(119,396)--(123,404)--(129,395)--(133,398)--(138,384)--(144,402)--(149,399)--(151,442);
\draw (71,458) .. controls (105,435) and (149,435) .. (194,460)
 .. controls (153,480) and (107,479) .. (71,458);
\draw (71,458) .. controls (111,454) and (158,457) .. (194,460);
\end{tikzpicture}}\end{minipage}
\par\noindent Stange anzubringen, sondern an einem Arme, so dass die Mitte des Spiegels
mit dem Aufhängungspunkte in Einer Höhe ist. Im Osten in schicklicher
Entfernung ist ein gegen den Spiegel gerichtetes Fernrohr, worin man das
Bild einer \textls[120]{verticalen} Scale sieht.

Versetzt man nun das Pendel in Schwingungen, und zwar so, dass die
Schwingungsebene der Meridian[ebene] (allgemein der Spiegelebene) parallel
ist, so dreht letztere sich nur in sich selbst um und das Scalenbild bleibt völlig
ruhig. Hat aber nach einiger Zeit das Azimuth der Schwingungsebene sich
geändert (von SW nach NO), so steigt das Scalenbild im Fernrohr auf und
nieder, oder was dasselbe ist, das Fadenkreuz scheint sich auf der Scala auf
und nieder zu bewegen.

\textsc{Weber} hat einen, allerdings nur erst sehr rohen Versuch der Ausführung
gemacht. Ich habe aber seine Einrichtung noch nicht selbst gesehen. Denn
meine Mobilität zu Fuss erstreckt sich seit \(\tfrac{1}{2}\) Jahre nicht weiter als von der
\clearpage\SourceLeaf{43}\HistoricalHead{38}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent Sternwarte zum Museum und zurück. Nur Einmahl bin ich bis zum Universitätshause
gegangen, wobei ich meinen Athem ganz verlor. Inzwischen, nach dem
was er mir berichtet, werden bei einer solchen Einrichtung, wenn sie mit
aller Sorgfalt in angemessenen Dimensionen und Localität ausgeführt wird,
die Versuche eine Eleganz erhalten, wovon andere Einrichtungen weit entfernt
bleiben müssen. Schon bei \textsc{Webers} roher Einrichtung, Fernrohr in kleiner
Entfernung, nicht fester, oft durch fahrende Wagen gestörter Aufstellung, betrug
die Amplitude der Bildbewegung schon nach \textls[120]{einer Minute} etwa
3 Scalentheile oder Millimeter. Es versteht sich, dass wenn die ursprüngliche
Bewegung in einem etwas kleinern Azimuth (SO nach NW) geschieht,
gleich Anfangs eine auf- und abgehende Bildbewegung vorhanden ist, die nach
und nach schwächer wird, bis sie in die entgegengesetzte übergeht. Ich
zweifle nicht, dass auf diese Art es möglich sein wird, die Erdrotation schon
nach wenigen Secunden erkennbar zu machen.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{43b}\HistoricalHead{38}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[5.]\\[.7em]
\textsc{Gerling} an \textsc{Gauss}. Marburg, 6. October 1852.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{Mein desiderium hinsichtlich des \textsc{Foucault}schen Experiments besteht
aber noch fort. Ich denke mir nämlich unter dem Erdpol die Pendel-Ebene
im Raume ruhend und scheinbar auf dem Horizont bis in \(24^{\mathrm{h}}\) um \(360^{0}\) sich
fortdrehend, weil sich die Erde um die Verticale darunter wegdreht. —
Unter der Breite \(\varphi\) dreht sich scheinbar die Ebene (quasi-Ebene) des Pendelschwungs
um \(360^{0}\mathbin{.}\sin\varphi\). — Zwischen beiden Fällen besteht aber der Unterschied,
dass ich im ersten Falle mir evident \textls[120]{elementar} Rechenschaft geben
kann, warum es so seyn muss (weil die Schwingungs-Ebene, oder die gerade
Linie, welche den Bogen im tiefsten Punkt tangirt \textls[120]{constant im Raume}
bleibt) und dagegen im zweiten, da die Schwingungsebene theilweise
mitdreht, mir nicht beantworten kann: was bleibt hier constant, damit das
scheinbare Zurückbleiben der betreffenden Berührungslinie \(360^{0}\mathbin{.}\sin\varphi\) betragen
könne? — Ich weiss nicht, ob ich Ihnen erzählt oder schon einmal geschrieben
habe, dass die \textsc{Foucault}schen Experimente mich schon im vorigen Jahre veranlassten
zu fragen, ob nicht die in allen mir bekannten Fallversuchen vor-
\clearpage\SourceLeaf{44}\HistoricalHead{39}{R}{GERLING AN GAUSS.}
\noindent kommende Abweichung nach \textls[120]{Süden}, von welcher die Theorie dieser Versuche
keine Rechenschaft gibt, ihren Grund in der während der Zeit des Fallens
vorgehenden Drehung des auf dem Horizont beschriebenen Orientirungs-Kreuzes
haben könnte? Ich berechnete mir für die Fallzeit den Winkel dieser Drehung,
und multiplicirte mit dessen Tangente die östliche Abweichung, fand
aber die auf diese Weise berechnete südliche Abweichung viel kleiner (wenn
ich mich recht erinnere nur \(\tfrac{1}{5}\) bis \(\tfrac{1}{3}\) der beobachteten).\}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{44b}\HistoricalHead{39}{R}{GERLING AN GAUSS.}
\begin{center}
[6.]\\[.7em]
\textsc{Gauss} an \textsc{Gerling}. Göttingen, 30. December 1852.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Den Apparat für den \textsc{Foucauld}schen Versuch, wovon ich Ihnen früher
geschrieben habe, denke ich ausführen zu lassen. Ich hoffe, dass dadurch
das Phänomen in jedem Local allemahl schon nach sehr kurzer Zeit bestimmt
hervortretend gemacht werden kann. Die Fallversuche nach \textsc{Guglielmini}\
u. a. sind eigentlich wenig geeignet, die Drehungsbewegungen der Erde erkennbar
zu machen, da sie nach den kostspieligsten Zurüstungen doch immer
nur höchst rohe Resultate geben können. Die Versuche von \textsc{Hook}\ und
selbst die von \textsc{Guglielmini} beweisen eigentlich gar nichts, da bei letzteren
das Loth erst \(\tfrac{1}{2}\) Jahr nach den Fallversuchen angewandt wurde. Wenn Sie
übrigens sagen, alle Versuche hätten eine Bewegung nach Süden ergeben,
wofür die Theorie keine Rechenschaft hätte, so verstehe ich diess nicht.
\textsc{Benzenbergs} Versuche in Hamburg gaben zwar eine solche, aber \textit{so}, dass
dieses Resultat gar keinen Werth hatte, wie er selbst \textit{nicht} verkannte, und
deshalb unternahm er ja eben die neuen Versuche in einem Schacht im
Bergischen und diese gaben keine Abweichung nach Süden, sondern nur
nach \textls[120]{Norden} (s. sein Buch\ p. 425). Bei Veranlassung Ihrer obigen
\clearpage\SourceLeaf{45}\HistoricalHead{40}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent Aeusserung habe ich übrigens die \textsc{Reich}schen Versuche\ wieder angesehen.
Derselbe findet nach \textls[120]{seiner} Rechnung (p. 46) eine Abweichung nach Süden
von \(4{,}374\) Millimeter mit einem wahrscheinlichen Fehler von \(2^{\mathrm{mm}}{,}700\). Auch
diess als richtig angenommen, würde ich doch seine folgenden Zeilen »Was
die letztere betrifft .\ .\ .\ .\ .\ .\ .\ nach Süden« nicht billigen können. Von einem
Resultate, dessen absolute Grösse nur \(1\tfrac{1}{2}\)mahl so gross ist als der wahrscheinliche
Fehler, darf man nicht sagen, dass sie »noch nicht ausser allen Zweifel
gesetzt sei«, sondern nur 1) in dem Fall, wo man gar nichts weiter davon
weiss, als den Ausfall der Versuche, — dass daraus für die Realität der Grösse
nur erst eine mässige Wahrscheinlichkeit resultire, hingegen 2) in dem Fall,
wo \textls[120]{andere} gewichtige Gründe gegen die Realität sprechen, würde ich sagen,
dass auf den Ausfall nur wenig zu geben sei, und 3) wenn wie hier seit 50
Jahren durch strenge Theorie \textls[120]{bewiesen} ist, dass eine Abweichung nach Süden
gar nicht stattnehmig sei, würde man sagen müssen, dass gar \textls[120]{nichts} darauf
zu geben sei. Was den letzten Theil von \textsc{Reichs} Phrasen betrifft, so finde
ich die Sache ungefähr eben so sonderbar, wie den Umstand, dass alle 3 jetzigen
Kaiser am 2. December ihren Thron bestiegen haben, und zwar \textsc{Franz Josef}
4 Jahr, \textsc{Nicolaus} 27 Jahre früher als \textsc{Nap[oleon]} III (ein Mathematiker könnte
die Sonderbarkeit noch erhöhen, wenn er die Zahlen so schriebe \(4=2^2\),
\(27=3^3\)). Mit solchen Phantasiespielen belustigt man sich wohl, aber niemand
legt ihnen eine ernsthafte Bedeutung bei.

Nun aber kommt noch ein Hauptpunkt. Ich finde \textsc{Reichs} Rechnung
\textls[120]{falsch}. Wie er es angefangen hat, obige Zahlen herauszubringen, weiss ich
nicht: aber eine richtige Rechnung giebt anstatt der Zahlen p. 45
\begin{center}
\begin{tabular}{rr}
28,282 & 2,703\\
5,061 & 2,700
\end{tabular}
\end{center}
\noindent folgende:
\par\smallskip\noindent\hspace*{\parindent}Hauptresultat für die \textls[120]{östliche} Abweichung
\begin{center}
\(28^{\mathrm{mm}}{,}527\),\quad wahrscheinlicher Fehler\quad \(3{,}481\),
\end{center}
\noindent\hspace*{\parindent}Hauptresultat für die südliche Abweichung
\begin{center}
\(3^{\mathrm{mm}}{,}540\),\quad [wahrscheinlicher Fehler]\quad \(3{,}400\).
\end{center}
\clearpage\SourceLeaf{46}\HistoricalHead{41}{R}{GAUSS AN GERLING.}
\noindent Nach Correction der falschen Orientirung erhalte ich hieraus:
\begin{center}
\begin{tabular}{@{}lr@{\,}r@{}l@{}l@{}}
Abweichung nach & Osten & 28 & \({}^{\mathrm{mm}}\) & ,605,\\
 & Süden & 2 & \(\phantom{{}^{\mathrm{mm}}}\) & ,874,
\end{tabular}
\end{center}
\noindent also die vermeintliche Abweichung nach Süden noch kleiner als der wahrscheinliche
Fehler darin.

Wenn Ihrem Briefe zufolge Ihr »Desiderium wegen des \textsc{Foucauld}schen
Versuches noch immer fortbesteht«, so kann ich darauf nur erwiedern, dass
meiner Ueberzeugung nach der Grund der für Sie Statt findenden Dunkelheit
darin liegt, dass Sie die Aufgabe für leichter ansehen, als sie ist, und erwarten,
dass sie sich durch ein Aperçu (um ein Wort zu gebrauchen, was
\textsc{Göthe} so oft zu seinem cheval de bataille machte) beantworten lasse, zu
welcher Erwartung Sie gar kein Recht haben. Es gibt sehr viele Fälle, wo
sich durch ein Aperçu in eine intricate Frage ein helles Licht bringen lässt,
aber auch andere, wo dies Licht nur ein Irrlicht ist, und höchstens die Wirkung
hat, dass mancher sich einbildet, nun die Sache zu verstehen, obwohl
er eigentlich sich darin bloss täuscht. Ich rechne dahin den Versuch des
p. \textsc{Schaub} in den A. N. Nro. 838, der kein elementarer Beweis ist, sondern
gar kein Beweis. Der Hergang der Sache im absoluten Raume kann so gedacht
werden. Ein materieller Punkt \(A\) wird nach einem festen Punkte \(C\) zu
angezogen, zugleich aber ist er genöthigt, von einem dritten Punkt \(B\) immer
in einer unveränderlichen Entfernung zu bleiben: man sucht die Bewegung
des Punktes \(A\) im Raum. Ist nun \(B\) gleichfalls fest und nimmt [man] die
Stärke der Anziehung nach \(C\) zu wie constant an, auch überhaupt \(AB\) wie
verschwindend gegen \(AC\), so ist die Aufgabe eine sehr leichte und zusammenfallend
mit der Aufgabe der Pendelschw[ingungen] auf nicht rotirender Erde.
Sobald man aber \(B\) nach gegebenem Gesetz als beweglich betrachtet, so
verhält es sich ganz anders, die Aufgabe ist eine gleichsam specifisch verschiedene
und sehr schwer. Erleichtert wird sie allerdings sehr, wenn man
die Art der Bewegung von \(B\) so annimmt, dass sie gleichförmig in einem
Kreise geschieht, dessen Planum durch eine von \(C\) dagegen gezogene Normale
im Centrum des Kreises getroffen wird. Das erstere ist der Fall, wo der
\HistoricalFoot{XI1.}{6}
\clearpage\SourceLeaf{47}\HistoricalHead{42}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent \textsc{Foucauld}sche Versuch unter dem Pole gemacht wird, das andere unter jeder
anderen Breite. Wer aus dem Umstande, dass im ersteren Falle die Auflösung
so leicht ist, sich zu der Erwartung verleiten lässt, auch im zweiten
(specifisch ganz verschiedenen) Fall eben so leicht oder fast eben so leicht fertig
werden zu können, täuscht sich. Es gibt keinen andern. Rath, als in einer
oder der anderen Form die strenge Behandlung durchzumachen. \textsc{Planas} Abhandlung
habe ich leider allen Suchens ungeachtet noch immer nicht wieder
finden können. Eine andere, im ganzen ähnliche Behandlung der Aufgabe,
gestützt auf meine Grundformeln in \textsc{Benzenbergs} Buch, hat \textsc{Clausen} in
den Bulletins der Petersburger Akademie gegeben, die ich aber auch in
diesem Augenblicke nicht genauer nachweisen kann.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{47b}\HistoricalHead{42}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[7.]\\[.7em]
\textsc{Gerling} an \textsc{Gauss}. Marburg, 28. Januar 1853.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{Sehr hat es mich erfreut zu lesen, dass Sie einen Apparat für die \textsc{Foucault}schen
Versuche wollen ausführen lassen. Hoffentlich wird dann auch
mehr Ernst und Genauigkeit in die Versuche selbst kommen, als mir bisher
dabei angewandt zu seyn scheint. Was ich für diesen Zweck früher, und wie
ich mir schmeichle gut, vorbereitet hatte, hat nun schon über ein Jahr geruht,
da die beiden Bedingungen der wirklichen Anwendung, ein ständiger Gehülfe,
den ich zu jeder Zeit zur Assistenz herbeicitiren könnte, und die eigene,
seit längerer Zeit mehr oder weniger gestörte, im letzten Jahr aber fast gänzlich
absorbirte Geistesruhe, die zu soliden Arbeiten unumgänglich nöthig ist,
mir fehlten.

Vielen Dank sage ich Ihnen für die ausführliche Auseinandersetzung,
weshalb sich die Theorie dieser Versuche nicht in ein Aperçu bringen lässt. —
Sie beantworten eigentlich meine Frage: »Was ist dabei als constant vorauszusetzen?«
dahin: »Es ist nichts constant zu setzen als die Anziehung nach
\clearpage\SourceLeaf{48}\HistoricalHead{43}{R}{GERLING AN GAUSS.}
\noindent dem Mittelpunkte der Erde und die Entfernung von dem im Kreise gleichförmig
umlaufenden Aufhängepunkt«. Die Entstehung meiner Frage schreibt
sich eigentlich aus einer ziemlichen Anzahl von Auseinandersetzungen her, die
mehr oder weniger Aehnlichkeit mit der von Ihnen gerügten \textsc{Schaub}schen in
No. 838 [der Astronomischen Nachrichten] darbieten. Dieselben gehen denn
darauf aus, dass bewiesen werden soll, der Winkel, den die successiven Lagen
der Mittagslinien durchlaufen, verhalte sich zu dem Winkel, den die correspondirenden
successiven Lagen der Meridianebene machen, wie \(\sin\varphi:1\).
Da dies aber ein bloss geometrischer Elementarsatz ist, so fragte ich: wie
das mit dem \textls[120]{Pendel} zusammenhänge, und weil die specifische Verschiedenheit
von dem Fall \(\varphi=90^0\) mir nicht klar war, so drückte ich das so aus:
»Für \(\varphi=90^0\) sagt ihr, die Pendel-Ebene sey constant, was ist aber nun constant
zu setzen, wenn \(\varphi<90^0\)? Ehe ihr mir dies erklärt, kann ich nicht
einsehen, dass jener geometrische Satz für die Aufgabe genügt«. — Auf \textsc{Hansens}
wie ich sehe inzwischen in Danzig gekrönte Abhandlung\ bin ich sehr
neugierig. Er hat im Herbst 1851 in Gotha mit meinem Kollegen \textsc{Stegmann},
wie ich höre, über den Gegenstand gestritten; und letzterer konnte mir damals,
als ich ihm die obige Frage einwarf, auch keine Auskunft geben. H.
wird also wohl den von Ihnen angegebenen specifischen Unterschied gehörig
herausheben. — \textsc{Clausens} Abhandlung habe ich bis jetzt nicht gesehen, werde
aber, sobald ich wieder ausgehen kann, einmal auf der Bibliothek danach
suchen.

Der andere Gegenstand, über den Sie mich belehren, verpflichtet mich
zu nicht minderem Dank, obwohl ich beschämt fühle, dass ich bei grösserer
Aufmerksamkeit (namentlich auf die Schlebuscher Versuche) doch vielleicht
noch selbst dazu gekommen seyn würde einzusehen, wie wenig Grund vorhanden
sey, in die bewussten Scrupel einzustimmen. Dies ist mir besonders
klar geworden, als ich in Folge Ihres Briefes die betreffenden Stellen in \textsc{Benzenberg}
und \textsc{Reich} wieder nachschlug. — Ganz überraschend war aber der Umstand,
dass \textsc{Reichs} Rechnungs-Resultat sogar falsch befunden wurde. — Ich
stelle mir vor, dass es von Nutzen seyn würde, wenn Sie auch dieses gelegent-\HistoricalFoot{}{6\textsuperscript{*}}
\clearpage\SourceLeaf{49}\HistoricalHead{44}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent lich veröffentlichen liessen, denn es ist gar leicht möglich, dass Viele, die mit
mir auf denselben falschen Weg geraten seyn können, dadurch gewarnt werden.
— Bei der Gelegenheit erlaube ich mir noch die Frage, ob es auf einem
Fehler meines Gedächtnisses (das leider sehr abgenommen hat) beruht, wenn
ich meine, vor ca. 8 Jahren gelesen zu haben, dass auch \textsc{Baily} diese Versuche
wiederholt oder ihre Wiederholung veranlasst habe? — Die Wiederholung der
anderen Versuche von \textsc{Reich} über Dichtigkeit der Erde durch \textsc{Baily} ist mir
ganz deutlich in der Erinnerung. — Jenes aber schwebt mir nur ganz dunkel
vor.\quad .\ .\ .\ .\ .\ .\ .\ \hspace{.6em}.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{49b}\HistoricalHead{44}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[8.]\\[.7em]
\textsc{Gauss} an \textsc{Gerling}. Göttingen, 21. April 1853.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Mein Apparat für die \textsc{Foucauld}schen Pendelschwingungen ist in den
Haupttheilen fertig; man wird damit in jedem Local die Einwirkungen der
Axendrehung der Erde schon in wenigen Secunden erkennbar machen
können. Es müssen freilich noch mehrere andere Theile hinzukommen.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{49c}\HistoricalHead{44}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[9.]\\[.7em]
\textsc{Gauss} an \textsc{Alexander von Humboldt}. Göttingen, 10. Mai 1853.
\par\smallskip\rule{.72\textwidth}{.35pt}\\
{\small [Briefe zwischen A. v. \textsc{Humboldt} und \textsc{Gauss}, Leipzig 1877, S. 66.]}\\
\rule{.72\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ \hspace{.6em}.\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}In der letzten Zeit habe ich mich mit der Ausführung eines Apparates
beschäftigt, um die \textsc{Foucauld}schen Versuche in anderer Gestalt auszuführen.
Ich habe es bei diesen, so wie \textsc{Foucauld} selbst, \textsc{Secchi} u. a. sie ausgeführt
haben, wie einen grossen Mangel betrachtet, dass dazu ein Local erforderlich
wird, wie es an wenig Orten zu Gebote steht. \textsc{Secchi} hat, wenn ich nicht
irre, eine Höhe von mehr als 100 Fuss, \textsc{Foucauld} eines von mehr als 200,
\textsc{Garthe}\ 134 u.s.w. Höhe. Mein Apparat ist in jedem Local anwendbar,
\clearpage\SourceLeaf{50}\HistoricalHead{45}{R}{GAUSS AN ALEXANDER V. HUMBOLDT.}
\noindent und zeigt schon jetzt die Einwirkung der Erdrotation nach kurzer Zeit auf
das schlagendste, ich hoffe aber (da er jetzt noch unvollständig ist) die noch
fehlenden Stücke, vielleicht successive, dahin zu bringen, dass alles in höchster
Eleganz und Präcision erscheint.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{51}\NoSourceHead
\begin{center}
[D.]\\[.7em]
\textbf{[VERMISCHTES.]}\\[1.2em]
[1.]\\[.7em]
\textsc{Gauss} an \textsc{Bessel}. Göttingen, 27. Januar 1829.
\par\smallskip\rule{.72\textwidth}{.35pt}\\
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Berlin 1880, S. 488.]}\\
\rule{.72\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Erst ganz seit Kurzem habe ich endlich einmal wieder anfangen können,
an eine wissenschaftliche Arbeit zu denken. Ich habe verschiedene schon vor
langer Zeit gehabte Ideen wieder aufgenommen, die sich auf eine von der
\textsc{Laplace}schen ganz verschiedene Behandlung der Theorie der Capillaraction
beziehen, und es ist mir bereits gelungen, das Meiste von dem, was mir früher
nur als möglich vorschwebte, zu verwirklichen. Ich hoffe auch mit dem noch
fehlenden Theile schon fertig zu werden, und wenn ich nur nicht zu früh
wieder anderweitige Störungen erfahre, diesen Gegenstand schriftlich auszuführen,
und schmeichle mir, dass Sie die Ausbeute nicht ohne Interesse demnächst
lesen werden.

Bei dieser Veranlassung habe ich nun aber auch die beiden Abhandlungen
von \textsc{Laplace} \textit{Th. de l’act. cap.}\ und \textit{Suppl. à la th. de l’act. cap.}\ 
sorgfältiger studirt, als früher von mir geschehen war. Dabei bin ich aber
zu meiner Verwunderung auf etwas gestossen, worüber ich gern Ihre Ansicht
erfahren möchte, wenn Sie anders diesen Gegenstand selbst auch zu einem
Gegenstand Ihres Studiums gemacht haben.
\clearpage\SourceLeaf{52}\HistoricalHead{47}{R}{GAUSS AN BESSEL.}
\noindent\hspace*{\parindent}Im Grunde hat \textsc{Laplaces} Theorie zwei Cardinalpuncte:
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{0pt}\setlength{\topsep}{0pt}}
\item[1)] die Wirkung eines Meniskus auf eine unendlich enge Röhre, welche
er auf eine sehr schöne Art entwickelt hat, und woraus leicht die
Fundamentalgleichung für die Oberfläche folgt;
\end{list}
\noindent\begin{minipage}[t]{.80\textwidth}\setlength{\parindent}{1.2em}
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{0pt}\setlength{\topsep}{0pt}}
\item[2)] den Satz, dass der Winkel der Oberfläche der Flüssigkeit
mit der Gefäss-Wand constant ist (bei einerlei Flüssigkeit
und einerlei Gefäss-Materie).
\end{list}
\noindent\hspace*{\parindent}Dieser zweite Satz wird überall in der Abhandlung vorausgesetzt.
\end{minipage}\hfill
\begin{minipage}[t]{.17\textwidth}\vspace{0pt}\centering
\GaussFigure{o-006}{\begin{tikzpicture}[x=1cm,y=1cm,line width=.55pt]
\draw (0,2.1) .. controls (.4,1.99) and (.8,1.99) .. (1.2,2.1) -- (1.2,1.94) -- (0,1.94) -- cycle;
\draw (.60,1.94) -- (.60,0);
\end{tikzpicture}}
\end{minipage}
\par\smallskip
\begin{list}{}{\setlength{\leftmargin}{5.2em}\setlength{\labelwidth}{4em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{.3em}\setlength{\topsep}{0pt}}
\item[pag. 20] »inclinaison qui, \textls[120]{comme on l’a vu}, doit être la même pour
tous les plans«
\item[pag. 23] »et \(\theta'\) est, \textls[120]{comme on l’a vu}, une quantité indépendante de ce
demi-diamètre«
\item[pag. 14] in der zweiten Abh[andlung] »l’angle \(\tilde\omega\) est constant, comme je
\textls[120]{l’ai fait voir} dans la théorie citée«.
\end{list}
\noindent Allein in der ganzen ersten Abhandlung \textls[120]{selbst} finde ich kein Wort, was
dienen kann dies \textls[120]{zu beweisen}. Es kann also wol nichts gemeint sein als
die Stelle in der Einleitung pag. 5, wo ich aber den Schluss, dass die »plans
(en question) sont également inclinés à leur parois« keinesweges auf eine befriedigende
Art begründet finde. Ich gestehe, dass mir dieser \textls[120]{Haupttheil}
von \textsc{Laplaces} Theorie der präcisen mathematischen Begründung des übrigen
keinesweges würdig zur Seite zu stehen, sondern mehr den Charakter der vagen
Aperçus, die man früher von dem ganzen Phänomene hatte, zu tragen scheint.

Freilich könnte man sagen, dass \textsc{Laplace} diese Lücke einigermassen in
der zweiten Abhandlung ausgefüllt hat. Das Rapprochement der ersten Methode
die Haarröhrchen zu behandeln mit der anderen in der zweiten Abhandlung
(die doch wohl im Grunde nichts weiter ist als die \textsc{Lalande}sche)
führt zu einer Bestimmung des Winkels quaestionis pag. 18. Allein erstlich
ist dies doch wol ein unwürdiger Umweg, und zweitens folgt\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{*}) Auch möchte sich gegen diesen Beweis wol sonst noch allerlei erinnern lassen.}\endgroup\ das Constantsein
des Winkels daraus nur für den ganz speciellen Fall, dass die Gefässwände
einen \textls[120]{senkrechten} Cylinder bilden.

Sie würden mich sehr verpflichten, wenn Sie mir Ihre Ansicht hierüber
gefälligst bald mittheilen wollten. Es ist aber nicht die Rede davon, in wie
\HistoricalHead{47}{R}{GAUSS AN BESSEL.}\clearpage\SourceLeaf{53}\HistoricalHead{48}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent fern man dies vage Räsonnement pag. 5 der Einleitung durch tiefere Untersuchung
zu der Würde eines Beweises erheben kann (denn das ist meine eigene
Meinung sogar), sondern ob nach Ihrem Gefühl jenes \textls[120]{wie es da steht} die
gerechten Forderungen, die der Geometer macht, befriedigt. Die Untersuchungen
pag. 44 sqq. geben eigentlich für den beabsichtigten Zweck gar
kein Resultat.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{53b}\HistoricalHead{48}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[2.]\\[.7em]
\textsc{Gauss} an \textsc{Olbers}. Göttingen, 14. Juni 1830.
\par\smallskip\rule{.72\textwidth}{.35pt}\\
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II 2, 1909, S. 544.]}\\
\rule{.72\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Von dem \textsc{Herzog von Sussex} hat die Sternwarte vor einiger Zeit ein von
\textsc{Hardy} verfertigtes verkehrtes Pendel erhalten, in einer etwa 4 mal so grossen
Dimension wie das früher von demselben geschenkte (G.G.A., 1820, S. 1866).
Es hat eine bedeutende Empfindlichkeit, wenn gleich \textsc{Hardys} Hoffnung, dass
man damit die Attraction der Sonne, des Mondes und der Berge soll messen
oder augenfällig machen können, theils viel zu sanguinisch, theils ohne Sinn
ist. Bei einer mittleren Stellung der Kugel entspricht ein Ausschlag des
Zeigers von 1 Linie einer Neigung von 24 Secunden, oder die Empfindlichkeit
ist so gross, wie die eines 34 mal so langen gewöhnlichen Pendels. Was mich
dabei am meisten interessirt, ist die Schärfe, mit der man die Dauer der
Vibrationen bestimmen kann, und die Regelmässigkeit, mit welcher die Ungleichheit
derselben der Temperatur folgt. Ich werde meine Versuche damit
vervielfältigen. Hier einige, wobei das Th[ermometer] sorgfältig notirt ist:
\begin{center}
\begin{tabular}{c|c}
\hline\hline
Therm. & Dauer einer\\
Centes. & Vibration\\
\hline\hline
\(15^0{,}8\) & \(3^{\mathrm{s}}{,}352\)\\
\(16\phantom{^0}{,}8\) & \(3\phantom{^{\mathrm{s}}}{,}364\)\\
\(18\phantom{^0}{,}2\) & \(3\phantom{^{\mathrm{s}}}{,}378\)\\
\(19\phantom{^0}{,}4\) & \(3\phantom{^{\mathrm{s}}}{,}395\)
\end{tabular}
\end{center}
\clearpage\SourceLeaf{54}\HistoricalHead{49}{R}{ENCKE AN GAUSS.}
\noindent\hspace*{\parindent}Natürlich ist die Temperaturänderung nicht, insofern sie die Länge der
Stange oder die Dichtigkeit der Luft afficirt (dieser Einfluss ist so gut wie
unmerklich), sondern insofern sie die Elasticität der Feder verändert, das
Agens, und ich glaube, dass man diesen, so viel ich weiss, bisher noch nie
quantitativ untersuchten Umstand zur Darstellung einer ganz neuen Art äusserst
empfindlicher Thermometer müsse benutzen können.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{54b}\HistoricalHead{49}{R}{ENCKE AN GAUSS.}
\begin{center}
[3.]\\[.7em]
\textsc{Encke} an \textsc{Gauss}. Berlin, 24. Mai 1842.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{Vor einigen Monaten erhielt ich von dem Chef der Artillerie eine Aufforderung
mich über die Art zu äussern, wie die Versuchsresultate der Artillerie
zu behandeln seyen, um sowohl einestheils Schusstafeln zu erhalten, welche
auch die möglichen Abweichungen geben, anderentheils bei künftigen Versuchen
eine Leitung zu haben und die Theorie zu vervollkommnen. Es war
dabei ausdrücklich bemerkt, dass man wünsche, ich solle von der bisherigen
ballistischen Theorie wo möglich keinen Gebrauch machen, da sie sich ungenügend
erwiesen. Als ein Beispiel waren folgende Zahlen gegeben, welche,
wie ich später erfuhr, zu einem 50 pf. Mörser, wo die Bombe etwa \(8\frac12\) Zoll
im Durchmesser hatte und das Geschoss etwa 6 Caliber lang war, gehörte.
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c@{\quad}c@{}lrrrrr}
&&&\multicolumn{5}{c}{Elevation}\\
Ladung && \multicolumn{1}{c}{(in Schritten)} & \(1^0\) & \(5^0\) & \(10^0\) & \(15^0\) & \(20^0\)\\
&\smash{\raisebox{-\normalbaselineskip}{\(\left\{\rule{0pt}{3\normalbaselineskip}\right.\)}}& Mittl. Schussweite & \(91{,}2\)&\(290{,}9\)&\(510{,}2\)&\(707{,}6\)&\(864{,}0\)\\
2 {℔} && »\quad Längenabweichung & \(4{,}5\)&\(14{,}7\)&\(14{,}5\)&\(21{,}1\)&\(23{,}5\)\\
&& »\quad Seitenabweichung & \(0{,}5\)&\(1{,}0\)&\(1{,}9\)&\(3{,}7\)&\(3{,}9\)\\[.6em]
&\smash{\raisebox{-\normalbaselineskip}{\(\left\{\rule{0pt}{3\normalbaselineskip}\right.\)}}& Mittl. Schussweite & \(201{,}7\)&\(754{,}2\)&\(1303{,}1\)&\(1729{,}9\)&\(2212{,}0\)\\
5 {℔} && »\quad Längenabweichung & \(14{,}8\)&\(22{,}7\)&\(34{,}3\)&\(26{,}5\)&\(41{,}4\)\\
&& »\quad Seitenabweichung & \(0{,}8\)&\(2{,}9\)&\(12{,}1\)&\(12{,}2\)&\(17{,}2\)\\[.6em]
&\smash{\raisebox{-\normalbaselineskip}{\(\left\{\rule{0pt}{3\normalbaselineskip}\right.\)}}& Mittl. Schussweite & \(358{,}0\)&\(1026{,}8\)&\(1716{,}8\)&\(2319{,}7\)&\(2832{,}4\)\\
{} && »\quad Längenabweichung & \(22{,}1\)&\(19{,}7\)&\(30{,}9\)&\(45{,}9\)&\(38{,}1\)\\
&& »\quad Seitenabweichung & \(0{,}9\)&\(5{,}0\)&\(11{,}3\)&\(17{,}0\)&\(31{,}9\)
\end{tabular}
\end{center}
\HistoricalFoot{XI 1.}{7}
\clearpage\SourceLeaf{55}\HistoricalHead{50}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent Bei jeder Elevation und Ladung wurden 15 Schuss gethan. In allem 225
Schuss.

Die mittlere Längenabweichung ist so zu verstehen, dass die Differenz
eines einzelnen Schusses vom Mittel aus allen ohne Rücksicht auf das Zeichen
genommen ist und daraus das Mittel gebildet. Ebenso die mittlere Seitenabweichung,
wo die wirkliche Richtung angenommen ist als mit der mittleren
Schusslinie gleichartiger Schüsse zusammenfallend.

Diese beobachteten Fehler schienen mir verhältnissmässig gering und sie
sind es auch wahrscheinlich nur dadurch geworden, dass auf die Lage des
Schwerpunktes des Geschosses genau Rücksicht genommen ist. Man bestimmt
jetzt die Lage des Schwerpunktes, indem man die Kugeln auf Quecksilber
schwimmen lässt. Wahrscheinlich hat man bei diesen Versuchen den Schwerpunkt
so gelegt, dass die Linie Schwerpunkt der äussern Figur und der
Masse mit der Axe des Rohrs zusammenfällt. Bei anderen Lagen ist die
Differenz der Schussweiten ungeheuer. Mir sind Versuche mitgetheilt, wo
unter ähnlichen Verhältnissen die Schussweite bei Schwerpunkt unten 838,0
Schritt betrug, bei Schwerpunkt oben aber 1362,1 Schritt.

Der Versuch, die bisher bekannten ballistischen Formeln mit diesen
Zahlen in Uebereinstimmung zu bringen, ist mir nicht geglückt. Wenn man
die Constante des Widerstandes und die Anfangsgeschwindigkeit aus irgend
zwei Werthen bestimmt, so weichen die übrigen viel zu stark ab. Ich habe
auch eine andere Hypothese versucht nämlich die Annahme, welche mir in
der Natur der Sache zu liegen scheint, dass bei dem Herausfahren der
Kugel aus der Mündung der Widerstand geringer ist als in den entfernteren
Theilen der Bahn, in so fern man annehmen kann, dass die Luft in gleichem
Sinne wie die Kugel in Bewegung gesetzt wird und sonach nicht als ein
ruhendes Medium zu betrachten sey. Indessen hat auch dieses nicht zu einem
erwünschten Ziele geführt.

Sonach habe ich durch die gewöhnlichen Interpolationsformeln die Bahn
für die zwischenliegenden Elevationsgrade ergänzt und, um von den Längenabweichungen
einigermassen Rechenschaft zu geben, die Differentialquotienten
in Bezug auf geänderte Elevation und Ladung numerisch aus den Interpolationsformeln
bestimmt und die mittlere Aenderung dieser beiden Elemente bestimmt,
welche hinreichen würde, um die Längenabweichungen wieder zu geben. In der
\clearpage\SourceLeaf{56}\HistoricalHead{51}{R}{ENCKE AN GAUSS.}
\noindent That findet sich dabei, dass man sehr nahe die Längenabweichungen erhält,
wenn man eine mittlere Variation von etwa 3 Minuten bei der Elevation um
\(\frac1{50}\) der Ladung annimmt. Die Seitenabweichungen sind fast ganz der Schussweite
proportional. Ausserdem habe ich empfohlen, sich womöglich an die
ballistischen Formeln anzuschliessen, um aus ihnen eine Form zu erhalten,
welche die Interpolation sicherer mache als die allgemeine Form der \textsc{Taylor}schen
Reihe.

Dieselbe Aufforderung war auch an \textsc{Bessel} ergangen und sein Gutachten
ist mir jetzt mitgetheilt worden. \textsc{Bessel} verwirft ganz alle Interpolation, so
lange man nicht aus der theoretischen Behandlung der Aufgabe eine bestimmte
Form erhalten hat, und spricht sich so aus, dass die grössten Fehler durch
die Interpolation auf dem gewöhnlichen Wege stattfinden würden, so dass man
bis zur Erhaltung der theoretischen Form jeden Versuch nur als ein einzelnes
isolirtes Faktum betrachten müsse.

Obgleich ich nun glaube, dass dieser Ausspruch vielleicht etwas scharf
abgefasst ist, um die Nothwendigkeit die Theorie zu verstehen eindringlich
zu machen, da \textsc{Bessel} doch auch als die möglicherweise anzuwendende Form,
wenn man sich diesen Fehlern aussetzen wolle, die gewöhnliche Interpolation
anführt und entwickelt, so hat mich doch der Ausspruch befremdet, weil ich
in der That nicht glaube, dass die Gefahr sehr grosser Fehler vorhanden
ist, wenn man die Versuche gehörig ausdehnt, auf die Intervalle an den
Grenzen des Anfangs und Endes weniger Gewicht legt und nicht ausserhalb
der Versuchswerthe hinausgeht. Namentlich ist mir aufgefallen, dass er sagt,
die Form der \textsc{Taylor}schen Reihe sei strenge nur bei unendlich kleinen Intervallen
anzuwenden.

Da wahrscheinlich der Gegenstand noch mehrfach gegen mich erwähnt
werden wird und da es mir in der That scheint, als wenn die Praxis hier der
Theorie vorgeeilt ist und die bisherigen Formeln nicht vermögen, innerhalb
der vorkommenden Fehlergrenzen die beobachteten Werthe wieder zu geben,
so möchte ich fast Sie ersuchen, Hochgeehrtester Herr Hofrath, diesem Gegenstande
einige Augenblicke zuzuwenden und mir gefälligst gelegentlich Ihre
Ansicht darüber mitzutheilen. Es werden grosse Summen auf die Versuche
gewendet und es wäre nicht unmöglich, dass, wenn eine befriedigende Theorie
\HistoricalFoot{}{7\textsuperscript{*}}
\clearpage\SourceLeaf{57}\HistoricalHead{}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent aufgestellt würde, die Versuche so geordnet werden könnten, dass das Gesetz
des Widerstandes dadurch ein neues Licht erhielte.\quad .\ .\ .\ .\ .\ .\ .\ .\}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{57b}\HistoricalHead{}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[4.]\\[.7em]
\textsc{Gauss} an \textsc{Encke}. Göttingen, 15. August 1842.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Für Ihre Mittheilung der Artillerie Versuche bin ich Ihnen sehr dankbar.
\textsc{Bessels} Aburtheilung ist unstreitig zu schroff. Es giebt ohne Zweifel viele
Fälle, wo man Beobachtungszahlen, auch ohne sie mit einer Theorie bemeistert
zu haben, mit Nutzen einer Interpolation unterwerfen kann, in so fern
man von der wirklichen Zuverlässigkeit aller jener Beobachtungszahlen eine
völlige Ueberzeugung hat. Von der anderen Seite ist nicht zu leugnen, dass
gerade dieser Ueberzeugung zumahl bei etwas verwickeltern Gegenständen
die volle Lebendigkeit fehlen kann, wenn man nicht ihren Zusammenhang unter
sich mit einer Einsicht in ihre Theorie durchdringt. Ich bekenne, dass die
mir mitgetheilten Zahlen mir doch vielen Zweifel an der Zuverlässigkeit, trotz
der Uebereinstimmung unter sich, zurücklassen, namentlich scheint es mir gar
nicht denkbar, dass die Schussweite von \(15^0\) bis \(20^0\) Elevation mehr zunehmen
sollte als von \(10^0\) bis \(15^0\), wie bei 5 Pfund Ladung die mir mitgetheilten
Zahlen ergeben: 1303,1 1729,9 2212,0.

Um sich darüber ein Urtheil zu bilden, müsste man alle Details der Versuche
genau kennen. Uebrigens gestehe ich, dass mir scheint, aus Versuchen,
bie \textls[120]{dloss} auf diese Art angestellt werden, könne nicht viel herauskommen.
\par\noindent\begin{minipage}[t]{.42\textwidth}\vspace{0pt}\centering
\GaussFigure{o-007}{\begin{tikzpicture}[x=.008cm,y=-.008cm,line width=.55pt]
\draw (99,382) .. controls (215,237) and (327,85) .. (546,43);
\draw (159,330) -- (211,246);
\draw (250,184) -- (291,139);
\draw (50,426) -- (90,376) -- (105,388) -- (65,439) -- cycle;
\draw (33,451) -- (50,430) -- (59,438) -- (42,459) -- cycle;
\draw (27,465) -- (35,454) -- (41,459) -- (32,470);
\draw (24,465) -- (33,461) -- (37,470) -- (30,476) -- cycle;
\end{tikzpicture}}
\end{minipage}\hfill
\begin{minipage}[t]{.55\textwidth}\vspace{0pt}\setlength{\parindent}{1.2em}
\noindent Man sollte, meine ich, auf Mittel denken,
jedem Schuss \textls[120]{mehrere} Resultate abzugewinnen,
als bloss die Schussweite. Ich
dächte z. B., dass es wohl thunlich wäre,
mehrere Tangenten der Trajectorie mit
grosser Schärfe zu erhalten, wenn hinterwerts
in schicklicher Entfernung Beobachter
mit Höhenmessungsinstrumenten aufgestellt
wären. Vielleicht liessen sich sogar von
der Seite her brauchbare Beobachtungen
\end{minipage}
\clearpage\SourceLeaf{58}\HistoricalHead{53}{R}{GAUSS AN ENCKE.}
\noindent machen, wenn die Aufstellung der Beobachter und Instrumente schicklich
arrangirt wäre. \textsc{Schumacher} schrieb mir vor 2 Jahren, dass in der Sammlung
des russischen Generalstabs in St. Petersburg 155 \textsc{Ertel}sche Theodolithen
sind. Ich weiss nicht, ob der preussische eben so viel besitzt. Aber
mit einem oder ein \textls[120]{Paar Dutzend} Theodolithen würde ich jeden Schuss
verfolgen lassen, und ich dächte, dass wenn man es recht anfinge, die Trajectorie
in vielen Punkten sich müsse ergreifen lassen. Ich würde nur
stärkere Elevationen gebrauchen. Ist man einmal Herr der Curven und
der Bewegungsgesetze, so kann man das nöthige für kleine Elevationen besser
durch Rechnung als durch Versuch finden.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{58b}\HistoricalHead{53}{R}{GAUSS AN ENCKE.}
\begin{center}
[5.]\\[.7em]
\textsc{Gauss} an \textsc{Schumacher}.
\par\smallskip\rule{.78\textwidth}{.35pt}\\
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, Altona 1860, S. 220.]}\\
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Vor einiger Zeit zeigten Sie in den A[stronomischen] N[achrichten]\ an, dass Sie aus England eine Linse erhalten hätten, um die \textsc{Brown}schen
Versuche über das Leben der Materie zu wiederholen. Was ist wol das Resultat
dieser Wiederholung gewesen.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{58c}\HistoricalHead{53}{R}{GAUSS AN ENCKE.}
\begin{center}
[6.]\\[.7em]
\textsc{Schumacher} an \textsc{Gauss}. [Altona,] 30. Dezember 1829.
\par\smallskip\rule{.78\textwidth}{.35pt}\\
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, Altona 1860, S. 221.]}\\
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{Die \textls[120]{Bewegung} aller Materie, d. h. der feinst möglich zerriebenen Materie
habe ich \textls[120]{allerdings} gesehen, und ich will Ihnen das Microscop dazu
mit nächster Post senden, da ich zu dieser nicht mit dem Einpacken fertig
werden kann.\quad \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\}}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{59}\HistoricalHead{54}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[7.]\\[.7em]
\textsc{Schumacher} an \textsc{Gauss}. Altona, 1830, Januar 5.
\par\smallskip\rule{.78\textwidth}{.35pt}\\
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, Altona 1860, S. 221.]}\\
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent\hspace*{\parindent}\{Anbei erhalten Sie, mein theuerster Freund!
\begin{list}{}{\setlength{\leftmargin}{1.8em}\setlength{\labelwidth}{1.3em}\setlength{\labelsep}{.5em}\setlength{\listparindent}{1.2em}\setlength{\itemsep}{.3em}\setlength{\topsep}{0pt}}
\item[1)] \textsc{Pritshards} Saphirlinse. Sie ist durch einen übergeschraubten Messingdeckel
verwahrt.
\item[2)] \textsc{Dollonds} Stand dazu, dessen einfacher Mechanismus keiner Erklärung
bedarf, nebst einem Planglas, um darauf ein Tröpfchen irgend einer feinst
möglich zerriebenen in Wasser aufgelösten Materie zu thun.
\item[3)] Ein Test-Object, was zu den schwierigsten Proben der Microscope gehört.
Es ist eine Schuppe von den Flügeln des gelben Kohlschmetterlings zwischen
Glas und Marienglas. Die Seite mit Marienglas muss natürlich
gegen das Microscop gewandt seyn, weil man sonst nicht wegen der Dicke
des Glases nahe genug kommen kann.

Sie erscheint \raisebox{-.6em}{
\GaussFigure{o-008}{
}
} aus Langstreifen zusammengesetzt, die Punkte
haben.
\item[4)] In einer blechernen Büchse eine Auflösung von Gummigutt in Wasser
zwischen Glas und Marienglas, und durch Oelfirniss luftdicht verschlossen,
den \textsc{Nehus} vor etwa 3 Monaten in London gekauft hat (bei \textsc{Cary}). Es
soll dadurch bewiesen werden, dass durch das Verdunsten des Wassers die
Bewegung der Atome \textls[120]{nicht} hervorgebracht wird, und es hält auch den
Einfluss localer Bewegungen durch Temperaturveränderungen mehr ab, als
wenn der Tropfen offen wäre. Obgleich man in London glaubte, diese
Vorrichtung könne die Bewegung der Atome auf 14 Tage sichern, so ist
sie noch jetzt an mehreren Stellen ebenso lebhaft darin, wie im Anfange.
An anderen Stellen hingegen, die wahrscheinlich aufgetrocknet sind, ist
alles todt. Sie werden leicht die lebendigen (oder besser beweglichen)
Atome ausfinden.\quad \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\}}
\end{list}
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\HistoricalHead{54}{L}{PHYSIK. BRIEFWECHSEL.}\clearpage\endgroup

\clearpage\begingroup\pdfbookmark[0]{[MAGNETISMUS UND GALVANISMUS.]}{orig-div-60-0}\hypertarget{orig-div-60-0}{}\zlabel{orig-div-60-0}\SourceLeaf{60}\NoSourceHead
\begin{center}
{\Large [MAGNETISMUS UND GALVANISMUS.]}\\[1.5em]
{\large [AMTLICHER BERICHT.]}\par
\end{center}
\noindent\hspace*{3em}An
\begin{center}Königliches Universitäts-Curatorium.\end{center}
\begin{center}\textls[80]{Vortrag des Hofraths \textsc{Gauss} in Göttingen, das Bedürfniss eines
besonderen Locals für magnetische Beobachtungen betreffend.}\end{center}
\noindent\hspace*{\parindent}Unter den Gegenständen, welchen die Naturforscher des gegenwärtigen
Jahrhunderts das lebhafteste Interesse widmen, nimmt die Lehre vom Magnetismus,
wenn nicht die erste, doch eine der ersten Stellen ein, und seit den
letzten zwölf Jahren ist durch die grossen Entdeckungen von \textsc{Oersted}, \textsc{Ampère},
\textsc{Arago} und \textsc{Faraday} in Beziehung auf das wunderbare Band, welches
jene Lehre mit der von der Electricität und dem Galvanismus verknüpft,
jenes Interesse noch viel mehr gesteigert worden. Fast noch wichtiger aber,
als der glänzende Zuwachs unerwarteter Thatsachen, die in diesen Gebieten
entdeckt sind, ist der Umstand, dass auch hier die Versuche einer alles frühere
weit überflügelnden Schärfe, und ihre einfachen Grundgesetze einer wahrhaft
mathematischen Präcision fähig werden, so dass die Scheidewand zwischen
eigentlich sogenannter Physik und angewandter Mathematik auch hier (wie
längst in der Bewegungslehre und Optik) zu sinken, und die tiefer eingreifende
Bearbeitung dem Mathematiker anheim zu fallen anfängt.

Am meisten ist das letztere in Beziehung auf die den Erdmagnetismus
angehenden Beobachtungen der Fall, worüber die feinsten Beobachtungen
\clearpage\SourceLeaf{61}\HistoricalHead{56}{L}{PHYSIK, AMTLICHER BERICHT.}
\noindent eigentlich nur von solchen Mathematikern, die mit den feinsten Beobachtungsmitteln
vertraut sind, also von den praktischen Astronomen, erwartet werden
können. Immer kann jedoch der Einzelne nur durch seinen Standpunkt beschränktes
liefern, und eine kräftige Förderung unserer Einsichten in diesem
höchst interessanten Felde kann nur durch die vereinten Bemühungen vieler,
an \textls[120]{vielen Punkten} unseres Erdkörpers, erreicht werden. Hr. \textsc{von Humboldt}
hat hiezu bereits einen grossartigen Impuls gegeben, und eine Vereinbarung
zu begründen angefangen, welcher zum Besten der Wissenschaft die
ausgedehnteste Verbreitung zu wünschen ist. Er hat auf eigne Kosten in
Berlin ein besonderes Gebäude für magnetische Beobachtungen errichtet, in
welchem beim Bau durchaus gar kein Eisen gebraucht ist, und dasselbe mit
kostbaren von \textsc{Gambey} in Paris verfertigten Instrumenten ausgerüstet: hier
werden fortwährende Beobachtungen, besonders über die magnetische Declination
und ihre höchst merkwürdige, man kann sagen räthselhafte, tägliche
und stündliche Aenderung angestellt. Allein diese Beobachtungen gewinnen
erst dadurch ihre grösste Wichtigkeit, dass Hr. \textsc{von Humboldt} seine ausgebreiteten
Verbindungen benutzt hat und noch benutzt, um ähnliche correspondirend
gleichzeitige Beobachtungen mit eben solchen Hilfsmitteln an einer
Menge anderer Oerter an den entlegensten Punkten der Erde zu veranlassen.
Gegenwärtig finden solche Statt in Freiberg in Sachsen, in Paris, an vielen
Punkten des russischen Reichs, z. B. Petersburg, Moskwa, Nicolajew; selbst
in Peking und Südamerika, und schon jetzt sind mehrere interessante Resultate
aus dieser Vereinbarung hervorgegangen.

Vor ungefähr einem Jahre machte Hr. \textsc{von Humboldt} in einem Schreiben
an unsern Prof. \textsc{Weber} hierüber einige Mittheilungen, mit der Aufforderung,
auch Göttingen an diesem Plan Theil nehmen zu lassen, dessen Curatorium
stets gern, was den Wissenschaften erspriesslich ist, befördert. Es waren jenem
Briefe zugleich die Preise der Instrumente, wie \textsc{Gambey} in Paris sie liefert
und wie sie an den andern genannten Oertern angewandt werden, beigefügt:
diese Preise beliefen sich auf etwa 4000 Francs. Als Prof. \textsc{Weber} mir damals
diesen Brief mittheilte, konnte ich zwar nicht verkennen, wie sehr wünschenswerth
es sei, dass auch Göttingen an diesen rühmlichen Bestrebungen Theil
nehme, musste jedoch für rathsam halten, einen Antrag darauf einstweilen
noch zu verschieben, da ich selbst eben damals mit Versuchen beschäftigt
\clearpage\SourceLeaf{62}\HistoricalHead{57}{R}{ÜBER EIN LOKAL FÜR MAGNETISCHE BEOBACHTUNGEN.}\HistoricalFoot{XI1.}{8}
\noindent war, die magnetischen Apparate in ihrer ersten Grundlage wesentlich zu vervollkommnen.

Diese meine Bemühungen, bei welchen ich von dem Prof. \textsc{Weber} vielfältig
unterstützt bin, habe ich im Laufe des Jahres 1832 zur Reife zu bringen
gesucht: meine Erwartungen sind nicht bloss erfüllt, sondern weit übertroffen,
und ich habe die eingerichteten Apparate bereits zu einer Arbeit über die
Intensität des Erdmagnetismus angewandt, die den Gegenstand einer von mir
in der königl. Societät am 15. Dec. v. J. gehaltenen Vorlesung ausmacht.
Einen Bericht über diese Vorlesung in den hiesigen gelehrten Anzeigen\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Wie ich soeben erfahre, hat Hr. \textsc{von Humboldt} dieser Anzeige die Ehre erzeigt, sie zu schnellerer Verbreitung in Frankreich selbst ins Französische zu übersetzen.}\endgroup\ beehre
ich mich, beizulegen, da derselbe sowohl einen allgemeinen Begriff von
den neuen Apparaten und deren Leistungen zu geben dienen kann, als auch
die Umstände andeutet, die in dem gegenwärtigen --- wie in \textls[120]{jedem andern}
Local, welches nicht besonders für ähnliche Zwecke angelegt ist --- unmöglich
machen, zu ganz reinen und der Schärfe der Hülfsmittel würdigen Resultaten
zu gelangen.

Ich glaube nunmehro, meine Arbeiten zu derjenigen Reife gebracht zu
haben, um bei dem Königl. Universitäts-Curatorium auf Errichtung eines besonderen
Gebäudes für die verschiedenen auf den Erdmagnetismus sich beziehenden
Beobachtungen antragen zu können. Ich würde eine Pflicht gegen
die hiesige gelehrte Anstalt versäumen, wenn ich nicht jetzt auf die Gelegenheit
aufmerksam machte, wo Göttingen nicht allein auf eine rühmliche Art
in die Reihe anderer schon bestehender und sich immer mehr vervielfältigender
ähnlicher Anlagen eintreten, sondern durch ganz neue Methoden und Hülfsmittel
den andern vorleuchten kann.

In einem solchen Local würden zunächst und hauptsächlich diejenigen
Beobachtungen zu machen sein, für welche die von Hrn. \textsc{von Humboldt} errichteten
und veranlassten Etablissements dienen, also

1. die currenten jeden Tag einigemahl zu bestimmten Stunden anzustellenden
Beobachtungen der Variation der magnetischen Abweichung. Diese
würde in der Regel Prof. \textsc{Harding} gern auf sich nehmen.
\clearpage\SourceLeaf{63}\HistoricalHead{58}{L}{PHYSIK, AMTLICHER BERICHT.}\HistoricalFoot{}{}
\noindent\hspace*{\parindent}2. Ahnliche Beobachtungen an bestimmten, unter allen Beobachtern in
den verschiedenen Welttheilen verabredeten Tagen (acht im Jahre) von Viertelstunde
zu Viertelstunde, oder wenigstens von Stunde zu Stunde. Da diese
jedesmahl zwei Tage und eine Nacht en suite befassen, so sind sie nur durch
eine Vertheilung unter mehrere Personen ausführbar; ausser Prof. \textsc{Harding}
und mir wird Prof. \textsc{Weber} stets gern Theil daran nehmen, auch wird dabei
immer auf die Beihülfe dieses und jenes talentvollen Studirenden gerechnet
werden können.

Ausserdem würde ich selbst von Zeit zu Zeit die erst jetzt möglich
werdende viel delicatere Bestimmung der absoluten magnetischen Intensität
vornehmen.

Endlich würde diese Einrichtung zu fast unzähligen andern magnetischen,
galvano-magnetischen und elektromagnetischen Beobachtungen und Messungen
dienen, und gewiss manche bisher noch dunkle Partie in diesen Lehren dadurch
aufgehellt werden können.

Die von mir eingerichteten Apparate empfehlen sich übrigens auch dadurch,
dass sie vergleichungsweise nur geringe Kosten verursachen. Der oben
angegebene Preis der von Herrn \textsc{von Humboldt} und an den andern Orten
gebraucht werdenden Instrumente fällt mithin hier ganz weg, und es handelt
sich bloss um das Gebäude. Zwar würde eines besondern, ganz zu diesem
Zweck eingerichteten Locals nur ein Apparat von beträchtlich grössern Dimensionen,
als die bisher von mir gebrauchten, ganz würdig sein; allein auch
Apparate von solchen beträchtlich grössern Dimensionen würden nur geringe
Kosten machen, die hier gar nicht in Anschlag zu kommen brauchen, sondern
füglich unter den currenten kleinen Ausgaben für die Sternwarte verrechnet
werden könnten. Von den bisher schon vorhandenen beiden Apparaten
könnte etwa der eine demnächst an das physikalische Cabinet abgegeben
werden, während der andere für allerlei erforderliche comparative Messungen
vor wie nach seine Dienste leisten würde.\quad .\ .\ .\ .\hspace{1.1em}.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

Göttingen, den 29. Januar 1833.
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{64}\NoSourceHead\HistoricalFoot{}{8\textsuperscript{*}}
\begin{center}
{\Large NACHLASS.}\\[1.3em]
{\large [BERECHNUNG MAGNETISCHER KRÄFTE.]}\par\medskip
\rule{.86\textwidth}{.35pt}\\
{\small [Aus Handbuch 15, Ba, Opuscula varii argumenti.\quad Volumen primum.\quad Brunovici 1800.]}\\
\rule{.86\textwidth}{.35pt}\\[.8em]
[1.]
\end{center}
\noindent{\small [S. 174]}
\begin{center}\textbf{Zierliche Construction für die magnetische Ablenkung.}\end{center}
\begin{center}
\GaussFigure{o-009}{\begin{tikzpicture}[x=.022cm,y=.022cm,line width=.55pt]
\coordinate (B) at (0,0);\coordinate (C) at (67,126);
\coordinate (D) at (198,0);\coordinate (A) at (301,0);
\draw (B)--(C)--(A);\draw (C)--(D);\draw (B)--(339,0);
\draw (263,10)--(263,-7)--(339,-7)--(339,10);
\node[below left,inner sep=1pt] at (B) {$B$};
\node[above,inner sep=1pt] at (C) {$C$};
\node[below,inner sep=1pt] at (D) {$D$};
\node[below,inner sep=2pt] at (301,-7) {$A$};
\node[below,inner sep=1pt] at (263,-7) {$\scriptstyle N$};
\node[below right,inner sep=1pt] at (339,-7) {$\scriptstyle S$};
\end{tikzpicture}}
\end{center}
\noindent\hspace*{\parindent}\begin{tabular}{@{}ll@{}}
\(A\)&Centrum eines Magnets\\
\(SN\)&Richtung seiner Axe\\
\(AB\)&deren Fortsetzung\\
\(C\)&ein Element freien Magnetismus\\
\(CB\)&senkrecht auf \(AC\)\\
\multicolumn{2}{@{}l@{}}{\(AD=\frac{1}{3}AB\)}
\end{tabular}\par
Dann wird, wenn der Magnetismus in \(C\) südlicher ist, solcher in der
Richtung \(CD\) angezogen; ist er nördlicher, in der entgegengesetzten abgestossen
mit einer Intensität
\[
=\frac{DC}{AD\mathpunct{.}AC^3}\times M,
\]
\noindent wo \(M\) das statische Moment des freien Magnetismus des Magnets in \(A\) ist.
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{65}\HistoricalHead{60}{L}{PHYSIK. NACHLASS.}
\begin{center}[2.]\end{center}
\noindent{\small [S. 185]}
\begin{center}\textbf{Rechnung für die Wirkung eines Magnets \(SN\) in grosser Ferne \(AP=r\).}\end{center}
\begin{center}
\GaussFigure{o-010}{
}
\end{center}
\noindent\begin{tabular}{@{}p{.10\textwidth}p{.86\textwidth}@{}}
\(u\)&Winkel zwischen \(AN\) und \(AP\)\\
\(PQ\)&Richtung der Kraft, welche in \(P\) auf positives magn. Fluidum wirkt\\
\(v\)&Winkel zwischen der Fortsetzung von \(AP\) und \(PQ\)
\end{tabular}\par
\noindent \(u\) und \(v\) werden nach einerlei Seite (beide von der linken nach der rechten
\begin{center}oder beide umgekehrt) gezählt\end{center}
\noindent\begin{tabular}{@{}p{.10\textwidth}p{.86\textwidth}@{}}
\(m\)&Moment des Magnetismus des Magnets \(SN\)\\
\(SN\)&seine magn[etische] Axe
\end{tabular}\par
\indent Dann ist
\[\operatorname{tang}v=\tfrac12\operatorname{tang}u\]
\noindent Stärke der Kraft
\[
\begin{aligned}
&\frac{m}{r^3}\surd(4\cos u^2+\sin u^2)\\
={}&\frac{m}{r^3}\surd(3\cos u^2+1)\\
={}&\frac{m}{r^3}\surd(4-3\sin u^2)\\
={}&\frac{m}{r^3}\surd(\tfrac52+\tfrac32\cos2u).
\end{aligned}
\]
\noindent Man kann diese Kraft auf drei verschiedene Arten in zwei zerlegen.
\par\medskip
\noindent\begin{tabular}{@{}p{.06\textwidth}cp{.66\textwidth}@{}}
I.&\(\dfrac{m}{r^3}\)&parallel mit \(NS\),\\[.6em]
&\(\dfrac{3m\cos u}{r^3}\)&nach Richtung \(AP\).
\end{tabular}\par\smallskip
\noindent{\small [S. 186]}\par\smallskip
\noindent\begin{tabular}{@{}p{.06\textwidth}ll@{}}
II.&\(\dfrac{2m}{r^3}\cos u\)&nach \(AP\),
\end{tabular}
\clearpage\SourceLeaf{66a}\HistoricalHead{61}{R}{BERECHNUNG MAGNETISCHER KRÄFTE.}
\noindent\begin{tabular}{@{}p{.06\textwidth}cp{.69\textwidth}@{}}
&\(\dfrac{m}{r^3}\sin u\)&nach der darauf senkrechten Richtung oder der Richtung, die
mit \(AN\) den Winkel \(u+90^0\) macht.\\[.6em]
III.&\(\dfrac{3m}{2r^3}\)&nach \(AP'\), wo \(NAP=PAP'\),\\[.6em]
&\(\dfrac{m}{2r^3}\)&parallel mit \(SN\).
\end{tabular}
\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{66b}\HistoricalHead{61}{R}{BERECHNUNG MAGNETISCHER KRÄFTE.}
\begin{center}
[3.]\par\medskip\rule{.86\textwidth}{.35pt}\\
{\small [Aus Handbuch 19, Be, Kleine Aufsätze aus verschiedenen Theilen der Mathematik.\\
Angefangen im März 1809, S. 185.]}\\
\rule{.86\textwidth}{.35pt}
\end{center}
\noindent\hspace*{\parindent}Die eine Bedingung zwischen Declinationen und Intensitäten kann am
einfachsten analytisch so dargestellt werden.

Es sein die Coordinaten von drei Orten \(x,y;\ x',y';\ x'',y''\); die partiellen
horizontalen magnetischen Kräfte an denselben \(\xi,\eta;\ \xi',\eta';\ \xi'',\eta''\). Dann ist
\[
\begin{aligned}
0={}&\xi x'+\xi'x''+\xi''x-\xi x''-\xi'x-\xi''x'\\
&{}+\eta y'+\eta'y''+\eta''y-\eta y''-\eta'y-\eta''y'.
\end{aligned}
\]
\noindent Geometrisch so:
\par\indent Es sein beim Durchschreiten des Umfangsdreiecks, welches die drei
Punkte 0, 1, 2 bilden, die Drei Seiten \(r'',r,r'\), deren Azimuthe \(A'',A,A'\); die
Drei Declinationen \(\delta,\delta',\delta''\); die Drei horizontalen Intensitäten \(h,h',h''\), so ist
\[
0=rh\cos(A-\delta)+r'h'\cos(A'-\delta')+r''h''\cos(A''-\delta'').
\]
\noindent NB. die Declinationen sind gegen Einen bestimmten Meridian zu nehmen.
\SourceLeaf{67a}\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{67b}\HistoricalHead{62}{L}{PHYSIK. NACHLASS.}
\begin{center}
\rule{.25\textwidth}{.35pt}\\
{\small [Aus Handbuch 15, Ba.]}\\
\rule{.25\textwidth}{.35pt}\\[.8em]
[4.]
\end{center}
\noindent{\small [S. 191]}
\begin{center}\textbf{Stärke eines Inductionsstosses.}\end{center}
\noindent\hspace*{\parindent}Es sei \(a\) die Elongation, auf welche die Nadel getrieben werden würde,
wenn keine Dämpfung vorhanden wäre. \(\varphi,\theta\) in der Bedeutung der Res. 1837.

Es wird dann
\begin{center}
\GaussNewcommand{\arraystretch}{2.5}
\begin{tabular}{ll}
erste wirkliche Elongation&\( +a\theta^{\frac12-\frac{\varphi}{\pi}}\),\\
zweite&\( -a\theta^{\frac32-\frac{\varphi}{\pi}}\),\\
dritte&\( +a\theta^{\frac52-\frac{\varphi}{\pi}}\)
\end{tabular}\\
u.s.w.\par\medskip
\begin{tabular}{ll}
also erster Schwingungsbogen&\(a(1+\theta)\theta^{\frac12-\frac{\varphi}{\pi}}\),\\
zweiter&\(a(1+\theta)\theta^{\frac32-\frac{\varphi}{\pi}}\).
\end{tabular}
\end{center}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{67c}\HistoricalHead{62}{L}{PHYSIK. NACHLASS.}
\begin{center}[5.]\end{center}
\noindent{\small [S. 187]}
\begin{center}\textbf{Ruhige Hinüberführung zu einem andern Gleichgewichtszustand.}\end{center}
\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{}}
Zwei Zeitintervalle \(t,t'\)\\
Schwingungsdauer \(T\)\\
Logarithmisches Decrement \(\lambda\)\\
\(R\) Quadrant
\end{tabular}
\clearpage\SourceLeaf{68a}\HistoricalHead{63}{R}{BERECHNUNG MAGNETISCHER KRÄFTE.}
\indent Es sei
\[
P=\frac{2Rt}{T},\quad Q=\frac{2Rt'}{T},
\]
\[
\log p=-\frac{\lambda}{[2R]}P,\quad\log q=+\frac{\lambda}{[2R]}Q,
\]
\noindent Gleichungen:
\[
\begin{aligned}
p\cos P+q\cos Q&=1,\\
p\sin P&=q\sin Q.
\end{aligned}
\]
\begin{center}
\GaussFigure{o-011}{\begin{tikzpicture}[x=.018cm,y=.018cm,line width=.55pt]
\draw (0,0)--(133,82)--(193,4)--cycle;
\node[above left,inner sep=1pt] at (67,45) {$q$};
\node[above right,inner sep=1pt] at (164,48) {$p$};
\node[below,inner sep=1pt] at (99,2) {$1$};
\node at (34,15) {$Q$};\node at (174,16) {$P$};
\end{tikzpicture}}
\end{center}
\noindent Daraus
\[
\frac{1+pp-qq}{2p}=\cos P,\quad
\frac{1+qq-pp}{2q}=\cos Q,
\]
\[
\cos(P+Q)=\frac{pp+qq-1}{2pq}.
\]
\noindent{\small [S. 186]}\par
\noindent Die auf der folgenden Seite [des Handbuchs, siehe das Vorhergehende] stehende
Aufgabe wird auf folgende Gleichung mit \textls[120]{Einer} unbekannten Grösse \((P)\) gebracht
(weil \(p=10^{-\lambda P}\))
\[
\frac{\log(1-2p\cos P+pp)}{\operatorname{Arc\,tg}\dfrac{p\sin P}{1-p\cos P}}=\frac{\lambda}{R}.
\]
\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{68b}\HistoricalHead{63}{R}{BERECHNUNG MAGNETISCHER KRÄFTE.}
\begin{center}
\rule{.25\textwidth}{.4pt}\\
\textbf{[Aus Handbuch 19, Be.]}\\[-.3ex]
\rule{.25\textwidth}{.4pt}
\end{center}
\begin{center}[6.]\end{center}
\noindent{\small [S. 199]}
\begin{center}\textbf{Aufgabe.}\end{center}
\indent Fünf Commutationen des galvanischen Stromes so anzuordnen, dass zwei
in der Kette befindliche Nadeln nachher eben so grosse Schwingungen haben,
wie vorher.

Es sein \(\dfrac{180^0}{n},\ \dfrac{180^0}{n'}\) die Schwingungszeiten der beiden Nadeln,
\[
T-t,\ T-u,\ T,\ T+u',\ T+t'
\]
\clearpage\SourceLeaf{69a}\HistoricalHead{64}{L}{PHYSIK. NACHLASS.}
\noindent die Augenblicke der fünf Commutationen. Die vorgeschriebene Bedingung
erfordert, dass
\[
\begin{array}{r@{}c@{}l}
\cos nt-\cos nu&{}+1{}&-\cos nu'+\cos nt'=0,\\
\sin nt-\sin nu&&+\sin nu'-\sin nt'=0,\\
\cos n't-\cos n'u&{}+1{}&-\cos n'u'+\cos n't'=0,\\
\sin n't-\sin n'u&&+\sin n'u'-\sin n't'=0.
\end{array}
\]
\noindent Der zweiten und vierten Gleichung wird Genüge geleistet, indem man \(u'=u,\)
\(t'=t\) setzt. Wir haben demnach
\[
\begin{aligned}
\cos nu-\cos nt&=\tfrac12,\\
\cos n'u-\cos n't&=\tfrac12,
\end{aligned}
\]
\noindent woraus sich \(t\) und \(u\) leicht durch Versuche bestimmen lassen. So findet sich
für die Schwingungsdauern \(20^{\prime\prime}6\) und \(43^{\prime\prime}1\)
\[
t=21^{\prime\prime}00,\quad u\mathpunct{.}=13^{\prime\prime}72.
\]
\noindent Die Zeiten der Commutationen folgen also so aufeinander
\[
0;\ 7^{\prime\prime}28;\ 21^{\prime\prime}00;\ 34^{\prime\prime}72;\ 42^{\prime\prime}00.
\]
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{69b}\HistoricalHead{64}{L}{PHYSIK. NACHLASS.}
\begin{center}[7.]\end{center}
\noindent{\small [S. 214]}
\begin{center}\textbf{Inducirte gemischte Bewegung.}\end{center}
\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{\quad}l@{}}
Schwingungsdauer des inducirenden Stabes&\(\dfrac{180^0}{n}=60^{\prime\prime}4\)\\[1ex]
Schwingungsdauer des passiven Stabes&\(\dfrac{180}{N}=20^{\prime\prime}6\)
\end{tabular}\par
\indent Dadurch wird die gemischte Bewegung inducirt, wenn die Verbindung
zur Zeit \(\theta\) anfängt, und für die Zeit \(0\) der inducirende Stab mit positiver
Bewegung durch die Mitte geht:
\[
\begin{aligned}
&(N\cos n\theta\sin N\theta-n\sin n\theta\cos N\theta)\sin Nt\\
&+(N\cos n\theta\cos N\theta+n\sin n\theta\sin N\theta)\cos Nt\\
&-N\cos nt.
\end{aligned}
\]
\noindent Hebt man die Verbindung zur Zeit \(\theta'\) auf und schliesst sie wieder zur Zeit
\(\theta''\), so ist die gemischte Bewegung hernach
\clearpage\SourceLeaf{70}\HistoricalHead{65}{R}{BERECHNUNG MAGNETISCHER KRÄFTE.}\HistoricalFoot{XI1.}{9}
\[
\begin{aligned}
&\left\{\begin{aligned}
&N\cos n\theta\sin N\theta-n\sin n\theta\cos N\theta\\
&-N\cos n\theta'\sin N\theta'+n\sin n\theta'\cos N\theta'\\
&+N\cos n\theta''\sin N\theta''-n\sin n\theta''\cos N\theta''
\end{aligned}\right\}\sin Nt\\[1ex]
&+\left\{\begin{aligned}
&N\cos n\theta\cos N\theta+n\sin n\theta\sin N\theta\\
&-N\cos n\theta'\cos N\theta'-n\sin n\theta'\sin N\theta'\\
&+N\cos n\theta''\cos N\theta''+n\sin n\theta''\sin N\theta''
\end{aligned}\right\}\cos Nt\\[1ex]
&-N\cos nt.
\end{aligned}
\]
\noindent Um die Coefficienten von \(\sin Nt\) und \(\cos Nt\) verschwinden zu machen, ist
am einfachsten
\[
\begin{aligned}
\theta&=-u,\\
\theta'&=0,\\
\theta''&=+u
\end{aligned}
\]
\noindent zu setzen, wodurch der ersten Bedingung von selbst Genüge geschieht, und
die zweite noch erfordert:
\[
N(2\cos nu\mathpunct{.}\cos Nu-1)+n\mathpunct{.}2\sin nu\mathpunct{.}\sin Nu=0
\]
\noindent oder
\[
(N+n)\cos(N-n)u+(N-n)\cos(N+n)u=N.
\]
\noindent Für unsere Zahlen ergiebt sich
\[
\begin{alignedat}{2}
(N+n)u&=0^{\mathrm R}{,}977766\qquad&Nu&=0^{\mathrm R}{,}729095\\
(N-n)u&=0^{\phantom{\mathrm R}}{,}480425&nu&=0^{\phantom{\mathrm R}}{,}248671\\
&&u&=7^{\prime\prime}5096.
\end{alignedat}
\]
\SourceLeaf{71a}\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}\endgroup

\clearpage\begingroup\SourceLeaf{71b}\HistoricalHead{66}{L}{PHYSIK. NACHLASS.}
\begin{center}[8.]\end{center}
\noindent{\small [S. 207]}
\begin{center}\textbf{[Zurückwerfungsmethode.]}\end{center}
\indent Der Lauf der Elongationen, bei abwechselnd angebrachten Inductionsstössen
kann am übersichtlichsten so dargestellt werden:
\par\noindent\hspace*{\parindent}\(\log\dfrac1{\mu\mu}=\text{Decrem. Logarithm.}\)
\par\noindent\hspace*{\parindent}\(x\) Wirkung eines Elongationsstosses
\par\noindent\hspace*{\parindent}Elongationen (zum natürlichen Ruhestand hinzuzusetzen):
\[
\begin{aligned}
&-\frac{\mu^3}{1+\mu^4}x+e\\[1ex]
&-\frac{\mu}{1+\mu^4}x-e\mu\mu\\[1ex]
&+\frac{\mu^3}{1+\mu^4}x+e\mu^4\\[1ex]
&+\frac{\mu}{1+\mu^4}x-e\mu^6\\[1ex]
&-\frac{\mu^3}{1+\mu^4}x+e\mu^8\\[1ex]
&-\frac{\mu}{1+\mu^4}x-e\mu^{10}
\end{aligned}
\]
\begin{center}etc.\end{center}
\clearpage\SourceLeaf{72a}\HistoricalHead{67}{R}{BERECHNUNG MAGNETISCHER KRÄFTE.}
\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}\endgroup

\clearpage\begingroup\SourceLeaf{72b}\HistoricalHead{67}{R}{BERECHNUNG MAGNETISCHER KRÄFTE.}\HistoricalFoot{}{9\textsuperscript{*}}
\begin{center}[9.]\end{center}
\noindent{\small [S. 217]}
\begin{center}\textbf{Berechnung gedämpfter Bewegungen der Magnetnadel.}\end{center}
\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{}}
\(T\) Schwingungsdauer (vergrösserte)\\
\(a:b\) Abnahme-Verhältniss der Bogen\\
\(t,t+T\) Beobachtungszeiten\\
\(A,A+\Delta\) Stand\\
\(k\) Modulus der brigg. Log.
\end{tabular}\par
\indent Dann gilt der Stand \(A+\dfrac{a}{a+b}\Delta\) für die Zeit
\[
t+\left(\frac{a}{a+b}-\frac{2\log\left(\dfrac ab\right)}{k\left(\pi^2+\left[\dfrac1{k^2}\right]\left(\log\dfrac ab\right)^2\right)}\right)
\]
\noindent oder, wenn man
\[
\frac{\log\dfrac ab}{k\pi}=\operatorname{tg}\varphi
\]
\clearpage\SourceLeaf{73a}\HistoricalHead{68}{L}{PHYSIK. NACHLASS.}
\noindent setzt, wo dann \(T\cos\varphi\) die ungedämpfte Schwingungsdauer wird,
\[
t+\left(\frac{a}{a+b}-\frac{\sin2\varphi}{\pi}\right)T.
\]
\noindent[Hier folgen Zahlenbeispiele.]
\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{73b}\HistoricalHead{68}{L}{PHYSIK. NACHLASS.}
\begin{center}[10.]\end{center}
\noindent{\small [S. 207]}
\begin{center}\textbf{Rotationscommutatoren mit drei Gleisen.}\end{center}
\begin{center}
\GaussFigure{o-012}{\begin{tikzpicture}[x=.011cm,y=.011cm,line width=.55pt]
\draw (0,140)--(1020,140);
\draw (0,70)--(1020,70);
\draw (68,3)--(938,3);
\draw (73,140)--(73,70) (377,140)--(377,70) (661,140)--(661,70);
\draw (241,70)--(241,3) (519,70)--(519,3) (804,70)--(804,3);
\foreach \x/\y in {158/140,91/70,268/70,158/3}{\draw[fill=white] (\x,\y) circle[radius=7];}
\node[above,inner sep=1pt] at (158,147) {$a$};
\node[below,inner sep=1pt] at (91,63) {$b$};
\node[below,inner sep=1pt] at (268,63) {$c$};
\node[below,inner sep=1pt] at (158,-4) {$d$};
\foreach \x/\y in {239/140,518/140,802/140,155/70,307/70,447/70,588/70,730/70,874/70,377/3,659/3}{
  \draw[white,line width=2pt] (\x,\y-7)--(\x,\y+7);
  \draw (\x-2.4,\y-8)--(\x-2.4,\y+8) (\x+2.4,\y-8)--(\x+2.4,\y+8);
}
\end{tikzpicture}}
\end{center}
\indent Die rothen Linien bedeuten metallene Gleise, auf welchen gleichzeitig
die Enden von vier Metalldrähten \(a,b,c,d\) sich bewegen; die schwarzen Einschnitte
sind Unterbrechungen des metallischen Zusammenhanges.
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{73c}\HistoricalHead{68}{L}{PHYSIK. NACHLASS.}
\begin{center}[11.]\end{center}
\noindent{\small [S. 209]}
\begin{center}\textbf{Induktionsversuche.}\end{center}
\noindent\begin{tabular}{@{}l@{\quad}l@{}}
\multicolumn{1}{c}{\textls[120]{Widerstand}}&\multicolumn{1}{c}{\textls[120]{Erregungskraft}}\\[1ex]
\(1\) im Multiplikator.&\(e\) durch den ersten Erreger.\\
\(r\) im ersten Erreger, Induktionsrolle.&\(E\) durch den zweiten Erreger.\\
\(R\) im zweiten Erreger, Induktionsrad.&
\end{tabular}
\par\medskip\noindent\textls[120]{Wirkungen}
\[
\left.\begin{array}{l}a,\ b,\ c\\A,\ B,\ C\end{array}\right\}
\left.\begin{array}{l}\text{durch ersten}\\\text{durch zweiten}\end{array}\right\}
\text{Erreger}\left\{\begin{array}{l}\text{je nachdem der andere ausgeschlossen, oder}\\
\text{ohne oder mit Theilung in der Kette ist.}\end{array}\right.
\]
\clearpage\SourceLeaf{74}\HistoricalHead{69}{R}{BERECHNUNG MAGNETISCHER KRÄFTE.}
\indent Es ist dann
\[
\begin{alignedat}{2}
a&=\frac{e}{1+r}\qquad&A&=\frac{E}{1+R}\\[1ex]
b&=\frac{e}{1+r+R}&B&=\frac{E}{1+r+R}\\[1ex]
c&=\frac{eR}{r+R+rR}&C&=\frac{Er}{r+R+Rr}.
\end{alignedat}
\]
\noindent Ferner
\[
\begin{aligned}
aB+bA-aA=h\ \text{gesetzt, also}\ h&=\frac{eE}{(1+r)(1+R)(1+r+R)}\\
h&=bB-(a-b)(A-B)
\end{aligned}
\]
\[
\begin{alignedat}{2}
e&=\frac{abA}{h}\qquad&E&=\frac{ABa}{h}\\[1ex]
r&=\frac{a(A-B)}h&R&=\frac{A(a-b)}h\\[1ex]
1+r&=\frac{bA}h&1+R&=\frac{aB}h\\[1ex]
1+r+R&=\frac{aA}h.
\end{alignedat}
\]
\begin{center}Bedingungsgleichungen\end{center}
\[
\begin{aligned}
0&=abA+acA-abC-acB-bcA\\
0&=aAB+bAC-cAB-bAC-aBC
\end{aligned}
\]
\begin{center}oder\end{center}
\[
\begin{aligned}
ab(A-C)&=ch\\
AB(a-c)&=Ch
\end{aligned}
\]
\begin{center}oder einfacher\end{center}
\[
\begin{aligned}
0&=\frac Aa+\frac Bb+\frac Cc-\frac Ab-\frac Ac\\[1ex]
0&=\frac aA+\frac bB+\frac cC-\frac aB-\frac aC
\end{aligned}
\]
\begin{center}oder\end{center}
\[
\begin{aligned}
0&=\frac Aa-\frac{A-B}b-\frac{A-C}c\\[1ex]
0&=\frac aA-\frac{a-b}B-\frac{a-c}C.
\end{aligned}
\]
\noindent Am besten
\[
\frac Rr=\frac aA\frac{A-C}{a-c}=\frac Aa\frac{a-b}{A-B}=\frac{Bc}{Cb}.
\]
\begin{center}\rule{.23\textwidth}{.4pt}\end{center}
\noindent{\small [S. 210]}
\par\indent Die umstehenden Relationen stellen sich auch so dar.
\begin{center}(\(\mu\) Widerstand im Multiplicator)\end{center}
\[
\begin{aligned}
(1)&=\frac E{\mu+R}\\[1ex]
(2)&=\frac E{\mu+r+R}\\[1ex]
(3)&=\frac{Er}{\mu r+\mu R+rR}\\[1ex]
(4)&=(1)-(2)=\frac{Er}{(\mu+R)(\mu+r+R)}\\[1ex]
(5)&=(1)-(3)=\frac{E\mu R}{(\mu+R)(\mu r+\mu R+rR)}
\end{aligned}
\]
\[
\begin{aligned}
(6)&=\frac e{\mu+r}\\[1ex]
(7)&=\frac e{\mu+r+R}\\[1ex]
(8)&=\frac{eR}{\mu r+\mu R+rR}\\[1ex]
(9)&=(6)-(7)=\frac{eR}{(\mu+r)(\mu+r+R)}\\[1ex]
(10)&=(6)-(8)=\frac{e\mu r}{(\mu+r)(\mu r+\mu R+rR)}.
\end{aligned}
\]
\clearpage\SourceLeaf{75}\HistoricalHead{70}{L}{PHYSIK. NACHLASS.}
\begin{center}Bedingungsgleichungen.\end{center}
\[
\begin{aligned}
\frac{(1)\mathpunct{.}(1)}{(4)\mathpunct{.}(5)}&=\frac{(6)\mathpunct{.}(6)}{(9)\mathpunct{.}(10)}\\[1ex]
\frac{(1)\mathpunct{.}(2)}{(3)\mathpunct{.}(5)}&=\frac{(6)\mathpunct{.}(7)}{(8)\mathpunct{.}(10)}\\[1ex]
\frac{(1)\mathpunct{.}(3)}{(2)\mathpunct{.}(4)}&=\frac{(6)\mathpunct{.}(8)}{(7)\mathpunct{.}(9)}
\end{aligned}
\]
\noindent oder
\[
\begin{aligned}
(1)\mathpunct{.}(1)\mathpunct{.}(9)\mathpunct{.}(10)&=(4)\mathpunct{.}(5)\mathpunct{.}(6)\mathpunct{.}(6)\\
(1)\mathpunct{.}(2)\mathpunct{.}(8)\mathpunct{.}(10)&=(3)\mathpunct{.}(5)\mathpunct{.}(6)\mathpunct{.}(7)\\
(1)\mathpunct{.}(3)\mathpunct{.}(7)\mathpunct{.}(9)&=(2)\mathpunct{.}(4)\mathpunct{.}(6)\mathpunct{.}(8)
\end{aligned}
\]
\[
\begin{aligned}
\frac Rr&=\frac{(1)\mathpunct{.}(9)}{(6)\mathpunct{.}(4)}=\frac{(5)\mathpunct{.}(6)}{(10)\mathpunct{.}(1)}=\frac{(2)\mathpunct{.}(8)}{(7)\mathpunct{.}(3)}\\[1ex]
\frac r\mu&=\frac{(4)\mathpunct{.}(8)}{(5)\mathpunct{.}(7)}=\frac{(3)\mathpunct{.}(4)\mathpunct{.}(6)}{(1)\mathpunct{.}(2)\mathpunct{.}(10)}=\frac{(1)\mathpunct{.}(3)\mathpunct{.}(9)}{(2)\mathpunct{.}(5)\mathpunct{.}(6)}\\[1ex]
\frac R\mu&=\frac{(3)\mathpunct{.}(9)}{(2)\mathpunct{.}(10)}=\frac{(1)\mathpunct{.}(8)\mathpunct{.}(9)}{(5)\mathpunct{.}(6)\mathpunct{.}(7)}=\frac{(4)\mathpunct{.}(6)\mathpunct{.}(8)}{(1)\mathpunct{.}(7)\mathpunct{.}(10)}
\end{aligned}
\]
\[
\begin{alignedat}{2}
\frac Er&=\frac{(1)\mathpunct{.}(2)}{(4)}\qquad&\frac eR&=\frac{(6)\mathpunct{.}(7)}{(9)}\\[1ex]
\frac ER&=\frac{(2)\mathpunct{.}(6)}{(9)}&\frac er&=\frac{(1)\mathpunct{.}(7)}{(4)}\\[1ex]
\frac{Er}{\mu R}&=\frac{(1)\mathpunct{.}(3)}{(5)}&\frac{eR}{\mu r}&=\frac{(6)\mathpunct{.}(8)}{(10)}.
\end{alignedat}
\]
\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}\endgroup

\clearpage\begingroup\SourceLeaf{76}\HistoricalHead{71}{R}{BERECHNUNG MAGNETISCHER KRÄFTE.}
\begin{center}[12.]\end{center}
\noindent\rule{\textwidth}{.4pt}\par
\begin{center}\small [Aus Handbuch 21, Bg. Aufsätze, Notizen und Rechnungen zur Mathematik und Astronomie gehörig.\\
Angefangen September 1813, S. 19.]\end{center}
\noindent\rule{\textwidth}{.4pt}
\begin{center}\textbf{Theorem über die Anziehung.}\end{center}
\indent Ein Körper von irgend einer beliebigen Gestalt und Zusammensetzung
übt in jedem Punkte des Raum’s eine bestimmte Anziehung aus. Sobald
man überall deren \textls[120]{Richtung} angeben kann, ist man auch im Stande ihre
Intensität anzugeben, ohne die Gestalt des Körpers selbst zu kennen. Denkt
man sich nemlich eine unendlich enge Röhre deren Wände eine solche Gestalt
haben, dass sie überall von der Richtung der Anziehung tangiert werden,
so ist die Anziehung überall der Weite proportional.

NB. Der Satz ist nicht allgemein zu verstehen; bloss die Intensitäten
in \textls[120]{derselben} Röhre kann man so unter sich vergleichen, nicht aber in verschiedenen
Röhren.

Die Vergleichung wird vollständig, indem man zugleich die Systeme
der Flächen betrachtet, gegen welche die Richtung normal ist.
\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}
\bigskip\begin{center}\rule{.23\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{77a}\NoSourceHead
\begin{center}\Large\textls[160]{BRIEFWECHSEL.}\end{center}
\bigskip\begin{center}[1.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 14. Februar 1832.\end{center}
\noindent . . . . . . . . . . . . . . . . . . . .\par
\indent Ich habe mich in der letzten Zeit etwas mit dem Magnetismus überhaupt
beschäftigt, namentlich auch die Intensität des Erdmagnetismus auf eine absolute,
klar verständliche Einheit zu bringen gesucht. Ich finde, dass sie
immer die Form hat \(\dfrac{\sqrt g}{r}\), wo \(g\) eine Gewicht und \(r\) eine Linie ist. Nach
einigen Versuchen ist in Göttingen, wenn \(r\) ein Zoll ist, \(g\) nur \textls[120]{wenige
Milligramme} gross. Die Zeit ist heute zu kurz, mich weiter darüber zu
erklären, zumahl da meine Rechnungen noch nicht reif sind. . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{77b}\NoSourceHead
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 18. Februar 1832.\end{center}
\begin{center}
\rule{.70\textwidth}{.4pt}\\
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, 1909, S. 584.]}\\[-.3ex]
\rule{.70\textwidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Ich beschäftige mich jetzt mit dem Erdmagnetismus, namentlich mit einer
\textls[120]{absoluten} Bestimmung von dessen Intensität. Freund \textsc{Weber} macht nach
meiner Angabe die Versuche. So wie man z. B. von Geschwindigkeit nur
durch Ansetzung einer Zeit und eines Raums einen klaren Begriff geben kann,
so, finde ich, muss zur vollständigen Bestimmung der Intensität des Erdmagnetismus
angegeben werden 1) ein Gewicht \(=p\), 2) eine Linie \(=r\), und dann
kann man den Erdmagnetismus durch \(\dfrac{\sqrt p}{r}\) ausdrücken, d. i. ein doppelt ge-
\clearpage\SourceLeaf{78a}\HistoricalHead{73}{R}{GAUSS AN OLBERS.}
\noindent wordener Erdmagnetismus, würde bei gleichem \(r\) ein viermahl so grosses Gewicht,
oder bei gleichem Gewicht ein halbsogrosses \(r\) herbeiführen. Es
scheint, dass, wenn man für \(r\) einen Zoll nimmt, \(p\) wohl nur wenige Milligramm
beträgt. Die Versuche sind aber noch nicht vollständig. Ich werde,
wenn es Sie interessirt, Ihnen gern demnächst etwas Näheres mittheilen und
bemerke nur, dass man dabei \textls[120]{zwei} Nadeln \(A\) und \(B\) nöthig hat (die eine ist
übrigens ein Stab), dass die Wirkung des Erdmagnetismus auf \(B\) mit der
Wirkung von \(A\) auf \(B\) vergleichbar ist, insofern man letztere in bestimmter
nicht zu kleiner Entfernung spielen lässt, deren Cubus die letztere Wirkung
umgekehrt proportional ist; die Wirkung des Erdmagnetismus auf \(A\) hingegen
ist mit dem Momente eines Gewichts, Produkt des Letzteren in eine Linie,
vergleichbar, was dann entweder durch die Wage, indem man ein kleines
Gewicht jene Wirkung aufheben lässt, oder durch Beobachtung der Schwingungszeiten
ausgemittelt werden kann.

Auch für Declination und Inclination hoffe ich, mehrere neue Verbesserungen
mit \textsc{Webers} Hilfe angeben zu können. . . . . . . . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{78b}\HistoricalHead{73}{R}{GAUSS AN OLBERS.}\HistoricalFoot{XI1.}{10}
\begin{center}[3.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, den 3. März 1832.\end{center}
\begin{center}
\rule{.70\textwidth}{.4pt}\\
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, S. 295.]}\\[-.3ex]
\rule{.70\textwidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Ich bin, wie Sie leicht denken können, zu wissenschaftlichen Arbeiten lange
Zeit wenig aufgelegt gewesen, habe aber doch in der letzten Zeit ein ziemlich
lebhaftes Interesse für einen Gegenstand gewonnen, oder vielmehr erneuert,
denn von jeher habe ich denselben als einen sehr reichhaltigen betrachtet,
aber erst jetzt ist mir alles, was mir früher darin dunkel war, in grosse Klarheit
getreten. Dies ist der Erdmagnetismus, und ich möchte wohl Ihre Verwendung
ansprechen, um einen Wunsch in Erfüllung gehen zu sehen. Der
vortreffliche \textsc{Hansteen}
\ hat uns vor einiger Zeit eine Karte der isodynamischen
Linien geliefert, und hoffentlich haben wir von demselben auch bald neue
\clearpage\SourceLeaf{79}\HistoricalHead{74}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent Declinations- und Inclinationskarten zu erwarten. Dadurch werden dann die
magnetischen Erscheinungen vollständig dargestellt, und für die meisten Personen
wird die Darstellung in dieser Form am angenehmsten sein. Allein
— was Ihnen vielleicht anfangs paradox scheinen wird — für denjenigen, der
versuchen will, das \textls[120]{Ganze der Erscheinungen} einer möglichst einfachen
Theorie unterwürfig zu machen, ist diese Darstellung nicht die zweckmässigste,
sondern eine andere wäre zu diesem Zweck von viel unmittelbarerer Brauchbarkeit.
Nemlich durch drei Karten, die die drei partiellen Intensitäten vor
Augen legten. Es sei \(m\) die ganze magnetische Kraft, \(i\) die Neigung, \(\delta\) die
Abweichung; dann werden die drei partiellen Kräfte:
\[
\begin{array}{@{}l@{\qquad}lllll@{}}
\xi=m\sin i & \text{in}&\text{verticaler}&\text{Richtung}&&\\
\eta=m\cos i\cos\delta &
\text{in}&\text{horizontaler}&\text{Richtung}&\text{nach}&\text{Norden}\\
\zeta=m\cos i\sin\delta &
\text{»}&\text{»}&\text{»}&\text{»}&\text{Westen.}
\end{array}
\]

\indent Wären die drei Karten für \(\xi,\eta,\zeta\) vorhanden, so wäre ich geneigt, einen
Versuch der oben angedeuteten Art zu machen; vielleicht entschlösse sich
Herr \textsc{Hansteen} dazu solche zu liefern, oder allenfalls auch nur Eine derselben.
Meine theoretische Untersuchung zeigt sogar, dass eine vollständige
Darstellung Einer partiellen Kraft an sich zureichend ist die andere a priori
abzuleiten. Selbst solche Karten erst zu entwerfen, werde ich mich nicht entschliessen,
da dazu eine längere innige critische Bekanntschaft mit den Quellen
erforderlich ist. Die Zurückführung auf eine kleine Anzahl von Polen z. B. 4,
halte ich übrigens für nicht naturgemäss; solche Pole sind nur Symptome in
den Erscheinungen, die keine scharfe Bedeutung haben, und wenn wir erst im
Besitz der allgemeinen alles auf einmal umfassenden Formel sind, ergeben
sich diese sogenannten Pole, wenn man sie wissen will, von selbst mit. Vielleicht
wird Ihnen, was ich sagen will, durch ein analoges Beispiel deutlicher.
Die Zeitgleichung bietet im Jahre mehrere Maxima und Minima dar, aber
man würde Unrecht haben, diesen eine ganz besondere Bedeutung beizulegen.

Mit einer anderen und wohl an sich nicht viel weniger wichtigen Seite
des Gegenstandes habe ich mich in den letzten Wochen viel und wie mir
deucht nicht ohne Erfolg beschäftigt, nemlich mit einem Mittel, die Intensität
\clearpage\SourceLeaf{80}\HistoricalHead{75}{R}{GAUSS AN SCHUMACHER.}\HistoricalFoot{}{10\textsuperscript{*}}
\noindent des Erdmagnetismus auf eine absolute Einheit zurückzuführen. Wenn ich
nicht irre, hat \textsc{Poisson}
\ zuerst ein Verfahren angegeben, und ich finde auch
in \textsc{Poggendorfs} Annalen,
\ einen Versuch, solches zur Anwendung zu bringen.
Allein ich finde dabei verschiedenes, was ich durchaus für unzulässig halten
muss, und halte mich überzeugt, dass durch solche Behandlung auch nicht
einmal ein grob genähertes Resultat erhalten werden kann. Ich habe mehrere
Reihen Versuche, aber unter andern Umständen, gemacht, deren schärfere
Berechnung, wie ich schon jetzt erkenne, eine ziemliche Annäherung geben
werden, deren Resultat aber weit von dem in \textsc{Poggendorfs} Annalen verschieden
ist (etwa \(\frac{1}{20}\) so gross\textsuperscript{***})).\begingroup\GaussNewcommand{\thefootnote}{}
\footnotetext{\textsuperscript{***}) Der Unterschied erscheint noch viel greller, wenn man erwägt, daß die
Größe eigentlich aus ihrem Quadrate bestimmt wird, welches also dort 400mal zu
gross gefunden ist.}
\endgroup\ Allein ich bin auf ein anderes Verfahren gekommen,
welches ein viel reineres Resultat geben kann, und ich halte es für möglich,
selbst die Genauigkeit des Resultats, wenn man alle nöthigen Vorkehrungen
macht, so weit zu treiben, dass sie derjenigen, die durch vergleichende Beobachtungen
mit Einer Nadel [erzielt wird], an die Seite gestellt werden kann,
oder sie vielleicht noch überbietet. Schon jetzt geben die Versuche, die hauptsächlich
Freund \textsc{Weber} nach meinen Angaben gemacht hat, eine Genauigkeit,
worin wohl schwerlich mehr, als einige Procent Ungewissheit zurückbleiben;
man wird es aber viel weiter treiben können. Es ist gewiss in zwiefacher
Rücksicht sehr wichtig, dass wir hierin ins Klare kommen. Ist die Möglichkeit
erst da, wenn auch unter Anwendung von einigen Vorkehrungen, die
absolute Grösse des Erdmagnetismus zu bestimmen, so soll man sich dies an
einer Anzahl Örter über der ganzen Erde angelegen sein lassen; reisende
Beobachter führen invariable Nadeln bei sich, womit sie die Verhältnisse anderer
Örter unter sich bestimmen, und indem sie von Zeit zu Zeit solche Punkte
berühren, wo die absolute Intensität ausgemittelt ist, versichern sie sich der
bleibenden Invariabilität ihrer Nadeln, und führen ihre Resultate auf absolutes
Maass. Aber noch wichtiger ist es für künftige Jahr-
\clearpage\SourceLeaf{81}\HistoricalHead{76}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent hunderte, in denen eben so bedeutende Änderungen in der absoluten Intensität
zu erwarten sind, wie wir lange bei der Declination und Neigung kennen.
Ich habe immer diese ungeheuren Änderungen, wie etwas höchst merkwürdiges
betrachtet. Ohne Zweifel ist die magnetische Erdkraft nicht das Resultat
von ein Paar grossen Magneten in der Nähe des Erdmittelpunkts,
die nach und nach viele Meilen weit sich von ihrem Platze bewegen, sondern
das Resultat aller in der Erde enthaltenen polarisirten Eisentheile, und zwar
mehr derjenigen, die der Oberfläche, als der, die dem Mittelpunkte näher liegen.
Allein was soll man von den ungeheuren Änderungen, die seit ein Paar Jahrhunderten
Statt gefunden haben, denken? Mir hat immer diese Erscheinung
eine besondere Gunst für die von \textsc{Cordier}
\ besonders hervorgehobene Hypothese
zu erwecken geschienen, wonach die feste Erdrinde vergleichungsweise nur
dünn ist. Natürlich können dann nur in dieser die magnetischen Kräfte ihren
Sitz haben, und die allmähliche Verdickung dieser Rinde durch Erstarren vorher
flüssig gewesener Schichten erklärt dann die eintretende grosse Veränderung
in dem Erdmagnetismus auf das ungezwungenste, die sonst ein grosses Räthsel
bleibt. Auch der Umstand, dass die sogenannten magnetischen Hauptpole
der Erde in die kältesten Gegenden fallen, wo vermuthlich die Erdrinde am
dicksten ist, scheint darauf hinzudeuten.

Doch ich breche hier ab und bitte Sie, recht bald wieder mit einigen
Zeilen zu erfreuen
\begin{flushright}
Ihren ganzen eigenen\hspace{2em}\\[.5ex]
C. F. G[\textsc{auss}].
\end{flushright}
\noindent . . . . . . . . . . . . . . . . . . . . . . . . . . .\par
\indent Was in der ex post roth eingeklammerten Stelle
\ gesagt ist, bedarf
\textls[120]{vielleicht} einer Berichtigung; es ist in dem fraglichen Aufsatze nicht klar
ausgesprochen, was die Einheit eigentlich bedeutet, womit die magnetische
Intensität gemessen werden soll; ich vermuthe aber (ich habe jetzt nicht Zeit
dies gleich genauer zu untersuchen), dass, um die dortige Zahl mit der meinigen
\textls[120]{vergleichbar} zu machen, meine erst noch mit \(\surd\) (doppelte Fallzeit
\clearpage\SourceLeaf{82a}\HistoricalHead{77}{R}{GAUSS AN GERLING}
\noindent in Einer Secunde in der gewählten Einheit) multiplicirt werden muss; dieser
Factor ist nun nahe \(=99\), wonach dann mein Resultat gegen 5mahl so gross
ist, wie das dortige. Eine kleine Ungewissheit wird bei der Übersetzung immer
bleiben, da die Herren \textsc{Rieser} und \textsc{Moser}
\ ihre Nadeln nicht gewogen haben.
Eine freilich auch nur flüchtige Reduction meiner Messungen gibt, die Dichtigkeit
des Wassers \(=1\) gesetzt,
\begin{center}
\begin{tabular}{@{}l@{\quad}r@{\,}l@{}}
Intensität im horizontalen Sinn & 1,\textsuperscript{millim.}&72 aus den Schwingungsversuchen\\
&1,&59 aus den Versuchen nach der andern\\
&&\quad Methode.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}\textsc{Rieser} und \textsc{Moser} geben \(0{,}13017\), welches aber erst noch mit \(\surd\) Dichtigkeit
des Stahls multiplicirt werden muss; nehme ich diese \(=7{,}8163\), so kommt
\[
0{,}364.
\]
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{82b}\HistoricalHead{77}{R}{GAUSS AN GERLING}
\begin{center}[4.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 2. April 1832.\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Ich habe seit etwa einem Monat mich recht viel mit dem Magnetismus
beschäftigt, und angefangen, nicht bloss diejenigen Ideen, die ich Ihnen Weihnachten
mittheilte, selbst (unter vielfachem Beistande von Freund \textsc{Weber}) auszuführen,
sondern alles noch viel weiter auszudehnen. Ich komme fast täglich
noch auf eine neue Idee, und muss nur bedauern, dass die Ausführung, wobei
anfangs bald dies bald jenes erst weitläufig herbeigeschafft werden muss, nicht
so schnell damit Schritt halten kann. Aber auch wie es jetzt steht, ist meine
Erwartung weit übertroffen. Die tägliche Variation kann ich schon fast von
Minute zu Minute verfolgen und wenige Bogensekunden (sage z. B. 2 oder 3)
\textls[120]{sicher} sichtbar machen. Ich hoffe in allen einzelnen Momenten, nemlich
Intensität, Declination, Inclination und Variation dieser drei Elemente die bisherige
Schärfe weit überbieten zu können. Die Schwingungsdauer bestimme
ich schon jetzt mit fast unglaublicher Schärfe. . . . . . . . . . . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{83a}\HistoricalHead{78}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[5.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 12. Mai 1832.\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Seit Anfang dieses Jahres habe ich mich sehr viel mit dem Erdmagnetismus
beschäftigt, sowohl von theoretischer als praktischer Seite. In letzterer
Beziehung ist es mir schon jetzt gelungen, durch Anwendung neuer Einrichtungen,
die sich durch Einfachheit, Sicherheit, Schärfe — und Wohlfeilheit
empfehlen — meine Erwartungen nicht bloss erfüllt, sondern weit übertroffen
zu sehen; die Messungen, die sich auf die absolute Declination, deren Intensität,
und die täglichen und stündlichen Variationen von beiden beziehen,
erhalten eine Genauigkeit, die der der astronomischen Beobachtungen fast
gleich kommt. Auch die Zurückführung der Intensität auf eine absolute Einheit
denke ich zu einer vergleichungsweise grossen Schärfe zu bringen und
späterhin mich auch mit der Inclination zu beschäftigen, wozu aber sehr gut
gearbeitete Aufhängungsaxen (\textls[120]{aber sonst nichts}) erforderlich sein werden.
Bald hoffe ich diese Dinge zu einer solchen Reife zu bringen, dass ich öffentlich
etwas darüber bekannt machen kann. Einstweilen habe ich am 4. u. 5.
Mai viele Aufzeichnungen der täglichen Variation gemacht; in Zukunft soll
diess aber vollständiger geschehen.

Aus den Zeitungen sehe ich, dass H[err] von \textsc{Humboldt} aus Paris zurückgerufen
sei; ist dies gegründet und ist er schon in Berlin angekommen? Ich
würde dann mit Vergnügen ihm einige vorläufige Mittheilungen von jenen
Beschäftigungen machen. . . . . . . . . . . . . . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{83b}\HistoricalHead{78}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[6.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 20. Junius 1832.\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Meine Zurückführung der Intensität auf absolute Einheit, wozu ich
schon mehrere, obwohl erst als vorläufig anzusehende Versuche gemacht habe,
gelingen ganz unvergleichlich. Aber das von \textsc{Moser} und \textsc{Rieser}
\ aus der
Beobachtung in Berlin berechnete Resultat ist nur \(\frac{1}{5}\) des meinigen, also ganz
\clearpage\SourceLeaf{84a}\HistoricalHead{79}{R}{GAUSS AN OLBERS.}
\noindent unbrauchbar (mein Resultat bestätigt sich auch durch Versuche an Nadeln
von den verschiedensten Dimensionen, obwohl kleine Nadeln wenig Genauigkeit
geben können). Jener enorme Fehler hat übrigens seinen Grund hauptsächlich
in einer ganz unzulässigen Berechnungsweise: nach richtigen Principien
finden sich, so gut es geht, Resultate, die wenigstens Annäherungen
sind und sogar mein Resultat zwischen sich haben. . . . . . . . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{84b}\HistoricalHead{79}{R}{GAUSS AN OLBERS.}
\GaussNewcommand{\HistoricalCurrencyLSeven}{%
\GaussFigure{o-013}{
}%
}

\begin{center}[7.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 2. August 1832.\end{center}
\begin{center}
\rule{.74\textwidth}{.4pt}\\
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, 1910, S. 587 ff.]}\\[-.3ex]
\rule{.74\textwidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Von jeher schien mir, dass die Apparate, deren man sich für die magnetischen
Bestimmungen bedient, sehr unvollkommen, und in einem schreienden
Misverhältnisse gegen die Schärfe unserer astronomischen und geodätischen
Messungen sind. Ich habe mir seit etwa 5 Monaten angelegen sein lassen,
diesem Übelstande abzuhelfen, wobei ich gleich anfangs von einigen schon
seit vielen Jahren gehabten Ideen ausging, aber freilich fast jede Woche noch
auf etwas Neues gekommen bin. Gegenwärtig habe ich zwei Apparate fertig
(ganz gleiche), womit absolute Declination und ihre Änderungen, Schwingungsdauer
etc. mit einer Schärfe gemessen werden können, die gar nichts zu wünschen
übrig lässt, angenommen für mich ein angemesseneres Local, wo kein
Eisen in der Nähe ist und jeder Luftzug abgehalten ist. Beides fehlt mir in
der Sternwarte und in meinem Hause, obwohl man den Einfluss davon auch
nicht überschätzen darf; auch so wie es jetzt ist, überbieten, meine ich, meine
Messungen alles Frühere \textls[120]{sehr} weit. Es ist hier aber eine sehr grosse Erndte
zu halten, und da ich, wenn der Himmel mir Leben und Kraft erhält, nicht
abgeneigt wäre, diesen Gegenständen ein eigenes Werk zu widmen, so wird
es damit, da ich stets alles Eilen mit Unreifem gehasst habe, wohl nicht so
ganz schnell gehen. Inzwischen habe ich die Absicht doch gleich eine Anwendung,
und zwar die allerwichtigste, in einer Societätsvorlesung bekannt zu
machen, nämlich die Bestimmung der absoluten Intensität des Erdmagnetis-
\clearpage\SourceLeaf{85}\HistoricalHead{80}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent mus.
\ Ich habe schon, so wie meine Apparate sich nach und nach vervollkommneten,
eine beträchtliche Anzahl vorläufiger Versuche gemacht, und die
letzten werden der Wahrheit, soweit es in meinem Local möglich ist, schon
sehr nahe kommen; doch habe ich erst neulich wieder neue Vervollkommnungen
hinzugesetzt, nämlich Vorkehrungen, um alle Distanzmessungen dabei
mit \textls[120]{mikroskopischer} Schärfe auszuführen. Auch hierbei ist mir Freund
\textsc{Weber} durch Mittheilung seiner Hülfsmittel äusserst hilfreich gewesen.

Jene Vorlesung hoffe ich binnen einigen Monaten ausarbeiten zu können,
und einen kleinen Anfang habe ich bereits damit gemacht, indem ich eine
Einleitung aufgeschrieben habe, die das Wesentliche der Grundideen in einer
mehr populären Darstellung entwickelt. Es scheint, dass wenige Personen
hiervon bisher eine klare Vorstellung haben. Da es Sie vielleicht interessirt,
diese Einleitung zu lesen, so habe ich mein Brouillon abschreiben lassen
(\textsc{Harding} hat die Gefälligkeit gehabt), und ich lege solche Abschrift
\ hier
bei. Bei der Bestimmung, welche der Aufsatz, wozu diese Einleitung gehört,
haben soll, ist es unnöthig zu bemerken, dass ich diese Mittheilung als \textls[120]{bloss}
\textls[120]{für Sie} bestimmt betrachten muss. Finden Sie, mein theurer \textsc{Olbers}, sich
aufgelegt, diesem Aufsatz Ihre Aufmerksamkeit zu schenken, und wünschen
über eines oder anderes darin weitere Aufklärung, so wird es mir die grösste
Freude sein, jeden Wink zu befolgen. Dieses Mal noch ein paar Worte über
die Schärfe meines Apparates.

Die absolute Declination wird mit grösster Leichtigkeit erhalten. Zwei
Secunden sind eine bestimmt sichtbar gemachte Grösse. Luftzug kann allerdings
bedeutend grössere Anomalien hineinbringen. Die tägliche Variation
kann man besonders in den Vormittagsstunden, wo sie am schnellsten ist,
schon nach einigen Zeitminuten sicher erkennen.

Bei Beobachtung der Schwingungsdauer einer Nadel lässt sich eine Schärfe
erreichen, die ich selbst früher für unglaublich gehalten haben würde. Die
Momente, wo eine Dauer zu Ende ist, haben nie einen Fehler von \(\frac{1}{10}\) Secunde,
sondern stets nur einige Hunderttheile. Ich beobachte nur kleine
Schwingungen, d. i. ich fange ungefähr da an, wo man sonst aufhörte, und
doch schwingt meine Nadel so, dass ich nach 6 oder 8 Stunden noch die
\clearpage\SourceLeaf{86}\HistoricalHead{81}{R}{GAUSS AN OLBERS.}\HistoricalFoot{XI1.}{11}
\noindent Momente mit grosser Sicherheit observire; habe ich eine neue Nadel eingehängt,
deren Schwingungsdauer noch unbekannt ist, so observire ich nur einige
wenige Schwingungen zu Anfang und kann dann getrost auf einige Stunden
in die Stadt gehen, wo nach meiner Zurückkunft von einer Ungewissheit,
wie \textls[120]{viele} Schwingungen unterdessen gemacht sind, gar keine Rede sein kann.
Ich habe sogar schon zuweilen bei Nacht etwas grössere Schwingungen eingeleitet,
aber nicht wie Herr \textsc{Quetelet} von \(60^{0}\), sondern z. B. von \(10^{0}\), wo
ich die Nadel bei Nacht ihrem Schicksal überlassen habe, und nach dem
Aufstehen am andern Morgen mit Sicherheit habe angeben können, wie viele
Schwingungen unterdessen gemacht sind.

Nichts desto weniger ist der modus prior (pag. 3) der Anlage dem
zweiten \textls[120]{bei weitem} nachzusetzen, und zwar deswegen, weil jener eine viel
längere Zeit erfordert, während welcher die \textls[120]{Veränderlichkeit} des Erdmagnetismus
sich auf das Entscheidenste bemerklich macht. Ich habe zwar
auch mehrere Versuche nach dem modus prior gemacht (die nahezu dieselben
Resultate geben), werde aber bei denen, die \textls[120]{gelten} sollen, mich nur
auf den zweiten Modus beschränken. Vielleicht interessirt es Sie, die Resultate
meiner letzten Versuche, obwohl solche immer erst als vorläufige zu betrachten
sind, kennen zu lernen.

Als Einheiten angenommen:
\begin{list}{}{\setlength{\leftmargin}{2.6em}\setlength{\labelwidth}{1.4em}\setlength{\labelsep}{.6em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{.2ex}}
\item[1)] das Gewicht (i. e. die \textls[120]{Masse}), die man ein Milligramm nennt,
\item[2)] den Millimeter,
\item[3)] diejenige beschleunigende Kraft, die in der Zeitsekunde einen doppelten
Fall von 1 Millimeter hervorbringt (wobei also die Schwere in
Göttingen \(=9812\) ist),
\end{list}
\noindent ist die Intensität des horizontalen Theils des Erdmagnetismus in Göttingen
\begin{center}
nach Versuchen vom 22.—26. Juli mit\\[.4ex]
\begin{tabular}{@{}r@{\quad}c@{\quad}l@{}}
Nadel 1 & . . . . . & \(=1{,}7762\)\\
mit Nadel A & . . . . . & \(=1.7780\)\\[-.5ex]
&\multicolumn{2}{r@{}}{\rule{8em}{.4pt}}\\[-.5ex]
&im Mittel&\(1{,}7771\)\textsuperscript{*}),\\
\end{tabular}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{}
\footnotetext{\textsuperscript{*}) Die Zahl bleibt dieselbe, wenn man respective das Gramm und den Meter als
Einheit ansieht.}\endgroup
\noindent wovon also die beiden einzelnen Resultate nicht viel mehr als den \(2000^{\text{ten}}\) Theil
\clearpage\SourceLeaf{87}\HistoricalHead{82}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent abweichen. Die \textls[120]{Veränderung} der Intensität während eines Tages ist öfter
4mahl so gross.

Ein früherer Versuch, mit fast gleichen Attentionen gemacht, gab
\[
1{,}7650
\]
\noindent aber in einem anderen Local, wo eben die Localität sehr gut \(\frac{1}{2}\) p[ro]c[ent]
Unterschied leicht erklärt, da überall Eisen nicht zu vermeiden war. Ich werde
demnächst auch das Verhältniss der Intensität am ersteren Local zu der ganz
im Freien zu bestimmen versuchen.

Noch frühere Versuche, wobei aber manche Cautelen\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}
\footnotetext{\textsuperscript{*}) Z. B. auch wegen Torsion der Fäden.}\endgroup\ noch nicht genug
berücksichtigt waren, mit anderen Nadeln und in \textls[120]{andern Localen} gaben
\begin{center}
\begin{tabular}{@{}r@{\quad}c@{\quad}l@{}}
am 21. Mai & . . . . . & \(1{,}788\)\\
24. Mai & . . . . . & \(1{,}777\)\\
4. Juni & . . . . . & \(1{,}779\).
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Eine Menge von Untersuchungen habe ich mir noch vorgesetzt, die aber
einen grossen Aufwand von Zeit kosten werden, z. B. über den Einfluss der
Temperatur auf die Nadeln, über das allmähliche Abnehmen der magnetischen
Kraft in den Nadeln, wenn sie anfangs so stark wie möglich magnetisirt sind
und dann \textls[120]{theils mit, theils ohne} Armatur aufbewahrt werden, über das
Verhalten anderer Körper, ganz besonders des Argentans pp. Bei allen diesen
Geschäften wird mir die Hülfe des trefflichen \textsc{Weber} äusserst schätzbar sein. —
Vielleicht wird unser Gouvernement, wenn die Geldklemme nicht zu gross ist,
demnächst nicht abgeneigt sein, ein eigenes magnetisches Häuschen, worin gar
kein Eisen ist, zu errichten. Ich werde aber nicht eher darauf antragen, als
bis alle meine Vorarbeiten gehörig \textls[120]{reif} sind.

Noch durch einen Umstand empfehlen sich meine Einrichtungen. Meine
beiden ganz gleichen Apparate, die für \textls[120]{alle} Fragen, bloss die Inclination
ausgenommen, zureichen und die oben bezeichnete Schärfe geben, kosten
inclusive von 6 Stahlstäben, jeder fast 1 {℔} schwer, zusammen nur 81 \HistoricalCurrencyLSeven;
\textsc{Gambey}sche Apparate für absolute Declination, tägliche Variation, Schwingungsdauer,
während sie alles nur sehr unvollkommen leisten, würden vielleicht
zusammen, \textls[120]{jeder einfach}, fast 20mahl so viel kosten. Ich werde zunächst
\clearpage\SourceLeaf{88a}\HistoricalHead{83}{R}{GAUSS AN ENCKE}
\noindent noch eine Anzahl Stäbe aus Englischem Gussstahl verfertigen lassen, die, wie
meine Erfahrungen zeigen, nicht bloss stärkern Magnetismus annehmen, sondern
ihn auch zäher an sich halten, als Nadeln aus Cementstahl. . . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{88b}\HistoricalHead{83}{R}{GAUSS AN ENCKE}\HistoricalFoot{}{11\textsuperscript{*}}
\begin{center}[8.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 18. August 1832.\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Meine Beschäftigungen mit dem Magnetismus haben seit meinem letzten
Briefe fortgedauert; meine Apparate, die ich in Duplo fertigen zu lassen für
nöthig gehalten habe, sind in sehr vielen Stücken weiter vervollkommnet, und
es bleibt jetzt eigentlich gar nichts weiter zu wünschen übrig, als ein gegen
Eisennähe und Luftzug ganz geschütztes Local. Mein Hauptaugenmerk ist
noch auf die absolute Intensität gerichtet, und ich habe die Absicht, über
diesen Theil der Untersuchungen zuerst etwas öffentlich zu sagen, wahrscheinlich
in einer Societätsvorlesung. Binnen einigen Monaten wird sich vielleicht
die Ausarbeitung, mit der ich bereits einen kleinen Anfang gemacht habe,
vollenden lassen. Bestimmt kann ich aber darüber nichts sagen. Ich hasse
alles übereilte Publiciren und wünsche immer nur reifes zu geben, und da
trifft es sich denn nicht selten, dass wegen dieses oder jenen Umstandes, der,
\textls[120]{nachdem} er erledigt ist, wenige Zeilen füllt, ein wochen- oder monatelanger
Aufenthalt entsteht. In dem bisherigen Vortrag der Lehre vom Magnetismus
findet sich aber so viel Vages, Nichtssagendes, Unlogisches (auch selbst bei
\textsc{Biot}),
\ dass hier erst ganz von vorne an aufgebaut werden muss. Es gehört
dahin der \textls[120]{Begriff} der Pole. Dann der schreiende Widerspruch, dass man
einmal annimmt, \textls[120]{in jedem Theilchen} einer Nadel sei eben so viel nördlicher
als südlicher Magnetismus, und nachher doch immer so spricht als sei
an einem Ende der Nadel bloss der Eine am andern der andere Magnetismus.
Mich hat diese Verworrenheit bei \textsc{Biot} im vorigen Herbst, als ich anfing mich
mit diesen Dingen zu beschäftigen, erst lange gequält. Ich konnte mit \textls[120]{seinem}
freien Magnetismus gar keinen Sinn verbinden. Durch die Beziehung auf die
Electricität hat \textsc{Biot} die Sache nur verwirrter gemacht. Ich bin nun freilich
\clearpage\SourceLeaf{89}\HistoricalHead{84}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent in diesen Dingen schon lange zu völliger Klarheit gekommen, allein es gehören
dazu mehrere neue höchst interessante Lehrsätze die \textls[120]{sehr tief} liegen, deren
\textls[120]{Entwicklung} die Grenzen der mir zunächst vorgesetzten Abhandlung weit,
sehr weit überschreiten würden, und die ich daher \textls[120]{in dieser} nur mit wenigen
Zeilen anzudeuten haben werde. Allein es ist von jeher mein gewissenhaft
befolgter Grundsatz gewesen, solche Andeutungen, die aufmerksame Leser in
jeder meiner Schriften in grosser Menge finden (sehen Sie z. B. meine \textit{Disquis.
Arithmet.} pag. 593)
\ stets dann erst zu machen, wenn ich den Gegenstand
für mich selbst ganz abgemacht habe, und so werden Sie übersehen, dass der
oben erwähnte Fall öfters vorkommen kann, wo um mit gutem Gewissen Eine
Zeile schreiben zu können, eine Monate erfordernde Meditation erfordert wird.
Diese Art zu arbeiten kann zuweilen die Folge haben, und hat sie zuweilen
gehabt, dass auf Dinge, die ich schon seit vielen Jahren besessen habe, später
ihrerseits auch andere kommen, und in der Bekanntmachung mir zuvorkommen;
sie wird vielleicht auch die Folge haben können, dass manches einmal mit mir
ganz untergeht, und ich weiss, dass einige meiner Freunde wünschen, dass ich
weniger in diesem Geiste arbeiten möchte: das wird aber nie geschehen; ich
kann einmal an lückenhaftem keine rechte Freude haben, und eine Arbeit,
an der ich keine Freude habe, ist mir nur eine Qual. Möge auch jeder in
\textls[120]{dem} Geiste arbeiten, der ihm am meisten zusagt. Was übrigens den gegenwärtigen
speciellen Fall betrifft, so hoffe ich, dass sich bei der Ausarbeitung
nicht so sehr viel finden wird, was noch lange aufhält.

Nach Vollendung dieser ersten Arbeit bin ich nicht abgeneigt, an ein
ausführlicheres Werk in deutscher Sprache über alle mit meinen Apparaten
anzustellenden Beobachtungen zu denken, worin denn auch diese Apparate
selbst vollständig beschrieben werden würden, was in der That allein schon
ein kleines Werkchen nöthig macht und von jener Abhandlung ausgeschlossen
bleiben muss, zumahl da es ohne Zeichnungen gar nicht geschehen könnte.
Alle Beobachtungen dieser Art gehören übrigens zu den reizendsten, die ich
kenne, sie übertreffen in dieser Beziehung auch die astronomischen, denen sie
an Praecision fast gleichkommen, ja in einiger Rücksicht noch übertreffen. Bei
der Winkelmessung kann man \(2''\) entschieden sichtbar machen, und es ist
\clearpage\SourceLeaf{90a}\HistoricalHead{85}{R}{GAUSS AN ENCKE.}
\noindent hauptsächlich nur der schwer ganz zu vermeidende Luftzug, welcher hindert,
dass man von dieser Genauigkeit entfernt bleibt, was indessen durch Vervielfältigung
wieder ersetzt werden kann. Bei allen Zeitansetzungen in Beziehung
auf Schwingungen hingegen ist die Schärfe entschieden weit grösser, als an
Beobachtungen am Pass[age] Instr[ument]. Es handelt sich immer nur von
Hunderttheilen der Secunde, nie, bei einiger Einübung, von Zehntheilen. Ich
würde selbst diese Schärfe für unglaublich halten, wenn ich sie nicht seit Monaten,
täglich vor mir sähe. Ich glaube, Sie würden es nicht bereuen, um
dies selbst zu sehen, eine Reise nach Göttingen gemacht zu haben, was man
ja jetzt in 40 Stunden kann. Wie sehr Sie mich durch einen solchen Besuch
erfreuen würden, brauche ich Ihnen nicht zu sagen. Mit dem Wunsche, bald
wieder durch einige Zeilen von Ihnen erfreut zu werden stets
\begin{flushright}
\begin{tabular}{c}
Ihr freundschaftlich ergebenster\\[.8ex]
C. F. \textsc{Gauss}.
\end{tabular}
\end{flushright}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{90b}\HistoricalHead{85}{R}{GAUSS AN ENCKE.}
\begin{center}[9.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 20. August 1833.\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Unsere grosse galvanische Kette (6000—7000 Fuss Draht) ist schon lange
ungestört bestehend und schon oft haben wir mit bestem Erfolg ganze kleine
Phrasen einander telegraphisch signalisirt. Ganz besonders merkwürdig und
anfangs für mich überraschend (obwohl es nach richtiger Theorie hätte vorhergesehen
werden können) war der Umstand, dass es dabei gar keiner grossen
Platten oder starken Säuren bedarf; \textls[120]{eine} Kupfer- und Zinkplatte, etwa wie
ein preussischer Thaler gross, und Tuchscheibe mit \textls[120]{reinem Brunnenwasser}
genetzt, ja sogar \textls[120]{destillirtes} Wasser ist vollkommen hinreichend, ja sogar
für die bisherigen Einrichtungen (die ursprünglich nicht \textls[120]{diesen} Zweck hatten)
noch zu stark; die grösste Platte (in sofern man \textls[120]{nur Ein Paar} nimmt) und
starke Säure würde nur etwa eine doppelt so grosse Wirkung geben. . . . . .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{91}\HistoricalHead{86}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[10.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 21. März 1834.\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Gestern und heute bin ich zum ersten male in die Betrachtung der stündlichen
Variationen eingetreten. Meistens ist (während der 44 Stunden) von
10 zu 10 Minuten aufgezeichnet, so jedoch dass jeder Ansatz ein Mittel aus
den 5 nächsten runden Minuten ist; z. B. für \(8^{\mathrm{h}}\,50'\) ist beobachtet bei
\(8^{\mathrm{h}}\,48'\,0''\), \(49'\,0''\), \(50'\,0''\), \(51'\,0''\), \(52'\,0''\) an einer Uhr, die genau die M. Z. zeigt.
Der Verlauf am ersten Tage ist eben der gewöhnliche gewesen, allein in der
vorigen Nacht von \(3^{\mathrm{h}}\) bis \(8^{\mathrm{h}}\) haben grosse Anomalien Statt gefunden, auf deren
Parallelismus mit anderen Beobb. ich sehr neugierig bin. Es haben unser 5
die Wachen getheilt und in diesem Augenblick, 21. März \(11^{\mathrm{h}}\) Abends, ist noch
ein Beobachter an der Arbeit. Reisete Hr. \textsc{Höfer} einen Tag später, so würde
ich ihm sogleich die Abschrift mitschicken, die nun später an H[errn] \textsc{Poggendorff}
eingeschickt werden wird.

Eine \textls[120]{vorläufige} Intensitätsbestimmung (mehreres Zubehör dazu ist erst
vor kurzem fertig geworden) in diesen Tagen hat \(1{,}769\) gegeben, fällt also
zwischen die älteren Bestimmungen.

Der Gebrauch grosser Nadeln hat etwas überaus angenehmes. Die Amplitude
der Schwingung nimmt so langsam ab, dass sie erst nach 2 oder \(2\frac{1}{4}\)
Stunden auf die Hälfte kommt.

Die Scala misst einen (ganzen) Bogen von \(7\frac{1}{2}\) Grad; fängt man also mit
so kleinen Schwingungen an, die noch innerhalb der Scala fallen, so sind
die Schwingungen selbst nach 12 Stunden noch gross genug, um sicher beobachtet
zu werden. Hänge ich eine neue Nadel auf von noch unbekannter
Schwingungsdauer, so ist die Beobachtung von einem halben Dutzend Schwingungen
zureichend, um nach 4 oder 5 Stunden, über die Zahl der verflossenen
Schwingungen nicht ungewiss zu sein. Die gegenwärtig aufgehängte Nadel
braucht \(21''\), sie ist aber noch keine der stärksten, die kräftigste würde circa
\(19''\) gebrauchen.

Eine Hauptschwierigkeit ist sich gute Spiegel zu verschaffen. Ein von
\textsc{Repsold} verfertigter fand sich \textls[120]{ganz unbrauchbar}. Es ist jetzt ein Spiegel
50 mm hoch, 75 breit eingesetzt, den wir durch Zerschneidung und Foliirung
\clearpage\SourceLeaf{92a}\HistoricalHead{87}{R}{GAUSS AN ENCKE.}
\noindent eines \textsc{Troughton}schen Glasdachs gewonnen haben. Dieser ist recht gut, es
ist aber ausserordentlich schwer, \textls[120]{gute} Spiegel von solcher Grösse zu machen.
Ein Künstler in Braunschweig beschäftigt sich jetzt mit dieser Aufgabe. Ein
Paar kleinere, die er als Probe hierher gebracht hat, werde ich morgen versuchen.
Der, wie gesagt ganz misrathene von \textsc{Repsold} hatte nur 40 mm bis
60 mm. Noch kleinere, aber für meinen Zweck \textls[120]{viel} zu kleine, haben wir
früher aus München erhalten, die sehr gut sind, allein die Schwierigkeit
wächst mit der Grösse. . . . . . . . . . . . . . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{92b}\HistoricalHead{87}{R}{GAUSS AN ENCKE.}
\begin{center}[11.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 14. Juni 1834.\end{center}
\noindent\hspace*{\parindent}Für die gewogentliche Mittheilung der Berliner magnetischen Beobachtungen
vom 21. und 22. März habe ich Ihnen, mein theuerster Freund, noch
meinen verbindlichsten Dank abzustatten. Man erkennt darin, wie Sie auch
selbst schon bemerkt haben, die Spur der in den Frühstunden des zweiten
Tages hier wahrgenommenen Anomalien, aber auch zugleich die Notwendigkeit
\textls[120]{viel} engerer Zwischenzeiten, wenn man dergleichen Anomalien und ihren
Parallelismus an verschiedenen Orten vollkommen übersehen will. Die Zahlen
der hiesigen Beobachtungen würden Ihnen gern zu Dienst stehen; allein
ihre öffentliche Bekanntmachung würde wohl nur \textls[120]{in dem} Fall von Interesse
sein können, wenn in irgend einem dritten Orte viel detaillirtere Beobachtungen
gemacht sind, als in Berlin.

Am 4. und 5. Mai sind hier die Beobachtungen noch viel detaillirter gemacht
als das erste mahl, nämlich durchweg von 10 zu 10 Minuten, ja wenigstens
zur Hälfte noch enger, nämlich von 5 zu 5 Min. und bei besonderen
Vorkommnissen anhaltend von Minute zu Minute. Beim Beobachten von 10
zu \(10'\) würden also die Aufzeichnungen so stehen
\clearpage\SourceLeaf{93}\HistoricalHead{88}{L}{PHYSIK. BRIEFWECHSEL.}
\GaussNewcommand{\LTimePair}[6]{\begin{array}{@{}r@{\;}r@{\;}r@{}}#1&#2&#3\\#4&#5&#6\end{array}}
\begin{center}\small
\(\text{Schema A.}\quad
\left.\begin{array}{@{}r@{\;}l@{\quad}l@{}}
\left.\LTimePair{8^{\mathrm{h}}}{57'}{49''}{}{58}{10}\right\}&\text{Mittel}&\text{. . .}\quad\text{gilt für }8^{\mathrm{h}}\,58'\\[.7ex]
\left.\LTimePair{}{58}{49}{}{59}{10}\right\}&\text{Mittel}&\text{. . . . . .}\quad8\;59\\[.7ex]
\left.\LTimePair{}{59}{49}{9}{0}{10}\right\}&\text{Mittel}&\text{. . . . . .}\quad9\;0\\[.7ex]
\left.\LTimePair{}{0}{49}{}{1}{10}\right\}&\text{Mittel}&\text{. . . . . .}\quad9\;1\\[.7ex]
\left.\LTimePair{}{1}{49}{}{2}{10}\right\}&\text{Mittel}&\text{. . . . . .}\quad9\;2\\[-.5ex]
\cline{1-1}
9\quad2\;49\quad&&\\
\text{etc. etc.}\quad&&
\end{array}\right\}\quad
\begin{gathered}\text{Mittel aus allen}\\\text{als für }9^{\mathrm{h}}\,0'\text{ gültig}\\\text{betrachtet.}\end{gathered}\)
\end{center}
\noindent\hspace*{\parindent}Bei Aufzeichnungen von 5 zu 5 Min. ist wohl mit halben Minuten beobachtet,
namentlich von H[errn] \textsc{Listing} und H[errn] Prof. \textsc{Weber}. Z. B.
\begin{center}\small
\(\text{Schema B.}\quad
\begin{array}{@{}r@{\quad}c@{\quad}r@{}}
\LTimePair{10^{\mathrm{h}}}{58'}{49''}{}{59}{10}&\text{. . . . . . . .}&10^{\mathrm{h}}\;59'\;0''\\[-.5ex]\cline{1-1}
\LTimePair{}{59}{19}{}{59}{40}&\text{. . . . . . . .}&10\;59\;30\\[-.5ex]\cline{1-1}
\LTimePair{}{59}{49}{11}{0}{10}&\text{. . . . . . . .}&11\;0\;0\\[-.5ex]\cline{1-1}
\LTimePair{}{0}{19}{}{0}{40}&\text{. . . . . . . .}&11\;0\;30\\[-.5ex]\cline{1-1}
\LTimePair{}{0}{49}{}{1}{10}&\text{. . . . . . . .}&11\;1\;0
\end{array}\)
\end{center}
\noindent Ich selbst habe gewöhnlich nur von 10 zu \(10'\) nach A, zuweilen von 5 zu \(5'\)
theils nach A theils nach B beobachtet.

In diesen Tagen, besonders am zweiten (5. Mai), haben sich nun merkwürdige
Anomalien gezeigt, von denen man bei Aufzeichnungen von Stunde
zu Stunde kaum eine Idee bekommen haben würde. Ich muss es daher als
etwas sehr interessantes betrachten, dass diesmal correspondirende Beobachtungen
mit beinahe eben so viel Detail da sind. H[err] \textsc{Sartorius} hat nemlich
in Waltershausen unter Beistand von zwei Gehülfen an einem zwar kleineren
\clearpage\SourceLeaf{94}\HistoricalHead{89}{R}{GAUSS AN ENCKE.}\HistoricalFoot{XI1.}{12}
\noindent aber dem hiesigen ähnlichen Apparat beobachtet, und die Mittel von 10 zu
\(10'\), wie sie aus dem Schema A sich ergeben, mir mitgetheilt. Der Beobachtungsort
zwischen Meinungen und Münnerstadt liegt ein paar Zeit-Minuten
östlich von Göttingen.

H[err] \textsc{Sartorius} hat in den ersten Stunden versäumt, wieder nach der
Marke zu sehen, welche er dann um \(10^{\mathrm{h}}\,40'\) zu seinem Schrecken bedeutend
verstellt fand. Von da an hat er jede Stunde mehreremahle nachgesehen und
nöthigenfalls nachgeholfen. Die ersten Beobachtungen sind mithin zu cassieren;
ich habe sie jedoch punctirt mitgezeichnet.

Sie werden nun gewiss mit freudiger Ueberraschung die graphische Darstellung
der Göttinger und Waltershauser Beobachtungen (jene schwarz, diese
roth) nach gleichem Maassstabe gezeichnet in dem anliegenden Blatt,
\ untere
Hälfte, betrachten. Die grossen schnell wechselnden Anomalien erkennt man
alle wieder und selbst an den meisten kleinern findet man die kenntliche Spur.
Ja ich halte für wahrscheinlich, dass die Harmonie noch frappanter ausfallen
würde, wenn die Waltershauser Beobachtungen in den kritischen Stunden
auch anstatt von 10 zu 10 Min. (wo sich kleinere Krausheiten verwischen)
von 5 zu 5 Minuten gemacht wären. Ich habe H[errn] \textsc{Sartorius} aufgefordert
mir noch die Resultate für jede einzelne Minute, die vorhanden sind, anstatt
der extrahirten Mittel, zu schicken, und hoffe, dass sich dann auch die Spur
der \textls[120]{hier mit entschiedenster Gewissheit} den 5. Mai Morgens \(8^{\mathrm{h}}\text{—}8^{\mathrm{h}}\,20'\)
bemerkten Einsenkung finden wird. Ich bemerke nur noch, dass die Göttinger
Zahlen \textls[120]{nicht} nach Mitteln aus je 5 Werthen, sondern direkt nach den \textls[120]{einzelnen}
vorhandenen Minuten zuerst in eine Zeichnung mit 5mahl grösserem
Maassstabe, und danach nach dem Augenmaasse verjüngt (in die correspondirenden
Quadrate) eingetragen sind.

Zur Vergleichung habe ich in der oberen Hälfte des Blattes nun auch
noch die hiesigen Beobachtungen vom 21. 22. März nach \textls[120]{demselben} Maassstabe
gezeichnet und darunter die mir von Ihnen mitgetheilten Berliner Zahlen,
ohne jedoch letztere Punkte durch Linien zu verbinden, wobei zu viel Willkührlichkeit
sich hätte einmischen müssen.

Ich glaube, dass durch die erwähnten Thatsachen sich ganz unzweifelbar
\clearpage\SourceLeaf{95}\HistoricalHead{90}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent herausstellt, dass nicht bloss die grösseren Ausschweifungen, sondern selbst die
kleineren und in kurzen Fristen wechselnden Fluctuationen \textls[120]{nicht} local, sondern
durch Kräfte, welche bis in sehr grosse Entfernungen hinaus wirken,
hervorgebracht sind, und das Interesse für die gleichzeitig an vielen Orten
anzustellenden Beobachtungen wird mithin umsomehr gesteigert. Am 21. u.
22. Juni soll hier wieder fleissig beobachtet werden, obwohl ich dabei den
Abgang des H[errn] Dr. \textsc{Weber} schmerzlich vermissen werde. H[err] \textsc{Listing}
wird wahrscheinlich diesmal noch theilnehmen können; auch ein anderer Zuhörer
von mir hat sich bisher einzuüben versucht. H[err] Hofr. \textsc{Harding} hat
solches aber noch zu sehr versäumt, um diesmal schon auf seinen Beistand
zählen zu können.

Unsre grosse galvanische Kette ist seit 6 Wochen wieder ganz in Ordnung,
\textsc{Schumacher} hat sie noch spielen sehen. Eine daneben gehängte Glasglocke
tönen zu machen, einen daneben gestellten auf etwas schmaler Basis
stehenden Körper umzuwerfen, einen Wecker auszulösen u. dergl., ist ganz
leicht.
\ Der Multiplicator hat 200 Umwindungen, und die ganze Drahtlänge
der Kette wird gegen 9000 pariser Fuss sein. Dennoch ist die Wirkung
noch zu stark für alphabetische Telegraphie, selbst wenn man nur Ein Plattenpaar
wie 1 pr[eussischer] Thaler gross und \textls[120]{reines Brunnenwasser} nimmt,
was anfangs Bewunderung erregt, aber doch ganz in der Ordnung ist.

Eine recht accurate Wiederholung der Intensitätsbestimmung hoffe ich
nun bald vornehmen zu können. Ich muss dann nur einmal anhaltend 4—5 Tage
ganz dabei bleiben können, und leider ist meine Zeit durch mancherlei
Geschäfte sehr zersplittert.

Die Stäbe, in Uslar bestellt, sind nunmehr alle fertig, obwohl noch nicht
hier und noch nicht gehärtet. Die 8 grossen (jeder à 25 {℔}) sind aber hier
und schon gehärtet und gestrichen. Zusammengesetzt werden sie ein schönes
Streichmittel bilden.

Herrn \textsc{von Humboldt} bitte ich unter meiner gehorsamsten Empfehlung
die graphische Darstellung mitzutheilen, wobei ich nur zu entschuldigen bitte,
dass sie nicht schön ist. Ich hatte sie zunächst bloss für meinen eigenen Gebrauch
gezeichnet, glaubte aber, dass es Ihnen interessant sein würde, davon
\clearpage\SourceLeaf{96}\HistoricalHead{91}{R}{GAUSS AN ENCKE.}\HistoricalFoot{}{12\textsuperscript{*}}
\noindent Kenntniss zu nehmen, und die Zeit fehlte, um eine saubere Zeichnung anzufertigen.
Finden Sie es angemessen, so können Sie auch der K. Akademie
von dem Inhalt dieses Briefes, was Sie wollen, communiciren.

\textsc{Schumacher} zeigt mir an, dass \textsc{Oerstedt} die Absicht habe, im Laufe des
Sommers, vielleicht in Gesellschaft von \textsc{Hansteen} auch hieher zu kommen.
\textsc{Schumacher} hat hier für sich einstweilen einen Apparat wie der kleinere
(mit 1 {℔}diger Nadel) bestellt; ein anderer von \textls[120]{derselben} Dimension wie
der hiesige grosse ist vor einigen Tagen für Leipzig fertig geworden, und bereits
dahin abgeschickt. Wenn ich H[errn] \textsc{Weber} recht verstanden habe, ist
auch einer für Dresden bestellt.

Ich muss in Beziehung auf die Zeichnungen noch bemerken, dass sie
überall nur nach der nominellen Zeit (Uhrzeit) gemacht sind. In Göttingen
war dies auf ein Paar Secunden genau mittlere Zeit; in Waltershausen war
die Uhr etwa 1—2 Minuten voraus, was mit dem Meridianunterschied zusammen
eine Verschiebung von etwa 3—4 Minuten nöthig machen würde, um die
dortigen Beobachtungen den Göttinger gleichzeitig zu machen. Mir deucht,
dass man dieses selbst in der Zeichnung an den hervortretenden Stellen wieder
erkennt. Ich möchte behaupten, dass
\begin{list}{}{\setlength{\leftmargin}{\parindent}\setlength{\rightmargin}{0pt}\setlength{\topsep}{0pt}\setlength{\partopsep}{0pt}}
\item[] wenn in Waltershausen an einem eben so feinen Apparat beobachtet
wäre, wie der hiesige ist (an dem dortigen entspricht 1 Scalentheil oder
Millimeter \(52''\,5\), also \(\frac{5}{2}\)mal so viel wie hier), und die Aufzeichnungen in
den letzten 6 Stunden von Minute zu Minute gemacht wären, man daraus
den Meridianunterschied bis auf einen \textls[120]{kleinen Bruchtheil einer Minute}
würde ableiten können, vorausgesetzt, dass die dabei thätigen
Kräfte den hiebei in Frage kommenden Raum in unmerklicher Zeit
durchdringen.
\end{list}
\noindent\hspace*{\parindent}Ob diese Voraussetzung wahr ist oder nicht, ist freilich noch unbekannt;
allein ich lebe der Hoffnung, dass wenn vielleicht in nicht langer Zeit ähnliche
Etablissements wie das hiesige in Altona, Copenhagen, Christiania, Berlin
und Russland (vielleicht auch Nord-Amerika) bestehen, wir über diese transcendent-interessante
Frage bald ins Reine kommen werden.

Erhalten Sie Ihr freundschaftliches Andenken
\begin{flushright}Ihrem treu ergebenen\end{flushright}
\noindent\hspace*{\parindent}Göttingen, 14. Juni 1834.\hfill C. F. \textsc{Gauss}.\hspace*{3em}
\clearpage\SourceLeaf{97a}\HistoricalHead{92}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent\hspace*{\parindent}P. S. Damit Sie mich nicht missverstehen, muss ich noch eine Bemerkung
beifügen. Ich erwarte gar nicht, dass die Waltershauser Beobachtungen,
wären sie ebenso detaillirt wie die hiesigen, genau die Copie von letzteren
darbieten würden, sondern finde vielmehr sehr natürlich, wenn die Wirkungen,
je entfernter vom eigentlichen Heerd (den wir doch der Wahrscheinlichkeit
nach weit im Norden von Göttingen zu suchen haben) sich desto mehr verflachen.
Die Zukunft wird uns darüber schon Licht geben.
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{97b}\HistoricalHead{92}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[12.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 8. August 1834.\end{center}
\noindent\hspace*{\parindent}Beigehend übersende ich Ihnen, mein theuerster Freund, die am 6. und
7. d. hier gemachten Magnetischen Beobachtungen, die für sich selbst sprechen
werden, und von denen Sie beliebigen Gebrauch machen können. Mir selbst
hat mein leider noch fortdauerndes Uebelbefinden eine unmittelbare Theilnahme
diesmahl nicht erlaubt, ich habe mich darauf beschränkt, zuweilen einen kleinen
Satz genau gleichzeitig correspondirender Beobachtungen in der Sternwarte
mit der 25 pfündigen Nadel zu machen, welche, so wie ähnliche an früheren
Tagen, eine höchst merkwürdige Harmonie zeigen und beweisen, dass auch
die kleinen Sprünge innerhalb weniger Minuten, die uns früher öfters beunruhigt
haben, durchaus reell sind, obwohl erst künftig Vergleichung mit
scharfen entferntern Beobachtungen ausweisen wird, ob auch diese \textls[120]{sehr weit}
entlegene Ursachen haben. Jedenfalls sind die Intervalle von 5 zu 5 Minuten
keinesweges zu enge, sondern, zu Zeiten starker oder sprudelnder Anomalien
eher noch zu gross. Allein ohne ein sehr zahlreiches Personal würde es nicht
wohl thunlich sein, 44 Stunden hindurch jede Minute aufzuzeichnen, allein
wenn die scharfen Apparate erst noch mehr verbreitet sein werden, möchte
es nützlich sein, zuweilen solche correspondirende Beobachtungen mit sehr
engen Intervallen für eine kleine Anzahl von Stunden zu verabreden. Wir
haben hier schon zuweilen solche Aufzeichnungen gleichzeitig an beiden Apparaten,
5 bis 6 Resultate in der Minute, gemacht; versuchsweise sogar einmal
\textls[120]{dadurch} die Uhren verglichen, was sich hinterdrein auf 12 Sekunden richtig
fand. Ich bin geneigt zu glauben, dass durch die Erscheinung am 7. August
\clearpage\SourceLeaf{98a}\HistoricalHead{93}{R}{GAUSS AN ENCKE.}
\noindent \(7\frac{3}{4}\) Uhr Abends der Längenunterschied zwischen Göttingen und anderen Orten
wohl viel genauer als durch Monds oder Trabanten Finsternisse bestimmt
werden könnte. \textsc{Webers} Aufzeichnungen für \(7^{\mathrm{h}}\,40'\) gaben immer für jede
Schwingungsdauer \((20'')\) zwei Scalentheile Wachsthum.

Alle hiesigen Theilnehmer erwarten nun mit Verlangen die correspondirenden
Beobachtungen, besonders von Ihnen. Der Leipziger Apparat scheint
am 22. Junius noch nicht hinlänglich gegen den Luftzug geschützt gewesen
zu sein, hoffentlich diesmal besser. \textsc{Sartorius} und \textsc{Listing} werden in München
beobachtet haben. \mbox{. . . . . . . . . . . . . . . . . . . . .}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{98b}\HistoricalHead{93}{R}{GAUSS AN ENCKE.}
\begin{center}[13.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 14. September 1834.\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Es sind schon mehreremale durch meinen Sohn und Dr. \textsc{Goldschmidt}
gleichzeitige Beobachtungen in der Sternwarte und dem M[agnetischen] O[bservatorium]
gemacht, die eine bewundernswürdige Uebereinstimmung geben,
selbst in den Zehnteln der Scalentheile. Versuchsweise wurden dadurch einmahl
die Uhren verglichen, und obwohl durchaus keine grösseren Anomalien
der magn[etischen] Decl[ination] dabei Statt gefunden hatten, fand sich doch
das Resultat bei hinterdrein gemachter Vergleichung durch den Chronometer
auf wenige Zeitsecunden richtig. Also eine neue Methode der Längenbestimmung.

Es sind hier bereits einige Versuche mit den Beobachtungen gemacht,
wo ein 4 {℔}diger Stab durch ein kleines an einem Ende aufgelegtes Gewicht
horizontal gemacht wurde und nachher, nach Umkehrung der Pole, am andern
Ende. Also die \textsc{Coulombsche} Methode, unter Anwendung des Princips, die
Horizontalstellung durch Spiegel, Scale und Fernrohr zu ermitteln.

Das Fernrohr in der oberen Etage, die Scale an der Decke. Eine vollständige
Beschreibung würde für einen Brief zu weitläuftig sein, und die Entwicklung
mehrerer dabei zu berücksichtigenden Momente erfordern. Aber
einige Idee wird umstehende Figur geben. Dieser Versuch ist gar nicht in
der Absicht gemacht, die Inclination selbst zu bestimmen, da das Local im
phys. Cabinet dazu gar nicht taugt, indem Eisen und andere Magnetstäbe in
\clearpage\SourceLeaf{99a}\HistoricalHead{94}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent der Nähe waren, daher ich auch das Resultat noch gar nicht berechnet habe,
\par\noindent\begin{minipage}[t]{.29\linewidth}\vspace{0pt}\centering
\GaussFigure{o-014}{\begin{tikzpicture}[x=.002in,y=-.002in,line width=.7pt,line cap=round,line join=round]
\draw (35,210)--(675,218);
\draw (213,213)--(365,215)--(365,228)--(212,227)--cycle;
\fill (212,227)--(366,228)--(365,239)--(362,243)--(359,246)
 --(354,244)--(349,241)--(340,241)--(336,243)--(329,242)
 --(324,244)--(319,242)--(313,243)--(308,241)--(302,242)
 --(296,240)--(291,242)--(286,241)--(280,240)--(275,242)
 --(269,239)--(265,241)--(260,240)--(255,239)--(249,240)
 --(244,238)--(239,239)--(233,238)--(228,239)--(223,237)
 --(217,239)--(214,236)--cycle;
\draw (475,195)--(536,79)--(564,92)--(501,209)--cycle;
\draw (543,82)--(575,24)--(587,29)--(555,88);
\draw (482,227)--(477,241);
\draw (470,249)--(466,263);
\draw (458,269)--(452,283);
\draw (447,290)--(442,303);
\draw (437,310)--(430,324);
\draw (427,331)--(421,346);
\draw (417,350)--(413,362);
\draw (406,369)--(401,377);
\draw (239,531)--(90,806)--(139,806)--(270,531);
\draw (340,532)--(336,805)--(384,808)--(390,532);
\draw (454,532)--(576,809)--(625,810)--(480,533);
\draw (165,474)--(559,475)--(557,532)--(165,530)--cycle;
\draw (270,473)--(358,310)--(450,473);
\draw (297,470)--(360,335)--(425,469);
\draw (360,337)--(360,466);
\draw[fill=white] (306,467)--(418,470)--(418,491)--(308,489)--cycle;
\end{tikzpicture}}

\end{minipage}\hfill\begin{minipage}[t]{.67\linewidth}\vspace{0pt}
\noindent sondern bloss zunächst zu prüfen, wie genau auf
diese Weise die Einstellung beobachtet werden
kann. Dieser Versuch ist sehr befriedigend ausgefallen;
man wird gewiss die Entfernung der
beiden Auflagestellen auf weniger als \(\frac{1}{1000}\) bestimmen
können. Ich bin daher überzeugt, dass
durch diese Methode die Inclination genauer als
mit irgend einem Inclinatorium bestimmt werden
kann, und in Zukunft werden wir gewiss diese
Operation im M[agnetischen] O[bservatorium] ausführen.
Wenn H[err] v[on] \textsc{H[umboldt]} behauptet,
\textsc{Biot} habe die Methode unbrauchbar gefunden,
\end{minipage}\par\noindent
so vermuthe ich, dass jener solche mit einer anderen Methode verwechselt
hat, denn \textsc{Biot} selbst urtheilt schon in seiner Physik\ III, p. 35, dass sie
die genaueste von allen sei. Hätte aber \textsc{Biot} ein anderes Urtheil später ausgesprochen,
so würde ich vorerst daraus weiter nichts schliessen, als dass er
ein schlechter Beobachter sein müsse. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{99b}\HistoricalHead{94}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[14.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 13. Oktober 1834.\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Wenn Sie die 4 Suiten zeichnen, was auf dem carrirten Papier sehr schnell
geht, werden Sie bemerken, dass der Gang an allen vier Orten derselbe ist,
ohne eine erhebliche Störung. Inzwischen bemerkt man doch einige obwohl
sehr kleine Störungen, die umso interessanter sind, da bei denselben die
Gleichheit an allen vier Orten und mit Rücksicht auf den Meridianunterschied
unverkennbar ist. Besonders die kleine Vertiefung in der Nacht, die für
Göttingen etwa \(2^{\mathrm h}\,50'\), für Braunschweig \(2^{\mathrm h}\,52\frac{1}{2}'\), für Leipzig \(3^{\mathrm h}\,0'\) und Berlin
\(3^{\mathrm h}\,5'\) eingetreten ist; auch das gleichzeitige steile Herabgehen am ersten Vormittage
um \(11^{\mathrm h}\) ist frappant. Endlich hat meine Aufmerksamkeit erregt die
\clearpage\SourceLeaf{100}\HistoricalHead{95}{R}{GAUSS AN ENCKE.}
\noindent Ausschweifung an demselben Vormittag \(8^{\mathrm h}\,40'\) im M[agnetischen] O[bservatorium],
wobei ich gerade correspondirend beobachtete und bewundernswürdig
genau dieselbe Figur erhielt; die Figur in Berlin ist ziemlich ähnlich, während
in Leipzig sich nur eine schwache Andeutung zeigt.

Auf Einladung von \textsc{Weber} hat mein Sohn in mehreren verabredeten
Stunden am 1. u. 2. Oktober beobachtet; hier war das Glück günstiger. Besonders
am 1. Oktober Abends \(8\text{---}10^{\mathrm h}\) waren überaus grosse Anomalien, die
ich in der Sternwarte ganz übereinstimmend hatte. \textsc{Weber} wird wahrscheinlich
in diesen Tagen zurückkommen und die Leipziger Beobachtungen mitbringen,
auf die ich sehr neugierig bin.

Die Beobachtungen vom 23. 24. September zeigen aufs neue wie nothwendig
und wichtig es ist, in kleinen Zeitintervallen zu beobachten. Da jedoch
besonders an den Orten, wo nicht zahlreiche Gehilfen sind, solche Beobachtungen
44 Stunden, und 8mahl im Jahre zu machen, gar zu ermüdend
ist, so ist es wohl am besten, künftig eine andere Terminbestimmung zu
machen, und die bisherigen ganz fahren zu lassen. Ohnehin können die mit
\textsc{Gambeyschen} Apparaten und in grossen Zeitintervallen gemachten, für unsere
Zwecke als ziemlich unnütz betrachtet werden. Ich dächte 24 Stunden und
6mahl im Jahre wäre genug, und würden gewiss, wenn auch nicht jedesmal
doch oft genug, interessante Erscheinungen zu erwarten sein. Nach allen bisherigen
Erfahrungen kommen grosse Anomalien mehr bei Nacht vor; um also
solche nicht zu zerschneiden, würde am rathsamsten sein, von einem Mittag
bis zum folgenden zu beobachten; ausserdem hat dies den Vortheil, dass das
beschwerliche Beleuchtungs Arrangement nur einmahl getroffen zu werden
braucht. Sobald \textsc{Weber} zurück ist, werden wir das Nöthige deshalb concertiren,
und Ihnen anzeigen. Auch Prof. \textsc{Rosenberger} wünscht in Halle Theil
zu nehmen, und wird in Kurzem hier kommen, um die Beobachtungsart
einzulernen.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Durch einen dichten Kasten hat meine 25 pfündige Nadel noch bedeutend
gewonnen. Ich werde bald scharfe Bestimmungen zur Ausmittlung des Temperatureinflusses
machen. Einen Multiplicator für die grosse Nadel von 250---300 Umwindungen lasse ich jetzt anfertigen. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ \raisebox{.6ex}{.}}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{101}\HistoricalHead{96}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[15.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 4. December 1834.\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Einer der früheren Apparate von 1832 (einpfündige Nadel) ist jetzt im
Phys. Kabinet aufgestellt, nebst dem Multiplicator von 68 Windungen, 300
Fuss Drahtlänge. Der Apparat im M[agnetischen] O[bservatorium] hat einen
Multiplicator von 200 Windungen, 1100 Fuss Drahtlänge. Seit Julius habe
ich in der Sternwarte eine \textls[120]{25pfündige} Nadel aufgehängt, woran die Beobb.
eine bewundernswürdige Harmonie geben; seit 6 Wochen hat auch diese Nadel
ihren Multiplicator von 270 Windungen, 2700 Fuss Drahtlänge. Alle drei Apparate
sind in Einer galvanischen Kette verbunden; ganze Drahtlänge die Multiplicatoren
mitgerechnet 11000---12000 Fuss. Die Versuche damit öffnen ein
ganz neues Feld zu Resultaten in scharfen quantitativen Verhältnissen. Die
Unmessbarkeit der Zeit, in der der Strom durchlaufen wird, ist bereits oft
constatirt; wir vergleichen die Uhren dadurch auf einen kleinen Bruch der
Secunde genau. Die Stärke des Stroms ist an allen Stellen dieselbe, ein
höchst wichtiges Resultat, dessen Zulässigkeit \textls[120]{während Regens} jedoch erst
noch geprüft werden wird. Am allerinteressantesten sind mir die Inductionsversuche,
wozu eine Rolle mit 1026 Drahtumwindungen da ist (die ich vielleicht
voriges Jahr Ihnen schon gezeigt habe). Ein Wechsel von
\par\nopagebreak\begin{center}
\GaussFigure{o-015}{\begin{tikzpicture}[x=.0095in,y=-.0095in,line width=.65pt]
\draw (90,22)--(50,22)--(50,44)--(90,44) (110,22)--(158,22)--(158,44)--(110,44);
\draw (90,10) rectangle (110,58);
\draw (278,23) rectangle (386,45);
\draw (423,11) rectangle (443,60);
\draw (50,104) rectangle (158,126);
\draw (191,94) rectangle (210,142);
\draw (315,105)--(278,105)--(278,127)--(315,127) (335,105)--(386,105)--(386,127)--(335,127);
\draw (315,95) rectangle (335,143);
\foreach \a/\b in {90/10,423/11,191/94,315/95}{
  \begin{scope}[shift={(\a,\b)}]
  \clip (1,1) rectangle (19,47);
  \draw[line width=.3pt]
  (0,4)--(3,1) (6,4)--(9,1) (12,4)--(15,1) (18,4)--(21,1)
  (2,8)--(5,5) (8,8)--(11,5) (14,8)--(17,5)
  (0,12)--(3,9) (6,12)--(9,9) (12,12)--(15,9) (18,12)--(21,9)
  (2,16)--(5,13) (8,16)--(11,13) (14,16)--(17,13)
  (0,20)--(3,17) (6,20)--(9,17) (12,20)--(15,17) (18,20)--(21,17)
  (2,24)--(5,21) (8,24)--(11,21) (14,24)--(17,21)
  (0,28)--(3,25) (6,28)--(9,25) (12,28)--(15,25) (18,28)--(21,25)
  (2,32)--(5,29) (8,32)--(11,29) (14,32)--(17,29)
  (0,36)--(3,33) (6,36)--(9,33) (12,36)--(15,33) (18,36)--(21,33)
  (2,40)--(5,37) (8,40)--(11,37) (14,40)--(17,37)
  (0,44)--(3,41) (6,44)--(9,41) (12,44)--(15,41) (18,44)--(21,41)
  (2,48)--(5,45) (8,48)--(11,45) (14,48)--(17,45);
  \end{scope}}
\foreach \a/\b/\c in {86/5/A,115/5/B,49/51/S,160/51/N,421/5/A,447/5/B,278/51/S,390/51/N,49/133/S,161/133/N,190/149/B,213/149/A,277/134/S,389/134/N,313/150/B,339/150/A}
  \node[inner sep=0pt,font=\small\itshape] at (\a,\b) {\c};
\node[font=\small\itshape] at (220,36) {durch};
\node[anchor=west,inner sep=0pt] at (-31,77) {dann};
\node[font=\small\itshape] at (242,119) {bis zu};
\end{tikzpicture}}
\end{center}
\noindent den man in \(1''\) bis \(2''\) machen kann, bringt einen galvanischen Strom in die mit
den Enden des Rollendrahtes verbundene Kette, der, wenn er durch die \textls[120]{ganze}
Kette geht, eine Bewegung von 11 Scalentheilen hervorbringt; und da mit
dem Commutator (alias Gyrotrop) die entgegengesetzte Bewegung der Rolle \textls[120]{zu}
\textls[120]{gleichem} Strom verwandt werden kann, so bringt man in kurzer Zeit die
\clearpage\SourceLeaf{102a}\HistoricalHead{97}{R}{GAUSS AN GERLING UND OLBERS.}
\noindent ganze Scale aus dem Felde. Am Apparat der 4 pf. Nadel des\linebreak M[agnetischen]
O[bservatoriums] beträgt die Wirkung desselben Manövers \(2\frac{1}{2}\)mahl so viel.
Diese Versuche, womit ich jetzt beschäftigt bin, sind um so interessanter, da
sie sehr scharfe Resultate zu geben fähig sind, was bei rein galvanischen,
wegen der Veränderlichkeit der electromotorischen Kraft und des Widerstandes
nur bedingungsweise der Fall ist. Doch habe ich auch in Beziehung auf
letztere schon überaus interessante Resultate gefunden. Ein Commutator von
einer anderen Einrichtung ist jetzt bei \textsc{Meierstein} in Bestellung gegeben und
wird in Kürze fertig sein. Mit diesen und einigen andern Abänderungen
hoffe ich binnen Einer Secunde \textls[120]{zwei vollständige} Wechsel machen und
dadurch die betreffenden Zahlen mit äusserster Schärfe bestimmen zu können.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{102b}\HistoricalHead{97}{R}{GAUSS AN GERLING UND OLBERS.}\HistoricalFoot{XI1.}{13}
\begin{center}[16.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad [Göttingen, Februar 1835].\end{center}
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II, 2, S. 617.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\ .\ Ueber das, was seit Juli 1834 hier Neues hinzugekommen, werde
ich vielleicht bald eine Notiz in den G. A.\, geben.
\ Die 25pfündige Nadel in
der Sternwarte, mit ihrem Multiplicator von 270 Windungen unter 2700 Fuss
Drahtlänge, in der grossen bis zum phys. Cabinet gehenden Kette, worin der
Strom eine Drahtlänge von fast \(\frac{1}{2}\) Meile zu durchlaufen hat, bietet zu vielen
interessanten Versuchen Gelegenheit, die noch auf lange Zeit Beschäftigung
geben, und noch umfassendere geben könnten, wenn die Geldmittel nicht so
beschränkt wären! Ein Versuch gehört aber zu den schönsten, die in diesem
Fach je gemacht sind, und wird wohl den meisten Naturforschern sehr überraschend
sein, obwohl ich nicht durch Zufall, sondern durch Prämeditation
darauf gekommen bin und des Erfolgs schon gewiss war, noch ehe ich ihn
gemacht hatte. Es ist folgender:

Wenn die 25 {℔} Nadel in beträchtliche Schwingungen gesetzt wird, z. B.
so grosse, wie der Kasten verstattet, etwa \(27^0\), so können dabei die Nadeln im
\clearpage\SourceLeaf{103}\HistoricalHead{98}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent m[agnetischen] O[bservatorium] und im phys. C[abinet] vollkommen in Ruhe sein
und bleiben darin, wenn die Kette nicht geschlossen ist oder eine der Nadeln
davon abgesperrt ist. Ist oder wird aber die Kette geschlossen, so dass die
Multiplicatoren im magn[etischen] Obs[ervatorium] und im Ph[ysicalischen]
C[abinet] mit darin sind, so fangen diese beiden Nadeln augenblicklich an
mitzuschwingen. Aber am merkwürdigsten ist die Art der Schwingungen.
Die natürliche Schwingungsdauer der Nadeln ist
\begin{center}\begin{tabular}{r@{\ }l@{\ }r}
25 {℔}&in der Sternwarte\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .&\(42''{,}3\)\\
4 {℔}&im m[agnetischen] O[bservatorium]\ .\quad .\quad .&\(20{,}5\)\\
1 {℔}&im ph[ysikalischen] C[abinet]\quad .\quad .\quad .\quad .&\(13{,}8\)
\end{tabular}\end{center}
\noindent so dass z. B. für die Nadel im m[agnetischen] O[bservatorium] die Stellung auf
der Scale in jedem Augenblick \(t\) durch die Formel
\[
A+R\cos\left(\tfrac{t-T}{20''{,}5}\cdot180^0\right)
\]
\noindent ausgedrückt wird, wenn \(A\) die Stellung der Nadel in Ruhe, \(R\) die an sich
willkürliche halbe Schwingungsgrösse, \(T\) eine Epoche bedeutet, wo die Nadelstellung
im Maximum war. Allein wenn die sympathetischen Schwingungen
eintreten, so sind diese, allgemein zu reden, immer gemischte, nemlich eine
natürliche von willkürlicher und eine inducirte von bestimmter Grösse, z. B.
unter obigen Voraussetzungen die Formel
\[
A+R\cos\left(\tfrac{t-T}{20''{,}5}\cdot180^0\right)+r\cos\left(\tfrac{t-T'}{42''{,}3}\cdot180^0\right).
\]
\par\noindent\hspace*{\parindent}Dieses \(r\) ist dem Schwingungsbogen der grossen Nadel proportional und,
wenn dieser am grössten ist, etwa \(=20\) Scalentheile. Fast noch merkwürdiger
ist der a priori vorausgesehene und in der Erfahrung auf das Vollkommenste
bestätigte Umstand, dass die inducirten Schwingungen, welche mit
den inducirenden von gleicher Dauer sind, mit diesen nicht gleichen Anfang
haben, sondern eine halbe Schwingungsdauer (das Bogenargument \(90^0\)) davon
abstehen. Die gezeichneten Figuren sehen allerliebst aus, und ich habe es
in meiner Gewalt, das \(R\) oder die natürliche Schwingung unmerklich zu
machen, wo dann die Nadel also rein eine ihr nicht natürliche Schwingung
zu machen gezwungen ist; sobald die Kette geöffnet wird, nimmt die Nadel
sogleich wieder ihre natürliche Schwingung allein an.
\clearpage\SourceLeaf{104}\HistoricalHead{99}{R}{GAUSS AN OLBERS.}\HistoricalFoot{}{13\textsuperscript{*}}
\noindent\hspace*{\parindent}Ganz ähnliche Erscheinungen im phys. C[abinet], nur dass aus den Statt
habenden Grössenverhältnissen das \(r\) kleiner wird als im m[agnetischen] O[bservatorium].

Am allermerkwürdigsten aber ist der gleichfalls genau vorausgesehene
Fall, wo in der Kette eine zweite Nadel ist, deren natürliche Schwingungsdauer
der der grossen gleich ist. Ich hatte dies nicht sofort realisiren können,
aber jetzt ist dies auch geschehen, genau mit dem erwarteten Erfolg. Im
phys. C[abinet] wurde die Nadel, wie man es nennt, astatisch gemacht,
d. i. zwei Nadeln mit entgegengesetzten Polen verbunden, wovon die eine
etwas weniges stärker ist als die andere. Auf diese wirkt der
\par\noindent\begin{minipage}[t]{.78\linewidth}
Erdmagnetismus schwächer, daher längere Schwingungsdauer,
während der Multiplicator nicht bloss ebenso stark wie vorher,
sondern noch fast 50 p[ro]c[ent] stärker einwirkt. So wurde
die Schwingungsdauer dieser Doppelnadel auch genau auf \(42''{,}3\)
gebracht. Der Erfolg ist, dass für den Augenblick, wo die
Kette geschlossen wird, indem die 25 {℔}dige schon vorher
schwang, die im ph[ysikalischen] C[abinet] sofort auch anfängt
\end{minipage}\hfill\begin{minipage}[t]{.19\linewidth}\vspace{0pt}\centering
\GaussFigure{o-016}{\begin{tikzpicture}[x=.0065in,y=-.0065in,line width=.65pt]
\draw (69,0)--(69,65);
\draw (12,65) rectangle (125,85);
\draw (65,85)--(65,138) (69,85)--(69,138);
\draw (12,138) rectangle (125,158);
\node[font=\small\itshape,inner sep=0pt] at (16,45) {N};
\node[font=\small\itshape,inner sep=0pt] at (122,45) {S};
\node[font=\small\itshape,inner sep=0pt] at (12,175) {S};
\node[font=\small\itshape,inner sep=0pt] at (124,175) {N};
\end{tikzpicture}}\end{minipage}
\par\noindent zu schwingen, und diese Schwingungen, anfangs mässig, nahmen beständig an
Grösse zu, so dass sie nach \(\frac{1}{2}\) Stunde auf 300 angewachsen waren. Hier sind
nun aber die Elongationen mit denen der grossen Nadel \textls[120]{gleichzeitig}, obwohl
nach Lage der Umstände entweder gleichnamig (d. i. Maximum mit
Maximum) oder ungleichnamig (Maximum mit Minimum). Das ganze Phänomen
ist eine Art von Abspiegelung dessen, was im Sonnensystem vorgeht,
nämlich der periodischen Störungen im ersten Fall, der Säcularstörungen im
zweiten, nur haben sie den Vorzug, dass, während wir bei den Planetenstörungen
bloss müssige Zuschauer sind, wir hier die \textls[120]{eben so scharf} oder zum
Theil \textls[120]{noch viel schärfer} zu messenden Wirkungen selbst nach Gefallen
hervorbringen. Ueberhaupt ist die Schärfe in allen diesen Dingen bewundernswürdig.
Wir vergleichen z. B. durch derartige Manövers die Uhren in der
Sternwarte, dem m[agnetischen] O[bservatorium] und ph[ysicalischen] C[abinet]
jeden Augenblick auf \(0''{,}1\) genau, und ich bin vollkommen überzeugt, dass
wir auf dieselbe Art eben so sicher die Uhren in Göttingen und Bremen ohne
Zwischenstation direkt vergleichen könnten, wenn nur jemand das Geld dazu
hergeben wollte, eine \(\frac{1}{2}\) fingersdicke Kette von Kupferdraht von Göttingen
\clearpage\SourceLeaf{105a}\HistoricalHead{100}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent nach Bremen zu führen. Vielleicht kann ich in Zukunft die Gleise von
Eisenbahnen zu analogen Zwecken benutzen.

Ich muss noch bemerken, dass freilich genau betrachtet, ebensogut die
Schwingungen der zweiten oder dritten Nadel, Schwingungen in den beiden
anderen erzeugen müssen; allein ich habe durch die Rechnung gefunden, dass
solche \textls[120]{unmerklich} sind, was auch die Versuche bestätigen. Vor der Hand,
d. i. so lange man sich nicht auch Nadeln von ähnlicher Kraft, wie meine
25 {℔}dige, oder stärkere verschafft, wird also dieser interessante Versuch der
sympathetischen Schwingungen in grosser Ferne anderwerts nicht nachgemacht
werden können. Ein paar solcher 25 {℔}diger Nadeln kommen übrigens
nach Copenhagen. Hier bleiben vorerst noch 12 oder 14. Eine etwas beträchtliche
Zahl muss man nothwendig besitzen, um in ihnen durch wiederholte
gegenseitige Verstärkung ihre volle Kraft hervorzurufen. \mbox{.\ .\ .\ .\ .\ .\ .\ .}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{105b}\HistoricalHead{100}{L}{PHYSIK. BRIEFWECHSEL.}
\GaussNewcommand{\HistoricalCurrencyLSeventeen}{%
\GaussFigure{o-017}{
}%
}

\begin{center}[17.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 6. August 1835.\end{center}
\begin{center}\begin{minipage}{.82\linewidth}\centering\hrule\vspace{3pt}
\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, S. 411.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Darf ich aber Ihnen vertraulich sagen, was mir selbst bei meinen Arbeiten
die meiste Satisfaction giebt, so sind es viel mehr die \textls[120]{theoretischen}
Eroberungen im Gebiet des Electromagnetismus, als die in dem des \textls[120]{reinen}
Magnetismus. In andern äussern Verhältnissen als die meinigen sind, liessen
sich wahrscheinlich auch für die Societät wichtige und in Augen des grossen
Haufens glänzende praktische Anwendungen daran knüpfen. Bei einem Budget
von 150 \HistoricalCurrencyLSeventeen\ jährlich für Sternwarte und magnetisches Observatorium zusammen
(dies nur im engsten Vertrauen für Sie) lassen sich freilich wahrhaft
grossartige Versuche nicht anstellen. Könnte man darauf aber Tausende von
Thalern wenden, so glaube ich, dass z. B. die Electromagnetische Telegraphie
zu einer Vollkommenheit und zu einem Maasstabe gebracht werden könnte,
vor der die Phantasie fast erschrickt. Der Kaiser von Russland könnte seine
Befehle ohne Zwischenstation in derselben Minute von Petersburg nach Odessa,
ja vielleicht nach Kiachta geben, wenn nur der Kupferdraht von gehöriger
\clearpage\SourceLeaf{106a}\HistoricalHead{101}{R}{GAUSS AN SCHUMACHER UND GERLING.}
\noindent (im Voraus \textls[120]{scharf} zu bestimmender) Stärke \textls[120]{gesichert} hingeführt, und an
beiden Endpunkten mächtige Apparate und gut eingeübte Personen wären.
Ich halte es nicht für unmöglich, eine Maschinerie anzugeben, wodurch eine
Depesche fast so mechanisch abgespielt würde, wie ein Glockenspiel ein Musikstück
abspielt, das einmal auf eine Walze gesetzt ist. Aber bis eine solche
Maschinerie allmählig zur Vollkommenheit gebracht würde, müssten natürlich
erst viele kostspielige Versuche gemacht werden, die freilich z. B. für
das K[önigreich] Hannover keinen Zweck haben. Um eine solche Kette in
\textls[120]{Einem} Schlage bis zu den \textls[120]{Antipoden} zu haben, wäre für 100 Millionen
Thaler Kupferdraht vollkommen zureichend, für eine halb so grosse Distanz
nur \(\frac{1}{4}\) so viel, und so im Verhältniss des \textls[120]{Quadrats} der Strecke. Vergleichen
Sie dazu eine Andeutung, die ich in meinem Aufsatz\, gegeben habe.

Dass wenigstens das erste ABC leicht zu lernen ist, können Sie daraus
abnehmen, dass neulich meine Tochter mehrere Buchstaben sogleich ohne
allen Unterricht sicher gelesen hat.

Auf ein ganz neues Verfahren die Zeichen durch Induction zu geben,
bin ich vor einigen Wochen gekommen, was sich in der Ausführung als ganz
vortrefflich bewährt, wenn gleich zur höchsten Vollkommenheit erst ganz
andere Apparate und gehörig eingeübte Personen erforderlich sind. Erst
wenn unter \textls[120]{solchen} Umständen Versuche in grossem Maassstabe gemacht
sein werden, kann man urtheilen, wie schnell sich manövriren lassen wird.
Ich glaube aber, dass es möglich sein wird, in jeder Minute 5—6 Buchstaben
zu signalisiren, wobei also nur die Länge der Depesche, aber gar nicht die
Entfernung in Betracht kommt. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{106b}\HistoricalHead{101}{R}{GAUSS AN SCHUMACHER UND GERLING.}
\begin{center}[18.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 26. August 1835.\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent In Beziehung auf die magnetogalvanische Telegraphie bin ich vor einigen
Wochen auf eine ganz neue Art die Induction dazu zu verwenden gekommen,
\clearpage\SourceLeaf{107a}\HistoricalHead{102}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent die sich in der Anwendung ungemein zierlich macht. Es lassen sich, wie die
Erfahrung gelehrt hat, in der Minute 6 bis 8 Buchstaben transmittiren. Sollte
jedoch dergleichen Telegraphie für bürgerliche Zwecke im Ernst und als bestehende
Staatseinrichtung benutzt werden, so würde es vortheilhafter sein,
anstatt \textls[120]{zweier} Stränge (Einer Kette) ihrer mehrere z. B. 7 zwischen den
beiden Orten gehen zu lassen. Freilich werden dann die Kosten für Metall
in demselben Verhältniss höher, dagegen kann man dann aber die Einrichtungen
leicht so machen, dass erstlich die Transmission noch viel geschwinder vor
sich geht, und zweitens, was noch wichtiger sein möchte, dass die currente
Handhabung durch ganz ordinaire Personen geschehen kann. Ich bin überzeugt,
dass auf solche Weise die elektromagnetische Telegraphie theils vollkommen
eben so schnell wie die optische, wo nicht schneller, ausgeführt
werden kann, theils mit \textls[120]{viel} geringeren Kosten, da man bei jener ohne Frage
Zwischenräume von 20 und mehreren Meilen nehmen kann, und drittens mit
anderen Vortheilen, deren man bei der optischen entbehrt, z. B. der Unabhängigkeit
von Wetter und Tageszeit, dem völligen Unbemerktbleiben, dass
correspondirt wird etc. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}

Da übrigens bei derartigen Ausführungen die Wissenschaft eigentlich gar
nicht interessirt ist, so scheint mir in der Ordnung, dass jene, obwohl bona
officia zu leisten bereit, doch solche nicht aufdrängt, sondern wartet, bis solche
gesucht werden. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{107b}\HistoricalHead{102}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[19.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Encke}.\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Ich bin nicht abgeneigt, künftig eine Schrift etwa \textit{Zum Gebrauch des
Magnetometers} abzufassen, welche ohne sich in tiefe Theorie einzulassen, alle
für den Liebhaber und den feinern Beobachter erforderliche Anleitung enthielte.
Vielleicht wäre eine Briefform am angemessensten. Läugnen kann
ich freilich nicht, dass dergleichen populäre Schriftstellerei nicht gerade meine
Liebhaberei ist, dass ich sie vielmehr als ein Opfer ansehe, welches zu bringen
nur die Nützlichkeit mich bewegen kann, zumal da mir soetwas, nach dem
ersten Versuch dieser Art, welchen ich in \textsc{Schumachers} Jahrbuch gemacht
\clearpage\SourceLeaf{108}\HistoricalHead{103}{R}{GAUSS AN ENCKE.}
\noindent habe\,, viel mehr Zeit kostet, als Sie ihm vielleicht ansehen. Ich werde
nun zuerst erwarten, ob unser Publicum solche Opfer zu erkennen weiss.

Mehr sagen meinem Geschmack \textls[120]{zwei} andere damit nahe zusammenhängende
Arbeiten zu, wovon auch bereits einiges niedergeschrieben ist. Das
eine, über allgemeine Theoreme die im verkehrten Verhältniss des Quadrats
der Entfernungen wirkende Kräfte betreffend, wo u. a. das Theorem (\textit{Intensitas
etc.} p. [7]) bewiesen werden würde; das zweite über die Grundgesetze der
Galvanischen Ströme und der Induction und deren Zurückführung auf absolute
Maasse.
\ Beides sind aber keine Arbeiten, die man nur aus dem Aermel schütteln
könnte. Ich könnte noch eine vierte Arbeit nennen, nemlich die Allgemeine
Theorie des Erdmagnetismus, die ich auszuführen mich anheischig machen
wollte, wenn die Thatsachen reichlich genug und in der \textls[120]{nothwendigen
Form} vorlägen. Diese Form muss aber eine ganz andere sein, als die gewöhnliche,
wonach die drei Elemente so gefasst werden: Declination, Inclination
und \textls[120]{ganze Intensität}. Diese Form ist für meinen Zweck ganz unbrauchbar.
Ich würde aber die Arbeit unternehmen, wenn wir nur noch eine Intensitäts-Karte
hätten, die die \textls[120]{horizontale Intensität} allein darstellte, obwohl auch
dann erst noch eine Umschmelzung nöthig wäre. \textsc{Hansteen} hatte mir Hoffnung
gemacht, mir die drei Karten in der gewünschten Form zu liefern,
scheint aber sein Versprechen vergessen zu haben.

Schon vor einigen Jahren hatte ich eine besondere Methode erdacht, die
Inclination zu bestimmen, wozu eine Nadel mit einer feinen Axe etwas ausserhalb
des Schwerpunktes nöthig ist, und wo man bloss Schwingungsdauern beobachtet.
Ein damals von mir gemachter ganz roher Versuch liess die Brauch-
\clearpage\SourceLeaf{109}\HistoricalHead{104}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent barkeit dieser Methode schon erkennen, aber die Herren \textsc{Sartorius} und \textsc{Listing}
haben sie mit einem besser gearbeiteten Apparat in Neapel recht glücklich
ausgeführt\,, sodass ich diese Methode für die allergenaueste halten möchte.
\ Ihr Resultat ist aber noch nicht definitiv, da sie ein Element der Nadel noch
nicht scharf bestimmt haben, was sie sich vorbehalten, nach ihrer Rückkehr
zu thun. Auch absolute Declination und Intensität haben sie mit vieler Sorgfalt
bestimmt; der erste Versuch nach Göttingen. Den dritten wird vermuthlich
\textsc{Svanberg} machen, falls Sie ihm nicht zuvorkommen.

Auch hier in Göttingen ist im Laufe des verflossenen Jahres manches
Neue experimentirt. Wir haben die Reibungselectricität durch die ganze
Kette vom physikalischen Cabinet zur Sternwarte getrieben, ihre magnetische
Wirkung gemessen, und gefunden, dass unter gewissen Vorsichtsregeln nur
wenig unterwegs verloren geht. Die magnetische Telegraphie durch Inductionsstösse
haben wir oft so ausgeführt, dass 7 und mehr Buchstaben in der Minute
transmittirt werden. Dass anstatt des früheren Inductors von 1050 Umwindungen
einer von 3537 angeschafft ist, haben Sie schon aus dem oben angeführten
Aufsatz [Werke V, S. 340] ersehen. Im Sept[ember] erhielten wir zuerst damit
physiologische Wirkungen, von denen Ihnen vielleicht H[err] \textsc{Poggendorf} erzählt
hat, da er gerade bei den allerersten Versuchen gegenwärtig war und selbst
Theil daran nahm. Aber was ich erst später fand, hat wie mir deucht eine
grosse Merkwürdigkeit, nemlich dass man, wenn man den Strom mit den Lippen
auffängt, d. i. an einer Lippe den Strom einströmen, an der anderen ausströmen
lässt, man die Richtung des Stromes jedesmahl bestimmt unterscheidet.
Immer empfindet man nemlich an der Lippe, wo der negative einströmt,
\textls[120]{allein}, wenn der Strom nicht zu stark ist, oder im entgegengesetzten Fall
doch ganz überwiegend. Dieser Versuch, den wir viele hundertmahl gemacht,
und selbst scherzweise zum Telegraphieren gebraucht haben, schlägt nie fehl.

Seit ein Paar Monaten habe ich nun aber den Inductor abermals fast
auf das doppelte verstärken lassen, sodass er gegen 7000 Umwindungen hat.
Hier sind die physiologischen Wirkungen weit stärker; man kann den Strom
selbst durch die nur wenig befeuchteten \textls[120]{Hände} gehend sehr fühlbar machen,
was bei dem schwächern Inductor nicht anging. Das allermerkwürdigste
\clearpage\SourceLeaf{110}\HistoricalHead{105}{R}{GAUSS AN ENCKE.}\HistoricalFoot{XI1.}{14}
\noindent aber scheint zu sein, dass (seit etwa 8—10 Tagen) es mir gelingt Funken
hervorzubringen, und dass diese Funken, nach der Richtung des Stromes eine
verschiedene Farbe haben. Ich lasse die Funken von einer feinen Nadel
gegen eine \textls[120]{feste} Metallfläche (nicht Quecksilber) überschlagen, wo der positive
Strom einen hellgelben Funken mit einem Stich ins \textls[120]{Grüne} giebt, der negative
einen \textls[120]{violetten} oder zuweilen \textls[120]{roth}gelben Funken. Mehreremale hat der letztere
die Spitze der Nadel geschmolzen. Die Entfernung muss dabei aber sehr
klein sein, vermuthlich unter \(\frac{1}{1000}\) Zoll, und ich bediene mich zur Stellung
einer sehr feinen Schraube (etwa 80 Gewinde auf den Zoll). Mit einer anderen
viel grobern Schraube hat der Versuch bisher noch nicht gelingen wollen.
Die Funken erfolgen selbst, wenn der Strom durch die \textls[120]{ganze} Kette geht,
jetzt fast eine Meile lang. Es werden sich hieran noch eine Menge höchst
interessanter Versuche knüpfen lassen, besonders wenn ich meine Vorrichtungen
erst etwas bequemer eingerichtet habe.

Herzlich wünsche ich Ihnen Glück zur Vollendung Ihrer Sternwarte. Der
Besitz so reicher Hilfsmittel muss Ihnen grossen Genuss gewähren.

Stets mit unwandelbarer Freundschaft
\begin{flushright}der Ihrige\par\medskip C. F. \textsc{Gauss}.\end{flushright}
\par\indent Göttingen den  Januar 1836.
\par
\indent Herrn von \textsc{Humboldt}, der jetzt vermuthlich nach Berlin zurückgekehrt
sein wird, bitte ich angelegentlich mich bestens zu empfehlen. In den letzten
Tagen haben wir auch angefangen, uns mit den Thermogalvanischen Strömen
zu beschäftigen. Vermittelst einer einfachen Vorrichtung können wir solche
durch die ganze 1 Meile lange Kette treiben, sodass z. B. von der Sternwarte
aus sämmtliche 4 Magnetometer (worunter jetzt zwei mit 25 pf.Stäben, da
\textsc{Weber} sich auch einen solchen aufgehängt hat) in sehr bedeutende Bewegungen
gesetzt werden können. Die Natur dieser Ströme ist durchaus nicht
von der auf andere Art hervorgebrachten verschieden.
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{111}\HistoricalHead{106}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[20.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 17. Januar 1836.\end{center}
\begin{center}\begin{minipage}{.82\linewidth}\centering\hrule\vspace{3pt}
\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, S. 435.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Aus dem reichen Gebiet des Electromagnetismus habe ich seit Anfang
dieses Jahrs noch eine schöne Provinz unsern Apparaten unterworfen, nemlich
die Thermogalvanische Erregung. Vermittelst einer besondern einfachen Vorrichtung
bringe ich auch \textls[120]{diese} Ströme in solcher Stärke hervor, dass von
der Sternwarte aus eine 24pfündige Nadel im physikalischen Cabinett in grosse
Bewegung gesetzt wird. Ich denke, dies wird ein höchst wichtiges Mittel sein,
um in der physikalischen Theorie der Wärme die interessantesten und feinsten
Experimente zu machen. — Einige andere damit verwandte Versuche, habe
ich mir auf die nächste Zeit vorgesetzt. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}

\bigskip\Needspace{14\baselineskip}
\begin{center}[21.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 1. März 1836.\end{center}
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, S. 633.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Seit Jan[uar] habe ich auch einige Versuche über den sogenannten Thermomagnetismus,
richtiger Thermogalvanismus angefangen; wir haben neue
Apparate angeordnet, womit man die Wirkung ganz ausserordentlich verstärken
kann. Vielleicht kann man davon für die Pyrometrie (Hochöfen,
Porzellanöfen, Schmelzöfen etc.) sehr wichtige Anwendungen machen. Meine
eigenen Versuche bleiben freilich bei den mesquinen, mir zu Gebote stehenden
Mitteln immer nur auf einen kleinen Maassstab beschränkt. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{112}\HistoricalHead{107}{R}{GAUSS AN OLBERS.}\HistoricalFoot{}{14\textsuperscript{*}}
\begin{center}[22.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 18. März 1836.\end{center}
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, S. 635.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Herzlichen Dank für die Unterstützung, die Sie der Reise meines Sohnes
durch Empfehlungsschreiben verschafft haben. — Mit einiger Ängstlichkeit
horche ich dem Sturm, der hier diese ganze Woche ununterbrochen getobt hat.

Die weite Verbreitung solcher Stürme gewahr zu werden, geben unsre
magnetischen Beobachtungen zuweilen Gelegenheit. Während des letzten Termins,
30/31. Januar, stürmte es hier sehr stark: aus \textls[120]{allen} Orten, von wo
correspondirende Beobachtungen eingelaufen sind (Haag, Leipzig, Marburg,
München, Mailand, Catanea) erschallen zugleich die Klagen über den heftigen
störenden Sturm.

Demungeachtet ist dieser Termin der merkwürdigste von allen bisher
abgewarteten gewesen. Mehrere grosse und schnelle Bewegungen sind vorgekommen;
allein nicht bloss bei diesen, sondern auch bei den kleinern findet
sich für alle Oerter die frappanteste Harmonie, nur auch hier wieder, je weiter
nach Süden, desto kleiner die Bewegungen, und zwar die Abnahme der Grösse
der Bewegungen in einem \textls[120]{viel} stärkern Verhältnisse, als die horizontale
Intensität grösser wird (vgl. A. N. No. 276, S. 186 ganz unten).
\ 
Wir haben also, wie es scheint, die Sitze der Magnetischen Gewitter fast immer vorzugsweise
im hohen Norden zu suchen. Aber um die Sitze in einzelnen Fällen
auszumitteln, muss unsere Association erst \textls[120]{viel weiter} verbreitet sein, als
sie bis jetzt ist, und auch dann wird die Arbeit keineswegs eine leichte sein,
aus einem Grunde, den ich Ihnen, wie ich hoffe, leicht werde klar machen
können. Schon jetzt weisen viele Erfahrungen darauf hin, dass in einem Tage
eine fast unzählbare Menge solcher magnetischen Gewitter oder Eruptionen
Statt finden, die an \textls[120]{sehr verschiedenen Orten} sein mögen. Nehmen Sie
z. B. an, es sei bloss Eine Eruption bei Island, die in Göttingen etwa eine
\clearpage\SourceLeaf{113}\HistoricalHead{108}{L}{PHYSIK. BRIEFWECHSEL.}\HistoricalFoot{}{}
\noindent solche Figur für die Bewegung der Magnetnadel geben würde, und in Sicilien
\par\noindent\begin{minipage}[t]{.19\linewidth}\vspace{0pt}\centering
\GaussFigure{o-018}{\begin{tikzpicture}[x=.0075in,y=.0075in,line cap=round,line join=round]
\draw[line width=1pt] (0,0) .. controls (20,5) and (45,22) .. (59,47)
.. controls (70,65) and (78,102) .. (87,103)
.. controls (92,104) and (96,97) .. (96,92)
.. controls (96,64) and (94,33) .. (105,15)
.. controls (116,-3) and (126,-1) .. (143,1);
\end{tikzpicture}}
\end{minipage}\hfill\begin{minipage}[t]{.78\linewidth}\vspace{0pt}
eine ganz ähnliche nur viel kleinere. Es sei eine halbe Stunde
nachher eine ähnliche über (oder unter\textsuperscript{*)}) Arabien. Diese für
sich allein wird auch eine ähnliche Figur hervorbringen, aber
für Sicilien die grössere, für Göttingen die kleinere. Nach Maass-
\end{minipage}\par\noindent
gabe des Verhältnisses der Stärke der beiden Eruptionen können sich nun
daraus die Formen der zusammengesetzten Erscheinungen sehr ungleich werden
und, wie bei einigem Nachdenken klar ist, die Zeiten der Maxima und Minima
an verschiedenen Orten auch sehr ungleich ausfallen. Schon oft sind Fälle
vorgekommen, wo man ganz von selbst einen solchen Hergang anzunehmen
veranlasst wird. Sehen Sie z. B. in den A[stronomischen] N[achrichten] Stück
276 in der Zeichnung die Stunde von 15\textsuperscript{h}—16\textsuperscript{h}.
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) Denn \textls[120]{darüber} wissen wir jetzt noch gar nichts, und wo aller Boden fehlt, hasse ich alles Hypothesiren.}
\endgroup\ 
Aber offenbar wird es \textls[120]{sehr vieler, sehr weit auseinanderliegender und sehr zuverlässiger und
scharfer} Beobachtungen bedürfen, um solche gemengten Wirkungen in ihre
einzelnen Bestandtheile aufzulösen, und aus diesen Gründen ist allerdings eine
recht grosse Verbreitung der Apparate und der Kenntniss, sie zu behandeln,
sehr wünschenswerth; vor allem aber auch eine gehörige gründliche Einsicht
in das, was damit geleistet werden kann, verglichen mit den ehemals gebrauchten
Apparaten, wobei, meine ich, gar nicht von \textls[120]{solchen} Problemen
hätte die Rede sein können.

Uebrigens breitet sich der Verein schon immer mehr aus. \textsc{Meierstein}
hat Apparate nach Halle, Freiberg, Wien und Bonn geliefert (wo sie freilich
noch nicht in Thätigkeit sind), nach Haag und München, wo trefflich beobachtet
wird, nach Upsala, wo nächstens angefangen werden soll. In Arbeit
hat er Apparate für Greenwich und Dublin. Nach Breslau sind von hier
Stäbe gesandt. Nach Krakau liefert \textsc{Breithaupt} in Cassel einen Apparat etc.

Bloss mit Berlin will es nicht vorwärts.

Die Beobachtungen des letzten Termins werden wohl auch noch lithographirt
werden. Es entsteht jedoch die Schwierigkeit, wie für künftige regelmässige
\clearpage\SourceLeaf{114}\HistoricalHead{109}{R}{GAUSS AN OLBERS UND SCHUMACHER.}
\noindent Lithographirung die \textls[120]{Kosten} gedeckt werden sollen. \textsc{Weber} meinte, dass
diess vielleicht durch Zusammentreten der Theilnehmer und Freunde geschehen
könnte, wo dann der Aufwand für einen einzelnen nicht so gar gross sein
und er dafür ein halbes Dutzend Abdrücke erhalten könnte. Ich zweifle aber,
dass diess ausführbar ist, denn natürlich kann H[err] Prof. W[\textsc{eber}] sich nicht
auf das Versenden und Einkassiren einlassen, das müsste durch Vermittlung
etwa eines Kunst- oder Buchhändlers geschehen, was sich aber schwerlich
hier in Göttingen einrichten lässt, zumahl da das Geschäft bei seiner Zersplitterung
doch zu unbedeutend sein würde.

Ich habe dagegen H[errn] Prof. \textsc{Weber} vorgeschlagen, in Göttingen ein
allgemeines eigenes physikalisches Journal zu begründen, welches ausser
vielem anderen Nutzen auch zur Magazinirung der magnetischen Beobachtungen
ein bequemes Mittel darbieten würde. Ich weiss aber noch nicht, ob seine
grosse Bescheidenheit ihm erlauben wird, so etwas zu unternehmen. Ich selbst
kann freilich Nichts dabei thun, als zu Zeiten einmal einen kleinen Beitrag
geben. Denn meine ganze Art zu arbeiten hat eine ganz entgegengesetzte
Richtung; meine Arbeiten sind nicht zum \textls[120]{Raumfüllen}, und ein Paar Bogen
erfordern jahrelange Vorarbeit. Auch ist mir die grösste Quaal, zu bestimmter
Zeit eine Arbeit vollenden zu \textls[120]{müssen}.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{114b}\HistoricalHead{109}{R}{GAUSS AN OLBERS UND SCHUMACHER.}
\GaussNewcommand{\HistoricalCurrencyTwentyThreeA}{%
\GaussFigure{o-019}{
}

\begin{center}[23.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 24. Juni 1836.\end{center}
\begin{center}\begin{minipage}{.82\linewidth}\centering\hrule\vspace{3pt}
\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, S. 73.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent \textsc{Steinheil} führt jetzt (als Probeversuch für künftig weiter zu erstreckende
magnetische Telegraphie) eine Drahtleitung von München nach Bogenhausen,
bei welcher Gelegenheit er schon eine interessante Bemerkung gemacht hat —
meinem Vermuthen nach in der atmosphärischen Electricität begründet, welche
sich also an den Magnetometern ausserordentlich stark sichtbar machen lässt.
\clearpage\SourceLeaf{115}\HistoricalHead{110}{L}{PHYSIK. BRIEFWECHSEL.}
\indent Für die magnetische Telegraphie zwischen Leipzig und Dresden sind dem
Vernehmen nach 8000 \HistoricalCurrencyTwentyThreeA\ ausgesetzt, namentlich zuerst 2000 \HistoricalCurrencyTwentyThreeB\ für die Bahnstrecke
von Leipzig nach Wurzen. Ich höre dies von \textsc{Weber}, bin aber ungewiss,
ob die Notiz schon bekannt werden darf.
\begin{flushright}Stets der Ihrige\hspace*{.18\linewidth}\\[6pt]
C. F. G.\hspace*{.12\linewidth}\end{flushright}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{115b}\HistoricalHead{110}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[24.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 23. Juli 1836.\end{center}
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, S. 642.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Unter meinen jetzigen magnetischen Experimenten ist das merkwürdigste
eines, wo die Inductionswirkung des Erdmagnetismus auf einen 700fachen
Drahtring, übersponnen und zusammen über 13000 Fuss lang, bestimmt wird.
Dieser Ring oder dieses Rad wird um eine Axe gedrehet, die einen horizontalen
Diameter des Rades bildet. Diese Drehungsaxe macht genau einen rechten
Winkel mit dem magnetischen Meridian, und die beiden Enden des Drahts
sind bis zum Multiplicator des grossen Magnetometers der Sternwarte fortgeführt,
welcher Multiplicator \textls[120]{jetzt} aus 610 Umwindungen übersponnenen
Drahts besteht. Die Drehung geschieht tactmässig nach der Uhr, alle 2 Secunden
Eine Umdrehung, und nach jeder halben Umdrehung wechselt vermöge eines
eigenthümlichen Mechanismus die Verbindung der Drahtendungen des Rades mit
ihren Fortsetzungen. Die Einrichtung ist nach Vorschrift der Theorie so, dass
dieser Wechsel genau Statt findet, wenn das Rad dem magnetischen Aequator
parallel ist, oder einfacher gesagt, normal gegen die Richtung der Erdmagnetischen
Kraft. So wirkt der durch die Induction erzeugte Strom immer in
Einerlei Sinn auf das Magnetometer und bewirkt, obgleich die ganze Drahtlänge
so gegen 20000 Fuss lang ist, doch noch Ausweichung von mehreren
hundert Scalentheilen an der 25pfündigen Nadel. Bei einigen Versuchen
wird auch noch der Draht des Inductors (\textsc{Schumachers} J. B. 1836, S. 41),
\clearpage\SourceLeaf{116}\HistoricalHead{111}{R}{GAUSS AN GERLING UND OLBERS.}
\noindent der aber jetzt nicht mehr 3537, sondern 7000 Umwindungen hat, mit in die
Kette aufgenommen, wo also der Strom gegen 27000 pariser Fuss sehr dünnen
Drahts zu durchlaufen hat und dann noch immer 325 Scalentheile Ausschlag
gibt. Diese Versuche machen einen Theil von denjenigen aus, die zum
Zweck haben, alles was sich auf die Wechselwirkung zwischen Magnetismus
und galvanischen Strömen bezieht, auf absolute Maasse zu bringen. Genäherte
Zahlenbestimmungen geben schon meine früheren Versuche. Die gegenwärtigen
werden aber die Genauigkeit noch sehr vergrössern.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\bigskip\Needspace{13\baselineskip}
\begin{center}[25.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 19. December 1836.\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Mein Sohn ist jetzt wieder in Stade; er hat sich 3 Wochen in Paris
aufgehalten und hat von den dortigen Gelehrten viel Gefälligkeit erfahren,
besonders von \textsc{Poisson} und \textsc{Libri}. Auch mit \textsc{Arago} ist er bekannt geworden,
welcher ihm erklärt hat, er ziehe doch die \textsc{Gambey}schen Apparate den
meinigen vor, weil letztere \textls[120]{zu viel} Anomalien zeigten. \textsc{Airy-Christis} Bedenklichkeiten
bestanden hingegen, wie Sie sich erinnern, darin, dass sie
meinten, meine Apparate zeigten \textls[120]{zu wenig} Anomalien.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{116b}\HistoricalHead{111}{R}{GAUSS AN GERLING UND OLBERS.}
\GaussNewcommand{\HistoricalCurrencyTwentyThreeA}{%
}}

\begin{center}[26.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 2. September 1837.\end{center}
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, S. 649.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent In der Sitzung der Societät im Jubiläum (19. September) werde ich eine
Vorlesung halten über ein neues Mittel für die Magnetischen Beobachtungen.
Es bezieht sich auf einen neuen Apparat, der für die (horizontale) Intensität
\clearpage\SourceLeaf{117}\HistoricalHead{112}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent ganz dasselbe leistet, was das Magnetometer für die Declination, wodurch
also die Aufgabe (Resultate, S. 12), soweit von dem horizontalen Theile der
Erdmagnetischen Kraft die Rede ist, erledigt wird. Von einer rohen Probe
der Grundidee finden Sie eine Andeutung in \textsc{Schumachers} Jahrbuch 1836,
S. 19, woraus freilich nicht zu erkennen ist, \textls[120]{in was} das Mittel besteht,
sondern nur ein secundärer Theil von dem, was \textls[120]{damit} geschieht. In diesem
Sommer habe ich aber den Apparat ordentlich ausführen lassen, und es sind
sogar die beiden letzten Termine (der Haupttermin vom 29. Juli und der
Extratermin vom 31. August) vollständig damit beobachtet, während ebenso
vollständig in beiden auch im M[agnetischen] O[bservatorium] der Verlauf
der Declination beobachtet ist.

Der horizontale Theil des Erdmagnetismus kann also jetzt so scharf beobachtet
werden, wie die Sterne am Himmel. Aber mit dem verticalen
Theile wird eine ähnliche Genauigkeit \textls[120]{niemals} erreicht werden können;
wer die Stelle der \textit{Intensitas vis etc.} p. 15 »Ex hoc rem — requiratur« gehörig
studirt und beherzigt hat, wird diess leicht von selbst einsehen. Wenn
man aber auch nicht die gleiche Genauigkeit wie bei dem horizontalen Theil
erreichen kann, so bin ich doch überzeugt, dass man viel mehr erreichen
kann, als bis jetzt erreicht ist. Das ist aber etwas, worauf ich mich nicht
einlassen kann. Bei den Instrumental-Hülfsmitteln für die beiden Elemente
des horizontalen Theils konnten geistige Mittel ausreichen, d. i. durch eine
\textls[120]{gehörige Einrichtung} konnte man Apparate zur Erreichung der höchsten
Genauigkeit darstellen, die eigentlich keine übermässig feine mechanische Arbeit
erfordern, und mit geringen Kosten angefertigt werden können. (Der
neue Apparat kommt nicht auf 50 \HistoricalCurrencyTwentySix, natürlich alles schon vorhandene, was
dabei gebraucht wird, ungerechnet, namentlich Uhr, Theodolith und Magnetstab.)
Dagegen sind bei allem, wobei der verticale Theil der magnetischen
Kraft auf irgend eine Art mit ins Spiel kommt, sei es als Inclination oder
anders, sehr fein, sehr vollkommen ausgearbeitete, also auch am Ende kost-
\clearpage\SourceLeaf{118}\HistoricalHead{113}{R}{GAUSS AN OLBERS UND ENCKE.}
\noindent bare Instrumente unentbehrlich, unerlässlich und können durch Nichts anderes
ersetzt werden. Ein Inclinationsapparat von der gewöhnlichen Einrichtung,
der nur so weit befriedigen soll, als wir jetzt wirklich sind, also wobei man
noch weit, sehr weit zurück ist gegen das, was man wünschen muss, kostet
schon mehr, als ich in einem oder zwei Jahren für Sternwarte und Magnetische
Anlagen \textls[120]{zusammen} zu verausgaben habe.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\bigskip\Needspace{19\baselineskip}
\begin{center}[27.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 20. November 1838.\end{center}
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, S. 697.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Ich gehe jetzt damit um, den Apparat, dessen in den »Resultaten für
1837« p. 7—8 erwähnt ist, auf eine eigenthümliche Art ausführen zu lassen.
Die Abänderung, welche \textsc{Weber} unter dem Namen Inductions-Inclinatorium
gemacht hat, ist zwar \textls[120]{im höchsten Grade sinnreich}; ich glaube aber
nicht, dass man auf diese Art jemals sehr \textls[120]{scharfe} Resultate erhalten kann.
Ich komme auf meine alte Art zurück (wobei ein von dem Drehungsapparat
ganz getrenntes Magnetometer gebraucht wird), lasse aber an jenem zwei getheilte
Kreise und Vorkehrungen zum scharfen Nivelliren anbringen. Ich
bin geneigt zu glauben, dass man damit ziemlich scharfe Inclinationen, wenigstens
so scharfe, wie mit den gewöhnlichen Inclinatorien, erhalten kann, ja,
wenn man noch anderes damit verbinden will, auch absolute Declination.
Doch werde ich erst den Erfolg abwarten, ehe ich mich weiter darüber äussere.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{118b}\HistoricalHead{113}{R}{GAUSS AN OLBERS UND ENCKE.}\HistoricalFoot{XI1.}{15}
\begin{center}[28.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 8. September 1839.\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Das gütige Interesse, welches Sie an meiner allgemeinen Theorie des
Erdmagnetismus bezeigen, ist mir sehr erfreulich gewesen. Wenn diese Ar-
\clearpage\SourceLeaf{119}\HistoricalHead{114}{L}{PHYSIK. BRIEFWECHSEL.}\HistoricalFoot{}{}
\noindent beit ein Verdienst hat, so besteht es meiner Meinung nach darin, dass man
früher nicht wusste, wie man überhaupt die Sache anzufassen habe, und dass
jetzt der Weg dazu offen ist. Ich habe insofern eine numerische Anwendung
ungern gemacht, als ich die Ueberzeugung hatte und habe, dass die groben
Data jetzt eine so grosse mechanische Arbeit, wie ich habe aufwenden müssen,
kaum verdienen, und dass bei guten Datis eine \textls[120]{nicht längere} Arbeit ganz
anders befriedigende Resultate hätte liefern können und müssen. Indessen
war ich eben so sehr überzeugt, dass eine \textls[120]{blosse} Auseinandersetzung der
Theorie gar keinen Eingang gefunden haben würde.

In Beziehung auf Ein Moment scheinen Sie übrigens sich nicht ganz in
den eigentlichen Standpunkt gesetzt zu haben, nämlich dass Sie pag. 47 einen
\textls[120]{Anstoss} gefunden haben. Sie scheinen dieses nur wie einen kleinen Nebenpunkt
zu betrachten, wo Ihnen nicht gleich gelungen sei die Lücke zu suppliren.
Es ist aber gar nicht meine Meinung gewesen, dass die Sache aus
\textls[120]{diesem} Gesichtspunkt betrachtet werden soll. Vielmehr ist diess nur Ein
Hauptsatz aus einer grösseren theoretischen Untersuchung, auf die ich selbst
nach meinem eigenen Maassstabe, einen viel grösseren Werth lege, als auf
die ganze Abhandlung, die jetzt gedruckt ist, insofern in \textls[120]{jener} Arbeit 10mahl
mehr \textls[120]{geistige von einander unabhängige} Schritte zu machen sind, als
in dieser, wo eigentlich nach der einmal gefassten Grund-Idee alles sich von
selbst macht.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{119b}\HistoricalHead{114}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[29.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Herger}.\end{center}
\noindent\hspace*{.18\linewidth}Wohlgeborener\par
\noindent\hspace*{.25\linewidth}Hochzuehrender Herr.\par\medskip
\indent Für das gütige Geschenk, welches Sie mir mit der ersten Lieferung Ihres
schätzbaren auch in seinem Aeussern so elegant ausgestatteten Werkes ge-
\clearpage\SourceLeaf{120}\HistoricalHead{115}{R}{GAUSS AN HERGER.}
\noindent macht haben, verfehle ich nicht, Ihnen meinen schuldigen verbindlichsten
Dank abzustatten. Der von Ihnen dabei bewiesene ausdauernde Fleiss, sowie
die Accuratesse und Nettigkeit der Ausführung gereichen Ihnen zur Ehre und
verdienen alle Anerkennung. Ihre Curven sind in der That nichts anderes
als die rechtwinklichten Trajectorien (denn so wird ohne Zweifel das unleserlich
geschriebene Wort in Herrn von \textsc{Humboldts} Briefe gelesen werden müssen)
zu denjenigen Curven, welche nach meiner Theorie gleiche Potentiale vorstellen.
Aber die Gestaltung des einen wie des andern Curvensystems in
\textls[120]{der Nähe} von künstlichen Magneten lässt sich theoretisch oder a priori nicht
bestimmen, ohne die Vertheilung des Magnetismus im Innern von diesen vorher
zu kennen, und so bieten, wie Hr. Pr[ofessor] \textsc{Ermann} richtig bemerkt, Ihre
Curven ein sehr schätzbares Material dar, wonach jede vorgebrachte oder vorzubringende
Hypothese über solche Vertheilung wird geprüft werden können.
Dürfte ich mir erlauben, noch einen Wunsch auszusprechen, so wäre es der,
dass in der Einleitung über die Versuche selbst, auf welche die gezeichneten
Curven sich gründen, ein vollständigeres Detail mitgetheilt würde, ein Wunsch,
den Sie vielleicht schon selbst im Fortgange der Einleitung zu erfüllen sich
vorgesetzt haben, da dies in der That das am meisten geeignete Mittel ist,
das Zutrauen zu Ihren Resultaten zu befestigen und zu erhöhen.

Genehmigen Sie die Bezeugung der besonderen Hochachtung womit ich
beharre Ewr. Wohlgeboren
\begin{flushright}ergebenster Diener\hspace*{.12\linewidth}\\[6pt]
C. F. \textsc{Gauss}.\hspace*{.16\linewidth}\end{flushright}
\indent Göttingen, 11. Februar 1845.
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{121}\HistoricalHead{116}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[30.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Bessel}.\quad Göttingen, 31. December 1831.\end{center}
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Berlin 1880, S. 504.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Bei der Lectüre von \textsc{Poissons} älterer Abhandlung über die Electricität
(1812) bin ich neulich auf einen meines Wissens neuen und wie mir scheint
artigen Satz gekommen. Er geht [a. a. O. S. 3] davon aus, dass die freie Electricität
sich unter der Oberfläche eines Isolirten Leiters sammelt, und meint, es
sei nicht zureichend, dass die Resultante aller Abstossungen in jedem Punkte
der innern Oberfläche jener Electricitätsschicht auf diese senkrecht sei, sondern
die physische Aufgabe fordere ausserdem noch die Bedingung, dass die Resultante
in jedem Punkte des innern eingeschlossenen Raums \(=0\) werde, weil sich
sonst neue Electricität zersetzen würde. Man mag diese Behauptung an sich
zugeben, allein ich \textls[120]{beweise}, dass, unter Voraussetzung der Repulsion im
verkehrten doppelten Verhältniss des Abstandes, die zweite Bedingung schon
von selbst in der ersten enthalten ist. Dann wird es offenbar ein Fehler, da
von neuem an die physische Natur zu appelliren, wo die Mathematik den
Gegenstand schon von selbst darreicht. Mein Satz gilt eben so gut von anziehenden
Kräften und heisst dann: Wenn ein wie immer gestalteter homogener
oder nicht homogener Körper aus Theilen besteht, die eine Anziehungskraft
im verkehrten doppelten Verhältniss des Abstandes ausüben, und dieser
Körper einen hohlen Raum umschliesst, an dessen Begrenzung in keinem
Punkte eine schiefe Resultante Statt hat, so ist die Resultante an jedem Punkte
dieser Begrenzung sowohl als in jedem Punkte des hohlen Raums \(=0\). —
Sobald man den Satz einmal aufgefasst hat, ist die Beweisführung eben nicht
schwer zu finden.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\bigskip\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\NoSourceHead\pdfbookmark[0]{[DIOPTRIK.]}{orig-div-122-0}\hypertarget{orig-div-122-0}{}\zlabel{orig-div-122-0}\SourceLeaf{122}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}
{\Large [DIOPTRIK.]}\par\bigskip
{\large\textls[150]{NACHLASS.}}\par\bigskip
[I.]\par\medskip
NEUER ALGORITHMUS.\par\medskip
\rule{\linewidth}{.4pt}\par
{\small [Aus Handbuch 21, Bg, Aufsätze, Notizen und Rechnungen zur Mathematik und Astronomie gehörig; Angefangen September 1813, S. 27, 28.]}\par
\rule{\linewidth}{.4pt}
\end{center}
\noindent\hspace*{\parindent}Die Grössen $A, B, C, D$ etc. entstehen aus $a, b, c, d$ etc. so, dass
\[
A=a,\quad B=bA-1,\quad C=cB-A,\quad D=dC-B\quad\text{etc.}
\]
\noindent Wir bezeichnen dann
\[
A\text{ mit }(a,a),\quad B\text{ mit }(a,b),\quad
C\text{ mit }(a,c),\quad D\text{ mit }(a,d)\quad\text{etc.},
\]
\noindent wo also bei $a, b, c, d$ etc. die Ordnung als bestimmt betrachtet wird.

Dieser Algorithmus bietet die interessante Eigenschaft, dass man\ \textls[120]{vier} oder mehr aufeinander folgende Elemente immer durch \textls[120]{drei} ersetzen kann.

Man hat dann folgende schöne Lehrsätze (Ordn[un]g $a,b,c,\, .\, .\, .\ g,h,i,\, .\, .\, .\ p,q,r,\, .\, .\, .\ z$)
\begin{equation}
(a,p)\mathbin{.}(i,z)-(i,p)\mathbin{.}(a,z)=(a,g)\mathbin{.}(r,z),,
\tag*{I.}
\end{equation}
\begin{equation}
\begin{aligned}
\partial(a,z)={}&(b,z)\partial a+(a,a)(c,z)\partial b\mathbin{+}{}\\
& (a,b)(d,z)\partial c+(a,c)(e,z)\partial d+\text{etc.}
\end{aligned}
\tag*{II.}
\end{equation}

\clearpage\SourceLeaf{123}\HistoricalHead{118}{L}{PHYSIK.\quad NACHLASS.}
Diese Formeln werden noch eleganter, wenn man die Bezeichnung\ modificirt und
\[
\begin{gathered}
(a,a)=0,\quad (a,b)=1,\quad (a,c)=b,\\
(a,d)=c(a,c)-(a,b),\quad (a,e)=d(a,d)-(a,c)\quad\text{etc.}
\end{gathered}
\]
\noindent setzt. Alsdann hat man nemlich:
\begin{equation}
(a,p)\mathbin{.}(i,z)-(i,p)\mathbin{.}(a,z)=(a,i)\mathbin{.}(p,z),
\tag*{I[a].}
\end{equation}
\begin{equation}
\begin{aligned}
\partial(a,z)={}&(a,b)(b,z)\partial b+(a,c)(c,z)\partial c\mathbin{+}{}\\
& (a,d)(d,z)\partial d+\text{etc.}
\end{aligned}
\tag*{II[a].}
\end{equation}

Auf Einer Axe seyn $\mu+1$ Gläser geordnet, deren Brennweiten $\frac{1}{f},\frac{1}{f'},\frac{1}{f''},\frac{1}{f'''}$ etc. $\frac{1}{f^\mu}$, die Distanzen von einander $h,h',h'',\, .\, .\, .\ h^{\mu-1}$ sind. Man mache, indem obigen Elementen $a,b,c$ etc. jetzt die Grössen $f,h,f',h',f'',h''$ etc. entsprechen:
\[
\begin{array}{cc}
[\mathrm{III.}]\left\{\begin{aligned}
\alpha&=1,\\ \alpha'&=(f,h),\\ \alpha''&=(f,h'),\\ \alpha'''&=(f,h''),
\end{aligned}\right.
&[\mathrm{IV.}]\left\{\begin{aligned}
\beta&=f,\\ \beta'&=(f,f'),\\ \beta''&=(f,f''),\\ \beta'''&=(f,f'''),
\end{aligned}\right.\\[1em]
{}[\mathrm{V.}]\left\{\begin{aligned}
\gamma&=0,\\ \gamma'&=h,\\ \gamma''&=(h,h'),\\ \gamma'''&=(h,h''),
\end{aligned}\right.
&[\mathrm{VI.}]\left\{\begin{aligned}
\delta&=1,\\ \delta'&=(h,f'),\\ \delta''&=(h,f''),\\ \delta'''&=(h,f''')
\end{aligned}\right.
\end{array}
\]
\begin{center}etc.\end{center}
\noindent\hspace*{\parindent}Die Bedeutung dieser Grössen versinnlicht folgende Figur:
\begin{center}
\GaussFigure{o-025}{%
}
\end{center}

\clearpage\SourceLeaf{124}\HistoricalHead{119}{R}{NEUER ALGORITHMUS.}
Hier wird nun:
\par\smallskip\noindent
\begin{tabular}{@{}p{.29\linewidth}@{\hspace{1em}}p{\dimexpr.71\linewidth-1em\relax}@{}}
\multicolumn{2}{@{}p{\linewidth}@{}}{$\delta^\mu$ die Vergrösserung; bei geradem $\mu$ ist $\delta^\mu$ positiv bei aufrechtem Bilde, negativ bei verkehrtem,}\\[.5em]
$\frac{g}{\beta},\ \frac{g}{\beta'},\ \frac{g}{\beta''}$ etc.&Grösse der einzelnen Bilder, wenn $g$ das Gesichtsfeld,\\[.5em]
$g\gamma',\ g\gamma'',\ g\gamma'''$ etc.&Oeffnungen der Gläser wegen des Gesichtsfeldes,\\[.5em]
$\frac{\omega}{\delta},\ \frac{\omega}{\delta'},\ \frac{\omega}{\delta''}$ etc.&Durchmesser der Stralenkegel,\\[.5em]
$\omega\alpha',\ \omega\alpha'',\ \omega\alpha'''$ etc.&Oeffnungen der Gläser wegen der Helligkeit.
\end{tabular}
\par\medskip
Für weitsichtige Augen muss $\beta^\mu=0$ werden; für kurzsichtige, deren Augenweite $=k$, muss $\beta^\mu\delta^\mu k=-1$ seyn.

Die Breite des farbigen Saumes um das Gesichtsfeld wird
\begin{equation}
\tfrac{1}{2}\delta^\mu g(\alpha^\mu\partial\delta^\mu-\beta^\mu\partial\gamma^\mu)
\tag*{[VII]}
\end{equation}
\noindent und zwar ist der Saum, wenn diese Grösse positiv wird, blau; roth, wenn sie negativ ist
\begin{equation}
\begin{aligned}
={}&\frac{1}{2}\delta^\mu g\frac{\partial n}{n-1}\{\alpha'\gamma'f'+\alpha''\gamma''f''\mathbin{+}{}\\
&\alpha'''\gamma'''f'''+\alpha^{\mathrm{IV}}\gamma^{\mathrm{IV}}f^{\mathrm{IV}}+\text{etc.}+\alpha^\mu\gamma^\mu f^\mu\},
\end{aligned}
\tag*{[VIIa]}
\end{equation}
\begin{equation}
\begin{aligned}
={}&\frac{1}{2}\delta^\mu g\frac{\partial n}{n-1}\{\alpha'(\delta+\delta')+\alpha''(\delta'+\delta'')\mathbin{+}{}\\
&\alpha'''(\delta''+\delta''')+\text{etc.}+\alpha^\mu(\delta^{\mu-1}+\delta^\mu)\},
\end{aligned}
\tag*{[VIIb]}
\end{equation}
\begin{equation}
\begin{aligned}
={}&\frac{1}{2}\delta^\mu g\frac{\partial n}{n-1}\{\gamma'(\beta+\beta')+\gamma''(\beta'+\beta'')\mathbin{+}{}\\
&\gamma'''(\beta''+\beta''')+\text{etc.}+\gamma^\mu(\beta^{\mu-1}+\beta^\mu)\}.\!
\end{aligned}
\tag*{[VIIc]}
\end{equation}
\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\NoSourceHead\SourceLeaf{125}
\begin{center}
[II.]\par\medskip
{\large [ANALYSE VON FERNROHREN.]}\par\medskip
\rule{.55\linewidth}{.4pt}\par
{\small [Aus Handbuch 20, Bf, S. 306, 308, 309.]}\par
\rule{.55\linewidth}{.4pt}\par\bigskip
[A.]\par\medskip
\textbf{Dimensionen des Baumannschen Kometensuchers.}
\end{center}
\begin{center}\small
\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.45}
\begin{tabular}{l|r|c|c|c}
\hline\hline
{}[Linsen]&Brennweite&Durchmesser&Dicke&Distanzen\\
\hline\hline
Objectiv&$862$&$52$&$15$&$772{,}7[-x=h]$\\
{}[Okular] 1&$5576=181{,}8$&$60{,}8$&$6{,}5$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$94{,}2\ [=h']$}\\
\hfill 2&$2984=97{,}3$&$45{,}4$&$5{,}4$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$14{,}2\ [=h'']$}\\
\hfill 3&$2065=67{,}3$&$38$&$5{,}0$&
\end{tabular}
\end{center}
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
[f\ ={}]&\ 1:862\quad[=0{,}00116009]\\
{}[f'\ ={}]&\ 1:181{,}8\ [=0{,}00550055]\\
{}[f''\ ={}]&\ 1:\phantom{1}97{,}3\ [=0{,}01027749]\\
{}[f'''\ ={}]&\ 1:\phantom{1}67{,}3\ [=0{,}01485884]
\end{aligned}
\]
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\alpha&=+1\\
{}[(f,h)\ ={}]\ \alpha'&=-0{,}103596[-0{,}00116009x]\\
{}[(f,h')\ ={}]\ \alpha''&=-0{,}059363[+0{,}00055899x]\\
{}[(f,h'')\ ={}]\ \alpha'''&=+0{,}075266[-0{,}00038681x]
\end{aligned}
\]

\clearpage\SourceLeaf{126}\HistoricalHead{121}{R}{ANALYSE VON FERNROHREN.}\HistoricalFoot{XI$_1$.}{16}
\[
\begin{aligned}
[f={}]\ \beta&=+0{,}00116009\\
{}[(f,f')\ ={}]\ \beta'&=-0{,}00172993[-0{,}00000638x]\\
{}[(f,f'')\ ={}]\ \beta''&=+0{,}00111983[+0{,}0000121263x]\\
{}[(f,f''')\ ={}]\ \beta'''&=-0{,}00000146[-0{,}0000178676x]
\end{aligned}
\]
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\gamma&=0\\
\gamma'&=+772{,}7\ [-1{,}0000x]\\
\gamma''&=-466{,}52[+0{,}48185x]\\
\gamma'''&=+352{,}28[-0{,}333219x]
\end{aligned}
\]
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\delta&=+1\\
\delta'&=+3{,}2503\ [-0{,}0055x]\\
\delta''&=-8{,}0450\ [+0{,}010453x]\\
\delta'''&=+13{,}27952[-0{,}015404x]
\end{aligned}
\]
\noindent\rule{\linewidth}{.4pt}\par\medskip
Für ein kurzsichtiges Auge, dessen Weite $k=147\ \mathrm{mm}$, ist
\[
\beta'''\mathbin{.}\delta'''\mathbin{.}147=-1,
\]
\noindent also nach Einsetzen der obigen Werte
\[
x^2-864{,}18x=-24641,
\]
\noindent was für $x$ den Wert liefert:]
\[
x=29{,}6\ \mathrm{mm};
\]
\noindent [der zweite aus der Gleichung sich ergebende Wert von $x$ ist aus physikalischen Gründen zu verwerfen.]
\begin{center}Farbiger Rand\end{center}
\[
\begin{array}{r@{\;}r@{\;}r@{\;}r}
[\alpha'\gamma'f'\ ={}]&+4{,}2503-0{,}103596&=&-0{,}440\\
{}[\alpha''\gamma''f''\ ={}]&-4{,}7947-0{,}059363&=&+0{,}285\\
{}[\alpha'''\gamma'''f'''\ ={}]&+5{,}0859+0{,}075266&=&+0{,}382\\\cline{4-4}
&&&+0{,}227
\end{array}
\]

\clearpage\SourceLeaf{127}\HistoricalHead{122}{L}{PHYSIK.\quad NACHLASS.}
[Gesichtsfeld $g=2\mathbin{.}7500''$]
\[
\begin{aligned}
0{,}227\mathbin{.}7500''&=1702''{,}5\\
\partial n&=0{,}0108\\
n-1&=0{,}515\\
\frac{1702''{,}5\mathbin{.}0{,}0108}{0{,}515}&=]\ 35''{,}7.
\end{aligned}
\]
\begin{center}\rule{.2\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{127b}\HistoricalHead{122}{L}{PHYSIK.\quad NACHLASS.}
\begin{center}[B.]\end{center}
\noindent{\small [S. 308]}
\begin{center}\textbf{Analyse meines Fraunhoferschen Zugfernrohres.}\end{center}
\begin{center}\small
\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1.5}
\begin{tabular}{l|c|c|c|c}
\hline\hline
&Brennweite&Oeffnung&Distanz von 4&\shortstack{[Distanzen der Gläser\\von einander]}\\
\hline\hline
Objectiv&$444\ \mathrm{mm}$&$35$&$629{,}09-x$&\raisebox{-.55\normalbaselineskip}[0pt][0pt]{$452{,}28-x\ [=h]$}\\
1 Ocular&$30{,}7$&$17$&$176{,}8$&\raisebox{-.55\normalbaselineskip}[0pt][0pt]{$46{,}2\quad[=h']$}\\
2&$38{,}9$&$15$&$130{,}0$&\raisebox{-.55\normalbaselineskip}[0pt][0pt]{$78{,}0\quad[=h'']$}\\
3&$44{,}0$&$21$&$52{,}6$&\raisebox{-.55\normalbaselineskip}[0pt][0pt]{$52{,}6\quad[=h''']$}\\
4&$31{,}1$&$14$&$0$&
\end{tabular}
\end{center}
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\alpha&=+1{,}0000\\
\alpha'&=+0{,}01864-0{,}002252x\\
\alpha''&=-0{,}09462-0{,}001137x\\
\alpha'''&=+0{,}03330+0{,}004580x\\
\alpha^{\mathrm{IV}}&=+0{,}04797-0{,}001427x
\end{aligned}\qquad
\begin{aligned}
\beta&=+0{,}002252\\
\beta'&=-0{,}001644-0{,}00007335x\\
\beta''&=-0{,}000786+0{,}00004414x\\
\beta'''&=+0{,}001543+0{,}00005995x\\
\beta^{\mathrm{IV}}&=+0{,}000000-0{,}0001584x
\end{aligned}
\]
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\gamma&=0\\
\gamma'&=+452{,}28-1{,}0000x\\
\gamma''&=+182{,}14-0{,}5048x\\
\gamma'''&=-888{,}04+2{,}0335x\\
\gamma^{\mathrm{IV}}&=+302{,}44-0{,}6336x
\end{aligned}\qquad
\begin{aligned}
\delta&=+1\\
\delta'&=+13{,}732-0{,}03257x\\
\delta''&=-9{,}050+0{,}01960x\\
\delta'''&=-11{,}133+0{,}02662x\\
\delta^{\mathrm{IV}}&=+20{,}861-0{,}04699x
\end{aligned}
\]

\clearpage\SourceLeaf{128}\HistoricalHead{123}{R}{ANALYSE VON FERNROHREN.}
Gesichtsweite eines myopischen Auges $=k$.\par
\noindent\hspace*{\parindent}Muss seyn
\[
\beta^{\mathrm{IV}}\delta^{\mathrm{IV}}k+1=0.
\]
\noindent\hspace*{\parindent}Für $k=147\ \mathrm{mm}$,
\[
x=2{,}05.
\]
\begin{center}Vergrösserung durch einen Versuch:\end{center}
\[
\frac{3^{0}\,40'\,25''}{10'\,35''}=20{,}83.
\]
\begin{center}Aperturen der Oculare\end{center}
\begin{center}
\GaussNewcommand{\arraystretch}{1.35}\setlength{\tabcolsep}{1em}
\begin{tabular}{c|c}
wegen Gesichtsfeld&[wegen] Helligkeit\\
$[g\gamma'\ ={}]\ 10{,}7$&$0{,}7\ [=\omega\alpha']$\\
$[g\gamma''\ ={}]\ 4{,}3$&$3{,}4\ [=\omega\alpha'']$\\
$[g\gamma'''\ ={}]\ 21{,}0$&$1{,}2\ [=\omega\alpha''']$\\
$[g\gamma^{\mathrm{IV}}\ ={}]\ 7{,}2$&$1{,}7\ [=\omega\alpha^{\mathrm{IV}}].$
\end{tabular}
\end{center}
\noindent\begin{minipage}[t]{.47\linewidth}
\begin{center}Farbiger Rand\end{center}
\[
\begin{array}{l}
+0{,}2746\ [=\alpha'\gamma'f']\\
-0{,}4430\ [=\alpha''\gamma''f'']\\
-0{,}6721\ [=\alpha'''\gamma'''f''']\\
+0{,}4675\ [=\alpha^{\mathrm{IV}}\gamma^{\mathrm{IV}}f^{\mathrm{IV}}]\\\hline
{}[-0{,}3748]
\end{array}
\]
\end{minipage}\hfill\begin{minipage}[t]{.51\linewidth}
\begin{center}Gesichtsfeld $[g]=1^{0}\,21'\,25''$\end{center}
\[ [\tfrac12 g=40'\,45''] \]
\end{minipage}
\[
-0{,}3748\times40'\,45''=-917''
\]
\[
\left[917''\mathbin{.}\frac{\partial n}{n-1}=\right]
917''\times\frac{0{,}0108}{0{,}515}=19''
\]
\[
[19''\mathbin{.}20{,}83=6'\,35''\,2].
\]
\begin{center}\rule{.2\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{129}\HistoricalHead{124}{L}{PHYSIK.\quad NACHLASS.}
\begin{center}[C.]\end{center}
\noindent{\small [S. 309]}
\begin{center}
\textbf{Analyse meines kleinen Ramsdenschen Fernrohrs.}\par\medskip
(Einheit sind Zehntel des Fuss.)
\end{center}
\begin{center}
\GaussNewcommand{\arraystretch}{1.4}\setlength{\tabcolsep}{9pt}
\begin{tabular}{r|c|c|c}
\hline\hline
&[Brennw.]&[Distanzen]&Oeffn[ung]\\
\hline\hline
Obj.&$7{,}866$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$8{,}097$}&$0{,}96$\\
{}[Ocul. 1]&$0{,}702$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$0{,}857$}&$0{,}35$\\
{}[2]&$0{,}837$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$1{,}407$}&$0{,}31$\\
{}[3]&$0{,}842$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$1{,}104$}&$0{,}41$\\
{}[4]&$0{,}585$&&$0{,}29$
\end{tabular}\par\medskip
Blendung $10\ \mathrm{mm}=0{,}306$ [Zehntelfuss]
\end{center}
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\alpha&=+1{,}0000\\
\alpha'&=+0{,}02937\\
\alpha''&=-0{,}10247\\
\alpha'''&=+0{,}05023\\
\alpha^{\mathrm{IV}}&=+0{,}05661
\end{aligned}\qquad\qquad
\begin{aligned}
\beta&=+0{,}12713\\
\beta'&=-0{,}08530\\
\beta''&=-0{,}03712\\
\beta'''&=+0{,}09678\\
\beta^{\mathrm{IV}}&=0
\end{aligned}
\]
\[
\begin{aligned}
\gamma&=0\\
\gamma'&=+8{,}097\\
\gamma''&=+0{,}931\\
\gamma'''&=-14{,}188\\
\gamma^{\mathrm{IV}}&=+5{,}725
\end{aligned}\qquad\qquad
\begin{aligned}
\delta&=+1\\
\delta'&=+10{,}534\\
\delta''&=-9{,}422\\
\delta'''&=-7{,}666\\
\delta^{\mathrm{IV}}&=+17{,}453.
\end{aligned}
\]
\begin{center}
[Aperturen der Ocularlinsen]\par\medskip
\setlength{\tabcolsep}{1em}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{lc|c}
&wegen Helligkeit&[wegen] Gesichtsfeld\\
I.&$0{,}0282\ [=\omega\alpha']$&$0{,}2491\ [=g\gamma']$\\
II.&$0{,}0984\ [=\omega\alpha'']$&$0{,}0303\ [=g\gamma'']$\\
III.&$0{,}0482\ [=\omega\alpha''']$&$0{,}4366\ [=g\gamma''']$\\
IV.&$0{,}0543\ [=\omega\alpha^{\mathrm{IV}}]$&$0{,}1762\ [=g\gamma^{\mathrm{IV}}].$
\end{tabular}\par\medskip
[Gesichtsfeld $g={}]\ 1^{0}\,45'\,50''$\par\medskip
$[\tfrac12g=3175'']$.
\end{center}

\clearpage\SourceLeaf{130}\HistoricalHead{125}{R}{ANALYSE VON FERNROHREN.}
\begin{center}[Farbiger Rand]\end{center}
\[
\begin{array}{r@{\;}r@{\;}r@{\;}r}
[\alpha'\gamma'f'\ ={}]&+0{,}02937+11{,}534&=&+0{,}3385\\
{}[\alpha''\gamma''f''\ ={}]&-0{,}10247+1{,}112&=&-0{,}1140\\
{}[\alpha'''\gamma'''f'''\ ={}]&+0{,}05023-17{,}088&=&-0{,}8583\\
{}[\alpha^{\mathrm{IV}}\gamma^{\mathrm{IV}}f^{\mathrm{IV}}\ ={}]&+0{,}05661+9{,}787&=&+0{,}5540\\\cline{3-4}
&&=&[-0{,}0798]
\end{array}
\]
\[
\left[-0{,}0798\mathbin{.}\frac{g}{2}=\right]-0{,}0798\mathbin{.}3175''=254''
\]
\[
\left[254''\frac{\partial n}{n-1}=\right]254''\times\frac{0{,}0108}{0{,}515}=5''.
\]
\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{131}\NoSourceHead
\begin{center}
[III.]\par\medskip
\Large DIOPTRIK.\par\medskip
\rule{.25\linewidth}{.4pt}\par\medskip
{\normalsize [Aus Scheda An, Cereri, Palladi, Iunoni sacrum, Febr. 1805, S. 70, 71.}\par\medskip
\rule{.25\linewidth}{.4pt}
\end{center}
\noindent\hspace*{\parindent}Drei Gläser, deren Brennweiten [in Fuss]
\[
2{,}090\left[=\frac1f\right],\quad 0{,}353\left[=\frac1{f'}\right],\quad 0{,}152\left[=\frac1{f''}\right]
\]
\noindent [sind,] sollen für ein kurzsichtiges Auge, dessen Gesichtsweite $=0{,}4$ ist, zu einem Fernrohre arrangirt werden in welchem der farbige Rand gehoben ist.
\begin{center}[I\textsuperscript{te} Hypothese.]\end{center}
\[
h=1{,}937,\qquad h'=0{,}2079
\]
\[
\begin{aligned}
\alpha&=1\\
\beta&=0{,}47847\\
\alpha'&=-0{,}07321\\
\beta'&=-0{,}68584\\
\alpha''&=-0{,}06938\\
\beta''&=+0{,}22939
\end{aligned}\qquad\qquad
\begin{aligned}
\gamma&=0\\
\delta&=1\\
\gamma'&=1{,}937\\
\delta'&=4{,}4867\\
\gamma''&=-1{,}0042\\
\delta''&=-11{,}0933.
\end{aligned}
\]
\begin{center}[Berechnung des farbigen Randes:]\end{center}
\[
\partial\delta'\left[=\gamma'f'\frac{\partial n}{n-1}\right]
=5{,}4867\mathbin{.}\left[\frac{\partial n}{n-1}\right],
\]
\[
\partial\gamma''\left[=h'\gamma'f'\frac{\partial n}{n-1}
=h'(\delta+\delta')\frac{\partial n}{n-1}\right]
=1{,}1407\mathbin{.}\left[\frac{\partial n}{n-1}\right],
\]
\[
\partial\delta''\left[=\{(f''h'-1)(\delta'+\delta)+(\delta''+\delta')\}\frac{\partial n}{n-1}\right]
=-4{,}5887\mathbin{.}\left[\frac{\partial n}{n-1}\right],
\]
\clearpage\SourceLeaf{132}\HistoricalHead{127}{R}{DIOPTRIK.}
\[
\begin{array}{r@{\quad}l}
[\alpha''\partial\delta''={}]&+0{,}31836\mathbin{.}\left[\frac{\partial n}{n-1}\right]\\[5pt]
{}[-\beta''\partial\gamma''={}]&\phantom{+}0{,}26166\mathbin{.}\left[\frac{\partial n}{n-1}\right]\\[5pt]\hline
{}[\alpha''\partial\delta''-\beta''\partial\gamma''={}]&+0{,}0567\mathbin{.}\left[\frac{\partial n}{n-1}\right].
\end{array}
\]
\begin{center}[II\textsuperscript{te} Hypothese.]\end{center}
\[
h=1{,}947,\qquad h'=0{,}2036
\]
\[
\begin{aligned}
\alpha&=1\\
\beta&=0{,}47847\\
\alpha'&=-0{,}06842\\
\beta'&=-0{,}67230\\
\alpha''&=-0{,}06846\\
\beta''&=+0{,}22190
\end{aligned}\qquad\qquad
\begin{aligned}
\gamma&=0\\
\delta&=1\\
\gamma'&=1{,}947\\
\delta'&=4{,}5156\\
\gamma''&=-1{,}0276\\
\delta''&=-11{,}2781.
\end{aligned}
\]
\begin{center}[Berechnung des farbigen Randes:]\end{center}
\[
\begin{aligned}
\partial\delta'&=5{,}5156\mathbin{.}\left[\frac{\partial n}{n-1}\right],\\[4pt]
\partial\gamma''&=1{,}1230\mathbin{.}\left[\frac{\partial n}{n-1}\right],\\[4pt]
\partial\delta''&=-4{,}8899\mathbin{.}\left[\frac{\partial n}{n-1}\right],\\[4pt]
{}[\alpha''\partial\delta''={}]&\ +0{,}33476\mathbin{.}\left[\frac{\partial n}{n-1}\right],\\[4pt]
{}[-\beta''\partial\gamma''={}]&\ -0{,}24919\mathbin{.}\left[\frac{\partial n}{n-1}\right],\\[4pt]
{}[\alpha''\partial\delta''-\beta''\partial\gamma''={}]&\ +0{,}0856\mathbin{.}\left[\frac{\partial n}{n-1}\right].
\end{aligned}
\]
\begin{center}III\textsuperscript{te} Hypothese.\end{center}
\[
[h={}]\ 1{,}917,\qquad [h'={}]\ 0{,}2165
\]
\[
\begin{aligned}
[\alpha&=1\\
\beta&=0{,}47847\\
\alpha'&=-0{,}08277\\
\beta'&=-0{,}71295\\
\alpha''&=-0{,}07158\\
\beta''&=+0{,}24203
\end{aligned}\qquad\qquad
\begin{aligned}
\gamma&=0\\
\delta&=1\\
\gamma'&=1{,}917\\
\delta'&=4{,}43059\\
\gamma''&=-0{,}95778\\
\delta''&=-10{,}73177.
\end{aligned}
\]
\clearpage\SourceLeaf{133}\HistoricalHead{128}{L}{PHYSIK.\quad NACHLASS.}
\begin{center}Berechnung des farbigen Randes:\end{center}
\[
\begin{aligned}
\partial\delta'&=5{,}4306\mathbin{.}\frac{\partial n}{n-1},\\[4pt]
\partial\gamma''&=1{,}1757\mathbin{.}\frac{\partial n}{n-1},\\[4pt]
\partial\delta''&=-3{,}99698\mathbin{.}\frac{\partial n}{n-1},\\[4pt]
\alpha''\partial\delta''&=0{,}2861\mathbin{.}\frac{\partial n}{n-1},\\[4pt]
-\beta''\partial\gamma''&=-0{,}2883\mathbin{.}\frac{\partial n}{n-1},\\[4pt]
\text{farbiger Rand}\quad\alpha''\partial\delta''-\beta''\partial\gamma''&=-0{,}0024\mathbin{.}\frac{\partial n}{n-1}].
\end{aligned}
\]
\noindent\hspace*{\parindent}Ort des Auges $0{,}089$\par
\noindent\hspace*{\parindent}Blendung v[om] Objectiv $0{,}116$\par
\noindent\hspace*{\parindent}Gesichtsfeld $4^{0}\,18'$.
\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\ifOmitOtherRights\par\noindent\OtherRightsOmittedText{Clemens Schaefer and Hans Boegehold}\par\else\input{parts/dioptrik_explanations_133b_135.tex}\fi
\clearpage\begingroup
\SourceLeaf{136}\NoSourceHead
\GaussNewcommand{\IVpoint}{\mathpunct{\vcenter{\hbox{.}}}}
\begin{center}
[IV.]\par\bigskip
\textbf{AUFGABE [AUS DER DIOPTRIK].}\par\medskip
\rule{.40\linewidth}{.4pt}\par
[Aus Handbuch 19, Be, S. 90.]\par
\rule{.40\linewidth}{.4pt}
\end{center}
\noindent\hspace*{\parindent}Ein Lichtstral fällt auf eine Kugelfläche, deren Halbmesser $=r$, Brechungsverhältniss $n:1$ ist. Abscissen $x$ werden vom Centrum gezählt. Vor der Brechung sind die Gleichungen der Lichtbahn
\[
\begin{aligned}
y&=\alpha+\mu x\\
z&=\beta+\nu x,
\end{aligned}
\]
\noindent nach der Brechung hingegen
\[
\begin{aligned}
y&=\alpha'+\mu'x\\
z&=\beta'+\nu'x.
\end{aligned}
\]
\noindent Man soll $\alpha',\beta',\mu',\nu'$ aus $\alpha,\beta,\mu,\nu$ bestimmen.

Ist $\mu=0$, $\nu=0$, so trifft der gebrochene Stral die Axe in
\[
x=\frac{\surd(nnrr-\alpha\alpha-\beta\beta)+\surd(rr-\alpha\alpha-\beta\beta)}{nn-1}
\]
\noindent und man hat
\[
\begin{aligned}
\alpha'&=\alpha\mathbin{.}\frac{\surd(nnrr-\alpha\alpha-\beta\beta)+\surd(rr-\alpha\alpha-\beta\beta)}{\surd(nnrr-\alpha\alpha-\beta\beta)+nn\surd(rr-\alpha\alpha-\beta\beta)}\\[6pt]
\mu'&=-\frac{\alpha(nn-1)}{\surd(nnrr-\alpha\alpha-\beta\beta)+nn\surd(rr-\alpha\alpha-\beta\beta)}\IVpoint
\end{aligned}
\]

Ist $\beta=0$, $\nu=0$, so hat man,
\[
\begin{aligned}
\surd((1+\mu\mu)rr-\alpha\alpha)&=P\\
\surd((1+\mu\mu)nnrr-\alpha\alpha)&=Q\\
nnP+Q+\alpha\mu(nn-1)&=N
\end{aligned}
\]
\noindent gesetzt,
\par\HistoricalFoot{}{17\textsuperscript{*}}
\clearpage\SourceLeaf{137}\HistoricalHead{132}{L}{PHYSIK.\quad NACHLASS.}
\[
\begin{aligned}
\alpha'&=\frac{\alpha(P+Q)}N=\alpha-\frac{\alpha(nn-1)(P+\alpha\mu)}N\\[6pt]
\mu'&=\mu-\frac{\alpha(1+\mu\mu)(nn-1)}N\IVpoint
\end{aligned}
\]
\noindent\hspace*{\parindent}Macht man
\[
\alpha=\lambda\surd(1+\mu\mu),\qquad \alpha'=\lambda'\surd(1+\mu'\mu'),
\]
\noindent so wird
\[
\begin{aligned}
\lambda'&=\frac\lambda n\\[6pt]
\mu'&=\mu-\frac{\lambda(1+\mu\mu)(nn-1)}{nn\surd(rr-\lambda\lambda)+\surd(nnrr-\lambda\lambda)+(nn-1)\lambda\mu}\IVpoint
\end{aligned}
\]
\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\ifOmitOtherRights\par\noindent\OtherRightsOmittedText{Clemens Schaefer}\par\else\input{parts/dioptrik_IV_explanations_137b_139.tex}\fi
\clearpage\begingroup
\SourceLeaf{140}\NoSourceHead
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\Vroot}{\mathord{\vcenter{\hbox{\Large$\surd$}}}}
\GaussNewcommand{\Vpoint}{\mathpunct{\vcenter{\hbox{.}}}}
\begin{center}
[V.]\par\bigskip
\textbf{ACHROMATISCHE DOPPELOBJECTIVE, OHNE RÜCKSICHT\\
AUF DICKE UND ABSTAND.}\par\medskip
\rule{.44\linewidth}{.4pt}\par
[Aus Handbuch 21, Bg, S. 29, 30.]\par
\rule{.44\linewidth}{.4pt}
\end{center}
\begin{center}
\begingroup\fontsize{9}{12}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{lcccccccl}
$(1+m):1$&Brechungsverhältniss&der&rothen&Strahlen&in&der&ersten&Linse;\\
$(1+m'):1$&»&»&»&»&»&»&zweiten&»\quad;\\
$(1+M):1$&»&»&violetten&»&»&»&ersten&»\quad;\\
$(1+M'):1$&»&»&»&»&»&»&zweiten&»\quad;
\end{tabular}\endgroup
\end{center}
\noindent $\frac1\rho,\frac1\sigma,\frac1{\rho'},\frac1{\sigma'}$ Halbmesser der Flächen, positiv, wenn convex;\par
\noindent $p,P$ erste Vereinigungsweite für rothe und violette Strahlen;\par
\noindent\hspace*{.5em}$\omega$\quad Brennweite.

[Dann ist:]
\begin{align}
\rho+\sigma&=\frac1{mp}\tag*{[1]}\\[4pt]
\rho-\sigma&=\frac{2m+4}{m+3}\mathbin{.}\frac1p+\frac{(m+1)\surd(4m+3)}{m(m+3)}\mathbin{.}\frac1p\surd(l-1)\tag*{[2]}\\[4pt]
\rho'+\sigma'&=\frac1{m'}\left(\frac1\omega-\frac1p\right)\tag*{[3]}\\[4pt]
\rho'-\sigma'&=\frac{2m'+4}{m'+3}\left(\frac1\omega+\frac1p\right)+\frac{(m'+1)\surd(4m'+3)}{m'(m'+3)}\left(\frac1\omega-\frac1p\right)\surd(l'-1);\tag*{[4]}
\end{align}
\noindent [Bedingung, dass die sphärische Aberration, die durch beide Linsen des Doppelobjektivs erzeugt wird, verschwindet:]
\begin{equation}
\begin{aligned}
0={}&\frac{(m+1)(4m+3)}{mm(m+3)}\mathbin{.}\frac l{p^3}
+\frac{(m'+1)(4m'+3)}{m'm'(m'+3)}l'\left(\frac1\omega-\frac1p\right)^3\\
&-\frac{4(m'+1)}{m'+3}\mathbin{.}\frac1{\omega p}\left(\frac1\omega-\frac1p\right)\Vpoint
\end{aligned}\tag*{[5]}
\end{equation}

Man setze
\begin{equation}
a=\frac{m(m+1)(4m+3)}{(m+3)(M-m)^3}\tag*{[6]}
\end{equation}
\clearpage\SourceLeaf{141}\HistoricalHead{136}{L}{PHYSIK.\quad NACHLASS.}
\begin{align}
b&=\frac{m'(m'+1)(4m'+3)}{(m'+3)(M'-m')^3}\tag*{[7]}\\[5pt]
c&=\frac{m'(m'+1)}{m'+3}\mathbin{.}\frac{4m(mM'-m'M)}{(M-m)^2(M'-m')^2}\tag*{[8]}\\[5pt]
e&=\frac{2m(m+2)}{m+3}\tag*{[9]}\\[5pt]
f&=\frac{(m+1)\surd(4m+3)}{m+3}\Vroot\frac{a-b+c}{a}\tag*{[10]}\\[5pt]
e'&=\frac{2(m'+2)}{m'+3}\mathbin{.}\frac{2mM'-m'M-mm}{m-M}\tag*{[11]}\\[5pt]
f'&=\frac{(m'+1)\surd(4m'+3)}{m'+3}\Vroot\frac{a-b+c}{b}\Vpoint\tag*{[12]}
\end{align}
\noindent So wird
\begin{align}
\frac{\rho-\sigma}{\rho+\sigma}&=e+f\operatorname{tang}\psi\tag*{[Ia]}\\[5pt]
\frac{\rho'-\sigma'}{\rho'+\sigma'}&=e'+f'\sec\psi,\tag*{[Ib]}
\end{align}
\noindent wo $\psi$ willkürlich angenommen werden kann, wenn bloss die rothen Strahlen genau vereinigt werden sollen.

Will man bloss die violetten Strahlen vereinigen, so setze man
\begin{align}
\frac{\rho-\sigma}{\rho+\sigma}&=E+F\operatorname{tang}\Psi,\tag*{[IIa]}\\[5pt]
\frac{\rho'-\sigma'}{\rho'+\sigma'}&=E'+F'\sec\Psi,\tag*{[IIb]}
\end{align}
\noindent wo die Formeln für $E,F,E',F'$ aus denen für $e,f,e',f'$ entstehen, wenn bloss alle kleinen Buchstaben mit den grossen vertauscht werden. Bestimmt man $\psi$ und $\Psi$ so, dass allen vier Gleichungen zugleich Genüge geschieht, so werden alle Strahlen vereinigt;
\[
\frac{\rho'+\sigma'}{\rho+\sigma}=-\frac{M-m}{M'-m'}\Vpoint
\]
\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\noindent\hspace*{\parindent}Noch einfacher wird folgendes Verfahren seyn
\[
\frac{M-m}{M'-m'}=\theta,\qquad p=\omega\left(1-\frac{m'}m\theta\right)
\]
\[
\begin{aligned}
a&=\frac{m(m+1)(4m+3)}{m+3}\\[5pt]
b&=\frac{m'(m'+1)(4m'+3)\theta^3}{m'+3}\\[5pt]
c&=\frac{m'(m'+1)}{m'+3}\mathbin{.}4mm\theta\left(1-\frac{m'\theta}m\right)
\end{aligned}
\]
\clearpage\SourceLeaf{142}\HistoricalHead{137}{R}{ACHROMATISCHE DOPPELOBJECTIVE, OHNE RÜCKSICHT AUF DICKE UND ABSTAND.}
\[
\begin{aligned}
e&=\frac{2m(m+2)}{m+3}\\[5pt]
f&=\frac{(m+1)\surd(4m+3)}{m+3}\Vroot\frac{a-b+c}{a}\\[5pt]
e'&=-\frac{2(m'+2)}{m'+3}\mathbin{.}\frac{2m-m'\theta}{\theta}\\[5pt]
f'&=\frac{(m'+1)\surd(4m'+3)}{m'+3}\Vroot\frac{a-b+c}{b}
\end{aligned}
\]
\[
\begin{aligned}
\frac{\rho-\sigma}{\rho+\sigma}&=\frac{2m(m+2)}{m+3}+\frac{(m+1)\surd(4m+3)}{m+3}\Vroot\frac{a-b+c}{a}\mathbin{.}\operatorname{tg}\psi\\[6pt]
\frac{\rho'+\sigma'}{\rho+\sigma}&=-\theta\\[6pt]
\frac{\rho'-\sigma'}{\rho+\sigma}&=+\frac{2(m'+2)}{m'+3}\mathbin{.}m\left(2-\frac{m'}m\theta\right)\\
&\qquad+\frac{(m'+1)\surd(4m'+3)}{m'+3}\mathbin{.}\Vroot\frac{a-b+c}{b}\mathbin{.}\theta\sec\psi
\end{aligned}
\]
\[
1-\frac{M'\theta}M=\frac mM\left(1-\frac{m'}m\theta\right)\Vpoint
\]
\begin{center}[Numerische Berechnung.]\end{center}
\[
\begin{array}{r@{\qquad}r@{\;}c@{\;}l}
m=0{,}504348&M-m&.\,.\,.\,.\,.&8{,}3350164\\
M=0{,}525976&M'-m'&.\,.\,.\,.\,.&8{,}6011905\\
m'=0{,}581810&\theta&.\,.\,.\,.\,.\,.\,.&9{,}7338259\\
M'=0{,}621730&m'&.\,.\,.\,.\,.\,.\,.&9{,}7647812
\end{array}
\]
\[
\begin{array}{r@{\;}l}
\theta m'=&0{,}31521514\\
m-\theta m'=&0{,}18913286\\
{}[\log(m-\theta m')=]&9{,}2767670
\end{array}
\]
\noindent\hspace*{\parindent}[Hier folgen Berechnungen der Konstanten $a,b,c,$ . . . $A,B,C,$ . . ., die schliesslich folgendes Resultat ergeben:]

Also
\[
\begin{aligned}
\frac{\rho-\sigma}{\rho+\sigma}&=0{,}7208547+0{,}8859269\operatorname{tg}\psi\\
&=0{,}7536083+0{,}8974447\operatorname{tg}\Psi\\[5pt]
\frac{\rho'-\sigma'}{\rho+\sigma}&=0{,}9974386+1{,}1353112\sec\psi\\
&=1{,}0353119+1{,}1407444\sec\Psi.
\end{aligned}
\]
\noindent Dieser Gleichung geschieht Genüge, wenn man setzt
\par\HistoricalFoot{XI1.}{18}
\clearpage\SourceLeaf{143}\HistoricalHead{138}{L}{PHYSIK.\quad NACHLASS.}
\[
\begin{aligned}
\frac{\rho-\sigma}{\rho+\sigma}&=+1{,}8334367\\[4pt]
\psi&=321^{0}\,28'\,13''{,}40\\
\Psi&=320^{0}\,16'\,8''{,}79\\[4pt]
\frac{\rho'-\sigma'}{\rho+\sigma}&=+2{,}8200047.
\end{aligned}
\]
\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\ifOmitOtherRights\par\noindent\OtherRightsOmittedText{Clemens Schaefer and Hans Boegehold}\par\else\input{parts/dioptrik_V_explanations_143b_147.tex}\fi
\clearpage\begingroup
\SourceLeaf{148}\NoSourceHead
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}
[VI.]\par\bigskip
\textbf{REFLEXION VON DER HINTERN FLÄCHE EINER LINSE.}\par\medskip
\rule{.44\linewidth}{.4pt}\par
[Aus Handbuch 19, Be, S. 230.]\par
\rule{.44\linewidth}{.4pt}
\end{center}
\begin{center}
\GaussFigure{o-027}{\begin{tikzpicture}[x=.011cm,y=.011cm,line width=.45pt]
\draw (48,0)--(1015,0);
\draw (187,172) .. controls (139,128) and (113,57) .. (113,0)
 .. controls (113,-65) and (144,-130) .. (188,-173);
\draw (187,172) .. controls (211,99) and (219,52) .. (219,0)
 .. controls (219,-65) and (210,-127) .. (188,-173);
\draw (142,6)--(142,-6);
\draw (434,10)--(434,-10);
\draw (962,10)--(962,-10);
\node[below,inner sep=2pt] at (142,-5) {$E$};
\node[below,inner sep=2pt] at (235,-5) {$N$};
\node[below,inner sep=2pt] at (434,-5) {$F$};
\node[below,inner sep=2pt] at (434,-44) {\itshape Brennpunkt};
\node[below,inner sep=2pt] at (962,-5) {$E'$};
\end{tikzpicture}}
\end{center}
\noindent\begin{tabular}{@{}l@{\quad}p{.91\linewidth}@{}}
$r$&Halbmesser der Vorderfläche, welche die Axe in $N$ trifft,\\
$r^{*}$&Halbmesser der Hinterfläche, an welcher die Reflexion geschieht,
\end{tabular}
\[
\frac{r}{n-1}=f,\quad\frac{r^{*}}{n}=f^{*},
\]
\noindent Dicke $=ne$.

In Beziehung auf das System von zwei Brechungen und Eine Reflexion,
\begin{center}
$F$ Brennpunkt, $E$ erster, $E'$ zweiter Hauptpunkt,\\
$E'-E=2F=$ doppelte Brennweite.
\end{center}
\noindent Die Coordinaten werden als wachsend betrachtet in dem Sinn der Bewegung der rückkehrenden Lichtstrahlen.
\begin{center}\textbf{\textls[120]{Formeln.}}\end{center}
\begin{align}
E&=N-\frac{ef}{f-e}\tag*{I.}\\[5pt]
E'&=N+\frac{(f^{*}-e)f}{f^{*}+f-e}\tag*{II.}\\[5pt]
E'-E&=2F=\frac{fff^{*}}{(f-e)(f+f^{*}-e)}.\tag*{III.}
\end{align}
\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\clearpage\SourceLeaf{149}\HistoricalHead{144}{L}{PHYSIK.\quad NACHLASS.}
\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}
\begin{center}\rule{.30\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{150}\NoSourceHead
\begin{center}
\textbf{\Large\textls[120]{BRIEFWECHSEL.}}\par\bigskip
[1.]\par\medskip
\textbf{\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 10. Junius 1810.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, S. 43.]\par
\rule{.75\linewidth}{.4pt}
\end{center}
\noindent\hspace*{\parindent}\{Schon wieder, werthester Freund! werden Sie mit einem Briefe heimgesucht! und sogar mit einem Briefe, der eine Bitte enthält. \textsc{Repsold} hat seine Schüsseln schon aus dem groben gedreht, und was selten bey ihm kommt, grade Zeit, die Arbeit zu beginnen. Er ist zu blöde, selbst zu bitten, glaubt aber, Sie würden vielleicht, wenn Sie seine Noth wüssten, ihm zu Hülfe kommen. Ich würde ihm gerne nach der \textsc{Klügel}schen Theorie in \textsc{Gilberts} Annal. Jahrg. 1810 Stück 3, sein 8füssiges Objectiv berechnen, indessen traue ich den Formeln K.s nicht, der schon früher nach dem vollkommensten, noch das \textls[120]{allervollkommenste} (\textit{sic}) Objectiv angab. Ich habe keine Zeit, die Formeln zu prüfen und ganz die Dioptrik zu treiben. Sie sehen also, in welcher Noth wir sind, wenn Sie uns nicht zu Hülfe kommen. Ich glaube Ihnen schon in einem vorigen Briefe gemeldet zu haben, dass das Objectiv 8 Fuss Brennweite haben soll. Bey dem Glase dazu ist
\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{cccc l r c r}
mittler.&Brech.&Verh.&des&Kronglases&$1{,}5157$,&Zerstreuung&$0{,}0051$\\
»&»&»&»&Flintglases&$1{,}6109$,&»&$0{,}0090$
\end{tabular}\endgroup
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\}
\HistoricalFoot{XI1.}{19}
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{151}\HistoricalHead{146}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\begin{center}
[2.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 25. Junius 1810.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, S. 45 f.]\par
\rule{.75\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}\textsc{Repsolds} Wunsch, dass zwei von den vier Flächen einerlei Halbmesser bekommen, lässt sich nicht erfüllen, wenn die Bedingung Statt finden soll, dass die dritte Fläche einen kleinern Halbmesser habe, als die zweite. Sie können sich davon leicht selbst überzeugen, wenn Sie folgende 4 Formeln näher prüfen, wodurch nach \textsc{Repsolds} Angaben über die Brechungs- und Zerstreuungsverhältnisse die 4 Halbmesser $f,g,f',g'$ dargestellt werden, wenn die Brennweite 96 Zoll werden und die Abweichung, wegen Gestalt der Gläser und wegen der Farben gehoben werden sollen. Diese Form ist mir eigenthümlich und wie ich glaube, die zierlichste, die man finden kann:
\[
\begin{aligned}
\frac1f&=+0{,}0556255-0{,}0276427\operatorname{tang}\varphi\\[5pt]
\frac1g&=+0{,}0083843+0{,}0276427\operatorname{tang}\varphi\\[5pt]
\frac1{f'}&=+0{,}0129083-0{,}0339803\operatorname{secans}\varphi\\[5pt]
\frac1{g'}&=-0{,}0498917+0{,}0339803\operatorname{secans}\varphi.
\end{aligned}
\]

Der Winkel $\varphi$ kann nach Gefallen angenommen werden, negative Halbmesser zeigen \textls[120]{hohle} Flächen an.

Bei diesen Formeln ist die Dicke der Gläser nicht in Betrachtung gezogen. Mit Rücksicht auf diese werden einige Abänderungen nöthig; ich habe ein System von Werthen auf das schärfste berechnet, wodurch die äussern Farben bei den sehr nahe an der Axe [verlaufenden Strahlen] und zugleich die mittlern [Strahlen], die in einem Abstande von 2 Zoll von der Axe [verlaufen,] genau in einen Punkt zusammengebracht werden, und mir dabei die Bedingung vorgeschrieben, dass die 2\textsuperscript{te} und die 3\textsuperscript{te} Fläche nicht viel verschieden seyn sollen; je ungleicher man sie nimmt, desto kleiner wird der Halbmesser der ersten Fläche, und man wünscht kleine Halbmesser so viel [wie] möglich zu vermeiden.
\clearpage\SourceLeaf{152}\HistoricalHead{147}{R}{GAUSS, SCHUMACHER.}
\begin{center}
Maassen für ein Doppelobjectiv von 96 Zoll Brennweite,\\
5 Zoll Öffnung:
\end{center}
\begingroup\small
\[
\begin{array}{r@{\;}c@{\quad}c}
&&\text{Dicke in der Axe}\\[-2pt]
\begin{array}{r}\text{Halbmesser der Flächen des Convexglases}\\\vphantom{42}\end{array}
&\left.\begin{array}{r@{\,}l}26^{\mathrm{Zoll}}&{,}202\\42&{,}972\end{array}\right\}&0{,}21\\[7pt]
\begin{array}{r}\text{des Concavglases}\\\vphantom{100}\end{array}
&\left.\begin{array}{r@{\,}l}39&{,}985\\100&{,}845\end{array}\right\}&0{,}11
\end{array}
\]\endgroup

Ich bin überzeugt, dass, wenn die Brechungs- und Zerstreuungsverhältnisse genau so sind, wie \textsc{Repsold} sie gefunden hat, und die Flächen genau kugelförmig werden, dieses Glas eine sehr gute Wirkung thun muss. . . . . . . . .
\bigskip\begin{center}
[3.]\par\medskip
\textbf{\textsc{Schumacher} an \textsc{Gauss}.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, S. 52.]\par
\rule{.75\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}\{\textsc{Repsold} hat jetzt nach vieler Mühe zwey Objective nach Ihrer Formel gefertigt. Das eine ist schlecht, das andere besser. Ganz lässt sich noch nicht darüber entscheiden, da es noch nicht sicher genug gefasst ist. Der Hauptgrund des Mislingens liegt wohl in der Dünne der Gläser, die so beym Poliren durchbiegen und ihre Gestalt verlieren. Die Brennweite trifft bis auf $0{,}005$ eines Fusses mit der berechneten überein. Er wird Ihnen noch das Minimum der Dicke der Gläser melden, über das sie nicht hinausgehen dürfen, ohne durchzubiegen, und dann um Modification Ihrer Formeln danach bitten.
\begin{flushright}d. 6\textsuperscript{ten} Sept. [1810].\end{flushright}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}\textsc{Repsold} hat jetzt die Fassung fertig, mit $\frac12$ Zoll Blendung thut es jetzt eben so viel, als das 6füssige, das Sie auf der hiesigen Sternwarte gesehen haben, aber auch nicht mehr, wie es doch wohl seyn sollte. Es ist immer ein vortreffliches Fernrohr, aber würde gewiss, wenn die Gläser nicht
\par\HistoricalFoot{}{19\textsuperscript{*}}
\clearpage\SourceLeaf{153}\HistoricalHead{148}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\noindent durchgebogen wären, noch mehr thun. \textsc{Repsold} wünscht für die Decimaleintheilung des Fusses und der Öffnung die er machen kann, $=0^{\mathrm F}{,}38$, die Formeln so eingerichtet, dass das Convexglas in der Axe
\begin{center}$0^{\mathrm F}{,}025$ dick seyn kann,\end{center}
\noindent und das Concavglas ebenda
\begin{center}$0^{\mathrm F}{,}018$ seyn kann;\end{center}
\noindent statt dass z. B. bey diesem letzten Sie bey der Berechnung nur $0^{\mathrm F}{,}009$ angenommen haben.

Das jetzt vollendete Fernrohr hat in der Axe
\begin{center}
bey dem convexen $0^{\mathrm F}{,}021$,\\
bey dem concaven $0^{\mathrm F}{,}012$,
\end{center}
\noindent die Brennweite $=8^{\mathrm F}{,}06$. Ein wenig färbt es noch bey Fixsternen. . . . . . .\}
\bigskip\begin{center}
[4.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 6. Oktober 1810.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, S. 54.]\par
\rule{.75\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Dass das Objectiv, welches \textsc{Repsold} geschliffen, nicht ganz nach seiner Erwartung ausgefallen ist, thut mir leid. Ich will die Rechnung noch einmal für eine etwas grössere Dicke der Gläser wiederholen, wozu ich bisher noch nicht habe kommen können, da ich die auf meine erste Rechnung sich beziehenden Papiere verlegt und bisher nicht Zeit gehabt habe, mich ganz von neuem wieder hineinzusetzen. Ich glaube aber, dass eine etwas vergrösserte Dicke die Dimensionen nur wenig verändern wird. . . . . . . . . . . . . . . .
\bigskip\begin{center}
[5.]\par\medskip
\textbf{\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 10. November 1810.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, S. 58.]\par
\rule{.75\linewidth}{.4pt}
\end{center}
\noindent\hspace*{\parindent}\{\textsc{Repsold} hat jetzt nach Ihren Formeln, werthester Freund, ein zweytes Objectiv vollendet, das ohnerachtet das Glas Streifen hat, vortreffliche
\clearpage\SourceLeaf{154}\HistoricalHead{149}{R}{GAUSS, SCHUMACHER, OLBERS.}
\noindent Wirkung thut. Es sitzt schon im Passageninstrumente und zeigt bey hellem Tage Mizar als Doppelstern. Beyde Sterne sind keine $20''$ von einander entfernt. Alle Sterne der vierten Grösse kann man jetzt bey Tage beobachten. Er ist voll Dank gegen Sie, muss aber bald, da er französisches Flintglas von \textsc{Cruynes} und \textsc{Lauçon} erhält, unterthänigst bey Ihnen einkommen und um neue Maasse, nach dem neuen Brechungs- und Zerstreuungsverhältniss, bitten? Wollen Sie nicht Ihre Formeln bekannt machen? . . . . . . .\}
\bigskip\begin{center}
[6.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 6. Januar 1811.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, S. 61.]\par
\rule{.75\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Dass \textsc{Repsolds} Glas so gut ausgefallen ist, freuet mich sehr. Wenn er französisches Flintglas erhalten und dessen Zerstreuungskraft durch Versuche geprüft hat, so will ich gern die Krümmungen der Linsen daraus berechnen, allein ich muss dann bitten, mir zugleich die Dimensionen des nach meinen Zahlen geschliffenen Glases wieder mitzutheilen, da ich sie alles Suchens ungeachtet nicht habe wieder auffinden können, und sonst wenn ich ganz von vorn anfangen müsste, eine viel längere Arbeit haben würde. . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{149}{R}{GAUSS, SCHUMACHER, OLBERS.}
\begin{center}
[7.]\par\medskip
\textbf{\textsc{Olbers} an \textsc{Gauss}.\quad Bremen, 10. Juli 1813.}\par\medskip
\rule{.80\linewidth}{.4pt}\par
[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II\,1, S. 524.]\par
\rule{.80\linewidth}{.4pt}
\end{center}
\noindent\{. . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Bei dieser Gelegenheit bitte ich Sie um eine Belehrung. Es scheint mir, dass wir die Aperturen unserer nicht achromatischen Cometensucher viel zu gross machen, wodurch die Bestimmtheit und Schärfe des Bildes leidet, ohne dass wir an Licht gewinnen. Dass die Lichtstärke eines Fernrohrs bei gleicher Durchsichtigkeit der Gläser wie das Quadrat des Durchmessers des Objectiv-Glases sich verhält, ist nur so lange wahr, als der Strahlenbüschel, der aus
\clearpage\SourceLeaf{155}\HistoricalHead{150}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\noindent dem letzten Augenglase kömmt, im Durchmesser kleiner, als der Durchmesser der Pupille unseres Auges ist. Dieser Durchmesser unserer Pupille wird auch des Nachts nicht viel über $2\frac12$ Pariser Linien betragen. Vergrössert nun ein Cometensucher $m$mal, und ist der Durchmesser unserer Pupille $=d$, so ist $md$ die einzig nützliche Apertur des Cometensuchers. Also für 8malige Vergrösserung und $d=2\frac12$ Linien gesetzt, würde $md=20$ Linien seyn. Ist die Apertur grösser, so gewinnt man nichts an Licht, nur der Durchmesser des Strahlenbüschels wird grösser, als ihn die Apertur unserer Pupille fassen kann. Es scheint mir also, dass wir die Objective unserer Cometensucher nie breiter als 2 Zoll, oder wenn wir 10mal vergrössern wollen, höchstens $2\frac12$ Zoll machen sollten. Die von \textsc{Ramsden} sind viel breiter. . . . . . .\}
\bigskip\begin{center}
[8.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 13. September 1813.}\par\medskip
\rule{.80\linewidth}{.4pt}\par
[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II\,1, S. 530.]\par
\rule{.80\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Ihre Bemerkung wegen der Objective schwach vergrössernder Fernröhre ist sehr gegründet. Von zwei übrigens gleichen Cometensuchern, wo bei einem das Objectiv nur eben äqual dem Product ist aus der Vergrösserung in die grösste Öffnung der Pupille, bei dem andern aber grösser, hat das erstere den entschiedenen Vorzug grösserer \textls[120]{Leichtigkeit} und Wohlfeilheit, ohne dass das andere mehr leistete, wenn anders \textls[120]{das Auge genau an seinem Platze steht.} Sobald aber diese Bedingung aufhört, hat man bei letzterem zwar etwas weniger Schärfe, aber keinen Verlust an Helligkeit, was bei ersterem sich umgekehrt verhält. Ich glaube daher, dass es doch wol gut ist, die Öffnung des Objectivs \textls[120]{etwas} grösser zu machen, als jenes Product, aber doch nicht so gross, wie bei den meisten Kometensuchern, die ich unter Händen gehabt habe. . . . . . .
\clearpage\SourceLeaf{156}\HistoricalHead{151}{R}{GAUSS AN SCHUMACHER UND ENCKE.}
\begin{center}
[9.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 7. Juni 1836.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, S. 62.]\par
\rule{.75\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Ich habe mich in der letzten Woche viel mit optischen, namentlich mit den sehr interessanten Beugungsversuchen beschäftigt. \textsc{Schwerdt} hat in diesem Felde recht viel geleistet, um diese höchst mannigfaltigen Erscheinungen, wozu \textsc{Fraunhofer} zuerst den Weg öffnete, aus Einem Princip abzuleiten. Inzwischen bleibt doch noch sehr viel übrig, bis die Theorie als vollständig und erschöpfend angesehen werden kann.
\bigskip\begin{center}
[10.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 3. Juni 1836.}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}In den letzten Wochen habe ich angefangen, mich mit einigen optischen Untersuchungen, namentlich auch mit den Diffractionsversuchen, etwas zu beschäftigen, welche reiche Gegenstände mich fast ebenso sehr zu interessiren anfangen, wie die magnetischen und elektromagnetischen. Beschäftigung mit den letzteren hat inzwischen dabei ihren Fortgang und wir werden in kurzem die interessanten Versuche über die Induction durch den blossen Erdmagnetismus, welche wir schon im März 1835 mit schwächern und im März 1836 mit stärkeren [Apparaten] angestellt hatten, mit noch viel stärkeren zu wiederholen [haben,] um alles auf genaue Zahlenbestimmungen zurückbringen zu können. Bei diesen Versuchen und den damit zusammenhängenden wird, in meinem Inductor, meinem neuen Multiplicator und in einem grossen Inductionsrade zusammen, \textls[120]{eine Meile} übersponnenen Drahts gebraucht werden.\par
\noindent . . . . . . . . . . . . . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{157}\HistoricalHead{152}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\begin{center}
[11.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 19. Januar 1840.}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}In einem Punkte thun Sie meines Erachtens H[errn] \textsc{März} Unrecht, ich meine wegen der Blendgläser. Bei voller Öffnung und hochstehender Sonne springt jedes Glas; auch mir zersprang ein Blendglas am P[assage-]I[nstrument gleich in der ersten Zeit; ich überzeugte mich aber bald, dass dies gar nicht anders sein kann, und machte mir daher gleich selbst Blendkappen von feinem Papier für P. I. und M[ittags-]Kr[eis]. Ich finde die Theorie jenes Vorgangs nirgends berührt, und es scheint, dass manche Physiker davon ganz falsche Vorstellungen haben, da, wenn ich nicht irre \textsc{Munke} (oder war es \textsc{Littrow}?) [es] vor einigen Jahren als etwas Miraculöses betrachtete, dass die Spinnfäden im Brennpunkt eines P. I. nicht verbrennen. Das ist aber ganz natürlich. In der That, ist $m$ die Vergrösserung eines Fernrohrs, die Brennweite $k$mal grösser als der Durchmesser des Objectivs, und setzt man den Sinus des $\odot$ Durchmessers $=\frac1{110}$, so wird, abstrahirt von dem Lichtverlust beim Durchgang durch die Gläser, die Intensität des Sonnenlichtes auf einem Flächenelement sein:
\begin{center}
\begin{tabular}{@{}l@{\;}l@{\quad}p{.76\linewidth}@{}}
1)&$=mm$&vor dem Ocular oder am Platze des Blendglases,\\[4pt]
2)&$=\left(\dfrac{110}{k}\right)^2$&im Brennpunkte oder am Platze der Fäden,
\end{tabular}
\end{center}
\noindent (nemlich die Intensität für einfache Beleuchtung durch die $\odot$ gleich 1 gesetzt).

An Ihrem Fernrohr ist Brennweite 720 Linien, Öffnung, wenn voll, $=43$ Linien, also $k=16\frac34$ und $\frac{110}{k}=6{,}6$. Brauchen Sie also eine 180mahlige Vergrösserung, so ist die erstere Intensität etwa 740mahl grösser als die zweite; für ein gewöhnliches Brennglas ist etwa $k=3$ und auch dann ist die Intensität 1) fast 25mahl stärker. Sie werden, wenn Sie kein Blendglas vorschrauben, und statt dessen ein Stück Zunder vorhalten, diess gleich in Brand gerathen sehen.

Übrigens giebt es gar kein Mittel, jene Intensität zu verändern, wenn man die Vergrösserung beibehält. Aber indem Sie eine Blendkapsel vorstecken, wird der Lichtcylinder vor dem Ocular so viel enger und es wird also von dem Blendglase nur \textls[120]{eine sehr kleine Stelle getroffen}, in welcher aber die Dichtigkeit des Lichtes noch eben so gross ist, wie vorher. . . . . .
\clearpage\endgroup

\clearpage\begingroup
\GaussNewcommand{\DioptrikCurrencyTwelve}{%
\GaussFigure{o-028}{
}}

\SourceLeaf{158}\HistoricalHead{153}{R}{GAUSS AN ENCKE.}
\begin{center}
[12.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 2. Januar 1840.}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Ebenso würden Sie mich verpflichten, wenn Sie mir etwas ausführlichere Auskunft über \textsc{Plössls} Arbeiten, namentlich sogen[annte] dialytische F[ern-]Röhre geben könnten. Irre ich nicht, so habe ich vor einigen Jahren irgendwo bei einer Prüfung der letztern eine Bezugnahme auf Sie gelesen. Ich würde mich also über eine Belehrung freuen (besonders wenn bezüglich auf \textls[120]{grössere} Fernröhre, als in seinem Preiscatalog aufgeführt sind) über die wesentlichsten Umstände, die derjenige wissen müsste, der ähnliches zu acquiriren wünscht: 1) Leistung, etwa durch einige Specialia erläutert, 2) Dimensionen, 3) Zubehör (Stativ eventuell Mikrometer, eingetheilte Kreise), 4) Preis, 5) Zeit, wie lange warten? Können Sie mir derartige Aufschlüsse geben, entweder über \textsc{Plössl} oder auch über \textsc{März}, so werde ich Ihnen dankbar sein; im entgegengesetzten Fall sehen Sie die Frage als gar nicht geschehen an. Ich möchte gern ein anständiges Sehwerkzeug acquiriren; bei der Armseligkeit oder Nullität der für hiesige Sternwarte bereiten Mittel allenfalls aus meiner Tasche. Natürlich ist von einem solchen grossen Fernrohr wie das Ihrige gar keine Rede. Auch eine parallatische Aufstellung hat ohne Neuen Bau hier keinen Werth, aber Azimuthalkreis und Höhenkreis würde ich dabei wünschen (die übrigens nur die Minute sicher und bequem geben dürfen), da man dann (vermöge einer von mir berechneten Hülfstafel)\ \textls[120]{fast eben so schnell und bequem}, wie mit einer parallatischen Aufstellung, jeden Gegenstand finden kann. Können Sie mir also dabei rathen, indem der Maasstab etwa der sein müsste, dass die Kosten höchstens 1000\,\DioptrikCurrencyTwelve\ oder wenigstens nicht viel darüber betrügen? Ich bin etwas mistrauisch gegen öffentliche Anpreisungen geworden; \textsc{Sartorius} hat ein \textsc{Plössl}sches Fernrohr
\par\HistoricalFoot{XI1.}{20}
\clearpage\SourceLeaf{159}\HistoricalHead{154}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\noindent erhalten, wovon er nicht viel rühmen will, ich weiss aber keine nähern Umstände. Ebenso hatte \textsc{Meyerstein} ein Objectiv von \textsc{März} erhalten, was ich gerne als Ablesefernrohr beim Magnetometer hätte gebrauchen mögen, da es stärkere Öffnungen und Vergrösserungen hat, als die jetzt von mir gebrauchten (die Vergrösserung war 60mahl, die sonstigen Dimensionen weiss ich nicht genau mehr). Allein mit der Wirkung dieses Objectives war ich durchaus nicht zufrieden. Dagegen habe ich einige (freilich nur kleinere terrestrische Zug-)Fernröhre von einem gewissen \textsc{Vogtländer} in Wien kürzlich in Händen gehabt, die ich in ihrer Art vortrefflich fand, und ganz entschieden besser, als \textsc{Frauenhofer}sche von derselben Grösse, die ich selbst besitze. . . . . . . .
\bigskip\begin{center}
[13.]\par\medskip
\textbf{\textsc{Encke} an \textsc{Gauss}.\quad Berlin, 12. Januar 1840.}
\end{center}
\noindent\{. . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Von \textsc{Plössls} Arbeiten kenne ich nur ein kleines zweifüssiges Fernrohr, was zu den ersten dialytischen gehört, die er gemacht hat, und was er als eines der besseren den Naturforschern in Wien präsentirte. Es ist nemlich eines der vier mit einem Sternchen bezeichneten. Herr v. \textsc{Buch} kaufte es damals für 140 fl. und hat es hier auf die Sternwarte gegeben. Dieses Fernrohr ist in der That vorzüglich. Seine Vergrösserung geht bis 80mal und entzückte auch \textsc{Hansen} als er hier war so sehr, dass er sogleich den Entschluss fasste, sich auch eines kommen zu lassen. \textsc{Frauenhofer}sche habe ich nicht damit vergleichen können, aber ich ziehe es den hiesigen guten englischen dreifüssigen bei weitem bei gleicher Vergrösserung vor. --- Grössere \textsc{Plössl} habe ich nicht gesehen. Es sind mehrere für die Navigationsschulen angeschafft worden, aber direct dahin abgegangen. . . . . . .\}
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{154}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\begin{center}
[14.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 17. September 1840.}\par\medskip
Hochgeschätztester Freund!
\end{center}
\noindent\hspace*{\parindent}Mein heutiges Schreiben bezieht sich zunächst noch einmal auf die \textsc{Plssöl}schen sogenannten dialytischen Fernröhre. Ich würde mich scheuen,
\par\clearpage\SourceLeaf{160}\HistoricalHead{155}{R}{GAUSS AN ENCKE.}
\noindent Sie noch einmal deshalb zu behelligen, beruhigte mich nicht theils Ihre oft erprobte unermüdliche Gefälligkeit, theils der Umstand, dass meine nachträglichen Fragen sich auf ganz \textls[120]{bestimmte Momente} richten.

Der Hauptgrund weshalb ich über jene Fernröhre zuverlässige Nachrichten wünschte, ist der, dass ich mit dem Gedanken umgehe, ein bewegliches Fernrohr von etwas grösseren Dimensionen zu acquiriren, allenfalls auf meine eigenen Kosten, und zweifelhaft bin, ob ich ein gewöhnliches Münchener oder ein dialytisches vorziehen soll, da von letzteren so viel gerühmt wird. Leider haben meine Bemühungen über letztere etwas Zuverlässiges zu erfahren, noch keinen bestimmten Erfolg gehabt. \textls[120]{Alles} was ich davon weiss, beruht auf vier Quellen:

1) Ihre gefällige Mittheilung in Beziehung auf ein kleines dialytisches Fernrohr, worüber Sie jedoch nichts \textls[120]{näheres}, sondern nur \textls[120]{im allgemeinen} anführen, dass es sehr vorzüglich, und \textsc{Hansen} so entzückt davon gewesen ist, dass er sich entschlossen habe, ein ähnliches zu acquiriren.

2) Eine ähnliche Privatmittheilung von \textsc{Schumacher}, die insofern etwas bestimmter ist, als er anführt, dass er sonst schwer zu erkennende Doppelsterne als solche sehr schön gesehen habe.

3) Ein Aufsatz von \textsc{Jaquin} in \textsc{Baumgartners} Zeitschrift, Bd. 3, S. 57,\ der im Grunde sehr oberflächlich ist, und wegen der Wirkungen sich nur auf Ihr, \textsc{Hansens} und \textsc{Schumachers} Zeugniss und namentlich auf die \textls[120]{Wirkung bei Doppelsternen} bezieht. Das einzige was ich daraus erfahren habe, ist der Umstand, dass \textsc{Plössl} nicht zwei, sondern \textls[120]{drei} Linsen zu gebrauchen scheint; eine grosse Kronglaslinse, eine halb so breite Flintglas, und noch eine, wie es scheint, auch so grosse Kronglaslinse. Vermuthlich stehen die beiden letzten \textls[120]{dicht} zusammen und etwa in der Mitte des Fernrohres; ich habe aber bedauern müssen, dass klare Angaben darüber in jenem Aufsatze fehlen.

4) Eine briefliche Mittheilung von \textsc{Sartorius}, der ein dialytisches Fernrohr für 340 Gulden (20 fl.-Fuss) aus Wien nach Sicilien hat kommen lassen, mit dem er sehr wenig zufrieden ist. Er sagt, dass es wo nicht schlechter, doch gewiss nicht besser sei, wie ein Münchner von demselben Preise, und
\par\HistoricalFoot{}{20\textsuperscript{*}}
\clearpage\SourceLeaf{161}\HistoricalHead{156}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\noindent klagt namentlich über das ausserordentlich kleine Gesichtsfeld und dass z. B. die Planeten nicht farbenfrei seien.

Gegenwärtig interessirt mich nun der Gegenstand noch mehr, als in der oben angegebenen Beziehung in einer andern rein theoretischen; ich bin nemlich mit einer dioptrischen Untersuchung beschäftigt, die ich nächstens drucken zu lassen denke\ und die mich zu dem Schlusse geführt hat, dass die ganze Einrichtung der dialytischen Fernröhre verwerflich sein möchte. Ich betrachte selbst diesen Schluss mit einigem Mistrauen, theils weil ich nie ein solches Fernrohr gesehen habe und meine Rechnungen sich nur auf ungewisse hypothetische Voraussetzungen stützen können, theils weil Sie und \textsc{Schumacher} so rühmlich über Ihre Instrumente urtheilen.

Indessen wird dadurch die Möglichkeit noch nicht ganz ausgeschlossen, dass Sie das Instrument in \textls[120]{Einer} Beziehung so vortrefflich gefunden haben, vortrefflicher als irgend ein anderes von ähnlicher Grösse, dass Sie dadurch vielleicht abgehalten sein könnten, die Prüfung auf \textls[120]{andere} Requisitionen auszudehnen. Es wäre denkbar, dass es in dieser Einen Beziehung ungewöhnliches vielleicht nur zufällig d. i. nicht \textls[120]{als} dialytisches, leistete, und doch wesentlich \textls[120]{als} dialytisches an andern Mängeln leiden müsste.

Am klarsten glaube ich mich auf folgende Art Ihnen verständlich machen zu können.

Zum vollkommenen \textls[120]{Achromatismus} gehören Zwei Bedingungen.

1) Dass das rothe und das blaue Bild (so will ich mich der Kürze wegen ausdrücken) in Eine normal gegen die Fernrohraxe liegende Ebene fallen.

2) \textls[120]{Dass sie gleiche Grösse haben.}

\begingroup\raggedright
Ist die erste Bedingung \textls[120]{allein} erfüllt, so werden Doppelsterne in der Mitte des Gesichtsfeldes äusserst scharf erscheinen können, wenn auch an der zweiten Bedingung beträchtlich viel fehlte, z. B. das rothe und blaue Bild im Verhältniss der Ungleichheit $\frac{51}{50}$ oder so stünden; in diesem Fall werden aber die Doppelsterne nicht mehr recht rein erscheinen, wenn man sie in einer beträchtlichen Entfernung vom Centrum des Gesichtsfeldes betrachtet. Grössere Gegenstände werden nicht \textls[120]{durchaus} zufrieden stellen; das Gesichtsfeld wird um diesen vitalen Fehler zu cachiren sehr verengt werden müssen.\par\endgroup

\clearpage\SourceLeaf{162}\HistoricalHead{157}{R}{GAUSS AN ENCKE.}
\noindent\hspace*{\parindent}Diess alles scheint bei \textsc{Sartorius}’ Fernrohr der Fall zu sein.

Ich finde in allen optischen Büchern die zweite Bedingung nirgends nur einmal erwähnt. Der Grund mag sein, dass bei der gewöhnlichen Einrichtung der achromatischen Objective sie mit der ersten von selbst, wo nicht genau doch sehr nahe erfüllt wird, so dass man, was davon fehlt, nicht bemerkt. Aber meine theoretische Untersuchung ergibt, dass bei einer grossen Trennung der Kronglas und der Flintglaslinse die Erfüllung der zweiten Bedingung \textls[120]{unmöglich} wird. Nur wenn man \textls[120]{drei} Linsen anwendet, und auch die dritte wieder in angemessene beträchtliche Entfernung von der zweiten stellt, würde die Erfüllung der Bedingung möglich werden; ich zweifle aber, dass bei den dialytischen Fernröhren hierin principmässig verfahren ist.

Meine Bitte geht also dahin

1) mich zu unterrichten, ob Ihr Fernrohr ein angemessen grosses Gesichtsfeld hat, wie es Münchner bei ähnlicher Vergrösserung verstatten.

2) Ob Doppelsterne, die beide hell sind, also z. B. Castor in beträchtlicher Entfernung vom Centrum noch ganz rein erscheinen, im gleichen ob Planeten \textls[120]{entfernt vom Centrum}, farblos sind.

Sollten Sie mir über die dialytischen Fernröhre noch andere litterarische Quellen als die bemerkten nachweisen können, werde ich sehr dankbar dafür sein.

In meinen theoretischen Schlüssen weiss ich keinen Fehler zu finden; aber ich bescheide mich, dass man a priori zumahl beim Mangel aller numerischen Data nicht wohl urtheilen kann, in welchem Masse theoretische indicirte Fehler bei der Praxis fühlbar werden. Übrigens bitte ich, was ich von jenen theoretischen Untersuchungen bemerkt habe, vorerst nur wie eine \textls[120]{confidentielle} Mittheilung zu betrachten. Eine baldige Antwort, insofern das Wetter Ihnen eine Prüfung verstattet, würde mir sehr willkommen sein. . . .
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{163}\HistoricalHead{158}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\GaussNewcommand{\DioptrikLetterFifteenDiagram}{%
\GaussFigure{o-029}{\begin{tikzpicture}[x=.005in,y=-.005in,line width=.55pt,line cap=round,line join=round]
\draw (42,71) .. controls (315,53) and (620,47) .. (870,33);
\draw (37,178) .. controls (315,179) and (620,188) .. (870,193);
\draw (870,33) .. controls (903,85) and (906,146) .. (870,193)
  .. controls (833,146) and (835,85) .. (870,33);
\draw (565,67) .. controls (578,100) and (581,143) .. (565,174)
  .. controls (549,145) and (548,100) .. (565,67);
\draw (671,66) -- (714,67) .. controls (705,97) and (705,139) .. (715,171)
  -- (670,170) .. controls (680,139) and (680,97) .. (671,66);
\draw (73,122) circle[radius=17];
\draw (132,122) circle[radius=17];
\node[anchor=west,font=\footnotesize\bfseries] at (88,244) {Objectiv-Linsen};
\node[anchor=west,font=\footnotesize\bfseries] at (784,244) {Ocular.};
\end{tikzpicture}}%
}

\begin{center}
[15.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 9. October 1840.}\par\medskip
\rule{.84\linewidth}{.4pt}\par\smallskip
{\footnotesize [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 406, 407.]}\par\smallskip
\rule{.84\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Da ich eine Gelegenheit habe, ein dialytisches Fernrohr zu acquiriren, wenn ich, ohne es vorher gesehen zu haben (es ist noch in Wien), es übernehmen will, da der Besteller es jetzt nicht braucht, so würde mir angenehm sein, wenn Sie mir vorher von dem Ihrigen noch eine nähere Mittheilung machen wollen. Ich hatte bisher geglaubt, dass es nur zwei (von einander getrennte Linsen) habe, und theoretische Betrachtungen ergeben, dass dann das ganze Princip, nichts taugen würde, d. i. dass gar kein reiner Achromatismus dann möglich ist. Allein nach Einsicht eines übrigens höchst oberflächlichen Aufsatzes von \textsc{Jaquier} in \textsc{Baumgartners} Zeitschrift\ scheint es, dass immer 3 Objectivlinsen da sind. Dann ist allerdings Achromatismus möglich, wenn sie \textls[120]{alle drei} getrennt sind.
\begin{center}\DioptrikLetterFifteenDiagram\end{center}
\noindent\hspace*{\parindent}Aber nach der Beschreibung scheint es, dass die zweite und dritte Linse nahe bei einander stehen, und dann muss ich wieder den vollkommenen Achromatismus bezweifeln. Gründlich a priori urtheilen kann ich freilich nicht, ohne genaue quantitative Data über die drei Brennweiten der drei Linsen und die beiden Distanzen, und so erlaube ich mir kein Urtheil darüber, in wie fern die Unvollkommenheit, welche die Theorie andeutet, in der Ausübung noch fühlbar ist. Unbeschadet dieser Unvollkommenheit könnte ein solches Fernrohr Doppelsterne im \textls[120]{Centrum des Gesichtsfeldes} ganz vortrefflich zeigen, und doch den \textls[120]{andern} Bedingungen, welche man an ein Fernrohr macht, nicht genügen. Betrachten Sie also doch gefälligst einmal z. B. Castor \textls[120]{weit vom Centrum} des Gesichtsfeldes, ob der Zwischenraum noch ganz rein erscheint?, oder ob ein Planet \textls[120]{weit vom Centrum} ganz
\par\clearpage\SourceLeaf{164}\HistoricalHead{159}{R}{GAUSS, SCHUMACHER.}
\noindent farbenfrei erscheint. \textsc{Sartorius} hat ein dialytisches Fernrohr von \textsc{Plössl}, ich glaube für 570 fl. erhalten, womit er \textls[120]{gar nicht zufrieden} ist. Die Venus zeigte stark Farben und das Gesichtsfeld sei ganz ungebührlich klein, verhältnissmässig zu den vorhandenen Vergrösserungen. Beides würde mit den Mängeln, welche die Theorie andeutet (so weit es wie gesagt, ohne genaue quantitative Data möglich ist) übereinstimmen. . . . . . . .
\begin{center}
[16.]\par\medskip
\textbf{\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 12. October 1840.}\par\medskip
\rule{.80\linewidth}{.4pt}\par\smallskip
{\footnotesize \{Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 409.]}\par\smallskip
\rule{.80\linewidth}{.4pt}
\end{center}
\noindent \{. . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Mit den dialytischen Fernröhren ist es mir so gegangen. Ein kleines von etwa 57 Millimeter Öffnung, welches ich von \textsc{Plössl} erhielt, ist vortrefflich, und thut vielleicht etwas mehr als die \textsc{Fraunhofer}schen von $2\frac{1}{2}$ Fuss Brennweite\textsuperscript{*)}.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) Es zeigt $\varepsilon$ Bootis scharf getrennt.}\endgroup\ Nachher verschrieb ich mir ein grösseres von 34 oder 37 Linien Öffnung (nach dem Preise wohl dasselbe, das \textsc{Sartorius} hat), das gar nicht gut ausfiel. 3 oder 4 kleinere, die ich für Freunde verschrieb, waren sehr mittelmässig, ebenso ein paar von derselben Grösse (57 Millimeter), die ich in Petersburg gesehen habe. Jetzt habe ich wieder eines derselben Gattung bekommen, das seit ein paar Jahren bestellt ist, aber für wen, weiss ich nicht mehr, und das in optischer Hinsicht \textls[120]{besser} als mein Fernrohr ist, obgleich die Metall-Arbeit daran schlechter ist. Ich habe gleich \textsc{Plössl} gefragt, für wen es sei, da ich in der langen Zeit die Bestellung vergessen habe. Seit 4 oder 5 Monaten warte ich vergebens auf Antwort, und glaube also es Jedem, der es wünscht, abgeben zu können. Wollen Sie durchaus ein dialytisches Fernrohr, so würde ich sehr zu \textls[120]{diesem} rathen. Der Preis ist 140 fl. Conventions-Münze (20 fl.-Fuss) und etwa 7 Mark für den Transport. Die beiden mittleren Linsen sind in allen \textsc{Plössl}schen Fernröhren fest verbunden, und sogar durch eine Mastix ähnliche Substanz an einander gekittet\textsuperscript{**)}.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{**) Nach \textsc{Jacquins} mündlicher Äußerung.}\endgroup\ \textsc{Steinheil}
\par\clearpage\SourceLeaf{165}\HistoricalHead{160}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\noindent hatte hier ein Fernrohr, bei dem die Entfernung der mittleren Linsen sowohl unter sich, als von der Objectivlinse verändert werden konnte, und meinte, wenn ich recht erinnere, durch Bewegung der einen mittleren Linse die Aberration wegen der Kugelgestalt, durch Bewegung der andern mittleren Linse den Achromatismus corrigiren zu können. Die von Ihnen angegebene Probe habe ich wegen des ungünstigen Wetters noch nicht machen können, werde aber sogleich, wenn sie gemacht ist, darüber berichten.

Ein sehr kleines Gesichtsfeld haben alle dialytischen Fernrohre, die ich gesehen habe, wahrscheinlich um die.\ Verzerrung des Bildes an den Gränzen nicht so merkbar zu machen. Alle haben \textls[120]{eine} einfache Objectivlinse, und in der Mitte \textls[120]{zwei} fest verbundene Linsen, an denen in allen Fällen nichts unter sich zu verändern ist. Bei einem einzigen Fernrohre war ihre Lage gegen die Objectivlinse durch 3 Schrauben, natürlich in engen Gränzen, zu ändern. . . . . . . .\}
\begin{center}
[17.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 24. October 1840.}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Theoretische Untersuchungen über die dialytischen Fernröhre scheinen mir zu ergeben, dass diese ganze Einrichtung nicht viel taugt. Es ist unmöglich, vollkommenen Achromatismus damit zu erreichen. \textls[120]{Nur im Centrum des Gesichtsfeldes} können die Bilder farbenfrei sein, nicht aber in beträchtlicher Entfernung vom Centrum. Daher scheint auch die Klage ihren Grund zu haben, dass diese Fernröhre ein ganz ungebührlich kleines Gesichtsfeld haben. In der That, bei grossen Gesichtsfeldern würde dieser der Theorie nach unvermeidliche Fehler gar zu merklich hervortreten. Ich selbst habe nie eins gesehen, vielleicht erhalte ich aber bald ein solches. . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{160}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\GaussNewcommand{\DioptrikCurrencyTwentyOne}{%
\GaussFigure{o-030}{
}}

\begin{center}
[18.]\par\medskip
\textbf{\textsc{Encke} an \textsc{Gauss}.\quad Berlin, 30. October 1840.}
\end{center}
\noindent \{. . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Über das dialytische Princip kenne ich nur eine Abhandlung von \textsc{Rogers} in den Memoirs der Astronomical Society of London, Vol. III, pag. 229: \textit{On}
\par\clearpage\SourceLeaf{166}\HistoricalHead{161}{R}{GAUSS AN ENCKE.}
\noindent\textit{the construction of large achromatic telescopes}, by \textsc{Alexander Rogers}; Read Apr. 11. 1828. --- Es ist diese Abhandlung, welche eine Prioritätsfrage zwischen \textsc{Rogers} und \textsc{Plössl} hervorgerufen hat, welche wie ich glaube zu Gunsten des erstern entschieden werden muss. Früher hatte ich gesucht, mich etwas mit der Theorie bekannt zu machen, und finde als Notiz bei \textsc{Rogers} Vorschlag beigeschrieben, dass entweder die Winkel, unter welchen die verschiedenfarbigen Strahlen zusammen kommen, oder die Punkte, in welchen sie die Axe schneiden, weiter von einander verschieden sind, als dass man ein gutes Resultat erwarten könnte. \textsc{Plössl} schiene mir durch mechanische Nachhilfe und Probiren der besten Entfernung, in welcher jedes Okular von der zusammengesetzten Linse zu stellen seyn mögte, diese Nachtheile praktisch so viel als möglich ausgeglichen zu haben. Es hat mich ungemein gefreut, dass Ihre Untersuchung ebenfalls Nachtheile der Construktion nachgewiesen hat. . . . . . . .\}
\begin{center}
[19.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 23. Dezember 1840.}
\end{center}
\noindent\hspace*{\parindent}Indem ich Ihnen, hochgeschätztester Freund, hieneben das dialytische Fernrohr mit dem verpflichtetsten Danke zurückschicke, muss ich zugleich um Verzeihung bitten, dass ich es so lange behalten. Schuld hat der Umstand, dass fast gleichzeitig mit dem Empfange ich von \textsc{Schumacher} die Nachricht erhielt, dass er ein ganz ähnliches (neues, schon vor 4 Jahren bestellt gewesenes aber nun disponibel gewordenes) an mich abgeschickt habe. Da sich dadurch die angenehme Gelegenheit eröffnete, zwei Instrumente neben einander zu vergleichen, und ich das Instrument täglich erwarten durfte, so ging in vergeblichem Warten ein Tag nach dem andern hin. Hinterdrein hat sich nun gefunden, dass es erst lange bei dem Spediteur in Hamburg liegen geblieben ist und auf dem Transport durch Fracht fast 3 Wochen zugebracht hat; erst vor 8 Tagen ist es angekommen, und anfangs war es wegen mehrfach mangelhafter mechanischer Arbeit gar nicht zu gebrauchen. Letzteres ist nun redressirt, und so habe ich einige Vergleichungen, freilich nur auf der Erde, angestellt. Die Wirkung der terrestrischen Oculare zeigt sich an beiden Instrumenten so gleich, dass ich keinen Unterschied angeben kann. Die
\par\HistoricalFoot{XI\textsubscript{1}.}{21}
\clearpage\SourceLeaf{167}\HistoricalHead{162}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\noindent stärksten astronomischen Oculare hingegen zeigen einen, obwohl nicht grossen Unterschied zum Vortheil Ihres Instruments. Allein die stärksten Vergrösserungen sind nicht bei beiden Instrumenten dieselben; an dem Ihrigen hatte ich sie früher $=99$ gemessen (die schwächere 62); an dem andern habe ich sie noch nicht bestimmt, allein sie ist augenscheinlich kleiner, vielleicht so wie in \textsc{Plössls} Catalog angegeben wird, 85. Da die Gewinde der Oculareinsätze bei beiden Instrumenten beinahe gleich sind, so liess sich das Ocular des Ihrigen bequem in das andere Instrument einschrauben, und dann war nach meinem Schätzen die Wirkung ganz dieselbe, wie an dem Ihrigen. Ich habe die Absicht, jenes Instrument zu behalten, und ich denke dann künftig noch ein neues Ocular dazu machen zu lassen, da, so viel ich bis jetzt nach der Theorie beurtheilen kann, die \textsc{Plössl}schen nicht dieser gemäss combinirt sind. Ich meine, dass wenigstens für die schwächere Vergrösserung durch eine andere Ocularanordnung \textls[120]{ohne sonstigen Nachtheil} ein grösseres Gesichtsfeld sich erzielen lassen wird.

Was ich Ihnen früher geschrieben habe, nemlich dass das [durch] dialytisch angeordnete Objectivlinsen hervorgebrachte Bild farbenrein \textls[120]{nicht sein kann}, bleibt unumstösslich wahr; allein eine tiefer eindringende Theorie hat mich überzeugt, dass dieses durch die Oculargläser wieder aufgehoben werden [kann] und, worauf es doch am Ende allein ankommt, \textls[120]{im Auge} ein vollkommen farbenreines Bild möglich ist, während diess bei einem Objectiv der gewöhnlichen Einrichtung theoretisch unmöglich ist, wenigstens nicht möglich für mehr als Einen Oculareinsatz. Ich habe einige Bemerkungen darüber einer Abhandlung beigefügt, die der Societät übergeben und jetzt bereits unter der Presse ist;\ schon 2 Bogen [sind] gedruckt. Der Inhalt dieser Abhandlung bezieht sich auf eine mir seit 40---45 Jahren eigenthümliche Weise, die Elemente der Dioptrik zu behandeln, und wovon etwas zu publiciren ich bisher nur darum Abstand genommen hatte, weil mir der Gegenstand gar zu elementarisch schien. Indessen dürfte sie doch wohl nicht überflüssig sein, da die gewöhnliche Behandlungsweise dioptrischer Rechnungen einen Charakter von Ungenauigkeit, ich möchte sagen Rohheit hat, der den mathematischen Sinn sehr beleidigt. \textsc{Bessel} ist, deucht mir, der erste, der in dioptrische Versuche
\par\clearpage\SourceLeaf{168}\HistoricalHead{163}{R}{GAUSS, ENCKE, GERLING.}
\noindent über schon fertige Linsengläser eine anständige Präcision zu bringen gesucht hat;\ nur muss man sich wundern, wie er in den Irrthum gerathen ist, als seien die Erscheinungen bei einem Objectiv von endlicher Dicke genau dieselben, wie sie bei einer im optischen Mittelpunkte des erstern befindlichen Linse von unendlich kleiner Dicke, von derselben Brennweite sein würden. In folge dieses Irrthums hat er eine ganz falsche Brennweite herausgebracht und ich würde mich nicht wundern, wenn der Fehler anstatt (nach seiner Schätzung) $\frac{1}{75000}$ zu sein, $\frac{1}{1500}$ betrüge. Ich muss Sie übrigens bitten, diese Mittheilung nur wie eine \textls[120]{bloss Ihnen vertraulich} gemachte zu betrachten.
\par\noindent . . . . . . . . . . . . . . . . . . . . .
\begin{center}
[20.]\par\medskip
\textbf{\textsc{Encke} an \textsc{Gauss}.\quad Berlin, 31. Dezember 1840.}
\end{center}
\noindent \{. . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Ihrer neuen Abhandlung über das dialytische Fernrohr sehe ich mit umso grösserem Verlangen entgegen, als Sie schon 1812 Ihre Unzufriedenheit mit der Behandlung solcher Aufgaben mir geäussert haben und ich so hoffen darf, dass auch auf diesem Felde wie auf jedem, welches Sie betreten, der neue und wahre Weg gezeigt werden wird. . . . . . . .\}
\begin{center}
[21.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 12. Mai 1841.}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Ich habe vorigen Winter ein kleines dialytisches Fernrohr angeschafft (Kosten cca. 100\,\DioptrikCurrencyTwentyOne) dessen leichte Handhabung und in seiner Art schon reines Bild mir bei \DioptrikMoonTwentyOne\ Betrachtungen viel Genuss macht. . . . . . . .
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{169}\HistoricalHead{164}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\GaussNewcommand{\DioptrikLetterTwentyTwoDiagram}{%
\GaussFigure{o-032}{\begin{tikzpicture}[x=.0058in,y=-.0058in,line width=.55pt,line cap=round,line join=round]
\draw (39,63) .. controls (20,91) and (22,130) .. (42,155)
 .. controls (61,130) and (59,94) .. (39,63);
\draw (39,63) -- (636,118) -- (770,130) -- (870,51);
\draw (42,155) -- (636,118) -- (759,110);
\draw (779,106) -- (869,34);
\draw (765,38) .. controls (749,60) and (748,105) .. (770,130)
 .. controls (786,104) and (782,65) .. (765,38);
\draw (632,62) -- (636,118);
\draw (615,74) -- (650,72);
\node[anchor=south,font=\small] at (39,62) {$C$};
\node[anchor=north,font=\small] at (42,156) {$D$};
\node[anchor=south,font=\small] at (631,61) {$A$};
\node[anchor=north,font=\small] at (638,120) {$B$};
\node[anchor=south,font=\small] at (765,37) {$E$};
\node[font=\small] at (113,106) {$2$};
\node[font=\small] at (705,90) {$1$};
\node[font=\small] at (820,87) {$3$};
\end{tikzpicture}}%
}

\begin{center}
[22.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 27. Junius 1846.}\par\medskip
\rule{.82\linewidth}{.4pt}\par\smallskip
{\footnotesize [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} V, Altona 1863, S. 170.]}\par\smallskip
\rule{.82\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Ich will jedoch eine Bemerkung mittheilen, die sich mir bei Gelegenheit meines diesmaligen Vortrags dargeboten hat; ich habe zwar jetzt nicht Zeit gehabt in dem \textsc{Piper}schen Manuscript\ die betreffende Stelle aufzusuchen, erinnere mich aber, dass Sie in einem früheren Briefe des Gegenstandes, als in dem Manuscript vorkommend, erwähnt haben.

Es ist der Satz, dass beim Gebrauch der Fernröhre der Kurzsichtige gegen den Weitsichtigen im Vortheil sei, weil er eine stärkere Vergrösserung geniesse. Sie bemerkten sehr richtig, dass die \textsc{Galilei}schen Fernröhre auszunehmen seien, wo das Gegentheil gelte, welche Fernröhre ich auch von meinem Vortrage von vorne herein ganz ausgeschlossen hatte. Aber die nähere Prüfung, die ich diesmal angestellt habe, zeigt, dass jener Satz auch bei astronomischen Fernröhren unrichtig, oder wenn Sie lieber wollen, dass er nur bedingungsweise richtig ist. Die Sache ist wirklich etwas captiös, und Ihnen daher vielleicht interessant, wenn ich etwas dabei verweile. Es ist ganz richtig, dass beim Betrachten eines \textls[120]{Objects} durch eine Loupe der Kurzsichtige im Vortheil vor dem Weitsichtigen ist, indem er mit der Loupe näher kommen kann und dadurch sich eine stärkere Vergrösserung verschafft. Bei dem astronomischen Fernrohr ist das Ocularglas eine Loupe, wodurch man das vom Objective dargestellte Bild betrachtet, und der Kurzsichtige bringt die Loupe dem Object (diesem Bilde) bekanntermaassen näher. Scheint daher meine frühere Behauptung nicht absolut richtig zu sein?

Sie ist es dennoch nicht.
\begin{center}\DioptrikLetterTwentyTwoDiagram\end{center}
\noindent\hspace*{\parindent}Es sei $CD$ das Objectiv, $AB$ das Bild eines Gegenstandes, $E$ das Ocular.
\par\clearpage\SourceLeaf{170}\HistoricalHead{165}{R}{GAUSS AN SCHUMACHER UND OLBERS.}
\noindent Ich sage nun, es ist nicht einerlei, ob $AB$ ein wirkliches Object ist, oder ein durch $CD$ effectuirtes Bild. Im ersten Fall schickt jeder Punkt von $AB$ z. B. \textls[120]{nach allen} Seiten Strahlen aus, im zweiten \textls[120]{bloss innerhalb} des kegelförmigen Raumes 1, der dieselbe Öffnung hat, wie der kegelförmige Raum $BCD=2$. Jene Strahlen füllen nach dem Durchgange durch $E$ einen beschränkten Raum 3 cylindrisch für weitsichtige Augen, conisch (eventuell herkommend von einer Spitze, für mich z. B. 5 Zoll entfernt) [für kurzsichtige], und da wo die Axe dieses Cylinders oder Kegels die Axe des Fernrohrs trifft, soll das Auge stehen, um alle Strahlen am besten aufzufangen. Man nennt das den Ort des Auges. Dieser Ort des Auges liegt nun (wie eine genauere Untersuchung zeigt) etwas weniges entfernter von dem Ocular bei der Stellung für ein kurzsichtiges Auge, als bei der für ein weitsichtiges, und durch diesen Umstand wird die grössere Annäherung des Oculars gegen das vom Object formirte Bild, die der Kurzsichtige anwendet, \textls[120]{mehr} als compensirt, so dass der Kurzsichtige, falls er sein Auge wirklich genau an den für sein Auge gültigen Ort bringt, allerdings eine~.etwas schwächere Vergrösserung hat, als der Fernsichtige. . . . . . . .
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{165}{R}{GAUSS AN SCHUMACHER UND OLBERS.}
\begin{center}
[23.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 25. Januar 1832.}\par\medskip
\rule{.78\linewidth}{.4pt}\par\smallskip
{\footnotesize [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, 1900, S. 581.]}\par\smallskip
\rule{.78\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Sie haben vielleicht vor einiger Zeit in den G. G. A.\ gesehen, dass der Preis auf verbesserte Photometer nicht hat zuerkannt werden können, wenn gleich zwei Abhandlungen eingegangen waren. Die zweite, deren Verfasser sich übrigens fast mit Gewissheit errathen liess, enthält manches Eigenthümliche, auch einen Vorschlag, der auf einer an sich sehr sinnreichen Idee beruht, die ich aber bei näherer Prüfung nicht stichhaltig gefunden habe. Übrigens kann ich nicht leugnen, dass mir scheint, alle Methoden, die sich darauf gründen, dass man das Licht so lange schwächt, bis es einem gegebenen Auge verschwindet, könnten nur sehr rohe Resultate geben; jedenfalls sollte
\par\clearpage\SourceLeaf{171}\HistoricalHead{166}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\noindent man damit anfangen zu prüfen, welche Übereinstimmung unter sich sie geben, und zwar nicht an 3 oder 6 Messungen, sondern an einigen Hunderten. Ich bin geneigt zu glauben, dass allemahl, wo das kleinste sichtbare Licht die Einheit abgeben soll, Ungewissheiten von 30 oder mehreren p[ro] c[ent] nicht zu vermeiden sein werden.

Ich habe mir eine Methode ausgesonnen, die auf ein anderes Princip sich stützt, wo nemlich das Auge über nichts als über Gleichheit oder Ungleichheit zweier Gegenstände, die es immer nebeneinander im Gesichtsfelde des Fernrohres sieht, zu urtheilen hat, und Freund \textsc{Gerling} die Hauptideen mitgetheilt. Ich hoffe, er wird sein grosses practisches Talent dazu anwenden, diese Idee auszuführen. Übrigens wissen Sie, dass (auf meine Veranlassung) die Aufgabe noch einmal wiederholt ist. . . . . . . . . . . . . . . . . . . . .

Ich komme noch einmal auf das Photometrische zurück. Ich vermuthe, dass das Urtheil über gleiche? oder ungleiche? Helligkeit einer ziemlich grossen Schärfe fähig sein wird, wenigstens einer grösseren, als irgend ein anderes Verfahren, sobald die Gegenstände nicht sehr ungleiche Färbung haben. Im entgegengesetzten Fall, z. B. wenn roth mit grün verglichen werden soll, wird dies freilich wegfallen. Ich habe indess eigentlich keinen recht deutlichen Begriff, \textls[120]{was} eigentlich gleiche Helligkeit hier bedeuten soll. Bei gleichen Farben schaut man das unmittelbar an; aber ungleiche können als Empfindungen in Rücksicht auf Gleichheit der Helligkeit im Grunde kaum verglichen werden. Am Ende bleibt da wohl gar nichts anderes übrig, als dass ein rother Stern und ein grüner Stern für gleich hell gelten, wenn einerlei aliquoter Theil die Grenze des Empfindbaren ist. Etwas ähnliches gilt dann von der specifischen Helligkeit ungleich gefärbter Flächen, wo das Princip auch schon von \textsc{Newton} gebraucht ist. Bei der astronomischen Anwendung möchte indessen daran nicht \textls[120]{so sehr viel} liegen, da doch die sehr abweichend gefärbten Sterne nur seltenere Ausnahmen sind. Aber darin mag wol viel subjectives liegen. Vielleicht wären Augen möglich, wenn auch nicht menschliche, für die das violette Licht (nach jenem Begriff) viel heller wäre als das gelbe. Doch verzeihen Sie, lieber \textsc{Olbers}, meine unreifen Zweifel, da Sie selbst aus diesen Gegenständen viel mehr Studium gemacht\,\raisebox{.15ex}{.}\ haben als ich. . . . . . . .
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{172}\HistoricalHead{167}{R}{GAUSS AN OLBERS.}
\begin{center}
[24.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 18. Februar 1832.}\par\medskip
\rule{.78\linewidth}{.4pt}\par\smallskip
{\footnotesize [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, 1900, S. 584.]}\par\smallskip
\rule{.78\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Vielleicht macht es Ihnen eine kleine Zerstreung, wenn ich Ihnen meine Grundidee zu einem Photometer, wie ich sie \textsc{Gerling} angegeben habe, anzeige. Denken Sie sich einen Spiegelsextanten mit der Modification, dass der kleine Spiegel gar nicht belegt ist, sondern bloss von seinen Glasflächen reflectirt, beide Spiegel aber \textls[120]{reichlich} so gross wie das Objectiv des Fernrohrs, der grosse auch so breit, wie es für die äussersten Fälle der Winkeldistanz zwischen zwei zu vergleichenden Sternen nöthig ist, damit \textls[120]{jeder} Punkt des Objectivs Licht bekomme. Man stellt den Sextanten so, als wollte man jene Distanz messen, so dass beide Bilder nahe beieinander erscheinen. Die ursprünglichen Lichtintensitäten der Sterne $A,B$ seien $a$ und $b$, die Intensität des Lichtes der Bilder $\alpha a,\,\beta b$, wo $\alpha$ und $\beta$ von der Öffnung des Objectivs, der unvollkommenen Durchsichtigkeit der Gläser abhängen, $\beta$ ausserdem auch noch von der Angulardistanz der Sterne. Jenseits des kleinen Spiegels ist aber noch eine Vorrichtung angebracht, vermöge der man das direct gesehene Licht auf einen beliebigen Bruch $=\mu$ reduciren kann, indem man statt des vollen Objectivs nur einen Sektor $=\mu\times360^{0}$ Licht verstattet. Diess $\mu$ bestimmt man so, dass beide Bilder gleich hell erscheinen; man hat also
\[
\mu\alpha a=\beta b.
\]
\noindent Jetzt macht man einen zweiten Versuch, indem man den Sextanten umkehrt und also den vorher direct gesehenen Stern reflectirt sieht. In diesem zweiten Versuch trete $\mu'$ an die Stelle von $\mu$. Man hat also
\[
\mu'\alpha b=\beta a.
\]
\noindent War ursprünglich $a=b$, so wird man nothwendig $\mu'=\mu$ finden und vice versa; sind aber $a,b$ ungleich, so hat man
\[
a:b=\beta:\mu\alpha=\mu'\alpha:\beta=\sqrt{\mu'}:\sqrt{\mu}.
\]
\noindent Zugleich wird immer $\mu\mu'=\frac{\beta\beta}{\alpha\alpha}$ eine bloss von der Angulardistanz abhängige
\par\clearpage\SourceLeaf{173}\HistoricalHead{168}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\noindent Grösse sein, über die man aus vielen Versuchen das Gesetz ausfindig machen kann; nachdem dies gefunden ist, werden auch einseitige Messungen ein Resultat geben. Dies ist die eigentlich mathematische Grundidee; es versteht sich, dass an die Stelle eines grossen Sextanten mit kleinem Fernrohr hier ein grosses Fernrohr mit kleinem Sextanten (nur um die Sterne bequem zugleich ins Gesichtsfeld bringen zu können) treten muss. . . . . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{168}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\begin{center}
\textbf{Anhang zu [23.].}\par\medskip
\textbf{\textls[80]{[Preisaufgabe der Königlichen Gesellschaft der Wissenschaften.]}}\par\medskip
\rule{.76\linewidth}{.4pt}\par\smallskip
{\footnotesize Göttingische Gelehrte Anzeigen 1831, 196. Stück, S. 1947---1949.}\par\smallskip
\rule{.76\linewidth}{.4pt}
\end{center}
\noindent\hspace*{\parindent}Für den November d. J. [1831] war von der \textls[120]{mathematischen} Classe der Hauptpreis auf die Beantwortung der Aufgabe gesetzt:
\par\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}In der praktischen Astronomie mangelt es noch immer an einem Mittel zur sichern Bestimmung der Lichtstärke der Himmelskörper, und die früher zu diesem Zwecke in Vorschlag gebrachten Vorrichtungen haben sich in der Anwendung wenig brauchbar gezeigt.

Da es jedoch von vielfachem und grossem Nutzen seyn würde, die verschiedenen Abstufungen des Sternenlichts und die darin statt findenden Veränderungen mit Sicherheit und Leichtigkeit beurtheilen zu können:
\par\begingroup\leftskip=\parindent\parindent=0pt
\noindent so wünscht die Königliche Societät neue, durch vollständige Beschreibungen erläuterte Vorschläge zu solchen auf photometrischen Grundsätzen beruhenden Vorrichtungen zu erhalten, mittelst welcher die verschiedenen Grade des Lichts der Fixsterne mit Sicherheit, Gleichförmigkeit und Leichtigkeit beurtheilt und festgestellt werden können, und deren Leistungen aus einer ausführlichen Darlegung der Resultate, die aus ihrer Anwendung auf Sterne von den verschiedensten Grössen erhalten worden sind, sich erkennen und beurtheilen lassen.\par\endgroup
\noindent Es waren darauf zwey Concurrenzschriften mit den Denksprüchen\par
\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{\quad}l@{}}
No. 1.&Errare humanum est;\\
No. 2.&Per aspera ad astra
\end{tabular}\par
\noindent bezeichnet eingegangen.
\clearpage\SourceLeaf{174}\HistoricalHead{169}{R}{PREISAUFGABE ÜBER PHOTOMETER.}
\noindent\hspace*{\parindent}Der Verfasser der ersten Abhandlung legt zuerst das Prinzip dar, nach welchem allein, seiner Meinung zufolge, dass Verhältniss der Lichtstärke der Himmelskörper bestimmt werden könne, gibt hierauf eine ausführliche, durch Abbildungen erläuterte Beschreibung einer Vorrichtung, mittelst welcher jenes Verhältniss sich werde festsetzen lassen, und zählt zuletzt die mancherley wichtigen Vortheile auf, welche die Astronomie und Physik von einer sichern und wichtigen Photometrie zu erwarten haben. --- Die in Vorschlag gebrachte Vorrichtung kommt im Wesentlichen mit dem seit vielen Jahren bereits bekannten \textsc{Köhler}schen Photometer ganz überein, dessen unmittelbare Anwendung nicht sehr brauchbar befunden worden ist, und unterscheidet sich von diesem nur durch einen künstlichern Mechanismus. Ob der Verfasser aber eine solche Vorrichtung wirklich ausgeführt, und ihre Leistungen bey den verschiedenen Lichtabstufungen der Sterne untersucht habe, geht aus der Abhandlung nicht hervor, indem darin überall keine Erfahrungen und Beobachtungen angeführt worden sind, aus welchen sich solche erkennen liessen. Da also diese Abhandlung die beiden Hauptbedingungen der Aufgabe unberücksichtigt gelassen hat, so konnte ihr der Preis nicht zuerkannt werden.

Der Verfasser der zweyten Concurrenzschrift hat dagegen beide Forderungen erfüllen gestrebt, indem er nicht nur das Lichtverhältniss auf eine neue, noch nicht versuchte, sinnreiche Art mittelst einer ganz einfachen, im Modell beygefügten, Vorrichtung zu bestimmen vorschlägt, sondern auch ihre Anwendbarkeit auf Sterne von ganz verschiedener Grösse durch das aus einer Reihe wirklich angestellter Beobachtungen erhaltene Resultat darzulegen sucht. Da aber theils diese Versuche zu wenig zahlreich und mannigfaltig sind, als dass dadurch schon eine Bürgschaft für die Richtigkeit der Resultate gewonnen wäre, auch eine eigentliche Theorie dieses Apparats, welche hier wesentlich und nothwendig ist, gänzlich vermisst wird: so konnte die Königl. Societät dieser Abhandlung in ihrer gegenwärtigen Gestalt den Preis nicht zuerkennen. In der Überzeugung jedoch, dass der Verfasser dieser Abhandlung, welcher Originalität, practischen Sinn und viele mechanische Anstelligkeit an den Tag legt, seinen Ideen mehr Vollendung gegeben, und die Anwendbarkeit des sinnreich gewählten Apparats durch zahlreichere Versuche mehr begründet haben würde, wenn die von ihm angeführten Hindernisse seine Musse zu diesen Untersuchungen weniger beschränkt hätten, findet die Kön. Societät
\par\HistoricalFoot{XI\textsubscript{1}.}{22}
\clearpage\SourceLeaf{175}\HistoricalHead{170}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\noindent sich um so mehr bewogen, die Gelegenheit zur weitern Ausbildung derselben durch eine wiederholte Aufstellung dieser Preisfrage darzubieten, da sie die Hoffnung hegen darf, dass dadurch noch mehrere Mitbewerber veranlasst werden könnten, dieser der Wissenschaft so vielfachen Nutzen versprechenden Aufgabe ihre Untersuchungen zu widmen. Sie stellet daher diese Frage: »Über die Bestimmung der Lichtstärke der Himmelskörper« noch einmal für den November 1834 auf.\ . . . . . . . .
\par\vspace{2\baselineskip}\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\pdfbookmark[0]{VERMISCHTES ZUR PHYSIK.}{orig-div-176-0}\hypertarget{orig-div-176-0}{}\zlabel{orig-div-176-0}\SourceLeaf{176}\NoSourceHead
\begin{center}
\textbf{\Large VERMISCHTES ZUR PHYSIK.}\par\bigskip
\textbf{\large [ZUR AKUSTIK.]}\par\bigskip
\textbf{\large\textls[120]{BRIEFWECHSEL.}}\par\bigskip
\textbf{\textsc{Gauss} an \textsc{W. Weber}.}
\end{center}
\noindent\hspace*{2\parindent}Wohlgeborner Herr\par
\noindent\hspace*{2\parindent}Hochzuverehrender Herr Professor

Ihr gütiges Schreiben nebst Ihren schätzbaren akustischen Abhandlungen erhielt ich zu einer Zeit, wo die Überhäufung mit Geschäften mich nöthigte, letztere einstweilen bei Seite zu legen, und mir ihre Lectüre auf eine etwas freiere Zeit vorzubehalten. Gegenwärtig sind wenigstens die Ferien — oder in Beziehung auf mich richtiger, ist die Zeit der Ferien — eingetreten. Ich habe Ihre Aufsätze zur Hand genommen; allein wie lebhaft mich auch die Originalität Ihrer Arbeiten interessirt hat, bin ich doch bald gewahr geworden, dass sie zu einer gründlichen Beurtheilung des reichhaltigen Inhalts durchaus eine nachhaltigere Beschäftigung erfordern und verdienen, als mir gegenwärtig vergönnt ist, ihnen widmen zu können. Ich darf es aber nicht länger verschieben, Ihnen für die gewogentliche Mittheilung meinen ergebensten Dank und zugleich meine Freude zu bezeugen, dass Sie sich diesen interessanten Untersuchungen mit so viel Eifer als Erfolg widmen.

Ich bin immer der Meinung gewesen, dass die Akustik zu denjenigen Theilen der mathematischen Physik gehört, wo noch die allerglänzendsten
\par\HistoricalFoot{}{22\textsuperscript{*}}
\clearpage\SourceLeaf{177}\HistoricalHead{172}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\noindent Fortschritte zu machen sind. In der That handelt es sich dabei bloss um räumliche und Zeit-Relationen und der Gegenstand sollte also ganz der Mathematik unterwürfig gemacht werden können; und doch wie wenig, wie äusserst wenig wissen wir noch! Bei den dem Anscheine nach gemeinsten Dingen wissen wir noch gar nicht einmal, wie wir sie angreifen sollen. Alle unsere bisherigen Untersuchungen beschränken sich 1) auf die Geschwindigkeit der Fortpflanzung und 2) auf die Dicke der Schallwellen; von dem Verhältniss dieser beiden Grössen hängt die Höhe der Töne ab. Aber das Unterscheidende, Eigenthümliche der Töne, was in einigen Fällen durch das Wort timbre bezeichnet wird, aber am wunderbarsten in den sogenannten articulirten Tönen sich äussert, dies ist, insofern mathematisch klare Einsicht gefordert wird, bis jetzt eine völlige terra incognita. Es scheint, dass dies nur von der Gestalt der Schallwellen abhängen kann. Welch ein unermessliches Feld liegt hier noch vor uns. Ich bin überzeugt, dass der menschliche Geist es einst öffnen, und hier dieselbe Klarheit schaffen wird, die den optischen Wissenschaften gegeben ist. Man sollte selbst glauben, dass für den, welcher lebendigen Eifer, mathematische Kraft, Anstelligkeit zu Versuchen und hinreichende Musse vereinigte, es so gar schwer nicht werden könnte, in diese Dunkelheit das erste Licht zu bringen. Es handelt sich nur darum, zu lehren, welches die specifischen Unterschiede für verschiedene Töne sind, nicht im schallgebenden Körper und nicht im Ohr, sondern in dem elastischen Medium zwischen beiden. In Beziehung auf den schallgebenden Körper ist für diesen Gegenstand durch \textsc{von Kempelens} genialisches Werk\ schon so sehr viel vorgearbeitet, dass man sich wundern muss, dass wir seitdem (seit 40 Jahren) noch nichts weiter gekommen sind. Herzlich wünsche ich, dass es Ihnen vorbehalten sein möge, hierin eine neue Bahn zu brechen.

Unter Versicherung meiner aufrichtigsten Hochachtung empfehle ich mich Ihrem freundschaftlichen Andenken
\par\medskip
\noindent\hspace*{\parindent}Göttingen den 2. April 1830.\hfill\begin{tabular}[t]{@{}c@{}}ganz ergebenst\\C. F. \textsc{Gauss}.\end{tabular}\hspace*{\parindent}
\par\vspace{2\baselineskip}\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{178}\NoSourceHead
\begin{center}
\textbf{\Large [ELEKTRIZITÄT UND MAGNETISMUS.]}\par\bigskip
\textbf{\large\textls[120]{BRIEFWECHSEL.}}\par\bigskip
[1.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{W. Weber}.}
\end{center}
\noindent\hspace*{\parindent}Wollen Sie, lieber \textsc{Weber}, einmal versuchen, ob Sie eine telegraphische Probe, die ich 5 Minuten nach dem Uhrzeichen anfangen will, lesen können? Hier der Schlüssel:
\[
\GaussNewcommand{\arraystretch}{1.2}\setlength{\arraycolsep}{12pt}
\begin{array}{c||c|c|c|c|c|c}
\hline\hline
{}&-3&-2&-1&+1&+2&+3\\
\hline\hline
-3&y&=&w&f&=&=\\
-2&-&h&a&s&b&-\\
-1&k&d&e&i&g&p\\
+1&v&o&n&r&l&q\\
+2&-&c&t&u&m&-\\
+3&-&-&x&z&-&-
\end{array}
\]
\noindent Die offenen Stellen können für die Ziffern und etwa den Schlusspunkt reservirt bleiben. Es ist also z. B. $x=+3-1$, d. i. drei positive und nach einer kleinen Pause von etwa 4 Secunden Ein negativer Stoss. Positiv und negativ verstehe ich nach dem Magnetometer der Sternwarte; ob der Ihrige damit conform ist, oder ob Sie sämmtliche Zeichen entgegengesetzt rechnen müssen, erkennen Sie an dem heutigen Uhrzeichen, welches in der Sprache der Sternwarte $+$ sein soll.
\par\medskip
\noindent\hspace*{\parindent}[Göttingen] 16. Jul. 1835.\hfill\begin{tabular}[t]{@{}l@{}}Von Herzen\\\hspace*{4em}Ihr G[\textsc{auss}.]\end{tabular}\hspace*{\parindent}
\clearpage\SourceLeaf{179}\HistoricalHead{174}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\noindent\hspace*{\parindent}Wenn Sie die Phrase nicht bis zu Ende gut lesen können, so wird glaube ich die Schuld nur an der kurzen Schwingungsdauer Ihrer Nadel liegen, die deshalb bald in bedeutende Bewegung kommen muss, wenn ich auch die Stösse so kurz, wie es die Einrichtung hier bis jetzt nur verstattet, gebe. Braucht man erst sehr schwere Nadeln, deren Schwingungsdauer etwa 1 Minute beträgt, so wird, hoffe ich, diese Methode nichts zu wünschen übrig lassen, und [es werden] in Einer Minute füglich 4 Buchstaben übermacht werden können.
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{174}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\GaussNewcommand{\EMThreeFigOne}{%
\begin{center}
\GaussFigure{o-033}{\begin{tikzpicture}[x=1cm,y=1cm,line width=.55pt]
\draw (0,0) circle (.48);\draw (-.48,0)--(.48,0);
\node at (0,.80){1};\node at (0,.23){$-$};\node at (0,-.23){$+$};
\draw (.56,.36) .. controls (.67,.18) and (.68,.02) .. (.65,-.11);
\draw (.60,.00)--(.65,-.11)--(.71,-.02);
\draw (2.6,0) circle (.48);\node at (2.6,.80){2};\node at (2.6,0){$+$};
\draw (5.2,0) circle (.48);\draw (4.72,0)--(5.68,0);
\node at (5.2,.80){3};\draw (5.2,.26) circle (.085);\node at (5.2,-.23){$+$};
\draw (4.66,.36) .. controls (4.54,.18) and (4.53,.02) .. (4.57,-.11);
\draw (4.51,-.02)--(4.57,-.11)--(4.62,.00);
\end{tikzpicture}}\par\smallskip\textbf{Figur 1.}
\end{center}}
\GaussNewcommand{\EMThreeFigTwo}{%
\begin{center}
\GaussFigure{o-034}{\begin{tikzpicture}[x=1cm,y=1cm,line width=.55pt]
\draw (0,0) circle (.35);\draw (-.35,0)--(.35,0);
\node at (0,.17){$-$};\node at (0,-.17){$+$};
\draw (2.6,0) circle (.7);\draw (2.6,-.7)--(2.6,.7);
\node at (2.25,0){$+$};\node at (2.95,0){$-$};
\end{tikzpicture}}\par\smallskip\textbf{Figur 2.}
\end{center}}
\GaussNewcommand{\EMThreeFigThree}{%
\begin{center}
\GaussFigure{o-035}{\begin{tikzpicture}[x=1cm,y=1cm,line width=.55pt]
\draw (-.08,.28)--(-.08,.82)
 .. controls (-.43,.88) and (-.57,1.27) .. (-.34,1.55)
 .. controls (-.16,1.79) and (.19,1.79) .. (.36,1.54)
 .. controls (.56,1.25) and (.41,.88) .. (.08,.82)
 --(.08,.28)
 .. controls (.43,.21) and (.57,-.15) .. (.34,-.42)
 .. controls (.15,-.66) and (-.18,-.66) .. (-.35,-.42)
 .. controls (-.55,-.13) and (-.42,.21) .. cycle;
\node at (0,1.25){$-$};\node at (0,-.16){$+$};
\node[below] at (0,-.64){\textbf{Aufriß.}};
\draw (2.47,1.68)--(2.73,1.68)--(2.73,.82)--(2.66,.82)--(2.66,.28)--(2.73,.28)--(2.73,-.57)--(2.47,-.57)--(2.47,.28)--(2.54,.28)--(2.54,.82)--(2.47,.82)--cycle;
\node at (2.6,1.25){$-$};\node at (2.6,-.16){$+$};
\node[below] at (2.6,-.64){\textbf{Grundriß.}};
\draw (5.2,.55) circle (.68);\node at (5.2,.55){$+$};
\end{tikzpicture}}\par\smallskip\textbf{Figur 3.}
\end{center}}

\begin{center}
[2.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{W. Weber}.}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Vor einigen Tagen habe ich noch einmal versucht, Kohle in die galvanische Kette zu bringen. Meine alten (20 Jahre alten) Kohlen leiten gar nicht, während frisch ausgeglühete Kohlen einen vergleichungsweise gegen die 13000 Fuss lange Drahtkette (Multiplicator u. Indicator $6000+7000$) nur \textls[120]{kleinen} Widerstand darboten. Was mir aber besonders merkwürdig war, ist, dass \textls[120]{pulverisirte} Kohlen (frische) in einer breiten und dünnen Schicht zwischen zwei Metallplatten \textls[120]{gar nicht} leiten wollten. Ich weiss nicht, ob diess auch schon von andern bemerkt ist.

Erfreuen Sie, geliebter \textsc{Weber}, mich bald mit einem Briefe, am liebsten, mit der Nachricht Ihrer baldigen Rückkehr.
\par\medskip
\noindent\hspace*{\parindent}G[öttingen] den 10. Julius 1838.\hfill Ihr treuer C. F. G.\hspace*{\parindent}
\begin{center}
[3.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{W. Weber}.}
\end{center}
\noindent\hspace*{\parindent}Die beiden für das Leipziger magnetische Observatorium und für Sie, mein theuerster Freund, bestimmten Exemplare der \textit{Observations etc.} sind mir nebst vielen andern zu vertheilenden, auf dem nicht ganz geraden Wege über Hamburg—Berlin—Leipzig von \textsc{Sabine} schon vor mehreren Wochen zugesandt: ich hatte bisher immer auf eine Gelegenheit zur Beförderung nach Leipzig gehofft, die sich aber nicht hat finden wollen.
\clearpage\SourceLeaf{180}\HistoricalHead{175}{R}{GAUSS AN W. WEBER.}
\noindent\hspace*{\parindent}Ihr Versuch, wodurch Sie die electrische Ungleichheit des Zinks und Kupfers direct erkennbar und messbar machen, hat mich sehr interessirt, und ich bin geneigt zu glauben, dass er der Anfangspunkt zu höchst wichtigen Fortschritten in dieser Lehre werden könnte. Ich fühle dabei aufs neue schmerzlichst, wie schön es gewesen sein würde, wenn ich mit Ihnen zusammen in diesem Felde hätte arbeiten können.

Rechnungen über die Vertheilung der Elektricität auf Ihrer zwei-metalligen Kugel lassen sich noch gar nicht machen, da es noch am Besten fehlt, nemlich an dem \textls[120]{präcisen} physikalischen Princip, wovon die Rechnungen ausgehen müssen. Diesem Princip vor allem müsste man auf die Spur zu kommen suchen; ist es einmal gefunden und befestigt, so wird es auf einmal in der Lehre Tag werden und neue Entdeckungen wie scheffelweise die Aepfel von einem schwerbelasteten Fruchtbaum uns von selbst in den Schooss fallen.

Wie die Elektricität auf einem leitenden (elektrisch homogenen) Körper sich vertheilt, dazu hat bekanntlich \textsc{Poisson} vor 30 Jahren die Grundgleichungen gegeben,\ und die Folgen für mehrere interessante obwohl immer höchst einfache Fälle entwickelt. Nach \textsc{Voltas} Meinung, an die ich \textls[120]{vor Ihrem Versuche} niemals recht habe glauben können, vertheilt sich die Elektricität auf einem zusammengesetzten Körper anders als auf einem homogenen, so zwar, dass z. B. Zink mehr positive Elektricität enthält, wenn es mit Kupfer verbunden ist, als es haben würde, wenn es mit eben so geformtem Zink verbunden wäre. Aber es ist dies nicht viel mehr als Nichts wissen, so lange wir nicht das Quantitative dieses Mehr im Ganzen wie im Einzelnen klar überschauen können und dazu fehlt es zur Zeit noch an Allem. Aber Versuche werden schon auf die Spur führen können, wenn sie in grösster Mannichfaltigkeit und in möglichster Schärfe ausgeführt werden. Ich will zunächst nur ein Paar unreife Gedanken hersetzen:

1) Wenn Sie anstatt Ihrer Kugel aus Zink und Kupfer eine andere aus Metall, z. B. Zink, und Glas nehmen, so würde, deucht mir, jedenfalls ein ähnlicher Erfolg Statt finden, aber mit dem wesentlichen Unterschiede, dass letztere sich in Einerlei Sinn drehen würde, Sie mögen eine positive oder eine
\clearpage\SourceLeaf{181}\HistoricalHead{176}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\noindent negative elektrisirte Kugel annähern, während nach Ihrer Mittheilung (von der mir gerade dies wie der wichtigste Punkt erschienen ist) bei Ihrer Kugel die Drehungen nach Maassgabe der Art der angenäherten Elektricität entgegengesetzt sind.

Ist diese Ansicht die richtige, so kann, deucht mir, eine solche Kugel dazu dienen, die Stärke der Elektrisirung der wirkenden Kugel zu messen. Diese Stärke der Elektrisirung wird wohl ziemlich schnell abnehmen, und in jedem Augenblicke ein Maass dafür zu haben, würde also ein wichtiges Bedürfniss befriedigen. Das Ganze sähe dann z. B. so aus:
\EMThreeFigOne
\noindent 1 die Zink-Kupferkugel, 2 die elektrisirte Kugel, 3 die Zink-Glaskugel. 1 und 3 sind zweckmässig bifilar aufgehängt und tragen Spiegel. Die Ablenkung von 3 wird dem Quadrate der Elektricitätsmenge von 2 proportional sein; wie wird sich aber die Ablenkung von 1 verhalten? Das eben sollen mannigfaltige Versuche lehren.

2) Mit sehr empfindlichen Beobachtungsmitteln würde sich vielleicht schon eine Ablenkung zeigen, wenn anstatt der elektrisirten 2 eine \textls[120]{nicht} elektrisirte Zink-Kupferkugel gebraucht wird, so
\EMThreeFigTwo
\noindent\hspace*{\parindent}Denn wenn es wahr ist, dass in der Berührung von Zink und Kupfer allezeit das erstere einen Überfluss positiver Elektricität gegen das letztere hat, so müssten sich doch zwei solcher Kugeln gleichsam wie polarisirte Magnete verhalten.

3) Sollte nicht anstatt einer aus Zink und Kupfer zusammengesetzten Kugel auch bloss ein metallisch verbundenes Paar Platten [sich] gebrauchen lassen? so aufgehängt:
\clearpage\SourceLeaf{182}\HistoricalHead{177}{R}{GAUSS AN W. WEBER.}
\EMThreeFigThree
\noindent\hspace*{\parindent}Mit Ihrer elektrisirten Kugel müssten Sie dächte ich diesem bifilar aufgehängten Scheibenpaar eben so gut eine Ablenkung ertheilen können wie Ihrer aus zwei Halbkugeln bestehenden Kugel, vermuthlich sogar eine stärkere, und solche Scheibenpaare lassen sich mit viel geringern Kosten herstellen.

Ich habe oben \textsc{Poissons} Arbeit von 1814\ erwähnt. Die mathematische Kunst darin verdient alle Anerkennung, aber ich habe noch einige Zweifel, ob die physikalische Grundlage ganz richtig ist. Ich meine, ob diejenige Wirkung der Elektricitätselemente auf einander, welche dem Quadrat verkehrt proportional, hier \textls[120]{allein} im Spiel ist, oder ob nicht zugleich eine Art Molecularaction in Betracht gezogen werden muss, die viel mehr dabei wirkt, etwa so wie bei liquiden Flüssigkeiten die gegenseitige Gravitation der Theile $\left(\mathrel{::}\frac{1}{dd}\right)$ nur die zweite Rolle spielt neben nur in unmessbar kleinen Entfernungen wirkenden Kräften. Es ist dies in diesem Augenblick nur ein flüchtiger Gedanke, da das Gewicht der von \textsc{Poisson} beigebrachten \textls[120]{Versuche} mir jetzt nicht gegenwärtig genug ist. Bei einer blossen Wirkung $\mathrel{::}\frac{1}{dd}$ kann ich mir von der Ursache des \textsc{Volta}schen Fundamentalsatzes gar keine Vorstellung machen: bei einer Mitwirkung von Molecularkräften liesse sich schon eher etwas dem Kalkül zugängliches denken.

Doch es ist Zeit, diese unreifen Gedanken — die nur durch das Zutreten von \textls[120]{Erfahrungen} zur Reife kommen (oder als nichtig sich ausweisen) können — abzubrechen.

Mit den herzlichsten Empfehlungen an Ihre Herren Brüder, ingleichen an Herrn Professor \textsc{Möbius}
\par\medskip
\noindent\hspace*{\parindent}Göttingen 27. Januar 1844.\hfill\begin{tabular}[t]{@{}c@{}}stets ganz der Ihrige\\C. F. \textsc{Gauss}.\end{tabular}\hspace*{\parindent}
\par\medskip\noindent\hspace*{\parindent}. . . . . . . . . . .
\par\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\HistoricalFoot{XI\textsubscript{1}.}{23}
\clearpage\endgroup

\clearpage\begingroup
\NoSourceHead\SourceLeaf{183}
\begin{center}
{\Large\textls[150]{NACHLASS.}}\par\bigskip
ZURÜCKFÜHRUNG\par
DER WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN\par
UND MAGNETISMUS AUF ABSOLUTE MAASSE.\par\bigskip
\textbf{[Erster Abschnitt.]}\par\medskip
1.
\end{center}
\noindent\hspace*{\parindent}Alle rein magnetischen Phänomene lassen sich durch die Annahme zweier magnetischen Fluida erklären, die nach einfachen der allgemeinen Schwere analogen Gesetzen auf einander wirken. Auch die Wechselwirkungen zwischen Magnetismus und Galvanismus nöthigen uns nicht, von jener Vorstellungsart abzugehen: allein wir müssen den früher bekannt gewesenen Naturgesetzen, nach welchen allein wir jene Phänomene noch nicht erklären können, andere beifügen, die man vor der Hand wenigstens wie neue physische Thatsachen zu betrachten hat, ohne die Hoffnung aufzugeben, dass es in Zukunft gelingen werde, sie auf noch einfachere Grundgesetze zurückzuführen.

\begin{center}2.\end{center}
\noindent\hspace*{\parindent}Wie es bei jeder schwierigen und verwickelten Naturwirkung nothwendig ist, mit den einfacheren Fällen anzufangen, so werden wir uns in der gegenwertigen Untersuchung auf die Betrachtung der galvanischen Ströme in solchen Leitern beschränken, deren Querschnitte sehr klein sind, so dass wir diese Querschnitte wie physische Punkte ansehen, oder die Ungleichheit der Entfernungen der einzelnen Punkte eines Querschnittes von einem äussern Punkte, auf welchen der Strom wirkt, bei Seite setzen dürfen. Der Stromträger kann
\clearpage\SourceLeaf{184}\HistoricalHead{179}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}
\noindent daher wie eine mathematische Linie betrachtet werden, deren Länge, von einem willkürlichen Anfangspunkte bis zu jedem unbestimmten Punkte in dem Sinn des positiven Stroms gemessen, wir durch $s$ bezeichnen: die positive Richtung ist die bei hydrogalvanischer Erregung vom Zink durch das Wasser nach dem Kupfer gehende.

\begin{center}3.\end{center}
\noindent\hspace*{\parindent}Das Mittel zur Abmessung der Stärke eines galvanischen Stroms finden wir in dessen Wirkung auf die magnetischen Fluida. Das Grundgesetz dafür, welches bald nach \textsc{Oersteds} Entdeckung durch vielfache Versuche gefunden und bestätigt wurde, ist folgendes: Das Strom-Element in dem Theile des Leiters $AB=ds$ übt auf ein magnetisches Element $\mu$ in dem Punkte $C$ eine bewegende Kraft in einer Richtung aus, welche nicht in der geraden Linie $AC$ liegt, sondern gegen die durch $ABC$ gelegte Ebene normal ist, und zwar steht diese bewegende Kraft im zusammengesetzten geraden Verhältniss der Länge $ds$, der Intensität des Stromes in $A$, welche wir durch $g$ bezeichnen wollen, der Menge des freien magnetischen Fluidums in $\mu$, und des Sinus des Winkels $BAC=u$, endlich daneben im verkehrten doppelten Verhältniss der Entfernung $AC=r$, und kann also durch die Formel
\[
\frac{\mu g\sin u\mathbin{.}ds}{rr}
\]
\noindent ausgedrückt werden. Dabei ist folgendes zu bemerken:

I. Läge $C$ in der durch $AB$ gehenden geraden Linie selbst, so bliebe zwar die Ebene $ABC$ unbestimmt, allein in diesem Falle findet wegen $\sin u=0$ gar keine Kraft Statt.

II. In allen übrigen Fällen gehen von $C$ \textls[120]{zwei} Normallinien gegen das Planum $ABC$ aus, $CD$ und $CD'$, wovon die eine der Richtung der Kraft entspricht, welche das Stromelement auf ein Element positiven magnetischen Fluidums ausübt, während ein negatives magnetisches Molecül in der entgegengesetzten sollicitirt wird. Die Unterscheidung ist eine völlig bestimmte, wie die von der Ordnung unter je dreien von einem Punkte ausgehenden und nicht in Einer Ebene liegenden geraden Linien, welche jedoch nicht durch Begriffe a priori, sondern nur durch Hinweisung auf eine in der wirklichen Welt bestehende in der Anschauung gegeben werden kann. Der Erfahrung
\HistoricalFoot{}{23\textsuperscript{*}}
\clearpage\SourceLeaf{185}\HistoricalHead{180}{L}{PHYSIK.\quad NACHLASS.}
\noindent zufolge verhalten sich in dieser Beziehung die drei Richtungen von $A$ nach $B$, von $A$ nach $C$ und von $C$ nach $D$ (oder was dasselbe ist von $A$ parallel mit $CD$) wie diejenige, die wir durch die Benennung Richtung nach vorn, Richtung nach der rechten Seite, und Richtung nach unten unterscheiden, wenn $D$ sich auf positiven Magnetismus bezieht, während in derselben Ordnung die Richtung nach oben der auf den negativen Magnetismus wirkenden Kraft entspricht.

III. Da die Formel $\frac{\mu g\sin u\mathbin{.}ds}{rr}$ eine bewegende Kraft ausdrückt, eben so wie $\frac{\mu\mu}{rr}$, welches die bewegende Kraft ist, welche ein dem $\mu$ gleiches magnetisches Element auf $\mu$ ausübt, so folgt, dass $gds$ mit $\mu$ homogen ist, oder die Intensität $g$ homogen mit einer beliebigen Menge magnetischen Fluidums dividirt durch eine Linie.

Genau genommen sind alle diese Grössen Zahlen, welche ihr Verhältniss zu beliebigen Grössen derselben Art, welche man als Einheiten wählt, ausdrücken. Für die Intensität $g$ liegt dann als Einheit die Intensität eines solchen Stromes zum Grunde, welcher einen Kreis bildet, dessen Halbmesser die Längeneinheit ist, und von welchem ein dem Halbmesser gleicher Bogen in seinem Mittelpunkt auf magnetische Fluida eben so stark wirkt, wie die als Einheit angenommene Menge des magnetischen Fluidums in derselben Entfernung wirken würde. Es wird nicht überflüssig sein, hier diejenigen Formeln zusammenzustellen, welche die Homogeneität der verschiedenen bei diesen und ähnlichen Untersuchungen vorkommenden Grössen darstellen. Es sei $R$ eine Lineargrösse, $t$ eine Zeitgrösse, $p$ eine Masse, $\mu$ ein Quantum magnetischen Fluidums, $T$ die Kraft des Erdmagnetismus oder eine damit homogene Kraft. Es ist sodann homogen
\[
\begin{aligned}
\mu&\text{ mit }\surd\frac{pR^3}{tt}\\[5pt]
T&\text{ mit }\surd\frac{p}{Rtt}\\[5pt]
g&\text{ mit }\frac{\mu}{R}\text{ oder mit }\surd\frac{pR}{tt}\text{ oder mit }RT.
\end{aligned}
\]
\noindent Homogene Grössen werden immer durch Zahlen ausgedrückt, deren Verhältniss von der Wahl der Fundamentaleinheiten für Raum, Zeit und Masse unabhängig ist.

IV. Nach allen Erfahrungen ist die Intensität eines galvanischen Stroms
\clearpage\SourceLeaf{186}\HistoricalHead{181}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}
\noindent an allen Stellen dieselbe, insofern keine Theilung Statt findet. Bei einer Theilung in zwei oder mehrere Äste ist die Summe der Intensitäten in den einzelnen Ästen der Intensität vor der Theilung gleich; etwas ähnliches findet Statt bei der Vereinigung mehrerer Äste zu Einem Strome, dessen Intensität der Summe der Intensitäten in den einzelnen vereinigten Armen gleich wird.

V. Zwei Ströme von gleicher Intensität, die eine und dieselbe Linie in entgegengesetzter Richtung durchlaufen, bringen in jedem Punkte des Raumes gleiche aber entgegengesetzte bewegende Kräfte hervor, mithin gar keine, wenn jene als coexistirend gedacht werden.

VI. Gegenseitigkeit oder Rückwirkung auf das Element des Stromträgers.

\begin{center}4.\end{center}
\noindent\hspace*{\parindent}Nach dem im vorigen Artikel aufgestellten Grundgesetz wird nun die Bestimmung der Kraft, welche ein Strom in jedem Punkte des Raumes auf die magnetischen Fluida ausübt, zu einer rein mathematischen Aufgabe. Ehe wir jedoch dafür allgemeine Formeln entwickeln, wollen wir einige der einfachsten Fälle besonders betrachten. Wir werden dabei den Factor $g\mu$ weglassen oder die Wirkung des Stroms, dessen Intensität $=1$ ist, auf die in Einem Punkte vereinigt gedachte Einheit des positiven magnetischen Fluidums zum Grunde legen.

Wir betrachten zuerst einen geradlinichten Strom, der auf einen Punkt $P$ wirkt; es sei $PA=a$ senkrecht gegen die gerade Linie und $x$ ein unbestimmtes Stück der letzteren, von $A$ an in dem Sinne der Richtung des Stromes gezählt. Der Winkel, den jedes Stromelement $dx$ mit der von seinem Anfangspunkt nach $P$ gezogenen geraden Linie $r$ macht, sei $u$, also
\[
\frac{\sin u\mathbin{.}dx}{rr}
\]
\noindent die Wirkung des Stromelements $dx$ auf $P$, welche dem vorhergehenden zufolge senkrecht gegen die Ebene durch $P$ und die gerade Linie, und zwar nach unten zu gerichtet ist, wenn man sich diese Ebene horizontal denkt und $P$ rechts von der geraden Linie liegt, die Richtung des Stromes in dieser als vorwärtsgehend betrachtet.

\clearpage\SourceLeaf{187}\HistoricalHead{182}{L}{PHYSIK.\quad NACHLASS.}
Da
\[
x=-a\operatorname{cotg}u,\quad r=+\frac{a}{\sin u},
\]
\noindent so wird
\[
\int\frac{\sin u\,dx}{rr}=\int\frac{\sin u\,du}{a}=\text{Const.}-\frac{\cos u}{a}.
\]
\noindent Sind also die Werthe von $x,u,r$ in dem Anfangs- und Endpunkte des Stromes resp.\ $x^0,u^0,r^0;\ x',u',r'$, so wird die ganze in $P$ wirkende Kraft
\[
=\frac{\cos u^0-\cos u'}{a}=\frac{x'}{ar'}-\frac{x^0}{ar^0}.
\]
\noindent Erstreckt sich die gerade Linie auf einer oder beiden Seiten ins unendliche, so bleibt demungeachtet die Kraft endlich; es wird dieselbe nemlich
\[
\begin{aligned}
&=\frac{1-\cos u'}{a}=\frac{r'+x'}{ar'}\text{, wenn der Strom ohne Anfang,}\\[5pt]
&=\frac{1+\cos u^0}{a}=\frac{r^0-x^0}{ar^0}\text{, wenn er ohne Ende,}\\[5pt]
&=\frac{2}{a},\text{ wenn er ohne Anfang und Ende ist,}
\end{aligned}
\]
\noindent und es erhellet hieraus, dass alle über eine gewisse Entfernung hinaus liegenden Theile eines Stromes in einem Leitungsdraht keine merkliche Wirkung mehr ausüben.
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{182}{L}{PHYSIK.\quad NACHLASS.}
\GaussNewcommand{\AbsoluteMaasseFigureFour}{%
\GaussFigure{o-036}{\begin{tikzpicture}[x=.0095cm,y=-.0095cm,line cap=round,line join=round,every node/.style={font=\small,inner sep=1pt}]
\coordinate (E) at (34,219);
\coordinate (F) at (391,51);
\coordinate (G) at (628,184);
\coordinate (H) at (271,349);
\coordinate (A) at (110,183);
\coordinate (B) at (567,150);
\coordinate (C) at (339,318);
\coordinate (D) at (213,317);
\coordinate (J) at (283,285);
\coordinate (P) at (283,182);
\draw[line width=.55pt] (E)--(F)--(G);
\draw[line width=.8pt] (G)--(H)--(E);
\draw[line width=.45pt,dash pattern=on 3pt off 3pt] (A)--(C);
\draw[line width=.55pt,dash pattern=on 3pt off 3pt] (D)--(B);
\draw[line width=.5pt] (J)--(P);
\node[left] at (E) {E};
\node[above] at (F) {F};
\node[right] at (G) {G};
\node[below] at (H) {H};
\node[above left] at (A) {A};
\node[above right] at (B) {B};
\node[below right] at (C) {C};
\node[below left] at (D) {D};
\node[below] at (J) {J};
\node[above] at (P) {P};
\end{tikzpicture}}}

\begin{center}5.\end{center}
\noindent\hspace*{\parindent}Wir wollen jetzt die Wirkung eines Stromes, der die vier Seiten eines Rechtecks $EFGH$ durchläuft, auf einen Punkt $P$ bestimmen. Es sei $PJ=k$ das Perpendikel aus $P$ auf die Ebene des Rechtecks und $AC$ und $DB$ mit den Seitenpaaren des Rechtecks parallel. Wir bezeichnen $AP,BP,CP,DP$ mit $a,b,c,d$; $AJ,BJ,CJ,DJ$ mit $\alpha,\beta,\gamma,\delta$, für den Fall der Figur als positiv betrachtet; endlich $EP,FP,GP,HP$ mit $e,f,g,h$, so dass
\begin{center}\AbsoluteMaasseFigureFour\par\small Figur 4.\end{center}
\[
\begin{gathered}
aa=\alpha\alpha+kk,\quad bb=\beta\beta+kk,\quad cc=\gamma\gamma+kk,\quad dd=\delta\delta+kk,\\
ee=\alpha\alpha+\delta\delta+kk=aa+\delta\delta=dd+\alpha\alpha\text{ u. s. w.}
\end{gathered}
\]

\clearpage\SourceLeaf{188}\HistoricalHead{183}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}
Fiele $J$ ausserhalb des Rechtecks, so würde nur eine oder einige der Grössen $\alpha,\beta,\gamma,\delta$ negativ zu setzen sein.

Dem vorigen Artikel zufolge ist die Wirkung von $EF$ auf $P$
\[
=\frac{\beta}{af}+\frac{\delta}{ae}.
\]
\noindent Die Richtung dieser Kraft ist normal gegen $AP$, und insofern der Strom in der Richtung $EFGH$ geht und das Rechteck horizontal gedacht wird, nach unten zu gerichtet; sie zerlegt sich in Eine senkrecht gegen die Ebene des Rechtecks
\[
=\frac{\alpha\beta}{aaf}+\frac{\delta\alpha}{aae}
\]
\noindent und eine parallel mit $AC$
\[
=\frac{k\beta}{aaf}+\frac{k\delta}{aae}.
\]
\noindent Behandelt man ebenso die drei anderen Seiten, so findet man, dass die ganze auf $P$ wirkende Kraft sich in folgende drei zerlegt:

I. Normal gegen das Planum, nach unten zu
\par\medskip\noindent
\begin{minipage}[c]{.57\linewidth}
\[
\begin{aligned}
&\frac{\delta\alpha}{dde}+\frac{\delta\alpha}{aae}\\[4pt]
&+\frac{\alpha\beta}{aaf}+\frac{\alpha\beta}{bbf}\\[4pt]
&+\frac{\beta\gamma}{bbg}+\frac{\beta\gamma}{ccg}\\[4pt]
&+\frac{\gamma\delta}{cch}+\frac{\gamma\delta}{ddh}
\end{aligned}
\]
\end{minipage}\hfill
\begin{minipage}[c]{.39\linewidth}
Man bemerkt leicht, dass diese acht Theile die Wirkung der acht Stücke des Stroms $DE,\allowbreak EA,\allowbreak AF,\allowbreak FB,\allowbreak BG,\allowbreak GC,\allowbreak CH,\allowbreak HD$ ausdrücken.
\end{minipage}\par\medskip

II. Parallel mit $AC$
\[
\frac{k\beta}{aaf}+\frac{k\delta}{aae}-\frac{k\delta}{cch}-\frac{k\beta}{ccg}.
\]

III. Parallel mit $BD$
\[
\frac{k\alpha}{bbf}+\frac{k\gamma}{bbg}-\frac{k\gamma}{ddh}-\frac{k\alpha}{dde}.
\]
\noindent Die Formeln werden einfacher, wenn $J$ in der Mitte von $AC$ oder $BD$ liegt. Im ersten Falle wird
\[
\begin{aligned}
a&=c,\quad e=h\\
\alpha&=\gamma,\quad f=g,
\end{aligned}
\]
\clearpage\SourceLeaf{189}\HistoricalHead{184}{L}{PHYSIK.\quad NACHLASS.}
\noindent Also die Kraft I
\[
=2\left(\frac{\alpha\delta}{aae}+\frac{\alpha\delta}{dde}+\frac{\alpha\beta}{aaf}+\frac{\alpha\beta}{bbf}\right),
\]
\noindent die Kraft $\mathrm{II}=0$,\par\noindent die Kraft III
\[
=2\left(\frac{k\alpha}{bbf}-\frac{k\alpha}{dde}\right).
\]
\noindent Liegt $J$ in der Mitte des Rechtecks, so dass zugleich $\alpha=\gamma$, $\beta=\delta$, folglich $a=c$, $b=d$, $e=f=g=h$, so wird die Kraft I
\[
=4\left(\frac{\alpha\beta}{aae}+\frac{\alpha\beta}{bbe}\right)
\]
\noindent und sowohl die Kraft II als $\mathrm{III}=0$.
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{184}{L}{PHYSIK.\quad NACHLASS.}
\begin{center}6.\end{center}
\noindent\hspace*{\parindent}Haben wir anstatt eines Rechtecks, eine grosse Anzahl gleicher und in gleichen Distanzen auf der Oberfläche eines rechtwinklichten Prisma liegender Vierecke, die alle von gleichen Strömen in übereinstimmender Richtung durchlaufen werden, so lässt sich die Summe aller Kräfte hinreichend genau durch Integration finden. Für alle diese Rechtecke haben nemlich $\alpha,\beta,\gamma,\delta$ gleiche Werthe, während $k$ ungleiche in arithmetischer Progression haben wird; ist $n$ die Anzahl der Rechtecke und $\lambda$ die Entfernung zweier auf einander folgender, und die äussersten Werthe von $k$ diese $k^0+\frac12\lambda$, $k'-\frac12\lambda$, so dass $k'=k^0+n\lambda$, so wird man die Summe aller Werthe jeder der drei Kräfte hinlänglich genau finden, wenn man ihren Ausdruck, $k$ als veränderlich betrachtend, mit $dk$ multiplicirt, von $k=k^0$ bis $k=k'$ integrirt und das gefundene Integral mit $\lambda$ dividirt.

Betrachten wir zuerst dieses Integral in Beziehung auf die beiden ersten Theile der ersten Kraft, $\frac{\alpha\delta}{aae}+\frac{\alpha\delta}{dde}$. Hier wird solches
\[
=\int\frac{\alpha\delta}{\surd(\alpha\alpha+\delta\delta+kk)}\left(\frac{1}{\alpha\alpha+kk}+\frac{1}{\delta\delta+kk}\right)dk.
\]
\noindent Dies Integral wird von $k=0$ anfangend
\[
\begin{aligned}
&=\operatorname{Arc\,sin}\frac{\delta k}{\surd(\alpha\alpha+\delta\delta)(\alpha\alpha+kk)}+\operatorname{Arc\,sin}\frac{\alpha k}{\surd(\alpha\alpha+\delta\delta)(\delta\delta+kk)}\\[5pt]
&=\operatorname{Arc\,tg}\frac{\delta k}{\alpha\surd(\alpha\alpha+\delta\delta+kk)}+\operatorname{Arc\,tg}\frac{\alpha k}{\delta\surd(\alpha\alpha+\delta\delta+kk)}
\end{aligned}
\]
\clearpage\SourceLeaf{190}\HistoricalHead{185}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}
\[
\begin{aligned}
&=\operatorname{Arc\,tg}\frac{k\surd(\alpha\alpha+\delta\delta+kk)}{\alpha\delta}\\[5pt]
&=\operatorname{Arc\,cos}\frac{\alpha\delta}{\surd(kk+\alpha\alpha)(kk+\delta\delta)}.
\end{aligned}
\]
\noindent Also innerhalb der Grenzen der Integration
\[
=\operatorname{Arc\,tg}\frac{k'\surd(\alpha\alpha+\delta\delta+k'k')}{\alpha\delta}-\operatorname{Arc\,tg}\frac{k^0\surd(\alpha\alpha+\delta\delta+k^0k^0)}{\alpha\delta}.
\]
\noindent Wenn man nach der Analogie $\alpha\alpha+\delta\delta+k^0k^0=e^0e^0$ setzt u. s. w., so wird die ganze Kraft I
\[
\begin{aligned}
={}&\frac{1}{\lambda}\biggl\{\operatorname{Arc\,tg}\frac{k'e'}{\alpha\delta}+\operatorname{Arc\,tg}\frac{k'f'}{\alpha\beta}+\operatorname{Arc\,tg}\frac{k'g'}{\beta\gamma}+\operatorname{Arc\,tg}\frac{k'h'}{\gamma\delta}\\[5pt]
&\phantom{\frac{1}{\lambda}}-\operatorname{Arc\,tg}\frac{k^0e^0}{\alpha\delta}-\operatorname{Arc\,tg}\frac{k^0f^0}{\alpha\beta}-\operatorname{Arc\,tg}\frac{k^0g^0}{\beta\gamma}-\operatorname{Arc\,tg}\frac{k^0h^0}{\gamma\delta}\biggr\}.
\end{aligned}
\]
\noindent Ebenso entsteht aus einem Theile der Kraft II das Integral
\[
\int\frac{\delta k\mathbin{.}dk}{(\alpha\alpha+kk)\surd(\alpha\alpha+\delta\delta+kk)}=-\log\left(\frac{\delta+\surd(\alpha\alpha+\delta\delta+kk)}{\surd(\alpha\alpha+kk)}\right)+\text{Const.},
\]
\noindent also innerhalb der Grenzen der Integration
\[
\log\frac{\delta+\surd(\alpha\alpha+\delta\delta+k'k')}{\delta+\surd(\alpha\alpha+\delta\delta+k^0k^0)}\left[=\log\frac{\delta+e'}{\delta+e^0}\right].
\]
\noindent Ähnliche Ausdrücke geben die andern drei Theile und die vier Theile von III. Es wird folglich die ganze Kraft II
\[
=\frac{1}{\lambda}\log\left\{\frac{\delta+e'}{\delta+e^0}\mathbin{.}\frac{\beta+f'}{\beta+f^0}\mathbin{.}\frac{\beta+g^0}{\beta+g'}\mathbin{.}\frac{\delta+h^0}{\delta+h'}\right\}.
\]
\noindent Und auf gleiche Weise die ganze Kraft III
\[
=\frac{1}{\lambda}\log\left\{\frac{\alpha+e^0}{\alpha+e'}\mathbin{.}\frac{\alpha+f'}{\alpha+f^0}\mathbin{.}\frac{\gamma+g'}{\gamma+g^0}\mathbin{.}\frac{\gamma+h^0}{\gamma+h'}\right\}.
\]
\noindent Es ist überflüssig zu bemerken, dass in diesen Formeln die Logarithmen hyperbolische und dass die Bögen in Theilen des Halbmessers auszudrücken sind.
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{185}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}
\begin{center}7.\end{center}
\noindent\hspace*{\parindent}Dieselben Formeln werden auch noch hinlängliche Genauigkeit geben, wenn wir Statt der getrennten Ströme in $n$ Rechtecken einen zusammenhängenden annehmen, der sich gleichsam Schraubenförmig so um das Prisma schlingt, dass die erste Umwindung zwischen dem ersten und zweiten
\HistoricalFoot{XI$_1$.}{24}
\clearpage\SourceLeaf{191}\HistoricalHead{186}{L}{PHYSIK.\quad NACHLASS.}
\noindent Rechteck, die zweite zwischen dem zweiten und dritten Rechteck liegt u. s. w. Die Anzahl dieser Umwindungen wird nun $n-1$ und die Integration schlechthin zwischen den äussersten Werthen von $k$ auszuführen sein, deren Differenz $\lambda(n-1)$ sein wird. Eine grössere Genauigkeit in diese Berechnung zu legen würde ohne Nutzen, obwohl ohne weitere Schwierigkeit als grössere Weitläuftigkeit des Calcüls sein.

Auf diese Weise lässt sich also die Kraft, mit welcher ein einen Multiplicator durchlaufender galvanischer Strom auf das magnetische Fluidum in jedem Punkte des Raumes wirkt, berechnen. Wir wollen diese Berechnung an einigen Beispielen erläutern.
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{186}{L}{PHYSIK.\quad NACHLASS.}
\begin{center}8.\end{center}
\noindent\hspace*{\parindent}Der Multiplicator, welcher die grosse Nadel im magnetischen Observatorium umgibt, besteht aus zwei ganz gleichen Hälften. Jede Hälfte enthält 135 Umwindungen, die in drei durch Seidenband von einander getrennten Schichten einen rechtwinklichten hölzernen Rahmen umgeben. Jede Schicht enthält daher 45 Umwindungen, die schraubenförmig zwischen zwei Grenzrechtecken laufen, die 67 Millimeter von einander abstehen. Es ist daher $k'-k^0=67^{\mathrm{mm}}$ und $\lambda=1^{\mathrm{mm}}{,}4889$. Es ist zureichend die Rechnung für die mittelste Schicht zu führen, für welche die Länge des Rechtecks $=1341^{\mathrm{mm}}$, die Breite oder vielmehr Höhe, da die Rechtecke vertical stehen, $=206^{\mathrm{mm}}$. Die beiden Rahmen stehen symmetrisch gegen den magnetischen Meridian auf der Nordseite dicht zusammen, während sie auf der Südseite etwas von einander abstehen, um die Spiegel am Südpol der Nadel frei zu lassen; jeder Rahmen macht mit dem magnetischen Meridian einen Winkel von $2^0\,9'\,19''=\theta$. Die Länge der Nadel beträgt $1222^{\mathrm{mm}}{,}4$; der\ Mittelpunkt und die Axen des östlichen und westlichen Rahmens treffen in dem Mittelpunkte der Nadel zusammen; der Abstand dieses Mittelpunktes von dem nächsten Rechtecke auf jeder Seite beträgt $32^{\mathrm{mm}}{,}5$.

Für diesen Mittelpunkt ist daher in Beziehung auf die mittlere Schicht jeder Multiplicatorhälfte in Millimetern
\[
\alpha=\gamma=670{,}5;\quad\beta=\delta=103;\quad k^0=32{,}5;\quad k'=99{,}5.
\]
\clearpage\SourceLeaf{192}\HistoricalHead{187}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}
\noindent Die ganze Kraft normal gegen den Multiplicator, d. i. gegen die Ebene der Grenzrechtecke, wird
\[
=\frac{4}{\lambda}\left(\operatorname{Arc\,tg}\frac{k'e'}{\alpha\beta}-\operatorname{Arc\,tg}\frac{k^0e^0}{\alpha\beta}\right),
\]
\noindent während die mit den Seiten der Rechtecke parallelen verschwinden. Jene Formel gibt $\frac{4}{\lambda}(44^0\,38'\,55''-17^0\,43'\,25'')$, oder für alle drei Schichten $\frac{12}{\lambda}(26^0\,55'\,30'')$ oder wenn man den Bogen in Theilen des Halbmessers ausdrückt und für $\lambda$ seinen Werth setzt, $3{,}8731$. Dieser Werth gilt für jede Multiplicatorhälfte; allein für die eine Hälfte ist die Kraft dem Rahmen zugekehrt, für die andere davon abgekehrt, und zwar werden, wenn der positive Strom oben von Süden nach Norden den Multiplicatordraht durchläuft, beide Richtungen (in Beziehung auf das positive magnetische Fluidum) von Ost nach West gehen, aber für die westliche Hälfte mit einer Abweichung von $2^0\,9'\,19''=\theta$ südlich, für die östliche Hälfte mit einer eben so grossen Abweichung nördlich (alles wie sich von selbst versteht in Beziehung auf den \textls[120]{magnetischen} Meridian). Die ganze Kraft ist daher rein westlich, und ihr Werth wird gefunden, wenn man die obige Zahl mit $2\cos\theta$ multiplicirt, $=7{,}5697$.

Für denjenigen Punkt der durch das Centrum der Nadel gehenden magnetischen Axe, welcher am nördlichen Ende der Nadel liegt, haben wir
\[
\alpha=59{,}75;\quad\gamma=1281{,}25;\quad\beta=\delta=103;\quad k^0=9{,}5;\quad k'=76{,}5,
\]
\noindent und es gehen aus der Wirkung der mittleren Schicht jeder Multiplicatorhälfte zwei Kräfte hervor, eine senkrecht gegen den Rahmen, die andere parallel mit dessen horizontalen Seiten. Die erste Kraft
\[
\begin{aligned}
&=\frac{2}{\lambda}\left(\operatorname{Arc\,tg}\frac{k'e'}{\alpha\beta}+\operatorname{Arc\,tg}\frac{k'g'}{\beta\gamma}-\operatorname{Arc\,tg}\frac{k^0e^0}{\alpha\beta}-\operatorname{Arc\,tg}\frac{k^0g^0}{\beta\gamma}\right)\\[5pt]
&=\frac{2}{\lambda}(60^0\,23'\,8''+36^0\,44'\,20''-10^0\,26'\,51''-5^0\,17'\,12'')=\frac{2}{\lambda}\mathbin{.}81^0\,23'\,25''.
\end{aligned}
\]
\noindent Von der Richtung dieser Kraft gilt dasselbe, was vorher von dem Mittelpunkte bemerkt wurde, so dass aus allen drei Schichten beider Multiplicatorhälften die rein westlich wirkende Kraft $=\frac{12\mathbin{.}81^0\,23'\,25''}{\lambda}\cos\theta$ hervorgeht, also nachdem der Bogen in Theilen des Halbmessers ausgedrückt ist $=11{,}4408$. Die zweite Kraft wird für die mittelste Schicht jeder Multiplicatorhälfte ihrer Grösse nach [durch]
\[
\frac{2}{\lambda}\log\frac{\beta+e'}{\beta+e^0}\mathbin{.}\frac{\beta+g^0}{\beta+g'}
\]
\HistoricalFoot{}{24\textsuperscript{*}}
\clearpage\SourceLeaf{193}\HistoricalHead{188}{L}{PHYSIK.\quad NACHLASS.}
\noindent ausgedrückt. Obige Zahlen geben die briggischen Logarithmen von
\[
\begin{array}{lr}
\beta+e^0&2{,}34724\\
\beta+e'&2{,}38834\\
\beta+g^0&3{,}14252\\
\beta+g'&3{,}14322.
\end{array}
\]
\noindent Also Werth der Formel $=\frac{2}{\lambda}\mathbin{.}0{,}04040\mathbin{.}2{,}3025$, oder für alle drei Schichten
\[
=\frac{6}{\lambda}\mathbin{.}0{,}04040\mathbin{.}2{,}3025=0{,}3748.
\]
\noindent Die Richtung dieser Kraft ist aber (bei der oben angenommenen Richtung des Stromes) für den westlichen Theil des Multiplicators von Nord nach Süd, für den östlichen von Süd nach Nord, für beide mit der westlichen Abweichung $=\theta$. Man sieht daraus leicht, dass wenn man jede dieser Kräfte in zwei andere zerlegt, die eine parallel mit dem magnetischen Meridian, die andere senkrecht dagegen, die ersteren sich aufheben, so dass die Gesamtwirkung rein nach West gerichtet ist; ihre Grösse wird gefunden, wenn man den vorigen Werth mit $2\sin\theta$ multiplicirt, und ergibt sich $=0{,}0282$.

Die ganze Wirkung des Multiplicators in dem nördlichsten Punkte der Centrallinie der Nadel besteht also in einer Kraft nach Westen $=11{,}4690$.

Wir haben eine ähnliche Rechnung noch für 19 andere Punkte in derselben Linie, bis zum südlichen Endpunkte hin, geführt. Hier ist die Übersicht der Resultate, wobei mit 0 der nördliche, mit 20 der südliche Endpunkt bezeichnet ist, und die Zwischenpunkte je $61^{\mathrm{mm}}{,}12$ von einander entfernt liegen.
\begin{center}
\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{|r|r||r|r||r|r|}\hline
0 & 11,4690 & 7 & 8,0232 & 14 & 7,0562\\
1 & 9,9611 & 8 & 7,8652 & 15 & 6,9561\\
2 & 9,2551 & 9 & 7,7143 & 16 & 6,8793\\
3 & 8,8605 & 10 & 7,5695 & 17 & 6,8388\\
4 & 8,5906 & 11 & 7,4305 & 18 & 6,8507\\
5 & 8,3763 & 12 & 7,2974 & 19 & 6,8771\\
6 & 8,1917 & 13 & 7,1723 & 20 & 6,3527\\\hline
\end{tabular}
\end{center}
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{188}{L}{PHYSIK.\quad NACHLASS.}
\begin{center}9.\end{center}
\noindent\hspace*{\parindent}Die Rechnungen des vorhergehenden Artikels sind hauptsächlich nur als Beispiele zur Erläuterung der Methode zu betrachten. Sie zeigen, dass der
\clearpage\SourceLeaf{194}\HistoricalHead{189}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}
\noindent Multiplicator auf die einzelnen Punkte innerhalb desselben ziemlich ungleich wirkt, und es erhellet daraus, dass eine genaue Berechnung der ganzen auf die Nadel wirkenden Kraft die Kenntniss der Vertheilung des Magnetismus in der Nadel voraussetzen würde. Ist $dm$ ein Element dieses Magnetismus, $x$ sein Abstand von einer durch den Aufhängungspunkt der Nadel senkrecht gegen deren magnetische Axe gelegten Vertical-Ebene (welche wir auf der Nordseite als positiv betrachten); $v$ die Multiplicatorkraft in jenem Punkte in der Richtung von Ost nach West senkrecht gegen den magnetischen Meridian, wie sie in den Beispielen des vorigen Art[ikels] berechnet ist; $g$ die Intensität des galvanischen Stromes, welcher den Multiplicator durchläuft, so wird
\[
g\int vxdm
\]
\noindent das Moment der Drehung um eine durch den Aufhängungspunkt gehende Verticallinie. Wäre $v$ in dem ganzen Raume, welchen die Nadel einnimmt, constant, so würde jenes Integral $gv\int xdm$ sein, wo offenbar $\int xdm$ das Moment des Magnetismus der Nadel ausdrückt, welches wir mit $M$ bezeichnen wollen. Setzen wir den horizontalen Theil der Erdmagnetischen Kraft $=T$, so wird die aus dieser und der Elektromagnetischen Kraft des Stromes im Multiplicator zusammengesetzte $=\surd(TT+ggvv)$, und $\frac{gv}{T}$ die Tangente ihrer Neigung gegen den magnetischen Meridian, und in dieser Richtung wird die Nadel im Gleichgewicht sein, insofern $v$ auch innerhalb des Raumes, welchen die Nadel in dieser Lage einnimmt, denselben Werth hat. Alle diese Voraussetzungen bleiben hinreichend genau gültig, wenn sich in der Mitte des Multiplicators eine sehr kleine Nadel befindet. Allein dieses ist nicht mehr der Fall bei der Nadel, wovon hier die Rede ist. Setzt man für diese
\[
\frac{\int vxdm}{\int xdm}\quad\text{oder}\quad\frac{\int vxdm}{M}=v^0,
\]
\noindent so wird $v^0$ als eine Art von Mittelwerth von $v$ angesehen werden können, der von der Vertheilung des Magnetismus in der Nadel abhängig ist, und ohne vollständige Kenntniss von dieser nicht a priori berechnet werden kann: wir werden aber weiter unten eine Methode entwickeln, durch die er aus Combination von Versuchen für unsere Nadel $=8{,}7196$ gefunden ist.

Das Drehungsmoment der Kraft des galvanischen Stromes zur Drehung der Nadel um die verticale Aufhängungsaxe, welches, wenn die Nadel sich im
\clearpage\SourceLeaf{195}\HistoricalHead{190}{L}{PHYSIK.\quad NACHLASS.}
\noindent magnetischen Meridian befindet, $=gv^0M$ ist, wird nun allerdings bei anderer Stellung der Nadel einen anderen Werth haben, dessen Bestimmung eine rein mathematische Aufgabe wird, sobald die Vertheilung des Magnetismus in der Nadel bekannt ist. In Ermangelung dieser Kenntniss können wir jedoch wenigstens übersehen, dass bei einer mässigen Neigung der magnetischen Axe der Nadel gegen den Meridian $=\varphi$, jener Werth durch eine Reihe ausgedrückt werden kann, welche die Form hat
\[
gM(v^0+v'\varphi\varphi+v''\varphi^4+\text{etc.}),
\]
\noindent wenn man, was ohne Zweifel erlaubt ist, den Magnetismus in der Nadel in Beziehung auf ihre Breite symmetrisch vertheilt voraussetzt. Das Drehungsmoment der Nadel durch den Erdmagnetismus wird hingegen, $\varphi$ von der Rechten nach der Linken gezählt,
\[
=-MT\sin\varphi=-MT(\varphi-\tfrac16\varphi^3+\text{etc.})
\]
\noindent sein. Für die Gleichgewichtslage haben wir daher
\[
0=gv^0-T\varphi+gv'\varphi\varphi-\tfrac16T\varphi^3+\text{etc.}
\]
\noindent Es wird mithin der Werth von $\varphi$ für den Ruhestand der Nadel durch die Reihe
\[
\varphi=\frac{gv^0}{T}-\frac{g^3v^0v^0v'}{T^3}\quad\text{etc.}
\]
\noindent ausgedrückt werden, wo man sich jedoch, in sofern es sich nur um solche electromagnetische Kräfte handelt, die nur eine mässige Abweichung hervorbringen können, auf das erste Glied beschränken, oder
\[
\varphi=\frac{gv^0}{T},
\]
\noindent oder, was eben so genau ist,
\[
\operatorname{tang}\varphi=\frac{gv^0}{T}
\]
\noindent setzen kann. Es würde übrigens, wenn man es der Mühe werth hielte, nicht an Mitteln fehlen, auch folgende Coefficienten wenigstens näherungsweise durch Combination solcher Beobachtung auszumitteln, wo man die Nadel unter dem Einfluss des galvanischen Stromes grössere und kleinere Schwingungen machen lässt und das Mittel der Ausweichungen vergleicht. Indessen [er]geben die Versuche, dass man innerhalb des Messungsvermögens unserer Apparate, die auf
\clearpage\SourceLeaf{196}\HistoricalHead{191}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}
\noindent Werthe des Winkels $\varphi$ von wenig Geraden beschränkt sind, die folgenden Glieder füglich bei Seite setzen kann.
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{191}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}
\begin{center}10.\end{center}
\noindent\hspace*{\parindent}Es erhellt daraus, dass der Multiplicator, sobald man den Werth von $v^0$, welcher ihm in Beziehung auf die in ihm befindliche Nadel entspricht, kennt, ein \textls[120]{Galvanometer} im eigentlichen Sinne wird, und die Intensität des ihn durchlaufenden Stroms auf das absolute Maass
\[
g=\frac{T\operatorname{tang}\varphi}{v^0}
\]
\noindent zurückführt. Man erinnere sich dabei, dass $\frac{1}{v^0}$ mit einer Linie homogen ist, z. B. für den oben erwähnten Multiplicator
\[
\frac{1}{v^0}=\frac{1\text{ Millimeter}}{8{,}7196}=0^{\mathrm{mm}}\,1147.
\]
\noindent Dieses ist in Übereinstimmung mit der Bemerkung Art. 3, III [oben S. 180], wonach $g$ mit $RT$ homogen sein muss.

Ein Paar Versuche mit einem hydrogalvanisch erregten Strome mögen eine Idee von der Stärke eines solchen Stromes geben.

I. Ein Paar quadratische Platten von Kupfer und Zink von 5 Zoll Seite durch eine mit Brunnenwasser getränkte Tuchscheibe geschieden, gaben einen Strom, wobei $\varphi=3^0\,27'\,3''$. Hieraus wird
\[
g=0{,}006915\,T,
\]
\noindent oder wenn wir $T=1{,}78$ setzen
\[
g=0{,}012309.
\]
\noindent Hiebei bestand der Leitungsdraht nur aus dem Multiplicatordraht und den kurzen und starken Zuführungsdrähten; dieser Leitungsdraht aequivalirt einem $6070{,}8$ Meter langen Kupferdraht von $1^{\mathrm{mm}}$ Dicke.

II. Indem derselbe Strom zugleich noch die ganze Drahtkette zwischen der Sternwarte, dem magnetischen Observatorium und dem physikalischen Kabinet und die an den beiden letzten Plätzen befindlichen Multiplicatoren durchlief, wobei der ganze Leitungsdraht einem Kupferdraht von $20216$ Meter Länge und $1^{\mathrm{mm}}$ Dicke aequivalirt, war $\varphi=1^0\,32'\,45''$, also
\[
g=0{,}003095\,T=0{,}005509.
\]
\clearpage\SourceLeaf{197}\HistoricalHead{192}{L}{PHYSIK.\quad NACHLASS.}
\noindent Nach dem, was weiter unten entwickelt werden wird, schliesst man hieraus, dass der Widerstand beim Übergang vom Zink durch die Flüssigkeit zum Kupfer so gross war, wie der in einer Kupferdrahtlänge von $5389{,}2$ Meter bei $1^{\mathrm{mm}}$ Dicke, und dass die Stromstärke bei einem kurzen Leitungsdraht von unmerklichem Widerstand
\[
=0{,}014705\,T=0{,}026175
\]
\noindent gewesen sein würde.

Bei dem Werthe $T=1{,}78$ liegen auf die [in] der \textit{Intensitas etc.}\ entwickelte Art als Längeneinheit das Millimeter, als Zeiteinheit die Secunde m. Z. und als Masseneinheit das Milligramm zum Grunde. Will man die drei Einheiten unbestimmt lassen und setzt man sie in ihnen resp. ausgedrückt
\[
\begin{array}{lr}
\text{das Millimeter}&=r\\
\text{die Secunde}&=t\\
\text{das Milligramm}&=p,
\end{array}
\]
\noindent so ist allgemein
\[
T=1{,}78\surd\frac{p}{rtt},
\]
\noindent sowie
\[
v^0=\frac{8{,}7198}{r}.
\]

III. Ein Versuch mit ebenso grossen Platten und demselben Leitungsdraht wie in II, aber unter Anwendung von Tuchscheiben mit gesäuertem Wasser gab
\[
\varphi=1^0\,47'\,40'';\quad g=0{,}003593\,rT=0{,}0063951\surd\frac{pr}{tt}.
\]

IV. Zwei gleiche Plattenpaare als Säule combinirt, unter ähnlichen Umständen wie in III gaben
\[
\varphi=3^0\,22'\,59'';\quad g=0{,}0067795\,rT=0{,}0120675\surd\frac{pr}{tt}.
\]
\noindent Aus Combination dieser beiden Beobachtungen folgt
\begin{flushleft}
der Übergangswiderstand\hfill $=1287{,}8$ Meter,\\[4pt]
die Stromstärke bei kurzem Leitungsdraht\\[2pt]
\hfill $=0{,}059993\,rT=0{,}106788\surd\dfrac{pr}{tt}.$
\end{flushleft}
\clearpage\SourceLeaf{198}\HistoricalHead{193}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}
\noindent\hspace*{\parindent}V. Indem der Conductor und das Reibzeug einer Elektrisirmaschine in die Kette gebracht war, wurde die Maschine fortwährend gedreht, 1 Umdrehung auf 1 Secunde. Dabei war die Wirkung $\varphi=1'\,57''\,6$; und der Durchgang der Elektricität aequivalirte einem Strom für welchen
\[
g=0{,}0005701\,rT=0{,}001015\surd\frac{pr}{tt}.
\]
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{193}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}
\begin{center}
\textbf{Zweiter Abschnitt.}\\[8pt]
\textls[100]{Allgemeine Ausdrücke für die Kraft, mit welcher ein wie immer}\\
\textls[100]{geformter Leiter eines galvanischen Stroms auf ein magnetisches}\\
\textls[100]{Element in jedem Punkte des Raumes wirkt.}\\[10pt]
11.
\end{center}
\noindent\hspace*{\parindent}Wir bezeichnen die Länge des Stromleiters, von einem beliebigen Anfangspunkte in demselben bis zu einem unbestimmten Punkte desselben $Q$, in der Richtung des positiven Stromes gezählt, durch $s$; die Coordinaten in Beziehung auf drei beliebige sich rechtwinklicht schneidende Axen für $Q$ durch $x,y,z$; die bewegende Kraft, welche das Stromelement $QQ'=ds$ in einem Punkte des Raumes $P$, dessen Coordinaten $a,b,c$, ausübt, durch $\omega$, indem wir die Intensität des Stromes und das magnetische Element, auf welches gewirkt wird, $=1$ setzen; die drei partiellen mit den Coordinatenaxen parallelen Kräfte, in welche sich $\omega$ zerlegt, durch $\xi,\eta,\zeta$, so dass $\frac{\xi}{\omega},\frac{\eta}{\omega},\frac{\zeta}{\omega}$ die Cosinus der Winkel sind, welche die Richtung der Kraft $\omega$ mit den Coordinatenaxen machen; endlich $PQ$ durch $r$, und $PS$ drücke die Richtung der Kraft aus.

Die hier erforderlichen Entwicklungen werden sich am leichtesten übersehen lassen, wenn wir alle hier vorkommenden Richtungen durch Punkte auf einer willkührlichen Kugelfläche bezeichnen (vergl. \textit{Disquiss. genn. circa superficies curvas}, art. 1). Es bezeichnen also (1), (2), (3) die Richtungen der drei Coordinatenaxen; (4) die Richtung der geraden Linie von $P$ nach $Q$; (5) die Richtung des Elements $QQ'$; (6) die Richtung der Kraft $\omega$, mit welcher das positive magnetische Fluidum 1 in $P$ durch das Stromelement $QQ'$ sollicitirt wird.
\HistoricalFoot{XI\textsubscript{1}.}{25}
\clearpage\SourceLeaf{199}\HistoricalHead{194}{L}{PHYSIK.\quad NACHLASS.}
\noindent\hspace*{\parindent}Nach dem, was oben gesagt ist, wird also $\omega=\frac{\sin(4)(5)}{rr}ds$ sein, ferner (6) ein Pol des grössten Kreises durch (4) und (5), und zwar derjenige, welcher von diesem Kreisbogen links liegt, wenn er in dem Sinne von (4) nach (5) durchlaufen wird, das Innere der Kugel als unten betrachtet. Die drei Axen der Coordinaten $x,y,z$ nehmen wir in solcher Ordnung liegend an, wie drei Richtungen nach vorne, nach der rechten und nach oben, unter welcher Voraussetzung also (1), (2), (3) diejenigen Pole der grössten Kreisbögen (3)(2), (1)(3), (2)(1) sein werden, welche gegen dieselben ebenso liegen wie (6) gegen (4)(5).

Aus dem allgemeinen Lehrsatz V (\textit{Disqu. Gen.} art. 2) folgt nun, dass
\[
\begin{aligned}
&\cos(3)(4)\mathbin{.}\cos(2)(5)-\cos(2)(4)\mathbin{.}\cos(3)(5)\\
&\qquad=\sin(3)(2)\mathbin{.}\sin(4)(5)\mathbin{.}\cos(1)(6),
\end{aligned}
\]
\noindent oder da $\sin(3)(2)=1$,
\[
\cos(3)(4)\mathbin{.}\cos(2)(5)-\cos(2)(4)\mathbin{.}\cos(3)(5)=\frac{rr\omega}{ds}\mathbin{.}\cos(1)(6),
\]
\noindent oder da
\[
\begin{array}{ll}
\cos(3)(4)=\dfrac{z-c}{r},&\cos(2)(5)=\dfrac{dy}{ds}\\[5pt]
\cos(2)(4)=\dfrac{y-b}{r},&\cos(4)(5)=\dfrac{dz}{ds}
\end{array}
\]
\noindent [folgt weiter:]
\[
\omega\mathbin{.}\cos(1)(6)=\xi,
\]
\[
\begin{array}{@{}l@{\hspace{6em}}l}
\mathrm{I.}&\xi=\dfrac{(z-c)dy-(y-b)dz}{r^3}
\end{array}
\]
\noindent und ebenso erhält man
\[
\begin{array}{@{}l@{\hspace{6em}}l}
\mathrm{II.}&\eta=\dfrac{(x-a)dz-(z-c)dx}{r^3}\\[8pt]
\mathrm{III.}&\zeta=\dfrac{(y-b)dx-(x-a)dy}{r^3}.
\end{array}
\]
\noindent Man würde für $\xi,\eta,\zeta$ dieselben Ausdrücke mit entgegengesetzten Zeichen erhalten, wenn man für die drei Coordinatenaxen die entgegengesetzte Ordnung gewählt hätte.
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\ifOmitOtherRights\par\noindent\OtherRightsOmittedText{Clemens Schaefer}\par\else\input{parts/absolute_maasse_historical_remark_200.tex}\fi
\clearpage\begingroup\NoSourceHead\pdfbookmark[0]{CHRONOLOGIE. NACHTRÄGE ZU BAND VI.}{orig-div-202-0}\hypertarget{orig-div-202-0}{}\zlabel{orig-div-202-0}\SourceLeaf{202}
\begin{center}
\vspace*{2.5in}
{\Large CHRONOLOGIE.}\\[.45in]
{\large NACHTRÄGE ZU BAND VI.}
\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\SourceLeaf{204}
\begin{center}
{\Large VERÖFFENTLICHUNGEN.}\\[1.8em]
{[I.]}\\[.8em]
\textbf{EINE LEICHTE METHODE, DEN OSTERSONNTAG ZU FINDEN.}\\[.7em]
\rule{.86\textwidth}{.35pt}\\[.2em]
{\small Astronomisches Jahrbuch für das Jahr 1814, Berlin 1811, S. 273.}\\[.2em]
\rule{.86\textwidth}{.35pt}
\end{center}
\noindent Im Julianischen Calender sey allemal $m=15$ und $n=6$.
\begin{center}
\begin{tabular}{@{}l r c r l l@{}}
Im Gregorian[ischen] von&1700&bis&1799&$m=23$&$n=3$.\\
&1800&&1899&$m=23$&$n=4$.
\end{tabular}
\end{center}
\begin{center}\small\setlength{\tabcolsep}{1.8pt}
\begin{tabular}{@{}cccccccccccl@{}}
Man&theile&das&vorgegebene&Jahr&durch&19&und&nenne&den&Rest&$a$,\\
»&»&»&»&»&»&4&»&»&»&»&$b$,\\
»&»&»&»&»&»&7&»&»&»&»&$c$,
\end{tabular}
\end{center}
\noindent Ferner [theile man]
\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}cclcccccc l@{}}
die&Anzahl&$(19a+m)$&durch&30&»&»&»&»&$d$,\\
»&»&$(2b+4c+6d+n)$&»&7&»&»&»&»&$e$.
\end{tabular}
\end{center}
\noindent So ist der \textls[120]{Ostersonntag} in beiden Calendern der $22+d+e$ März*).
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) Wenn im gregor[ianischen] Calender die Rechnung Ostern am 26st. April giebt, setzt man allemal den 19t. und wenn sie den 25st. bringt, den 18t.}\endgroup
\begin{center}Z. B. für 1812.\end{center}
\[
\begin{array}{r@{\;}l}
&1812\\[-8pt]19)&\rule{2em}{.35pt}\\[-3pt]&\text{rest. }7=a
\end{array}
\qquad
\begin{array}{r@{\;}l}
&1812\\[-8pt]4)&\rule{2em}{.35pt}\\[-3pt]&\text{rest. }0=b
\end{array}
\qquad
\begin{array}{r@{\;}l}
&1812\\[-8pt]7)&\rule{2em}{.35pt}\\[-3pt]&\text{rest. }6=c.
\end{array}
\]
\begin{center}Für den Jul[ianischen] Calender.\end{center}
\[
\begin{array}{r@{\;}l}
(19\mathbin{.}7)+15=&148\\[-6pt]30)&\rule{2em}{.35pt}\\[-3pt]&\text{rest. }28=d
\end{array}
\qquad
\begin{array}{r@{\;}l}
(2\mathbin{.}0)+(4\mathbin{.}6)+(6\mathbin{.}28)+6=&198\\[-6pt]7)&\rule{2em}{.35pt}\\[-3pt]&\text{rest. }2=e
\end{array}
\]
\[
22+28+2\text{ März}=52\text{ März}=21\text{ April der Ostersonntag.}
\]
\clearpage\SourceLeaf{205}\HistoricalHead{200}{L}{CHRONOLOGIE.\quad VERÖFFENTLICHUNGEN.}
\begin{center}Für den Gregor[ianischen] Calender.\end{center}
\[
\begin{array}{r@{\;}l}
(19\mathbin{.}7)+23=&156\\[-6pt]30)&\rule{2em}{.35pt}\\[-3pt]&\text{rest. }6=d
\end{array}
\qquad
\begin{array}{r@{\;}l}
(2\mathbin{.}0)+(4\mathbin{.}6)+(6\mathbin{.}6)+4=&64\\[-6pt]7)&\rule{2em}{.35pt}\\[-3pt]&\text{rest. }1=e
\end{array}
\]
\[
22+6+1\text{ März}=29\text{ März der Ostersonntag.}
\]
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Bei den Angaben dieser Notiz hat \textsc{Gauss} nicht berücksichtigt, daß in den Jahren 1700 bis 1899 Ostern im gregorianischen Kalender zweimal auf den 25. April fällt, nämlich 1734 und 1886. Für diese zwei Jahre ergibt die Rechnung den 25. April, und Ostern ist auch tatsächlich an diesem Tage zu begehen, da die Zahl $11m+11$ durch 30 dividiert, einen Rest liefert, der größer als 19 ist; nur sofern $11m+11$, durch 30 dividiert, einen Rest gibt, der kleiner als 19 ist, wird Ostern, wenn aus der Rechnung der 25. April folgt, nicht an diesem Tage, sondern am 18. April begangen, wie \textsc{Gauss} in seiner ersten Veröffentlichung*) richtig angibt.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) \textsc{Gauss}, \textit{Berechnung des Osterfestes}, Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde, herausgeg. vom Freiherrn v. \textsc{Zach} 2, August 1800, S. 121, Werke VI, S. 73 ff., vgl. S. 79 unter II; die für die Jahre 1700 bis 1899 gültige Zahl $m=23$ gehört auch nicht zu den a. a. O. S. 79, Z. 8 v. u. verzeichneten acht Ausnahmewerten. Auch \textsc{Gauss}' Angabe in seiner zweiten Veröffentlichung, \textit{Noch etwas über die Bestimmung des Osterfestes}, Braunschweigisches Magazin 1807 September 12, Werke VI, S. 85, Z. 15 v. u., nach der für die Verlegung des Osterfestes vom 25. auf den 18. April erforderlich ist, daß der Rest der Division der Jahreszahl durch 19 mindestens gleich 11 wird, ist völlig korrekt; diese Bedingung trifft offenbar für die Jahre 1734 und 1886 nicht zu.}\endgroup\ In ihr führt er sogar 1734 und 1886 als Jahre mit dem absolut spätesten Osterdatum an (Werke VI, S. 74, vorletzte und letzte Zeile). Daß Ostern unter Umständen am 25. April zu feiern ist, hat übrigens auch der Freiherr v. \textsc{Zach}**) bei seiner ersten Wiedergabe der \textsc{Gauss}schen Osterformel nicht beachtet.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{**) \textit{Tables abrégées et portatives de la lune} par le Baron \textsc{de Zach}, Florence 1809. Die Osterformel findet man a. a. O. S. 67, auf S. XIII wird \textsc{Gauss} als ihr Urheber genannt.}\endgroup\ Trotzdem er sich an \textsc{Gauss}' erste Publikation in der Beziehung anschließt, ist nach seinen Angaben Ostern \textls[120]{stets} am 18. April zu begehen, wenn sich durch die Rechnung der 25. April ergibt. Auch \textsc{Delambre} hat in seinem \textit{Abrégé d'Astronomie}, Paris 1813, S. 647 sowie in seiner \textit{Astronomie théorique et pratique} III, Paris 1814, S. 712 die unrichtige Angabe, daß Ostern im gregorianischen Kalender nie auf den 25. April fallen kann. Seine irrigen Angaben hat \textsc{Delambre} später***) verbessert.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{***) \textsc{Delambre}, \textit{Formules pour calculer la Lettre Dominicale, le Nombre d'Or, l'Epacte et la fête de Pâques, pour une année Grégorienne ou Julienne quelconque}, Connaissance des tems pour l'an 1817, Paris 1815, S. 307 ff., insbesondere S. 315; vergl. auch \textsc{Delambre}, \textit{Histoire de l'Astronomie moderne} I, Paris 1821, S. 24.}\endgroup\ Auch v. \textsc{Zach} hat$\dagger$) bei einer erneuten Wiedergabe der \textsc{Gauss}schen Osterformel richtige Angaben über den 25. April als Osterdatum im gregorianischen Kalender gemacht.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{$\dagger$) Baron \textsc{de Zach}, \textit{Notes}, Correspondance astronomique I, Genua 1818, S. 568.}\endgroup
\begin{flushright}\textsc{Loewy.}\end{flushright}
\endgroup
\begin{center}\rule{.24\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\SourceLeaf{206}
\begin{center}
{[II.]}\\[.8em]
\textbf{BERICHTIGUNG ZU DEM AUFSATZE:}\\[.4em]
\textbf{BERECHNUNG DES OSTERFESTES MON. CORR. 1800 AUG. S. 121[*)].}\\[.7em]
\rule{\textwidth}{.35pt}\\[.2em]
{\small Zeitschrift für Astronomie und verwandte Wissenschaften, herausgeg. von v. \textsc{Lindenau} u. \textsc{Bohnenberger},\\
1, 1816 Jan. u. Febr., S. 158.}\\[.2em]
\rule{\textwidth}{.35pt}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[*) Werke VI, S. 73.]}\endgroup
\noindent\hspace*{\parindent}Die Hülfsgrösse $M$ wird durch die S. 129 [Werke VI, S. 78] gegebene Regel vom Jahre 4200 bis 4300, von 4500 bis 4600, von 4800 bis 4900 u. s. f. um eine Einheit zu klein gefunden, und in spätern Jahrhundert[en] kann der Unterschied zwischen dem Resultate jener Regel und dem, was die Einrichtung des gregorianischen Kalenders erfordert, immer grösser werden. Ich verdanke diese Bemerkung dem Hrn. Dr. \textsc{Tittel} aus Erlau, welcher sich gegenwärtig in Göttingen aufhält, und mit ausgezeichnetem Eifer dem Studium der astronomischen Wissenschaften widmet.

Der Grund dieses Unterschieds liegt in dem von mir bey Aufstellung jener Regel nicht beachteten Umstande, dass die Urheber des gregorianischen Kalenders die sogenannte Mondsgleichung, die bis 3900 incl. aller 300 Jahre angebracht wird, von 4200 auf 4300 verlegen, weil ihrer Meinung nach diese Gleichung eigentlich aller $312\frac12$ Jahr einmal angebracht werden muss. Ohne mich hier auf die Frage einzulassen, ob durch diese Anordnung der beabsichtigte Zweck erreicht wird, bemerke ich nur, dass meine Regel mit der Einrichtung des gregorianischen Kalenders, wie er ist, leicht in völlige Übereinstimmung gebracht werden kann, wenn nur für die Zahl $p$ nicht wie a. a. O. vorgeschrieben ist, der Quotient bey Division der Zahl $k$ mit 3, sondern der Quotient bey Division der Zahl $13+8k$ mit 25 angenommen wird.
\HistoricalFoot{XI\textsubscript{1}.}{26}
\clearpage\SourceLeaf{207}\HistoricalHead{202}{L}{CHRONOLOGIE.\quad VERÖFFENTLICHUNGEN.}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Daß \textsc{Gauss}' ursprüngliche Vorschrift (Monatliche Correspondenz der Erd- und Himmels-Kunde 2, August 1800, S. 128, Werke VI, S. 78) über die Bestimmung der Zahl $p$ vom Jahre 4200 an ihre Gültigkeit verliert, hat vor \textsc{Gauss} als erster \textsc{Français}*) öffentlich festgestellt und gleichzeitig die Zahl $p$ durch die Formel $p=Q\left(\dfrac{k-Q\left(\dfrac{k-17}{25}\right)}{3}\right)$ bestimmt, die unbeschränkte Gültigkeit hat; hierbei soll allgemein $Q\left(\dfrac{a}{b}\right)$ den ganzzahligen Quotienten bedeuten, der sich bei Division der ganzen Zahl $a$ durch die ganze Zahl $b$ ergibt.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) J. F. \textsc{Français}, \textit{Solution directe des principaux problèmes du calendrier}, Annales de Mathématiques pures et appliquées, 4, 1813, S. 273.}\endgroup\ Für die Rechnung ist \textsc{Français}' Formel etwas bequemer als die \textsc{Gauss}sche Festsetzung $p=Q\left(\dfrac{8k+13}{25}\right)$, die \textsc{Gauss} auch handschriftlich in sein Exemplar der Monatlichen Correspondenz 2, S. 128 eingetragen hat (Vergl. Werke VI, S. 79, Z. 5 v. u.). Weiter ist vor \textsc{Gauss}' Veröffentlichung \textsc{Delambre} in der oben S. 200, dritte Fußnote genannten Abhandlung (vergl. besonders a. a. O. S. 316), anscheinend ohne \textsc{Français}' Aufsatz zu kennen, auf die gleiche Verbesserung wie dieser gekommen. Vergl. ferner \textsc{Delambre}, \textit{Histoire de l'Astronomie moderne}, t. I, Paris 1821, S. 25. Auch L. \textsc{Ciccolini}**) hat nach seinen Angaben seit 1813 erkannt, daß die \textsc{Gauss}sche Osterformel vom Jahre 4200 an eine Änderung erfordert; er hat daher die von $p$ abhängige \textsc{Gauss}sche Zahl $M$ (Werke VI, S. 78) in einer von \textsc{Gauss} abweichenden Weise bestimmt.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{**) L. \textsc{Ciccolini}, \textit{Formole analitiche pel calcolo della Pasqua e correzione di quelle di Gauss con critiche osservazioni su quanto ha scritto del calendario il Delambre}, Roma 1817, vergl. Vorrede S. VII, sowie S. 76. Nachtrag hierzu: \textit{Al signor Francesco Carlini astronomo di Brera}, Biblioteca italiana 13, 1819, S. 350; vergl. auch die S. 346 voraufgehende Besprechung des \textsc{Ciccolini}schen Buches, als deren Verfasser \textsc{Carlini} anzusehen ist.}\endgroup\ Schließlich hat P. \textsc{Tittel}, der die vorstehende \textit{Berichtigung} veranlaßt hat, in seiner Arbeit \textit{Methodus technica, brevis, perfacilis ac perpetua construendi calendarium ecclesiasticum stylo tam novo quam vetere}, Goettingae 1816, § 11, Solutio I, S. 10***) bei der sogenannten Mondgleichung den Wert $Q\left(\dfrac{8k+13}{25}\right)$.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{***) Diese Stelle gehört nicht zu denjenigen, die \textsc{Tittel} in der Einleitung seiner Schrift als von \textsc{Gauss} stammend bezeichnet; vergl. den folgenden Abschnitt [III.].}\endgroup

Infolge der für die Zahl $p$ notwendig werdenden Korrektur sind auch \textsc{Gauss}' Angaben in seinem Aufsatz \textit{Noch etwas über die Bestimmung des Osterfestes}, Braunschweigisches Magazin 1807 September 12 (Werke VI, S. 86), über diejenigen Jahrhunderte, für die Ostern im julianischen und im gregorianischen Kalender auf das gleiche Datum fällt, unzutreffend. Für den richtigen Wert $p=Q\left(\dfrac{8k+13}{25}\right)$ ergibt sich, daß bereits im 68. Jahrhundert, d. i. vom Jahre 6700 bis 6799, also weit früher als \textsc{Gauss} findet, Ostern in beiden Kalendern auf einerlei Datum fallen würde, wenn dieselben solange ungeändert im Gebrauch bleiben sollten. Einerlei Datum würde aber alsdann in den beiden Kalendern immer um 7 volle Wochen auseinander sein. Mit dem Jahre 6800 hört diese Übereinstimmung wieder auf und tritt von 20700 bis 20799 von neuem ein, wo aber der Unterschied 22 Wochen betragen würde. In diesem Sinne (vgl. \textsc{Franz Goldscheider}, \textit{Über die Gausssche Osterformel}, II. Teil, Wissenschaftliche Beilage zum Jahresbericht des Luisenstädtischen Realgymnasiums zu Berlin, Ostern 1899, S. 6 und 7) ist der Inhalt des vorletzten Abschnitts der angeführten \textsc{Gauss}schen Arbeit zu berichtigen.
\begin{flushright}\textsc{Loewy.}\end{flushright}
\endgroup
\begin{center}\rule{.24\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\SourceLeaf{208}
\GaussNewcommand{\ChronMoon}{\mathord{\vcenter{\hbox{\begin{tikzpicture}[x=1ex,y=1ex]
\path[use as bounding box] (0,0) rectangle (.65,1.1);
\path[fill=black] (.6,1.1) .. controls (-.1,1.05) and (-.1,.05) .. (.6,0)
.. controls (.13,.2) and (.13,.9) .. (.6,1.1) -- cycle;
\end{tikzpicture}}}}}
\begin{center}
{[III.]}\\[.8em]
\textbf{[DE CALENDARIO ECCLESIASTICO.]}\\[.7em]
\rule{\textwidth}{.35pt}\\[.2em]
{\small P. \textsc{Tittel}, Methodus technica, brevis, perfacilis ac perpetua construendi Calendarium ecclesiasticum stylo\\
tam novo quam vetere, Goettingae 1816, pag. 7, 11, 13.}\\[.2em]
\rule{\textwidth}{.35pt}\\[1em]
\{§ 8.\\[.7em]
\textbf{Problema.}\\[.7em]
\textls[100]{Determinare numerum festivalem Stylo veteri pro quocunque anno dato.}\\[.7em]
\textbf{Solutio III.}
\end{center}
\noindent\hspace*{\parindent}Indice anni dati successive per numeros 19, 4, 7 diviso, oriatur ex divisione
\begin{center}
\begin{tabular}{@{}r l l r l l@{}}
1)&indicis dati . . .&per&19,&residuum&$a$\\
2)&indicis dati . . .&per&4,&residuum&$b$\\
3)&indicis dati . . .&per&7,&residuum&$c$\\
4)&numeri $19a+15$ . . .&per&30,&residuum&$d$\\
5)&numeri $2b+4c+6d+6$ . . .&per&7,&residuum&$e$.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Erit absque ulla exceptione numerus festivalis quaesitus, aequalis summae: $d+e+1$.
\begin{center}
§ 12.\\[.7em]
\textbf{Problema.}\\[.7em]
\textls[100]{Calculare aequationem lunaesolarem pro quocunque anno assignato.}\\[.7em]
\textbf{Solutio.}
\end{center}
\noindent\hspace*{\parindent}Subtrahatur aequatio lunaris anni assignati per (§ 11.) calculata ab aequatione solari eiusdem anni, per (§ 10.) definita; differentia dividatur per 30,
\HistoricalFoot{}{26\textsuperscript{*}}
\clearpage\SourceLeaf{209}\HistoricalHead{204}{L}{CHRONOLOGIE.\quad VERÖFFENTLICHUNGEN.}
\noindent neglectoque quotiente notetur solummodo residuum, istud ipsum erit aequatio lunaesolaris quaesita. Si itaque aequationem solarem anni assignati $\odot$, lunarem $\ChronMoon$, lunaesolarem $\odot\ChronMoon$ vocemus; erit $\odot\ChronMoon={}$ residuo numeri $(\odot-\ChronMoon)$, per 30 divisi.
\begin{center}\textbf{Exempla.}\end{center}
\noindent\hspace*{\parindent}1) Aequatio lunaesolaris anni 1815 est: 6. Erat enim pro hoc anno in (§ 10.) $\odot=14$, in (§ 11.) $\ChronMoon=8$, adeoque $\odot\ChronMoon=6$.

2) Aequatio lunaesolaris anni 1783 erat: aeque 6. Erat enim pro anno hocce in (§ 10.) $\odot=13$, in (§ 11.) $\ChronMoon=7$, unde $\odot\ChronMoon=6$ sequitur.

3) Aequatio lunaesolaris anni 28066 erit 28. Nam pro hoc anno obtinuimus in (§ 10.) $\odot=210$, in (§ 11.) $\ChronMoon=92$, hinc $\odot-\ChronMoon=118$, adeoque $\odot\ChronMoon=28$.
\begin{center}
§ 14.\\[.7em]
\textbf{Problema.}\\[.7em]
\textls[100]{Determinare numerum festivalem cuiuscunque anni dati stylo novo.}\\[.7em]
\textbf{Solutio II.}
\end{center}
\noindent\hspace*{\parindent}A. Oriatur ex divisione:
\begin{center}
\begin{tabular}{@{}r l l r l l@{}}
1)&indicis anni dati&per&19,&residuum&$a$\\
2)&indicis anni dati&per&4,&residuum&$b$\\
3)&indicis anni dati&per&7,&residuum&$c$\\
4)&numeri $19a+17+\odot\ChronMoon$&per&30,&residuum&$d$\\
5)&numeri $2b+4c+6d+4+\odot$&per&7,&residuum&$e$.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}B. Numerus festivalis quaesitus erit aequalis numero: $(d+e+1)$, exceptis duobus casibus:

1) Si $d+e+1=36$ inveniatur. Aut

2) Si fuerit $d+e+1=35$, simulque $d=28$, $e=6$, et aequatio lunaesolaris aliquem ex sequentibus valoribus obtinuerit: 4, 7, 12, 15, 18, 23, 26, 29.

His enim duobus casibus numerus festivalis, lege ordinaria obtentus 7 unitatibus mulctandus est, adeoque fiet numerus festivalis casu primo $36-7=29$; casu vero secundo $28=35-7$.\}
\clearpage\SourceLeaf{210}\HistoricalHead{205}{R}{BEMERKUNGEN.}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Die vorstehend abgedruckten Stellen aus \textsc{Tittel}s Werk werden durch die Worte der Einleitung: »Solutiones elegantissimas: in 8. § tertiam, in 12. § primam, in 14. § secundam in acceptis referendas habeo Viro celeberrimo \textsc{Carolo Friderico Gauss}« als von \textsc{Gauss} herrührend gekennzeichnet.

Da März $21+{}$ Festzahl das Osterdatum ergibt, so stimmt für den julianischen Kalender die Solutio III des § 8. mit der \textsc{Gauss}schen Vorschrift in den Werken VI, S. 78 völlig überein.

Nach \textsc{Tittel} (\textit{Methodus technica} § 11., S. 10) lautet die Mondgleichung
\[
\ChronMoon=Q\left(\frac{13+8k}{25}\right)+2
\]
\noindent und (ebenda § 10., S. 9) die Sonnengleichung
\[
\odot=k-Q\left(\frac{k}{4}\right)^{*)},
\]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) $k$ bedeute die Säkularzahl des Jahres $A$, also $k=Q\left(\frac{A}{100}\right)$; $Q$ und $R$ haben die Bedeutung von Quotient und Rest.}\endgroup
\noindent also ist (siehe oben § 12.)
\[
\odot\ChronMoon=R\left(\frac{k-Q\left(\dfrac{k}{4}\right)-Q\left(\dfrac{13+8k}{25}\right)-2}{30}\right);
\]
\noindent mithin ergibt sich für die von \textsc{Gauss} (Werke VI, S. 78) mit $M$ bezeichnete Größe, wenn man gemäß der \textit{Berichtigung} (oben S. 201) $p=Q\left(\frac{13+8k}{25}\right)$ nimmt, die Kongruenz $M\equiv\odot\ChronMoon+17$ (mod. 30), und weiter wird $N\equiv\odot+4$ (mod. 7). Infolgedessen tritt für \textsc{Tittel}s Größe 4) der Ausdruck $19a+M$ und für seine Größe 5) der Ausdruck $2b+4c+6d+N$. Dies stimmt mit der von \textsc{Gauss} für den gregorianischen Kalender gegebenen Vorschrift überein (Werke VI, S. 78), wenn man bedenkt, daß Ostern an dem durch März $21+{}$ Festzahl bestimmten Tage gefeiert wird.
\begin{flushright}\textsc{Loewy.}\end{flushright}
\endgroup
\begin{center}\rule{.24\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\SourceLeaf{211}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}
{\Large\textls[180]{NACHLASS.}}\\[1.5em]
{[I.]}\\[.8em]
\textbf{[DEN WOCHENTAG DES 1. JANUAR EINES JAHRES ZU FINDEN.\\
GÜLDENE ZAHL. EPAKTE. OSTERGRENZE.]}\\[.8em]
\rule{\textwidth}{.35pt}\\[.2em]
{\small [Handschriftliche Eintragung in: Sammlung astronomischer Tafeln, unter Aufsicht der Kgl. Preußischen Akademie der Wissenschaften, I. Band, Berlin 1776. — 1798 von \textsc{Gauss} erworben.]}\\[.2em]
\rule{\textwidth}{.35pt}
\end{center}
\noindent\hspace*{\parindent}Bezeichnet man den kleinsten positiven Rest einer Grösse $A$ nach dem Modulus $m$ durch $R:A$ (mod. $m$), so lassen sich alle Vorschriften des Gregori[ani]schen Kalenders auf folgende geschmeidige Art darstellen:
\begin{center}1.\end{center}
\noindent\hspace*{\parindent}Wenn man die Tage vom 1\textsuperscript{ten} Januar 1701 an zählt, d. i. diesen mit 1, den 2\textsuperscript{ten} mit 2, den 31\textsuperscript{ten} Dec. 1700 mit 0, den 30\textsuperscript{ten} mit $-1$ etc. bezeichnet, so ist der 1\textsuperscript{te} Januar in irgend einem Jahre $A$
\[
\begin{aligned}
={}&1+(A-1701)365+\frac14\bigl((A-1701)-R:(A-1701)\ \mathrm{mod.}\,4\bigr)\\
&-\frac1{100}\bigl((A-1701)-R:(A-1701)\ \mathrm{mod.}\,100\bigr)\\
&+\frac1{400}\bigl((A-1601)-R:(A-1601)\ \mathrm{mod.}\,400\bigr).
\end{aligned}
\]
\begin{center}2.\end{center}
\noindent\hspace*{\parindent}Die Wochentage Sonntag, Montag etc. mit 0, 1 etc. bezeichnet, ist der 1\textsuperscript{te} Januar irgend eines Jahres, qua Wochentag,
\clearpage\SourceLeaf{212}\HistoricalHead{207}{R}{WOCHENTAG DES 1. JANUAR. GÜLDENE ZAHL. EPAKTE. OSTERGRENZE.}
\[
\left.\begin{aligned}
\equiv{}&6+A+(2A+5R:(A-1)\ \mathrm{mod.}\,4)\\
&+(3A+4R:(A-1)\ \mathrm{mod.}\,100)\\
&+(A+2+6R:(A-1)\ \mathrm{mod.}\,400)
\end{aligned}\right\}\ \mathrm{mod.}\,7.
\]
\noindent Also von 1601 bis 2000
\[
\equiv6+6A+5R:(A-1)\ \mathrm{mod.}\,4+4R:(A-1)\ \mathrm{mod.}\,100.
\]
\noindent Allgemein
\[
\begin{aligned}
\equiv{}&1+5R:(A-1)\ \mathrm{mod.}\,4+4R:(A-1)\ \mathrm{mod.}\,100\\
&+6R:(A-1)\ \mathrm{mod.}\,400.
\end{aligned}
\]
\begin{center}3.\end{center}
\noindent\hspace*{\parindent}Güldene Zahl $=1+R:A$ (mod. 19).\par
\noindent\hspace*{\parindent}Epakte von 1700 bis $1900\equiv11(R:A\ \mathrm{mod.}\,19)\ \mathrm{mod.}\,30$.\par
\noindent\hspace*{\parindent}Ostergrenze
\[
\begin{aligned}
&18\ \text{April}-R:(5+11R:A\ \mathrm{mod.}\,19)\ \mathrm{mod.}\,30\\
={}&21\ \text{Merz}+R:(23+19\text{[*)]}R:A\ \mathrm{mod.}\,19)\ \mathrm{mod.}\,30.
\end{aligned}
\]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[*) In der Handschrift steht hier irrtümlich 11 statt 19.]}\endgroup
\begin{center}\textbf{BEMERKUNGEN ZU 1 UND 2.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Wählt man den 31. Dezember 1700 als Ausgangstermin, zählt diesen, wie es \textsc{Gauss} verlangt, mit 0, den ihm folgenden 1. Januar 1701 mit 1 u.s.w., so sind bis zum 1. Januar des Jahres $A$ ($A\geqq1701$), diesen Tag mitgerechnet, entsprechend den 365 regulären Tagen eines Jahres $1+(A-1701)\mathbin{.}365$ Tage vergangen. Hierzu kämen, wenn jedes vierte Jahr ein Schaltjahr wäre, noch die Schalttage in der Anzahl
\[
Q\left(\frac{A-1701}{4}\right)^{**)}.
\]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{**) Sind $a$ und $b$ irgend welche ganze Zahlen ($b>0$), so soll $R\left(\frac ab\right)$ den kleinsten nicht negativen Rest der Division von $a$ durch $b$ und $Q\left(\frac ab\right)$ den zugehörigen Quotienten bedeuten. (Für $R\left(\frac ab\right)$ schreibt \textsc{Gauss} $R:a$ (mod. $b$); der oben S. 206, erste Textzeile von \textsc{Gauss} gegebenen Definition des Symbols $R:a$ (mod. $b$) muß also noch hinzugefügt werden, daß man ihm den Wert Null beizulegen hat, wenn $a$ durch $b$ teilbar ist.) Z. B. ist für $A=1696$:
\[
\begin{gathered}
Q\left(\frac{1696-1701}{4}\right)=-2,\quad R\left(-\frac54\right)=3,\\
Q\left(\frac{1696-1701}{100}\right)=-1,\quad R\left(-\frac5{100}\right)=95.
\end{gathered}
\]
Bei dieser Festsetzung gibt (vergl. den Artikel 1, oben S. 206) für $A<1701$ die negative Zahl
\[
\begin{aligned}
&1+(A-1701)\mathbin{.}365+Q\left(\frac{A-1701}{4}\right)\\
&\qquad-Q\left(\frac{A-1701}{100}\right)+Q\left(\frac{A-1601}{400}\right)
\end{aligned}
\]
an, wieviel Tage der 1. Januar des Jahres $A$ vor dem 31. Dezember 1700 liegt. Mithin wird auch der Wochentag des 1. Januar eines Jahres $A<1701$ durch unsere Formel (2) (siehe oben im Text) bestimmt, so daß der von \textsc{Gauss} im Artikel 2 gegebenen Regel allgemeine Gültigkeit seit der Einführung des gregorianischen Kalenders, auch für $A<1701$, zukommt.}\endgroup
\clearpage\SourceLeaf{213}\HistoricalHead{208}{L}{CHRONOLOGIE. NACHLASS.}
\noindent Nun sind aber die durch 400 nicht teilbaren Säkularjahre keine Schaltjahre, folglich ist dem Ausdruck
\[
1+(A-1701)\mathbin{.}365+Q\left(\frac{A-1701}{4}\right)
\]
\noindent noch die Zahl
\[
-Q\left(\frac{A-1701}{100}\right)+Q\left(\frac{A-1601}{400}\right)
\]
\noindent beizufügen; die zu subtrahierende Größe gibt nämlich die Anzahl der Schalttage, die ausfallen würden, wenn \textls[120]{kein} Säkularjahr ein Schaltjahr wäre, die zu addierende Größe bestimmt die Anzahl der Schalttage, die hinzutreten, da die durch 400 teilbaren Säkularjahre Schaltjahre sind.

Bedeuten $\lambda$ und $a$ ganze positive Zahlen, so hat man
\[
A-a=\lambda Q\left(\frac{A-a}{\lambda}\right)+R\left(\frac{A-a}{\lambda}\right)
\]
\noindent oder
\begin{equation}
Q\left(\frac{A-a}{\lambda}\right)=\frac1\lambda\left\{A-a-R\left(\frac{A-a}{\lambda}\right)\right\}.\tag*{(1)}
\end{equation}
\noindent Wendet man die Gleichung (1) der Reihe nach an erstens für $a=1701$ und $\lambda=4$, zweitens für $a=1701$ und $\lambda=100$, drittens für $a=1601$ und $\lambda=400$, so wird
\[
\begin{aligned}
&1+(A-1701)\mathbin{.}365+Q\left(\frac{A-1701}{4}\right)-Q\left(\frac{A-1701}{100}\right)+Q\left(\frac{A-1601}{400}\right)\\
&\quad=1+(A-1701)\mathbin{.}365+\frac14\left[(A-1701)-R\left(\frac{A-1701}{4}\right)\right]\\
&\qquad\qquad-\frac1{100}\left[(A-1701)-R\left(\frac{A-1701}{100}\right)\right]\\
&\qquad\qquad+\frac1{400}\left[(A-1601)-R\left(\frac{A-1601}{400}\right)\right],
\end{aligned}
\]
\noindent wie \textsc{Gauss} im Artikel 1 angibt.

Der 1. Januar 1701 war ein Samstag; zählt man nach \textsc{Gauss} die Wochentage in der Reihenfolge Sonntag, Montag u.s.w. mit 0, 1 u.s.w., so erhält Samstag die Nummer 6. Die Zahl, die dem Wochentag des 1. Januar des Jahres $A$ entspricht, ist daher kongruent
\begin{equation}
\begin{aligned}
&6+(A-1701)\mathbin{.}365+Q\left(\frac{A-1701}{4}\right)-Q\left(\frac{A-1701}{100}\right)+Q\left(\frac{A-1601}{400}\right)\\
&\quad\equiv6+A+\left[Q\left(\frac{A-1}{4}\right)-425\right]-\left[Q\left(\frac{A-1}{100}\right)-17\right]\\
&\qquad\qquad+\left[Q\left(\frac{A-1}{400}\right)-4\right]\quad(\mathrm{mod.}\,7).
\end{aligned}\tag*{(2)}
\end{equation}
\noindent Multipliziert man die Identität
\[
A-1=4Q\left(\frac{A-1}{4}\right)+R\left(\frac{A-1}{4}\right)
\]
\noindent mit 2, so wird
\[
2A-2=8Q\left(\frac{A-1}{4}\right)+2R\left(\frac{A-1}{4}\right)
\]
\noindent und folglich
\begin{equation}
Q\left(\frac{A-1}{4}\right)\equiv2A-2-2R\left(\frac{A-1}{4}\right)\quad(\mathrm{mod.}\,7).\tag*{(3)}
\end{equation}
\clearpage\SourceLeaf{214}\HistoricalHead{209}{R}{BEMERKUNGEN.}
\noindent Multipliziert man die Identität
\[
A-1=100Q\left(\frac{A-1}{100}\right)+R\left(\frac{A-1}{100}\right)
\]
\noindent mit 3, so wird
\[
3A-3=300Q\left(\frac{A-1}{100}\right)+3R\left(\frac{A-1}{100}\right)
\]
\noindent und folglich
\[
3A-3\equiv6Q\left(\frac{A-1}{100}\right)+3R\left(\frac{A-1}{100}\right)\quad(\mathrm{mod.}\,7)
\]
\noindent oder
\begin{equation}
-Q\left(\frac{A-1}{100}\right)\equiv3A-3+4R\left(\frac{A-1}{100}\right)\quad(\mathrm{mod.}\,7).\tag*{(4)}
\end{equation}
\noindent Weiter ist
\[
A-1=400Q\left(\frac{A-1}{400}\right)+R\left(\frac{A-1}{400}\right)
\]
\noindent und folglich
\begin{equation}
Q\left(\frac{A-1}{400}\right)\equiv A-1+6R\left(\frac{A-1}{400}\right)\quad(\mathrm{mod.}\,7).\tag*{(5)}
\end{equation}
\noindent Setzt man für $Q\left(\frac{A-1}{4}\right)$, $-Q\left(\frac{A-1}{100}\right)$ und $Q\left(\frac{A-1}{400}\right)$ ihre Werte aus (3), (4) und (5) in (2) ein, so geht (2) über in
\[
\begin{aligned}
&6+A+\left[2A-2-2R\left(\frac{A-1}{4}\right)-425\right]\\
&\qquad+\left[3A-3+4R\left(\frac{A-1}{100}\right)+17\right]+\left[A-1+6R\left(\frac{A-1}{400}\right)-4\right]\\
&\quad\equiv6+A+\left[2A+5R\left(\frac{A-1}{4}\right)\right]+\left[3A+4R\left(\frac{A-1}{100}\right)\right]\\
&\qquad\qquad+\left[A+2+6R\left(\frac{A-1}{400}\right)\right]\quad(\mathrm{mod.}\,7)\\
&\quad\equiv1+5R\left(\frac{A-1}{4}\right)+4R\left(\frac{A-1}{100}\right)+6R\left(\frac{A-1}{400}\right)\quad(\mathrm{mod.}\,7).
\end{aligned}
\]

Dies ist das Resultat von \textsc{Gauss}. Seine Angaben über die Jahre von 1601 bis 2000 ergeben sich aus der Tatsache, daß in diesem Zeitraum die Säkularjahre keine Schaltjahre sind und infolgedessen in der Formel (2) das Glied $Q\left(\frac{A-1601}{400}\right)$, also in der vorletzten Formel das Glied $A+2+6R\left(\frac{A-1}{400}\right)$ fortgelassen werden kann.
\begin{center}\textbf{BEMERKUNGEN ZU 3.}\end{center}
\noindent\hspace*{\parindent}Die goldene Zahl, die Ordnungszahl des Jahres $A$ im 19jährigen Mondzyklus ist, wie \textsc{Gauss} angibt, $1+R\left(\frac A{19}\right)$ (vergl. auch Werke VI, S. 75).

Die gregorianische Epakte hat für das Jahr $A$ den Wert
\[
E=R\left(\frac{53+11R\left(\dfrac A{19}\right)-M}{30}\right),
\]
\clearpage\HistoricalFoot{XI\textsubscript{1}.}{27}
\noindent wobei
\[
M=R\left(\frac{15+k-Q\left(\dfrac{8k+13}{25}\right)-Q\left(\dfrac k4\right)}{30}\right),\quad k=Q\left(\frac A{100}\right)
\]
\noindent zu nehmen ist. Die gregorianische Ostergrenze (d. h. der Ostervollmond) fällt auf
\[
\text{März }21+R\left(\frac{M+19R\left(\dfrac A{19}\right)}{30}\right);
\]
\clearpage\SourceLeaf{215}\HistoricalHead{210}{L}{CHRONOLOGIE. NACHLASS.}
\noindent wenn jedoch der 19. April herauskommt, so ist allemal der 18. zu nehmen, und wenn sich der 18. April ergibt und zugleich $R\left(\frac A{19}\right)>10$ ist, der 17. April. Der erste Ausnahmefall
\[
R\left(\frac{M+19R\left(\dfrac A{19}\right)}{30}\right)=29
\]
\noindent ist nur möglich, wenn $M$ einen der von \textsc{Gauss}, Werke VI, S. 79 angegebenen 19 Werte
\[
0,\ 2,\ 3,\ 5,\ 6,\ 8,\ 10,\ 11,\ 13,\ 14,\ 16,\ 17,\ 19,\ 21,\ 22,\ 24,\ 25,\ 27,\ 29
\]
\noindent besitzt; der zweite Ausnahmefall
\[
R\left(\frac{M+19R\left(\dfrac A{19}\right)}{30}\right)=28,\quad R\left(\frac A{19}\right)>10
\]
\noindent kann nur eintreten, wenn $M$ einen der von \textsc{Gauss} ebenda angegebenen 8 Werte
\[
2,\ 5,\ 10,\ 13,\ 16,\ 21,\ 24,\ 29
\]
\noindent hat. Setzt man also
\[
R\left(\frac{M+19R\left(\dfrac A{19}\right)}{30}\right)=d,\quad R\left(\frac A{19}\right)=a,
\]
\noindent so wird die gregorianische Ostergrenze \textls[120]{ausnahmslos} bestimmt durch die Formel
\[
\text{März }21+d-Q\left(\frac{d+Q\left(\dfrac a{11}\right)}{29}\right).
\]

Für die Jahre 1700 bis 1899 hat $M$ den Wert 23; für diesen Zeitraum ergibt sich also in Übereinstimmung mit der Angabe von \textsc{Gauss} (oben S. 207, Artikel 3)
\[
E=R\left(\frac{11R\left(\dfrac A{19}\right)}{30}\right).
\]
\noindent Da der Wert $M=23$ bei den beiden besprochenen Ausnahmefällen nicht auftritt, wird die Ostergrenze für die Jahre 1700 bis 1899, wie \textsc{Gauss} a. a. O. und auch in seiner ersten Veröffentlichung Werke VI, S. 75 angibt, durch die Formel
\[
\text{März }21+R\left(\frac{23+19R\left(\dfrac A{19}\right)}{30}\right)=\text{April }18-R\left(\frac{5+11R\left(\dfrac A{19}\right)}{30}\right)
\]
\noindent bestimmt, ohne daß hier eine Korrektur erforderlich wäre.
\begin{flushright}\textsc{Loewy.}\end{flushright}
{\normalsize \begin{center}\rule{.24\textwidth}{.35pt}\end{center}}
\clearpage\endgroup\endgroup

\clearpage\begingroup
\SourceLeaf{216}\NoSourceHead
\begin{center}
[II.]\par\medskip
\large PRAECEPTA UNIVERSALIA AD COMPUTANDUM DIEM PASCHATIS\par
ANNI CUIUSLIBET DATI SECUNDUM CALENDARIUM TUM\par
GREGORIANUM TUM IULIANUM.
\end{center}
\noindent\rule{\textwidth}{0.4pt}
\begin{center}\small
[Handschriftliche Eintragung in \textsc{Christian Wolf}, Elementa matheseos universae, tomus IV. --- Von \textsc{Gauss} 1800 erworben.]
\end{center}
\noindent\rule{\textwidth}{0.4pt}
\begin{center}
\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{|c|c|c|}\hline
Prodeat ex divisione & per & residuum (minimum positivum)\\
Numeri anni & $19$ & $a$\\
Numeri anni & $4$ & $b$\\
Numeri anni & $7$ & $c$\\
$19a+M$ & $30$ & $d$\\
$2b+4c+6d+N$ & $7$ & $e$\\\hline
\multicolumn{3}{|c|}{Eritque dies Paschatis $22+d+e$ Mart. sive $d+e-9$ April.}\\\hline
\end{tabular}
\end{center}
\begin{center}
Ex[emplum] pro $1715$.
\[
\begin{array}{rc}
a&5\\
b&3\\
c&0\\
19a+M&118\\
d&28\\
2b+4c+6d+N&177\\
e&2
\end{array}
\]
Pascha $21$ Apr.
\end{center}
\noindent\hspace*{\parindent}In Calendario Iuliano semper est $M=15$, $N=6$.
\begin{flushright}$27^{\ast}$\end{flushright}

\clearpage\SourceLeaf{217}\HistoricalHead{212}{L}{CHRONOLOGIE.\quad NACHLASS.}
In Gregoriano vero hi numeri per centenos saltem annos valores invariabiles habent; et quidem est
\begin{center}\small
\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{rcc|rcc}
Ab Introd. C. G. usque ad $1699$ & $M=22$ & $N=2$ & $2300$---$2399$ & $M=26$ & $N=1$\\
$1700$---$1799$ & $23$ & $3$ & $2400$---$2499$ & $25$ & $1$\\
$1800$---$1899$ & $23$ & $4$ & $2500$---$2599$ & $26$ & $2$\\
$1900$---$1999$ & $24$ & $5$ & $2600$---$2699$ & $27$ & $3$\\
$2000$---$2099$ & $24$ & $5$ & $2700$---$2799$ & $27$ & $4$\\
$2100$---$2199$ & $24$ & $6$ & $2800$---$2899$ & $27$ & $4$\\
$2200$---$2299$ & $25$ & $0$ & $2900$---$2999$ & $28$ & $5$
\end{tabular}\par
etc.
\end{center}
\noindent Generaliter in Calendario Greg[oriano] inveniuntur valores ipsorum $M$, $N$ per centenis annis a $100k$ usque ad $100k+99$ sequenti modo:
\begin{center}
Dividatur $k$ per $\left|\begin{smallmatrix}3\\4\end{smallmatrix}\right|$ et oriatur inde quotiens abiecto residuo $\left|\begin{smallmatrix}p\\q\end{smallmatrix}\right|$ eritque
\end{center}
\[
\begin{aligned}
M&\equiv15+k-p-q\quad(\text{M[od.]}\ 30)\\
N&\equiv4+k-q\quad(\text{M[od.]}\ 7).
\end{aligned}
\]

\textls[120]{Duae ab his regulis dantur Exceptiones in Calend. Greg.}

1) Quoties calculus producit $26^{\mathrm{tum}}$ April. pro die Paschatis, sumi debet ipsius loco $19^{\mathrm{mus}}$ Apr. ---

Hic casus occurrere nequit, nisi in saeculis, ubi $11(M+1)$ per $30$ divisus praebet residuum minus quam $19$, puta ubi $M\equiv0,\allowbreak 2,\allowbreak 3,\allowbreak 5,\allowbreak 6,\allowbreak 8,\allowbreak 10,\allowbreak 11,\allowbreak 13,\allowbreak 14,\allowbreak 16,\allowbreak 17,\allowbreak 19,\allowbreak 21,\allowbreak 22,\allowbreak 24,\allowbreak 25,\allowbreak 27,\allowbreak 29$.

2) Quoties evadit $d=28$, $e=6$ atque insuper $11(M+1)$ per $30$ divisus producit residuum minus quam $8$, Pascha celebratur non $25^{\mathrm{to}}$ April., sed $18^{\mathrm{vo}}$ April. Ad hunc finem esse debet $M=2,\allowbreak 5,\allowbreak 10,\allowbreak 13,\allowbreak 16,\allowbreak 21,\allowbreak 24,\allowbreak 29$.

\begin{center}\small BEMERKUNGEN.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Die vorliegende Eintragung scheint \textsc{Gauss} erst nach seiner Veröffentlichung \textit{Berechnung des Osterfestes} in der Monatlichen Correspondenz zur Beförderung der Erd- und Himmels-Kunde 2, August 1800, S. 121, Werke VI, S. 73, gemacht zu haben. In der hier vorliegenden Aufzeichnung wird bei dem zweiten Ausnahmefalle bemerkt, daß für die in Frage kommenden $8$ Werte des $M$ der Ausdruck $11(M+1)$ durch $30$ dividiert einen Rest gibt, der sogar kleiner als $8$ ist, nicht nur, wie es in \textsc{Gauss}' Veröffentlichung heißt,
\clearpage\SourceLeaf{218}\HistoricalHead{213}{R}{BEMERKUNGEN.}
\noindent kleiner als $19$ (siehe Werke VI, S. 79, Z. 12 v. u.); ferner werden hier die Werte von $M$ und $N$ bis für das Jahr $2999$ statt wie dort bis $2499$ angegeben.

In \textsc{Kästners} \textit{Anfangsgründen der angewandten Mathematik} (Der mathematischen Anfangsgründe zweyter Theil), Zweyte Abtheilung, von \textsc{Gauss} 1791 erworben, hat \textsc{Gauss} auch eine Eintragung über die Bestimmung des Osterfestes gemacht, die aus der Zeit vor der ersten Veröffentlichung zu stammen scheint, wie aus der noch nicht ganz klaren Angabe über die zwei Ausnahmefälle im Gregorianischen Kalender hervorgeht. Hingegen ist dort eine andere Bestimmung von $M$ und $N$ angegeben. In seiner ersten Veröffentlichung (Werke VI, S. 78) gibt \textsc{Gauss}, ebenso wie oben S. 212, zur Bestimmung von $M$ und $N$ folgende Vorschrift:
\begin{center}
$\left\{\begin{smallmatrix}M\\N\end{smallmatrix}\right\}$ der Rest, den man erhält, wenn man $\left\{\begin{smallmatrix}15+k-p-q\\4+k-q\end{smallmatrix}\right\}$ mit $\left\{\begin{smallmatrix}30\\7\end{smallmatrix}\right\}$ dividiert,
\end{center}
\noindent dabei ist
\[
p=Q\left(\frac{k}{3}\right),\quad q=Q\left(\frac{k}{4}\right)
\]
\noindent zu nehmen. In der erwähnten Eintragung bei \textsc{Kästner} heißt es:
\begin{quote}\normalsize
»Allgemein von $100k$ bis $100k+99$
\[
\begin{aligned}
k&\equiv p\quad(\text{Mod.}\ 3)\\
&\equiv q\quad(\text{Mod.}\ 4)\\
&\equiv r\quad(\text{Mod.}\ 7)\\
M&\equiv15+\tfrac{5}{12}k+\tfrac{1}{3}p+\tfrac{1}{4}q\quad(\text{Mod.}\ 30)\\
N&\equiv4+2q+6r\quad(\text{Mod.}\ 7)\text{«.}
\end{aligned}
\]
\end{quote}
\noindent\hspace*{\parindent}Bedeuten $Q$ und $R$ Quotient bezw. Rest und bedient man sich der Identitäten
\begingroup\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{align}
k&=3Q\left(\frac{k}{3}\right)+R\left(\frac{k}{3}\right),\tag*{(1)}\\
k&=4Q\left(\frac{k}{4}\right)+R\left(\frac{k}{4}\right),\tag*{(2)}\\
k&=7Q\left(\frac{k}{7}\right)+R\left(\frac{k}{7}\right),\tag*{(3)}
\end{align}
\endgroup
\noindent so ist erstens nach (1) und (2)
\[
\begin{aligned}
15+k-Q\left(\frac{k}{3}\right)-Q\left(\frac{k}{4}\right)
&=15+k-\frac{k-R\left(\frac{k}{3}\right)}{3}-\frac{k-R\left(\frac{k}{4}\right)}{4}\\
&=15+\frac{5}{12}k+\frac{1}{3}R\left(\frac{k}{3}\right)+\frac{1}{4}R\left(\frac{k}{4}\right);
\end{aligned}
\]
\noindent multipliziert man ferner (2) mit $2$ und (3) mit $6$ und addiert, so hat man
\[
8k=8Q\left(\frac{k}{4}\right)+2R\left(\frac{k}{4}\right)+42Q\left(\frac{k}{7}\right)+6R\left(\frac{k}{7}\right)
\]
\noindent oder
\[
k\equiv Q\left(\frac{k}{4}\right)+2R\left(\frac{k}{4}\right)+6R\left(\frac{k}{7}\right)\quad(\text{mod.}\ 7).
\]
\noindent Folglich ist zweitens
\[
4+k-Q\left(\frac{k}{4}\right)\equiv4+2R\left(\frac{k}{4}\right)+6R\left(\frac{k}{7}\right)\quad(\text{mod.}\ 7).
\]
\clearpage\SourceLeaf{219}\HistoricalHead{214}{L}{CHRONOLOGIE.\quad NACHLASS.}
\noindent Hiermit sind beide Aussagen von \textsc{Gauss} als gleichwertig erwiesen; beide haben nur bis zum Jahre $4200$ Gültigkeit (vergl. S. 201 oben).

Zu \textsc{Gauss}' erster Veröffentlichung über das Osterfest (Werke VI, S. 73) ist noch zu bemerken, daß er auf S. 128--129 seines Exemplars der Monatlichen Correspondenz zur Beförderung der Erd- und Himmels-Kunde 2, zwischen dem Text seinem Aufsatze handschriftliche Bemerkungen beigefügt hat. Von diesen hat \textsc{Schering} bei dem Abdruck des \textsc{Gauss}schen Aufsatzes in die Werke VI, S. 79, Z. 11 die folgende übernommen »(Z. B. 1609, 1989)«. Bei der letzten Zahl hat sich \textsc{Gauss} verschrieben; die fragliche Jahreszahl ist 1981, wie man Werke VI, S. 85, Z. 15 v. u. richtig angegeben findet. Auch in der erwähnten Eintragung in \textsc{Kästners} \textit{Anfangsgründen} heißt es in korrekter Weise bei den Ausnahmefällen:
\begin{center}\normalsize
Dies geschieht zum ersten Male $\begin{array}{r}1954\\1981,\end{array}$ wo Ostern den $\begin{array}{c}18_{\mathrm{ten}}\\19\end{array}$ April fällt.
\end{center}
\noindent\hspace*{\parindent}Ferner hat \textsc{Gauss} in sein Exemplar der Monatlichen Correspondenz bei der Ausnahme II (Werke VI, S. 79, Z. 18) eingetragen:
\begin{center}\normalsize
oder ist $a>10$.
\end{center}
\noindent Dieses einfachere Kriterium statt des Restcharakters von $11M+11$ (vergl. oben S. 212) findet sich auch in der \textsc{Gauss}schen Veröffentlichung \textit{Noch etwas über die Bestimmung des Osterfestes} (Werke VI, S. 85, Z. 12 v. u.). Die weiteren \textsc{Gauss}schen Eintragungen am besprochenen Orte hat \textsc{Schering} unter der Überschrift »[Handschriftliche Bemerkung]« in die Werke VI, S. 79 unten übernommen; vergl. zu der dort gegebenen Bestimmung von $p$ die \textit{Berichtigung}, oben S. 201, zu den auf die Zeiträume zwischen Ostern und Michaelis bezüglichen Zählungen \textsc{Franz Goldscheider}, \textit{Über die Gausssche Osterformel} II, Wissenschaftliche Beilage zum Jahresbericht des Luisenstädtischen Realgymnasiums zu Berlin, Ostern 1899, S. 29.
\begin{flushright}\textsc{Loewy.}\end{flushright}
{\normalsize \begin{center}\rule{0.25\textwidth}{0.4pt}\end{center}}
\clearpage\endgroup\endgroup

\clearpage\begingroup\NoSourceHead\SourceLeaf{220}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}
[III.]\par\medskip
\textbf{BERECHNUNG DES NEUMONDS TISRI FÜR JEDES JÜDISCHE JAHR $A$.}\par\medskip
\rule{\textwidth}{.35pt}\par
{\small [Handschriftliche Eintragung in \textsc{Christian Wolf}, Elementa matheseos universae, tomus IV. --- Von \textsc{Gauss} 1800 erworben.]}\par
\rule{\textwidth}{.35pt}
\end{center}
\begin{center}[1.]\end{center}
\noindent\hspace*{\parindent}Den Tag von Molad Tohu oder den 7. Oct. des Jahres 953 der Julian. Periode bezeichnen wir mit 2, den folgenden mit 3 etc. in inf. Man fragt, auf welchen Tag $x$ der Neumond Tisri des Jahres $A$ fallen werde.

Auflös[ung]. Es entstehe aus der Division der Zahl $7A+13$ mit $19$ der Rest $a$, so ist
\[
\begin{aligned}
x&=\frac{5604}{25\,920}+\frac{1}{19}(235A-234-a)\times\left(29\frac{13753}{25\,920}\right)\\
&=A\times365\frac{24311}{98\,496}-1\frac{272\,953}{492\,480}a-363\frac{234\,606}{492\,480}.
\end{aligned}
\]
\begin{center}[2.]\end{center}
\noindent\hspace*{\parindent}Auf welchen Tag des Julianischen Kalenders fällt der Neumond Tisri des Jahres $A$?

Jahr Christi $=A-3761$.

$A-1$ mit $4$ dividirt, gebe den Rest $b$, so ist der gesuchte Tag
\[
A-3761\ \text{Jahr,}\qquad \frac{1}{4}b-\frac{313}{98\,496}A-1\frac{272\,953}{492\,480}a+8\frac{380\,994}{492\,480}\ \text{Octob.}
\]

\clearpage\SourceLeaf{221}\HistoricalHead{216}{L}{CHRONOLOGIE.\quad NACHLASS.}
\begin{center}\small BEMERKUNGEN.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Dieser Ansatz unterscheidet sich in zweifacher Weise von \textsc{Gauss}' \textit{Bestimmung des jüdischen Osterfestes} (Werke VI, S. 80, vergl. auch X\textsubscript{1}, S. 560). Erstens wird statt des bei der Osterberechnung auftretenden Restes von $12A+17$ durch $19$ der für die Rechnung bequemere von $7A+13$ durch $19$, wofür man den gleichwertigen von $7A-6$ durch $19$ setzen kann, verwendet. Zweitens bildet, was bedeutsamer ist, statt des jüdischen Osterfestes --- das \textsc{Gauss} in seiner erwähnten Veröffentlichung wohl nur in Analogie zu seiner früher gegebenen Formel für das christliche Osterfest behandelt hat --- hier der Neumond Tišri\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Tišri ist der siebente Monat des jüdischen Jahres; gemäß Leviticus Kap. 23, Vers 24 wird (abgesehen von gewissen genau festgelegten Ausnahmen) an seinem Neumond der »Feiertag des Blasens«, das jüdische Neujahrsfest, begangen, mit dessen Eintritt die Zählung des neuen Jahres beginnt.}\endgroup, der das wirkliche Fundament der jüdischen Chronologie ist, den Ausgangspunkt. Es soll hier eine Bestätigung der beiden von \textsc{Gauss} aufgestellten Ausdrücke gegeben werden; im Jahresbericht der Deutschen Mathematiker-Vereinigung 26, 1917, S. 304 zeige ich, wie man von dem \textsc{Gauss}schen Ansatze aus zu einer formelmäßigen Bestimmung des jüdischen Neujahrsfestes und des jüdischen Osterfestes gelangen kann.

Der jüdische Kalender hat in einem Zyklus von $19$ Jahren immer je $7$ Schaltjahre von $13$ Monaten, nämlich die Jahre $3,6,8,11,14,17$ und $19$ des Zyklus, während die andern Jahre aus $12$ Monaten bestehen. Geht man von dem Beginn des 9. Jahres irgend eines Zyklus, also von dem Beginn des Jahres $19Z+9$, wobei $Z$ irgend eine ganze positive Zahl bedeutet, immer um $8$ volle Jahre zurück, so sind, wie man sich überzeugt, in jedem solchen achtjährigen Intervall stets $3$ Schaltjahre enthalten. Nun läßt sich jede ganze positive Zahl $A$ in einer und auch nur in einer einzigen Weise in die Form
\begin{equation}
A=19Z+9-8a\tag*{(1)}
\end{equation}
\noindent bringen, wobei $a$ und $Z$ ganzzahlig sind und $a$ der Ungleichung $0\leqq a<19$ genügt. Setzt man die mit $7$ multiplizierte Gleichung (1) in die Form
\begin{equation}
7A=19(7Z-3a+3)+a+6,\tag*{(1*)}
\end{equation}
\noindent so findet man sofort ihre Lösungen
\begin{equation}
a=R\left(\frac{7A-6}{19}\right)\tag*{(2)}
\end{equation}
\noindent und
\begin{equation}
Z=\frac{Q\left(\frac{7A-6}{19}\right)+3R\left(\frac{7A-6}{19}\right)-3}{7},\tag*{(3)}
\end{equation}
\noindent wo $Q,R$ den ganzzahligen nicht negativen Quotienten bezw. Rest bedeuten. Aus der Darstellung der ganzen positiven Zahl $A$ in der Form (1) ergibt sich unmittelbar die Anzahl der Schaltjahre, die von Beginn der jüdischen Zeitrechnung, dem Beginn des jüdischen Jahres 1, bis zum Anfang des jüdischen Jahres $A$ vergangen ist. Von Beginn der jüdischen Zeitrechnung bis zu Beginn des Jahres $19Z+9$ sind $7Z+3$ Schaltjahre verflossen, nämlich $7Z$ Schaltjahre in den völlig abgelaufenen $Z$ Zyklen und die Schaltjahre 3, 6, 8 der acht verflossenen Jahre des $(Z+1)^{\mathrm{ten}}$ Zyklus. Geht man vom Beginn des Jahres $19Z+9$ bis zum Anfang des Jahres $19Z+9-8a$ zurück, so liegen in diesen $a$ achtjährigen Intervallen, die wir zurückgingen, nach der oben gemachten Bemerkung $3a$ Schaltjahre. Mithin beträgt die seit Beginn der jüdischen Zeitrechnung bis zum Anfang des jüdischen Jahres $A=19Z+9-8a$ verflossene Anzahl von Schaltjahren $7Z+3-3a$; diese Zahl ist nach (3) und (2) gleich $Q\left(\frac{7A-6}{19}\right)$. Die bis zum Beginn des jüdischen Jahres
\clearpage\SourceLeaf{222}\HistoricalHead{217}{R}{BEMERKUNGEN.}\HistoricalFoot{XI\textsubscript{1}.}{28}
\noindent $A$ vergangene Anzahl von Schaltjahren ist daher gleich der größten in $\dfrac{7A-6}{19}$ enthaltenen ganzen Zahl $Q\left(\dfrac{7A-6}{19}\right)$.

Die bis zu Beginn des Jahres $A$ vergangenen $A-1$ Jahre enthalten $12(A-1)+Q\left(\frac{7A-6}{19}\right)$ Monate, nämlich erstens $12(A-1)$ reguläre Monate und zweitens $Q\left(\frac{7A-6}{19}\right)$ Schaltmonate.

Nach den Gleichungen (3) und (2) ist
\begin{equation}
12(A-1)+Q\left(\frac{7A-6}{19}\right)=12(A-1)+7Z+3-3a.\tag*{(4)}
\end{equation}
\noindent Nun ist nach der Gleichung (1*)
\[
7Z+3-3a=\frac{7A-a-6}{19};
\]
\noindent folglich geht der Ausdruck (4) über in
\[
\begin{aligned}
12(A-1)+\frac{7A-a-6}{19}
&=\frac{1}{19}[12\mathbin{.}19(A-1)+7A-a-6]\\
&=\frac{1}{19}(235A-234-a).
\end{aligned}
\]

Nach jüdischer Annahme fiel der Neumond Tišri des Jahres 1, der Molad Tohu\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Im Hebräischen bedeutet \textls[120]{Molad} soviel wie Geburt, hier insbesondere das Erscheinen des Mondlichts, also \textls[120]{Neumond}, und \textls[120]{Tohu} soviel wie \textls[120]{wüst} mit Bezug auf die Schöpfung, vergl. Genesis Kap. 1, Vers 2. Molad Tohu ist der Neumond der Schöpfung, der Ausgangspunkt der jüdischen Zeitrechnung.}\endgroup, auf einen Montag und zwar traf er $5\frac{204}{1080}$ Stunden $=\frac{5604}{25920}$ Tage nach Beginn des fraglichen Montags ein; als Tagesanfang gilt hierbei nach jüdischer Zählung die Zeit 6 Uhr abends, also eine um 6 Stunden frühere Zeit als nach christlicher Rechnung. Da der jüdische Monat $29\frac{13753}{25920}$ Tage besitzt, sind seit Beginn jenes Tages, an dem der Molad Tohu stattfand, wie \textsc{Gauss} angibt,
\begin{equation}
\begin{aligned}
&\frac{5604}{25920}+\frac{1}{19}(235A-234-a)\mathbin{.}\left(29\frac{13753}{25920}\right)\\
&\qquad=365\frac{24311}{98496}A-1\frac{272953}{492480}a-363\frac{234606}{492480}
\end{aligned}\tag*{(5)}
\end{equation}
\noindent Tage verflossen. Dabei gilt als Tagesbeginn des Molad Tohu, der auf den 7. Oktober 3761 v. Chr.\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Das Jahr 1 der sogenannten julianischen Periode ist das 4713. v. Chr., so daß die von \textsc{Gauss} oben S. 215 gegebene Bestimmung »des Jahres 953 der Julian. Periode« auf das Jahr $4714-953=3761$ v. Chr. hinaus kommt.}\endgroup\ fiel, nach jüdischer Rechnung der voraufgehende Sonntag abends 6 Uhr.

\textls[120]{Man setze den Ausdruck (5) gleich $x+\xi$, wobei $x$ den ganzzahligen Bestandteil bezeichnet und $\xi$ der positive echte Bruch ist.} Numeriert man alsdann Samstag den 5. Oktober 3761 v. Chr. mit 0, den folgenden Sonntag mit 1, Montag, den Tag von Molad Tohu, mit 2, den folgenden Dienstag mit 3 u.s.w., so erhält der Neumond Tišri des Jahres $A$ die Nummer $x+2$. Die \textsc{Gauss}sche Angabe über die Numerierung ist also dementsprechend abzuändern.

Um das Datum zu bestimmen, auf das der Neumond Tišri des jüdischen Jahres $A$ fällt, verfahren wir folgendermaßen: Wie wir gesehen haben, fällt dieser Neumond auf den $(x+2)^{\mathrm{ten}}$ Tag nach dem 5. Oktober 3761 v. Chr., d. h. auf den $(x+7)^{\mathrm{ten}}$ Tag nach dem 0. Oktober 3761 v. Chr.; er möge nun $A-1$ julianische Jahre und $t$ Tage nach dem 0. Oktober 3761 v. Chr. fallen, $t$ bedeute hierbei im Falle, daß der Neumond Tišri vor dem 0. Oktober eintrifft, eine negative Zahl. Die $A-1$ julianischen Jahre besitzen $Q\left(\frac{A-1}{4}\right)$ Schalttage; denn das julianische Jahr 3761 v. Chr., von dessen 0. Oktober gezählt werden soll, ist als
\clearpage\SourceLeaf{223}\HistoricalHead{218}{L}{CHRONOLOGIE.\quad NACHLASS.}
\noindent Schaltjahr anzusehen, dessen Schalttag bereits vorüber ist, und auf dieses Jahr folgen die Schaltjahre immer in vierjährigen Intervallen, so daß das erste derselben nach Ablauf von $A-1=4$ julianischen Jahren zu berücksichtigen ist. Die fraglichen $A-1$ julianischen Jahre enthalten daher
\[
365(A-1)+Q\left(\frac{A-1}{4}\right)=365\frac{1}{4}(A-1)-\frac{1}{4}R\left(\frac{A-1}{4}\right)
\]
\noindent Tage; denn es ist
\[
A-1=4Q\left(\frac{A-1}{4}\right)+R\left(\frac{A-1}{4}\right).
\]
\noindent Mithin fällt der Neumond Tišri des Jahres $A$ genau
\[
t+365\frac{1}{4}(A-1)-\frac{1}{4}R\left(\frac{A-1}{4}\right)
\]
\noindent Tage nach dem 0. Oktober 3761 v. Chr. Da er aber, wie oben gezeigt, $x+7$ Tage nach dem genannten Termin fällt, so hat man die Gleichung
\[
t+365\frac{1}{4}(A-1)-\frac{1}{4}R\left(\frac{A-1}{4}\right)=x+7
\]
\noindent oder
\begin{equation}
t=x+7-365\frac{1}{4}(A-1)+\frac{1}{4}R\left(\frac{A-1}{4}\right).\tag*{(6)}
\end{equation}
\noindent Addiert man bei (6) rechts und links $\xi$ und ersetzt rechter Hand $x+\xi$ durch seinen Wert nach (5), so wird
\begin{equation}
\begin{aligned}
t+\xi={}&365\frac{24311}{98496}A-1\frac{272953}{492480}a-363\frac{234606}{492480}\\
&+7-365\frac{1}{4}(A-1)+\frac{1}{4}R\left(\frac{A-1}{4}\right)
\end{aligned}\tag*{(7)}
\end{equation}
\noindent oder
\begin{equation}
t+\xi=\frac{1}{4}R\left(\frac{A-1}{4}\right)-\frac{313}{98496}A-1\frac{272953}{492480}a+8\frac{380994}{492480}\text{\textsuperscript{*)}}.\tag*{(7*)}
\end{equation}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) Erweitert man rechts vom Gleichheitszeichen Zähler und Nenner des Koeffizienten von $A$ mit 5, so sieht man, daß $t+\xi$ auf den Nenner $492480=19\mathbin{.}24\mathbin{.}1080$ gebracht werden kann. Es ist aber für die Ausführung und Nachprüfung der Rechnung von Bedeutung, daß sich $\xi$ stets als echter Bruch mit dem Nenner $25920=24\mathbin{.}1080$ schreiben läßt. $\xi$ kann nämlich auch als der echte Bruch des in (5) links vom Gleichheitszeichen stehenden Ausdrucks erklärt werden, bei dem $\dfrac{235A-234-a}{19}$ als Anzahl der bis zum Beginn des Jahres $A$ verflossenen Monate eine ganze Zahl ist.}\endgroup
\noindent Es ist mithin $t$ der ganzzahlige Bestandteil, $\xi$ der positive echte Bruch des Ausdrucks, der auf der rechten Seite von (7*) steht. Dieses Resultat, wonach also der Neumond Tišri des jüdischen Jahres $A$ auf den $t^{\mathrm{ten}}$ julianischen Oktober des Jahres $A-3761$ n. Chr. fällt, stimmt mit der Angabe von \textsc{Gauss} überein. Ist $t$ gleich Null oder negativ so ist der $t^{\mathrm{te}}$ julianische Oktober mit dem $(30+t)^{\mathrm{ten}}$ julianischen September gleichbedeutend.
\begin{flushright}\textsc{Loewy.}\end{flushright}
{\normalsize \begin{center}\rule{.25\textwidth}{.35pt}\end{center}}
\clearpage\endgroup\endgroup

\clearpage\begingroup\NoSourceHead\pdfbookmark[0]{THEORETISCHE ASTRONOMIE. NACHTRÄGE ZU DEN BÄNDEN VI UND VII.}{orig-div-224-0}\hypertarget{orig-div-224-0}{}\zlabel{orig-div-224-0}\SourceLeaf{224}
\vspace*{.22\textheight}
\begin{center}
{\Large THEORETISCHE ASTRONOMIE.}\par\vspace{1.6em}
NACHTRÄGE ZU DEN BÄNDEN VI UND VII.
\end{center}
\fancyfoot[R]{\small 28\textsuperscript{*}}
\clearpage\endgroup

\GaussNewcommand{\AstNode}{\mathord{\vcenter{\hbox{\begin{tikzpicture}[x=1ex,y=1ex,line width=.06ex]
\draw (-.27,.03) circle (.135);
\draw (.27,.03) circle (.135);
\draw (-.19,.14) .. controls (-.55,.78) and (.55,.78) .. (.19,.14);
\end{tikzpicture}}}}}
\clearpage\begingroup\NoSourceHead\SourceLeaf{226}
\begin{center}
{\Large ELLIPTISCHE BAHNBESTIMMUNG.}\par\vspace{1.2em}
{\large\textls[140]{NACHLASS.}}\par\vspace{1.2em}
[I.]
\end{center}
\noindent{\small [S. 1]}
\begin{center}
BESTIMMUNG DER BAHNEN DER HIMMELSKÖRPER.
\end{center}
\noindent\rule{\linewidth}{.35pt}\par
\noindent{\small [Aus Handbuch 16, Bb, Den astronomischen Wissenschaften gewidmet, November 1801, S. 1—8.]}
\par\noindent\rule{\linewidth}{.35pt}
\begin{center}
[1.]\par\medskip
\textls[100]{Bedeutung der hier vorkommenden Zeichen.}
\end{center}
\noindent\begin{minipage}[t]{.48\linewidth}
\small\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}l@{\quad}p{.77\linewidth}@{}}
$\alpha$ .\,.\,. & Geocentrische Länge des Weltkörpers\\
$\delta$ .\,.\,. & Geocentrische Breite\\
$\Theta$ .\,.\,. & Tangente der Breite\\
$\Delta$ .\,.\,. & Kurtirter Abstand von der Erde\\
$\lambda$ .\,.\,. & Heliocentrische Länge\\
$\beta$ .\,.\,. & Heliocentrische Breite\\
$\vartheta$ .\,.\,. & Tangente dieser Breite\\
$\rho$ .\,.\,. & Kurtirter Abstand von der Sonne\\
$r$ .\,.\,. & Wahrer Abstand von der Sonne
\end{tabular}
\end{minipage}\hfill\vrule width .35pt\hfill
\begin{minipage}[t]{.48\linewidth}
\small\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}l@{\quad}p{.77\linewidth}@{}}
$t$ .\,.\,. & Zeit der Beobachtung\\
$v$ .\,.\,. & Länge in der Bahn\\
$M$ .\,.\,. & Wahre Anomalie [\textsuperscript{*})]\\
$E$ .\,.\,. & Eccentrische Anomalie [\textsuperscript{*})]\\
$N$ .\,.\,. & Mittlere Anomalie [\textsuperscript{*})]\\
$u$ .\,.\,. & Mittlere Länge\\
$R$ .\,.\,. & Abstand der Sonne von der Erde\\
$V$ .\,.\,. & Wahre Länge der Sonne\\
$U$ .\,.\,. & Mittlere Länge der Sonne.
\end{tabular}
\end{minipage}
\par\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*}) Vom Aphelium gezählt.]}\endgroup
\clearpage
\HistoricalHead{222}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}\SourceLeaf{227}
Dieselben Zeichen mit Linien haben ähnliche Bedeutungen für andere Beobachtungen.

\medskip\noindent\begin{minipage}[c]{.54\linewidth}
\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}l@{\quad}p{.78\linewidth}@{}}
$\AstNode$ .\,.\,. & Länge des aufsteigenden Knoten\\
$i$ .\,.\,. & Neigung der Bahn\\
$g$ .\,.\,. & Tangente derselben\\
$\omega$ .\,.\,. & Ort der Sonnenferne\\
$e$ .\,.\,. & Eccentricität\\
$\varphi$ .\,.\,. & Bogen dessen Sinus $=e$\\
$a$ .\,.\,. & Halbe grosse Axe\\
$b$ .\,.\,. & Halbe kleine Axe\\
$p$ .\,.\,. & Halber Parameter
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[c]{.42\linewidth}
\setlength{\parindent}{1.2em}
Anm. Die Längen sind sämmtlich siderisch, oder von einem festen, übrigens willkürlichen Punkte des Himmels an gezählt.
\end{minipage}
\clearpage\endgroup

\clearpage\begingroup\HistoricalHead{222}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent{\small [S. 2]}
\begin{center}
[2.]\par\medskip
\textls[100]{Formeln zur ersten Annäherung aus dreien Beobachtungen.}
\end{center}
\begin{equation}
\begin{aligned}
\frac{R'}{\Delta'}\left(1-\frac{R^{\prime3}}{r^{\prime3}}\right)&={}\\
&\frac{\Theta\sin(\alpha''-\alpha')-\Theta'\sin(\alpha''-\alpha)+\Theta''\sin(\alpha'-\alpha)}
{\frac12(U'-U)(U''-U')\{\Theta''\sin(V'-\alpha)-\Theta\sin(V'-\alpha'')\}}
\text{[\textsuperscript{*})]},
\end{aligned}\tag*{I.}
\end{equation}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*}) Vgl. Werke VI, S. 159.]}\endgroup
\begin{equation}
\begin{aligned}
\text{genau}\quad\left[\frac{1}{\Delta'R'R'}\left(1-\frac{R^{\prime3}}{r^{\prime3}}\right)\right]&={}\\
&\frac{d\alpha' dd\Theta'-d\Theta' dd\alpha'+\Theta'd\alpha^{\prime3}}
{dU^2\{\Theta'\cos(V'-\alpha')d\alpha'+\sin(V'-\alpha')d\Theta'\}}.
\end{aligned}\tag*{[a.]}
\end{equation}

Hat man nach dieser Formel $\dfrac{R'}{\Delta'}\left(1-\dfrac{R^{\prime3}}{r^{\prime3}}\right)$ bestimmt, so findet man darnach leicht durch Verbindung mit der Gleichung
\[
\frac{r'}{\Delta'}=\surd\left(1+\Theta'\Theta'+\frac{R'R'}{\Delta'\Delta'}-2\frac{R'}{\Delta'}\cos(V'-\alpha')\right)
\]
\noindent vermittelst weniger Versuche einen nahen Werth von $\Delta'$.
\begin{equation}
\begin{aligned}
\frac{\Delta''}{\Delta}
&=\frac{\Theta'\sin(V'-\alpha)-\Theta\sin(V'-\alpha')}
{\Theta''\sin(V'-\alpha')-\Theta'\sin(V'-\alpha'')}
\mathbin{.}\frac{t''-t'}{t'-t}\\
&=\frac{\dfrac{\sin(V'-\alpha)}{\sin(V'-\alpha')}-\dfrac{\Theta}{\Theta'}}
{\dfrac{\Theta''}{\Theta'}-\dfrac{\sin(V'-\alpha'')}{\sin(V'-\alpha')}}
\mathbin{.}\frac{t''-t'}{t'-t}\text{[\textsuperscript{**})]}.
\end{aligned}\tag*{II.}
\end{equation}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) Vgl. Werke VI, S. 157.]}\endgroup
\noindent Völlig genau ist
\begin{equation}
\begin{aligned}
\frac{2d\Delta'}{\Delta'}&={}\\
&-\frac{\Theta'dd\alpha'\cos(V'-\alpha')+(\Theta'd\alpha^{\prime2}+dd\Theta')\sin(V'-\alpha')}
{\Theta'd\alpha'\cos(V'-\alpha')+d\Theta'\mathbin{.}\sin(V'-\alpha')}.
\end{aligned}\tag*{[b.]}
\end{equation}

In Ansehung der ersten Formel ist noch zu bemerken, dass $U'-U$,
\par\clearpage
\HistoricalHead{223}{R}{BESTIMMUNG DER BAHNEN DER HIMMELSKÖRPER.}\SourceLeaf{228}
\begingroup\raggedright\noindent $U''-U'$ in Theilen des Radius ausgedrückt werden müssen; auf die Weise ist $\log(\text{mot. med. }\odot\text{ diurn.})=8{,}2355820.792$\textup{[\textsuperscript{*})]}.\par\endgroup
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*})] Wenn man auf die Erdmasse mit Rücksicht nimmt, muss man log mot. diurni Planetae in distantia media setzen: $8{,}2355814.21\mathbin{.}[A^{\frac32}:a^{\frac32}$, wo wie auch im Folgenden $A$ die halbe große Achse der Erdbahn bedeutet].}\endgroup

Nachdem man nun $\Delta'$ und $\dfrac{\Delta''}{\Delta}$ bestimmt hat, kann man, hinreichend genau zur ersten Näherung
\[
\begin{aligned}
\log\Delta&=\log\Delta'-\frac{t'-t}{t''-t}\log\frac{\Delta''}{\Delta},\\
\log\Delta''&=\log\Delta'+\frac{t''-t'}{t''-t}\log\frac{\Delta''}{\Delta}
\end{aligned}
\]
\noindent setzen.

Ist die Neigung der Bahn sehr gering, so sind obige Gleichungen unbrauchbar; die beobachtete Länge, ihre Veränderung und deren Zu- oder Abnahme gibt sodann bloss folgende Gleichung:
\begin{equation}
0=2\frac{d\Delta}{dU}\frac{d\alpha}{dU}+\Delta\frac{d^2\alpha}{dU^2}
+R\left(\frac{A^3}{R^3}-\frac{A^3}{r^3}\right)\sin(V-\alpha).
\tag*{[c.]}
\end{equation}
\noindent [Im übrigen ist:]
\begin{equation}
\begin{aligned}
0={}&\Theta\mathbin{.}\Delta\mathbin{.}\frac{d\alpha^2}{dU^2}
+2\frac{d\Delta}{dU}\frac{d\Theta}{dU}+\Delta\frac{d^2\Theta}{dU^2}\\
&-R\Theta\left(\frac{A^3}{R^3}-\frac{A^3}{r^3}\right)\cos(V-\alpha).
\end{aligned}\tag*{[d.]}
\end{equation}
\clearpage\endgroup

\clearpage\begingroup\HistoricalHead{223}{R}{BESTIMMUNG DER BAHNEN DER HIMMELSKÖRPER.}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent{\small [S. 3]}
\begin{center}
[3.]\par\medskip
\textls[100]{Vorschriften zur Berechnung der Elemente, aus zweien geocentrischen Örtern, der Zwischenzeit, und den zugehörigen Abständen}\textup{[\textsuperscript{**})]}.
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) Vgl. Theoria motus, art. 124, Werke VII, 1906, S. 165.]}\endgroup
\[
\rho=\surd\{RR+\Delta\Delta-2R\Delta\cos(V-\alpha)\}.
\]
\noindent Ganz allgemein
\[
\left\{\begin{aligned}
\Delta\sin\alpha-R\sin V&=\rho\sin\lambda\\
\Delta\cos\alpha-R\cos V&=\rho\cos\lambda
\end{aligned}\right\};
\]
\noindent folglich
\begin{equation}
\left\{\begin{aligned}
\Delta\sin(V-\alpha)&=\rho\sin(V-\lambda)\\
\Delta\cos(V-\alpha)-R&=\rho\cos(V-\lambda)
\end{aligned}\right\},\tag*{I.}
\end{equation}
\begin{equation}
\left\{\begin{aligned}
R\sin(V-\alpha)&=\rho\sin(\alpha-\lambda)\\
R\cos(V-\alpha)-\Delta&=-\rho\cos(\alpha-\lambda)
\end{aligned}\right\},\tag*{II.}
\end{equation}
\begin{equation}
\left\{\begin{aligned}
(\Delta+R)\sin\tfrac12(V-\alpha)&=\rho\sin\{\tfrac12(V+\alpha)-\lambda\}\\
(\Delta-R)\cos\tfrac12(V-\alpha)&=\rho\cos\{\tfrac12(V+\alpha)-\lambda\}
\end{aligned}\right\}\tag*{III.}
\end{equation}
\clearpage
\HistoricalHead{224}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}\SourceLeaf{229}
\[
r=\rho\sec\beta,\qquad
\vartheta=\operatorname{tang}\beta=\frac{\Delta}{\rho}\operatorname{tang}\delta=\frac{\Delta\Theta}{\rho}.
\]
\noindent Allgemein [$\vartheta=g\sin(\lambda-\AstNode)$, also]
\[
\left\{\begin{aligned}
\vartheta'\sin\lambda-\vartheta\sin\lambda'&=g\sin(\lambda'-\lambda)\sin\AstNode\\
\vartheta'\cos\lambda-\vartheta\cos\lambda'&=g\sin(\lambda'-\lambda)\cos\AstNode
\end{aligned}\right\}
\]
\[
g\sin(\lambda'-\lambda)=\surd\bigl(\vartheta\vartheta+\vartheta'\vartheta'-2\vartheta\vartheta'\cos(\lambda'-\lambda),
\]
\noindent folglich
\begin{equation}
\left\{\begin{aligned}
\vartheta\sin(\lambda'-\lambda)&=g\sin(\lambda'-\lambda)\sin(\lambda-\AstNode)\\
\vartheta'-\vartheta\cos(\lambda'-\lambda)&=g\sin(\lambda'-\lambda)\cos(\lambda-\AstNode)
\end{aligned}\right\},\tag*{I.}
\end{equation}
\begin{equation}
\left\{\begin{aligned}
\vartheta'\sin(\lambda'-\lambda)&=g\sin(\lambda'-\lambda)\sin(\lambda'-\AstNode)\\
\vartheta'\cos(\lambda'-\lambda)-\vartheta&=g\sin(\lambda'-\lambda)\cos(\lambda'-\AstNode)
\end{aligned}\right\},\tag*{II.}
\end{equation}
\begin{equation}
\begin{aligned}
(\vartheta'+\vartheta):2\cos\tfrac12(\lambda'-\lambda)&=g\sin\bigl(\tfrac12(\lambda+\lambda')-\AstNode\bigr),\\
(\vartheta'-\vartheta):2\sin\tfrac12(\lambda'-\lambda)&=g\cos\bigl(\tfrac12(\lambda+\lambda')-\AstNode\bigr),
\end{aligned}\tag*{III.}
\end{equation}
\[
\begin{aligned}
\operatorname{tang}(v-\AstNode)&=\frac{\operatorname{tang}(\lambda-\AstNode)}{\cos i},\\
\cos(v-\AstNode)&=\cos(\lambda-\AstNode)\cos\beta,\\
\sin(v-\AstNode)&=\frac{\sin\beta}{\sin i},
\end{aligned}
\]
\[
\operatorname{tang}(v'-v)=\sec i\mathbin{.}\frac{\sin(\lambda'-\lambda)}{\cos(\lambda'-\lambda)+\vartheta\vartheta'}.
\]

Hiedurch hat man also die beiden Örter in der Bahn und zugleich die wahren Abstände von der Sonne [sowie die Länge des aufsteigenden Knotens und die Neigung der Bahn].
\clearpage\endgroup

\clearpage\begingroup\HistoricalHead{224}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\noindent{\small [S. 4]}
\begin{center}[4.]\end{center}
\noindent\hspace*{\parindent}Um aus diesen Datis die Bahn zu bestimmen, bedient man sich der Regula falsi, indem man einen so nahen Werth als möglich für den h[alben] Parameter, die Excentricität oder das Aphelium voraussetzt, daraus die [übrigen] Elemente der Bahn, und sodann die Zeit von der ersten zur zweiten Beobachtung ableitet, und mit der gegebenen Zwischenzeit vergleicht. Um aber bei der ersten Hypothese sich nicht zu sehr von der Wahrheit zu entfernen, bemerken wir, dass ziemlich genau $\surd p=\frac12(rr+r'r')\frac{v'-v}{U'-U}$ sei. Noch genauer erhält man $p$, wenn man aus dem ersten angenäherten Werthe die Grösse $\mathfrak{R}$ vermittelst der Formel
\[
\frac{1}{\mathfrak{R}}=
\frac{\frac12\left(\frac1r+\frac1{r'}\right)}{\cos\frac12(v'-v)}
-\frac{2\sin\frac14(v'-v)^2}{p\cos\frac12(v'-v)}
\]
\clearpage
\HistoricalHead{225}{R}{BESTIMMUNG DER BAHNEN DER HIMMELSKÖRPER.}\SourceLeaf{230}
\noindent oder
\[
\frac1{\mathfrak{R}}=\frac12\left(\frac1r+\frac1{r'}\right)
+\left(\frac12\left(\frac1r+\frac1{r'}\right)-\frac1p\right)
\frac{2\sin\frac14(v'-v)^2}{\cos\frac12(v'-v)}
\]
\noindent bestimmt u[nd] sich dann der Formel $\surd p=\frac16(rr+r'r'+4\mathfrak{R}\mathfrak{R})\frac{v'-v}{U'-U}$ bedient\textup{[\textsuperscript{*})]}, welche Operation man auch leicht mehreremal wiederholen kann. Auf diese Art bekommt man gewöhnlich, wenn die Zwischenzeit nicht zu gross ist, einen so genauen Werth von $p$, dass die folgende Rechnung mehr zur Bestätigung, als zur Verbesserung desselben dienen wird\textup{[\textsuperscript{**})]}.
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*}) Vgl. Werke VI, S. 161—162, ferner Theoria motus, art. 86, Werke VII, 1906, S. 109 und die Schlußworte des art. 84, a. a. O. S. 108.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) S. 8] Es sei $\dfrac{r'}r=\operatorname{tg}(45^{0}+\varphi)$, so dass
\[
\begin{gathered}
\frac1{rr}+\frac1{r'r'}=\frac2{rr'\cos2\varphi},\qquad
\frac1r+\frac1{r'}=\frac{2\cos\varphi}{\surd(rr'\cos2\varphi)};\\
\frac1r-\frac1{r'}=\frac{2\sin\varphi}{\surd(rr'\cos2\varphi)},\qquad v'-v=\delta,
\end{gathered}
\]
so ist
\[
\frac1{\mathfrak{R}}=
\frac{\cos\varphi\left(1-\dfrac{2\sin\frac14\delta^2}{p\cos\varphi}\surd(rr'\cos2\varphi)\right)}
{\cos\frac12\delta\surd(rr'\cos2\varphi)}
\]
und
\[
\begin{aligned}
\text{mot. m. }\odot\mathbin{.}\surd p&=\frac16\delta(rr+r'r'+4\mathfrak{R}\mathfrak{R})\\
&=\frac{\delta rr'}{\cos2\varphi}\left\{\frac13+\frac23
\left(\frac{\cos\frac12\delta\cos2\varphi}
{\cos\varphi\left(1-\dfrac{2\sin\frac14\delta^2}{p\cos\varphi}\surd(rr'\cos2\varphi)\right)}\right)^2\right\}
\end{aligned}
\]
oder näherungsweise [$m=\text{mot. m. }\odot$ gesetzt]
\[
p=\left(\frac{rr'\delta}{m}\right)^2\mathord{{}^{3}\!\surd}
\left\{\cos2\varphi^2\left(
\frac{\cos\frac12\delta}
{\cos\varphi\left(1-\dfrac{2\sin\frac14\delta^2}{p\cos\varphi}\surd(rr'\cos2\varphi)\right)}
\right)^8\right\}.
\]
}\endgroup
\begin{center}
\textls[100]{I. Bestimmung der Bahn, wenn $p$ als bekannt vorausgesetzt wird}\textup{[\textsuperscript{***})]}.
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{***}) Vgl. Werke VI, S. 161 und Theoria motus, art. 79, Werke VII, 1906, S. 102.]}\endgroup
\[
\left\{\begin{aligned}
\cos v\mathbin{.}\left(1-\frac p{r'}\right)-\cos v'\mathbin{.}\left(1-\frac pr\right)
&=e\sin(v'-v)\mathbin{.}\sin\omega\\
\sin v'\mathbin{.}\left(1-\frac pr\right)-\sin v\mathbin{.}\left(1-\frac p{r'}\right)
&=e\sin(v'-v)\mathbin{.}\cos\omega
\end{aligned}\right\},
\]
\[
\begin{aligned}
e\sin(v'-v)=\surd\Bigl\{&\left(1-\frac pr\right)^2+\left(1-\frac p{r'}\right)^2\\
&-2\left(1-\frac pr\right)\left(1-\frac p{r'}\right)\cos(v'-v)\Bigr\},
\end{aligned}
\]
\[
\left\{\begin{aligned}
\left(1-\frac pr\right)\cos(v'-v)-\left(1-\frac p{r'}\right)
&=e\sin(v'-v)\mathbin{.}\sin(v-\omega)\\
\left(1-\frac pr\right)\sin(v'-v)
&=e\sin(v'-v)\mathbin{.}\cos(v-\omega)
\end{aligned}\right\},
\]
\HistoricalFoot{XI\textsubscript{1}.}{29}
\clearpage
\HistoricalHead{226}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}\SourceLeaf{231}
\[
\left\{\begin{aligned}
\left(1-\frac pr\right)-\left(1-\frac p{r'}\right)\cos(v'-v)
&=e\sin(v'-v)\mathbin{.}\sin(v'-\omega)\\
\left(1-\frac p{r'}\right)\sin(v'-v)
&=e\sin(v'-v)\mathbin{.}\cos(v'-\omega)
\end{aligned}\right\},
\]
\[
\frac{\dfrac p{r'}-\dfrac pr}{2\sin\frac12(v'-v)}=e\sin\bigl(\tfrac12(v'+v)-\omega\bigr),
\]
\[
\frac{2-\dfrac pr-\dfrac p{r'}}{2\cos\frac12(v'-v)}=e\cos\bigl(\tfrac12(v'+v)-\omega\bigr).
\]
\begin{center}
\textls[100]{II. Bestimmung der Bahn, wenn man $e$ [oder $\omega$] als bekannt voraussetzt}\textup{[\textsuperscript{*})]}.
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*}) Vgl. Werke VI, S. 160—161 und Theoria motus, art. 80—81, Werke VII, 1906, S. 103.]}\endgroup
\noindent\hspace*{\parindent}Allgemein. Man mache
\[
\begin{aligned}
e(r'\sin v'-r\sin v)&=k\sin\zeta,\\
e(r'\cos v'-r\cos v)&=k\cos\zeta,
\end{aligned}
\]
\noindent so ist $r'-r=k\cos(\omega-\zeta)$\textup{[\textsuperscript{**})]},
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) $\zeta$ hat hier eine andere Bedeutung, als in den folgenden Zeilen.]}\endgroup
\par\noindent folglich, wenn man macht
\[
\begin{aligned}
e(r'+r)\sin\tfrac12(v'-v)&=k\sin\zeta,\\
e(r'-r)\cos\tfrac12(v'-v)&=k\cos\zeta,
\end{aligned}
\]
\noindent so wird $r'-r=k\cos\bigl(\omega-\zeta-\tfrac12(v'+v)\bigr)$.
\par\noindent Also
\[
\operatorname{tang}\zeta=\frac{r'+r}{r'-r}\operatorname{tang}\tfrac12(v'-v),
\]
\[
\cos\bigl(\omega-\zeta-\tfrac12(v'+v)\bigr)=\frac{\cos\zeta}{e\cos\frac12(v'-v)}.
\]
\noindent{\small [S. 5]}\par
\noindent Eben diese Formel findet gleichfalls ihre Anwendung, wenn man $\omega$ als bekannt voraussetzt. Ferner ist sodann
\[
p=-\frac{2e\operatorname{tang}\zeta\cos\frac12(v'-v)\sin\bigl(\frac12(v'+v)-\omega\bigr)}
{\dfrac1r+\dfrac1{r'}}\text{[\textsuperscript{***})]}.
\]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{***})] Denomin. $=\dfrac{2\cos\psi}{\surd(rr'\cos2\psi)}$ ponendo $\dfrac r{r'}=\operatorname{tg}(45^{0}\pm\psi)$.}\endgroup
\clearpage
\HistoricalHead{227}{R}{BESTIMMUNG DER BAHNEN DER HIMMELSKÖRPER.}\SourceLeaf{232}
\begin{center}
\textls[100]{III. Bestimmung der mittlern Anomalie aus der wahren, und der Zeit.}
\end{center}
\[
\operatorname{tang}\tfrac12E=\operatorname{tang}\tfrac12M\mathbin{.}\operatorname{tang}(\tfrac12\varphi+45^{0}),
\]
\[
\begin{aligned}
\sin E&=\frac rb\sin M,\\
\cos E&=\frac ra\cos M-e=\frac{\cos M-e}{1-e\cos M},
\end{aligned}
\]
\[
\operatorname{cotang}\tfrac12(E-M)=\frac{\operatorname{cotang}\frac12\varphi}{\sin M}-\operatorname{cotang}M,
\]
\[
\sin(E-M)=\frac{er}{p}\sin M\mathbin{.}(1-\cos M\mathbin{.}\operatorname{tang}\tfrac12\varphi),
\]
\[
\sin\tfrac12(E-M)=\sin M\mathbin{.}\sin\tfrac12\varphi\surd\frac rp=\sin E\sin\tfrac12\varphi\surd\frac ar,
\]
\[
\sin\tfrac12(E+M)=\sin M\mathbin{.}\cos\tfrac12\varphi\surd\frac rp.
\]
\begin{center}\rule{.18\linewidth}{.35pt}\end{center}
\[
\sin(E'-E)=\frac{rr'}{ab}\sin(M'-M)-e\sin E'+e\sin E,
\]
\[
\sin\tfrac12(E'-E)^2=\frac{rr'}{bb}\sin\tfrac12(M'-M)^2,
\]
\[
\begin{aligned}
&\cos\tfrac12(E'-E)\cos\tfrac12(M'-M)
+\frac{\sin\frac12(E'-E)\sin\frac12(M'-M)}{\surd(1-ee)}\\
&\hspace{5em}=\frac{\surd\dfrac{r'}r+\surd\dfrac r{r'}}2,
\end{aligned}
\]
\[
\frac{\sin\frac12(E'+E)}{\sin\frac12(E'-E)}=\frac{\sin\frac12(M'+M)}{\sin\frac12(M'-M)}.
\]
\begin{center}\rule{.18\linewidth}{.35pt}\end{center}
\[
N=E+e\sin E;\qquad
\]
\[
N-M=2\operatorname{Arc}\sin\left\{\sin M\sin\tfrac12\varphi\surd\frac rp\right\}+\sin\varphi\sin M\mathbin{.}\frac rb.
\]
\noindent Zeit von der ersten zur zweiten Beobachtung $=\dfrac{a^{\frac32}(N'-N)}{\text{mot. diurn. }\odot\text{ med.}}$, wobei die mittl[ere] tägliche siderische Bewegung der Sonne $=3548^{\prime\prime}{,}19223$ und der Logar[ithmus] $=3{,}5500071$. — Stimmt diese berechnete Zeit $=T$ mit der beobachteten $t'-t$ nicht überein, so wiederholt man die Rechnung, indem man als neuen Werth des h[alben] Parameters $\dfrac{TT}{(t'-t)^2}\mathbin{.}p$ zum Grunde legt.
\clearpage\endgroup

\clearpage\begingroup\HistoricalHead{227}{R}{BESTIMMUNG DER BAHNEN DER HIMMELSKÖRPER.}
\begin{center}[5.]\end{center}
\noindent\hspace*{\parindent}Mit den solchergestalt gefundenen Elementen, die den beiden äussern Beobachtungen genau Genüge leisten, berechnet man nun den geocentrischen Ort für die Zeit der mittlern Beobachtung. Stimmt derselbe ganz mit dem beobachteten, so hat man die ganze Bahn schon richtig; wo nicht, so muss man die Elemente durch neue Hypothesen verbessern. — Übrigens [wird] man
\fancyfoot[R]{\small 29\textsuperscript{*}}
\par\clearpage
\HistoricalHead{228}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}\SourceLeaf{233}
\noindent zur Berechnung des geocentrischen Orts aus dem heliocentrischen in der Bahn folgende Formeln sehr brauchbar finden.
\[
\begin{aligned}
r\cos(v-\AstNode)+R\cos(V-\AstNode)&=\Delta\cos(\alpha-\AstNode),\\
r\sin(v-\AstNode)\mathbin{.}\cos i+R\sin(V-\AstNode)&=\Delta\sin(\alpha-\AstNode),\\
r\sin(v-\AstNode)\mathbin{.}\sin i&=\Delta\mathbin{.}\Theta,
\end{aligned}
\]
\[
\begin{aligned}
&\Delta\surd(1+\Theta\Theta)={}\\
&\surd\Bigl\{rr+RR+2rR\bigl(\cos(v-\AstNode)\cos(V-\AstNode)\\
&\hspace{3em}+\sin(v-\AstNode)\sin(V-\AstNode)\cos i\bigr)\Bigr\}={}\\
&\surd\Bigl\{(r+R)^2\bigl(\cos\tfrac12i^2\cos\tfrac12(V-v)^2\\
&\hspace{3em}+\sin\tfrac12i^2\cos\bigl(\tfrac12(V+v)-\AstNode\bigr)^2\bigr)\\
&\hspace{2em}+(r-R)^2\bigl(\cos\tfrac12i^2\mathbin{.}\sin\tfrac12(V-v)^2\\
&\hspace{3em}+\sin\tfrac12i^2\sin\bigl(\tfrac12(V+v)-\AstNode\bigr)^2\bigr)\Bigr\}.
\end{aligned}
\]
\begin{center}
[6.]\par\medskip
\textls[100]{Erste Verbesserungsmethode.}
\end{center}
\noindent{\small [S. 6]}\par
\noindent\hspace*{\parindent}Man mache zwei neue Hypothesen, indem man die curtirten Abstände von der Erde für die äussern Beobachtungen etwas verändert; berechne daraus die Elemente der Bahn, und hieraus die mittlere Beobachtung. Durch Vergleichung der für diese nach den drei Hypothesen gefundenen Fehler wird man sodann die Abstände viel genauer ableiten und daraus der Wahrheit viel nähere Elemente finden. Da diese Rechnungen den vorhin beschriebenen ganz ähnlich sind, so ist darüber nichts weiter hinzuzusetzen.
\begin{center}
[7.]\par\medskip
\textls[100]{Zweite Verbesserungsmethode.}
\end{center}
\noindent\hspace*{\parindent}Man verändere die aus der ersten Hypothese abgeleitete Neigung der Bahn und den Ort des Knoten etwas; berechne damit die zwei heliocentrischen Örter in der Bahn und Abstände von der Sonne; aus den beiden äussern und der Zwischenzeit berechne man die Elemente und den heliocentrischen Ort und Abstand der mittlern Beobachtung. Dasselbe berechne man nach den drei Hypothesen aus dem beobachteten geocentrischen Orte, und leite aus der Vergleichung der Fehler die nähern Werthe für Neigung und Knoten ab. Hier müssen wir also auflösen folgende
\clearpage
\HistoricalHead{229}{R}{BESTIMMUNG DER BAHNEN DER HIMMELSKÖRPER.}\SourceLeaf{234}
\begin{center}\textls[100]{Aufgabe.}\end{center}
\noindent\hspace*{\parindent}Aus dem geocentrischen Orte, Neigung der Bahn und Länge des Knoten, den heliocentrischen Ort in der Bahn und die Abstände von der Sonne und Erde zu finden\textsuperscript{*})
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{*}) Der letztere ist eigentlich bloss zur genauen Bestimmung der Aberration nöthig.}\endgroup
\[
\frac R\Delta=\frac{\sin(\alpha-\AstNode)-\dfrac\Theta g}{\sin(V-\AstNode)},
\]
\[
\frac r\Delta=\surd\left(1+\Theta\Theta+\frac{RR}{\Delta\Delta}-2\frac R\Delta\cos(V-\alpha)\right),
\]
\[
\sin(v-\AstNode)=\frac\Theta{\dfrac r\Delta\sin i},
\]
\[
\begin{aligned}
\cos(v-\AstNode)&=\frac\Delta r\cos(\alpha-\AstNode)-\frac Rr\cos(V-\AstNode)\\
&=\frac\Delta r\left(\frac{\sin(V-\alpha)}{\sin(V-\AstNode)}+\frac\Theta g\operatorname{cotg}(V-\AstNode)\right),
\end{aligned}
\]
\[
\begin{aligned}
\operatorname{cotg}(v-\AstNode)&=\frac{\sin i}\Theta\frac{\sin(V-\alpha)}{\sin(V-\AstNode)}+\cos i\operatorname{cotg}(V-\AstNode)\\
&=\frac{\cos i\mathbin{.}g}{\Theta\sin(V-\AstNode)}\left(\sin(V-\alpha)+\frac\Theta g\cos(V-\AstNode)\right).
\end{aligned}
\]
\clearpage\endgroup

\clearpage\begingroup\HistoricalHead{229}{R}{BESTIMMUNG DER BAHNEN DER HIMMELSKÖRPER.}
\begin{center}
[8.]\par\medskip
\textls[100]{Dritte Verbesserungsmethode.}
\end{center}
\noindent{\small [S. 7]}\par
\noindent\hspace*{\parindent}Nach drei Hypothesen für Knoten und Neigung berechne man die heliocentrischen Örter für alle drei Beobachtungen und aus diesen den Kegelschnitt. Hiezu wird man folgende Vorschriften vorzüglich brauchbar finden[\textsuperscript{**})]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) Vgl. Theoria motus, art. 82—83, Werke VII, 1906, S. 105.]}\endgroup
{\small
\[
\operatorname{tang}\omega=
\frac{\dfrac{\sin\tfrac12(v''-v')\sin\tfrac12(v''+v')}{r}
+\dfrac{\sin\tfrac12(v'-v)\sin\tfrac12(v'+v)}{r''}
-\dfrac{\sin\tfrac12(v''-v)\sin\tfrac12(v''+v)}{r'}}
{\dfrac{\sin\tfrac12(v''-v')\cos\tfrac12(v''+v')}{r}
+\dfrac{\sin\tfrac12(v'-v)\cos\tfrac12(v'+v)}{r''}
-\dfrac{\sin\tfrac12(v''-v)\cos\tfrac12(v''+v)}{r'}}.
\]
}
\noindent Der Zähler in diesem Ausdruck ist
\[
=2\frac ep\sin\tfrac12(v''-v')\sin\tfrac12(v'-v)\sin\tfrac12(v''-v)\sin\omega,
\]
\noindent der Nenner
\[
=2\frac ep\sin\tfrac12(v''-v')\sin\tfrac12(v'-v)\sin\tfrac12(v''-v)\cos\omega.
\]
\clearpage
\HistoricalHead{230}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}\SourceLeaf{235}
\noindent\hspace*{\parindent}Man findet also auf diese Weise zu gleicher Zeit $\omega$ und $\dfrac ep$. — Bequemer als obige allgemeine Formel ist folgende, die man leicht aus jener ableitet:
\[
\frac ep\sin\bigl(\omega-\tfrac12(v+v'')\bigr)
=\frac{\dfrac1r-\dfrac1{r''}}{2\sin\tfrac12(v''-v)},
\]
\[
\frac ep\cos\bigl(\omega-\tfrac12(v+v'')\bigr)
=\frac{\begin{aligned}
&\left(\frac1r-\frac1{r'}\right)\operatorname{cotang}\frac12(v'-v)\\
&-\left(\frac1{r'}-\frac1{r''}\right)\operatorname{cotang}\frac12(v''-v')
\end{aligned}}{2\sin\tfrac12(v''-v)}.
\]

Durch Vertauschung des Winkels $v'$ mit $v$ oder $v''$ erhält man aus dieser Formel noch zwei ganz ähnliche. Endlich dient zur Berechnung von $p$ folgende Formel:
\[
\frac1p=\frac{\dfrac1r\sin(v''-v')+\dfrac1{r''}\sin(v'-v)-\dfrac1{r'}\sin(v''-v)}
{4\sin\tfrac12(v''-v')\sin\tfrac12(v'-v)\sin\tfrac12(v''-v)},
\]
\noindent woraus $p$ unmittelbar folgt, oder eine von diesen:
\[
\begin{aligned}
\frac1p&=\frac1r+\frac ep\cos(v-\omega)\\
&=\frac1{r'}+\frac ep\cos(v'-w)\\
&=\frac1{r''}+\frac ep\cos(v''-\omega).
\end{aligned}
\]
\begin{center}[9.]\end{center}
\noindent{\small [S. 8]}\par
\noindent\hspace*{\parindent}Wir fügen diesem Traktat noch einige andere Formeln bei, die bei diesen Rechnungen sehr brauchbar sind:
\[
\begin{aligned}
\sin(v-\lambda)&=\frac{\sin\tfrac12i^2\sin2(v-\AstNode)}{\cos\beta}
=\operatorname{tang}\tfrac12i\sin\beta\cos(\lambda-\AstNode)\\
&=2\sin\tfrac12i^2\sin(v-\AstNode)\cos(\lambda-\AstNode)\\
&=\operatorname{tg}\tfrac12i\operatorname{tg}\beta\cos(v-\AstNode)\\
&=\cos\beta\sin2(\lambda-\AstNode)\mathbin{.}\tfrac12\operatorname{tang}i\mathbin{.}\operatorname{tang}\tfrac12i.
\end{aligned}
\]
\noindent Für die grösste Mittelpunktsgleichung ist $\cos E=-\dfrac{\operatorname{tg}\tfrac12\varphi}{1+\surd\cos\varphi}$ und die
\[
\mathrm{M.\ G.}=2\operatorname{Arc}[\sin]\frac{\sin\tfrac12\varphi\sin E}{\sqrt[4]{\cos\varphi}}+\sin\varphi\sin E.
\]
\noindent Als äusserst scharfe Annäherung ist folgende Formel völlig hinreichend:
\[
\mathrm{Aequ.\ C.\ max.}=\varphi+e+\tfrac38(\varphi-e).
\]
\clearpage
\HistoricalHead{231}{R}{BESTIMMUNG DER BAHNEN DER HIMMELSKÖRPER.}\SourceLeaf{236}
\begin{center}\textls[100]{Differentialformeln:}\end{center}
\noindent\begin{tabular}{@{}l@{\quad}p{0.84\linewidth}@{}}
$m$ . . . . . & mittl. Anomalie zur Zeit der Epoche,\\
$U$ . . . . . & mittl. Bewegung der Sonne von der Epoche bis zur Beobachtung.
\end{tabular}
\[
\begin{aligned}
\mathrm{I.}\quad dv&=d\omega+\frac{aa\cos\varphi}{rr}dm-\frac{3U\cos\varphi}{2rr\surd a}da-\frac ar(2-e\cos M)\sin E\,d\varphi,\\[1ex]
\text{Pars ultima}&=-\frac{aa}{rr}(1+\cos\varphi^2+e\cos E)\sin E\,d\varphi,
\end{aligned}
\]
\[
\mathrm{II.}\quad dr=\left(\frac ra+\frac32\frac{U\operatorname{tg}\varphi\sin M}{a^{\frac32}}\right)da-a\operatorname{tg}\varphi\sin M\,dm+a\cos\varphi\cos M\,d\varphi,
\]
\[
\mathrm{III.}\quad d\lambda=d\AstNode+\frac{\cos i}{\cos\beta^2}d(v-\AstNode)-\cos(\lambda-\AstNode)\operatorname{tg}\beta\,di,
\]
\[
\mathrm{IV.}\quad d\vartheta=\frac{\cos(\lambda-\AstNode)\sin i}{\cos\beta^2}d(v-\AstNode)+\frac{\sin(\lambda-\AstNode)}{\cos\beta^2}di,
\]
\[
\mathrm{V.}\quad d\rho=\cos\beta\,dr-\tfrac12\rho\sin2\beta\,d\vartheta.
\]
\begin{center}\rule{0.25\linewidth}{0.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\SourceLeaf{237}
\begin{center}
[II.]\par\medskip
[WEITERES ZUR BAHNBESTIMMUNG.]\par\medskip
\rule{0.92\linewidth}{0.35pt}\par
{\small [Aus Scheda Ag, Cereri Ferdinandeae Sacrum; November 1801, S. 5—17.]}\par
\rule{0.92\linewidth}{0.35pt}\par\medskip
[1.]\par\medskip
\textls[100]{Vorschriften,}\\um aus
\end{center}
\noindent{\small [S. 5]}\par
\begin{center}
\begin{tabular}{@{}l@{\quad}l@{\quad}l@{}}
geocent[rischer] Länge eines Weltkörpers & . . . . . . . . & $\alpha$\\
\hspace{3em}Breite & . . . . . . . . . . . . . . . . . . . & $\beta$\\
Neigung seiner Bahn & . . . . . . . . . . . . . . . . . . . . & $i$\\
Ort des aufsteigenden Knoten & . . . . . . . . . . . . . . . & $\AstNode$\\
Länge der Sonne & . . . . . . . . . . . . . . . . . . . . . . & $V$\\
Abstand der Sonne von der Erde & . . . . . . . . . . . . . & $R$
\end{tabular}\par\medskip
\textls[100]{abzuleiten:}\par\medskip
\begin{tabular}{@{}l@{\quad}l@{\quad}l@{}}
heliocentrische Länge des Weltkörpers & . . . . . . . . . . & $v$\\
Abstand desselben von der Sonne & . . . . . . . . . . . . & $r$\\
Curtirter Abstand von der Erde & . . . . . . . . . . . . . & $\Delta$.
\end{tabular}
\end{center}
\[
\mathrm{I.}\quad\operatorname{cotang}(v-\AstNode)=\frac{\cos i\cos(V-\AstNode)\operatorname{tang}\beta-\sin i\sin(\alpha-V)}{\sin(V-\AstNode)\operatorname{tang}\beta},
\]
\[
\mathrm{II.}\quad\Delta=R\frac{\operatorname{tg}i\sin(V-\AstNode)}{\operatorname{tg}i\sin(\alpha-\AstNode)-\operatorname{tg}\beta},
\]
\[
\mathrm{III.}\quad r=\Delta\frac{\operatorname{tang}\beta}{\sin(v-\AstNode)\sin i},
\]
\noindent [Zur Kontrolle:]
\[
\operatorname{tang}(v-\AstNode)=\frac1{\cos i}\mathbin{.}\frac{\Delta\sin(\alpha-\AstNode)-R\sin(V-\AstNode)}{\Delta\cos(\alpha-\AstNode)-R\cos(V-\AstNode)},
\]
\[
r=\surd\bigl(\Delta\Delta\sec\beta^2+RR-2R\Delta\cos(\alpha-V)\bigr).
\]
\clearpage
\HistoricalHead{233}{R}{WEITERES ZUR BAHNBESTIMMUNG.}\SourceLeaf{238}\HistoricalFoot{XI1.}{30}
\begin{center}
\textls[100]{Beispiele}[\textsuperscript{*})].\par\medskip
I. [erste Beobachtung.]
\end{center}
\noindent{\small [S. 6]}\par
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*}) Diese Beispiele beziehen sich auf \textsc{Piazzis} Beobachtungen der Ceres, vergl. S. 239.]}\endgroup
\[
\begin{array}{r@{\;}c@{\;}l@{\qquad}r@{\;}c@{\;}l}
V&=&282^0\;2'\;28''60&\log R&=&9{,}992\,6317\\
\alpha&=&53\;19\;42''35&\log\operatorname{tg}\beta&=&8{,}725\,0840n\\
\AstNode&=&81\;27\;4''62&\log\operatorname{tg}i&=&9{,}262\,1790
\end{array}
\]
\[
\begin{aligned}
V-\AstNode&=200^0\;35'\;23''98\\
\alpha-\AstNode&=331\;52\;37''73\\
\alpha-V&=131\;17\;13''75
\end{aligned}
\]
\[
\begin{array}{r@{\;}c@{\;}l}
\log\cos i&=&9{,}992\,8560\\
\log\operatorname{cot}(V-\AstNode)&=&0{,}425\,1865\\\cline{2-3}
&&0{,}418\,0426
\end{array}
\]
\[
\begin{array}{r@{\;}c@{\;}l}
\log\sin i&=&9{,}255\,0351\\
\log\sin(\alpha-V)&=&9{,}875\,8782\\
\mathrm{Compl.}\,\mathrm{l[og]}\sin(V-\AstNode)&=&0{,}453\,8546n\\
\mathrm{Compl.}\,\mathrm{l[og]}\operatorname{tang}\beta&=&1{,}274\,9160n\\\cline{2-3}
&&0{,}859\,6839
\end{array}
\]
\[
\begin{array}{r@{\quad}l}
{}[\cos i\mathbin{.}\operatorname{cotang}(V-\AstNode)=]&2{,}618\,4398\\[1ex]
\left[\dfrac{\sin i\mathbin{.}\sin(\alpha-V)}{\sin(V-\AstNode)\mathbin{.}\operatorname{tang}\beta}=\right]&7{,}239\,0833\text{[\textsuperscript{**})]}\\\cline{2-2}
{}[\operatorname{cotang}(v-\AstNode)=-]&4{,}620\,6435\\
{}[\log=]&0{,}664\,7025[n]
\end{array}
\]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) Der richtige Wert ist bei Anwendung 7-stelliger Tafeln $7{,}239\,0883$.]}\endgroup
\[
\begin{array}{r@{\quad}l}
v-\AstNode=&-12^0\;12'\;41''85\\
{}[\AstNode=]&81\;27\;4\;62\\\cline{2-2}
v=&69\;14\;22\;77
\end{array}
\]
\begingroup\small\setlength{\arraycolsep}{1pt}
\[
\begin{array}{r@{\;}l@{\;}r@{\;}l}
\sin(\alpha-\AstNode)=&\text{. . . . . . . . . . . . . . .}\;-0{,}471\,36368&&\\[1ex]
\log\dfrac{\operatorname{tg}\beta}{\operatorname{tg}i}=&9{,}462\,9050n\;\text{. . .}\;\underline{-0{,}290\,33867\text{[\textsuperscript{***})]}}&\log\sin(V-\AstNode)=&9{,}546\,1454n\\
\text{[Differenz }=]&-0{,}181\,02501\;\text{. . . . . . . . . . . . .}&\log=&9{,}257\,7386n\\\cline{4-4}
&&&0{,}288\,4068\\[1ex]
&&[\log R=]&9{,}992\,6317\\\cline{4-4}
&&\log\Delta=&0{,}281\,0385
\end{array}
\]
\endgroup
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{***}) Der genaue Wert ist bei Anwendung 7-stelliger Tafeln $0{,}290\,33873$.]}\endgroup
\clearpage
\HistoricalHead{234}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}\SourceLeaf{239}
\[
\begin{array}{r@{\;}c@{\;}l}
\log\Delta&=&0{,}281\,0385\\
\log\operatorname{tg}\beta&=&8{,}725\,0840n\\
\mathrm{C.}\log\sin i&=&0{,}744\,9649\\
\mathrm{C.}\log\sin(v-\AstNode)&=&0{,}674\,6422n\\\cline{2-3}
\log r&=&0{,}425\,7296
\end{array}
\]
\begin{center}II. [zweite Beobachtung].\end{center}
\noindent{\small [S. 7]}\par
\[
\begin{array}{r@{\;}c@{\;}l@{\qquad}r@{\;}c@{\;}l}
V&=&322^0\;35'\;5''89&\log R&=&9{,}994\,5823\\
\alpha&=&56\;26\;43''70&\log\operatorname{tg}\beta&=&8{,}020\,1510n\\
\AstNode&=&81\;27\;4''62&\log\operatorname{tg}i&=&9{,}262\,1790
\end{array}
\]
\noindent [Die Rechnung ergab]
\[
\begin{array}{r@{\;}l}
{}[v=]&78^0\;26'\;32''49\\
\log\Delta=&0{,}374\,1524\\
\log r=&0{,}419\,1792.
\end{array}
\]
\begin{center}III. [dritte Beobachtung].\end{center}
\noindent{\small [S. 8]}\par
\[
\begin{array}{r@{\;}c@{\;}l@{\qquad}r@{\;}c@{\;}l}
V&=&302^0\;21'\;29''24&\log R&=&9{,}993\,1886\\
\alpha&=&53\;39\;2''62&\log\operatorname{tg}\beta&=&8{,}474\,2601\\
\AstNode&=&81\;27\;4''62&\log\operatorname{tg}i&=&9{,}262\,1790.
\end{array}
\]
\noindent [Die Rechnung ergab]
\[
\begin{array}{r@{\;}l}
{}[v=]&73^0\;48'\;36''17\text{[\textsuperscript{*})]}\\
\log\Delta=&0{,}327\,2519\\
{}[\log r=]&0{,}422\,7241\text{[\textsuperscript{**})]}.
\end{array}
\]
\begingroup\GaussNewcommand{\thefootnote}{}
\footnotetext{[\textsuperscript{*}) Später verbessert in] $35''77$.}
\footnotetext{[\textsuperscript{**}) Die letzten drei Dezimalen später verbessert in] 177.}
\endgroup
\clearpage\endgroup

\clearpage
\begingroup
\HistoricalHead{235}{R}{WEITERES ZUR BAHNBESTIMMUNG.}
\HistoricalFoot{}{30\textsuperscript{*}}
\SourceLeaf{240}
\begin{center}
[2.]
\end{center}
\noindent{\small [S. 9]}
\begin{center}
\textls[100]{Vorschriften,}\\
um aus\\
dreien Längen in der Bahn $v,v',v''$ und\\
den correspondirenden Abständen $r,r',r''$\\
abzuleiten:\\
die Bestimmungsstücke des Kegelschnitts, nemlich\\
\begin{tabular}{ll}
h[alben] Parameter $p$,&Eccentricität $e$,\\
halbe grosse Axe $a$,&Länge des Aphelium $\omega$,\\
h[albe] kleine Axe $b$.&
\end{tabular}
\end{center}
{\small
\[
\operatorname{tg}\omega=
\frac{\dfrac{\sin\frac12(v''-v')\sin\frac12(v''+v')}{r}
+\dfrac{\sin\frac12(v'-v)\sin\frac12(v'+v)}{r''}
-\dfrac{\sin\frac12(v''-v)\sin\frac12(v''+v)}{r'}}
{\dfrac{\sin\frac12(v''-v')\cos\frac12(v''+v')}{r}
+\dfrac{\sin\frac12(v'-v)\cos\frac12(v'+v)}{r''}
-\dfrac{\sin\frac12(v''-v)\cos\frac12(v''+v)}{r'}}.
\]}
\noindent Der Zähler dieses Ausdrucks wird
\[
=2\frac ep\sin\tfrac12(v''-v')\sin\tfrac12(v'-v)\sin\tfrac12(v''-v)\mathbin{.}\sin\omega,
\]
\noindent der Nenner
\[
=2\frac ep\sin\tfrac12(v''-v')\sin\tfrac12(v'-v)\sin\tfrac12(v''-v)\mathbin{.}\cos\omega.
\]

Auch leitet man, durch eine leichte Betrachtung, hieraus folgende zur Rechnung bequemere Formeln ab
\[
2\frac{er'}p\sin\{\omega-\tfrac12(v+v'')\}\sin\tfrac12(v''-v)
=\frac{r'}r-\frac{r'}{r''}=A,
\]
\[
\begin{aligned}
&2\frac{er'}p\cos\{\omega-\tfrac12(v+v'')\}\sin\tfrac12(v''-v)\\
&\qquad=\left(\frac{r'}r-1\right)\operatorname{cotg}\tfrac12(v'-v)
-\left(1-\frac{r'}{r''}\right)\operatorname{cotg}\tfrac12(v''-v')=B,
\end{aligned}
\]
\noindent woraus man also zugleich $\omega$ und $\frac ep$ ableitet. Man kann aus dieser Formel auch zwei andre ähnliche ableiten, indem man $v'$ und $r'$ mit $v''$ und $r''$, oder mit $v$ und $r$ vertauscht.
\clearpage
\HistoricalHead{236}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\SourceLeaf{241}
\noindent{\small [S. 10]}\par\noindent Endlich findet man $p$ entweder durch eine von folgenden Formeln
\[
\frac1p=\frac1r+\frac ep\cos(v-\omega)
=\frac1{r'}+\frac ep\cos(v'-\omega)
=\frac1{r''}+\frac ep\cos(v''-\omega)
\]
\noindent oder unmittelbar durch diese
\[
\frac1p=\frac{\frac1r\sin(v''-v')+\frac1{r''}\sin(v'-v)-\frac1{r'}\sin(v''-v)}
{4\sin\frac12(v'-v)\sin\frac12\sin(v''-v')\sin\frac12(v''-v)}.
\]
\noindent Setzt man $e=\sin\varphi$, so ist $b=\dfrac p{\cos\varphi}\quad a=\dfrac p{\cos\varphi^2}$\textsuperscript{[*)]}.\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In diesen Formeln wurde ein Schreibfehler verbessert.]}\endgroup
\begin{center}\textls[100]{Beispiel.}\end{center}
\[
\begin{array}{rl@{\qquad}rl}
v=&69^0\,14'\,22''77&\log\dfrac1r=&9{,}574\,2704\\[8pt]
v'=&73\;48\;36''17&\log\dfrac1{r'}=&9{,}577\,2579\text{\textsuperscript{[**)]}}\\[8pt]
v''=&78\;26\;32''49&\log\dfrac1{r''}=&9{,}580\,8208
\end{array}
\]
\[
\frac{r'}r=0{,}993\,144\,633\text{\textsuperscript{[**)]}}
\qquad
\frac{r'}{r''}=1{,}008\,237\,624\text{\textsuperscript{[**)]}}
\]
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Nach S. 234 ist $\log\frac1{r'}=9{,}577\,2759$; auch die Werte von $\frac{r'}r$ und $\frac{r'}{r''}$ zeigen Unstimmigkeiten.]}\endgroup
\[
\begin{array}{rl}
\log\left(\dfrac{r'}r-1\right)=&7{,}836\,0307\,n\\[3pt]
\log\operatorname{cotg}\tfrac12(v'-v)=&1{,}398\,9691\\\cline{2-2}
&9{,}234\,9998\,n\\[4pt]
&-0{,}171\,79075\\
&-0{,}203\,66677\\\cline{2-2}
B=&+0{,}031\,87602\\[3pt]
\log B=&8{,}503\,4641\\
\log A=&8{,}178\,7753\,n\\\cline{2-2}
{}[\log\operatorname{cotg}(\omega-\tfrac12(v'+v''))=]&9{,}675\,3112\,n\\[8pt]
\omega-\tfrac12(v+v'')=&-25^0\,20'\,13''58\\
{}[\tfrac12(v+v'')=]&73\;50\;27''63\\\cline{2-2}
\omega=&48^0\,30'\,14''05
\end{array}
\]
\[
\begin{array}{rl}
\log\left(1-\dfrac{r'}{r''}\right)=&7{,}915\,8020\,n\\[3pt]
\log\operatorname{cotg}\tfrac12(v''-v')=&1{,}393\,1182\\\cline{2-2}
&9{,}308\,9202\,n\\[8pt]
\log\tfrac12 B=&8{,}202\,4341\\
\log\cos(\omega-\tfrac12(v+v''))=&9{,}956\,0750\\\cline{2-2}
&8{,}246\,3591\\[3pt]
\log\sin\tfrac12(v''-v)=&8{,}904\,2957\\\cline{2-2}
&9{,}342\,0634\\[3pt]
\log r'=&0{,}422\,7421\\\cline{2-2}
\log\dfrac ep=&8{,}919\,3213
\end{array}
\]
\clearpage
\HistoricalHead{237}{R}{WEITERES ZUR BAHNBESTIMMUNG.}
\SourceLeaf{242}
\noindent{\small [S. 11]}
{\footnotesize\setlength{\arraycolsep}{3pt}
\[
\begin{array}{rlll}
\log\dfrac ep=&8{,}919\,3213&8{,}919\,3213&8{,}919\,3213\\[8pt]
\log\cos M=&9{,}970\,9153&9{,}956\,1861&9{,}937\,7996\quad[M=v-\omega]\\[8pt]\cline{2-4}
&8{,}890\,2366&8{,}875\,5074&8{,}857\,1209\\[8pt]
{}\left[\log\dfrac1r=\right]&9{,}574\,2704&9{,}577\,2579&9{,}580\,8208\\[8pt]\cline{2-4}
{}\left[\log\left(r\mathbin{.}\dfrac ep\cos M\right)=\right]&9{,}315\,9662&9{,}298\,2495&9{,}276\,3001\\[8pt]
{}[\text{Numerus}=]&0{,}206\,9980&0{,}198\,7236&0{,}188\,9297\\[8pt]
{}\left[\log\dfrac rp=\right]&0{,}081\,7066&0{,}078\,7190&0{,}075\,1562\\[8pt]\cline{2-4}
\log\dfrac1p=&9{,}655\,9770&9{,}655\,9769&9{,}655\,9770\\[8pt]
\log\dfrac ep=&8{,}919\,3213&&\\[8pt]\cline{2-2}
\log e=&9{,}263\,3443&\varphi=10^0\,33'\,59''43&\log\cos\varphi=9{,}992\,5724
\end{array}
\]}
\[
\begin{array}{rl}
p\;\text{. . . . .}&0{,}344\,0230\\
b\;\text{. . . . .}&0{,}351\,4506\\
a\;\text{. . . . .}&0{,}358\,8782.
\end{array}
\]
\clearpage
\endgroup

\clearpage
\begingroup
\HistoricalHead{237}{R}{WEITERES ZUR BAHNBESTIMMUNG.}
\begin{center}
[3.]\par\medskip
\textls[100]{Vorschriften,}\\
um aus\\
Eccentricität $=e=\sin\varphi$, und wahrer Anomalie $=M$\\
\textls[100]{abzuleiten}\\
eccentrische Anomalie $=E$, und mittlere Anomalie $=N$
\end{center}
\[
\begin{array}{rl}
\mathrm{I.}&\operatorname{tang}\tfrac12E=\operatorname{tang}\tfrac12M\operatorname{tang}(45^0+\tfrac12\varphi),\\
\mathrm{II.}&N=E+\sin E\sin\varphi.
\end{array}
\]

Ist zugleich der Abstand $r$ bekannt und $a,b,p$, so bedient man sich öfters mit Vortheil folgender Formeln:
\[
\sin E=\sin M\mathbin{.}\frac rb,
\]
\[
\cos E=\frac ra\cos M-e=\frac rp(\cos M-e)=\frac{\cos M-e}{1-e\cos M}.
\]
\noindent{\small [S. 12]}\par\noindent Auch folgende Formeln sind sehr brauchbar:
\[
\begin{array}{rl}
\mathrm{I.}&\operatorname{cotg}\tfrac12(E-M)=\dfrac{\operatorname{cotg}\tfrac12\varphi}{\sin M}-\operatorname{cotg}M,
\end{array}
\]
\clearpage
\HistoricalHead{238}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\SourceLeaf{243}
\[
\begin{array}{rl}
\mathrm{II.}&\operatorname{cotg}\tfrac12(E'-E)=\dfrac{\operatorname{cotg}\tfrac12(M'-M)}{\cos\varphi}
-\dfrac{\operatorname{tang}\varphi\cos\tfrac12(M'+M)}{\sin\tfrac12(M'-M)},\\[6pt]
\mathrm{III.}&\sin(E'-E)=\dfrac{rr'}{ab}\sin(M'-M)\mathbin{.}\{-N'+N+E'-E\}.
\end{array}
\]
\begin{center}\textls[100]{Beispiele.}\end{center}
\noindent I.
\[
\begin{array}{rl}
v=&69^0\,14'\,22''77\\
\omega=&48\;30\;14''05\\\cline{1-2}
M=&20^0\,44'\,8''72\\[4pt]
\tfrac12M=&10\;22\;4''36\\
\log\operatorname{tg}\tfrac12M=&9{,}262\,3440\\
\log\operatorname{tg}(45^0+\tfrac12\varphi)=&0{,}080\,5506\\\cline{1-2}
{}[\log\operatorname{tg}\tfrac12E]=&9{,}342\,8946\\
\tfrac12E=&12^0\,25'\,13''763\\
E=&24\;50\;27''526\\
&+\;4\;24\;59''978\\\cline{2-2}
N=&29^0\,15'\,27''50
\end{array}
\]
\[
\begin{array}{rl}
\varphi=&10^0\,33'\,59''43\\
45^0+\tfrac12\varphi=&50\;16\;59''715\\[6pt]
\log\sin E=&9{,}623\,3539\\
\log\sin\varphi=&9{,}263\,3443\\\cline{1-2}
&8{,}886\,6982\\
\log1''=&4{,}685\,5749\\\cline{1-2}
&4{,}201\,1233
\end{array}
\]
\[
15\,899''978=4^0\,24'\,59''978\text{\textsuperscript{[*)]}}
\]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Dieser Wert beruht auf einem Versehen; er sollte lauten: $15\,889''978=4^0\,24'\,49''978$. Er wurde nicht verbessert, weil damit das Beispiel in der folgenden Nr. [4.] gerechnet worden ist.]}\endgroup
\begin{center}Contrôle\end{center}
\[
\begin{array}{rl}
\log\sin M=&9{,}549\,0749\\
\log r=&0{,}425\,7296\\
\mathrm{C.}\log b=&9{,}648\,5494\\\cline{1-2}
{}[\log\sin E=]&9{,}623\,3539
\end{array}
\]
\noindent II.
\[
\begin{array}{rl@{\qquad}l@{\qquad}rl}
v=&73^0\,48'\,36''17&&E=&30^0\,14'\,45''012\\
\omega=&48\;30\;14''05&\text{[die Rechnung ergab]}&N=&35^0\,32'\,17''47\\\cline{1-2}
M=&25^0\,18'\,22''12&&&
\end{array}
\]
\noindent{\small [S. 13]}\par
\noindent III.
\[
\begin{array}{rl@{\qquad}l@{\qquad}rl}
v=&78^0\,26'\,32''49&&E=&35^0\,40'\,56''998\\
\omega=&48\;30\;14''05&\text{[die Rechnung ergab]}&N=&41^0\,48'\,39''71\\\cline{1-2}
M=&29^0\,56'\,18''44.&&&
\end{array}
\]
\begin{center}
[4.]\par\medskip
\textls[100]{Vorschrift}\\
zur Bestimmung der Zeit, in welcher eine gegebne mittlere Bewegung geschieht.
\end{center}
\noindent\hspace*{\parindent}Diese erhält man in Tagen, wenn man die mittlere Bewegung mit $a^{3/2}$ multiplicirt, und das Product mit der tägl[ichen] mittlern Bewegung der Sonne dividirt. Diese ist $3548''19223$, $\log=3{,}550\,0071$.
\clearpage
\HistoricalHead{239}{R}{WEITERES ZUR BAHNBESTIMMUNG.}
\SourceLeaf{244}
\begin{center}\textls[100]{Beispiele.}\end{center}
\[
\begin{array}{rl}
N=&29^0\,15'\,27''50\\
N'=&35\;32\;17''47\\
N''=&41\;48\;39''71
\end{array}
\qquad
\begin{array}{rl}
N'-N=&6^0\,16'\,49''97=22\,609''97\\
N''-N'=&6\;16\;22''24=22\,582''24
\end{array}
\]
\[
\begin{array}{rl}
\log a=&0{,}358\,8782\\
{}[\tfrac32\log a=&0{,}538\,3173]\\
{}[\mathrm{C.}\log3548''\;\text{. . .}=]&6{,}449\,9929\\\cline{1-2}
&6{,}988\,3102
\end{array}
\]
\[
\begin{array}{rl@{\qquad}rl}
\log(N'-N)=&4{,}354\,3000&\log(N''-N')=&4{,}353\,7670\\
&6{,}988\,3102&&6{,}988\,3102\\\cline{2-2}\cline{4-4}
&1{,}342\,6102&&1{,}342\,0772\\[4pt]
&22^{\mathrm d}\,009\,5025&&21^{\mathrm d}\,982\,505
\end{array}
\]
\begin{center}[5.]\end{center}
\noindent{\small [S. 14]}\par
\noindent\hspace*{\parindent}Hätte man in obigen Beispielen $\log\operatorname{tg}i=9{,}267\,1790$. vorausgesetzt, so würde man folgende Resultate erhalten haben:
\[
\begin{array}{rl}
v-\AstNode=&12^0\;0'\,17''22\\
v=&69\;26\;47''40\\
\log\Delta=&0{,}273\,1377\\
\log r=&0{,}420\,3009
\end{array}
\]
\noindent\hspace*{\parindent}[Hier bricht die Aufzeichnung ab.]
\begin{center}[6.]\end{center}
\noindent{\small [S. 16]}\par
\noindent\hspace*{\parindent}Sämmtliche vorstehende Beispiele beziehen sich auf den neuen von \textsc{Piazzi} im Anfang dieses Jahrs zu Palermo entdeckten Planeten, und zwar auf folgende drei Beobachtungen
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{ll@{\quad}ll@{\quad}lll}
\text{Jan.}&2{,}360\,4699&\text{Länge}&53^0\,19'\,44''3&\text{Breite}&3^0\;2'\,24''9&\text{südlich}\\
&22{,}305\,8067&&53\;39\;1''8&&1\;42\;28''1&\\
&42{,}258\,3125&&56\;26\;40''0&&0\;36\;2''9.&
\end{array}
\]}

Die kleinen Abweichungen in obigen Annahmen [von den \textsc{Piazzi}schen Zahlen] rühren von den wegen Aberration und Präcession der Nachtgleichen
\clearpage
\HistoricalHead{240}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\SourceLeaf{245}
\noindent angebrachten Verbesserungen her. Zur Berechnung der Aberration sind folgende scheinbare tägliche Bewegungen gebraucht worden:
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{llrlr}
1^{\text{te}}\text{ Beobachtung}&\text{B[ewegung] in der Länge}&-179''85&\text{in d[er] Breite}&-256''1\\
2^{\text{te}}&&+279''2&&-216''95\\
3^{\text{te}}&&+687''5667&&-177''0667.
\end{array}
\]}
\begin{center}[7.]\end{center}
\noindent\hspace*{\parindent}Durch Interpolation [aus den mit drei verschiedenen Hypothesen über $i$ und $\AstNode$ gefundenen Resultaten] fand man sodann folgende Elemente, welche die beiden äussern Beob[achtungen] genau, die mittl[ere] mit $+1''84$ Fehler in d[er] Länge u[nd] $-2''36$ in d[er] Breite darstellen\textsuperscript{[*)]}.\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. Werke VI, S. 200.]}\endgroup
\par\medskip\noindent{\small [S. 17]}
\[
\begin{array}{rl}
\text{Neigung der Bahn}&10^0\,32'\,19''\\
\AstNode&81\;8\;50\\
\omega&330\;14\;33\\
e=&0{,}083\,28356
\end{array}
\]
\[
\begin{array}{rl}
\text{Grösste Aequ. C[entri]}=&9^0\,32'\,57''\\
\log a=&0{,}438\,1058\\
\text{temp. rev.}=&4^a\,54\,107\\
\text{mot. diurnus}=&781''355
\end{array}
\]
\[
\text{long. med. Jan.}\;2{,}360\,4699\;\text{. . .}\;78^0\,25'\,13''.
\]
\begin{center}\rule{.25\linewidth}{.3pt}\end{center}
\clearpage
\endgroup

\clearpage
\begingroup
\NoSourceHead
\HistoricalFoot{XI1.}{31}
\SourceLeaf{246}
\begin{center}
[III.]\par\medskip
{\large [ZUR BAHNBESTIMMUNG DER CERES.]}\par\medskip
\rule{.44\linewidth}{.3pt}\\
{\small [Aus Scheda Ah, S. 1—8, 10—13.]}\\
\rule{.44\linewidth}{.3pt}
\end{center}
\noindent{\small [S. 1]}\par
\begingroup\raggedright\noindent\hspace*{\parindent}\textls[100]{Berechnung der Bahn des neuen von \textsc{Piazzi} entdeckten Planeten aus folgenden drei, von den Wirkungen der Aberration, Präcession der Nachtgleichen und den wahrscheinlichsten Beobachtungsfehlern bereits befreieten Beobachtungen.}\par\endgroup
\begin{center}
\textls[100]{[Ableitung der III. Elemente nach der zweiten Verbesserungsmethode.]}
\end{center}
{\footnotesize\setlength{\arraycolsep}{2.5pt}
\[
\begin{array}{rlllll}
&\left[\begin{gathered}\text{Mittlere}\\\text{Sonnenzeit}\end{gathered}\right]
&\left[\begin{gathered}\text{Geocentri-}\\\text{sche Länge}\end{gathered}\right]
&\left[\begin{gathered}\text{Geocentrische}\\\text{Breite, südlich}\end{gathered}\right]
&\left[\begin{gathered}\text{Länge d. Sonne}\\+20''\text{ Aberration}\end{gathered}\right]
&\left[\begin{gathered}\text{Log. Abstand der}\\\text{Sonne von d. Erde}\end{gathered}\right]\\[3pt]
\text{Januar}&1{,}363\,4005&53^0\,22'\,59''9&3^0\;6'\,40''8&281^0\;1'\,30''90&9{,}992\,6156\\
&21{,}308\,3647&53\;34\;21''9&1\;46\;7''0&301\;20\;37''55&9{,}993\,1434\\
&42{,}258\,3125&56\;26\;37''9&0\;35\;56''5&322\;35\;5''76&9{,}994\,5823.
\end{array}
\]}
\noindent\hspace*{\parindent}\textbf{Erste Hypothese.}\quad Ort des $\AstNode=81^0\,2'\,35''$; $i=10^0\,36'\,30''$\textsuperscript{[*)]}.\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Diese Werte entsprechen den II. Elementen; vgl. Werke VI, S. 200.]}\endgroup
\par\medskip
\noindent\hspace*{\parindent}\textbf{Berechnung der ersten Beobachtung.}
\par\medskip\noindent [Formeln:
\[
\frac R\Delta=\frac{\sin(\alpha-\AstNode)-\frac\theta g}{\sin(V-\AstNode)},
\]
\[
\frac r\Delta=\surd\left(1+\theta\theta+\frac{RR}{\Delta\Delta}-2\frac R\Delta\cos(V-\alpha)\right),
\]
\[
\operatorname{tang}(v-\AstNode)=\frac{\frac\theta{\sin i}\operatorname{tang}(V-\AstNode)}
{\frac\theta g-\frac{\sin(\alpha-V)}{\cos(V-\AstNode)}},
\]
\begin{center}\textbf{Zur Probe:}\end{center}
\[
\sin(v-\AstNode)=\frac\Delta r\mathbin{.}\frac\theta{\sin i}],
\]
\clearpage
\HistoricalHead{242}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\SourceLeaf{247}
\[
\begin{array}{rl}
V-\alpha=&227^0\,38'\,31''00\\
V-\AstNode=&199\;58\;55''90\\
\alpha-\AstNode=&-27\;39\;35''10,
\end{array}
\]
\[
\begin{array}{rl}
\log\theta=&8{,}735\,2511\,[n]\\
\log g=&9{,}272\,5272\\\cline{2-2}
{}\left[\log\dfrac\theta g=\right]&9{,}462\,7239\,[n]
\end{array}
\]
\[
\begin{array}{rl}
\sin(\alpha-\AstNode)=[-]&0{,}464\,21995\\
{}\left[\dfrac\theta g=-\right]&0{,}290\,21772\\\cline{2-2}
{}[\text{Differenz}=-]&0{,}174\,00223
\end{array}
\]
\[
\begin{array}{rl}
{}\left[\log\left(\sin(\alpha-\AstNode)-\dfrac\theta g\right)=\right]&9{,}240\,5548\,[n]\\[3pt]
{}[\log\sin(V-\AstNode)=]&9{,}533\,6807\,[n]\\\cline{2-2}
{}\left[\log\dfrac R\Delta=\right]&9{,}706\,8741\\[3pt]
{}[\log R=]&9{,}992\,6156\\\cline{2-2}
{}[\log\Delta=]&0{,}285\,7415
\end{array}
\]
\noindent\rule{\linewidth}{.3pt}
\[
\begin{array}{rl}
{}\left[\log2\dfrac R\Delta=\right]&0{,}007\,9041\\[3pt]
{}[\log\cos(\alpha-V)=]&9{,}828\,5063\,[n]\\\cline{2-2}
{}[\text{Summe}=]&9{,}836\,4104\,[n]
\end{array}
\]
\[
\begin{array}{rl}
{}[1+\theta\theta=]&1{,}002\,95462\\[8pt]
{}\left[\dfrac{RR}{\Delta\Delta}=\right]&0{,}259\,26756\\[8pt]
{}\left[-2\dfrac R\Delta\cos(\alpha-V)=\right]&0{,}686\,13635\\[8pt]\cline{2-2}
{}\left[\dfrac{rr}{\Delta\Delta}=\right]&1{,}948\,35853\\[8pt]
{}\left[\log\dfrac{rr}{\Delta\Delta}=\right]&0{,}289\,6688\\[8pt]
{}\left[\log\dfrac r\Delta=\right]&0{,}144\,8344\\[8pt]
{}[\log\Delta=]&0{,}285\,7415\\[8pt]\cline{2-2}
\log r=&0{,}430\,5759
\end{array}
\]
\noindent\rule{\linewidth}{.3pt}
\[
\begin{array}{rl}
\sin(\alpha-V)\;\text{. . . .}&9{,}868\,6143\\
\cos(V-\AstNode)\;\text{. . . .}&9{,}973\,0349\,[n]\\\cline{2-2}
{}\left[-\dfrac{\sin(\alpha-V)}{\cos(V-\AstNode)}\;\text{. . . .}\right]&9{,}895\,5794\\[3pt]
{}[\text{Numerus}=]&0{,}786\,28393\\[3pt]
{}\left[\dfrac\theta g=-\right]&0{,}290\,21772\\\cline{2-2}
{}\left[\dfrac\theta g-\dfrac{\sin(\alpha-V)}{\cos(V-\AstNode)}=\right]&0{,}496\,06621
\end{array}
\]
\[
\begin{array}{rl}
\operatorname{tang}(V-\AstNode)\;\text{. . . .}&9{,}560\,6458\\[3pt]
{}\left[\mathrm{C.}\log\left(\dfrac\theta g-\dfrac{\sin(\alpha-V)}{\cos(V-\AstNode)}\right)=\right]&0{,}304\,4603\\[3pt]
{}\left[\dfrac\theta{\sin i}\;\text{. . . .}\right]&9{,}470\,2108\,[n]\\\cline{2-2}
{}[\operatorname{tg}(v-\AstNode)\;\text{. . . .}]&9{,}335\,3169\,[n]\\[3pt]
{}[\cos(v-\AstNode)\;\text{. . . .}]&9{,}990\,0595\\\cline{2-2}
{}[\sin(v-\AstNode)\;\text{. . . .}]&9{,}325\,3764\,[n]\\[5pt]
{}[v-\AstNode=-]&12^0\,12'\,43''76\\
{}[\AstNode=]&81\;2\;35''00\\\cline{2-2}
v=&68\;49\;51''24.
\end{array}
\]
\clearpage
\HistoricalHead{243}{R}{ZUR BAHNBESTIMMUNG DER CERES.}
\SourceLeaf{248}
\noindent\hspace*{\parindent}\textbf{[Zur Probe:]}
\[
\begin{array}{rl}
{}\left[\dfrac\theta{\sin i}\;\text{. . . .}\right]&9{,}470\,2108\,[n]\\[3pt]
{}\left[\dfrac r\Delta\;\text{. . . .}\right]&0{,}144\,8344\\\cline{2-2}
{}[\sin(v-\AstNode)\;\text{. . . .}]&9{,}325\,3764\,[n].
\end{array}
\]
\noindent\hspace*{\parindent}\textbf{Zweite Beobachtung.}
\[
\begin{array}{rl}
V-\alpha=&247^0\,46'\,15''65\\
V-\AstNode=&220\;18\;2''55\\
\alpha-\AstNode=&-27\;28\;13''10
\end{array}
\quad\text{[Die Rechnung ergab:]}\quad
\begin{array}{rl}
{}[\log\Delta=]&0{,}331\,9954\\
{}[v=]&73^0\,19'\,11''47\\
\log r=&0{,}428\,2441.
\end{array}
\]
\noindent{\small [S. 2]}\par
\noindent\hspace*{\parindent}\textbf{Dritte Beobachtung.}
\[
\begin{array}{rl}
V-\alpha=&266^0\;8'\,27''86\\
V-\AstNode=&241\;32\;30''76\\
\AstNode-\alpha=&24\;35\;57''10
\end{array}
\quad\text{[Die Rechnung ergab:]}\quad
\begin{array}{rl}
{}[\log\Delta=]&0{,}381\,8140\\
{}[v=]&78^0\,5'\,59''16\\
\log r=&0{,}425\,5949.
\end{array}
\]
\begin{center}\rule{.20\linewidth}{.3pt}\end{center}
\clearpage
\endgroup

\clearpage
\begingroup
\HistoricalHead{243}{R}{ZUR BAHNBESTIMMUNG DER CERES.}
\HistoricalFoot{}{31\textsuperscript{*}}
\noindent{\small [S. 2 u. 10]}
\begin{center}\textls[100]{Berechnung der Bahn aus den beiden äussern Beobachtungen.}\end{center}
{\footnotesize\setlength{\arraycolsep}{2pt}
\[
\begin{array}{l|l|l|l|l}
\hline
\left[\begin{gathered}\text{Mittlere}\\\text{Sonnenzeit}\end{gathered}\right]&[v]&[\log r]&[2\log r]&[rr]\\\hline
\text{[Januar] }1{,}363\,4005&68^0\,49'\,51''24&0{,}430\,5759&0{,}861\,1518&7{,}263\,598\,333\\
42{,}258\,3125&78\;5\;59''16\textsuperscript{[*)]}&0{,}425\,5949&0{,}851\,1898&7{,}098\,880\,645\\\hline
{}[t''-t=]40{,}894\,9120&[v''-v=]9^0\,16'\,7''92&\multicolumn{3}{l}{[\frac12(rr+r''r''=]7{,}181\,239\,489}
\end{array}
\]}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In der Handschrift steht infolge eines Schreibfehlers: $78^0\,5'\,19''16$; \textsc{Gauss} hat zunächst die Rechnung mit diesem irrtümlichen Wert durchgeführt; die richtige Rechnung steht auf S. 10 ff. der Scheda. Nach der letztern wurden alle Zahlen verbessert.]}\endgroup
\[
\begin{array}{rl}
{}[=]&33\,367''92\\[3pt]
{}[\frac12(v''-v)=]&4^0\,38'\,3''96\\[3pt]
{}[\frac14(v''-v)=]&2\;19\;1''98.
\end{array}
\]
\noindent [Formeln:
\[
\surd p=\tfrac12(rr+r''r'')\frac{v''-v}{U''-U},
\]
\[
p\text{ genauer}=\left(\tfrac12(rr+r''r'')\frac{v''-v}{U''-U}\right)^2
\mathbin{.}\mathord{{}^{3}\!\surd}\left(\frac{2\mathfrak R\mathfrak R}{rr+r''r''}\right)^4,
\]
\[
\frac1{\mathfrak R}=\frac12\left(\frac1r+\frac1{r''}\right)
+\left(\frac12\left(\frac1r+\frac1{r''}\right)-\frac1p\right)
\frac{2\sin\frac14(v''-v)^2}{\cos\frac12(v''-v)},
\]
\clearpage
\HistoricalHead{244}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\SourceLeaf{249}
\[
\frac ep\sin\left(\tfrac12(v''+v)-\omega\right)
=\frac{\frac12\left(\frac1{r''}-\frac1r\right)}{\sin\frac12(v''-v)},
\]
\[
\frac ep\cos\left(\tfrac12(v''+v)-\omega\right)
=\frac{\frac1p-\frac12\left(\frac1{r''}-\frac1r\right)}{\cos\frac12(v''-v)},
\]
\[
b=\frac p{\cos\varphi},\qquad a=\frac p{\cos\varphi^2},
\]
\[
\text{mot. diurn. med.}=\frac{\text{mot. diurn. }\odot\text{ med.}}{a^{\frac32}},
\]
\[
M=v-\omega,\qquad M''=v''-\omega,
\]
\[
\begin{aligned}
\tfrac12(E-M)&=\operatorname{arc}\sin\left\{\sin M\sin\tfrac12\varphi\mathbin{.}\surd\frac rp\right\}\\[4pt]
\tfrac12(E''-M'')&=\operatorname{arc}\sin\left\{\sin M''\sin\tfrac12\varphi\mathbin{.}\surd\frac{r''}p\right\}
\end{aligned}
\]
\begin{center}zur Probe\end{center}
\[
\begin{aligned}
\operatorname{tg}\tfrac12E&=\operatorname{tg}\tfrac12M\;\operatorname{tg}(\tfrac12\varphi+45^0),\\
\operatorname{tg}\tfrac12E''&=\operatorname{tg}\tfrac12M''\;\operatorname{tg}(\tfrac12\varphi+45^0),
\end{aligned}
\]
\[
N-E=\sin\varphi\sin M\mathbin{.}\frac rb,\qquad
N''-E''=\sin\varphi\sin M''\mathbin{.}\frac{r''}b,
\]
\[
t''-t=\frac{N''-N}{\text{mot. diurn. med.}}.]
\]
\[
\begin{array}{rl}
{}[t''-t\;\text{. . .}]&1{,}611\,6693\\[3pt]
{}[\text{mot. med. }\odot\text{ diurn.}]&3{,}550\,0071\\\cline{2-2}
{}[U''-U\;\text{. . .}]&5{,}161\,6764\\[3pt]
{}[v''-v\;\text{. . .}]&4{,}523\,3292\\\cline{2-2}
{}\left[\dfrac{U''-U}{v''-v}\;\text{. . .}\right]&0{,}638\,3472
\end{array}
\]
\[
\begin{array}{rl}
{}[\frac12(rr+r''r'')\;\text{. . .}]&0{,}856\,1994\\[3pt]
{}\left[\dfrac{U''-U}{v''-v}\;\text{. . .}\right]&0{,}638\,3472\\\cline{2-2}
{}[(\surd p)\;\text{. . .}]&0{,}217\,8522\\[3pt]
{}[(p)\;\text{. . .}]&0{,}435\,7044\\[3pt]
{}\left[\mathord{{}^{3}\!\surd}\left(\dfrac{2\mathfrak R\mathfrak R}{rr+r''r''}\right)^4\;\text{. . .}\right]&-1223\textsuperscript{[*)]}\\\cline{2-2}
\text{Parameter }[p\;\text{. . .}]&0{,}435\,5821
\end{array}
\]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Dieser Wert folgt aus der untenstehenden letzten Annäherung zur Bestimmung von $p$; auch in der Handschrift ist nur diese, nicht auch die vorhergehenden Annäherungen, aufgezeichnet; der zuerst gefundene Näherungswert von $p$ ist mit $(p)$ bezeichnet.]}\endgroup
\noindent\rule{\linewidth}{.3pt}
\[
\begin{array}{rlll}
{}\left[\dfrac1r\;\text{. . .}\right]&9{,}569\,4241&[=]&0{,}371\,042\,906\\[8pt]
{}\left[\dfrac1{r''}\;\text{. . .}\right]&9{,}574\,4051&[=]&0{,}375\,322\,931\\[8pt]\cline{4-4}
\multicolumn{3}{r}{\left[\dfrac12\left(\dfrac1r+\dfrac1{r''}\right)=\right]}&0{,}373\,182\,9185\\[8pt]
\multicolumn{3}{r}{\left[\dfrac1p=\right]}&0{,}366\,790\,339
\end{array}
\]
\[
\begin{array}{rl}
{}[2\sin\frac14(v''-v)^2\;\text{. . .}]&7{,}514\,4812\\[3pt]
{}[\cos\frac12(v''-v)\;\text{. . .}]&9{,}998\,5777\\\cline{2-2}
{}[\text{Diff.}]&7{,}515\,9035
\end{array}
\]
\[
\begin{array}{rl}
{}\left[\dfrac12\left(\dfrac1r+\dfrac1{r''}\right)-\dfrac1p\;\text{. . .}\right]&7{,}805\,6761\\[8pt]
{}\left[\dfrac{2\sin\frac14(v''-v)^2}{\cos\frac12(v''-v)}\;\text{. . .}\right]&7{,}515\,9035\\[8pt]\cline{2-2}
{}[\text{Summe }\ast]&5{,}321\,58
\end{array}
\]
\[
\begin{array}{rl}
{}\left[\dfrac12\left(\dfrac1r+\dfrac1{r''}\right)=\right]&0{,}373\,182\,918\\[8pt]
{}[\ast=]&20\,969\\[8pt]\cline{2-2}
{}\left[\dfrac1{\mathfrak R}=\right]&0{,}373\,203\,887\\[8pt]
{}\left[\dfrac1{\mathfrak R}\;\text{. . .}\right]&9{,}571\,94614
\end{array}
\]
\[
\begin{array}{rl}
{}[\mathfrak R\;\text{. . .}]&0{,}428\,05386\\[8pt]
{}[\mathfrak R\mathfrak R\;\text{. . .}]&0{,}856\,1077\\[8pt]
{}[\frac12(rr+r''r'')\;\text{. . .}&0{,}856\,1]994\\[8pt]
{}\left[\dfrac12\dfrac{rr+r''r''}{\mathfrak R\mathfrak R}\;\text{. . .}\right.&0{,}000\,0\big]917\\[8pt]
{}\left[\mathord{{}^{3}\!\surd}\left(\dfrac12\dfrac{rr+r''r''}{\mathfrak R\mathfrak R}\right)\;\text{. . .}\right.&0{,}000\,0\big]306\\[8pt]\cline{2-2}
{}\left[\mathord{{}^{3}\!\surd}\left(\dfrac12\dfrac{rr+r''r''}{\mathfrak R\mathfrak R}\right)^4\;\text{. . .}\right.&0{,}000\,1223\big]
\end{array}
\]
\clearpage
\HistoricalHead{245}{R}{ZUR BAHNBESTIMMUNG DER CERES.}
\SourceLeaf{250}
\[
\begin{array}{rl}
{}\left[\dfrac12\left(\dfrac1{r''}-\dfrac1r\right)=\right]&0{,}002\,140\,0125\\[3pt]
{}[\text{. . .}]&7{,}330\,4163\\[3pt]
{}[\sin\frac12(v''-v)\;\text{. . .}]&8{,}907\,4003\\\cline{2-2}
{}[\frac ep\sin(\frac12(v''+v)-\omega)\;\text{. . .}]&8{,}423\,0160
\end{array}
\]
\[
\begin{array}{rl}
{}[\frac12(\frac1{r''}+\frac1r)-\frac1p=&0{,}00]6\,392\,5795\\[8pt]
{}[\text{. . .}]&7{,}805\,6761\\[8pt]
{}[\cos\frac12(v''-v)\;\text{. . .}]&9{,}998\,5777\\[8pt]\cline{2-2}
\frac ep\cos(\frac12(v''+v)-\omega)\;\text{. . .}&7{,}807\,0984\,[n]\\[8pt]
\frac ep\sin(\frac12(v''+v)-\omega)\;\text{. . .}&8{,}423\,0160\\[8pt]\cline{2-2}
{}[\operatorname{cotang}(\frac12(v''+v)-\omega)\;\text{. . .}]&9{,}384\,0824\,[n]
\end{array}
\]
\[
\begin{array}{rl}
{}[\frac12(v''+v)-\omega)=]&103^0\,36'\,43''53\\[3pt]
{}[\frac12(v''+v)=]&73\;27\;55''20\\\cline{2-2}
{}[\omega=]&329\;51\;11''67\\[5pt]
{}[\frac12(v''+v)-\omega=]&103^0\,36'\,43''53\\[3pt]
{}[\frac12(v''-v)=]&4\;38\;3''96\\\cline{2-2}
{}[M=v-\omega]&98\;58\;39''57\\[3pt]
{}[M''=v''-\omega]&108\;14\;47''49
\end{array}
\]
\[
\begin{array}{rl}
{}[\sin(\frac12(v''+v)-\omega)\;\text{. . .}]&9{,}987\,6267\\\cline{2-2}
{}[\frac ep\;\text{. . .}]&8{,}435\,3893\\[3pt]
{}[p\;\text{. . .}&0{,}]435\,5821\\\cline{2-2}
{}[e=\sin\varphi\;\text{. . .}]&8{,}870\,9714\\[3pt]
{}[\frac12\sin\varphi\;\text{. . .}]&8{,}569\,9414\\[3pt]
{}[\cos\frac12\varphi\;\text{. . .}]&9{,}999\,6997\\\cline{2-2}
\log\sin\frac12\varphi=&8{,}570\,2417\textsuperscript{[*)]}
\end{array}
\]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Anscheinend nach der Formel $\sin\dfrac12\varphi=\dfrac12\dfrac{\sin\varphi}{\cos\frac12\varphi}$ gerechnet.]}\endgroup
\[
\varphi=4^0\,15'\,39''00\qquad\qquad\tfrac12\varphi=2\;7\;49''50
\]
\[
\begin{array}{rl}
p\;\text{. . .}&0{,}435\,5821\\
b\;\text{. . .}&0{,}436\,7841\\
a\;\text{. . .}&0{,}437\,9861\\
{}[\surd a\;\text{. . .}]&0{,}218\,9930\\
{}[a^{3/2}\;\text{. . .}]&0{,}656\,9791\\
{}[\text{mot. diurn. }\odot\text{ med. }&3{,}]550\,0071\\\cline{2-2}
{}[\text{mot. diurn. med.}]&2{,}893\,0279
\end{array}
\]
\noindent\rule{\linewidth}{.3pt}
\par\noindent{\small [S. 3 u. 10]}
\[
\begin{array}{rl}
{}[\sin M\;\text{. . .}]&9{,}994\,6467\\
{}[\sin\frac12\varphi\;\text{. . .}]&8{,}570\,2417\\\cline{2-2}
{}[\text{Summe}]&8{,}564\,8884\\[3pt]
{}[\surd\frac rp\;\text{. . .}]&-25\,031\\\cline{2-2}
{}[\sin\frac12(E-M)=]&8{,}562\,3853\\[3pt]
{}[\frac12(E-M)=&2^0\,5'\,31''94
\end{array}
\]
\[
\begin{array}{rl}
{}[\sin M''\;\text{. . .}]&9{,}977\,5947\\
{}[\sin\frac12\varphi\;\text{. . .}]&8{,}570\,2417\\\cline{2-2}
{}[\text{Summe}]&8{,}547\,8364\\[3pt]
{}[\surd\frac{r''}p\;\text{. . .}]&-49\,936\\\cline{2-2}
{}[\sin\frac12(E''-M'')]\;\text{. . .}&8{,}542\,8428\\[3pt]
{}[\frac12(E''-M'')=]&2^0\,0'\,0''39
\end{array}
\]
\begin{center}[Zur Probe von $E$ und $E''$]\end{center}
\[
\begin{array}{rl}
{}[\frac12M=]&49^0\,29'\,19''785\\[3pt]
{}[\operatorname{tang}(\frac12\varphi+45^0)\;\text{. . .}]&0{,}032\,3264\\[3pt]
{}[\operatorname{tang}\frac12M\;\text{. . .}]&0{,}068\,3297\\\cline{2-2}
{}[\operatorname{tang}\frac12E\;\text{. . .}]&0{,}100\,6561\\[5pt]
{}[\frac12M''=]&54^0\,7'\,23''745\\[3pt]
{}[\operatorname{tang}(\frac12\varphi+45^0)\;\text{. . .}]&0{,}032\,3264\\[3pt]
{}[\operatorname{tang}\frac12M''\;\text{. . .}]&0{,}140\,7051\\\cline{2-2}
{}[\operatorname{tang}\frac12E''\;\text{. . .}]&0{,}173\,0315
\end{array}
\]
\clearpage
\HistoricalHead{246}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\SourceLeaf{251}
\[
\begin{array}{rl}
{}[\sin M\;\text{. . .}]&9{,}994\,6467\\
{}[r\;\text{. . .}]&0{,}430\,5759\\\cline{2-2}
{}[r\sin M\;\text{. . .}]&0{,}425\,2226\\
{}[b\;\text{. . .}]&0{,}436\,7841\\\cline{2-2}
{}[\text{Diff.}]&9{,}988\,4385\\
{}[\sin\varphi\text{ (in Sek.) . . .}]&4{,}185\,3965\\\cline{2-2}
{}[N-E\;\text{. . .}]&4{,}173\,8350\\
=&14\,922''27
\end{array}
\]
\[
\begin{array}{rl}
{}[\sin M'']&9{,}977\,5947\\
{}[r'']&0{,}425\,5949\\\cline{2-2}
{}[r''\sin M''\;\text{. . .}]&0{,}403\,1896\\
{}[b\;\text{. . .}]&0{,}436\,7841\\\cline{2-2}
{}[\text{Diff. . . .}]&9{,}966\,4055\\
\text{. . .}&4{,}185\,3965\\\cline{2-2}
{}[N''-E''\;\text{. . .}]&4{,}151\,8020\\
=&14\,184''11
\end{array}
\]
\[
\begin{array}{rl}
{}[E=]&103^0\;9'\,43''45\\
{}[N-E=]&4\;8\;42''27\\\cline{2-2}
{}[N=]&107\;18\;25''72\\[5pt]
{}[E''=]&112^0\,14'\,48''27\\
{}[N''-E''=]&3\;56\;24''11\\\cline{2-2}
{}[N''=]&116\;11\;12''38\\
{}[N=]&107\;18\;25''72\\\cline{2-2}
{}[N''-N=]&8\;52\;46''66\\
=&31\,966''66
\end{array}
\]
\[
\begin{array}{rl}
{}[N''-N\;\text{. . .}]&4{,}504\,6973\\
{}[\text{mot. diurn. med. . . .}]&2{,}893\,0280\\\cline{2-2}
{}[T=t''-t\;\text{. . .}]&1{,}611\,6693.
\end{array}
\]
\noindent\hspace*{\parindent}[Die berechnete Zwischenzeit $T$ stimmt mit der beobachteten überein; die Rechnung braucht also nicht mit einem verbesserten Werte von $p$ wiederholt zu werden und die gefundenen Elemente genügen den beiden äussern Beobachtungen genau.]
\begin{center}\rule{.20\linewidth}{.3pt}\end{center}
\clearpage
\endgroup

\clearpage
\begingroup
\HistoricalHead{246}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\begin{center}\textls[100]{Berechnung der mittlern Beobachtung.}\end{center}
\noindent{\small [S. 3 u. 11]}
\[
\begin{array}{rl}
{}[\frac12(t''+t)=\text{Januar}]&21{,}810\,8565\\[3pt]
{}[t'=]&21{,}308\,3647\\\cline{2-2}
{}[\frac12(t''+t)-t'=]&0{,}502\,4918\\[3pt]
{}[\text{. . .}]&9{,}701\,1290\\[3pt]
{}[\text{mot. diurn. med. . . .}]&2{,}893\,0280\\\cline{2-2}
{}[\frac12(N''+N)-N'\;\text{. . .}]&2{,}594\,1570\\[3pt]
=&392''79.
\end{array}
\]
\[
\begin{array}{rl}
{}[\frac12(N''+N)=]&111^0\,44'\,49''05\\
-&6\;32''79\\\cline{2-2}
{}[N'=]&111\;38\;16''26
\end{array}
\]
\noindent\hspace*{\parindent}[Nach den Formeln:
\[
\begin{aligned}
E'&=N'-e\sin E',\\
r'&=a(1+e\cos E'),\\
\sin\tfrac12(E'-M')&=\sin E'\sin\tfrac12\varphi\surd\frac a{r'},\\
v'&=M'+\omega
\end{aligned}
\]
\clearpage
\HistoricalHead{247}{R}{ZUR BAHNBESTIMMUNG DER CERES.}
\SourceLeaf{252}
\noindent ergibt sich sodann:]
\[
\begin{array}{rl}
\log r'=&0{,}428\,1295\\
\text{Fehler}=-&1146
\end{array}
\qquad
\begin{array}{rl}
v'=&73^0\,19'\,29''52\\
\text{Fehler}=+&18''05.
\end{array}
\]
\noindent\rule{\linewidth}{.3pt}
\clearpage
\endgroup

\clearpage
\begingroup
\HistoricalHead{247}{R}{ZUR BAHNBESTIMMUNG DER CERES.}
\noindent{\small [S. 4]}\par
\noindent\hspace*{\parindent}\textbf{Zweite Hypothese}\quad $\AstNode=80^0\,55'\,18''$\qquad $i=10^0\,39'\,26''$.
\begin{center}\textbf{Erste Beobachtung.}\end{center}
\[
\begin{array}{rl}
V-\alpha=&227^0\,38'\,31''0\\
V-\AstNode=&200\;6\;12''9\\
\alpha-\AstNode=&-27\;32\;18''1
\end{array}
\]
\noindent [Die Rechnung ergab:]
\[
\begin{array}{rl}
{}[\log\Delta=]&0{,}289\,5514\\
v=&68^0\,43'\,56''42\\
{}[\log r=]&0{,}433\,2122.
\end{array}
\]
\begin{center}\textbf{Zweite Beobachtung.}\end{center}
\[
\begin{array}{rl}
V-\alpha=&247^0\,46'\,15''65\\
V-\AstNode=&220\;25\;19''55\\
\alpha-\AstNode=&-27\;20\;56''10
\end{array}
\]
\noindent [Die Rechnung ergab:]
\[
\begin{array}{rl}
{}[\log\Delta=]&0{,}334\,7027\\
v=&73^0\,13'\,18''71\\
{}[\log]r=&0{,}430\,2870.
\end{array}
\]
\begin{center}\textbf{Dritte Beobachtung.}\end{center}
\[
\begin{array}{rl}
V-\alpha=&266^0\;8'\,27''86\\
V-\AstNode=&241\;39\;47''76\\
\alpha-\AstNode=&-24\;28\;40''10
\end{array}
\]
\noindent [Die Rechnung ergab:]
\[
\begin{array}{rl}
{}[\log\Delta=]&0{,}384\,3225\\
{}[v=]&77^0\,59'\,20''55\\
{}[\log r=]&0{,}427\,7033.
\end{array}
\]
\begin{center}\textls[100]{Berechnung der Bahn aus den äussern Beobachtungen.}\end{center}
\noindent{\small [S. 5]}
\[
\begin{array}{rl}
{}[\frac12(rr+r''r'')\;\text{. . .}]&0{,}860\,9506\\
{}[\frac{U''-U}{v''-v}\;\text{. . .}]&0{,}638\,9176\\\cline{2-2}
{}[(\surd p)\;\text{. . .}]&0{,}222\,0330\\
{}[(p)\;\text{. . .}]&0{,}444\,0660\\
{}[\mathord{{}^{3}\!\surd}\left(\frac{2\mathfrak R\mathfrak R}{rr+r''r''}\right)^4\;\text{. . .}]&-1855\\\cline{2-2}
{}[p\;\text{. . .}]&0{,}443\,8805\\
{}[\mathfrak R\;\text{. . .}]&0{,}429\,3744
\end{array}
\]
\[
\begin{array}{rl}
{}[\frac ep\cos(\frac12(v''+v)-\omega)\;\text{. . .}]&8{,}054\,6093\\
{}[\frac ep\sin(\frac12(v''+v)-\omega)\;\text{. . .}]&8{,}464\,9725\\\cline{2-2}
{}[\operatorname{cotang}(\frac12(v''+v)-\omega)\;\text{. . .}]&9{,}589\,6368[n]\\
{}[\frac12(v''+v)-\omega=]&111^0\,14'\,31''545\\
{}[\omega=]&322\;7\;6''94\\
{}[\frac ep\;\text{. . .}]&8{,}495\,5296\\
{}[e=\sin\varphi\;\text{. . .}]&8{,}939\,4101\\
b\;\text{. . .}&0{,}445\,5295\\
a\;\text{. . .}&0{,}447\,1785\\\cline{2-2}
{}[\text{mot. diurn. med. . . .}&2{,}]879\,2394
\end{array}
\]
\[
\begin{array}{rl}
{}[M=]&106^0\,36'\,49''48\\
{}[M''=]&115\;52\;13''61\\
{}[E=]&111\;20\;12''13\\
{}[E''=]&120\;16\;37''27\\
{}[N=]&115\;58\;42''98\\
{}[N''=]&124\;34\;50''67\\\cline{2-2}
{}[N''-N=]&8^0\,36'\,7''69\\
{}[\text{. . .}&4{,}]490\,9088\\
{}[\text{mot. diurn. med. . . .}&2{,}]879\,2394\\\cline{2-2}
{}[T=t''-t\;\text{. . .}&1{,}]611\,6694.
\end{array}
\]
\noindent\hspace*{\parindent}[Die Zwischenzeit $T$ stimmt auch hier mit der beobachteten überein.]
\clearpage
\HistoricalHead{248}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\SourceLeaf{253}
\begin{center}\textls[100]{Berechnung der mittlern Beobachtung.}\end{center}
\noindent{\small [S. 6]}\par
\noindent\hspace*{\parindent}[Die Rechnung ergab]
\[
\begin{array}{rl}
\log r'=&0{,}430\,4911\\
\text{Fehler}=+&2041
\end{array}
\qquad
\begin{array}{rl}
{}[v=]&73^0\,13'\,3''335\\
\text{Fehler}=-&15''375.
\end{array}
\]
\noindent\rule{\linewidth}{.3pt}
\clearpage
\endgroup

\clearpage
\begingroup
\HistoricalHead{248}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\noindent\hspace*{\parindent}\textbf{Dritte Hypothese}\quad $\AstNode=80^0\,55'\,18''$\qquad $i=10^0\,36'\,30''$.
\par\medskip\noindent\hspace*{\parindent}[Die Rechnung ergab:]
{\small\setlength{\arraycolsep}{4pt}
\[
\begin{array}{rccc}
&\text{Erste Beobachtung}&\text{[Zweite Beobachtung]}&\text{[Dritte Beobachtung]}\\
{}[\log\Delta]&0{,}292\,9753&0{,}335\,8423&0{,}384\,6397\\
{}[v]&68^0\,38'\,45''31&73^0\,10'\,53''70&77^0\,58'\,31''18\\
{}[\log r]&0{,}435\,5885&0{,}431\,1483&0{,}427\,9709.
\end{array}
\]}
\noindent{\small [S. 7]}\par
\noindent\hspace*{\parindent}[Die] \textls[100]{Berechnung der Bahn aus den äussern Beobachtungen} [und die Berechnung der mittleren Beobachtung ergab
\[
\text{Fehler in }\log r'=+6639\qquad\text{Fehler in }v'=-99''45.]
\]
\begin{center}\textls[100]{Fehler der drei Hypothesen.}\end{center}
\noindent{\small [S. 8 u. 11]}
\[
\begin{array}{ccc|rr}
\multicolumn{3}{c}{}&[\Delta r]&[\Delta v]\\
\mathrm{III}&\AstNode&i&+6639&-99''45\\
\mathrm{I}&\AstNode+437''&i&-1146&-18''05\\
\mathrm{II}&\AstNode&i+176''&+2041&-15''375.
\end{array}
\]
\noindent\hspace*{\parindent}[Aus den Fehlern der Hypothesen III und I schliesst man:
\[
\frac{\partial\Delta r}{\partial\AstNode}=-\frac{7785}{437}\qquad\text{und}\qquad
\frac{\partial\Delta v}{\partial\AstNode}=\frac{11750}{437}
\]
\noindent und aus denen der Hypothesen III und II:
\[
\frac{\partial\Delta r}{\partial i}=-\frac{4598}{176}\qquad\text{und}\qquad
\frac{\partial\Delta v}{\partial i}=\frac{8407{,}5}{176}.
\]
\noindent\hspace*{\parindent}Bestimmt man sodann die an die Hypothese III anzubringenden Correctionen $\Delta i$ und $\Delta\AstNode$ aus der Gleichung
\[
\begin{aligned}
\Delta r&=-\frac{\partial\Delta r}{\partial\AstNode}\Delta\AstNode-\frac{\partial\Delta r}{\partial i}\Delta i,\\
\Delta v&=-\frac{\partial\Delta v}{\partial\AstNode}\Delta\AstNode-\frac{\partial\Delta v}{\partial i}\Delta i,
\end{aligned}
\]
\clearpage
\HistoricalHead{249}{R}{BEMERKUNGEN.}
\SourceLeaf{254}
\noindent so wird diese Gleichung\textsuperscript{*)}]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. \textit{Theoria motus}, art. 120—122.]}\endgroup
\[
\begin{aligned}
6639&=7785x+4598y,\\
9945&=11750x+8407{,}5y,
\end{aligned}
\]
\noindent [wo $x=\dfrac{\Delta\AstNode}{437''}$ und $y=\dfrac{\Delta i}{176''}$ gesetzt ist.

Die Auflösung ergibt]
\[
\log x=9{,}946\,0893\qquad[\log y=8{,}7125n],
\]
\noindent [also
\[
\Delta\AstNode=]385''99\qquad[\Delta i=-9''08].
\]
\noindent [Es ergibt sich]
\[
\begin{array}{rr}
&80^0\,55'\,18''\\
&6\;26\\\cline{2-2}
{}[\AstNode=]&81\;1\;44
\end{array}
\qquad
\begin{array}{rr}
&10^0\,36'\,30''\\
&-9''08\\\cline{2-2}
{}[i=]&10\;36\;20''92.
\end{array}
\]
\noindent{\small [S. 12 u. 13]}\par
\noindent\hspace*{\parindent}[Mit diesen Werten als] \textbf{Vierte Hypothese} [wurde die] \textls[100]{Berechnung der Bahn} [von neuem ausgeführt und die III. Elemente gefunden\textsuperscript{**)}.]
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Vgl. Werke VI, S. 201.]}\endgroup
\clearpage
\endgroup

\clearpage
\begingroup
\HistoricalHead{249}{R}{BEMERKUNGEN.}
\HistoricalFoot{XI1.}{32}
\makeatletter\tagsleft@true\let\veqno\leqno\makeatother
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\noindent\hspace*{\parindent}Die ältesten im Nachlaß erhaltenen \textsc{Gauss}schen Rechnungen und Notizen zur Bahnbestimmung, insbesondere für Ceres, finden sich in den Schedae Ag und Ah, sowie im Handbuch Bb, und zwar in den ersten beiden vorzugsweise die numerischen Rechnungen, im letzteren dagegen nur Formelentwicklungen; sie stammen aus dem November 1801, sodaß also die allerersten Untersuchungen aus dem September und Oktober (vergl. das \textit{Tagebuch} No. 119 u. 121, Werke X1, S. 561, 563) verloren gegangen sind. Man wird aber in der Notiz [I.], oben S. 221ff., die auf den ersten Seiten des Handbuchs Bb unter der Überschrift »Erste Abhandlung« steht, einen Niederschlag der in der Tagebuchnotiz No. 121 erwähnten »permultae formulae« erblicken dürfen.

Die Notiz [II.], oben S. 232ff., steht in der Scheda Ag. Die Zahlenbeispiele bilden die fortlaufende Rechnung zur Ableitung der I. Elemente der Ceres, die \textsc{Gauss} an v. \textsc{Zach} schickte (Werke VI, S. 200f.). Die vorausgesetzten Werte von $i$ und $\AstNode$ sind vielleicht einer noch früheren, verloren gegangenen Originalrechnung\textsuperscript{***)}\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotetext{\textsc{Gauss} sagt in der Einleitung zur \textit{Theoria motus} (Werke VII, 1906, S. 8), daß er die erste Bahnbestimmung der Ceres im Oktober 1801 gemacht habe.}\endgroup\ entnommen; bemerkenswert ist, daß \textsc{Gauss} von der hier angewandten »Dritten Verbesserungsmethode« (siehe S. 229) später in der \textit{Theoria motus}, art. 82 (vergl. auch art. 126) sagt, daß sie »orbitae dimensiones eruendi magnam praecisionem nunquam admittet, nisi tria loca heliocentrica intervallis considerabilibus ab invicem distent«.
\clearpage
\HistoricalHead{250}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\SourceLeaf{255}
Die Notiz [III.], oben S. 241ff., steht in der Scheda Ah; es ist dies das Original der Berechnung der Ceres-Elemente III. durch Verbesserung der Elemente II. Die numerischen Rechnungen sind beim Abdruck gekürzt worden, insbesondere wurden die bei drei Beobachtungen gleichlautenden Rechnungen nur bei der ersten Beobachtung ausführlich abgedruckt.

Wie \textsc{Gauss} nicht nur in der Einleitung zur \textit{Theoria motus} und in einem Briefe an \textsc{Olbers} vom 6. August 1802 sagt, sondern wie auch aus der Anmerkung hervorgeht, mit der \textsc{von Lindenau} die Herausgabe des ihm von \textsc{Gauss} übergebenen Manuskripts \textit{Summarische Übersicht der zur Bestimmung der Bahnen der beiden neuen Hauptplaneten angewandten Methoden} (Monatl. Corresp., Sept. 1809 und Werke, Bd. VI, S. 148) begleitet hat, unterscheiden sich die Methoden der \textit{Theoria motus} sehr wesentlich von den ältesten \textsc{Gauss}schen Rechnungsweisen; die ersteren sind nach den Tagebuchnotizen No. 125—129 (Werke X1, S. 564, 565) auch erst in den Jahren 1805/06 entstanden. Doch erwähnt \textsc{Gauss} auch einige der letzteren gelegentlich in der \textit{Theoria motus}; auf die betreffenden Parallelstellen ist oben durch Fußnoten hingewiesen. Die erwähnte \textit{Summarische Übersicht} hatte \textsc{Gauss} schon im Jahre 1802 zusammengestellt und am 6. August an \textsc{Olbers} gesandt (siehe \textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 1, 1900, S. 65).

In den Artikeln 124—129 der \textit{Theoria motus} bespricht \textsc{Gauss} zehn verschiedene Methoden der Bahnbestimmung; man wird bemerken, daß die unter [I.] abgedruckten Notizen [3]—[6] sich an die erste dieser Methoden, die Notiz [7] an die siebente (\textit{Theoria motus}, art. 129, No. II) und die Notiz [8] an die achte (\textit{Theoria motus}, art. 129, No. III) anschließt; doch fehlt bei der Notiz [8] der Hinweis, daß die Interpolation auf die verbesserten Werte durch Vergleichung der berechneten Zwischenzeiten mit den beobachteten erfolgen soll. Die Notiz [II.] schließt sich ebenfalls an die achte Methode und die Notiz [III.] an die siebente an.

Über die Ableitung der Formeln findet man das nötige teils in der \textit{Summarischen Übersicht} teils in der \textit{Theoria motus} an den in den Fußnoten angegebenen Stellen; nur für die Formeln a—d auf S. 222—223, die streng gelten, scheint es nicht überflüssig hier eine kurze Ableitung zu geben:

Sind $x,y,z$ die heliozentrischen Koordinaten des Planeten, $X,Y,Z$ die Koordinaten der Sonne in Bezug auf die Erde, $U$, wie bei \textsc{Gauss}, die mittlere Länge der Sonne und $A$ die halbe große Achse der Erdbahn, so hat man:
\begin{equation*}
\frac{d^2x}{dU^2}+\frac{A^3x}{r^3}=0,\qquad
\frac{d^2X}{dU^2}+\frac{A^3X}{R^3}=0;\tag*{(1)}
\end{equation*}
\noindent da aber
\begin{equation*}
x=\Delta\cos\alpha-R\cos V,\quad X=R\cos V,\quad x+X=\Delta\cos\alpha,\tag*{(2)}
\end{equation*}
\noindent so ergibt die Summe der Gleichungen (1)
\begin{equation*}
\begin{aligned}
\frac{d^2(\Delta\cos\alpha)}{dU^2}&=-A^3\left(\frac{x}{r^3}+\frac{X}{R^3}\right)\\
&=-\frac{A^3\Delta\cos\alpha}{r^3}-A^3R\cos V\left(\frac1{R^3}-\frac1{r^3}\right)
\end{aligned}\tag*{(3)}
\end{equation*}
\noindent und ebenso erhält man aus den den Gleichungen (1) entsprechenden Gleichungen in $y,Y$ und $z,Z$, sowie aus den den Gleichungen (2) entsprechenden:
\[
\begin{array}{lll}
y=\Delta\sin\alpha-R\sin V,&Y=R\sin V,&y+Y=\Delta\sin\alpha,\\
z=\Delta\mathbin{.}\theta,&Z=0,
\end{array}
\]
\noindent die folgenden Parallelgleichungen zu (3):
\begin{equation*}
\frac{d^2(\Delta\sin\alpha)}{dU^2}=-\frac{A^3\Delta\sin\alpha}{r^3}-A^3R\sin V\left(\frac1{R^3}-\frac1{r^3}\right),\tag*{(4)}
\end{equation*}
\begin{equation*}
\frac{d^2(\Delta\mathbin{.}\theta)}{dU^2}=-\frac{A^3\Delta\mathbin{.}\theta}{r^3}.\tag*{(5)}
\end{equation*}
\clearpage
\HistoricalHead{251}{R}{BEMERKUNGEN.}
\SourceLeaf{256}
Führt man die Differentiation auf den linken Seiten der Gleichungen (3)—(5) aus, multipliziert sie zur Elimination von $\dfrac{d^2\Delta}{dU^2}$ und $\dfrac{d\Delta}{dU}$ der Reihe nach mit
\[
\theta\frac{d\alpha}{dU}\cos\alpha-\frac{d\theta}{dU}\sin\alpha,\quad
\theta\frac{d\alpha}{dU}\sin\alpha+\frac{d\theta}{dU}\cos\alpha,\quad
-\frac{d\alpha}{dU}
\]
\noindent und addiert, so wird
\begin{equation*}
\begin{aligned}
&\Delta\frac{d^2\alpha}{dU^2}\frac{d\theta}{dU}-\Delta\frac{d\alpha}{dU}\frac{d^2\theta}{dU^2}-\Delta\mathbin{.}\theta\left(\frac{d\alpha}{dU}\right)^3\\
&\qquad=-A^3R\left(\frac1{R^3}-\frac1{r^3}\right)\left(\theta\frac{d\alpha}{dU}\cos(V-\alpha)+\frac{d\theta}{dU}\sin(V-\alpha)\right)
\end{aligned}\tag*{(6)}
\end{equation*}
\noindent und dies ist die Gleichung (a) der Nachlaßnotiz, wo nur $A=1$ gesetzt ist. Man vergleiche hierzu den Brief von \textsc{Olbers} an \textsc{Gauss} vom 11. September 1802 und \textsc{Laplace}, \textit{Mécanique céleste}, Première Partie, Livre II, No. 31 (Band I, S. 207 der Originalausgabe von 1799).

Um die Gleichung (b) abzuleiten, multipliziert man in ähnlicher Weise die Gleichungen (3)—(5) zur Elimination von $\dfrac{d^2\Delta}{dU^2}$ und $R$ der Reihe nach mit $-\theta\sin V$, $\theta\cos V$, $\sin(V-\alpha)$ und addiert.

Die Gleichungen (a) und (b) lassen sich auch aus I und II durch den Grenzübergang $\lim\Delta U=0$ ableiten, wobei noch zu beweisen ist, daß die in I und II vernachlässigten Glieder beim Grenzübergang verschwinden.

Die Gleichung (c) erhält man durch Multiplikation der Gleichung (3) bezw. (4) mit $-\sin\alpha$ bezw. $\cos\alpha$ und Addition und endlich die Gleichung (d) durch Multiplikation der Gleichungen (3)—(5) mit $-\theta\cos\alpha$, $-\theta\sin\alpha$, $+1$ und Addition.

Die Gleichungen für $\log\Delta$ und $\log\Delta''$, S. 223, beruhen auf der Voraussetzung, daß die Logarithmen der Abstände von der Erde sich proportional den Zwischenzeiten ändern, daß also
\[
\frac{\log\Delta''-\log\Delta'}{t''-t'}=\frac{\log\Delta'-\log\Delta}{t'-t}.
\]
\noindent\hspace*{\parindent}Mit der auf S. 229 bei Gelegenheit der »zweiten Verbesserungsmethode« erwähnten »Aufgabe« hat sich \textsc{Gauss} öfters beschäftigt; es finden sich darüber Notizen im Handbuch Bb, S. 15 und in der Scheda Ah, S. 5 (mit Beispielen) und \textsc{Gauss} hat diesen Teil seiner Untersuchungen in der Monatl. Corresp. Juni 1802 (Bd. VI, S. 87) veröffentlicht; vergl. auch \textit{Theoria motus}, art. 74.

Vielleicht ist es erwünscht, die Ableitung der Formel für $p$ in der Fußnote S. 225 aus der vorhergehenden Gleichung hier zu geben, da sie nicht sofort zu übersehen ist. Die Größen $\delta$ und $\varphi$ sind klein, ihr Cosinus nahe gleich Eins; setzt man also
\[
\frac{\cos\frac12\delta}{\cos\varphi\left(1-\frac{2\sin\frac14\delta^2}{p\cos\varphi}\surd(rr'\cos2\varphi)\right)}=1+\xi,
\qquad\cos2\varphi=1+x,
\]
\noindent so hat man unter Vernachlässigung der Quadrate von $x$ und $\xi$ näherungsweise:
\[
\begin{aligned}
m\surd p&=\frac{\delta rr'}3(1-x+2(1+x)(1+2\xi))\\
&=\delta rr'(1+\tfrac13x+\tfrac43\xi)\\
&=\delta rr'\mathord{{}^{3}\!\surd}(1+x+4\xi)\\
&=\delta rr'\mathord{{}^{3}\!\surd}(\cos2\varphi\mathbin{.}(1+\xi)^4).
\end{aligned}
\]
\noindent\hspace*{\parindent}Der auf S. 230 (letzte Zeile) von \textsc{Gauss} angegebene Wert für die größte Mittelpunktsgleichung ist eine Näherungsformel ähnlicher Art, wie die vorstehende; \textsc{Gauss} bediente sich häufig solcher Näherungsausdrücke: man vergleiche Werke VII, 1906, S. 330, 332 u. a., im besonderen S. 335. Entwickelt man nach Potenzen von $e$, so ergibt die Näherungsformel die Reihe:
\[
2e+\frac{11}{48}e^3+\frac{528}{5120}e^5+\mathinner{\cdotp\cdotp\cdotp},
\]
\begin{flushright}32\textsuperscript{*}\end{flushright}
\clearpage
\HistoricalHead{252}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\SourceLeaf{257}
\noindent während der genaue Wert ist:
\[
2e+\frac{11}{48}e^3+\frac{599}{5120}e^5+\mathinner{\cdotp\cdotp\cdotp}.
\]
\noindent\hspace*{\parindent}Außer den oben beim Text angegebenen wurden noch einige weitere kleinere Schreibfehler beim Abdruck verbessert.

Es schien angebracht, im vorstehenden die ältesten Urkunden der Arbeiten von \textsc{Gauss} auf diesem Gebiete zum Abdruck zu bringen, wenn auch viele Einzelheiten aus der \textit{Summarischen Übersicht} und der \textit{Theoria motus} entnommen werden können.
\begin{flushright}\textsc{Brendel}.\end{flushright}
\begin{center}\rule{.24\linewidth}{.3pt}\end{center}
\clearpage
\endgroup

\clearpage
\begingroup
\NoSourceHead
\makeatletter\tagsleft@true\let\veqno\leqno\makeatother
\SourceLeaf{258}
\begin{center}
{\large\bfseries DIE GAUSS’SCHE METHODE\\ZUR BERECHNUNG EINER KREISBAHN\textsuperscript{*)}.}\par\medskip
\rule{\linewidth}{.3pt}\\
{\small [Aus W. \textsc{Klinkerfues}, Theoretische Astronomie, 1. Aufl., Braunschweig 1871, S. 63,\\
3. Aufl., herausgegeben von H. \textsc{Buchholz}, Braunschweig 1912, S. 237.]}\\
\rule{\linewidth}{.3pt}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{Der Verfasser [\textsc{Klinkerfues}] verdankt diese Methode den mündlichen Mittheilungen von \textsc{Gauss}, bei Gelegenheit eines Auftrages zur Untersuchung der Bahn der Eunomia.}\endgroup
\noindent\hspace*{\parindent}Das Verfahren von \textsc{Gauss}, an zwei vollständige Beobachtungen eines Planeten eine Kreisbahn anzuschliessen, gewährt für die Ekliptik eine sehr bequeme Rechnung.

Wir beginnen damit, uns die Lage der Bahnebene gegen die Ekliptik, sowie die Bedingungen der Aufgabe . . . . . in [der beigefügten] Figur zu versinnlichen.
\begin{center}
\GaussFigure{o-039}{\begin{tikzpicture}[x=.53in,y=.53in,line width=.55pt,line cap=round,line join=round]
\draw (0,0)--(9.8,0);
\draw (1.95,0) .. controls (3.05,.77) and (4.35,1.30) .. (5.5,1.55)
  .. controls (6.10,1.70) and (6.95,1.80) .. (7.6,1.80)
  .. controls (8.45,1.83) and (9.10,1.70) .. (9.8,1.55);
\draw (4.15,0) .. controls (4.55,.61) and (5.02,1.12) .. (5.5,1.55)
  .. controls (6.02,2.08) and (6.52,2.48) .. (7.1,2.85)
  .. controls (8.05,3.47) and (9.02,3.84) .. (9.8,4.10);
\draw (6.75,0) .. controls (6.95,.63) and (7.30,1.30) .. (7.6,1.80)
  .. controls (8.02,2.43) and (8.48,3.02) .. (8.9,3.48)
  .. controls (9.20,3.73) and (9.53,3.95) .. (9.8,4.10);
\draw (5.75,0) .. controls (6.00,1.20) and (6.53,2.12) .. (7.1,2.85);
\draw (7.92,0) .. controls (7.88,1.44) and (8.28,2.65) .. (8.9,3.48);
\draw (4.45,0) .. controls (4.45,.11) and (4.39,.19) .. (4.32,.26);
\draw (7.05,0) .. controls (7.06,.11) and (6.98,.21) .. (6.87,.28);
\draw (5.84,1.63) .. controls (5.82,1.71) and (5.76,1.78) .. (5.73,1.79);
\draw (7.94,1.81) .. controls (7.95,1.92) and (7.87,2.03) .. (7.78,2.06);
\draw (9.46,3.98) .. controls (9.47,3.94) and (9.49,3.92) .. (9.52,3.92);
\node[below] at (.45,0) {$E$};
\node[below] at (1.95,0) {$\AstNode$};
\node[below] at (4.15,0) {$T$};
\node[below] at (5.75,0) {$A$};
\node[below] at (6.75,0) {$T'$};
\node[below] at (7.92,0) {$A'$};
\node[below] at (9.8,0) {$C$};
\node[above left,inner sep=1pt] at (5.5,1.55) {$P$};
\node[above left,inner sep=1pt] at (7.6,1.80) {$P'$};
\node[above,inner sep=1pt] at (7.1,2.85) {$\Pi$};
\node[right,inner sep=2pt] at (8.9,3.48) {$\Pi'$};
\node[above right,inner sep=1pt] at (9.8,4.10) {$D$};
\node[right,inner sep=2pt] at (9.8,1.55) {$O$};
\node at (4.55,.13) {$\gamma$};
\node at (7.15,.13) {$\gamma'$};
\node at (5.89,1.66) {$\eta$};
\node at (7.96,1.94) {$\eta'$};
\node at (9.39,3.90) {$\varepsilon$};
\end{tikzpicture}}
\end{center}
\clearpage
\HistoricalHead{254}{L}{THEORETISCHE ASTRONOMIE.}
\SourceLeaf{259}
Es sei $EC$ der die Ekliptik vorstellende grösste Kreis der Himmelskugel, $T$ und $T'$ seien die Örter der Erde auf derselben, d. h. diejenigen Punkte der Sphäre, auf welche die Radienvectoren der Erde in den beiden Beobachtungen gerichtet sind. Durch jede vollständige Beobachtung wird die Richtung oder eine Gerade, auf welcher der Planet sich zur Zeit der Beobachtung befinden muss, völlig bekannt, demnach auch die Lage der Ebene, welche durch diese Gerade und den Radiusvector der Erde in derselben Beobachtung gelegt werden kann. Diese Ebenen für die erste und die zweite Beobachtung werden in der Figur durch die grössten Kreise $TD$ und $T'D$, welche sich in $D$ schneiden, vorgestellt. $\AstNode PP'O$ sei die Bahnebene des Planeten, worin $\AstNode$ der aufsteigende Knoten in der Ekliptik, $P$ und $P'$ die heliocentrischen Örter des Planeten in beiden Beobachtungen. Die geocentrischen Örter, in der Figur mit $\Pi$ und $\Pi'$ bezeichnet, fallen offenbar ebenfalls in die grössten Kreise $TD$ und $T'D$. Man kann ferner noch leicht bemerken, dass der Bogen $TP$ nichts Anderes ist, als der Winkel, welchen der Radiusvector des Planeten mit dem Radiusvector der Erde in der ersten Beobachtung bildet, $T'P'$ dasselbe für die zweite Beobachtung. Diese beiden Bogen sind nicht von vornherein gegeben, dagegen die Bogen $T\Pi$ und $T'\Pi'$, d. h. die Winkel, welche an der Erde die Beobachtungsrichtungen mit den Verlängerungen der Radienvectoren der Erde in beiden Beobachtungen bilden; diese . . . wollen wir . . . mit $\chi$ und $\chi'$ bezeichnen . . . Stellen $z$ und $z'$ die Winkel am Planeten im Dreieck: Sonne, Erde, Planet für die Beobachtungszeiten $t$ und $t'$ vor, so ist nach dem Vorhergehenden:
\[
\begin{aligned}
TP&=\chi-z,\\
T'P'&=\chi'-z',\\
T\Pi&=\chi,\\
T'\Pi'&=\chi'.
\end{aligned}
\]
\noindent\hspace*{\parindent}Der Kürze halber bezeichnen wir auch noch die sphärischen Winkel $TDT'$ mit $\varepsilon$, $DTC$ mit $\gamma$, $DT'C$ mit $\gamma'$. Legen wir noch durch $\Pi$ und $\Pi'$ die Bogen $\Pi A$ und $\Pi'A'$ senkrecht zur Ekliptik, so ist, wenn:
\[
\begin{array}{rlll}
\lambda,\lambda'&\text{die geocentrischen}&\text{Längen}&\text{des Planeten,}\\
\beta,\beta'&\text{»}\quad\text{»}&\text{Breiten}&\text{»}\quad\text{»}\\
L,L'&\multicolumn{3}{l}{\text{die Längen der Erde bedeuten,}}
\end{array}
\]
\clearpage
\HistoricalHead{255}{R}{DIE GAUSS’SCHE METHODE ZUR BERECHNUNG EINER KREISBAHN.}
\SourceLeaf{260}
\[
\begin{aligned}
TA&=\lambda-L,\\
T'A'&=\lambda'-L',\\
\Pi A&=\beta,\\
\Pi'A'&=\beta',
\end{aligned}
\]
\noindent also nach den Formeln rechtwinkliger sphärischer Dreiecke
\begin{equation*}\operatorname{tg}\gamma=\frac{\operatorname{tg}\beta}{\sin(\lambda-L)},\tag*{(1)}\end{equation*}
\begin{equation*}\sin\chi=\frac{\sin\beta}{\sin\gamma}.\tag*{(2)}\end{equation*}
\noindent\hspace*{\parindent}Die Formel für $\chi$:
\[
\cos\chi=\cos\beta\cos(\lambda-L)
\]
\noindent kann zur Controle der Rechnung dienen. Für einen eben entdeckten noch in der Nähe seiner Opposition befindlichen Planeten, pflegt der Winkel $\chi$ nicht gross zu sein, weshalb seine Bestimmung durch (1) und (2) der anderen vorzuziehen ist.

Bei der zweiten Beobachtung hat man analog:
\begin{equation*}\operatorname{tg}\gamma'=\frac{\operatorname{tg}\beta'}{\sin(\lambda'-L')},\tag*{(3)}\end{equation*}
\begin{equation*}\sin\chi'=\frac{\sin\beta'}{\sin\gamma'}.\tag*{(4)}\end{equation*}
\noindent\hspace*{\parindent}Nach der Berechnung von $\gamma$ und $\gamma'$ kann man nun sofort zur Auflösung des Dreiecks $TDT'$, d. h. zur Bestimmung der beiden Seiten $TD$, $T'D$ und des Winkels $TDT'$ oder $\varepsilon$, aus den Winkeln $\gamma$, $(180^0-\gamma')$ und der dazwischen liegenden Seite $TT'$ oder $L'-L$ schreiten. Die \textsc{Gauss}’schen Dreiecksformeln liefern hier die Gleichungen:
\begin{align*}
\sin\tfrac12\varepsilon\mathbin{.}\sin\tfrac12(TD+T'D)&=\sin\tfrac12(L'-L)\sin\tfrac12(\gamma'+\gamma),\tag*{(5)}\\
\sin\tfrac12\varepsilon\mathbin{.}\cos\tfrac12(TD+T'D)&=\cos\tfrac12(L'-L)\sin\tfrac12(\gamma'-\gamma),\tag*{(6)}\\
\cos\tfrac12\varepsilon\mathbin{.}\sin\tfrac12(TD-T'D)&=\sin\tfrac12(L'-L)\cos\tfrac12(\gamma'+\gamma),\tag*{(7)}\\
\cos\tfrac12\varepsilon\mathbin{.}\cos\tfrac12(TD-T'D)&=\cos\tfrac12(L'-L)\cos\tfrac12(\gamma'-\gamma).\tag*{(8)}
\end{align*}
\noindent\hspace*{\parindent}Hat man diese Vorbereitungsrechnungen beendigt, so erhält man für jede Hypothese über den Werth von $r$ oder den Abstand des Planeten von der Sonne sofort die Bogen $DP$ und $DP'$, aus denen man dann in
\clearpage
\HistoricalHead{256}{L}{THEORETISCHE ASTRONOMIE.}
\SourceLeaf{261}
\noindent Verbindung mit dem von ihnen eingeschlossenen Winkel $\varepsilon$ die Seite $PP'$ des Dreiecks $PDP'$, d. h. den heliocentrischen Bogen $PP'$, welcher, wenn die Hypothese richtig ist, gleich $\dfrac{k(t'-t)}{r^{\frac32}}$ sein soll, bestimmen kann. Denn ein Blick auf die Figur zeigt, dass:
\begin{align*}
DP&=DT-PT=DT-(\chi-z),\tag*{(9)}\\
DP'&=DT'-P'T'=DT'-(\chi-z'),\tag*{(10)}
\end{align*}
\noindent während
\[
\sin z=\frac{R\sin\chi}{r},\qquad\sin z'=\frac{R'\sin\chi'}{r};
\]
\noindent wobei $R$ und $R'$ die Radienvectoren der Erde vorstellen.

Setzen wir der Kürze halber:
\[
\text{Winkel }DPO=\eta,\qquad\text{Winkel }DP'O=\eta',
\]
\noindent so haben wir wieder nach den \textsc{Gauss}schen trigonometrischen Formeln:
\begin{align*}
\sin\tfrac12PP'\sin\tfrac12(\eta'+\eta)&=\sin\tfrac12\varepsilon\sin\tfrac12(DP+DP'),\tag*{(11)}\\
\cos\tfrac12PP'\sin\tfrac12(\eta'-\eta)&=\sin\tfrac12\varepsilon\cos\tfrac12(DP+DP'),\tag*{(12)}\\
\sin\tfrac12PP'\cos\tfrac12(\eta'+\eta)&=\cos\tfrac12\varepsilon\sin\tfrac12(DP-DP'),\tag*{(13)}\\
\cos\tfrac12PP'\cos\tfrac12(\eta'-\eta)&=\cos\tfrac12\varepsilon\cos\tfrac12(DP-DP'),\tag*{(14)}
\end{align*}
\noindent aus denen $PP'$, $\eta'$ und $\eta$ sich ergeben. Die beiden letzteren Grössen $\eta$ und $\eta'$ gewinnen erst Interesse, wenn man den definitiven Werth von $r$ gefunden hat, weshalb es vortheilhaft ist, dieselben aus den Versuchen zu eliminiren. Man addire zu dem Zwecke die Gleichungen (11) und (13), nachdem man auf beiden Seiten in das Quadrat erhoben hat, wodurch sich ergibt:
\begin{equation*}
\begin{aligned}
\sin\tfrac12PP'{}^2&=\sin\tfrac12\varepsilon^2\sin\tfrac12(DP+DP')^2\\
&\quad+\cos\tfrac12\varepsilon^2\sin\tfrac12(DP-DP')^2,
\end{aligned}\tag*{(15)}
\end{equation*}
\noindent (während kaum nöthig scheint, zu bemerken, dass sich der Exponent 2 nicht auf die in Klammern stehenden Bogen, sondern auf das Quadriren des Sinus bezieht).

Hat man die definitive Lösung gefunden, so rechnet man nach den Formeln (9) und (12), so dass auch $\eta$ und $\eta'$ bekannt werden. Wieder ein Blick auf [die] Figur zeigt uns, wie die drei Elemente $\AstNode$, $i$ und der Abstand vom Knoten bei der ersten Beobachtung oder das Argument der Breite $u$
\clearpage
\HistoricalHead{257}{R}{DIE GAUSS’SCHE METHODE ZUR BERECHNUNG EINER KREISBAHN.}
\SourceLeaf{262}
\noindent durch Auflösung des Dreiecks $P\AstNode T$ zu finden sind. In diesem ist offenbar:
\[
\begin{aligned}
\text{Winkel }P\AstNode T&=i=\text{Neigung der Bahnebene zur Ekliptik,}\\
\AstNode P&=u,\\
\AstNode T&=L-\AstNode,
\end{aligned}
\]
\noindent und da auch Winkel $\AstNode PT=\eta$, $PT\AstNode=180^0-\gamma$, $PT=\chi-z$, so ist nach den Dreiecksformeln:
\begin{align*}
\sin\tfrac12i\sin\tfrac12[u+(L-\AstNode)]&=\sin\tfrac12(\chi-z)\sin\tfrac12(\gamma+\eta),\tag*{(16)}\\
\sin\tfrac12i\cos\tfrac12[u+(L-\AstNode)]&=\cos\tfrac12(\chi-z)\sin\tfrac12(\gamma-\eta),\tag*{(17)}\\
\cos\tfrac12i\sin\tfrac12[u-(L-\AstNode)]&=\sin\tfrac12(\chi-z)\cos\tfrac12(\gamma+\eta),\tag*{(18)}\\
\cos\tfrac12i\cos\tfrac12[u-(L-\AstNode)]&=\cos\tfrac12(\chi-z)\cos\tfrac12(\gamma-\eta).\tag*{(19)}
\end{align*}
\noindent\hspace*{\parindent}Zur Controle der Rechnung dient die Übereinstimmung des $i$ oder der Neigung, wie sie aus (16) und (17) und aus $\sin\tfrac12i$ folgt, mit der aus (18) und (19) und aus $\cos\tfrac12i$.

Zu weiterer Sicherung der Richtigkeit kann man noch das Dreieck $\AstNode P'T'$ zur Bestimmung der Elemente verwenden.

Man hat darnach auch:
\begin{align*}
\sin\tfrac12i\sin\tfrac12[u'+(L'-\AstNode)]&=\sin\tfrac12(\chi'-z')\sin\tfrac12(\gamma'+\eta'),\tag*{(20)}\\
\sin\tfrac12i\cos\tfrac12[u'+(L'-\AstNode)]&=\cos\tfrac12(\chi'-z')\sin\tfrac12(\gamma'-\eta'),\tag*{(21)}\\
\cos\tfrac12i\sin\tfrac12[u'-(L'-\AstNode)]&=\sin\tfrac12(\chi'-z')\cos\tfrac12(\gamma'+\eta'),\tag*{(22)}\\
\cos\tfrac12i\cos\tfrac12[u'-(L'-\AstNode)]&=\cos\tfrac12(\chi'-z')\cos\tfrac12(\gamma'-\eta').\tag*{(23)}
\end{align*}
\noindent\hspace*{\parindent}Das Argument der Breite in der zweiten Beobachtung, $u'$, muss noch der Bedingung genügen, dass $u'-u=PP'=\dfrac{k(t'-t)}{r^{\frac32}}$ wird, wie es immer der Fall sein wird, wenn die Rechnung vorher in allen Theilen scharf geführt worden ist.
\begin{center}\rule{.24\linewidth}{.3pt}\end{center}
\clearpage
\endgroup

\clearpage\begingroup\NoSourceHead\pdfbookmark[0]{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. NACHTRÄGE ZU BAND VI.}{orig-div-264-0}\hypertarget{orig-div-264-0}{}\zlabel{orig-div-264-0}\SourceLeaf{264}
\HistoricalFoot{}{33\textsuperscript{*}}
\begin{center}
\vspace*{2.5in}
{\Large PRAKTISCHE UND SPHÄRISCHE\\[.15in]ASTRONOMIE.}\\[.45in]
{\large NACHTRÄGE ZU BAND VI.}
\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\SourceLeaf{266}
\def\Bsec#1#2{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\def\Barc#1#2{#1\mathord{\overset{\prime\prime}{,}}#2}
\begin{center}
{\Large\bfseries [ASTRONOMISCHE BEOBACHTUNGEN\\AUS DER BRAUNSCHWEIGER ZEIT.]}\par\medskip
{\large\bfseries VERÖFFENTLICHUNGEN UND BRIEFWECHSEL.}\par\medskip
\textbf{[I.]}\par\smallskip
\textbf{[LÄNGENBESTIMMUNG VON BRAUNSCHWEIG, HELMSTÄDT UND\\WOLFENBÜTTEL.]}
\end{center}
\noindent\rule{\linewidth}{.35pt}
\begin{center}\small
[Monatliche Correspondenz. Band X. S. 302--307. 1804 October.\\
Aus v. \textsc{Zach}'s Bericht über die Kgl. Preussische trigonometrische Aufnahme von Thüringen u. s. w.]
\end{center}
\noindent\rule{\linewidth}{.35pt}
\begin{center}\textls[100]{\{1. Braunschweig.\}}\end{center}
\noindent\hspace*{\parindent}\{Der geheime Rath Freyherr von \textsc{Ende} und Dr. \textsc{Gauss} in Braunschweig hatten die Gefälligkeit, unsere Brockensignale in Braunschweig, Helmstädt und Wolfenbüttel zu beobachten. Der geh. R. v. E. hatte seinen eigenen \textsc{Arnold}'schen Chronometer, und dem Dr. \textsc{Gauss} überschickte ich einen dergleichen zu diesem Behufe. Ersterer beobachtete in seiner Wohnung in der Steinstrasse, letzterer an der Südseite der Stadt auf dem Garten des Kaufmanns \textsc{Köppe}, etwa 400 Par. Fuss westlich, und 3500 Fuss südlich vom Andreas-Thurm. Des Freyh. v. \textsc{Ende} Wohnung ist $\Bsec15$ östlich von \textsc{Köppe}'s Garten. Da die Witterung nicht die günstigste war, so musste man bisweilen zu einzelnen Höhen seine Zuflucht nehmen, um die Zeitbestimmung zu erhalten, worin auch wahrscheinlich die kleinen Differenzen zu suchen sind, welche sich in der Bestimmung der Länge von Braunschweig finden. Diese Bestimmungen laufen also:
\clearpage\SourceLeaf{267}\HistoricalHead{262}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. VERÖFFENTLICHUNGEN UND BRIEFWECHSEL.}
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c|rrr|rrr|r}
\hline\hline
1803&\multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\auf Seeberg}}&\multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\in Braunschweig}}&\shortstack{Länge in Zeit\\westl. v. Seeberg}\\\hline\hline
9. August&$9^{\mathrm h}$&$11^{\mathrm m}$&$\Bsec31$&$9^{\mathrm h}$&$10^{\mathrm m}$&$\Bsec{16}4$&$\Bsec{46}7$\\
&&21&$2{,}5$&&20&$16{,}3$&$46{,}2$\\
&&31&$2{,}9$&&30&$16{,}3$&$46{,}7$\\
&&41&$3{,}3$&&40&$16{,}2$&$47{,}1$\\
&&51&$2{,}6$&&50&$15{,}7$&$46{,}9$\\
&10&1&$3{,}4$&10&0&$16{,}3$&$47{,}1$\\\hline
\multicolumn{4}{l}{Anzahl d. Sign. 6}&\multicolumn{4}{r}{Mittel\quad$\Bsec{46}{78}$}\\\hline
15. August&$9^{\mathrm h}$&$1^{\mathrm m}$&$\Bsec{26}3$&$9^{\mathrm h}$&$0^{\mathrm m}$&$\Bsec{40}9$&$\Bsec{45}4$\\
&&10&$27{,}1$&&9&$40{,}9$&$46{,}2$\\
&&20&$26{,}5$&&19&$41{,}0$&$45{,}5$\\
&&30&$26{,}1$&&29&$41{,}1$&$45{,}0$\\
&&40&$26{,}4$&&39&$41{,}5$&$44{,}9$\\
&&50&$26{,}7$&&49&$41{,}8$&$44{,}9$\\\hline
\multicolumn{4}{l}{Anzahl d. Sign. 6}&\multicolumn{4}{r}{Mittel\quad$\Bsec{45}{32}$}\\\hline
\end{tabular}
\end{center}
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c|rrr|rrr|r}
17. August&$9^{\mathrm h}$&$0^{\mathrm m}$&$\Bsec{24}0$&$8^{\mathrm h}$&$59^{\mathrm m}$&$\Bsec{36}3$&$\Bsec{47}7$\\
&&10&$24{,}4$&9&9&$36{,}1$&$48{,}3$\\
&&20&$24{,}5$&&19&$36{,}3$&$48{,}2$\\
&&30&$24{,}3$&&29&$35{,}8$&$48{,}5$\\
&&40&$24{,}5$&&39&$36{,}0$&$48{,}5$\\
&&50&$25{,}0$&&49&$36{,}4$&$48{,}6$\\
&10&0&$25{,}4$&&59&$36{,}5$&$48{,}9$\\\hline
\multicolumn{4}{l}{Anzahl d. Sign. 7}&\multicolumn{4}{r}{Mittel\quad$\Bsec{48}{39}$}\\\hline
18. August&$6^{\mathrm h}$&$20^{\mathrm m}$&$\Bsec{18}0$&$6^{\mathrm h}$&$19^{\mathrm m}$&$\Bsec{28}3$&$\Bsec{49}7$\\
&&30&$18{,}4$&&29&$28{,}3$&$50{,}1$\\
&&40&$18{,}9$&&39&$28{,}6$&$50{,}3$\\
&&50&$18{,}6$&&49&$28{,}3$&$50{,}3$\\
&7&0&$18{,}6$&&59&$28{,}3$&$50{,}3$\\\hline\hline
\multicolumn{4}{l|}{Anzahl d. Sign. 5}&\multicolumn{3}{l}{Am 18. August}&$\Bsec{50}{14}$\\
\multicolumn{4}{l|}{\phantom{Anzahl}»\quad»\quad»\quad7}&\multicolumn{3}{l}{\phantom{Am}»\quad17.\quad»}&$48{,}39$\\
\multicolumn{4}{l|}{\phantom{Anzahl}»\quad»\quad»\quad6}&\multicolumn{3}{l}{\phantom{Am}»\quad15.\quad»}&$45{,}32$\\
\multicolumn{4}{l|}{\phantom{Anzahl}»\quad»\quad»\quad6}&\multicolumn{3}{l}{\phantom{Am}»\quad9.\quad»}&$46{,}78$\\\hline
\multicolumn{4}{l}{Anzahl d. Sign. 24}&\multicolumn{4}{r}{Mittel\quad$\Bsec{47}{66}$}
\end{tabular}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[Handschriftliche Bemerkung von \textsc{Gauss} in seinem Exemplar:]
\[
\begin{array}{lrrr}
\text{\textsc{Köppens} Garten}&9.&5&\Bsec{50}{30}\\
&10.&7&47{,}70\\
&15.&7&51{,}21\\
&17.&7&46{,}07\\
&18.&8&48{,}11\\
&22.&5&51{,}30\\
&25.&7&49{,}30\\\cline{2-4}
&&46&\Barc{49}{14}.
\end{array}
\]
}\endgroup
\clearpage\SourceLeaf{268}\HistoricalHead{263}{R}{LÄNGENBESTIMMUNG VON BRAUNSCHWEIG, HELMSTÄDT UND WOLFENBÜTTEL.}
\noindent\hspace*{\parindent}Nach diesen Beobachtungen liegt die Wohnung des Freyh. von \textsc{Ende} in Braunschweig $32^{\mathrm m}\,\Bsec{47}{34}$ von Paris, oder geographische Länge von Ferro $28^0\,11'\,50''$, und Kaufmann \textsc{Köppe}'s Garten $32^{\mathrm m}\,\Bsec{48}{84}$\textsuperscript{[*)]} oder von Ferro $28^0\,12'\,\Barc{12}5$.
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Von \textsc{Gauss}' Hand in seinem Exemplar verbessert in] $32^{\mathrm m}\,45^{\mathrm s}\,86$.}\endgroup

Auch hier ergiebt sich dieselbe Probe wie bey Magdeburg. Dr. \textsc{Gauss} beobachtete nämlich die Bedeckung desselben Sterns $\varepsilon$ im Widder vom Monde\textsuperscript{[**)]}. Stellen wir die vom Can. \textsc{David} berechneten wahren Conjunctions-Zeiten abermahls zusammen, und leiten die Längenunterschiede daraus ab, so kommt aus dieser Beobachtung der Längenunterschied von Braunschweig mit Paris aus der Beobachtung
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Im Briefe an \textsc{Olbers} vom 12. August 1803 schreibt \textsc{Gauss}:] Am $9^{\mathrm{ten}}$ habe ich auch Austritt von $\varepsilon$ Arietis beobachtet $10^{\mathrm h}\,38^{\mathrm m}\,\Bsec{39}5$ m[ittlere] Z[eit], wie ich glaube \textls[120]{sehr} gut; von \textsc{Ende} sah ihn mit einem nur sehr nothdürftig aufgestellten oder vielmehr aufgehängten, vielleicht auch an sich schwächern Fernrohr $8^{\mathrm s}$ später. Sollten Sie den Austritt auch beobachtet [haben], so bitte ich um die Communication. [Vgl. auch Monatl. Corresp., Band VIII, S. 468.]}\endgroup
\begin{center}
\begin{tabular}{lr}
von Magdeburg&$32^{\mathrm m}\,\Bsec{45}5$\\
\phantom{von }Wien&$32\quad50{,}0$\\
\phantom{von }Prag&$32\quad40{,}5$\\
\phantom{von }Leipzig&$32\quad39{,}3$\\
\phantom{von }Danzig&$32\quad50{,}0$\\\cline{1-2}
\phantom{von }Mittel&$32^{\mathrm m}\,\Bsec{45}1$
\end{tabular}
\end{center}
\noindent welche astronomische Bestimmung $\Bsec2{99}$\textsuperscript{[***)]} von der terrestrischen abweicht. Merkwürdig ist, dass die Braunschweiger und Magdeburger Beobachtung dieser Sternbedeckung den Längenunterschied für beyde Städte am genauesten gibt. Noch eine andere Prüfung dieser Länge machte Dr. \textsc{Gauss}, indem er auf \textsc{Köppe}'s Garten Azimuthe des Brocken mit seinem Sextanten gemessen hatte. Verbunden mit der Polhöhe $52^0\,15'\,30''$ berechnete er daraus den Längenunterschied $\Bsec{22}9$. Da Seeberg $\Bsec{27}0$ östlich von dem Brocken liegt, so folgt daraus $\Bsec{49}9$ für Seeberg und Braunschweig. Die terrestrische Bestimmung weicht hiervon $\Bsec23$ ab.
\begingroup\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Von \textsc{Gauss}' Hand in seinem Exemplar verbessert in] $\Bsec07$.}\endgroup

\begingroup\raggedright Die Breite seiner Wohnung bestimmte der Freyherr v. E. aus vielen Circum-Meridianhöhen der Sonne folgendermassen:\par\endgroup
\clearpage\SourceLeaf{269}\HistoricalHead{264}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. VERÖFFENTLICHUNGEN UND BRIEFWECHSEL.}
\begin{center}
\begin{tabular}{rrrr}
1803&6.&Aug.&$52^0\,15'\,\Barc{47}6$\\
»&7.&»&$55{,}1$\\
»&16.&»&$55{,}2$\\\hline
\multicolumn{3}{l}{Mittel}&$52^0\,15'\,\Barc{52}6$.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Dr. \textsc{Gauss} hat die Polhöhe auf \textsc{Köppe}'s Garten im vorigen Sommer $52^0\,15'\,35''$ gefunden; fast dasselbe folgt aus der Reduction der Polhöhe seiner vorigen Wohnung, die er $52^0\,16'\,5''$ bestimmt hatte und die $30''$ nördlicher liegt. Ich habe im Sept[ember] 1800 diese Breite im Hotel d'Angleterre $52^0\,15'\,43''$ beobachtet (M. C., II. Bd., S. 562). Daraus würde die Breite vom Dr. \textsc{Gauss} etwas kleiner werden, hingegen nach obiger Bestimmung des Freyh. v. \textsc{Ende} in seiner Wohnung etwas grösser.\}
\begin{center}\textls[100]{\{2. Helmstädt.\}}\end{center}
\noindent\hspace*{\parindent}\{Den 18. August [1803] verfügten sich der Geh. R. von \textsc{Ende} und Dr. \textsc{Gauss} nach Helmstädt, und, nachdem sie daselbst in des Hofraths \textsc{Pfaff} Garten ein Dutzend correspondirende Sonnenhöhen genommen hatten, beobachteten sie hierauf des Abends am 19. Aug. folgende Brocken-Signale:
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c|rrr|rrr|r}
\hline\hline
1803&\multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\auf Seeberg}}&\multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\in Helmstädt}}&\shortstack{Länge in Zeit\\östl. v. Seeberg}\\\hline\hline
19. August&$6^{\mathrm h}$&$0^{\mathrm m}$&$\Bsec{16}5$&$6^{\mathrm h}$&$1^{\mathrm m}$&$\Bsec{24}7$&$1^{\mathrm m}\quad\Bsec82$\\
&&20&$16{,}2$&&21&$24{,}9$&$8{,}7$\\
&&30&$16{,}2$&&31&$24{,}6$&$8{,}4$\\
&&40&$16{,}0$&&41&$25{,}1$&$9{,}1$\\
&&50&$16{,}5$&&51&$25{,}1$&$8{,}6$\\
&7&0&$16{,}7$&7&1&$25{,}2$&$8{,}5$\\
&9&10&$16{,}6$&9&11&$26{,}9$&$10{,}3$\\
&&20&$16{,}2$&&21&$26{,}8$&$10{,}6$\\
&&30&$16{,}6$&&31&$26{,}7$&$10{,}1$\\
&&40&$16{,}7$&&41&$26{,}9$&$10{,}2$\\
&&50&$17{,}1$&&51&$26{,}7$&$9{,}6$\\\hline
\multicolumn{4}{l}{Anzahl d. Sign. 11}&\multicolumn{4}{r}{Mittel\quad$1^{\mathrm m}\quad\Bsec9{30}$}
\end{tabular}
\end{center}
\clearpage\SourceLeaf{270}\HistoricalHead{265}{R}{LÄNGENBESTIMMUNG VON BRAUNSCHWEIG, HELMSTÄDT UND WOLFENBÜTTEL.}
\noindent\hspace*{\parindent}Den 21. August wurden correspondirende Höhen im Gasthofe zum Erbprinzen, und hierauf folgende Signale beobachtet:
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c|rrr|rrr|r}
\hline\hline
1803&\multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\auf Seeberg}}&\multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\in Helmstädt}}&\shortstack{Länge in Zeit\\östl. v. Seeberg}\\\hline\hline
21. August&$9^{\mathrm h}$&$10^{\mathrm m}$&$\Bsec56$&$9^{\mathrm h}$&$11^{\mathrm m}$&$\Bsec{14}5$&$1^{\mathrm m}\quad\Bsec89$\\
&&20&$5{,}5$&&21&$14{,}2$&$8{,}7$\\
&&30&$5{,}6$&&31&$14{,}6$&$9{,}0$\\
&&40&$5{,}8$&&41&$14{,}3$&$8{,}5$\\
&&50&$6{,}0$&&51&$14{,}4$&$8{,}4$\\
&10&0&$5{,}5$&10&1&$14{,}5$&$9{,}0$\\\hline
\multicolumn{4}{l}{Anzahl d. Sign. 6}&\multicolumn{4}{r}{Mittel\quad$1^{\mathrm m}\Bsec8{75}$}
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Da des Hofraths \textsc{Pfaff} Garten, und der Gasthof zum Erbprinzen ungefähr in demselben Meridian liegen, so kann man für den Längenunterschied zwischen Seeberg und Helmstädt setzen $1^{\mathrm m}\Bsec9{03}$, welches von Paris macht $34^{\mathrm m}\Bsec{44}{03}$, oder Länge von Ferro $28^0\,41'\,\Barc0{45}$.

Den 19. August wurden in des Hofraths \textsc{Pfaff} Garten acht Circum-Meridianhöhen der Sonne beobachtet, welche für die Polhöhe dieses Ortes gaben $52^0\,13'\,\Barc{37}7$. Acht dergleichen Höhen den 21. Aug. im Gasthofe zum Erbprinzen genommen, gaben die Polhöhe $52^0\,13'\,\Barc{51}5$. Auf meiner Harzreise im Jahr 1793 fand ich durch einige Winkel-Beobachtungen auf dem Brocken die Breite durch Interpolation für die Hauptkirche in Helmstädt $52^0\,12'\,58''$, für die Länge $28^0\,40'\,10''$, welches für die Methode, nach welcher ich diese Bestimmungen gemacht und berechnet hatte (Berl. Astr. Jahrb., 1799, S. 141) immer sehr genau ist.\}
\begin{center}\textls[100]{\{3. Wolfenbüttel.\}}\end{center}
\noindent\hspace*{\parindent}\{In Wolfenbüttel wurden den 25. August in des Drosten von \textsc{Rodenberg} Pavillon, nahe beim Schlosse, sechzehn Paar correspondirende Sonnenhöhen, und hierauf folgende Feuer-Signale beobachtet:
\HistoricalFoot{XI\textsubscript{1}.}{34}
\clearpage\SourceLeaf{271}\HistoricalHead{266}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. VERÖFFENTLICHUNGEN UND BRIEFWECHSEL.}
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c|rrr|rrr|r}
\hline\hline
1803&\multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\auf Seeberg}}&\multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\in Wolfenbüttel}}&\shortstack{Länge in Zeit\\westl. v. Seeberg}\\\hline\hline
25. August&$8^{\mathrm h}$&$59^{\mathrm m}$&$\Bsec{41}7$&$8^{\mathrm h}$&$58^{\mathrm m}$&$\Bsec{54}8$&$\Bsec{46}9$\\
&9&9&$41{,}6$&9&8&$53{,}9$&$47{,}6$\\
&&19&$41{,}5$&&18&$54{,}0$&$47{,}5$\\
&&29&$41{,}8$&&28&$54{,}1$&$47{,}7$\\
&&39&$41{,}9$&&38&$54{,}2$&$47{,}7$\\
&&49&$41{,}9$&&48&$54{,}6$&$47{,}3$\\
&&59&$42{,}1$&&58&$54{,}3$&$47{,}8$\\\hline
\multicolumn{4}{l}{Anzahl d. Sign. 7}&\multicolumn{4}{r}{Mittel\quad$\Bsec{47}{50}$}
\end{tabular}
\end{center}
\noindent welches von Paris östliche Länge $32^{\mathrm m}\Bsec{47}5$ und die Länge von Ferro gibt $28^0\,11'\,\Barc{52}5$. Zehn Meridianhöhen der Sonne in Wolfenbüttel gaben die Polhöhe $52^0\,9'\,29''$. Meine Bestimmung von Wolfenbüttel vom Brocken aus und durch genommene Winkel interpolirt, gibt Breite $52^0\,8'\,44''$, Länge $28^0\,11'\,39''$.\}
\clearpage\endgroup

\clearpage\begingroup
\hypertarget{orig-native-271-II}{}
\HistoricalHead{266}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. VERÖFFENTLICHUNGEN UND BRIEFWECHSEL.}
\def\Bsec#1#2{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\def\BCeres{\mathord{\tikz[baseline=-.2ex,x=1em,y=1em,line width=.045em]{
  \draw (.40,.47) .. controls (.30,.66) and (.02,.58) .. (.04,.36) .. controls (.06,.20) and (.25,.18) .. (.35,.29);
  \draw (.32,.34)--(.32,-.02);
  \draw (.19,.10)--(.46,.10);}}}
\def\BJuno{\mathord{\tikz[baseline=-.2ex,x=1em,y=1em,line width=.045em]{
  \draw (.23,.72)--(.23,-.04);
  \draw (.05,.63)--(.41,.39) (.05,.39)--(.41,.63);
  \draw (.06,.13)--(.40,.13);}}}
\begin{center}
[II.]\\[.6em]
[BEOBACHTUNGEN VON PLANETEN.]\\[.7em]
\textsc{Gauss} an \textsc{Olbers}.
\end{center}
\begin{center}\small
\rule{.94\linewidth}{.35pt}\\
{}[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II\textsubscript{1}, 1900, S. 201—202, 234, 236, 251.]\\
\rule{.94\linewidth}{.35pt}
\end{center}
\begin{center}Braunschweig, 7. September 1804. — [Beobachtungen der Ceres.]\end{center}
\noindent . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Endlich habe ich auch zum erstenmale das Vergnügen gehabt, unsre $\BCeres$ hier in Braunschweig zu beobachten. Den 29. August ging sie 32 Ceti um $11^{\mathrm h}18^{\mathrm m}2^{\mathrm s}$ nach einem Mittel aus 3 gut harmonirenden Beobb. $\Bsec{23}5$ vor und war um $11^{\mathrm h}31^{\mathrm m}11^{\mathrm s}$ um $1'3''$ nördlicher. Daraus finde ich
\begin{center}\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{rlrl}
&&&Differenz von d. Ephem.\\
$11^{\mathrm h}18^{\mathrm m}2^{\mathrm s}$ t. m.&AR app.&$15^0\;0'\,32''$&$-7'\,32''$\\
&Decl. app.&$9^0\,55'\,23''$ austr.&$+4'\;3''$.
\end{tabular}
\end{center}
\clearpage\SourceLeaf{272}\HistoricalHead{267}{R}{BEOBACHTUNGEN VON PLANETEN IN BRAUNSCHWEIG.}
\noindent\hspace*{\parindent}. . . . . . Vorgestern habe ich die $\BCeres$ wieder beob[achtet]; allein die Beobb., welche unterbrochen wurden, stimmten schlecht. Nach einer folgte sie
\begin{center}um $11^{\mathrm h}1^{\mathrm m}$ auf 28 Ceti $22^{\mathrm s}$ und ging vor 30 voraus $78^{\mathrm s}$\end{center}
\noindent nach der $2^{\mathrm{ten}}$
\begin{center}um $11^{\mathrm h}16^{\mathrm m}$ auf 28 Ceti $19^{\mathrm s}$ und ging voraus vor $30:81^{\mathrm s}$.\end{center}
\noindent Decl. aus beiden Beobb. im Mittel $10^0\,36'\,52''$. Doch ist diese noch zweifelhafter, da der Declinationsunterschied gerade sehr unvortheilhaft für den Durchmesser des Gesichtsfeldes war. . . . . . .
\begin{center}Braunschweig, 23. November 1804. — [Beobachtungen der Juno.]\end{center}
\noindent . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Ich selbst habe die Juno noch am 16., 18., 19. beobachtet und mit dem $\ast$ 8. Grösse, der nördl[ich] folgte, verglichen. Die Beobachtungen sind aber alle nicht sehr zuverlässig, besonders die Declination
\begin{center}\small\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{r rrr rrr rrr l}
&\multicolumn{3}{c}{M[ittlere] Z[eit]}&&&&&&&\\
Nov. 16.&$6^{\mathrm h}$&$39^{\mathrm m}$&$56^{\mathrm s}$&$356^0$&$17'$&$58''$&$10^0$&$59'$&$25''$&\\
18.&6&21&6&356&33&56&10&58&41&\\
19.&6&4&43&356&42&47&10&58&34&wohl zu gross
\end{tabular}
\end{center}
\noindent u[nd] nur auf Eine Beobachtung gegründet. . . . . . .
\begin{center}Braunschweig, 7. December 1804. — [Beobachtung der Ceres.]\end{center}
\noindent . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Ceres habe ich am 4. Dec[ember] gleichfalls beobachtet:
\begin{center}$7^{\mathrm h}10^{\mathrm m}\qquad 2^0\,48'\,9''\qquad 10^0\,57'\,45''.$\end{center}
\noindent Die Ephemeride gibt also die AR $6'$ zu klein, die Decl. $3\tfrac34{}'$ zu gross. . . . .
\begin{center}Braunschweig, 7. December 1804. — [Beobachtung der Juno.]\end{center}
\noindent\hspace*{\parindent}Seit meinem letzten Briefe . . . sind mir noch gar keine auswärtige Beobb. der Juno wieder zugekommen; Ihre vom 18. Nov. und die Seeberger vom 6. Nov. waren also die letzten. Da ich indess wünschte, meinen astronomischen Freunden eine verbesserte Ephemeride mittheilen zu können, so habe ich
\HistoricalFoot{}{34\textsuperscript{*}}
\clearpage\SourceLeaf{273}\HistoricalHead{268}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. VERÖFFENTLICHUNGEN UND BRIEFWECHSEL.}
\noindent am 4. Dec. die $\BJuno$ einmal wieder selbst beobachtet und mit 17 Bode und dem darauf folgenden $\ast$ 7. 8. Grösse wiederholt verglichen. Die Position dieser Sterne habe ich selbst aus der \textit{Hist. Cél.} abgeleitet und damit gefunden:
\begin{center}\small
Dec. 4.\quad $6^{\mathrm h}43^{\mathrm m}$ M. Z.\quad AR $359^0\,42'\,17''$\quad D. $10^0\,16'\,3''$.
\end{center}
\noindent Die Beobachtungen stimmten nicht schlecht, doch fällt der etwanige Fehler in der Grösse des Gesichtsfeldes ganz auf die Declination . . . . . .
\begin{center}Braunschweig, 12. Februar 1805. — [Beobachtungen der Juno.]\end{center}
\noindent . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Ich selbst habe die Juno nur noch zweimal beobachtet, am 26. Januar und 1. Febr[uar], am letztern Tage eigentlich nur sie gesehen, da 240 Ceti Bode, womit ich sie ein paarmal verglich, zu nördlich stand, um eine brauchbare Position daraus abzuleiten.

Die Beob. vom 26. Januar ist:
\begin{center}$1805\ \text{Jan.}\ 26.\qquad 7^{\mathrm h}1^{\mathrm m}47^{\mathrm s}\qquad 28^0\,43'\,5''\qquad 2^0\,50'\,53''.$\end{center}
\noindent Ich habe diese Beob., die sich auf 5 Vergl[eichungen] mit einem $\ast$ 8. Gr[össe] $17^0\,58'$, $3^0\,1'$ gründet, noch nicht mit den Elementen verglichen. . . . . . .
\begin{center}\small BEMERKUNGEN.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Zu I. — Der bekannte und einflussreiche Direktor der Seeberger Sternwarte v. \textsc{Zach} erhielt vom Könige von Preussen den Auftrag zu einer Gradmessung, die von der bayerischen Grenze über den Seeberg bei Gotha bis nach Westfalen gehen sollte und über die er in der Monatlichen Correspondenz, Jahrgang 1804 berichtet. Anfang August 1803 ging er auf den Brocken, von wo er fast täglich Pulversignale gab, die von anderen Punkten zum Zwecke von Längenbestimmungen beobachtet wurden. Er hatte auch \textsc{Gauss} gebeten, an diesen Beobachtungen teilzunehmen.

Zu II sind Kreismikrometerbeobachtungen von Planeten zusammengestellt, die aus Braunschweig stammen und die \textsc{Gauss} selbst nicht veröffentlicht hat.
\begin{flushright}\textsc{Brendel}.\end{flushright}
\endgroup
\begin{center}\rule{.24\linewidth}{.5pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\SourceLeaf{274}
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\begin{center}
{\large [VERSCHIEDENE BEOBACHTUNGEN\\IN GÖTTINGEN.]}\\[1em]
NACHLASS, VERÖFFENTLICHUNGEN UND\\BRIEFWECHSEL.
\end{center}
\begin{center}\small
\rule{.92\linewidth}{.35pt}\\
Tagebuch der astronomischen Beobachtungen auf der königl. Sternwarte zu Göttingen.\\
{}[Erster Band; Angefangen] November 1808.\\
\rule{.92\linewidth}{.35pt}
\end{center}
\noindent [1. Seite] 12, 1808 December 18.

\{Austritt des I. $\ObsJupiter$-Trabanten, beobachtet von Herrn Prof[essor] \textsc{Gauss} mit 10 f. Reflector, schwächste Vergr.
\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{l lrrr}
\raisebox{-.5\normalbaselineskip}{um $22^{\mathrm h}29^{\mathrm m}58^{\mathrm s}$ nach Shelton\}\textsuperscript{[*)]} ist in}&Sternzeit&$22^{\mathrm h}$&$31^{\mathrm m}$&$\ObsSec80$\\
&Mittl. Zeit&4&42&$44{,}7$\textsuperscript{[**)]}.
\end{tabular}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Hardings} Handschrift.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Gauss}’ Handschrift.]}\endgroup
\noindent [2. Seite] 55, 1809 September 4.

Der Eintritt von $\lambda$ Geminorum geschah unter dem Horizont; der Austritt wurde beobachtet am dunkeln aber sichtbaren Mondsrande
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{l r|l}
von Herrn Dr. \textsc{Schumacher} mit&&also in $\ast$-Zeit $(1^{\mathrm m}\ObsSec{47}{18}+\text{Uhrzeit})$\\
\quad Short&$0^{\mathrm h}28^{\mathrm m}\ObsSec{13}3$&$0^{\mathrm h}30^{\mathrm m}\ObsSec0{48}=13^{\mathrm h}35^{\mathrm m}\ObsSec86$ M. Z.\\
von mir mit Herschel&$28\;13{,}5$&$30\;0{,}68=13\;35\;8{,}8$\\
von Herrn Professor \textsc{Harding}&&\\
\quad mit gr. Dollond&$28\;14{,}0$&$30\;1{,}18=13\;35\;9{,}3$.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Sehr gute Beobachtung\textsuperscript{[***)]}.
\begingroup\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Vgl. auch Brief von \textsc{Gauss} an \textsc{Olbers} vom 12. September 1809 und an \textsc{Bessel} vom gleichen Tage.]}\endgroup
\clearpage\SourceLeaf{275}\HistoricalHead{270}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. NACHLASS.}
\noindent [3. Seite] 58, 1809 October 3.

Bei zieml[ich] heitrer Luft, wiewohl späterhin ein starker Nebel sich verbreitete, wurde die Vesta viermal mit einem Sterne der \textit{Histoire Céleste} $a$, p. 253, 1797 Febr. 17
\begin{center}\begin{tabular}{c|c|c|c|c}
8&$6^{\mathrm h}56^{\mathrm m}\ObsSec{33}5$&$6^{\mathrm h}57^{\mathrm m}\ObsSec24$&—&$28^0\,57'\,20''$
\end{tabular}\end{center}
\noindent verglichen; ein anderer anonymer Stern, $b$, [der] etwa $15'$ nördlicher stehen mochte, wurde mitbeobachtet. Vesta hatte die 8. Grösse
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{r r l|r r|r r}
\multicolumn{3}{c}{$\ObsVesta$}&\multicolumn{2}{c}{$a$}&\multicolumn{2}{c}{$b$}\\\hline
$2^{\mathrm h}\;1^{\mathrm m}53^{\mathrm s}$&$4^{\mathrm m}37^{\mathrm s}$&S[üdl.]&$4^{\mathrm m}47^{\mathrm s}\mathord{:}\mathord{:}\mathord{:}$&$7^{\mathrm m}25^{\mathrm s}$&$6^{\mathrm m}\;\ObsSec55$&$8^{\mathrm m}\ObsSec{53}5$\\
$13\quad2$&$16\quad1$&&$15\quad50$&$18\quad50{,}5$&$17\quad51$&$19\quad38$\\
$29\quad19$&$30\quad36$&S&$32\quad16$&$33\quad17$&$32\quad41$&$35\quad38$\\
$40\quad25{,}5$&$43\quad23$&&$43\quad14$&$46\quad11$&$44\quad52$&$47\quad21$\\
$55\quad11$&$56\quad53{,}5$&N&$57\quad52$&$59\quad46$&—&—
\end{tabular}
\end{center}
\noindent Reduction des Sterns $a$ aus der \textit{Histoire Céleste} . . . $[\alpha]$ appar. $104^0\,29'\,\ObsArc3{82}$ $[\delta\ \text{app.}]$ $19^0\,50'\,\ObsArc{17}{22}$.
\begin{center}\small
\begin{minipage}[t]{.49\linewidth}\centering
Es ging also $\ObsVesta$ dem $a$ vor:\\[.4em]
$\left.\begin{array}{lrrr}
\text{Uhrzeit}&2^{\mathrm h}&28^{\mathrm m}&\ObsSec{12}9\\
\ast\ \mathrm Z.&2&33&16{,}9\\
\mathrm{M.\ Z.}&13&44&3
\end{array}\right\}\ \text{um}\ 2^{\mathrm m}\ObsSec{48}5$\\[.5em]
$[\alpha=]\ 103^0\,46'\,\ObsArc{56}3$
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}\centering
und war nördlicher als $a$:\\[.4em]
Uhrzeit $2^{\mathrm h}42^{\mathrm m}\ObsSec{59}9:$ [um] $\ObsArc{54}1$\\[3.3em]
$[\delta=]\ 19^0\,51'\,\ObsArc{11}3$.
\end{minipage}
\end{center}
\noindent\hspace*{\parindent}Nach der ersten Beob. der Stern $b$ $16'12''$ N[ördlich] von der $\ObsVesta$; nach 2. und 4. [Beobachtung] folgt $b$ $1^{\mathrm m}\ObsSec{24}1$ dem $a$.
\medskip\noindent [4. Seite] 60, 1809 October 4.

Vergleichung der Vesta mit dem Stern $a$ von gestern
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{r r l|r r l}
\multicolumn{3}{c}{$\ObsVesta$}&\multicolumn{2}{c}{$a$}&\\\cline{1-5}
$1^{\mathrm h}55^{\mathrm m}23^{\mathrm s}$&$58^{\mathrm m}20^{\mathrm s}$&N[ördlich]&$57^{\mathrm m}13^{\mathrm s}$&$60^{\mathrm m}10^{\mathrm s}$&\\
$2\quad2\quad8$&$2\quad49$&&$3\quad55$&$4\quad43$&\\
$6\quad30$&$9\quad29$&&$8\quad20$&$11\quad18{,}5$&\\
$15\quad48$&$16\quad43$&S&$17\quad40$&$18\quad30$&\\
$30\quad16$&$32\quad19$&N&$32\quad4$&$34\quad11$&[Beob.] Dr. \textsc{Schumacher}.
\end{tabular}
\end{center}
\clearpage\SourceLeaf{276}\HistoricalHead{271}{R}{VERSCHIEDENE BEOBACHTUNGEN IN GÖTTINGEN.}
\begin{center}\small
\begin{minipage}[t]{.49\linewidth}\centering
Also $\ObsVesta$ geht $a$ vor\\[.4em]
\setlength{\tabcolsep}{2pt}\begin{tabular}{lrrrl}
Uhrzeit&$2^{\mathrm h}$&$2^{\mathrm m}$&$\ObsSec{25}5$&[um] $1^{\mathrm m}\ObsSec{49}9$\\
$\ast$ Zeit&2&7&$32{,}0$&\\
M. Z.&13&14&27&
\end{tabular}\\[.5em]
$[\alpha=]\ 104^0\,1'\,\ObsArc{35}6$
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}\centering
$\ObsVesta$ ist nördlicher als $a$:\\[.4em]
\setlength{\tabcolsep}{2pt}\begin{tabular}{lrrrl}
{}[Uhrzeit]&$2^{\mathrm h}$&$9^{\mathrm m}$&$\ObsSec{22}0$&[um] $\ObsArc{11}7$\\
{}[$\ast$ Zeit]&2&14&$28{,}5$&
\end{tabular}\\[1.7em]
$[\delta=]\ 19^0\,50'\,\ObsArc{28}9$
\end{minipage}
\end{center}
\noindent\hspace*{\parindent}Mira Ceti heute Abend 5. 6. Grösse.
\clearpage\endgroup

\clearpage\begingroup
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\hypertarget{orig-native-276-5}{}
\HistoricalHead{271}{R}{VERSCHIEDENE BEOBACHTUNGEN IN GÖTTINGEN.}
\def\ObsMoon{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.04em]{
  \draw (.42,.69) .. controls (-.06,.68) and (-.06,.05) .. (.42,.04);
  \draw (.42,.69) .. controls (.10,.59) and (.10,.14) .. (.42,.04);}}}
\def\ObsCeresR{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.10,.52) .. controls (.22,.76) and (.47,.64) .. (.44,.43) .. controls (.42,.25) and (.23,.22) .. (.13,.33);
  \draw (.19,.34)--(.19,-.05);
  \draw (.05,.10)--(.33,.10);}}}
\noindent [5. Seite] 98, 1810 August 23.

\{Austritt Nr. 130 Tauri Flamst. am dunkeln $\ObsMoon$-Rande
\begin{center}\begin{tabular}{rrrll}
$23^{\mathrm h}$&$32^{\mathrm m}$&$\ObsSec{37}5$&\textsc{Gauss}&10 f. Herschel\\
&32&$37{,}8$&\textsc{Harding}&5 f. Geffken
\end{tabular}\end{center}
\noindent bei völlig heiterm Himmel. Sehr gute Beob.

Beim Eintritt am hellen $\ObsMoon$-Rande zitterte der $\ObsMoon$ zu sehr in den Dünsten des Horizonts, so dass der Stern kurz vor dem Eintritte unsichtbar ward.
\begin{center}\begin{tabular}{rr rrr l}
Wahrer Austritt in $\ast$ Zeit&$=$&$23^{\mathrm h}$&$37^{\mathrm m}$&$\ObsSec{45}{36}$&[G]\\
Mittl. Zeit&$=$&13&31&$10{,}46$&G\\
&&&&$10{,}8$&H\}\textsuperscript{[*)]}.
\end{tabular}\end{center}
\medskip\noindent [6. Seite] 109, 1810 September 18.
\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{lrll}
\{Eintritt $\alpha$ Tauri am hellen $\ObsMoon$-Rande&$22^{\mathrm h}19^{\mathrm m}\ObsSec{25}7$&H[\textsc{arding}]&5 f. Reflect.\\
&$26{,}2$&G[\textsc{auss}]&10 f. Reflect.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Austritt $\alpha$ Tauri am dunkeln $\ObsMoon$-Rande $23^{\mathrm h}14^{\mathrm m}\ObsSec{49}0$ G. und H.\}\textsuperscript{[*)]}.
\begin{center}\small\setlength{\arraycolsep}{3pt}
$\begin{array}{lrrrl}
\text{Sternzeit Eintritt}&22^{\mathrm h}&25^{\mathrm m}&\ObsSec{41}{07}&\text{\textsc{Harding}}\\
&&25&41{,}37&\text{\textsc{Gerling}}\\
&&25&41{,}57&\text{\textsc{Gauss}}\\
\hfill\text{Austritt}&23&21&4{,}51&\mathrm{H.\ G.\ G.}
\end{array}\quad
\left.\begin{array}{rrr}
10^{\mathrm h}&37^{\mathrm m}&\ObsSec43\\
&&4{,}6\\
&&4{,}8\\
11&32&18{,}7
\end{array}\right\}\begin{array}{l}
\text{\textsuperscript{[**)]}}\\
\mathrm{M.\ Z.}\\
\phantom{\mathrm{M.\ Z.}}\\
\phantom{\mathrm{M.\ Z.}}
\end{array}$
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Harding}’s Handschrift.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Gauss}’ Handschrift.]}\endgroup
\medskip\noindent [7. Seite] 126, 1811 Febr. 21.

Heute Abends wurde Ceres zweimal mit zwei Sternen der \textit{Hist. Cél.} verglichen, die dort pag. 65 so beobachtet sind:
\clearpage\SourceLeaf{277}\HistoricalHead{272}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. NACHLASS UND BRIEFWECHSEL.}
\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{lr|c|c|rrr|c|rrr|}
1794 April 25&7&$a$&—&$10^{\mathrm h}$&$28^{\mathrm m}$&$\ObsSec{45}3$&$29'16''$&$22^0$&$3'$&$25''$\\
&9&$b$&&&29&$50{,}5$&&22&5&5
\end{tabular}.
\end{center}
\noindent Meine Beobachtungen waren folgende:
\begin{center}\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{rr|rr|rr|}
\multicolumn{2}{c}{$a$}&\multicolumn{2}{c}{$\ObsCeresR$}&\multicolumn{2}{c}{$b$}\\
$5^{\mathrm h}47^{\mathrm m}21^{\mathrm s}$&$50^{\mathrm m}7^{\mathrm s}$&$5^{\mathrm h}48^{\mathrm m}30^{\mathrm s}$&$56^{\mathrm m}56^{\mathrm s}$&$48^{\mathrm m}24^{\mathrm s}$&$51^{\mathrm m}\ObsSec{14}8$\\
$51\quad58$&$55\quad4$&$52\quad55$&$56\quad5$&$53\quad8$&$56\quad6$
\end{tabular}.
\end{center}
\medskip\noindent [8. Seite] 127, 1811 März 1\textsuperscript{[*)]}.

Der Austritt des $\alpha$ Tauri hinterm hellen Mondsrande
\begin{center}\begin{tabular}{l lrrr}
$8^{\mathrm h}17^{\mathrm m}15^{\mathrm s}$ Uhrzeit&Sternzeit&$8^{\mathrm h}$&$22^{\mathrm m}$&$\ObsSec{19}{89}$\\
&M. Z.&9&47&$16{,}4$.
\end{tabular}\end{center}
\medskip\noindent [9. Seite] 127, 1811 März 7.\textsuperscript{[*)]}.
\begin{center}\small\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{l|l|r|r|}
Eintritt o Leonis am&&Sternzeit&M. Z.\\
\quad dunkeln Rande&$10^{\mathrm h}36^{\mathrm m}41^{\mathrm s}$&$10^{\mathrm h}41^{\mathrm m}\ObsSec{45}{52}$&$11^{\mathrm h}42^{\mathrm m}\ObsSec{43}8$\\
Austritt&$11\quad47\quad7$ vielleicht $1^{\mathrm s}$ zu spät&$11\quad52\quad11{,}52$&$12\quad52\quad58{,}2$
\end{tabular}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. auch Brief von \textsc{Gauss} an \textsc{Schumacher} vom 10. März 1811 und an \textsc{Olbers} vom 12. März 1811; der letztere wurde erst 1921 in einem Buche der Kiewer Sternwartenbibliothek aufgefunden und von \textsc{Grawe} im Jahresbericht der Neurussischen Naturforschenden Gesellschaft 1921 veröffentlicht; er wird auch in diesem Bande in der Abteilung Varia abgedruckt werden.]}\endgroup
\clearpage\endgroup

\clearpage\begingroup
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\def\ObsJuno{\mathord{\tikz[baseline=-.2ex,x=1em,y=1em,line width=.045em]{
  \draw (.23,.72)--(.23,-.04);
  \draw (.05,.63)--(.41,.39) (.05,.39)--(.41,.63);
  \draw (.06,.13)--(.40,.13);}}}
\hypertarget{orig-native-277-10}{}
\HistoricalHead{272}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. NACHLASS UND BRIEFWECHSEL.}
\noindent [10. Seite] 134, 1811 Mai 11.

Heute Abend bei sehr heiterm Himmel wurde die Vesta aufgesucht: ein Stern 7. Gr[össe] $1^0$ östlich von dem Platze, der von Herrn Prof[essor] \textsc{Harding} berechneten Ephemeride wurde dafür angenommen und mit vier Sternen der \textit{Hist. Cél.} verglichen, die pag. 346 so vorkommen:
\begin{center}\begin{tabular}{c|rrr|rrr}
$a$&$16^{\mathrm h}$&$21^{\mathrm m}$&$\ObsSec{14}{21}$&$60^0$&$46'$&$38''$\\
$b$&16&22&$15\;60$&61&8&58\\
$c$&16&22&$35\;90$&60&54&48\\
$d$&16&26&$37\;89$&60&14&24
\end{tabular}\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{rr|rr|rr|rr|rr}
\multicolumn{2}{c}{$a$}&\multicolumn{2}{c}{$b$}&\multicolumn{2}{c}{$c$}&\multicolumn{2}{c}{$\ObsVesta$}&\multicolumn{2}{c}{$d$}\\
$1^{\mathrm h}16^{\mathrm m}26^{\mathrm s}$&—&$16^{\mathrm m}49^{\mathrm s}$&$19^{\mathrm m}24^{\mathrm s}$&$17^{\mathrm m}16^{\mathrm s}$&$19^{\mathrm m}39^{\mathrm s}$&$21^{\mathrm m}22^{\mathrm s}$&$23^{\mathrm m}41^{\mathrm s}$&&\\
&&$28\quad32$&$29\quad28$&&&$32\quad21{,}5$&$34\quad27$&&\\
&&&&&&$49\quad25$&$50\quad22$&$50^{\mathrm m}25^{\mathrm s}$&$52^{\mathrm m}30^{\mathrm s}$
\end{tabular}\end{center}
\clearpage\SourceLeaf{278}\HistoricalHead{273}{R}{VERSCHIEDENE BEOBACHTUNGEN IN GÖTTINGEN.}
\noindent Hieraus beiläufig
\begin{center}\begin{tabular}{r lrrr}
$\ObsVesta\;10^{\mathrm h}13^{\mathrm m}$ M. Z.:&AR&$246^0$&$49'$&$21''$\\
&D&12&29&8.
\end{tabular}\end{center}
\medskip\noindent [11. Seite] 165, 1812 Febr. 8.

\{Von Mira Ceti hatte Herr Professor \textsc{Gauss} diesen Abend mit seinem Cometensucher gar keine Spur finden können\}\textsuperscript{[*)]}.
\medskip\noindent [12. Seite] 176, 1812 Juni 3.

Heute Abend bestätigte sich, dass der am 1. Juni für Juno gehaltene Stern bloss ein Fixstern gewesen sei, was schon am 2. Juni bemerkt war. Jedoch glaube ich die Juno heute Abend wirklich erkannt zu haben, da die Configuration der Sterne sich geändert hatte. Hienach nehme ich folgende geschätzte Positionen der Juno an:
\begin{center}\begin{tabular}{lr rrrr}
Jun.&1.&$283^0$&$17'$&$-4^0$&$54'$\\
&2.&283&8&$-4$&52\\
&3.&282&59&$-4$&50.
\end{tabular}\end{center}
\noindent\hspace*{\parindent}Die Ephemeride gibt also die Rectasc[ension] $14'$ zu klein und die Declination gut oder eine Kleinigkeit zu weit nördlich.

Was aus dem am 5. Mai gesehenen und nachher vermissten Sterne\textsuperscript{[**)]}, welcher $16'$ nördl[ich] und in einer ein Paar Min. grössern Rectascension stand, geworden sei, weiss ich nicht zu erklären.
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Hardings} Handschrift.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Unter dem 5. Mai findet sich die Zeichnung einer] Karte zur Aufsuchung der Juno[, wo der später vermisste Stern durch grüne Farbe gekennzeichnet ist.]}\endgroup
\begin{center}\small
\rule{.81\textwidth}{.35pt}\\[.2em]
Monatliche Correspondenz, Band XXIII, S. 510—511, 1811 Mai.\\[-.2em]
\rule{.81\textwidth}{.35pt}
\end{center}
\begin{center}
[13.]\quad Auszug aus zwei Schreiben des Herrn Professor \textsc{Gauss}.\\[.4em]
Göttingen, am 25. Apr. u. 12. Mai 1811.
\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} Am 22. April war ich so glücklich, die Juno wirklich aufzufinden und ein Paarmal zu beobachten; am 23. fand ich nur eben Gelegenheit, die Richtigkeit meiner Vermuthung zu bestätigen; allein gestern sind wieder ein Paar Beobachtungen gelungen. Juno hat kaum die zehnte Grösse.
\HistoricalFoot{XI\textsubscript{1}.}{35}
\clearpage\SourceLeaf{279}\HistoricalHead{274}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\noindent Am 27. März hatte ich auch gewiss die Juno gesehen. Hier meine Beobachtungen:
\begin{center}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{lr|rrr|rrr|rrr}
\hline\hline
\multicolumn{2}{c|}{1811}&\multicolumn{3}{c|}{Mittl. Z.}&\multicolumn{3}{c|}{AR. $\ObsJuno$}&\multicolumn{3}{c}{Südl. Decl.}\\\hline\hline
April&22&$9^{\mathrm h}$&$51^{\mathrm m}$&$35^{\mathrm s}$&$216^0$&$41'$&$50''$&$0^0$&$58'$&$16''$\\
&24&10&32&55&216&17&59&0&46&50
\end{tabular}\end{center}
\noindent\hspace*{\parindent}\textsc{Bodens} Ephemeride gibt also die gerade Aufsteigung jetzt um 7 Minuten zu gross, die Declinationen aber gut. Meine beobachteten Declinationen sind nicht ganz genau, da die Sterne nicht bequem standen. Heute Abend kommt Juno bis auf $1'$ einem Stern neunter Grösse nahe, der nicht in der \textit{Histoire céleste} steht und den ich Sie zu bestimmen bitte, da ich vielleicht heute Abend die Juno damit vergleiche. Seine scheinbare Stellung, so gut ich sie habe bestimmen können, ist:
\begin{center}
AR. $216^0\,6'\,59''$.\quad Decl. austr. $0^0\,38'\,39''$.
\end{center}
\noindent Nahe dabei steht ein Stern der \textit{Histoire céleste}, dessen Bestimmung ich ebenfalls wünschte
\begin{center}
AR. $216^0\,16'\,52''$.\quad Decl. austr. $0^0\,34'\,45''$.
\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} Seit meinem letzten Brief habe ich noch folgende Beobachtungen der Juno gemacht:
\begin{center}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{lr|rrr|rrr|rrr}
\hline\hline
\multicolumn{2}{c|}{1811}&\multicolumn{3}{c|}{Mittl. Z.}&\multicolumn{3}{c|}{Ger. Aufst.}&\multicolumn{3}{c}{Decl. austr.}\\\hline\hline
April&25&$10^{\mathrm h}$&$19^{\mathrm m}$&$22^{\mathrm s}$&$216^0$&$6'$&$\ObsArc36$&$0^0$&$40'$&$\ObsArc36$\\
&26&10&17&30&215&54&$7{,}3$&0&33&$51{,}5$
\end{tabular}\end{center}
\noindent\hspace*{\parindent}Bisher hat es mir an Zeit gefehlt, Resultate daraus zu ziehen. Da die hiesigen Beobachtungen dieses Jahr vielleicht die einzigen sind, so würde es mir äusserst wichtig sein, die Position der verglichenen Sterne möglichst genau zu haben, besonders der zwei Ihnen schon das letztemal angezeigten, auf die sich die beiden letzten Declinationen gründen\textsuperscript{*)}.
\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{Aus viertägigen am Passagen-Instrument und Quadranten gemachten Beobachtungen erhielt ich für den 19. Mai 1811 die scheinb. Position dieser Sterne:
\begin{center}\setlength{\tabcolsep}{3pt}
\begin{tabular}{llllll|lllll}
Nr.&I&AR.&$216^0$&$6'$&$\ObsArc{48}3$&Decl.&austr.&$0^0$&$38'$&$\ObsArc{13}0$\\
»&II&»&216&16&$48{,}5$&»&»&0&34&$21{,}6$.
\end{tabular}\end{center}
\noindent\hspace*{\parindent}Wir sind neugierig zu erfahren, ob noch irgend ein anderer Astronom die Juno beobachtet haben wird. Am hiesigen lichtstarken Passagen-Instrument war sie nicht ein einzigesmal sichtbar, auch wenn die Fäden ganz unerleuchtet blieben.\quad v. \textsc{L[indenau]}.}\endgroup
\clearpage\SourceLeaf{280}\HistoricalHead{275}{R}{VERSCHIEDENE BEOBACHTUNGEN IN GÖTTINGEN.}
\noindent\hspace*{\parindent}Den Cometen habe ich wegen Mondschein und schlechtem Wetter gar nicht suchen können. Gestern aber habe ich die Vesta beobachtet, aber nur flüchtig so eben reducirt:
\begin{center}
1811 Mai 11.\quad $10^{\mathrm h}13^{\mathrm m}$ M. Z.\quad $246^0\,49'$ AR.\quad $12^0\,29'$ süd. Ab.
\end{center}
\noindent\textsc{Hardings} Ephemeride weicht also $1^0\,18'$, die von \textsc{Bode} nur $22'$ in AR. ab. Der Planet ist übrigens leicht zu sehen, denn er hat 6.—7. Grösse.
\clearpage\endgroup

\clearpage\begingroup
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\hypertarget{orig-native-280-14}{}
\HistoricalHead{275}{R}{VERSCHIEDENE BEOBACHTUNGEN IN GÖTTINGEN.}
\begin{center}[14.]\quad \textsc{Gauss} an \textsc{Encke}, Göttingen, 1. December 1816.\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} Auf Ihren Aufsatz\textsuperscript{[*)]} über den Cometen von 1812 freue ich mich im Voraus. Ich habe im Tagebuch [der Sternwarte] nachgesehen; viel wird es nicht sein, was Sie werden gebrauchen können. Ich habe ihn nur eine Nacht beobachtet, am 8. Sept. [1812] um $2^{\mathrm h}45^{\mathrm m}$ Sternzeit, wo ich ihn mit zwei Sternen der \textit{Hist. céleste}
\begin{center}\begin{tabular}{llrrr}
A.&p. 52&$8^{\mathrm h}$&$31^{\mathrm m}$&$\ObsSec{52}5$\\
B.&p. 216&$8^{\mathrm h}$&$33^{\mathrm m}$&$\ObsSec8{5}$
\end{tabular}\end{center}
\noindent verglichen habe:
\begin{center}\begin{tabular}{llllrr}
auf A&folgte&der&Comet&$4^{\mathrm m}$&$\ObsSec4{375}$\\
» B&»&»&»&$3^{\mathrm m}$&$\ObsSec9{75}$;
\end{tabular}\end{center}
\noindent den Declinationsunterschied habe ich noch nicht berechnet\textsuperscript{[**)]}. Wollen Sie gefälligst die scheinbaren Positionen dieser Sterne reduciren, so will ich hernach die Cometenörter mit Rücksicht auf den Werth jeder Vergleichung Ihnen genau bestimmen. Hr. Professor \textsc{Harding} hat den Cometen am 13. und 14. September mit dem kleinen Dollond beobachtet. Leider habe ich das Heft meiner Beob[achtungen], worin dessen Gesichtsfeld bestimmt ist, und welches
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Lindemann} und \textsc{Bohnenberger}, Zeitschrift für Astronomie, Bd. II, S. 377 (1816).]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Im \textit{Tagebuch der Sternwarte}, II. Bd., S. 1, ist das Beobachtungsresultat wie folgt angegeben:]
\begin{center}\begin{tabular}{llrrr}
$2^{\mathrm h}44^{\mathrm m}\ObsSec{49}9$ Sternzeit&AR.&$129^0$&$12'$&$\ObsArc{30}5$\\
&Decl.&14&54&$42{,}1$.
\end{tabular}\end{center}}\endgroup
\HistoricalFoot{}{35\textsuperscript{*}}
\clearpage\SourceLeaf{281}\HistoricalHead{276}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\noindent bei meinem Umzuge verkramt ist, noch nicht wieder auffinden können. Wollen Sie indessen vorläufig die Sterne reduciren, so will ich demnächst jene Beobachtungen auch berechnen. Leider wimmeln sie nur von Schreibfehlern, die zum Theil durch Conjecturen werden herausgebracht werden müssen.\ \mbox{. . .}

\noindent [Folgen Mittheilungen über \textsc{Hardings} Beobachtungen.]
\begin{center}[15.]\quad \textsc{Gauss} an \textsc{Encke}, Göttingen, 3. März 1817.\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} Die Reduction der hiesigen Cometenbeobachtungen von 1812 werden Sie bereits vor längerer Zeit von Hrn. von \textsc{Lindenau} erhalten haben\textsuperscript{[*)]}.\ \mbox{. . . . . .}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die betreffende anscheinend briefliche Mittheilung an v. \textsc{Lindenau} ist nicht vorhanden; die Beobachtungen (vgl. den vorigen Brief) sind nicht veröffentlicht.]}\endgroup
\begin{center}[16.]\quad \textsc{Gauss} an \textsc{Gerling}, Göttingen, 29. Mai 1818.\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} Künftig soll, hoffe ich, keine Planetenopposition von mir unbeobachtet bleiben. Für die Vesta war es diesmal zu spät. Hoffentlich haben Sie bereits andere gute Beobachtungen. Nur einmal habe ich sie beobachtet. Mein Resultat, worauf ich jedoch, da damals am Kreise noch berichtigt wurde, wenig Gewicht lege, mögen Sie einmal mit vergleichen, es ist folgendes:
\begin{center}\begin{tabular}{llrrr}
1818 April 20.\quad $11^{\mathrm h}25^{\mathrm m}\ObsSec{38}4$ M. Z.&AR. $=$&$199^0$&$47'$&$\ObsArc{28}8$\\
&D. $=$&$+5$&20&$17{,}3$.
\end{tabular}\end{center}
\noindent\hspace*{\parindent}Da der Kreis vom Meridian etwas abwich, so werden Sie die Culminationszeit von der in Sternzeit verwandelten AR. um eine Kleinigkeit verschieden finden. Gegenwärtig ist der Kreis bis auf ein Paar Zehntel einer Zeitsecunde im Meridian. In den nächsten Tagen werde ich die Beobachtungen für die Uranusopposition anfangen.
\begin{center}[17.]\quad \textsc{Gauss} an \textsc{Encke}, Göttingen, 1819 Febr. 25.\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} Meine Beobachtungen [der Pallas] sind eigentlich nicht zu meiner Zufriedenheit, weil ich meine zu feinen Fäden nicht gut beleuchten konnte und nur die \textls[120]{drei vollständigen} verdienen Vertrauen\textsuperscript{[**)]}
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Die beiden Beobachtungen vom 31. August und 4. September hat \textsc{Gauss} veröffentlicht, Astronomisches Jahrbuch für 1821, Werke VI, S. 416.]}\endgroup
\clearpage\SourceLeaf{282}\HistoricalHead{277}{R}{VERSCHIEDENE BEOBACHTUNGEN IN GÖTTINGEN.}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{llr l rrr rrr l}
{}[1818]&Aug.&31.&$12^{\mathrm h}25^{\mathrm m}\ObsSec8{7}$&$345^0$&$49'$&$\ObsArc{45}1$&$+2^0$&$23'$&$\ObsArc2{4}$&\\
&Sept.&1.&—&\multicolumn{3}{c}{—}&$+2$&10&$22{,}9$&$\mathord{:}\,\mathord{:}\,\mathord{:}$\\
&&4.&$12\quad6\quad26{,}8$&345&5&$5{,}8$&$+1$&32&$43{,}4$&\\
&&10.&—&\multicolumn{3}{c}{—}&$+0$&14&$9{,}2$&$\mathord{:}$\\
&&12.&—&\multicolumn{3}{c}{—}&$-0$&12&$33{,}3$&$\mathord{:}\,\mathord{:}$\\
&&13.&—&\multicolumn{3}{c}{—}&$-0$&25&$43{,}0$&$\mathord{:}\,\mathord{:}$\\
&&17.&$11\quad5\quad37{,}5$&342&39&$4{,}8$&$-1$&19&$29{,}5$.&
\end{tabular}\end{center}
\begin{center}[18.]\quad \textsc{Gauss} an \textsc{Olbers}; Göttingen, 9. Oktober 1825.\end{center}
\begin{center}\small
\rule{.92\textwidth}{.35pt}\\[.2em]
\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II\textsubscript{2}, Berlin 1909, S. 428.\\[-.2em]
\rule{.92\textwidth}{.35pt}
\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} Ich habe ihn [den Cometen 1825 IV] zweimal im Meridian zu beobachten versucht, allein die Beobachtungen taugen nicht viel, denn so hübsch er jetzt dem blossen Auge vorkommt, so elend wird er schon bei der kleinsten 80m[aligen] Vergrösserung des Mer[idian]-Kreises und der allergeringsten Beleuchtung, die ihn ganz auslöscht.

Hier die Beobachtungen
\begin{center}\begin{tabular}{lr rrr rrr}
1825 Okt.&4.&$38^0$&$0'$&$50''$&$-14^0$&$6'$&$18''$\\
&6.&34&3&$42$\textsuperscript{[*)]}&$-18$&16&57.
\end{tabular}\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Diese Zahl ist nach dem darauf folgenden Briefe von \textsc{Olbers} an \textsc{Gauss} vom 12. Oktober verbessert; vgl. auch den Brief von \textsc{Gauss} an \textsc{Schumacher} vom 21. November.]}\endgroup
\begin{center}[19.]\quad \textsc{Gauss} an \textsc{Schumacher}, Göttingen, 25. Juni 1831.\end{center}
\begin{center}\small
\rule{.92\textwidth}{.35pt}\\[.2em]
Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, Altona 1860—65, II, S. 264.\\[-.2em]
\rule{.92\textwidth}{.35pt}
\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} Von der neulichen Sternbedeckung konnte ich wegen Wolken den Austritt nicht sehen. Den Eintritt habe ich aber sehr gut beobachtet:

Eintritt $\gamma$ Librae am dunkeln Mondsrande
\begin{center}1831 Juni 21.\quad $16^{\mathrm h}8^{\mathrm m}\ObsSec{23}4$\quad Sternzeit.\end{center}
\clearpage\SourceLeaf{283}\HistoricalHead{278}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}[20.]\quad \textsc{Gauss} an \textsc{Schumacher}, Göttingen, 27. September 1835.\end{center}
\begin{center}\small
\rule{.92\textwidth}{.35pt}\\[.2em]
Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, Altona 1860—65, II, S. 421.\\[-.2em]
\rule{.92\textwidth}{.35pt}
\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} Den Cometen [1835 III Halley] habe ich nach dem Mondschein zum ersten Mal wieder beobachtet:
\begin{center}\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{lrrr l lrrr}
1835 Sept. 21.&$11^{\mathrm h}$&$25^{\mathrm m}$&$26^{\mathrm s}$&M. Z.&Abw[eichung] $=$&$30^0$&$33'$&$\ObsArc5{6}$\\
&11&29&25&&G[erade] A[ufsteigung] $=$&93&33&$20{,}0$
\end{tabular}\end{center}
\noindent ohne noch bei der Reduction auf die Refraction Rücksicht zu nehmen.
\clearpage\endgroup

\clearpage\begingroup
\hypertarget{orig-native-283-21}{}
\HistoricalHead{278}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}[21.]\quad \textsc{Gauss} an \textsc{Olbers}, 11. November 1835.\end{center}
\begin{center}\small
\rule{.92\textwidth}{.35pt}\\[.2em]
\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II\textsubscript{2}, Berlin 1909, S. 628.\\[-.2em]
\rule{.92\textwidth}{.35pt}
\end{center}
\noindent\begin{minipage}[t]{.16\textwidth}
\vspace*{7\baselineskip}
\centering
\GaussFigure{o-040}{\begin{tikzpicture}[x=.167pt,y=-.167pt,line cap=round,line join=round]
\draw[line width=1.2pt] (0,560)
 .. controls (43,417) and (99,199) .. (161,63)
 .. controls (187,10) and (213,-6) .. (239,1)
 .. controls (295,10) and (329,68) .. (341,150)
 .. controls (353,249) and (345,359) .. (334,458);
\draw[line width=1.25pt] (237.7,132.3) ellipse[x radius=1.9pt,y radius=1.85pt];
\fill (235,89.3) ellipse[x radius=.80pt,y radius=.57pt];
\fill (251.3,88) ellipse[x radius=.66pt,y radius=.58pt];
\fill[rotate around={22:(268,91)}] (268,91) ellipse[x radius=1.03pt,y radius=.53pt];
\fill[rotate around={39:(218,93.3)}] (218,93.3) ellipse[x radius=.89pt,y radius=.66pt];
\fill[rotate around={28:(225.3,101.7)}] (225.3,101.7) ellipse[x radius=.87pt,y radius=.46pt];
\draw[line width=.28pt] (220,96)--(223.7,99.8);
\fill (201.3,102.3) ellipse[x radius=.83pt,y radius=.61pt];
\fill (211.7,105) ellipse[x radius=.43pt,y radius=.42pt];
\fill (244,99.7) ellipse[x radius=.76pt,y radius=.65pt];
\fill[rotate around={24:(259,102.7)}] (259,102.7) ellipse[x radius=1.00pt,y radius=.60pt];
\fill (221,111.7) ellipse[x radius=.59pt,y radius=.58pt];
\fill (236,110.7) ellipse[x radius=.55pt,y radius=.54pt];
\fill (252,114) ellipse[x radius=.82pt,y radius=.70pt];
\fill (190.7,114.3) ellipse[x radius=.80pt,y radius=.57pt];
\fill (205,116) ellipse[x radius=.75pt,y radius=.78pt];
\fill (185,127.7) ellipse[x radius=.91pt,y radius=.77pt];
\fill (200.3,129) ellipse[x radius=.81pt,y radius=.90pt];
\fill (214.7,129) ellipse[x radius=.67pt,y radius=.91pt];
\end{tikzpicture}}

\end{minipage}\hfill
\begin{minipage}[t]{.80\textwidth}
\setlength{\parindent}{1.2em}
\noindent\hspace*{\parindent}\mbox{. . . . . .} Den Cometen [1835 III Halley] habe ich nur wenige Male beobachten können; in der günstigen Zeit habe ich ihn auch nur einmal gesehen, wo sein Anblick etwas sehr Auffallendes darbot. Es war (ich glaube am 12. Oct., doch schreibe ich in diesem Augenblick nur aus dem Gedächtniss) ein sehr heller und \textls[120]{sehr} kleiner Kern da, der aber nach dem Scheitelpunkt des parabolischen Schweifs zu, obwohl nicht genau, sondern etwas seitwärts, einen fächerartigen Auswuchs hatte, etwa wie ein Kreissektor von $120^0$, viel heller als der Schweifstoff, aber viel schwächer als der Kern, und eher \textls[120]{rothgelb}, während der Kern weissgelb war. Leider habe ich dies nur einige Minuten beobachtet, da mein Vorsatz, an spätern Abenden eine ganz besondere Aufmerksamkeit darauf zu richten, durch das stets ungünstige Wetter vereitelt wurde. Ich weiss also garnicht, was ich daraus machen soll. Dr. \textsc{Goldschmidt} und meine Tochter sahen es ganz ebenso wie ich. Die grosse Helligkeit des Kerns machte mir Hoffnung, den Cometen bei \textls[120]{Tage} sehen zu können; ich habe ihm mehrere Male im Meridian aufgepasst, aber immer vergeblich, wiewohl auch jedesmal die Luft etwas dunstig war.
\end{minipage}
\clearpage\endgroup

\clearpage\begingroup
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\SourceLeaf{284}\HistoricalHead{279}{R}{VERSCHIEDENE BEOBACHTUNGEN IN GÖTTINGEN.}
\noindent [22.]
\begin{center}\small
\rule{.78\textwidth}{.35pt}\\[.2em]
Astronomische Nachrichten, Band XV, Nr. 345, S. 167.\\[-.2em]
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent\hspace*{\parindent}\{Sternbedeckung in Göttingen\textsuperscript{[*)]}. — Herr Hofrath \textsc{Gauss} hat mir folgende von ihm beobachtete Bedeckung des Sterns $57\,\delta$ Arietis mitgetheilt:
\begin{center}\begin{tabular}{llrrrl}
1837 December 9.&Eintritt&$5^{\mathrm h}$&$2^{\mathrm m}$&$\ObsSec{57}0$&M. Z.\\
&Austritt&5&20&$13{,}0$.&
\end{tabular}\end{center}
\noindent\hspace*{\parindent}Den Eintritt hält er für sehr gut, den Austritt für unzuverlässig.\}
\begin{center}\small
\rule{.78\textwidth}{.35pt}\\[.2em]
Astronomische Nachrichten, Band XXI, Nr. 494, S. 221.\\[-.2em]
\rule{.78\textwidth}{.35pt}
\end{center}
\begin{center}[23.]\quad (\textsc{Gauss} an \textsc{Schumacher}) Göttingen 1844 Januar 2.\end{center}
\noindent\hspace*{\parindent}Den Cometen [1843 III] habe ich am 1sten December zuerst gesehen und an mehreren folgenden Abenden am Kreismikrometer beobachtet; die Beobachtungen sind aber noch nicht reducirt, da ich die Durchmesser der Mikrometerringe noch nicht scharf bestimmt habe. Bloss die letzte vom 13ten December kann ich mittheilen, da die bei jenen Durchmessern zurückbleibende Ungewissheit auf die Declinationsbestimmung geringern Einfluss hat. Zur Vergleichung diente ein Stern 9. Grösse aus \textsc{Bessels} Zone 47, dessen scheinbare Stellung für diesen Abend Herr Doctor \textsc{Goldschmidt} auf
\begin{center}$78^0\,38'\,51''\,6\qquad+3^0\,40'\,12''\,2$\end{center}
\noindent berechnet hat. Der Comet folgt
\begin{center}$9^{\mathrm h}43^{\mathrm m}13^{\mathrm s}\,7$ m. Z. um $\ObsSec{25}{86}$,\end{center}
\noindent also
\begin{center}AR $=78^0\,45'\,19''\,5$\end{center}
\noindent und war
\begin{center}$9^{\mathrm h}35^{\mathrm m}50^{\mathrm s}\,9$ m. Z. südlicher $0'\,47''\,5$,\end{center}
\noindent also
\begin{center}Decl. $=+3^0\,39'\,24''\,7$\textsuperscript{[**)]}.\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. den Brief an \textsc{Schumacher} vom 22. December 1837.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Die schärfere Reduction dieser Beobachtung siehe Astron. Nachr., Band XXI, S. 238 (Werke VI, S. 465), wobei aber der Abdruck Werke VI einen Druckfehler (1842 statt 1843) enthält.]}\endgroup
\clearpage\SourceLeaf{285}\HistoricalHead{280}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}\small
\rule{.96\textwidth}{.35pt}\\[.2em]
Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, Altona 1860—65, IV. S. 208, V. S. 228, 247.\\[-.2em]
\rule{.96\textwidth}{.35pt}
\end{center}
\begin{center}[24.]\quad \textsc{Gauss} an \textsc{Schumacher}, Göttingen, 10. Januar 1844.\end{center}
\noindent\hspace*{\parindent}Erst gestern Abend \mbox{. . . . .} habe ich den Cometen [1843 III] wiedergesehen, nachdem es fast volle vier Wochen ununterbrochen trübe gewesen war. Aber auch gestern Abend war die betreffende Stelle nur zuweilen zwischen Wolken sichtbar. Ich konnte nur eine einzige Vergleichung mit einem Stern 9. Grösse machen, der dem Cometen etwa 8 Minuten südlich folgte. Für Declination war der Durchgang unbrauchbar: die Rectascension ergab sich
\begin{center}1844 Jan. 9.\quad $8^{\mathrm h}57^{\mathrm m}19^{\mathrm s}$\quad AR. $=77^0\,5'\,\ObsArc{30}8$\end{center}
\noindent etwa $1\frac12$ Minuten mehr als die Elemente. Nach einem vollen Monat Zwischenzeit nach den letzten den Elementen zum Grunde liegenden Beobachtungen ist dies alles, was man erwarten kann. Auch bei der Declination werden die Elemente höchstens ein paar Minuten im Fehler sein. Der Comet war \textls[120]{sehr} lichtschwach, vielleicht zum Theil Folge des ungünstigen Luftzustandes.\linebreak
\mbox{. . . . . .}
\begin{center}[25.]\quad \textsc{Gauss} an \textsc{Schumacher}, Göttingen, 4. November 1846.\end{center}
\noindent\hspace*{\parindent}Ich verfehle nicht, Ihnen \mbox{. . . . .} abermals eine Meridianbeobachtung des Transuranischen Planeten mitzutheilen:
\begin{center}\begin{tabular}{llrrr}
1846 Nov. 3.\quad $7^{\mathrm h}0^{\mathrm m}\ObsSec{50}7$ M. Z.&G. A. $=$&$327^0$&$50'$&$\ObsArc3{5}$\\
&Abweichung $=$&$-13$&34&$13{,}1$.
\end{tabular}\end{center}
\noindent\hspace*{\parindent}Die Beobachtungen stimmen noch immer gut mit einer Kreisbahn (Halbmesser $=29{,}932$); indessen lässt sich daraus noch nichts über den Grad der Kleinheit der Ellipticität schliessen.
\begin{center}[26.]\quad \textsc{Gauss} an \textsc{Schumacher}, Göttingen, 1. December 1846.\end{center}
\noindent\hspace*{\parindent}Ich schicke Ihnen \mbox{. . . . .} hier noch eine Meridianbeobachtung des neuen Planeten [Neptun], die jedoch nicht ganz so gut sein wird wie die frühern, da der Planet in der etwas dunstigen Luft nur schwer zu sehen war.
\begin{center}\begin{tabular}{llrrr}
1846 Nov. 30.\quad $5^{\mathrm h}15^{\mathrm m}\ObsSec{20}6$&G. A. $=$&$327^0$&$59'$&$\ObsArc8{7}$\\
&Abweichung $=$&$-13$&30&$52{,}4$.
\end{tabular}\end{center}
\clearpage\SourceLeaf{286}\HistoricalHead{281}{R}{VERSCHIEDENE BEOBACHTUNGEN IN GÖTTINGEN.}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}In dem im Nachlass befindlichen \textit{Tagebuch der Sternwarte}, das in zwei Bänden die Zeit vom 3. November 1808 bis zum 8. Oktober 1818 und vom 30. Oktober 1820 bis zum 15. April 1822, jedoch mit Unterbrechungen, umfasst, sind anfangs ziemlich regelmässig, später mehr vereinzelt, die auf der Sternwarte zu Göttingen angestellten Beobachtungen, häufig nebst ihrer Reduktion, eingetragen. Die Beobachtungen der ersten Zeit sind vorwiegend von \textsc{Harding}, im besonderen am Mauerquadranten, in der späteren vorwiegend von \textsc{Gauss} angestellt, teilweise auch von \textsc{Gauss}’ Schülern und Gästen. Reduziert und veröffentlicht ist davon nur ein Teil. In Nr. 1—12 sind aus dem \textit{Tagebuch} diejenigen noch unveröffentlichten Beobachtungen von \textsc{Gauss} wiedergegeben, deren Reduktion aus dem Buche entnommen werden konnte.

Beim Abdruck ist die ursprüngliche Form der Eintragung wiedergegeben worden, um einen Einblick in die Eigenart des \textit{Tagebuchs} zu gewähren. Unberücksichtigt blieben hierbei: eine Beobachtung der Ceres von 1809 August 10., eine Verfinsterung des 1. Jupitermondes vom 5. Februar 1810, eine Beobachtung des Kometen 1811 I., eine Bedeckung eines Sternes im Taurus vom 16. Dezember 1812, sowie mehrere andere, besonders am Mauerquadranten, wegen Fehlens oder Unvollständigkeit der Reduktion. Man vergleiche den Aufsatz über \textsc{Gauss}’ astronomische Arbeiten, Werke XI\textsubscript{2}.

Die Notizen 13.—26. betreffen Beobachtungen, die in den Werken bisher nicht abgedruckt sind, insbesondere solche aus dem Briefwechsel, die \textsc{Gauss} selbst nicht veröffentlicht hat.
\begin{flushright}\textsc{Brendel}.\end{flushright}
\endgroup
\begin{center}\rule{.24\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\providecommand{\ReichenbachGreek}{}
\GaussNewcommand{\ReichenbachBeta}{\text{\ReichenbachGreek ϐ}}
\SourceLeaf{287}\NoSourceHead
\begin{center}\large
BEOBACHTUNGEN MIT\\
EINEM 12-ZÖLLIGEN REICHENBACHSCHEN\\
KREISE ZUR BESTIMMUNG DER POLHÖHE\\
DER [ALTEN] GÖTTINGER STERNWARTE.
\end{center}
\begin{center}\small
\rule{.78\textwidth}{.35pt}\\[.2em]
Monatliche Correspondenz, Band XXVII, S. 481—484, 1813 Mai.\\[-.2em]
\rule{.78\textwidth}{.35pt}
\end{center}
\begin{center}\textls[120]{Aus einem Schreiben des Hrn. Prof. \textsc{Gauss}.}\quad Göttingen, 18. Mai 1813.\end{center}
\noindent\hspace*{\parindent}Sie wissen, theuerster Freund, welche zufällige Hindernisse den Anfang der astronomischen Beobachtungen mit dem herrlichen \textsc{Reichenbach}schen Kreise, welchen unsere Sternwarte gegen Ende des vorigen Jahres erhielt, bis zur Mitte des März verzögert haben. Ich habe jetzt das Vergnügen, Ihnen die Erstlinge meiner Beobachtungen mitzutheilen, welche die Bestimmung der Polhöhe der Sternwarte zum Zweck haben. Auf der Südseite des Meridians, wo ich dem Kreise eine eben so feste Aufstellung wie er jetzt für die Nordseite hat, noch nicht habe geben können, sind noch keine Beobachtungen angestellt.
\begin{center}
Zenith-Distanzen des Polarsterns in der untern Culmination.
\medskip
\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{r|c|c|c|c|c}
\hline\hline
1813&\begin{tabular}{@{}c@{}}Scheinb. Zenith-Distanz\\in der untern Culmin.\end{tabular}&\begin{tabular}{@{}c@{}}Anz. der\\Beob.\end{tabular}&Barometer&\begin{tabular}{@{}c@{}}Thermo-\\meter\end{tabular}&\begin{tabular}{@{}c@{}}Re-\\fraction\end{tabular}\\
\hline\hline
März 20.&$40^0\,8'\,\ObsArc{35}{64}$&10&$27\,\mathrm Z\quad8\mathord{\overset{\mathrm l}{,}}9$&$+2\mathord{\overset{0}{,}}5$&$\ObsArc{49}{84}$\\
22.&$35{,}14$&18&$27\qquad8{,}3$&$+1{,}25$&$50{,}05$\\
26.&$33{,}67$&18&$28\qquad1{,}2$&$+0{,}5$&$51{,}01$\\
31.&$38{,}60$&18&$27\qquad5{,}7$&$+5{,}5$&$48{,}70$\\
April 3.&$38{,}05$&18&$27\qquad7{,}8$&$+1{,}75$&$49{,}86$\\
7.&$41{,}05$&32&$27\qquad10{,}3$&$+5{,}5$&$49{,}39$\\
8.&$39{,}94$&22&$27\qquad9{,}9$&$+8{,}25$&$48{,}65$
\end{tabular}\endgroup
\end{center}
\clearpage\SourceLeaf{288}\HistoricalHead{283}{R}{BEOBACHTUNGEN MIT EINEM 12-ZÖLLIGEN REICHENBACHSCHEN KREISE.}
\noindent Hieraus also:
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{r|c|c|c}
\hline\hline
1813&\begin{tabular}{@{}c@{}}Wahre Zenith-Distanz\\des Polarsterns\end{tabular}&\begin{tabular}{@{}c@{}}Scheinbare\textsuperscript{[*)]}\\Polar-Distanz\end{tabular}&Polhöhe\textsuperscript{[*)]}\\
\hline\hline
März 20.&$40^0\,9'\,\ObsArc{25}{48}$&$1^0\,41'\,\ObsArc{20}{34}\;(\ObsArc{19}{63})$&$51^0\,31'\,\ObsArc{54}{86}\;(\ObsArc{54}{15})$\\
22.&$25{,}19$&$20{,}92\;(20{,}24)$&$55{,}73\;(55{,}05)$\\
26.&$24{,}68$&$22{,}09\;(21{,}48)$&$57{,}41\;(56{,}80)$\\
31.&$27{,}33$&$23{,}58\;(23{,}02)$&$56{,}25\;(55{,}69)$\\
April 3.&$27{,}91$&$24{,}46\;(23{,}93)$&$56{,}55\;(56{,}02)$\\
7.&$30{,}44$&$25{,}64\;(25{,}16)$&$55{,}20\;(54{,}72)$\\
8.&$28{,}59$&$25{,}92\;(25{,}46)$&$57{,}33\;(56{,}87)$\\
\multicolumn{3}{l}{Mittel aus 136 Beobachtungen}&$51^0\,31'\,\ObsArc{56}{20}\;(\ObsArc{55}{64})$.
\end{tabular}\endgroup
\end{center}
\noindent\hspace*{\parindent}Bei Berechnung dieser Beobachtungen liegt die Polar-Distanz $\alpha$ im kleinen Bär für den Anfang von 1812
\[=1^0\,41'\,\ObsArc{41}{74}\]
\noindent zum Grunde\textsuperscript{**)}. Herr \textsc{Pond} hat sie mit dem neuen \textsc{Troughton}schen Kreise in Greenwich für dieselbe Epoche
\begin{center}\begin{tabular}{ll}
aus Sommerbeobachtungen&$=1^0\,41'\,\ObsArc{41}{60}$\\
aus Winterbeobachtungen&$=1\quad41\quad41{,}00$
\end{tabular}\end{center}
\noindent gefunden; die Pariser Astronomen haben mit dem \textsc{Reichenbach}schen dreifüssigen Kreise erhalten:
\[1^0\,41'\,\ObsArc{41}{19}.\]
\noindent\hspace*{\parindent}Endlich folgt aus den Rechnungs-Resultaten, die Herr von \textsc{Zach} aus \textsc{Orianis} Beobachtungen gezogen, und Mon. Corresp. Bd. XXVII, S. 110 mitgetheilt hat, eine Verminderung der Polar-Distanz gegen von \textsc{Zachs} eigene Bestimmung von $\ObsArc{0}{77}$, also für $1812=1^0\,41'\,\ObsArc{40}{97}$. Das Mittel wäre also aus von \textsc{Zachs}, \textsc{Ponds}, \textsc{Orianis} und den Bestimmungen der französischen Astronomen
\[1^0\,41'\,\ObsArc{41}{30}\]
\noindent genau mit dem Mittel aus \textsc{Ponds} Resultate harmonirend, wonach obige Polhöhe um $\ObsArc{0}{44}$ zu vermindern wäre. Die Reduction auf den Mittelpunkt der Sternwarte beträgt noch $-\ObsArc{0}{16}$; wir haben also die Polhöhe der Göttinger
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die eingeklammerten Zahlen hat \textsc{Gauss} in seinem Handexemplar handschriftlich eingetragen.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotetext{Wie ich sie aus Combination von Herrn von \textsc{Zachs} neuester Angabe für 1810 mit den Bestimmungen von \textsc{Méchain} und \textsc{Delambre} angenommen hatte.}\endgroup
\HistoricalFoot{}{$36^{*}$}
\clearpage\SourceLeaf{289}\HistoricalHead{284}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. VERÖFFENTLICHUNGEN UND BRIEFWECHSEL.}
\noindent Sternwarte $=51^0\,31'\,\ObsArc{56}{04}$ oder $=51^0\,31'\,\ObsArc{55}{60}$ $(51^0\,31'\,\ObsArc{55}{48})$ je nachdem wir für die Declination des Polarsterns blos Herrn von \textsc{Zachs} Bestimmung, oder das Mittel von vier Astronomen annehmen. \textsc{Mayers} Bestimmung dieser Polhöhe wäre demnach nur $2''$ oder $\ObsArc{1}{6}$ zu klein.

Ich habe in diese Reihe die Beobachtungen von drei andern Abenden nicht mit aufgenommen, weil dies meine \textls[120]{allerersten} Versuche waren; inzwischen stimmen auch diese auf das schönste überein, es sind folgende:
\begin{center}\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{rrrlr}
1813&März&14.&Vier Zenith-Distanzen des Polarsterns \textls[120]{ausser}&\\
&&&\quad der Culmination geben Polhöhe\quad\mbox{. . . . . .}&$51^0\,31'\,\ObsArc{56}{57}$\\[.3em]
»&»&15.&Zenith-Distanz von $\ReichenbachBeta$ Cephei in der untern&\\
&&&\quad Culmination 4 Beobachtungen.\,\mbox{. . . . . . .}&$56{,}14$\\[.3em]
»&»&17.&Zenith-Distanz von $\ReichenbachBeta$ Cephei in der untern&\\
&&&\quad Culmination 6 Beobachtungen.\,\mbox{. . . . . . .}&$54{,}77$\\[-.4em]
\multicolumn{5}{r}{\rule{1.35in}{.35pt}}\\[-.2em]
\multicolumn{4}{r}{Mittel aus 14 Beobachtungen}&$51^0\,31'\,\ObsArc{55}{68}$.
\end{tabular}\endgroup\end{center}
\noindent\hspace*{\parindent}Die Beobachtungen vom 14. waren bei solchen Stundenwinkeln angestellt, wo die Declination wenig Einfluss auf die Rechnung hatte; über die Art der Berechnung erkläre ich mich bei einer andern Gelegenheit umständlicher. Der Polarstern ist ein am Firmament so wohl bestimmter Punkt, dass man ihn zu jeder Stunde mit gleicher Schärfe zu Breitenbestimmungen anwenden kann; ja ich glaube, dass es in Rücksicht auf \textls[120]{das Beobachten} noch vortheilhafter wäre, ihn immer in beträchtlicher Entfernung vom Meridian zu beobachten. Bekanntlich stören der Beobachter und der, welcher das Niveau einstellt, einander immer wechselseitig etwas, und zwar mehr, wenn ein Object von ganz oder fast ganz constanter Höhe observirt wird, da hingegen, wenn die Höhe im Zunehmen oder Abnehmen begriffen ist, der Beobachter, sobald das Niveau gut steht, die \textls[120]{schärfste} Bissection durch \textls[120]{Abwarten} erreichen kann. Die Beobachtungen in der Culmination haben nur den Vorzug einer kürzern einfachern Berechnung und der Unabhängigkeit von der Rectascension des Sterns, letztere ist aber so gut bestimmt, dass der daraus entspringende Fehler als $0$ angesehen werden darf; man weicht ihm überdies auch aus, wenn man zwei \textls[120]{Sets} von Beobachtungen ungefähr in gleichen Abständen vor und nach der Culmination anstellt. Doch hiervon ein andermal ausführlicher. Die Declination von $\ReichenbachBeta$ Cephei ist nach \textsc{Piazzi} angenommen.
\begin{center}\rule{.31\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{290}\NoSourceHead
\begin{center}\Large ÜBER DAS KREISMIKROMETER.\par\bigskip\large\textls[120]{BRIEFWECHSEL.}\end{center}
\begin{center}\small
\rule{\textwidth}{.35pt}\\[.2em]
[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II\textsubscript{1}, Berlin 1900, S. 402. 409 und II\textsubscript{2}, Berlin 1909, S. 69.]\\[-.2em]
\rule{\textwidth}{.35pt}
\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}, Göttingen, 5. Januar 1808.\end{center}
\noindent\mbox{. . . . . . . . . . . . . . .}\par
\noindent\hspace*{\parindent}Mein Verfahren zur Reduction der Kreismikr[ometer-]Beobacht[ungen] mit Rücksicht auf Refraction gründet sich darauf, dass in dem kreisförmigen Gesichtsfelde sich vom Himmel ein Ausschnitt zeigt, der als elliptisch angesehen werden kann: die grosse Axe dieser Ellipse liegt in dem Vertikalkreise; diese Voraussetzung weicht nur ganz unmerklich von der Wahrheit ab. Es sei
\begin{center}\begin{tabular}{rl}
$2r$&wahrer Halbmesser des Gesichtsfeldes,\\
$2kr$&grosse (vertikale) Axe der Ellipse,\\
$2hr$&kleine (horizontale) Axe der Ellipse,
\end{tabular}\end{center}
\noindent so werden $h$, $k$ von der Höhe abhängige Faktoren, etwas weniges grösser als $1$ sein. Setzt man für den sich im Mittelpunkt des Fernrohrs zeigenden Stern die wahre Zenithdistanz $=z$, die scheinbare $=z'=z-\rho$, so ist (hinreichend genau):
\[
k=\frac{dz}{dz'}=\frac{1}{1-\dfrac{d\rho}{dz}},\qquad h=\frac{\sin z}{\sin z'}\mathpunct{\cdot}
\]
\noindent\hspace*{\parindent}Setzt man nun $\surd\bigl(1-\frac{hh}{kk}\bigr)=\lambda$ (wo $\lambda$ die Excentricität der Ellipse bedeuten wird), so hat man folgende Formeln:
\begin{center}\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lr@{}}
Zeit des Eintritts und Austritts (in Secunden)\quad\mbox{. . . . . . . . . . . . .}&$t,t'$\\
\multicolumn{2}{@{}l@{}}{Zeit, wo dem $\ast$ und dem Mittelpunkte des Fernrohrs einerlei Stunden-}\\
\quad winkel entspricht\quad\mbox{. . . . . . . . . . . . . . . . . . . . . . . . . .}&$\Theta$\\
Declination des Mittelp[un]kts\quad\mbox{. . . . . . . . . . . . . . . . . . . . . .}&$D$\\
\quad »\quad »\quad Sterns\,\mbox{. . . . . . . . . . . . . . . . . . . . . . . . . . . . . .}&$\delta$\\
Positionswinkel (positiv westlich)\,\mbox{. . . . . . . . . . . . . . . . . . . . .}&$p$
\end{tabular}\endgroup\end{center}
\[\frac{2rh}{15}=R.\]
\clearpage\SourceLeaf{291}\HistoricalHead{286}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\noindent\hspace*{\parindent}Man setze
\[\mathrm{I.}\quad\frac{(t'-t)\cos\delta}{R}\surd(1-\lambda\lambda\sin p^2)=\cos\psi\]
\noindent so ist
\begingroup\small
\[\mathrm{II.}\quad\delta=D\pm kr\sin\psi\surd(1-\lambda\lambda\sin p^2)=D\pm\frac{k}{h}\cdot hr\sin\psi\surd(1-\lambda\lambda\sin p^2)\]
\[\mathrm{III.}\quad\Theta=\tfrac12(t+t')+\frac{\delta-D}{15\cos\delta}\cdot\frac{\lambda\lambda\sin p\cos p}{1-\lambda\lambda\sin p^2}\mathpunct{\cdot}\]
\endgroup
\noindent $h$ kann man für alle Höhen als constant betrachten; ich finde
\[\begin{array}{rclll}
\log h&=&0{,}00012&\text{von }z=0^0&\text{bis }82^0\\
\log h&=&0{,}00011&\text{von }z=83^0&\text{bis }85^0\\
\log h&=&0{,}00010&\text{für }z=86^0&\\
\log h&=&0{,}00009&\text{für }z=87^0.&
\end{array}\]
\noindent Es ist also nur eine Tafel für $\frac{k}{h}$ und $\lambda$ erforderlich; hier eine solche, flüchtig berechnet:
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.13}
\begin{tabular}{r|r|r||r|r|r||r|r|r||r|r|r}
\hline\hline
$z$&$\log\frac{k}{h}$&$\log\lambda$&$z$&$\log\frac{k}{h}$&$\log\lambda$&$z$&$\log\frac{k}{h}$&$\log\lambda$&$z$&$\log\frac{k}{h}$&$\log\lambda$\\[.2em]
\hline\hline
$0^0$&$0{,}00000$&$-\infty$&$22^0$&$0{,}00002$&$7{,}982$&$44^0$&$0{,}00011$&$8{,}360$&$66^0$&$0{,}00061$&$8{,}723$\\
1&&$6{,}618$&23&2&$8{,}003$&45&12&375&67&67&743\\
2&&$6{,}919$&24&2&024&46&13&390&68&73&764\\
3&&$7{,}095$&25&3&044&47&14&405&69&81&786\\
4&&220&26&3&064&48&15&420&70&$0{,}00090$&808\\
5&&317&27&3&083&49&16&435&71&$0{,}00100$&832\\
6&&397&28&3&101&50&17&451&72&112&856\\
7&&463&29&4&119&51&19&466&73&126&882\\
8&&523&30&4&137&52&20&481&74&143&908\\
9&&575&31&4&154&53&21&497&75&162&936\\
10&&622&32&5&171&54&23&513&76&186&966\\
11&$0{,}00000$&664&33&5&188&55&25&529&77&215&$8{,}997$\\
12&$0{,}00001$&703&34&6&204&56&27&545&78&251&$9{,}030$\\
13&&739&35&6&220&57&29&561&79&295&065\\
14&&772&36&6&236&58&31&578&80&353&104\\
15&&804&37&7&252&59&34&595&81&425&144\\
16&&833&38&7&268&60&36&612&82&519&187\\
17&&861&39&8&283&61&39&629&83&651&235\\
18&&887&40&9&299&62&43&647&84&$0{,}00836$&288\\
19&$0{,}00001$&912&41&$0{,}00009$&314&63&47&665&85&$0{,}01081$&$9{,}343$\\
20&$0{,}00002$&937&42&$0{,}00010$&329&64&51&684&&&\\
21&$0{,}00002$&$7{,}960$&43&$0{,}00011$&$8{,}345$&65&$0{,}00055$&$8{,}703$&&&
\end{tabular}\endgroup\end{center}
\clearpage\endgroup

\clearpage\begingroup
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\SourceLeaf{292}\HistoricalHead{287}{R}{ÜBER DAS KREISMIKROMETER.}
\begin{center}\textsc{Gauss} an \textsc{Olbers}, Göttingen, 11. Februar 1808.\end{center}
\noindent\mbox{. . . . . . . . . . . . . . .}\par
\noindent\hspace*{\parindent}\textsc{Bessels} Methode\textsuperscript{[*)]}, Kreismikrometerbeobachtungen mit Rücksicht auf Refraction zu reduciren, kenne ich nicht, und kann also in Rücksicht auf die Schärfe zwischen derselben und der meinigen [keine Vergleichung] anstellen. Bei der meinigen liegen zwei nur näherungsweise richtige Voraussetzungen zum Grunde, [1.] dass das kreisförmige Gesichtsfeld durch die Refraction elliptisch wird (wenn ich mir diese \textls[120]{Phrase} erlauben darf), 2. dass das Verhältnis der Dimensionen der Ellipse zu denen des Kreises unabhängig von der Grösse des Gesichtsfeldes ist. Der letzten kann man überhoben sein, wenn man sich für sein Fernrohr eine besondere Tabelle construirt, wie die meinige, die eigentlich für ein unendlich kleines Feld gilt; der Unterschied wird aber bei einem nicht zu grossen Gesichtsfelde $=0$ sein. Ueber die Unrichtigkeit der ersten Voraussetzung will ich nächstens einmal eine Untersuchung anstellen; ich zweifle aber, dass dieselbe, vielleicht ganz kleine Höhen ausgenommen, nur so viel Einfluss haben könne, als die Behandlung der Kreismikrometerbeobb. überhaupt, insofern man sich erlaubt, den Parallel im Gesichtsfelde als geradlinig zu betrachten.\quad\mbox{. . . . . .}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Monatl. Corresp, Bd. XVII, März 1808 ]}\endgroup
\begin{center}\textsc{Gauss} an \textsc{Olbers}, Göttingen, 13. Februar 1821.\end{center}
\noindent\mbox{. . . . . . . . . . . . . . .}\par
\begingroup\raggedright \noindent\hspace*{\parindent}Erlauben Sie mir noch ein Wort über die Berechnung der Kreismikrom[eter]beobachtungen nach dem Princip der Wahrscheinlichkeitsrechnung. Ist $\dfrac{15\,\mathrm{mora}.\cos\delta}{2\,\mathrm{rad.}}=\cos\varphi$ für den Stern u[nd] $\varphi'$ dasselbe für den Kometen, so ist Decl.-Unt[erschied] $=r\sin\varphi\mp r\sin\varphi'$. Das dem Rectascensionsunterschiede beizulegende Gewicht ist dann $\dfrac{2}{\dfrac{1}{\cos\varphi^2}+\dfrac{1}{\cos\varphi^{\prime 2}}}$ u[nd] das Gewicht der Decl.-Best[immung] $=\dfrac{2}{\dfrac{1}{\sin\varphi^2}+\dfrac{1}{\sin\varphi^{\prime 2}}}$.\par\endgroup

Hiebei ist freilich nur der Fehler des Sehens berücksichtigt und die Beob. des $\ast$ u[nd] Kometen als gleich leicht angesehen. (Man könnte die Verschiedenheit leicht berücksichtigen, wenn sie in Zahlen bekannt wäre.)
\clearpage\SourceLeaf{293}\HistoricalHead{288}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\noindent Auch das Gesichtsfeld ist als genau bekannt betrachtet. Aber auch ohne diese Umstände zu berücksichtigen, wird es doch viel genauer sein, die Beobachtungen nach jenen Gewichten zu berechnen, als wenn man alle Resultate als gleich genau ansieht. Ich habe dies bei den Cometenbeobb. gethan. Die Rechnung ist höchst einfach, wenn man sich meiner kleinen Logarithmentafeln bedient; ich gehe für die erste Formel mit der Differenz der Logarithmen von $\cos\varphi^2$ u[nd] $\cos\varphi^{\prime 2}$ in die Kolumne $A$ ein und subtrahire $B$ allemal von dem \textls[120]{kleinern} Logarithmen von $2\cos\varphi^2$ oder $2\cos\varphi^{\prime 2}$. Ebenso bei der andern Formel. Am 10. Februar waren z. B. meine einzelnen Resultate\textsuperscript{[*)]}
\begin{center}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{rlr|rlr}
\hline\hline
\multicolumn{3}{c|}{für Decl.-Unterschied}&\multicolumn{3}{c}{für $AR$}\\
\hline\hline
$\ObsArc{135}{5}$&Gewicht&$0{,}666$&$\ObsArc{47}{25}$&Gewicht&$0{,}294$\\
$126{,}0$&»&$0{,}889$&$52{,}05$&»&$0{,}001$\\
$140{,}7$&»&$0{,}138$&$47{,}95$&»&$1{,}000$\\
$149{,}9$&»&$0{,}614$&$47{,}90$&»&$0{,}812$\\
$134{,}1$&»&$0{,}719$&$48{,}00$&»&$0{,}240$\\
&&&$48{,}25$&»&$1{,}000$\\
&&&$47{,}55$&»&$1{,}000$\\
&&&$48{,}25$&»&$0{,}116$
\end{tabular}\end{center}
\noindent\hspace*{\parindent}Also die Gewichte \textls[120]{sehr} ungleich. Bei der Decl. müssen die sehr nahe beim Centrum geschehenen Durchgänge ganz verworfen werden, aber von den $AR$ braucht man gar keine auszuschliessen.

Das Gewicht einer $AR$, die für $\ast$ u[nd] Komet central ist, ist hiebei als Einheit angenommen, sowie das einer Decl.-Bestimmung, wo $\ast$ und Komet hart am Rande hinstreichen.
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Beobachtungen des Kometen 1821, Berl. Astron. Jahrbuch für 1825, Werke VI, S. 439.]}\endgroup
\begin{center}BEMERKUNGEN.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Zum Brief vom 5. Januar 1808. — Setzt man voraus, dass das Kreismikrometer aus der Himmelskugel eine Ellipse ausschneidet, die als eben betrachtet werden kann, so ist eine Beziehung zwischen der Länge der vom Stern beschriebenen Sehne und ihrem Abstand von der Mitte der Ellipse herzustellen. Man bezeichne die erstere mit $\mu$ und den letzteren mit $d$, lege ein rechtwinkliges Koordinatensystem durch die beiden Axen $a$ und $b$ der Ellipse und nenne $\alpha$ den Winkel, unter dem die Sehne die $x$-Axe schneidet.
\clearpage\SourceLeaf{294}\HistoricalHead{289}{R}{ÜBER DAS KREISMIKROMETER. BEMERKUNGEN.}
\noindent Dann sind die Gleichungen der Ellipse und der Sehne
\[x^2(1-\lambda^2)+y^2=b^2,\qquad y\cos\alpha=x\sin\alpha+d,\]
\noindent also die Schnittpunkte beider entsprechend dem Ein- und Austritt des Sterns
\[x(1-\lambda^2\cos\alpha^2)=-d\sin\alpha\pm\surd\bigl\{(1-\lambda^2)(a^2(1-\lambda^2\cos\alpha^2)-d^2)\bigr\}\]
\noindent und hieraus folgt für die Länge der Sehne
\[\frac14\mu^2=\frac14\left(\frac{x_2-x_1}{\cos\alpha}\right)^2=\frac{(1-\lambda^2)(a^2(1-\lambda^2\cos\alpha^2)-d^2)}{(1-\lambda^2\cos\alpha^2)^2}.\]
\noindent\hspace*{\parindent}Führt man den Winkel $\psi$ ein, indem man setzt
\[d^2=a^2\sin\psi^2(1-\lambda^2\cos\alpha^2),\]
\noindent so wird
\[\frac14\mu^2=\frac{a^2(1-\lambda^2)\cos\psi^2}{1-\lambda^2\cos\alpha^2}.\]
\noindent\hspace*{\parindent}Da
\[d=\delta-D,\qquad\mu=(t'-t)\cos\delta,\qquad p=90^0-\alpha,\]
\noindent so folgen die beiden \textsc{Gauss}schen Gleichungen I und II aus den beiden vorstehenden. Ferner hat man für die Abszisse der Sehnenmitte
\[\frac12(x_2+x_1)=-\frac{d\sin\alpha}{1-\lambda^2\cos\alpha^2}.\]
\noindent Die Abszisse des Fusspunktes des vom Mittelpunkt auf die Sehne gefällten Lotes ist gleich
\[-d\sin\alpha.\]
\noindent Der Abstand beider also $=\dfrac{d\lambda^2\sin\alpha\cos\alpha}{1-\lambda^2\cos\alpha^2}$ entsprechend der \textsc{Gauss}schen Gleichung III.

Als Kreismikrometer diente seinerzeit der Rand des Gesichtsfeldes.

Zum Brief vom 13. Februar 1821. — Bedeutet $\varphi$ den Winkel zwischen dem Parallel und dem nach dem Eintrittsort gezogenen Radius des Gesichtsfeldes, so ist die Eintrittsdauer, und damit der mittlere Fehler der Eintrittszeit, $=\dfrac{1}{\cos\varphi}$, wenn dieser bei senkrechtem Eintritt $=1$ gesetzt wird. Hiernach wird das mittlere Fehlerquadrat der AR-Differenz von Stern und Objekt $=\dfrac{1}{\cos\varphi^2}+\dfrac{1}{\cos\varphi^{\prime 2}}$, also das Gewicht wie im obigen Briefe. In gleicher Weise folgt das Gewicht der Deklinationsbestimmung. Auf die Deklination — den Faktor $\cos\delta$ — ist dabei keine Rücksicht genommen.

Mit dem Ausdruck »mora« bezeichnet \textsc{Gauss} die Durchgangsdauer $t'-t$.
\begin{flushright}\textsc{Brendel}.\end{flushright}
\begin{center}\rule{.31\textwidth}{.35pt}\end{center}
\clearpage\endgroup\endgroup

\clearpage\begingroup
\providecommand{\HeliometerGreek}{}
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\SourceLeaf{295}\NoSourceHead
\begin{center}{\Large [ÜBER DAS HELIOMETER.]}\par\bigskip
{\large\textls[140]{BRIEFWECHSEL.}}\par\medskip
\textsc{Gauss} an \textsc{Gerling}, Göttingen, 17. Junius 1814.\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .}\quad Die Art, wie unser Heliometer das Repetiren bewirkt, ist äusserst einfach. Die Hauptsache ist, dass beide Objectivhälften für sich beweglich sind; nur die eine Hälfte gibt aber eine Ablesung, diese heisse $A$, die andere $B$. Jedes Halbobjectiv macht von jedem Objecte ein Bild. Die Objecte seien 1, 2, so habe ich vier Bilder $A_1$, $A_2$, $B_1$, $B_2$. Ich bringe erst (gleichviel auf welche Art) $A_1$ mit $B_2$ in Berührung und lese ab; dann bringe ich durch Bewegung von $A$, $A_2$ mit $B_1$ in Berührung und lese wieder ab, so gibt der Unterschied den doppelten Winkel; jetzt lasse ich $A$ ruhen und bringe durch Bewegung von $B$ wieder $A_1$ mit $B_2$ in Berührung, dann wieder durch Bewegung von $A$, $A_2$ mit $B_1$ und lese wieder ab; auf diese Weise erhalte ich das vierfache etc.; beide Objectivhälften bewegen sich hiebei immer wechselsweise in einerlei Sinn und die Repetition kann so weit getrieben werden als die Grösse der Scale (die von der Weite des Rohrs abhängt und etwa $1^0 30'$ bis $1^0 35'$ beträgt) erlaubt. Da der Mittelpunkt des Oculars hiebei immer mit den Mittelpunkten von $A$, $B$ ein gleichschenklichtes Dreieck machen muss, so ist das Ocular selbst beweglich und kann mit Hülfe einer Scale immer schnell und scharf gestellt werden. Uebrigens werden aber die Beobachtungen erst dann ihren vollen Werth erhalten, wenn der Heliometer eine bessere Aufstellung hat; ich habe in München ein \textls[120]{parallatisches} Stativ bestellt, wodurch ich im Stande sein werde, helle und schwache Gegenstände bei Nacht und bei Tage leicht aufzufinden, auch wie ich hoffe
\clearpage\SourceLeaf{296}\HistoricalHead{291}{R}{ÜBER DAS HELIOMETER.}
\noindent den Positionswinkel unmittelbar zu messen, ein Vortheil, der bei der gewöhnlichen Aufstellung wegfällt. Die vier Vergrösserungen schätze ich auf 50, 70, 100, 150mal. Seit einigen Tagen beobachte ich einen sehr kleinen Sonnenfleck (nur ein Paar Secunden gross), ich hoffe, dass \textsc{Nicolai} ihn zugleich am P[assagen]-I[nstrument] beobachten wird; dann werden sich gute Resultate ergeben. Ich dachte ihn zugleich am Quadranten zu beobachten, allein es ist nur an Einem Mittage heiter gewesen, und da zeigte das elende Fernrohr desselben den Fleck beinahe gar nicht; auch ist die Zeit beinahe zu kurz für Einen Beobachter, beide Ränder und den Flecken zu nehmen und sechsfach abzulesen.\quad\mbox{. . . . . .}
\begin{center}\small\rule{.94\textwidth}{.35pt}\par
[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II 1, Berlin 1900, S. 555. 586. 592.]\par
\rule{.94\textwidth}{.35pt}\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}, Göttingen, 7. Juli 1814.\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .}\quad Mein Heliometer gibt die Rotation der Objektive nur in Graden an; ein geübtes Auge fehlt aber beim Schätzen wohl nicht leicht über $3'$, und das gibt erst bei einer Distanz von $19'$ einen Fehler von $1''$\mbox{. . . . . .}\quad Sonst denke ich die Declinationen künftig noch auf eine andre Art zu bestimmen. Ich gebe den Objectiven eine solche Stellung, dass ihre Bewegung in der Richtung eines Stundenkreises geschieht (wie es auch bei einem Faden wird sein müssen), entferne sie ungefähr um den Declinationsunterschied und bediene mich dann des Feldes als Kreismikrometer. Da ich sodann die beiden Objecte sehr nahe an Einem Rande durchgehen lassen kann, so erhalte ich, wie Sie wissen, den Declinationsunterschied, oder vielmehr die Correction dessen, was der Hel[iometer] unmittelbar angibt, mit grosser Schärfe. — Von Doppelsternen habe ich nur einen, {\HeliometerGreek β} Scorpii, erst einmal beobachtet, ich fand den Abstand $\ObsArc{13}{6}$.\quad\mbox{. . . . . .}
\begin{center}\textsc{Gauss} an \textsc{Olbers}, Göttingen, 3. April 1815.\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .}\quad Die \textsc{Fraunhofer}schen Heliometer werden noch neue theoretisch-dioptrische Untersuchungen veranlassen, wobei noch ganz besondere Schwierigkeiten Statt finden. Da diese Instrumente bis $1\frac23$ Grad \mbox{. . . .}\ messen, und es selbst sehr wichtig sein wird, aus grossen Winkeln den Werth der
\HistoricalFoot{}{$37^{\ast}$}
\clearpage\SourceLeaf{297}\HistoricalHead{292}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\noindent Scale abzuleiten, so kommt der Umstand in Betracht, dass nach aller Strenge die Verschiebung des Objectivs dem Winkel nicht proportional ist. Soll man nun die Tangente der Hälfte, den Sinus der Hälfte oder noch etwas anderes nehmen? Das soll billig theoretisch entschieden werden, aber hier eben ist nun die Schwierigkeit. Wohin soll man eigentlich das Bild setzen von Strahlen, die nicht parallel mit der Axe auf ein Objectiv fallen? Ich denke mir einen Hauptstrahl, der auf die Mitte des Objectivs $C$ (geneigt gegen die Axe) fällt. Die Ebene durch den Strahl und die Axe gehe durch $CD$, und $D$ sei dem $C$ unendlich nahe, so kann man allerdings den Punkt bestimmen, wo die auf $C$ und $D$ fallenden Parallelstrahlen sich schneiden, und wenn das Objectiv nach richtigen Principien gearbeitet ist, d. i. so, dass die sogenannte Abweichung wegen der Kugelgestalt gehoben ist, so werden auch alle übrigen Parallelstrahlen, die in derselben Ebene durch $CD$ auffallen, sich sehr nahe in eben dem Punkte vereinigen.
\begin{center}
\GaussFigure{o-041}{\begin{tikzpicture}[x=1.1cm,y=1.1cm,line width=.55pt]
\draw (0,0) circle[radius=1];
\draw (0,1)--(0,.96) (0,.88)--(0,.77) (0,.69)--(0,.59)
 (0,.52)--(0,.40) (0,.30)--(0,.22) (0,.14)--(0,-.02)
 (0,-.13)--(0,-.24) (0,-.32)--(0,-.40) (0,-.48)--(0,-.65)
 (0,-.72)--(0,-.82) (0,-.90)--(0,-1);
\draw (-.055,.195)--(.055,.305) (-.055,.305)--(.055,.195);
\draw (-.055,-.055)--(.055,.055) (-.055,.055)--(.055,-.055);
\draw (-.435,-.055)--(-.325,.055) (-.435,.055)--(-.325,-.055);
\node[anchor=west,inner sep=2pt] at (.10,.25) {$D$};
\node[anchor=west,inner sep=2pt] at (.10,0) {$C$};
\node[anchor=east,inner sep=2pt] at (-.46,0) {$E$};
\end{tikzpicture}}
\end{center}
\noindent Allein dasselbe darf man nicht von den Parallelstrahlen behaupten, die seitwärts (im $E$) auffallen; mit einem Wort, der Brennpunkt, aus $C$ und $D$ bestimmt, wird ein anderer sein, als aus $C$ und $E$ bestimmt. Beträchtlich wird der Unterschied freilich nicht sein, aber allgemein zu reden von derselben Ordnung, wie der Unterschied zwischen Bogen und Sinus. Vielleicht wird man auf 3erlei verschiedene Art rechnen müssen, je nachdem die Objecte sind, die man zusammenbringt: anders wenn zwei Punkte einander decken sollen (wie Sterne und kleine Löcher etc.), anders wenn zwei Linien der Länge nach sich berühren (wie die Sonnenränder), anders wenn zwei Linien sich bloss an den Endpunkten berühren. Von einer andern Seite betrachtet, scheint es mir doch, als ob man den Brennpunkt immer aus $C$ und $D$ bestimmen müsse, ohne sich um $E$ zu bekümmern. Ich habe mir zum Behuf dieser Rechnung von \textsc{Fraunhofer} die vier Halbmesser der Glasflächen ausgebeten.\quad\mbox{. . . . . .}
\begin{center}\textsc{Gauss} an \textsc{Olbers}, Göttingen, 29. Mai 1815.\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .}\quad Mein parallatisches Stativ ist denn endlich angekommen. Es ist ein treffliches Kunstwerk, freilich etwas complicirt. Es hat mir viel Vergnügen gemacht, für die mannichfaltigen Berichtigungen dabei Methoden auszusinnen.
\clearpage\SourceLeaf{298}\HistoricalHead{293}{R}{ÜBER DAS HELIOMETER.}
\noindent Bisher habe ich sie aber erst im Groben gemacht, da in dem neuen Ocular erst Spinnenfäden eingezogen werden müssen, woran es bisher gefehlt hat.\quad\mbox{. . . . .}\quad Aber auch bei der frühern groben Berichtigung fand ich die Venus sogleich am Tage. Sehen Sie zur Probe die Messung des Venusdurchmessers am 16. Mai Nachmittags
\begin{center}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{clrrc}
Abfahrtspunct&Partes&50&$56{,}4$&1fach\\
2fach&&50&$13{,}6$&$21{,}40=\ObsArc{12}{08}$\\
4fach&&49&$71{,}1$&$21{,}32=12{,}04$\\
6fach&&49&$30{,}0$&$21{,}07=11{,}90$\\
8fach&&48&$88{,}6$&$20{,}97=11{,}84$\\
10fach&&48&$47{,}6$&$20{,}88=11{,}79$.
\end{tabular}\end{center}
\noindent\hspace*{\parindent}Die theoretische Schwierigkeit, wovon ich Ihnen in meinem letzten Briefe schrieb, hat insofern eine praktische Wichtigkeit, als ich gern den genauen Werth der Scale aus einem so grossen Winkel, als das Instrument nur fasst, bestimmen möchte. Ich denke dabei in Zukunft etwa folgendes Verfahren anzuwenden. Ich lasse etwa 6 Stangen $A$, $B$, $C$ etc. ausstecken
\begin{center}
\GaussFigure{o-042}{\begin{tikzpicture}[x=.65cm,y=.65cm,line width=.35pt]
\draw (-.60,0)--(5.60,0);
\draw (0,.18)--(0,.30) (0,.36)--(0,.48);
\draw (2,.08)--(2,.22) (2,.53)--(2,.65) (2,.68)--(2,.76);
\draw (3,.10)--(3,.18) (3,.33)--(3,.48) (3,.60)--(3,.74);
\draw (4,.05)--(4,.74);
\draw (5,.07)--(5,.25) (5,.49)--(5,.73);
\node at (0,1.15) {$A$};\node at (1,1.15) {$B$};
\node at (2,1.15) {$C$};\node at (3,1.15) {$D$};
\node at (4,1.15) {$E$};\node at (5,1.15) {$F$};
\end{tikzpicture}}
\end{center}
\noindent so dass $AB$, $BC$, $CD$ etc. ungefähr unter sich gleich sind und etwa einen Winkel von $1\frac12$ Grad machen, messe die Entfernungen einzeln mit dem Heliometer und $AF$ collective mit dem Kreise durch Repetition. Es fehlt nur noch an einem schicklichen von der Sternwarte aus sichtbaren Platze.\quad\mbox{. . . . . .}
\begin{center}BEMERKUNGEN.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Im Juni 1814 erhielt die Göttinger Sternwarte ein \textsc{Fraunhofer}sches Heliometer, von dem \textsc{Gauss} jedoch keinen häufigen Gebrauch gemacht hat. Auf der alten Sternwarte fehlte anfangs ein brauchbares Stativ, und auf der neuen Sternwarte fand sich zunächst keine günstige Gelegenheit zur Aufstellung des Instruments. Weiterhin war \textsc{Gauss}' Zeit durch andere Arbeiten vollständig in Anspruch genommen. Näheres darüber findet man in dem Aufsatz über \textsc{Gauss}' astronomische Arbeiten, Werke XI 2.
\begin{flushright}\textsc{Brendel}.\end{flushright}
\endgroup
\begin{center}\rule{.31\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\providecommand{\InstrumentMoneyMark}{%
\begin{tikzpicture}[x=.024em,y=-.024em,baseline=-.72em,line width=.055em,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (37,43);
\draw (25,39) .. controls (25,28) and (26,12) .. (26,5)
 .. controls (26,-2) and (32,-1) .. (33,5)
 .. controls (35,12) and (33,17) .. (28,18);
\draw (26,8) .. controls (17,6) and (15,13) .. (20,18)
 .. controls (25,23) and (35,21) .. (36,15)
 .. controls (37,11) and (33,8) .. (29,8);
\draw (16,22) .. controls (21,31) and (31,32) .. (36,24);
\draw (26,38) .. controls (25,44) and (17,45) .. (16,38)
 .. controls (15,34) and (19,34) .. (19,38);
\draw (15,28) .. controls (12,23) and (8,19) .. (6,23)
 .. controls (3,28) and (7,33) .. (9,28)
 .. controls (10,22) and (5,21) .. (3,26)
 .. controls (0,29) and (1,32) .. (3,31);
\end{tikzpicture}}

\SourceLeaf{299}\NoSourceHead
\begin{center}{\Large [BERICHTE UND ANTRÄGE\par
ZUR ANSCHAFFUNG VON INSTRUMENTEN\par
FÜR DIE GÖTTINGER STERNWARTE.]}\par\medskip
\rule{.80\textwidth}{.35pt}\par
{\small [Aus den Akten des Kuratoriums der Universität Göttingen.]}\par
\rule{.80\textwidth}{.35pt}\par\medskip
[I.]\end{center}
\noindent\hspace*{\parindent}Unterthänigstes P[ro] M[emoria]\\
die Anschaffung der Instrumente für die\\
neue Sternwarte in Göttingen betreffend.

Da der Bau des Hauptgebäudes der neuen Sternwarte im Wesentlichen jetzt so gut wie vollendet ist, und nach dem Beschluss des hohen königl. Curatorium der Bau der Seitenflügel im nächsten Frühjahr mit Nachdruck betrieben werden wird, so rückt nun die gänzliche Vollendung dieses für die Universität und für die Wissenschaft selbst gleich wichtigen Instituts immer näher. Schon zwölf Jahre sind seit seiner ersten Gründung verflossen. Es ist gewiss, dass die Erwartung des ganzen für die Astronomie sich interessirenden Europa auf die künftige Thätigkeit desselben gerichtet ist. Es ist höchst wünschenswerth, dass diese Thätigkeit sofort nach Vollendung des Baues auf eine würdige Art anfangen könne: allein dazu ist unumgänglich nöthig, dass die Sternwarte im Besitz von wenigstens einem der erst herbeizuschaffenden Hauptinstrumente sei.

Der ganzen Anlage der neuen Sternwarte, in Rücksicht der Instrumente, wofür sie eingerichtet ist, liegt ein \textls[120]{ganz bestimmter Plan} zum Grunde, bei welchem sowohl auf die bereits vorhandenen, als auf die demnächst aus
\clearpage\SourceLeaf{300}\HistoricalHead{295}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}
\noindent Lilienthal zu erwartenden, als endlich auf die neu anzuschaffenden [Instrumente] ganz bestimmte Rücksicht genommen ist. Da die Hauptinstrumente besonders unter den letztern eine äusserst feste Aufstellung erfordern, so ist für jedes derselben gleich zu Anfang ein besonderes 12 Fuss tiefes Fundament aus festen Quadern gelegt. Freilich hat in dem beträchtlichen seitdem verflossenen Zeitraume die Instrumentalastronomie in mehrern Stücken wichtige Verbesserungen und Abänderungen erhalten, die auch bei jenem Plane einige Modificationen nöthig machen werden: inzwischen werden doch jene Fundamente im Wesentlichen ihre ursprüngliche Bestimmung behalten.

Um nun beurtheilen zu können, was von den neu anzuschaffenden Instrumenten zuerst und am dringendsten nöthig sein wird, muss wenigstens eine allgemeine Uebersicht der Bedürfnisse einer Sternwarte vom ersten Range, wie die hiesige werden soll, vorausgehen, wobei ich jedoch alles weitläuftige Detail vermeiden will.

Die Hauptbedürfnisse einer Sternwarte nach dem heutigen Zustande der praktischen Astronomie lassen sich auf drei Classen zurückführen, Uhren, Sehwerkzeuge und Messwerkzeuge; letztere zerfallen wiederum in bewegliche und feste. Was ausser diesen Rubriken etwa noch erforderlich ist, wie z. B. Barometer, Thermometer und dergl., sind verhältnissmässig nur Kleinigkeiten, bei welchen ich mich hier nicht aufhalten will.

\textls[120]{Uhren.} Die Anzahl der auf einer Sternwarte nothwendigen astronomischen Uhren hängt von der Ausdehnung des Locals ab. Auf einer Sternwarte wie die hiesige alte, welche nur aus Einem Saale besteht, war Eine Hauptuhr hinreichend; auf der neuen Sternwarte werden drei erforderlich sein, nämlich eine in der westlichen Abtheilung, die zweite in der östlichen, die dritte in der Rotunde. Zu diesen drei Pendeluhren muss noch eine tragbare Uhr (Chronometer) hinzukommen, um jene unter sich vergleichen zu können.

Ein freilich nur französischer, aber zu diesem Zweck hinreichend guter Chronometer ist bereits vorhanden; auch ist die Hauptpendeluhr der alten Sternwarte von \textsc{Shelton}, obgleich sie schon über 40 Jahre daselbst im Gange ist, noch immer sehr gut, und vollkommen werth, auf der neuen Sternwarte eine der drei Hauptuhren zu werden. Die alte Sternwarte hat zwar ausser derselben noch ein Paar andere Pendeluhren, die indessen nur wenig Werth haben, und hier also nicht in Betracht kommen. Zwei Pendeluhren von der
\clearpage\SourceLeaf{301}\HistoricalHead{296}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}
\noindent ersten Güte müssen demnach noch hinzukommen. Zu den allerdringendsten Bedürfnissen gehören indessen dieselben nicht. In der Rotunde ist nicht eher eine Uhr nöthig, als bis das dahin zu setzende Aequatorealinstrument zugleich da ist, so wie in den beiden Abtheilungen der untern Sternwarte die Uhren zugleich mit den daselbst aufzustellenden Instrumenten da sein müssen. Ueberdies hat die Sternwarte in Zukunft aus Lilienthal auch eine Pendeluhr zu erwarten, die wie ich glaube als eine von den Hauptuhren wird dienen können.

\textls[120]{Sehwerkzeuge} d. i. achromatische Fernröhre und Spiegelteleskope. Die alte Sternwarte besitzt von Instrumenten dieser Classe mehrere recht gute; noch weit mehr wird sie aber in Zukunft aus Lilienthal erhalten, wo sich bekanntlich ein grosser Reichthum von Spiegelteleskopen, zum Theil von grossen Dimensionen, befindet. In dieser Beziehung bleibt demnach wenig zu wünschen übrig.

\textls[120]{Bewegliche Messinstrumente.} Aus dieser Classe besass die alte Sternwarte vor noch nicht langer Zeit nur wenig, was auf der neuen einen Platz verdient hätte. Allein durch verschiedene seit drei Jahren aus München von dem berühmten Künstler \textsc{Reichenbach} erhaltene Instrumente nemlich\par
\noindent\hspace*{\parindent}einen 12zolligen \textsc{Borda}ischen Kreis\\
\hspace*{\parindent}einen\enspace 8zolligen Theodolith und\\
\hspace*{\parindent}einen $3\frac12$fussigen Heliometer, zu welchem ich das im vorigen Jahre bestellte parallatische Stativ täglich erwarte, ist diese Lücke schon grossentheils ausgefüllt, so dass nur hauptsächlich noch ein guter Spiegelkreis zu wünschen ist, wie sie der englische Künstler \textsc{Troughton} u. a. verfertigen. Dies Instrument ist indessen theils kein sehr grosses Objekt, theils gehört dessen Anschaffung auch nicht zu den dringendsten Bedürfnissen, indem die Sternwarte einen freilich nur sehr schlecht gearbeiteten Spiegelkreis von einem französischen Künstler besitzt, der wenn auch unbrauchbar zu wirklichen Beobachtungen, doch dazu dienen kann, beim Unterricht die Einrichtung dieses Instruments zu zeigen, welches besonders bei der Schifffahrt so wichtig ist.

Bei allen bisher betrachteten Rubriken fanden wir demnach kein sehr dringendes Bedürfniss; allein anders verhält es sich mit den\par
\noindent\hspace*{\parindent}\textls[120]{Festen Messinstrumenten}, welche fast alle erst neu anzuschaffen sind. Von diesen wird daher etwas umständlicher gehandelt werden müssen.
\clearpage\SourceLeaf{302}\HistoricalHead{297}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}
Dem von Anfang an entworfenen Plane zufolge soll die neue Sternwarte folgende fünf feste Instrumente enthalten, für welche schon im Voraus alle Einrichtungen berechnet und getroffen sind.\par
\noindent\hspace*{\parindent}A. Ein Aequatoreal, in der Rotunde aufzustellen, wofür das Drehdach eingerichtet ist.\par
\noindent\hspace*{\parindent}B. Ein grosses Passageinstrument, unten, in der westlichen Abtheilung.\par
\noindent\hspace*{\parindent}C. Ein grosser Meridiankreis, ebendaselbst.\par
\noindent\hspace*{\parindent}D. Ein kleineres Passageinstrument, in der östlichen Abtheilung.\par
\noindent\hspace*{\parindent}E. Der schon auf der alten Sternwarte seit 60 Jahren befindliche Mauerquadrant ebendaselbst.

Für die Instrumente B, C, D, E sind die oben erwähnten Fundamente gelegt und die beiden Durchschnitte des Gebäudes sowie die Dachklappen eingerichtet.

Es wird nöthig sein, von diesen Instrumenten wenigstens mit einigen Zügen den Gebrauch zu bezeichnen.

Als Hauptzweck aller grossen Sternwarten in wissenschaftlicher Rücksicht muss angesehen werden »die Bewegungen und Stellungen der Himmelskörper auf der Himmelskugel mit der höchsten Präcision zu bestimmen«. Diese Stellungen werden bestimmt durch die sogenannten geraden Aufsteigungen, gerade eben so wie die Oerter auf der Erde durch Breite und Länge bestimmt werden. Am zweckmässigsten ist es, diese Bestimmungen immer dann zu machen, wo die Himmelskörper eben in der Mittagsfläche sich befinden oder wo sie, wie man es nennt, culminiren. Und gerade dies ist die Bestimmung der Instrumente B, C, D, E; die Passageinstrumente B, D dienen für die geraden Aufsteigungen; der Meridiankreis C dient für die Abstände vom Pol, zu welchem Zweck man ehemals den Mauerquadranten E anwandte, der aber nach der neuern Beobachtungsart dazu bei weitem nicht so zweckmässig ist, als der Meridiankreis.

Es gibt aber Fälle, wo die Beobachtung eines Himmelskörpers im Augenblick der Culmination unmöglich ist; dann ist man gezwungen, ihn ausser der Mittagsfläche zu beobachten, und dazu dient das Aequatoreal A, und zwar für gerade Aufsteigung und Abstand vom Pol zugleich. Das Aequatoreal ist also gewissermassen ein Nothbehelf, wo die Meridianinstrumente nicht ausreichen.
\HistoricalFoot{XI 1.}{38}
\clearpage\SourceLeaf{303}\HistoricalHead{298}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}
Aus dieser kurzen Darstellung geht schon hervor, dass die Instrumente B, C als die wichtigsten der ganzen Sternwarte angesehen werden müssen. Diese, wenn sie von der ersten Güte sind, erheben eigentlich die Sternwarte zum ersten Range, und die Beobachtungsregister, welche von den ersten Sternwarten z. B. der Greenwicher jährlich gedruckt werden, enthalten fast gar nicht anderes als die täglichen, mit den Meridianinstrumenten angestellten Beobachtungen, und auf diesen seit 50 oder 60 Jahren gedruckten Greenwicher Beobachtungen beruhet der grösste Theil der heutigen Astronomie. Nicht eher wird sich die Göttinger Sternwarte neben die Greenwicher, Pariser, Mayländer, Palermer und die eben jetzt zur Vollendung kommenden Ofner und Neapler Sternwarten stellen können, als bis sie mit tüchtigen Meridianinstrumenten versehen ist.

Uebrigens muss ich noch bemerken, dass dem Plane nach die Instrumente D, E hauptsächlich für den Unterricht bestimmt sein sollen, oder für solche weniger wichtige Beobachtungen, um derentwillen man etwa Beobachtungen an den Hauptinstrumenten B, C nicht stören oder unterbrechen will. Soll aber der Mauerquadrant, welcher nur ein schlechtes, nichtachromatisches Fernrohr hat (er wurde noch vor Erfindung der achromatischen Fernröhre verfertigt), und an dem mehrere Haupttheile durch den langen Gebrauch sich sehr ausgeschliffen haben, diesen Dienst wirklich leisten können, so muss er ein ganz neues achromatisches Fernrohr, neue Zapfenbewegung u. s. f. bekommen.

Es ergibt sich hieraus, dass, wenn die neue Sternwarte nach gänzlicher Vollendung des Baues nicht noch lange feiern soll, die beiden Hauptinstrumente B und C wenigstens nun bald bestellt werden müssen, zumal da man bei solchen grössern Instrumenten immer mehrere Jahre warten muss. Hiebei muss nun aber noch ein wichtiger Umstand in Betracht gezogen werden.

Der Bestellung des Passageinstruments B stände an sich nichts im Wege und das Beste wäre, dies bei dem berühmten und einzigen Künstler \textsc{Reichenbach} zu thun. Diese Instrumente haben im Wesentlichen jetzt eine sehr bestimmte Einrichtung und nur die Vollkommenheit der Ausführung unterscheidet eines von dem andern. Allein anders verhält es sich mit den Meridiankreisen. Die Instrumente welche diesen Namen führen sind zum Theil von ganz
\clearpage\SourceLeaf{304}\HistoricalHead{299}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}
\noindent verschiedner Einrichtung und noch ist es nicht ganz entschieden, welcher der höchste Preis gebührt.

Der erste Meridiankreis, welcher in der praktischen Astronomie eine Epoche gemacht hat, war der, welchen die Palermer Sternwarte vor einigen 20 Jahren von dem berühmten \textsc{Ramsden} erhielt, und bei dem Plane zu unserer neuen Sternwarte hat man ohne Zweifel einen solchen im Sinn gehabt. Dieser Kreis kostete damals etwas über 3000 Thaler; seine Grösse ist 5 Fuss im Durchmesser.

Vor etwa 10 oder 12 Jahren vollendete ein ungemein geschickter Künstler in Hamburg, \textsc{Repsold}, einen Meridiankreis, beinahe 4 Fuss im Durchmesser, von einer ganz verschiedenen und sehr sinnreichen Einrichtung, der auch das Eigenthümliche hat, dass er zugleich das Passageinstrument in sich vereinigt. Dies Instrument, von welchem nachher noch weiter die Rede sein wird, ist eine Reihe von Jahren hindurch in einer kleinen auf dem Hamburger Walle erbauten Sternwarte (die aber in der neuesten Zeit abgetragen wurde) aufgestellt gewesen, und manche vortreffliche Beobachtungen sowohl von dem Künstler selbst, als von Hrn. \textsc{Schumacher}, jetzigem Director der Mannheimer Sternwarte, damit angestellt.

Eine noch viel grössere Celebrität haben aber die seit wenigen Jahren von \textsc{Reichenbach} verfertigten 3fussigen Meridiankreise erworben, welche wiederum eine gänzlich verschiedene Einrichtung haben, und an Genauigkeit alles, was bis dahin geleistet war, übertreffen. Auf vielen der berühmtesten Sternwarten hat man sich beeifert, solche Kreise (deren Preis ehemals gegen 2000 \InstrumentMoneyMark\ war, neuerlich aber wie ich höre bedeutend erhöhet ist) anzuschaffen; der Künstler hat dergleichen für Mayland, Marseille, Ofen, Paris, Neapel, München verfertigt.

So höchst vortrefflich nun diese \textsc{Reichenbach}schen dreifüssigen Kreise auch sind, so scheint es doch fast, als ob ein neuer sechsfussiger Kreis von dem englischen Künstler \textsc{Troughton}, der seit ein Paar Jahren in Greenwich aufgestellt ist, sie noch übertrifft. Dieser Kreis, den man zum Unterschiede einen Mauerkreis nennt, hat abermals eine ganz andere Einrichtung: aber einer Privatnachricht zufolge soll er 1800 Guinees gekostet haben. Nach ganz neuerlich erhaltenen Nachrichten soll auch \textsc{Reichenbach} wieder auf wichtige
\HistoricalFoot{}{$38^{\ast}$}
\clearpage\SourceLeaf{305}\HistoricalHead{300}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}
\noindent Abänderungen und Verbesserungen bei seinen Kreisen bedacht gewesen sein, die ihnen vielleicht wieder den entschiedenen Vorrang geben werden.

Da es bei dem Verhältnisse, in welchem das Königreich Hannover zu England steht, wohl nicht für unmöglich angesehen werden muss, dass trotz des hohen Preises eines solchen Mauerkreises auch die Göttinger Sternwarte noch einen solchen Vorzug etwa durch eine ausserordentliche Munificenz des Prinzen Regenten erhalten könnte, und da auf alle Fälle im gegenwärtigen Augenblick die allervortheilhafteste Einrichtung der Meridiankreise noch immer streitig ist, so wäre \textls[120]{von dieser Seite} betrachtet am rathsamsten, den Entschluss hierüber und die Bestellung noch etwas zu verschieben, während von der andern Seite es doch höchst wichtig ist, dass die neue Sternwarte gleich nach der Vollendung auf eine würdige Art in Thätigkeit komme. Man könnte freilich das Passageinstrument B sogleich bestellen, allein mit diesem allein können nur unvollständige Beobachtungen gemacht werden, und die Sternwarte würde noch ganz der Selbstständigkeit ermangeln.

Unter diesen Umständen muss ein Ausweg willkommen sein, wodurch alle Wünsche sich vereinigen lassen, und wodurch ausserdem noch die Möglichkeit gewonnen wird, die Kosten für die neu anzuschaffenden Instrumente auf mehrere Jahre füglicher zu vertheilen. Dieser Ausweg besteht darin, sofort den oben erwähnten \textsc{Repsold}schen Kreis anzuschaffen, den, wie ich jetzt bestimmt weiss, der Künstler für 1300—1400 Thaler (Hamburgisch) abzulassen erbötig ist, mehrere daran zu machende Abänderungen, welche ich wünschte, mit inbegriffen.

Mein Plan ist nicht, dass dies Instrument noch ausser den 5 oben angeführten Instrumenten hinzukommen soll; auf diese Art würde selbst kein Platz dafür da sein. Sondern es sollte dafür das kleinere Passageinstrument D ganz wegfallen, und auf demselben Platze, wohin dieses bestimmt war, jener Kreis aufgestellt werden. Nach den Versicherungen des Baumeisters \textsc{Müller} könnte das Zimmer, wohin dieser Kreis also kommen würde, mit leichter Mühe ganz ausgebaut und so schon gegen den nächsten Herbst das Instrument aufgestellt und gebraucht werden.

Der Vortheil hievon wäre nun sehr evident. Der \textsc{Repsold}sche Kreis wird freilich den neuesten \textsc{Reichenbach}schen und \textsc{Troughton}schen Kreisen an Vollkommenheit nachstehen; allein aus eigner Ansicht des Instruments, aus
\clearpage\SourceLeaf{306}\HistoricalHead{301}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}
\noindent Berichten mehrerer meiner astronomischen Freunde\textsuperscript{*)}, endlich aus der Prüfung vieler damit gemachten Beobachtungen habe ich die Ueberzeugung, dass dies Instrument, welches Kreis und Passageinstrument in sich vereinigt, ein sehr vortreffliches ist, welches sich füglich dazu qualificirt, solange auf der neuen Sternwarte als Hauptinstrument zu dienen, bis die Instrumente B und C herbeigeschafft sind.
\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{Herr v. \textsc{Lindenau}, der das Instrument später als ich gesehen hat, nachdem ein neues Fernrohr von 8 Fuss Länge daran angebracht war, versicherte, dies Fernrohr gehöre zu den vollkommensten die er kenne, und stehe dem 8fussigen Fernrohr am Passageinstrument der Seeberger Sternwarte (von \textsc{Ramsden}) nicht nach.}\endgroup

Die neue Sternwarte wird demnach schon 2 oder 3 Jahre früher als sonst möglich wäre, eine würdige Thätigkeit beginnen können, womit sie schon einen sehr ehrenvollen Platz unter den ersten Sternwarten erhält. Es wird nun weniger dringend, die Instrumente B und C sogleich zu bestellen, was besonders in Rücksicht auf C ein grosser Vortheil ist; auch B mag dann immerhin ein Jahr später bestellt werden, als sonst nöthig wäre, obwohl doch gut wäre, nicht gar zu lange damit zu warten.

Auf zwei Einwürfe habe ich noch zu antworten:\par
\noindent\hspace*{\parindent}I. Die Vergrösserung der Kosten betreffend, so ist dieselbe, näher betrachtet, so gut wie gar keine. Das kleine Passageinstrument D, welches nun wegfällt, würde wenigstens 700 Thaler und die oben erwähnten Reparaturen am Mauerquadranten, \textls[120]{welche dann auch wegfallen könnten}, würden auch circa 600 \InstrumentMoneyMark\ betragen. Der Mauerquadrant sollte zu einem doppelten oben angegebenen Zweck dienen; zum Unterricht ist er auch ohne die Reparaturen eben so brauchbar, für eigentliche Beobachtungen von wissenschaftlichem Werth wird er durch den \textsc{Repsold}schen Kreis ersetzt, der doch ohne Vergleich mehr leistet, als der Mauerquadrant selbst nach allen Reparaturen leisten könnte. Sollten also die Kosten auf diese Weise auch noch eine Kleinigkeit mehr betragen als nach dem ursprünglichen Plane der Fall gewesen sein würde, so wird dies mehr als compensirt, durch den Vortheil, gerade die grössten Ausgaben für Instrumente noch ein und mehrere Jahre weiter hinausschieben zu können.\par
\noindent\hspace*{\parindent}II. In Beziehung auf den Unterricht ist das Wegfallen des kleinen Passageinstrumentes, wenn an dessen Stelle der \textsc{Repsold}sche Kreis tritt,
\clearpage\SourceLeaf{307}\HistoricalHead{302}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}
\noindent durchaus kein Verlust, sondern wahrer Gewinn. Das kleinere Passageinstrument D zeigte doch nur im Kleinen, was B im Grossen zeigt, und die Zöglinge der praktischen Astronomie erhalten nun Gelegenheit, noch ein Instrument mehr von einer ganz originellen Einrichtung kennen zu lernen. Dass das wichtige Instrument B dabei keiner Gefahr ausgesetzt werde, muss der Direktor verhüten und kann es nach meinen Erfahrungen auch; ganz ungeschickten Händen würde man auch das Instrument D nicht haben Preis geben dürfen.

Das Fundament für D ist glücklicherweise so, dass es mit geringen Abänderungen auch für den \textsc{Repsold}schen Kreis benutzt werden kann.

Noch ein wichtiger Umstand verdient bemerkt zu werden. Ich weiss, dass ein gewisser anderer auswärtiger Astronom gleichfalls Absichten auf dies Instrument hat. Ich habe mich vorher bei Hrn. \textsc{Repsold} versichert, dass es jetzt noch uns zu Gebote steht. Ob dies aber nach einigen Monaten noch der Fall sein würde, wage ich nicht zu verbürgen.

Nach allen hier aufgeführten Gründen, unterwerfe ich es nun dem höhern Ermessen des königl. hohen Curatorium, ob mein hier gethaner Vorschlag Dessen Genehmigung verdiene, und sehe den weitern Verfügungen in tiefster Ehrfurcht entgegen.

Göttingen den 9. Februar 1815.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}
\clearpage\endgroup

\clearpage\begingroup
\hypertarget{orig-native-307-lower}{}\HistoricalHead{302}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}
\begin{center}[II.]\end{center}
\noindent\hspace*{\parindent}Unterthänigstes P. M.\\
Die Bestellung der astronomischen\\
Instrumente für die neue Sternwarte\\
in Göttingen betreffend.

Da jetzt die Zeit eingetreten ist, wo wiederum an dem Baue der hiesigen neuen Sternwarte fortgefahren wird, und die gänzliche Vollendung dieses Baues im gegenwärtigen Jahre zu hoffen steht, so scheint es nunmehro Zeit zu sein, Maassregeln wegen Ausrüstung der Sternwarte mit denjenigen Instrumenten zu treffen, durch welche sie erst zu dem ihr gebührenden Range erhoben werden wird. Ich will mich hier in kein weitläuftiges Detail wegen dieser
\clearpage\SourceLeaf{308}\HistoricalHead{303}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}
\noindent Instrumente einlassen, da ich mich in dieser Hinsicht auf ein früheres unterthäniges P. M. beziehen kann, und also nur kurz bemerken, dass, nachdem der Ankauf des \textsc{Repsold}schen Instruments genehmigt worden (welches im Laufe dieses Sommers abgeliefert werden soll) und nachdem die reichhaltige Sammlung von Sehwerkzeugen aus Lilienthal grösstentheils schon hier angelangt ist, unsre \textls[120]{Hauptbedürfnisse} in denjenigen fixen Instrumenten bestehen werden, von welchen ich in vorgedachtem P. M. umständlicher gesprochen habe, nemlich
\begin{center}
\(\left.\begin{tabular}{@{}rl@{}}1)&einem Mittagsfernrohre\\2)&einem Meridiankreis\end{tabular}\right\}\) beide im westlichen Observationszimmer,\par\smallskip
\(\left.\begin{tabular}{@{}rp{.68\textwidth}@{}}3)&einem Aequatoreal, oder\\&einem grossen parallatisch aufzustellenden Refraktor\end{tabular}\right\}\) in der Rotunde.
\end{center}

Solange die Sternwarte diese Instrumente, und besonders die beiden ersten, noch nicht besitzt, wird sie ihre Wirksamkeit auf eine ganz würdige und vollständige Art noch nicht beginnen können, und es scheint daher um so nothwendiger, diese Instrumente jetzt sobald als möglich zu bestellen, da ohnehin von der Bestellung bis zur Vollendung, Ablieferung und Aufstellung derselben immer noch eine geraume Zeit verstreichen wird.

Die erste Frage ist nun, von welchem Künstler diese Instrumente in grösster Vollkommenheit erwartet werden können. Es scheint allgemein anerkannt zu sein, dass die Arbeiten des grossen Künstlers \textsc{Reichenbach} in München von den Arbeiten keines andern jetzt lebenden Künstlers übertroffen werden, und ich glaube daher, dass unsre Sternwarte sich Glück wünschen kann, wenn sie von jenem Künstler ihre Ausrüstung erhält. Allein es ist nicht hinreichend, einem Künstler aufzugeben, ein Instrument von dieser oder jener Benennung in vorgeschriebener Grösse anzufertigen. Bei Nr. 1, dem Mittagsfernrohr, welches seiner Natur nach das am wenigsten zusammengesetzte ist, liesse sich dies allenfalls thun. Allein die Instrumente, welche den Namen Meridiankreis führen, sind, obgleich sie einen und denselben letzten Zweck haben, in den letzten 25 Jahren von so mannichfaltiger Einrichtung gebaut, und jede Einrichtung hat so manche eigenthümliche Vortheile, dass es unter den Astronomen noch unentschieden ist, welcher Gattung von Kreisen der Preis der grössten Vortrefflichkeit beizulegen sei. Die Meridiankreise, mit welchen \textsc{Piazzi} in Palermo, \textsc{Pond} in Greenwich, \textsc{Oriani} und \textsc{Bouvard} in Mayland und
\clearpage\SourceLeaf{309}\HistoricalHead{304}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}
\noindent Paris, \textsc{Bessel} in Königsberg observiren (resp. von \textsc{Ramsden}; \textsc{Troughton}; \textsc{Reichenbach}; \textsc{Carry}) sind gewissermaassen ganz verschiedene Instrumente, und eben jetzt ist \textsc{Reichenbach} wiederum mit einer ganz neuen Art beschäftigt, nach welcher er Kreise, für Ofen, Turin, Warschau und München bestimmt, construiren will. — Eine ähnliche, wenn auch nicht ganz so grosse, Mannichfaltigkeit findet auch bei No. 3, dem Aequatoreal, statt.

Unter dieser Umständen scheint in der That nichts wünschenswerther und nothwendiger, als eine mündliche Rücksprache des Astronomen mit dem Künstler, wo beide ihre Ideen gegenseitig austauschen, Vortheile und Nachtheile gegen einander abwägen, und wo die Bedürfnisse der Wissenschaft, die Bedenklichkeiten, welchen diese oder jene Einrichtungen ausgesetzt sein möchten, die Hülfsmittel, welche das Genie des Künstlers findet, die Schwierigkeiten zu überwinden, gehörig erwogen und ausgeglichen werden können, nicht zu gedenken, dass die persönliche Communication des Astronomen mit dem Künster auch im Allgemeinen für die künftige Aufstellung, Behandlung und Schonung der Instrumente, wenn er deren Bau in der Werkstatt des Künstlers selbst gesehen hat, von dem allergrössten Nutzen sein muss.

Auch in anderen ähnlichen Fällen hat man eine solche Maassregel für dienlich gehalten. So wurde vor Erbauung der Palermer Sternwarte \textsc{Piazzi} von der Neapolitanischen Regierung nach England geschickt, um bei \textsc{Ramsden} die Instrumente zu bestellen, und hielt sich dort selbst mehrere Jahre auf, um die Vollendung zu betreiben (welches letztere glücklicherweise bei \textsc{Reichenbach} nicht nöthig sein wird, wenn er einmal die Verfertigung übernommen haben wird); gleicherweise wurden \textsc{Pasquich} von Ofen, \textsc{Tralles} von Berlin nach München geschickt, und noch mehrere ähnliche Beispiele liessen sich anführen, wenn es nöthig wäre.

Sollte königl. Curatorium diesen Ansichten Beifall schenken, und für gut finden, mich mit dem Auftrage der Reise nach München und der persönlichen Communication mit Herrn \textsc{Reichenbach} zu beehren, so scheint mir die Zeit der bevorstehenden Osterferien dazu am gelegensten, wo, eingezogener Erkundigung zu Folge, \textsc{Reichenbach} in München anwesend sein wird. Ich würde dann suchen, diesen grossen Künstler zur Uebernahme der Verfertigung unsrer Bedürfnisse zu disponiren, alles Nöthige mit ihm verabreden, und nach meiner Zurückkunft dem königl. Curatorium von den Resultaten der Verabredung,
\clearpage\SourceLeaf{310}\HistoricalHead{305}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}
\noindent den Bedingungen, unter welchen der Künstler die Instrumente liefern will u. s. w. Bericht abstatten, damit sodann die definitive Bestellung vom k. Curatorium verfügt werden könne, und die hiesige neue Sternwarte die gewisse Aussicht erhalte, sobald als möglich mit den andern vom ersten Range ehrenvoll wetteifern zu können.
\begin{flushright}Unterthänigst\end{flushright}
Göttingen den 24. März 1816.
\begin{flushright}\textsc{Carl Friedrich Gauss}.\end{flushright}
\clearpage\endgroup

\clearpage\begingroup
\hypertarget{orig-native-310-lower}{}\HistoricalHead{305}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}\HistoricalFoot{XI1.}{39}
\begin{center}Unterthänigster Bericht\par\smallskip
Ueber meine Reise nach München und Benedictbeurn\par
wegen der astronomischen Instrumente.\end{center}

\noindent\hspace*{\parindent}In Folge des mir unter dem 28. März d. J. [1816] ertheilten höhern Auftrages habe ich die Reise nach München und Benedictbeurn am 18. April angetreten, mich mit den dortigen Instituten zur Verfertigung astronomischer Instrumente genau bekannt gemacht, und besonders mit dem Salinenrath \textsc{von Reichenbach} wegen derjenigen Instrumente, deren Bedürfniss für die neue Sternwarte am dringendsten sein wird, eine zwar nur provisorische, aber umständliche Rücksprache genommen. Ich habe jetzt die Ehre, hier dem hohen Curatorium über das Wesentliche unterthänigen Bericht abzustatten.

Vor etwa 10 oder 12 Jahren bildete sich in München das Institut zur Verfertigung astronomischer Instrumente, welches mit Recht eine so grosse Celebrität erhalten, und beinahe allen Sternwarten des festen Landes Instrumente geliefert hat, die den besten englischen von den Kennern gleichgesetzt und in mehr als Einer Rücksicht selbst vorgezogen werden. Die Seele dieses Institutes war der damalige k. bayrische Artilleriehauptmann, jetzt Salinenrath \textsc{von Reichenbach}, der mit seinen grossen Talenten für die Mechanik feine theoretische Einsichten verbindet, und sich auch als Schriftsteller (über die eisernen Brücken) bekannt gemacht hat. Die neue von ihm erfundene höchst sinnreiche Theilungsmethode würde allein schon allen seinen Instrumenten einen entschiedenen Vorzug geben, wenn sie sich auch nicht durch eine Menge anderer eigenthümlicher Vollkommenheiten empföhlen. In Verbindung mit ihm trat der Geheime Rath \textsc{von Utzschneider}, welcher einen Theil seines
\clearpage\SourceLeaf{311}\HistoricalHead{306}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}
\noindent grossen Vermögens zur Unterstützung des Instituts verwandte, und besonders in der ihm gehörenden vormaligen Abtei Benedictbeurn (16 Stunden jenseits von München) für den optischen Theil der Instrumente sehr ins Grosse gehende Anlagen machte. In der dortigen Glasfabrik wird, nach langen Versuchen, wobei keine Kosten gespart wurden, sowohl das Crownglas als das Flintglas jetzt in einer bisher nie erreichten Vollkommenheit verfertigt; die optischen Gläser werden nach eigenthümlichen Methoden bearbeitet, und die dort verfertigten achromatischen Fernröhre lassen die englischen jetzt hinter sich zurück, wie ich weiterhin noch näher anzeigen werde. Endlich trat dem Verein noch ein geschickter Mechaniker in München Namens \textsc{Liebherr} bei, welcher besonders die Verfertigung der astronomischen Uhren besorgte. Alle diese Anstalten bildeten Ein Ganzes, und die sämmtlichen daraus hervorgegangenen Instrumente sind mit der Firma: \textsc{Reichenbach, Utzschneider} und \textsc{Liebherr} bezeichnet.

Seit einigen Jahren ist nun zwar diese Verbindung wieder aufgehoben: allein die drei Werkstätten, obgleich nicht mehr unter Einer Verwaltung stehend, liefern fortwährend dieselben Arbeiten, und unterstützen dabei einander wechselseitig. Der Salinenrath \textsc{von Reichenbach} hat auf die grössern und feinern astronomischen Messwerkzeuge nach allen Theilen Europens so viele Bestellungen, dass seine grosse mit zahlreichen Arbeiten besetzte Werkstatt sie kaum bestreiten kann, zumal, da er die delicatesten Arbeiten dabei eigenhändig ausführt, wozu er, da der Maschinenbau im Grossen bei den bayrischen Salinen ihn immer sehr beschäftigt, nur einen Theil seiner Zeit verwenden kann. — Das optische Institut in Benedictbeurn steht jetzt für sich unter der unmittelbaren Leitung eines sehr talentvollen und thätigen Mannes, \textsc{Fraunhofer}, und liefert die Fernröhre, so wie alle astronomischen Instrumente, bei welchen die Fernröhre die Hauptsache sind. — \textsc{Liebherr} macht sein Hauptgeschäft aus der Verfertigung astronomischer Uhren, an denen er neuerdings eine sinnreiche ihm eigenthümliche Verbesserung angebracht hat.

Nach dieser allgemeinen Uebersicht komme ich auf die Bedürfnisse unsrer neuen Sternwarte. Ich darf mich dabei auf meine frühern unterthänigen Darstellungen beziehen, wo ich ausführlich entwickelt habe, dass, ganz dem ersten ursprünglichen Plane von 1803 gemäss, nachdem nur das \textsc{Repsold}sche Instrument (über dessen baldige Ablieferung ich posttäglich bestimmte Nachricht
\clearpage\SourceLeaf{312}\HistoricalHead{307}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}\HistoricalFoot{}{39\textsuperscript{*}}
\noindent erwarte) an die Stelle des kleinern Passageinstruments und der Renovation des Mauerquadranten getreten ist, das wesentliche Bedürfniss noch in folgendem besteht:
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont
\(\text{Fixe Instrumente}\left\{\begin{array}{@{}l@{\;}l@{}}
\begin{tabular}{@{}l@{}}im westlichen\\Observationszimmer\end{tabular}&\left\{\begin{tabular}{@{}rl@{}}I.&Der Meridiankreis.\\II.&Das Passageinstrument.\end{tabular}\right.\\[3pt]
\text{in der Rotunde}&\begin{tabular}{@{}rp{.39\textwidth}@{}}III.&\textls[120]{Entweder} ein Aequatoreal \textls[120]{oder} ein grosses parallatisch aufzustellendes achromatisches Fernrohr\end{tabular}
\end{array}\right.\)\par\smallskip
und dazu . . . . . . . . . . . . . . .\quad IV. Zwei astronomische Pendeluhren.
\par\endgroup\end{center}

Ich werde mich nun über diese vier Artikel umständlich erklären.
\begin{center}\textls[120]{I. Der Meridiankreis.}\end{center}
\noindent\hspace*{\parindent}Bei dem gegenwärtigen Zustande der praktischen Astronomie hat man dieses Instrument gewissermaassen als das wichtigste auf einer Sternwarte des ersten Ranges zu betrachten, und da man dergleichen Kreise seit 30 Jahren von der mannichfaltigsten Art gebauet hat, so war es ein Hauptaugenmerk meiner Reise, über die vortheilhafteste Einrichtung mit \textsc{Reichenbach} Rücksprache zu nehmen. Ich wusste bereits vorher, aus Briefen von \textsc{Reichenbach}, dass dieser jetzt damit umgeht, den astronomischen Kreisen eine ganz neue Einrichtung zu geben. Ich fand in München bereits vier solcher neuer Kreise in Arbeit, von denen drei für die Sternwarten in Ofen, Turin und Warschau bestellt sind, der vierte ohne jedoch noch bestimmt bestellt zu sein, für eine andere Sternwarte gewünscht wird. Da ich an diesen Kreisen während meines Aufenthalts in München täglich habe arbeiten sehen, die Zeichnungen davon immer vor Augen gehabt und mich mit dem Künstler über ihre Eigenthümlichkeiten besprochen habe, so kann ich aus Ueberzeugung sagen, dass diese Gattung von Kreisen, von einem Künstler wie \textsc{Reichenbach} ausgeführt, meiner Meinung nach keiner andern nachsteht, vielmehr wesentliche eigenthümliche Vorzüge hat. Der Preis eines solchen Meridiankreises ist 3500 Gulden bayrisch (24 fl.-Fuss). Das Fundament für den Meridiankreis auf der neuen Sternwarte, welches schon seit 1803 liegt, deutet zwar darauf hin, dass damals die Absicht gewesen sein mag, einen solchen Kreis zu haben wie den \textsc{Ramsden}schen, mit welchem \textsc{Piazzi} in Palermo beobachtet, und welcher 450 Guinees gekostet hat, und gegenwärtig in England wahrscheinlich noch beträchtlich
\clearpage\SourceLeaf{313}\HistoricalHead{308}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}
\noindent höher zu stehen kommen würde. Inzwischen kann jenes Fundament, wie ich mich durch genaue Ausmessung jetzt versichert habe, auch eben so gut für einen Kreis von der neuen \textsc{Reichenbach}schen Einrichtung dienen; und ich halte mich überzeugt, dass die neue Sternwarte, wenn sie einen solchen Kreis besitzen wird, nicht bloss mit der Palermer Sternwarte, sondern auch mit der Greenwicher \textls[120]{rühmlich} wird wetteifern können, obgleich der \textsc{Troughton}sche Meridiankreis, welchen letztere besitzt, einer Privatnachricht zu Folge 1800 Guinees gekostet hat.

Ich trage daher darauf an, einen Meridiankreis von der neuen Einrichtung bei H. \textsc{von Reichenbach} sofort bestellen zu dürfen, wo hoffentlich der vierte noch nicht bestimmt bestellte und schon ziemlich vorgerückte noch zu erhalten stehen wird. Aber auch in diesem günstigen Falle wird bis zur Vollendung noch wenigstens Ein Jahr gewartet werden müssen, und noch viel länger, wenn über den vierten schon anderweitig disponirt und ein fünfter erst von neuem anzufangen wäre.
\begin{center}\textls[120]{II. Das Passageinstrument.}\end{center}
\noindent\hspace*{\parindent}Zwei Passageinstrumente von \textsc{Reichenbach} habe ich auf meiner Reise zu sehen Gelegenheit gehabt, ein 6füssiges in München, welches der dortigen Sternwarte gehört, und ein kleineres auf der Sternwarte des Pater \textsc{Placidus Heinrich} in Regensburg; an beiden ist die Arbeit des Meisters würdig. Der Preis eines sechsfüssigen Passageinstrumentes, dergleichen \textsc{Reichenbach} auch nach Ofen, Mayland, Neapel und Pisa geliefert hat, ist 2100 fl., und ich glaube behaupten zu können, dass mit einem solchen Instrumente eben so viel geleistet werden kann, wie mit dem 8füssigen von \textsc{Ramsden} auf der Seeberger Sternwarte, welches ich genau kenne, und welches viel mehr gekostet hat. Uebrigens habe ich mit \textsc{Reichenbach} noch verschiedene nicht unwichtige an dem Passageinstrumente anzubringende Verbesserungen verabredet. \textsc{Reichenbach} erklärte sich auch bereit, Passageinstrumente von grösserer Dimension als sechsfüssig, auf Verlangen zu liefern; allein aus andern wichtigen Rücksichten hält er selbst es nicht für rathsam, über diese Grösse hinauszugehen. Da ein solches Passageinstrument gleichfalls nicht unter Einem Jahre nach der Bestellung geliefert werden kann, so trage ich unterthänigst darauf an, diese Bestellung jetzt machen zu dürfen.
\clearpage\SourceLeaf{314}\HistoricalHead{309}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}
\begin{center}\textls[120]{III. Aequatoreal — oder parallatisch montirtes achromatisches}\par
\textls[120]{Fernrohr.}\end{center}
\noindent\hspace*{\parindent}Der Bau der neuen Sternwarte ist so, dass nur das Eine \textls[120]{oder} das andere von diesen beiden Instrumenten wird aufgestellt werden können, und zwar in der Rotunde mit dem Drehdach: bei der wahrhaft unvergleichlichen Vortrefflichkeit, welche beide Arten von Instrumenten, nemlich die Aequatoreale von \textsc{Reichenbach} und die grossen Achromate von \textsc{Fraunhofer} haben, ist es in der That schwer, sich zu einer Wahl zu entschliessen. Glücklicherweise haben beide Instrumente gewissermaassen ähnliche Bestimmungen, nur dass bei dem Aequatoreal mehr das Messen, bei dem parallatisch montirten Achromat mehr das Sehen die Hauptsache ausmacht. Unsrer Sternwarte würde eine Hauptzierde fehlen, wenn sie nicht entweder das eine oder das andere hätte; allein welches von beiden auch gewählt werde, so wird die Entbehrung des andern nicht zu sehr empfunden werden. Beide Instrumente gehören übrigens zu den kostbarsten: wenn dagegen in Rücksicht der Dringlichkeit eine Rangordnung gemacht und die Anschaffung der Instrumente nicht auf Einmal geschehen soll, so leidet es keinen Zweifel, dass dieses Nr. III dem Meridiankreis und dem Passageinstrument nachstehen müsse. Das Aequatoreal von \textsc{Reichenbach}, welches der Münchner Sternwarte gehört, habe ich dort genau kennen gelernt: es ist ein Meisterstück der Kunst; ähnliche Instrumente hat H. \textsc{von Reichenbach} nach Ofen, Neapel und Pisa geliefert. Der Preis ist, wenn ich nicht irre, 3500 Gulden. — Einen grossen Achromat von 10 Fuss Brennweite, \(7\frac14\) Zoll Oeffnung, parallatisch montirt und vermittelst eines Uhrwerks der täglichen Bewegung der Himmelskörper von selbst folgend, hat das optische Institut in Benedictbeurn nach Neapel geliefert, und dasselbe hat 4500 Gulden gekostet: noch niemals war bisher ein Refraktor von dieser Grösse verfertigt worden. Allein seitdem ist man noch weiter fortgeschritten: ich fand in Benedictbeurn die Gläser zu einem riesenhaften Achromat von 15 Fuss Brennweite und 9 Zoll Oeffnung vollendet, es fehlte aber noch an der Aufstellung, so dass sich die Wirkung am Himmel noch nicht beobachten liess. Der Geheime Rath \textsc{von Utzschneider} äusserte seine Bereitwilligkeit, dieses ganz einzige Instrument, wenn es vollendet sein würde, auf einige Zeit auf die hiesige Sternwarte zu schicken, ohne dass diese eine Verbindlichkeit übernähme,
\clearpage\SourceLeaf{315}\HistoricalHead{310}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}
\noindent sondern nur, damit erprobt würde, was sich durch die optische Kunst leisten lasse, deren möglichste Vervollkommnung, ohne Rücksicht auf Gewinn, die Tendenz des Instituts in Benedictbeurn ist.

Bei so bewandten Umständen möchte ich vorschlagen, die Bestellung des in der Rotunde aufzustellenden Instruments, ja selbst noch die Entscheidung zwischen Aequatoreal oder parallatischem Refraktor, noch eine Zeitlang zu verschieben, bis erst astronomische Erfahrungen den Werth der grossen Verbesserungen der optischen Werkzeuge in Benedictbeurn noch mehr zu würdigen erlauben.
\begin{center}\textls[120]{IV. Astronomische Uhren.}\end{center}
\noindent\hspace*{\parindent}Die neue Sternwarte bedarf wegen der Ausdehnung des Gebäudes dreier Pendeluhren, wovon eine im westlichen, eine im östlichen Observationszimmer und eine in der Rotunde nöthig sein wird. Es brauchen jedoch nur zwei neue angeschafft zu werden, indem die \textsc{Shelton}sche, obgleich schon beinahe ein halbes Jahrhundert auf der alten Sternwarte befindlich, noch immer eine sehr gute Uhr und für den zweiten Platz auf der neuen Sternwarte vollkommen zureichend ist. Von den beiden neuen Uhren müsste wenigstens die Eine von höchster Vollkommenheit sein, während an die andere nicht ganz eben so hohe Forderungen gemacht zu werden brauchen. Der Mechaniker \textsc{Liebherr}, welcher auch theils nach Neapel, theils nach Ofen, theils behuf der astronomischen Beobachtungen bei der grossen Vermessung von Bayern astronomische Uhren geliefert hat\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Letztere ist mir von dem Astronomen H. \textsc{Soldner}, der stets mit dieser Uhr beobachtet hat, sehr gerühmt.}\endgroup, macht sich anheischig, eine astronomische Pendeluhr in grösster Vollkommenheit etwa 6 Monat nach der Bestellung zu liefern. Das einzige, was dabei Bedenken machen könnte, ist der ausserordentlich geringe Preis, welchen er fordert, nemlich 25 Carolin oder 275 Gulden, kaum ein Viertel von dem, was eine solche Uhr in England kosten würde — wenn man nicht schon gewohnt wäre, alle Preise dort viel niedriger zu finden als auswärts. Da übrigens die dritte Uhr nicht eher nöthig sein wird, als bis in der Rotunde ein Instrument stehen wird, so trage ich unterthänigst darauf an, vorerst nur Eine Astronomische Uhr bei \textsc{Liebherr} bestellen zu dürfen. Gesetzt auch, dass dieselbe noch etwas zu wünschen übrig
\clearpage\SourceLeaf{316}\HistoricalHead{311}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}
\noindent liesse (welches zu erwarten ich übrigens gar keinen Grund habe), so würde doch nichts verloren sein; denn selbst die dritte Uhr wüsste ich anderswoher für einen eben so billigen Preis nicht zu erhalten\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{In dem zu Anfang des Jahres 1815 eingereichten P. M. über die für die neue Sternwarte nothigen Instrumente [siehe oben S. 295] hatte ich als möglich angegeben, dass vielleicht nur Eine neue Uhr anzuschaffen wäre, wenn nämlich unter den aus Lilienthal zu erwartenden Uhren eine wäre, welche sich für den dritten Platz qualificirte. Allein ich habe seitdem erfahren, dass dies nicht der Fall ist, indem von den erst noch abzuliefernden Uhren aus Lilienthal keine mit Compensation versehen ist, mithin dieselben nur zu einem untergeordneten Gebrauch werden angewandt werden können.}\endgroup.

Fasse ich also die Resultate dieses Berichtes zusammen, so geht mein unterthänigster Antrag und Bitte dahin:\par
\hspace*{\parindent}dass ich autorisirt werden möge, sofort zu bestellen
\begin{center}\begin{tabular}{@{}rp{.85\textwidth}@{}}
I.&den Meridiankreis bei dem Salinenrath \textsc{von Reichenbach}.\\
II.&Ein sechsfüssiges Passageinstrument bei demselben.\\
IV.&Eine der beiden noch nöthigen Uhren bei \textsc{Liebherr}.
\end{tabular}\end{center}

Dass dagegen noch etwas verschoben werde die Auswahl und Bestellung von Nro. III, des Instruments für die Rotunde, so wie auch die Bestellung der zweiten noch nöthigen Uhr.

Bei bedeutenden Bestellungen von Instrumenten pflegen sonst die Künstler die Vorausbezahlung eines Theils des Preises zu verlangen. Obgleich eine solche Forderung an sich nicht unbillig ist, da wenige Künstler im Stande sind, so grosse Vorschüsse aus eignen Mitteln zu machen, so scheint doch der Salinenrath \textsc{von Reichenbach} diese Forderung nicht zu machen, sondern die Zahlung erst bei Ablieferung der Instrumente zu erwarten.
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\noindent\hspace*{\parindent}Die Specification der unmittelbaren Reisekosten habe ich die Ehre hier beizufügen. Die Dauer der Reise hat zwar 36 Tage betragen, wovon 8 Tage auf die Hinreise nach München über Mühlhausen, Gotha, Meiningen, Würzburg, Anspach, Nördlingen und Augsburg, 12 Tage auf den Aufenthalt in München, die Reise nach Benedictbeurn, den Aufenthalt daselbst und die Rückreise nach München, und 16 Tage auf die Rückreise von München über Reichenhall, Landshut, Regensburg und Nürnberg kamen. Allein da dieser Umweg auf der Rückreise und einige Tage Aufenthalt auf der Seeberger Sternwarte zu dem unmittelbaren Zweck der Reise nicht nothwendig waren,
\clearpage\SourceLeaf{317}\HistoricalHead{312}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}
\noindent so habe ich die Rückreise auf demselben Wege wie die Hinreise berechnet, wo dann die ganze Dauer nur 28 Tage betragen haben würde.
\begin{flushright}Unterthänigst\end{flushright}
Göttingen, den 5. Junius 1816.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}
\bigskip
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Da der Bau der neuen Göttinger Sternwarte sich infolge der politischen Verhältnisse über viele Jahre hingezogen hatte, verzögerte sich auch die Herstellung der neuen Instrumente, die dort Aufstellung finden sollten. Auch mussten die zur Anschaffung erforderlichen Mittel auf mehrere Jahre vertheilt werden, so dass \textsc{Gauss} erst verhältnissmässig spät in den Besitz der Instrumente gelangte. Die Originale der hier abgedruckten Berichte befinden sich im Kuratorium der Göttinger Universität.
\begin{flushright}\textsc{Brendel}.\end{flushright}\par\endgroup
\begin{center}\rule{.24\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{318}\NoSourceHead\HistoricalFoot{XI1.}{40}
\begin{center}
{\large [BESTIMMUNGEN DES SONNEN-\\DURCHMESSERS AM MITTAGSFERNROHR.]}\par\medskip
\textls[150]{BRIEFWECHSEL.}\par\medskip
\rule{.64\textwidth}{.3pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Leipzig 1880.]}\par
\rule{.64\textwidth}{.3pt}\par\medskip
\textsc{Gauss} an \textsc{Bessel}, Göttingen, 5. März 1820.
\end{center}

\noindent\hspace*{\parindent}Da man an dem \textsc{Reichenbach}schen Meridiankreise, wenn man nichts übereilen will, jeden Mittag nicht gut mehr als einen Sonnenrand, d. i. den obern oder den untern beobachten kann, so war mir daran gelegen zu sehen, einen wie grossen Sonnendurchmesser ein ähnliches Fernrohr gibt, und welche Uebereinstimmung dabei stattfindet; ich habe daher neulich alle meine mit dem [\textsc{Reichenbach}schen] Mittagsfernrohr beobachteten Sonnendurchmesser genau berechnet und folgendes gefunden:
\begin{center}
\begin{tabular}{@{}rlrrcc@{}}
&&&Fäden&Durchg.-Zeit&Reducirtes Resultat\\
1819&Aug.&29.&3&\(129\overset{\mathrm{s}}{,}17\)&\(128\overset{\mathrm{s}}{,}23\)\\
&Dec.&26.&5&\(142{,}52\)&\(128{,}21\)\\
1820&Jan.&1.&2&\(142{,}30\)&\(128{,}31\)\\
&&4.&7&\(141{,}91\)&\(128{,}22\)\\
&&12.&7&\(140{,}71\)&\(128{,}13\)\\
&&13.&7&\(140{,}46\)&\(128{,}06\)\\
&&14.&7&\(140{,}60\)&\(128{,}35\)\\
&&15.&7&\(140{,}59\)&\(128{,}49\)\\
&&24.&7&\(138{,}39\)&\(128{,}15\)\\
&Febr.&1.&7&\(136{,}44\)&\(128{,}01\)\\
&&9.&7&\(134{,}60\)&\(128{,}02\)\\
&&15.&7&\(133{,}56\)&\(128{,}28\)\\
&&16.&7&\(133{,}16\)&\(128{,}09\)\\
&&20.&7&\(132{,}53\)&\(128{,}27\)\\
&&22.&7&\(131{,}86\)&\(127{,}98\)\\
&&27.&7&\(131{,}17\)&\(128{,}16\)\\
&&28.&7&\(130{,}95\)&\(128{,}11\)\\
&&29.&7&\(130{,}71\)&\(128{,}02\)\\
&März&5.&7&\(130{,}10\)&\(128{,}11\)\\\cline{2-6}
&\multicolumn{4}{l}{Mittel aus 122 Fäden}&\(128{,}160.\)
\end{tabular}
\end{center}
\clearpage\SourceLeaf{319}\HistoricalHead{314}{L}{PRAKT. UND SPHÄR. ASTRONOMIE. REICHENBACHSCHES PASSAGENINSTRUMENT.}
\noindent Dies stimmt sehr nahe mit der Angabe in \textsc{Carlini}s Tafeln. Ausgeschlossen sind hiebei die Beobachtungen im Herbst, weil Anfang September das Sonnenglas einen Sprung bekommen hatte, und ich so lange, bis ich von \textsc{Reichenbach} ein neues erhielt, gezwungen war, mich eines andern zu bedienen, wodurch die Sonne roth und nicht so schön begrenzt erschien, wie durch die \textsc{Reichenbach}sch[en]. Die Beobachtungen sind aus eben diesem Grunde, weil ich ihnen weniger traute, auch nicht zahlreich,
\begin{center}21 Fäden geben im Mittel \(128\overset{\mathrm{s}}{,}213\).\end{center}
\noindent An den Tagen, wo die Differenz vom Mittel besonders gross ist, wie am 14. und 15. Januar, wallte die Sonne sehr stark.

\begin{center}\textsc{Bessel} an \textsc{Gauss}, Königsberg, 20. November 1820.\end{center}
\noindent\hspace*{\parindent}. . . . . . \{Den mittlern Halbmesser der Sonne geben mir die oben angeführten 65 Sonnenbeobachtungen im Sinne der AR \(=16'1\overset{\prime\prime}{,}245\) und im Sinne der Decl[ination \(=\)] \(16'1\overset{\prime\prime}{,}11\); die erste Zahl ist kaum von der verschieden, welche Sie mir einmal mittheilten.\}

\begin{center}\textsc{Gauss} an \textsc{Bessel}, Göttingen, 11. März 1821.\end{center}
\noindent\hspace*{\parindent}. . . . . . Von meinen eignen Beobachtungen am M[ittags-]F[ernrohr] geben 271 Appulse von Januar—Julius 1820 den mittlern Halbmesser [der Sonne] \(16'1\overset{\prime\prime}{,}01\).

\begin{center}BEMERKUNGEN.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Das \textsc{Reichenbach}sche Passageninstrument erhielt \textsc{Gauss} im November 1818. Die im Nachlass erhaltenen dürftigen und zum Abdruck nicht geeigneten Notizen umfassen Beobachtungen von etwa 60 Hauptsternen, deren Deklinationen \textsc{Harding} gleichzeitig am \textsc{Repsold}schen Meridiankreise bestimmte (vgl. Werke IV, S. 426). Diese Notizen weisen im wesentlichen auf eine Beobachtungsreihe vom 27. Juli bis 29. August 1819 hin, obwohl die Beobachtungen wenigstens bis zum März 1820 fortgesetzt wurden, wie aus dem vorstehenden Briefe hervorgeht. Veröffentlicht sind jedoch nur die gelegentlichen Anschlüsse von Planeten (Werke VI, S. 423—424).

Ausserdem diente das Passageninstrument in den Jahren 1819—1822 zur Beobachtung von Mondsternen, an die nach der bekannten von \textsc{Nicolai} angegebenen Methode auf \textsc{Gauss}’ Vorschlag von ihm selbst, von \textsc{Nicolai} in Mannheim, \textsc{Soldner} in Bogenhausen, \textsc{Encke} auf dem Seeberg, \textsc{Schumacher} in Altona, F. G. W. \textsc{Struve} in Dorpat und \textsc{Bessel} in Königsberg der Mond angeschlossen wurde (vgl. Werke VI, S. 441 und sonst).

Man sehe auch den Aufsatz über \textsc{Gauss}’ astronomische Arbeiten, Werke XI2.
\begin{flushright}\textsc{Brendel}.\end{flushright}
\begin{center}\rule{.24\textwidth}{.3pt}\end{center}
\par\endgroup
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{320}\NoSourceHead\HistoricalFoot{}{40\textsuperscript{*}}
\begin{center}
{\large [ÜBER DEN\\REPSOLDSCHEN MERIDIANKREIS.]}\par\medskip
\textls[150]{BRIEFWECHSEL.}\par\medskip
\textsc{Gauss} an \textsc{Gerling}, Göttingen, 25. August 1818.
\end{center}

\noindent\hspace*{\parindent}. . . . . . Ueber den \textsc{Repsold}schen Kreis habe ich vor einigen Wochen einen kleinen Aufsatz in die hiesigen G[elehrten] A[nzeigen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{1818 S. 1257, Werke VI, S. 410.]}\endgroup] gegeben, den Sie vermuthlich gelesen und daraus die Vortrefflichkeit dieses Instruments mit mehrerm ersehen haben werden. Die Mikroskope sind nicht unmittelbar an dem Stein, sondern an dem (schiebbaren Theile der) Lager befestigt, durch Arme, die sich auf zwei conischen Spitzen drehen, so dass die Mikroskope eine kleine Bewegung senkrecht auf die Fläche des Instruments haben. Dies ist deswegen nöthig, weil der Kreis keine absolut vollkommene Ebene ist, und mit Hülfe eines Röllchens an den Mikroskopen, welches auf der Kreisfläche läuft, behalten jene immer genau gleichen Abstand von dieser. Die Mikroskope werden nicht nach der Libelle eingestellt, sondern bleiben wo sie einmal sind; täglich mehreremal oder vielmehr nahe bei jeder wichtigen Beobachtung wird aber nivellirt und dabei die Mikroskope \textls[120]{abgelesen} (jedes 2mal, weil) allemal die Libelle auch umgehängt wird). Meine Erfahrung hat mich von der Nothwendigkeit dieses Verfahrens überzeugt; anfangs hatte ich seltner nivellirt und mehr auf die \textsc{Pond}sche Art observirt, indem ich die Sterne auf die nächsten Nordstern-Culminationen bezog; allein in 12 Stunden ändern sich die Mikroskope oft um 3 bis 4 Secunden und zwar immer gemeinschaftlich, welches auf ein Wanken des Steins, als Drehung um eine horizontale Axe von Ost nach West, zu deuten scheint. Ich halte es für einen Fehler des \textsc{Pond}schen Kreises, dass ihm ein solches Versicherungsmittel wie meine herrliche Libelle ist, fehlt.

Ein definitives Resultat für die Polhöhe werde ich erst nach Jahr und Tag geben können, wenn mehrere Circumpolarsterne in beiden Culminationen
\clearpage\SourceLeaf{321}\HistoricalHead{316}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. REPSOLDSCHER MERIDIANKREIS.}
\noindent oft genug beobachtet sind. Vermuthlich liegt sie zwischen \(51^\circ31'49''\) und \(50''\). Ich theile Ihnen einige bis jetzt reducirte Zenithdistanzen auf den Anfang von 1818 mit, denen ich \textsc{Pond}s Polardistanzen und die daraus folgende Polhöhe beisetze. Natürlich ist dies Verfahren des \textsc{Repsold}schen Kreises unwürdig, und umgekehrt, wenn erst aus C[ircum]p[olar]sternen die Polhöhe abgeleitet ist, werden daraus die Declinationen geschlossen werden müssen. Indessen lässt sich vorläufig hieraus abnehmen, dass meine Declinationen von den \textsc{Pond}schen wohl nur sehr wenig abweichen werden. Bei \(\alpha\) Librae würde die Uebereinstimmung mit den übrigen noch grösser sein, wenn ich dieselbe Refraction wie \textsc{Pond} gebraucht hätte (ich habe \textsc{Bessel}s Tafel angewandt). Die Beob[achtungen] von mehrern andern Sternen habe ich noch nicht reducirt. Die Zahl der Beob[achtungen] ist nach der Formel \(\frac{4ab}{a+b}\) berechnet, wo \(a\) die Zahl der Beob[achtungen] bedeutet, wo der Kreis im Osten war, \(b\) die wo er im Westen war (gemäss meiner Wahrscheinlichkeitstheorie).

Lauter Tag-Beobachtungen
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{@{}l|r|rrr|rrr|rrr@{}}\hline\hline
&Beobb.&\multicolumn{3}{c|}{Z[enith-]D[istanz]}&\multicolumn{3}{c|}{\shortstack{\textsc{Pond}s Pol[ar-]\\Dist[anz]}}&\multicolumn{3}{c}{Polhöhe}\\\hline\hline
Nordstern U. C.&\(16{,}5\)&\(-40^\circ\)&\(7'\)&\(53\overset{\prime\prime}{,}60\)&\(1^\circ\)&\(39'\)&\(44\overset{\prime\prime}{,}35\)&\(51^\circ\)&\(31'\)&\(50\overset{\prime\prime}{,}75\)\\
\(\beta\) Ursae min. O. C.&\(13{,}7\)&\(-23\)&22&\(7{,}18\)&15&6&\(2{,}50\)&&&\(50{,}32\)\\
Capella O. C.&\(8{,}9\)&\(+5\)&43&\(46{,}87\)&44&11&\(57{,}65\)&&&\(49{,}22\)\\
Arcturus&\(18{,}5\)&\(+31\)&23&\(43{,}25\)&69&51&\(53{,}95\)&&&\(49{,}30\)\\
\(\beta\) Leonis&14&\(+35\)&56&\(26{,}01\)&74&24&\(37{,}50\)&&&\(48{,}51\)\\
\(\alpha\) Orionis&\(8{,}9\)&\(+44\)&9&\(57{,}13\)&82&38&\(8{,}85\)&&&\(48{,}28\)\\
\(\alpha^2\) Librae&\(13{,}7\)&\(+66\)&48&\(30{,}11\)&105&16&\(38{,}70\)&&&\(51{,}41\)
\end{tabular}\par\endgroup\end{center}
\noindent . . . . . . . . . . . .

\begin{center}BEMERKUNGEN.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Die im Nachlass vorhandenen Stücke über \textsc{Gauss}’ Untersuchungen am \textsc{Repsold}schen Meridiankreise sind äusserst spärlich und zum Abdruck nicht geeignet. \textsc{Gauss} erhielt den Kreis im April 1818 und führte im wesentlichen neben der sorgfältigen Untersuchung des Instruments eine längere Reihe von Deklinationsbestimmungen von Zirkumpolarsternen und einige Rektascensionsbestimmungen, im besonderen des Polarsterns, aus. Die Beobachtungen mit dem Instrumente traten jedoch bald in den Hintergrund, als \textsc{Gauss} im August 1819 in den Besitz des \textsc{Reichenbach}schen Meridiankreises gelangte, dem er nun seine Aufmerksamkeit zuwandte. Vgl. den Aufsatz über \textsc{Gauss}’ astronomische Arbeiten, Werke XI2.
\begin{flushright}\textsc{Brendel}.\end{flushright}
\begin{center}\rule{.24\textwidth}{.3pt}\end{center}
\par\endgroup
\clearpage\endgroup

\clearpage\begingroup
\providecommand{\ReichenbachSymbolFont}{}
\SourceLeaf{322}\NoSourceHead
\begin{center}
{\large [BEOBACHTUNGEN AM\\REICHENBACHSCHEN MERIDIANKREISE.]}\par\medskip
BRIEFWECHSEL.\par\medskip
\rule{\textwidth}{.3pt}\par
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II1, Berlin 1900 und II2, Berlin 1909. Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Leipzig 1880. Briefwechsel zwischen \textsc{Olbers} und \textsc{Bessel}, 2 Bände, Leipzig 1852.]}\par
\rule{\textwidth}{.3pt}\par\medskip
\textsc{Gauss} an \textsc{Olbers}[, Göttingen, Mai 1819].
\end{center}

\noindent\hspace*{\parindent}. . . . . . Ueber die Constantenfehler der Höhenmessungs-Instrumente sind noch von Niemand Untersuchungen angestellt, auch von \textsc{Bessel} nicht. Meine Meinung ist, dass jedes Instrument hiebei ein Individuum ist, und dass wir das Wahre noch gar nicht kennen. Jedes Instrument wird seinem Bau nach, sowie wegen der \textls[120]{Biegungen} der Theile Fehler der gemessenen Zenithdistanzen von der Form \(\alpha\sin z+\beta\cos z\) haben; der zweite Theil fällt weg bei Instrumenten, die umgewandt werden können, also nicht bei \textsc{Pond}s Kreise, aller Wahrscheinlichkeit nach ist er aber unmerklich. Allein der erste Theil kann meiner Meinung nach durch alles Aequilibriren nicht mit Gewissheit weggeschafft werden, und ich sehe durchaus kein Mittel, ihn zu erforschen, als durch den {\ReichenbachSymbolFont ☿}-Horizont[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{{\ReichenbachSymbolFont ☿} \(=\) Quecksilber.]}\endgroup]. Leider sind diese Beob. sehr mühsam und ich habe bisher nur erst ein Paar gemacht, die zeigen, dass \(\alpha\) bei \textsc{Repsold}s Kreise nur sehr klein sein kann. Wäre \textsc{Bessel}s [\textsc{Cary}scher] Kreis fehlerfrei, so müsste, nach den Resultaten zu schliessen, \(\alpha\) bei \textsc{Pond}s Kreise
\clearpage\SourceLeaf{323}\HistoricalHead{318}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\noindent etwa \(=-3\overset{\prime\prime}{,}3\) u[nd] bei \textsc{Repsold}s Kreise \(=-4\overset{\prime\prime}{,}8\) sein, was anzunehmen mir schwer wird; eher möchte ich zugeben, dass \textsc{Pond}s Kreis fehlerfrei sei und \(\alpha=-1\overset{\prime\prime}{,}5\) bei mir u[nd] \(=+3\overset{\prime\prime}{,}3\) bei \textsc{Bessel}. . . . . . .

\begin{center}\textsc{Bessel} an \textsc{Gauss}, 20. März 1820.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . Was das neue Instr[ument, den Königsberger \textsc{Reichenbach}schen Meridiankreis] anlangt, so wird seine Güte hauptsächlich von der Unveränderlichkeit seiner Collimationslinie abhängen, worüber mir, des Wetters und einiger Veränderungen des Fadennetzes wegen, bis jetzt die Erfahrungen fehlen. Zu Anfang werde ich, um über diesen Punkt aufs Reine zu kommen, das Instr[ument] sehr häufig umlegen; später und wenn erst die Biegung des Fernrohrs untersucht sein wird, wird es zweckmässiger sein, die Kreise lange unberührt zu lassen. — Inzwischen zweifle ich nicht daran, dass fortgesetzte Beob[achtungen] manche Winke an die Hand geben werden, wie das Instrument recht zweckmässig angewandt werden kann. — Sie haben gewiss Recht, wenn Sie den Gebrauch der starken Vergrösserungen anrathen; allein die Uebung und Gewohnheit macht auch hier sehr viel, und wenn es sich zeigen sollte, dass mit dem zweiten Oculare (dem nächst schwächsten) die Beob[achtung] eben so genau gemacht werden kann, so würde dieses den Vorzug haben, dass man dann das Fernrohr gar nicht berühren dürfte, indem dieses Ocular alle Fäden hinlänglich übersehen lässt. — Wenn ich früher mit 44m[aliger] Vergr[össerung] und 3 starken Metallfäden einen ziemlich kleinen Beobachtungsfehler erhielt (\(0\overset{\prime\prime}{,}1022\)), so ist zu erwarten, dass die Vergrösserung, wovon ich rede, 5 feine Fäden und ein lichtstärkeres Fernrohr ihn auf die Hälfte reduciren werden, in welchem Falle ich die Annehmlichkeit, die das erwähnte Ocular darbietet, doch dem von der stärkeren Vergr[össerung] vielleicht zu erwartenden Vortheile \textls[120]{gleich} achten würde. Sobald anhaltend heiteres Wetter einfällt, will ich mit den verschiedenen Ocularen Versuche machen. . . . . . .

. . . . . . Vier Beob[achtungen] des Polarsterns, wovon die 2 ersten und die 2 letzten in entgegengesetzter Lage gemacht sind, geben mir die Polhöhe \(54^\circ42'50''\,79\). Später habe ich einen fehlgeschlagenen Versuch gemacht, dieses Sterns Z[enith]d[istanz] aus \textls[120]{Oel} zu nehmen; das Gefäss war etwa 8 Zoll breit und 16 Zoll lang, allein doch war die Oberfl[äche] nicht eben,
\clearpage\SourceLeaf{324}\HistoricalHead{319}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}
\noindent wie das undeutliche Bild des Sterns zeigte. Ich werde nun Wasser versuchen, was wohl besser gelingen wird. . . . . . .\} [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vermuthlich war die Krümmung des Quecksilberhorizonts infolge der Kapillarität der Grund, warum weder \textsc{Gauss} noch \textsc{Bessel} diesen sogleich regelmässig benutzten. Vgl. die auf Seite 342 abgedruckte Briefstelle.]}\endgroup]

\begin{center}\textsc{Olbers} an \textsc{Bessel}, 20. April 1820.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . Weder von \textsc{Pond}s noch von \textsc{Gauss}’ Erfolge der Versuche, auf einem Quecksilberhorizont zu beobachten, ist mir bisher etwas Näheres bekannt geworden. . . . . . .\}

\begin{center}\textsc{Bessel} an \textsc{Gauss}, 30. April 1820.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . Ueber die Polhöhe habe ich [mit dem neuen \textsc{Reichenbach}schen Meridiankreise] nur wenige Resultate, weil das Wetter nur selten ruhig genug ist; diese wenigen stimmen aber gut überein und ich theile sie Ihnen mit, da Sie selbst am besten wissen, welcher Werth solchen einseitigen Bestimmungen gebührt. Es sind Beobachtungen der doppelten Höhe des Polarsterns von einem \textls[120]{Wasser}horizonte, die mit der Declination aus meinen Tafeln berechnet wurden. . . . . . .

. . . . . . Hiernach wird die Polhöhe nahe an \([54^\circ42']50''\) kommen, wenngleich noch viel fehlt, ehe man dieses bis auf \(0\overset{\prime\prime}{,}1\) oder \(0\overset{\prime\prime}{,}2\) behaupten kann. Directe Beobachtungen würden etwa \(51\overset{\prime\prime}{,}6\) geben oder die Biegung im Horizonte etwa \(=3''\). — Hätte man die strenge Prüfung durch Beob[achtungen] von einem Horizonte nach meinem früheren Vorschlage bei den Wiederholungskreisen angewandt, so würde man vielleicht auch hier stets dieselben absoluten Höhen gefunden haben; denn diese Instrumente scheinen mir noch \textls[120]{weit} gefährlicher zu sein als unsere einfacheren Meridiankreise, zumal da Flexion der Kreise und der von \textsc{Bohnenberger} aufgefundene Fehler[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Wirkung der Schwere auf die Achse: \textsc{Bohnenberger}, \textit{Zusatz zu dem} — (Werke VI, S. 393 abgedruckten) — \textit{Schreiben des Herrn Hofrath Gauss}, Zeitschrift für Astronomie, Bd. 4, S. 141, Juli-August 1817.]}\endgroup] hinzukommen. Mein \textsc{Cary}scher Kreis ist aber so gebaut, dass an eine Flexion gar nicht zu denken ist; — wenn der neue [\textsc{Reichenbach}sche] Kr[eis] dieselbe Polhöhe gibt und sonach der Grund der Zweifel entweder geschwächt wird oder gar verschwindet, so wird es unnöthig sein, die lange projectirte Beobachtungsreihe über den Polarstern aus einem Horizonte wirklich zu machen. . . . . . . .\}
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{325}\HistoricalHead{320}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}\textsc{Bessel} an \textsc{Olbers}, 11. Mai 1820\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die Briefe von \textsc{Bessel} an \textsc{Olbers} konnten beim Abdruck nicht mit den Originalen verglichen werden, weil ihr Verbleib, sowie der des ganzen \textsc{Olbers}schen Nachlasses nicht zu ermitteln war.]}\endgroup.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . Ich habe mehrere Prüfungen [mit dem \textsc{Reichenbach}schen Meridiankreise] unter den Händen, unter denen die mit dem Wasserhorizonte die langwierigste werden wird, indem sehr windstilles Wetter dazu erfordert wird, und Sterne, die in dazu schicklichen Höhen culminiren, nicht sehr häufig sind. Inzwischen habe ich etwa 20 Culminationen beobachtet, theils gegen Süden theils gegen Norden, wodurch ich den Einfluss der Biegung vergrössere, indem ich eine Entfernung auf verschiedenen Seiten des Zeniths sowohl direkt als vom Wasserhorizonte beobachte. Sobald die Anzahl der Beobachtungen hinreichend ist, werde ich die Biegung herauszubringen suchen und sie dann mit der auf eine andere Weise gefundenen vergleichen. Ich habe nämlich eine Beobachtungsreihe über den Polarstern angefangen, welche mir die Höhen desselben ganz unabhängig, nicht nur von der Biegung, sondern auch von mehreren anderen, wenigstens möglichen, Fehlern, worüber ich Ihnen ein andermal schreiben werde, gibt: nämlich die Messung seiner doppelten Höhe oder die Entfernung des reflectirten Bildes vom Sterne selbst: dadurch erhalte ich die Polhöhe und diese verglichen mit der durch Umlegung des Instrumentes erhaltenen, gibt die Biegung. . . . . . .\}

\begin{center}\textsc{Gauss} an \textsc{Bessel}, 12. Mai 1820.\end{center}
\noindent\hspace*{\parindent}. . . . . . Ganz unveränderlich scheint der Collimationsfehler[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Indexfehler des Kreises.]}\endgroup\ am \textsc{Reichenbach}schen Meridiankreise] doch nicht zu sein. Ich habe seit dem 21. Febr[uar] bis jetzt erst zweimal umgelegt, in der ersten Periode war der Ort des Pols so gut wie ganz constant, in der dritten aber anfangs merklich kleiner, und jetzt scheint er eher grösser zu sein (in der ersten Periode im Mittel \(321^\circ29'31''\,87\)), wie folgendes Tableau zeigt, wo alle 12 Stunden von einander entfernten Beob[achtungen] eines und desselben Sterns (und zwar, bis auf genauere Reduction, ohne Rücksicht auf die 6 stündige Declinationsänderung) aufgenommen sind. (Sie sehen zugleich daraus, dass ich zuweilen Sterne von der \(5^{\mathrm{ten}}\) Grösse im Mittag beobachte.)
\clearpage\SourceLeaf{326}\HistoricalHead{321}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}\HistoricalFoot{XI1.}{41}
\begin{center}\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2.3pt}
\begin{tabular}{@{}rlr|rlr@{}}
April 13.&\(\zeta\) Cephei&\(321^\circ29'29\overset{\prime\prime}{,}36\)&April 18.&\(\delta\) Cephei&\(321^\circ29'30\overset{\prime\prime}{,}23\)\\
&\(\gamma\) Cassiopeiae&\(30{,}42\)&&\(\iota\) Cephei&\(29{,}99\)\\
&Nordst[ern]&\(30{,}40\)&&\(\kappa\) Cassiopeiae&\(29{,}83\)\\
&\(\delta\) Cassiop[eiae]&\(29{,}53\)&&Nordstern&\(29{,}49\)\\
&\(\varepsilon\) Cassiop[eiae]&\(29{,}43\)&» 19.&\(\beta\) Cassiop[eiae]&\(31{,}25\)\\
&\(\beta\) Ursae min.&\(30{,}42\)&» 21.&Nordstern&\(30{,}21\)\\
&\(\zeta\) Cephei&\(28{,}74\)&» 22.&\(\gamma\) Cephei&\(30{,}40\)\\
&\(\iota\) Cephei&\(30{,}46\)&» 24.&\(\varepsilon\) Cephei&\(31{,}57\)\\
&\(\alpha\) Ursae mai.&\(29{,}67\)&» 25.&\(\alpha\) Ursae&\(31{,}23\)\\
» 15.&\(\kappa\) Draconis&\(30{,}27\)&» 26.&\(\iota\) Cephei&\(31{,}81\)\\
&\(\omega\) Cephei (5 Gr.)&\(29{,}53\)&&\(\lambda\) Draconis&\(30{,}54\)\\
&Nordstern&\(31{,}17\)::&Mai 10.&\(\lambda\) Draconis\begingroup\GaussNewcommand{\thefootnote}{*)}\raisebox{.65ex}{\footnotemark}\endgroup&\(31{,}70\)\\
» 17.&\(\alpha\) Ursae mai.&\(30{,}53\)&&\(\gamma\) Cephei&\(31{,}79\)\\
&Nordstern&\(29{,}58\)&» 11.&\(\gamma^2\) Ursae min.&\(32{,}54\)\\
» 18.&Nordstern&\(30{,}82\)&&\(\beta\) Ursae min.&\(32{,}84\)
\end{tabular}\par\endgroup\end{center}
\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{Dazwischen in den Vorm[ittags]st[unden] fast immer ungünstig; auch Abhaltung durch meine leidigen Vorlesungen.}\endgroup

\noindent\hspace*{\parindent}Ich möchte wohl wissen, wie Sie, wenn Sie eine ähnliche Erfahrung machen, es mit der Definitiv-Reduction der Beobachtungen halten wollen. Wenn man recht oft umlegt, also sehr kurze Perioden macht, so möchte es am zweckmässigsten sein, für den Ort des Pols das (gehörige) Mittel aus allen Bestimmungen in jeder Periode zum Grunde zu legen; aber das lässt sich nicht immer thun. Wenn in einer längern Periode der Ort des Pols etwas veränderlich erscheint, ohne dass man doch nachweisen kann, \textls[120]{wann} eine Veränderung eingetreten oder inwiefern sie allmählich erzeugt ist, so scheint \textls[120]{einige Willkürlichkeit} bei der Reduction nicht wohl zu vermeiden zu sein. . . . . . .

Um die Resultate unsrer Kreise zu vergleichen, wünschte ich, dass Sie mir einige Beob[achtungen] \textsc{Maskelyne}scher Sterne[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Maskelyne} hatte 1805 seinen Katalog von 36 Fundamentalsternen herausgegeben. Die Felder in der folgenden Tabelle enthalten die Anzahl der Beob. dieser 36 Sterne.]}\endgroup] mittheilten. Ich würde gleich Ihnen mehrere schicken, wenn ich wüsste, welche Sie vorzüglich beobachtet haben. Damit Sie Ihrerseits nicht in demselben Fall sind, schreibe ich den Poll[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Englische Bezeichnung für »Register«.]}\endgroup] hier her, wie er heute steht
\clearpage\SourceLeaf{327}\HistoricalHead{322}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}\begingroup\setlength{\tabcolsep}{5pt}
\begin{tabular}{r|r|r|r|r|r|r|r|r@{\qquad}lr}
4&12&18&6&4&—&—&—&5&d. i. \(\gamma\) Pegasi&4 mal\\
3&4&11&6&2&1&—&—&—&\(\alpha\) Arietis&3 »\\
4&11&12&4&2&—&—&—&3&\(\alpha\) Ceti&4 »\\
10&9&11&2&1&—&2&2&4&\(\alpha\) Tauri&10 » etc.\\\cline{1-9}
\multicolumn{9}{l}{Summa 153 Beob[achtungen].}&&
\end{tabular}\par\endgroup\end{center}

\noindent\hspace*{\parindent}Auf gut Glück wähle ich den Procyon aus; scheinbare Z[enith]d[istanz] bloss von Refraction nach Ihren Tafeln befreit
\begin{center}\begingroup\setlength{\tabcolsep}{4pt}
\begin{tabular}{rlr}
\multicolumn{3}{c}{Erste Periode, Ort des Pols \(321^\circ29'31\overset{\prime\prime}{,}87\)}\\
52&d. i. Februar 22.&\(45^\circ48'49\overset{\prime\prime}{,}68\)\\
58&&\(\phantom{45^\circ48'}49{,}23\)\\[.7ex]
\multicolumn{3}{c}{Zweite Periode, Ort des Pols \(38^\circ25'53\overset{\prime\prime}{,}54\)}\\
85&&\(314^\circ\ 6'37\overset{\prime\prime}{,}10\)\\
88&&\(\phantom{314^\circ\ 6'}36{,}06\)\\
89&&\(\phantom{314^\circ\ 6'}37{,}29\)\\
90&&\(\phantom{314^\circ\ 6'}36{,}42\)\\[.7ex]
\multicolumn{3}{c}{Dritte Periode, (Data zur Best[immung] des Pols: oben)}\\
106&&\(45^\circ48'46\overset{\prime\prime}{,}61\)\\
107&&\(\phantom{45^\circ48'}46{,}32\)\\
108&&\(\phantom{45^\circ48'}47{,}42\)\\
109&&\(\phantom{45^\circ48'}47{,}93\)\\
117&&\(\phantom{45^\circ48'}47{,}19\)\\
130&&\(\phantom{45^\circ48'}46{,}59.\)
\end{tabular}\par\endgroup\end{center}

\noindent\hspace*{\parindent}Ueber meine Polhöhe wage ich noch nichts zu bestimmen; dürfte man den Ort des Pols der 1. und 2. Periode verbinden, so wäre sie \(51^\circ31'49\overset{\prime\prime}{,}16\); allein ich habe Ursache zu glauben, dass der Collimationsfehler in den ersten Tagen nach der ersten Umlegung sich etwas geändert, das Wetter erlaubte damals nicht gleich, Circumpolarsterne zu beobachten. Beim zweiten Umlegen war es günstiger und ich erhielt von 13 Sternen, die ich vorher beobachtet hatte, die unmittelbar folgende entgegengesetzte Culmination (dies scheint mir im allgemeinen die sicherste Art zu sein) allein leider war damals dazwischen ein kleines Derangement des Netzes (vielleicht durch ein Insect oder sonst etwas darauf gefallenes) gewesen; übrigens gaben diese 13 Sterne
\clearpage\SourceLeaf{328}\HistoricalHead{323}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}
\noindent im Mittel fast genau \(51^\circ31'48\overset{\prime\prime}{,}00\). Versteht sich, dass dies noch etwanige Flexion \textls[120]{oder alle sonstige} Einwirkung der Schwere involvirt, in Beziehung auf welche \textls[120]{jedes} Instrument als Individuum betrachtet und unerlässlich durch directe Beobachtung der Einfluss bestimmt werden muss (welches übrigens keine Eile hat). Ich habe erst neulich und zwar gerade den Abend vor Empfang Ihres Briefs die erste Beobachtung des Nordsterns auf einem Wasserhorizont gemacht, welche in Zukunft öfters wiederholt werden soll. Jene gab
\begin{center}\begingroup\fontsize{8.5}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}l@{\quad}l@{}}
Mai 10. oder \(130^{\mathrm{d}}12^{\mathrm{h}}56^{\mathrm{m}}\)&\\
\raisebox{.5\normalbaselineskip}{\(\left.\begin{array}{@{}rrrr@{}}\text{direct}&319^\circ&50'&20\overset{\prime\prime}{,}51\\\text{reflect[irt]}&220&5&3{,}99\end{array}\right\}\)}&\begin{tabular}{@{}rrrrl@{}}W[ahre] Z[enith]—D[istanz]&\(40^\circ\)&\(7'\)&\(21\overset{\prime\prime}{,}74\)&(flüchtig\\Decl[ination]&88&20&\(51{,}05\)&berechnet)\\\cline{1-4}Polhöhe&51&31&\(47{,}21\)&\(-d\delta.\)\end{tabular}
\end{tabular}\par\endgroup\end{center}

\begin{center}\textsc{Bessel} an \textsc{Olbers}, 5. Juni 1820.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . Meine Untersuchungen über die Polhöhe geben jetzt im Mittel unter Voraussetzung der Declination des Polarsterns \(50\overset{\prime\prime}{,}18\); ohne Wasserhorizont \(51\overset{\prime\prime}{,}9\) Polhöhe. . . . . . .\}

\begin{center}\textsc{Bessel} an \textsc{Gauss}, 1. Juni 1820.\end{center}
\noindent\hspace*{\parindent}\{Unter dem herzlichsten Danke für die vielen lehrreichen Mittheilungen Ihres Briefes vom 12. Mai überschicke ich Ihnen hier einige Beobachtungsreihen von \textsc{Maskelyne}schen Sternen, die nun zeigen werden, wie unsere Kreise sich gegen einander verhalten: . . . . . .\}

[folgen Beobachtungen von \(\alpha\) Aurigae, \(\beta\) Tauri, \(\alpha\) Canis mai., \(\alpha\) Geminorum, \(\alpha\) Canis min., \(\beta\) Geminorum, von März 6. bis Mai 25.]
\clearpage\endgroup

\clearpage\begingroup
\hypertarget{orig-native-328b}{}\HistoricalHead{323}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}\HistoricalFoot{}{41\textsuperscript{*}}
\begin{center}\textsc{Gauss} an \textsc{Bessel}, 28. Juni 1820.\end{center}
\noindent\hspace*{\parindent}. . . . . . Sehr interessant waren mir Ihre Beobachtungen von 6 Sternen. Ich schicke Ihnen hier meine Beobachtungen derselben Sterne. Es scheint, dass die meisten nahe mit den Ihrigen harmoniren und dass meine Beob[achtungen] die Polardistanzen nur etwa \(1''\) grösser geben mit Ausnahme des Sirius, wo meine Beob[achtungen] die Polardistanz wohl \(7''\) grösser geben.
\clearpage\SourceLeaf{329}\HistoricalHead{324}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\noindent Hier meine Beobachtungen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Scheinbare Örter.]}\endgroup]. Das Datum ist durch die gezählten Sterntage designirt, so dass z. B. 53 die Culmination am 23. Februar bedeutet.
\begin{center}\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}

\end{tabular}\par\endgroup\end{center}

\noindent\hspace*{\parindent}Ich habe auch die bisherigen Beob[achtungen] von \(\alpha\) Virginis beigefügt in der Hoffnung, dass dieses zur Aufklärung des grossen Unterschiedes beim Sirius etwas beitragen wird. Die Refractionen sind alle nach Ihrer Tafel (die ich mir in eine etwas andere Form gebracht habe) berechnet.

In den geraden Perioden habe ich gleich die Complemente zu \(360^\circ\) von dem, was das Instrument gab, angesetzt. Die scheinb[are] Zenithdistanz des Pols ist
\begin{center}\begingroup\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}l@{\quad}p{.57\textwidth}@{}}
\(\begin{array}{rrrr}\mathrm{I}&51^\circ&29'&31\overset{\prime\prime}{,}92\end{array}\)&\\
\(\left.\begin{array}{rrrr}\mathrm{II}&&34&6{,}46\\\mathrm{III}&&29&30{,}78\\\mathrm{IV}&&34&6{,}65\end{array}\right\}\)&sind noch keine Definitivresultate, werden aber schwerlich mehr als ein Paar Zehntel anders ausfallen\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup.
\end{tabular}\par\endgroup\end{center}
\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotetext{Ausser der letzten (IV), die sich nur auf sehr wenige Circumpol[ar]sternbeob[achtungen] gründet und vielleicht etwa \(1''\) zu klein ist.}\endgroup
\clearpage\SourceLeaf{330}\HistoricalHead{325}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}
\noindent\hspace*{\parindent}Alle obigen Beob[achtungen], die der Capella ausgenommen, sind nach \textsc{Harding}s Hilfstafel berechnet. Ich setze bloss die Mittel her\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\footnotetext{\textls[120]{Ohne eigene Bewegung} auf den Anf[ang] v[on] 1820 reducirt.}\endgroup:
\begin{center}\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}c|c|c|}\hline\hline
\(\beta\) Tauri&Sirius\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup&Castoris praec.\\\hline\hline
\begin{tabular}[t]{@{}lrr@{}}
I.&3&\(28^\circ26'41\overset{\prime\prime}{,}24\)\\
II.&4&\(41{,}75\)\\
III.&4&\(40{,}97\)\\[.8ex]
G[\textsc{auss}]&11&\(28^\circ26'41\overset{\prime\prime}{,}33\)\\
B[\textsc{essel}]&&\(42{,}55\)\\
Diff[erenz]&&\(+1{,}22\)
\end{tabular}&
\begin{tabular}[t]{@{}lrr@{}}
I.&5&\(-16^\circ28'35\overset{\prime\prime}{,}91\)\\
II.&10&\(36{,}01\)\\
III.&4&\(35{,}93\)\\
IV.&1&\(34{,}71\)\\[.8ex]
G.&20&\(-16^\circ28'35\overset{\prime\prime}{,}90\)\\
B.&&\(28{,}90\)\\
Diff.&&\(+7{,}00\)
\end{tabular}&
\begin{tabular}[t]{@{}lrr@{}}
I.&1&\(32^\circ16'20\overset{\prime\prime}{,}50\)\\
II.&5&\(21{,}67\)\\
III.&6&\(22{,}28\)\\[.8ex]
G.&12&\(32^\circ16'21\overset{\prime\prime}{,}88\)\\
B.&&\(23{,}20\)\\
Diff.&&\(+1{,}32\)
\end{tabular}
\end{tabular}\par\endgroup\end{center}
\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotetext{Aus meinen Beob[achtungen] des Sirius habe ich den wahrscheinl[ichen] Fehler Einer Beob[achtung] \(=0\overset{\prime\prime}{,}61\) gefunden.}\endgroup
\begin{center}\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}c|c|c@{}}\hline\hline
Procyon&Pollux&Spica\\\hline\hline
\begin{tabular}[t]{@{}lrr@{}}
I.&2&\(5^\circ40'41\overset{\prime\prime}{,}07\)\\
II.&4&\(42{,}45\)\\
III.&8&\(42{,}39\)\\
IV.&2&\(43{,}39\)\\[.8ex]
G.&16&\(5^\circ40'42\overset{\prime\prime}{,}36\)\\
B.&&\(43{,}00\)\\
Diff.&&\(+0{,}64\)
\end{tabular}&
\begin{tabular}[t]{@{}lrr@{}}
II.&4&\(28^\circ27'5\overset{\prime\prime}{,}80\)\\
III.&10&\(6{,}41\)\\[.8ex]
G.&14&\(28^\circ27'6\overset{\prime\prime}{,}24\)\\
B.&&\(7{,}10\)\\
Diff.&&\(+0{,}86\)
\end{tabular}&
\begin{tabular}[t]{@{}lrr@{}}
III.&6&\(-10^\circ13'6\overset{\prime\prime}{,}67\)\\
IV.&4&\(4{,}22\)\\[.8ex]
G.&10&\(-10^\circ13'5\overset{\prime\prime}{,}69\)
\end{tabular}
\end{tabular}\par\endgroup\end{center}

\noindent\hspace*{\parindent}Im ganzen Junius ist das Wetter äusserst schlecht gewesen; nur ein Paar Circumpolarsternbeobachtungen habe ich erhalten. Ueberhaupt muss Ihr Klima \textls[120]{viel} besser sein, als das hiesige. Wenn ich den Ort des Pols bloss auf den Nordstern gründen wollte, so würde ich in Monatsfrist auch nicht eine einzige Bestimmung gehabt haben (kaum einmal eine \textls[120]{einseitige}). Für mich ist eine Anzahl von Normalsternen ein wahres Bedürfniss. Bei günstigem Wetter habe ich es übrigens recht gut thunlich gefunden, den Nordstern auch bei Tage aus einem Wasserspiegel zu beobachten; eine vollständige Beob[achtung] der Art, die ich am 13. Mai gemacht habe, werden Sie in den hiesigen G[elehrten] A[nzeigen, Werke VI, S. 429] gefunden haben. — Sonnenbeobachtungen am Kreise habe ich seit Eröffnung des Tagebuchs erst 29 erhalten. Die gleichzeitigen Beob[achtungen] am M[ittags]f[ernrohr] sind grösstentheils noch nicht reducirt (weil so häufig bei der Sonne oder den verglichenen Sternen ein oder der andere Faden ausfällt, so habe ich die Reduction aufgeschoben, bis ich die Fadenintervalle des neuen Netzes aus 25 vollständigen Nordst-[beobachtungen] haben würde, welche Anzahl ich erst gestern voll erhalten habe; eben deswegen sind auch die meisten Rectascensionen am Kreise noch nicht reducirt). Verglichen mit den Mayländer Ephemeriden geben meine Beobachtungen mit wenigen Ausnahmen bis zum Solstitium den Sonnenort etwas nördlicher; drei Beobachtungen in der Nähe des Solstitiums hingegen geben:
\clearpage\SourceLeaf{331}\HistoricalHead{326}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL UND NACHLASS.}
\[
\left.\begin{array}{rr}\text{Juni }20&-1\overset{\prime\prime}{,}54\\25&+0{,}64\\27&+0{,}23\end{array}\right\}\quad\text{Mittel }-0\overset{\prime\prime}{,}22.
\]

\noindent\hspace*{\parindent}Hienach scheinen also die Sonnentafeln einer Vergrösserung der Epoche jetzt zu bedürfen; über das Quantum aber kann ich noch nicht urtheilen, bis die Beob[achtungen] erst lange genug nach dem Solstitium fortgesetzt und schärfer discutirt sind. Doch vermuthe ich, dass sie wenigstens so gross, wo nicht grösser, ausfällt als Ihre Rectascensionvermehrung der Fundamentalsterne mit sich bringt. . . . . . .
\clearpage\endgroup

\clearpage\begingroup
\hypertarget{orig-native-331b}{}\HistoricalHead{326}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL UND NACHLASS.}
\begin{center}\textsc{Bessel} an \textsc{Gauss}, 10. Juli 1820.\end{center}
\noindent\hspace*{\parindent}\{Ihr lieber Brief vom 28. Juni hat mich auf einen Fehler beim Sirius aufmerksam gemacht. . . . . . . Wenn man diesen Fehler abändert, so geben 23 Beob[achtungen], genau reducirt, \(106^\circ28'33\overset{\prime\prime}{,}57\), und wenn man zwei davon ausschliesst, welche am 7. und 11. März, als ich das Instrument noch zu wenig in Ordnung hatte, gemacht wurden, \(33\overset{\prime\prime}{,}15\). Für \(\alpha\) Virginis finde ich aus 16 Beob[achtungen] \(100^\circ13'5\overset{\prime\prime}{,}50\); für \(\alpha\) Leonis aus 13 B[eobachtungen] \(77^\circ9'24\overset{\prime\prime}{,}01\); für \(\beta\) Leonis aus 14 B[eobachtungen] \(74^\circ25'18\overset{\prime\prime}{,}21\). — Ich bin eben beschäftigt, mehrere Sterne zu reduciren, so dass Sie also noch mehrere Vergleichungspunkte erhalten können und werden.

Inzwischen geht aus Allem hervor, dass Ihre Polardistanzen etwas grösser ausfallen werden, als die meinigen. Es wird sich wohl zeigen, was der Grund davon ist; allein ich bemerke, dass ausser der Biegung noch eine kleine Ursache zur Verschiedenheit vorhanden sein kann, die es vielleicht der Mühe werth wäre ganz zu entfernen, damit wir früher als beim letzten Endresultate \textls[120]{vollkommen} zusammenstimmen. Es ist wohl nicht ganz einerlei, wo man das äussere Thermometer hinhängt. . . . . . .

Ich habe das ununterbrochen trübe Wetter benutzt, einige Beobachtungen zu reduciren, und namentlich habe ich gesucht, die Biegung herauszubringen. Zwei Reihen von Beob[achtungen] geben aber keine gute Uebereinstimmung, indem ich aus der einen diese Biegung im Horizonte \(=2''\) und aus der andern \(=1''\) finde; ich kann noch nicht genau angeben, wie weit dieses ausserhalb der Wahrscheinlichkeit liegt, allein ich setze diese Untersuchung fort und
\clearpage\SourceLeaf{332}\HistoricalHead{327}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}
\noindent hoffe, wenn nur endlich das Wetter sich ändert, bald der Wahrheit ziemlich nahe zu kommen, wozu die Möglichkeit der Tagbeobachtungen von Wasser förderlich ist. Seit dem 23. Juni habe ich den Polarstern nicht auf diese Art beobachten können, indem nur 3 Culminationen bei heiterem aber unruhigem Wetter vorgefallen sind. Uebrigens glaube ich meine Polhöhe bis auf \(50\overset{\prime\prime}{,}7\) vergrössern und die Declination meiner Tafeln um \(0\overset{\prime\prime}{,}30\) verkleinern zu müssen. Ob diese letzte Aenderung richtig ist, kann ich noch nicht behaupten, da einige Reihen eben so bestimmt eine grössere Verminderung angeben als andere die Richtigkeit der Tafeln, oder gar eine geringe Vermehrung; wobei es mir fast scheint, als ob beide durch den Umstand von einander geschieden werden, dass die Nacht-Culmination in eine Tag-Culmination überging. Es wird überhaupt sehr misslich sein, vor einem Jahre definitive Resultate zu ziehen. . . .
Nach meinen bisherigen Untersuchungen müssen Sie, wenn nicht die Strahlenbrechung einen kleinen Unterschied hervorbringt, bei Ihrem Instrumente die Biegung sehr nahe \(=0\) finden. Ich bin sehr begierig zu hören, was Ihre Untersuchungen wirklich geben werden; doch vielleicht finde ich schon ein vorläufiges Resultat in dem Aufsatze in den G[elehrten] Anz[eigen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Gottingische Gelehrte Anzeigen, Stück 91, 1820 Juni 5; Werke VI, S. 429.]}\endgroup], dessen Sie erwähnen, der aber noch nicht hier ist. . . . . . .\}

\begin{center}\textsc{Bessel} an \textsc{Olbers}, 3. August 1820.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . Sobald ich die Biegung meines Instruments vorläufig \(=1\overset{\prime\prime}{,}5\) bestimmt hatte und die dadurch verbesserten Polardistanzen mit den mir von Göttingen mitgetheilten verglich, erkannte ich, dass das Göttinger Instrument eine weit geringere Biegung haben muss; dass sie aber ganz unmerklich sein sollte, glaube ich kaum. . . . . . .\}

\begin{center}\textsc{Gauss} an \textsc{Bessel}, 17. August 1820.\end{center}
\noindent\hspace*{\parindent}. . . . . . Ich habe seit einiger Zeit die Zenithalsterne beobachtet, die \textsc{Schumacher} in Lauenburg im vorigen Jahre observirt hatte. Jeder Stern ist in beiden Lagen des Instruments 3mal oder darüber beobachtet. 13 Sterne sind jetzt absolvirt und die übrigen 5 oder 6 hoffe ich auch bald zu beendigen. Ich habe jetzt die Reduction auf den Anfang von 1820 gemacht (ganz mit
\clearpage\SourceLeaf{333}\HistoricalHead{328}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\noindent Ihren Elementen). Ich meine \textsc{Schumacher} habe mir gesagt, dass er auch Sie zu Beob[achtungen] dieser Sterne aufgefordert habe. Vielleicht haben Sie also auch bereits die Data zur Vergleichung. Hier meine Resultate:
\begin{center}\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}lrrrllr@{}}
47 Draconis&\(7^\circ\)&\(38'\)&\(26\overset{\prime\prime}{,}35\)&N.&E[rror] I[ndicis]&\(2'17\overset{\prime\prime}{,}19\)\\
Cephei 2 Hev.&6&50&\(16{,}06\)&&&\(16{,}96\)\\
48 Draconis&6&2&\(55{,}95\)&&&\(17{,}36\)\\
53 Draconis&5&1&\(32{,}34\)&&&\(17{,}06\)\\
33 Cygni&4&29&\(25{,}71\)&&&\(18{,}35\)\\
49 Draconis&3&52&\(25{,}79\)&&&\(17{,}18\)\\
46 Draconis&3&49&\(49{,}51\)&&&\(16{,}62\)\\
51 Draconis&1&35&\(38{,}56\)&&&\(16{,}96\)\\
\(\kappa\) Cygni&1&30&\(37{,}18\)&&&\(17{,}20\)\\
20 Cygni&1&0&\(18{,}21\)&&&\(17{,}54\)\\
\(\iota\) Cygni&0&10&\(46{,}28\)&S.&&\(17{,}06\)\\
\(\iota'\) Cygni praec.&1&25&\(6{,}27\)&&&\(18{,}03\)\\
\(\theta\) Cygni&1&43&\(15{,}97\)&&&\(17{,}79\)\\\cline{2-7}
&\multicolumn{5}{r}{Mittel des C[ollimations-]F[ehlers]}&\(2'17\overset{\prime\prime}{,}33\)
\end{tabular}\par\endgroup\end{center}
\noindent bei gewöhnlicher, d. i. 220maliger Vergr[össerung] des M[eridian]-F[ern]r[ohrs].

\noindent\hspace*{\parindent}Meine gleichzeitigen Circumpolarstern-Beobachtungen gaben den Ort des Pols (so weit sie bisher berechnet sind)
\begin{center}\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}lllrrrlrrr@{}}
Kreis&in&Ost&\(321^\circ\)&\(29'\)&\(31\overset{\prime\prime}{,}46\)&also P[ol]h[öhe]&\(51^\circ\)&\(31'\)&\(48\overset{\prime\prime}{,}79\)\\
»&»&West&38&25&\(54{,}03\)&&&&\(48{,}64\)\\\cline{7-10}
\multicolumn{7}{r}{Mittel}&\(51^\circ\)&\(31'\)&\(48\overset{\prime\prime}{,}71\)
\end{tabular}\par\endgroup\end{center}
\noindent welches noch die Flexion implicirt. Inzwischen weicht dieselbe nur \(0\overset{\prime\prime}{,}31\) von derjenigen ab, die ich durch die Beob[achtungen] aus dem Wasserhorizont mit den directen abgeleitet, und dies ist eine so kleine Grösse, worüber man bei einem nicht multiplicirenden Instrument mit Verniertheilung wohl \textls[120]{nie} etwas entscheiden kann.
\clearpage\endgroup

\clearpage\begingroup
\hypertarget{orig-native-333b}{}\HistoricalHead{328}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}\textsc{Gauss} an \textsc{Bessel}, 7. December 1820.\end{center}
\noindent\hspace*{\parindent}. . . . . . Bei der Reduction der Beobachtungen zu Polardistanzen hingegen nehme ich den Ort des Pols nur von einer Umlegung zur nächsten als
\clearpage\SourceLeaf{334}\HistoricalHead{329}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}\HistoricalFoot{XI1.}{42}
\noindent constant an und bestimme diesen aus dem Ensemble \textls[120]{aller} Circumpolarsterne (etwa vom Zenith bis zum Pol), die während der Zeit in beiden Culminationen beobachtet sind. Wenn dies Verfahren immer strenge befolgt wird, so ist wenigstens am Ende kein constanter Fehler zu befürchten. Meine Beobachtungen vom Febr[uar] bis Sept[ember] zerfallen so in 7 Perioden, und ich hatte bis dahin erst für die 4 ersten Perioden den Ort des Pols definitiv bestimmt. Zur Reduction der übrigen 3 konnte ich lange nach meiner Zurückkunft, wo eine Menge zum Theil verdriesslicher Geschäfte auf mich warten, keine Zeit finden. Ich habe daher, um, was noch von jener übrig war, abzuthun, auch noch die beiden letzten Nächte zu Hülfe genommen und werde Ihnen sogleich meine Endresultate anzeigen. . . . . . .
\begin{center}\begingroup\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrrc@{}}
\multicolumn{4}{c}{Ort des Pols in den einzelnen Perioden:}&Gewicht:\\
I.&\(321^\circ\)&\(29'\)&\(31\overset{\prime\prime}{,}92\)&\(43{,}9\)\\
II.&38&25&\(53{,}58\)&\(64{,}0\)\\
III.&321&29&\(30{,}78\)&\(90{,}8\)\\
IV.&38&25&\(53{,}68\)&\(25{,}1\)\\
V.&321&29&\(31{,}37\)&\(21{,}5\)\\
VI.&38&25&\(54{,}53\)&\(10{,}7\)\\
VII.&321&29&\(32{,}74\)&\(8{,}7\)
\end{tabular}\par\endgroup\end{center}

\noindent\hspace*{\parindent}Die einzelnen Bestimmungen stimmen immer sehr gut und zeigen gar keine Spur eines Unterschiedes nach den Declinationen, als Beweis der Vortrefflichkeit Ihrer Refractionstafel; ja selbst noch südlichere Sterne, wie \(\alpha\) Cygni, \(\alpha\) Aurigae, stimmen immer gut genug, ich habe sie aber nie zugezogen. Als Beispiel die fünfte Periode:
\begin{center}\begingroup\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrlr@{}}
\(\delta\) Ursae min.&\(321^\circ29'30\overset{\prime\prime}{,}64\)&Gewicht:&\(2{,}0\)\\
\(\varepsilon\) Ursae min.&\(31{,}41\)&&\(4{,}0\)\\
1 Drac[onis] Hev.&\(31{,}70\)&&\(2{,}0\)\\
\(\zeta\) Dracon[is]&\(31{,}13\)&&\(2{,}7\)\\
\(\mathrm{o}'\) Ursae mai.&\(31{,}57\)&&\(2{,}0\)\\
\(d\) Camelop[ardalis]&\(31{,}41\)&&\(4{,}8\)\\
\(\delta\) Aurigae&\(31{,}44\)&&\(2{,}0\)\\
\(\theta\) Ursae mai.&\(31{,}65\)&&\(2{,}0\)
\end{tabular}\par\endgroup\end{center}

\noindent\hspace*{\parindent}Die Reductionen der Sterne sind nun so gemacht, dass ich, wenn der
\clearpage\SourceLeaf{335}\HistoricalHead{330}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\noindent Stern in einer Periode \(a\)-mal beob[achtet] ist und das Gewicht der Best[immung] des Pols \(=b\) war, das Gewicht der Declination \(\dfrac{ab}{a+b}\) setze. Z. B. [Piazzi] XX, 222 ist in der fünften Periode einmal, in der sechsten dreimal, in der siebenten dreimal beobachtet, daraus
\begin{center}\begin{tabular}{@{}lrlr@{}}
V.&\(59^\circ48'55\overset{\prime\prime}{,}73\)&Gewicht&\(1{,}0\)\\
VI.&\(56{,}16\)&&\(2{,}3\)\\
VII.&\(56{,}60\)&&\(2{,}2\)\\\hline
&\(59^\circ48'56\overset{\prime\prime}{,}26\)&&\(5{,}5\)
\end{tabular}\end{center}

\noindent\hspace*{\parindent}Meistens stimmen die Resultate[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Für die von \textsc{Schumacher} in Lauenburg beobachteten Sterne; vergl. den Brief an \textsc{Bessel} vom 17. August 1820, S. 327.]}\endgroup] aus verschiedenen Perioden recht gut, nur bei ein Paar Sternen (wo auch die Luft etwas stark zitterte) sind sie [die Unterschiede] grösser, nämlich:
\begin{center}\begingroup\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrr|lrr@{}}
\(\eta\) Cephei&\(61^\circ8'30\overset{\prime\prime}{,}65\)&\(1{,}0\)&\(\omega'\) Cygni&\(48^\circ47'26\overset{\prime\prime}{,}06\)&\(1{,}8\)\\
&\(34{,}25\)&\(2{,}3\)&&\(25{,}17\)&\(2{,}3\)\\
&\(32{,}69\)&\(2{,}2\)&&\(28{,}74\)&\(0{,}9\)
\end{tabular}\par\endgroup\end{center}

\noindent\hspace*{\parindent}Hier nun meine Endresultate[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark[\value{footnote}]\endgroup], denen ich noch das Datum, wofür das Mittel gilt, beigeschrieben habe, da die eigene Bewegung noch nicht abgezogen ist. Ich habe noch \(\alpha\) Lyrae und \(\alpha\) Cygni beigefügt:
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}lrrrclrlr@{}}
&&&&Gewicht&&&&\\
\(\eta\) Cephei&\(61^\circ\)&\(8'\)&\(32\overset{\prime\prime}{,}97\)&\(5{,}5\)&August&18.&B[\textsc{essel}:]&\(-1\overset{\prime\prime}{,}50\)\\
XX. 222&59&48&\(56{,}26\)&\(5{,}5\)&»&17.&&\(-0{,}84\)\\
\(\iota\) Draconis&59&36&\(0{,}19\)&\(4{,}5\)&»&20.&&—\\
47 »&59&10&\(15{,}18\)&\(5{,}3\)&Juli&21.&&\(+0{,}15\)\\
2 Ceph[ei] Hev.&58&22&\(4{,}48\)&\(4{,}9\)&August&9.&&\(+0{,}31\)\\
48 Draconis&57&34&\(44{,}79\)&\(6{,}1\)&Juli&21.&&\(-0{,}91\)\\
53 »&56&33&\(21{,}14\)&\(6{,}1\)&»&21.&&\(-0{,}62\)\\
33 Cygni&56&1&\(13{,}71\)&\(4{,}9\)&August&9.&&\(-0{,}86\)\\
49 Draconis&55&24&\(14{,}60\)&\(6{,}1\)&Juli&20.&&\(-0{,}78\)\\
46 »&55&21&\(38{,}26\)&\(6{,}1\)&»&21.&&\(-0{,}20\)
\end{tabular}\par\endgroup\end{center}
\clearpage\SourceLeaf{336}\HistoricalHead{331}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}\HistoricalFoot{}{42\textsuperscript{*}}
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}lrrrclrlr@{}}
XX. 391&53&49&\(48{,}37\)&\(4{,}5\)&August&20.&[\textsc{Bessel}:]&\(-0{,}74\)\\
51 Dracon[is]&53&7&\(27{,}35\)&\(6{,}1\)&Juli&21.&&\(-0{,}57\)\\
\(\kappa\) Cygni&53&2&\(25{,}99\)&\(6{,}1\)&»&21.&&\(-1{,}06\)\\
XXI. 32&52&49&\(56{,}04\)&\(4{,}5\)&August&19.&&\(-2{,}25\)\\
20 Cygni&52&32&\(6{,}67\)&\(5{,}0\)&»&9.&&\(-0{,}85\)\\
\(\iota\) »&51&21&\(2{,}15\)&\(5{,}7\)&»&4.&&\(-1{,}00\)\\
\(c\) » praec.&50&6&\(42{,}23\)&\(5{,}0\)&»&9.&&\(-0{,}54\)\\
\(c\) » sequ.&50&6&\(15{,}77\)&\(4{,}5\)&»&19.&&\(-1{,}10\)\\
\(\theta\) »&49&48&\(32{,}67\)&\(6{,}3\)&»&5.&&\(-1{,}19\)\\
\(\omega'\) »&48&47&\(26{,}13\)&\(5{,}0\)&»&12.&&\(-0{,}59\)\\
\(\alpha\) »&44&38&\(30{,}63\)&\(6{,}3\)&»&13.&&—\\
\(\alpha\) Lyrae&38&37&\(19{,}68\)&\(6{,}1\)&Juli&21.&&—\\\hline
\multicolumn{8}{c}{Mittel ohne Rücks[icht] auf Gew[icht]}&\(-0{,}80\)
\end{tabular}\par\endgroup\end{center}

\noindent\hspace*{\parindent}Von \(\alpha\) Cygni sind noch zwei alte Bestimmungen, welche geben
\begin{center}\(44^\circ38'30\overset{\prime\prime}{,}37\)\quad [Gewicht] \(2{,}0\)\quad Apr[il] 9.\end{center}
\noindent Auch ist früher \(\eta\) Cephei als Circumpolarstern in der ersten Periode beobachtet:
\begin{center}Decl[ination] \(61^\circ8'31\overset{\prime\prime}{,}92\)\quad Gewicht \(=4{,}8\)\quad Febr[uar] 29.\end{center}
\noindent Ebenso mehrere Ihrer andern Sterne, \(\delta\), \(\varepsilon\), \(\zeta\) Cephei und \(c\) Lacertae, deren Resultate aber heute der Kürze der Zeit wegen ich nicht ebenso zusammenstellen kann. So lasse ich auch erst künftig die Resultate für die \textsc{Maskelyne}schen Sterne vollständig folgen. . . . . . .

Ueber die Unterschiede unsrer Declinationen wage ich noch kein Urtheil zu äussern, wir müssen erst viel mehr Erfahrungen vergleichen. Wie glücklich würde man sich vor wenigen Jahren schon bei einer \textls[120]{solchen} Uebereinstimmung gehalten haben, zumal bei einem Instrument von so kleinen Dimensionen, was nicht repetirt und wo die Ablesung im Grunde noch der schwache Theil ist. . . . . . .

. . . . . . Damit Sie desto leichter prüfen können, ob vielleicht einer von uns bei Piazzi XXI. 32, der am meisten differirt, einen Reductionsfehler begangen hat, setze ich die Beob[achtungen] noch dafür einzeln her. . . . . . .
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{337}\HistoricalHead{332}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}\textsc{Bessel} an \textsc{Olbers}, 8. Februar 1821.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . Ich glaube es wird Ihnen angenehm sein, das Verhalten der \textsc{Pond}schen Polardistanzen gegen die, welche mein Instrument giebt, genau kennen zu lernen. . . . . . .

. . . . . . Dass \textsc{Ponds} Polardistanzen also sämmtlich zu klein sind, darüber ist nicht der geringste Zweifel, da auch die meinigen noch um etwa \(1''\times(\cos\varphi+\sin\mathrm{ZD})\) vergrössert werden müssen. . . . . . .\}

\begin{center}\textsc{Gauss} an \textsc{Bessel}, 11. März 1821.\end{center}
\noindent\hspace*{\parindent}Ihren . . . . . . Brief vom 28. Dec[ember] würde ich schon früher beantwortet haben, wenn ich nicht gewünscht hätte, die Resultate meiner Beobachtungen der Fundamentalsterne von 1820 mit beizufügen. Erst jetzt hat \textsc{Harding} die vor einem Jahre angefangene Hülfstafel vollendet, und ich eile daher, Ihnen jetzt diese Resultate anzuzeigen, doch bloss für Sie, indem ich mir deren baldige Bekanntmachung vorbehalte. Bei der Gewichtsbestimmung ist auf die Menge der Beob[achtungen], woraus in jeder Periode der Ort des Pols bestimmt war, Rücksicht genommen und also das Gewicht Einer Zenithdistanz, als solcher, als Einheit angenommen. Die Differenzen mit den Zahlen, die Sie mir aus Ihren Beob[achtungen] angezeigt haben, sind so klein, und etwas Constantes so wenig bestimmt durchscheinend, dass unsre Instrumente beinahe als übereinstimmend angesehen werden mögen. . . . . . .

[Folgt eine Tabelle, deren Angaben unten in der Zusammenstellung Seite 346 verwendet worden sind.]

\begin{center}\textsc{Bessel} an \textsc{Olbers}, 9. April 1821.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . Die constante Differenz zwischen den Declinationen südlicher Sterne, hier und in Göttingen beobachtet, scheint nun gänzlich verschwunden zu sein; wenigstens stimmen die mir von \textsc{Gauss} jetzt mitgetheilten Angaben für die Fundamentalsterne fast vollkommen und weichen nur um einige Zehntelsekunden \(+\) und \(-\) voneinander ab. Man wird dies durch Wiederholung der Beobachtungen noch weiter treiben können; allein das Hauptaugenmerk muss immer auf die constanten Fehler gerichtet sein, indem
\clearpage\SourceLeaf{338}\HistoricalHead{333}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}
\noindent die Erkenntnis derselben der Bestimmung erst Interesse und Werth geben muss. . . . . . .\}

\begin{center}\textsc{Bessel} an \textsc{Gauss}, 19. April 1821.\end{center}
\noindent\hspace*{\parindent}\{Es ist mir auffallend gewesen, aus Ihrem verehrten Briefe vom 11. März zu sehen, dass unsere Declinationen der Fundamentalsterne jetzt übereinstimmen, da dieses doch früher nicht der Fall zu sein schien. Es wird aber dadurch gezeigt, dass es immer misslich ist, auf wenige und stets in \textls[120]{einer} Jahreszeit gemachte Beob[achtungen] ein Resultat zu gründen, selbst wenn die zufälligen Beobachtungsfehler sehr klein sind. Wie unsere gemeinschaftlichen Beob[achtungen] dieser Sterne nun mit der Biegung, welche doch bei unseren Instrumenten verschieden zu sein scheint, vereinigt werden können, muss die Folge lehren. Ich theile Ihnen hier noch die Differenzen für die Sterne mit, welche ich Ihnen früher nicht angab: (Beobb. von 1820)[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Diese sind auf Seite 346 verwendet worden.]}\endgroup]. . . . . . .\}

\begin{center}\textsc{Olbers} an \textsc{Gauss}, 22. Januar 1824.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . Bei Gelegenheit des geringen Unterschiedes, im Mittel \(1\overset{\prime\prime}{,}89\), der Münchener Polhöhe fiel mir ein, [ein]mal gehört zu haben (von wem weiss ich nicht mehr, von \textsc{Bessel} selbst war es nicht), dass \textsc{Bessel} Ihre Polhöhe von Göttingen um \(1\tfrac{1}{2}''\) zu gross halte. Wenn B[\textsc{essel}] dies wirklich glaubt oder geäussert hat, so kann dies doch wohl nur daher rühren, dass Sie aus hinreichenden Gründen \textsc{Bessels} Refraction nicht gebraucht haben. . . . .\}
\clearpage\endgroup

\clearpage\begingroup
\hypertarget{orig-native-338b}{}\HistoricalHead{333}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}
\begin{center}\textsc{Gauss} an \textsc{Olbers}, 1. Februar 1824.\end{center}
\noindent\hspace*{\parindent}. . . . . . Sehr befremdet hat mich die Stelle Ihres vorletzten Briefes, dass \textsc{Bessel} geäussert haben soll, er halte meine Polhöhe für \(1\overset{\prime\prime}{,}5\) zu gross. Sie drücken Sich so aus, als halten Sie für zweifelhaft, ob er dieses wirklich geäussert habe, und nehmen es nur unter der Voraussetzung an, dass ich seine Refraction aus Gründen nicht gebraucht hätte. Allein diese Voraussetzung hat \textls[120]{nicht} Statt, und \textsc{Bessel} \textls[120]{weiss}, dass ich seine Refraction
\clearpage\SourceLeaf{339}\HistoricalHead{334}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\noindent gebraucht habe, obgleich seine Gründe mich keinesweges überzeugt haben, dass es nothwendig sei, die \textls[120]{äussere} Temperatur zum Grunde zu legen. Letzteres habe ich jedoch bisher der Gleichförmigkeit wegen wirklich gethan.

Was übrigens meine Polhöhe betrifft, so ist sie allerdings insofern hypothetisch, als ich die Inflexion des Fernrohrs noch nicht hinreichend untersucht habe. Insofern diese Inflexion vernachlässigt wird, kann ich von meiner Polhöhe nach den Beobachtungen von 1820 \textls[120]{Nichts} ablassen. Die eigne Untersuchung der Inflexion halte ich keinesweges für unnöthig, sondern sie ist nur verschoben, bis die \textls[120]{Zeit} dazu sein wird. Dass ich sie aber bisher \(=0\) gesetzt habe, geschah
\par\noindent\hspace*{\parindent}1) weil die wenigen Beobachtungen aus dem Wasserhorizont gar keine merkliche Flexion anzeigen,
\par\noindent\hspace*{\parindent}2) weil \textsc{Bessels} Declinationen der südlichen Sterne (Fundamentalsterne) sehr gut mit den meinigen übereinstimmen.

Es ist an \textls[120]{sich} nicht unmöglich, dass zahlreiche Beobachtungen eine nicht ganz unmerkliche Flexion geben u[nd] vielleicht meine Polhöhe um \(1''\) kleiner geben können. Allein \textls[120]{dann} würden \textls[120]{alle meine} Bestimmungen der Fundamentalsterne südlicher werden als die \textsc{Bessel}schen u[nd] ich habe durchaus keinen Grund, meine Bestimmungen für weniger genau zu halten als die \textsc{Bessel}schen.

Auf keinen Fall kann ich darin auch nur den kleinsten Grund zur Verminderung meiner Polhöhe finden, dass ihre Uebertragung auf München vermittelst der geodätischen Messungen \(1\overset{\prime\prime}{,}7\) mehr gibt als die dortigen Messungen. . . . . . .

Wenn man übrigens überlegt, was für eine ungeheure Arbeit erfordert wird, um eine Ungewissheit von \(1''\) auf eine Ungewissheit von \(\tfrac{1}{2}''\) zu reduciren, und zwar eine an sich durchaus geistlose Arbeit, so wird man zweifelhaft, ob der Zweck so viel werth ist wie die Mittel, und ob man es verantworten könne, einen grossen Theil der Kräfte eines Menschenlebens darauf zu wenden. . . .

\begin{center}\textsc{Gauss} an \textsc{Olbers}, 2. Februar 1824.\end{center}
\noindent\hspace*{\parindent}Nothwendig . . . . . muss ich heute noch einmal auf die Polhöhe meiner Sternwarte zurückkommen.
\clearpage\SourceLeaf{340}\HistoricalHead{335}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}
Ich habe Ihnen gestern geschrieben, dass ich, 1) \textls[120]{wenn mein Instrument keine Flexion hat}, von meiner Polhöhe \(51^0\,31'\,48\overset{\prime\prime}{,}7\) nichts ablassen kann, 2) dass ich das Dasein einer merklichen Biegung an sich gar nicht für unmöglich halte, da die sehr wenigen bisherigen Beobachtungen aus dem Wasserhorizont (die genau genommen eine \textls[120]{kleine} Biegung in dem Sinne, dass das Instrument die Z[enith]d[istanzen] zu klein angibt, wirklich andeuteten) lange nicht zureichen, dies zu entscheiden, 3) dass aber, wenn eine Biegung (in dem Sinne, wie ich gesagt habe, eine \textls[120]{negative} Biegung) Statt fände, sie die Uebereinstimmung meiner Declinationen der Fundamentalsterne mit den \textsc{Bessel}schen zerstören u[nd] meine südlicher geben würde, und dass ich aus \textls[120]{dieser} Ursache bisher immer geglaubt habe, die Biegung könne nicht merklich sein, da ich mir bewusst bin, meine eignen Beobachtungen mit Sorgfalt u[nd] schöner Uebereinstimmung unter sich gemacht zu haben.

Sie sehen, die Eine Hälfte meines Arguments beruht gerade auf dem Vertrauen selbst, was ich zu \textsc{Bessels} Bestimmungen habe.

Allein heute gestaltet sich die Sache ganz anders.

Meine Declinationen der Fundamentalsterne stimmten mit den \textsc{Bessel}schen sehr schön überein, ohne einen Ausschlag nach einer Seite zu zeigen, nach dem Verzeichniss der Declinationen, welches \textsc{Bessel} mir, vor 3 Jahren etwa, in einem Briefe[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In dem Briefe vom 19. April 1821, S. 333.]}\endgroup]\ schickte. \textls[120]{Dies} habe ich immer im Gedächtnisse gehabt und gar nicht daran gedacht, es mit dem später gedruckten zu vergleichen. Der 7. Band von \textsc{Bessels} Beob[achtungen] war sogar bisher noch nicht gebunden, da ich mich begnügt hatte, die Einleitung im allgemeinen zu durchlaufen, ohne die Zahlen mit den Briefen zu vergleichen.

Allein heute bekomme ich diesen Band vom Buchbinder zurück u[nd] sehe, dass diese Declinationen alle \textls[120]{ganz anders} sind als die im Briefe. Jetzt sind von 35 Fundamentalsternen (\(\alpha^2\) Capricorni habe ich gar nicht beobachtet) 34 bei mir nördlicher und nur einer, \(\alpha'\) Capricorni, den ich aber nur Einmal beobachtet habe, \(0\overset{\prime\prime}{,}16\) südlicher.

Mein Argument fällt also hienach ganz weg, und ich halte es nunmehro, \textls[120]{wieder im Vertrauen auf \textsc{Bessels} Bestimmungen}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Denn meine durch Flexion nicht verbesserten Declinationen weichen von den \textsc{Bessel}schen in demselben Sinn ab, obwohl nicht so viel, wie die \textls[120]{aller andern} Astronomen \textsc{Piazzi}, \textsc{Brinkley}, \textsc{Oriani} u[nd] \textsc{Pond}.}\endgroup\ für \textls[120]{höchst}
\clearpage\SourceLeaf{341}\HistoricalHead{336}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\noindent\textls[120]{wahrscheinlich}, dass alle meine Zenithdistanzen zu klein sind und die Polhöhe zu gross.

Auch meine Circumpolarsterne, die alle ganz unabhängig von der Polhöhe durch obere und untere Culmination bestimmt sind, stimmen damit überein. Ich habe 1820 37 solcher Polarabstände bestimmt; unter diesen sind 17, die \textsc{Bessel} auch hat, und unter diesen sind 14, wobei meine Polardistanz kleiner ist als bei \textsc{Bessel}, wie eine negative Flexion meines Instruments es hervorbringen müsste; die drei, wobei meine Polardistanz \textls[120]{grösser} ist, sind
\begin{center}\begin{tabular}{@{}lr@{}}
Nordstern & \(+0\overset{\prime\prime}{,}16\)\\
\(\zeta\) Ursae min. & \(+0{,}95\)\\
\(\beta\) Ursae min. & \(+0{,}64\)
\end{tabular}\end{center}
\noindent alle dem Pol noch näher, wo also die Flexion jene Wirkung noch nicht so entschieden zeigen kann. Beim Nordstern ist ohnehin der Unterschied fast 0, und von \(\zeta\) Ursae min. habe ich nur 2 Beob[achtungen] (bei \(\beta\) das Gewicht von \(12{,}6\) Beob[achtungen]).

Ich werde einstweilen aus der Vergleichung mit \textsc{Bessels} Bestimmung die Flexion abzuleiten suchen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. Notiz 5 und den Brief an \textsc{Bessel} vom 14. März 1824, S. 338.]}\endgroup], bis sich Zeit u[nd] Gelegenheit findet, sie direct selbst zu bestimmen.

Wenn ich die Declinationen der von mir im Aug[ust] 1820 beob[achteten] Zenithalsterne von \textsc{Bessel} entlehnen wollte, so würden diese Sterne folgendes Resultat meiner Polhöhe geben:
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lr@{\hspace{15pt}}lr@{}}
\(\eta\) Cephei & \(51^0\,31'\,46\overset{\prime\prime}{,}82\) & P[\textsc{iazzi}] XX. 391 & \(51^0\,31'\,46\overset{\prime\prime}{,}73\)\\
P[\textsc{iazzi}] XX. 222 & \(47{,}56\) & 51 Drac[onis] & \(46{,}76\)\\
47 Drac[onis] & \(47{,}52\) & \(\kappa\) Cygni & \(46{,}82\)\\
Ceph[ei] 2 Hev. & \(47{,}65\) & P[\textsc{iazzi}] XXI. 32 & \(46{,}54\)\\
48 Drac[onis] & \(46{,}72\) & 20 Cygni & \(46{,}32\)\\
53 Dracon[is] & \(46{,}94\) & \(\iota\) Cygni & \(46{,}36\)\\
33 Cygni & \(46{,}60\) & \(c'\) Cygni pr[aec]. & \(47{,}01\)\\
49 Dracon[is] & \(46{,}77\) & \(\prime\prime\)\quad sequ. & \(46{,}70\)\\
46 Dracon[is] & \(47{,}46\) & \(\theta\) Cygni & \(46{,}17\)\\
 & & \(\omega'\) Cygni & \(47{,}53\)\\\hline
\multicolumn{3}{@{}l}{Mittel ohne Rücksicht auf Anz[ahl] d[er] B[eobachtungen]} & \(51^0\,31'\,46\overset{\prime\prime}{,}84\)
\end{tabular}\endgroup\end{center}
\clearpage\SourceLeaf{342}\HistoricalHead{337}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}\HistoricalFoot{XI1.}{43}
Wären \textsc{Bessels} Declinationen absolut genau, wofür natürlich diese schöne Uebereinstimmung an sich \textls[120]{gar nichts} beweisen kann, so würde der »\textls[120]{mittlere}« Fehler, welcher in diesem Endresultat zu befürchten ist, \(=0\overset{\prime\prime}{,}104\), oder der sogenannte wahrscheinliche Fehler \(=0\overset{\prime\prime}{,}07\) sein.

Die Münchener Polhöhe würde also ganz übereinstimmen. Ich wiederhole aber, dass ich \textls[120]{darin} durchaus \textls[120]{gar keinen} Grund für die absolute Richtigkeit finden kann. . . . . . .

\begin{center}\textsc{Gauss} an \textsc{Olbers}, 28. Februar 1824[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. Notiz 5, S. 348.]}\endgroup].\end{center}
\noindent\hspace*{\parindent}. . . . . . Wenn ich annehme, dass \textsc{Bessels} Bestimmung der Flexion des Fernrohrs seines Meridiankreises richtig ist, so wird die Flexion des Fernrohrs an dem meinigen aus der Vergleichung von 34 Fundamentalsternen, 1820 beobachtet,
\[
=1\overset{\prime\prime}{,}51\sin z,
\]
\noindent welche Grösse zu der beobachteten Zenithdistanz addirt werden muss. Für die Polhöhe finde ich dann aus sämmtlichen Circumpolarstern-Beobachtungen von 1820
\[
51^0\,31'\,47\overset{\prime\prime}{,}92\quad\text{oder}\quad51^0\,31'\,48\overset{\prime\prime}{,}03,
\]
\noindent je nachdem die Zahl der Beobachtungen in jeder Periode berücksichtigt oder nicht berücksichtigt wird. Ich nehme daher einstweilen \(51^0\,31'\,48\overset{\prime\prime}{,}0\) an, bis ich eine ganz selbstständige Bestimmung der Flexion machen kann. Man darf an diesem Resultate nichts erhebliches ändern, ohne die Uebereinstimmung der \textsc{Bessel}schen Beobachtungen mit den meinigen, 1820, zu vernichten. Da der \textsc{Repsold}sche Kreis jetzt doch nicht aufgestellt ist und auch wohl sobald nicht wieder aufgestellt werden kann, da der Zenithsector an diesem Platze steht, so lasse ich jetzt eine Einrichtung machen, um die zu jenem Kreise gehörenden schönen Mikroskope zur Prüfung der Theilung des \textsc{Reichenbach}schen Kreises zu verwenden. Inzwischen wird nun wohl vor künftigem Winter an den Gebrauch nicht zu denken sein. . . . . . .
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{343}\HistoricalHead{338}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}\textsc{Gauss} an \textsc{Bessel}, 14. März 1824.\end{center}
\noindent\hspace*{\parindent}. . . . . . Die Polhöhe der hiesigen Sternwarte hatte ich bisher \(=51^0\,31'\,48\overset{\prime\prime}{,}7\) gesetzt. Diese Zahl gründet sich auf das Ensemble aller sehr zahlreichen schön harmonirenden Beobachtungen der Circumpolarsterne von 1820, indem ich dabei die Flexion des Fernrohrs \(=0\) setzte. Zu dieser Voraussetzung, die übrigens nur provisorisch gelten sollte, wurde ich veranlasst

1) durch die wenigen Reflexionsbeobachtungen, die nur eine ganz unbedeutende Flexion anzeigten, noch mehr aber

2) durch die schöne Uebereinstimmung meiner Declinationen der Fundamentalsterne mit den Ihrigen \textls[120]{so wie Sie sie mir früher in einem Briefe}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vom 19. April 1821, S. 333.]}\endgroup] \textls[120]{mitgetheilt hatten}.

Ich hatte später gar nicht beachtet, dass Ihre gedruckten Declinationen davon bedeutend differiren und alle südlicher sind als die meinigen.

Kürzlich habe ich nun in Ermanglung hinlänglicher directer Bestimmungen der Flexion diese aus der Vergleichung meiner Declinationen mit den Ihrigen abzuleiten gesucht[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Vgl. Notiz 5, S. 348.]}\endgroup]. Meine Polhöhe aus allen Circumpolarsternbeobachtungen ist
\[
51^0\,31'\,48\overset{\prime\prime}{,}78-0\overset{\prime\prime}{,}570f
\]
\noindent oder
\[
51\quad31\quad48{,}89-0{,}569f
\]
\noindent je nachdem ich auf die Anzahl der Messungen in jeder Umlegungsperiode Rücksicht nehme oder nicht. \(f\) bedeutet den Flexionscoeffizienten, so dass die wahre Z[enith]d[istanz]
\[
=z\,\text{obs.}+f\sin z
\]
\noindent [ist.] Der Theil, der von \(\cos z\) abhängt, falls er überhaupt vorhanden ist, verschwindet so gut wie ganz durch die Verbindung der Beob[achtungen] in beiden Lagen des Kreises.

Aus der Vergleichung von 33 Fundamentalsternen nach Ihrer und meiner Bestimmung folgt
\[
f=+1\overset{\prime\prime}{,}51
\]
\noindent und damit die Polhöhe
\[
51^0\,31'\,47\overset{\prime\prime}{,}92\quad\text{oder}\quad51^0\,31'\,48\overset{\prime\prime}{,}03.
\]
\clearpage\SourceLeaf{344}\HistoricalHead{339}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}\HistoricalFoot{}{43*}
Die Declinationen von Ihnen u[nd] mir stimmen dann vortrefflich. Auch die Declinationen der Circumpolarsterne harmoniren dann sehr gut.

\textsc{Schumacher} schreibt mir, dass Sie aus Ihren Beobachtungen der Z[enithal-]sterne vom Jan[uar]---Febr[uar] dieses Jahres verbunden mit der Polhöhe von Königsberg, und mit meinen Beob[achtungen] derselben Sterne verglichen, die Polhöhe von Göttingen noch mehr als \(2''\) kleiner gefunden hätten. Das ist mir unbegreiflich. Es ist entschieden, dass die Polhöhe \(51^0\,31'\,46''\) mit den Beobachtungen von 1820 durchaus unverträglich ist, wenn nicht ganz enorme Unterschiede zwischen den Declinationen der Fundamentalsterne hervorgehen sollen. Ich möchte Sie übrigens bitten, \textls[120]{für den Zweck der Bestimmung der Amplitudo} zwischen Göttingen u[nd] Königsberg auch Ihre dazu gemachten Beobachtungen bloss auf das Zenith zu beziehen und alle Einmischung des Platzes des Pols dabei auszuschliessen.

In Rücksicht auf die Flexion ist mir noch mehreres vorgekommen, was eine gründliche Beachtung zu erfordern scheint, wozu ich aber, wenn überhaupt, schwerlich vor nächstem Winter werde kommen können. Ich werde dann vor allen Dingen die Theilung sorgfältig durchprüfen.

\begin{center}\textsc{Bessel} an \textsc{Olbers}, 25. März 1824.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . Dass der Zweifel über \textsc{Schumachers} Polhöhe jetzt gänzlich gehoben ist, werden Sie wissen. Meine Beobachtungen im Januar geben
\[
\begin{array}{llll}
\text{Göttingen} & 54^0\,42'\,50\overset{\prime\prime}{,}4 & -3^0\,11'\,4\overset{\prime\prime}{,}19 & =51^0\,31'\,46\overset{\prime\prime}{,}21\\
\text{Altona} & \qquad\text{»} & -1\ \ 10\ \ 5,48 & =53\ \ 32\ \ 44,92.
\end{array}
\]
Die früheren gemeinschaftlichen Beobachtungen mit \textsc{Gauss} gaben für Göttingen \(46\overset{\prime\prime}{,}88\). Wenn dagegen \textsc{Gauss} seine Beobachtungen von 1820 mit derjenigen Biegung reducirt, welche er aus der Vergleichung meiner Declinationen gefunden hat, so findet er \(48''\) etwa, so dass noch ein Unterschied übrig bleibt, welcher bis jetzt unerklärlich ist und vermuthlich daher rührt, dass die Biegung nicht ganz regelmässig dem Gesetze folgt, welchem sie folgen müsste, wenn sie von der Beschaffenheit wäre, dass sie überall durch unveränderliche Gegengewichte aufgehoben werden könnte. . . . . . .\}
\clearpage\SourceLeaf{345}\HistoricalHead{340}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}\textsc{Gauss} an \textsc{Olbers}, 3. Mai 1824.\end{center}
\noindent\hspace*{\parindent}. . . . . . Das eine Zeitlang anhaltende schöne Wetter hat mich zu Beobachtungen des Nordsterns in beiden Culminationen und sowohl direct als im \(\nabla\)-Horizont[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\(\nabla=\) Wasser.]}\endgroup] angereizt. Diese Beobachtungen sind schon ziemlich zahlreich. Gestern stand das Resultat so
\begin{center}
\begin{tabular}{@{}cccccrcrc@{}}
Polhöhe & aus & der & obern & Culmination & \(51^0\,31'\,47\overset{\prime\prime}{,}812\), & Gewicht & 30,1 & Beob.\\
» & » & » & untern & » & \(51\phantom{^0}\,31\phantom{'}\,47{,}465\), & » & 27,4 & »\\
\hline
\multicolumn{5}{r}{Polhöhe} & \(51^0\,31'\,47\overset{\prime\prime}{,}638\), & Gewicht & 57,4 & Beob.
\end{tabular}
\end{center}
Correction der Decl. in \textsc{Sch[umachers]} H[ülfs-]T[afeln] \(=-0\overset{\prime\prime}{,}173\), Gewicht dito.

Diese Messungen sind aber alle in Einer Lage des Kreises gemacht, und involviren daher (ausser den Theilungsfehlern) noch den Einfluss von \(y\), wenn man annimmt, dass die Correction der Zenithd[istanz] \(z\) wegen der Flexion die Form hat
\[
x\sin z+y\cos z.
\]
Inzwischen kann der Natur der Sache nach dies \(y\), wenn überhaupt etwas, doch nur eine sehr kleine Grösse sein. Sie zu eliminiren, habe ich den Kreis gestern umgelegt; es ist nun aber schlechtes Wetter eingetreten. --- Wie die Resultate einzeln harmoniren, zeigt folgendes Tableau:

Polhöhe aus der obern Culmination:
\begin{center}
\(\left.\begin{array}{@{}lrrlr@{}}
\text{April} & 20. & 51^0\,31'\,47\overset{\prime\prime}{,}265, & \quad\text{Gewicht} & 2{,}66\\
 & 21. & 47{,}925\phantom{,} & & 6{,}86\\
 & 27. & 47{,}765\phantom{,} & & 6{,}86\\
 & 28. & 47{,}688\phantom{,} & & 6{,}86\\
\text{Mai} & 1. & 48{,}173\phantom{,} & & 6{,}86
\end{array}\right\}\)\ \begin{tabular}{@{}l@{}}Correction wegen des\\ Standes des Wasser-\\ gefässes \(-0\overset{\prime\prime}{,}021\).\end{tabular}
\end{center}
Aus der untern Culmination:
\begin{center}
\(\left.\begin{array}{@{}lrrlr@{}}
\text{April} & 21. & 51^0\,31'\,47\overset{\prime\prime}{,}185, & \quad\text{Gewicht} & 6{,}86\\
 & 25. & 47{,}335\phantom{,} & & 6{,}86\\
 & 29. & 47{,}942\phantom{,} & & 6{,}86\\
\text{Mai} & 1. & 47{,}494\phantom{,} & & 6{,}86
\end{array}\right\}\)\ \begin{tabular}{@{}l@{}}Correction wegen des\\ Standes des Wasser-\\ gefässes \(-0\overset{\prime\prime}{,}024\).\end{tabular}
\end{center}
\clearpage\SourceLeaf{346}\HistoricalHead{341}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}
Nach den Principien meiner \textit{Theor}[\textit{ia}] \textit{C}[\textit{ombinationis}] \textit{E}[\textit{rrorum}] fände sich der m[ittlere] F[ehler] einer Beobachtung hieraus \(=0\overset{\prime\prime}{,}764\), und der m[ittlere] Fehler der Polhöhe (die Theilungsfehler und das \(y\) noch bei Seite gesetzt)
\[
=0\overset{\prime\prime}{,}101,
\]
\noindent oder wahrscheinl[icher] F[ehler]
\[
=0\overset{\prime\prime}{,}068.
\]
Inzwischen sind diese Beobachtungen zur Ausmittlung des m[ittlern] Fehlers Einer Beobachtung noch nicht zahlreich genug. Zur Prüfung der Theilung habe ich einen Apparat anfertigen lassen, den ich nun aber vor nächstem Herbst nicht werde brauchen können.

\begin{center}\textsc{Bessel} an \textsc{Gauss}, 14. Juni 1824.\end{center}
\{. . . . . . Es ist mir, gleich nachdem ich meine erste Mittheilung an \textsc{Schumacher} gesandt hatte, selbst aufgefallen, dass es besser sein würde, die Zenithalsterne unabhängig vom Orte des Pols zu reduciren; was ich auf diese Weise gefunden habe, schickte ich mit der nächsten Post nach, und Sie werden es längst kennen. Woher die Differenz von \(1\overset{\prime\prime}{,}8\) kommt, mag der Himmel wissen. Ihre älteren Beobachtungen (der Lauenburger Sterne) geben zwar nur \(1\overset{\prime\prime}{,}1\), allein auch dieses ist zu viel. Sollte wohl das Gesetz, dass die Flexion sich nach dem Sinus der Z[enith]d[istanz] richtet, unrichtig sein? --- möglich ist dieses gewiss, allein welche neue Schwierigkeit bietet sich dann dar! --- Wenn Sie wieder in Göttingen sein werden, so bin ich zu neuen corresp[ondirenden] Beob[achtungen] gern erbötig. . . . . . .\}

\begin{center}\textsc{Gauss} an \textsc{Bessel}, 2. Juli 1828.\end{center}
Für die Bestimmung der absoluten Polhöhe habe ich in diesem Frühjahr eine neue Reihe von Polarsternbeobachtungen gemacht, zahlreicher wie die frühern, Ablesungen mit den Mikroskopen u[nd] alle 136 Beobachtungen sich nur auf 4 verschiedne Theilstrichpaare beziehend. Die Uebereinstimmung der Beobachtungen unter sich ist ungemein befriedigend; das Endresultat wird, ohne die Theilungsfehler zu berücksichtigen, \textls[120]{etwas} (einige Zehntel der Secunde)
\clearpage\SourceLeaf{347}\HistoricalHead{342}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\quad BRIEFWECHSEL UND NACHLASS.}
\tolerance=9999\emergencystretch=6em
\noindent kleiner als das in der \textls[120]{angezeigten} \penalty0 \textls[120]{Abhandlung}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Bestimmung des Breitenunterschiedes zwischen den Sternwarten von Göttingen und Altona}, Werke IX, S. 1.]}\endgroup], u[nd] wenn man die Theilungsfehler nach der daselbst mitgetheilten Formel berechnet, einige Zehntel grösser. In diesem Augenblick ist der Kreis einer Reparatur in dem Saale wegen abgenommen; wenn er wieder aufgestellt sein wird, werde ich die individuellen Fehler jener 4 Diameter aufs sorgfältigste prüfen, eben so wie die Werthe der Gewinde der Mikroskopschrauben, um so die hiesige Polhöhe als definitiv festzusetzen und diese Arbeit ganz zum Abschluss zu bringen.

Die Biegung des Fernrohrs in der Verticalstellung ergibt sich wieder mit demselben Zeichen wie in der Schrift[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup] und auch der Grösse nach wenig davon verschieden; der wahrscheinliche darin noch befindliche Fehler ist viel kleiner als der gefundene Fehler selbst, und da diese Bestimmung von den Theilungsfehlern unabhängig ist, so sehe ich dies Resultat als reell an. . . . .

\bigskip
\begin{center}\rule{0.8\linewidth}{0.4pt}\\[2pt]{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, zweiter Band, Altona 1830.]}\\[-4pt]\rule{0.8\linewidth}{0.4pt}\end{center}

\begin{center}\textsc{Gauss} an \textsc{Schumacher} [Göttingen, im Juli 1827].\end{center}
\noindent\rlap{\raisebox{-2.0cm}[0pt][0pt]{\GaussFigure{o-044}{\begin{tikzpicture}[x=0.65cm,y=0.65cm,line width=0.6pt]
\begin{scope}
\clip (2.10,1.63) -- (5.60,1.60) -- (6.25,1.32) -- (6.25,0.88) -- (1.43,0.92) -- (1.43,1.35) -- cycle;
\foreach \i in {0,0.09,...,6.5} {\draw[line width=0.3pt] (1.0+\i,0.6) -- ++(1.3,1.3);}
\end{scope}
\draw (2.10,1.63) -- (5.60,1.60);
\draw (2.35,2.35) -- (0.57,2.35) -- (0.57,0.38) -- (7.12,0.38) -- (7.12,2.32) -- (5.32,2.32) -- (5.32,1.85) -- (6.25,1.32) -- (6.25,0.88) -- (1.43,0.92) -- (1.43,1.35) -- (2.35,1.85) -- cycle;
\draw (2.63,0.38) -- (2.85,0.05) -- (4.80,0.03) -- (5.00,0.38);
\end{tikzpicture}}}}\parshape 7 0pt \linewidth 0.34\linewidth 0.66\linewidth 0.34\linewidth 0.66\linewidth 0.34\linewidth 0.66\linewidth 0.34\linewidth 0.66\linewidth 0.34\linewidth 0.66\linewidth 0pt \linewidth\hspace*{\parindent}. . . . . habe ich mir ein neues Gefäss für das Quecksilber zu den Nadirbeobachtungen drehen lassen von dieser Form, worin die ganze Quecksilberoberfläche bewunderungswürdig plan bleibt; das Bild des Fadennetzes ist darin bedeutend heller und schöner als im vorigen. . . . . . . .

\bigskip
\begin{center}\rule{0.25\linewidth}{0.4pt}\end{center}
\tolerance=1000\emergencystretch=3em
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{348}\NoSourceHead
\begin{center}
{\LARGE\bfseries\textls[200]{NACHLASS.}}

\medskip
{\large [I.]}

\smallskip
{\large\bfseries RESULTATE DER BEOBACHTUNGEN AM REICHENBACHSCHEN\\ KREISE FÜR DIE EINZELNEN STERNE.}

\medskip
\rule{.7\textwidth}{.4pt}\\[2pt]
{\small [Zusammengestellt aus dem Beobachtungsbuche Pe (27) und einem einzelnen Zettel.]}\\[-2pt]
\rule{.7\textwidth}{.4pt}

\bigskip
{\large [1.]}

\smallskip
{\large [Declinationen von Circumpolarsternen für das mittlere Aequinoctium 1820,0; \SourceUncertain{Gesamtresulta}{the end of the line lies beyond the right edge of the scan}}
\end{center}

\noindent\resizebox{\textwidth}{!}{%
\begin{tabular}{l|rrr|r|c|c|c|c|c|c|c|c|c|l}
\hline\hline
 & \multicolumn{3}{c|}{\shortstack{\textsc{Gauss}\\1820}} & [\(p\)] & [\(E\)] & \shortstack{\textsc{Gauss}[*)]\\1819} & \shortstack{\textsc{Littrow}\\1817} & \shortstack{\textsc{Bessel}\\1815} & \shortstack{\textsc{Pond}\\1813} & \shortstack{\textsc{Oriani}\\1811} & \shortstack{v. \textsc{Zach}\\1810} & \shortstack{\textsc{Piazzi}\\1800} & \shortstack{\textsc{Bradley}\\1755} & \shortstack{\SourceUncertain{m[ot}{cut off at the right edge of the scan}\\pr[opr.\\\SourceUncertain{a[nnu}{cut off at the right edge of the scan}}\\
\hline
Nordstern & \(88^0\) & \(20'\) & 54,11 & 44,1 & [?] & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
\(\delta\) Ursae minoris & 86 & 34 & 42,96 & 4,7 & [233] & --- & --- & --- & --- & --- & --- & \(40\overset{\prime\prime}{,}77\) & \(40\overset{\prime\prime}{,}45\) & \(+\)\,\SourceUncertain{\(0\overset{\prime\prime}{,}\)}{the digits are cut off at the right edge of the scan}\\
\(\omega\) Cephei & 85 & 17 & 10,07 & 2,0 & [106] & \(8\overset{\prime\prime}{,}29\) & --- & \(9\overset{\prime\prime}{,}80\) & --- & --- & --- & 5,76 & 8,27 & ---\\
\(\varepsilon\) Ursae minoris & 82 & 18 & 59,06 & 6,0 & [193] & --- & --- & --- & --- & --- & --- & 61,50 & 59,97 & ---\\
1 Draconis Hev. & 82 & 6 & [22,73] & [8,0] & [?] & --- & --- & --- & --- & --- & --- & 24,20 & --- & ---\\[4pt]
\(\zeta\) Ursae minoris & 78 & 20 & 33,98 & 2,0 & [196] & --- & --- & --- & --- & --- & --- & 34,23 & 35,40 & ---\\
\(\gamma\) Cephei & 76 & 37 & [42,56] & 12,0 & [112] & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
\end{tabular}}

\noindent\rule{.25\textwidth}{.4pt}

\hspace*{3em}[*) Beobachtet mit dem \textsc{Repsold}schen Meridiankreise.]\hfill[**) 1817.]\hfill[***) 1820 ?]\hfill[\dag) 1813.]

\hspace*{3em}[\(p=\) Gewicht, \(E=\) Epoche.]
\clearpage\SourceLeaf{349}\HistoricalHead{344}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. NACHLASS.}
\begin{center}[2.]\end{center}
\begin{center}{\large[Beobachtungen der Circumpolarsterne in beiden Culminationen;}\end{center}
\begin{center}\resizebox{\textwidth}{!}{\begin{tabular}{@{}l|rrl|r|r|c|r|r|r|c|r|r|r|c@{}}
\hline\hline
 & \multicolumn{6}{c|}{I. Periode} & \multicolumn{4}{c|}{II. Periode} & \multicolumn{4}{c}{III. Periode}\\
 & \multicolumn{3}{c|}{[$\delta$ (1820,0)]} & [$P$] & [$p$] & [$E$] & [$\delta$] & [$P$] & [$p$] & [$E$] & [$\delta$] & [$P$] & [$p$] & [$E$]\\
\hline\hline
 & & & & $321^0\,29'$ & & & & $38^0\,25'$ & & & & $321^0\,29'$ & & \\
Nordstern & \multicolumn{3}{l|}{B[essel]$-0\overset{\prime\prime}{,}25$} & $32\overset{\prime\prime}{,}87$ & 3,2 & [?] & B$-0\overset{\prime\prime}{,}89$ & $52\overset{\prime\prime}{,}89$ & 12,9 & [?] & B$-0\overset{\prime\prime}{,}33$ & $30\overset{\prime\prime}{,}92$ & 21,8 & [?]\\
$\delta$ Ursae minoris & $86^0$ & $34'$ & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
$\omega$ Cephei & 85 & 17 & --- & --- & --- & --- & --- & --- & --- & --- & $10\overset{\prime\prime}{,}07$ & 29,60 & 2,0 & [106]\\
$\varepsilon$ Ursae minoris & 82 & 18 & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
1 Draconis Hev. & 82 & 6 & $22\overset{\prime\prime}{,}43$ & 32,00 & 4,0 & [75] & --- & --- & --- & --- & --- & --- & --- & ---\\
\end{tabular}}\end{center}
\vfill
\noindent\rule{0.25\textwidth}{0.4pt}\par\smallskip
{\small\hspace*{\parindent}[$P$ = Ort des Pols, entsprechend dem Indexfehler.]}
\clearpage\SourceLeaf{350}\HistoricalHead{345}{R}{RESULTATE DER BEOBACHTUNGEN AM REICHENBACHSCHEN KREISE.}\HistoricalFoot{XI1.}{44}
\begin{center}{\large [2.]}\\[4pt]{\Large Declinationen und Ort des Pols in den einzelnen Perioden\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die schräg gedruckten Zahlen sind wegen kleinerer Rechenfehler verbessert.]}\endgroup.]}\end{center}
\begingroup\scriptsize\def\TV{\hspace{\tabcolsep}\vrule width 1pt\hspace{\tabcolsep}}
\noindent\resizebox{\textwidth}{!}{%
\begin{tabular}{c|c|c|c@{\TV}c|c|c|c@{\TV}c|c|c|c@{\TV}c|c|c|c}
\hline\hline
\multicolumn{4}{c@{\TV}}{IV. [Periode]} & \multicolumn{4}{c@{\TV}}{V. [Periode]} & \multicolumn{4}{c@{\TV}}{VI. [Periode]} & \multicolumn{4}{c}{VII. [Periode]}\\
{}[$\delta$] & [$P$] & [$p$] & [$E$] & [$\delta$] & [$P$] & [$p$] & [$E$] & [$\delta$] & [$P$] & [$p$] & [$E$] & [$\delta$] & [$P$] & [$p$] & [$E$]\\
\hline\hline
 & $38^0\,25'$ & & & & $321^0\,29'$ & & & & $38^0\,25'$ & & $\cdot$ & & $321^0\,29'$ & & \\
$\mathrm{B}-0\overset{\prime\prime}{,}37$ & $53\overset{\prime\prime}{,}53$ & 6,2 & [?] & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
--- & --- & --- & --- & $44\overset{\prime\prime}{,}41$ & $30\overset{\prime\prime}{,}64$ & 2,0 & [222] & --- & --- & --- & --- & $41\overset{\prime\prime}{,}87$ & $32\overset{\prime\prime}{,}95$ & 2,7 & [241]\\
--- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
$59\overset{\prime\prime}{,}78$ & \textit{53,97} & 2,0 & [154] & 58,71 & 31,41 & 4,0 & [212] & --- & --- & --- & --- & --- & --- & --- & ---\\
--- & --- & --- & --- & 21,82 & 31,70 & 2,0 & [?] & --- & --- & --- & --- & 24,24 & 31,69 & 2,0 & [?]\\
\end{tabular}}
\endgroup
\clearpage\SourceLeaf{351}\HistoricalHead{346}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. NACHLASS.}
\begin{center}[3.]\end{center}

\begin{center}{\large [Declinationen der Hauptsterne für das mittlere Aequinoctium 1820,0; Gesamtresultat.]}\end{center}

\begin{center}
\resizebox{\textwidth}{!}{%
\begin{tabular}{l|rrr|r|r|c|c|c|c|c|c|c|r|c}
\hline\hline
 & \multicolumn{5}{c|}{\textsc{Gauss} 1820} & \textsc{Bessel} & \textsc{Pond} & \textsc{Bessel} & \textsc{Pond} & \textsc{Oriani} & \textsc{v.~Zach} & \textsc{Piazzi} & \multicolumn{1}{c|}{\textsc{Bradley}} & \shortstack{m[otus]\\pr[oprius]\\a[nnuus]} \\
 & \multicolumn{3}{c|}{$[\delta]$} & \multicolumn{1}{c|}{$[p]$} & \multicolumn{1}{c|}{$[E]$} & 1820 & 1820 & 1815 & 1813 & 1811 & 1810 & 1800 & \multicolumn{1}{c|}{1755} & \\
\hline\hline
Capella & $+45^0$ & $48'$ & $9\overset{\prime\prime}{,}48$ & 16,5 & 122 & $[9\overset{\prime\prime}{,}95]$ & $11\overset{\prime\prime}{,}51$ & $11\overset{\prime\prime}{,}67$ & $13\overset{\prime\prime}{,}36$ & $12\overset{\prime\prime}{,}86$ & --- & $16\overset{\prime\prime}{,}75$ & $36\overset{\prime\prime}{,}46$ & $-\,0\overset{\prime\prime}{,}415$ \\
$\alpha$ Cygni & 44 & 38 & 30,56 & 8,3 & 196 & [29,11] & 31,41 & 27,40 & --- & 29,41 & --- & 30,67 & 28,71 & $+$\,0,028 \\
$\alpha$ Lyrae & 38 & 37 & 19,52 & 6,1 & 203 & [18,78] & 20,55 & 15,81 & --- & 16,66 & --- & 14,01 & 0,07 & $+$\,0,299 \\
Castor & 32 & 16 & 21,95 & 12,2 & 119 & [22,60] & 23,69 & 19,45 & --- & --- & --- & 23,84 & 26,23 & $-$\,0,066 \\
Pollux & 28 & 27 & 6,25 & 13,8 & 123 & [7,07] & 7,55 & --- & --- & --- & --- & 7,47 & 10,16 & $-$\,0,060 \\[1.5ex]
$\beta$ Tauri & 28 & 26 & 41,42 & 12,3 & 110 & [42,24] & 43,11 & --- & --- & 43,98 & --- & 44,93 & 53,74 & $-$\,0,190 \\
\end{tabular}}
\end{center}

\vspace{2ex}\noindent\rule{.25\textwidth}{.4pt}

[\(p=\) Gewicht, \(E=\) Epoche.]
\clearpage\SourceLeaf{352}\NoSourceHead
\begin{center}[4.]\end{center}
\begin{center}\large [Declinationen der Hauptsterne, nach den einzelnen Perioden geordnet.]\end{center}
\begin{center}
\resizebox{\linewidth}{!}{%
\setlength{\tabcolsep}{3pt}%
\begin{tabular}{l|r@{\ }r@{\ }r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r}
\hline\hline
 & \multicolumn{3}{c|}{$\delta$ (1820,0)} & $A$ & $p$ & $E$ & \multicolumn{4}{c|}{I. Periode} & \multicolumn{4}{c|}{II. Periode} & \multicolumn{4}{c|}{III. Periode} & \multicolumn{4}{c|}{IV. Periode} & \multicolumn{4}{c|}{V. Periode} & \multicolumn{2}{l}{VI. P} \\
 & & & & & & & $\delta$ & $A$ & $p$ & $E$ & $\delta$ & $A$ & $p$ & $E$ & $\delta$ & $A$ & $p$ & $E$ & $\delta$ & $A$ & $p$ & $E$ & $\delta$ & $A$ & $p$ & $E$ & $\delta$ & $A$ \\
\hline\hline
 & & & & & & & & & & & & & & & & & & & & & & & & & & & & \\
Capella & $+45^0$ & $48'$ & $9\overset{\prime\prime}{,}34$ & 18 & 16,5 & 122 & $9\overset{\prime\prime}{,}22$ & 5 & 4,5 & 59 & $9\overset{\prime\prime}{,}62$ & 5 & 4,6 & 89 & $\SourceUncertain{9\overset{\prime\prime}{,}02}{9^{\prime\prime}\,02}$ & 2 & 2,0 & 106 & $\SourceUncertain{9\overset{\prime\prime}{,}37}{9^{\prime\prime}37}$ & 2 & 1,9 & 191 & $8\overset{\prime\prime}{,}83$ & 3 & 2,6 & 215 & $10\overset{\prime\prime}{,}32$ & 1 \\
$\alpha$ Cygni & 44 & 38 & 30,57 & 10 & 8,3 & 196 & --- & --- & --- & --- & 31,26 & 1 & 1,0 & 84 & 29,48 & 1 & 1,0 & 116 & --- & --- & --- & & 29,62 & 2 & 1,8 & 221 & 30,76 & 4 \\
$\alpha$ Lyrae & 38 & 37 & 19,68 & 7 & 6,1 & 203 & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & 19,29 & 3 & 2,7 & 193 & 19,98 & 4 & 3,4 & 210 & --- & --- \\
Castor & 32 & 16 & 21,93 & 13 & 12,2 & 119 & 20,50 & 1 & 1,0 & 52 & 21,63 & 5 & 4,6 & 91 & 22,28 & 6 & 5,6 & 118 & --- & --- & --- & --- & 22,83 & 1 & 1,0 & 221 & --- & --- \\
Pollux & 28 & 27 & 6,23 & 15 & 13,8 & 123 & --- & --- & --- & --- & 5,76 & 4 & 3,8 & 98 & 6,41 & 10 & 9,0 & 123 & --- & --- & --- & --- & 6,39 & 1 & 1,0 & 221 & --- & --- \\
\end{tabular}}
\end{center}

\hspace*{3em}[$A$ = Anzahl der Beobachtungstage.]
\clearpage\SourceLeaf{353}\HistoricalHead{348}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. NACHLASS.}
\begin{center}[5.]\\[.3ex]
{\large Correction wegen der Biegung.}\end{center}

Die Correction der abgelesenen Zenithdistanz \(z\) sei
\[
=x\sin\,(z+c)+y\cos\,(z+c).
\]
\noindent Die folgende Tafel gilt für östliche Lage des Kreises; bei westlicher ändert \(x\) in (1) und \(y\) in (2) das Zeichen.

\begin{center}[Tafel 1.]\end{center}
\begin{center}\small
\begin{tabular}{l|r@{\quad}r|r@{\quad}r}
\hline\hline
 & \multicolumn{2}{c|}{Corr. [des] Ort[s] des Pols (1)} & \multicolumn{2}{c}{Corr. d. Declination (2)}\\
\hline\hline
Nordstern & \(-0{,}622\,x\) & \(+0{,}783\,y\) & \(-0{,}023\,x\) & \(-0{,}018\,y\)\\
\(\delta\) Ursae [min.] & \(-0{,}621\,x\) & \(+0{,}782\,y\) & \(-0{,}047\,x\) & \(-0{,}037\,y\)\\
\(\omega\) Cephei & \(-0{,}620\,x\) & \(+0{,}780\,y\) & \(-0{,}064\,x\) & \(-0{,}051\,y\)\\
\(\varepsilon\) Ursae min. & \(-0{,}617\,x\) & \(+0{,}776\,y\) & \(-0{,}105\,x\) & \(-0{,}083\,y\)\\
1 Dracon. H. & \(-0{,}616\,x\) & \(+0{,}776\,y\) & \(-0{,}108\,x\) & \(-0{,}085\,y\)\\[1.5ex]
\(\zeta\) Ursae m[in ] & \(-0{,}609\,x\) & \(+0{,}767\,y\) & \(-0{,}158\,x\) & \(-\)\SourceUncertain{\(0{,}126\)}{\(\theta{,}126\)}\(\,y\)\\
\(\gamma\) Cephei & \(-0{,}605\,x\) & \(+0{,}762\,y\) & \(-0{,}181\,x\) & \(-0{,}144\,y\)\\
\end{tabular}
\end{center}
\clearpage\SourceLeaf{354}\HistoricalHead{349}{R}{RESULTATE DER BEOBACHTUNGEN AM REICHENBACHSCHEN KREISE.}
\noindent Also der Ort des Pols in den 7 Perioden[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Hier wurden kleinere Rechenfehler nicht verbessert; man vergleiche die Zahlen der Notiz 2., wo die verbesserten Zahlen angegeben sind.]}\endgroup]:

\begin{center}[Tafel 2.]\end{center}
\begin{center}\small
%
\end{tabular*}
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Die Bestimmung dieses Wertes geschieht im Folgenden; man sehe auch die Bemerkungen zur Berichtigung kleinerer Rechenfehler S.~356.]}\endgroup

\begin{center}Bedingungsgleichungen zur Bestimmung von \(x\) [ohne Berücksichtigung von \(y\),]\\ aus 33 Sternen[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Hier wurden kleinere Rechenfehler nicht verbessert; man sehe darüber die Bemerkungen S.~356].}\endgroup].\end{center}

\begin{center}[Tafel 3.]\end{center}
\begin{center}\small
\begin{tabular}{l|r|r@{\quad}l|r|r}
\hline\hline
 & \(p\) & \multicolumn{2}{c|}{[Bedingungsgleichungen]} & \(e\) [rror] & \(pee\)\\
\hline\hline
{[Capella]} & \(16{,}5\) & \(+\,0\overset{\prime\prime}{,}22\) & \(-\,0{,}672\,x\) & \(-\,0\overset{\prime\prime}{,}79\) & \(10{,}30\)\\
{[\(\alpha\) Cygni]} & \(8{,}3\) & \(+\,2{,}09\) & \(-\,0{,}686\,x\) & \(+\,1{,}05\) & \(9{,}15\)\\
{[\(\alpha\) Lyrae]} & \(6{,}1\) & \(+\,1{,}95\) & \(-\,0{,}788\,x\) & \(+\,0{,}76\) & \(3{,}52\)\\
{[Castor]} & \(12{,}1\) & \(+\,0{,}90\) & \(-\,0{,}900\,x\) & \(-\,0{,}46\) & \(2{,}58\)\\
{[Pollux]} & \(13{,}8\) & \(+\,0{,}70\) & \(-\,0{,}963\,x\) & \(-\,0{,}75\) & \(7{,}33\)\\[1.5ex]
{[\(\beta\) Tauri]} & \(12{,}3\) & \(+\,1{,}02\) & \(-\,0{,}964\,x\) & \(-\,0{,}44\) & \(2{,}38\)\\
{[\(\alpha\) Andromedae]} & \(4{,}7\) & \(+\,2{,}93\) & \(-\,0{,}973\,x\) & \(+\,1{,}46\) & \(10{,}02\)\\
{[\(\alpha\) Coronae]} & \(8{,}8\) & \(+\,2{,}20\) & \(-\,0{,}982\,x\) & \(-\,0{,}72\) & \(4{,}56\)\\
{[\(\alpha\) Arietis]} & \(7{,}7\) & \(+\,1{,}45\) & \(-\,1{,}057\,x\) & \(-\,0{,}15\) & \(0{,}17\)\\
{[Arcturus]} & \(10{,}2\) & \(+\,1{,}96\) & \(-\,1{,}091\,x\) & \(+\,0{,}31\) & \(0{,}98\)\\
 & & & & &
\end{tabular}
\end{center}
\clearpage\SourceLeaf{355}\HistoricalHead{350}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. NACHLASS.}
\begin{center}[Tafel 3. (Fortsetzung.)]\end{center}
\begin{center}
\small
\begin{tabular}{l|r|c|r|r}
\hline\hline
 & \(p\) & [Bedingungsgleichungen] & \(e\) [rror] & \(pee\) \\
\hline\hline
\noalign{\smallskip}
[\(\alpha\) Tauri] & 11,3 & \(+0\overset{\prime\prime}{,}86-1{,}150\,x\) & \(-0\overset{\prime\prime}{,}88\) & 8,75 \\
{}[\(\beta\) Leonis] & 9,2 & \(+1{,}49-1{,}159\,x\) & \(-0{,}25\) & 0,58 \\
{}[\(\alpha\) Herculis] & 4,6 & \(+3{,}04-1{,}166\,x\) & \(+1{,}28\) & 7,54 \\
{}[\(\alpha\) Pegasi] & 3,8 & \(+2{,}74-1{,}182\,x\) & \(+0{,}96\) & 3,50 \\
{}[\(\gamma\) Pegasi] & 4,7 & \(+3{,}08-1{,}181\,x\) & \(+1{,}30\) & 7,80 \\[1.5ex]
[Regulus] & 14,7 & \(+1{,}46-1{,}198\,x\) & \(-0{,}35\) & 1,80 \\
{}[\(\alpha\) Ophiuchi] & 7,7 & \(+2{,}64-1{,}192\,x\) & \(+0{,}84\) & 5,43 \\
{}[\(\gamma\) Aquilae] & 1,8 & \(+2{,}50-1{,}220\,x\) & \(+0{,}66\) & 0,78 \\
{}[\(\alpha\) Aquilae] & 9,2 & \(+2{,}69-1{,}251\,x\) & \(+0{,}80\) & 5,89 \\
{}[\(\alpha\) Orionis] & 10,5 & \(+1{,}60-1{,}269\,x\) & \(-0{,}31\) & 1,01 \\[1.5ex]
[\(\alpha\) Serpentis] & 11,6 & \(+2{,}68-1{,}271\,x\) & \(+0{,}76\) & 6,70 \\
{}[\(\beta\) Aquilae] & 3,5 & \(+3{,}62-1{,}283\,x\) & \(+1{,}68\) & 9,88 \\
{}[Procyon] & 16,0 & \(+2{,}34-1{,}289\,x\) & \(+0{,}39\) & 2,43 \\
{}[\(\alpha\) Ceti] & 4,7 & \(+1{,}41-1{,}321\,x\) & \(-0{,}58\) & 1,58 \\
{}[\(\beta\) Virginis] & 7,4 & \(+2{,}06-1{,}324\,x\) & \(+0{,}06\) & 0,03 \\[1.5ex]
[\(\alpha\) Aquarii] & 5,8 & \(+2{,}83-1{,}366\,x\) & \(+0{,}77\) & 3,44 \\
{}[\(\alpha\) Hydrae] & 9,4 & \(+1{,}97-1{,}436\,x\) & \(-0{,}20\) & 0,38 \\
{}[\(\beta\) Orionis] & 6,8 & \(+2{,}05-1{,}439\,x\) & \(-0{,}12\) & 0,10 \\
{}[Spica] & 11,6 & \(+1{,}83-1{,}453\,x\) & \(-0{,}36\) & 1,50 \\
{}[\(\alpha'\) Capricorni] & 0,9 & \(+4{,}51-1{,}484\,x\) & \(+2{,}27\) & 4,64 \\[1.5ex]
[\(\alpha'\) Librae] & 2,0 & \(-0{,}16-1{,}494\,x\) & \(-2{,}41\) & 11,62 \\
{}[\(\alpha^2\) Librae] & 6,3 & \(+2{,}72-1{,}487\,x\) & \(+0{,}48\) & 1,45 \\
{}[Sirius] & 23,1 & \(+2{,}05-1{,}496\,x\) & \(-0{,}21\) & 1,02 \\
\end{tabular}
\end{center}
Hieraus die Normalgleichung
\[
0=611{,}770-405{,}509\,x
\]
\[
x=+1\overset{\prime\prime}{,}51
\]
\[
\Sigma pee=138{,}84
\]
\[
\sqrt{\tfrac{\Sigma pee}{32}}=2\overset{\prime\prime}{,}083\quad\text{Error med[ius] obs[ervationis] sing[ulae].}
\]
\begin{center}\rule{4cm}{0.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{356}\NoSourceHead
\begin{center}
{\large [II.]}\par\medskip
{\large [ÜBER DIE KONSTANTEN\\
DES REICHENBACHSCHEN MERIDIANKREISES.]}\par\medskip
\rule{.8\textwidth}{.4pt}\par\smallskip
{\small [Aus dem Beobachtungsbuch Pe (24), betitelt:]\\
Beobachtungen am \textsc{Reichenbach}schen Meridiankreise [1846---1851].}\par\smallskip
\rule{.8\textwidth}{.4pt}
\end{center}

Für die Abstände der Fäden vom mittelsten sind aus 19 Durchgängen des Nordsterns 1846 März 7.---Jun. 18. folgende Werthe gefunden (in Zeitsecunden):

\noindent\begin{minipage}[t]{.44\textwidth}
\begin{tabular}[t]{@{}l@{\ }c@{\quad}l@{\quad}r@{}}
17 & [Durchgänge] & I & \(41\overset{\prime\prime}{,}41023\)\\
19 & » & II & \(28{,}28178\)\\
19 & » & III & \(13{,}91125\)\\
17 & » & V & \(14{,}30670\)\\
17 & » & VI & \(29{,}05091\)\\
17 & » & VII & \(41{,}65672\)
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.54\textwidth}
\setlength{\parindent}{1.2em}\indent Die Fäden sind hier in der Ordnung gezählt, wie die Antritte in der obern Culmination erfolgen, wenn der Kreis in West ist (gegenwärtige Lage des Instruments). Eintrittspunkt und Austrittspunkt haben so die Entfernung; \ \(58\overset{\prime\prime}{,}761\); \ \(58\overset{\prime\prime}{,}325\).
\end{minipage}

Die einzelnen Resultate stehen in dem Notizenbuche in 4\textsuperscript{to} »N«, Resultate der Beobachtungen am \textsc{Reichenbach}schen Kreise S. 38\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Im Nachlass als Beobachtungsbuch Pe (27) bezeichnet, aus dem die Notizen unter I. entnommen sind.]}\endgroup].

Der Abstand der horizontalen Fäden von einander, am Platze des Fadens IV ist durch Operationen von 1846 Jun. 5., die im kleinen blauen Buche[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Im Nachlass als Handbuch Ba (15) bezeichnet.]}\endgroup{} Seite 229] stehen, und durch andere vermittelst einer Latte, auf der horizontale Linien im Lichten \(11^{\mathrm{mm}}\) von einander entfernt und \(1^{\mathrm{mm}}65\) dick, am 15. Junius 1846 im Mittel gefunden

\noindent\begin{minipage}[t]{.56\textwidth}
\begin{center}\(=10\overset{\prime\prime}{,}3\) im Lichten.\end{center}
\noindent Die Dicke der Fäden wird angenommen zu
\begin{center}\(1\overset{\prime\prime}{,}8\).\end{center}
\end{minipage}\hfill
\begin{minipage}[t]{.40\textwidth}
\vspace{\abovedisplayskip}
\setlength{\parindent}{1.2em}\indent Aus den Nadirbestimmungen (bis 1848 Mai 11.) folgt Distanz der Fäden von Mitte zu Mitte \(11\overset{\prime\prime}{,}56\).
\end{minipage}
\clearpage\SourceLeaf{357}\HistoricalHead{352}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\quad NACHLASS.}
An der Axenlibelle entspricht Einem Scalentheile die Neigung \(1\overset{\prime\prime}{,}84843 = 2''\times\frac{12}{13}\cdot\frac{812}{811}\). Hiebei ist das Fortrücken der \textls[120]{ganzen} Blase verstanden. Einer Aenderung der \textls[120]{Summe} der Scalentheile, die die beiden Enden der Blase bezeichnen, entspricht also die Neigungsänderung \(0\overset{\prime\prime}{,}924215\). Unter \(i\) wird die Neigung der Axe verstanden, positiv wenn das östliche Ende höher ist. Aus 12 Umlegungen des Kreises von 1819 Dec. 26. bis 1826 Mai 15., wo jedesmal unmittelbar vorher und nachher nivellirt ist, war im Mittel gefunden, dass \(i\) um \(4\overset{\prime\prime}{,}12\) grösser erscheint, wenn der Kreis in West ist, als wenn er in Ost [ist]. Es folgt hieraus, dass der unmittelbar aus dem Nivellement hervorgehende Werth von \(i\), bei der Lage \textsc{Kreis West}, um \(1\overset{\prime\prime}{,}03\) vermindert werden muss, um die Neigung der Drehungsaxe zu erhalten. Die einzelnen Resultate stehen im Octavnotizenbuche[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Im Nachlass als Pg (31 b) bezeichnet]}\endgroup\ Seite 48].

Die Nivellirungen von 1829---1830 haben auch den Unterschied des Werthes von \(i\) ergeben, je nachdem das Objectiv nach Norden oder nach Süden gekehrt ist. Nämlich es findet sich im erstern Fall, Objectiv Nord,

\noindent\hspace*{\parindent}
\begin{tabular}{@{}l@{\quad}l@{\quad}l@{\quad}l@{}}
Kreis West & aus 20 Bestimmungen: & \(i\) grösser um & \(0\overset{\prime\prime}{,}26\)\\
Kreis Ost & aus 24 Bestimmungen: & \(i\) grösser um & \(0\overset{\prime\prime}{,}61\)
\end{tabular}\quad im Mittel \(0\overset{\prime\prime}{,}45\).

Neuere Resultate der Nivellements sind im Buche [N\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Siehe die erste Fussnote auf voriger Seite.]}\endgroup] S. 39 zusammengestellt.

\noindent\hspace*{\parindent}\begin{tabular}{@{}p{0.78\textwidth}@{\quad}l@{}}
Das Nördliche Meridianzeichen[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\endgroup] erscheint mit der Oeffnung & \(9\overset{\prime\prime}{,}504\).\\
\hspace*{0.36\textwidth}Dicke der Pfeiler \dotfill & 5,939.\\
Das Südliche Zeichen mittelste Oeffnung \dotfill & 6,013.\\
\hspace*{0.36\textwidth}Jede [Öffnung] der beiden andern Pfeiler & 3,006.\\
\hspace*{0.36\textwidth}[Dicke der] Pfeiler \dotfill & 3,369.
\end{tabular}
\begingroup\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Das nördliche Meridianzeichen bestand aus zwei Pfeilern (vgl. die Abbildungen im Briefe an \textsc{Bessel} vom 10. Mai 1818 und an \textsc{Olbers} vom 3. December 1820); das südliche besass vier Pfeiler. Das nördliche Zeichen ist vor einigen Jahren bei der Feldbestellung beseitigt worden, das südliche ist (1923) noch vorhanden, aber stark durch Wald verwachsen.]}\endgroup

Es stehen demnach von der Mitte ab
\[
%
\]
\clearpage\SourceLeaf{358}\HistoricalHead{353}{R}{ÜBER DIE KONSTANTEN DES REICHENBACHSCHEN MERIDIANKREISES.}\HistoricalFoot{XI1.}{45}
Nach den Messungen von 1821 und 1823 ist das Azimuth der Mitte \(+2\overset{\prime\prime}{,}614\).

Die Libelle von \textsc{Repsold} ist seit 1827 Sept. 1 angebracht. Werth eines halben Scalentheils, Verrückung der Blase, ist gefunden:

\noindent\begin{minipage}[c]{.3\textwidth}\begin{tabular}{@{}l@{\ }l@{\quad}l@{}}
1827 & Sept. 1. & \(0\overset{\prime\prime}{,}57685\)\\
1844 & Oct. 31. & \(0{,}58410\)
\end{tabular}\end{minipage}\hfill\begin{minipage}[c]{.68\textwidth}
Was so zu verstehen ist: Ablesungen der Libelle \(a\) und \(b\). Correction der Ablesung des Kreises
\[
=+(a+b-110).0\overset{\prime\prime}{,}5841=+(a+b-110).0\overset{\prime\prime}{,}6\times\frac{38}{39}.
\]
\end{minipage}

Die Länge der Blase steht mit der Temperatur im Innern in genauem Zusammenhange; ist diese in Centesimalgraden \(=t\), so findet sich \(k(b-a)+t=C\) constant.

Für \(k=\frac{1}{2}\) geben 11 Bestimmungen aus 1844 \(C=31\overset{0}{,}764\), 10 aus 1844 \(C=31\overset{0}{,}650\).

[Für] \(k=\frac{1}{2}\cdot\frac{44}{43}\) [geben 11 Bestimmungen aus 1844 \(C=\)] \(32\overset{0}{,}327\), [10 aus 1844 \(C=\)] \(32\overset{0}{,}020\).

Für die zweite Libelle ist, für \(k=\frac{1}{2}\cdot\frac{7}{6}\), \(C=44^0\,00\) aus 5 [Bestimmungen von 1848 (zwischen \(14\overset{0}{,}4\) und \(21\overset{0}{,}8\)).

Am 5. Junius 1846 wurden zwei \textsc{Meierstein}sche Ablesungsmikroskope angebracht. Am nördlichen werden die Zähne von unten nach oben, am südlichen von oben nach unten gezählt, und zwar die drei durchbohrten mit 5, 10, 15.

Steht das Fadenkreuz auf 10, so sind die Visirpunkte auf \(A+42^0\,54'\,19''\) und \(A+222^0\,54'\,23''\), wenn der Hauptindex (Nord unten) auf \(A\) steht. Ein Hunderttheil eines Gewindes wird vorläufig gesetzt
\begin{align*}
&=\frac{180''}{725{,}38}=\frac{1}{4}\cdot\frac{134}{135}\ \text{Secunde am Nördlichen}\\
&=\frac{180''}{708{,}97}=\frac{1}{4}\cdot\frac{65}{64}\ \ \text{Secunde am Südlichen Mikroskop.}
\end{align*}

Eines der Mikroskope wog mit der Fassung \(1\,\frac{26}{175}=1{,}15\) Pfund.

Das Gegengewicht der Alhidade wog 11,875 Pfund, wurde aber durch eingelegte Schrotkörner auf 12,38 Pfund gebracht.

Um Passageinstrument und Meridiankreis einander entgegen zu richten, muss letzteres auf \(87^0\,31'\) Z[enith]-D[istanz] gestellt sein; also grobe Ablesung (August 1848) \(95^0\,8'\,44''\).
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{359}\HistoricalHead{354}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\quad BEMERKUNGEN.}
\begin{center}BEMERKUNGEN.\end{center}

\textsc{Gauss}' erste Beobachtungsreihe am \textsc{Reichenbach}schen Meridiankreise umfasst die Zeit vom 21. Februar bis zum 9. September 1820. Er beobachtete in dieser Zeit 37 Zirkumpolarsterne in beiden Kulminationen und 35 südlichere Sterne. Aus den Beobachtungen der ersteren leitete er ausser den Deklinationen den Indexfehler, oder, wie er es nennt, den Ort des Pols ab, auf den er die Bestimmung der Deklinationen der südlicheren Sterne gründete. Die Polhöhe, die sich aus der Verbindung beider Kreislagen ergibt, ist hierbei also ausgeschaltet (vgl. jedoch hierzu die Briefe von \textsc{Gauss} an \textsc{Bessel} vom 14. März 1824, oben Seite 338, und von \textsc{Bessel} an \textsc{Gauss} vom 14. Juni 1824, oben Seite 341, sowie andere Briefstellen). Nadirbeobachtungen wurden erst seit 1826 auf \textsc{Bohnenbergers} Vorschlag üblich und auch späterhin von \textsc{Gauss} angestellt; näheres darüber sehe man in dem Aufsatz über \textsc{Gauss}' praktisch-astronomische Arbeiten, Werke XI\,2.

Im Sommer 1820 beobachtete \textsc{Gauss} ausserdem eine Reihe von Zenithsternen, die \textsc{Schumacher} im Vorjahre 1819 in Lauenburg im Anschluss an die dänische Gradmessung beobachtet hatte (Vgl. Werke VI, S. 434).

Die gesamte Beobachtungsperiode wird durch sechsmaliges Umlegen des Kreises in sieben einzelne Perioden geteilt, nämlich
\begin{center}\begin{tabular}{r@{\quad}c@{\quad}l}
I. & Periode & Februar 21 bis März 19,\\
II. & » & März 20 bis April 12,\\
III. & » & April 13 bis Mai 27,\\
IV. & » & Mai 28 bis Juli 16,\\
V. & » & Juli 21 bis August 10,\\
VI. & » & August 11 bis August 17,\\
VII. & » & August 20 bis September 9.
\end{tabular}\end{center}

Die ungeraden Perioden entsprechen der östlichen, die geraden der westlichen Kreislage. Die Epoche der Beobachtungen ist in Tagen vom 1. Januar 1820 gezählt, so dass dieses Datum als 0 angesetzt wird (vgl. Brief an \textsc{Bessel} vom 12. Mai, S. 322).

\textit{Zu Abschnitt} [I.] »Resultate der Beobachtungen am \textsc{Reichenbach}schen Kreise für die einzelnen Sterne«:

Im Nachlass ist ausser dem in den Notizen [1] bis [5] verwendeten Material und den Untersuchungen über die Teilungsfehler aus dem Jahre 1826 (vgl. Werke IX, S. 46) so gut wie nichts erhalten. Die eigentlichen Beobachtungsprotokolle fehlen gänzlich. Die Notizen [1.]---[4.] sind im Wesentlichen aus dem Beobachtungsbuche Pe (27) mit dem Titel »Resultate der Beobachtungen am \textsc{Reichenbach}schen Kreise für die einzelnen Sterne« frei zusammengestellt und dabei nach einem später im Nachlass aufgefundenen Zettel ergänzt, da die Urschrift ihrer Form nach einen unmittelbaren Abdruck nicht zuliess und unverständlich gewesen wäre. In dem Buche stehen bei jedem einzelnen Stern die bereits nach den Nonien gemittelten und von Refraktion befreiten Kreisablesungen, die Reduktion auf den Jahresanfang und die weitere Bearbeitung, zuletzt eine Vergleichung mit anderen Beobachtern und die hieraus abgeleitete Eigenbewegung.

Die Notizen [1] und [2] geben die Resultate der Beobachtungen der Zirkumpolarsterne. Diese stehen im Buche Pe nicht vollständig, insbesondere fehlen solche aus der IV. bis VII. Periode, die VI. gänzlich. So ergibt eine Vergleichung mit dem Briefe an \textsc{Bessel} vom 7. Dezember 1820, dass die Angaben aus der V. Periode für \(\delta\) Urs.\ min~, \(\varepsilon\) Urs.\ min., 10 Camelop., \(o'\) Urs.\ mai und \(\theta\) Urs.\ mai.\ dem Buche entsprechen, die für die drei anderen Sterne aber dort fehlen; die Beobachtungen des Polarsterns sind im Buche nicht verzeichnet und auch an anderen Stellen des Nachlasses werden solche nur in dürftigen Notizen erwähnt. Jedoch gelang es durch die Auffindung des erwähnten Zettels im Nachlass, auf dem \textsc{Gauss} den »Ort des Pols« in
\clearpage\SourceLeaf{360}\HistoricalHead{355}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}\HistoricalFoot{}{45*}
\noindent den sieben Perioden ausgerechnet hat, die fehlenden Beobachtungen zu ergänzen. Beim Polarstern gibt \textsc{Gauss} auf diesem Zettel nicht die Deklination selbst, sondern vermutlich seine Differenz gegen \textsc{Bessels} Tafeln an; wenigstens kann die Abkürzung »B« kaum anders gedeutet werden. Auf kleinere Rechenfehler wurde die Reduktion der Beobachtungen nicht geprüft, weil eine solche Arbeit nur bei einer Neureduktion zweckmässig wäre, die wegen Fehlens der Originalbeobachtungen nur teilweise durchgeführt werden könnte, man sehe auch das weiter unten über die Notiz [5] Gesagte. Es wurden nur die am Schlusse der Notiz \SourceUncertain{[2]}{[2,} aus dem Mittel der Beobachtungen abgeleiteten Werte für den »Ort des Pols«, wo nötig, verbessert; es sind dies die kursiv gesetzten Zahlen.

Die Eigenbewegung hat \textsc{Gauss} aus der Vergleichung seiner Beobachtungen mit \textsc{Bradley}, für \textit{b} Camelop. mit \textsc{Piazzi}, abgeleitet, wie die Nachrechnung ergibt. Die in den Notizen [1] und [2] angegebenen Deklinationen verstehen sich ohne Berücksichtigung dieser; die Notizen wurden daher durch Hinzufügung der Epoche ergänzt. Die Art der Bestimmung des Gewichts ergibt sich aus dem Briefe von \textsc{Gauss} an \textsc{Bessel} vom 7. Dezember 1820, S. 329, 330.

In den Göttingischen Gelehrten Anzeigen vom 5. Juni 1820 (Werke VI, S. 431), wo \textsc{Gauss} den \textsc{Reichenbach}schen Kreis beschreibt, gibt er auch eine Zusammenstellung des Ortes des Pols aus der I. Periode; dort stellt er jedoch die Beobachtungen je eines einzelnen Tages, an dem der betreffende Stern in beiden Kulminationen beobachtet wurde, zusammen, übrigens ganz übereinstimmend mit den Aufzeichnungen im Beobachtungsbuch Pe, während in der Notiz [2] das Gesamtresultat für den Ort des Pols in jeder Periode für jeden Stern aufgeführt ist.

Die Notizen [3] und [4] geben die beobachteten Deklinationen der südlicheren Hauptsterne. Diese \SourceUncertain{fanden}{fänden} sich vollständig im Beobachtungsbuche Pe vor. Die zur Bestimmung der Deklinationen der südlicheren Sterne von \textsc{Gauss} benutzten Werte für den Ort des Pols sind: in der II. Periode \(38^0\,25'\,53\overset{\prime\prime}{,}58\), in der III. Periode \(321^0\,29'\,30\overset{\prime\prime}{,}78\), in der IV. Periode \(38^0\,25'\,53\overset{\prime\prime}{,}68\), in den übrigen Perioden, wie in der Notiz [2] angegeben. Die Deklinationen in der Notiz [3] wären also um sehr kleine Grössen zu verbessern. Die Eigenbewegung hat \textsc{Gauss} auch hier durch Vergleichung mit \textsc{Bradley} berechnet, und im Gegensatz zu den Notizen [1] und [2] sind in Notiz [3] die \textsc{Gauss}schen Deklinationen mit Rücksicht auf diese auf den Jahresanfang reduziert, gelten also nicht für die daneben gesetzte Epoche. Es geschah dies, weil \textsc{Gauss} diese Werte in dem Briefe an \textsc{Bessel} vom 11. März 1821, oben S. 332, so angibt; dort finden sich Schreibfehler bei Capella, \(\alpha^1\) und \(\alpha^2\) Librae, sowie in den Vorzeichen der Eigenbewegung bei \(\alpha\) Cygni, \(\alpha\) Pegasi und \(\alpha\) Aquarii, die hier verbessert wurden. Die \textsc{Bessel}schen Örter von 1820 stehen nicht in der Nachlassnotiz, sondern sind aus den Angaben in dem Briefe von \textsc{Bessel} an \textsc{Gauss} vom 19. April 1821, oben S. 333, und aus denen im vorgenannten Briefe von \textsc{Gauss} an \textsc{Bessel} abgeleitet worden.

Zur Notiz [5], die ebenfalls aus dem Beobachtungsbuch Pe abgedruckt ist, vergleiche man die im vorigen auf S. 333---338 abgedruckten Briefstellen. Als \textsc{Gauss} bemerkte, dass \textsc{Bessel} seine Deklinationen im Berliner Astronomischen Jahrbuch für 1825 südlicher als in seinem Briefe vom 19. April 1821 angesetzt hatte, versuchte er seine eigenen Deklinationen durch Bestimmung des Biegungsgliedes mit jenen in Übereinstimmung zu bringen und damit auch seine Polhöhe zu verbessern. Er berechnete den Ausdruck für das Biegungsglied für die Zirkumpolarsterne (Tafel 1, S. 348), hieraus die Verbesserung für den Ort des Pols in den sieben Perioden (Tafel 2, S. 349) und damit die Verbesserung der Deklinationen der südlicheren Sterne (Tafel 3, S. 349). Die letzteren bringt er zur Übereinstimmung mit den neuen \textsc{Bessel}schen Deklinationen im Berliner astronomischen Jahrbuch für 1825, indem er die Biegung \(x\) durch Ausgleichung entsprechend bestimmt.

Die Formel \(x\sin(z+c)+y\cos(z+c)\) in der Tafel 1 gilt für südliche Kulmination bei östlicher Kreislage (ungerade Perioden) und für nördliche Kulmination bei westlicher Kreislage (gerade Perioden). In der entgegengesetzten Kreislage ist das zweite Glied negativ zu nehmen. Das Glied in \(x\) entspricht un-
\clearpage\SourceLeaf{361}\HistoricalHead{356}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\quad BEMERKUNGEN.}
\noindent gleicher Massenverteilung zwischen Objektiv- und Okularende, das in \(y\) einer solchen in der Richtung senkrecht dazu; das letztere wirkt stets in konstantem Sinne zur Kreisablesung. Für die Tafel 1 gelten die Ausdrücke
\[
\begin{aligned}
\text{Korrektion des Ortes des Pols} &= -\tfrac{1}{2}\,x(\sin z_1+\sin z_2)+\tfrac{1}{2}\,y(\cos z_1+\cos z_2),\\
\text{»}\qquad\quad\text{der Deklination}\qquad\; &= \phantom{-}\tfrac{1}{2}\,x(\sin z_1-\sin z_2)-\tfrac{1}{2}\,y(\cos z_1-\cos z_2),
\end{aligned}
\]
\noindent wo \(z_1\) die Zenithdistanz in oberer und \(z_2\) in unterer Kulmination bedeutet. \textsc{Gauss} berechnet hieraus das Biegungsglied für den »Ort des Pols in den sieben Perioden« mit Vernachlässigung von \(y\), das »nur eine sehr kleine Grösse sein kann« (vgl. den Brief an \textsc{Olbers} vom 3. Mai 1824, S. 340) und hieraus das für die Polhöhe. Die Koeffizienten der Grössen \(x\) und \(y\) wurden nicht nachgeprüft.

In den Bedingungsgleichungen zur Bestimmung von \(x\) (Tafel 3) stehen die Differenzen »\textsc{Gauss} minus \textsc{Bessel}«, entsprechend den Zahlen von \textsc{Gauss} in der Notiz [3] und denen von \textsc{Bessel} im Berliner Jahrbuch für 1825; das Glied in \(x\) ist gleich
\[
-x\sin z\pm\text{Korrektion des Ortes des Pols.}
\]

Die Nachprüfung der Differenz »\textsc{Gauss} minus \textsc{Bessel}« ergab, dass vier Werte kleinere Schreibfehler enthalten, zum Teil entsprechend den Schreibfehlern in dem Briefe an \textsc{Bessel} vom 11. März 1821; man findet nämlich für Capella \(0\overset{\prime\prime}{,}36\), für \(\alpha\) Lyrae \(1\overset{\prime\prime}{,}75\), für Pollux \(0\overset{\prime\prime}{,}71\) und für \(\alpha^2\) Librae \(2\overset{\prime\prime}{,}74\).

Auch führt die Auflösung der Bedingungsgleichungen, so wie sie in der Urschrift und im obigen Abdruck stehen, zur Normalgleichung
\[
0=636{,}251-407{,}489\,x
\]
\noindent und hiermit zu dem von dem \textsc{Gauss}schen wenig abweichenden Wert
\[
x=+1\overset{\prime\prime}{,}56.
\]

Ausser kleineren Ungenauigkeiten ist der Wert von \(e\) bei \(\alpha\) Coronae mit umgekehrten Vorzeichen angesetzt.

Weitere Einzelheiten ergeben sich aus den abgedruckten Briefstellen, die zeigen, wie lebhaft der Meinungsaustausch zwischen \textsc{Gauss} und \textsc{Bessel} war. Der zuerst abgedruckte Brief vom Mai 1819 fällt noch in die Zeit vor der Aufstellung des \textsc{Reichenbach}schen Kreises, als \textsc{Gauss} noch am \textsc{Repsold}schen Kreise beobachtete. Die Werte des Indexfehlers in den sieben Perioden finden sich auch in dem Briefe an \textsc{Bessel} vom 7. Dezember 1820 (S. 329), so wie sie \textsc{Gauss} ohne Berücksichtigung der Biegung als definitiv angenommen haben dürfte und übereinstimmend mit den Aufzeichnungen im Beobachtungsbuch Pe. Vorläufige Werte für die drei ersten Perioden, die sehr wenig abweichen, stehen in dem Briefe an \textsc{Bessel} vom 12. Mai 1820 (S. 322).

Aus allem scheint hervorzugehen, dass die Angaben im Briefwechsel bis etwa zum Juni 1820 als vorläufige anzusehen sind; in dem Briefe an \textsc{Bessel} vom 28. Juni entspricht der angegebene Indexfehler der I. und III. Periode dem endgiltigen Wert, der der II. und IV. Periode weicht davon noch um einige Hundertel Sekunden ab. Die Zahlen der folgenden Briefe und die in den abgedruckten Notizen dürften als die endgiltigen anzusehen sein, immer abgesehen von der Biegung und abgesehen von kleineren Rechenfehlern.

Ein zweites Beobachtungsbuch Pf (28) ist zwar mit dem Titel »Resultate aus den Beobachtungen am \textsc{Reichenbach}schen Meridiankreise und Mittagsfernrohr« versehen, enthält jedoch ausser ganz vereinzelten Aufzeichnungen über verschiedene Instrumente und einem Register der \textsc{Repsold}schen Uhr von 1820 Februar 21 bis März 19 nur noch eine Zusammenstellung der Indexfehler aus den einzelnen Sternen und den einzelnen Beobachtungstagen. Die hier angegebenen Werte weichen von den endgiltigen (vgl. auch Werke VI, S. 431) um einige Hundertel Sekunden ab und sind also, wie die im Briefwechsel vor dem Juni enthaltenen, als vorläufige anzusehen. Deutlich zeigt sich, dass der erste Teil der Zusammenstellung in diesem Buche,
\clearpage\SourceLeaf{362}\HistoricalHead{357}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}
\noindent enthaltend die drei ersten Perioden, früher, etwa im Mai oder Anfang Juni 1820, der zweite, vielleicht mit Ausnahme der vierten Periode, viel später gemacht ist; dies entspricht auch dem Briefe an \textsc{Bessel} vom 7. Dezember 1820, wo \textsc{Gauss} sagt, dass er längere Zeit nicht zur Reduktion der drei letzten Perioden kommen konnte. Die lange Unterbrechung ist eine Folge von \textsc{Gauss}' nun beginnenden Arbeiten zur Hannoverschen Gradmessung, die ihn auch nicht zur Fortsetzung und Veröffentlichung seiner Beobachtungen kommen liessen.

Ausser in den beiden besprochenen Beobachtungsbüchern Pe und Pf und in dem sogleich zu besprechenden Buch Pc sind im Nachlass nur einzelne verstreute Notizen über \textsc{Gauss}' Beobachtungen mit den Fundamentalinstrumenten vorhanden. Über seine Beobachtungen mit dem \textsc{Repsold}schen Meridiankreise, aufgestellt im April 1818, und dem \textsc{Reichenbach}schen Passageninstrument, aufgestellt im September 1818, sind die Aufzeichnungen im Nachlass so lückenhaft und unzusammenhängend, dass davon nichts bearbeitet werden konnte. Es konnten darüber nur einige Stellen aus dem Briefwechsel abgedruckt werden. Näheres darüber ist aus dem Aufsatz über \textsc{Gauss}' astronomische Arbeiten Werke XI 2 zu ersehen.

\textit{Zu Abschnitt} [II.] »Über die Konstanten des \textsc{Reichenbach}schen Meridiankreises«.

Das Buch Pc (24), im Nachlassverzeichnis ursprünglich als »Tagebuch der Sternwarte III« bezeichnet, trägt den Titel »Beobachtungen am \textsc{Reichenbach}schen Kreise« und enthält Aufzeichnungen und Beobachtungen aus den Jahren 1846 bis 1851. Im hohen Alter machte \textsc{Gauss} nochmals eine lange sich über 5 Jahre erstreckende Beobachtungsreihe mit dem Kreise. Die einleitenden Worte auf den ersten Seiten des Buches (Seite 351) zeigen, dass er nach 20jähriger Unterbrechung seine wichtigsten Aufzeichnungen über den Kreis von neuem zusammenstellte und die Instrumentalkonstanten neu bestimmte. Die im Buche darauf folgenden Beobachtungen füllen über 20 Seiten. \textsc{Gauss} beobachtete jetzt nochmals fast alle früher beobachteten Hauptsterne --- mehrere davon 10- bis 20mal und öfter --- und einige wenige andere Sterne. Auch schloss er den Neptun und einige neu entdeckte kleine Planeten an. Die Bestimmungen umfassen Rektaszension und Deklination; sie sind nicht vollständig reduziert und daher nicht abgedruckt. Die Planetenbeobachtungen hat \textsc{Gauss} jedoch veröffentlicht (Werke VI, S. 471---478). Eine Neureduktion aller dieser Beobachtungen dürfte durchführbar sein.

\begin{flushright}\textsc{Brendel}.\end{flushright}

\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{363}\NoSourceHead
\begin{center}
{\LARGE VERSCHIEDENES ZUR SPHÄRISCHEN UND\\ PRAKTISCHEN ASTRONOMIE.\par}
\vspace{1.5ex}
{\Large VERÖFFENTLICHUNGEN, NACHLASS UND\\ BRIEFWECHSEL.\par}
\vspace{1ex}
\rule{0.85\linewidth}{0.4pt}\\[0.3ex]
{\small [Sammlung von Hülfstafeln, herausgegeben im Jahre 1822 von H. C. \textsc{Schumacher};\\ neu herausgegeben und \textit{vermehrt} von G. H. L. \textsc{Warnstorff}, Altona 1845, S. 135 u. 127.]\par}
\vspace{-0.5ex}
\rule{0.85\linewidth}{0.4pt}
\end{center}

\begin{center}[1.]\end{center}

\begin{center}\{Tafel um für eine bestimmte Polhöhe aus dem Stundenwinkel und der Declination, Azimuth, Höhe und parallaktischen Winkel zu berechnen.\}\end{center}

\{Diese Tafel, deren Einrichtung auf einer gefälligen Mittheilung des Herrn Hofraths \textsc{Gauss} beruhet, macht, wegen der kurzen Rechnung das Einstellen eines Sternes mit \textit{einem} Fernrohre, das einen Azimuthalkreis und Höhenquadranten hat, \textit{fast} eben so leicht wie ihre Einstellung mit einem parallaktisch aufgestellten Fernrohre. Sie ist hier als Beispiel für die Polhöhe von Altona gegeben.

Das Argument ist der Stundenwinkel in Zeit, und sie ist von Minute zu Minute von \(0^{\mathrm{h}}\) bis \(6^{\mathrm{h}}\) berechnet, was, wie nachher gezeigt wird, jedem Bedürfnisse genügt. Sie enthält 5 Columnen, die mit \(A\), \(B\), \(\log C\), \(\log D\) und \(\log E\) bezeichnet werden, von denen die 5\,te übrigens von selbst (abgesehen von dem möglichen Abweichen der letzten Ziffer um eine Einheit) aus der 3\,ten und 4\,ten folgt, da \(C=DE\). Die Absicht ist eigentlich nicht, dass man interpoliren solle, sondern zunächst nur, dass man jeden Stern, da man
\clearpage\SourceLeaf{364}\HistoricalHead{359}{R}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. HÜLFSTAFELN.}
\noindent erfährt, wo der Stern für jede runde Minute steht, leicht finden könne, und so hätte man sich auch begnügen können, die Tafel von 5 zu 5 Minuten zu berechnen. Ist sie indessen, wie hier, für jede Minute berechnet, so kann man sie auch zu besonderen Zwecken, z. B. wenn der Refractions-Einfluss auf Kreismikrometerbeobachtungen berechnet werden soll, mit Interpolation gebrauchen, was immer noch bequem genug geht.

Bei ihrer Berechnung sind folgende Formeln zu Grunde gelegt, in denen \(t\) den Stundenwinkel, \(\varphi\) die Polhöhe bezeichnet.
\begin{flalign*}
&\text{1)} & \sin\varphi\,.\,\mathrm{tg}\,t &= \mathrm{tg}\,A &&\\
&\text{2)} & \mathrm{cotg}\,\varphi\,.\cos t &= \mathrm{tg}\,B &&\\
&\text{3)} & \sin B\,.\,\mathrm{tg}\,t &= \mathrm{cotg}\,\varphi\,.\sin A=E. &&
\end{flalign*}
Man berechnet durch die Formeln (1) und (2) die Winkel \(A\) und \(B\), dann aus \textls[120]{einer} der beiden Formeln (3) \(E\), wo dann, indem man
\[
E=\mathrm{tg}\,\theta
\]
\noindent setzt
\[
\begin{gathered}
C=\sin\theta\\
D=\cos\theta
\end{gathered}
\]
\noindent wird.

Der Gebrauch dieser Tafel ist folgender: Man rechnet Azimuth und Stundenwinkel vom Südpunkte aus nach der Seite hin, wo der Stern steht. Beide können also nicht über \(180^0\) wachsen. Bezeichnet man dann die Declination mit \(\delta\), die Höhe mit \(h\), so ist
\begin{flalign*}
&\text{1)} & C\,.\,\mathrm{tg}\,(B+\delta) &= \mathrm{tg}\,u\qquad\qquad\text{Azimuth}\;=A+u &&\\
&\text{2)} & D\,.\sin(B+\delta) &= \sin h. &&
\end{flalign*}
Auf einem so kurzen und bequemen Wege lässt sich das, was man gewöhnlich sucht, aus dieser Tafel finden. Ist die Höhe sehr gross, was aber bei dem Gebrauche selten vorkommt, so erhält man sie schärfer aus
\begin{flalign*}
&\text{3)} & \frac{\sin u}{E} &= \mathrm{tg}\,h. &&
\end{flalign*}
\noindent Für den parallaktischen Winkel \((=p)\) hat man
\begin{flalign*}
&\text{4)} & \frac{E}{\cos(B+\delta)} &= \mathrm{tg}\,p. &&
\end{flalign*}
\noindent Wenn man (wie bei Refractionsrechnungen) das Azimuth \textls[120]{nicht} nöthig hat, wohl aber \(p\), also die Formel (1) ausfällt, so kann man zur schärferen Be-
\clearpage\SourceLeaf{365}\HistoricalHead{360}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE.\ \ VERÖFFENTLICHUNGEN.}
\noindent rechnung von \(h\) auch

\noindent\hspace*{2em}5)\hfill\(\cos p\,.\,\mathrm{tg}\,(B+\delta)=\mathrm{tg}\,h\)\hfill\null

\noindent anwenden.

Für die Werthe von \(t\) über 6 Stunden hinaus hat man nur zu beobachten, dass wie zu
\begin{center}
\begin{tabular}{r@{\quad}l@{\ }l@{\ }l@{\ }l@{\ }l}
\(t<6^{\mathrm{h}}\) gehören: & \(A\), & \(B\), & \(C\), & \(D\), & \(E\)\\
zu \(12^{\mathrm{h}}-t\) gehören wird: & \(180^0-A\), & \(-B\), & \(C\), & \(D\), & \(E\),
\end{tabular}
\end{center}
\noindent d.\ i. statt \(A\) nimmt man das Complement zu \(180^0\), \(B\) setzt man nur negativ, und \(C\), \(D\), \(E\) bleiben ungeändert.

Ebenso leicht kann man vermittelst dieser Tafel die umgekehrte Aufgabe auflösen, wenn Azimuth und Höhe gegeben sind, und Stundenwinkel und Declination gesucht werden. Das Argument ist dann nicht wie vorher der Stundenwinkel, sondern das in \textls[120]{Zeit verwandelte Azimuth}. Mit diesem Argumente nimmt man, wie vorher, \(A\), \(B\), \(\log C\), \(\log D\), \(\log E\). Dann ist
\begin{alignat*}{2}
C\,.\,\mathrm{tg}\,(h-B)&=\mathrm{tg}\,u &\qquad\qquad\qquad t&=A-u\\
D\,.\,\sin\,(h-B)&=\sin\delta &&
\end{alignat*}
\noindent oder für sehr grosse Declinationen
\[
\frac{\sin u}{E}=\mathrm{tg}\,\delta.
\]
\noindent [Folgt die Tafel für die Polhöhe von Altona\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Im Nachlass (Lb 1) befindet sich eine ebensolche Tafel für die Polhöhe von Göttingen.]}\endgroup.]\}

\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-365b}{}\HistoricalHead{360}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE.\ \ VERÖFFENTLICHUNGEN.}
\begin{center}
[2.]

\textls[120]{Methode die Breite aus dem Mittel mehrerer von der Culmination entfernten Zenithdistanzen eines Sterns zu finden.}

(Mittheilung des Herrn Hofraths \textsc{Gauss}.)
\end{center}

1) Man nimmt das Mittel der Uhrzeiten der Reihe, und zieht (ohne Rücksicht auf das Zeichen) jede einzelne Uhrzeit davon ab. So erhält man die Differenzen
\[
{}^{1}\tau,\ {}^{2}\tau,\ {}^{3}\tau,\ \ldots\ {}^{n}\tau
\]
\noindent wo \(n\) die Anzahl der Beobachtungen ist.
\clearpage\SourceLeaf{366}\HistoricalHead{361}{R}{HÜLFSTAFELN.}\HistoricalFoot{XI1.}{46}
\noindent 2) Mit diesen \(\tau\) nimmt man die Zahlen \(m\left[=\frac{2\sin\frac12\tau^2}{\sin1^{\prime\prime}}\right]\) aus der Tafel pag. 39 [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Auf dieser und den folgenden Seiten der \textsc{Warnstorff}schen Hülfstafeln sind die Grössen \(\frac{2\sin\frac12t^2}{\sin1^{\prime\prime}}\) und \(\frac{2\sin\frac12t^4}{\sin1^{\prime\prime}}\) gegeben.]}\endgroup]
\begin{center}mit \({}^1\tau,\ {}^2\tau,\ {}^3\tau,\ \ldots\ {}^n\tau\)\\
die Zahl \({}^1m,\ {}^2m,\ {}^3m,\ \ldots\ {}^nm.\)\end{center}
\noindent Dann ist
\[
\frac{1}{n}\,({}^1m+{}^2m+{}^3m+\cdots+{}^nm)=M.
\]
3) Wird ein Stern beobachtet und bedeutet \(v\) die tägliche Voreilung der Uhr vor Sternzeit (retardirt die Uhr, so nimmt man \(v\) negativ), so sucht man mit
\[
\left(1-\frac{2v}{86\,400+v}\right)M
\]
\noindent aus den Zahlen \(m\) der Tafel pag. 39 das dazu gehörige Argument \(=T\).

4) Man verwandelt das Mittel der Uhrzeiten der Reihe in Sternzeit \((=S)\), dann ist, wenn \(A\) die gerade Aufsteigung des Sterns bedeutet
\[
\begin{gathered}
S-(A+T)=t\\
S-(A-T)=t'.
\end{gathered}
\]
5) Man berechne darauf mit \(t,\ t'\) und der angenommenen Breite \((=\varphi)\) die Zenithdistanzen \(z,\ z'\) aus den Formeln
\[
\begin{aligned}
\mathrm{tg}\,\theta&=\cos t\,.\,\mathrm{cotg}\,\delta, &\qquad \mathrm{tg}\,\theta'&=\cos t'\,.\,\mathrm{cotg}\,\delta,\\
\cos z&=\frac{\sin\delta}{\cos\theta}\cdot\sin\,(\varphi+\theta), &\qquad \cos z'&=\frac{\sin\delta}{\cos\theta'}\cdot\sin\,(\varphi+\theta').
\end{aligned}
\]
Bedeutet nun \(Z\) das Mittel der beobachteten Zenithdistanzen (\(+\) Refraction), so ist bei Beobachtungen des Nordsterns, wenn die angenommene Breite auf ein paar Sekunden richtig war, die Verbesserung der angenommenen Breite, welche die beobachteten Zenithdistanzen geben, geradezu
\[
d\varphi=\tfrac12\,(z+z')-Z.
\]
6) Entfernt die angenommene Breite bei Beobachtungen des Nordsterns sich weiter von der aus den Beobachtungen abgeleiteten, so muss man, wie überhaupt bei Sternen, die weiter vom Pol abstehen, mit Logarithmen von 5 Decimalstellen die Grössen \(A,\ B\) berechnen:
\clearpage\SourceLeaf{367}\HistoricalHead{362}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. VERÖFFENTLICHUNGEN.}
\[
A=\frac{\sin\delta}{\cos\theta}\,\frac{\cos(\varphi+\theta)}{\sin z},\qquad B=\frac{\sin\delta}{\cos\theta'}\,\frac{\cos(\varphi+\theta')}{\sin z'},
\]
\noindent wo man \(\frac{\sin\delta}{\cos\theta}\), \(\frac{\sin\delta}{\cos\theta'}\) schon aus den vorigen Rechnungen hat, oder
\[
A=\mathrm{cotg}\,z\,.\,\mathrm{cotg}\,(\varphi+\theta),\qquad B=\mathrm{cotg}\,z'\,.\,\mathrm{cotg}\,(\varphi+\theta')
\]
\noindent oder endlich
\[
\tfrac{1}{2}\,(A+B)=\frac{\cos\varphi\,.\,\sin\delta}{\sin Z}-\frac{\sin\varphi\cos\delta}{\sin Z}\cos\tfrac{1}{2}\,(t+t').
\]
\noindent Dann ist
\[
d\varphi=\frac{\tfrac{1}{2}\,(z+z')-Z}{\tfrac{1}{2}\,(A+B)}.
\]
\noindent Bei der Sonne wäre
\begin{center}
\(v\) . . . Voreilung der Uhr vor wahrer Sonnenzeit.\\
\begin{tabular}{@{}l@{\quad}l@{}}
(Mittel der Uhrzeiten \(+\,T\)) & in wahre Zeit verwandelt \(=t\)\\
(Mittel der Uhrzeiten \(-\,T\)) & in wahre Zeit verwandelt \(=t'\).
\end{tabular}
\end{center}

\bigskip
\begin{center}BEMERKUNGEN ZU DEN NOTIZEN [1] UND [2].\end{center}
\begingroup\small
\textsc{Schumacher} hat eine grössere Reihe von »\textit{Hülfstafeln}« herausgegeben; nämlich

1) \textit{Hülfstafeln zu Zeit- und Breitenbestimmungen,} 1820, in denen die weiter unten abgedruckten »\textit{Tafeln zur Berechnung der Aberration, Präcession, Lunar- und Solarnutation}« von \textsc{Gauss} enthalten sind.

2) \textit{Sammlung von Hülfstafeln,} Heft I (1822), Heft II (1825). Das erste Heft enthält die Refraktionstafeln von \textsc{Gauss} (Werke VI, S. 185).

3) \textit{Astronomische Hülfstafeln für 1821 bis 1829} (9 Bände).

Die von \textsc{Warnstorff} im Jahre 1845 veranstaltete Tafelsammlung wird von ihm als eine neue Ausgabe der »\textit{Sammlung von Hülfstafeln, herausgegeben im Jahre 1822 von H. C. Schumacher}« bezeichnet. Der Verfasser sagt in der Vorrede: »Bei dieser Arbeit hat Herr Konferenzrat \textsc{Schumacher} mich mit Rat und Tat unterstützt. Nicht weniger verdankt die Sammlung der bereitwilligen Güte des \SourceUncertain{Herrn}{Herm} Hofrat \textsc{Gauss}, von dem mehrere Mitteilungen herrühren, und der mir erlaubte, ihm das ganze Werk vor dem Drucke zur Durchsicht vorzulegen . . . . . . Diese zweite Ausgabe unterscheidet sich nach. Inhalt und Form wesentlich von der früheren.«

In der Tat enthält die neue Ausgabe nicht die Refraktionstafeln von \textsc{Gauss}; dagegen findet man darin das vorstehend Abgedruckte, sowie die Werke VI, S. 166 abgedruckte »\textit{Tafel für die Mittagsverbesserung}« aus der Monatlichen Korrespondenz (\SourceUncertain{April}{Apnl} 1811), die \textit{Tafeln zur Höhenbestimmung aus Barometerbeobachtungen} (Werke IX, S. 456) aus dem Berliner Astronomischen Jahrbuch für 1818 und endlich die weiter unten unter »Varia« abgedruckte »\textit{Interpolationsmethode}«.

Im Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} ist in der Zeit von September 1844 bis Februar 1845 sehr häufig von der \textsc{Warnstorff}schen Ausgabe die Rede, indem \textsc{Schumacher} hierzu sehr weitgehend \textsc{Gauss}' Rat in Anspruch nahm.

\hfill\textsc{Brendel}.\par
\endgroup
\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{368}\HistoricalHead{363}{R}{REDUCTION VON CIRCUMMERIDIANHÖHEN.}\HistoricalFoot{}{46*}
\vspace*{8\baselineskip}
\begin{center}[3.]\\[.3\baselineskip]{\large [ÜBER DIE REDUCTION VON CIRCUMMERIDIANHÖHEN.]}\end{center}
\noindent\rule{\textwidth}{.4pt}
\begin{center}\small [Handschriftliche Eintragung in \textsc{Gauss} Exemplar von \textsc{Bode}, \textit{Astronomisches Jahrbuch} für 1817.]\end{center}
\noindent\rule{\textwidth}{.4pt}
\begin{center}{\large [I.] \textls[120]{Einfachste Methode, die Reduction der Circummeridianhöhen in Reihen aufzulösen.}}\end{center}
\noindent\hspace*{\parindent}[\(\zeta=\) Zenithdistanz im Meridian,\\
\(\zeta+x=\)\hspace{4em}»\hspace{4em}, gehörig zum Stundenwinkel \(h\),]
\[
\cos(\zeta+x)=\cos\zeta-2\sin\tfrac{1}{2}h^2\,.\cos\varphi\,.\cos\delta=\cos\zeta-B.
\]
Es sei
\[
x=Bu'+BBu''+B^3u'''+\text{etc.},
\]
\noindent so wird, insofern man bloss \(B\) als veränderlich betrachtet,
\[
\frac{dx}{dB}=u'+2Bu''+3BBu'''+4B^3u^{\mathrm{IV}}+\text{etc.}
\]
\noindent Nun ist
\[
\frac{d\cos(\zeta+x)}{dB}=-\sin(\zeta+x)\cdot\frac{dx}{dB}=-1.
\]
\noindent Also
\[
\frac{dx}{dB}=\frac{1}{{\surd}(1-(\cos\zeta-B)^2)}=\frac{1}{\sin\zeta}\left(1+\frac{2\cos\zeta}{\sin\zeta^2}B-\frac{BB}{\sin\zeta^2}\right)^{-\frac{1}{2}}.
\]
\noindent [Die Entwicklung nach Potenzen von \(B\) gibt]
\[
\left[\frac{dx}{dB}\right]=\frac{1}{\sin\zeta}-\frac{\cos\zeta}{\sin\zeta^3}B+\left(\frac{1}{2\sin\zeta^3}+\frac{3\cos\zeta^2}{2\sin\zeta^5}\right)BB-\left(\frac{3\cos\zeta}{2\sin\zeta^5}+\frac{5\cos\zeta^3}{2\sin\zeta^7}\right)B^3
\]
\[
+\left(\frac{3}{8\sin\zeta^5}+\frac{15\cos\zeta^2}{4\sin\zeta^7}+\frac{35\cos\zeta^4}{8\sin\zeta^9}\right)B^4+\text{etc.}
\]
\[
\Bigg[+(-1)^n\,\frac{1.3.5\ldots(2n-1)}{1.2.3\ldots n}\Bigg\{\frac{\cos\zeta^n}{\sin\zeta^{n+1}}+\frac{n(n-1)}{2(2n-1)}\,\frac{\cos\zeta^{n-2}}{\sin\zeta^{n-1}}
\]
\[
\hspace*{10em}+\frac{n(n-1)(n-2)(n-3)}{2.4(2n-1)(2n-3)}\,\frac{\cos\zeta^{n-4}}{\sin\zeta^{n-3}}+\cdots\Bigg\}B^n+\cdots\Bigg].
\]
\clearpage\SourceLeaf{369}\HistoricalHead{364}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. NACHLASS.}
Folglich [, wenn man] \(\frac{B}{\sin\zeta}=C\) [setzt,]
{\small \begin{align*}
x={}&C-\tfrac{1}{2}\,\mathrm{cotg}\,\zeta\,.\,CC+(\tfrac{1}{2}\,\mathrm{cotg}\,\zeta^2+\tfrac{1}{6})\,C^3-(\tfrac{5}{8}\,\mathrm{cotg}\,\zeta^3+\tfrac{3}{8}\,\mathrm{cotg}\,\zeta)\,C^4\\
&+(\tfrac{7}{8}\,\mathrm{cotg}\,\zeta^4+\tfrac{3}{4}\,\mathrm{cotg}\,\zeta^2+\tfrac{3}{40})\,C^5-(\tfrac{21}{16}\,\mathrm{cotg}\,\zeta^5+\tfrac{35}{24}\,\mathrm{cotg}\,\zeta^3+\tfrac{5}{12}\,\mathrm{cotg}\,\zeta)\,C^6\\
&+(\tfrac{33}{16}\,\mathrm{cotg}\,\zeta^6+\tfrac{45}{16}\,\mathrm{cotg}\,\zeta^4+\tfrac{15}{16}\,\mathrm{cotg}\,\zeta^2+\tfrac{5}{112})\,C^7+\cdots\\
&-(-1)^n\,\frac{1.3.5\ldots(2n-3)}{1.2.3\ldots n}\Bigl(\mathrm{cotg}\,\zeta^{n-1}+\frac{(n-1)\,(n-2)}{2\,(2n-3)}\,\mathrm{cotg}\,\zeta^{n-3}\\
&\hspace{14em}+\frac{(n-1)\,(n-2)\,(n-3)\,(n-4)}{2\,.\,4\,(2n-3)\,(2n-5)}\,\mathrm{cotg}\,\zeta^{n-5}+\cdots\Bigr)\,C^n\pm\cdots
\end{align*}}
\begin{center}\rule{8em}{0.4pt}\end{center}

[II.] Allgemein [folgt aus der Gleichung
\[
\cos z=\sin\varphi\,\sin\delta+\cos\varphi\,\cos\delta\,\cos h
\]
\noindent wenn] \(\sin\tfrac{1}{2}\,\delta h=\eta\) und \(\Bigl[\frac{dz}{dh}=\Bigr]\,\frac{\cos\varphi\,\cos\delta\,\sin h}{\sin z}=M\) gesetzt [wird, durch Entwicklung nach Potenzen von \(\eta\):]
\begin{align*}
\delta z={}&M\delta h+(2M\,\mathrm{cotg}\,h-2MM\,\mathrm{cotg}\,z)\,\eta\eta\\
&+(-\tfrac{4}{3}M-4MM\,\mathrm{cotg}\,h\,\mathrm{cotg}\,z+\tfrac{4}{3}M^3(1+3\,\mathrm{cotg}\,z^2))\,\eta^3\\
&+(2MM\,\mathrm{cotg}\,z\,(1-\mathrm{cotg}\,h^2)+4\,M^3\,\mathrm{cotg}\,h\,(1+3\,\mathrm{cotg}\,z^2)\\
&\hspace{16em}-M^4\,\mathrm{cotg}\,z\,(6+10\,\mathrm{cotg}\,z^2))\,\eta^4+\cdots
\end{align*}
\begin{center}\rule{8em}{0.4pt}\end{center}

\begin{center}\rule{\linewidth}{0.4pt}\\[2pt]{\small [Handschriftliche Eintragung in \textsc{Gauss}' Exemplar von \textsc{Lalande}, \textit{Tables de Logarithmes}.]}\\[-4pt]\rule{\linewidth}{0.4pt}\end{center}

\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{\qquad}r@{\enspace}l@{}}
[III.] & \(a\) & hauteur près la culmination\\
 & \(a+x\) & hauteur dans la culmination\\
 & \(\delta\) & déclinaison\\
 & \(\varphi\) & élévation du pole \(=90^0+\delta-a-x\)\\
 & [\(h\) & Stundenwinkel.
\end{tabular}

Bildet man die Differenz der beiden Gleichungen
\begin{align*}
\sin a&=\sin\varphi\,\sin\delta+\cos\varphi\,\cos\delta\,\cos h,\\
\sin(a+x)&=\sin\varphi\,\sin\delta+\cos\varphi\,\cos\delta,
\end{align*}
\noindent so wird]
\clearpage\SourceLeaf{370}\HistoricalHead{365}{R}{CIRCUMMERIDIANHÖHEN.\quad DAUER DER DÄMMERUNG.}
\[
\sin\tfrac{1}{2}x=\frac{\cos\delta\cos\varphi\sin\frac{1}{2}h^2}{\cos(a+\frac{1}{2}x)},
\]
\noindent[und setzt man] \(h\) en sec[ondes] de tems \(=n\),

\noindent[so folgt sehr genähert:]
\[
x=\frac{112{,}5\,n^2\cos\delta\cos\varphi}{206\,265^2\sin(\varphi-\delta)}\cdot\frac{\sqrt[3]{\sec\frac{1}{2}x}}{\sqrt[3]{\sec\frac{1}{2}h^2}}\cdot\frac{\sin(\varphi-\delta)}{\sin(\varphi-\delta+\frac{1}{2}x)}.
\]

\vspace{4\baselineskip}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{orig-native-370b}{}\HistoricalHead{365}{R}{CIRCUMMERIDIANHÖHEN.\quad DAUER DER DÄMMERUNG.}
\begin{center}
[4.]

\rule{.25\textwidth}{.4pt}\\
{\small [Einzelne Zettel, Lc 1.]}\\
\rule{.25\textwidth}{.4pt}
\end{center}

\begin{center}\textls[120]{Kleinste Zwischenzeit zwischen den Durchgängen durch zwei gegebene Almucantarats, rein analytisch.}\end{center}

Höhen \(a=A+\alpha\), \(a'=A-\alpha\)

Stundenwinkel \(h=H-\varepsilon\), \(h'=H+\varepsilon\)

Polhöhe \(\varphi\)

Declination \(\delta\).

[Es wird für eine gegebene Polhöhe \(\varphi\) die Declination \(\delta\) gesucht, für die die genannte Zwischenzeit \(h'-h=2\varepsilon\) möglichst klein ist.]
\begin{flalign*}
\text{1)}&& \sin a&=\sin\varphi\sin\delta+\cos\varphi\cos\delta\cos h&&\\
\text{2)}&& \sin a'&=\sin\varphi\sin\delta+\cos\varphi\cos\delta\cos h'&&
\end{flalign*}
\noindent Bedingung des Minimum \(\frac{d(h'-h)}{d\delta}=0\), oder \(\frac{dh}{d\delta}=\frac{dh'}{d\delta}\), also
\begin{flalign*}
\text{3)}&& \frac{\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h}{\sin h}&=\frac{\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h'}{\sin h'}.&&
\end{flalign*}

Es werde noch gesetzt
\begin{flalign*}
\text{4)}&& F\cos a&=\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h&&\\
\text{5)}&& G\cos a&=\hphantom{\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h}\llap{$\cos\varphi\sin h$}&&\\
\text{6)}&& F'\cos a'&=\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h'&&\\
\text{7)}&& G'\cos a'&=\hphantom{\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h'}\llap{$\cos\varphi\sin h'$}.&&
\end{flalign*}
\noindent Aus Quadrirung der Gleichungen 1), 4), 5) und Addirung folgt
\[
FF+GG=1,
\]
\clearpage\SourceLeaf{371}\HistoricalHead{366}{L}{SHÄRISCHE UND PRAKTISCHE ASTRONOMIE. NACHLASS.}
\noindent und ebenso aus 2), 6), 7) wird
\[
F'F'+G'G'=1.
\]
\noindent Die Gleichung 3) ergibt \(\frac{F}{G}=\frac{F'}{G'}\). Hieraus folgt, dass entweder \(F'=F\), \(G'=G\) oder \(F'=-F\), \(G'=-G\) sein muss, was denn zwei verschiedene Arten, den Gleichungen 1), 2), 3) Genüge zu leisten, ergibt.

\begin{center}\textls[120]{Erste Auflösung}: \(F'=F\), \(G'=G\).\end{center}

Man bemerke zuerst, dass nach 5) und 7) die Grössen \(\sin h\), \(\sin h'\) gleiche Zeichen haben, oder die Durchgänge durch die beiden Almucantarats auf einer und derselben Seite des Meridians Statt finden müssen, insofern \(a\) und \(a'\) immer zwischen den Grenzen \(-90^0\) und \(+90^0\) liegen. Führt man jetzt in den Gleichungen 1), 2); 4), 6); 5), 7) anstatt \(a\), \(a'\), \(h\), \(h'\) die Grössen \(A\), \(\alpha\), \(H\), \(\varepsilon\) ein, so gibt die resp. Addition und Subtraction je zweier
\[
\begin{array}{@{}r@{\qquad}r@{\;=\;}l@{}}
\text{8)} & \sin A\cos\alpha & \sin\varphi\sin\delta+\cos\varphi\cos\delta\cos H\cos\varepsilon\\
\text{9)} & \cos A\sin\alpha & \phantom{\sin\varphi\sin\delta+{}}\cos\varphi\cos\delta\sin H\sin\varepsilon\\
\text{10)} & F\cos A\cos\alpha & \sin\varphi\cos\delta-\cos\varphi\sin\delta\cos H\cos\varepsilon\\
\text{11)} & F\sin A\sin\alpha & \phantom{\sin\varphi\cos\delta-{}}\cos\varphi\sin\delta\sin H\sin\varepsilon\\
\text{12)} & G\cos A\cos\alpha & \cos\varphi\sin H\cos\varepsilon\\
\text{13)} & G\sin A\sin\alpha & \cos\varphi\cos H\sin\varepsilon.
\end{array}
\]

Es folgt hieraus vermöge \(10)\times13)-11)\times12)\)
\[
\cos\varphi\sin\varphi\cos\delta\cos H\sin\varepsilon-\cos\varphi^2\sin\delta\cos\varepsilon\sin\varepsilon=0
\]
\noindent oder
\[
\begin{array}{@{}r@{\qquad}r@{\;=\;}l@{}}
\text{14)} & \tan\!\mathrm{g}\,\varphi\cos H & \tan\!\mathrm{g}\,\delta\cos\varepsilon.
\end{array}
\]
\noindent Aus \(9)^2+11)^2+13)^2\) folgt \(\sin\alpha^2=\cos\varphi^2\sin\varepsilon^2\) oder
\[
\begin{array}{@{}r@{\qquad}r@{\;=\;}l@{}}
\text{15)} & \sin\alpha & \pm\cos\varphi\sin\varepsilon,
\end{array}
\]
\noindent hiemit aus 9), 11), 12), 13)
\[
\begin{array}{@{}r@{\qquad}r@{\;=\;}l@{}}
\text{16)} & \cos\;A & \pm\cos\delta\sin H\\
\text{17)} & F\sin A & \pm\sin\delta\sin H\qquad\text{unnöthig}\\[1ex]
\text{18)} & G\cos\alpha & \pm\dfrac{\cos\varphi\cos\varepsilon}{\cos\delta}\\[2ex]
\text{19)} & G\sin A & \pm\cos H
\end{array}
\]
\clearpage\SourceLeaf{372}\HistoricalHead{367}{R}{\SourceUncertain{DAUER}{DAÜER} DER DÄMMERUNG.}
\noindent und aus 18), 19)
\begin{flalign*}
&\text{20)}&\cos a\cos H\cos\delta&=\sin A\cos\varphi\cos\varepsilon&&
\end{flalign*}
\noindent und mit 14) verbunden
\begin{flalign*}
&\text{21)}&\cos a\sin\delta&=\sin A\sin\varphi.&&
\end{flalign*}
\noindent Die Gleichungen 15), 16), 21) enthalten die Auflösung der Aufgabe [, indem \(\varepsilon\) aus 15), \(\delta\) aus 21) und sodann \(H\) aus 16) folgt, letzteres schärfer und eindeutig aus 14)].

\begin{center}\textls[120]{Zweite Auflösung}: \(F'=-F\), \(G'=-G\).\end{center}
Hier werden zufolge Gl[eichungen] 5) u[nd] 7) die Durchgänge auf entgegengesetzten Seiten des Meridians liegen. Die Gleichungen 1), 2), 4)—7) erhalten hier folgende Gestalt
\begin{flalign*}
&\text{22)}&\sin A\cos a&=\phantom{-}\sin\varphi\sin\delta+\cos\varphi\cos\delta\cos H\cos\varepsilon&&\\
&\text{23)}&\cos A\sin a&=\hphantom{-\sin\varphi\sin\delta+{}}\cos\varphi\cos\delta\sin H\sin\varepsilon&&\\
&\text{24)}&F\sin A\sin a&=-\sin\varphi\cos\delta+\cos\varphi\sin\delta\cos H\cos\varepsilon&&\\
&\text{25)}&F\cos A\cos a&=\hphantom{-\sin\varphi\cos\delta}-\cos\varphi\sin\delta\sin H\sin\varepsilon&&\\
&\text{26)}&G\sin A\sin a&=\hphantom{-\sin\varphi\cos\delta}-\cos\varphi\sin H\cos\varepsilon&&\\
&\text{27)}&G\cos A\cos a&=\hphantom{-\sin\varphi\cos\delta}-\cos\varphi\cos H\sin\varepsilon.&&
\end{flalign*}
Hienach vermöge 24)~\(\times\)~27)~\(-\)~25)~\(\times\)~26)
\[
0=\cos\varphi\sin\varphi\cos\delta\cos H\sin\varepsilon-\cos\varphi^2\sin\delta\cos\varepsilon\sin\varepsilon
\]
\noindent oder
\begin{flalign*}
&\text{27[a])}&\operatorname{tang}\varphi\cos H&=\operatorname{tang}\delta\cos\varepsilon.&&
\end{flalign*}
Ferner aus 23)\(^2+{}\)25)\(^2+{}\)27)\(^2\): \(\cos A^2=\cos\varphi^2\sin\varepsilon^2\) oder
\begin{flalign*}
&\text{28)}&\cos A&=\pm\cos\varphi\sin\varepsilon&&
\end{flalign*}
\noindent und durch Verbindung mit 23), 25), 27):
\begin{flalign*}
&\text{29)}&\sin a&=\pm\cos\delta\sin H&&\\
&\text{30)}&F\cos a&=\pm\sin\delta\sin H&&\\
&\text{31)}&G\cos a&=\pm\cos H&&\\
&\text{32)}&G\sin A&=\pm\tfrac{\cos\varphi\cos\varepsilon}{\cos\delta}.&&
\end{flalign*}
\noindent Dann aus 31) u[nd] 32)
\clearpage\SourceLeaf{373}\HistoricalHead{368}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. NACHLASS.}
\noindent\hspace*{\parindent}33)\hfill\(\cos a\cos\varphi\cos\varepsilon=\sin A\cos H\cos\delta\)\hfill\mbox{}

\noindent und mit 27[a]) verbunden:

\noindent\hspace*{\parindent}34)\hfill\(\cos a\sin\varphi=\sin A\sin\delta\)\hfill\mbox{}

\noindent wo 28), 29) u[nd] 34) alles zur Auflösung gehörige enthalten.

Übrigens müssen für die erste Auflösung in 15)—19) entweder bloss die obern oder bloss die untern [Vorzeichen] gewählt werden, und ebenso für die zweite Auflösung in den Gleichungen 28)—32).

\begin{center}\rule{4.5em}{0.4pt}\end{center}

Durch geometrische Betrachtungen erhält man die Auflösung am zierlichsten, wenn man die Construction auf einer Himmelskugel vornimmt, auf der die Sterne fest sind, das Zenith beweglich. Anstatt der vorgeschriebenen Höhen \(a\), \(a'\) gebraucht man lieber die Zenithdistanzen \(90^0-a=t\), \(90^0-a'=t'\). Man betrachte auf jener Kugelfläche das Viereck, wo \(PZ=PZ'=90^0-\varphi\), \(SZ=t\), \(SZ'=t'\). Bei diesen vorgeschriebenen Grössen der Seiten kann das

\begin{center}
\GaussFigure{o-045}{\begin{tikzpicture}[scale=0.8,line width=1.1pt]
\coordinate (P1) at (3.78,3.25);
\coordinate (Z1) at (2.0,0.6);
\coordinate (Za) at (6.5,1.6);
\coordinate (S1) at (4.9,2.25);
\draw (Z1) to[bend left=15] (P1);
\draw (P1) to[bend left=18] (Za);
\draw (Z1) to[bend left=15] (S1);
\draw (S1) to[bend left=10] (Za);
\node[above] at (P1) {\(P\)};
\node[below] at (Z1) {\(Z\)};
\node[below right] at (Za) {\(Z'\)};
\node[below] at (S1) {\(S\)};
\coordinate (P2) at (11.5,3.25);
\coordinate (Z2) at (10.15,0.45);
\coordinate (Zb) at (12.4,0.4);
\coordinate (S2) at (13.6,1.05);
\draw (Z2) to[bend left=15] (P2);
\draw (P2) to[bend left=18] (Zb);
\draw (Z2) to[bend left=15] (S2);
\draw (S2) to[bend right=5] (Zb);
\node[above] at (P2) {\(P\)};
\node[below] at (Z2) {\(Z\)};
\node[below] at (Zb) {\(Z'\)};
\node[right] at (S2) {\(S\)};
\end{tikzpicture}}
\end{center}

\noindent Viereck durch Verschiebung unendlich viele verschiedene Gestalten annehmen, so jedoch, dass \(ZZ'\) nicht grösser als \(t+t'\) und nicht kleiner als \(t-t'\) werden kann. Zugleich kann aber \(ZZ'\) nicht grösser als \(2\,(90^0-\varphi)\) werden. Ist \(t+t'<2\,(90^0-\varphi)\), so sind beide Formen (\(ZZ'=t-t'\) und \(ZZ'=t+t'\)) möglich, und die dabei Statt findenden Werthe des Winkels \(P\) geben die kleinste und die grösste Dauer des Überganges von \(t\) zu \(t'\); im entgegengesetzten Fall findet bloss ein Minimum, kein Maximum Statt; nämlich \(P\) kann dann den Werth \(180^0\) erreichen und bei weiterer Formänderung des Vierecks in überstumpfe Werthe übergehen.
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{374}\HistoricalHead{369}{R}{DAUER DER DÄMMERUNG.}\HistoricalFoot{XI1.}{47}
\begin{center}
[5.]\\[8pt]
\rule{.27\textwidth}{.4pt}\\[2pt]
{\small [Einzelne Zettel, Lc 1.]}\\[-4pt]
\rule{.27\textwidth}{.4pt}
\end{center}
\begin{center}\textls[120]{Dämmerung [bei] südl[icher] Decl[ination]} \(=\delta\), \textls[120]{[deren] Dauer der Äquinoctialdämmerung} [\(\lambda\)] \textls[120]{gleich [ist].}\quad \(D\) [\(=\)] \textls[120]{Tiefe unter dem Horiz[ont beim Aufhören der Dämmerung,} \(t=\) \textls[120]{Stundenwinkel beim Untergang.}]\end{center}

\noindent\hspace*{2em}\makebox[3em][l]{1)}\hfill\(\sin D=\sin\varphi\sin\delta-\cos\varphi\cos\delta\cos(t+\lambda),\)\hfill\null

\noindent\hspace*{2em}\makebox[3em][l]{2)}\hfill\(\sin D=\cos\varphi\sin\lambda\)\hfill\null

\noindent[für das Äquinoctium, wo \(\delta=0\), \(t=90^0\)]

\noindent\hspace*{2em}\makebox[3em][l]{3)}\hfill\(0=\sin\varphi\sin\delta-\cos\varphi\cos\delta\cos t.\)\hfill\null

\noindent\hspace*{4em}Aus 1) u[nd] 2):

\noindent\hspace*{2em}\makebox[3em][l]{[3 a]}\hfill\(\sin\lambda=\operatorname{tang}\varphi\sin\delta-\cos\delta\cos t\cos\lambda+\cos\delta\sin t\sin\lambda.\)\hfill\null

\noindent\hspace*{4em}[Aus] 1), 2), 3):

\noindent\hspace*{2em}\makebox[3em][l]{[3 b]}\hfill\(\sin\lambda=\cos\delta\cos t\,.\,(1-\cos\lambda)+\cos\delta\sin t\sin\lambda.\)\hfill\null

\noindent[Aus den beiden letzten Gleichungen folgt
\[
0=\operatorname{tang}\varphi\sin\delta-\cos\delta\cos t
\]
\noindent und aus 3 b)
\[
1=\cos\delta\cos t\operatorname{tang}\tfrac{1}{2}\lambda+\cos\delta\sin t.]
\]
\noindent Also

\noindent\hspace*{2em}\makebox[3em][l]{4)}\hfill\(1=\operatorname{tang}\varphi\sin\delta\operatorname{tang}\tfrac{1}{2}\lambda+\cos\delta\sin t\)\hfill\null

\noindent oder quadrirt
\[
1-2\operatorname{tang}\varphi\sin\delta\operatorname{tang}\tfrac{1}{2}\lambda+\operatorname{tang}\varphi^2\sin\delta^2\operatorname{tang}\tfrac{1}{2}\lambda^2=\cos\delta^2-\operatorname{tang}\varphi^2\sin\delta^2
\]
\noindent und
\[
\sin\delta=\frac{2\operatorname{tang}\varphi\operatorname{tang}\tfrac{1}{2}\lambda}{1+\operatorname{tang}\varphi^2+\operatorname{tang}\varphi^2\operatorname{tang}\tfrac{1}{2}\lambda^2}=\frac{2\cos\varphi\sin\varphi\operatorname{tang}\tfrac{1}{2}\lambda}{1+\sin\varphi^2\operatorname{tang}\tfrac{1}{2}\lambda^2}
\]
\noindent oder
\[
\sin\varphi\operatorname{tang}\tfrac{1}{2}\lambda=\operatorname{tang}w
\]
\noindent gesetzt, [wo \(\lambda\) aus 2) bestimmt werden kann]:
\[
\sin\delta=\frac{2\cos\varphi\operatorname{tang}w}{1+\operatorname{tang}w^2}=\cos\varphi\sin2w.
\]
\begin{center}Q. E. D.\end{center}
\clearpage\SourceLeaf{375}\HistoricalHead{370}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}BEMERKUNGEN.\end{center}
Die Zettel, aus denen die beiden vorstehenden Notizen entnommen sind, fanden sich in \textsc{Gauss}' Exemplar von \textsc{Fontana}, \textit{Disquisitiones physico-mathematicae} vor; sie sind jetzt im Nachlass unter Lc 1 eingeordnet. \textsc{Fontana} löst in einem Kapitel das Problem der kürzesten Dämmerung, das \textsc{Gauss} in der Notiz [4] behandelt. Mit diesem, wie mit dem in der Notiz [5] gelösten Problem, hatten sich damals ausser \textsc{Nonius}, dessen Namen und Formeln \textsc{Gauss} auf einem der Zettel angibt, auch andere beschäftigt; vgl. Berliner astronomisches Jahrbuch für 1783, Seite 94 und Connaissance des Temps pour l'an 1818, Seite 382.

Die Dauer der kürzesten Dämmerung ergibt sich aus der ersten Notiz, wenn man diese auf die Sonne bezieht. Für kleine südliche Deklinationen der Sonne ist die Dämmerung kürzer als die des Aequinoktiums und erreicht ein Minimum; bei weiterer Abnahme der Deklination nimmt sie wieder zu, wird der Aequinoktialdämmerung gleich und übersteigt sie.

Für Göttingen (\(\varphi=51^0{,}530\)) findet man für die kürzeste Dämmerung wenn man \(\mathrm{A}-\alpha=-18^0\) annimmt, \(2\varepsilon=1^{\mathrm{h}}56^{\mathrm{m}}{,}5\), \(H=6^{\mathrm{h}}22^{\mathrm{m}}{,}1\) und \(\delta=-7^0{,}12\), und für die Deklination, bei der die Dämmerungsdauer derjenigen der Aequinoktien (nämlich \(1^{\mathrm{h}}59^{\mathrm{m}}{,}1\)) gleich ist, \(\delta=-14^0{,}38\).
\begin{flushright}\textsc{Brendel}.\end{flushright}
\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{376}\HistoricalHead{371}{R}{MONDFINSTERNISSE.}\HistoricalFoot{}{47*}
\vspace*{8\baselineskip}
\begin{center}[6.]\\[2pt]{\large [ÜBER DIE BERECHNUNG VON MONDFINSTERNISSEN.]}\\[6pt]\textsc{Gauss} an \textsc{Gerling} [ohne Datum.]\end{center}

Die Auflösung der Aufgabe, den Anfang und das Ende der [Mond-]Finsterniss auf der Erde mit Rücksicht auf die sphäroidische Gestalt der letztern zu bestimmen, ist nicht ganz richtig[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Der Zweck des Briefes ergibt sich aus dessen Schlussworten, die lauten:] »Sonst habe ich nichts erhebliches bei Ihrem Vortrage zu erinnern gefunden. Ihr M[anuskri]pt will ich morgen Hrn. \textsc{Enke} mitgeben.«}\endgroup]. Offenbar müssen beim ersten Anfang der Finsterniss der Kreis, der die Projection des Mondes ist, und die Ellipse, die die Projection der Erde ist, einander berühren; aber dieser Berührungspunkt und die Mittelpunkte des Kreises und der Ellipse liegen nun nicht mehr in Einer geraden Linie, wie Sie doch auch bei der sphäroidischen Erde angenommen haben. Die einfachste vollkommen strenge Auflösung für diesen Fall scheint mir etwa auf folgende Art geführt werden zu müssen:

Es sei

\noindent\hangindent=4.5em\hangafter=1\makebox[4.5em][r]{\(\delta\) \dots\ }Halbmesser des Mondes,

\noindent\hangindent=4.5em\hangafter=1\makebox[4.5em][r]{\(\xi\), \(\eta\) \dots\ }Coordinaten des Mittelpunktes des Mondes beim Anfang oder Ende der Finsterniss,

\noindent\hangindent=4.5em\hangafter=1\makebox[4.5em][r]{\(x, y\) \dots\ }die Coordinaten desjenigen Punktes der Projection des Erdumfangs, wo die Berührung geschieht,

\noindent\hangindent=4.5em\hangafter=1\makebox[4.5em][r]{\(a\), \(b\) \dots\ }die halben Axen der Projection des Erdsphäroids,

\noindent so hat man

\noindent\hspace*{2em}1)\hfill\(\frac{xx}{aa}+\frac{yy}{bb}=1\)\hfill\hbox{}

\noindent\hspace*{2em}2)\hfill\((\xi-x)^2+(\eta-y)^2=\delta\delta\)\hfill\hbox{}

\noindent\hspace*{2em}3)\hfill\((\xi-x)\,dx+(\eta-y)\,dy=0.\)\hfill\hbox{}
\clearpage\SourceLeaf{377}\HistoricalHead{372}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. BRIEFWECHSEL.}
\noindent Diese dritte Gleichung folgt aus der Bedingung der Berührung, vermöge welcher unter allen Punkten des Umfangs der Erdellipse derjenige, dessen Coordinaten \(x, y\) sind, das kleinste \(\delta\) in Beziehung auf den als bestimmt anzusehenden Punkt, dessen Coordinaten \(\xi, \eta\) sind, geben muss; 3) ist also aus der Differentiation von 2) gefunden, indem bloss \(x\) u[nd] \(y\) als veränderlich betrachtet werden. --- Die Differentiation von 1) gibt
\begin{flalign*}
&\text{4)} && \frac{x\,dx}{aa}+\frac{y\,dy}{bb}=0, &&
\end{flalign*}
\noindent und aus der Verbindung von 3) u[nd] 4)
\begin{flalign*}
&\text{5)} && aay\,(\xi-x)=bbx(\eta-y). &&
\end{flalign*}
\noindent Man setze, um 2) Genüge zu thun,
\begin{flalign*}
&\text{6)} && \xi-x=\delta\cos\psi &&\\
&\text{7)} && \eta-y=\delta\sin\psi, &&
\end{flalign*}
\noindent so wird 5):
\begin{flalign*}
&\text{8)} && \frac{aay}{bbx}=\mathrm{tg}\,\psi &&
\end{flalign*}
\noindent und folglich, wenn man \(x\) u[nd] \(y\) aus 1) u[nd] 8) bestimmt, aus 6) u[nd] 7):
\begin{flalign*}
&\text{9)} && \xi=\left\{\frac{aa}{\sqrt{(aa\cos\psi^2+bb\sin\psi^2)}}+\delta\right\}\cos\psi &&\\
&\text{10)} && \eta=\left\{\frac{bb}{\sqrt{(aa\cos\psi^2+bb\sin\psi^2)}}+\delta\right\}\sin\psi. &&
\end{flalign*}
Da nun \(\xi\) u[nd] \(\eta\) Functionen von der Zeit \(t\) sind, so hat man zwei Gleichungen zwischen \(t\) und \(\psi\), aus denen beide Grössen bestimmt werden müssen. Die indirecte Methode wird dazu am bequemsten sein. Um also erst genäherte Werthe zu erhalten, darf man \(b=a\) und den Weg des Mondes geradlinig und der Zeit proportional beschrieben ansehen. \(\xi\) u[nd] \(\eta\) haben also die Form

\noindent\(\left.\begin{array}{@{}l@{}}\xi\;=A+Bt\\ \eta=C+Dt\end{array}\right\}\)\ \parbox[c]{0.76\linewidth}{wo man auch der Bequemlichkeit wegen \(A=0\) setzen kann,\\ wenn man die Zeit vom Augenblick der \Conjunction{} in AR zählt,}

\noindent also \(D\xi-B\eta=DA-BC\) oder
\[
D(a+\delta)\cos\psi-B(a+\delta)\sin\psi=DA-BC,
\]
\noindent woraus \(\psi\) leicht folgt, und damit auch \(t\). Nachdem die genäherten Werthe gefunden sind, darf man, wenigstens innerhalb der kleinen Zwischenzeit zwischen
\clearpage\SourceLeaf{378}\HistoricalHead{373}{R}{MONDFINSTERNISSE.}
\noindent diesen genäherten Zeitmomenten u[nd] den wahren, \(\xi\) u[nd] \(\eta\) linearisch durch \(t\) bestimmt oder in der Form \(\xi=A'+B't\), \(\eta=C'+D't\) enthalten ansehen. Hier thut man nun besser, \(t\) von der Zeit der genäherten Zeitmomente des Anfangs u[nd] Endes (versteht sich, dass \textls[120]{für jedes} eine eigne Rechnung geführt werden muss) an zu zählen, wo also \(A'\) u[nd] \(C'\) den ersten genäherten Werthen von \(\xi\) u[nd] \(\eta\) gleich sind und \(B'\), \(D'\) durch Interpolation oder auf andere Weise leicht mit äusserster Schärfe gefunden werden.

Wenn man dann für \(\xi\) u[nd] \(\eta\) ihre Werthe aus 9) u[nd] 10) in der Gleichung \(D'\xi-B'\eta=D'A'-B'C'\) substituirt, so erhält man eine Gleichung, in der bloss \(\psi\) unbekannt, und also aus ihr durch leichte Rechnung gefunden werden kann. Aus \(\psi\) folgt dann leicht Polhöhe, Stundenwinkel, \(\xi\) und \(t\), und aus \(t\) u[nd] Stundenwinkel die Länge des Orts\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Offenbar bezeichnet \(\psi\) die Richtung der geraden Linie vom Berührungsp[un]kt bis zum M[ittelpun]kt des \MoonSign; und die Richtung der geraden Linie vom M[ittelpun]kt der Erde bis zum Berührungsp[un]kte hat zur Tangente \(\frac{y}{x}\), jener Winkel aber \(\frac{aay}{bbx}\).}\endgroup. . . .

\begin{center}\rule{1.6in}{0.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{379}\HistoricalHead{374}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. NACHLASS.}
\vspace*{8\baselineskip}
\begin{center}
{[}7.{]}\\[2pt]
{\large {[}LÄNGENBESTIMMUNG AUS STERNBEDECKUNGEN.{]}}\\[6pt]
\rule{.32\textwidth}{.4pt}\\[-2pt]
{\small {[}Aus Handbuch Be ({\scriptsize 19}), Seite {\scriptsize 71}.{]}}\\[-6pt]
\rule{.32\textwidth}{.4pt}
\end{center}

\begin{center}
Bedeckung des Aldebaran 1812 Oct. 22.\\[4pt]
Aus der Connaissance des tems.
\end{center}

\begin{center}\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{r@{\,}r@{\;}r|l@{\,}r@{\;}r|l@{\,}r@{\;}r|l@{\,}r@{\;}r|l@{\,}r@{\;}r|c|c}
\multicolumn{3}{c|}{W[ahre] Z.} & \multicolumn{3}{c|}{St[ern]. Z.} & \multicolumn{3}{c|}{Stund. W.} & \multicolumn{3}{c|}{Länge des\,\MoonSign} & \multicolumn{3}{c|}{Breite des \MoonSign} & Aeq.\,H.\,Par[allaxe] & Halbm[esser]\\
\(10^{\mathrm{h}}\) & \(40^{\mathrm{m}}\) & \(0^{\mathrm{s}}\) & \(0^{\mathrm{h}}\) & \(29^{\mathrm{m}}\) & \(15\overset{\mathrm{s}}{,}1\) & \(20^{\mathrm{h}}\) & \(4^{\mathrm{m}}\) & \(3\overset{\mathrm{s}}{,}3\) & \(65^0\) & \(47'\) & \(27\overset{\prime\prime}{,}9\) & \(-\,5^0\) & \(0'\) & \(17\overset{\prime\prime}{,}3\) & \(3622\overset{\prime\prime}{,}56\) & \\
12 & 40 & 0 & 2 & 29 & 34,1 & 22 & 4 & 22,3 & 67 & 1 & 23,3 & \(-\,4\) & 59 & 12,5 & 3618,72 & \(993\overset{\prime\prime}{,}7\)\\
14 & 40 & 0 & 4 & 29 & 53,1 & 24 & 4 & 41,3 & 68 & 15 & 8,3 & \(-\,4\) & 57 & 59,6 & 3614,89 & \\
\end{tabular}
\end{center}

\begin{center}
\begin{tabular}{r@{\ }l@{\qquad}l@{\ \ }l@{\qquad}l@{\ \ }l}
Aldebaran :\ \ AR & \(=66^0\,17'\,56\overset{\prime\prime}{,}7\) & Länge & \(67^0\,10'\,28\overset{\prime\prime}{,}2\) & Obl. Ecl. & \(23^0\,27'\,42\overset{\prime\prime}{,}4\)\\
D & \(=16\quad\ 7\ \,20,7\) & Breite & \(-\,5\ \,28\ \,\SourceUncertain{45,5}{45.5}\) & {[}\(p=\){]} & \(\phantom{0}9\ \,15\quad 5,9\)
\end{tabular}
\end{center}

\noindent\hspace*{3em}Zur Berechnung der Coordinaten des Mondes

\begin{center}
\begin{tabular}{l@{\qquad\quad}l}
Länge des Mondes \(\lambda\) & Länge des Sterns \(l\)\\[2pt]
Breite des Mondes \(\beta\) & Breite des Sterns \(b\)\\[2pt]
 & Positionswinkel \(p\)
\end{tabular}
\end{center}

\noindent\makebox[3em][l]{[1]}\hfill\(\displaystyle\frac{\mathrm{tang}\,\beta}{\cos(\lambda-l)}=\mathrm{tang}\,\beta^*\qquad\beta^*=\beta+\frac{\sin2\beta\,.\,(\lambda-l)^2}{4\times206265}\)\hfill\null

\noindent\makebox[3em][l]{[2]}\hfill\(\displaystyle\frac{\mathrm{tang}(\lambda-l)\cos\beta^*}{\sin(\beta^*-b)}=\mathrm{tang}\,u\qquad\mathrm{tang}\,u=\frac{\lambda-l}{\beta^*-b}\cos\beta^*\sqrt[3]{\sec(\lambda-l)^2.\sec(\beta^*-b)}\)\hfill\null

\noindent\makebox[3em][l]{[3]}\hfill\(\displaystyle\frac{206265\sin(\lambda-l)\,.\cos\beta}{\sin u}\,\frac{\sin(\mathrm{par.\ hor.\ const.})}{\sin(\mathrm{par.\ hor.})}=A=\frac{(\lambda-l)\cos\beta\,.\sin(\mathrm{par.\ c.})}{\sqrt[3]{\sec(\lambda-l)}\,.\sin u\sin(\mathrm{par.})}\)\hfill\null

\noindent\makebox[3em][l]{[4]}\hfill\(\displaystyle\left.\begin{aligned}x&=A\sin(u-p)\\y&=A\cos(u-p)\end{aligned}\right\}\) in Beziehung auf den Aequator.\hfill\null
\clearpage\SourceLeaf{380}\HistoricalHead{375}{R}{STERNBEDECKUNGEN.}
[Im Beispiel ergibt sich für die beiden äussern Oerter:]
\begin{center}
\begin{tabular}{r@{\qquad\qquad}r@{\qquad\qquad}r}
$\beta^*$ & $-\quad5^0\;\;0'\,22''$ & $-\quad4^0\,58'\;\;3''$\\[2pt]
$u$ & $108\;\;56\;\;30$ & $64\;\;\;30\;\;\mathit{58}$\\[2pt]
[log] $A$ & $3{,}71927\,n$ & $3{,}6321\mathit{0}$\\[2pt]
$x$ & $-\,5164\overset{\prime\prime}{,}5$ & $+\,3522\overset{\prime\prime}{,}6$\\[2pt]
$y$ & $+\;\;\;881{,}9$ & $+\,244\mathit{2}{,}\mathit{4}$
\end{tabular}
\end{center}
[Es seien für den]
\begin{center}
\begin{tabular}{c@{\qquad\qquad}c@{\qquad\qquad\qquad}c}
St[unden-]W[inkel] & \multicolumn{2}{c}{[die] Coord[inaten des Mondes]}\\[2pt]
$T$ & $x$ & $y$\\[2pt]
$T+t$ & $x'$ & $y'$
\end{tabular}
\end{center}
\noindent\hspace*{2\parindent}$\theta$ Zeit der Zusammenkunft, wo Absc[isse] $=0$, Ord[inate] $=\eta$

\noindent\hspace*{2\parindent}$\zeta$ Neigung der Bahn, $n$ Bewegung in $1^{\mathrm{s}}$ St[ern-]Z[eit].

\noindent[5]\hfill$\frac{y'-y}{x'-x}=\operatorname{tang}\zeta\qquad\frac{x'-x}{t\cos\zeta}=\frac{y'-y}{t\sin\zeta}=n$\hfill\mbox{}

\noindent[6]\hfill$y-x\operatorname{tang}\zeta=\eta$\hfill\mbox{}

\noindent[7]\hfill$\theta=T-\frac{xt}{x'-x}$\hfill\mbox{}

\noindent[8]\hfill Zeit der Zusammenkunft in Länge $=\theta-\frac{\eta\sin p}{n\cos(\zeta-p)}$.\hfill\mbox{}

[Die Rechnung ergibt]
\begin{center}
$\zeta=10^0\,11'\,\mathit{0}''\qquad\log n=9{,}7862\mathit{7}\qquad\eta=+\,18\mathit{09}{,}\mathit{6}$\\[2pt]
[$\theta=$] \Conjunction{} in AR $22^{\mathrm{h}}\,27^{\mathrm{m}}\,6\overset{\mathrm{s}}{,}\mathit{7}$\qquad \Conjunction{} in Long. $22^{\mathrm{h}}\,19^{\mathrm{m}}\,10\overset{\mathrm{s}}{,}\mathit{7}$
\end{center}
\noindent Coordinaten eines Punkts der Erde, wo Stundenwinkel des Sterns $h$, verbesserte Polhöhe [$\varphi$], verbesserte Horizontalparallaxe $P$
\[
\text{I.}\qquad\left\{\begin{array}{l@{\qquad\qquad}l}
a=P\cos\varphi\sin h & =P\sin z\sin M\\
b=P\sin\varphi\cos\delta-P\cos\varphi\sin\delta\cos h & =P\sin z\cos M
\end{array}\right.
\]
\[
\text{II.}\qquad\left\{\begin{array}{r@{\;}l}
\text{Es sei}\;\;b-\eta & =q\sin\mu\\
a\qquad & =q\cos\mu
\end{array}\right.\qquad\text{Halbmesser [des] }\Moon=\rho.
\]
Bei der Berührung Richtung der Linie vom proj[icirten] Ort des P[un]kts der Erde zum projic[irten] Ort des Mondsmittelp[unkts] $=\zeta+90^0+\nu$; Zeit $=\theta+\vartheta$, also

\noindent[9]\hfill$\begin{array}{r@{}l}
n\vartheta\cos\zeta-q\cos\mu & {}=-\rho\sin(\nu+\zeta)\\
n\vartheta\sin\zeta-q\sin\mu & {}=\phantom{-}\;\rho\cos(\nu+\zeta).\ \ .
\end{array}$\hfill\mbox{}
\clearpage\SourceLeaf{381}\HistoricalHead{376}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. NACHLASS.}
\noindent Hieraus
\[
\begin{array}{@{}l@{\qquad}c@{}}
\text{III.} & \cos\nu=\dfrac{q\sin(\zeta-\mu)}{\rho}\\[2ex]
\text{IV.} & \vartheta=\dfrac{q}{\cos\nu}\cdot\dfrac{\cos(\zeta-\mu+\nu)}{n}=\dfrac{q}{n}\cos(\zeta-\mu)-\dfrac{\rho}{n}\sin\nu.
\end{array}
\]
\noindent Da aus II. zwei Werthe für \(\nu\) folgen, so gilt im Allgemeinen der, wofür \(\sin\nu\) positiv ist, für einen Eintritt, der andere für einen Austritt.

Die Bedeutung von \(\mu\), \(\nu\), \(\zeta\) ist am leichtesten so zu übersehen:

In der Projection sind drei Punkte
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[1.] Ort des Mondsmittelpunkts zur Zeit \(\theta\),
\item[2.] Ort des Mondsmittelpunkts zur Zeit \(\theta+\vartheta\),
\item[3.] Ort des Beobachtungsorts oder des Punkts im Mondsrande, wo die Berührung geschieht,
\end{list}
\noindent\hspace*{1.5em}
\begin{tabular}{@{}l@{\hspace{2.5em}}l@{\hspace{3em}}l@{\hspace{.6em}}c@{\hspace{.6em}}c@{\hspace{.6em}}c@{}}
1.2 & Länge \(=n\vartheta\) & Richtung \(\zeta\) & gegen & die & Abscissenlinie\\
1.3 & Länge \(=q\) & Richtung \(\mu\) & » & » & »\\
3.2 & Länge \(=\rho\) & \multicolumn{4}{l@{}}{Richtung \(\zeta+90^0+\nu\) gegen die Abscissenlinie.}
\end{tabular}

Ferner ist \(90^0-M\) die Richtung der Linie von der Projection des Mittelp[un]kts der Erde zum Punkt 3.

Die Richtungen von grössten Kreisen durch den Stern werden also folgendermassen dargestellt

\noindent\hspace*{3em}\begin{tabular}{@{}l@{\ }l@{}}
\(0\) . . . . . . . & Parallel mit dem Aequator nach Osten\\
\(90^0\) . . . . . . & nach dem Nordpol des Aequators\\
\(p\) . . . . . . . & Parallel mit der Ekliptik nach Osten\\
\(90^0-M\) . . . & Vertical nach oben\\
\(\zeta+90^0+\nu\) . . & nach dem Mondsmittelpunkt [durch den Punkt 3].
\end{tabular}

Man kann also ohne Bedenken die Richtungen von grössten Kreisen durch den Mittelp[un]kt des scheinb[aren] Mondsorts setzen

\noindent\hspace*{3em}\(\left.\begin{array}{@{}l@{}}
0\ \text{. . . . . . .}\\
90^0\ \text{. . . . . .}\\
p\ \text{. . . . . . .}\\
90^0-M\ \text{. . .}
\end{array}\right\}\)\ wie oben\\
\hspace*{3em}\(\zeta-90^0+\nu\) . . nach dem Stern [Punkt 3],\\
immer von Osten nach Norden zu gezählt.
\clearpage\SourceLeaf{382}\HistoricalHead{377}{R}{STERNBEDECKUNGEN.}\HistoricalFoot{XI1.}{48}
Der Stern erscheint also vom südl[ichen] Mondsrande
\begin{center}\begin{tabular}{@{}r@{\qquad}c@{\qquad}c@{\qquad}c@{\qquad}c@{\qquad}c@{\qquad}l@{}}
\(\zeta+\nu\) & nach & Osten & in & Bez[ug] & auf & Aequator\\
\(\zeta+\nu-p\) & » & » & » & » & » & Ekliptik\\
\(\zeta+\nu+M\) & » & » & » & » & » & den untersten Punkt.
\end{tabular}\end{center}
\noindent\begin{tabular}{@{}l@{\quad}l@{\qquad}r@{\qquad\qquad}r@{}}
Beispiel & & \multicolumn{1}{c}{Eintritt} & \multicolumn{1}{c}{Austritt}\\
& & \multicolumn{1}{c}{in Göttingen} & \multicolumn{1}{c}{in Göttingen}\\
& [Beobachtungszeit & \(22^{\mathrm{h}}\,7^{\mathrm{m}}\,45\overset{\mathrm{s}}{,}3\) & \(23^{\mathrm{h}}\,11^{\mathrm{m}}\,18\overset{\mathrm{s}}{,}0\)]\\
& \hspace*{2em}[=] & \(331^0\,56'\,20''\) & \(347^0\,49'\,30''\)\\
& \hspace*{2em}[\(\log a =\)] & \(3{,}02575\,n\) & \(2{,}67734\,n\)\\
& \hspace*{2em}[\(b-\eta =\) & \(346\overset{\prime\prime}{,}9\) & \(287\overset{\prime\prime}{,}3\)]\\
& \hspace*{2em}[\(\mu =\)] & \(161^0\,5\mathit{3}'\,\mathit{46}''\) & \(148^0\,5\mathit{2}'\,\mathit{13}''\)\\
& \hspace*{2em}[\(\log q =\)] & \(3{,}047\mathit{80}\) & \(2{,}744\mathit{87}\)\\
& \hspace*{2em}[\(\nu =\) & \(122^0\,9'\,59''\) & \(-\,111^0\,40'\,0''\)]\\
& \hspace*{2em}[\(\vartheta =\)] & \(-\,2984\overset{\mathrm{s}}{,}\mathit{1}\) & \(+\,82\mathit{7}\overset{\mathrm{s}}{,}\mathit{8}\)\\
& \hspace*{2em}[\(\theta+\vartheta =\)] & \(21^{\mathrm{h}}\,37^{\mathrm{m}}\,22\overset{\mathrm{s}}{,}\mathit{6}\) & \(22^{\mathrm{h}}\,40^{\mathrm{m}}\,5\mathit{4}\overset{\mathrm{s}}{,}\mathit{5}\)\\
& \hspace*{2em}[Beobachtung:] & \(22\quad\phantom{0}7\enspace45{,}3\) & \(23\enspace11\enspace\phantom{0}18{,}0\)\\
\cline{2-4}
& \hspace*{2em}[also Länge] & \(30^{\mathrm{m}}\,2\mathit{2}\overset{\mathrm{s}}{,}\mathit{7}\) & \(30^{\mathrm{m}}\,2\mathit{3}\overset{\mathrm{s}}{,}\mathit{5}\)\\
\end{tabular}
\begin{center}[im Mittel\qquad\(30^{\mathrm{m}}\,23\overset{\mathrm{s}}{,}1\)].\end{center}

\begin{center}\small BEMERKUNGEN.\end{center}
{\small
\textsc{Gauss} entnimmt aus der Mondephemeride drei Oerter, aus deren Daten er die Bewegung des Mondes gegen den Stern ableitet. Jedoch benutzt er in der vorstehenden Notiz nur die beiden äusseren Oerter; vermutlich sollte der dritte dazu dienen, die zweiten Differenzen der Mondbewegung, wenn nötig, zu berücksichtigen. Man denke sich um den Erdmittelpunkt eine Kugel gelegt und projiziere den Vorgang auf die an den Ort des Sterns gelegte Tangentialebene; den Radius der Kugel, d.~h. die Längeneinheit nimmt \textsc{Gauss} gleich der Entfernung des Mondes vom Erdmittelpunkt im mittleren Ort und die Zeit zählt er durch den Stundenwinkel des Sterns.

Den Bogen zwischen dem Stern und dem Mondmittelpunkt berechnet \textsc{Gauss} aus dem Dreieck »Pol der Ekliptik — Mond — Stern« durch Einführung der Hilfsgrössen

\hspace*{2em}\(\beta^*\) . . . Breite des Fusspunkts des vom Mondort auf den Breitenkreis des Sterns gefällten Lotes,

\hspace*{2em}\(u\)\enspace . . . Winkel am Stern,

\noindent wodurch man die Gleichungen [{\footnotesize 1}] und [{\footnotesize 2}], sowie für den Sinus dieses Bogens
\[
\sin\alpha=\frac{\sin(\lambda-l)\cos\beta}{\sin u}
\]
\noindent erhält. Die Projection \(A\) des Abstandes \(\Delta\) des Mondes vom Erdmittelpunkt auf die Tangentialebene ist \(=\Delta\sin\alpha\), also in der gewählten Längeneinheit und in Sekunden verwandelt
\[
A=206\,265\,\frac{\sin\pi_0}{\sin\pi}\sin\alpha
\]
\par}
\clearpage\SourceLeaf{383}\HistoricalHead{378}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. VERÖFFENTLICHUNG.}
\noindent entsprechend der Gleichung [3], wenn \(\pi\) die dem Zeitmoment entsprechende Parallaxe des Mondes und \(\pi_0\) seine Parallaxe für den mittleren Ort ist. Legt man nun in der Tangentialebene ein rechtwinkliges Koordinatensystem durch den Sternort, die \(y\)-Axe nach dem Nordpol des Aequators, die \(x\)-Axe nach Osten, so sind die Polarkoordinaten des Mondmittelpunkts in dieser Ebene \(A\) und \(u-p\), wenn \(p\) den »Positionswinkel«, d.\,h. den Winkel am Stern im Dreieck »Pol der Ekliptik — Pol des Aequators — Stern« bedeutet; hieraus folgen seine rechtwinkligen Koordinaten, wie in Gleichung [4].

Die Ausdrücke [5] bis [6] für die Neigung \(\zeta\) der Mondbahn und die Ordinaten \(\eta\) zur Zeit der Konjunktion in AR ergeben sich leicht. Die allgemein in der Zeit \(t_2-t_1\) vom Mond durchlaufene Strecke ist \(n(t_2-t_1)\) und ihre Komponenten
\[
\begin{aligned}
x_2-x_1&=n\,(\SourceUncertain{l}{t}_2-t_1)\cos\zeta\\
y_2-y_1&=n\,(t_2-t_1)\sin\zeta.
\end{aligned}
\]
\noindent Für \(x_2=0\), \(x_1=x\), \(y_2=\eta\), \(y_1=y\) erhält man den Wert [7] von
\[
\theta=T-\frac{x}{n\cos\zeta}=T-\frac{y-\eta}{n\sin\zeta}=T-\frac{x}{x'-x}\,t.
\]
\noindent Zählt man die Zeit von der Konjunktion, so hat man allgemein für die Koordinaten \(X\), \(Y\) des Mondes zur Zeit \(\tau\):
\[
\begin{aligned}
X&=n\,(\tau-\theta)\cos\zeta\\
Y-\eta&=n\,(\tau-\theta)\sin\zeta.
\end{aligned}
\]
Die Abszisse des Mondmittelpunkts, bei der die Konjunktion in Länge stattfindet, ist gleich
\[
-\frac{\eta\cos\zeta\sin p}{\cos(\zeta-p)},
\]
\noindent und hieraus folgt der Ausdruck [8] in der Notiz.

Die »verbesserte« Horizontalparallaxe des Mondes, d.\,h. der Radius des Beobachtungsortes, ausgedrückt in der gewählten Längeneinheit und in Sekunden, ist
\[
P=\frac{206\,265\sin\pi_0}{R},
\]
\noindent wenn \(R\) der Radius des Beobachtungsortes ist. Damit folgen für die rechtwinkligen Koordinaten \(a\) und \(b\) der Projektion des Beobachtungsortes die Ausdrücke I.

Bezeichnet man mit \(\zeta+\nu\) den Positionswinkel für den Ein- und Austritt, gezählt vom Südpunkt des Mondes nach Osten, so sind die Koordinaten für den entsprechenden Zeitpunkt \((\theta+\vartheta)\) einerseits
\[
\begin{aligned}
X&=a-\rho\sin(\zeta+\nu)\\
Y&=b+\rho\cos(\zeta+\nu)
\end{aligned}
\]
\noindent und andererseits
\[
\begin{aligned}
X&=n\vartheta\cos\zeta\\
Y-\eta&=n\vartheta\sin\zeta,
\end{aligned}
\]
\noindent woraus unmittelbar die Gleichungen [9] folgen.

Aus der beobachteten Zeit, d.\,h. dem Stundenwinkel \(h\) des Ein- oder Austritts finden sich durch die Gleichungen I. bis IV. die Grössen \(\zeta+\nu\) und \(\vartheta\). \(\theta+\vartheta\) ist die Zeit der Berührung für den Nullmeridian (im Beispiel Paris) und \(\theta+\vartheta-h\) demnach die Längendifferenz.

Aus dem Zahlenbeispiel in der Handschrift sind nur die wichtigsten Zahlen abgedruckt und ein Rechenfehler in den letzten Dezimalen verbessert worden; die geänderten Ziffern sind kursiv gesetzt. Das Beispiel scheint ein fingiertes zu sein, da diese Bedeckung des Aldebaran anscheinend in Göttingen nicht beobachtet worden ist. Das Original der Rechnung ergibt für Ein- und Austritt genau das gleiche Ergebnis für die Länge, nämlich \(30^{\mathrm{m}}\,23\overset{\mathrm{s}}{,}0\), was die eben ausgesprochene Vermutung bestätigen dürfte. Nach den neuesten Bestimmungen ist die Längendifferenz \(30^{\mathrm{m}}\,35\overset{\mathrm{s}}{,}4\).

\begin{flushright}\textsc{Brendel}.\end{flushright}

\begin{center}\rule{4cm}{0.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{384}\HistoricalHead{379}{R}{TAFELN FÜR ABERRATION, PRAECESSION, NUTATION.}\HistoricalFoot{}{48*}
\vspace*{6\baselineskip}
\begin{center}
[8.]\\[2pt]
{\large TAFELN ZUR BERECHNUNG DER ABERRATION, PRAECESSION,\\
LUNAR- UND SOLARNUTATION FÜR STERNZEIT EINGERICHTET.}
\end{center}

\noindent\rule{\textwidth}{0.4pt}\\
\noindent{\small\centering\textit{Hülfstafeln zu Zeit- und Breitbestimmungen}, herausgegeben von H. C. \textsc{Schumacher}, Kopenhagen 1820.\par}
\noindent\rule{\textwidth}{0.4pt}

\{Die . . . . . folgenden Tafeln zur Berechnung der Aberration, Praecession, Lunar- und Solar-Nutation sind von \textsc{Gauss}, dessen gütige Mittheilung ich sie verdanke. Sie setzen keine Ephemeride voraus, und ihr eigentlicher Zweck ist: \textls[120]{Gruppen von Beobachtungen}, d.\,h. mehrere in einem Jahre gemachte Meridianbeobachtungen zusammen zu reduciren, wo man nur das Mittelresultat, ohne die einzelnen besonders verlangt. Bei einzelnen Beobachtungen wird ihr Vortheil gegen die bisher bekannten nicht entschieden sein.

Die Argumente der Tafeln finden sich auf folgende Art. Es sei

\noindent\begin{tabular}{@{\hspace{3em}}l@{\ \ }p{0.78\textwidth}@{}}
\(f\) . . . & das Datum,\\
\(g\) . . . & die Sternzeit in Decimalen des Tages,\\
\(h\) . . . & die Länge des Orts westlich von Göttingen, den ganzen Umfang als Einheit angesehen;
\end{tabular}

\noindent endlich ist
\[
\left.\begin{array}{@{}l@{\ \ }l@{}}
i=0 & \text{vom Anfange des Jahrs bis zu}\\
 & \text{dem Tage wo AR}\;\odot=g\\
i=1 & \text{von da bis zu Ende des Jahrs}
\end{array}\right\}\ \text{wenn }g<18^{\mathrm{h}}\,40^{\mathrm{m}}
\]
\[
\begin{array}{@{}l@{\ \ }l@{}}
 & \text{und so respective}\\
\multicolumn{2}{@{}l@{}}{i=-1\ \text{ oder }\ 0\ \text{ wenn }g>18^{\mathrm{h}}\,40^{\mathrm{m}}}
\end{array}
\]
\noindent und
\begin{center}
\begin{tabular}{r|l}
1817 & \(k=+\,0{,}75847\)\\[2pt]
1818 & \(\phantom{k=+\,}0{,}51621\)\\[2pt]
1819 & \(\phantom{k=+\,}0{,}27395\)\\[2pt]
1820 & \(\phantom{k=+\,}0{,}03168\) (\(+\,1{,}03168\) nach dem Februar)\\[2pt]
1821 & \(\phantom{k=+\,}0{,}78942\)
\end{tabular}
\end{center}
\clearpage\SourceLeaf{385}\HistoricalHead{380}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. VERÖFFENTLICHUNG.}
\noindent dann ist das Argument für Tafel I
\[
=f+g+h+i+k.
\]
Es sei ferner \(f'\) Datum vom Anfang des Jahrs an gezählt (d.~i. den 1\textsuperscript{sten} Januar als 1 in gemeinen, als 0 in Schaltjahren) und
\begin{center}
\begin{tabular}{r|l}
1817 & \(k'=2189{,}25024\)\\
1818 & \(\phantom{k'={}}2555{,}25024\)\\
1819 & \(\phantom{k'={}}2921{,}25024\)\\
1820 & \(\phantom{k'={}}3288{,}25024\)\\
1821 & \(\phantom{k'={}}3654{,}25024\)\\
1822 & \(\phantom{k'={}}4020{,}25024\)\\
1823 & \(\phantom{k'={}}4386{,}25024\)
\end{tabular}

\&c.
\end{center}
\noindent dann ist das Argument für Tafel II
\[
=f'+g+h+i+k'.
\]
Mit diesen Argumenten nimmt man aus den Tafeln \(A\), \(B\), \(C\), \(D\), \(E\), \(F\).

Es sei nun
\[
\begin{aligned}
\alpha &= \text{grader Aufsteigung}\\
\varepsilon &= \text{Schiefe der Ekliptik}\\
a &= \tfrac{\cos\alpha}{\cos\delta}\\
b &= \tfrac{\sin\alpha}{\cos\delta}\\
c &= 46\overset{\prime\prime}{,}0175+20\overset{\prime\prime}{,}044\,.\,\sin\alpha\operatorname{tang}\delta\\
d &= \operatorname{tang}\delta\,.\,\cos\alpha\\
a' &= \cos\delta\,.\,\operatorname{tang}\varepsilon-\sin\delta\,.\,\sin\alpha\\
b' &= \sin\delta\cos\alpha\\
c' &= 20\overset{\prime\prime}{,}044\,.\,\cos\alpha\\
d' &= -\sin\alpha.
\end{aligned}
\]
Dann ist
\begin{center}
Inbegriff der Aberration, Praecession, Lunar- und Solar-Nunation
\end{center}
\[
\begin{aligned}
\text{für }\mathrm{AR} &= aA+bB+c(C+E)+d(D+F)\\
\text{für }\quad\delta\quad &= a'A+b'B+c'(C+E)+d'(D+F).
\end{aligned}
\]
\noindent Die zweite Tafel ist noch nicht vollständig, aber in bei weitem grösserer Aus-
\clearpage\SourceLeaf{386}\HistoricalHead{381}{R}{TAFELN FÜR ABERRATION, PRAECESSION, NUTATION.}
\noindent dehnung, als der Gebrauch für dieses Jahr erheischt. Sie soll vollständig im nächsten Jahrgang erscheinen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Ein weiterer Jahrgang der Hülfstafeln ist nicht erschienen; vgl. die Bemerkungen Seite 362.]}\endgroup].

Die beiden ersten Theile geben die Aberration, wobei \textsc{Lindenaus} Constante zum Grunde liegt (\(20\overset{\prime\prime}{,}61\)). Wer \textsc{Delambres}\SourceUncertain{'}{˙} Constante vorzieht, hat bei den Logarithmen dieser Theile nur 0,00755 abzuziehen.

Die Coefficienten \(c\), \(c'\) sind die jährliche Praecession, es kann also jeder nach Gutdünken die darin vorkommenden Constanten wählen. Südliche Declinationen werden bei dem Gebrauche dieser Tafel als negative angesehen.\}

[Folgen die Tafeln, die 8 Druckseiten umfassen.]

\bigskip
\begin{center}BEMERKUNGEN.\end{center}
\begingroup\small
In seinem Exemplar der \textsc{Schumacher}schen Hülfstafeln, in denen die vorstehenden Tafeln veröffentlicht sind, hat \textsc{Gauss} eine längere »Notiz für den Gebrauch meiner Specialtafeln« handschriftlich eingetragen, was darauf hindeutet, dass er diese Tafeln zur Reduktion seiner Beobachtungen benutzt hat. Die früher (1808) in der Monatlichen Correspondenz erschienenen »\textit{Allgemeinen Tafeln für Aberration und Nutation}« sind bereits Werke VI, S. 123 f. abgedruckt.

\hfill\textsc{Brendel}.
\endgroup

\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{387}\HistoricalHead{382}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. NACHLASS.}
\vspace*{8\baselineskip}
\begin{center}
[9.]\\[2pt]
{\large [ZUR PRAECESSION DER NACHTGLEICHEN.]}
\end{center}
\noindent\rule{\textwidth}{.4pt}
\begin{center}\small
[Handschriftliche Eintragung in \textsc{Gauss}' Exemplar von \textsc{Bessels} Preisschrift\\
»\textit{Untersuchung der Grösse und des Einflusses des Vorrückens der Nachtgleichen}«, Berlin 1815.]
\end{center}
\noindent\rule{\textwidth}{.4pt}
\begin{center}[I.]\end{center}
Die bequemste Art, Rectascension und Declination von einer Epoche auf eine andere zu übertragen, scheint folgende zu sein:
\[
\text{[A]}\qquad\begin{alignedat}{2}
\sin\tfrac{1}{2}q\sin\tfrac{1}{2}(\lambda'+\lambda+r-p)&=\cos\tfrac{1}{2}(\Psi'-\Psi)\sin\tfrac{1}{2}(V'-V)&&=\sin x\sin y\\
\sin\tfrac{1}{2}q\cos\tfrac{1}{2}(\lambda'+\lambda+r-p)&=\sin\tfrac{1}{2}(\Psi'-\Psi)\sin\tfrac{1}{2}(V'+V)&&=\sin x\cos y\\
\cos\tfrac{1}{2}q\sin\tfrac{1}{2}(\lambda'-\lambda+r+p)&=\sin\tfrac{1}{2}(\Psi'-\Psi)\cos\tfrac{1}{2}(V'+V)&&=\cos x\sin z\\
\cos\tfrac{1}{2}q\cos\tfrac{1}{2}(\lambda'-\lambda+r+p)&=\cos\tfrac{1}{2}(\Psi'-\Psi)\cos\tfrac{1}{2}(V'-V)&&=\cos x\cos z.
\end{alignedat}
\]
\noindent Nachdem hieraus \(p\), \(q\), \(r\) bestimmt sind, hat man
\begin{center}
\begin{tabular}{@{}c@{\quad}l@{\qquad}c@{}}
 & & Zur Controlle:\\[2pt]
 & 1)\qquad\(\frac{\mathrm{tg}\,\delta}{\cos(\alpha+p)}=\mathrm{tg}\,u\) & 4)\quad\(\sin(\alpha+p)\cos\delta=\sin(\alpha'-r)\cos\delta'\)\\[6pt]
[B] & 2)\quad\(\frac{\cos u}{\cos(u+q)}\,\mathrm{tg}\,(\alpha+p)=\mathrm{tg}\,(\alpha'-r)\) & oder\\[6pt]
 & 3)\quad\(\cos(\alpha'-r)\,\mathrm{tg}\,(u+q)=\mathrm{tg}\,\delta'\) & \(\frac{\cos u}{\cos(u+q)}=\frac{\cos(\alpha+p)}{\cos(\alpha'-r)}\,\frac{\cos\delta}{\cos\delta'}\)
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}l@{\qquad}c@{\quad}r@{\;}l@{}}
 & & \multicolumn{2}{c}{Nach \textsc{Bessels} Zahlen}\\[4pt]
\(p=\lambda+z-y\) & & \(y\)&\(=0\overset{\prime\prime}{,}101251\,(t+t')\)\\
\(q=2x\) & [C] & \(z\)&\(=\{23\overset{\prime\prime}{,}08759-0\overset{\prime\prime}{,}00005585844\,(t+t')\}(t'-t)\)\\
\(r=-\lambda'+z+y\) & & \(q\)&\(=\{20\overset{\prime\prime}{,}05039-0\overset{\prime\prime}{,}0000485102\,(t+t')\}(t'-t)\)\\
 & & \(\lambda\)&\(=0\overset{\prime\prime}{,}17926\,(t'-t)-0\overset{\prime\prime}{,}0002660394\,(t'-t)^2.\)
\end{tabular}
\end{center}
\clearpage\SourceLeaf{388}\HistoricalHead{383}{R}{PRAECESSION.}
\begin{center}\rule{.62\textwidth}{.4pt}\\[2pt]{\small [Eintragungen in Handbuch Bf (21), Seite 15 und 24.]}\\[-4pt]\rule{.62\textwidth}{.4pt}\end{center}

\begin{center}{\large [II.]}\end{center}

\begin{center}\textbf{Praecession.}\end{center}

\begin{center}{\large [Methode zur Bestimmung der Constanten der Praecession.]}\end{center}

Es sei \(\alpha\) Rectascension, \(\delta\) Declination und
\[
\begin{aligned}
\frac{d\alpha}{dt}&=m+n\,\mathrm{tang}\,\delta\sin\alpha\\
\frac{d\delta}{dt}&=n\cos\alpha.
\end{aligned}
\]
\noindent Das Integral dieser Gleichungen wird, wenn man Kürze halber \(m=\theta\cos\varepsilon\), \(n=\theta\sin\varepsilon\) [setzt und diese Grössen als constant ansieht],
\[
\begin{aligned}
\sin\delta&=\cos A\sin\varepsilon\sin(B+\theta t)+\sin A\cos\varepsilon\\
\cos\delta\sin\alpha&=\cos A\cos\varepsilon\sin(B+\theta t)-\sin A\sin\varepsilon\\
\cos\delta\cos\alpha&=\cos A\cos(B+\theta t).
\end{aligned}
\]

Die Werthe der vier Constanten \(A\), \(B\), \(\varepsilon\), \(\theta\) sind aus zwei Oertern bestimmbar. Man hat nämlich
\[
\cos\tfrac{1}{2}(\delta'+\delta)\,.\,\sin\tfrac{1}{2}(\delta'-\delta)=\cos A\,.\,\cos(B+\tfrac{1}{2}\theta(t+t'))\,.\,\sin\tfrac{1}{2}\theta(t'-t)\,.\,\sin\varepsilon
\]
\begin{multline*}
\left.\begin{aligned}
&\cos\tfrac{1}{2}(\delta'+\delta)\,.\,\cos\tfrac{1}{2}(\delta'-\delta)\,.\,\cos\tfrac{1}{2}(\alpha'+\alpha)\,.\,\sin\tfrac{1}{2}(\alpha'-\alpha)\\
-&\sin\tfrac{1}{2}(\delta'+\delta)\,.\,\sin\tfrac{1}{2}(\delta'-\delta)\,.\,\sin\tfrac{1}{2}(\alpha'+\alpha)\,.\,\cos\tfrac{1}{2}(\alpha'-\alpha)
\end{aligned}\right\}=\\
\cos A\,.\,\cos(B+\tfrac{1}{2}\theta(t+t'))\,.\,\sin\tfrac{1}{2}\theta(t'-t)\,.\,\cos\varepsilon
\end{multline*}
\begin{multline*}
\left.\begin{aligned}
&\cos\tfrac{1}{2}(\delta'+\delta)\,.\,\cos\tfrac{1}{2}(\delta'-\delta)\,.\,\sin\tfrac{1}{2}(\alpha'+\alpha)\,.\,\sin\tfrac{1}{2}(\alpha'-\alpha)\\
+&\sin\tfrac{1}{2}(\delta'+\delta)\,.\,\sin\tfrac{1}{2}(\delta'-\delta)\,.\,\cos\tfrac{1}{2}(\alpha'+\alpha)\,.\,\cos\tfrac{1}{2}(\alpha'-\alpha)
\end{aligned}\right\}=\\
\cos A\,.\,\sin(B+\tfrac{1}{2}\theta(t+t'))\,.\,\sin\tfrac{1}{2}\theta(t'-t)
\end{multline*}
\begin{multline*}
\left.\begin{aligned}
&\cos\tfrac{1}{2}(\delta'+\delta)\,.\,\cos\tfrac{1}{2}(\delta'-\delta)\,.\,\cos\tfrac{1}{2}(\alpha'+\alpha)\,.\,\cos\tfrac{1}{2}(\alpha'-\alpha)\\
+&\sin\tfrac{1}{2}(\delta'+\delta)\,.\,\sin\tfrac{1}{2}(\delta'-\delta)\,.\,\sin\tfrac{1}{2}(\alpha'+\alpha)\,.\,\sin\tfrac{1}{2}(\alpha'-\alpha)
\end{aligned}\right\}=\\
\cos A\,.\,\cos(B+\tfrac{1}{2}\theta(t+t'))\,.\,\cos\tfrac{1}{2}\theta(t'-t).
\end{multline*}
\noindent Man setze demnach
\[
\begin{aligned}
\mathrm{cotg}\,\tfrac{1}{2}(\delta'-\delta)\,.\,\cos\tfrac{1}{2}(\alpha'+\alpha)&=M\cos\psi\\
\mathrm{tang}\,\tfrac{1}{2}(\delta'+\delta)\,.\,\sin\tfrac{1}{2}(\alpha'+\alpha)&=M\sin\psi,
\end{aligned}
\]
\noindent so wird
\[
\begin{aligned}
\mathrm{cotg}\,\varepsilon&=M\sin(\tfrac{1}{2}(\alpha'-\alpha)-\psi)\\
\mathrm{tang}\,(\tfrac{1}{2}\theta(t'-t))&=\tfrac{\mathrm{tang}\,(\frac{1}{2}(\alpha'-\alpha)-\psi)}{\cos\varepsilon}
\end{aligned}
\]
\clearpage\SourceLeaf{389}\HistoricalHead{384}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. NACHLASS.}
\noindent und [setze] demnächst
\[
\frac{\mathrm{tang}\,\delta}{\sin\alpha}=\mathrm{tang}\,\omega,
\]
\noindent [so wird]
\[
\frac{\cos(\omega-\varepsilon)}{\cos\omega}\,\mathrm{tang}\,\alpha=\mathrm{tang}\,(B+\theta t)
\]
\[
\mathrm{tang}\,(\omega-\varepsilon).\sin(B+\theta t)=\mathrm{tang}\,A.
\]
\noindent Für den Polarstern setzen wir für \(1750\colon\ \delta=87^0\,58'\,\phantom{0}2\overset{\prime\prime}{,}40\qquad\alpha=10^0\,41'\,\phantom{0}0\overset{\prime\prime}{,}10\)\\
\hspace*{\fill}\(1812\colon\ \delta'=88\phantom{^0}\,18\phantom{'}\,18,81\qquad\alpha'=13\phantom{^0}\,46\phantom{'}\,22,50.\)

\noindent Hieraus
\[
\varepsilon=22^0\,22'\,56''\qquad31\,\theta=27'\,14\overset{\prime\prime}{,}0\qquad\theta=52\overset{\prime\prime}{,}71\qquad m=48\overset{\prime\prime}{,}738\qquad n=20\overset{\prime\prime}{,}071
\]
\noindent \(A=67^0\,9'\,28''\qquad B\) für \(1781\ \ldots\ 85^0\,18'\,9''.\)

\begin{center}[III.]\end{center}
\begin{center}[Methode zur Reduction des Ortes polnaher Sterne.]\end{center}
Setzt man \(87^0\,39'\,4\overset{\prime\prime}{,}67+26\overset{\prime\prime}{,}355\ (t-1781)=\Delta\) und
\[
\begin{array}{l@{\qquad}c@{\qquad}l}
(7,6034309)\sin\Delta=\sin\zeta\sin P & & \delta=90^0-2\zeta\\[-1ex]
 & \text{und} & \\[-1ex]
(9,5848893)\cos\Delta=\sin\zeta\cos P & & \alpha=P-Q\\
(9,9652617)\cos\Delta=\cos\zeta\sin Q & &
\end{array}
\]
\noindent so wird von selbst
\[
(9,9999965)\sin\Delta=\cos\zeta\cos Q.
\]
\noindent So findet sich [für den Polarstern]
\begin{center}
\begin{tabular}{r@{\qquad\quad}r@{\qquad\qquad\quad}r}
 & \(\alpha\)\hspace*{2.5em} & \(\delta\)\hspace*{2.5em}\\
1690 & \(8^0\,25'\,27\overset{\prime\prime}{,}67\) & \(87^0\,38'\,14\overset{\prime\prime}{,}74\)\\
1790 & \(12\phantom{^0}\,33\phantom{'}\,47,08\) & \(88\phantom{^0}\,11\phantom{'}\,\phantom{0}8,84\)\\
1800 & \(13\phantom{^0}\,\phantom{0}5\phantom{'}\,42,84\) & \(88\phantom{^0}\,14\phantom{'}\,24,54\)\\
1801 & \(13\phantom{^0}\,\phantom{0}9\phantom{'}\,57,91\) & \(88\phantom{^0}\,14\phantom{'}\,48,80\)\\
1804 & \(13\phantom{^0}\,18\phantom{'}\,58,42\) & \(88\phantom{^0}\,15\phantom{'}\,42,69\)\\
1754 & \(10\phantom{^0}\,51\phantom{'}\,20,75\) & \(87\phantom{^0}\,59\phantom{'}\,21,44.\)
\end{tabular}
\end{center}
\begin{center}[IV.]\end{center}
\begin{center}Zusatz zu der Methode [Notiz I], die Praecession zu berechnen.\end{center}
Man setze
\[
\frac{\mathrm{tang}\,\frac{1}{2}(\alpha'-\alpha).\cos\frac{1}{2}(\delta'+\delta)}{\sin\frac{1}{2}(\delta'-\delta)}=\mathrm{tang}\,p,\quad\frac{\mathrm{tang}\,\frac{1}{2}(\alpha'+\alpha).\sin\frac{1}{2}(\delta'-\delta)}{\cos\frac{1}{2}(\delta'+\delta)}=\mathrm{tang}\,q
\]
\clearpage\SourceLeaf{390}\HistoricalHead{385}{R}{PRAECESSION.}\HistoricalFoot{XI1.}{49}
\noindent[und
\[
\begin{array}{r@{\;=\;}l@{\qquad\qquad}r@{\;=\;}l}
2M & 90^0-(A+\varepsilon) & 2u & 90^0+B+\theta t\\
2N & 90^0-(A-\varepsilon) & 2u' & 90^0+B+\theta t'.]
\end{array}
\]

Man kann dann \(M\), \(N\), \(u\), \(u'\) aus folgenden Gleichungen bestimmen, wo \(\delta+\pi=\delta'+\pi'=90^0\):
\[
\begin{array}{r@{\;=\;}l@{\qquad}r@{\;=\;}l}
\sin M\sin u & \sin\tfrac12\pi\sin\tfrac12(p-q+\alpha) & \sin M\sin u' & \sin\tfrac12\pi'\sin\tfrac12(p+q+\alpha')\\
\sin N\cos u & \sin\tfrac12\pi\cos\tfrac12(p-q+\alpha) & \sin N\cos u' & \sin\tfrac12\pi'\cos\tfrac12(p+q+\alpha')\\
\cos N\cos u & \cos\tfrac12\pi\sin\tfrac12(p-q-\alpha) & \cos N\cos u' & \cos\tfrac12\pi'\sin\tfrac12(p+q-\alpha')\\
\cos M\sin u & \cos\tfrac12\pi\cos\tfrac12(p-q-\alpha) & \cos M\sin u' & \cos\tfrac12\pi'\cos\tfrac12(p+q-\alpha')
\end{array}
\]
\noindent Für den Polarstern setzen wir mit verbesserten Datis
\[
\begin{array}{r@{\;=\;}l@{\qquad}r@{\;=\;}l@{\qquad}l}
\alpha & 10^0\,55'\,34\overset{\prime\prime}{,}380 & \delta & 87^0\,59'\,41\overset{\prime\prime}{,}12 & (1755)\\
\alpha' & 13\phantom{^0}\,57\phantom{'}\,\phantom{3}7{,}656 & \delta' & 88\phantom{^0}\,19\phantom{'}\,17{,}21 & (1815),
\end{array}
\]
\noindent[woraus man findet]
\[
\begin{array}{r@{\;=\;}l@{\qquad}l@{\;}l@{\qquad}l@{\;}l}
p & 16^0\,34'\,55\overset{\prime\prime}{,}92 & [M=] & \phantom{2}0^0\,13'\,44\overset{\prime\prime}{,}56 & [u\phantom{'}=] & 87^0\,31'\,52\overset{\prime\prime}{,}93\\
q & \phantom{1}1\phantom{^0}\,\phantom{3}7\phantom{'}\,15{,}10 & [N=] & 23\phantom{^0}\,17\phantom{'}\,55{,}78 & [u'=] & 87\phantom{^0}\,57\phantom{'}\,29{,}41
\end{array}
\]
\noindent Motus in 60 annis [: \(60\theta=\)] \(25'\,36\overset{\prime\prime}{,}48\).

\begin{center}BEMERKUNGEN.\end{center}

Die vorstehenden Notizen dürften durch \textsc{Bessels} Preisschrift (1815) veranlasst sein; im besonderen ist die Notiz I. in das Deckblatt von \textsc{Gauss}' Exemplar dieser Schrift eingetragen.

\textit{Zu Notiz} I: Die Bedeutung der von \textsc{Gauss} gewählten Bezeichnungen ergibt sich aus der nebenstehenden Figur, die die Ansicht vom Zentrum der Himmelskugel aus darstellt. Es seien \(E_0\) die Fundamentalebene der festen Ekliptik zur Zeit \(t_0\), \(E\) und \(E'\) die Lage der Ekliptik und \(A\) und \(A'\) die des Aequators zu den Zeiten \(t\) und \(t'\) und \(S\) der Ort eines Sterns, so ist nach \textsc{Bessels} Bezeichnung

\begin{center}
\GaussFigure{o-046}{
}
\end{center}
\clearpage\SourceLeaf{391}\HistoricalHead{386}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. BEMERKUNGEN.}
\[
\begin{array}{@{}l@{\quad}l@{\quad}l@{\ }l@{\ }l@{}}
\text{der}&\text{Bogen}&G\VernalEquinox&=\lambda&\smash{\raisebox{-1.4ex}{$\left.\rule{0pt}{2.8ex}\right\}$\ Präzession durch die Planeten}}\\
\text{»}&\text{»}&G'\VernalEquinox'&=\lambda'&\\
\text{»}&\text{»}&GG'&=\Psi'-\Psi&\text{Lunisolarpräzession}\\
\text{»}&\text{Winkel}&AGE_0&=V&=\text{Schiefe der festen Ekliptik zur Zeit }t\\
\text{»}&\text{»}&AG'E_0&=V'&=\text{\quad»\quad\ »\quad\ »\qquad»\qquad»\quad»\quad}t'.
\end{array}
\]
\noindent Des weiteren bezeichnet \textsc{Gauss}
\[
\begin{array}{@{}c@{\quad}c@{\quad}l@{\qquad\qquad}l@{\ }l@{}}
\text{den}&\text{Bogen}&Q\VernalEquinox\ \text{mit}\ 90^0-p&\multicolumn{2}{l}{\text{ausserdem ist}}\\
\text{»}&\text{»}&Q\VernalEquinox'\ \text{mit}\ 90^0+r&N\VernalEquinox&=\alpha\\
\text{»}&\text{Winkel}&AQA'\ \text{mit}\ q&N'\VernalEquinox'&=\alpha'\\
\text{»}&\text{»}&SQA\ \text{mit}\ u&SN&=\delta\\
&&&SN'&=\delta'.
\end{array}
\]
Es ergeben sich dann im Dreieck \(GQG'\) die Formeln A) und in den rechtwinkligen Dreiecken \(SQN\) und \(SQN'\) die Formeln B). Der Kürze halber bezeichnet \textsc{Gauss} noch
\[
\begin{gathered}
\tfrac{1}{2}q\ \text{mit}\ x\\
\tfrac{1}{2}(\lambda'+\lambda+r-p)\ \text{mit}\ y\\
\tfrac{1}{2}(\lambda'-\lambda+r+p\ \text{mit}\ z.
\end{gathered}
\]
Die Zahlenwerte C) folgen aus den von \textsc{Bessel} auf Seite 46 seiner Preisschrift angegebenen Zahlen, was durch Nachrechnen bestätigt wurde. Bei der Anwendung der Formeln kann die Präzession allein, wie auch zugleich die Nutation berücksichtigt werden.

\textit{Zu Notiz} III: Die Art und Weise, wie \textsc{Gauss} die Grössen \(\zeta\), \(P\), \(Q\) einführt, ist nicht leicht zu übersehen: Setzt man \(B+\theta t=2\Delta-90^0\) und schreibt man
\[
\begin{aligned}
\cos\delta\sin\alpha&=-\cos A\cos\varepsilon\cos2\Delta-\sin A\sin\varepsilon=\cos(A+\varepsilon)\sin^2\Delta-\cos(A-\varepsilon)\cos^2\Delta\\
\cos\delta\cos\alpha&=\cos A\sin2\Delta=\left(\frac{\cos(A+\varepsilon)\cos(A-\varepsilon)}{\cos A+\sin\varepsilon}+\cos A+\sin\varepsilon\right)\sin\Delta\cos\Delta,
\end{aligned}
\]
\noindent setzt man weiter
\[
\begin{array}{@{}l@{}}
\tfrac{1}{2}\cos(A+\varepsilon)\sin\Delta=\sin\zeta\sin P\\[2pt]
\tfrac{1}{2}(\cos A+\sin\varepsilon)\cos\Delta=\sin\zeta\cos P\\[2pt]
\dfrac{\cos(A-\varepsilon)}{\cos A+\sin\varepsilon}\cos\Delta=\cos\zeta\sin Q\\[8pt]
\sin\Delta=\cos\zeta\cos Q
\end{array}
\]
\noindent so wird:
\[
\begin{aligned}
\cos\delta\sin\alpha&=\sin2\zeta\sin(P-Q)\\
\cos\delta\cos\alpha&=\sin2\zeta\cos(P-Q)
\end{aligned}
\qquad\text{also}\qquad
\begin{aligned}
\delta&=90^0-2\zeta\\
\alpha&=P-Q.
\end{aligned}
\]
\noindent Die numerische Rechnung ergibt
\[
\begin{aligned}
\sin\zeta\sin P&=(7{,}6034274)\sin\Delta\\
\sin\zeta\cos P&=(9{,}5848857)\cos\Delta\\
\cos\zeta\sin Q&=(9{,}9652653)\cos\Delta\\
\cos\zeta\cos Q&=\sin\Delta,
\end{aligned}
\]
\noindent wo die eingeklammerten Zahlen Logarithmen sind.

Die etwas abweichenden Werte von \textsc{Gauss} erhält man, wenn man bemerkt, dass die Grössen \(\cos\zeta\sin Q\) und \(\cos\zeta\cos Q\) mit einem konstanten Faktor versehen werden konnen. Der Logarithmus dieses Faktors
\clearpage\SourceLeaf{392}\HistoricalHead{387}{R}{PRAECESSION.}
\noindent bei \textsc{Gauss}' Werten findet sich aus der Vergleichung mit den obigen zu 9,9999965; möglicherweise ist dies die Grösse \(\cos\frac{31}{2}\,\theta\), die bei der Reduktion des Arguments \(\Delta\) von 1781 auf 1750 aufgetreten sein könnte. Es ist nämlich:
\[
2\Delta-90^0=B_{1781}+\theta\,(t-1781)=B_{1750}+31\,\theta+\theta\,(t-1781)=B_{1781}-31\,\theta+\theta\,(t-1750).
\]

\textit{Zu Notiz} IV: Zur Erleichterung der Uebersicht der Formeln mögen noch die folgenden angeführt werden:
\[\adjustbox{max width=\linewidth}{$\displaystyle 
\mathrm{tg}\,(p-q)=\frac{\sin\alpha'\cos\delta\cos\delta'+\sin\alpha\sin\delta\sin\delta'-\sin\alpha}{(\sin\delta'-\sin\delta)\cos\alpha}=\frac{\sin\alpha\cos\delta\cos\delta'+\sin\alpha'\sin\delta\sin\delta'-\sin\alpha'}{(\sin\delta-\sin\delta')\cos\alpha'}
$}\]
\[
\sin\,(N+M)\sin 2u=\cos\delta\cos\alpha\qquad\qquad\qquad\sin\,(N+M)\sin 2u'=\cos\delta'\cos\alpha'
\]
\[
\begin{aligned}
\frac{\cos\,(N+M)}{\sin\,(N-M)}&=\frac{\sin A}{\sin\varepsilon}=\frac{\sin\alpha'\sin\delta\cos\delta'-\sin\alpha\cos\delta\sin\delta'}{\sin\delta'-\sin\delta}\\
\frac{\cos\,(N+M)}{\cos\,(N-M)}&=\frac{\sin A}{\cos\varepsilon}=\frac{\sin\alpha'\sin\delta\cos\delta'-\sin\alpha\cos\delta\sin\delta'}{\cos\delta'\sin\alpha'-\cos\delta\sin\alpha}.
\end{aligned}
\]
\hfill\textsc{Brendel}.

\begin{center}\rule{4.5cm}{0.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{393}\HistoricalHead{388}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. BRIEFWECHSEL.}
\vspace*{9\baselineskip}
\begin{center}[10.]\end{center}
\begin{center}{\large [ÜBER DIE GRÖSSENORDNUNGEN DER FIXSTERNE.]}\end{center}
\begin{center}\rule{.72\linewidth}{.4pt}\\[2pt]{\small [\textsc{Wilhelm Olbers}, \textit{Sein Leben und seine Werke}, II\,2, Berlin 1909.}\\[-2pt]\rule{.72\linewidth}{.4pt}\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}, Göttingen, 18. März 1821.\end{center}
\noindent. . . . . . . . . . . .

Was die Grössenordnungen der Fixsterne betrifft, so kann ich nicht leugnen, dass es mir immer am \textls[120]{zweckmässigsten} geschienen hat, das Normallicht der einzelnen Ordnungen in geometrischer Progression abnehmen zu lassen. Denn die Natur schneidet keine Ordnungen ab, sondern lediglich unsere Willkür. \textsc{Lalande} hat dieses \textls[120]{Prinzip} auch ausdrücklich ausgesprochen, indem er den Exponenten \(=\tfrac{1}{4}\) setzt, welches aber wohl etwas zu viel, d. i. der Nenner zu gross ist, Conn[aissance] des tems XV. p. 383. Es scheint mir auch natürlich, dass diejenigen, die zuerst Ordnungen für die mit blossen Augen sichtbaren [Sterne] festgesetzt haben, wohl ein solches \textls[120]{Prinzip} eigentlich befolgt haben, wenngleich ohne sich desselben klar bewusst zu sein. Uebrigens gebe ich Ihnen gern und um so lieber zu, dass der Lichtabfall von den Sternen 6. bis 7. Grösse geringer sei als von der 1. zur 2., da ich hierin Ihrem geübtern Auge mehr traue als meinem eignen, so wie auch mein eignes Auge eben so urtheilen würde, wenn auch die hellern Sterne, die man zur ersten Grösse zählt, mit zugezogen werden. Dagegen würde ich wirklich das \textls[120]{Durchschnitts}verhältniss der Sterne 2. zur 3., das der 3. zur 4. etc. ungefähr für das nämliche gehalten haben, wie das der 7. zur 8., indem ich nämlich die Vorstellung der Sterne 7. u[nd] 8. Grösse aus der Bezeichnung der \textit{hist}[\textit{oire}] \textit{cél}[\textit{este}], die hierin gleichsam die Gesetzgeberin war, annehme. Gewiss würde es recht wünschenswerth sein, wenn man durch wirkliche pho-
\clearpage\SourceLeaf{394}\HistoricalHead{389}{R}{GRÖSSENORDNUNGEN DER FIXSTERNE.}
\noindent tometrische Messungen über das Lichtverhältniss der Sterne mehr ins Klare käme u[nd] dann würde ich der Meinung sein, dass es am vortheilhaftesten wäre
\[
\sqrt[4]{\frac{\text{Licht der Sterne, die unbestritten zur 2. Klasse gehören}}{\text{Licht der Sterne, die zur 6. Klasse gezählt \textls[120]{sind}}}}=\omega
\]
\noindent gesetzt, die nächste ganze Zahl zu
\[
2+\frac{\log\dfrac{\text{Normallicht der 2. Klasse}}{\text{Licht eines Sterns}}}{\log\omega}
\]
\noindent als die Ordnungszahl zu betrachten, alle zur ersten Klasse zählend, wo der Werth dieser Formel \(<1\frac{1}{2}\) wäre. Salvis melioribus . . . . . . . . . . . . . .

\begin{center}\rule{1.5in}{0.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{395}\HistoricalHead{390}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE.\quad NACHLASS.}
\vspace*{8\baselineskip}
\begin{center}[11.]\end{center}
\begin{center}\large [ÜBER DIE FREQUENZ VON OPTISCHEN DOPPELSTERNEN.]\end{center}
\begin{center}\rule{.6\textwidth}{.4pt}\\[2pt]{\small [Handschriftliche Eintragung in Handbuch Be (19), Seite 260.]}\\[-2pt]\rule{.6\textwidth}{.4pt}\end{center}
\begin{center}Doppelsterne, wo die Distanz nicht über \(\lambda\) Secunden.\end{center}
Auf einem Theile der Himmelskugel, dessen Fläche \(=4\,\pi k\), befinden sich \(k M\) Sterne ohne Regel zerstreuet.

Die Wahrscheinlichkeit, dass darunter sich befinden
\[
\begin{array}{@{}l@{\qquad\qquad}c@{\qquad\quad}l@{}}
\text{Doppelsterne} & \text{ist:} & \\[4pt]
\phantom{Dopp}0 & e^{-\omega} & \\[4pt]
\phantom{Dopp}1 & \omega e^{-\omega} & \\[4pt]
\phantom{Dopp}2 & {}^{1}\!/_{2}\,\omega\omega e^{-\omega} & \text{wo}\quad \omega=\dfrac{\lambda\lambda MMk}{8.206\,265^{2}} \\[4pt]
\phantom{Dopp}3 & {}^{1}\!/_{6}\,\omega^{3}e^{-\omega} & \\[4pt]
\phantom{Dopp}4 & {}^{1}\!/_{24}\,\omega^{4}e^{-\omega} & \\[4pt]
\multicolumn{2}{@{}l}{\hspace{5em}\text{u. s. w.}} &
\end{array}
\]
\noindent\hspace*{\parindent}Mittlere zu erwartende Anzahl \(=\omega\).

\vspace{\baselineskip}
\begin{center}BEMERKUNGEN.\end{center}
{\small Wenn zunächst Ein Stern auf der gegebenen Himmelsfläche vorhanden ist, so ist die Wahrscheinlichkeit, dass ein zweiter innerhalb eines mit dem Radius \(\lambda\) um den ersten beschriebenen Kreises fällt, gleich \(\alpha=\frac{\lambda^{2}}{4k}\). Zur Vereinfachung der Aufgabe werde weiterhin angenommen, dass Sterne, deren Abstand kleiner als \(\lambda\) ist, zusammenfallen und dass jeder neu hinzukommende Stern, der kein Doppelstern ist, eine Fläche vom Inhalt \(\lambda^{2}\pi\) besetzt. Unter dieser Annahme wird bei Hinzukommen eines weiteren Sterns die besetzte Fläche zu klein angenommen, wenn dieser ein Doppelstern ist, dagegen zu gross, wenn er keiner ist. Doch kommt dieser Fehler nicht in Betracht, wenn die gegebene Himmelsfläche nicht äusserst dicht mit Sternen besetzt ist, also Doppelsterne nicht übermässig häufig sind. Die \textsc{Gauss}schen Formeln beanspruchen für diesen Fall keine Giltigkeit. Die Wahrscheinlichkeit, dass unter \(i\) Sternen sich kein Doppel-\par}
\clearpage\SourceLeaf{396}\HistoricalHead{391}{R}{FREQUENZ VON DOPPELSTERNEN.}
\noindent stern befindet, ist daher
\[
W_0=(1-\alpha)(1-2\,\alpha)(1-3\,\alpha)\dots\Big\{1-(i-1)\,\alpha\Big\}.
\]
\noindent Die Wahrscheinlichkeit dagegen, dass alle Sterne zusammenfallen, dass also ein \(i\)-facher Stern vorhanden ist, der als gleichbedeutend mit \(i-1\) Doppelsternen gezählt wird, wäre
\[
W_{i-1}=\alpha^{i-1},
\]
\noindent welche Formel aber aus dem angegebenen Grunde nicht Stich hält.

Um den allgemeinen Ausdruck abzuleiten, denke man sich der Reihe nach je einen Stern hinzutretend; dann wird die Wahrscheinlichkeit, dass

\noindent\hspace*{6em}a) ein dritter Stern zum Doppelstern wird,\par
\noindent\hspace*{10em}1) und die beiden ersten zusammenfallen . . . . . . . \(\alpha^2\)\par
\noindent\hspace*{10em}2) und die beiden ersten nicht zusammenfallen . . . \((1-\alpha)\,2\,\alpha\)\par
\noindent\hspace*{6em}b) der dritte Stern kein Doppelstern ist,\par
\noindent\hspace*{10em}1) und die beiden ersten zusammenfallen . . . . . . . \(\alpha\,(1-\alpha)\)\par
\noindent\hspace*{10em}2) und die beiden ersten nicht zusammenfallen . . . \((1-\alpha)(1-2\,\alpha)\).

Beim Hinzukommen eines vierten Sterns wird die Wahrscheinlichkeit, dass dieser ein Doppelstern:
\begin{center}
\begin{tabular}{@{}c@{\quad}c@{\quad}l@{\quad}l@{\quad}l@{}}
im & Falle & a\,1) & . . . & \(\alpha^3\)\\
» & » & a\,2) & . . . & \((1-\alpha)\,(2\,\alpha)^2\)\\
» & » & b\,1) & . . . & \(\alpha(1-\alpha)\,2\,\alpha\)\\
» & » & b\,2) & . . . & \((1-\alpha)\,(1-2\,\alpha)\,3\,\alpha\)
\end{tabular}
\end{center}
\noindent und die Wahrscheinlichkeit, dass der vierte kein Doppelstern
\begin{center}
\begin{tabular}{@{}c@{\quad}c@{\quad}l@{\quad}l@{\quad}l@{}}
im & Falle & a\,1) & . . . & \(\alpha^2(1-\alpha)\)\\
» & » & a\,2) & . . . & \((1-\alpha)\,2\,\alpha\,(1-2\,\alpha)\)\\
» & » & b\,1) & . . . & \(\alpha(1-\alpha)(1-2\,\alpha)\)\\
» & » & b\,2) & . . . & \((1-\alpha)(1-2\,\alpha)(1-3\,\alpha)\).
\end{tabular}
\end{center}

Dehnt man die Betrachtung auf \(i\) Sterne aus, so findet man die Wahrscheinlichkeit, dass sich darunter Ein Doppelstern befindet, gleich
\[\adjustbox{max width=\linewidth}{$\displaystyle 
\begin{array}{@{}r@{\;\;}l@{}}
W_1= & \phantom{+}\;(1-\alpha)\,(1-2\,\alpha)\,(1-3\,\mathrm{a})\;\;.\;.\;.\;\Big\{1-(i-2)\,\alpha\Big\}(i-1)\,\alpha\\
& +\,(1-\alpha)\,(1-2\,\alpha)\,(1-3\,\alpha)\;\;.\;.\;.\;\Big\{1-(i-3)\,\alpha\Big\}(i-2)\,\alpha\Big\}\,1-(i-2)\,\alpha\Big\}\\
& +\,(1-\alpha)\,(1-2\,\alpha)\,(1-3\,\alpha)\;\;.\;.\;.\;\Big\{1-(i-4)\,\alpha\Big\}(i-3)\,\alpha\Big\{1-(i-3)\,\alpha\Big\}\;\Big\{1-(i-2)\,\alpha\Big\}\\
& +\cdot\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\\
& +\,\alpha\,(1-\alpha)\,(1-2\,\alpha)(1-3\,\alpha)\;.\;.\;.\;\Big\{1-(i-2)\,\alpha\Big\}\\
= & \phantom{+}\;(1-\alpha)(1-2\,\alpha)\,(1-3\,\alpha)\;\;.\;.\;.\;\Big\{1-(i-2)\alpha\Big\}\;\alpha(1+2+3+\cdots+(i-1)).
\end{array}
$}\]

Die weitere Entwicklung gibt für das Vorhandensein von 2, 3, 4, . . . \(n\) Doppelsternen die Wahrscheinlichkeiten
\[
\begin{array}{@{}r@{\;=\;}l@{}}
W_2 & (1-\alpha)(1-2\,\alpha)\;\;.\;.\;.\;\Big\{1-(i-3)\,\alpha\Big\}\,\alpha^2k_2^{\SourceUncertain{i+2}{i-2}}\\
W_3 & (1-\alpha)\,(1-2\,\mathrm{a})\;\;.\;.\;.\;\Big\{1-(i-4)\,\alpha\Big\}\,\alpha^3\,k_3^{i-3}\\
\multicolumn{2}{@{}l@{}}{.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.}\\
W_n & (1-\alpha)\,(1-2\,\alpha)\;\;.\;.\;.\;\Big\{1-(i-n-1)\,\alpha\Big\}\,\alpha^n\,k_n^{i-n},
\end{array}
\]
\noindent wo die \(k_n^\nu\) die Kombinationen der Elemente 1, 2, 3, . . . \((\nu-1)\) zur \(n\). Klasse mit Wiederholung bedeuten und zwar aufgefasst als Produktsummen, also
\clearpage\SourceLeaf{397}\HistoricalHead{392}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE.\quad BEMERKUNGEN.}
\[
\begin{aligned}
k_1^\nu&=1+2+3+\cdots+(\nu-1)\\
k_2^\nu&=1\,.\,1+1\,.\,2+1\,.\,3+\cdots+1\,.\,(\nu-1)\\
&\hphantom{{}=1\,.\,1}+2\,.\,2+2\,.\,3+\cdots+2\,(\nu-1)\\
&\hphantom{{}=1\,.\,1+1\,.\,2}+3\,.\,3+\cdots+3\,(\nu-1)\\
&\hphantom{{}=1\,.\,1+1\,.\,2+1\,.\,3}+\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\\
&\hphantom{{}=1\,.\,1+1\,.\,2+1\,.\,3+\cdots}+(\nu-1)^2\\
\text{u. s. w.}&
\end{aligned}
\]

Die vorstehenden Ausdrücke sind, unter den gemachten Voraussetzungen, streng. Da aber \(i\) eine grosse Zahl bedeuten soll, so sind sie zur Rechnung ungeeignet und können näherungsweise, wie folgt, umgeformt werden, wobei sich die von \textsc{Gauss} aufgezeichneten Formeln ergeben.

Man hat, wenn \(s\alpha<1\) ist:
\[
(1-\alpha)\,(1-2\,\alpha)\;\ldots\;(1-s\alpha)=e^{-\alpha R_1^{(s)}-\frac{1}{2}\alpha^2R_2^{(s)}-\frac{1}{3}\alpha^3R_3^{(s)}-\cdots}
\]
\noindent wo \(R_i^{(s)}=\sum\limits_1^s n^i\) die \textsc{Bernoulli}schen Polynome sind, also
\[
R_1^{(s)}=\frac{s\,(s+1)}{2},\quad R_2^{(s)}=\frac{s}{6}\,(2\,s^2+3\,s+1)\quad\text{u. s. w.}
\]
\noindent Die Reihe im Exponenten konvergiert für \(s\alpha<1\), wird aber divergent (asymptotisch), wenn man nach Potenzen von \(s\) ordnet.

Ist \(s\alpha\) klein, so ist genähert:
\[
(1-\alpha)(1-2\,\alpha)\;\ldots\;(1-s\,\alpha)=e^{-\frac{1}{2}s^2\alpha}.
\]

Ist ferner, wie vorausgesetzt, \(\alpha\) sehr klein, \(i\) gross, aber \(i\alpha\) klein (\(i^2\alpha\) von endlicher Grössenordnung) und \(n\) klein im Vergleich mit \(i\), so kann man setzen;
\[
(1-\alpha)\,(1-2\,\alpha)\;\ldots\;\bigl\{1-(i-n-1)\,\alpha\bigr\}=e^{-\frac{1}{2}i^2\alpha}.
\]

Mit der Bezeichnung von \textsc{Gauss} ist \(\frac{1}{2}i^2\alpha=\omega\), also
\[
W_0=e^{-\omega}
\]
\noindent und zunächst
\[
W_n=\alpha^n e^{-\omega}k_n^{i-n}.
\]

Zur Entwicklung der Produktsummen \(k_n^{i-n}\) kann man die Funktionen betrachten:
\[
\begin{aligned}
f_1\,(m,\nu)&=m+(m+1)+(m+2)+\cdots+(\nu-1)\\
f_2\,(m,\nu)&=mf_1\,(m,\nu)+(m+1)\,f_1\,(m+1,\nu)+\cdots+(\nu-1)^2\\
f_3\,(m,\nu)&=mf_2\,(m,\nu)+(m+1)\,f_2\,(m+1,\nu)+\cdots+(\nu-1)^3\\
\text{u. s. w.,}&
\end{aligned}
\]
\noindent wonach
\[
f_1\,(m,\nu)=\frac{\nu\,(\nu-1)-m\,(m-1)}{2},
\]
\noindent und mit Hilfe der \textsc{Euler}schen Summenformel
\[
f_n\,(m,\nu)=\sum_m^{\nu-1}xf_{n-1}\,(x,\nu)=\int_m^\nu xf_{n-1}\,(x,\nu)\,dx-\Bigl|\tfrac{1}{2}\,y-\frac{B_1}{2\,!}\,y'+\frac{B_2}{4\,!}\,y'''-+\cdots\Bigr|_m^\nu,
\]
\noindent wo \(y=xf_{n-1}\,(x,\nu)\) gesetzt ist.

Die strenge Entwicklung dieser Ausdrücke gibt der Reihe nach
\[\adjustbox{max width=\linewidth}{$\displaystyle 
\begin{aligned}
f_2\,(m,\nu)&=\tfrac{1}{24}\bigl\{3\,(\nu^2-m^2)^2-2\,(\nu-m)\,(\nu^2-2\,\nu m-5\,m^2)-3\,(\nu-m)\,(\nu+3\,m)+2\,(\nu-m)\bigr\}\\
f_3\,(m,\nu)&=\tfrac{1}{48}\bigl\{(\nu^2-m^2)^3+(\nu-m)\,(\nu^2-m^2)\,(\nu^2+4\,\nu m+7\,m^2)-(\nu-m)\,(3\,\nu^3+5\,\nu^2m-7\,\nu m^2-17\,m^3)\\
&\hphantom{{}=\tfrac{1}{48}\bigl\{(\nu^2-m^2)^3+(\nu-m)\,(\nu^2-m^2)}-(\nu-m)\,(\nu^2+6\,\nu m-17\,\nu^2)+2\,(\nu-m)\,(\nu+3\,m)\bigr\}\\
\text{u. s. w.}&
\end{aligned}
$}\]
\clearpage\SourceLeaf{398}\HistoricalHead{393}{R}{FREQUENZ VON DOPPELSTERNEN.}
Wird \(\nu\) als sehr gross vorausgesetzt, so dass nur die höchste Potenz in diesen Ausdrücken berücksichtigt zu werden braucht, so kann, weil \(m<\nu\) ist, gesetzt werden:
\[
f_n(m,\nu)=\int\limits_m^\nu xf_{n-1}(x,\nu)\,dx,
\]
\noindent womit man die Näherungswerte erhält:
\[
\begin{aligned}
f_1(m,\nu)&=\tfrac{1}{2}(\nu^2-m^2)\\
f_2(m,\nu)&=\frac{1}{2\,.\,4}(\nu^2-m^2)^2\\
&\phantom{=}\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\\
f_n(m,\nu)&=\frac{1}{n!}\left(\frac{\nu^2-m^2}{2}\right)^n,
\end{aligned}
\]
\noindent also
\[
f_n(0,\nu)=\frac{1}{n!}\left(\frac{\nu^2}{2}\right)^n.
\]
\noindent Da nun \(k_n^{i-n}=f_n\SourceUncertain{(}{,}0,i-n-1)\), so wird, wenn wieder \(n\) klein im Vergleich mit \(i\) angenommen wird,
\[
k_n^{i-n}=\frac{1}{n!}\left(\frac{i^2}{2}\right)^n
\]
\noindent also
\[
W_n=\frac{1}{n!}\,\omega^n e^{-\omega}
\]
\noindent und dies ist die \textsc{Gauss}sche Formel.

Für die »mittlere zu erwartende« d.\,h. die wahrscheinlichste Anzahl von Doppelsternen, entsprechend dem Maximum von \(W_n\) ergibt sich \(n=\omega\); die Rechnung bei Annahme von \(kM=100\,000\) Sternen führt in den \textsc{Herschel}schen Klassen zu den Werten:
\begin{center}
\begin{tabular}{r@{\qquad\qquad}r}
\(\lambda\) & \(n\)\\[2pt]
\(1''\) & \(0{,}03\)\\
\(2''\) & \(0{,}12\)\\
\(4''\) & \(0{,}47\)\\
\(8''\) & \(1{,}88\)\\
\(12''\) & \(4{,}23\)\\
\(16''\) & \(7{,}52\)\\
\(24''\) & \(16{,}92\)\\
\(32''\) & \(30{,}09.\)
\end{tabular}
\end{center}
\begin{flushright}\textsc{Brendel}.\end{flushright}
\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{399}\HistoricalHead{394}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. BRIEFWECHSEL.}
\vspace*{8\baselineskip}
\begin{center}[12.]\\[.6ex]
{\large [ÜBER EIN MIKROMETER\\
ZUR BEOBACHTUNG VON KOMETEN AM MERIDIANKREISE.]}\\[1ex]
\rule{.8\textwidth}{.4pt}\\[-.2ex]
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, Band IV. V., Altona 1862/63.]}\\[-1.2ex]
\rule{.8\textwidth}{.4pt}\end{center}

\begin{center}\textsc{Schumacher} an \textsc{Gauss}, Altona, 8. October 1844.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . Ich muss es in meinem Briefe vergessen haben, zu bemerken, dass sie [eine Beobachtung des Kometen 1844 I am Altonaer Meridiankreise] an den beiden letzten Fäden gemacht ist, weil da erst der Comet sichtbar ward. Bei den anderen Beob[achtungen] ist er nicht an den Fäden beobachtet, weil er gar keine Beleuchtung wegen des Mondscheins ertrug, sondern an einem sehr kleinen Kreismicrometer, das der seelige \textsc{Repsold} in das Feld des Meridiankreises gesetzt hat, und das auch im dunkelen Felde sichtbar ist, und in dessen Mitte man zur Declinationsbestimmung den Cometen scharf einstellen kann. Die AR wird aus An- und Austritten am äussern und innern Rande beobachtet und beruhet also im Allgemeinen auf 4 Zeitmomenten. Ich glaube, diese Beob[achtungen] sind bedeutend sicherer als die \textsc{Rümker}schen, der ebenso wenig in seinem Meridiankreise den Cometen \textls[120]{mit} Beleuchtung, und die Fäden \textls[120]{ohne} Beleuchtung sehen kann. Er hilft sich damit, dass er abwechselnd beleuchtet und verdunkelt, und das Bild des Cometen ohne Beleuchtung auf die Fäden mit Beleuchtung bezieht . . . . . .\}

\bigskip
\begin{center}\textsc{Gauss} an \textsc{Schumacher}, Göttingen, 14. October 1844.\end{center}
Ich danke Ihnen . . . . . für die Erläuterung der Art, wie die Cometenbeobachtungen in Altona angestellt werden. Hoffentlich geben Sie in dem expromittirten Artikel in den nächsten A[stronomischen] N[achrichten] eine
\clearpage\SourceLeaf{400}\HistoricalHead{395}{R}{KOMETENOCULAR.}\HistoricalFoot{}{50*}
\noindent detaillirte Nachricht über die Art, \textls[120]{wie} Ihr Kreismikrometer angebracht ist, und über die Dimensionen, oder, wenn dies nicht an jenem Orte geschehen wird, theilen Sie mir eine solche Nachricht gelegentlich mit. Wenn dies Mikrometer nicht ganz unabhängig vom Fadensysteme sein soll, so würde bei meinem Meridiankreis es einige Schwierigkeiten haben, es \textls[120]{in derselben Ebene}, worin die Fäden sind, anzubringen, und würde, um Platz zu gewinnen, der äusserste Faden wohl weggenommen werden müssen. Für schickliche Dimensionen würde ich halten, die Metallbreite des Ringes etwa 1 Millimeter gross zu nehmen, und eben so gross den innern Durchmesser. Bei meinem Instrument werden 2 Bogenminuten etwa durch \textsuperscript{7}/\textsubscript{8} Millimeter repräsentirt. Uebrigens ist mir noch nicht klar, wie es möglich ist, auf diese Art gute Rectascensionen zu erhalten. Dass man mit vieler Schärfe beurtheilen kann, ob der Komet in der Mitte eines sehr kleinen Kreises ist, begreife ich wohl, aber da man, um dies möglichst scharf zu haben, doch wenigstens eine Nachhülfe machen muss, wenn der Komet schon im innern Raum ist, so passen die beiden ersten Appulse nicht zu dem 3 und 4 ten. Ich habe gedacht, ich wollte in meinem Instrument anstatt eines kleinen Kreises lieber zwei verticale Streifen, jeden 1 Mill[imeter] breit, den einen vor dem ersten, den andern nach dem letzten Faden anbringen; dies gäbe auch 4 Appulse für die Rectascension, und wäre es dabei gleichgültig, ob schon genau auf die Höhe gestellt ist oder nicht. Die Declination dächte ich, müsste sich bei einem lichtstarken Kometen auch ohne Lampenbeleuchtung beobachten lassen, indem der Comet selbst die beiden horizontalen Fäden (zumal wenn sie \textls[120]{nicht gar zu fein} sind), \textls[120]{während er auf ihnen bleibt}, nothdürftig sichtbar machen sollte. Ich werde nächstens versuchen, ob dies bei dem jetzigen Cometen der Fall ist. Jedenfalls hätte dann dies das Angenehme, dass zwischen den einzelnen Operationen, aus denen eine vollständige Beobachtung besteht, hinlänglich Zeit bleibt, so dass nichts übereilt zu werden braucht . . . . .

\begin{center}\textsc{Gauss} an \textsc{Schumacher}, Göttingen, 18. Juni 1845.\end{center}
\noindent . . . . . . . Wenn Sie zufällig meinen Brief aufgehoben haben, werden Sie die Stelle, wo ich meine Idee für das Cometenocular angegeben habe, leicht finden. Er muss um oder nach der Mitte October 1844 geschrieben sein.
\clearpage\SourceLeaf{401}\HistoricalHead{396}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. VERÖFFENTLICHUNG.}
\noindent Denn Ihr Brief vom 25. October bezieht sich darauf, indem Sie sagen, Sie wollen sie selbst bald ausführen lassen. Meine Vorrichtung ist nichts als ein Gitterwerk. Die Metallstreifen haben eine Breite von \(1\,{}^{3}\!/_{4}\) Minute, die verticalen Zwischenräume sind \(2'\,50''\), und ebenso gross der horizontale, so dass 3\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Gauss} schreibt 4.]}\endgroup] quadratische Oeffnungen erscheinen. Ausserdem geht durch das Centrum ein verticaler und ein horizontaler Spinnenfaden; bei Tage, oder bei Nacht, wo das Feld beleuchtet ist, hat man für Rectascension 9 Phasen. Für Cometen, wenn die Fäden sich nicht erkennen lassen, 8. In solchem Falle wird man den Cometen mit aller hinreichenden Schärfe doch auf die horizontale Mitte bringen können, da sich auch ohne Beleuchtung doch die Fensterchen erkennen lassen. Bei unserm Cometen konnte ich, obgleich ich keine Beleuchtung gebrauchte, doch nothdürftig auch die Fäden erkennen. Ich habe schon bemerkt, dass ich eine besondere, mit allem Zubehör versehene Röhre für diese Vorrichtung habe machen lassen, sie hat aber dieselben \textls[120]{Gewinde}, wie das Originalrohr, so dass ich, ausser dem neu von \textsc{Meyerstein} angefertigten Ocular, auch die 4 ursprünglichen nach Belieben einschrauben kann. Es beobachtet sich recht angenehm daran. Wollen Sie sich selbst einen ähnlichen Apparat machen lassen, so können Sie ohne Nachtheil die zwei horizontalen Metallstreifen etwas schmaler machen lassen, als die verticalen. Sonst halte ich die von mir gewählten Dimensionen für recht schicklich. . . . . . .
\begin{center}
\GaussFigure{o-047}{\begin{tikzpicture}[scale=1.5]
\draw[line width=.5pt] (0,0) circle (1);
\begin{scope}
\clip (-1.01,-1.02) rectangle (1.01,1.02);
\draw[line width=1.6pt] (-0.19,-1.0) -- (-0.19,1.0);
\draw[line width=1.6pt] (0.19,-1.0) -- (0.19,1.0);
\draw[line width=.5pt] (-0.07,-1.0) -- (-0.07,1.0);
\draw[line width=.5pt] (0.07,-1.0) -- (0.07,1.0);
\draw[line width=.4pt,dash pattern=on 3pt off 1.5pt] (0,-1.0) -- (0,1.0);
\draw[line width=1.6pt] (-1.0,0.09) -- (1.0,0.09);
\draw[line width=1.6pt] (-1.0,-0.09) -- (1.0,-0.09);
\draw[line width=.5pt] (-1.0,0.03) -- (1.0,0.03);
\draw[line width=.5pt] (-1.0,-0.03) -- (1.0,-0.03);
\end{scope}
\end{tikzpicture}}
\end{center}
\begin{center}\rule{8em}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{402}\HistoricalHead{397}{R}{ANZEIGE.}
\vspace*{6\baselineskip}
\begin{center}\rule{.6\textwidth}{.4pt}\\[2pt]{\small Göttingische gelehrte Anzeigen, 45. Stück, 17. März 1828.}\\[-2pt]\rule{.6\textwidth}{.4pt}\end{center}

Bei Vandenhoek \& Ruprecht: \textit{Theorie der astronomischen Strahlenbrechung} von Dr. J. C. \textsc{Eduard Schmidt}, Privatdozenten auf der Universität zu Göttingen. VI und 102 Seiten in 4. 1828.

Die Bestimmung der wahren Grösse der Refraction, welche ein von einem Gestirn zur Erde gelangender Lichtstrahl bei seinem Durchgang durch die Luft erleidet, ist bei der Reduction der astronomischen Beobachtungen ein so wichtiges Element, dass ein Beitrag zu den von den berühmtesten Mathematikern über diesen Gegenstand angestellten Untersuchungen den Astronomen immer willkommen sein wird. Der Verf. der vorliegenden Schrift ist bei seinen Untersuchungen vorzüglich darauf ausgegangen, die Refractionen bloss aus solchen Bestimmungen herzuleiten, die ohne vorhergegangene astronomische Beobachtungen sich darstellen liessen; denn die Refractionsconstante, welche \textsc{Delambre} aus astronomischen Beobachtungen berechnet hat, lässt sich gleichfalls, wie \textsc{Biot} und \textsc{Arago} gethan haben, aus dioptrischen Versuchen herleiten.

Indem der Verf. den Satz zum Grunde legt, dass die Brechung der Lichtstrahlen aus einer Anziehung der brechenden Materie auf das Licht, die nur in unmerklichen Entfernungen wirkt, hervorgebracht wird, beweist derselbe zuerst, dass die Summe aller einzelnen Anziehungen der einzelnen Theile der brechenden Materie immer nach der Linie gerichtet sein wird, welche durch das angezogene Lichttheilchen gelegt ist und senkrecht auf der brechenden Oberfläche steht. Aus dieser Eigenschaft wird dann die Differentialgleichung der Bahn des Lichttheilchens in Polarcoordinaten und der Differentialausdruck der Refraction abgeleitet, dessen Integration sogleich in dem Fall bewerkstelligt werden kann, wenn die Erde als eben angenommen wird, weil dann die Abnahme der Dichtigkeit der Atmosphäre nicht weiter in Betracht kommt.

Um nun aber die Differentialformel der Refraction in demjenigen Fall,
\clearpage\SourceLeaf{403}\HistoricalHead{398}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE.\quad VERÖFFENTLICHUNG.}
\noindent welcher in der Natur stattfindet, integriren zu können, muss man nothwendigerweise das Gesetz bestimmen, welches die Abnahme der Dichtigkeit in den verschiedenen Höhen über der Erdoberfläche befolgt. Diese Dichtigkeit hängt von der Temperatur und dem Druck ab, der in den verschiedenen Luftschichten stattfindet, und der Verf. nimmt für den Ausdruck der Temperatur die Formel
\[
\frac{1+0{,}00375\,t}{1+0{,}00375\,t'}=1-\frac{z}{b}
\]
\noindent an, wo \(t\) die Temperatur nach dem Centesimalthermometer in der Entfernung \(z\) von der Oberfläche der Erde, \(t'\) die Temperatur an der Oberfläche selbst, und \(b\) die Höhe der Atmosphäre bedeutet. Diese Formel leistet allen Beobachtungen, die man über die Abnahme der Temperatur in höhern Luftschichten angestellt hat, im allgemeinen Genüge, indem die Abnahme der Temperatur gleichförmig gefunden wird, und sie ausserdem bei grösserer Kälte am Erdboden langsamer von Statten geht als bei höhern Temperaturen. Indem dieses Gesetz mit den allgemeinen Gesetzen des Gleichgewichts flüssig elastischer Körper verbunden wird, findet der Verf. das durch \(\omega\) bezeichnete Verhältniss der Dichtigkeit der Luft in der Entfernung \(z\) von der Erdoberfläche zu der Dichtigkeit an der Oberfläche selbst vermittelst der Formel
\[
\log.\,\omega=m\log\cdot\frac{a(b-z)}{b(a+2z)}-\log\cdot\frac{b-z}{b},
\]
\noindent wo \(a\) den Halbmesser der Erde \(=6\,366\,198\) Meter bedeutet und
\[
m=\frac{6{,}063976}{1+0{,}00375\,t'}
\]
\noindent genommen wird. Die noch übrig bleibende unbekannte Grösse \(b\) findet der Verf. aus den von \textsc{Gay Lussac} bei seiner Luftschiffahrt über Barometer und Thermometer angestellten Beobachtungen
\[
=49\,100\ \text{Meter},
\]
\noindent welche Zahl die Höhe der Atmosphäre ausdrückt. Hierauf folgen einige Vergleichungen der nach dieser Formel berechneten Dichtigkeiten mit denjenigen, welche man auf den Gipfeln verschiedener Berge beobachtet hat, und beide Resultate stimmen im Allgemeinen bis auf den 400\,sten Theil mit einander überein. Nur die Beobachtung auf dem Chimborasso macht eine Ausnahme, wo sich der Unterschied auf \(\frac{1}{64}\) beläuft. Dieser in der heissen Zone liegende
\clearpage\SourceLeaf{404}\HistoricalHead{399}{R}{ANZEIGE.}
\noindent Berg musste aber, wie man leicht voraussehen konnte, eine andere Höhe der Atmosphäre geben als in der gemässigten Zone, und man findet für die heissen Gegenden eine Höhe der Atmosphäre von \(57\,500\) Meter, so dass also nach dem Aequator hin die Höhe zunimmt.

Die in den folgenden Paragraphen über die Ableitung der Höhe der Atmosphäre aus der Dämmerung angestellten Untersuchungen geben, jenachdem man die verschiedenen Bestimmungen der Astronomen über die Dauer der Dämmerung zum Grunde legt, sehr von einander abweichende Resultate, indem aus diesen die Höhe der Atmosphäre zwischen \(31\,900\) und \(67\,800\) Meter folgt, die aber doch im Mittel wieder auf die frühere Höhe zurückweisen.

Nachdem der Verf. die terrestrische Refraction betrachtet hat, geht derselbe zu der eigentlichen Entwicklung der Differentialformel für die astronomische Refraction über, deren Auseinandersetzung von \S\,\(13\) bis \S\,\(22\) dargestellt ist. Die dabei angewandten analytischen Transformationen und Integrationen, welche in völliger Allgemeinheit durchgeführt sind, so dass die gefundenen Formeln sich für jede beliebige Höhe der Atmosphäre anwenden lassen, übergehen wir, und bemerken nur dass in dem Fall der Horizontalrefraction sich die Reihe, welche die Refraction ausdrückt, durch die vom Herrn Hofrath \textsc{Gauss} in der Abhandlung \textit{Disquisitiones gen. circa Seriem inf.} Commentt. recent. Soc. Gott. Vol. II[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke III, S. 123 ff.]}\endgroup] eingeführte merkwürdige Function \(\Pi z\) angeben lässt. Der Verf. findet ihren Werth bei einem Barometerstande von \(76\) Centimeter und \(+\,2^0\,8\) nach dem Centesimalthermometer \(=36'\,4''\,8\).

Hierauf stellt der Verf. die gefundenen allgemeinen Formeln, vermöge der angegebenen Höhe der Atmosphäre von \(49\,100\) Meter, numerisch dar und berechnet daraus eine Tafel, welche bis zu \(70^0\) Zenithdistanz von Grad zu Grad, bis \(80^0\) durch halbe Grad, und von da bis \(90^0\) von zehn zu zehn Minuten durchgeführt ist. Dabei sind noch zwei Tabellen, die zur Correction der Refraction wegen des Barometers und Thermometers dienen, hinzugefügt, und ein darauf folgendes Beispiel erläutert den Gebrauch der Tafeln. Die hiebei gebrauchte Beobachtung ist bei einer scheinbaren Zenithdistanz von \(85^0\,59'\,41''\), bei einer Temperatur von \(-\,45^0\) Fahrenheit, und Barometerstand von \(29''\,32\) englisches Mass, gemacht, und die beobachtete Refraction beträgt
\clearpage\SourceLeaf{405}\HistoricalHead{400}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. VERÖFFENTLICHUNG.}
\noindent \(14'\,56''\), während die aufgestellte Theorie \(14'\,54''34\) also nur einen unmerklichen Unterschied gibt. Zur bessern Übersicht der Übereinstimmung der Theorie mit den Beobachtungen hat der Verf. eine Reihe beobachteter Refractionen in grossen Zenithabständen von \textsc{Bradley} und \textsc{Groombridge} aufgestellt, und es ergibt sich daraus, dass die Unterschiede mit abwechselnden Vorzeichen immer nur gering sind.

Die in den folgenden Paragraphen angestellten Untersuchungen enthalten eine Formel, die den Logarithmen der Refraction vermittelst der Logarithmen der Tangente der scheinbaren Zenithdistanz und einer zuzufügenden Correction angibt, nebst einer zweiten Formel, welche die Refraction ohne Rücksicht auf das Gesetz der Abnahme der Dichtigkeit bis zu einer ziemlich grossen Zenithdistanz darstellt. Hieran schliessen sich allgemeine Untersuchungen über die durch die Veränderung der Höhe der Atmosphäre hervorgebrachten Aenderungen der Refraction, wo der Verf. die Nothwendigkeit ausspricht, für jeden Beobachtungsort eine andere Tafel, wenigstens für die nahe am Horizont stattfindenden Refractionen, zu berechnen.

Das Ganze schliesst mit einer analytischen Untersuchung über die Aenderungen der Strahlenbrechung, wenn die Luftschichten das von \textsc{Pictet} und \textsc{Six} gefundene Gesetz der Temperatur beobachten, indem anfangs in geringen Höhen über der Erdoberfläche nach Sonnenuntergang die Temperatur zunimmt, und dann so abnimmt, dass in einer Höhe von 73 Meter die Wärme der an der Erde wieder gleichkommt. Das vom Verf. gewählte Beispiel in Zahlen zeigt, dass, wenn man an der Oberfläche und in der Höhe von 73 Meter die Temperatur \(=0\), in einer Höhe von 36,5 Meter die Temperatur \(=+2^0\) annimmt, die Horizontalrefraction um \(7'\,8''\,1\) grösser ausfällt als im gewöhnlichen Zustand der Atmosphäre, so dass in dem Theil der Luft von der Erdoberfläche bis zu einer Höhe von 73 Meter eine positive Refraction von \(753''\,1\) und eine negative von \(102''2\) stattfindet. In grössern Höhen wird der Unterschied unmerklich.

\vspace{2\baselineskip}
\begin{center}BEMERKUNGEN.\end{center}
{\small Die in den Göttingischen Gelehrten Anzeigen erschienenen Besprechungen wissenschaftlicher Veröffentlichungen tragen nicht den Namen des Referenten; bei der Herausgabe der ersten sechs Bände dieser Werke hat \textsc{Schering} daher die Urheberschaft der von \textsc{Gauss} verfassten Rezensionen durch die Rechnungs-}
\clearpage\SourceLeaf{406}\HistoricalHead{401}{R}{ANZEIGE.}
\noindent bücher der K. Gesellschaft der Wissenschaften feststellen müssen (Werke VI, S. 654). Seitdem ist in den Nachrichten der Gesellschaft aus dem Jahre 1887 als Ergänzungsheft ein Aufsatz von F. \textsc{Wüstenfeld}, „\textit{Die Mitarbeiter an den G. G. A. in den Jahren 1801 bis 1830}“ erschienen, in dem ein Verzeichnis der Verfasser aller Aufsätze und Besprechungen bis 1830 zusammengestellt ist. In diesem Verzeichnis ist auch die im Vorstehenden abgedruckte, im VI. Bande der Werke nicht aufgenommene, Besprechuug \textsc{Gauss} zugeschrieben, während andererseits als Verfasser der Werke VI, S. 489 abgedruckten Anzeige von \textsc{Zach}, \textit{Tabulae speciales aberrationis et nutationis}, nicht \textsc{Gauss}, sondern \textsc{Harding} angegeben ist.

Indessen scheint in dem Register von \textsc{Wüstenfeld} das Vorkommen von Irrtümern nicht ganz ausgeschlossen, da darin die Anzeigen von \textsc{Oltmans}, \textit{Conspectus longitudinum et latitudinum geographicarum} (G. G. A. 1808, S. 1928, Werke VI, S. 509) und die von \textsc{Mollweide}, \textit{De methodo ab Archimede adhibita etc.} (G. G. A. 1808, S. 49, Werke IV, S. 357), die anscheinend auch von \textsc{Gauss} herrühren, ganz fehlen.
\begin{flushright}\textsc{Brendel}.\end{flushright}
\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\pdfbookmark[0]{BEWEGUNG DES SONNENSYSTEMS.}{orig-div-410-0}\hypertarget{orig-div-410-0}{}\zlabel{orig-div-410-0}\SourceLeaf{410}\HistoricalHead{405}{R}{GÖTTINGER PREISFRAGE VOM JAHRE 1819.}
\vspace*{8\baselineskip}
\begin{center}{\LARGE\bfseries A) VERÖFFENTLICHUNGEN UND BRIEFWECHSEL.}\end{center}
\begin{center}{\large\bfseries [I) HAUPTPREISFRAGE\textsuperscript{1}) DER GÖTTINGER SOCIETÄT. DER WISSENSCHAFTEN VOM JAHRE 1819 FÜR DEN NOVEMBER 1822, BETREFFEND DIE BEWEGUNG DES SONNENSYSTEMS\textsuperscript{*}).]}\end{center}
\noindent\begin{minipage}[t]{.475\textwidth}\setlength{\parindent}{1.2em}\begin{otherlanguage}{latin}
Notum est astronomos nonnullos ex observatis motibus fixarum propriis suspicatos esse motum proprium systematis nostri solaris versus signum Herculis.

Nuperiores quidem aliorum disquisitiones etsi eum motum neutiquam confirmarint, rem tamen nondum ad liquidum deduxerunt, et quamquam id doceant, in motibus istis propriis hactenus observatis effectus motus proprii systematis nostri solaris nullatenus praevalere quidem, spem tamen non adimunt, fore ut inquisitione accuratiore, calculo probabilium nixa, utique in istis motibus fixarum vestigia quoque hujus solaris motus agnoscere liceat.

Desiderat ergo R[egia] S[ocietas] S[cientiarum]

novam eamque accuratam indaginem observatorum in stellis fixis motuum propriorum, ad eruendam, si licebit, directionem verisimillimam motus systematis nostri solaris.
\end{otherlanguage}\end{minipage}\hfill\vrule\hfill\begin{minipage}[t]{.475\textwidth}\setlength{\parindent}{1.2em}
Bekanntlich haben einige Astronomen in den beobachteten eignen Bewegungen der Fixsterne eine Bewegung unsers Sonnensystems, gegen das Sternbild des Hercules zu, zu erkennen[**)] geglaubt.

Neuere Untersuchungen anderer Astronomen haben zwar diess nicht bestätigt, erschöpfen jedoch den Gegenstand nicht, und obgleich sie zeigen, dass in den beobachteten eignen Bewegungen die Wirkung der eignen Bewegung unsers Sonnensystems nicht überwiegend vorherrsche, schliessen sie die Hoffnung nicht aus, dass eine strengere Untersuchung, gestützt auf die Wahrscheinlichkeitsrechnung, in jenen noch die Spuren von dieser[***)] erkennen könne.

Die Kön. Societät wünscht demnach\,:

Eine neue sorgfältige Discussion der beobachteten eignen Bewegungen der Fixsterne, um wo möglich die wahrscheinlichste Richtung der Bewegung unsers Sonnensystems auszumitteln.
\end{minipage}

\vspace{1ex}\noindent\rule{.25\textwidth}{.4pt}

{\footnotesize
[1) Bemerkungen und fortlaufend nummerierte Anmerkungen siehe in Teil C am Schluss dieser Abteilung.]

[*) Diese Hauptpreisfrage wurde in den \textit{Göttingischen Gelehrten Anzeigen} dreimal veröffentlicht (1819, S. 1935; 1820, S. 1933; 1821, S. 1897); laut Gött. Gel. Anz. 1822, S. 1939, hat sich jedoch bis zum letzten Einlieferungstermin, dem 30. Sept. 1822, niemand um den ausgesetzten Hauptpreis von fünfzig Dukaten beworben.]

[**) Abweichende Lesart: Statt »\textls[120]{des Hercules zu, zu erkennen}« steht im Jahrgang 1821, S. 1898 nur »\textls[120]{des Hercules zu erkennen}«.]

[***) Im Originaltext steht hier in allen drei Jahrgängen »\textls[120]{die Spuren von diesen}«; es sollte aber, wie der lateinische Text zeigt, »\textls[120]{die Spuren von dieser}« heissen.]

}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{411}\HistoricalHead{406}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\begin{center}\large\bfseries [II) STÜCKE AUS DEM BRIEFWECHSEL ZWISCHEN BESSEL, GAUSS UND OLBERS IN DEN JAHREN 1821 BIS 1826 (S. 406---432)].\end{center}
\noindent\rule{\textwidth}{.4pt}
\begin{center}\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II 2, Berlin 1909.\enspace Briefwechsel zwischen \textsc{Olbers} und \textsc{Bessel}, 2. Band, Leipzig 1852.\enspace Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Leipzig 1880.]\end{center}
\noindent\rule{\textwidth}{.4pt}
\begin{center}\textsc{Olbers} an \textsc{Gauss}.\enspace Bremen, 25. November 1821.\end{center}
[. . . . . Ich hoffe, Sie haben sich nun von den Beschwerden Ihres mühsamen Messungs-Geschäfts erholt und die Unruhen des kurzen königlichen Besuchs überstanden, und so darf ich es wohl wagen, Sie um Ihren Rath und Ihre Belehrung bei einer kleinen Untersuchung zu bitten, der ich in diesen Tagen mehrere Stunden gewidmet habe.

Bekanntlich hatten \textsc{Prevost} und \textsc{Herschel} aus den ihnen bekannten eigenen Bewegungen der Fixsterne ungefähr die Richtung zu bestimmen gesucht, worin sich unsere Sonne bewegt, und ein ziemlich übereinstimmendes Resultat bloss aus allgemeinen geometrischen Betrachtungen gefunden. \textsc{Wurm}, \textsc{Burckhardt} und \textsc{Biot} fanden indess, wie sie die Analyse auf diese Frage anwandten, die \textsc{Herschel}sche Angabe keinesweges bestätiget. Durch \textsc{Bessel} sind uns die eigenen Bewegungen der Fixsterne viel genauer bekannt geworden; allein auch er glaubt aus den eigenen Bewegungen von 71 Sternen, die über \(22''\) in 45 Jahren betragen, schliessen zu müssen, dass sich noch nichts über die Richtung der eigenen Bewegung unserer Sonne daraus schliessen lasse (Fund. Astron. Sect. XII)[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Zitat siehe Seite 411, Fussnote; die Liste der 71 Sterne S. 452---453.]}\endgroup]. Wie ich diese 71 Sterne, und noch 6 andere, also 77 Sterne, deren eigene Bewegung am grössten und also am zuverlässigsten bekannt ist, näher untersuchte, so war doch in den Bewegungen nach der Rectascension wenigstens eine Beziehung auf gewisse Punkte unverkennbar. Es waren nämlich von diesen 77 Sternen \hfill{\small [vgl. [6], S. 412]}
\begin{center}
[1]\quad$\left\{\begin{tabular}{@{}l r c r c c r c c r c@{}}
im & 1. & Quadr. & 20, & davon & gehen & 12 & vorwärts & und & 8 & rückwärts\\
» & 2. & » & 16, & » & » & 1 & » & » & 15 & »\\
» & 3. & » & 21, & » & » & 4 & » & » & 17 & »\\
» & 4. & » & 20, & » & » & 15 & » & » & 5 & »
\end{tabular}\right.$
\end{center}
Es hat also doch wohl keinen Zweifel, dass sich unsere Sonne ungefähr gegen den \(270^0\) des Aequators bewegt. Es kam nun darauf an, dies näher zu bestimmen.
\clearpage\SourceLeaf{412}\HistoricalHead{407}{R}{OLBERS' ENTWURF.}
Wenn man die Rectascension des Punkts, gegen den sich unsere Sonne bewegt, \(=A\), die Declination desselben \(=D\) und dann[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Genauere Angaben über \textsc{Olbers}' Apexberechnung siehe S. 414.]}\endgroup]
\par\noindent\hspace*{2em}[2]\hfill\(\mathrm{cotang}\,D\,.\cos A=P\)\ \ und\ \ \(\mathrm{cotang}\,D\,.\sin A=Q\)\hfill\hbox{}\par
\noindent setzt, so erhält man für jeden Stern leicht eine Gleichung von der Form
\par\noindent\hspace*{2em}[3]\hfill\(a\,.\,P+b\,.\,Q-c=\varepsilon.\)\hfill\hbox{}\par
Hier sind \(a\), \(b\), \(c\) bekannte Grössen; \(\varepsilon\) aber hängt von der eigenthümlichen Bewegung des Sterns ab. Wäre der Stern selbst unbeweglich und seine beobachtete Bewegung bloss scheinbar durch die Fortrückung unsers Sonnensystems hervorgebracht, so würde freilich
\par\noindent\hspace*{2em}[4]\hfill\(\varepsilon=0\)\hfill\hbox{}\par
\noindent sein, und man könnte aus zwei Sternen \(P\) und \(Q\) bestimmen. So, oder auf eine ähnliche Art, ist man bisher verfahren: man hat \(P\) und \(Q\) aus 2 oder höchstens aus dem Mittel von ein paar Sternen bestimmt und dann freilich gefunden, dass andere Sterne nicht mit diesen Werthen von \(P\) und \(Q\) stimmen wollten. Es kann schlechterdings nicht erlaubt sein, \(\varepsilon=0\) zu setzen. Aber da \(\varepsilon\) innerhalb gewisser Grenzen alle möglichen positiven und negativen Werthe, so viel wir bisher wissen, mit gleicher Wahrscheinlichkeit haben kann, so wird die Summe aller \(\varepsilon\) bei einer grossen Anzahl von Sternen nahe \(=0\) oder doch sehr klein sein. Ich habe also für alle 77 Sterne die Coefficienten \(a\), \(b\) und \(c\) der Gleichung \(a\,.\,P+b\,.\,Q-c=\varepsilon\) berechnet. Nun scheint es mir, und darüber möchte ich gern Ihre Belehrung haben, dass man hier \textls[120]{nicht} die Methode der kleinsten Quadrate anwenden müsse, um \(P\) und \(Q\) zu bestimmen. Denn nicht die Summe aller Quadrate von \(\varepsilon\) soll ein Minimum werden, sondern die Summe der \(\varepsilon\) selbst nach ihren algebraischen Zeichen genommen \(=0\). Gebraucht man die Methode der kleinsten Quadrate nicht, so wird sich das Willkürliche, was dann in der Bestimmung von \(P\) und \(Q\) bleibt, dadurch heben, dass man die 77 Gleichungen in zwei Gruppen theilt, wovon die eine alle die enthält, bei denen \(c\) positiv, die andere alle die, bei denen \(c\) negativ ist. So erhält man zwei Gleichungen, in denen \(\Sigma c\) sehr gross ist, und da der positive oder negative Werth von \(\varepsilon\) von dem von \(c\) ganz unabhängig ist, so wird doch \(\Sigma\varepsilon\) für jede Gruppe sehr klein sein. --- Sagen
\clearpage\SourceLeaf{413}\HistoricalHead{408}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\noindent Sie mir doch mit ein paar Worten, lieber \textsc{Gauss}, ob ich hier auf dem rechten Wege bin. . . . . . .\}

\begin{center}\textsc{Olbers} an \textsc{Gauss}. Bremen, 11. December 1821.\end{center}
\{. . . . . Sie werden einen Brief von mir[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Olbers} meint seinen auf S. 406—408 abgedruckten Brief vom 25. November 1821.]}\endgroup] vorgefunden haben, worinnen ich von einigen Untersuchungen sprach, die ich über die Richtung der eigenen Bewegung unserer Sonne angestellt habe. Sehr bald darauf sah ich aus den G.\,G.\,A., dass die Societät eine Preisfrage[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Die Preisfrage ist oben S. 405 abgedruckt.]}\endgroup] über diese Richtung aufgestellt hat. Damit werden denn meine Rechnungen ganz unnütz: denn Sie können leicht denken, dass ich mich nicht um einen solchen Preis bewerben werde, und dass ich weder Lust noch Geschick habe, die feinen Untersuchungen anzustellen, die wir hoffentlich dieser Preisfrage[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup] zu verdanken haben werden. — Aber doch möchte ich die Bitte wiederholen, ob Sie nicht die Güte haben wollen, mich mit ein paar Worten zu belehren, wie man hier die Wahrscheinlichkeitsrechnung am besten anwendet, um so mehr, da die Methode der kleinsten Quadrate mir ein ziemlich abweichendes Resultat von der anderen, die ich vorzuziehen geneigt wäre, gibt. . . . .\}

\begin{center}\textsc{Gauss} an \textsc{Olbers}. Göttingen, den 18. Dezember 1821[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Gauss}' Brief vom 18. Dezember 1821 ist sein erster Brief über den Gegenstand, wird daher im Folgenden als sein »erster Apexbrief« bezeichnet und hat, wie aus der Erwähnung der Preisfrage hervorgeht, sich mit \textsc{Olbers}' Brief vom 11. Dezember 1821 gekreuzt; vgl. die Bemerkungen und fortlaufend nummerierten Anmerkungen in Teil C am Schluss dieser Abteilung.]}\endgroup].\end{center}
\noindent\hspace*{\parindent}. . . . . Sehr interessant sind mir Ihre Rechnungen über die eigne Bewegung der Sonne. Die Aufgabe ist übrigens, auf meine Veranlassung, schon vor 2 Jahren aufgegeben {\small[S.~405]}, und das Wenige, was ich damals selbst erst in Beziehung auf dieselbe gearbeitet hatte, ist nicht aufbewahrt, und mir aus dem Gedächtniss gekommen. Es wird nicht ganz leicht sein, die ächte Auflösung bloss aus den Principien der Wahrscheinlichkeitsrechnung abzuleiten; und ich bin in diesen Tagen viel zu sehr mit ganz heterogenen, zum Theil sehr unangenehmen Dingen beschäftigt gewesen, als dass ich \textls[120]{daran} nur hätte denken können. Darf ich aber auf einen gewissen vorgreifenden Tact einiges Gewicht legen,
\clearpage\SourceLeaf{414}\HistoricalHead{409}{R}{ERSTER VERSUCH.}\HistoricalFoot{XI1.}{52}
\noindent so wird eine solche Auflösung am Ende zusammenfallen müssen mit der, wo man mit der angenommenen Richtung der \(\odot\) Bewegung \textls[120]{so viel als möglich} von den eignen \textls[120]{beobachteten} Bewegungen der Sterne weg erklären kann {\small[[30\,a], S.~421]}, oder die Summe der Quadrate der eignen Bewegungen, von denen man nichts mehr wegerklären kann, muss ein Minimum werden[\textsuperscript{2})]. In dieser Beziehung sind dann 2 Fälle zu unterscheiden. Wenn die eigne beobachtete Bew[egung] auf der Himmelskugel \(PP'\) mit der Richtung \(PS\) einen spitzen Winkel macht [Fig. 1], so lässt sich gar nichts wegerklären, u[nd] solche Sterne müssen daher ganz aus der Rechnung wegfallen[\textsuperscript{3})].

Ist hingegen jener Winkel stumpf [Fig. 2], so \textls[120]{kann} \(PQ\) Folge der eignen
\begin{center}
\begin{minipage}[b]{.47\textwidth}\centering
\GaussFigure{o-048}{\begin{tikzpicture}[scale=.8,font=\sffamily\scriptsize]
\draw[thick] (0,0)--(4.6,2.15);
\draw[thick,-stealth] (0,0)--(1.92,2.3);
\draw[densely dotted] (1.95,2.35)--(2.5,1.17);
\foreach \p in {(0,0),(1.95,2.35),(2.5,1.17),(4.6,2.15)} \draw[fill=white] \p circle (.07);
\path (0,0)--(1.95,2.35) node[midway,sloped,above] {m pr. obs.};
\node[left] at (-.02,.05) {P};
\node[below] at (.35,-.08) {[Stern]};
\node[above] at (1.95,2.4) {P'};
\node[above right] at (2.4,1.17) {Q};
\node[above] at (4.6,2.25) {S};
\node[right] at (4.62,2.0) {[Apex]};
\node[font=\sffamily\tiny,align=left] at (4.0,1.55) {wohin die\\Sonne geht};
\end{tikzpicture}}\\[1ex]
{\footnotesize[Figur 1\,*):\\ Auszuschliessender, ungünstiger, rückläufiger oder retrograder Stern \(P\), der sich dem Apex \(S\) nähert.]}
\end{minipage}\hfill\vrule\hfill
\begin{minipage}[b]{.47\textwidth}\centering
\GaussFigure{o-049}{\begin{tikzpicture}[scale=.8,font=\sffamily\scriptsize]
\draw[thick] (0,0)--(0,1.65);
\draw[densely dashed] (0,1.65)--(-.05,4.5);
\draw[densely dashed] (-.05,4.5)--(1.1,4.5);
\draw[thick,-stealth] (0,1.65)--(1.07,4.42);
\foreach \p in {(0,0),(0,1.65),(-.05,4.5),(1.1,4.5)} \draw[fill=white] \p circle (.07);
\path (0,1.65)--(1.1,4.5) node[midway,sloped,below] {m.pr.obs.};
\node[left] at (-.1,4.5) {Q};
\node[right] at (1.12,4.55) {P'};
\node[left] at (-.05,1.6) {P};
\node[right,rotate=15] at (.05,1.72) {[Stern]};
\node[right] at (.03,.08) {S};
\node[below,rotate=20] at (.1,-.12) {[Apex]};
\end{tikzpicture}}\\[1ex]
{\footnotesize[Figur 2\,*):\\ Günstiger, d.\,h. vom Apex \(S\) sich entfernender Stern \(P\).]}
\end{minipage}
\end{center}
\noindent\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In beiden Figuren: \(PP'=\) beobachtete Eigenbewegung an der Sphäre nach Grösse und Richtung; \(PS=\) Grosskreisbogen vom Stern \(P\) zum Apex \(S\); \(P'\,Q\) senkrecht zu \(PS\).]}\endgroup Bew[egung] der \(\odot\) sein, und \(QP'\) ist die kleinste wirkliche eigne Bewegung, die nicht wegerklärt werden kann. In der Fig[ur] 1 war dies nicht der Fall, u[nd] eigentlich ist da die wirkliche eigne Bew[egung] grösser als \(PP'\), obwohl man wegen des unbekannten Verhältnisses der Entfernung zu der Geschwindigkeit der \(\odot\) nicht weiss, wie viel; je grösser jene gedacht wird, desto geringer wird die Vergrösserung. Ich meine also, man soll den Punkt \(S\) da auf die Himmelskugel setzen[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textls[120]{Erste Apexdefinition}: Quadratsumme der Lote \(P'\,Q\) aller günstigen Sterne gleich Minimum. Vgl. \textsc{Bessels} Apexdefinition S. 427 unten.]}\endgroup], wo die Summe aller \((P'Q)^2\), die im Fall der Fig[ur] 2 sind, ein Minimum wird[\textsuperscript{4})] \(=s\). Für ein anderes \(S\), dem vorigen
\clearpage\SourceLeaf{415}\HistoricalHead{410}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\noindent unendlich nahe, wird dann jene Summe der Quadrate die Form bekommen

\noindent\hspace*{2\parindent}[5]\hfill\(s+a(dA)^2+2b(dD)(dA)+c(dD)^2\)\hfill\null

\noindent und die Coefficienten \(a\) und \(c\) werden dann mit den Gewichten der Bestimmung von \(A\) u[nd] \(D\) in einen einfachen Zusammenhang treten. So \textls[120]{ahne} ich die Auflösung. Die Rechnungsformeln habe ich nicht entwickelt[\textsuperscript{5})], sie können aber wohl nicht sehr schwierig sein. Die eigentliche Schwierigkeit liegt aber dann darin, dass man, so lange \(S\) noch unbekannt ist, noch nicht weiss, welche Sterne auszuschliessen sind. Man wird also wohl die Rechnung mehr als einmal machen müssen. Einmal vielleicht, indem man gar keine Sterne ausschliesst. Nachdem man die auszuschliessenden Sterne jetzt erkannt hat, macht man die 2. Rechnung, die ein etwas verändertes Resultat geben u[nd] vielleicht zu einer 3. nöthigen wird, indem einige der das 2. Mal ausgeschlossenen Sterne wieder aufgenommen u[nd] andere ausgeschlossen werden. Eine 4. Rechnung wird schwerlich nöthig sein[\textsuperscript{6})]. Diese Methode hat wenigstens die Präsumtion für sich, dass alle Willkürlichkeit wegfällt, u[nd] dass, welche Fundamentalebene auch gewählt wird, bei einerlei Datis auch einerlei Resultat herauskommen muss.

Uebrigens glaube ich, dass das Endresultat wohl nicht viel von dem verschieden sein wird, was Ihre 2. Methode gibt. Genau kann ich über diese nicht urtheilen, da Sie die Fassung der Grössen \(a\), \(b\), \(c\), \(\varepsilon\) nicht angegeben haben[\textsuperscript{7})]; denn völlig bestimmt scheinen sie nicht, da ein beliebiger Factor hinzugedacht werden kann. Ich vermuthe[\textsuperscript{7a})], dass Ihr \(\varepsilon=\frac{\sin\Delta}{\sin D}\cdot P'Q\), wo \(\Delta=PS\). Ihre erste Methode scheint \textls[120]{aus der Ursache} der zweiten nachzustehen, weil sie ein grösseres \(D\) ungerechterweise begünstigt[\textsuperscript{7b})]. Ich bin neugierig, ob dies so im Erfolg ist. Beide Methoden involviren insofern eine Willkürlichkeit, als sie von der Wahl des Aequators als Fundamentalebene abhängen, ebenso wie die Abtheilung in 2 Gruppen bei der 2. Methode auch etwas Willkürliches implicirt. In praktischer Rücksicht wird dies jedoch wohl nicht viel bedeuten.

Doch ich muss Ihre gewohnte Nachsicht in Anspruch nehmen, dass ich mein \textls[120]{unreifes} Geschwätz neben Ihre Untersuchung zu stellen wage, und nur Ihr ausdrückliches Verlangen, über diese Aufgabe meine Vorstellung Ihnen
\clearpage\SourceLeaf{416}\HistoricalHead{411}{R}{KRITIK AN OLBERS’ ENTWURF.}\HistoricalFoot{}{52*}
\noindent anzuzeigen, hat mich dazu vermocht, da ich etwas Reifes jetzt nicht schreiben \textls[120]{kann}.

Uebrigens bemerke ich noch, dass die obige Auflösungsart, wenn sie überhaupt die richtige ist, es doch nur bei dem gegenwärtigen Zustande unserer Kenntnisse ist, wo wir nur von einer kleineren Anzahl eigner \textls[120]{beobachteter} Bewegungen auf der Himmelskugel die \textls[120]{Richtung} etwas genau kennen. Nach 100 oder mehrern Jahren, wenn dies erst von viel mehr Sternen gilt (indem die absolute beob[achtete] Bew[egung] viel grösser geworden), wird man die Sache anders angreifen u[nd] \textls[120]{bloss} die beobachteten Richtungen benutzen müssen. Jetzt \textls[120]{scheint} es mir aber damit noch zu früh, und so wird freilich jetzt auf die Sterne, die grosse eigne Bew[egung] zeigen u[nd] die uns näher stehen mögen, verhältnissmässig zu viel Gewicht gelegt[\textsuperscript{8})]. Wollte man das andere Verfahren \textls[120]{jetzt} anwenden, so würden die Beobachtungsfehler noch zu viel an den Richtungen verderben, bei Sternen, wo die ganze Bewegung mässig ist. Doch noch einmal Ihre Verzeihung. . . . . . . . . . .

\begin{center}\rule{6em}{0.4pt}\end{center}

\begin{center}\textsc{Olbers} an \textsc{Bessel}. Bremen, 24. December 1821[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Zu diesem Brief von \textsc{Olbers} vgl. die Bemerkungen in Teil C am Schluss dieser Abteilung.]}\endgroup].\end{center}
\noindent\hspace*{\parindent}\{. . . . . Ich hatte ganz vergessen, dass die Gött[inger] Societät für künftiges Jahr einen Preis auf die Bestimmung der Richtung der eigenen Bewegung der \(\odot\) gesetzt hat {\small[S.~405]}: sonst würde ich das Resultat ruhig abgewartet, und mich selbst nicht haben verleiten lassen, ein paar Tage darüber zu rechnen. Da ich neulich zufällig \textsc{Herschels} erste Abhandlung über diesen Gegenstand wieder durchlief, war es mir sehr auffallend, dass durch allgemeine Betrachtungen die \textls[120]{beiläufige} Richtung der Bewegung unserer Sonne so gut erwiesen schien, und dass doch alle, die sie auf analytischem Wege näher haben bestimmen und verificiren wollen, nichts als Widerspruch und Ungewissheit gefunden haben. Zu den 71 Sternen, die Sie in den \textit{Fund}[\textit{amentis}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Fr. W. Bessel}, \textit{Fundamenta Astronomiae pro anno 1755 deducta ex obs. viri incompar. J. Bradley,} Regiomonti 1818, p. 310. Ein Verzeichnis dieser 71 \textsc{Bessel}schen Sterne siehe S. 452---453.]}\endgroup] geben, fügte ich noch 6 Fundamentalsterne, deren Bewegung zwar kleiner als \(20''\) in
\clearpage\SourceLeaf{417}\HistoricalHead{412}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\noindent 45 Jahren, aber doch sehr sicher bestimmt ist, und von den Sternen, die \textsc{Cacciatore} nach \textsc{Piazzis} Astronomie, 1.\,Band [\textsuperscript{9})], in ähnlicher Absicht gebraucht hat, noch diejenigen 5, die \textsc{Bradley} entweder gar nicht, oder nicht vollständig beobachtet hat. Als ich diese 82 Sterne ordnete, war doch eine Beziehung auf die Bewegung unserer \(\odot\) sehr auffallend. Es fanden sich nämlich nach den Fortrückungen in AR: \hfill{\footnotesize[vgl. [1], S. 406]}

\noindent\hspace*{2em}[6]\hfill\(\left\{\begin{array}{@{\,}l@{\quad}l@{\quad}c@{\quad}r@{\quad}c@{\quad}r@{\quad}l}
\text{im} & \text{1.} & \text{Quadranten} & 16 & \text{rechtläufig,} & 8 & \text{rückläufig}\\[2pt]
\text{»} & \text{2.} & \text{»} & 1 & \text{»} & 15 & \text{»}\\[2pt]
\text{»} & \text{3.} & \text{»} & 4 & \text{»} & 18 & \text{»}\\[2pt]
\text{»} & \text{4.} & \text{»} & 15 & \text{»} & 5 & \text{»}
\end{array}\right.\)\hfill\null

Es scheint also ganz offenbar, dass sich unsere Sonne nahe gegen den Colur der Wintersonnenwende bewegt.

Dies suchte ich nun näher durch Rechnung zu bestimmen. Wenn \(A\) die Rectascension und \(D\) die Declination des Punktes ist, gegen den sich unsere \(\odot\) bewegt, und man \hfill{\footnotesize[vgl. die Parallelstelle S. 414--415]}

\noindent\hspace*{2em}[7]\hfill\(\left\{\begin{array}{@{\,}l}
\text{cotang}\,D\,.\cos A=P,\\[2pt]
\text{cotang}\,D\,.\sin A=Q
\end{array}\right.\)\hfill\null

\noindent setzt, so erhält man für jeden Stern leicht eine Gleichung von der Form [\textsuperscript{9a})]

\noindent\hspace*{2em}[8]\hfill\(a\,.\,P+b\,.\,Q+c=\varepsilon.\)\hfill\null

Hier ist \(\varepsilon\) eine unbekannte, von der eigenthümlichen Bewegung jedes Sterns abhängende Grösse. Entstände der sogenannte motus proprius der Fixsterne bloss scheinbar aus der Fortrückung unserer Sonne, so wäre \(\varepsilon=0\). Allein dies lässt sich schlechterdings nicht annehmen: vielmehr ist \(\varepsilon\) eine Grösse von eben der Ordnung wie \(c\). Da aber alle positive und negative Werthe von \(\varepsilon\) innerhalb gewisser Grenzen gleich möglich sind, so wird für eine grosse Anzahl von Sternen die Summe aller \(\varepsilon\) sehr klein sein. Mir schien hier die Methode der kleinsten Quadrate nicht so ganz passend, da nicht die Summe aller Quadrate von \(\varepsilon\) ein Minimum, sondern die Summe aller \(\varepsilon\) selbst \(=0\) werden soll. Ich entwickelte also die Coefficienten \(a\), \(b\), \(c\) obiger Gleichung für alle 82 Sterne und theilte sie in zwei Gruppen, wovon die erste alle die, worin \(c\) positiv, die andere diejenigen befasste, worin \(c\) negativ war. So wurde die Summe aller \(c\) in jeder Gruppe sehr gross, und da das Zeichen von \(\varepsilon\) von dem von \(c\) ganz unabhängig ist, die Summe aller \(\varepsilon\) wahrscheinlich sehr
\clearpage\SourceLeaf{418}\HistoricalHead{413}{R}{OLBERS' BERECHNUNG.}
\noindent klein. Den sich so ausnahmlich stark bewegenden Sternen \(d\) [40 \(o^2\)] Eridani, \(\mu\) Cassiopejae und 61 Cygni legte ich nur \(\SourceUncertain{\frac{1}{5}}{\frac{1}{8}}\), und \(e\) Eridani den halben Werth bei. So erhielt ich die beiden Gleichungen
\[
\text{[9]}\qquad\left\{\begin{array}{@{}l@{}}
208{,}152\,.\,P-177{,}950\,.\,Q-\phantom{0}738{,}667=\Sigma\varepsilon\ \ \text{aus 36 Sternen,}\\
174{,}633\,.\,P+294{,}203\,.\,Q+1008{,}068=\Sigma\varepsilon'\ \text{aus 46 Sternen,}
\end{array}\right.
\]
\noindent und damit
\[
\text{[10]}\qquad A=276^0\,23',\quad D=15^0\,9'. \tag*{\small[vgl.\ [21], S.\ 415]}
\]
\noindent Der mittlere Werth eines \(\varepsilon\) ist \(=\pm21\overset{\prime\prime}{,}3\). Nun ist es nicht wahrscheinlich, dass in \(\Sigma\varepsilon\) und \(\Sigma\varepsilon'\) die Menge der positiven und negativen \(\varepsilon\) die der entgegengesetzten um 6 übertreffen wird. Ich setzte also:
\[
\text{[11]}\qquad \Sigma\varepsilon=\Sigma\varepsilon'=\pm127\overset{\prime\prime}{,}8
\]
\noindent und erhielt daraus die Grenzen für die Werthe von \(P\) und \(Q\), und
\[
\text{[12]}\qquad\left\{\begin{array}{@{}l@{\ }r@{\ }r@{\qquad}r@{\ }r@{}}
A= & 274^0 & 33' & 277^0 & 45'\\
D= & 17 & 37 & 13 & 26\,.
\end{array}\right.
\]

Ich bin indessen weit entfernt, die Grenzen von \(A\) und \(D\) für so sicher zu halten, und getraue mir noch weiter nichts zu behaupten, als dass sich unsere \(\odot\) ungefähr gegen den Colur der Wintersonnenwende in einer nördlichen Richtung bewegt. Ich sehe wohl, dass das Problem noch eine viel feinere Anwendung der Wahrscheinlichkeits-Rechnung erfordert: wie denn auch die Methode der kl[einsten] Quadr[ate] ein in der Declin[ation] ganz abweichendes Resultat gibt. Nach dieser erhält man nämlich die beiden Gleichungen:
\[
\text{[13]}\qquad\left\{\begin{array}{@{}r@{}l@{}}
42371{,}104\,.\,P- & \phantom{0}2611{,}727\,.\,Q-\phantom{13}842{,}546=0\\
-\ \ 2611{,}727\,.\,P+ & 35168{,}085\,.\,Q+13724{,}126=0
\end{array}\right.
\]
\noindent und damit
\[
\text{[14]}\qquad A=269^0\,23',\quad D=68^0\,40'\quad .\ .\ .\ .\ .\ .\ .\} \tag*{\small[vgl.\ [26], S.\ 415]}
\]

\begin{center}\textsc{Olbers} an \textsc{Gauss}. Bremen, 29. December 1821[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Zu diesem Brief von \textsc{Olbers} vgl. die Bemerkungen in Teil C am Schluss dieser Abteilung.]}\endgroup].\end{center}
\noindent\hspace*{\parindent}\{. . . . . Sehr danke ich für die Belehrung wegen der Methode, die wahrscheinlichste Richtung des mot[us] propr[ius] unserer Sonne aus den beobachteten
\clearpage\SourceLeaf{419}\HistoricalHead{414}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\noindent Veränderungen der Fixsterne zu finden. Ich sehe nun wohl, dass hier eine viel feinere Anwendung des Probabilitäts-Calculs erforderlich ist, als ich angewandt habe. Indessen will ich Ihnen doch mittheilen, was mir meine Rechnung gegeben hat. Erst die Formeln:

Wenn der Punkt, nach dem die Bewegung unserer \(\odot\) gerichtet ist, die Rectasc[ension] \(A\) und die Declination \(D\) hat, die scheinbaren beobachteten Veränderungen eines Fixsterns \(d\alpha\) und \(d\delta\) sind, dessen Rectascension \(\alpha\) und Decl[ination] \(\delta\) ist, und die eigenthümliche Bewegung des Fixsterns nach den bekannten 3 Coordinaten \(dx\), \(dy\), \(dz\) ist, so erhält man, wenn man der Kürze wegen
\[
\begin{array}{l@{\qquad\qquad}l}
{[15]} & \left\{\begin{array}{l}\text{cotang}\,D\,.\cos A=P\\ \text{cotang}\,D\,.\sin A=Q\end{array}\right.\\[8pt]
{[16]} & R=\text{Abstand des Fixsterns von unserer }\odot\\[8pt]
{[17]} & \dfrac{\cos\alpha\,.\,dy-\sin\alpha\,.\,dx}{R}=m\\[8pt]
{[18]} & \dfrac{\cos\delta\,.\,dz-\cos\alpha\,.\sin\delta\,.\,dx-\sin\alpha\,.\sin\delta\,.\,dy}{R}=n
\end{array}
\]
\noindent setzt, die Gleichung [19]:
\[
\begin{array}{l}
\quad(\cos\delta\,.\sin\delta\,.\cos\alpha\,.\,d\alpha-d\delta\,.\sin\alpha)\,.\,P+(\sin\delta\,.\cos\delta\,.\sin\alpha\,.\,d\alpha+d\delta\,.\cos\alpha)\,.\,Q-\\
\cos\delta^2.\,d\alpha=(m\,.\cos\alpha\,.\sin\delta-n\,.\sin\alpha)\,.\,P+(m\,.\sin\delta\,.\sin\alpha+n\,.\cos\alpha)\,.\,Q-m\,.\cos\delta.
\end{array}
\]
\noindent Das, was auf das Gleichungszeichen folgt, ist, was·ich \(\varepsilon\) nenne, und würde nur dann \(=0\) sein, wenn \(m\) und \(n=0\) wären, oder der Stern gar keine eigene Bewegung hätte. Aber \(m\) und \(n\) sind höchst wahrscheinlich im Mittel ebenso gross als \(d\alpha\) und \(d\delta\).

Zu den 77 Sternen, deren ich in meinem vorigen Schreiben erwähnte, habe ich noch aus den Sternen, die \textsc{Piazzi} im ersten Bande seiner Astronomie[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{G. \textsc{Piazzi}, \textit{Lezioni elementari di astronomia etc.}, 2 vol., Palermo 1817; deutsch von J. H. \textsc{Westphal}, Berlin 1822 u.\,d. Titel: \textsc{Joseph Piazzi}, Lehrbuch der Astronomie, mit einer Vorrede von \textsc{Gauss}.]}\endgroup] zu dieser Untersuchung anführt[\textsuperscript{9})], die 5 genommen, die \textsc{Bessel} nicht hat, weil sie \textsc{Bradley} entweder gar nicht oder nicht vollständig beobachtet hatte. Alle übrigen sind unter den 77 Sternen enthalten, oder ihre von \textsc{Piazzi} angegebene scheinbare Bewegung wird durch den \textsc{Bradley}-\textsc{Bessel}schen Catalog widerlegt. Von diesen 82 Sternen habe ich die Coefficienten von \(P\) und \(Q\) entwickelt, aber den sich so anomalisch stark bewegenden Sternen \(\mu\) Cassiop[eiae], \(d\) [40 o\textsuperscript{2}]
\clearpage\SourceLeaf{420}\HistoricalHead{415}{R}{OLBERS' BERECHNUNG.}
\noindent Erid[ani] und 61 Cygni nur \(\tfrac{1}{5}\) und \textit{e} Eridani nur \(\tfrac{1}{2}\) des Werths der übrigen Sterne beigelegt und dann die Gleichungen zusammengezählt, in denen \(-\cos\delta^2.\,da\) positiv, und diejenigen, worin es negativ wurde. So erhielt ich die beiden Gleichungen
\[
\text{[20]}\quad\left\{\begin{array}{l@{}l}
208{,}152\,.\,P-177{,}950\,.\,Q-\phantom{0}738\overset{\prime\prime}{,}667=\Sigma\varepsilon & \quad\text{aus 36 Sternen}\\
174{,}653\,.\,P+294{,}203\,.\,Q+1008{,}068=\Sigma\varepsilon' & \quad\text{aus 46 Sternen}
\end{array}\right.
\]
\noindent und hieraus
\[
\text{[21]}\qquad\qquad A=276^0\,23\tfrac{1}{2}'\ \text{und}\ D=15^0\,9',\qquad\qquad\text{\small[\textsc{Olbers}' 1. Ergebnis]}
\]
\noindent wenn ich
\[
\text{[22]}\qquad\qquad\qquad\Sigma\varepsilon,\ \Sigma\varepsilon'=0
\]
\noindent setzte. Der mittlere Werth von \(\varepsilon\) ist \(=\pm21\overset{\prime\prime}{,}3\).

Nun ist es schon nicht mehr wahrscheinlich, dass \(\Sigma\varepsilon\), \(\Sigma\varepsilon'\) grösser als \(6\varepsilon\) sein sollten. Setzt man also
\[
\text{[23]}\qquad\qquad\qquad\Sigma\varepsilon=\Sigma\varepsilon'=\pm127\overset{\prime\prime}{,}8,
\]
\noindent so erhält man die wahrscheinlichen Grenzen für \(A\) und \(D\)
\[
\text{[24]}\qquad\qquad\left\{\begin{array}{l@{\qquad}l}
A=274^0\,33' & D=17^0\,36\tfrac{1}{2}'\\
A=277^0\,45' & D=13^0\,26\tfrac{1}{2}'
\end{array}\right.
\]
Ich bin weit entfernt, die Grenzen der Unsicherheit von \(A\) und \(D\) für so eng zu halten, weil ich ganz wohl weiss, dass dies nur eine sehr rohe unsichere Art ist, sie zu bestimmen.

Behandle ich hingegen die 82 Gleichungen, unter denselben Voraussetzungen für die 4 oben bezeichneten Sterne, nach der Methode der kleinsten Quadrate, so ergeben sich die beiden Gleichungen:
\[
\text{[25]}\quad\left\{\begin{array}{l}
+42371{,}104\,.\,P-2611{,}727\,.\,Q-\phantom{1372}842{,}546=0\\
-2611{,}727\,.\,P+35168{,}085\,.\,Q+13724{,}126=0.
\end{array}\right.
\]
\noindent Diese beiden Gleichungen geben
\[
\text{[26]}\qquad\qquad A=269^0\,23'\,8'',\qquad D=68^0\,39'\,56''.\qquad\qquad\text{\small[\textsc{Olbers}' 2. Ergebnis]}
\]
Dies so grosse \(D\), vermöge dessen die Sonne sich fast senkrecht von der Ebene der Ekliptik gegen Norden bewegen würde, kommt mir deswegen etwas unwahrscheinlich vor, weil so die Bewegung der \(\odot\) in der Ebene des Aequators gegen den Kolur der Wintersonnenwende, die doch so deutlich in den
\clearpage\SourceLeaf{421}\HistoricalHead{416}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\noindent \(d\alpha\) erscheint, sehr unbedeutend sein müsste. Auf der Ebene der Ekliptik bewegte sich nach dieser Bestimmung von \(D\) sogar unsere Sonne gegen den Kolur der Sommersonnenwende.

Das endliche Resultat aller meiner Rechnungen wird also wohl nichts mehr lehren, als was sich schon ohne allen Calcul aus der blossen Ansicht von den \(+\) und \(-\) Werthen von \(d\alpha\) und \(d\delta\) in den verschiedenen Quadranten von selbst ergiebt: dass nämlich unsere Sonne ungefähr gegen den Kolur des Steinbocks unter einer nördlichen Richtung fortrückt.

Verzeihen Sie, lieber \textsc{Gauss}, dass ich Ihnen ein so Langes und so Breites über diese zu nichts Gewissem führenden Rechnungen vorgeplaudert habe. --- Wir müssen nun wohl erwarten, ob Ihre Preisfrage nicht einem geschicktern Astronomen Veranlassung gegeben hat, durch Anwendung der von Ihnen angedeuteten Methode und mehrerer Sterne zu einem sicherern Resultate zu gelangen. . . . .\}

\begin{center}\textsc{Gauss} an \textsc{Olbers}. Göttingen, 15. Januar 1822[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Gauss}' zweiter Apexbrief (Hauptträgheitsachsenmethode); vgl. die Bemerkungen.]}\endgroup].\end{center}
Herzlichen Dank . . . . . . . . . . . für Ihren letzten gütigen Brief, und für die gefällige Mittheilung Ihrer interessanten Rechnungen über die eigne Bewegung unsers Sonnensystems. Ich habe mich nicht enthalten können, auch wieder einige Tage auf diesen Gegenstand zu verwenden. Ich habe die zweite Methode, deren ich in meinem letzten Briefe erwähnte, etwas weiter ausgeführt, wobei nicht die Grösse, sondern bloss die Richtung der beobachteten eignen Bewegung der Sterne auf der Himmelskugel in Anwendung kommt. Ich habe zwar dieselbe nicht strenge an die Wahrscheinlichkeitsrechnung geknüpft, was auch nicht so ganz leicht sein möchte; doch ist mir nicht unwahrscheinlich, dass diese Verknüpfung nur eben dahin führen wird. Ist \(PT\) auf der H[immels]kugel[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Den Fusspunkt des vom Antiapex auf den Grosskreis der E.-B. gefällten Lotes nennt \textsc{Gauss} am 15. Januar \(Q\), am 23. Januar \(T\), am 29. Januar wieder \(Q\); statt dessen ist hier überall \(T\) gesetzt.]}\endgroup] auf die Richtung der beob[achteten] eignen Bewegung senkrecht, so soll \(\Sigma\sin PT^2\) ein Minimum werden[\textsuperscript{10})], wobei aber eigentlich diejenigen Sterne ausgeschlossen werden müssen, für welche \(PST\) stumpf ist, wenn nämlich \(P\) den P[un]kt bedeutet, von welchem unsere Sonne
\clearpage\SourceLeaf{422}\HistoricalHead{417}{R}{HAUPTTRÄGHEITSACHSEN-METHODE.}\HistoricalFoot{XI1.}{53}
\begin{center}
\GaussFigure{o-050}{\begin{tikzpicture}[scale=0.9,font=\sffamily\small]
\draw[thick,->] (0.05,0.06) -- (2.10,2.53);
\draw[thick,->] (2.24,2.70) -- (2.68,3.17);
\draw[thick] (2.25,2.56) -- (4.02,1.12);
\draw[thick] (0.07,0.02) -- (1.80,0.47);
\draw[thick] (2.60,0.68) -- (4.01,1.04);
\draw[fill=white] (0,0) circle (0.08);
\draw[fill=white] (2.17,2.62) circle (0.08);
\draw[fill=white] (4.08,1.06) circle (0.08);
\node[left] at (-0.05,0.05) {S};
\node[below right] at (-0.05,-0.02) {[Stern]};
\node[below] at (2.20,2.55) {T};
\node[above] at (4.08,1.12) {P};
\node[below right] at (3.55,1.02) {[Antiapex]};
\node[rotate=50.4,above] at (1.00,1.21) {[m pr.\ obs.]};
\node[rotate=30] at (0.68,0.42) {[$\Delta\psi'$]};
\node at (2.20,0.57) {[$\chi_0$]};
\end{tikzpicture}}

[Figur 3\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Der Grosskreisbogen \(ST\) stellt in Figur 3 die \textls[120]{Richtung} (nicht aber die Grösse) der beobachteten Eigenbewegung des Sterns \(S\) auf der Himmelskugel dar.\par
\noindent\hspace*{3em}Statt \(T\) schreibt \textsc{Gauss} hier \(Q\), vgl. die zweite Fussnote S. 416.\par
\noindent\(PT=\) sphärisches Lot vom Antiapex \(P\) auf den Bogen \(ST\);\par
\noindent\hangindent=3em\hangafter=1 \(PST=\Delta\psi'\) ist bei den »günstigen« Sternen \(S\) (S. 409) ein spitzer Winkel, bei den »ungünstigen« (retrograden) Sternen \(S\) dagegen ein stumpfer Winkel.\par
\noindent Figur 3 veranschaulicht folgende Apexdefinitionen, in denen\par
\noindent\hspace*{3em}\(n\) die Anzahl der ungünstigen (retrograden) Sterne,\par
\noindent\hspace*{3em}\(\sum\) die Summation über sämtliche Sterne,\par
\noindent\hspace*{3em}\(\sum(g)\) die Summation über alle günstigen Sterne,\par
\noindent\hspace*{3em}\(\sum(u)\) die Summation über alle ungünstigen Sterne bedeuten soll:\par
\noindent\textsc{Gauss}' 2. Apexdefinition (S. 416, 15. Januar 1822):
\[
\sum(g)\sin^2(PT)=\text{Minimum}
\]
\noindent\hspace*{3em}führt auf die \textsc{Gauss-Kobold-Harzer}sche Hauptträgheitsachsen-Methode (S. 417---418);\par
\noindent\textsc{Gauss}' 3. Apexdefinition (1. Fussnote S. 420, 22. Januar 1822):
\[
n=\text{Minimum}
\]
\noindent\hspace*{3em}führt (S. 422, 22. Januar 1822) auf \textsc{Gauss}' graphisch-abzählende Methode (S. 451);\par
\noindent\textsc{Gauss}' 5., bald wieder verworfene Apexdefinition (S. 421, Formel [31]):
\[
\sum(g)\sin^2(PT)+n=\text{Minimum};
\]
\noindent\textsc{Gauss}' 6. Apexdefinition (S. 423, Formel [32], 29. Januar 1822; wiederholt im Jahre 1838, S. 438):
\[
\sum(g)\sin^2(PT)+\sum(u)\sin^2(SP)=\text{Minimum};
\]
\noindent\textsc{Gauss}' 8., erst 1838 von ihm erwähnte Apexdefinition (S. 436, Formel [44]):
\[
\sum(u)\sin^2\chi_0=\text{Minimum};
\]
\noindent\textsc{Argelander}s Apexdefinition von 1837 (Astr. Nachr. Bd. 16 (1839), p. 45; vgl. S. 433):
\[
\sum(\Delta\psi'.\,\sin\chi_0)^2=\text{Minimum};
\]
\noindent\textsc{Kobold}s Apexdefinition (Astr. Nachr. Bd. 132 (1893), p. 314; vgl. Teil C, Anm. 10)):
\[
\sum\sin^2(PT)=\text{Minimum}.
\]
\noindent Über \textsc{Gauss}' 1., 4. und 7. Apexdefinition vgl. die Fussnoten S. 409, S. 420 und S. 424.]}\endgroup]
\end{center}
\noindent sich wegbewegt. Das lässt sich nicht ohne wiederholte Rechnung erreichen, bei der ersten ignorirt man die Bedingung ganz. Die Auflösung ist dann von mathematischer Seite vieler Eleganz fähig und eigentlich, mathematisch zu reden, einerlei mit der Bestimmung der 3 freien Axen eines Körpers, oder der
\clearpage\SourceLeaf{423}\HistoricalHead{418}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\noindent 3 Hauptaxen eines Ellipsoids. Die von andern gegebene Aufl[ösung] dieser Aufgabe ist noch beträchtlicher Vervollkommnung fähig, und von der meinigen sehen Sie eine einen etwas speciellern Fall betreffende Probe in meiner Abhandl[ung] über die Attraction elliptischer Ringe[\textsuperscript{11})]. Die Natur der Sache bringt es hier aber mit sich, dass der P[un]kt, von dem die Sonne kommt, von dem, wohin sie geht, in der Auflösung noch nicht unterschieden wird (wie es auch bei der Ihrigen der Fall ist, die die beiden entgegengesetzten Punkte nicht unterscheidet). Man muss hinterdrein die einzelnen Sterne vergleichen und den P[un]kt \(P\) für den P[un]kt, wohin die Sonne geht, wählen, von welchem sich die Mehrzahl der Sterne entfernen.

Ich habe die Auflösung auf 70 Sterne aus \textsc{Bessels} Tafel angewandt (die ich zu zehnen nach der abnehmenden Grösse von \(\Delta s\) gruppirt hatte[\textsuperscript{12})] und so den 71\textsuperscript{sten} wegliess) und für die beiden P[un]kte gefunden

\medskip
\noindent\hspace*{2em}[27]\hfill\(\left\{\begin{array}{l}\alpha=\phantom{+3}79^0\,40'\\[2pt]\delta=+3^0\,49'\end{array}\right.\;\left\|\;\begin{array}{r}259^0\,40'\\[2pt]-3^0\,49'.\end{array}\right.\)\hfill\parbox{4.4cm}{\footnotesize\centering [Ergebnis der zweiten Apexdefinition (Hauptträgheitsachsen-Methode)]}
\medskip

\noindent Die P[un]kte treten sehr bestimmt hervor, indem für dieselben jenes

\medskip
\noindent\hspace*{2em}[28]\hfill\(\Sigma\sin PT^2=14{,}2\)\hfill\hspace*{6em}
\medskip

\noindent wird, während dessen Maxima \(90^0\) davon (u[nd] unter sich) entfernt beinahe gleich u[nd] resp. 28,4 und 27,4 werden.

Mit der Sonderung der Sterne habe ich heute angefangen, u[nd] nach einem Ueberschlage finde ich, dass unter den 30 Sternen, die die grössten scheinbaren Bewegungen haben, 19 sind, die sich dem ersten, und 11, die sich dem zweiten P[un]kte nähern, so dass der letztere als der angesehen werden muss, auf den die \(\odot\) zu geht. Mich soll wundern, wie die Scheidung aller 71 ausfallen wird, u[nd] dann werde ich auch die Wiederholung noch vornehmen[\textsuperscript{13})]. Sollte das Verhältniss bei der Gesamtzahl nicht viel ungleicher ausfallen, so darf man schon schliessen, dass die wirkliche Bewegung der Sonne im Raum bedeutend langsamer ist, als die mittlere wirkliche Geschwindigkeit der Sterne. Ich finde nach einer etwas flüchtigen Rechnung, dass, wenn alle Sterne u[nd] die Sonne gleiche wirkliche Geschwindigkeit, aber ganz unabhängige Richtungen hätten, bei einer sehr grossen Anzahl von Sternen nur etwa \(\frac{1}{9}\) aller sich auf der Himmelskugel dem Punkte nähern dürften, auf den die Sonne
\clearpage\SourceLeaf{424}\HistoricalHead{419}{R}{ERGEBNISS DER HAUPTTRÄGHEITSACHSEN-METHODE.}\HistoricalFoot{}{53*}
\noindent zu geht \(\Big(\)genau: \(\frac{1}{2}-\frac{\pi}{8}\Big)\); hätten die Sterne aber alle gleiche Geschwindigkeit \(=a\), \textls[120]{grösser} als die der \(\odot=1\), so wäre statt jenes Bruches \(\frac{1}{2}-\frac{\pi}{8a}\) zu setzen (für \(a<1\) muss eine ganz andere Formel[\(^{14}\)) {\small Formel [39], S.~431}] genommen werden), so dass, wenn jener Bruch \(=\mu\), man \(\frac{\pi}{4-8\mu}\) für eine Art mittlere Geschwindigkeit der Sterne annehmen könnte[\(^{15}\))].

Es scheint mir bemerkenswerth, dass jenes \(\Sigma\sin PT^2\) zugleich die Summe der Quadrate der kleinsten \textls[120]{wirklichen} Bewegungen der Sterne ist, womit man die beobachteten erklären \textls[120]{kann}, die der \(\odot=1\) gesetzt; es würde aber für meinen heutigen Brief viel zu weitläuftig werden, dies umständlicher zu entwickeln[\(^{16}\))]. . . . . . .

\begin{center}\textsc{Gauss} an \textsc{Olbers}. Göttingen, 22. Januar 1822[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Gauss}' dritter Apexbrief (S. 419--422); vgl. die Bemerkungen in Teil C am Schluss dieser Abteilung.]}\endgroup].\end{center}
Ich kann nicht unterlassen, Ihnen . . . . . noch einiges von meinen fernern seit Absendung meines letzten Briefes über die eigne Bewegung der Sterne angestellten Rechnungen mitzutheilen. Die tabellarische Zusammenstellung der beobachteten e[igenen] B[ewegungen] liess es mir doch als sehr auffallend erscheinen, dass unter 71 Sternen sich 48 nach Süden und nur 23 nach Norden bewegen[\(^{17}\))]. Mein gefundenes Resultat, wonach der Punkt, wohin die Sonne geht, sogar noch etwas südlich vom Aequ[ator] liegen sollte, wurde mir dadurch doch etwas verdächtig, und ich beschloss daher, zuerst die Sache noch auf eine ganz andere Art anzugreifen[\(^{18}\))]:

Es sei \(Q\) der, in dem grössten Kreise auf der Himmelskugel, in welchem die Bewegung eines Sterns erscheint, \(90^0\) von dem Sterne \textls[120]{in dem Sinn der Bewegung} entfernte Punkt[\(^{19}\))]; \(P\) der Punkt, von welchem unsere Sonne wegrückt. Man sieht leicht, dass, wenn der Stern sich dem \(P\) nähern soll, die Bedingung die sein wird, dass \(PQ<90^0\), oder wenn man sich einen grössten Kreis denkt, der \(P\) zum Pol hat, u[nd] also die Kugelfläche in zwei Hälften theilt, so soll \(Q\) in derjenigen Halbkugel liegen, worin \(P\) sich befindet. Es kommt demnach darauf an, {\small [dritte Apexdefinition:]} alle 71 auf der Kugelfläche zerstreut liegende Punkte \(Q\) durch einen grössten Kreis so ungleich wie mög-
\clearpage\SourceLeaf{425}\HistoricalHead{420}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\noindent lich zu scheiden[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Aus dieser dritten Apexdefinition (Anzahl der ungünstigen Sterne \(=\) Minimum) entwickelt \textsc{Gauss} später (S. 422, S. 423, S. 434 und S. 445) sein graphisch-abzählendes Verfahren.]}\endgroup][\textsuperscript{20})]. Ich habe mich begnügt, {\footnotesize [vierte Apexdefinition:]} nur den gemeinschaftlichen Schwerpunkt aller \(Q\)'s (im Innern der Kugel) zu suchen[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Diese vierte, vektorielle Apexdefinition (Schwerpunkt aller \(Q\)) ersetzt \textsc{Gauss} später (S. 424) durch seine siebente Apexdefinition [34], die ihn auf die \textsc{Bravais-Airy}sche Methode führt.]}\endgroup][\textsuperscript{21})]; der dadurch gezogene Radius, fortgesetzt, wird, wo nicht genau, doch sehr nahe das \textls[120]{vorteilhafteste} \(P\) auf der Kugel geben. Ich finde auf diese Weise[\textsuperscript{22})]
\[
[29]\qquad\left\{\begin{array}{@{}l@{\quad}r@{}}
\text{AR von diesem } P\ .\ .\ .\ . & 84^0\,31'\\
\text{Declination} & -\,33^0\,50'\\
\text{Abstand jenes Schwer-} & \\
\text{p[un]kts vom Centrum} & 0{,}38768
\end{array}\right\}\qquad
\left[\begin{array}{@{}c@{}}
\text{\footnotesize Siehe die Berichtigung [30] in der Nach-}\\
\text{\footnotesize schrift vom 23. Januar 1822, S. 421}
\end{array}\right]
\]
\noindent Der Punkt \(P\) gegenüber, \textls[120]{wohin} unsere Sonne sich bewegt, läge also in \(264^0\,31'\) AR u[nd] \(33^0\,50'\) Nördl. Declination, und ich finde (freilich meistens nur überschläglich), dass unter den 71 Sternen 59 sich dem \(P\) nähern und nur 12 davon entfernen[\textsuperscript{23})].

Dass die {\footnotesize [Hauptträgheitsachsen-]}Methode, wonach ich, wie in meinem letzten Briefe erzählt, früher gerechnet habe, \textls[120]{richtig} angewandt, so viel von diesem Verfahren differiren soll, ist mir ziemlich unwahrscheinlich, u[nd] es lassen sich mehrere Ursachen denken:

1. habe ich dabei die Positionen {\footnotesize [\(a\), \(d\)]} der Punkte {\footnotesize [\textsc{Bessel}schen Pole, S. 452]}, die resp. von jedem Stern u[nd] seinem \(Q\) um \(90^0\) entfernt sind, nach \textsc{Bessels} Tafel, \textsc{Bradley} p. 310, schlechthin zum Grunde gelegt, und es wäre doch möglich, dass darin hin und wieder einige Rechnungs- oder Druckfehler wären.

2. In meiner oder vielmehr grösstentheils Herrn \textsc{Schnürleins} Rechnung von den 6 Grössen[\textsuperscript{24})]
\[
[29\mathrm{a}]\qquad\qquad xx,\ yy,\ zz,\ yz,\ xz,\ xy,\ \text{wo}\ \left\{\begin{array}{@{}l@{}}
x=\cos a\cos d\\
y=\sin a\cos d\\
z=\sin d,
\end{array}\right.
\]
\noindent welche sich auf \textsc{Bessels} erwähntes Tableau gründen, könnte wohl hie und da ein Rechnungsfehler eingeschlichen sein, besonders wo ein \(+\) mit \(-\) verwechselt oder eine Logarithmen-Charakteristik um eine Einheit unrichtig angesetzt wäre.

3. Sollten aber auch beide Voraussetzungen ungegründet sein, so wäre es doch möglich, dass die \textls[120]{erste} Rechnung nach jener frühern {\footnotesize [Hauptträgheits-}
\clearpage\SourceLeaf{426}\HistoricalHead{421}{R}{PROVISORISCHE SCHWERPUNKTS-METHODE.}
\noindent{\small achsen-]}Methode, wobei noch gar kein Stern ausgeschlossen ist, ein von der Wahrheit zu stark abweichendes Resultat gegeben hätte, wodurch denn die auszuschliessenden Sterne selbst grossentheils unrichtig gewählt werden. In der That werden dadurch 23 Sterne als auszuschliessen bezeichnet, u[nd] nachdem diese ausgeschlossen waren, gab die neue Rechnung\,[\textsuperscript{25})] ein nicht mehr ganz so markirt hervortretendes Resultat für das bewusste Minimum, als ich vor dem Ausschluss gehabt hatte. Ich bin daher im Begriff, die Rechnung nach der ersten {\small [Hauptträgheitsachsen-]}Methode zu wiederholen, indem ich diejenigen 12 Sterne ausschliesse\,[\textsuperscript{25})], die die andere {\small [, den Schwerpunkt der \(Q\) ermittelnde]} Methode bezeichnet hat.

Den 23. Januar. Ich habe die erwähnte Rechnung so weit geführt, um gewiss zu sein, dass nach Ausschluss jener Sterne ein Resultat kommt, das dem obigen [[29]] sich wenig nähert. In \textls[120]{diesem} habe ich dabei einen kleinen Rechnungsfehler bemerkt, nach dessen Verbesserung ich statt der obigen Zahlen
\[
\text{[30]}\qquad\qquad\left\{\begin{array}{r}86^0\,18'-34^0\,48'\\266^0\,18'+34^0\,48'\end{array}\right\}\;0{,}37814\qquad\parbox[c]{.3\textwidth}{\centering\small [Ergebnis der vierten Apexdefinition (Schwerpunktsmethode) von S. 419---420]}
\]
\noindent finde.

Jenes Paradoxon ist indessen doch nur scheinbar. Das bei der {\small [Hauptträgheitsachsen-]}Methode des vorigen Briefes zum Grunde gelegte Princip ist an sich unverwerflich, nämlich
\[
\text{[30a]}\;\left\{\parbox[c]{.82\textwidth}{den P[un]kt \(P\) {\small [Antiapex]} auf der Himmelskugel so zu wählen, dass sich die beobachteten eignen Bewegungen mit dem geringsten Aufwand wahrer eigner Bewegungen der Sterne erklären lassen {\small [vgl. S. 409]},}\right.
\]
\noindent allein die Summe, die ein Minimum werden soll, ist eigentlich\,[\textsuperscript{26})]\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Später, S. 423, verwirft \textsc{Gauss} diese fünfte Apexdefinition [31] zugunsten seiner 6. Definition [32].]}\endgroup]
\[
\text{[31]}\qquad\qquad\Sigma\,(\sin PT)^2+n,\qquad\text{\small [fünfte Apexdefinition, berichtigt durch [32], S. 423]}
\]
\noindent wo \(n\) die Anzahl der Sterne, die sich von {\small [dem Antiapex]} \(P\) entfernen, bedeutet und \(T\) den dem \(P\) nächsten P[un]kt in der beobachteten Richtung (ich glaube in meinem vorigen Briefe mit \(Q\) bezeichnet\,[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Figur 3, S. 417. Über die Benennung \(Q\) oder \(T\) vgl. die zweite Fussnote S. 416.]}\endgroup]) \textls[120]{derjenigen} Sterne, die sich dem \(P\) nähern. Es enthält nun gar keinen Widerspruch, dass an einer \textls[120]{ganz}
\clearpage\SourceLeaf{427}\HistoricalHead{422}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\noindent\textls[120]{andern} Stelle, als dem \(P\), wo diese Summe {\small[nämlich \(\textstyle\sum(\sin PT)^2\)]} nach ihrem wahren Sinn ein Minimum ist, das Aggregat

\noindent\hspace*{2em}[31]\hfill\(\Sigma\,(\sin PT)^2+n\)\hfill\hspace*{4em}

\noindent ein Minimum wird, insofern man dieselbe Scheidung der Sterne hier gelten lässt, die bei jenem \(P\) galt, was aber nicht erlaubt ist. Die Summe nach ihrem wahren Sinn ist eigentlich auf der Kugelfläche eine functio discontinua und ändert sich sprungsweise von einer Figur zur andern; indem man sich nämlich die ganze Kugelfläche durch die 71 grössten Kreise, die durch die einzelnen Sterne senkrecht auf deren beobachteter Bewegung [gezogen werden], in eine ungeheuer grosse Anzahl Dreiecke und andere Polygone zerlegt denkt. Es wird aber nicht schwer sein, das wahre \(P\) aufzufinden, wenn man sich die Mühe geben will, die Lage von etwa 6 oder 10 derjenigen dieser 71 grösster Kreise zu bestimmen, die am nächsten bei dem oben gefundenen P[un]kte vorbeigehen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Das Ergebnis dieser graphisch-abzählenden Methode siehe in der 1. Fussnote S. 424. Vgl. Anmerkung 34) in Teil C am Schluss dieser Abteilung.]}\endgroup]. Ich habe einen kleinen Anfang damit gemacht (\textit{w} Herculis[\textsuperscript{27})] u[nd] \textit{b} Aquilae gehören dazu), zweifle aber, dass ich Zeit haben werde, diese Rechnung jetzt selbst zu vollenden. Vermuthlich lässt sich von den oben erwähnten 12 Sternen, die sich von \(P\) entfernen, noch einer oder ein Paar abdingen[\textsuperscript{28})]. Denn ich bin jetzt mit der Aufstellung des Zenithsectors beschäftigt, der nächstens beobachtungsfertig sein u[nd] einen grossen Theil meiner Zeit in Anspruch nehmen wird. Uebrigens ist auch zu präsumiren, dass ein so berechnetes \(P\) wenig von dem obigen abliegen werde u[nd] weniger, als ohnehin schon bei der Unzuverlässigkeit der beobachteten eignen Bewegung an Unsicherheit zurückbleiben muss.

Sollte die hiesige Societät keine, oder keine angemessene Preisschrift[\textsuperscript{29})] erhalten, so werde ich in Zukunft diese Untersuchung selbst einmal ausführen, u[nd] wenn ich hier wieder zu anhaltenden Beobachtungen am Meridiankreise komme, die eigne Bewegung dieser u[nd] anderer Sterne zu einem besondern Gegenstand machen[\textsuperscript{30})] (wie ich es im Jahre 1820 schon bei vielen gethan habe).

\noindent. . . . . .
\clearpage\SourceLeaf{428}\HistoricalHead{423}{R}{GRAPHISCH-ABZÄHLENDE METHODE.}
\begin{center}\textsc{Gauss} an \textsc{Olbers}. Göttingen, den 29. Januar 1822[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Gauss}' vierter Apexbrief (S. 423—425); vgl. die Bemerkungen in Teil C am Schluss dieser Abteilung.]}\endgroup].\end{center}

\noindent{\small[a) Sechste Apexdefinition [32] von \textsc{Gauss}.]}

Fast muss ich mich schämen, Sie . . . . . so oft mit meinem Geplauder über die eigne Bewegung der Fixsterne zu ermüden; aber noch einmal muss ich Ihre Nachsicht in Anspruch nehmen und eine Unrichtigkeit in meinem letzten Briefe [{\small 22.—23. Januar 1822, S. 421, Formel [31]}] verbessern.

Bei dem Princip nämlich, die beobachteten eignen Bewegungen mit dem absolut geringsten Aufwande wahrer eigner Bewegung der Sterne selbst zu erklären, muss, wenn \(S\) einen Stern, \(P\) den P[un]kt, von dem die \(\odot\) wegrückt, \(ST\) die beobachtete Richtung der eignen Bewegung, \(PT\) ein Perpendikel auf \(ST\) bedeuten, nicht \(\Sigma\sin TP^2+n\) ein Minimum werden, sondern[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Diese sechste Apexdefinition [32] kehrt bei \textsc{Gauss} auffallenderweise unter dem Namen »Beste Methode« in einer handschriftlichen Notiz aus dem Februar 1838 (S. 438) wieder, ohne dass jedoch \textsc{Gauss} je nach dieser Definition den Apex berechnet zu haben scheint. In praxi gibt \textsc{Gauss} später (S. 465) stets der bequemeren 7. Apexdefinition [34], S. 424, den Vorzug. — Vgl. ferner die zweite Fussnote S. 416.]}\endgroup]

\medskip
\noindent\hspace*{\parindent}[32]\hfill\(\Sigma\sin TP^2+\Sigma\sin SP^2,\)\hfill{\small[sechste Apexdefinition, vgl. Figur 3, S. 417]}
\medskip

\noindent wo der erste Theil für die Sterne gilt, bei denen \(S\) spitz, der zweite, wo \(S\) stumpf ist[\textsuperscript{31})].

\medskip
\noindent{\small[b) Ergebnis der auf der dritten Apexdefinition von S. 419 beruhenden graphisch-abzählenden Methode.]}

Die genauere Prüfung des berechneten \(P\) meines letzten Briefes hat ergeben, dass nicht 12 sondern 13 Sterne sich von diesem P[un]kte entfernen[\textsuperscript{32})], dass man aber \textls[120]{zwei} abhandeln kann, wenn man \(P\) in das Viereck[\textsuperscript{33})] setzt, wo Rectascensionen und Declinationen der vier Ecken auf der äussern H[immels]-K[ugel] diese sind: (für Aeq[uinox] 1777\textonehalf)[\textsuperscript{34})]

\begingroup\GaussNewcommand{\thefootnote}{***)}
\begin{center}
\begin{tabular}{@{}c@{\hspace{1.2em}}c@{\hspace{.6em}}c@{\hspace{1.5em}}c@{}}
[33] & \(\left\{\begin{array}{@{}l@{\;\;}r@{\;}r@{\;}c@{\;}r@{\;}r@{}}
[A] & 78^0 & 40' & \text{—} & 30^0 & 40'\\
{}[B] & 78 & 42 & \text{—} & 30 & 57\\
{}[C] & 79 & 13 & \text{—} & 31 & 9\\
{}[D] & 80 & 4 & \text{—} & 30 & 32.
\end{array}\right\}\) & \parbox{6.5em}{\centering[Ergebnis der graphisch-abzählenden Methode]} &
\GaussFigure{o-051}{\begin{tikzpicture}[scale=.8,font=\scriptsize,baseline=(current bounding box.center)]
\coordinate (A) at (0,0);
\coordinate (D) at (5,0.35);
\coordinate (B) at (0.12,-1.15);
\coordinate (C) at (1.6,-1.95);
\coordinate (E) at (0.4,-3.3);
\draw[thick] (A)--(D)--(C)--(B)--cycle;
\draw[dotted,thick] (B)--(E);
\foreach \p in {A,B,C,D} \draw[fill=white] (\p) circle (2.5pt);
\node[above left] at (A) {[A]};
\node[above right] at (D) {[D]};
\node[left] at (B) {[B]};
\node[below] at (C) {[C]};
\path (A)--(D) node[midway,above,sloped] {[\SourceUncertain{\(\delta\)}{3} Cygni]};
\path (D)--(C) node[midway,above,sloped] {[\SourceUncertain{\(\chi\)}{x} Herculis]};
\path (B)--(C) node[midway,above,sloped] {[\(\tau\) Cygni]};
\path (B)--(E) node[midway,above,sloped] {[\SourceUncertain{m}{\(\mu\)} Tauri]};
\node at (1.8,-3.85) {\small[Figur 4\,\footnotemark]};
\end{tikzpicture}}
\end{tabular}
\end{center}
\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Man muss in Fig. 4 den Antiapex \(P\) in das Innere des Vierecks \(ABCD\) auf der Himmelskugel legen, wenn sich möglichst wenige Sterne (11 von 71) von ihm entfernen sollen. Vgl. \textsc{Gauss}' Zeichnung, S. 451.]}\endgroup
\clearpage\SourceLeaf{429}\HistoricalHead{424}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\noindent Weniger als 11 Sterne scheinen sich von \textls[120]{keinem} Punkte der Himmelskugel zu entfernen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Das Endergebnis der auf der 3. Apexdefinition (S. 420, erste Fussnote) aufgebauten, in Anmerkung 34) zu erläuternden, graphisch-abzählenden Methode besteht darin, dass der Antiapex \(P\) innerhalb des (S. 423) durch [33] definierten, in Figur 4 veranschaulichten Vierecks auf der Himmelskugel liegt. Vgl. die Parallelstelle S. 435, \textsc{Encke}s Glosse S. 445, \textsc{Gauss}' Erwiderung S. 446 und \textsc{Gauss}' Zeichnung S. 451.]}\endgroup]. Jene sind:
\[
\text{[33\,a]}\quad\left\{\begin{array}{c}
\text{\(w\) Herculis, 33 Virginis, \(\chi\) Draconis, \(z\) Sagittae, \(b^1\) Cygni,}\\
\text{54 Piscium, \(\sigma\) Draconis, \(\beta\) Virginis, \(\varepsilon\) Eridani, \(\delta\) Eridani, \(\tau\) Ceti[\textsuperscript{35})].}
\end{array}\right.
\]
\noindent{\small [c) Siebente Apexdefinition, Methode von \textsc{Gauss-Bravais-Airy}.]}

Uebrigens ist die Methode meines \textls[120]{letzten} Briefes[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Als »Methode meines letzten Briefes« bezeichnet \textsc{Gauss} in diesem Briefe seine erste vektorielle oder Schwerpunkts-Methode von S. 420, nämlich die dort als vierte Apexdefinition bezeichnete Aufsuchung des »Schwerpunkts aller \(Q\)'s«. Vgl. Anm. 21) in Teil C am Schluss dieser Abteilung.]}\endgroup] noch grosser Vervollkommnung fähig, wodurch sie wohl am Ende die \textls[120]{ächte} und am ungezwungensten mit der Wahrscheinlichkeitsrechnung zu verknüpfende[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Über das seiner 7. Apexdefinition [34] zugrnndeliegende Minimalprinzip spricht sich \textsc{Gauss} weder hier, noch später aus; auch der Nachlass enthält darüber keinerlei Andeutungen. Vgl. hierzu Anm. 36) in Teil C am Schluss dieser Abteilung. --- Über die praktische Durchführung vgl. S. 465.]}\endgroup] sein wird. Zugleich empfiehlt sie sich dann durch ihre grosse Einfachheit. Das wesentliche wäre folgendes[\textsuperscript{36})]:

Es seien \(x\), \(y\), \(z\) die drei Coordinaten des P[un]ktes \(P\) auf der Kugelfläche (also \(xx+yy+zz=1\)); ferner seien \(a\), \(b\), \(c\) die Coordinaten eines Sterns und \(A\), \(B\), \(C\) die Coordinaten des in der Richtung der beobachteten eignen Bewegung \(90^0\) vom Sterne entfernten P[un]ktes (alle 6 auf der Kugelfläche). Man bestimme \(\xi\), \(\eta\), \(\zeta\) aus den Gleichungen[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\endgroup]
\[
\text{[34]}\qquad\left\{\begin{array}{r@{\;}c@{\;}l}
\Sigma A&=&\phantom{-}\xi.\Sigma(bb+cc)-\eta\Sigma ab-\zeta\Sigma ac\\
\Sigma B&=&-\xi\Sigma ab+\eta\Sigma(aa+cc)-\zeta\Sigma bc\\
\Sigma C&=&-\xi\Sigma ac-\eta\Sigma bc+\zeta\Sigma(aa+bb).
\end{array}\right\}\qquad\text{\small\begin{tabular}{c}[\textsc{Gauss}' siebente\\Apexdefinition]\end{tabular}}
\]
\indent Sodann hat man
\[
\text{[35]}\qquad x=\frac{\xi}{\surd(\xi\xi+\eta\eta+\zeta\zeta)},\quad y=\frac{\eta}{\surd(\xi\xi+\eta\eta+\zeta\zeta)},\quad z=\frac{\zeta}{\surd(\xi\xi+\eta\eta+\zeta\zeta)}.
\]
\noindent Wären alle Sterne, deren Anzahl \(=m\), gleichförmig auf der H[immels]kugel vertheilt, so würde
\[
\text{[36]}\qquad\qquad\Sigma ab=\Sigma ac=\Sigma bc=0
\]
\clearpage\SourceLeaf{430}\HistoricalHead{425}{R}{METHODE VON GAUSS --- BRAVAIS --- AIRY.}\HistoricalFoot{XI1.}{54}
\noindent und
\[
\mbox{[37]}\hspace{6em}\Sigma(bb+cc)=\Sigma(aa+cc)=\Sigma(aa+bb)=\tfrac{2}{3}m
\]
\noindent werden und dann der P[un]kt \(P\) so kommen, wie ihn die Methode meines letzten Briefes[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Siehe die zweite Fussnote S. 424.]}\endgroup] gibt, welche schlechtweg \(\Sigma A\), \(\Sigma B\), \(\Sigma C\) den \(x\), \(y\), \(z\) proportional setzt[\textsuperscript{37})]; allein diese Voraussetzung ist schon deswegen nicht erlaubt, weil unser Catalog die südlichen in Europa unsichtbaren Sterne nicht mit enthält, auch bei denjenigen, die \textls[120]{wenig} über unsern Horizont kommen, verhältnissmässig zu dürftig sein mag. Mein Sohn soll nach und nach zu seiner Uebung die sechs Summen \(\Sigma(bb+cc)\) etc. berechnen, u[nd] dann werde ich, da ich \(\Sigma A\), \(\Sigma B\), \(\Sigma C\) schon habe, das Resultat nochmals verbessern. Der Quotient
\[
\mbox{[38]}\hspace{8em}\frac{\surd(\xi\xi+\eta\eta+\zeta\zeta)}{m}\hspace{8em}\mbox{[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup]}
\]
\noindent\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Mit \(m\) hat \textsc{Gauss} auf S. 424 und in Formel [37] die Anzahl der Sterne bezeichnet. Dagegen soll in Formel [38] der Nenner \(m\), dem Zusammenhange nach, wohl eine andere Bedeutung haben, die \textsc{Gauss} hier nicht angibt. Auch in der von \textsc{Gauss} veranlassten und von ihm selbst vermutlich auch weiter benutzten, in der nächsten Fussnote erwähnten Abschrift seines obigen Briefs lässt \textsc{Gauss} den Nenner \(m\) in Formel [38] unverändert stehen.]}\endgroup wird dann zugleich die mittlere Geschwindigkeit der Fixsterne mit der unserer Sonne zu vergleichen dienen[\textsuperscript{38}) \begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Gauss} hat einer im Juli 1826 von ihm selbst veranlassten, S. 431, 3. Zeile v. o. erwähnten Abschrift seiner vorstehend (S. 408---425) abgedruckten vier ersten »Apexbriefe« an \textsc{Olbers} aus dem Winter 1821---22 später, und zwar frühestens im Juli 1826 bezw. im Februar 1838, noch zwei Notizen angefügt, die weiter unten (S. 431 und S. 440) an den den beiden letzteren Daten entsprechenden Stellen abgedruckt werden.]}\endgroup]. . . . . . . .

\begin{center}\textsc{Olbers} an \textsc{Gauss}. Bremen, 2. Februar 1822[\begingroup\GaussNewcommand{\thefootnote}{\textdagger)}\footnotemark\GaussNewcommand{\thefootnote}{[\textdagger)}\footnotetext{Mit diesem Brief beantwortet \textsc{Olbers} \textsc{Gauss}' 2., 3. und 4. Apexbrief, S. 416---425, vgl. die Bemerkungen in Teil C am Schluss dieser Abteilung.]}\endgroup].\end{center}
\{Sie haben mir . . . . . durch Ihre 3 letzten Briefe eine sehr grosse Freude gemacht. Ich habe sie mit ebenso viel Interesse als Belehrung gelesen, und es ist mir äusserst angenehm, Sie gewissermaassen zur Untersuchung dieser so wichtigen Materie veranlasst zu haben. Nach der letzten Modification Ihrer Methode scheint mir nichts mehr zu wünschen übrig, sowohl was die Leichtigkeit der Rechnung, als die zu erreichende Sicherheit des Resultats betrifft.
\clearpage\SourceLeaf{431}\HistoricalHead{426}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\noindent Ich hoffe, Sie werden uns \textls[120]{auf alle Fälle} diese Untersuchungen gedruckt geben, wenn auch, wie ich doch jetzt kaum glaube, auf die Preisfrage der Societät {\footnotesize[S.~405]} eine nicht unwürdige Abhandlung eingehen sollte. Sie werden diese Untersuchungen vielleicht als ein Beispiel mit Ihrer so sehnlich erwarteten neuen Darstellung der Wahrscheinlichkeitsrechnung in Verbindung bringen können.

\textsc{Herscheln} scheint doch in seiner \textls[120]{zweiten} Abhandlung über die eigene Bewegung unserer Sonne {\footnotesize[S.~449, Fussnote]} eine ähnliche Idee mit der, worauf Ihre erste Methode[\textsuperscript{39})] gegründet war, vorgeschwebt zu haben: nur misslang freilich die Ausführung. Ueberhaupt halte ich den alten H[\textsc{erschel}] für einen guten mathematischen Kopf, dem es aber gar zu sehr an aller wissenschaftlichen Ausbildung fehlte. Seine so zu sagen natürliche Mathematik leitete ihn mehrentheils richtig.

Gern würde ich Ihrem H[err]n Sohn meine Hülfe anbieten und einen Theil der zur Formirung der 6 Summen \(\Sigma(bb+cc)\) etc. nöthigen Rechnungen übernehmen, wenn ich nicht gerade jetzt anderweitig beschäftigt wäre. . . . . . .\}

\begin{center}\textsc{Gauss} an \textsc{Bessel}. Göttingen, 15. November 1822[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Zu diesem Brief von \textsc{Gauss} vgl. die Bemerkungen in Teil C am Schluss dieser Abteilung.]}\endgroup].\end{center}
Unsere Societät hatte vor drei Jahren die Bestimmung der Richtung der Bewegung unseres Sonnensystems als Preisfrage[\textsuperscript{40})] {\footnotesize[S.~405]} aufgegeben; der Termin ist abgelaufen und nichts eingegangen. Ich habe im vorigen Winter selbst Untersuchungen darüber angestellt[\textsuperscript{41})], aber nichts davon gegen Sie erwähnt[\textsuperscript{42})], weil ich es für möglich hielt, dass Sie uns mit einer Abhandlung beehren würden[\textsuperscript{43})], und Ihnen nicht vorgreifen wollte. Künftig werde ich daher diese Arbeit wieder vornehmen[\textsuperscript{44})], allein erst, wenn ich mehr Zeit habe, und dann wünsche ich auch alle beobachteten eigenen Bewegungen erst neu zu bestimmen[\textsuperscript{45})], wozu ich erst wieder in anhaltendes Beobachten kommen muss, was vor 1824 schwerlich geschehen kann. Sehr vieles findet sich freilich schon in meinen Beobachtungen von 1820, was aber grösstentheils noch nicht berechnet ist. Vielleicht unterstützen Sie mich dabei demnächst mit Ihren Beobachtungsresultaten. Bei der Behandlung habe ich einen besonderen
\clearpage\SourceLeaf{432}\HistoricalHead{427}{R}{BESSELS STANDPUNKT.}\HistoricalFoot{}{54*}
\noindent Weg[\textsuperscript{46})] genommen, und die eigene Bewegung der Sonne scheint sich doch ziemlich prononcirt zu zeigen. Für den Augenblick sind mir jedoch meine eigenen Untersuchungen und ihre, so viel ich mich erinnere, nicht ganz uninteressanten Resultate ganz fremd geworden.

\begin{center}\textsc{Bessel} an \textsc{Gauss}. Königsberg, [ohne Datum, Winter 1822/1823\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Zu diesem Brief von \textsc{Bessel} vgl. die Bemerkungen in Teil C am Schluss dieser Abteilung.]}\endgroup].\end{center}
\noindent\hspace*{\parindent}\SourceUncertain{[}{\{}. . . . . . Dass keine Antwort auf Ihre{\textbullet}Preisfrage {\small[S. 405]} eingegangen ist, wird sich verschmerzen lassen, wenn Sie dadurch veranlasst werden, selbst diesen Gegenstand zu untersuchen. Ich hatte bei der Bearbeitung der \textit{Fund}[\textit{amenta}] \textit{Astr}[\textit{onomiae}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Zitat von \textsc{Bessels} \textit{Fundamenta Astronomiae} siehe S. 411, zweite Fussnote.]}\endgroup] die Absicht, eine erschöpfendere Abhandlung über die eigenen Bewegungen auszuarbeiten, oder vielmehr eine solche zu versuchen; allein bei näherer Ansicht schien es mir, dass die \textls[120]{kleinen} Bewegungen nicht eher in die Rechnung gezogen werden dürften, als bis alle Zweifel über constante Unterschiede der verglichenen Cataloge gehoben wären; --- solche Zweifel aber hatte ich in der That und fand sie dadurch bestätigt, dass die Rectascensionen eine andere Präcession gaben als die Declinationen, wovon später ein Grund bekannt geworden ist, welchen ich damals nicht für möglich hielt, indem ich zu fest auf die Uebereinstimmung der Fundamental-Cataloge von Greenwich und Palermo baute. --- Ich glaubte daher \textls[120]{nur} die grösseren eigenen Bewegungen zu Rathe ziehen zu dürfen, indem eine Verschiedenheit von einigen Secunden bei diesen wenigstens keine \textls[120]{totale} Veränderung hervorbringt; diese aber gaben mir keine Gegend des Himmels zu erkennen, welche der Concurrenz viel günstiger wäre als die übrigen, und daher begnügte ich mich, dieses Resultat anzuzeigen. --- Es ist zwar nicht schwer, denjenigen Punkt zu finden, welcher das Maximum der Projectionen der Bewegungen auf die nach den Sternen gezogenen grössten Kreise gibt[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Bessel} schwebt anscheinend \textsc{Gauss}' 1. Apexdefinition von S. 409 vor.]}\endgroup]; --- aber ohne ihn näher aufgesucht zu haben, glaube ich, nach der Auftragung der in den \textit{Fundamentis}[\textsuperscript{**})] gegebenen Bestimmung der Pole auf einen Globus, doch nicht, dass das Maximum vom Minimum so sehr verschieden sein würde, dass die Bewegung nach \textls[120]{einer} Richtung mit grosser Wahrscheinlichkeit daraus folgte. --- Desto erfreulicher
\clearpage\SourceLeaf{433}\HistoricalHead{428}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\noindent wird es mir aber sein, wenn Ihre genaueren, und wahrscheinlich von ganz anderen Gesichtspunkten ausgehenden Untersuchungen mich eines Besseren belehren. . . . . . . .\}

\begin{center}\textsc{Olbers} an \textsc{Gauss}. Bremen, 30. Mai 1823[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Zu diesen Briefen von \textsc{Olbers} vgl. die Bemerkungen in Teil C am Schluss dieser Abteilung.]}\endgroup].\end{center}
\noindent\hspace*{\parindent}\{. . . . . Ihre Briefe {\small[S. 408---425]} . . . . über die eigene Bewegung unserer Sonne habe ich wieder hervorgesucht und noch einmal mit vielem Interesse und vieler Belehrung gelesen. Es sind in allem 4. Sie haben nur zu befehlen, \textls[120]{wann} und \textls[120]{wohin} ich sie schicken soll[\textsuperscript{47})].

Bei meinen damaligen Untersuchungen über diesen Gegenstand {\small[S. 406---416]} wurde ich veranlasst, das von \textsc{Bessel} in den \textit{Fund}[\textit{amenta Astronomiae}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Zitat von \textsc{Bessels} \textit{Fundamenta Astronomiae} siehe S. 411, zweite Fussnote.]}\endgroup] gegebene \textsc{Bradley}sche Sternverzeichnis und besonders die Vergleichung mit dem \textsc{Piazzi}schen genauer durchzugehen, und da war es mir auffallend, dass die \textls[120]{negativen} Differenzen beider Verzeichnisse in allen Punkten der Rectascension so sehr vorherrschen[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{In \textsc{Bessels} auf S. 453---454 abgedruckter Katalogvergleichung (\textsc{Piazzi-Bradley}) von 71 Sternen findet man in Spalte 4 bei \(\Delta\alpha\) bzw. \(\Delta\delta\) 43 bzw. 47 Minuszeichen und nur 28 bzw. 24 Pluszeichen. Wegen der systematischen Katalogfehler vgl. die Parallelstellen S. 427 (\textsc{Bessel}), S. 430 (\textsc{Olbers}) und S. 444 (\textsc{Gauss}).]}\endgroup]. Dies deutet doch wohl dahin, dass die von \textsc{Bessel} aus einer bestimmten Zahl der beiden Verzeichnissen gemeinschaftlichen Sterne abgeleitete Präcession doch noch wohl etwas zu klein sei. Wenn der daraus entstehende constante Fehler aller eigenen Bewegungen der Fixsterne auch keinen sehr merklichen Einfluss auf die daraus zu findende Richtung der Bewegung unserer Sonne hat, so glaube ich doch, dass sich alles am Ende noch besser in Harmonie bringen lassen würde, wenn dieser Umstand beseitigt werden könnte. . . . .\}

\begin{center}\textsc{Olbers} an \textsc{Gauss}. Bremen, 11. October 1823[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup].\end{center}
\noindent\hspace*{\parindent}\{Ich benutze die Gelegenheit, . . . . . . . . . . . Ihnen einliegend Ihre trefflichen 4 Briefe, die eigene Bewegung unserer Sonne betreffend, Ihrem Verlangen gemäss wieder zu schicken: doch unter \textls[120]{der ausdrücklichen Bedingung}, dass Sie mir dieselben alle 4 nach gemachtem Gebrauch unfehlbar wieder einhändigen. Ich habe meine Rechnungen über diesen Gegenstand
\clearpage\SourceLeaf{434}\HistoricalHead{429}{R}{ANWENDUNG AUF KOMETENBAHNEN.}
\noindent nicht weiter fortgesetzt, da sie, wenn von Ihnen das Ganze nach Ihrer vollkommneren Methode abgehandelt wird, keinen Werth behalten können. Gern möchte ich mal durch einen wirklichen Versuch praktisch sehen, \textls[120]{wie genau} sich wohl die Richtung der Bewegung unserer Sonne aus den eigenen Bewegungen der Fixsterne durch irgend eine Methode bestimmen liesse, wenn dieser Versuch nicht gar zu ausgedehnte und langweilige Rechnungen erforderte.

Wenn man nämlich voraussetzte, dass alle die 125 Cometen, deren Bahnen jetzt berechnet sind, in dem nämlichen Augenblick, z. B. den 1. Jan. 1824, \(0^{\mathrm{h}}\), durch ihre Sonnennähe gingen, und man nun für einen und denselben Zeitmoment 60 oder 80 Tage nach diesem Perihel den geocentrischen Ort und die geocentrische scheinbare stündliche Bewegung eines jeden dieser Cometen berechnete, so würde man alsdann sehen können, wie genau sich wieder die Richtung der Bewegung unserer Erde, die man während einer Stunde ohne Bedenken als geradlinig ansehen kann, aus einer bestimmten Zahl oder allen 125 dieser stündlichen Bewegungen wieder herausbringen liesse. Der Fall wäre wenigstens, wie mich dünkt, dem, worin wir uns in Ansehung unserer Sonne in Bezug auf die Fixsterne befinden, völlig analog, nur dass bei letztern auch die gewiss sehr häufigen Fehler und Unzuverlässigkeiten in den angegebenen eigenen Bewegungen in Betrachtung kommen. . . . . . .\}

\begin{center}\textsc{Gauss} an \textsc{Olbers}. Göttingen, 2. November 1823.\end{center}
\noindent\hspace*{\parindent}. . . . . . . . Ferner habe ich Ihnen für die gütige Communication der Briefe über die eigne Bewegung der Fixsterne zu danken: ich werde sie Ihnen, wenn Sie einen Werth darauf legen, demnächst[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Erst im Juli 1826 kam \textsc{Gauss}, durch ein Erinnerungsschreiben von \textsc{Olbers} (S. 430) gemahnt, dazu, seine vier ersten Apexbriefe (S. 408—425) abschreiben zü lassen und die Originalbriefe wieder an \textsc{Olbers} zurückzuschicken, vgl. S. 431, 1. Fussnote.]}\endgroup] wieder zustellen. Sinnreich und treffend ist Ihre Parallele mit den geocentrischen Cometenbewegungen, und es würde immer interessant sein, das was die Wahrscheinlichkeitsrechnung a priori lehrt, faktisch daran nachzuweisen. . . . . . . .
\clearpage\SourceLeaf{435}\HistoricalHead{430}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\begin{center}\textsc{Gauss} an \textsc{Bessel}. Göttingen, 5. November 1823[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Zu dem Briefwechsel von 1823 und 1826 vgl. die Bemerkungen in Teil C am Schluss dieser Abteilung.]}\endgroup].\end{center}
\noindent\hspace*{\parindent}. . . . . . . . . . . Ich habe die Absicht, sobald Musse und Geistesheiterkeit es erlauben, meine Untersuchungen über die eigene Bewegung unseres Sonnensystems weiter auszubilden. Bei der Anwendung möchte ich aber \textsc{Piazzis} Katalog lieber ausschliessen[\textsuperscript{48}]), theils weil die Vergleichung neuer Beobachtungen mit \textsc{Bradley} schon an sich mehr Schärfe gibt, theils weil \textsc{Piazzis} Beobachtungen schon deswegen nicht ganz befriedigend sind, da das Jahr der einzelnen Bestimmungen unbekannt ist {\small[Parallelstelle S. 435, Z. 6 v. u.]}. Ich möchte, soweit es die Umstände erlauben, alle Sterne, deren jährliche eigene Bewegung über \(0\overset{\prime\prime}{,}5\) beträgt, (etwa 71 Stück) selbst neu beobachten[\textsuperscript{49})], werde es aber mit Dank anerkennen, wenn Sie mir gelegentlich, was Sie selbst in dieser Beziehung bestimmt haben, in den Resultaten mittheilen wollten. . . . . . .

\begin{center}\textsc{Olbers} an \textsc{Gauss}. Bremen, 12. Juni 1826[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup].\end{center}
\{. . . . . . . . Darf ich Sie wohl erinnern, lieber \textsc{Gauss}, mir gelegentlich, \textls[120]{wenn Sie sie nämlich nicht mehr brauchen}, Ihre beiden Briefe über die eigene Bewegung unserer Sonne wieder zu schicken[\textsuperscript{47})]? Da jetzt nach \textsc{Bessels} Untersuchungen die Präcession grösser angenommen werden muss, so hat dies auf die Resultate unserer[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Olbers}' Rechnungs-Resultate sind auf Seite 413 und Seite 415 unter [10], [14], [21] und [26] angegeben.]}\endgroup] Rechnungen keinen unbedeutenden Einfluss, da sich nun die Grösse und Richtung der eigenen Bewegung der Fixsterne sehr merklich ändert. . . . . . . . . .\}

\begin{center}\textsc{Gauss} an \textsc{Olbers}. Göttingen, 14. Juli 1826[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup].\end{center}
Lange . . . . habe ich vergeblich nach den Briefen gesucht, auf die Ihre freundschaftliche Güte einen solchen Werth legt, dass Sie solche zurückverlangen[\textsuperscript{47})]. Ich wusste, dass sie von mir wohl aufgehoben waren, ja ich erinnerte mich, sie noch vor nicht gar langer Zeit gesehen zu haben, aber nirgends konnte ich sie finden. Endlich habe ich sie nebst einigen andern auf die eignen
\clearpage\SourceLeaf{436}\HistoricalHead{431}{R}{FORMEL FÜR DIE ANZAHL DER »UNGÜNSTIGEN« STERNE.}
\noindent Bewegungen der Sterne Bezug habenden Papieren in \textsc{Bessels} \textit{Bradley} vor ein paar Tagen aufgefunden; ich habe geeilt, da die Sachen mir selbst wieder fremd geworden waren, das Erheblichste abschreiben zu lassen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Wie G. in seinem Briefe an \textsc{Olbers} vom 14. Juli 1826 erwähnt (S. 431 Z. 3 v. o.), hat er sich aus seinen vier ersten »Apexbriefen« an \textsc{Olbers} vom 18. Dezember 1821 und 15., 22. und 29. Januar 1822, die er sich im Jahre 1823 zurückerbeten hatte, alle die Apexberechnung betreffenden, S. 408 bis S. 425 abgedruckten Stellen im Juli 1826 vor der Rückgabe dieser Briefe an \textsc{Olbers} abschreiben lassen. Diese Abschrift hat sich in \textsc{Gauss}' Nachlass vorgefunden und trägt von \textsc{Gauss}' Hand zwei nachträgliche, in den Originalbriefen nicht vorkommende Notizen. Diese Notizen, die nicht datiert sind, kommen, weil sie frühestens im Juli 1826 bezw. im Februar 1838 geschrieben sein können, erst hier bzw. auf S. 440 zum Abdruck.]\par [Die erste, oben (S. 431—432) abgedruckte Notiz ist eine von \textsc{Gauss} zu den Worten »eine ganz andere Formel genommen werden« seines Briefs vom 15. Januar 1822 (S. 419, Zeile 3 v. o.) unter dessen Abschrift gesetzte Fussnote.]}\endgroup] und war schon im Begriff, sie mit der Post an Sie abzuschicken, als Hr.~\textsc{Kraut} zu mir kam und sich erbot mitzunehmen, was ich etwa an Sie schicken wollte. So übergebe ich demselben also diese Briefe und zugleich Ihre mir gütigst geliehenen Exemplare von \textsc{Krayenhof}[\textsc{f}]\textsc{s} \textit{Précis}[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{C. R. T. v. \textsc{Krayenhoff}, \textit{Précis historique des opérations géodésiques et astronomiques faites en Hollande,} la Haye 1815.]}\endgroup] u[nd] \textsc{Müllers} Karte mit verbindlichstem Danke. . . . . . . . .

\bigskip
\begin{center}\rule{.85\textwidth}{.4pt}\end{center}
\begin{center}\begin{minipage}{.82\textwidth}\small\noindent [Eine nachträgliche, vielleicht 1826 verfasste handschriftliche Notiz ohne Datum zu dem am 15. Januar 1822 an \textsc{Olbers} gesandten Briefe, betreffend eine Formel [39] bezw. [47] für die \textit{Anzahl der »ungünstigen«} (d. h. dem Apex sich nähernden) \textit{Sterne} im Falle \textit{überwiegender} Pekuliargeschwindigkeit der Sonne\,\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup.]\end{minipage}\end{center}
\begin{center}\rule{.85\textwidth}{.4pt}\end{center}

Diese Formel ist

\medskip
\noindent\hspace*{1.5em}[39]\hfill$\dfrac{1}{2}-\dfrac{1}{4}\cdot\cos\varphi-\dfrac{\varphi}{\mathbf{2}.\sin\varphi}$,\hfill\begin{tabular}[c]{@{}l@{}}\small[berichtigt durch\\\small[47], S. 437\,\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\endgroup]\end{tabular}\begingroup\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Eine Parallelstelle in \textsc{Gauss}' Brief an \textsc{Argelander} vom 16. Februar 1838 (S. 437, Formel [47]) gibt folgende Aufschlüsse: In [39] ist der Nenner des letzten Gliedes in \(\mathbf{4}\sin\varphi\) zu berichtigen; durch Formel [39] bezw. [47] stellt \textsc{Gauss} die prozentuale \textit{Anzahl der »ungünstigen«} (d. h. dem Apex sich nähernden) \textit{Sterne} (Fig. 1, S. 409), also die \textit{Wahrscheinlichkeit retrograder Bewegungen} dar für den \SourceUncertain{I}{1}dealfall, dass alle Sterne \textit{gleichförmig} über die Himmelskugel verbreitet sind und eine Pekuliargeschwindigkeit von \textit{gleichem} linearen Betrage \(a=\sin\varphi\) und zufälliger Richtung im Raume haben, die Pekuliargeschwindigkeit der Sonne gleich Eins gesetzt. \textit{Voraussetzung:} \(a\leqq 1\). Eine \textit{Herleitung} der \textsc{Gauss}schen Formel [39] bezw. [47] siehe in der zu S. 419 gehörigen Anm. 15) in Teil C am Schluss dieser Abteilung; bei ihr tritt als Zwischenresultat auch \textsc{Gauss}' umstehende Formel [41] auf.]}\endgroup
\clearpage\SourceLeaf{437}\HistoricalHead{432}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\noindent wenn

\noindent\hspace*{2em}[40]\hfill\(a=\sin\varphi.\)\hfill\hspace*{4em}\null

Ist \(A\) der Abstand des Punkts {\small [Apex]} vom Stern, so ist

\noindent\hspace*{2em}[41]\hfill\(\left\{\begin{array}{ll}n\cdot\left(\dfrac{1}{2}-\dfrac{\sin A}{2a}\right) & \text{die Anzahl solcher sich {\small [dem Apex]} nähernder,}\\[2ex] n\cdot\left(\dfrac{1}{2}+\dfrac{\sin A}{2a}\right) & \text{sich entfernender Sterne.}\end{array}\right.\)\hfill\null

{\small [Es folgt dann in \textsc{Gauss}' Handschrift unter Formel [41] noch in roter Tinte der Vermerk :]\par}
\begin{center}S. die Anmerkung am Schluss.\end{center}
{\small [Die Anmerkung, auf die \textsc{Gauss} hier verweist, hat er an den Schluss der Abschrift des Briefes vom 29. Januar 1822 gesetzt, da vorher kein Platz mehr in der Abschrift war; sie ist --- wie aus der Erwähnung der \textsc{Argelander}schen Schrift vom Jahre 1837 hervorgeht --- erst nach deren Erscheinen und Empfang (Februar 1838, laut S. 433) abgefasst und wird dementsprechend erst an späterer Stelle --- S. 440 --- abgedruckt.]\par}
\begin{center}\rule{4.5cm}{0.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{438}\HistoricalHead{433}{R}{BERICHT AN ARGELANDER.}\HistoricalFoot{XI1.}{55}
\begin{center}\large [III) STÜCKE AUS VERÖFFENTLICHUNGEN, BRIEFEN UND NOTIZEN AUS DEN JAHREN 1838 BIS 1850 (S. 433—450).]\end{center}

\begin{center}\textsc{Gauss} an \textsc{Argelander}. \quad Göttingen, 16. Februar 1838[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Da das Original dieses Briefes nicht mehr vorhanden ist, ist hier der in den \textit{Astronomischen Nachrichten}, Bd. 183, No. 4380, Dezember 1909, Seite 185—188 veröffentlichte Brieftext \textls[120]{ohne Vergleichung mit dem Originalbrief} abgedruckt. Vgl. die Bemerkungen in Teil C am Schluss dieser Abteilung.]}\endgroup].\end{center}

Für das Geschenk, welches Sie mir mit Ihrer Schrift über die Bewegung des Sonnensystems[\textsuperscript{50})\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Fr. Argelander}, \textit{Über die eigene Bewegung des Sonnensystems, hergeleitet aus den eigenen Bewegungen der Sterne} (lu le 3 février 1837), Mémoires présentés à l'Académie des Sciences de St. Pétersbourg par divers savants, Petersburg 1837, S. 561—605. Berichtigungen zu dieser Arbeit siehe Anm. 50) in Teil C am Schluss dieser Abteilung; \textsc{Argelanders} Apexdefinition siehe S. 417 unten; sein Resultat S. 450; seinen Nachtrag in den \textit{Astr. Nachr.}, S. 437, 3. Fussnote; \textsc{Gauss}' abfällige Kritik S. 441.]}\endgroup] gemacht haben, und für Ihren gütigen Brief habe ich Ihnen meinen verbindlichsten Dank abzustatten. Jene habe ich mit grossem Vergnügen gelesen: ich glaube nicht, dass Sie einen einzigen Leser haben, der an dem Gegenstande ein lebhafteres Interesse nimmt, als ich. Ich glaube Ihnen mein Interesse nicht besser beweisen zu können, als wenn ich einiges von meinen eigenen frühern Versuchen über dieselbe Frage beifüge.

Sie wissen, dass 1819 (auf meine Veranlassung) dieselbe Untersuchung von der hiesigen Societät d[er] W[issenschaften] als Preisfrage {\footnotesize [S. 405]} aufgegeben war[\textsuperscript{51})]. Der Termin war Michaelis 1822. Zum Theil in der Absicht, mich im Voraus auf diesem Gebiete zu orientiren, um etwa einlaufende Concurrenzschriften gründlich beurtheilen zu können, zum Theil durch eine andere äussere Veranlassung[\textsuperscript{52})], beschäftigte ich mich im Anfang dieses Jahres 1822 selbst mit Rechnungen darüber, nach den Daten, die damals zu Gebote standen; ich kam auf eine nicht unbeträchtliche Anzahl \textls[120]{verschiedener} Methoden, nach denen das Problem sich behandeln liess, und habe in Beziehung auf mehrere die Rechnung wenigstens provisorisch ausgeführt[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Von \textsc{Gauss}' Ergebnissen für den Apex sind aus dem Januar 1822 die folgenden bekannt; sie be-}\endgroup]. Vieles von [den] meinigen damaligen
\clearpage\SourceLeaf{439}\HistoricalHead{434}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\noindent ruhen alle auf den 71 \textsc{Bessel}schen Sternen (S. 453---454) und gelten im Äquinox 1777,5:\par\smallskip\noindent{\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{c|c|c|c|c|c}\hline\hline
Methode & Sterne & Rekt. & Dekl. & Belegstelle & Ungünstig\\\hline\hline
\(\left.\begin{tabular}{@{}c@{}}Hauptträgheitsachsen-Methode\\(\textsc{Kobold-Harzer})\end{tabular}\right\}\) & \(\left\{\begin{tabular}{@{}c@{}}70\\49\end{tabular}\right.\) & \begin{tabular}{@{}c@{}}\(259^0\,40'\)\\\(261^0\,22'\)\end{tabular} & \begin{tabular}{@{}c@{}}\(-\,3^0\,49'\)\\\(-\,1^0\,24'\)\end{tabular} & \begin{tabular}{@{}c@{}}[27], S. 418\\Anm. 13), in Teil C\end{tabular} & \begin{tabular}{@{}l@{}}23 von 71\\?\end{tabular}\\
Schwerpunkt der \(Q\) & 71 & \(266^0\,18'\) & \(+\,34^0\,48'\) & [30], S. 421 & 13 von 71\\
Hauptträgheitsachsen-Methode & 59 & ? & ? & Anm. 13), in Teil C & ?\\
Zeichnung S. 451 & 71 & \multicolumn{2}{c|}{\(\left\{\begin{tabular}{@{}c|c@{}}\multicolumn{2}{c}{Viereck bei}\\\(259^0\,10'\) & \(+\,30^0\,50'\)\end{tabular}\right\}\)} & \(\left\{\begin{tabular}{@{}c@{}}[33], S. 423\\und [42], S. 435\end{tabular}\right\}\) & \textit{11} von 71\\
\multicolumn{6}{c}{Hierzu tritt im April 1838 als Endergebnis aus \textsc{Argelanders} 390 Åboer Sternen (Äquinox 1792,5)}\\
\textsc{Bravais-Airy} & 390 & \(\mathit{261}^0\,\mathit{51}'\) & \(+\,\mathit{27}^0\;\;\mathit{6}'\) & [63], S. 444 & 77 von 390]
\end{tabular}}}\endgroup
\noindent Untersuchungen habe ich, gewissermaassen unmittelbar wie sie entstanden, dem Dr. \textsc{Olbers} in Briefen {\small[S. 408---425]} mitgetheilt: allein leider sind meine meisten Papiere darüber entweder nicht aufbewahrt, oder wenigstens jetzt nicht aufzufinden. Ich wurde bald durch andere Geschäfte genöthigt, diese Untersuchungen abzubrechen, die ich ohnehin damals nur wie provisorische[\textsuperscript{53})] betrachtete, und mein Vorsatz blieb, später erst selbst alle Sterne von stärkern eigenen Bewegungen neu zu beobachten, also eine ähnliche Arbeit auszuführen, wie Sie in Helsingfors ausgeführt haben. Aber freilich habe ich im Drange anderer Arbeiten keine Musse finden können, u[nd] Ihre Beobachtungen machen sie auch jetzt überflüssig. Aber gewiss würde ich diese Ihre Beob[achtungen] sobald thunlich selbst zu dem in Rede stehenden Zwecke bearbeitet haben, wenn Sie nicht zuvorgekommen wären.

Aus den wenigen Notizen, die mir von meinen frühern Rechnungen jetzt zur Hand sind, will ich wenigstens eine anführen, wobei die kunstloseste Methode[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Gauss} schildert nun \textsc{Argelander} seine aus dem 3. und 4. Apexbrief (S. 422 und S. 423) bekannte graphisch-abzählende Methode.]}\endgroup] von allen zu Grunde liegt und die zugleich die höchste Anschaulichkeit hat.

Wenn die Sonne auf den Punkt \(Q\) der Himmelskugel zu rückt, so müssen (obgleich bei jedem einzelnen Sterne das zusammengesetzte Resultat dieser Bewegung und seiner wirklichen Bewegung allemahl eine scheinbare Bewegung in jedem Sinn zulässt) doch bei einer grossen Anzahl die Sterne überwiegen, die von dem Punkt \(Q\) sich (scheinbar) entfernen, und derjenige Punkt hat die meisten Ansprüche für \(Q\) zu gelten, von dem sich die grösste Zahl entfernt[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Hier, sowie S. 435, Zeile 14 v. o., fasst \textsc{Gauss} seine dritte Definition des Antiapex (Mindestzahl ungünstiger Sterne) noch schärfer, als in seinem 3. Apexbrief an \textsc{Olbers} (S. 420, erste Fussnote).]}\endgroup].
\clearpage\SourceLeaf{440}\HistoricalHead{435}{R}{RÜCKSCHAU AUF DIE ERGEBNISSE DES JAHRES 1822.}\HistoricalFoot{}{55*}
Ist \(S\) der Platz eines Sterns, und \(SS'\) ein Element seiner scheinbaren Bewegung, so schneidet offenbar derjenige grösste Kreis durch \(S\), der gegen \(SS'\) normal ist, die Kugelfläche in zwei Hälften, wo die eine die Punkte enthält, von denen sich \(S\) entfernt, die andere diejenigen, denen \(S\) sich nähert. Zieht man diese grössten Kreise für alle in Frage kommenden (71[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die kleine Rangliste dieser 71 \textsc{Bessel}schen Sterne siehe Seite 453—454.]}\endgroup] bei meiner Arbeit) Sterne, so wird dadurch die ganze Kugelfläche in eine ungeheuer grosse Anzahl von Figuren (Dreiecke und andere Polygone) getheilt; innerhalb jeder Figur sind alle Punkte insofern gleichgültig, als die Anzahl der Sterne, die sich von ihnen entfernen (ich nenne sie \textls[120]{günstige} Sterne), dieselbe ist. Es ist nun freilich unmöglich, diese Figurirung für die \textls[120]{ganze} Kugelfläche auszuführen, aber für ein mässiges Stück geht es sehr leicht an. Ich habe damals eine solche Zeichnung {\small[S. 451—452]} für die Gegend gemacht, wohin das Resultat[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Nämlich das Resultat der Schwerpunktsmethode [30], S. 421: Rekt. \(266^0\,18'\), Dekl. \(+\,34^0\,48'\).]}\endgroup] einer meiner anderen Methoden den Punkt \(Q\) {\small[Apex]} versetzt hatte, und hier liess sich nun leicht diejenige Figur herausfinden, für welche die kleinste Zahl ungünstiger Sterne[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Siehe die letzte Fussnote S. 434.]}\endgroup] gilt. Es ist dies das Viereck, dessen Ecken durch folgende Zahlen bestimmt werden[\textsuperscript{54})\begingroup\GaussNewcommand{\thefootnote}{\textdagger)}\footnotemark\GaussNewcommand{\thefootnote}{[\textdagger)}\footnotetext{Das in [42] angegebene Viereck gilt für den Apex, liegt daher dem in Figur 4, S. 423 dargestellten, für den Antiapex giltigen Viereck auf der Himmelskugel diametral gegenüber.]}\endgroup]
\[
[42]\quad\left\{\begin{array}{l@{\quad}r@{\,}r@{\;}r@{\qquad}r@{\,}r@{\;}r@{\qquad}l}
{[}\mathrm{A}'{]} & \alpha= & 258^0 & 40' & \delta= & 30^0 & 40' & \text{eigentlich Position}\\
{[}\mathrm{B}'{]} & & 258\phantom{^0} & 42\phantom{'} & & 30\phantom{^0} & 57\phantom{'} & \text{für }1777\tfrac{1}{2}\\
{[}\mathrm{C}'{]} & & 259\phantom{^0} & 13\phantom{'} & & 31\phantom{^0} & 9\phantom{'} & \text{also für 1800 die Rectascension}\\
{[}\mathrm{D}'{]} & & 260\phantom{^0} & 4\phantom{'} & & 30\phantom{^0} & 32\phantom{'} & \text{etwa \(13'\) grösser.}
\end{array}\right.
\]
Sie werden mit Vergnügen bemerken, wie nahe diese Bestimmung aus 71 Sternen (und eigentlich unsichern Datis, weil man nicht weiss, für welches Jahr \textsc{Piazzis} Positionen gelten {\small[Parallelstelle S. 430, Z. 8 v. o.]}) der Ihrigen {\small[\(260^0\,50\overset{\prime}{,}8+31^0\,17\overset{\prime}{,}3\) (1800,0), S. 450]} aus 390 kommt und dass der Unterschied weit unterhalb der von Ihnen angesetzten Grenzen der Unsicherheit fällt; für jenes Polygon sind 11 Sterne ungünstig und 60 günstig, erstere sind[\textsuperscript{55})\begingroup\GaussNewcommand{\thefootnote}{\textdagger\textdagger)}\footnotemark\GaussNewcommand{\thefootnote}{[\textdagger\textdagger)}\footnotetext{In der kleinen Rangliste der von \textsc{Gauss} im Jahre 1822 benutzten 71 \textsc{Bessel}schen Sterne (S. 453—454)}\endgroup]
\[
[43]\qquad\left\{\begin{array}{l}
\phantom{54\ }\text{\(w\) Herculis, 33 Virginis, \(\chi\) Draconis, \(z\) Sagittae, \(b^1\) Cygni,}\\
\text{54 Piscium, \(\sigma\) Draconis, \(\beta\) Virginis, \(\varepsilon\) Eridani, \(\delta\) Eridani, \(\tau\) Ceti.}
\end{array}\right.
\]
\clearpage\SourceLeaf{441}\HistoricalHead{436}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{treten die in [43] angeführten elf ungünstigen Sterne unter den Rangnummern 20, 52, 51, 53, 67 sowie 59, 6, 30, 19, 25 und 5 auf und sind in der 7. Spalte durch ein U gekennzeichnet. Vgl. die Parallelstelle [33 a], S. 424 sowie die letzte Fussnote S. 454.]}\endgroup In der Umgebung kommen vor Polygone mit 12, 13, 14, 15 bis 16 ungünstigen Sternen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. \textsc{Gauss}' Zeichnung, S. 451---452.]}\endgroup], u[nd] ich glaube nicht, dass irgendwo ein zweites mit 11, noch weniger mit 10 etc. existirt.

Dieses Resultat ist eines von denen, die ich damals {\footnotesize[S. 423---424]} \textsc{Olbers} mitgetheilt hatte[\textsuperscript{56})].

Diese 71 Sterne sind übrigens nicht ganz identisch mit den 71 Ihrer 1. und 2. Classe, denn \(b^1\) Cygni gehört bei Ihnen zur dritten; welcher andere unter jenen nicht enthaltenen dafür unter Ihre 71 gekommen ist, oder ob vielleicht noch mehrere sich umtauschen, habe ich, da das Zusammensuchen ziemlich zeitraubend ist, noch nicht ermittelt. Unter \textls[120]{Ihren} 71 Sternen sind übrigens 12 mit Winkeln über 90 Grad angesetzt (für \(\psi'-\psi\)), was dasselbe bedeutet, als wenn ich sie ungünstig gegen den Platz Ihres \(Q\) nenne. Es würden 13 sein, wenn ich \(b^1\) Cygni mit dazuzähle. Die 2, die ich da weniger habe, sind \(\chi\) Herculis und \(\eta\) Serpentis. Bei \(\chi\) Herculis liegt die Ursache in der kleinen Verschiedenheit der Daten und unserer beiderseitigen Resultate für {\footnotesize[den Apex]} \(Q\). Bei \(\eta\) Serpentis hingegen, wie ich beim Nachrechnen gefunden habe, in einem Rechnungsfehler Ihres Tableaus. Sie setzen (Ihre No. 424) {\footnotesize[den Positionswinkel der Eigenbewegung]} \(\psi=317^0\,52'\), während der richtige Werth \(222^0\,8'\) ist {\footnotesize[S. 460]}, also \(\psi'-\psi\) nicht \(-155^0\,14'\), sondern \(-59^0\,30'\).

Ich will noch bemerken, dass es naturgemässer wäre, nicht die Anzahl der ungünstigen Sterne, sondern
\begingroup\GaussNewcommand{\thefootnote}{**)}
\begin{center}\makebox[\linewidth]{\hspace*{2em}[44]\hfill\(\Sigma\sin^2\chi\)\hfill{\footnotesize[s. Apexdefinition \footnotemark]}}\end{center}
\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Formel [44] ist \textsc{Gauss}' achte (letzte) Apexdefinition; vgl. die auf S. 417 gegebene Zusammenstellung.]}\endgroup
\noindent für die ungünstigen Sterne zu einem Minimum zu machen[\textsuperscript{57})], wodurch deren ungleichem Gewicht nach Maassgabe der Entfernung {\footnotesize[Apexdistanz\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Gauss} bezeichnet oben mit \(\chi\) (und S. 432 mit \(\varDelta\)) die Apexdistanz, S. 417 dagegen mit \(\chi_0\) (und S. 438 mit \(\vartheta\)) die Antiapexdistanz eines Sterns \(S\). In allen späteren Zahlenrechnungen von \textsc{Gauss}, z. B. auch S. 462---465, bedeutet \(\vartheta\) dagegen laut [67 a], S. 456 die Apexdistanz des Sterns.]}\endgroup]}
\begin{center}\makebox[\linewidth]{\hspace*{2em}[45]\hfill\(\chi=QS\)\hfill\hspace*{6em}}\end{center}
\clearpage\SourceLeaf{442}\HistoricalHead{437}{R}{FORMEL FÜR DIE ANZAHL DER »UNGÜNSTIGEN« STERNE.}
\noindent sein Recht widerführe. Ich hatte diese Rechnung[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die von \textsc{Gauss} hier erwähnte, auf seiner 8. Apexdefinition [44] sich aufbauende, als unvollendet abgebrochen bezeichnete Rechnung konnte im Nachlass nicht aufgefunden werden.]}\endgroup] damals angefangen, aber noch nicht vollendet, als ich die Arbeit abbrechen musste. Es könnte so wohl sein, dass der Punkt {\small[Apex]} \(Q\) nach diesem Princip in ein anderes Polygon fiele, wenn z. B. zwei vorher günstige Sterne mit kleinem \(\chi\) ungünstig, und dagegen ein vorher ungünstiger mit grossem \(\chi\) (rectius mit grossem \(\sin\chi\)) günstig würde.

In Ihrer ganzen Zahl 390 finde ich übrigens, wenn ich recht gezählt habe und unter Berichtigung des Rechenfehlers bei \(\eta\) Serpentis, 70 ungünstige, 320 günstige Sterne[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Nach einer (vermutlich) späteren Rechnung von \textsc{Gauss} (S. 439 links) sind von den 390 Sternen 72 für \textsc{Argelanders} Antiapex (\(80^0\,50\overset{\prime}{,}8\)—\(31^0\,17\overset{\prime}{,}3\) (1800,0)) ungünstig und 318 günstig.]}\endgroup\ \textsuperscript{58})].

Hätten übrigens alle Sterne gleiche absolute Geschwindigkeit im Raum \(=a\), die der \(\odot=1\) gesetzt, und wären alle beob[achteten] Sterne gleichförmig über die Himmelskugel verbreitet, so würden nach einer theoretischen, damals schon von mir ausgeführten Untersuchung[\textsuperscript{59})] unter einer grossen Zahl (\(n\)) Sterne

\medskip
\noindent\hspace*{\parindent}[46]\hfill\(\displaystyle\frac{1}{2}\cdot n-\frac{\pi}{8.a}\cdot n\)\hfill{\small[Parallelstelle S. 419, Zeile 2 v. o.]}
\medskip

\noindent ungünstige sein, insofern \(a>1\); für \(a<1\) gilt aber eine ganz andere Formel, nämlich \(a=\sin\varphi\) gesetzt {\small[vgl. die Parallelstelle [39], S. 431]}

\medskip
\noindent\hspace*{\parindent}[47]\hfill\(\displaystyle\left(\frac{1}{2}-\frac{1}{4}\cdot\cos\varphi-\frac{\varphi}{4.\sin\varphi}\right)\cdot n.\)\hfill\hspace*{8em}
\medskip

Sowohl aus Ihrem als aus meinem Resultate darf man daher schliessen, dass die Geschwindigkeit unserer Sonne nicht zu den grössern gehört, sondern noch etwas unter den Mittelwerth fällt. {\small[Parallelstellen S. 418, Zeile 6 v. u. und S. 442, Zeile 8 v. o.]}[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Gauss} fügt dann noch hinzu, wie H. \textsc{Kobold} in den \textit{Astronomischen Nachrichten} Bd. 183, No. 4380, Dez. 1909, Seite 188 erwähnt, dass er die Kürze der die zugrunde liegenden Daten der \textsc{Argelander}schen Arbeit (S. 433, 2. Fussnote) betreffenden Angaben bedaure, und äussert den Wunsch nach einer Vervollständigung derselben, der durch \textsc{Argelander} in seinem in den \textit{Astronomischen Nachrichten} Bd. 16 (1838—1839), No. 363—364, Seite 43—56 veröffentlichten Nachtrag erfüllt wurde.]}\endgroup]
\clearpage\SourceLeaf{443}\HistoricalHead{438}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\noindent\rule{\textwidth}{0.4pt}
\begin{center}\small [Erste handschriftliche Notiz\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup, vermutlich aus dem Februar 1838; sie betrifft \textsc{Gauss}' »\textls[120]{Sechste Apexdefinition}« vom 29. Januar 1822. vgl. S. 423, Formel [32], sowie die Fussnote auf S. 417, Z. 9 v. u.**).]\end{center}
\noindent\rule{\textwidth}{0.4pt}

\medskip
\noindent\begin{minipage}[c]{0.3\textwidth}
\centering
\GaussFigure{o-052}{

\end{array}
\]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Zu dieser ersten Notiz von \textsc{Gauss} vgl. Anmerkung 60) in Teil C am Schluss dieser Abteilung.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Zur Abfassungszeit seiner vier ersten Apexbriefe hatte \textsc{Gauss}, wie aus S. 409 und S. 417 ersichtlich ist, \textit{andere Bezeichnungen} angewandt, als hier in Figur 5, und zwar hatte er damals\par\hangindent=4em\noindent\hspace*{2em}den Apex mit $S$ (S. 447 hingegen mit $P$),\par\hangindent=4em\noindent\hspace*{2em}den Antiapex mit $\boldsymbol{P}$ statt $\boldsymbol{R}$,\par\hangindent=4em\noindent\hspace*{2em}die Antiapexdistanz eines Sterns $S$ mit $\chi_0$ statt $\vartheta$ (S. 436, 3. Fussnote),\par\hangindent=4em\noindent\hspace*{2em}den Positionswinkelunterschied der parallaktischen und der beobachteten Bewegung eines Sterns mit $\Delta\psi'$ statt $\psi$ (in allen späteren Rechenmanuskripten \{[67\,a], S. 456\} aber mit $\omega$ oder $\psi-\psi^0$),\par\hangindent=4em\noindent\hspace*{2em}und die Anzahl der (im Sinne der Figur 1, S. 409) »ungünstigen« Sterne mit $n$ statt $\beta$ bezeichnet.\par\hangindent=4em\noindent\hspace*{2em}Der Punkt $\boldsymbol{P}$ der Figur 5 hiess früher, bei Aufstellung der »Schwerpunktmethode« (S. 419--420) $Q$, während der Punkt $Q$ der Figur 5 den S. 420 und S. 453--454 erwähnten »\textsc{Bessel}schen Pol« des Sterns $S$ bedeutet. Laut [67\,a], S. 456 haben $\vartheta$ und $\psi$ im späteren Nachlass andere Bedeutung.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[***)}\footnotetext{In [51] und [52] hat man sich zum 2. und 3. Gliede der rechten Seite Summenzeichen hinzuzudenken.]}\endgroup
\clearpage\SourceLeaf{444}\HistoricalHead{439}{R}{ANDEUTUNG NEUER PLÄNE?}
\begin{center}\rule{.88\linewidth}{.4pt}\end{center}
{\leftskip=2.5em\rightskip=2.5em\noindent [Zweite handschriftliche Notiz\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup, vermutlich aus dem Februar 1838; sie betrifft die \textls[120]{Abweichungen} ($\omega=\psi-\psi'$) \textls[120]{der beobachteten Eigenbewegungen} Positionswinkel $\psi'$) der 390 von \textsc{Argelander} zur Apexberechnung verwandten Sterne \textls[120]{von deren parallaktischen}, d.\,h. auf den \textsc{Argelander}schen Antiapex\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup{} gerichteten \textls[120]{Bewegungen} (Positionswinkel $\psi$).]\par}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Zu dieser zweiten Notiz von \textsc{Gauss} vgl. Anmerkung 61) in Teil C am Schluss dieser Abteilung.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Argelanders} Antiapex liegt bei $80^0\,50\overset{\prime}{,}8$ Rekt., $-31^0\,17\overset{\prime}{,}3$ Dekl. (1800,0); vgl. die 1. Fussnote S.~450; Zitat siehe S.~433, zweite Fussnote. Von den 390 Åboer Sternen sind, nach \textsc{Gauss}, nur obige 71 bzw. 72 Sterne für \textsc{Argelanders} Antiapex ($80^0\,50\overset{\prime}{,}8-31^0\,17\overset{\prime}{,}3$ (1800,0)) ungünstig, aber 77 oder 78 Sterne für \textsc{Gauss}' Antiapex ($81^0\,51'-27^0\,6'$ (1792,5), S.~471) ungünstig. Die letzteren 77 Sterne sind in Spalte 9 der Grossen Rangliste, S.~462—465 durch ein u gekennzeichnet.]}\endgroup
\begin{center}\rule{.88\linewidth}{.4pt}\end{center}

\noindent\rule{\linewidth}{.4pt}

\noindent\begin{minipage}[t]{.47\linewidth}
\begin{center}
{\large\textsc{Argelanders} Endresultat}\\
{\small[ist]} {\large ungünstig} {\small[d.\,h. $|\omega|>90^0$]} {\large bei}\\
{\small[folgenden]} {\large 71} {\small[72\,***)]} {\large Sternen [:]}\\\relax
[Nummern im Åboer Katalog, S.~458—461:]
\end{center}
\begin{center}
}
\end{center}
\end{minipage}
\begingroup\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Den Stern Åbo 459 ($=$ \textit{b}$^1$ Cygni $=$ \textit{No. 83}, S.~462, vgl. S.~436, Z.~13 v.~o.) hat \textsc{Gauss} hier anscheinend erst übersehen und nicht mitgezählt, später aber nachgetragen.]}\endgroup
\clearpage\SourceLeaf{445}\HistoricalHead{440}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\begin{center}\small\rule{.72\textwidth}{.4pt}\\[2pt]
{[}Dritte handschriftliche Notiz\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Obige Notiz nebst den \textls[120]{beistehenden Figuren} 6 und 7 hat \textsc{Gauss}, wie auf S. 431 u. S. 432 erwähnt, ohne Datum an den Schluss der von ihm im Juli 1826 veranlassten Abschrift seines »vierten Apexbriefes« vom 29. Januar 1822 gesetzt. Diese Notiz kann --- wie aus der Erwähnung von \textsc{Argelanders} Arbeit vom Jahre 1837 gefolgert werden kann --- erst nach deren Erscheinen und Empfang, also frühestens im Februar 1838, abgefasst sein. Vgl. Anm. 39) in Teil C am Schluss dieser Abteilung.]}\endgroup, frühestens aus dem Februar 1838;\\
sie betrifft eine \textls[120]{stellarstatische Wahrscheinlichkeitsformel} [55].]\\[-2pt]
\rule{.72\textwidth}{.4pt}\end{center}

\noindent\begin{minipage}[t]{.48\textwidth}\vspace{0pt}
\GaussFigure{o-053}{\begin{tikzpicture}[x=0.0062cm,y=0.0062cm,font=\scriptsize]
\draw (0,0) circle (228);
\draw (-228,0) -- (228,0);
\draw (-217,78) -- (118,-190);
\draw[dotted] (-117,190) -- (-10,10);
\fill (-117,88) circle (1.2);
\fill (-117,74) circle (1.2);
\draw plot[domain=24:133,samples=400,smooth] ({(258+6*sin(66*\x))*cos(\x)},{(258+6*sin(66*\x))*sin(\x)});
\node at (-42,22) {$u$};
\node at (-67,-22) {$\vartheta$};
\node at (-247,40) {1};
\node at (-129,-215) {2};
\node at (215,-125) {3};
\node at (68,275) {4};
\node at (0,-290) {\small[Figur 6\textsuperscript{**)}]};
\end{tikzpicture}}\hspace{.5em}%
\GaussFigure{o-054}{\begin{tikzpicture}[x=0.0062cm,y=0.0062cm,font=\scriptsize]
\draw (0,0) circle (220);
\draw (0,220) -- (0,0);
\draw (-200,90) -- (200,90);
\draw (-200,90) -- (0,0);
\node at (-80,112) {$u$};
\node at (-98,26) {$r$};
\node[anchor=west] at (2,50) {$90-\vartheta$};
\node at (-10,-290) {\small[Figur 7\textsuperscript{**)}]};
\end{tikzpicture}}
\end{minipage}\hfill
\begin{minipage}[t]{.5\textwidth}\vspace{0pt}
\hspace*{\parindent}Für den ersten Fall, wo \(a>1\), ist die allgemeine Formel folgende: Es sei
\[
[53]\qquad\qquad\frac{\sin\chi}{a}=\cos u.
\]
\noindent Dann ist die Anzahl der Sterne, wo die Differenz \(\psi-\psi'\) in \textsc{Argelanders} Sinn {\small[S. 439]} zwischen
\end{minipage}
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Figur 6 stellt eine Kugel, und Figur 7 denjenigen Querschnitt (Kleinkreis) dieser Kugel vor, der in Figur 6 als die unter dem Winkel \(\vartheta\) nach links ansteigende Sehne des Umrisskreises der Kugel sich darstellt. Der Mittelpunkt der Figur 7 steht daher (auch bei \textsc{Gauss}) auf gleicher Höhe mit dem Mittelpunkt der Sehne der Figur 6, und der Kreisdurchmesser der Figur 7 ist gleich der Länge der Sehne der Figur 6 gemacht. Vgl. die Erläuterungen in Anm. 62) in Teil C am Schluss dieser Abteilung.]}\endgroup
\[
[54]\qquad\left\{\begin{array}{@{}l@{\quad}c@{\quad}c@{\quad}c@{\quad}c@{\quad}c@{\quad}c@{\quad}r@{}}
0\text{ und }\vartheta & \text{liegt,} & \text{proportional} & \text{dem} & \text{Theil} & \text{der} & \text{Kugelfläche} & 3\\
0\text{ und }180-\vartheta\;[ & \text{»\,,} & \text{»} & \text{»} & \text{»} & \text{»} & \text{»} & ]\;\;4\\
\multicolumn{8}{@{}l@{}}{1\text{ und }4\text{ bilden eine Halbkugel, }2\text{ und }3\text{ gleichfalls, also }2\pi.}
\end{array}\right.
\]
\noindent Die Formel für {\small[den Flächeninhalt des Kugeloberflächenstücks]} 1 ist\,[\textsuperscript{62})]
\[
[55]\qquad 2\;\mathrm{Arc.\,tang}\,\sin u\;\mathrm{tang}\,\vartheta-2\cos u\sin\vartheta\;\mathrm{Arc.\,tang}\,\frac{\mathrm{tang}\,u}{\cos\vartheta}.
\]

\begin{center}\small\rule{.55\textwidth}{.4pt}\\[2pt]
{[}\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II, 2.]\\[-2pt]
\rule{.55\textwidth}{.4pt}\end{center}

\begin{center}\textsc{Gauss} an \textsc{Olbers}. Göttingen, 4. März 1838.\end{center}
\noindent\hspace*{\parindent}. . . . . . . Vor 16 Jahren habe ich einmal mit Ihnen über die eigene Bewegung der Fixsterne correspondirt[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Siehe den Briefwechsel \textsc{Gauss-Olbers} von November 1821 bis Februar 1822, S. 406---426.]}\endgroup]. Ich bin jetzt durch \textsc{Argelanders}
\clearpage\SourceLeaf{446}\HistoricalHead{441}{R}{NEUE WAHRSCHEINLICHKEITSFORMEL. --- ÜBER ARGELANDER.}\HistoricalFoot{XI1.}{56}
\noindent Schrift[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Über \textsc{Argelanders} Apexberechnung vgl. die 2. Fussnote Seite 433.]}\endgroup] veranlasst, etwas wieder auf diese Sachen zurückzukommen, und nicht abgeneigt, unter Benutzung der neuern Data die Untersuchung selbst vorzunehmen.

Unter uns, die Nachrechnungen, die ich bisher gemacht habe, zeigen, dass \textsc{Argelanders} Arbeit eine höchst lüderliche[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Gauss}' scharfe Ausdrücke (»höchst lüderlich« und »wahrer Augiasstall«) beziehen sich wohl nur auf \textsc{Argelanders} Flüchtigkeitsfehler; an \textsc{Argelanders} \textit{Methode} setzt \textsc{Gauss} nichts aus.]}\endgroup] ist. Auf sein Tableau pag. 33 bis 38 {\small [593---598 in der Originalpaginierung]} ist gar nichts zu rechnen, da es von Rechnungsfehlern wimmelt. . . . . . . .

\begin{center}\textsc{Olbers} an \textsc{Gauss}. Bremen, 10. März 1838.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . . Ihre Belehrung über \textsc{Argelanders} Arbeit war mir ebenso neu als unerwartet. Führen Sie doch ja Ihren Entschluss aus, die neueren, wie es mir scheint, jetzt sehr reichhaltigen und zuverlässigen Data zu benutzen, um uns die wahrscheinlichste Richtung der Bewegung unserer Sonne kennen zu lehren. Gewiss eines der interessantesten Probleme der neueren Astronomie. . . . . . . .\}

\begin{center}\textsc{Gauss} an \textsc{Olbers}. Göttingen, den 5. April 1838[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Zu diesem Brief vgl. die Bemerkungen in Teil C am Schluss dieser Abteilung.]}\endgroup].\end{center}
\noindent\hspace*{\parindent}. . . . . . Ich habe eine \textls[120]{erste} Rechnung über die eigne Bewegung der Sonne jetzt beendigt. Ich habe die nämlichen 390 Sterne, die \textsc{Argelander} gebraucht hatte, zum Grunde gelegt. Alle Vorarbeiten habe ich aber erst neu machen müssen[\begingroup\GaussNewcommand{\thefootnote}{\dag)}\footnotemark\GaussNewcommand{\thefootnote}{[\dag)}\footnotetext{\textsc{Gauss} hat die Eigenbewegungen aller 390 \textsc{Argelander}schen Sterne neu berechnet (S. 456---457), insbesondere auch den Positionswinkel \(\psi^0\) jeder Eigenbewegung und den dekadischen Logarithmus ihres Betrags (in Bogensekunden pro Jahr); die letzteren beiden Werte sind S. 458---461 abgedruckt.]}\endgroup], theils weil sein Tableau gar zu dürftig und unzureichend, theils weil es, wie ich Ihnen schon gemeldet habe, ein wahrer Augiasstall[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup] ist.

Ich habe zuerst die sämmtlichen Sterne ganz scharf nach der Grösse der beobachteten eignen Bewegung rangirt[\begingroup\GaussNewcommand{\thefootnote}{\dag\dag)}\footnotemark\GaussNewcommand{\thefootnote}{[\dag\dag)}\footnotetext{\textsc{Gauss}' grosse »Rangliste« der 390 Åboer Sterne ist S. 462---465 aus \textsc{Gauss}' nachgelassenen Pa-}\endgroup]. Es finden sich (seinem eignen
\clearpage\SourceLeaf{447}\HistoricalHead{442}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{pieren zusammengestellt; \textit{die \textsc{Gauss}schen Rangnummern 1 bis 390 sind dort} (und auch schon S. 458---461) \textit{kursiv gedruckt.}]}\endgroup
\noindent Princip zuwider) 8 darunter[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die acht oben von \textsc{Gauss} erwähnten Åboer Sterne, deren jährliche E.\,B. \(<0\overset{\prime\prime}{,}1\), bilden naturgemäss den Schluss (\textit{Nr. 383---390}) der grossen \textsc{Gauss}schen Rangliste, S. 465; vgl. S. 458, Fussnote.]}\endgroup] deren eigne Bewegung unter \(0\overset{\prime\prime}{,}1\) in Einem Jahr ist, die kleinste bei \(\eta\) Herculis \(=0\overset{\prime\prime}{,}08573\).

Ich habe sie hienach in 39 Decaden getheilt. Ich habe jede Decade zuerst einzeln behandelt, nach einer Methode {\small[\textsc{Gauss}-\textsc{Bravais}-\textsc{Airy}sche Methode \begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Die \textsc{Gauss}-\textsc{Bravais}-\textsc{Airy}sche \SourceUncertain{Apexmethode}{Apexmetbode}, für die sich \textsc{Gauss} nun endgiltig entscheidet, besteht in der Anwendung der Formeln [34] und [35] von S. 424 bzw. [73] bis [75] von S. 467; vgl. deren Herleitung in Anm. 36) in Teil C am Schluss dieser Abteilung und ihre Resultate S. 469 und S. 471.]}\endgroup]}, die von der \textsc{Argelander}schen ganz verschieden ist, und wobei ein willkürfreies Princip eine ganz \textls[120]{directe} Bestimmung des Endresultats gibt.

Da die wirkliche eigne Bewegung der Sterne im Raume von derselben Ordnung wie die unsrer Sonne, und im Ganzen (nach meinen Resultaten) eher \textls[120]{grösser}[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Vgl. die Parallelstellen S. 418, Zeile 6 v.\,u. und S. 437, Zeile 2 v.\,u.]}\endgroup] ist, so war natürlich, dass bei einer so kleinen Zahl von Sternen wie 10, die letztere oft fast gar nicht hervortritt, sondern fast ganz verdunkelt wird, und ich war gefasst, unter diesen 39 partiellen Resultaten viele zu finden, die einen fast ganz entgegengesetzten Punkt geben würden. So arg ist es aber doch lange nicht geworden. Sämmtliche 39 Punkte[\begingroup\GaussNewcommand{\thefootnote}{\dag)}\footnotemark\GaussNewcommand{\thefootnote}{[\dag)}\footnotetext{Die Liste dieser 39 einzelnen partiellen Resultate (Dekaden-Apices) ist S. 469 in Spalte 16---17 aus dem Nachlass abgedruckt; desgleichen die Liste der Apices aus je 30 Sternen usw., Seite 471.]}\endgroup] liegen in Einer Halbkugel, oder vielmehr in einem Stück der Kugelfläche, welches noch merklich kleiner als die Halbkugel ist. Ich setze auf jeder Seite die Extreme her
\begin{center}
\begin{tabular}{@{}c@{\quad}l@{}}
{[56]} & $\left\{\begin{tabular}{@{}l@{\quad}r@{\ \ }r@{\qquad}l@{}}
Kleinste Rectascension & $175^0$ & $43\rlap{$'$}$ & 13\textsuperscript{te} Decade\\
 & $213$ & $0$ & 14\textsuperscript{te} Decade\\ \cline{2-4}
Grösste Rectascension & $312$ & $35$\rlap{[\begingroup\GaussNewcommand{\thefootnote}{\dag\dag)}\footnotemark\endgroup]} & 36\textsuperscript{te} Decade\\
 & $302$ & $6$ & 25\textsuperscript{te} Decade
\end{tabular}\right.$\\[1ex] \cline{2-2}
\rule{0pt}{3ex}{[57]} & $\left\{\begin{tabular}{@{}l@{\quad}r@{\ \ }r@{\qquad}l@{}}
Nördlichste Declination & $+73$ & $22$ & 23\textsuperscript{te} Decade\\
 & $+59$ & $30$ & 13\textsuperscript{te} Decade\\ \cline{2-4}
Südlichste Declination & $-58$ & $39$ & 24\textsuperscript{te} Decade\\
 & $-20$ & $1$ & 35\textsuperscript{te} Decade.
\end{tabular}\right.$
\end{tabular}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[\dag\dag)}\footnotetext{Den Wert \(312^0\,35'\) bei der 36. Dekade berichtigt \textsc{Gauss} später (S. 469, Spalte 16) in \(313^0\,14'\).]}\endgroup
\clearpage\SourceLeaf{448}\HistoricalHead{443}{R}{ERGEBNISSE VOM FRÜHJAHR 1838.}\HistoricalFoot{}{56*}
Ich habe sodann 13 Gruppen von je 30 Sternen (immer genau nach der Grössenrangirung) gemacht. Natürlich darf man hier nicht das Mittel aus den vorigen Bestimmungen nehmen, sondern muss die Rechnungen ganz von neuem machen.

Hier liegen die Resultate[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Äquinox 1792,5. Ausführlichere Angaben über die Resultate [60] bis [63] siehe S. 471 unten Spalte 16---17.]}\endgroup] schon weit enger zusammen. Die Extreme für
\[

\]

Nachher habe ich auf ähnliche Weise 6 Gruppen gebildet, die 5 ersten à 60, die letzte zu 90 Sternen. Die Resultate sind[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup]
\[
\text{[60]}\qquad\qquad\left\{%
\right.
\]

Nochmalige Zusammenfassung in 3 Gruppen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup]
\[
\text{[61]}\quad\left\{%
\right.
\]

Alle schlechthin in Ein System zusammengefasst geben[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup]
\[
\text{[62]}\qquad\qquad\text{\textit{1---390}}\qquad\Big|\qquad 261^0\,44'\,6''+29^0\,39'\,23''\text{[\begingroup\GaussNewcommand{\thefootnote}{**}\footnotemark\endgroup].}
\]
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{G. berichtigt obiges Gesamtresultat [62] im nächsten Briefe, S. 444 unten, in\par\noindent [63]\hfill\textit{1---390}\quad \(261^0\,51'\,7''+27^0\,5'\,52''\) (1792,5).]\hfill\mbox{}}\endgroup

Dies ist freilich wenig von \textsc{Argelanders} Endresultat[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Argelanders} Endresultat aus denselben 390 Sternen war (vgl. S. 450, 1. Fussnote)\par\noindent [62 a]\hfill\(260^0\,50\overset{\prime}{,}8+31^0\,17\overset{\prime}{,}3\) (1800,0).]\hfill\mbox{}}\endgroup] verschieden. Indessen ist die Vereinigung der drei letzten Gruppen in Eine nicht recht zu-
\clearpage\SourceLeaf{449}\HistoricalHead{444}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\noindent lässig, erstlich weil an sich die kleinen Bewegungen geringere Zuverlässigkeit geben und daher den folgenden Gruppen ungleiches Gewicht beigelegt werden müsste, dessen richtige Taxirung aber eigenthümliche Schwierigkeiten hat. Zweitens aber, was unendlich wichtiger ist, weil (cf. die obigen 6 Gruppen) die letztern Gruppen so unverkennbar einen südlichern Punkt indiciren, was den gegründeten Verdacht erregt, dass eine \textls[120]{constante} Ursache im Spiel ist. Eine solche constante Ursache wäre, wenn \textls[120]{durchschnittlich} \textsc{Bradleys} Declinationen zu südlich, oder \textsc{Argelanders} zu nördlich wären, oder beides zugleich Statt fände. Offenbar werden dadurch die Resultate verfälscht (im Sinn der Declination) u[nd] desto mehr, je kleiner die beobachtete eigne Bewegung ist. Nach einem freilich sehr rohen und sehr precären Ueberschlage, schätze ich, dass, [um] diese Discordanz wegzuschaffen, man annehmen müsste, die beobachtete 75jährige Declinationsbewegung sei eben durchschnittlich \(4''\) zu gross (zu nördlich). Ich möchte die Möglichkeit von \(-2\overset{\prime\prime}{,}5\) bei \textsc{Bradley} und \(+1\overset{\prime\prime}{,}5\) constanten Durchschnittsfehler bei \textsc{Argelander} nicht unbedingt leugnen. Auch könnte \textls[120]{vielleicht} eine strengere Rechnung, die aber fast unüberwindliche Arbeit erfordern würde, etwas weniger als \(4''\) geben. Wäre die Erklärung die richtige, so dürfte die wahre Declination wohl \(40^0\) erreichen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Hierauf bezieht sich vielleicht folgende handschriftliche Notiz in \textsc{Gauss}' Nachlass (S. 471 unten):]\par\noindent\hspace*{1.5em}{\scriptsize[62 b]}\hfill{\normalsize Dekl.\ \(40^0\,25'\)\qquad 8,67263}\hfill\null\par\noindent[im übrigen hat sich über diese Überschlagsrechnung von \textsc{Gauss} nichts ermitteln lassen.]}\endgroup]. . . . . . .

\begin{center}\textsc{Gauss} an \textsc{Olbers}. Göttingen, 11. April 1838.\end{center}
\noindent\hspace*{\parindent}. . . . . . In der allerletzten Rechnung, deren Resultat [[62]] ich Ihnen in meinem vorigen Briefe anzeigte, habe ich einen Rechnungsfehler gefunden. Das Resultat, wenn man pure \textls[120]{alle} 390 Sterne zusammen nimmt, ist
\par\noindent\hspace*{1.5em}[63]\,[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Auf den in [63] angegebenen Apex bezieht \textsc{Gauss} hinfort die Berechnung der Apexdistanzen und der parallaktischen Bewegungen der Sterne (vgl. [67 a], S. 456). Bei einer späteren Neuberechnung aus denselben Sternen nach der gleichen Methode erhielt er (Teil B III S. 4) den nur wenig verschiedenen Wert\par\noindent\hspace*{1.5em}[63 a]\hfill{\bfseries\boldmath\(261^0\,31'\,15''\)}\hfill{\bfseries\boldmath\(+27^0\,20'\,16''\)}\hfill(1792,5).]\hspace*{3em}\par}\endgroup]\hfill{\bfseries\boldmath\(261^0\,51'\,7''\)\quad und\quad\(+27^0\,5'\,52''\)},\hfill{\small[Äquinox 1792,5]}\hspace*{2em}\par
\noindent also doch etwas mehr vom \textsc{Argelander}schen[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Argelander} hatte \(260^0\,50\overset{\prime}{,}8+31^0\,17\overset{\prime}{,}3\) (1800,0); vgl. S. 450, 1. Fussnote.]}\endgroup] abweichend. . . .
\clearpage\SourceLeaf{450}\HistoricalHead{445}{R}{ENCKES KRITIK.}
\begin{center}\textsc{Olbers} an \textsc{Gauss}. Bremen, 17. April 1838.\end{center}
\noindent\hspace*{\parindent}\{Den herzlichsten innigsten Dank . . . . für Ihre beiden lieben Briefe vom 5. und 11. April {\small [S. 441---444]}. Sehr interessant war mir das Resultat Ihrer Rechnung über die eigene Bewegung unserer Sonne, mit welchem Problem, wie Sie wissen, ich mich auch früher {\small [S. 406---416]} beschäftigt habe. Ich hoffe, Sie werden das Umständlichere darüber in den \textit{Astr}[\textit{onomischen}] \textit{Nachrichten} bekannt machen . . . .\}

\bigskip
\begin{center}{\large [ÜBER EINEN VERSCHOLLENEN BRIEF VON GAUSS AN\\ A. V. HUMBOLDT\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Über diesen Brief von \textsc{Gauss} an A. v. \textsc{Humboldt} ist weiter nichts bekannt, als was hier \textsc{Encke} und später (S. 450 bei [66]) A. v. \textsc{Humboldt} im »\textit{Kosmos}« darüber berichten.]}\endgroup].}

\medskip
{\large [a) ENCKE IN DEN ASTRONOMISCHEN NACHRICHTEN, {\normalsize 1848.}]}

\smallskip
\rule{.8\textwidth}{.4pt}\\[2pt]
{\small [\textsc{Encke}, \textit{Über die Études d'astronomie stellaire} (von F. G. W. \textsc{Struve}),\\ Astronomische Nachrichten, Band 26 (1848), No. 622, Seite 348.]}\\[-2pt]
\rule{.8\textwidth}{.4pt}\end{center}
\noindent\hfill 1847.\hspace*{3em}

\{. . . . . Ueberhaupt möchte ich mir hier erlauben, eine Darstellung von \textsc{Gauss} anzuführen, die er gelegentlich in einem Briefe an H[errn] v. \textsc{Humboldt}[*)] im Jahre 1828 gab, und welche die Unbestimmtheit, die in der Bestimmung der Richtung der Sonnenbewegung für jetzt noch liegt, und wahrscheinlich noch lange liegen wird, mir klarer hervorhebt, als die sogenannten wahrscheinlichen Fehler. \textsc{Gauss} hat die 71 Sterne in \textsc{Bessels} \textit{Fundamentis}[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Zitat von \textsc{Bessels} \textit{Fundamenta Astronomiae} siehe S. 411, 2. Fussnote; Sternliste S. 453---454.]}\endgroup], welche starke eigene Bewegungen haben, untersucht, und bestimmt dadurch ein Viereck[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Uber das \textsc{Gauss}sche Viereck für den Apex oder Antiapex, sowie die 11 ungünstigen Sterne vgl. die Figuren auf S. 451---452, sowie die auf S. 452 unten aufgeführten Parallelstellen und Erläuterungen.]}\endgroup] am Himmel, von kleinen Dimensionen, was sehr nahe mit \textsc{Argelanders} Bestimmung {\small [S. 450, 1. Fussnote]} zusammentrifft. Er fügt nun hinzu:\}

\begingroup\leftskip=1.5em
»Wählt man innerhalb desselben irgend einen Punkt als den aus, auf welchen die Richtung der Sonnenbewegung zugeht, so entfernen sich den Beobachtungen zufolge von den 71 Sternen ihrer 60 von demselben, während nur 11 sich nähern infolge der wirklichen eigenen Bewegung. Jedem andern Punkte ausserhalb des Vierecks werden sich mehr als 11 nähern.«\par\endgroup
\clearpage\SourceLeaf{451}\HistoricalHead{446}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\{Diese Darstellung, wobei man nicht vergessen muss, dass \textit{das Nähern und Entfernen im weitesten Sinne zu nehmen ist}\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Zu dieser Bemerkung \textsc{Enckes} betreffend die Bedeutung der Worte »Nähern« und »Entfernen« in \textsc{Gauss}' Sprachgebrauch vgl. die nachfolgende scharfe Entgegnung von \textsc{Gauss} (S. 446---447) in seinem Briefe an den Herausgeber der \textit{Astronomischen Nachrichten,} H. C. \textsc{Schumacher}, der ihm \textsc{Enckes} Manuskript für die A. N. vor dem Abdruck zugesandt hatte.]}\endgroup], \textit{keineswegs als ein Durchkreuzen oder Vorübergehen an dem Viereck zu verstehen}, zeigt sehr klar, wie eine auf eine grössere Anzahl von Sternen gegründete Bestimmung auf diesem Wege doch eigentlich nur die Überzeugung von dem Vorhandensein der Sonnenbewegung verstärken kann, nicht aber in demselben Maasse scharf den Punkt angeben, wohin die Sonne sich bewegt. Fände ein fehlerzeigendes Dreieck statt, um einen Ausdruck der Feldmesser zu gebrauchen, durchschnitten sich alle eigenen Bewegungen gehörig verlängert ganz in der Nähe des Punktes, so wäre der Fall anders. Aber da man immer, so viel bis jetzt wenigstens ermittelt ist, nur auf ein Nähern und Entfernen einer gewissen Anzahl der eigenen Bewegungen hinauskommt, so bleibt ein Spielraum, der nicht zu einer ganz scharfen Bestimmung führen kann. . . . . . . . . . . .\}

\begin{center}\textsc{Gauss} an \textsc{Schumacher}. \quad 27. October 1847\,[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Gauss}' Entgegnung auf \textsc{Enckes} vorstehende Kritik (S. 445---446); vgl. die vorige Fussnote.]}\endgroup].\end{center}
\begin{center}\rule{.4\textwidth}{.4pt}\\[2pt]{\small [Briefwechsel \textsc{Gauss}-\textsc{Schumacher}, 5. Band\,\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Briefwechsel zwischen C. F. \textsc{Gauss} und H. C. \textsc{Schumacher}, herausgegeben von C. A. F. \textsc{Peters}, fünfter Band, Altona 1863, S. 384---386, im Brief No. 1201.]}\endgroup.]}\\[-2pt]\rule{.4\textwidth}{.4pt}\end{center}
\noindent\hspace*{\parindent}. . . . . . Dass ich jemals das, was er [\textsc{Encke}] aus einem Briefe von mir an \textsc{Humboldt} anführt, an diesen geschrieben hatte, war meinem Gedächtniss ganz entfallen. Ich habe gar nichts dagegen, dass diese Mittheilung, so wie hier geschieht, veröffentlicht werde. Was aber \textsc{Encke} de Suo beifügt, ist für mich etwas \textls[120]{dunkel} gehalten (wie mehreres in dem Aufsatze). So z. B. der Zusatz, \textit{dass das Nähern »keineswegs als ein Kreuzen oder Vorübergehen an dem Viereck zu verstehen sei«}, scheint mir die Sache, anstatt sie weiter aufzuklären (was sie auch nicht nöthig hat), nur zu verwirren, warum soll man vor etwas warnen, was einzumischen (da es, so viel ich sehe, gar keinen Sinn hat,) niemandem einfällt.
\clearpage\SourceLeaf{452}\HistoricalHead{447}{R}{ENTGEGNUNG AUF ENCKES KRITIK.}
Ich wurde hier unterbrochen, und fahre nach einer Zwischenzeit von mehrern Stunden fort. Nochmaliges Betrachten des \textsc{Encke}schen Passus hat mich bald erkennen lassen, was er gemeint hat. Er bemerkt ganz recht, dass das »Annähern« im weitesten Sinne zu nehmen sei (eigentlich nur im \textls[120]{wahren} Sinne, nämlich man soll nichts \SourceUncertain{hinein\textls[120]{legen}}{\textls[120]{hineinlegen}}, was nicht schon darin liegt). Es bedeutet nämlich \textls[120]{weiter nichts}, als dass, wenn \(P\) irgend ein Punkt innerhalb jenes Vierecks, \(S\) der Platz eines Sterns (jetzt) auf der Himmelskugel, \(T\) der Platz in einem (nahen) künftigen Augenblick bedeutet, der sphärische Winkel zwischen den grössten Kreisbögen \(SP\) und \(ST\)[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Winkel \(SPP'\) in Figur 1, S. 409.]}\endgroup] ein spitzer ist. Das Wort »\textls[120]{naher} künftiger Augenblick« ist so zu verstehen, wie es in Beziehung auf Fixsternbewegungen sein muss, also meinethalben nach einem Jahr, oder nach hundert, ja tausend Jahren. Aber von selbst versteht sich, dass, wenn man sich vorstellt, der Stern ginge immer in dem Grössten-Kreis-Bogen \(ST\) fort, durch das: »der Stern nähert (sic im praesens) sich dem Punkt \(P\)« nicht ausgeschlossen wird, dass nach 20\,000 oder 100\,000 Jahren eine Zeit kommen kann, wo er sich wieder entfernt. Ich setzte natürlich voraus, dass in jeder Sache stillschweigend ein schicklicher Maassstab für Zeiträume verstanden wird. Ein ganz anderer Maassstab gilt z. B. von der Bewegung eines Schiffs, wenn man sagt, es nähere sich einer Insel, während es lavirt, also, solange es einerlei Cours behält, wo jener Winkel vielleicht 85 Grad betragen könnte, und dann das Schiff bald, bei gleichem Cours, sich entfernen würde. Das ungefähr hat \textsc{Encke} im Sinne gehabt, wenn er seine Erläuterung hinzusetzt, dass mit dem Annähern gar nicht gesagt sei, die Richtung der Bewegung gehe wirklich direct auf die Insel zu, so dass, fortgesetzt, sie die Insel kreuzen würde. Für Leser, die halb im Schlafe lesen, mag immerhin jene Warnung gut sein (falls sie sie überhaupt verstehen), für einen aufmerksamen Leser hingegen, ist sie natürlich ganz überflüssig. Dies Alles geht übrigens mich nichts an, und Sie lassen \textsc{Enckes} Aufsatz ganz ungeändert drucken.
\clearpage\SourceLeaf{453}\HistoricalHead{448}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\tolerance=9999\emergencystretch=6em
\begin{center}\large [b) A. V. HUMBOLDT IM »KOSMOS« 1850.]\end{center}
\noindent\rule{\textwidth}{.4pt}
{\small\centering [\textsc{Alexander von Humboldt}, \textit{Kosmos, Entwurf einer physischen Weltbeschreibung,} dritter Band. Stuttgart und Tübingen 1850. (Theil A. Ergebnisse der Beobachtung aus dem uranologischen Theile der physischen Weltbeschreibung. \SourceUncertain{\(\alpha\)}{\textit{a}}. Astrognosie (Fixsternhimmel), 5. Abschnitt: Eigene Bewegung der Fixsterne etc.), p. 279—280 und p. 287.]\par}
\noindent\rule{\textwidth}{.4pt}

\{. . . . . Wenn sorgfältig abgezogen wird, was dem Vorrücken der Nachtgleichen, der Nutation der Erdachse, der Abirrung des Lichts und einer durch den Umlauf um die Sonne erzeugten parallactischen Veränderung angehört, so ist in der übrig bleibenden jährlichen Bewegung der Fixsterne noch immer zugleich das enthalten, was die Folge der \textls[120]{Translation} \penalty0 \textls[120]{des} \penalty0 \textls[120]{ganzen} \penalty0 \textls[120]{Sonnensystems} \penalty0 \textls[120]{im} \penalty0 \textls[120]{Weltraume} und die Folge der wirklichen Eigenbewegung der Fixsterne ist. In der herrlichen Arbeit \textsc{Bradley}'s über die Nutation[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{James Bradley}, \textit{a letter . . . . concerning an apparent Motion observed in some of the fixed Stars}; London Phil. Trans. 1748, S. 1 = Phil. Trans Abridged vol. 10, London 1756, S. 32—53. Da A. v. \textsc{Humboldt} die Äusserung \textsc{Bradleys} etwas frei übersetzt, ist hier der englische Originaltext zum Vergleich beigefügt.]}\endgroup], in seiner grossen Abhandlung vom Jahre 1748, findet sich die erste Ahndung der Translation des Sonnensystems und gewissermassen auch die Angabe der vorzüglichsten Beobachtungs-Methode.

\noindent\begin{minipage}[t]{.47\textwidth}\setlength{\parindent}{1.2em}\indent [For if our own solar system be conceived to change it's place, with respect to absolute space; this might, in process of time, occasion an apparent change in the angular distances of the fixed stars; and in such a case, the places of the nearest stars being more affected, than of those that are very remote; their relative positions might seem to alter; tho' the stars\end{minipage}\hfill\vrule\hfill\begin{minipage}[t]{.47\textwidth}\setlength{\parindent}{1.2em}\indent »»Wenn man erkennt««, heisst es dort\textsuperscript{**)}, »»\textls[120]{dass} \penalty0 \textls[120]{unser} \penalty0 \textls[120]{Planetensystem} \penalty0 \textls[120]{seinen} \penalty0 \textls[120]{Ort} \penalty0 \textls[120]{verändert} \penalty0 \textls[120]{im} \penalty0 \textls[120]{absoluten} \penalty0 \textls[120]{Raume}, so kann daraus in der Zeitfolge eine scheinbare Variation in der Angular-Distanz der Fixsterne sich ergeben. Da nun in diesem Falle die Position der uns näheren Gestirne mehr als die der entfernteren betheiligt ist; so werden die relativen Stel-\end{minipage}
\begingroup\GaussNewcommand{\thefootnote}{\{**)}\footnotetext{\textsc{Arago} hat (\textit{Annuaire pour 1842,} p. 383) zuerst auf diese merkwürdige Stelle \textsc{Bradleys} aufmerksam gemacht. Vgl. in demselben \textit{Annuaire} den Abschnitt über die Translation des ganzen Sonnensystems p. 389—399.\} [Anmerkung A. v. \textsc{Humboldts}.] [Das erste Zitat soll heissen: \textit{Annuaire pour l'an 1842, présenté au roi par le Bureau des Longitudes,} 2. éd., Paris 1842, p. 388, nicht 383; im zweiten Zitat muss es heissen p. 385—399.]}\endgroup
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{454}\HistoricalHead{449}{R}{AUS HUMBOLDTS KOSMOS.}\HistoricalFoot{XI1.}{57}
\noindent\begin{tabular}{@{}p{.475\textwidth}|p{.475\textwidth}@{}}
\noindent themselves were really immoveable. And on the other hand, if our own system be at rest, and any of the stars really in motion, this might likewise vary their apparent positions; and the more so, the nearer they are to us, or the swifter their motions are, or the more proper the direction of the motion is, to be rendered perceptible by us. Since then the relative places of the stars may be changed from such a variety of causes, considering that amazing distance at which it is certain some of them are placed, it may require the observations of many ages, to determine the laws of the apparent changes, even of a single star: much more difficult therefore must it be, to settle the laws relating to all the most remarkable stars.]
&
\noindent lungen beider Classen von Gestirnen zu einander verändert scheinen, obgleich eigentlich alle unbewegt geblieben sind, Wenn dagegen unser Sonnensystem in Ruhe ist und einige Sterne sich wirklich bewegen, so werden sich auch ihre scheinbaren Positionen verändern: und zwar um so mehr, als die Bewegungen schneller sind, als die Sterne in einer günstigen Lage und in kleinerer Entfernung von der Erde sich befinden. Die Veränderung der relativen Position kann von einer so grossen Zahl von Ursachen abhangen, dass vielleicht viele Jahrhunderte hingehen werden, ehe man das Gesetzliche erkennen wird.«««
\end{tabular}

Nachdem seit \textsc{Bradley} bald die blosse Möglichkeit, bald die grössere oder geringere Wahrscheinlichkeit der Bewegung des Sonnensystems in den Schriften von \textsc{Tobias Mayer}, \textsc{Lambert} und \textsc{Lalande} erörtert worden war, hatte \textsc{William Herschel}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Über die Bewegung des Sonnensystems hat \textsc{William Herschel} in den Jahren 1783, 1805 und 1806 in den Philosophical Transactions of the Royal Society folgende drei Abhandlungen veröffentlicht:\par 1) \textit{On the proper Motion of the Sun and Solar System}, Phil. Trans. 73, London 1783, pp. 247 bis 283 \(=\) \textit{Scientific papers}, vol 1, p. 108;\par 2) \textit{On the Direction and Velocity of the Motion of the Sun and Solar System}, Phil. Trans. 1805, pp. 233---256 \(=\) \textit{Scientific papers}, vol. 2, p. 317;\par 3) \textit{On the Quantity and Velocity of the Solar Motion}, Phil. Trans. 1806, pp. 205---237 \(=\) \textit{Scientific papers}, vol. 2, p. 338.]}\endgroup] das Verdienst, zuerst die Meinung durch wirkliche Beobachtung (1783, 1805 und 1806) zu befestigen. Er fand, was durch viele spätere und genauere Arbeiten bestätigt und näher begrenzt worden ist: dass unser Sonnensystem sich nach einem Punkte hinbewegt, welcher nahe dem
\clearpage\SourceLeaf{455}\HistoricalHead{450}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL B: TABELLEN.}
\noindent Sternbild des Hercules liegt, in RA. \(260^0\,44'\) und nördlicher Decl. \(26^0\,16'\) (auf 1800 reducirt).

\textsc{Argelander} fand[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Argelander}s Apexberechnung vom Jahre 1837 aus 390 (nicht 319) Sternen hatte das Ergebnis
\[
\text{[64 a]}\qquad 260^0\,50\overset{\prime}{,}8\qquad +31^0\,17\overset{\prime}{,}3\quad(1800{,}0)\quad\text{(l. c. S. 433, 2. Fussnote),}
\]
an welches \textsc{Gauss} in seinem Brief vom 16. Februar 1838 (S. 435 unten bei [42]) und wohl auch \textsc{Encke} in seiner Kritik (S. 445, Zeile 6 v. u.) anknüpft; \textsc{Humboldt}s Zitat [64] hingegen bezieht sich auf die Apexberechnung von G. \textsc{Lundahl}, deren Ergebnis
\[
\text{[64 b]}\qquad\begin{array}{lll}
257^0\,49\overset{\prime}{,}7 & +28^0\,49\overset{\prime}{,}7 & (1792{,}5),\quad\text{oder}\\
257^0\,54' & +28^0\,49' & (1800{,}0)
\end{array}
\]
\textsc{Argelander} in den Astr. Nachr. Bd. 17 (1840), No. 398, p. 209 veröffentlichte.]}\endgroup] (aus Vergleichung von 319 Sternen und mit Beachtung von \textsc{Lundahls} Untersuchungen)
\[
\text{[64]}\qquad\left\{\begin{array}{lll}
\text{für 1800:} & \text{RA.}\ 257^0\,54\overset{\prime}{,}1, & \text{Decl.}\ +28^0\,49\overset{\prime}{,}2;\\
\text{für 1850:} & \text{RA.}\ 258^0\,23\overset{\prime}{,}5, & \text{Decl.}\ +28^0\,45\overset{\prime}{,}6.
\end{array}\right.
\]
\noindent\textsc{Otto Struve}[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Othon Struve}, \textit{Mémoire sur l'évaluation numérique de la constante de la précession des équinoxes, eu égard au mouvement propre du centre de gravité du système solaire dans l'espace}, Astr. Nachr. Bd. 21 (1843), No. 485, gibt p. 73 als Apex an: \(261^0\,23'\) \(+37^0\,36'\) (1792,5).]}\endgroup] (aus 392 Sternen)
\[
\text{[65]}\qquad\left\{\begin{array}{lll}
\text{für 1800:} & \text{RA.}\ 261^0\,26{,}9, & \text{Decl.}\ +37^0\,35\overset{\prime}{,}5,\\
\text{für 1850:} & \phantom{\text{RA.}\ }261^0\,52\overset{\prime}{,}6, & \text{Decl.}\ +37^0\,33\overset{\prime}{,}0.
\end{array}\right.
\]
\noindent Nach \textsc{Gauss}\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{\{***)}\footnotetext{Nach einem Briefe an mich, s. \textsc{Schum}. Astr. Nachr. No. 622, S. 348.\} [Anmerkung von A. \textsc{von Humboldt}.]\par\hspace*{\parindent}[Dies Zitat A. v. \textsc{Humboldt}s bezieht sich auf den weiter oben, S. 445---446 auszugsweise wiederabgedruckten Aufsatz \textsc{Encke}s.]}\endgroup{} fällt die gesuchte Stelle in ein Viereck, dessen Endpunkte sind:

\medskip
\noindent\hspace*{2em}[66]\hfill\(\displaystyle\left\{\begin{array}{llll}
\text{RA.} & 258^0\,40' & \quad\text{Decl.} & +30^0\,40'\\
 & 258^0\,42' & & +30^0\,57'\\
 & 259^0\,13' & & +31^0\,\phantom{0}9'\\
 & 260^0\,\phantom{0}4' & & +30^0\,32'.
\end{array}\right\}\)\,[\begingroup\GaussNewcommand{\thefootnote}{\dag)}\footnotemark\GaussNewcommand{\thefootnote}{[\dag)}\footnotetext{Zu dem in [66] im Äquinox 1777,5 angegebenen \textsc{Gauss}schen Viereck für den Apex vgl. \textsc{Gauss}' Zeichnung für den Antiapex S. 452, sowie die dort angeführten Parallelstellen und Erläuterungen.]}\endgroup]\hspace*{6em}
\medskip

\noindent\hfill. . . . . . . . . . . .\}.

\begin{center}\rule{8em}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{456}\HistoricalHead{451}{R}{ZEICHNUNG VOM \SourceUncertain{JAHRE}{JAHBE} 1822.}\HistoricalFoot{}{57*}
\begin{center}
{\LARGE B) (S. 451---480:) \textbf{ZEICHNUNGEN UND TABELLEN}\\
\textbf{AUS DEM NACHLASS.}}

\medskip
{\large {[}I) S. 451---452: GAUSS' ZEICHNUNG VOM JANUAR 1822 ZUR GRAPHISCH-ABZÄHLENDEN APEX-ERMITTELUNG AUS 71 STERNEN\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Das \textit{schwarze Viereck} \(ABCD\) auf der äusseren Himmelskugel bei \(79^0\,10'\)---\(30^0\,50'\) (vgl. [33], S. 423) ist nach \textsc{Gauss}' 3. Apexdefinition (letzte Fussnote S. 434) \textit{der wahrscheinlichste Bereich für den Antiapex,} weil von den 71 \textsc{Bessel}schen Sternen (S. 453---454) sich \textit{nur elf Sterne} auf der Himmelskugel von diesem Viereck entfernen und die übrigen 60 Sterne sich dem Viereck nähern, wogegen von jedem \textit{ausserhalb} des Vierecks \(ABCD\) gelegenen Punkte \(N\) der Himmelskugelfläche sich \textit{mehr als elf Sterne} entfernen. \textsc{Gauss} hat in jedes Teilpolygon seiner Figuren S. 451---452 die Anzahl (11 bis 16) der sich von ihm entfernenden \textsc{Bessel}schen Sterne eingeschrieben.]\par [\textsc{Gauss}' vollständige Zeichnung ist S. 452 wiedergegeben, und zwar auf den halben Masstab ver-}\endgroup].}
\end{center}

\begin{center}
\GaussFigure{o-055}{
}

\smallskip
Figur 8.
\end{center}
\clearpage\SourceLeaf{457}\HistoricalHead{452}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL B: TABELLEN.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\hspace*{-1.8em}kleinert und mit einigen erläuternden Zutaten des Bearbeiters versehen; das in Fig. 8, S. 451 vergrössert dargestellte quadratförmige Teilstück der \textsc{Gauss}schen Zeichnung ist in Fig. 9, S. 452 in deren linkem oberen Quadranten vom Bearbeiter durch Umrahmung kenntlich gemacht.]}\endgroup
\begin{center}
\GaussFigure{o-056}{%
}

Figur 9 [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Zu dieser \textit{graphisch-abzählenden Methode der Ermittelung des Antiapex} vgl. folgende \textit{Briefstellen}:\\
\hspace*{1.5em}%
\\
ferner die \textit{Erläuterungen} S. 451 und in Anm. 34) in Teil C am Schluss dieser Abteilung.]}\endgroup].
\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{458}\HistoricalHead{453}{R}{KLEINE RANGLISTE DER 71 BESSELSCHEN STERNE.}
\begin{center}\large [II) S. 453—454: KLEINE RANGLISTE DER 71 VON GAUSS\\ IM JANUAR 1822 ZUR APEXBERECHNUNG STETS BENUTZTEN\\ »BESSELSCHEN STERNE« MIT GROSSER EIGENBEWEGUNG\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup.]\end{center}

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}

\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Nur die Spalten 1 und 2 dieser Rangliste sind im Nachlass noch vorhanden. Vgl. zu dieser Rangliste die \textit{Briefstellen} auf S. 418—420, sowie S. 435 (mit der letzten Fussnote), und bezüglich der »\textsc{Bessel}schen Pole« die \textit{Erläuterungen} in Anm. 10) in Teil C am Schluss dieser Abteilung.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[1)}\footnotetext{40 Eridani, Nr. 2 obiger Liste, wird von \textsc{Flamsteed}, \textsc{Bessel}, \textsc{Gauss}, \textsc{Argelander} mit \textit{d} Eridani, von \textsc{Airy} und \textsc{Boss} mit o\textsuperscript{2} Eridani bezeichnet.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[2)}\footnotetext{Bei \(\gamma\) Serpentis, No. 11 obiger Liste, schreibt \textsc{Gauss}, statt \(d=+15^0\,44'\), versehentlich \(d=+54^0\,44'\) aus \textsc{Bessels} Tabelle (\textit{Fund. Astr.} p. 310) ab und rechnet mit diesem fehlerhaften Werte von \(d\) weiter.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[3)}\footnotetext{Nr. 20 obiger Liste \(=\) 72 Herculis ist bei \textsc{Bessel}, \textit{Fund. Astr.} p. 234 fälschlich als 74 Herculis bezeichnet.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[4)}\footnotetext{Nr. 25 obiger Liste \(=\) 12 Eridani heisst auch \(\alpha\) Fornacis.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[5)}\footnotetext{Zu Spalte 7 vgl. die letzte Fussnote auf S. 454.]}\endgroup
\clearpage\SourceLeaf{459}\HistoricalHead{454}{L}{BEWEGUNG DES SONNENSYSTEMS.\quad TEIL B: TABELLEN.}
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}
\begin{adjustbox}{max width=\linewidth}
\end{adjustbox}
\end{center}
\noindent\rule{.25\linewidth}{0.4pt}

{\small
[1) 2 Arietis, Nr. 41 obiger Liste, synonym mit 107 Piscium, vgl. \textsc{Flamsteed-Baily}, British Catalogue of stars, London 1835, p. 645.]

[2) 15 Sagittae, Nr. 53 obiger Liste, wird von \textsc{Bessel}, \textsc{Gauss}, \textsc{Argelander} als \textit{z} Sagittae bezeichnet, vgl. \textsc{Flamsteed-Baily}, British Catalogue of stars, London 1835, p. 628.]

[3) Nr. 57 obiger Liste \(=\) \(\iota\) (Jota) Ursae Maj. ist bei \textsc{Bessel}, \textit{Fund. Astr.} p. 310 fälschlich als lateinisch i Ursae Maj. bezeichnet.]

[4) Statt \(\alpha\) Crateris, Nr. 61 obiger Liste, schreibt \textsc{Gauss} \(\alpha\) Hydrae.]

[5) \textit{R}, \textit{U} in Spalte 7: Die 23 mit \textit{R} bezeichneten Sterne sind nach \textsc{Gauss} inbezug auf den nach der Hauptträgheitsachsen-Methode bei der ersten Näherungsrechnung gefundenen Antiapex \(79^0\,40'\) AR. \(+\,3^0\,49'\) Dekl. (S. 434 1. Fussnote), die 11 mit \textit{U} bezeichneten inbezug auf den bei \(79^0\,10'\) AR. \(-\,30^0\,50'\) Dekl. gelegenen graphisch-abzählend ermittelten Antiapex (S. 451—452) ungünstig (»retrograd«, S. 409).]
}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{460}\HistoricalHead{455}{R}{APEXBERECHNUNGEN VOM JAHRE 1838.}
\begin{center}\large [III) S.~455---480: TABELLARISCHE ÜBERSICHT\\ ZUR APEX-BERECHNUNG AUS 390 STERNEN NACH DER\\ GAUSS-BRAVAIS-AIRYSCHEN METHODE (FRÜHJAHR 1838\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup).]\end{center}

\begin{center}[\textls[120]{Äquinox 1792,5}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup.]\end{center}

\begin{center}\textsf{\textbf{[a) \textsc{Gauss}' Bezeichnungen in seinen Berechnungen und Tabellen vom Frühjahr 1838\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup.]}}\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Im Gegensatz zu den vorläufigen Apexberechnungen im Jahre 1822 legt \textsc{Gauss} im Jahre 1838 allen Apexberechnungen das Äquinox 1792,5 zugrunde, vgl. die Bemerkungen zu [68], S.~456.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{In seinem \textit{4. Apex-Briefe}, S.~424, benutzt \textsc{Gauss} \textit{andere} Bezeichnungen.]}\endgroup

\begin{center}[\textit{1}) \textit{Allgemeine Bezeichnungen für beide Apexberechnungen.}]\end{center}

\[
\text{[67]}\;\left\{\begin{minipage}[c]{0.88\linewidth}\setlength{\parindent}{0pt}
\par\noindent\hangindent=5em\hangafter=1 [Sternort \(=\alpha,\delta\) (Äquinox 1792,5, siehe Beispiel S.~456 bei [68])\\ bzw. \(x, y, z\) auf der heliozentrischen Einheitskugel (aus \(\alpha\) und \(\delta\) berechnet nach den Formeln [72], S.~467);
\par\noindent\hangindent=5em\hangafter=1 Eigenbewegung eines Sterns in einem Jahre (vgl. die Beispiele [69] und [69\,a], S.~457) \(=\varepsilon_{\alpha}, \varepsilon_{\delta}\)\\ bzw. ihr Betrag \(=\Delta s\) (S.~471 \(r\) genannt), ihr Positionswinkel \(=\psi^0\);
\par\noindent\hangindent=5em\hangafter=1 Hilfsgrössen \(u\) und \(h\) definiert durch [71], S.~467;
\par\noindent\hangindent=5em\hangafter=1 Richtungscosinusse der Eigenbewegung eines Sterns \(=\xi, \eta, \zeta\) (berechnet nach den Formeln [71], S.~467);
\par\noindent\begin{minipage}[c]{0.36\linewidth}lineare Geschwindigkeit\\ \hspace*{\fill}der Sonne \(=\boldsymbol{R}\),\\ ihre Komponenten\\ \hspace*{\fill}\(=-\boldsymbol{X}, -\boldsymbol{Y}, -\boldsymbol{Z}\),\end{minipage}$\left\{\begin{minipage}[c]{0.6\linewidth}in Teilen der mittleren zum Visionsradius senkrechten linearen Eigenbewegungskomponente der benutzten Sterne. \(\boldsymbol{X}\), \(\boldsymbol{Y}\), \(\boldsymbol{Z}\) werden durch Elimination aus den \textsc{Gauss-Bravais-Airy}schen Apexformeln [73], S.~467 erhalten.\end{minipage}\right.$
\par\noindent$\left.\begin{array}{@{}l@{}}\text{Antiapex }=\boldsymbol{A},\ \boldsymbol{D}\\ \text{Apex }=180^0+\boldsymbol{A},\ -\boldsymbol{D}\end{array}\right\}$ (1792,5) berechnet nach [74], S.~467.
\par\noindent\hangindent=8em\hangafter=1 1. bis 39. »Dekade« der nach abnehmendem Betrage \(\Delta s\) ihrer Eigenbewegung geordneten 390 Sterne laut deren Rangliste, S.~462---465;
\par\noindent\hangindent=5em\hangafter=1 \(m=\) Anzahl der jeweils benutzten Sterne (S.~471 unten, Spalte 18\,a);
\par\noindent\hangindent=8em\hangafter=1 \(\Omega=\) Quadratsumme der übrigbleibenden (als Pekuliarbewegungen der Sterne gedeuteten) Fehler (vgl. [75], S.~467, u. S.~480).]
\end{minipage}\right.
\]
\clearpage\SourceLeaf{461}\HistoricalHead{456}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL B: TABELLEN.}
\textit{[2) Sonderbezeichnungen für die zweite Apexberechnung (S. 475—480), bei welcher \textsc{Gauss} die 390 Sterne je nach ihrem Abstande \(\vartheta\) von dem bei der ersten Berechnung (S. 444 und 471) erhaltenen Apex \(261^0\,51'\,7''+27^0\,5'\,52''\) (Äquinox 1792,5) in fünf parallaktische Zonen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Nach modernem Sprachgebrauch.]}\endgroup, sog. »Classen«\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Nähere Angaben über \textsc{Gauss}' »Classen« siehe in der Fussnote auf den Seiten 478—479]}\endgroup, gruppiert:]}
\[
\text{[67\,a]}\qquad\left\{\parbox[c]{.6\textwidth}{\raggedright\setlength{\parindent}{0pt}%
\hangindent=5em\hangafter=1 [\(\vartheta=\) Apexdistanz eines Sterns\textsuperscript{*)};\par
\hangindent=5em\hangafter=1 \(\psi^0=\) Positionswinkel seiner \textit{beobachteten} Eigenbewegung;\par
\hangindent=5em\hangafter=1 \(\psi=\) Positionswinkel seiner zum Antiapex gerichteten »\textit{parallaktischen} Bewegung«\textsuperscript{*)};\par
\hangindent=5em\hangafter=1 \(\omega=\psi-\psi^0\);\par
\hangindent=5em\hangafter=1 »Classe 1—5« eines Sterns\textsuperscript{**)} je nach dem absoluten Betrage \(|90^0-\vartheta|\) seiner »parallaktischen Breite«\textsuperscript{*)}.]}\right\}\quad\parbox[c]{7em}{\centering [bezogen auf\\den Apex\\\(261^0\,51'\,7''\)\\\(+27^0\,5'\,52''\)\\(1792,5).]}
\]
\begin{center}\textsf{\textbf{[b) \textsc{Gauss}' Berechnung der Eigenbewegungsgrössen \(\Delta s\) und \(\psi^0\) für jeden Stern.}}]\end{center}
\begin{center}[Rechnungsbeispiel: \(\delta\) \textls[120]{Cassiopeae}.]\end{center}
\[
\text{[68]}\qquad\left\{\begin{tabular}{c|c|c}
\hline\hline
\begin{tabular}{@{}c@{}}{}[Epoche und Äquinox\\(Katalog-No.)]\end{tabular} & {}[Rektaszension] & {}[Deklination]\\
\hline\hline
\begin{tabular}{@{}c@{}}{}[1830,0]\\{}[(Åbo No. 36)]\end{tabular} & \(\left\{\begin{array}{r}1^{\mathrm{h}}\,14^{\mathrm{m}}\,45\overset{\mathrm{s}}{,}91\\=18^0\,41'\,28\overset{\prime\prime}{,}7\end{array}\right\}\) & \(+59^0\,20'\,54\overset{\prime\prime}{,}1\)\\
\begin{tabular}{@{}c@{}}{}[1755,0]\\{}[(Bradley No. 180)]\end{tabular} & \(17^0\,30'\;\;6\overset{\prime\prime}{,}0\) & \(+58^0\,57'\;\;8\overset{\prime\prime}{,}1\)\\
\hline
\begin{tabular}{@{}c@{}}{}[1792,5 (Mittelwert)]\\{}[jährliche E.-B. (Åbo)]\end{tabular} & \begin{tabular}{@{}l@{}}\(\alpha=18^0\;\;5'\,47''\)\\\(\varepsilon_\alpha=+0\overset{\prime\prime}{,}6345\)\end{tabular} & \begin{tabular}{@{}l@{}}\(\delta=+59^0\;\;9'\;\;1''\)\\\(\varepsilon_\delta=-0\overset{\prime\prime}{,}044\)\end{tabular}
\end{tabular}\right.
\]
\hspace*{4em}[Bemerkungen zu [68]:

Als Äquinox benutzt \textsc{Gauss} bei seinen Apexberechnungen jeweils das arithmetische Mittel aus den Äquinoktien der beiden Sternkataloge, aus deren Vergleichung die Eigenbewegungen der Sterne erhalten worden sind. Im Jahre 1822 benutzt \textsc{Gauss} die Kataloge von \textsc{Bradley-Bessel} (Äquinox 1755,0) und \textsc{Piazzi} (Äqu. 1800,0), berechnet also den Apex im Äquinox 1777,5, wie er in seinen Briefen S. 423 und S. 435 selbst erwähnt. Im Jahre 1838 hingegen vergleicht er \textsc{Bradley-Bessel} mit \textsc{Argelanders} Åboer Katalog (Äquinox 1830,0) und bezieht dementsprechend den Apex auf das Äquinox 1792,5.

Rektaszension und Deklination der Sterne reduziert \textsc{Gauss} auf Epoche und Äquinox 1792,5, indem er zwischen beiden Katalogörtern des Sterns das arithmetische Mittel nimmt. Die Komponenten der Eigenbewegung \(\varepsilon_\alpha\) und \(\varepsilon_\delta\) entnimmt \textsc{Gauss} in der Regel unverändert dem Åboer Sternkatalog; bei einigen wenigen Sternen nimmt er jedoch kleine Abänderungen an den Åboer Eigenbewegungen vor, vielleicht durch
\clearpage\SourceLeaf{462}\HistoricalHead{457}{R}{BERECHNUNG DER EIGENBEWEGUNGEN.}\HistoricalFoot{XI1.}{58}
\noindent\textsc{Argelanders} dem Åboer Katalog beigegebene »Annotationes« veranlasst. \textsc{Gauss}' ausführlicher Katalog der \(\alpha\), \(\delta\), \(\varepsilon_\alpha\), \(\varepsilon_\delta\) der 390 Åboer Sterne befindet sich in seinem handschriftlichen Nachlass im Oktavheft No.~35.\,b, betitelt »Beobachtungen und Rechnungen XI. b\('' \), S. 4---10, und kann hier nicht zum Abdruck kommen.]

[Aus \(\delta\), \(\varepsilon_\alpha\) und \(\varepsilon_\delta\) berechnet \textsc{Gauss} nach bekannten Formeln \(\psi^0\) und \(\Delta s\) beispielsweise für \(\delta\) Cassiopeae wie folgt\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Nur das in [69] und [69\,a] mit einer Doppellinie Umrahmte steht in \textsc{Gauss}' Papieren; was ausserhalb der umrahmten Täfelchen steht, ist also lediglich erläuternder Zusatz des Bearbeiters.]}\endgroup:]
\[
[69]\qquad\left\{\begin{array}{@{}l@{}}
{[}\log\cos\delta\ \ (1792{,}5)\\
\log\varepsilon_\alpha\ \text{in Bog.-Sek. pro Jahr}\\
\log\,(\varepsilon_\alpha\,.\cos\delta=\Delta s\,.\sin\psi^0)\\
\hfill\log\,(\varepsilon_\delta=\Delta s\,.\cos\psi^0)\hspace*{2.2em}\\
\hfill\log\sin\psi^0\hspace*{2.6em}\\
\hfill\psi^0\hspace*{4.6em}\\
\log\Delta s\ \ \text{(Bogen-Sek. pro Jahr)]}
\end{array}\right.\qquad
\begin{tabular}{||c||}
\hline\hline
9.70994\\
9.80243\\
9.51237\\
8.64345\,\(n\)\\
9.99607\\
97.42.\ \ 6\\
9.51630\\
\hline\hline
\end{tabular}
\]

[In dieser Weise verfährt \textsc{Gauss} bei jedem der 390 schon von \textsc{Argelander} zur Apexbestimmung ausgewählten stärkstbewegten Åboer Sterne. Nachstehend ein Ausschnitt aus \textsc{Gauss}' Originalzetteln\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup, der zugleich einen Rechenfehler\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Beim Stern Åbo No.~551 irrt sich \textsc{Gauss} beim Niederschreiben des Positionswinkels \(\psi^0\) um \(90^0\) (vgl. S. 461, 3. Fussnote) und rechnet (S. 461 links) mit dem falschen Werte \(67^0\,13'\,51''\) (statt \(157^0\,13'\,51''\)) weiter.]}\endgroup{} veranschaulicht:
\[\adjustbox{max width=\linewidth}{$\displaystyle 
[69\mathrm{a}]\;\left\{
\right\}\)} & \multicolumn{1}{c}{\(i\)} & \multicolumn{1}{c|}{\textit{175}} & \multicolumn{1}{c|}{\textit{85}} & \multicolumn{1}{c|}{\textit{47}} & \multicolumn{1}{c}{\textit{299}}\\
\end{tabular}\right.
$}\]

Die wahlweise Beschriftung der Zeile \(f\) in obigem Schema ist natürlich so zu verstehen, dass \textsc{Gauss} hier von Fall zu Fall den \textit{grösseren} der beiden Absolutwerte \(|\sin\psi^0|\) oder \(|\cos\psi^0|\) der Logarithmentafel entnimmt, damit ein Fehler im Werte von \(\psi^0\) möglichst wenig Einfluss auf den errechneten Wert von \(\Delta s\) gewinnt. Die von \textsc{Gauss} nach dem Rechenschema [69\,a] neu errechneten Eigenbewegungsgrössen \(\psi^0\) und \(\log\Delta s\) sind in nachstehendem Eigenbewegungskatalog (S. 458---461) zusammengestellt, und in der mit \textit{\textsc{Gauss}} überschriebenen Spalte ist die dem Betrage von \(\log\Delta s\) entsprechende \textit{\textsc{Gauss}sche Rangnummer} jedes Sterns für die Rangliste (S. 462---465) in \textit{Kursivdruck} beigesetzt.]
\clearpage\SourceLeaf{463}\HistoricalHead{458}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL B: TABELLEN.}
\begin{center}{\large\bfseries\sffamily [c) \textsc{Gauss}' Katalog der jährlichen Eigenbewegungen von 390 Åboer Sternen (S. 458--461)\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Äquinox 1792,5.} Eigenbewegungen über \(1\overset{\prime\prime}{.}0\) jährlich sind durch Fettdruck des Logarithmus, Eigenbewegungen unter \(0\overset{\prime\prime}{.}1\) durch Fettdruck der Kennziffer (8) des Logarithmus hervorgehoben. Über die letzteren Sterne, die dem Programm nach eigentlich auszuschliessen waren, vgl. \textsc{Gauss}' Brief vom 5. April 1838, S. 442, Zeile 1 von oben. Die von \textsc{Gauss} auf volle Bogensekunden und fünf Dezimalstellen berechneten Werte von \(\psi^0\) und log E.-B. sind hier zwecks Raumersparnis auf Zehntelbogenminuten und drei Dezimalstellen abgerundet. \textit{Die Rangummern der Sterne für die \textsc{Gauss}sche Rangliste (S. 462--465) sind stets kursivgedruckt.}]}\endgroup.]}\end{center}

\begin{center}\scriptsize
\adjustbox{max width=.32\linewidth}{
}
\end{center}
\clearpage\SourceLeaf{464}\HistoricalHead{459}{R}{KATALOG DER EIGENBEWEGUNGEN.}\HistoricalFoot{}{58*}
\begin{center}\textsf{\textbf{[c)\ \ \textsc{Gauss}' Katalog der jährlichen Eigenbewegungen von 390 Åboer Sternen (Fortsetzung).]}}\end{center}
\begingroup\scriptsize\setlength{\tabcolsep}{3pt}
\begin{center}
%
\end{center}
\endgroup
\noindent\rule{.3\textwidth}{.4pt}

{\small [*) Bei dem Stern Åbo No. 320 (\(\iota\) Virginis) läuft \textsc{Gauss} ein Rechenfehler unter, der, obzwar in seiner Wirkung geringfügig, seiner Besonderheit wegen hier angemerkt werden soll:
\begin{center}
%
\end{center}
\noindent Anscheinend ist \textsc{Gauss} bei diesem Stern, als er zum \(\log\operatorname{tang}\psi^0\) (\(9.01953\,n\)) den zugehörigen Winkel \(\psi^0\) auf-\par}
\clearpage\SourceLeaf{465}\HistoricalHead{460}{L}{BEWEGUNG DES SONNENSYSTEMS.\quad TEIL B: TABELLEN.}
\begin{center}\textbf{\textsf{[c) \textsc{Gauss}' Katalog der jährlichen Eigenbewegungen von 390 Åboer Sternen (Fortsetzung)\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup).]}}\end{center}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{schlug, aus der Tangens-Spalte seiner Logarithmentafel in die Cotangens-Spalte abgeirrt, weil in beiden Spalten zufällig auf derselben Seite dieselbe Mantisse (.01953), nur mit verschiedenen Kennziffern, vorkommt. \textsc{Argelander} hat für \(\psi^0\) nahezu den richtigen Wert. Wenn \textsc{Gauss} den Widerspruch seines Wertes für \(\psi^0\) mit demjenigen \textsc{Argelanders} überhaupt bemerkt hat, hat er den Fehler wahrscheinlich \textsc{Argelander} zur Last gelegt; jedenfalls rechnet \textsc{Gauss} mit dem falschen Werte (\(174^0\,32'\,20''\)) für \(\psi^0\) weiter (\textit{Rangnummer 101,} S. 463).]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Schluss des E.-B.-Kataloges siehe S. 461. Über die Bedeutung fettgedruckter Werte der Eigenbewegung siehe S. 458, Fussnote. Weitere Erläuterungen siehe in Teil C am Schluss dieser Abteilung.]}\endgroup
\begin{center}{\footnotesize\setlength{\tabcolsep}{3pt}
\adjustbox{max width=\linewidth}{
}}\end{center}
\clearpage\SourceLeaf{466}\HistoricalHead{461}{R}{AUFSTELLUNG DER GROSSEN RANGLISTE.}
\noindent\begin{minipage}[t]{.37\textwidth}
\begin{center}{\large\bfseries [c) \textsc{Gauss}' Katalog der Eigenbewegungen (Schluss).]}\end{center}
\begin{center}\small [\(339^0.09<\alpha<359^0.5\)]\end{center}
\vspace{-1ex}
\begin{center}\footnotesize
\adjustbox{max width=\linewidth}{%
}
\end{center}
\end{minipage}\hfill
\begin{minipage}[t]{.6\textwidth}
\begin{center}{\large\bfseries [d) Einer der Vorordnungszettel, mittels deren \textsc{Gauss} die Aufstellung seiner nachfolgenden Grossen Rangliste (S. 462—465) vorbereitet.]}\end{center}
[\textsc{Gauss} teilt seinen vorstehenden Katalog der Eigenbewegungen (S. 458—461) in Abschnitte von je 35 (zuletzt 40) Sternen und ordnet \textit{zunächst in jedem Abschnitt für sich} die Sterne nach ihrem »Range« um, d.\,h. nach abnehmendem Betrag ihrer Eigenbewegung. Nachstehend als Stichprobe, und zugleich als Beispiel zweier Flüchtigkeitsfehler\,*)\,**) der Vorordnungszettel mit den letzten 40 Sternen (Åbo No. 506—560) des Eigenbewegungskatalogs in ihrer Rangordnung (nur das Umrahmte steht bei \textsc{Gauss}):]

\smallskip
\noindent[70]\enspace\(\left\{\footnotesize
\begin{tabular}{!{\vrule width 1.5pt}c|r||c|r!{\vrule width 1.5pt}l}
\multicolumn{4}{c}{}&\\[-2.5ex]
\cline{1-4}\cline{1-4}
\multicolumn{1}{c|}{\shortstack{[Åbo\\No.]}} & \multicolumn{1}{c||}{[log E.-B.]} & \shortstack{[Åbo\\No.]} & \multicolumn{1}{c}{[log E.-B.]} & \\
\noalign{\global\arrayrulewidth=1.5pt}\cline{1-4}\noalign{\global\arrayrulewidth=0.4pt}
&&&&\\
540 & \textbf{0.31634} & 532 & 9.44183 & \\
558 & 0.12125 & 547 & 41019 & \\
542 & 9.87039 & 520 & 40007 & \\
552 & 78545 & 534 & 39894 & \\
530 & 74924 & 526 & 36577 & \\
524 & 71034 & 548 & 35036 & \\
533 & 69273 & 537 & 34353 & \\
508 & 67435 & 539 & 33853 & \\
551 & 65014 & 556 & 33664 & \\
559 & 63482 & 545 & 31781 & \\
&&&&\\
541 & 9.58780 & 515 & 9.31730 & \\
509 & 55887 & \textbf{540} & \textbf{9.31634} & [F\quad *)]\\
527 & 55323 & 514 & 31395 & \\
506 & 51923 & \underline{560} & 30707 & [**)]\\
513 & 50962 & 553 & 24219 & \\
517 & 49527 & 512 & 21987 & \\
531 & 48459 & 529 & 21965 & \\
544 & 46816 & 536 & 21764 & \\
550 & 45862 & 549 & 10705 & \\
538 & 44951 & 554 & 01149 & \\
&&&&\\
\noalign{\global\arrayrulewidth=1.5pt}\cline{1-4}\noalign{\global\arrayrulewidth=0.4pt}
\end{tabular}\right.\)
\end{minipage}

\bigskip
\noindent\rule{.3\textwidth}{.4pt}

{\small
[*) Den Stern Åbo No. 540 (= Bradley 3077, von \textsc{Gauss} »\textit{Anonyma}« genannt), dessen log E.-B. = \textbf{0}.31634, nimmt \textsc{Gauss} in obigem Vorordnungszettel, ausser an der ihm zukommenden Stelle an der Spitze der Liste, versehentlich noch einmal mit falscher Kennziffer (\textbf{9}.31634) an der am Rande mit F bezeichneten Stelle auf. Infolgedessen erscheint dieser Stern auch \textit{fälschlich zweimal} in \textsc{Gauss}' grosser Rangliste, nämlich unter den Rangnummern \textit{5} (richtig) und \textit{261} (falsch) (S. 462 und 464).]

[**) Der Stern
\begin{center}Åbo No. 546, dessen log E.-B. = 9.26095,\end{center}
\noindent müsste auf dem obigen Vorordnungszettel [70] seinem Range nach an der mit einem kurzen Strich gekennzeichneten Stelle zwischen den Sternen Åbo No. 560 und 553 stehen. \textsc{Gauss} übersieht ihn hier jedoch, sodass dieser Stern auch in \textsc{Gauss}' Rangliste fehlt und für \textsc{Gauss}' Apexberechnung \textit{verloren geht}. Seinem Range nach müsste er in \textsc{Gauss}' grosser Rangliste (S. 464) zwischen den Sternen mit den Rangnummern \textit{289} und \textit{290} stehen; der Bearbeiter bezeichnet ihn deshalb im obigen Eigenbewegungskatalog mit \textit{289\,A}.]

[***) Bei dem Stern Åbo No. 551 (= \(\lambda\) Andromedae) setzt \textsc{Gauss} (wie aus [69\,a], S. 457 ersichtlich ist) den Positionswinkel \(\psi^0\) der E.-B. \textit{um einen rechten Winkel falsch} an, und rechnet mit dem falschen Werte (\(67^0\,13'\,51''\)) weiter. Der richtige Wert ist gleich \(\psi^0=157^0\,13'\,51''\).]
}
\clearpage\SourceLeaf{467}\HistoricalHead{462}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL B: TABELLEN.}
\begin{center}\textbf{\textsf{[e) \textsc{Gauss}' grosse „Rangliste“\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Erläutert in der Fussnote S.~465.]}\endgroup{} der 390 stark bewegten Sterne (Frühjahr 1838) (Äquinox 1792,5) (S.~462-}}\end{center}

\begin{center}\textbf{\textsf{1.—5. Dekade}}\qquad \(5\overset{\prime\prime}{,}14>\text{\textbf{\textsf{E.-B.}}}>0\overset{\prime\prime}{,}59\)\end{center}
\begin{center}\scriptsize\setlength{\tabcolsep}{2pt}

\end{center}
\clearpage\SourceLeaf{468}\HistoricalHead{463}{R}{GROSSE RANGLISTE DER 390 ÅBOER STERNE.}

\begin{center}\textbf{\textsf{[e) \textsc{Gauss}' grosse „Rangliste“ der 390 stark bewegten Sterne (Fortsetzung).]}}\end{center}

\begin{center}\textbf{\textsf{11.---15. Dekade}}\hspace{4em}\textbf{\textsf{$0\overset{\mathrm{s}}{,}405>{}$\SourceUncertain{E -B.}{E.-B.}$\;>0\overset{\mathrm{s}}{,}322$}}\end{center}

\begin{center}\scriptsize\setlength{\tabcolsep}{2pt}
%
\end{center}
\clearpage\SourceLeaf{469}\HistoricalHead{464}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL B: TABELLEN.}
\begin{center}\textbf{[e) \textsc{Gauss}' grosse „Rangliste“ der 390 stark bewegten Sterne (Fortsetzung).]}\end{center}

\begin{center}\textbf{21.---25. Dekade}\qquad\qquad \(\mathbf{0\overset{\prime\prime}{,}255>}\) \textbf{E.-B.} \(\mathbf{>0\overset{\prime\prime}{,}214}\)\end{center}
\begin{center}\footnotesize
%
\end{center}
\clearpage\SourceLeaf{470}\HistoricalHead{465}{R}{GROSSE RANGLISTE (FORTSETZUNG).}\HistoricalFoot{XI1.}{59}
\begin{center}\textsf{\textbf{[e) \textsc{Gauss}' grosse „Rangliste“ der 390 stark bewegten Sterne (Schluss)\textsuperscript{*}).]}}\end{center}

\begin{center}\textsf{\textbf{31.---35. Dekade \(0\overset{\prime\prime}{,}174>\) E.-B. \(>0\overset{\prime\prime}{,}13\)}}\end{center}

\noindent\adjustbox{width=\textwidth,max totalheight=.86\textheight}{\setlength{\tabcolsep}{3pt}%
%
}

\medskip\noindent\rule{0.3\textwidth}{0.4pt}

{\small [*) Die Spalten 1, 2, 4, 6---9 sind aus verschiedenen \SourceUncertain{Na}{Nach-, the rest of the line cut off by the edge of the scan}lassstücken zusammengestellt, Spalte 3 und 5 sowie das \SourceUncertain{alpha}{alphabe-, the rest of the line cut off by the edge of the scan}tische Sternregister S. 466 sind Zutat des Bearbeiters. \SourceUncertain{Für}{Für die, the rest of the line cut off by the edge of the scan} in Spalte 5 mit \textsf{\textbf{H}}, \textsf{\textbf{M}}, \textsf{\textbf{N}}, \textsf{\textbf{P}}, --- oder \textsf{\textbf{V}} gekennzeichneten \SourceUncertain{St}{Sterne, the rest of the line cut off by the edge of the scan} wählt \textsc{Gauss} eine \textsf{\textbf{andere}}, auf S. 473 angegebene \textsf{\textbf{\SourceUncertain{Benenn}{Benennung, the rest of the line cut off by the edge of the scan}}} \textsf{\textbf{Rechenfehler}} und \textsf{\textbf{Versehen}} sind durch \textit{Kursivdruck} und \SourceUncertain{}{a further word (die?), cut off by the edge of the scan} Signatur \textsf{\textbf{F}} bzw. \(\ast\) gekennzeichnet und S .474 berichtigt. \SourceUncertain{Ü}{Über, the rest of the line cut off by the edge of the scan} \(\boldsymbol{\vartheta}\) (Apexdistanz), \(\boldsymbol{\psi}\) und \(\boldsymbol{\omega}\) vgl. S. 475, über die »\textsf{\textbf{Klasse}}« \SourceUncertain{(Spal}{(Spalte 7), the rest of the line cut off by the edge of the scan} S. 478---479 unten. »\textsf{\textbf{u}}« (= ungünstig) bedeutet, das \(|\omega|\) \SourceUncertain{\(>\)}{\(>\) and the rest of the line, cut off by the edge of the scan}\par}
\clearpage\SourceLeaf{471}\HistoricalHead{466}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL B: TABELLEN.}
\begin{center}[\textbf{\textit{f}}) \textbf{Sternbild-Register zu vorstehender Rangliste (S. 462--465)}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die nach Stern\textit{katalogen} benannten Sterne No. \textit{5. 9. 24. 26. 34. 73. 79. 88. 89. 97. 100. 121. 124. 167. 170. 176. 199. 214. 221. 261. 298. 301. 307. 318. 341. 351} der Rangliste sind hier nicht aufgeführt.]}\endgroup.]\end{center}
\begingroup\footnotesize\setlength{\tabcolsep}{1.5pt}
\noindent\rule{\textwidth}{0.8pt}\\
\noindent\makebox[0.6\textwidth][c]{\textit{Die Nummern in der Rangliste sind kursiv gedruckt}}\\[-2pt]
\noindent\rule{0.6\textwidth}{0.4pt}\par\smallskip
\noindent\begin{minipage}[t]{0.195\textwidth}
\noindent\textbf{Andromedae}\hfill And\\
\adjustbox{max width=\linewidth}{
}\\
siehe auch Crateris\par\smallskip
\noindent\textbf{Lacertae}\hfill Lac\\
\adjustbox{max width=\linewidth}{\begin{tabular}{@{}rlr@{}}
3&$\beta$&\textit{263}
\end{tabular}%
}
\end{minipage}
\par\endgroup
\clearpage\SourceLeaf{472}\HistoricalHead{467}{R}{AUFSTELLUNG DER NORMALGLEICHUNGEN.}\HistoricalFoot{}{59*}
\begingroup
\GaussNewcommand{\Bd}[1]{\multicolumn{1}{c@{\hspace{\tabcolsep}\vrule width 1.5pt\hspace{\tabcolsep}}}{#1}}
\GaussNewcommand{\Nd}[1]{\multicolumn{1}{c}{#1}}
\GaussNewcommand{\ThickRule}[1]{\noalign{\global\arrayrulewidth=1.5pt}\cline{#1}\noalign{\global\arrayrulewidth=.4pt}}
\begin{center}\textbf{[g) Aufstellung der Normalgleichungen zur rangweisen Apexberechnung.]}\\
{[}Bezeichnungen siehe Seite 455. Äquinox 1792,5.]\end{center}
\begin{center}[Rechnungsbeispiel: \(\delta\) \textls[120]{Cassiopeae}\textsuperscript{**}).\end{center}
Dieser Stern steht infolge eines Versehens (S. 474) \textit{zweimal} in der Rangliste (S. 462---465), nämlich unter \textit{No. 303} und \textit{Nr. 141}. Aus der Gegenüberstellung beider Berechnungen erkennt man die hier durch \textit{Kursivdruck} hervorgehobenen Flüchtigkeitsfehler: in der 31. Dekade bei \(\log\eta\), in der 15. Dekade bei \(\alpha-u\), wo G. bei den Bogenminuten \(u\) versehentlich von \(\delta\) statt von \(\alpha\) abzieht.
\begin{center}
\adjustbox{max width=\linewidth}{
}
\end{center}
\begin{center}\textls[120]{\SourceUncertain{Ubersicht}{Übersicht}.}\end{center}
\textsc{Gauss} berechnet für jeden einzelnen Stern (\(\alpha\), \(\delta\)) \SourceUncertain{dessen}{d…, the rest lost at the right edge of the scan} Koordinaten \(x\), \(y\), \(z\), sowie die Richtungskosinusse \SourceUncertain{\(\xi\), \(\eta\), \(\zeta\)}{a fragment of \(\xi\), the rest lost} seiner Eigenbewegung nach untenstehenden \SourceUncertain{Formeln [72]}{Formel…, the rest lost} und [71], und dann aus den zehn Sternen jeder \SourceUncertain{Rangdekade}{Rang…, the rest lost} (S. 462---465) einen Antiapex (A, D) nach \SourceUncertain{untenstehenden}{untensteh…, the rest lost} Formeln [73] und [74]. Die Koeffizienten und die \SourceUncertain{Resultate}{Re…, the rest lost} aus allen Rangdekaden sind S. 468---469 abgedruckt\SourceUncertain{. Ent}{lost}sprechend behandelt \textsc{Gauss} Gruppen von je 30, 60, \SourceUncertain{90,}{9…, the rest lost} 150, 180 und allen 390 Sternen (S. 470---471).
\[
[71]\;\left\{\begin{array}{r@{\;}c@{\;}r|r@{\;}c@{\;}l}
\multicolumn{3}{c|}{\textit{Hilfsgrössen u und h:}} & \multicolumn{3}{c}{\textit{Richtungskosinu\SourceUncertain{sse}{lost}}}\\
h\,.\cos u & = & \sin\delta\,.\cos\psi^0 & \xi & = & -h\,.\cos\,(\alpha-u\text{\SourceUncertain{)}{lost}}\\
h\,.\sin u & = & \sin\psi^0 & \eta & = & -h\,.\sin\,(\alpha-u\text{\SourceUncertain{)}{lost}}\\
\multicolumn{3}{c|}{h\text{ positiv}} & \zeta & = & \cos\delta\,.\cos\psi^0
\end{array}\right.
\]
\begin{center}\rule{.8\linewidth}{.4pt}\end{center}
\[
[72]\qquad\left\{\begin{array}{r@{\;}c@{\;}l}
x & = & \cos\delta\,.\cos\alpha\\
y & = & \cos\delta\,.\sin\alpha\\
z & = & \sin\delta
\end{array}\right.
\]
\begin{center}\rule{.8\linewidth}{.4pt}\end{center}
\begin{center}\textit{Normalgleichungen}\textsuperscript{*}):\end{center}
\[
[73]\;\left\{\begin{array}{l@{\;}c@{\;}lll}
\Sigma\xi & = & X.\Sigma(y^2+z^2) & -Y.\Sigma xy & -Z.\Sigma x\text{\SourceUncertain{\(z\)}{z, half cut off}}\\
\Sigma\eta & = & -X.\Sigma xy & +Y.\Sigma(x^2+z^2) & -Z.\Sigma y\text{\SourceUncertain{\(z\)}{z, half cut off}}\\
\Sigma\zeta & = & -X.\Sigma xz & -Y.\Sigma yz & +Z.\Sigma(x^2\text{\SourceUncertain{\(+y^2)\)}{lost}}
\end{array}\right.
\]
\begin{center}\rule{.8\linewidth}{.4pt}\end{center}
\[
[74]\qquad\left\{\begin{array}{r@{\;}c@{\;}l}
X & = & R\,.\cos D\,.\cos A\\
Y & = & R\,.\cos D\,.\sin A\\
Z & = & R\,.\sin D
\end{array}\right.
\]
Zur Theorie vgl. Anmerkung 36) in Teil C am \SourceUncertain{Schluss}{Sc…, the rest lost} dieser Abteilung.]

\noindent\rule{.4\linewidth}{.4pt}

[\textsuperscript{*}) Die Normalgleichungen [73] treten bereits S. \SourceUncertain{}{page number lost at the right edge} bei [34] in anderer Bezeichnung auf und entsprechen \SourceUncertain{denen}{de…, the rest lost} von \textsc{Bravais} und \textsc{Airy}. Über die wirkliche \SourceUncertain{Berechnung}{Berech…, the rest lost} der Summe der Fehlerquadrate
\[
[75]\quad\Omega=\text{Minimum}=m-X\Sigma\xi-Y\Sigma\eta-Z\Sigma\zeta
\]
\noindent vgl. das Eliminationsbeispiel S. 480.]

[\textsuperscript{**}) Nach dem in der linken Spalte \SourceUncertain{abgedruckten}{abgedruck…, the rest lost} Rechenschema behandelt \textsc{Gauss} alle Sterne der 7.---\SourceUncertain{12.,}{lost} 19.---27., 31.---36. und der 38. Rangdekade (S. 462---465), während er für die Sterne der 1.---6., 13.---18., 28.---30. \SourceUncertain{und}{a fragment, the rest lost} 37.---39. Dekade ein anderes, weniger gedrängtes Rechenschema verwendet. Die 38. Dekade hat \textsc{Gauss}, wohl nur \SourceUncertain{ver}{v…, the rest lost}sehentlich, zweimal gerechnet. Die errechneten Dekadensummen \(\Sigma\xi\) bis \(\Sigma xy\) siehe S. 468, die Eliminations-\SourceUncertain{Ergebnisse}{Ergebn…, the rest lost} S. 469, ein Eliminationsbeispiel S. 480. Nur das \textit{mit fetten Linien Umrahmte} steht in \textsc{Gauss}' Papieren; das Übrige \SourceUncertain{auf}{a fragment, the rest lost} dieser Seite ist Zutat oder Rekonstruktion des Bearbeiters.]
\clearpage\endgroup
\clearpage\SourceLeaf{473}\HistoricalHead{468}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL B: TABELLEN.}
\begin{center}{\large\textsf{\textbf{[$\boldsymbol{\mathfrak{h}}$) (S. 468---472) Rangweise Apexberechnung *).]}}}\end{center}
\begin{center}\textsf{\textbf{[$\boldsymbol{\mathfrak{h}}$\,1) Gleichungs-Koeffizienten aus je 10 Sternen der Rangliste (S. 462---465)\,*):]}}\end{center}
\begin{center}\scriptsize\setlength{\tabcolsep}{2.5pt}

\end{center}
\noindent\rule{.3\textwidth}{.4pt}

{\small\hfill[*) Einige \textbf{\textit{Fehlergebnisse}} sind S. 468---471 \textbf{\textit{kursivgedruckt}}; Näheres S. 470 (Fussnote) u. S. 472 links.]}
\clearpage\SourceLeaf{474}\HistoricalHead{469}{R}{RANGWEISE APEXBERECHNUNG AUS ZEHN STERNEN.}
\begin{center}[\textsf{\textbf{h\,2)}} \textsf{\textbf{Apices}} ({\footnotesize 1792,5}) \textsf{\textbf{aus je 10 Sternen der Rangliste}} (Briefstelle S.~{\footnotesize 442})\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Erläuterungen S.~{\footnotesize 467} rechts und S.~{\footnotesize 472} rechts.]}\endgroup:]\end{center}
\begin{center}\resizebox{\textwidth}{!}{\setlength{\tabcolsep}{3pt}%
\begin{tabular}{r||l|l|l||l|l|c||c||c|l}
\hline\hline
\multicolumn{4}{c||}{\begin{tabular}{@{}c@{}}$-X$, $-Y$, $-Z$\\$=$ Geschwindigkeit der Sonne\end{tabular}} & \multicolumn{2}{c|}{{\boldmath$180^0+A$}, {\boldmath$-D$} $=$ \textsf{\textbf{Apex}}} & \multicolumn{1}{c||}{\begin{tabular}{@{}c@{}}Geschwindig-\\keit der Sonne\end{tabular}} & \multicolumn{3}{c}{\begin{tabular}{@{}c@{}}$\Omega$ $=$ kleinste Summe\\der zehn Fehlerquadrate\end{tabular}}\\
\hline
\multicolumn{1}{c||}{12} & \multicolumn{1}{c|}{13} & \multicolumn{1}{c|}{14} & \multicolumn{1}{c||}{15} & \multicolumn{1}{c|}{16} & \multicolumn{1}{c|}{17} & 18 & 19 & 20 & \multicolumn{1}{c}{21}\\
\hline
\rotatebox{90}{\textsf{\textbf{Dekade}}} & \multicolumn{1}{c|}{\textsf{\textbf{log}} {\boldmath$X$}} & \multicolumn{1}{c|}{\textsf{\textbf{log}} {\boldmath$Y$}} & \multicolumn{1}{c||}{\textsf{\textbf{log}} {\boldmath$Z$}} & \multicolumn{1}{c|}{{\boldmath$180^0+A$}} & \multicolumn{1}{c|}{{\boldmath$-D$}} & \textsf{\textbf{log}} {\boldmath$R$} & \begin{tabular}{@{}c@{}}{\boldmath${\varOmega}$}\\\textsf{\textbf{Minimum}}\end{tabular} & \rotatebox{90}{\textsf{\textbf{Dekade}}} & \multicolumn{1}{c}{{\boldmath${\varSigma\varOmega}$}}\\
\hline\hline
\noalign{\vskip 1ex}
\textbf{1} & 9.54581 & 9.64140 & 9.67654$\boldsymbol{n}$ & \textbf{231}$^{\mathbf{0}}$\textbf{15}$'$\textbf{18}$''$ & {\boldmath$+40^0\,13'\,12''$} & 9.86649 & 6.86170 & \textbf{1} & \\
\textbf{2} & 9.12552 & 9.81174 & 9\,75760$\boldsymbol{n}$ & \textbf{258 21 44} & {\boldmath$+40\ 50\ 53$} & 9.94198 & 4.88507 & \textbf{2} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,20.23529\\
\textbf{3} & 9.32445$\boldsymbol{n}$ & 9.63587 & 9.26483$\boldsymbol{n}$ & \textbf{296 \phantom{0}1 15} & {\boldmath$+20\ 55\ 40$} & 9.71192 & 8.48852 & \textbf{3} & \\
\textbf{4} & 9.61254 & 9.82115 & 9.41874$\boldsymbol{n}$ & \textbf{238 15 36} & {\boldmath$+18\ 36\ 30$} & 9.91482 & 6.24580 & \textbf{4} & \\
\textbf{5} & 9.48737 & 9.65034 & 9.62737$\boldsymbol{n}$ & \textbf{235 30 22} & {\boldmath$+38\ \ \ 0\ 51$} & 9.83790 & 7.31201 & \textbf{5} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,21.01774\\
\textbf{6} & 9.14654 & 9.46161 & 9.70202$\boldsymbol{n}$ & \textbf{244 10 \phantom{0}7} & {\boldmath$+57\ 25\ 58$} & 9.77631 & 7.45993 & \textbf{6} & \\
\noalign{\vskip 1.5ex}
\textbf{7} & 9.23549 & 9.76878 & 9.69588$\boldsymbol{n}$ & \textbf{253 40 30} & {\boldmath$+39\ \ \ 3\ 20$} & 9.89649 & 5.64192 & \textbf{7} & \\
\textbf{8} & 8.76766 & 9.79842 & 9.82370$\boldsymbol{n}$ & \textbf{264 40 39} & {\boldmath$+46\ 32\ 34$} & 9.96283 & 4.99370 & \textbf{8} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,15.92304\\
\textbf{9} & 8.89439 & 9.81559 & 9.63084$\boldsymbol{n}$ & \textbf{263 \phantom{0}9 48} & {\boldmath$+32\ 58\ 38$} & 9.89498 & 5.28742 & \textbf{9} & \\
\textbf{10} & 8.34729 & 9\,74519 & 9.87219$\boldsymbol{n}$ & \textbf{267 42 33} & {\boldmath$+53\ 14\ 18$} & 9.96849 & 3.46899 & \textbf{10} & \\
\textbf{11} & 9.62950 & 9.88977 & 9.59461$\boldsymbol{n}$ & \textbf{241 13 28} & {\boldmath$+23\ 57\ \ \ 0$} & 9.98615 & 3.92025 & \textbf{11} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,\phantom{1}9.71266\\
\textbf{12} & 9.15872 & 0.02333 & 8.78547$\boldsymbol{n}$ & \textbf{262 13 22} & {\boldmath$+\ \ 3\ 16\ 45$} & 0.02805 & 2.32342 & \textbf{12} & \\
\noalign{\vskip 1.5ex}
\textbf{13} & 9.61121 & 8.48536$\boldsymbol{n}$ & 9.84230$\boldsymbol{n}$ & \textbf{175 43 11}$\ast$ & {\boldmath$+59\ 30\ \ \ 6$}$\ast$ & 9.90697 & 5.40983 & \textbf{13} & \\
\textbf{14} & 9.74958 & 9.53223 & 9.82480$\boldsymbol{n}$ & \textbf{212 59 45}$\ast$ & {\boldmath$+44\ 54\ 35$} & 9.97600 & 5.11408 & \textbf{14} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,15.38057\\
\textbf{15} & 9.55341 & 9.83951 & 9.55484$\boldsymbol{n}$ & \textbf{242 38 21} & {\boldmath$+24\ 45\ 18$} & 9.93289 & 4.85666 & \textbf{15} & \\
\textbf{16} & 8.95762$\boldsymbol{n}$ & 9.46407 & 9.69339$\boldsymbol{n}$ & \textbf{287 18 19} & {\boldmath$+58\ 17\ 43$} & 9.76358 & 7.58189 & \textbf{16} & \\
\textbf{17} & 9.29693$\boldsymbol{n}$ & 9.98623 & 9.56833$\boldsymbol{n}$ & \textbf{281 33 28} & {\boldmath$+20\ 31\ 14$} & 0.02359 & 2.81100 & \textbf{17} & \smash{\raisebox{-1.2ex}{$\left.\rule[-4.6ex]{0pt}{9.6ex}\right\}$}}\,(\textit{14.97449})\\
(\textit{18} & \textit{9.16450} & \textit{9.90132} & \textit{8.97764}$\boldsymbol{n}$ & \textit{259 36 46} & $+$ \textit{6 41 16} & \textit{9.91146} & \textit{4.58160} & \textit{18}) & \phantom{$\}$}\,\phantom{(}16.79630\\
\textbf{18} & 9.44800 & 9.76406 & 9.38661$\boldsymbol{n}$ & \textbf{244 13 11} & {\boldmath$+20\ 41\ \ \ 9$} & 9.83853 & 6.40341 & \textbf{18} & \\
\noalign{\vskip 1.5ex}
\textbf{19} & 8.94108 & 9.92250 & 9.36600$\boldsymbol{n}$ & \textbf{264 \phantom{0}2 30} & {\boldmath$+15\ 26\ 14$} & 9.94081 & 4.84876 & \textbf{19} & \\
\textbf{20} & 8\,88017 & 9.82395 & 8.04197 & \textbf{263 30 24} & {\boldmath$-\ \ 0\ 56\ 25$} & 9.82680 & 6.61249 & \textbf{20} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,13.92\textit{3}10\\
\textbf{21} & 8.46928 & 0.02610 & 9.15931$\boldsymbol{n}$ & \textbf{268 24 39} & {\boldmath$+\ \ 7\ 44\ 10$} & 0.03023 & 2.46085 & \textbf{21} & \\
\textbf{22} & 9.50883$\boldsymbol{n}$ & 9.75538 & 9.64692$\boldsymbol{n}$ & \textbf{299 32 44} & {\boldmath$+34\ \ \ 7\ 32$} & 9.89795 & 4.60957 & \textbf{22} & \\
\textbf{23} & 9.03960 & 9.268\textit{7}1 & 9.85806$\boldsymbol{n}$ & \textbf{239 26 44} & {\boldmath$+73\ 21\ 51$}$\ast$ & 9.87663 & 5.19073 & \textbf{23} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,17.47310\\
\textbf{24} & 8.85853$\boldsymbol{n}$ & 9.43915 & 9.66880 & \textbf{284 42 59} & {\boldmath$-58\ 38\ 44$}$\ast$ & 9.7373\textit{7} & 7.67280 & \textbf{24} & \\
\noalign{\vskip 1.5ex}
\textbf{25} & 9.32041$\boldsymbol{n}$ & 9.52301 & 9.31658$\boldsymbol{n}$ & \textbf{302 \phantom{0}5 45}$\ast$ & {\boldmath$+27\ 4\mathit{7}\ 28$} & 9.64820 & 8.59147 & \textbf{25} & \\
\textbf{26} & 9.72473 & 9.50279 & 9.51723$\boldsymbol{n}$ & \textbf{210 57 31} & {\boldmath$+28\ \ \ 0\ 15$} & 9.84557 & 7.41233 & \textbf{26} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,21.49965\\
\textbf{27} & 9.28962 & 9.71186 & 9.70234$\boldsymbol{n}$ & \textbf{249 16 54} & {\boldmath$+42\ 27\ 37$} & 9.87298 & 5.49585 & \textbf{27} & \\
\textbf{28} & 8.78582$\boldsymbol{n}$ & 9.85648 & 8.92124 & \textbf{274 51 27} & {\boldmath$-\ \ 6\ 35\ 52$} & 9.86093 & 5.98303 & \textbf{28} & \\
\textbf{29} & 9.38592 & 9.66403 & 8.736\textit{89}$\boldsymbol{n}$ & \textbf{242 12 23} & {\boldmath$+\ \ 5\ 58\ 26$} & 9.71963 & 8.38830 & \textbf{29} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,20.21027\\
\textbf{30} & 9.31012 & 9\,85847 & 7.05974$\boldsymbol{n}$ & \textbf{254 12 11} & {\boldmath$+\ \ 0\ \ \ 5\ 15$} & 9.87519 & 5.83894 & \textbf{30} & \\
\noalign{\vskip 1.5ex}
\textbf{31} & 9\,25660 & 9\,64560 & 9.26782$\boldsymbol{n}$ & \textbf{247 47 20} & {\boldmath$+21\ 12\ \ \ 8$} & 9.70952 & 7.83684 & \textbf{31} & \\
\textbf{32} & 8.45373 & 9.73679 & 8.72785$\boldsymbol{n}$ & \textbf{267 \phantom{0}1 \phantom{0}1} & {\boldmath$+\ \ 5\ 35\ 15$} & 9.73945 & 8.20400 & \textbf{32} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,23.5600\textit{1}\\
\textbf{33} & 8.73630 & 9.79504 & 9.29192$\boldsymbol{n}$ & \textbf{265 \phantom{0}0 28} & {\boldmath$+17\ 22\ \ \ 5$} & 9.81695 & 7.51917 & \textbf{33} & \\
\textbf{34} & 9.30162 & 9.89277 & 9.77640$\boldsymbol{n}$ & \textbf{255 37 17} & {\boldmath$+36\ 32\ 16$} & 0.00162 & 3.27678 & \textbf{34} & \\
\textbf{35} & 8.76844$\boldsymbol{n}$ & 9.79493 & 9.35823 & \textbf{275 22} \textit{\textbf{09}} & {\boldmath$-20\ \ \ 0\ 49$}$\ast$ & 9.82389 & 7.10009 & \textbf{35} & \smash{\raisebox{-1.2ex}{$\left.\rule[-4.6ex]{0pt}{9.6ex}\right\}$}}\,(\textit{19.19144})\\
(\textit{36} & \textit{9.44821}$\boldsymbol{n}$ & \textit{9.48489} & \textit{8.37745}$\boldsymbol{n}$ & \textit{312 35 \phantom{0}0} & $+$ \textit{3 17 26} & \textit{9.61856} & \textit{8.81457} & \textit{36}) & \phantom{$\}$}\,\phantom{(}18.95830\\
\textbf{36} & 9.48367$\boldsymbol{n}$ & 9.51059 & 8.78378$\boldsymbol{n}$ & \textbf{313 13 31}$\ast$ & {\boldmath$+\ \ 7\ 47\ \ \ 0$} & 9.65228 & 8.58143 & \textbf{36} & \\
\noalign{\vskip 1.5ex}
\textbf{37} & 9.04086$\boldsymbol{n}$ & 9.33881 & 9.44779$\boldsymbol{n}$ & \textbf{296 43 41} & {\boldmath$+48\ 56\ 19$} & 9.57042 & 9.18072 & \textbf{37} & \\
\textbf{38} & 8.78610 & 9.82256 & 8.30835 & \textbf{264 44 47} & {\boldmath$-\ \ 1\ 44\ 44$} & 9.82459 & 7.53411 & \textbf{38} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,20.92334\\
\textbf{39} & 8.90600 & 9.96868 & 9.02682$\boldsymbol{n}$ & \textbf{265 \phantom{0}3 10} & {\boldmath$+\ \ 6\ 29\ 53$} & 9.97310 & 4.20851 & \textbf{39} & \\
\noalign{\vskip 1ex}
\end{tabular}}\end{center}
\clearpage\SourceLeaf{475}\HistoricalHead{470}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL B: TABELLEN.}
\begin{center}\textsf{\textbf{[b 3) Gleichungs-Koeffizienten aus je 30 Sternen der Rangliste\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup:]}}\end{center}

\begin{center}\resizebox{\textwidth}{!}{%
}\end{center}

\bigskip
\begin{center}\textsf{\textbf{[b 5) Gleichungs-Koeffizienten aus je 60 oder mehr (m) Sternen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup:]}}\end{center}

\begin{center}\resizebox{\textwidth}{!}{%
%
}\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Bei der 18. und 36. Dekade (S. 468) hat \textsc{Gauss} seine anfänglich errechneten \textit{(kursiven)} Zahlenwerte der Gleichungskoeffizienten nachträglich berichtigt (aufrechte Ziffern). Diese Berichtigung führt ihn sinngemäss auch zu einer Neuberechnung der Koeffizienten beim \textit{6. und 12. Dreissig} (S. 470 oben). Hingegen lässt er den durch Einbeziehen der 18. und 36. Dekade mit ihren falschen Koeffizientenwerten begangenen Fehler bei den grossen Gruppen \textit{121—180} und \textit{301—390} (S. 470 unten) unberichtigt. Weitere Bemerkungen siehe S. 472.]}\endgroup
\clearpage\SourceLeaf{476}\HistoricalHead{471}{R}{RANGWEISE APEXBERECHNUNG AUS 30 ODER MEHR STERNEN.}
\begin{center}[\textbf{h 4)} \textbf{Apices} (1792,5) \textbf{aus je 30 Sternen der Rangliste} (Briefstelle S. 443 oben):]\end{center}

\begin{center}\resizebox{\textwidth}{!}{\footnotesize
\begin{tabular}{r||l|l|l||l|l|c||c|c||l}
\hline\hline
\multicolumn{4}{c||}{\begin{tabular}{@{}c@{}}$-X,\ -Y,\ -Z$\\ $=$ Geschwindigkeit der Sonne\end{tabular}} & \multicolumn{2}{c|}{{\boldmath$180^0+A,\ -D=$} \textbf{Apex}} & \multicolumn{1}{c||}{\begin{tabular}{@{}c@{}}Geschwindig-\\ keit der Sonne\end{tabular}} & \multicolumn{3}{c}{\begin{tabular}{@{}c@{}}$\Omega=$ \textbf{kleinste Summe}\\ \textbf{der 30 Fehlerquadrate}\end{tabular}}\\
\hline
12 & \multicolumn{1}{c|}{13} & \multicolumn{1}{c|}{14} & \multicolumn{1}{c||}{15} & \multicolumn{1}{c|}{16} & \multicolumn{1}{c|}{17} & 18 & 19 & 20 & \multicolumn{1}{c}{21}\\
\hline
 & \multicolumn{1}{c|}{\textbf{log} {\boldmath$X$}} & \multicolumn{1}{c|}{\textbf{log} {\boldmath$Y$}} & \multicolumn{1}{c||}{\textbf{log} {\boldmath$Z$}} & \multicolumn{1}{c|}{{\boldmath$180^0+A$}} & \multicolumn{1}{c|}{{\boldmath$-D$}} & \textbf{log} {\boldmath$R$} & {\boldmath${\varOmega}$} & \rotatebox{90}{\textbf{\textit{Dreissig}}} & \multicolumn{1}{c}{\begin{tabular}{@{}c@{}}\textbf{\textit{Nos. der}}\\ \textbf{\textit{Rangliste}}\end{tabular}}\\
\hline
 & & & & & & & & & \\
\textbf{1} & 8.93143 & 9.71254 & 9.61223\,\textbf{\textit{n}} & {\boldmath$260^0\,36'\ \phantom{0}3''$} & {\boldmath$+38^0\ 3'53''$} & 9.82226 & 21.92680 & \textbf{1} & \hfill\textbf{\textit{1---\phantom{0}30}}\\
\textbf{2} & 9.39188 & 9.67504 & 9.64159\,\textbf{\textit{n}} & {\boldmath$242\ 28\ 50$} & {\boldmath$+39\ 23\ 23$} & 9.83910 & 22 25705 & \textbf{2} & \hfill\textbf{\textit{31---\phantom{0}60}}\\
\textbf{3} & 8.96795 & 9.78934 & 9.72619\,\textbf{\textit{n}} & {\boldmath$261\ 25\ 14$} & {\boldmath$+40\ 31\ 48$} & 9.91338 & 16.21273 & \textbf{3} & \hfill\textbf{\textit{61---\phantom{0}90}}\\
\textbf{4} & 9.17521 & 9.89024 & 9.59857\,\textbf{\textit{n}} & {\boldmath$259\ \mathit{35}\ 26$} & {\boldmath$+26\ 38\ 28$} & 9.94690 & 12.88976 & \textbf{4} & \hfill\textbf{\textit{91---120}}\\
 & & & & & & & & & \\
\textbf{5} & 9.60164 & 9.50886 & 9.76652\,\textbf{\textit{n}} & {\boldmath$218\ 55\ 28{\ast}$} & {\boldmath$+48\ 40\ 24{\ast}$} & 9.89091 & 17.70518 & \textbf{5} & \hfill\textbf{\textit{121---150}}\\
\textit{6} & \textit{9.14527}\,\textbf{\textit{n}} & \textit{9.82569} & \textit{9.53636}\,\textbf{\textit{n}} & \textit{281 47 24} & \textit{+26 41 39} & \textit{9.88390} & \textit{17.34103} & \textit{6} & \smash{\raisebox{-.55\baselineskip}{$\left.\rule[-.9\baselineskip]{0pt}{1.9\baselineskip}\right\}$\,\textbf{\textit{151---180}}}}\\
\textbf{6} & 9.03468\,\textbf{\textit{n}} & 9.76987 & 9.58518\,\textbf{\textit{n}} & {\boldmath$280\ 25\ 32$} & {\boldmath$+32\ 44\ \phantom{0}0$} & 9.85220 & 18.92633 & \textbf{6} & \\
\textbf{7} & 8.91504 & 9.92940 & 9.16560\,\textbf{\textit{n}} & {\boldmath$264\ 28\ 27$} & {\boldmath$+\phantom{0}9\ 43\ 47$} & 9.93772 & 14.65823 & \textbf{7} & \hfill\textbf{\textit{181---210}}\\
\textbf{8} & 9.18285\,\textbf{\textit{n}} & 9.68743 & 9.42226\,\textbf{\textit{n}} & {\boldmath$287\ 22\ 31{\ast}$} & {\boldmath$+27\ 23\ 46$} & 9.75937 & 22.78534 & \textbf{8} & \hfill\textbf{\textit{211---240}}\\
 & & & & & & & & & \\
\textbf{9} & 9.30217 & 9.56496 & 9.49946\,\textbf{\textit{n}} & {\boldmath$241\ 21\ 52$} & {\boldmath$+37\ \phantom{0}2\ 46$} & 9.71954 & 23.44684 & \textbf{9} & \hfill\textbf{\textit{241---270}}\\
\textbf{10} & 9.19956 & 9.81358 & 8.35223 & {\boldmath$256\ 19\ 50$} & {\boldmath$-\phantom{0}1\ 55\,\mathit{30}{\ast}$} & 9.82630 & 20.87349 & \textbf{10} & \hfill\textbf{\textit{271---300}}\\
\textbf{11} & 8.94385 & 9.73340 & 9.13690\,\textbf{\textit{n}} & {\boldmath$260\ 46\ 43$} & {\boldmath$+14\ \phantom{0}2\ \phantom{0}0$} & 9.75221 & 23.78987 & \textbf{11} & \hfill\textbf{\textit{301---330}}\\
\textit{12} & \textit{8.76947}\,\textbf{\textit{n}} & \textit{9.76160} & \textit{8.93117}\,\textbf{\textit{n}} & \textit{275 48 51} & \textit{+\phantom{0}8 21 46} & \textit{9.76849} & \textit{22.56917} & \textit{12} & \smash{\raisebox{-.55\baselineskip}{$\left.\rule[-.9\baselineskip]{0pt}{1.9\baselineskip}\right\}$\,\textbf{\textit{331---360}}}}\\
\textbf{12} & 8.77953\,\textbf{\textit{n}} & 9.76717 & 9.00049\,\textbf{\textit{n}} & {\boldmath$275\ 52\ 28$} & {\boldmath$+\phantom{0}9\ 34\ 39$} & 9.77566 & 22.27315 & \textbf{12} & \\
\textbf{13} & 8.71864\,\textbf{\textit{n}} & 9.79411 & 9.12630\,\textbf{\textit{n}} & {\boldmath$274\ 48\ 16$} & {\boldmath$+12\ \phantom{0}5\ \phantom{0}9$} & 9.80537 & 23.17777 & \textbf{13} & \hfill\textbf{\textit{361---390}}\\
\end{tabular}}\end{center}

\vspace{2\baselineskip}
\begin{center}[\textbf{h 6)} \textbf{Apices aus je 60 oder mehr (\textit{m}) Sternen}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. zu Tabelle h 6) den auf S. 472 rechts unten gegebenen Nachtrag $\gamma$).]}\endgroup{} (Briefstelle [60] ffg., S. 443):]\end{center}

\begin{center}\resizebox{\textwidth}{!}{\footnotesize
}\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Zu dieser noch der Aufklärung bedürfenden Fussnote von \textsc{Gauss} vgl. die erste Fussnote S. 444.]}\endgroup
\clearpage\SourceLeaf{477}\HistoricalHead{472}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL B: TABELLEN.}
\begin{center}\large[\textit{Bemerkungen zu den Tabellen h\,1 bis h\,6, S. 468---471:}]\end{center}
\noindent\begin{minipage}[t]{.485\textwidth}\setlength{\parindent}{1.2em}
\begin{center}[\(\alpha\)) \textsf{\textbf{Berichtigungen.}}]\end{center}
[\(\alpha\)\,1) Beim Übertragen der Zahlenwerte aus den einzelnen Rechnungsblättern in die Tabellen h\,1 bis h\,6, S. 468---471, sind \textsc{Gauss} die folgenden Versehen untergelaufen:

\begin{center}\footnotesize
\adjustbox{max width=\linewidth}{
}
\end{center}

\textit{Mit den falschen Werten rechnet \textsc{Gauss} weiter; die falschen Ziffern sind in den Tabellen h\,1 bis h\,6 (S. 468---471) kursivgedruckt.}]

[\(\alpha\)\,2) Über die \textit{18. und 36. Dekade} sowie das \textit{6. und 12. Dreissig} vgl. die Fussnote S. 470.]
\end{minipage}\hfill
\begin{minipage}[t]{.485\textwidth}\setlength{\parindent}{1.2em}
\begin{center}[\(\beta\)) \textsf{\textbf{Erläuterungen.}}]\end{center}
[\(\beta\)\,1) \textit{In den Spalten 16---17} der Tabellen h\,2) und h\,4) sind diejenigen Rektaszensions- und Deklinationswerte \textit{durch ein Sternchen gekennzeichnet,} welche \textsc{Gauss} selbst in seinem Briefe an \textsc{Olbers} (S. 442---443 bei [56] bis [59]) als \textit{Extremwerte} besonders hervorhebt.]

[\(\beta\)\,2) \textit{Die Anzahl m der} für Tabelle h\,5) und h\,6), S. 470---471, \textit{benutzten Sterne} (60 bis 390) ist jeweils aus Spalte 18\,a, S. 471, zu ersehen.]

[\(\beta\)\,3) Bei der \textit{Eliminationsrechnung für die} 19. bis 21. Dekade sowie für das aus ihrer Vereinigung entstehende »\textit{7. Dreissig}« wendet \textsc{Gauss} ausnahmsweise \textit{sechsstellige} (sonst 5-stellige) Logarithmen an; bei der 19. bis 21. Dekade berechnet er den Antiapex aus nur 10 Sternen sogar auf \textit{Zehntelbogensekunden}

\begin{center}\footnotesize
\begin{tabular}{l|c|c}
& A & D \\
\hline
&& \\
19. Dekade & \(84^0\,\phantom{0}2'\,29\overset{\prime\prime}{,}7\) & \(-15^0\,26'\,14\overset{\prime\prime}{,}4\) \\
20.\quad\ » & 83\ \ 30\ \ 23,6 & \(+\)\ \ 0\ \ 56\ \ 25,4 \\
21.\quad\ » & 88\ \ 24\ \ 38,6 & \(-\)\ \ 7\ \ 44\ \ \ \ 9,6 \\
\end{tabular}
\end{center}

\noindent sonst nur auf \textit{volle} Bogensekunden.]

\begin{center}[\(\gamma\)) \textsf{\textbf{Nachtrag zu Tabelle h\,6), S. 471 unten:}}]\end{center}

\begin{center}\footnotesize
\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|lll}
\hline\hline
\begin{tabular}{@{}c@{}}[\textit{Nos. der}\\\textit{Rangliste:}]\end{tabular} & [\(\log X\)] & [\(\log Y\)] & [\(\log Z\)] \\
\hline\hline
&&& \\
\textit{1--- 60}*) & 9,20789 & 9,69539 & 9,60756\,\textbf{\textit{n}} \\
\textit{61---120}*) & 9,07893 & 9,84011 & 9,67139\,\textbf{\textit{n}} \\
\textit{121---180}*) & 9,06830 & 9,70110 & 9,66346\,\textbf{\textit{n}} \\
\textit{181---240}*) & 8,64281\,\textbf{\textit{n}} & 9,82146 & 9,30609\,\textbf{\textit{n}} \\
\textit{241---300}*) & 9,28161 & 9,69512 & 9,19067\,\textbf{\textit{n}} \\
\textit{301---390}\phantom{*)} & \multicolumn{3}{c}{fehlt im Nachlass} \\
&&& \\
\textit{1---120}**) & 9,16313 & 9,77847 & 9,64267\,\textbf{\textit{n}} \\
\textit{121---240}*) & 8,44693 & 9,76528 & 9,52481\,\textbf{\textit{n}} \\
\textit{241--390}*) & 8,82177 & 9,73848 & 9,15510\,\textbf{\textit{n}} \\
&&& \\
\textit{1---180}\(\dagger\)) & 8,98450 & 9,74942 & 9,66370\,\textbf{\textit{n}} \\
\textit{1---390}\(\dagger\dagger\)) & [8,91406 & 9,75819 & 9,47160\,\textbf{\textit{n}}] \\
\end{tabular}\end{adjustbox}
\end{center}
\end{minipage}

\medskip
\noindent\rule{.25\textwidth}{.4pt}\par
{\footnotesize
[*) Aus den Eliminationszetteln zusammengestellt.]

[**) Rechenfehler bei der Elimination.]

[\(\dagger\)) Auf das Titelblatt der von Dr. med. L. F. \textsc{Gazert} am 10. März 1838 in Göttingen verteidigten Doktoratsthesen geschrieben.]

[\(\dagger\dagger\)) Im Nachlass stehen nur die Richtungskosinusse
\[

\]
}
\clearpage\SourceLeaf{478}\HistoricalHead{473}{R}{ZUSÄTZE ZUR RANGWEISEN APEXBERECHNUNG.}\HistoricalFoot{XI1.}{60}
\begin{center}{\large\textsf{\textbf{[i) (S. 473--474) Zusätze zur grossen Rangliste auf S. 462--465.]}}}\end{center}
\begin{center}\textsf{\textbf{[i1) Abweichende Benennung einzelner Sterne durch G\textsc{auss}.]}}\end{center}
\noindent{\footnotesize
\begin{minipage}[t]{0.485\textwidth}\centering
\adjustbox{max width=\linewidth}{%
\end{minipage}}

\noindent\rule{0.25\textwidth}{.4pt}

{\small
[\textsuperscript{*}) Dieselben Signaturen H, M, N, P, --, V sind den betreffenden Sternen in Spalte 5 der grossen Rangliste auf Seite 462---465 beigesetzt.]

[\textsuperscript{**}) \textsc{Gauss} benutzt das \textit{alte} Sternverzeichnis von \textsc{Tobias Mayer}: »\textit{Fixarum Zodiacalium Catalogus novus ex observationibus Gottingensibus ad initium anni 1756 constructus. Auctore \textsc{Tobia Mayer}}«, erschienen in: »\textsc{Tobiae Mayeri} \textit{Opera inedita}, vol. 1, Gottingae 1775«. Neben die alten Sternnummern sind hier in eckigen Klammern die durchweg etwas höheren Sternnummern aus folgender \textit{Neubearbeitung} gesetzt: »\textit{\textsc{Tobias Mayer's} Sternverzeichniss, nach den Beobachtungen auf der Göttinger Sternwarte in den Jahren 1756---1760 neu bearbeitet von \textsc{Arthur Auwers}}, Leipzig 1894«.]

[\textsuperscript{***}) Der Stern Åbo No. 10 wird später versehentlich ausgelassen, vgl. S. 474, letzte Fussnote.]

[\dag) \textsc{Joseph Piazzi}, \textit{Praecipuarum stellarum inerrantium positiones mediae ineunte saeculo XIX ex observationibus habitis in specula Panormitana ab anno 1792 ad annum 1813.} Panormi 1814.]

[\dag\dag) Åbo No. 540 (Anonyma) \(=\) \textsc{Boss} 5976 wird versehentlich zweimal von \textsc{Gauss} in die Rangliste eingereiht, vgl. S. 461, erste Fussnote.]

[\dag\dag\dag) »\textit{d} Eridani« bedeutet bei \textsc{Gauss} \(\mathrm{o}^2\) Eridani, vgl. S. 453, Fussnote 1).]

[\textsuperscript{*}\dag) \textit{b} Vulpeculae wird bei der zonenweisen Apexberechnung (S. 475---480), wohl versehentlich, »6 Vulpeculae« genannt.]
}
\clearpage\SourceLeaf{479}\HistoricalHead{474}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL B: TABELLEN.}

\begin{center}{\sffamily\bfseries [12) Rechenfehler.]}\end{center}

\begin{center}\small
\adjustbox{max width=\linewidth}{
}
\end{center}

\begin{center}{\sffamily\bfseries [13) Sonstige Versehen beim Aufstellen der grossen Rangliste (S. 462---465):]}\\[2pt]
{[}\textit{Drei versehentlich doppelt}***) \textit{aufgenommene Sterne}:]\end{center}

\begin{center}\small
\adjustbox{max width=\linewidth}{%
}
\end{center}

\begin{center}{[}\textit{Drei versehentlich ausgelassene Sterne}:]\end{center}

\begin{center}\small
\adjustbox{max width=\linewidth}{%
\\
\end{tabular}}
\end{center}

\noindent\rule{.3\textwidth}{.4pt}

{\small
[*) Dieselben Signaturen F und $\ast$ sind in Spalte 5 der grossen Rangliste (S. 462---465) angewandt.]

[**) Über die Abkürzung der Namen der Sternbilder vgl. S. 466.]

[***) \textsc{Gauss} übersieht die Doppelaufnahme der drei genannten Sterne und führt daher für sie alle Rechnungen \textls[120]{zweimal}, unabhängig von einander, durch. Aus diesem Grunde ist einer von ihnen, $\delta$ Cassiopeae, auf S. 467 als Beispiel gewählt.]

[\textdagger)\,\textdagger\textdagger) In seinen Vorordnungszetteln (vgl. [70], S. 461) schreibt \textsc{Gauss} beim Ordnen:]
}

\begin{center}\small
\adjustbox{max width=\linewidth}{\begin{tabular}{l|c|c}
\hline\hline
[der 35 Sterne Åbo No. 1---46:] & [der 35 Sterne Åbo No. 47---92:] & [der 140 Sterne Åbo No. 1---198:]\\
\hline\hline
[79]$\left\{\begin{tabular}{@{}r@{\quad}l@{}}{[}Åbo No.] & {[}log E.-B.]\\
.. & .......\\
7 & 9,59645\\
9 & 9,57414\\
37 & 9,56359\\
39 & 9,54825\\
26 & 9,54226\\
21 & 9,52019\\
{[}richtig] 36 & 9,51630\,[\textdagger)]\\
13 & 9,49074\\
32 & 9,46505\\
2 & 9,43206 [usw.]\end{tabular}\right.$ & \begin{tabular}{@{}r@{\quad}l@{}}{[}Åbo No.] & {[}log E.-B.]\\
.. & .......\\
73 & 9,32231\\
76 & 9,30089\\
84 & 9,29541\\
51 & 9,29062\\
62 & 9,25826\\
91 & 9,24249\\
{[}falsch] \textbf{36} & 9,23545\,[\textdagger)]\\
63 & 9,10388\\
52 & 9,08577\\
80 & 9,03044 [usw.]\end{tabular} & \begin{tabular}{@{}r@{\ }l@{}}{[}Åbo No.] & {[}log E.-B.]\\
... & ......\\
10\textbf{9}, & 18260\,[\textdagger\textdagger)]\\
11 & 9,15959\\
63 & 9,10388\\
104 & 9,09646\\
186 & 9,09574\\
52 & 9,08577\\
5 & 9,04020\\
80 & 9,03044\\
189 & 9,02743\\
106 & 9,01588\end{tabular}\\
\end{tabular}}
\end{center}

[Hier entspringen also folgende beide Fehler:]

[\textdagger) In der mittleren Spalte müsste bei 9,23545 Åbo No. 56 (statt No. 36) stehen. Dies Versehen zieht die Doppelaufnahme von Åbo No. 36 und zugleich die Auslassung des Sterns Åbo No. 56 nach sich.]

[\textdagger\textdagger) In der letzten Spalte hat \textsc{Gauss}, wie oben angedeutet, die Kennziffer 9 des ersten Logarithmus so dicht neben die richtige Sternnummer Åbo No. 10 geschrieben, dass er diese Nummer später fälschlich als Åbo No. 109 liest. Dies Versehen zieht also die Doppelaufnahme des Sterns Åbo No. 109 und zugleich die Auslassung des Sterns Åbo No. 10 nach sich.]
\clearpage\SourceLeaf{480}\HistoricalHead{475}{R}{APEXDISTANZ UND PEKULIARGESCHWINDIGKEIT.}\HistoricalFoot{}{60*}
\begin{center}\textbf{\sffamily [k) (S. 475---476) Vorbereitungen zur zweiten („zonenweisen”) Apexberechnung.]}\end{center}

[Bezeichnungen:

Die Bezeichnungen \(R\) (lineare Geschwindigkeit der Sonne), \(x\), \(y\), \(z\) (Sternort), \(\xi\), \(\eta\), \(\zeta\) (Richtungskosinusse der E.-B.), \(\psi^0\) und \(\psi\) (Positionswinkel der beobachteten bezw. der parallaktischen \SourceUncertain{Bewegung),}{Bewegun[clipped]} \(\omega=\psi-\psi^0\) (Richtungsabweichung der parallaktischen gegen die beobachtete Bewegung), behalten \SourceUncertain{ihre}{i[clipped]} auf S. 455---456 angegebene Bedeutung; dagegen bezeichnet \textsc{Gauss} hier mit \(A\) und \(D\) Rektaszension \SourceUncertain{und}{un[clipped]} Deklination des \textls[200]{Apex} (nicht mehr des Antiapex) und mit \(\mu\) den Kosinus der Antiapexdistanz des \SourceUncertain{Punktes}{Punkt[clipped]} \(Q\) (Figur 10), wenn \(Q\) wieder, wie auf S. 419, den Punkt mit den Koordinaten \(\xi\), \(\eta\), \(\zeta\) bedeutet, der \SourceUncertain{auf}{a[clipped]} der heliozentrischen Einheitskugel \(90^0\) vom Stern in Richtung seiner E.-B. entfernt liegt; ferner mit \(X\), \SourceUncertain{\(Y\),}{[clipped],} \(Z\) die \textls[200]{Richtungskosinusse} (statt der Komponenten) der mit umgekehrtem Vorzeichen \SourceUncertain{genommenen}{genommen[clipped]} Geschwindigkeit der Sonne, also die Koordinaten des Antiapex auf der heliozentrischen \SourceUncertain{Einheitskugel.}{Einheitskug[clipped]} Ferner bedeutet \(\vartheta\) einmal die Antiapexdistanz, ein andermal die Apexdistanz eines Sterns. \(\Delta\) \SourceUncertain{bedeutet}{bedeut[clipped]} (Fig. 11) die Deklination des Fusspunkts des vom Apex auf den Meridian des Sterns (\(\alpha\), \(\delta\)) an der \SourceUncertain{Sphäre}{Sph[clipped]} gefällten Lotes. Äquinox \(=1792{,}5\).]

\begin{center}\textbf{\sffamily [\SourceUncertain{k1}{kl}): Berechnung von \(\boldsymbol{\vartheta}\), \(\boldsymbol{\psi}\) und \(\boldsymbol{\omega=\psi-\psi^0}\).]}\end{center}

\noindent\begin{minipage}[t]{0.48\textwidth}
\centering [\textls[200]{Methode der Richtungskosinusse}\textsuperscript{*)}.]

\medskip
\GaussFigure{o-057}{\begin{tikzpicture}[scale=0.78,font=\sffamily\small]
\coordinate (S) at (0,0);
\coordinate (Q) at (5,3.6);
\coordinate (A) at (5.4,1.0);
\draw[thick] (S) to[out=50,in=203] (Q);
\draw[thick,->] (3.6,3.15) -- (4.3,3.38);
\draw[thick] (Q) -- (A);
\draw[thick] (S) to[out=20,in=180] (A);
\draw (S) ++(20:0.9) arc (20:50:0.9);
\node[rotate=40] at (0.6,0.45) {$\omega$};
\node[rotate=45] at (1.7,2.45) {90$^0$};
\node[rotate=28] at (3.15,3.55) {E-B.};
\node at (4.55,2.35) {($\mu$)};
\node at (2.7,1.15) {(m)};
\node at (2.7,0.3) {$\vartheta$};
\node[above] at (Q) {Q($\xi$,$\eta$,$\xi$)};
\node[right,align=left] at (A) {Antiapex\\(X,Y,Z)};
\node[left,align=center] at (-0.05,-0.25) {Stern\\(x,y,z)};
\foreach \p in {S,Q,A} \draw[fill=white] (\p) circle (2.5pt);
\end{tikzpicture}}

[Figur 10.]

\medskip
\adjustbox{max width=\linewidth}{\begin{tabular}{@{}l@{\quad}l@{}}
[80] & $\left\{\begin{array}{l}[\log X=9{,}10096,\\ \phantom{[}\log Y=9{,}94509,\\ \phantom{[}\log Z=9{,}65850\,n\end{array}\right.$\\
 & (S. 472, letzte Fussnote).]\\[1ex]
[81] & $\left\{\begin{array}{l}\xi.X+\eta.Y+\zeta.Z=\mu,\\ x.X+y.Y+z.Z=m=\SourceUncertain{\cos}{ccs}\vartheta,\\ \text{[wo $\vartheta$ die Antiapexdistanz des Sterns,}\\ \cos\omega=\mu:\sin\vartheta.\text{]}\end{array}\right.$
\end{tabular}}

\medskip
\raggedright\noindent\rule{0.5\linewidth}{0.4pt}

\justifying\footnotesize\hspace*{\parindent}[*) Die Methode der Richtungskosinusse hat \textsc{Gauss} nur \textls[200]{einmal} (bei 61 Cygni) durchgeprobt, sonst aber verworfen, vermutlich, weil es ihm zu ungenau war, \(\vartheta\) und \(\omega\) durch ihren Kosinus zu bestimmen. Auch für den Stern 61 Cygni hat \textsc{Gauss}, wie es scheint, die Winkel \(\vartheta\) und \(\omega\) \textls[200]{zunächst} nach der trigonometrischen Methode und erst \textls[200]{hinterher}, als blosse Rechnungskontrolle, noch einmal mittels der Richtungskosinusse berechnet.]
\end{minipage}\hfill\vrule\hfill
\begin{minipage}[t]{0.48\textwidth}
\centering [\textls[200]{Trigonometrische Methode}.]

\medskip
\GaussFigure{o-058}{
}

\raggedright[und als Rechnungskontrolle:]

\centering
%

[\(\sin(\alpha-A)\) und \(\sin\psi\) haben gleiches Vorzeichen.]

[\(\omega=\psi-\psi^0\)].
\end{minipage}
\clearpage\SourceLeaf{481}\HistoricalHead{476}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL B: TABELLEN.}
\begin{center}[\textsf{\textbf{k2) Vergleichung beider Komponenten des Restfehlers (Pekuliargeschwindigkeit)}} \textsuperscript{*})]\end{center}

\begin{center}\small
%
\\
\hline\hline
[\(\rightarrow\)] 1 & 3,10858 & 4,42048\\
2 & 3,17948 & 2,28855\\
3 & 6,02059 & 3,25384\\
4 & 3,66262 & 2,60888\\
5 & 5,42921 & 2,49761\\
6 & 5,90887 & 2,53734\\
7 & 4,50233 & 1,49769\\
8 & 4,00791 & 1,74460\\
9 & 3,84649 & 1,59931\\
10 & 2,84821 & 1,39166\\
11 & 3,64267 & 1,02489\\
12 & 2,34721 & 1,33984\\
13 & 5,13564 & 4,23279\\
14 & 5,65299 & 1,61739\\
{}[\(\rightarrow\)]15 & 2,30647 & 3,12695\\
{}[\(\rightarrow\)]16 & 3,84712 & 5,00749\\
17 & 3,21786 & 2,79499\\
{}[\(\rightarrow\)]18 & 3,03955 & 4,75296\\
19 & 4,11297 & 1,20081\\
{}[\(\rightarrow\)]20 & 2,38177 & 4,46782\\
\hline
\begin{tabular}[b]{@{}l@{}}[Über-\\trag]\end{tabular} & [78,19854] & [53,40589]
\end{tabular}\hfil\vrule width 1pt\hfil
\begin{tabular}[t]{r|r|r}
\hline\hline
\begin{tabular}[c]{@{}c@{}}[De-\\kade]\end{tabular} & \([\Sigma\{(\sin\omega)^2\}]\) & \begin{tabular}[c]{@{}c@{}}\([\Sigma\{(\cos\omega\)\\\(-\boldsymbol{R}.\sin\vartheta)^2\}]\)\end{tabular}\\
\hline\hline
\begin{tabular}[b]{@{}l@{}}[Über-\\trag]\end{tabular} & [78,19854] & [53,40589]\\
21 & 3,12608 & 0,87619\\
22 & 2,91396 & 2,48310\\
23 & 5,80212 & 1,03326\\
{}[\(\rightarrow\)]24 & 4,94597 & 6,81324\\
{}[\(\rightarrow\)]25 & 2,75839 & 6,90767\\
{}[\(\rightarrow\)]26 & 3,91602 & 5,06601\\
27 & 3,01254 & 2,95640\\
28 & 3,95770 & 3,33246\\
{}[\(\rightarrow\)]29 & 2,31081 & 5,99653\\
30 & 3,68402 & 2,55750\\
{}[\(\rightarrow\)]31 & 2,50003 & 5,36039\\
32 & 5,54717 & 2,03607\\
{}[\(\rightarrow\)]33 & 1,96341 & 5,18868\\
{}[\(\rightarrow\)]34 & 1,33958 & 2,78036\\
{}[\(\rightarrow\)]35 & 2,29995 & 6,73026\\
{}[\(\rightarrow\)]36 & 4,92083 & 5,84199\\
{}[\(\rightarrow\)]37 & 3,57546 & 6,15206\\
38 & 5,28332 & 3,16071\\
39 & 3,58575 & 2,63143\\
\hline
 & [145,64165] & [131,31020]
\end{tabular}\hfil
\begin{tabular}[t]{c|r|r}
\hline\hline
[Dreissig] & \([\Sigma\{(\sin\omega)^2\}]\) & \begin{tabular}[c]{@{}c@{}}\([\Sigma\{(\cos\omega\)\\\(-\boldsymbol{R}.\sin\vartheta)^2\}]\)\end{tabular}\\
\hline\hline
1 & 12,30865 & 9,96287\\
2 & 15,00070 & 7,64383\\
3 & 12,35673 & 4,84160\\
4 & 8,83809 & 3,75639\\
5 & 13,09510 & 8,97713\\
6 & 10,10453 & 12,55544\\
7 & 9,62082 & 6,54482\\
8 & 13,66205 & 10,32960\\
9 & 9,68695 & 14,93008\\
10 & 9,95253 & 11,88649\\
11 & 10,01061 & 12,58514\\
12 & 8,56036 & 15,35261\\
13 & 12,44453 & 11,94420\\
\hline
390 & 145,64165 & 131,31020 [\textsuperscript{**})]\\
30 & 11,203204 & 10,100785\\
10 & \textsf{\textbf{3,734401}} & \textsf{\textbf{3,366928}}\\
\multicolumn{1}{l}{\(\Sigma\) Quadr.} & \multicolumn{1}{r}{57,2899} & \multicolumn{1}{r}{124,4257}\\
\multicolumn{1}{l}{\(\left.\begin{tabular}{@{}c@{}}E. m.\\für 10\end{tabular}\right\}\)} & \multicolumn{1}{l}{\(\pm\)1,228} & \multicolumn{1}{l}{\(\pm\)1,809}\\
\multicolumn{1}{l}{für Endr.} & \multicolumn{1}{l}{\(\pm\)0,1966} & \multicolumn{1}{l}{\(\pm\)0,2898}\\
\multicolumn{1}{l}{\textsf{\textbf{Differenz}}} & \multicolumn{2}{l}{\textsf{\textbf{+0,367473=1,0494.e}}[\textsuperscript{***})].}\\
\multicolumn{1}{l}{\textsf{\textbf{m. E.}}} & \multicolumn{1}{l}{\textsf{\textbf{\(\pm\)0,34936}}} & \multicolumn{1}{l}{}
\end{tabular}
\end{center}

Die Wahrscheinlichkeit, dass der Fehler zwischen \(-\infty\) und \(-\)1,0494.\(e\) liegt, ist nahe 0,147[\textdagger)].
\noindent\textsf{\textbf{Man kann also fast 6 gegen 1 wetten, dass}}

\noindent\hspace*{\parindent}\textsf{\textbf{[(86)]}}\hfill\textsf{\textbf{\(\boldsymbol{\varSigma}\) sin \((\boldsymbol{\psi}-\boldsymbol{\psi}^0)^2\) grösser ist als \(\boldsymbol{\varSigma}\,\{\)cos \((\boldsymbol{\psi}-\boldsymbol{\psi}^0)-\boldsymbol{R}\) . sin \(\boldsymbol{\vartheta}\}^2\)}} [\textdagger\textdagger)].\hfill\null

\noindent\rule{.3\textwidth}{.4pt}

\noindent\hspace*{\parindent}[\textsuperscript{*}) \(\left.\begin{array}{@{}ll@{}}\cos\omega-\boldsymbol{R}.\sin\vartheta & \text{in Richtung zum Antiapex,}\\ \sin\omega & \text{in Richtung senkrecht dazu,}\end{array}\right\}\ (\omega=\psi-\psi^0)\)

\noindent beide linear und transversal, in Einheiten der mittleren linearen Eigenbewegung aller 390 Sterne.]

[\textsuperscript{**}) Es sei der Restfehler für die \(i\)te Dekade mit \(w_i\) bezeichnet; dann ergibt sich

\begin{center}\small
\adjustbox{max width=\linewidth}{\begin{tabular}{l|r|r|c|c|r|c|c}
\hline\hline
 & & & & & & \multicolumn{2}{c}{mittl.\ Fehler}\\
 & & & & & & \multicolumn{2}{c}{\(\overbrace{\hspace{11em}}\)}\\
{}[87] & \multicolumn{1}{c|}{\begin{tabular}[c]{@{}c@{}}\(w_1\)\\1.\,Dekade\end{tabular}} & \multicolumn{1}{c|}{\begin{tabular}[c]{@{}c@{}}Summe\\\([w]\)\end{tabular}} & \begin{tabular}[c]{@{}c@{}}Mittelwert\\\(W=\)\\\([w]:39\)\end{tabular} & \begin{tabular}[c]{@{}c@{}}Ab-\\weichung\\\(v_1=w_1-W\)\end{tabular} & \multicolumn{1}{c|}{\begin{tabular}[c]{@{}c@{}}\(\Sigma\) Quadr.\\\([vv]\)\end{tabular}} & \begin{tabular}[c]{@{}c@{}}\(m(w)\)\\\(=\sqrt{[vv]:38}\)\end{tabular} & \begin{tabular}[c]{@{}c@{}}\(M(W)\)\\\(=m(w):\sqrt{39}\)\end{tabular}\\
\hline\hline
\(p_1=\Sigma\sin^2\omega\) & 3,10858 & 145,64165 & 3,734401 & \(-\)0,62582 & 57,2899 & \(\pm\)1,228 & \(\pm\)0,1966\\
\(p_2=\Sigma(\cos\omega-\boldsymbol{R}.\sin\vartheta)^2\) & 4,42048 & 131,31020 & 3,366928 & \(+\)1,05355 & 124,4257 & \(\pm\)1,809 & \(\pm\)0,2898\\
\hline
\multicolumn{1}{c|}{\(p_1-p_2\)} & \(-\)1,31190 & \(+\)14,33145 & \textsf{\textbf{+0,367473}} & \(-\)1,67937 & \(-\)67,1358 & \(\pm\)2,187 & \textsf{\textbf{\(\pm\)0,34936}}\\
 & & & \textsf{\textbf{=1,0494.e}} & & & & \textsf{\textbf{\(=\pm\) e.]}}\\
 & & & \textsuperscript{***}) & & & & \\
\end{tabular}}
\end{center}

[\textsuperscript{***}) Unbedeutender Rechenfehler; Richtig wäre hier: Differenz \(=+\) 0,367473 \(=\) 1,0\textbf{5185}.e.]

\noindent\hspace*{\parindent}[\textdagger) \(1{,}0494:\sqrt{2}=0{,}74203;\quad\dfrac{1-\Phi(0{,}74203)}{2}=0{,}1470;\quad\Phi(x)=\dfrac{2}{\sqrt{\pi}}\cdot\displaystyle\int_0^x e^{-t^2}\cdot dt.\)

Die vorerwähnte Berichtigung hätte hier ergeben:
\[
1{,}0\mathbf{5185}:\sqrt{2}=0{,}74\mathbf{377};\quad\frac{1-\Phi(0{,}74377)}{2}=0{,}14\mathbf{64}\ \text{statt}\ 0{,}1470.]
\]

[\textdagger\textdagger) In Wirklichkeit ist allerdings bei 15 von 39 Dekaden das Gegenteil der Fall; sie sind oben mit einem Pfeil gekennzeichnet. Um so auffälliger ist es, dass \textsc{Gauss} das Ergebnis [(86)] so stark betont.]
\clearpage\SourceLeaf{482}\HistoricalHead{477}{R}{ZONENWEISE APEXBERECHNUNG AUS JE ZEHN STERNEN.}

\begin{center}
\textsf{\textbf{[I) (S.~477---480) Zonenweise}}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup\textsf{\textbf{ Apexberechnung aus den 390 Åboer Sternen.]}}\\[1ex]
\textsf{\textbf{[\SourceUncertain{I1}{11}) Apices aus den einzelnen Zonendekaden}} \begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Über die Abgrenzung der fünf »Classen« (parallaktischen Zonen) vgl. die letzte Fussnote auf S.~478.]}\endgroup\textsf{\textbf{.]}}
\end{center}
\begin{center}
\resizebox{\textwidth}{!}{%
}
\end{center}
\clearpage\SourceLeaf{483}\HistoricalHead{478}{L}{BEWEGUNG DES SONNENSYSTEMS.\quad TEIL B: TABELLEN.}

\begin{center}\textbf{[12) Gleichungskoeffizienten *) aus je drei oder mehr Zonendekaden.]}\end{center}

\begin{center}\resizebox{\textwidth}{!}{%
\right.
$}\]

\noindent[**) Die Schlusszeile liefert für S. 480 aus allen 390 Sternen folgende Koeffizienten:
\[\adjustbox{max width=\linewidth}{$\displaystyle 
[89]\left\{%
}\end{center}

\noindent S. 462—465 ist jedem Stern seine »Classe« in Spalte 7 als arabische Ziffer beigeschrieben.]
\clearpage\SourceLeaf{484}\HistoricalHead{479}{R}{ZONENWEISE APEXBERECHNUNG AUS JE 30 ODER MEHR STERNEN.}
\begin{center}{\sffamily\bfseries [13) Apices\,*) aus je drei oder mehr Zonendekaden\,**).]}\end{center}
\noindent\resizebox{\textwidth}{!}{%
%
} & & & [$\dagger$)] & & & \\
\textbf{I} & \textbf{1---3} & & \textit{[10---390]} & {\boldmath$272^0\,36'\,26''$} & {\boldmath$+33^0\,10'\,34''$} & 9.96556 & [30] & 26.22765 & [$1\overset{\prime\prime}{.}33$---$0\overset{\prime\prime}{.}08$\SourceUncertain{6}{6 (the digit is cut off at the edge of the scan)}\\
\cline{1-2}\cline{4-10}
 & \textbf{1---3} & {\boldmath$66^0\,15'$} & \textit{[1---104} & {\boldmath$228^0\,19'\,12''$} & {\boldmath$+61^0\,43'\,17''$} & 9.69462 & [30 & 25.36840 & [$5\overset{\prime\prime}{.}13$---$0\overset{\prime\prime}{.}39$\SourceUncertain{3}{3, 5 or 8 (the digit is cut off at the edge of the scan)}\\
\textbf{II} & \textbf{4---6} & & \textit{111---264} & {\boldmath$271\;\;35\;\;47$} & {\boldmath$+50\;\;36\;\;\phantom{0}8$} & 9.66745 & 30 & 26.79923 & 0.375---0.20\SourceUncertain{3}{3, 5 or 8 (the digit is cut off at the edge of the scan)}\\
 & \textbf{7---9} & & \textit{268---388]} & {\boldmath$269\;\;\phantom{0}0\;\;51$} & {\boldmath$+\phantom{0}3\;\;31\;\;52$} & 9.79449 & 30] & 24.95689 & 0.201---0.09\SourceUncertain{6}{6 or 0 (the digit is cut off at the edge of the scan)}\\
\cline{1-2}\cline{4-10}
 & \textbf{1---3} & {\boldmath$43^0\,50'$} & \textit{[4---140} & {\boldmath$246^0\,32'\,38''$} & {\boldmath$+27^0\,49'\,44''$} & 9.84099 & [30 & 21.51334 & [$2\overset{\prime\prime}{.}25$---$0\overset{\prime\prime}{.}331$\\
\textbf{III} & \textbf{4---6} & & \textit{146---256} & {\boldmath$264\;\;\phantom{0}8\;\;35$} & {\boldmath$+11\;\;39\;\;17$} & 9.90770 & 30 & 16.91397 & 0.326---0.21\SourceUncertain{0}{0 or 6 (the digit is cut off at the edge of the scan)}\\
 & \textbf{7---9} & & \textit{258---389]} & {\boldmath$220\;\;42\;\;14$} & {\boldmath$+15\;\;55\;\;46$} & 9.61638 & 30] & 26.63454 & 0.208---0.087\\
\cline{1-2}\cline{4-10}
 & \textbf{1---3} & {\boldmath$23^0\,32'$} & \textit{[8---127} & {\boldmath$270^0\,\phantom{0}2'\,43''$} & {\boldmath$+25^0\,55'\,30''$} & 9\ 92727 & [30 & 11.06636 & [$1\overset{\prime\prime}{.}46$---$0\overset{\prime\prime}{.}35$\SourceUncertain{3}{3, 5 or 8 (the digit is cut off at the edge of the scan)}\\
\textbf{IV} & \textbf{4---6} & & \textit{129---244} & {\boldmath$235\;\;\phantom{0}3\;\;12$} & {\boldmath$+30\;\;\phantom{0}2\;\;\phantom{0}0$} & 9.83009 & 30 & 18.68435 & 0.349---0.21\SourceUncertain{5}{5, 3 or 8 (the digit is cut off at the edge of the scan)}\\
 & \textbf{7---9} & & \textit{245---378]} & {\boldmath$266\;\;35\;\;41$} & {\boldmath$+12\;\;29\;\;55$} & 9.83049 & 30] & 18.03830 & 0.218---0.106\\
\cline{1-2}\cline{4-10}
 & \textbf{1---3} & {\boldmath$11^0\,10'$} & \textit{[3---124} & {\boldmath$262^0\,16'\,24''$} & {\boldmath$+28^0\,29'\,34''$} & 9.87975 & [30 & 12.91385 & [$3\overset{\prime\prime}{.}75$---$0\overset{\prime\prime}{.}357$\\
\textbf{V} & \textbf{4---6} & & \textit{134---260} & {\boldmath$283\;\;29\;\;\phantom{0}1$} & {\boldmath$+21\;\;49\;\;35$} & 9.82548 & 30 & 17.83976 & 0.344---0.206\\
 & \textbf{7---9} & & \textit{262---385]} & {\boldmath$274\;\;39\;\;54$} & {\boldmath$+16\;\;38\;\;20$} & 9.85519 & 30] & 15.62881 & 0.206---0.095\\
 & & {\bfseries{\boldmath$0^0\;\,0'$}]} & \multicolumn{1}{l||}{\begin{tabular}{@{}l@{}}[parallakt.\\Aequator]\end{tabular}} & & & & & & \\
\hline\hline
\multicolumn{2}{c|}{\small [13]} & \small [14] & \multicolumn{1}{c||}{\small [15]} & \small [16] & \small [17] & \small [18] & \small [18a] & \small [19] & \multicolumn{1}{c}{\small [20]}\\
\hline\hline
\multicolumn{2}{c|}{} & \multicolumn{2}{c||}{[Apex oder Antiapex]} & & & & & & \\
\multicolumn{2}{c|}{\textbf{I}} & {\bfseries [{\boldmath$90^0\;\,0'$}---{\boldmath$66^0\,15'$}} & \textit{[10---390} & {\boldmath$272^0\,36'\,26''$} & {\boldmath$+33^0\,10'\,34''$} & 9.96556 & [30 & 26.22765 & [$1\overset{\prime\prime}{.}33$---$0\overset{\prime\prime}{.}086$\\
\multicolumn{2}{c|}{\textbf{II}} & {\bfseries{\boldmath$66^0\,15'$}---{\boldmath$43^0\,50'$}} & \textit{1---388} & {\boldmath$261\;\;16\;\;52$} & {\boldmath$+36\;\;26\;\;15$} & 9.68240 & 90 & 82.09454 & \phantom{[}5.13---0.096\\
\multicolumn{2}{c|}{\textbf{III}} & {\bfseries{\boldmath$43^0\,50'$}---{\boldmath$23^0\,32'$}} & \textit{4---389} & {\boldmath$249\;\;18\;\;46$} & {\boldmath$+21\;\;17\;\;43$} & 9.77736 & 90 & 69.96712 & \phantom{[}2.25---0.087\\
\multicolumn{2}{c|}{\textbf{IV}} & {\bfseries{\boldmath$23^0\,32'$}---{\boldmath$11^0\,10'$}} & \textit{8---378} & {\boldmath$258\;\;\phantom{0}2\;\;\phantom{0}3$} & {\boldmath$+24\;\;16\;\;54$} & 9.84801 & 90 & 49.94771 & \phantom{[}1.46---0.106\\
\multicolumn{2}{c|}{\textbf{V}} & {\bfseries{\boldmath$11^0\,10'$}--- {\boldmath$0^0\;\,0'$}} & \textit{3---385]} & {\boldmath$272\;\;38\;\;\phantom{0}8$} & {\boldmath$+23\;\;10\;\;42$}$\cdot$ & 9.84748 & 90] & 47.11967 & \phantom{[}3.75---0.095\\
\multicolumn{2}{c|}{} & \multicolumn{2}{c||}{[parallakt. Aequator]} & & & & & & \\
\hline
\multicolumn{2}{c|}{\textbf{I---V}} & [ganzer Himmel] & \textit{[1---390]} & {\boldmath$261^0\,31'\,15''$} & {\boldmath$+27^0\,20'\,16''$} & 9.80921 & [390] & 279.39482 & [$5\overset{\prime\prime}{.}13$---$0\overset{\prime\prime}{.}086$]\\
\multicolumn{2}{c|}{} & & & \multicolumn{2}{c|}{$\underbrace{\hspace{14em}}$} & & & & \\
\multicolumn{2}{c|}{} & & & \multicolumn{2}{c|}{[Endergebnis\,***)]} & & & & \\
\end{tabular}}

\noindent\rule{.25\textwidth}{.4pt}

{\footnotesize
[*) Berechnet mittels der Normalgleichungen (S. 478 unten) der \textsc{Gauss-Bravais-Airy}'schen Apexmethode aus den auf S. 478 zusammengestellten Gleichungs-Koeffizienten. Beispiel einer Eliminations-Rechnung siehe S. 480.]

[**) Zonen-Einteilung nach parallaktischen Zonen (»Classen«) siehe S. 478, letzte Fussnote.]

[***) Dies das Endergebnis [63\,a] aus allen 390 Åboer Sternen auf Grund der auf Seite 480 abgedruckten Eliminationsrechnung nach der »\textsc{Gauss-Bravais-Airy}schen Methode« (S. 424 bzw. S. 478 u. 480). Über das \textit{frühere} Endergebnis [63] aus \textit{denselben} 390 Sternen nach \textit{derselben} Methode vgl. S. 444 unten bzw. S. 471 unten.]

[$\dagger$) Bezeichnet man den Mittelwert der \textit{linearen} »transversalen« (d. h. zum Visionsradius senkrechten), von der Sonne aus beobachteten Eigenbewegungen der jeweils zur Apexberechnung benutzten Fixsterne mit \(t\), so beträgt die errechnete \textit{lineare} Geschwindigkeit der \textit{Sonne} im Raume (Spalte [18] der Tabellen auf S. 469, 471, 477 und 479) \(=R\cdot t\).]
}
\clearpage\SourceLeaf{485}\HistoricalHead{480}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL C: BEMERKUNGEN.}
\begin{center}\textsf{\textbf{[14) Eliminationsrechnung zu \textsc{Gauss} letzter Apexberechnung (390 Sterne).]}}\end{center}
\begin{center}[$\alpha$) \textit{Die Original-Rechnung von \textsc{Gauss}*)\,**) nach der \textsc{Gauss}-\textsc{Bravais}-\textsc{Airy}schen Methode (S. 424):}]\end{center}
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}
\begin{adjustbox}{max width=\linewidth}
\end{adjustbox}
\end{center}
\begin{center}[$\beta$) \textit{Schlüssel zu obigem Rechenschema von \textsc{Gauss}:}]\end{center}
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}
\adjustbox{max width=\linewidth}{%
}
\end{center}
\begin{center}[$\gamma$) \textit{Formeln} [91] \textit{zu obigem Rechenschema von \textsc{Gauss}:}]\end{center}
\begin{center}\small
[91]\,$\left\{\adjustbox{max width=.9\linewidth}{%
\end{tabular}}\right.$
\end{center}
\noindent\rule{.3\textwidth}{.4pt}

\noindent\hspace*{\parindent}[*) Aufstellen der Normalgleichungen siehe S. 478.]

\noindent\hspace*{\parindent}[**) $(ac:b)$ berechnet \textsc{Gauss} als Produkt von $(a:\sqrt{b})$ und $(c:\sqrt{b})$,\\\hspace*{4em}$(cc:b)$ als Quadrat von $(c:\sqrt{b})$ usw. Die Bezeichnungen $a$, $b$, $c$, \ldots, $e_1$, $f_1$, $g_1$, $h_1$, $i_1$, $h_2$, $i_2$ stehen nicht bei \textsc{Gauss}. $m=$ Anzahl der Sterne (im Beispiel $m=390$).]

\noindent\hspace*{\parindent}[***) In $X$ geringfügige, durch Fettdruck hervorgehobene Rechenfehler.]
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{486}\HistoricalHead{481}{R}{BEMERKUNGEN.}\HistoricalFoot{XI1.}{61}
\vspace*{4\baselineskip}
\begin{center}\LARGE C) BEMERKUNGEN DES BEARBEITERS.\end{center}

Nach heutigem Sprachgebrauch versteht man unter »\textls[120]{Eigenbewegung}« (E.-B.) eines Sterns seine Relativbewegung gegen die Sonne; unter »\textls[120]{Pekuliarbewegung}« seine Relativbewegung gegen das zugrundegelegte Koordinatensystem; unter »\textls[120]{Sonnenbewegung}« oder »\textls[120]{Bewegung des Sonnensystems}« die Relativbewegung der Sonne gegen dasselbe Koordinatensystem; und unter »\textls[120]{Parallaktischer Bewegung}« eines Sterns diejenige Eigenbewegung, die er allein infolge der Sonnenbewegung, bei verschwindender Pekuliarbewegung, hätte. Dabei ist noch zu unterscheiden, ob man die »\textls[120]{lineare Bewegung im Raume}« meint, oder deren Projektion auf die Sphäre, d.~h. auf eine zum Visionsradius senkrechte Projektionsebene (diese Projektion sei im folgenden immer als die »\textls[120]{lineare transversale Bewegung}« bezeichnet), oder endlich die »\textls[120]{anguläre Bewegung}« oder »\textls[120]{Winkelbewegung}«, d.~h. den Winkelbetrag der linearen transversalen Bewegung, gemessen von der Sonne aus.

»\textls[120]{Apexachse}« heisst derjenige Durchmesser der Himmelskugel, längs dessen sich die Sonne und das Sonnensystem bewegt; »\textls[120]{Apex}« und »\textls[120]{Antiapex}« heissen die Durchstosspunkte der Apexachse mit der heliozentrischen Himmelskugel, und zwar ist die \textls[120]{Bewegung des Sonnensystems vom Antiapex zum Apex gerichtet}.

»\textls[120]{Apexdistanz}« und »\textls[120]{Antiapexdistanz}« eines Sterns ist der von der Sonne aus gemessene Winkelabstand des Sterns vom Apex bezw. vom Antiapex.

»\textls[120]{Parallaktischer Äquator}« heisst derjenige Grosskreis am Himmel, dessen Ebene auf der Apexachse senkrecht steht, dessen Pole also der Antiapex und der Apex sind.

»\textls[120]{Parallaktische Breite}« eines Sterns ist der Winkelabstand des Sterns vom parallaktischen Äquator; es ist der Komplementwinkel der Apexdistanz und wird nach dem Apex zu positiv oder nördlich, nach dem Antiapex zu negativ oder südlich gezählt.

»\textls[120]{\textsc{Bessel}scher Pol}«\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Eine \textls[120]{Liste} \textls[120]{\textsc{Bessel}scher Pole} siehe Seite 453, Spalte 6.}\endgroup{} eines Sterns ist einer der beiden Pole desjenigen Grosskreises auf der heliozentrischen Himmelskugel, auf dem, von der Sonne aus beobachtet, die Eigenbewegung des Sterns vor sich geht; er wird im Einklang mit \textsc{Bessel}, am deutlichsten durch folgende Schwimmerregel von H.~\textsc{Kobold}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{F. W. \textsc{Bessel} in seinen auf Seite 411 zitierten \textit{Fundamenta Astronomiae}; H. \textsc{Kobold}, \textit{Untersuchung der Eigenbewegungen des Auwers-Bradley-Katalogs nach der Besselschen Methode,} Nova Acta der kais. Leop.-Carol. deutschen Akademie der Naturforscher, Bd. 64, Nr. 5, S. 221. (Halle 1895.)}\endgroup{} definiert:

\noindent\makebox[3.5em][c]{(1)}\hspace{1.5em}$\left\{\parbox[c]{.82\textwidth}{\hspace*{\parindent}»Eine in der Richtung der Eigenbewegung mit dem Gesichte dem Mittelpunkte der Sphäre zugewandte schwimmende Figur zeigt mit ausgestreckter \textit{Linken} auf den \textsc{Bessel}schen Pol.«}\right.$

Als »\textls[120]{günstig}« oder »\textls[120]{ungünstig}« bezeichnet \textsc{Gauss} einen Fixstern, je nachdem sich der Fixstern, von der Sonne aus beobachtet, dem Antiapex oder dem Apex nähert. (Vgl. etwa S. 409, S. 417, S. 435, S. 437, S. 439, S. 451, S. 454 (letzte Fussnote), S. 465 (Fussnote). Statt »ungünstig« sagt man heute vielfach »\textls[120]{rückläufig}« oder »\textls[120]{retrograd}«.

Der »\textls[120]{Rang}« eines Sterns ist bei \textsc{Gauss} ein Mass für den Winkelbetrag seiner jährlichen Eigenbewegung im grössten Kreis; in den beiden »\textls[120]{Ranglisten}« (S. 453—454 für 71 Sterne, S. 462—465 für
\clearpage\SourceLeaf{487}\HistoricalHead{482}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL C.}
\noindent 390 Sterne) nimmt daher der Fixstern 61 Cygni die erste Stelle ein. Die Rangliste der 390 Sterne zerschneidet \textsc{Gauss} in 39 »\textls[120]{Dekaden}« (S.~442; S.~462---465), die weiterhin als »\textls[120]{Rangdekaden}« bezeichnet werden sollen, zur Unterscheidung von den sogleich zu nennenden Zonendekaden. Je drei Rangdekaden bilden ein »\textls[120]{Dreissig}«.

Ein drittes Einteilungsprinzip für die Sterne ist bei \textsc{Gauss} die Apexdistanz oder deren Komplement, die »\textls[120]{parallaktische Breite}« der Sterne; durch acht Parallelkreise zum parallaktischen Äquator der heliozentrischen Himmelskugel, die \textsc{Gauss} in \(11^0\,10'\), \(23^0\,32'\), \(43^0\,50'\) und \(66^0\,15'\) nördlicher und \SourceUncertain{südlicher}{südlichcr} parallaktischer Breite gezogen denkt, und Zusammenfassung je zweier zum parallaktischen Äquator symmetrisch gelegener Himmelsstreifen in \textit{eine} Zone erhält \textsc{Gauss} im ganzen \textls[120]{fünf parallaktische Zonen} und nennt die in einer Zone liegenden Sterne eine »\textls[120]{Klasse}«. Längs des parallaktischen Äquators liegen die Sterne der Klasse V, in der Nähe des Apex oder des Antiapex die Sterne der Klasse I. Als Apex gilt dabei der Ort \(261^0\,51'\,7''+27^0\,5'\,52''\) im Äquinox 1792,5 (vgl. etwa S.~456 und S.~478, letzte Fussnote). Bei dieser Einteilung enthält dann Klasse I 30 Sterne, jede der übrigen vier Klassen aber je 90 von den 390 Åboer Sternen. Innerhalb jeder Klasse ordnet \textsc{Gauss} die Sterne wieder nach ihrem aus der Rangliste, S.~462---465, ersichtlichen Rang und fasst sie wiederum in Dekaden zusammen, die weiterhin »\textls[120]{Zonendekaden}« genannt werden sollen. Je drei Zonendekaden bilden wieder ein »\textls[120]{Dreissig}«.

Es erwies sich als nötig, in ausgedehntem Masse \textls[120]{auf nachgaussische Arbeiten Bezug} zu nehmen, weil \textsc{Gauss} die beiden Methoden, die wir heute als Methoden von \textsc{Bravais} und \textsc{Airy}, bezw. von (»\textsc{Bessel}«,) \textsc{Kobold} und \textsc{Harzer} zubezeichnen pflegen, schon im Januar 1822 besessen (vgl. Gleichung [34], S.~424 u. S.~416---418) und letztere 1822 (vgl. Gleichung [27], S.~418), erstere 1838 (S.~442---443) zu umfangreichen Apexberechnungen benutzt hat, ohne etwas darüber zu veröffentlichen. Es erscheint demnach berechtigt, in der Benennung der Methoden zum Ausdruck zu bringen, dass, historisch betrachtet, \textsc{Bravais} und \textsc{Airy}, \textsc{Kobold} und \textsc{Harzer} selbständige Wiedererfinder dieser beiden schon von \textsc{Gauss} angewandten Methoden zur Apexberechnung gewesen sind. Dementsprechend sind hier für diese beiden modernen Methoden der Apexberechnung die Benennungen »\textls[120]{\textsc{Gauss}-\textsc{Bravais}-\textsc{Airy}sche Apexmethode}« und »\textls[120]{\textsc{Gauss}-\textsc{Kobold}-\textsc{Harzer}sche Hauptträgheitsachsenmethode}« benutzt.

\begin{center}\rule{7em}{0.4pt}\end{center}

\begin{center}\textls[120]{Bemerkungen zu \textsc{Gauss}' Brief an \textsc{Olbers} vom 18. Dezember 1821} (S.~408).\end{center}

\textsc{Gauss} erwähnt zunächst seine (leider verloren gegangenen) Vorarbeiten über den Apex aus dem Jahre 1819.

An die Spitze stellt er als Leitmotiv das \textls[120]{\textsc{Airy}sche Postulat} (Variationsprinzip): »Der Apex (richtiger gesagt: das Koordinatensystem) soll so gewählt werden, dass von den beobachteten E.-B. möglichst viel durch die Sonnenbewegung wegerklärt wird, oder: »Die Quadratsumme der Pekuliarbewegungen der Sterne soll ein Minimum werden«. In dieser Fassung genügt das \textsc{Airy}sche Postulat freilich noch nicht; es müssen vielmehr noch Festsetzungen hinzutreten:

a) darüber, ob das Prinzip auf die \textls[120]{linearen} Bewegungen im Raum angewandt werden soll, oder auf die \textls[120]{linearen transversalen} Bewegungen, oder auf die \textls[120]{angulären} Bewegungen oder endlich auf gewisse trigonometrische \textls[120]{Funktionen} der letzteren;

b) über die \textls[120]{Abstände der Gestirne} von der Sonne. Denn die Pekuliarbewegung ist gleich der E.-B., abzüglich der parallaktischen Bewegung. Die beiden letzteren sind aber an sich nicht kommensurabel, die E.-B. ist von vornherein nur als Winkelgrösse, die parallaktische Bewegung aber als Streckengrösse gegeben. Man braucht also den Abstand der Sterne, um entweder die E.-B. in lineares Mass, oder die parallaktische Bewegung in Winkelmass umzurechnen.
\clearpage\SourceLeaf{488}\HistoricalHead{483}{R}{BEMERKUNGEN.}\HistoricalFoot{}{61*}
In seinen nächsten Briefen an \textsc{Olbers} sucht \textsc{Gauss} auf diese Fragestellungen a) und b) diejenige Antwort zu finden, zu der sein logisches Gewissen Ja sagen kann. Erst am 29. Januar 1822 erreicht er dies Ziel; im ersten Brief sehen wir nur einen ersten Vorstoss, eine erste Apexdefinition (unten Anm. 4): Sie betrifft die angulären Bewegungen; über die Abstände der Sterne wird so verfügt, dass die transversale Pekuliarbewegung auf der transversalen parallaktischen Bewegung senkrecht steht, also möglichst klein ausfällt. Der Richtungs\textls[120]{sinn} der E.-B. wird bei dieser Definition gar nicht verwandt: \textsc{Gauss} schliesst darum die »\textls[120]{retrograden Sterne}« aus, d.\,h. diejenigen, die sich dem Apex anstatt dem Antiapex nähern. Es ist eine Sackgasse, die er selbst als »unreifes Geschwätz« bezeichnet, und für die er die entsprechenden Rechnungsformeln daher gar nicht erst aufstellt.

\begin{center}\textls[120]{Einzelanmerkungen.}\end{center}

1) \textls[120]{Diese Preisfrage der Göttinger Sozietät} der Wissenschaften, S. 405, Gött. Gel. Anz. 194. Stück, 4. Dezember 1819, wurde im nächsten Jahre wiederholt, hat aber keinen Bearbeiter gefunden. Vgl. \textsc{Gauss}' Briefe an \textsc{Olbers} und \textsc{Argelander} vom 22. Januar 1822, 16. Februar 1838.

2) \textsc{Airy}sches Postulat, s. oben.

3) \textsc{Gauss} stellt hier also von vornherein die Schwierigkeiten in den Vordergrund, die gerade die retrograden Sterne bei der Herausarbeitung einer grundsätzlich befriedigenden Definition des Apex der Sonnenbewegung bereiten.

4) \textsc{Gauss}' \textls[120]{erste Apexdefinition} lässt sich also etwa so formulieren: Die über sämtliche nichtretrograden Sterne erstreckte Quadratsumme ihrer zum Grosskreis (Stern-Antiapex) senkrechten E.-B.-Komponenten an der Sphäre soll ein Minimum sein. Die stärkstbewegten Sterne, wie 61 Cygni, erhalten hier also das grösste Gewicht (vgl. jedoch Anm. 8). Über sechs weitere Apexdefinitionen von \textsc{Gauss} vgl. die Anm. 10, 20, 21, 26 und 31.

5) Zu seinen \textls[120]{endgiltigen Formeln für die Apexberechnung} gelangt \textsc{Gauss} in seinen Briefen an \textsc{Olbers} vom 15. Januar 1822 (Formeln von \textsc{Kobold-Harzer}) und vom 29. Januar 1822 (Formeln von \textsc{Airy}). Später, als er nach langer Pause 1837 seine Untersuchungen wieder aufnimmt, rechnet er nur noch nach den \textsc{Airy}schen Formeln, nachdem eine graphisch-abzählende Kontroll-Methode (Anm. 34) zu Gunsten der \textsc{Airy}schen Methode entschieden hatte.

6) Diesem Grundsatz, man müsse die \textls[120]{retrograden Sterne erst durch sukzessive Näherung heraussuchen}, um sie dann bei der endgiltigen Apexberechnung auszuschliessen, bleibt \textsc{Gauss} auch späterhin bei allen Anwendungen der »\textsc{Kobold-Harzer}schen Formeln« treu, während er umgekehrt in die »\textsc{Airy}schen Formeln« \textls[120]{alle} beobachteten Eigenbewegungssterne ausnahmslos eingehen lässt.

7) \textsc{Olbers} holt in seinem Brief an \textsc{Gauss} vom 29. Dezember 1821 die von \textsc{Gauss} vermissten näheren Angaben über seine (\textsc{Olbers}') Apexmethode nach.

7 a) Siehe die Ableitung in der Anmerkung 9 a).

7 b) Siehe die Bestätigung in der Anmerkung 9 a).

8) Man beachte \textsc{Gauss}' Standpunktwechsel um die Jahreswende 1821/22. Am 18. Dezember 1821 hält er es für ein noch nicht vermeidbares Übel, zur Apexdefinition ausser den Richtungen auch die Grössenbeträge der an der Sphäre beobachteten E.-B. mitheranzuziehen; vom 15. Januar 1822 an nimmt er hingegen \textls[120]{als Bestimmungsstücke für alle seine Apexdefinitionen} ausnahmslos \textls[120]{nur noch die Richtungen} (Positionswinkel) der beobachteten Eigenbewegungen, nicht mehr Grössenbeträge. Auf die Gefahr, dass beim \textls[120]{Vorhandensein systematischer Katalogfehler} der benutzten Sternkataloge die beobachteten Eigenbewegungen desto stärker den aus ihnen errechneten Apex der Sonne verfälschen müssen, je kleiner ihr Betrag ist, kommt \textsc{Gauss} in seinem Briefe an \textsc{Olbers} vom 5. April 1838 zu sprechen, wo er die
\clearpage\SourceLeaf{489}\HistoricalHead{484}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL C.}
\noindent Sterne nach abnehmendem Betrage ihrer E.-B. in Gruppen (Dekaden usw.) rangiert und auf jede Gruppe für sich die \textsc{Airy}sche Methode anwendet.

\begin{center}\rule{.18\textwidth}{.4pt}\end{center}

\begin{center}\textls[120]{Bemerkungen zu \textsc{Olbers}' Brief an \textsc{Bessel} vom 24. Dezember 1821 und zu \textsc{Olbers}' Brief an \textsc{Gauss} vom 29. Dezember 1821.}\end{center}

\textsc{Olbers}' Briefe an \textsc{Bessel} und an \textsc{Gauss} vom 24. und 29. Dezember 1821 (Brieftexte siehe Seite 411 und 413) decken einander inhaltlich zum grossen Teil; in den Einzelangaben zeigen sich geringfügige Abweichungen, zum Beispiel:

\begin{center}
\adjustbox{max width=\linewidth}{\begin{tabular}{l|c|c}
\hline\hline
 & im Brief an \textsc{Bessel} & im Brief an \textsc{Gauss}\\
\hline\hline
der Koeffizient von \(P\) in der Gleichung für \(\Sigma\varepsilon'\) . . . . & 174,6\textbf{3}3 & 174,6\textbf{5}3\\
\hline
\(\left.\begin{tabular}{@{}l@{}}der Apex nach der Formel\\ \(\Sigma\varepsilon=\Sigma\varepsilon'=0\) berechnet\end{tabular}\right\}\) . . . . . . . . . . . . \(A\) & \(276^0\,23'\) & \(276^0\,23{}^{1}\!/{}_{2}\)\\
die Grenzwerte für \(D\) . . . . . . . . . . . . . . \(\left\{\vphantom{\begin{tabular}{@{}c@{}}1\\1\end{tabular}}\right.\) & \begin{tabular}{@{}c@{}}\(17^0\,3\)\textbf{7}\('\)\\ \(13^0\,26'\)\end{tabular} & \begin{tabular}{@{}c@{}}\(17^0\,3\)\textbf{6}\({}^{1}\!/{}_{2}\)\\ \(13^0\,26{}^{1}\!/{}_{2}\)\end{tabular}\\
\hline
\(\left.\begin{tabular}{@{}l@{}}der Apex nach der Methode der\\ kleinsten Quadrate berechnet\end{tabular}\right\}\) . . . . . . . \(\left\{\begin{tabular}{@{}l@{}}\(A\)\\ \(D\)\end{tabular}\right.\) & \begin{tabular}{@{}c@{}}\(269^0\,23'\)\\ \(68^0\,\)\textbf{40}\(\boldsymbol{'}\)\end{tabular} & \begin{tabular}{@{}c@{}}\(269^0\,23'\,\)\,\textbf{8}\(\boldsymbol{''}\)\\ \(68^0\,\)\textbf{39}\(\boldsymbol{'}\)\,\textbf{56}\(\boldsymbol{''}\)\end{tabular}\\
\end{tabular}}
\end{center}

\begin{center}\textls[120]{Einzelanmerkungen.}\end{center}

9) \textsc{Olbers} zitiert \textsc{Nicol. Cacciatore}, den Gehilfen, späteren Nachfolger \textsc{Piazzis} in Palermo. Das Zitat bezieht sich wohl auf eine Stelle auf der 5. Vorwortseite von J. \textsc{Piazzis} Sternkatalog: \textit{Praecipuarum stellarum inerrantium positiones mediae ineunte saeculo XIX ex observationibus habitis in specula Panormitana 1792---1813,} Panormi 1814.

Unter d Eridani, S. 413, ist hier wohl der Stern »KEID« \(=\) \SourceUncertain{o}{0}\textsuperscript{2} Eridani \(=\) Piazzi IV\textsuperscript{h} 29 zu verstehen.

Der Stern mit halbem Gewicht, S. 413, soll vermutlich nicht c Eridani sein, wie in der Urschrift des Briefes steht, sondern e Eridani \(=\) Piazzi III\textsuperscript{h} 47, den \textsc{Cacciatore} l. c. gleichfalls benutzt.

9 a) \textls[120]{Herleitung der \textsc{Olbers}schen Apexformel:}

Es sei etwa mit \(V\) die lineare Eigengeschwindigkeit der Sonne, mit \(-X\), \(-Y\), \(-Z\) die kartesischen Komponenten von \(V\) bezeichnet. Dann ist
\[
\left.\begin{aligned}
-X&=V.\cos.D.\cos A\\
-Y&=V.\cos.D.\sin A\\
-Z&=V.\sin D
\end{aligned}\quad\right\}
\begin{tabular}{c}wenn \(A\) und \(D\)\\ Rektaszension und Deklination\\ des Apex bedeuten.\end{tabular}
\]
\noindent\textsc{Olbers} setzt
\[
\frac{X}{Z}=P=\operatorname{cotang}D.\cos A\quad\text{und}\quad\frac{Y}{Z}=Q=\operatorname{cotang}D.\sin A.
\]

Die lineare parallaktische Bewegung eines Sterns \((\alpha,\delta)\) beträgt im Parallel
\[
-\sin\alpha.X+\cos\alpha.Y,
\]
\noindent in Deklination
\[
-\sin\delta.\cos\alpha.X-\sin\delta.\sin\alpha.Y+\cos\delta.Z.
\]
\clearpage\SourceLeaf{490}\HistoricalHead{485}{R}{BEMERKUNGEN.}
\noindent\textsc{Olbers} bezeichnet ferner die anguläre Pekuliarbewegung des Sterns \((\alpha,\delta)\) im Parallel mit \(m\), in Deklination mit \(n\), und die anguläre beobachtete E. B. des Sterns \((\alpha,\delta)\) im Parallel mit \(d\alpha\,.\,\cos\delta\), in Deklination mit \(d\delta\), folglich die anguläre parallaktische Bewegung des Sterns \((\alpha,\delta)\) im Parallel mit \(d\alpha\,.\,\cos\delta-m\), in Deklination mit \(d\delta-n\). Bezeichnet man etwa mit \(\pi\) den Positionswinkel der parallaktischen Bewegung des Sterns \((\alpha,\delta)\) an der Sphäre, in üblicher Weise gezählt von Nord über Ost usw., so ergibt sich das eine Mal
\[
\mathrm{tang}\,\pi=\frac{d\alpha\,.\,\cos\delta-m}{d\delta-n},
\]
\noindent das andere Mal
\[
\mathrm{tang}\,\pi=\frac{-\sin\alpha\,.\,P+\cos\alpha\,.\,Q}{-\sin\delta\,.\,\cos\alpha\,.\,P-\sin\delta\,.\,\sin\alpha\,.\,Q+\cos\delta};
\]
\noindent durch Gleichsetzen dieser beiden Quotienten erhält man die von \textsc{Olbers} angegebene Gleichung.

Es ist nun auch leicht, die von \textsc{Gauss} in seinem Brief an \textsc{Olbers} vom 18. Dezember 1821 (siehe oben S. 410) geäusserte Vermutung, dass die von \textsc{Olbers} mit \(\varepsilon\) bezeichnete rechte Seite der \textsc{Olbers}schen Apexgleichung die folgende anschauliche Bedeutung habe:
\[
\varepsilon=\frac{\sin\Delta}{\sin D}\cdot P'Q,
\]
\noindent als richtig zu bestätigen. Hier soll \(P'Q\) diejenige Komponente der beobachteten Eigenbewegung (also auch der angulären Pekuliarbewegung) bedeuten, die zu der durch Sonne, Antiapex und Stern gelegten Ebene senkrecht steht; ferner soll \(\Delta\) die Antiapexdistanz des Sterns und \(D\) die Deklination des Apex sein.

Schreibt man nämlich die oben angegebenen Ausdrücke für die lineare parallaktische Bewegung und die anguläre Pekuliarbewegung in Gestalt folgenden Schemas
\begin{center}\small
\adjustbox{max width=\linewidth}{\begin{tabular}{@{}p{3.6cm}||c|c||c@{}}
\multicolumn{1}{@{}l}{} & \multicolumn{1}{c}{im Parallel} & \multicolumn{1}{c}{in Deklination} & \multicolumn{1}{c@{}}{Total}\\ \cline{2-3}\noalign{\vskip\doublerulesep}\cline{2-3}
\raggedright\hangindent=1.5em\hangafter=1 lineare transversale parallaktische Bewegung & \(-\sin\alpha\,.\,X+\cos\alpha\,.\,Y\) & \(-\sin\delta\,.\,\cos\alpha\,.\,X-\sin\delta\,.\,\sin\alpha\,.\,Y+\cos\delta\,.\,Z\) & \(V.\,\sin\Delta\)\\ \hline
\raggedright\hangindent=1.5em\hangafter=1 anguläre transversale Pekuliarbewegung & \(m\) & \(n\) & \\ \cline{2-3}\noalign{\vskip\doublerulesep}\cline{2-3}
\end{tabular}}
\end{center}
\noindent so ergibt sich durch Vergleich mit \textsc{Olbers}' Ausdruck für \(\varepsilon\) unmittelbar, dass die Determinante dieses umrahmten Schemas den Wert \(Z\,.\,\varepsilon\) hat. Die Determinante ihrerseits ist — bis auf das Vorzeichen — gleich dem Flächeninhalt des auf der Himmelskugel von der linearen parallaktischen Transversalbewegung und der angulären transversalen Pekuliarbewegung gebildeten Parallelogramms. In diesem Parallelogramm ist die zum Antiapex gerichtete Grundlinie gleich \(V.\,\sin\Delta\), die Höhe gleich \(P'Q\). Es ist daher — immer abgesehen vom Vorzeichen —
\[
\varepsilon=\frac{\text{Determinante}}{Z}=\pm\frac{V.\,\sin\Delta\,.\,P'Q}{-V.\,\sin D}=\mp\frac{\sin\Delta}{\sin D}\cdot P'Q,
\]
\noindent was zu beweisen war.

Das Vorzeichen von \(\varepsilon\) richtet sich danach, ob der Positionswinkel der beobachteten E. B., vermindert um den Positionswinkel der parallaktischen Bewegung des Sterns, im einzelnen Fall zwischen 0 und 180 oder zwischen 180 und 360 Grad liegt.

\textsc{Gauss} hatte ferner in seinem Brief an \textsc{Olbers} vom 18. Dezember 1821 die Vermutung geäussert, dass die Anwendung der Methode der kleinsten Quadrate auf die \textsc{Olbers}sche Gleichung »»ein grösseres \(D\) ungerechterweise begünstige«« (weil nämlich \(\sin D\) im Nenner von \(\varepsilon\) auftritt); auch diese Vermutung findet sich nun durch \textsc{Olbers}' Ergebnis
\[
D=+\,68^0\,39'\,56''
\]
\noindent für die Deklination des Apex in überraschendem Masse bestätigt.
\begin{center}\rule{4cm}{0.4pt}\end{center}
\clearpage\SourceLeaf{491}\HistoricalHead{486}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL C.}
\begin{center}\textls[120]{Bemerkungen zu \textsc{Gauss}' Brief an \textsc{Olbers} vom 15. Januar 1822} (S. 416).\end{center}
\textsc{Gauss} stellt in diesem zweiten Brief ein neues \textls[120]{Variationsprinzip} für den Apex, nämlich dasjenige \textls[120]{von Herrn \textsc{Kobold}} (siehe das Zitat auf S. 417, sowie die folgende Anm. 10) und gelangt sogleich zu den \textsc{Kobold}schen Apexformeln in der \textls[120]{\textsc{Harzer}schen Fassung}. Er befindet sich hier also auf dem Niveau von 1893. Rechnerisch läuft die Methode darauf hinaus, die Hauptträgheitsachsen des Systems der \textsc{Bessel}schen Pole (Anm. 10---11) zu berechnen. \textsc{Gauss} selbst nennt diese \textls[120]{Hauptträgheitsachsenmethode} später seine »\textls[120]{erste Methode}«. Er erhält nach ihr bemerkenswerterweise, genau wie \textsc{Kobold}, einen dicht am Aequator gelegenen Apex. Aber auch das \textsc{Kobold}sche Variationsprinzip ignoriert den Richtungs\textls[120]{sinn} der einzelnen Eigenbewegungen (\textsc{Kobold} 1893); auch diesmal greift \textsc{Gauss} daher wieder zu dem Gewaltmittel, die widerspenstigen retrograden Sterne einfach auszuschliessen. Aber im nächsten Brief reut es ihn schon.

Dann kommt ein theoretischer Abstecher: \textsc{Gauss} gibt eine Formel an (ohne Beweis), die es gestatten soll, aus der Häufigkeit retrograder Eigenbewegungen bereits einen Rückschluss auf den Betrag der Sonnenbewegung, gemessen an der durchschnittlichen Pekuliargeschwindigkeit der Sterne, zu ziehen. Der Beweis wird in Anm. 15 gegeben.

Der Schlusssatz, der das \textsc{Kobold}sche Prinzip anscheinend in Beziehung zum \textsc{Airy}schen Prinzip setzen soll, bedarf noch der Aufklärung.

\begin{center}\textls[120]{Einzelanmerkungen.}\end{center}
10) \textls[120]{\textsc{Gauss} zweite Definition des Antiapex} \(P\) lautet demnach (Figur 3, S. 417):

\par\noindent\makebox[0pt][l]{\hspace*{2em}(2)}\hfill\(\Sigma(\sin PT)^2=\text{Minimum},\)\hfill\null\par
\noindent wobei die Summe wieder nur über alle nichtretrograden Sterne erstreckt werden soll. Sie bedeutet, dass eine der drei \textls[120]{Hauptträgheitsachsen des Systems der \textsc{Bessel}schen Pole aller nichtretrograden Sterne} auf den Apex zeigt. Unter »\textsc{Bessel}schem Pol« \((a,\ d)\) eines Sterns wird dabei im Anschluss an F. W. \textsc{Bessel} (\textit{Fundamenta Astronomiae} pro anno 1755 deducta ex observationibus . . . \textsc{James Bradley} . . 1750---1762 institutis, Regiomonti 1818, Seite 310) derjenige Pol des Grosskreises der beobachteten Eigenbewegung eines Sterns an der Sphäre verstanden, von dem aus gesehen die beobachtete E.-B. des Sterns von rechts nach links vor sich geht. \textsc{Bessel} hat a. a. O. für 71 Sterne \((\alpha,\ \delta)\) aus deren beobachteten E.-B. \(\Delta\alpha,\ \Delta\delta\) deren \textsc{Bessel}sche Pole \((a,\ d)\) nach folgenden Formeln berechnet:

\par\noindent\begin{tabular*}{\linewidth}{@{\hspace*{2em}}l@{\extracolsep{\fill}}c@{\extracolsep{\fill}}r@{}}
(3) & $\left\{\begin{array}{r@{\;=\;}l}\Delta\delta & \Delta s\,.\cos\psi\\ \cos\delta\,.\,\Delta\alpha & \Delta s\,.\sin\psi\end{array}\right.$ & \\
\cline{2-2}
(4) & $\left\{\begin{array}{r@{\;=\;}l}\sin d & \cos\delta\,.\sin\psi\\ \mathit{cos}\,(\alpha-a) & -\mathrm{tang}\,\delta\,.\,\mathrm{tang}\,d.\end{array}\right.$ & \\
\end{tabular*}\par
\noindent Vgl. hierüber die Tabelle der \textsc{Bessel}schen Sterne und ihrer Pole S. 453---454 und Anm. 12.

Sieht man davon ab, dass \textsc{Gauss} die Summe (2) grundsätzlich nur über die (erst durch wiederholte Näherung zu ermittelnden) nichtretrograden Sterne erstreckt wissen will, so erkennt man seine zweite Apexdefinition als gleichbedeutend mit der \textls[120]{Apexdefinition von \textsc{Kobold} und \textsc{Harzer}}, vgl. besonders E. \textsc{Anding}, \textit{Kritische Untersuchung über die Bewegung der Sonne durch den Weltraum}, I, München 1901, Seite 44. \textsc{Anding}, l. c. S. 45, macht auch auf die Verwandtschaft dieser (\textsc{Gauss}-)\textsc{Kobold}-\textsc{Harzer}schen Definition des Apex,

\par\noindent\makebox[0pt][l]{\hspace*{2em}(5)}\hfill\(\Sigma(\sin PT)^2=\text{Minimum},\)\hfill\null\par
\noindent mit der \textls[120]{Definition \textsc{Argelander}s} von 1837, nämlich

\par\noindent\makebox[0pt][l]{\hspace*{2em}6)}\hfill\(\Sigma(\Delta\psi'\,.\sin\chi_0)^2=\text{Minimum}\)\hfill\null
\clearpage\SourceLeaf{492}\HistoricalHead{487}{R}{BEMERKUNGEN.}
\noindent aufmerksam (\(\chi_0=SP=\) Distanz des Sterns \(S\) vom Antiapex \(P\), Figur 3, S. 417), aus der man die \textsc{Gauss}-\textsc{Kobold}sche Definition erhält, wenn man den Positionswinkel \(\Delta\psi'=\sphericalangle\, TSP\) der beobachteten E.-B. eines Sterns an der Sphäre, bezogen auf die Richtung seiner parallaktischen Bewegung, durch seinen Sinus ersetzt.

In seinen Briefen an \textsc{Olbers} vom 22. und \SourceUncertain{29}{2?}. Januar 1822 sucht \textsc{Gauss} seine zweite Definition des Apex durch \textls[120]{Mitberücksichtigung der retrograden} Sterne zu veredeln, ohne diesen jedoch Gleichberechtigung mit den nichtretrograden Sternen zuzugestehen.

Über \textls[120]{\textsc{Argelanders} Arbeit} urteilt \textsc{Gauss} in seinem Briefe vom 16. Februar 1838 an \textsc{Argelander} höflich, in dem vom 5. April 1838 an \textsc{Olbers} jedoch recht abfällig. Diese Kritik betrifft indessen wohl nicht \textsc{Argelanders} Methode, sondern nur die mangelnde Sorgfalt ihrer Durchführung.

11) \textsc{Gauss} Werke, Bd. III, S. 331--355 (Determinatio attractionis).

Zu seiner \textls[120]{Hauptträgheitsachsenmethode} (»\textls[120]{ersten Methode}«) für die Ermittlung des Apex benutzt \textsc{Gauss} --- wie sich aus seinen nachgelassenen Papieren, insbesondere aus einer Belegstelle in Handbuch Bf (Nr. 21), S. 41--42, vgl. Anm. 13) rekonstruieren liess, genau \textls[120]{dasselbe Formelschema, wie} P. \textls[120]{\textsc{Harzer}} i.~J. 1893, vgl. über letzteres Astron. Nachr. Bd. 133 (1893), Nr. 3173, S. 81, oder E. \textsc{Anding} \textit{Kritische Untersuchungen} . . . (vgl. Anm. 10) (1901), Seite 41. \textsc{Gauss} wie \textsc{Harzer} berechnet eine der drei reellen Wurzeln \(\lambda\) der kubischen Gleichung
\begin{flalign*}
\text{(7)}\qquad && \left|\begin{array}{lll}
\Sigma xx-\lambda & \Sigma xy & \Sigma xz\\
\Sigma xy & \Sigma yy-\lambda & \Sigma yz\\
\Sigma xz & \Sigma yz & \Sigma zz-\lambda
\end{array}\right|=0 &&
\end{flalign*}
\noindent und löst alsdann die linearen homogenen Gleichungen
\begin{flalign*}
\text{(8)}\qquad && \left\{\begin{aligned}
X.\Sigma xx+Y.\Sigma xy+Z.\Sigma xz &= X.\lambda\\
X.\Sigma xy+Y.\Sigma yy+Z.\Sigma yz &= Y.\lambda\\
X.\Sigma xz+Y.\Sigma yz+Z.\Sigma zz &= Z.\lambda
\end{aligned}\right. &&
\end{flalign*}
\noindent nach \(X\), \(Y\), \(Z\) auf. Hier bedeuten, auf der zum Beobachter (zur Sonne) konzentrischen Einheitskugel
\begin{flalign*}
\text{(9)}\qquad && X=\cos D\,.\cos A,\quad Y=\cos D\,.\sin A,\quad Z=\sin D &&
\end{flalign*}
\noindent die rechtwinkligen kartesischen Koordinaten des gesuchten Antiapex (\(A\), \(D\)), und
\begin{flalign*}
\text{(10)}\qquad && x=\cos d\,.\cos a,\quad y=\sin d\,.\sin a,\quad z=\sin d &&
\end{flalign*}
\noindent die rechtwinkligen kartesischen Koordinaten des in Anm. 10 definierten »\textsc{Bessel}schen Pols« (\(a\), \(d\)) eines Sterns.

Das Grundsätzlich-Besondere ist hier wieder, dass \textsc{Gauss} die Summe nur über die nichtretrograden Sterne erstreckt haben will. Wir sehen ihn daher das angegebene Rechenschema in \textls[120]{wiederholten Näherungen} anwenden (vgl. Anm. 13), jeweils unter Ausschliessung der in bezug auf den letzterrechneten Antiapex retrograden Sterne.

12) \textsc{Gauss} ordnet die 71 \textsc{Bessel}schen E.-B.-Sterne, d.~h. diejenigen Sterne, welche \textsc{Bessel} in seinen \textit{Fundamenta Astronomiae} (l.~c. Anm. 10) S. 310 zusammengestellt hat, nach abnehmendem Betrag der beobachteten Eigenbewegung um. Ueber den Zweck dieser Umgruppierung äusserst er sich hier nicht; vermutlich geschieht sie hier aus denselben Erwägungen, denen er in seinem Brief an \textsc{Olbers} vom 5. April 1838 Ausdruck gibt. Die im Nachlass vorhandene Liste ist auf S. 453--454 abgedruckt, wobei die Spalten 3--9 vom Bearbeiter hinzugefügt sind. Spalte 1 gibt die laufende Nummer, unter der \textsc{Gauss} selbst den in Spalte 2 genannten Stern führt, die Spalten 3 bis 6 sind \textsc{Bessels} \textit{Fund. Astr.} entnommen, und zwar: die Spalten 3 und 4, welche die laufende Nr. bei \textsc{Bradley} sowie die Koordinatendifferenzen (\textsc{Piazzi} minus \textsc{Bradley} nach
\clearpage\SourceLeaf{493}\HistoricalHead{488}{L}{BEWEGUNG DES SONNENSYSTEMS.\quad TEIL C.}
\noindent \textsc{Bessels} Berechnung) angeben, den Seiten 138 bis 281 des genannten Werks; die Spalten 5 und 6 dagegen (45facher Betrag der jährlichen E.-B., sowie Rektaszension \(a\) und Deklination \(d\) des in Anmerkung 10 definierten »\textsc{Bessel}schen Pols« des Sterns im Aequinox 1777,5) gleichfalls nach \textsc{Bessels} Rechnung aus Seite 310 der \textit{Fund. Astronomiae.} Als 8. und 9. Spalte ist noch jedem Stern seine Nummer in den Katalogen von \textsc{Argelander} und \textsc{Boss} beigesetzt (560 \textit{stellarum fixarum positiones mediae ineunte anno} 1830 ex observationibus \textls[120]{Aboae} habitis deduxit . . . \textsc{Fredr. Guil. Aug. Argelander}, Helsingforsiae 1835 und \textit{Preliminary General Catalogue of 6166 stars for the epoch} 1900 . . ., prepared . . . by \textsc{Lewis Boss}, Washington 1910).

13) Wie sich aus \textsc{Gauss}' Briefen vom 15. und 22.—23. Januar 1822 ergibt, rechnet er nach seiner »Ersten Methode« (\textsc{Kobold-Harzers} \textls[120]{Hauptträgheitsaxen-Methode}) drei sukzessive \textls[120]{Näherungen}, über deren Ergebnisse sich nur noch folgendes aus dem Nachlass feststellen lässt:

\begin{center}
\adjustbox{max width=\linewidth}{\begin{tabular}{l|c|c|c}
\hline\hline
Näherung & \begin{tabular}[c]{@{}c@{}}Anzahl der\\benutzten Sterne\end{tabular} & Apex & \begin{tabular}[c]{@{}c@{}}Anzahl der inbezug auf nebenstehenden\\Apex retrograden Sterne\end{tabular}\\
\hline\hline
Erste & 70 & \(259^0\,40'\quad -3^0\,49'\) & 23 von 71 Sternen\\
\hline
Zweite & 49 \begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup & \(261^0\,21'\,51''\quad -1^0\,24'\,30''\) & ?\\
\hline
Dritte & 59 \begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup & ?\qquad\qquad\quad ? & ?\\
\end{tabular}}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{*)}\addtocounter{footnote}{-1}\footnotetext{\(71-23+1=49\) Sterne, da \textsc{Gauss} den Stern No. 64 (5 Serpentis) erst nachträglich als retrograd erkannt hat; die 23 retrograden Sterne sind in der Tabelle S. 453, 454 mit \(R\) gekennzeichnet.}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{**)}\addtocounter{footnote}{1}\footnotetext{\(71-12=59\) Sterne. Ausgeschlossen sind zwölf inbezug auf den Apex \(266^0\,18'+34^0\,48'\) retrograde Sterne, ein dreizehnter ist übersehen, vgl. Anm. 23.}\endgroup

Die Originalrechnungen zu den beiden ersten Näherungen, auf je einem losen Folioblatt im Nachlass befindlich, enthalten für jeden Stern die sechs Produkte \(xx\) bis \(yz\) auf \textls[120]{sieben} (!) \textls[120]{Dezimalen}; die in Anm. 11 erwähnte Belegstelle in \textsc{Gauss}' Handbuch No. 21, S. 41—42 ist eine auf fünf Dezimalstellen gekürzte Reinschrift der zweiten Näherung. Ein Begleitzettel zum Manuskript zur ersten Näherung trägt auch Notizen zur dritten Näherung, doch ohne deren Ergebnisse.

14) Über diese andere Formel siehe S. 431—432. Dass im Nenner der Formel auf S. 431 \(4\sin\varphi\) anstatt \(2\sin\varphi\) stehen muss, geht aus der folgenden Anmerkung 15 (Gleichung 16) hervor; die Formel ist auch im Briefe an \textsc{Argelander}, S. 437, richtig angegeben; die Formeln auf Seite 432 entsprechen der Gleichung (11) der Anm. 15, in der die Apexdistanz mit \(\chi\) statt \(A\) bezeichnet ist.

15) \textls[120]{Gauss' Formel für die Wahrscheinlichkeit retrograder Sterne.}

Da sich im Nachlass ausser der in Anm. 14 erwähnten Notiz nichts über die Herleitung der \textsc{Gauss}schen Formel für die Wahrscheinlichkeit retrograder Sterne findet, so soll nachstehend versucht werden, eine Rekonstruktion des \textsc{Gauss}schen Gedankengangs zu geben:

\textls[120]{Annahmen}: \textsc{Gauss} setzt die Pekuliargeschwindigkeit der Sonne gleich eins; von den Sternen bekannter Eigenbewegung macht er die vereinfachende Annahme, dass ihre \textls[120]{Pekuliargeschwindigkeiten alle denselben Betrag} \(a\) haben und sich nur durch ihre räumliche Richtung unterscheiden, und zwar nimmt er weiterhin an, dass — an jeder Stelle des Kosmos für sich betrachtet — die Pekuliargeschwindigkeiten der dort befindlichen Sterne \textls[120]{nach allen Richtungen des Raums gleichförmig gestreut} seien.
\clearpage\SourceLeaf{494}\HistoricalHead{489}{R}{BEMERKUNGEN.}\HistoricalFoot{XI1.}{62}
\textls[120]{Fragestellung}: Wie gross ist unter den genannten Annahmen die Wahrscheinlichkeit, dass ein Stern, von der bewegten Sonne aus beurteilt, an der Himmelskugel »retrograd« (Figur 1, S. 4\SourceUncertain{6}{6 or 0}9), d.\,h. unter spitzem Winkel mit dem vom Stern zum Apex der Sonne führenden Grosskreisbogen, zu laufen scheint?

Die Antwort, die \textsc{Gauss} auf diese Fragen gibt, ist in den nachstehenden Formeln (11), (15) und (16\SourceUncertain{)}{) or none} enthalten, und zwar gilt (11) speziell für einen Stern von der Apexdistanz \(\chi\), (15) und (16) aber im Durchschnitt über die ganze Himmelskugel, wobei die Sterne, auf die sich der Durchschnittswert beziehen soll, als \textls[120]{gleichförmig über die ganze Himmelskugel verstreut} vorgestellt werden.

a) Die Formel (11) wird durch folgende Betrachtung erhalten, die sich auf einen bestimmten Stern von der Apexdistanz \(\chi\) bezieht:

Die Pekuliargeschwindigkeit der Sonne zerlegt man in die beiden Komponenten \(\cos\chi\) und \(\sin\chi\) parallel und senkrecht zum Visionsradius des Sterns; die letztere Komponente wird in der Zeichnungsebene, die auf dem Visionsradius senkrecht stehen soll, durch einen Pfeil \(SE\) von der Länge \(\sin\chi\) dargestellt.

\noindent\begin{minipage}[t]{.44\textwidth}\vspace{0pt}
\GaussFigure{o-059}{\begin{tikzpicture}[scale=.62,every node/.style={font=\sffamily\scriptsize}]
\draw[thick] (0,0) circle (2.25);
\draw[dotted,thick] (1.28,3.1) -- (1.28,-3.3);
\node[rotate=-90] at (1.55,2.6) {Basis};
\node[rotate=-90] at (1.55,-1.0) {der};
\node[rotate=-90] at (1.55,-2.65) {Kalotte};
\draw[thick] (0,0) -- (1.65,1.55);
\draw[thick] (1.28,0) -- (1.65,1.55);
\draw[thick,->] (0,0) -- (1.2,0);
\draw[dashed] (1.28,0) -- (2.25,0);
\draw[dashed] (2.6,0) -- (2.85,0);
\draw[fill=white] (0,0) circle (.09);
\draw[fill=white] (1.28,0) circle (.09);
\draw[fill=white] (2.25,0) circle (.09);
\draw[fill=white] (1.65,1.55) circle (.09);
\node at (-.3,0) {\normalsize S};
\node at (.55,-.28) {\tiny Sonne};
\node at (.6,.85) {\(a\)};
\node at (1.92,1.7) {\normalsize U};
\node at (1.5,-.32) {\normalsize E};
\node at (2.45,0) {\normalsize V};
\draw[thick] (2.95,-.8) -- (5.63,-.8);
\draw[thick,->] (5.55,-.8) -- (3.05,-.8);
\draw[thick,->] (2.95,-.8) -- (6.27,2.25);
\draw[thick,->] (5.63,-.8) -- (6.3,2.2);
\draw[fill=white] (2.95,-.8) circle (.09);
\draw[fill=white] (5.63,-.8) circle (.09);
\draw[fill=white] (6.32,2.3) circle (.09);
\node at (2.92,-.42) {\normalsize S};
\node at (5.75,-1.18) {\normalsize E};
\node at (6.32,2.65) {\normalsize U};
\node at (4.4,-.55) {m parall.};
\node at (4.25,-1.1) {sin x};
\node[rotate=48] at (4.35,1.05) {m peculiaris};
\node[rotate=48] at (4.75,.55) {\(a\)};
\node[rotate=77] at (6.2,.5) {m propr. obs};
\node at (4.6,-1.75) {\tiny (im doppelten Maßstab)};
\end{tikzpicture}}
\end{minipage}\hfill
\begin{minipage}[t]{.54\textwidth}\vspace{0pt}
\noindent Dann ist \(ES\) die parallaktische Verschiebung des Sterns an der Sphäre, siehe nebenstehende Figuren. Die Pekuliargeschwindigkeit des Sterns, die nach Voraussetzung die Länge \(a\) hat, ist durch irgend einen Radius \(SU\) der um \(S\) als Mittelpunkt geschlagenen Kugel vom Durchmesser \(2a\) gegeben. Offensichtlich ist der Stern \(S\) dann und nur dann retrograd, wenn \(SEU\) ein \textls[120]{stumpfer} Winkel ist, da ja der Vektor \(EU\) die beobachtbare Eigenbewegung des Sterns \(S\) darstellt.

Entweder ist nun
\end{minipage}
\[
a\leqq\sin\chi;
\]
\noindent dann liegt \(E\) keinesfalls innerhalb der Kugel um \(S\), der Stern \(S\) ist in diesem Fall also sicher nicht retrograd; oder aber es ist
\[
a>\sin\chi;
\]
\noindent dann liegt \(E\) im Inneren der Kugel um \(S\), und \(SEU\) ist allemal dann ein stumpfer Winkel, wenn der Punkt \(U\) auf der Oberfläche der Kugelkalotte liegt, deren Höhe \(EV=a-\sin\chi\).

Der Flächeninhalt dieser Kugelkalotte, in Teilen der vollen Kugeloberfläche, ist durch die Formel

\noindent(11)\hfill\(\displaystyle\frac{a-\sin\chi}{2a},\quad\text{sofern }a\geqq\sin\chi,\)\hfill\null

\noindent gegeben. Es ist dies der Ausdruck für die Wahrscheinlichkeit, dass ein bestimmter Stern unter der Bedingung \(a\geqq\sin\chi\) eine retrograde Bewegung zeigt; im Falle \(a<\sin\chi\) ist diese Wahrscheinlichkeit gleich Null.

\noindent\begin{minipage}[t]{.24\textwidth}\vspace{0pt}
\GaussFigure{o-060}{\begin{tikzpicture}[scale=.62,every node/.style={font=\sffamily\scriptsize}]
\draw[thick] (0,0) circle (1.63);
\draw[thick] (0,0) -- (0,2.1);
\draw[thick] (0,0) -- (2.25,0);
\draw[thick] (0,0) -- (2.0,1.25);
\draw[thick] (1.35,-1.15) -- (1.35,1.25);
\draw[thick] (1.45,-1.15) -- (1.45,1.25);
\draw (.65,0) arc (0:32:.65);
\draw[fill=white] (0,0) circle (.08);
\node at (0,2.55) {\normalsize\(\varphi\)};
\node at (2.25,1.4) {\normalsize\(\chi\)};
\node at (2.5,0) {\normalsize 0};
\node at (.6,.58) {1};
\node at (.82,.2) {x};
\end{tikzpicture}}
\end{minipage}\hfill
\begin{minipage}[t]{.74\textwidth}\vspace{0pt}
\hspace*{\parindent}b) Für die ganze Himmelskugel ist daher die Wahrscheinlichkeit einer retrograden Bewegung durch das bestimmte Integral

\noindent(12)\hfill\(\displaystyle\varkappa=\int_0^{\phi}\frac{a-\sin\chi}{2a}\sin\chi\cdot d\chi\)\hfill\null

\noindent gegeben; im Falle \(a\geqq1\) ist die obere Grenze \(\varphi=\dfrac{\pi}{2}\) zu setzen,\newline
im Falle \(a\leqq1\) dagegen aus der Gleichung
\end{minipage}

\noindent(13)\hfill\(\sin\varphi-a=0\)\hfill\(\left(0\leqq\phi\leqq\dfrac{\pi}{2}\right)\)
\clearpage\SourceLeaf{495}\HistoricalHead{490}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL C.}
\noindent\begin{minipage}[t]{0.63\textwidth}
\noindent zu berechnen, da im letzteren Falle (siehe nebenstehende Figur) ein
\[
\text{zwischen }\chi=\varphi\quad\text{und}\quad\chi=180^0-\varphi
\]
\noindent gelegener »parallaktischer Äquatorgürtel« keine retrograden Sterne enthalten kann. Die Auswertung des Integrals (12) ergibt in jedem Falle

\noindent(14)\hfill\(\displaystyle\frac{1}{2}-\frac{\varphi}{4a}-\frac{1}{2}\cos\varphi+\frac{\sin 2\varphi}{8a},\)\hfill\hbox{}

\noindent also im Falle \(a\geqq 1\)

\noindent(15)\hfill\(\displaystyle\varkappa=\frac{1}{2}-\frac{\pi}{8a}\quad\text{oder}\quad a=\frac{\pi}{4-8\varkappa},\)\hfill\hbox{}
\end{minipage}\hfill\begin{minipage}[t]{0.35\textwidth}
\centering
\adjustbox{max width=\linewidth}{\GaussFigure{o-061}{\begin{tikzpicture}[scale=1.05,>=stealth]
\draw[thick] (0,0) circle (1.6);
\draw[dashed] (-2.0,0) node[left]{\small $180^0$} -- (2.0,0) node[right]{\small $0^0$};
\draw[->] (-0.494,1.522) -- (-0.494,0);
\draw (-0.494,0) -- (-0.494,-1.522);
\draw[->] (0.494,1.522) -- (0.494,0);
\draw (0.494,0) -- (0.494,-1.522);
\draw[->] (0,0) -- (-0.494,1.522);
\draw (0,0) -- (0.494,-1.522);
\draw[->] (0,0) -- (0.494,1.522);
\draw (0,0) -- (-0.494,-1.522);
\draw[dotted] (0,0) -- (1.294,0.941);
\draw[dotted] (1.294,0.941) -- (1.6,1.1) node[right]{\small $\chi$};
\draw[double,thick] (1.294,0.941) -- (1.294,-0.941);
\draw (-0.494,1.522) -- (-0.62,1.9) node[above left]{\small $180^0-\varphi$};
\draw (0.494,1.522) -- (0.62,1.9) node[above right]{\small $\varphi$};
\node at (-0.64,0.8) {\scriptsize a};
\node at (0.28,0.85) {\scriptsize 1};
\node at (0.64,0.8) {\scriptsize a};
\foreach \p in {(-0.494,1.522),(0.494,1.522),(-0.494,-1.522),(0.494,-1.522),(0,0)} \draw[fill=white] \p circle (0.06);
\node at (0,-1.72) {$\underbrace{\hspace{1.04cm}}$};
\node[align=center,below] at (0,-1.85) {\scriptsize parallakt\\[-2pt]\scriptsize Äquatorgürtel};
\end{tikzpicture}}}
\end{minipage}

\noindent im Falle \(a=\sin\varphi\leqq 1\) hingegen, die Formel S. 431 berichtigend,

\noindent(16)\hfill\(\displaystyle\varkappa=\frac{1}{2}-\frac{\varphi}{4\sin\varphi}-\frac{1}{4}\cos\varphi.\)\hfill\hbox{}

Diese beiden Endformeln für die Wahrscheinlichkeit retrograder Sterne werden von \textsc{Gauss} explizit und richtig in seinem Brief vom 16. Februar 1838 an \textsc{Argelander}, S. 437, angeführt, er hat \SourceUncertain{ihnen}{ibnen} also noch 16 Jahre nach ihrer Aufstellung Interesse beigelegt. Aus ihnen ergibt sich folgende \textls[120]{Tabelle für den zu erwartenden Prozentsatz \(\varkappa\) retrograder Sterne}:

\medskip
\noindent(17)\hfill\begin{tabular}{|c|c|}
\hline
\(a\) & \(\varkappa\) in \({}^0\!/_0\)\\
\hline
0.0 & 0.0\\
0.1 & 0.1\\
0.2 & 0.4\\
0.3 & 0.7\\
0.4 & 1.3\\
0.5 & 2.2\\
0.6 & 3.2\\
\hline
\end{tabular}\hfill\begin{tabular}{|c|r|}
\hline
\(a\) & \(\varkappa\) in \({}^0\!/_0\)\\
\hline
0.7 & 4.5\\
0.8 & 6.0\\
0.9 & 8.0\\
1.0 & 10.7\\
1.1 & 14.3\\
1.2 & 17.3\\
1.3 & 19.8\\
\hline
\end{tabular}\hfill\begin{tabular}{|c|c|}
\hline
\(a\) & \(\varkappa\) in \({}^0\!/_0\)\\
\hline
1.4 & 22.0\\
1.5 & 23.8\\
1.6 & 25.5\\
1.7 & 26.9\\
1.8 & 28.2\\
1.9 & 29.3\\
2.0 & 30.4\\
\hline
\end{tabular}\hfill\hbox{}
\medskip

16) Woran hat \textsc{Gauss} bei dieser auffälligen Schlussbemerkung wohl gedacht? Er kommt später nicht mehr darauf zurück.

\begin{center}\rule{1.6in}{0.4pt}\end{center}

\begin{center}\textls[120]{Bemerkungen zu} \textsc{Gauss}' \textls[120]{Brief an} \textsc{\textls[120]{Olbers}} \textls[120]{vom 22. Januar 1822}, S. 419:\end{center}
Im dritten Brief stellt \textsc{Gauss} eine dritte, eine vierte und eine fünfte Apexdefinition auf. Die dritte \textls[120]{Definition} (Anm. 20) enthält ein diskontinuierliches Definitionsprinzip, nämlich die \textls[120]{Mindestanzahl retrograder Sterne}; ihre Durchführung verschiebt \textsc{Gauss} jedoch auf den nächsten Brief (vgl. Anm. 34).

Mit der vierten \textls[120]{Definition} (Anm. 21) kehrt er endlich zum \textsc{Airy}schen Variationsprinzip zurück. Über die Abstände der Sterne verfügt er dabei (ohne es auszusprechen) so, dass alle Sterne gleiche lineare transversale E.-B. haben: man erkennt das daran, dass er die Richtungskosinus \(A\), \(B\), \(C\) dieser linearen transversalen E.-B. einführt und über sie summiert. Die Richtung zum Antiapex erhält er durch Superposition dieser Richtungskosinus (Formel (23)). Dies läuft allerdings darauf hinaus, die Pekuliarbewegung gleich der linearen \textls[120]{transversalen} Eigenbewegung, abzüglich der linearen \textls[120]{räumlichen} parallaktischen Bewegung zu setzen. Im nächsten Brief reut \textsc{Gauss} bereits diese Inkonsequenz, und er verdrängt dort seine vierte Definition durch die \textsc{Airy}sche Methode.
\clearpage\SourceLeaf{496}\HistoricalHead{491}{R}{BEMERKUNGEN.}\HistoricalFoot{}{62*}
Dann handelt es sich für \textsc{Gauss} noch darum, das Paradoxon aufzuklären, dass der nach \textsc{Kobold}s Methode berechnete Apex so dicht beim Äquator liegt. Er vermutet den Grund hierfür in seiner Ausschliessung der retrograden Sterne und hofft auf ein besseres Ergebnis, wenn er das \textls[120]{\textsc{Kobold}sche Variationsprinzip durch Zusatzglieder veredelt}, die sich speziell auf die retrograden Sterne beziehen. So gelangt er zu einer fünften \textls[120]{Definition} (Anm. 26), und im nächsten Brief zu einer sechsten: aber es ist wohl eine Sackgasse; \textsc{Gauss} verzichtet darauf, Rechnungsformeln für die fünfte und sechste Definition aufzustellen, und die dritte Definition, durch die Mindestanzahl retrograder Sterne, tritt wieder in den Vordergrund.

\begin{center}\textls[120]{Einzelanmerkungen}:\end{center}

17) Das von \textsc{Gauss} angegebene Abzählungsresultat, wonach von 71 Sternen 48 nach Süden und nur 23 nach Norden sich bewegen, lässt sich nicht ohne weiteres nachprüfen, da die vom Bearbeiter hinzugefügte Spalte 7 der Tabelle auf S. 453/454 ein etwas abweichendes Resultat ergibt: 47 Sterne laufen nach Süd, 24 nach Nord.

18) Aus Misstrauen gegen seine erste (\textsc{Kobold-Harzer}sche) Methode tut \textsc{Gauss} nun die ersten tastenden Schritte in Richtung nach seiner zweiten (\textsc{Airy}schen) Methode, die er dann eine Woche später (29. Januar 1822) in fertiger Formulierung besitzt.

19) Der Punkt \(Q\), den \textsc{Gauss} hier jedem E.-B.-Stern an der Sphäre zuordnet, ist von ihm dadurch definiert, dass er auf dem Grosskreis der E.-B. des Sterns 90 Grad vor dem Stern voraus liegen soll. Mit anderen Worten: \textls[120]{Der von der Sonne nach dem Punkte \(Q\) gerichtete Vektor soll parallel und gleichgerichtet sein zu der beobachteten} (zum Visionsradius senkrechten Komponente der E.-B. \textls[120]{des Sterns}. Um die Punkte \(Q\) für die 71 Besselschen Sterne zu berechnen, geht \textsc{Gauss} nicht auf deren E.-B. selbst zurück, sondern auf die bereits von \textsc{Bessel} berechneten »\textsc{Bessel}schen Pole« dieser Sterne (vgl. Anm. 10), indem er sich den Umstand zunutze macht, dass die Vektoren von der Sonne zum Stern selbst, zu seinem \textsc{Bessel}schen Pol und zu seinem Punkte \(Q\), auf einander senkrecht stehen. Die von \textsc{Gauss} hierbei benutzten Rechnungsformeln sind nicht ersichtlich. Sechzehn Jahre später, als er dieselbe \textsc{Airy}sche Methode auf die 390 \textsc{Argelander}schen Sterne anwendet (vgl. Brief an \textsc{Olbers} vom 5. April 1838, S. 441), bedient er sich zur Berechnung der Punkte \(Q\) der nachfolgenden (vom Bearbeiter aus den im Nachlass vorhandenen Zwischenrechnungen rekonstruierten) Formeln (18) bis (21), in denen \(\alpha\), \(\delta\) die Koordinaten eines Sterns, \(\varepsilon_\alpha\), \(\varepsilon_\delta\) bezw.\(\Delta\varsigma\), \(\psi\) seine beobachtete E.-B., \(180^0+\alpha-u\) und \(\rho\) die gesuchte Rektaszension und Deklination des Punktes \(Q\) bezeichnen:
\[
\begin{array}{@{}l@{\hspace{8em}}r@{\;=\;}l@{}}
(18) & \varepsilon_\alpha\,.\,\cos\delta & \Delta\varsigma\,.\,\sin\psi\\
(19) & \varepsilon_\delta & \Delta\varsigma\,.\,\cos\psi
\end{array}\left.\vphantom{\begin{array}{l}x\\x\end{array}}\right\}\text{ hieraus }\Delta\varsigma\text{ und }\psi,
\]
\[\adjustbox{max width=\linewidth}{$\displaystyle 
\begin{array}{@{}l@{\hspace{8em}}r@{\;=\;}l@{}}
(20) & \mathrm{tang}\,u & \dfrac{\sin\psi}{\sin\delta\,.\,\cos\psi}\\[3ex]
(21) & \cos\rho & \dfrac{\sin\psi}{\sin u}
\end{array}\left.\vphantom{\begin{array}{l}\dfrac{x}{x}\\[3ex]\dfrac{x}{x}\end{array}}\right\}\text{ hieraus }u\text{ und }\rho.\qquad
\begin{array}[t]{r}(\psi\;=\;\text{Winkel am Stern}\\ \text{in der Figur.)}\end{array}
$}\]
\begin{center}
\GaussFigure{o-062}{\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\coordinate (Q) at (0,0);
\coordinate (P) at (2.35,1.40);
\coordinate (S) at (5.55,0);
\draw (Q)--(P)--(S)--cycle;
\draw[dashed] (P)--(1.15,1.95);
\draw[->] (1.8,0)--(1.25,0);
\draw (P)++(155.4:0.5) arc[start angle=155.4,end angle=210.8,radius=0.5];
\node at ($(P)+(183:0.32)$) {\(u\)};
\draw (S)++(156.4:0.45) arc[start angle=156.4,end angle=180,radius=0.45];
\filldraw[fill=white] (Q) circle (0.07);
\filldraw[fill=white] (P) circle (0.07);
\filldraw[fill=white] (S) circle (0.07);
\node[above right] at (P) {Pol};
\node[left] at (Q) {Q};
\node[below right] at (S) {Stern};
\node[rotate=30.8,above left] at (1.17,0.70) {\(90^0-\rho\)};
\node[rotate=-23.6,above right] at (3.95,0.70) {\(90^0-\delta\)};
\node[below] at (2.55,0) {\(90^0\)};
\node[above] at (3.75,0) {Richtung der E B.};
\end{tikzpicture}}
\end{center}

Die Formeln (20) und (21) sind die Fundamentalformeln für das Quadrantendreieck mit den Ecken: Punkt \(Q\), Himmelspol, Stern. \(u\) ist in diesem Dreieck der Aussenwinkel am Pol (siehe nebenstehende Figur).

Um Anschluss an die \textsc{Airy}sche Darstellungsform zu erhalten, seien noch die kartesischen Koordinaten \(A\), \(B\), \(C\) des Punktes \(Q\) mittels der Formeln (18) bis (21) durch die Koordinaten \(\alpha\), \(\delta\) des Sterns und seine E.-B.-
\clearpage\SourceLeaf{497}\HistoricalHead{492}{L}{BEWEGUNG DES SONNENSYSTEMS.\quad TEIL C.}
\noindent Grössen \(\varepsilon_{\alpha}\), \(\varepsilon_{\delta}\), \(\Delta\varsigma\) ausgedrückt:
\[
\text{(22)}\qquad\left\{\begin{aligned}
A &= -\cos(u-\alpha)\cos\rho &&= -\sin\alpha\,.\,\sin\psi-\cos\alpha\,.\,\sin\delta\,.\,\cos\psi\\
&&&= -\frac{1}{\Delta\varsigma}(\varepsilon_{\alpha}\sin\alpha\,.\,\cos\delta+\varepsilon_{\delta}\cos\alpha\,.\,\sin\delta)\\
B &= +\sin(u-\alpha)\cos\rho &&= +\frac{1}{\Delta\varsigma}(\varepsilon_{\alpha}\cos\alpha\,.\,\cos\delta-\varepsilon_{\delta}\sin\alpha\,.\,\sin\delta)\\
C &= \sin\rho=+\frac{1}{\Delta\varsigma}\SourceUncertain{\varepsilon_{\delta}}{\varepsilon\delta}\cos\delta.
\end{aligned}\right.
\]
\noindent Hier ist \(A^2+B^2+C^2=1\), weil \(Q\) auf der Einheitskugel liegen soll. \(A\), \(B\), \(C\) sind die Richtungskosinus der beobachteten auf dem Visionsradius senkrechten E.-B.-Komponente des Sterns \(\alpha\), \(\delta\).

20) Hier deutet \textsc{Gauss} zum ersten Mal seine \textls[120]{neue} (\textls[120]{dritte}) \textls[120]{Definition} des Apex, nämlich durch die Mindestzahl retrograder Sterne, an: »Der Apex soll so ermittelt werden, dass inbezug auf ihn möglichst wenige Sterne eine retrograde E.-B. haben«.

Er springt hier zwar sofort wieder von dieser Apexdefinition ab, kommt aber am 29. Januar 1822 und nochmals am 16. Februar 1838 auf sie zurück, und entwickelt aus ihr eine graphische, abzählende Methode der Apexermittlung, vgl. Anm. 34.

21) Die am 22. Januar 1822 von \textsc{Gauss} erreichte \textls[120]{Vorstufe zur} \textsc{Airy}\textls[120]{schen Methode} (siehe das Literaturverzeichnis S. 506) besteht also darin, dass er die von der Sonne nach den Punkten \(Q\) der einzelnen E.-B.-Sterne gezogenen Einheitsvektoren zu einer Resultierenden vereinigt und die Richtung dieses resultierenden Vektors als Richtung nach dem Antiapex der Sonnenbewegung ansieht.
\[
\text{(23)}\qquad\left\{\begin{tabular}{c|c|c|c}
 & \begin{tabular}{@{}c@{}}Kartesische\\Koordinaten\end{tabular} & Rektaszension & Deklination\\
\hline\hline
Punkt \(Q\) & \(A,\ B,\ C\) & \(180+\alpha-u\) & \(\rho\)\\
\hline
Antiapex & \(x,\ y,\ z\) & & \\
\hline\hline
\end{tabular}\right.
\]
\[
\text{(24)}\qquad x:y:z=\Sigma A:\Sigma B:\Sigma C.
\]
\noindent In diesen Formeln spricht sich \textsc{Gauss}' \textls[120]{vierte Apexdefinition} aus. Die Summation erstreckt sich hierbe. über sämtliche E.-B.-Sterne, auch über die retrograden. Über die Berechnung der Komponenten \(A\), \(B\), \(C\) vgl. Anm. 19.

22) In seiner Nachschrift berichtigt \textsc{Gauss} die Werte für den Apex
\[
\begin{array}{rl}
 & 264^0\,31'+33^0\,50'\qquad 0{,}38768\\
\text{in}\ & 266^0\,18'+34^0\,48'\qquad 0{,}37814.
\end{array}
\]

23) \textsc{Gauss} schreibt am 29. Januar 1822 berichtigend, dass von den 71 \textsc{Bessel}schen Sternen nicht 12, sondern 13 inbezug auf den Apex \(266^0\,18'+34^0\,48'\) retrograd seien. Es sind dies, wie sich mit Hilfe der (in Figur 9) auf S. 452 wiedergegebenen Zeichnung feststellen liess, die folgenden Sterne:

33 Virginis, \(\tau\) Cygni, \(\chi\) Herculis, \textit{b} Aquilae, \(\chi\) Draconis, 15 \textit{z} Sagittae, \textit{b} Cygni, 54 Piscium, \(\sigma\) Draconis, \(\beta\) Virginis, \(\varepsilon\) Eridani, \(\delta\) Eridani und \(\tau\) Ceti.

24) Vgl. Anm. 11 zum Brief vom 15. Januar 1822, Formel (10).

25) Diese Neuberechnungen des Apex nach den \textsc{Kobold-Harzer}schen Hauptträgheitsachsenformeln sind in Anm. 13 bereits als »zweite und dritte Näherung« erwähnt.

26) Verdrossen darüber, dass die \textsc{Kobold-Harzer}sche Apexmethode — auch bei Ausschluss der retrograden Sterne — immer wieder einen Apex dicht am Himmelsäquator ergibt, anstatt bei 34 oder 35
\clearpage\SourceLeaf{498}\HistoricalHead{493}{R}{BEMERKUNGEN.}
\tolerance=9999\emergencystretch=6em
\noindent Grad nördlicher Deklination, gibt \textsc{Gauss} jene »zweite« Apexdefinition \(\Sigma\,(\sin PT)^2 = \) Minimum (die Summation unter Ausschluss der retrograden Sterne, vgl. Anm. 10). die den Unterbau seiner \textls[120]{Hauptträgheitsachsenmethode} bildete, nicht sogleich auf, sondern sinnt nach, wie sich diese Definition wohl durch \textls[120]{Mitberücksichtigung} \penalty0 \textls[120]{der} \penalty0 \textls[120]{retrograden} \penalty0 \textls[120]{Sterne} veredeln liesse. In Verfolgung dieses Gedankens stellt er am 22. und 29. Januar 1822 zwei neue eigenartige Apexdefinitionen (seine fünfte und sechste Definition) auf, indem er die ebengenannte zweite Definition zunächst mit der dritten Definition (Anm. 20) (Mindestzahl retrograder Sterne) verschmilzt und dann an der dritten Definition noch eine weitere Veredelung vornimmt, um eine sonst auftretende Diskontinuität wieder zu beseitigen:

\noindent\textls[120]{Fünfte} \penalty0 \textls[120]{Apexdefinition} (functio discontinua):

\noindent\hspace*{\parindent}(25)\hfill\(\Sigma\,(\sin PT)^2+n = \) Minimum;\hfill\mbox{}

\noindent\textls[120]{Sechste} \penalty0 \textls[120]{Apexdefinition} (functio continua):

\noindent\hspace*{\parindent}(26)\hfill\(\Sigma\,(\sin PT)^2+\Sigma\,(\sin SP)^2 = \) Minimum.\hfill\mbox{}

\noindent Auf der linken Seite bezieht sich jedesmal der erste (\textsc{Kobold}sche) Term nur auf die nichtretrograden Sterne, der zweite Term dagegen nur auf die retrograden Sterne, deren Anzahl \textsc{Gauss} mit \(n\) bezeichnet. \(T\) ist gemäss Figur 3, S. 417, der dem Antiapex \(P\) nächstgelegene Punkt des Grosskreises der Eigenbewegung des Sterns \(S\), wie im Brief vom 15. Januar 1822 näher ausgeführt ist. Angewandt hat \textsc{Gauss}, soweit bekannt, weder seine fünfte, noch seine sechste Apexdefinition; vielleicht erschien ihm die rechnerische Durchführung zu umständlich. Statt dessen gibt er vielmehr den \textsc{Kobold}schen Term \(\Sigma\,(\sin PT)^2\) ganz auf und kehrt zur dritten Definition des Antiapex durch die Mindestanzahl retrograder Sterne zurück.

27) Der Abdruck dieses Briefs in dem Werke »\textsc{Wilhelm Olbers}, sein Leben und seine Werke«, Band II.\,2, Seite 160 hat die falsche Lesart \(\omega\) Herculis; es muss aber \(w\) Herculis heissen. Über die Durchführung des graphischen Verfahrens vgl. Anm. 33---34.

28) Mit den Worten »Vermutlich lässt sich von den oben erwähnten 12 Sternen, die sich von \(P\) (dem Antiapex) entfernen, noch einer oder ein paar abdingen« kehrt \textsc{Gauss} ausdrücklich zu seiner dritten Apexdefinition (durch die Mindestzahl retrograder Sterne) zurück. In den unmittelbar vorangehenden Sätzen entwickelt er seinen Plan, auf der Himmelskugel ein Polygonnetz zu zeichnen, an dem er die erforderlichen Abzählungen der retrograden Sterne vorzunehmen gedenkt. Über die Durchführung dieses Plans und das erzielte Ergebnis berichtet \textsc{Gauss} erst im nächsten Brief.

29) Über die Preisfrage der Göttinger Societät, den Apex betreffend, vgl. Anm. 1.

30) Die Absicht, im Interesse einer sichereren Apexbestimmung selbst neue E.-B.-Beobachtungen am Meridiankreise anzustellen, äussert \textsc{Gauss} auch wieder in seinen Briefen an \textsc{Bessel} vom 15. November 1822 und 5. November 1823, vgl. Anm. 49. Hiernach hat \textsc{Gauss} jedoch (im Jahre 1838) seinen weiteren Apexstudien den Åboer Sternkatalog \textsc{Argelanders} zugrunde gelegt, vgl. den Brief an \textsc{Olbers} vom 5. April 1838, S. 441.

\begin{center}\rule{4.5em}{.4pt}\end{center}

\begin{center}\textls[120]{Bemerkungen} \penalty0 \textls[120]{zu} \penalty0 \textls[120]{\textsc{Gauss}'} \penalty0 \textls[120]{Brief} \penalty0 \textls[120]{an} \penalty0 \textls[120]{\textsc{Olbers}} \penalty0 \textls[120]{vom} \penalty0 \textls[120]{29.} \penalty0 \textls[120]{Januar} \penalty0 \textls[120]{1822,} \penalty0 \textls[120]{S.} \penalty0 \textls[120]{423:}\end{center}

Diesen vierten Brief kann man wohl als den wichtigsten und reichhaltigsten Brief von \textsc{Gauss} über den Apex bezeichnen. Gelangt er hier doch endlich zu einer Verwirklichung des \textsc{Airy}schen Variationsprinzips, die sein eigenes logisches Gewissen zufrieden stellt. Im einzelnen kann man im Brief drei Themata erkennen:

\textls[120]{Zunächst} macht \textsc{Gauss} einen letzten Versuch, das \textls[120]{\textsc{Kobold}sche} \penalty0 \textls[120]{Variationsprinzip} \penalty0 \textls[120]{durch} \penalty0 \textls[120]{ein} \penalty0 \textls[120]{auf} \penalty0 \textls[120]{die} \penalty0 \textls[120]{retrograden} \penalty0 \textls[120]{Sterne} \penalty0 \textls[120]{bezügliches} \penalty0 \textls[120]{Zusatzglied} \penalty0 \textls[120]{zu} \penalty0 \textls[120]{retten}; aber auch diese sechste Apexdefinition (Anm. 31) empfindet er wohl als eine Sackgasse; jedenfalls macht er von ihr keinen weiteren Gebrauch.
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{499}\HistoricalHead{494}{L}{BEWEGUNG DES SONNENSYSTEMS.\quad TEIL C.}
\tolerance=9999\emergencystretch=6em
An \textls[120]{zweiter} Stelle arbeitet \textsc{Gauss} aus seiner dritten Apexdefinition (Mindestzahl retrograder Sterne) jetzt ein hübsches und einleuchtendes, in der praktischen Durchführung freilich schwerfälliges \textls[120]{graphisch-statistisches} \penalty0 \textls[120]{Verfahren} heraus: durch Abzählungen im Netz der durch jeden Stern senkrecht zu seiner E.-B. gelegten Grosskreise (Anm. 34) gewinnt er nämlich ein bestimmtes sphärisches Viereck am Himmel als wahrscheinlichsten Bereich für den Antiapex. Dies Ergebnis erachtet er als prinzipiell so wichtig, dass er es nicht nur \textsc{Olbers}, sondern auch A. v. \textsc{Humboldt} und \textsc{Argelander} mitteilt (Anm. 33).

\textls[120]{Drittens} erfindet \textsc{Gauss} nun die \textsc{Airy}sche Methode. Sie ergibt sich ihm vermutlich durch Anwendung des \textsc{Airy}schen Variationsprinzips auf die linearen transversalen Bewegungen der Sterne. Über die Abstände der Sterne von der Sonne verfügt er allerdings etwas abweichend von \textsc{Airy}. Er setzt nämlich --- wie man annehmen muss; er spricht sich selbst leider nicht darüber aus --- gerade so wie früher bei seiner vierten Apexdefinition, die linearen transversalen E.-B. aller Sterne ihrem Betrage nach gleich einer Konstanten (die in Anm. 36, Formel (38) mit \(t\) bezeichnet ist) und operiert dementsprechend auch hier wieder mit der Summe der Richtungskosinus \(A\), \(B\) und \(C\) der linearen transversalen Eigenbewegungen der Sterne.

Die Normalgleichungen erscheinen bei \textsc{Gauss} weit durchsichtiger als bei \textsc{Airy} (Anm. 36), nämlich in kartesischen statt in Polarkoordinaten. Man sieht sofort, dass in den Normalgleichungen als Koeffizienten der Unbekannten die Trägheits- und Deviationsmomente des Sternsystems auftreten, und begreift, warum das so sein muss.

An \textls[120]{vierter} Stelle sei hier noch auf eine von \textsc{Gauss} hergeleitete Formel für die \textls[120]{Häufigkeitsfunktion} \penalty0 \textls[120]{der} \penalty0 \textls[120]{Positionswinkel} \penalty0 \textls[120]{der} \penalty0 \textls[120]{Eigenbewegungen} \penalty0 \textls[120]{der} \penalty0 \textls[120]{Sterne} (Anm. 39) hingewiesen, die auf Seite 438 abgedruckt und bewiesen ist. Sie findet sich zwar nicht im Originalbrief, wohl aber in einer im Nachlass vorhandenen Abschrift desselben vor und zwar ohne Beweis und ohne Anwendung. Vielleicht hat sie \textsc{Gauss} erst um 1838 dort nachgetragen.

\begin{center}\textls[120]{Einzelanmerkungen:}\end{center}

31) \textsc{Gauss} wiederholt hier seine Figur von S. 417 und wählt für den Fusspunkt des vom Antiapex \(P\) auf den Grosskreis der Eigenbewegung eines Sterns gefällten Lotes die Bezeichnung \(Q\), die hier aus den in der Fussnote S. 416 erörterten Gründen in \(T\) abgeändert wurde.

Über diese \textls[120]{sechste} \penalty0 \textls[120]{Apexdefinition}, nämlich das Variationsprinzip
\[
\Sigma\,(\sin TP)^2+\Sigma\sin\,(SP)^2=\text{Minimum},
\]
\noindent in dem sich die zweite Summation nur über die retrograden Sterne, die erste Summation nur über die übrigen Sterne erstrecken soll, vergleiche man das in Anm. 26 Gesagte. Indem \textsc{Gauss} hier aus der fünften Apexdefinition die Anzahl \(n\) der retrograden Sterne herausnimmt und durch die Quadratsumme der Sinus der Antiapexdistanzen \(SP\) der retrograden Sterne ersetzt, gibt er nicht nur dem einzelnen retrograden Stern das seiner Antiapexdistanz entsprechende Gewicht, sondern beseitigt auch die Diskontinuität, die der fünften Apexdefinition anhaftete.

32) Die Namen dieser inbezug auf den Apex \(266^0\,18'+34^0\,48'\) retrograden Sterne siehe in Anm. 23.

33) Dasselbe \textls[120]{sphärische} \penalty0 \textls[120]{Viereck} \penalty0 \textls[120]{als} \penalty0 \textls[120]{wahrscheinlichsten} \penalty0 \textls[120]{Bereich} \penalty0 \textls[120]{für} \penalty0 \textls[120]{den} \penalty0 \textls[120]{Antiapex}, das \textsc{Gauss} hier am 29. Januar 1822 \textsc{Olbers} mitteilt, hat er, wenn \textsc{Encke} richtig berichtet (vgl. S. 445), im Jahre 1828 auch in seinem Brief an A. v. \textsc{Humboldt} und am 16. Februar 1838 in seinem Brief an \textsc{Argelander} (vgl. S. 435) genau angeführt; er kommt auch noch am 27. Oktober 1847 in seinem Brief an H. C. \textsc{Schumacher} (vgl. S. 446) auf das genannte Viereck zurück; ferner ist eine Andeutung in \textsc{Gauss}' Brief vom 15. November 1822 an \textsc{Bessel} anscheinend auf das genannte Viereck zu beziehen (Anm. 46). Aus alledem erhellt die grosse Wichtigkeit, die \textsc{Gauss} gerade dieser graphisch-abzählenden Methode der Apex-
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{500}\HistoricalHead{495}{R}{BEMERKUNGEN.}
\noindent bestimmung beigelegt hat; um so bedauerlicher ist es, dass sich im Nachlass darüber weiter nichts vorfand, als die Originalzeichnung (vgl. die folgende Anmerkung) ohne erläuternden Text.

34) \textls[120]{Abzählende graphische Methode der Apexbestimmung von \textsc{Gauss}}.

Man vergleiche hierzu das Zeichnungsblatt von \textsc{Gauss} (Figur 9, S. 452).

\textsc{Gauss} benutzt die freie Rückseite eines Sonderabdrucks der in \textsc{Gauss}' Werken, Bd. VI, S. 246 erwähnten, im 9. Bande von \textsc{v. Zachs} »Monatlicher Correspondenz zur Beförderung der Erd- und Himmelskunde«, Gotha, März 1804 von \textsc{Harding} nach einer Ephemeride von \textsc{Gauss} veröffentlichten Karte vom »Lauf der Ceres vom 30. April 1804 bis 19. Januar 1805«. In diese Cereskarte ist handschriftlich mit roter Tinte auch noch der Lauf der Juno vom 5. September 1804 bis 19. Januar 1805 eingezeichnet. Diese Ceres-Juno-Karte trägt dazu den Randvermerk »Betreffend die eigene Bewegung der Fixsterne. Januar 1822«. Auf der Rückseite dieses Kartenblatts befindet sich die Zeichnung, mittels der \textsc{Gauss} das angegebene Viereck als wahrscheinlichsten Ort für den Antiapex ermittelt hat.

Besonders zu beachten ist:

A) Das von \textsc{Gauss} in der genannten Figur angewandte Projektionsverfahren.

Das Verfahren von \textsc{Gauss} stützt sich darauf, dass er zuvor schon einen genäherten Ort für den Antiapex \(P\) nach anderen Methoden gefunden hatte, nämlich \(86^0{,}3\) Rektaszension, \(-34^0{,}8\) Deklination (Anm. 22). Es kommt mithin nur noch darauf an, die nähere Umgebung dieser Stelle nach einem besseren Antiapex abzusuchen. Diese nähere Umgebung ist in der Zeichnung dargestellt, und zwar ist der Mittelpunkt \(P\) der Zeichnung der genäherte Ort des Antiapex, in dem die Zeichnungsebene die Himmelskugel berührt. Die Umgebung von \(P\) ist vom Kugelmittelpunkt aus auf die Zeichnungsebene projiziert. Die Himmelskugel hat einen Radius von 25 englischen Zoll \(=\) 635 mm. Dies gilt nur für die Originalzeichnung; in der Reproduktion, S. 452, ist ihr Massstab verkleinert.

B) Die zwölf geradlinigen Transversalen in Figur 9.

Jede Transversale entspricht einem bestimmten Stern, nämlich demjenigen, dessen Name ihr beigeschrieben ist und trägt auf \textls[120]{einer} Seite eine Schraffierung durch einige dem Namen gegenüber angebrachte kurze Striche. Die Transversale ist das Abbild desjenigen Grosskreises der Himmelskugel, der durch den Stern selbst geht und auf seiner beobachteten E.-B.-Richtung senkrecht steht. Der Stern durchsetzt demnach infolge seiner Eigenbewegung seine Transversale rechtwinklig, und zwar ist die Schraffierung so gewählt, dass er dabei von der nichtschraffierten Seite auf die schraffierte Seite seiner Transversalen übertritt. Für einen irgendwo in der Figur, beispielsweise im Punkte \(N\) willkürlich angenommenen hypothetischen Antiapex \(N\) sind dann alle diejenigen Sterne »günstig«, deren Transversalen dem Punkte \(N\) ihre schraffierte Seite zukehren; denn sie alle nähern sich ihm; umgekehrt sind alle diejenigen Sterne ungünstig für den Antiapex \(N\), auf deren nichtschraffierter Transversalenseite \(N\) liegt; denn sie alle entfernen sich von ihm. Die Figur fasst nur die Transversalen von zwölf Sternen; die der übrigen 59 Sterne bleiben nämlich ganz ausserhalb des Bereichs der Zeichnung, und \textsc{Gauss} hat sich irgendwie davon Rechenschaft gegeben, dass unter diesen 59 nicht eingezeichneten Sternen genau neun sind, die sich zufolge ihrer beobachteten E.-B vom Bereich seiner Figur entfernen, also als ungünstig in die Wagschale fallen gegen jeden im Bereich der Zeichnung angenommenen hypothetischen Antiapex.

C) Die Abzählung der retrograden Sterne in Figur 9.

Dem in der Zeichnung angegebenen Punkt \(N\) kehren zum Beispiel fünf Transversalen ihre nichtschraffierte Seite zu, nämlich diejenigen von \(\chi\) Herculis, \(b\) Aquilae, \(\tau\) Cygni, \(\pi\) Cancri, \(\alpha\) Aquilae; dazu kommen die vorerwähnten neun immer ungünstigen Sterne \(\chi\) Draconis, \(z\) Sagittae, \(b'\) Cygni, 54 Piscium, \(\sigma\) Draconis, \(\beta\) Virginis, \(\varepsilon\) Eridani, \(\delta\) Eridani, \(\tau\) Ceti. Im ganzen sind demnach inbezug auf den Punkt \(N\) als Antiapex \(9+5=14\) Sterne retrograd. \textsc{Gauss} setzt dementsprechend in dasjenige Teilpolygon seiner Figur, das
\clearpage\SourceLeaf{501}\HistoricalHead{496}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL C.}
\noindent den Punkt \(N\) in sich enthält, die Zahl 14 ein. In entsprechender Weise zählt er für alle Teilpolygone seiner Figur die Anzahl der retrograden Sterne ab, schraffiert die Polygone mit nur zwölf retrograden Sternen und entdeckt schliesslich das von ihm doppeltschraffierte Viereck mit nur elf retrograden Sternen. Den Umstand, dass am Rande seiner Figur schon allenthalben Polygone mit 13 bis 17 retrograden Sternen auftreten, hat er vielleicht im Auge gehabt, als er am 15. November 1822, S. 427, an \textsc{Bessel} schrieb, die eigene Bewegung der Sonne scheine sich doch »ziemlich prononcirt« zu zeigen. Wie die Figur lehrt, treten für das ausgezeichnete Viereck zu dem schon genannten festen Stamm von neun ungünstigen Sternen nur die folgenden beiden Sterne als ungünstig neu \SourceUncertain{hinzu}{binzu}: \(w\) Herculis und 33 Virginis. Am Rande seiner Zeichnung hat \textsc{Gauss} angemerkt:

Hier bleiben ungünstig
\[
\text{(27)}\qquad\qquad\left\{\begin{array}{r|ll}
20&w&\text{Herculis}\\
52&\phantom{[}33&\text{Virginis}\\
51&\chi&\text{Draconis}\\
53&[15\;z&\text{Sagittae]}\\
67&[b'&\text{Cygni]}\\
59&[54&\text{Piscium]}\\
6&[\sigma&\text{Draconis}\\
30&[\beta&\text{Virginis]}\\
19&[\varepsilon&\text{Eridani]}\\
28&[\delta&\text{Eridani]}\\
5&[\tau&\text{Ceti]}
\end{array}\right.
\]

Die laufenden Nummern, mit deren Angabe sich \textsc{Gauss} in der vorstehenden Tabelle bei den letzten acht Sternen begnügt, entsprechen ihrer laufenden Nummer in der S. 453---454 gegebenen Tabelle der \textsc{Bessel}schen Sterne.

35) Unter \(z\) Sagittae ist bei \textsc{Gauss} 15 Sagittae zu verstehen, vgl. die Fussnote S. 454.

36) \textls[120]{Die \textsc{Airy}sche Methode bei \textsc{Gauss}.}

a) \textls[120]{Variationsprinzip der \textsc{Airy}schen Apexmethode. Fehlergleichungen von \textsc{Airy}.}

Das \textsc{Airy}sche Prinzip lautet:
\begin{center}Die Quadratsumme aller linearen transversalen (d. h. zum Visionsradius senkrechten) Pekuliargeschwindigkeiten der Sterne soll ein Minimum sein.\end{center}

Dies Prinzip übersetzt \textsc{Airy} (in seiner S. 506 zitierten Abhandlung, S. 149) in die folgenden Fehlergleichungen
\[\adjustbox{max width=\linewidth}{$\displaystyle 
\text{(28)}\;\left\{\begin{array}{@{}r@{}l@{}l@{}l@{\;}l}
\sin\alpha\,.\,X-{}&\cos\alpha\,.\,Y&&+r\,.\,\varepsilon_{\alpha}\,.\cos\delta&=\text{lineare Pekuliarbewegung im Parallel}\\
\sin\delta\,.\cos\alpha\,.\,X+{}&\sin\delta\,.\sin\alpha\,.\,Y-{}&\cos\delta\,.\,Z&+r\,.\,\varepsilon_{\delta}&=\text{lineare Pekuliarbewegung in Deklination.}
\end{array}\right.
$}\]

Hier sind diejenigen Terme weggelassen, die von \textsc{Airy} zur Mitberücksichtigung etwaiger systematischer Katalogfehler eingeführt werden. Ferner bedeutet \(-X\), \(-Y\), \(-Z\) die gesuchte lineare Eigengeschwindigkeit der Sonne in kartesischen Koordinaten, \(\alpha\), \(\delta\), \(\varepsilon_{\alpha}\), \(\varepsilon_{\delta}\) Ort und E.-B. eines Sterns an der Sphäre, \(r\) den Abstand des Sterns von der Sonne, also die Länge des Visionsradius.

\begin{center}b) \textls[120]{Normalgleichungen in Polarkoordinaten} \(\alpha\), \(\delta\) \textls[120]{der Sterne (nach \textsc{Airy}).}\end{center}

Indem \textsc{Airy} in bekannter Weise die partiellen Ableitungen der Quadratsumme der Fehlergleichungen (28) nach \(X\), \(Y\), \(Z\) gleich Null setzt, erhält er (a. a. O. S. 151) folgende Normalgleichungen:
\clearpage\SourceLeaf{502}\HistoricalHead{497}{R}{BEMERKUNGEN.}\HistoricalFoot{XI1.}{63}
\tolerance=9999\emergencystretch=6em
\noindent\makebox[0pt][l]{(29)}\hfill$\displaystyle\left\{\begin{array}{@{}l@{}}
+X.\Sigma(\sin^2\alpha+\sin^2\delta.\cos^2\alpha)-Y.\Sigma\cos^2\delta.\sin\alpha.\cos\alpha-Z.\Sigma\sin\delta.\cos\delta.\cos\alpha\\
\hfill+\Sigma r.\sin\alpha(\varepsilon_\alpha.\cos\delta)+\Sigma r.\sin\delta.\cos\alpha.\varepsilon_\delta=0\\
-X.\Sigma\cos^2\delta.\sin\alpha.\cos\alpha+Y.\Sigma(\cos^2\alpha+\sin^2\delta.\sin^2\alpha)-Z.\Sigma\sin\delta.\cos\delta.\sin\alpha\\
\hfill-\Sigma r.\cos\alpha(\varepsilon_\alpha.\cos\delta)+\Sigma r.\sin\delta.\sin\alpha.\varepsilon_\delta=0\\
-X.\Sigma\sin\delta.\cos\delta.\cos\alpha-Y.\Sigma\sin\delta.\cos\delta.\sin\alpha+Z.\Sigma\cos^2\delta-\Sigma r.\cos\delta.\varepsilon_\delta=0.
\end{array}\right.$\hfill\null

\noindent c) \textls[120]{Normalgleichungen} \penalty0 \textls[120]{der} \penalty0 \textls[120]{\textsc{Airy}schen} \penalty0 \textls[120]{Methode} \penalty0 \textls[120]{in} \penalty0 \textls[120]{kartesischen} \penalty0 \textls[120]{Koordinaten} \(a\), \(b\), \(c\)
\begin{center}\textls[120]{der} \penalty0 \textls[120]{Sterne} (\textls[120]{nach} \penalty0 \textls[120]{\textsc{Gauss}}).\end{center}

\textsc{Gauss} benutzt statt der Polarkoordinaten (\(\alpha\), \(\delta\)) der Sterne deren kartesische Koordinaten \(a\), \(b\), \(c\), also

\noindent\makebox[0pt][l]{(30)}\hfill$\displaystyle\left\{\begin{array}{@{}l@{}}
a=\cos\delta.\cos\alpha\\
b=\cos\delta.\sin\alpha\\
c=\sin\delta
\end{array}\right.$\hfill\null

\noindent und erhält demzufolge die Normalgleichungen in folgender, mit den \textsc{Airy}schen Formeln (29) völlig gleichbedeutender Gestalt:

\noindent\makebox[0pt][l]{(31)}\hfill$\displaystyle\left\{\begin{array}{@{}l@{}}
+X.\Sigma(b^2+c^2)-Y.\Sigma ab-Z.\Sigma ac=\Sigma A.(r.\Delta s)\\
-X.\Sigma ab+Y.\Sigma(c^2+a^2)-Z.\Sigma bc=\Sigma B.(r.\Delta s)\\
-X.\Sigma ac-Y.\Sigma bc+Z.\Sigma(a^2+b^2)=\Sigma C.(r.\Delta s),
\end{array}\right.$\hfill\null

\noindent wo \(A\), \(B\), \(C\) die in Anm. 19, Formel (22) angegebenen Richtungskosinus der transversalen Eigenbewegung des Sterns (\(a\), \(b\), \(c\)) bedeuten sollen.

\noindent\hspace*{\parindent}d) \textls[120]{Geometrische} \penalty0 \textls[120]{Deutung} \penalty0 \textls[120]{der} \penalty0 \textls[120]{\textsc{Gauss}-\textsc{Airy}schen} \penalty0 \textls[120]{Normalgleichungen} (29) \textls[120]{oder} (31).

Die \textsc{Gauss}-\textsc{Airy}schen Normalgleichungen (29) oder (31) lassen folgende einfache geometrische Deutung zu:

Die Vektorsumme der transversalen Pekuliargeschwindigkeiten aller Sterne soll verschwinden. (»transversal« bedeutet wiederum »senkrecht zum Visionsradius«.)

Man verifiziert diese Behauptung am einfachsten an der \textsc{Gauss}schen Fassung (31) durch folgende Betrachtung:

Die transversale Pekuliargeschwindigkeit eines Sterns ist, als Vektor aufgefasst, gleich dem E.-B.-Vektor, vermindert um den Vektor der parallaktischen Verschiebung. Auf der rechten Seite der Gleichungen (31) steht nun \SourceUncertain{schon}{Schon} die lineare E.-B. des Sterns fertig unter dem Summenzeichen. Man braucht sich also nur noch davon zu überzeugen, dass auf der linken Seite dieser Gleichungen unter dem Summenzeichen wirklich die parallaktische Verschiebung steht. Um dies einzusehen, führt man einen Hilfsvektor \(\mathfrak{h}\) ein, der auf dem Visionsradius und auch auf dem parallaktischen Verschiebungsvektor senkrecht steht, nämlich das Vektorprodukt aus den Vektoren \(\mathfrak{r}\) und \(\mathfrak{v}\), wo

\noindent\(\mathfrak{r}\) die umgekehrte Sonnengeschwindigkeit (\(X\), \(Y\), \(Z\)) (Länge \(R\)),

\noindent\(\mathfrak{v}\) den Visionsradius (\(a\), \(b\), \(c\)) (Länge 1),

\noindent\(X\) die Antiapexdistanz des Sterns, also den Winkel zwischen \(\mathfrak{r}\) und \(\mathfrak{v}\) bedeuten soll.

Der Vektor

\noindent\makebox[0pt][l]{(32)}\hfill$\displaystyle\mathfrak{h}=[\mathfrak{r}\mathfrak{v}]=(h_1,h_2,h_3)\quad\text{(Länge }R\sin X\text{)}$\hfill\null

\noindent hat dann die Komponenten

\noindent\makebox[0pt][l]{(33)}\hfill$\displaystyle h_1=Yc-Zb,\quad h_2=Za-Xc,\quad h_3=Xb-Ya$\hfill\null
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{503}\HistoricalHead{498}{L}{BEWEGUNG DES SONNENSYSTEMS.\ \ TEIL C.}
\noindent und der Vektor \(\mathfrak{p}\) der parallaktischen Verschiebung ist durch das Vektorprodukt \(\mathfrak{p}\) von \(\mathfrak{v}\) und \(\mathfrak{h}\) gegeben;

\noindent\makebox[4em][l]{(34)}\hfill\(\mathfrak{p}=[\mathfrak{v}\mathfrak{h}]=(p_1,\,p_2,\,p_3)\quad\text{(Länge }R\sin X\text{)}.\)\hfill\mbox{}

Für die Komponenten des Vektors findet man:

\noindent\makebox[4em][l]{(35)}\hfill\(p_1=bh_3-ch_2,\quad p_2=ch_1-ah_3,\quad p_3=ah_2-bh_1\)\hfill\mbox{}

\noindent oder durch Einsetzen der Formeln (33):

\noindent\makebox[4em][l]{(36)}\hfill\(\left\{\begin{array}{l@{\;}l@{\;}l@{\;}l}
p_1= & +X(c^2+b^2) & -Yba & -Zca\\
p_2= & -Xab & +Y(a^2+c^2) & -Zcb\\
p_3= & -Xac & -Ybc & +Z(b^2+a^2).
\end{array}\right.\)\hfill\mbox{}

\noindent Auf der linken Seite der Normalgleichungen (31) steht also unter dem Summenzeichen wirklich der parallaktische Verschiebungsvektor \(\mathfrak{p}=(p_1,p_2,p_3)\) des Sterns mit den kartesischen Koordinaten \(a\), \(b\), \(c\) und die Normalgleichungen (31) nehmen jetzt die folgende einfache Gestalt an:

\noindent\makebox[4em][l]{(37)}\hfill\(\left\{\begin{array}{l}
\Sigma\,[A\,(r\,\Delta s)-p_1]=0\\
\Sigma\,[B\,(r\,\Delta s)-p_2]=0\\
\Sigma\,[C\,(r\,\Delta s)-p_3]=0.
\end{array}\right.\)\hfill\mbox{}

\noindent Hiermit ist die folgende eingangs aufgestellte Behauptung bewiesen:

Die Normalgleichungen der \textsc{Gauss-Airy}schen Methode verlangen, dass die Vektorsumme der transversalen Pekuliargeschwindigkeiten aller Sterne verschwinden soll.

\begin{center}e) \textls[120]{Mechanische Deutung der Koeffizienten der Normalgleichungen.}\end{center}
Die Formeln (36) besagen, dass die parallaktische Verschiebung eines Sterns gleich ist dem Drehimpuls, den er erführe, wenn er auf der Einheitskugel mit einer der Sonnengeschwindigkeit entsprechenden Winkelgeschwindigkeit um den Antiapex als ruhenden Pol rotieren würde.

Die Koeffizienten von \(X\), \(Y\), \(Z\) in den Normalgleichungen (31) sind die Trägheits- und Deviationsmomente des Sternsystems oder, anders ausgedrückt, die Koeffizienten der Gleichung des Trägheitsellipsoids der Sterngesamtheit, sofern man alle Sterne als mit derselben Masse (1) begabt und in gleichem Abstande (1) von der Sonne befindlich voraussetzt. Es tritt demnach bei der \textsc{Airy}schen Methode das Trägheitsellipsoid der Sterne selbst auf, während bei der \textsc{Kobold-Harzer}schen Methode das Trägheitsellipsoid ihrer \textsc{Bessel}schen Pole eine Rolle spielte. Während es bei der \textsc{Kobold-Harzer}schen Methode darauf ankam, die Lage der Hauptachsen zu finden, genügt es bei der \textsc{Airy}schen Methode, die Gleichungskoeffizienten des Trägheitsellipsoids zu berechnen, nämlich die Trägheits- und Deviationsmomente, die als Koeffizienten der Unbekannten \(X\), \(Y\), \(Z\) in den linearen Bestimmungsgleichungen (31) auftreten.

\begin{center}f) \textls[120]{Unterschied in der Weiterbehandlung der Normalgleichungen bei} \textls[120]{\textsc{Gauss}} \textls[120]{und} \textls[120]{\textsc{Airy}}.\end{center}
Bis zur Aufstellung der Normalgleichungen (29) bezw. (31) gehen \textsc{Gauss} und \textsc{Airy} völlig zusammen. Sie gehen aber auseinander in der Weiterbehandlung der rechten Seite dieser Gleichungen. \textsc{Airy} setzt für \(r\,.\,\Delta s\) wirklich die lineare E.-B. des einzelnen Sterns ein, so gut es geht, d.\,h. er entnimmt den Betrag der E.-B., \(\Delta s\), den Beobachtungen, und setzt (a.\,a.\,O. S.~156) für den Radiusvektor \(r\) den seiner Grössenklasse entsprechenden hypothetischen (von F.\,G.\,W. \textsc{Struve} statistisch gewonnenen) Zahlenwert ein. \textsc{Gauss} hingegen geht mehr summarisch vor: Er ersetzt in den Gleichungen (31) die einzelnen linearen Eigenbewegungen \((r\,.\,\Delta s)\) durch ihren Mittelwert \(t\):

\noindent\makebox[4em][l]{(38)}\(t=\) durchschnittliche lineare transversale E.-B. der zur Apexermittlung benutzten Sterne,
\clearpage\SourceLeaf{504}\HistoricalHead{499}{R}{BEMERKUNGEN.}
\noindent und führt anstelle der Geschwindigkeitskomponenten \(X\), \(Y\), \(Z\) dimensionslose Verhältniszahlen \(\xi\), \(\eta\), \(\zeta\) ein, indem er
\par\noindent(39)\hfill\(\displaystyle X=\xi t,\quad Y=\eta t,\quad Z=\zeta t\)\hfill\hphantom{(39)}
\par\noindent setzt. Die Eigengeschwindigkeit der Sonne wird in dieser neuen Bezeichnung ihrem Betrage nach gleich
\par\noindent(40)\hfill\(\displaystyle R=\sqrt{X^2+Y^2+Z^2}\;=\;t\sqrt{\xi^2+\eta^2+\zeta^2}\,.\)\hfill\hphantom{(40)}
\par\noindent Indem \textsc{Gauss} jetzt die Normalgleichungen (31) durch \(t\) kürzt, erhält er sie in ihrer folgenden endgültigen Gestalt:
\par\noindent(41)\hfill\(\displaystyle \left\{\begin{array}{@{}l@{\;}l@{\;}l@{\;}l@{}} {}+\xi\,\Sigma(b^2+c^2) & {}-\eta\,\Sigma ab & {}-\zeta\,\Sigma ac & {}=\Sigma A\\ {}-\xi\,\Sigma ab & {}+\eta\,\Sigma(c^2+a^2) & {}-\zeta\,\Sigma bc & {}=\Sigma B\\ {}-\xi\,\Sigma ac & {}-\eta\,\Sigma bc & {}+\zeta\,\Sigma(a^2+b^2) & {}=\Sigma C,\end{array}\right.\)\hfill\hphantom{(41)}
\par\noindent in der nur noch Verhältniszahlen ohne physikalische Dimension auftreten. Die drei Unbekannten \(\xi\), \(\eta\), \(\zeta\) sind die durch \(-t\) dividierten Geschwindigkeitskomponenten der Sonne. Ferner bezeichnet \textsc{Gauss} auf seinen Rechnungsblättern aus dem Jahr 1838, S. 469---471, (vgl. den Brief an \textsc{Olbers} vom 5. April 1838, S. 441) mit \(\Omega\) die Quadratsumme der übrigbleibenden »Fehler«, das heisst also die Quadratsumme der durch die Masseinheit \(t\) (vgl. Formel (38)) dividierten linearen transversalen Pekuliargeschwindigkeiten der \(n\) benutzten Sterne und berechnet \(\Omega\) nach einer der bekannten Regeln der Ausgleichsrechnung, beispielsweise gibt er folgende Formel:
\par\noindent(42)\hfill\(\displaystyle \Omega=\Sigma\left\{\left(\frac{\text{lin. transvers. Pek.-Geschw.}}{t}\right)^{2}\right\}=n-\xi\,\Sigma A-\eta\,\Sigma B-\zeta\,\Sigma C.\)\hfill\hphantom{(42)}
\par\noindent\(\Omega\) ist, im Vergleich zur Anzahl \(n\) der benutzten Sterne, \textls[120]{der durch Sonnenbewegung nicht mehr wegerklärbare Rest} der beobachteten Eigenbewegungen der Sterne.

Die vorstehende Entwicklung hat den Zweck, \textls[120]{die Wesensgleichheit dieser endgültigen \textsc{Gauss}schen Apexmethode mit der \textsc{Airy}schen Methode} ins Licht zu rücken; es wird jedoch nicht behauptet, \textsc{Gauss} habe seine Methode gerade auf dem angegebenen Wege gewonnen. Insbesondere findet sich für die vermutete Einführung der in (38) definierten Masseinheit \(t\) keine Belegstelle in \textsc{Gauss}' Papieren. Es bleibt vielmehr ungewiss, welcher Gedankengang \textsc{Gauss} auf seine Apexformeln (41) geführt haben mag. Er spricht sich auffälliger Weise nirgends darüber aus, dass er sie hier als »die ächte und am ungezwungensten mit der Wahrscheinlichkeitsrechnung zu verknüpfende Methode« (S. 424) bezeichnet, und dass er sie in seinem Brief an \textsc{Olbers} vom 5. April 1838 (S. 442) »ein willkürfreies Prinzip« nennt, »das eine ganz direkte Bestimmung des Endresultats gibt«; dies sind die einzigen Anhaltspunkte, die er uns über die Erfindung der \textsc{Airy}schen Methode überliefert hat.

37) Vgl. die Anmerkung 21, Formel (24).

38) Der Nenner \(m\) ist hier zu streichen. Der Sachverhalt, den \textsc{Gauss} hier im Auge hat, ist durch Formel (40) der Anm. 36 klargestellt.

39) Gemeint ist die im Briefe an \textsc{Olbers} vom 18. Dezember 1821, S. 409---410, aufgestellte Bedingung \(\Sigma(P'Q)^2=\) Minimum; die in demselben Briefe, S. 411, angedeutete Methode, bei der nur die Richtungen der E.-B. berücksichtigt werden, bezeichnet \textsc{Gauss} in seinem Briefe an \textsc{Olbers} vom 15. Januar 1822, S. 416, (vorübergehend) als seine zweite Methode.

\begin{center}\rule{.18\textwidth}{.4pt}\end{center}
\clearpage\SourceLeaf{505}\HistoricalHead{500}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL C.}
\begin{center}\textls[120]{Bemerkungen zu \textsc{Gauss}' Briefwechsel mit \textsc{Bessel} vom Winter 1822---1823,}\\ \textls[120]{Seite 426---427.}\end{center}
Dieser Briefwechsel ergibt auf \textsc{Gauss}' Seite nichts Neues, da \textsc{Gauss} selbst seine eigenen Apexresultate »ganz fremd« geworden sind; er gibt aber \textsc{Bessel} Veranlassung, seine abwartende Haltung in der Apexfrage näher zu begründen.

40) Über die Göttinger Preisfrage vom Jahre 1819 vgl. die Anm. 1, S. 483.

41) Vgl. die auf Seite 408 und 416---425 abgedruckten vier ersten Apexbriefe von \textsc{Gauss} an \textsc{Olbers}.

42) \textsc{Bessel} war demnach zwar über \textsc{Olbers}' Apexberechnung durch \textsc{Olbers}' Brief vom 24. Dezember 1821, S. 411, unterrichtet, nicht aber über die Apexuntersuchungen von \textsc{Gauss}.

43) \textsc{Gauss} spielt hier auf die das Apexproblem betreffende Stelle in \textsc{Bessels} \textit{Fund. Astron.}, S. 308---310 an. \textsc{Bessel} spricht sich über die Gründe, die ihm eine Weiterbeschäftigung mit Apexberechnungen nicht rätlich erscheinen liessen, in seinem Antwortbrief, S. 427, aus.

44) \textsc{Gauss} spricht seinen Vorsatz, seine alten Apexuntersuchungen vom Winter 1821---22 wieder aufzunehmen, am 15. November 1822 und am 5. November 1823 in seinen Briefen an \textsc{Bessel}, sowie anscheinend auch im Mai 1823 mündlich gegenüber \textsc{Olbers} (Anm. 47) aus, scheint ihn aber erst 1838 verwirklicht zu haben.

45) Über \textsc{Gauss}' unausgeführt gebliebenen Plan, selbst Eigenbewegungsbeobachtungen am Meridiankreis anzustellen, vgl. Anm. 30 und 49.

46) Mit dem »besonderen Weg« meint \textsc{Gauss} vermutlich seine graphisch-abzählende Apexermittlung, Anm. 34; darauf scheint wenigstens der Ausdruck »ziemlich prononcirt« hinzudeuten.

\begin{center}\rule{0.18\textwidth}{0.4pt}\end{center}

\begin{center}\textls[120]{Bemerkungen zu \textsc{Olbers}' Briefwechsel mit \textsc{Gauss} in den Jahren 1823 und 1826,}\\ \textls[120]{die Apexberechnung betreffend.}\end{center}
Die S. 429---430 abgedruckten Briefstellen betreffen die Hin- und Hersendung von \textsc{Gauss}' vier ersten Apexbriefen (S. 408, 416---425) und zeigen die besondere Wichtigkeit, die \textsc{Gauss} und \textsc{Olbers} diesen Briefen beilegen. \textsc{Olbers} erörtert den Einfluss der fehlerhaften Präzessionskonstante auf die Apexberechnung und eine interessante Parallele mit dem Apexproblem der geozentrischen Kometenbewegungen.

\begin{center}\textls[120]{Einzelanmerkung:}\end{center}
47) Augenscheinlich hat \textsc{Gauss}, als er in der zweiten Maihälfte 1823 \textsc{Olbers} in Bremen besuchte, diesen um Rückgabe seiner (\textsc{Gauss}') vier Apexbriefe aus dem Winter 1821---1822 gebeten; \textsc{Olbers} hat sie im Oktober 1823 an \textsc{Gauss} übersandt, und \textsc{Gauss} hat sie sich im Juni-Juli 1826 abschreiben lassen, ehe er sie an \textsc{Olbers} zurücksandte. Diese Abschrift der vier ersten Apexbriefe ist noch im Nachlass vorhanden und besonders wichtig durch den von \textsc{Gauss} an ihrem Schluss angebrachten, im Originalbrief fehlenden, auf Seite 440 abgedruckten Zusatz über die zu erwartende Streuung in den Positionswinkeln der Eigenbewegungen der Sterne.

\begin{center}\rule{0.18\textwidth}{0.4pt}\end{center}

\begin{center}\textls[120]{Bemerkungen zu \textsc{Gauss}' Brief an \textsc{Bessel} vom 5. November 1823, S. 430.}\end{center}
Diese Briefstelle gibt Aufschluss über \textsc{Gauss}' Bemühungen, besseres Eigenbewegungsmaterial als Unterlage zu einer neuen Apexberechnung zu erlangen.

\begin{center}\textls[120]{Einzelanmerkungen:}\end{center}
48) \textsc{Gauss}' Apexberechnungen lag im Winter 1821---22 die von \textsc{Bessel} in den \textit{Fund. Astron.} gegebene Katalogvergleichung zwischen \textsc{Bradley} und \textsc{Piazzi} zugrunde; nun aber verwirft \textsc{Gauss} \textsc{Piazzis} Katalog.
\clearpage\SourceLeaf{506}\HistoricalHead{501}{R}{BEMERKUNGEN.}
49) Wie \textsc{Gauss} in seinem Briefe vom 16. Februar 1838 an \textsc{Argelander} erwähnt, blieb sein Plan, selbst Eigenbewegungsbeobachtungen am Meridiankreis anzustellen, aus Zeitmangel unausgeführt. Über \textsc{Gauss}' frühere Bestimmungen von Eigenbewegungen aus eigenen Beobachtungen im Jahre 1820, die er in seinem Briefe an \textsc{Olbers} vom 22. Januar 1822 (S. 422) erwähnt, siehe S. 343, 346, 354, 355 dieses Bandes.

\begin{center}\rule{.18\textwidth}{.4pt}\end{center}

\begin{center}\textls[120]{Bemerkungen zu} \textsc{Gauss}' \textls[120]{Brief an} \textsc{Argelander} \textls[120]{vom 16. Februar 1838}, S. 433.\end{center}

Das Erscheinen von \textsc{Argelanders} Apexarbeit vom Jahre 1837 gibt \textsc{Gauss} Veranlassung, \textsc{Argelander} in seine Apexuntersuchungen vom Winter 1821---22 einzuweihen. Dass sich \textsc{Gauss} hierbei auf seine graphisch-abzählende Methode und seine Formel für die Häufigkeit retrograder Sterne beschränkt, dagegen seine »\textsc{Airy}sche Methode« gar nicht erwähnt, braucht nicht als Zurücksetzung oder Zurückhaltung der letzteren gedeutet zu werden, sondern kann daran liegen, dass \textsc{Gauss} die \textsc{Airy}sche Methode im Februar 1838 als noch nicht erprobt ansah oder seine Notizen über sie gerade nicht zur Hand hatte.

\begin{center}\textls[120]{Einzelanmerkungen}:\end{center}

50) \textsc{Argelanders} Apexuntersuchungen befinden sich an folgenden beiden Stellen:

a) \textsc{Fr. Argelander}, \textit{Über die eigene Bewegung des Sonnensystems, hergeleitet aus den eigenen Bewegungen der Sterne} (lu le 3 février 1837), Mémoires présentés à l'Académie des Sciences de St. Pétersbourg par divers savants, Petersburg 1837, pag. 561---605. \textsc{Gauss} benutzt offenbar einen Sonderabdruck, der die Seitenzahlen 1 bis 45 trägt. Zu diesem Sonderabdruck war ein Druckfehlerverzeichnis auf besonderem losem Blatt ausgegeben worden. Ein Exemplar dieses Druckfehlerverzeichnisses befindet sich in \textsc{Gauss}' handschriftlichem Nachlass. Es ist von besonderer Wichtigkeit wegen der handschriftlichen Notizen, zu denen \textsc{Gauss} die freie Rückseite des Blatts benutzt hat. Einen Abdruck dieser Notizen siehe S. 438---439.

Das Druckfehlerverzeichnis selbst sei hier, da wohl nicht allgemein zugänglich, nachstehend abgedruckt:

\begin{center}\adjustbox{max width=\linewidth}{\begin{tabular}{@{}l r@{\;${=}$\;}l|l r l|l|l@{}}
\multicolumn{6}{l}{} & \multicolumn{1}{|c|}{statt} & \multicolumn{1}{c}{lies}\\
\hline
pag. & 4 & 564 & Zeile & 17 & (nicht 27) & seine & jene\\
» & 11 & 571 & Zeile & 21 & & Reibungen & Richtungen\\
» & 13 & 573 & Zeile & 19 & & auf den & auf dem\\
» & 14 & 574 & Zeile & 20 & & $-\,$Cotg $d$ & $-\,$Cotg $d_1$\\
» & 20 & 580 & Zeile & 20 & & gewiss & gering\\
» & 21 & 581 & Zeile & 16 & & eines & einer\\
» & 27 & 587 & Zeile & 6 & & $d\psi'$ Sin $\delta$ & $d\psi'$ Sin $\chi$\\
» & 27 & 587 & Zeile & 6 & & Cos Tg$D$ Cotg $(\alpha-A)$ & Cos $\delta$ Tg$D$ Cotg $(\alpha-A)$\\
» & 27 & 587 & Zeile & 20 & & erweitert & erleichtert\\
» & 27 & 587 & Zeile & 26 & & Richtungsgleichungen & Bedingungsgleichungen\\
» & 28 & 588 & Zeile & 1 & \multicolumn{1}{|l|}{} & Zeiten & Zeichen\\
» & 30 & 590 & Zeile & 9 & \multicolumn{1}{|l|}{} & drittehalb & achtehalb\\
» & 34 & 594 & No. & 14 & \multicolumn{1}{|l|}{Col. $\psi'$} & $124^0\,\SourceUncertain{55}{35}'$ & $124^0\,45'$\\
» & 35 & 595 & No. & 419 & \multicolumn{1}{|l|}{Col. $\psi$} & $346^0\,47'$ & $346^0\,37'$\\
» & 36 & 596 & No. & 41 & \multicolumn{1}{|l|}{Col. $\psi'-\psi$} & \phantom{0}$37^0\,22'$ & \phantom{0}$33^0\,22'$\\
» & 38 & 598 & No. & 246 & \multicolumn{1}{|l|}{Col. $\psi$} & $223^0\,46'$ & $123^0\,46'$\\
» & 38 & 598 & No. & 217 & \multicolumn{1}{|l|}{} & No. 217 & No. 277\\
» & 41 & 601 & Zeile & 18 & \multicolumn{1}{|l|}{} & nah & nahe\\
» & 41 & 601 & Zeile & 19 & \multicolumn{1}{|l|}{} & undedeutende & unbedeutende\\
» & 42 & 602 & Zeile & 23 & \multicolumn{1}{|l|}{} & im Raume & im Perseus\\
\end{tabular}}\end{center}
\clearpage\SourceLeaf{507}\HistoricalHead{502}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL C.}
\noindent b) \textsc{Fr. Argelander}, \textit{Über die eigene Bewegung des Sonnensystems}, Astronomische Nachrichten Band 16, Altona 1839, Seite 43---56 (nebst Berichtigung Seite 284) und Band 17 (1840), Seite 209---216.

51) Über die Göttinger Preisfrage vgl. Anm. 1.

52) Die äussere Veranlassung war wohl \textsc{Olbers}' Apexberechnung S. 406.

53) \textsc{Gauss}' vier erste Apexbriefe an \textsc{Olbers} siehe Seite 408, 416---425.

54) Siehe die Figur auf Seite 451.

55) Im Erstabdruck dieses Briefs, Astron. Nachr. Bd. 183, Seite 187, Zeile 30---32 von oben ist zu berichtigen
\begin{center}\begin{tabular}{@{}l@{\qquad}l@{\quad}l@{}}
\(\omega\) Herculis & in & \(w\) Herculis\\
\(z\) (\(\zeta\)?) Sagittae & in & \(z\) Sagittae\\
\(\gamma\) Ceti & in & \(\tau\) Ceti.
\end{tabular}\end{center}
\noindent Über die Bezeichnung »\(z\) Sagittae« vgl. die Fussnote 2, Seite 454.

56) In \textsc{Gauss}' viertem Apexbrief an \textsc{Olbers}, Seite 423---424.

57) \textsc{Gauss}' sechste Apexdefinition vom 29. Januar 1822, die hier wieder anklingt, motiviert er ausführlicher in der auf S. 438 abgedruckten Notiz. Hingegen ist von den hier von \textsc{Gauss} als »angefangen, aber nicht vollendet« bezeichneten Rechnungen im Nachlass nichts vorhanden.

58) \textsc{Gauss}' Verzeichnis dieser 72 (nicht 70) für \textsc{Argelander}s Apex ungünstigen Sterne siehe S. 439.

59) Über \textsc{Gauss}' Formel für die Wahrscheinlichkeit retrograder Sterne vgl. Anm. 15, Seite 488.

\begin{center}\rule{.25\textwidth}{.4pt}\end{center}

\begin{center}\textls[120]{Bemerkungen zu der auf Seite} 438---439 \textls[120]{abgedruckten Notiz von} \textls[120]{\textsc{Gauss}}.\end{center}

60) Diese Notiz befindet sich auf der freien Rückseite des bereits in Anm. 50 erwähnten gedruckten Druckfehlerverzeichnisses. Sie ist als gleichzeitig mit \textsc{Gauss}' Brief vom 16. Februar 1838 an \textsc{Argelander} entstanden anzusehen und deswegen wichtig, weil sie einen klaren Einblick in den Gedankengang gewährt, der \textsc{Gauss} bereits am 22. Januar 1822 auf seine merkwürdige sechste Apexdefinition geführt hatte (vgl. Anm. 26). Die Gedankenentwicklung ist wohl ohne weiteres verständlich: \(P\) ist der im Grosskreis der beobachteten Eigenbewegung \(90^0\) vom Stern vorausgelegene Punkt der Himmelskugel, \(Q\) der »\textsc{Bessel}sche Pol« der beobachteten Eigenbewegung, \(R\) der Antiapex, \(SR=\vartheta\) die Antiapexdistanz des Sterns, \(\psi\) die Positionswinkeldifferenz der beobachteten gegen die parallaktische Bewegung des Sterns \(S\). \(\alpha\) ist die Anzahl der günstigen, \(\beta\) die Anzahl der ungünstigen (»retrograden«) Sterne. Für die günstigen ist \(\psi<90^0\), für die retrograden \(\psi>90^0\). In der Figur 5, S. 438, muss man sich von \(R\) aus die Grosskreise nach \(S\), \(P\) und \(Q\) gezogen denken.

61) Es folgt dann, S. 439, ein Nummernverzeichnis der 72 für \textsc{Argelander}s Apex ungünstigen (retrograden) Sterne (\textsc{Gauss} schreibt »71 Sterne«, weil er No. 459 anfänglich übersehen hatte), und schliesslich --- und das verdient besondere Beachtung --- eine Zusammenstellung derjenigen \textsc{Argelander}schen Sterne, deren beobachtete Eigenbewegung auf ihrer parallaktischen Bewegung ungefähr senkrecht steht (Winkel \(\psi\) zwischen \(\pm 80^0\) und \(\pm 100^0\)). (Z. B. findet \textsc{Argelander} für Stern No. 495 den Winkel \(\psi-\psi'=-80^0\,13'\), wie man durch Nachschlagen bei \textsc{Argelander}, in der oben, Anm. 50, unter a) genannten Abhandlung, S. 595, 2. Zeile von unten, leicht bestätigt. Was \textsc{Gauss} hier \(\psi\) nennt, heisst bei \textsc{Argelander} \(\psi-\psi'\).) \textsc{Gauss} erhält das Ergebnis, dass von den 390 \textsc{Argelander}schen Sternen 23 einen Positionswinkel \(\psi\) zwischen \(\pm 80^0\) und \(\pm 100^0\) haben. Von hier führt offenbar eine Gedankenbrücke zu jener \textsc{Gauss}schen Formel [55] für die Wahrscheinlichkeitsfunktion des Positionswinkels der Eigenbewegungen der Sterne,- die auf S. 440 abgedruckt und in der folgenden Anmerkung begründet ist. Von einer zahlenmässigen Auswertung jener Formel findet sich allerdings auch hier nichts. Man kann sich aber wohl denken, dass \textsc{Gauss} sie als Kriterium
\clearpage\SourceLeaf{508}\HistoricalHead{503}{R}{BEMERKUNGEN.}
\noindent benutzen wollte, um die Hypothese von der zufälligen Verteilung der Pekuliarbewegungen, auf der diese Formel beruht, an der Erfahrung statistisch zu prüfen.

62) \textls[120]{Ableitung der \textsc{Gauss}schen Formel für die Häufigkeitsfunktion des Positionswinkels der Eigenbewegung der Sterne.}

Es ist nicht bekannt, auf welchem Wege \textsc{Gauss} seine oben (S. 440) aus dem Nachlass mitgeteilte Formel [55] gefunden hat. Dass diese Formel unter der Voraussetzung

\smallskip\par\noindent\makebox[\linewidth]{\rlap{\hspace*{2.2em}(43)}\hfill\(0^0\leqq\vartheta\leqq90^0\)\hfill}\par\smallskip
\noindent richtig ist, lässt sich folgendermassen zeigen:

\begin{center}
\GaussFigure{o-063}{
}
\end{center}

Es sei in der Figur, in der die Zeichnungsebene links senkrecht zum Visionsradius gedacht ist,

\smallskip\par\noindent\makebox[\linewidth]{\rlap{\hspace*{2.2em}(44)}\hfill\(\displaystyle\overline{ES}=\cos u=\frac{\sin\chi}{a}\)\hfill}\par\smallskip
\noindent diejenige parallaktische Verschiebung au der um die Sonne \(S\) geschlagenen Einheitskugel, die ein Stern in der Apexdistanz \(\chi\) erleidet, wenn die Eigengeschwindigkeit der Sonne gleich

\smallskip\par\noindent\makebox[\linewidth]{\rlap{\hspace*{2.2em}(45)}\hfill\(\displaystyle R=\frac{1}{a}\)\hfill}\par\smallskip
\noindent gesetzt wird. Die Pekuliargeschwindigkeit des Sterns sei durch den Vektor \(\overline{SZ}\) nach Grösse und Richtung dargestellt. Dann ist \(\overline{EZ}\) die beobachtbare Eigenbewegung des Sterns in der zum Visionsradius senkrecht gedachten Zeichnungsebene. Parallel zum Visionsradius denken wir uns durch den Punkt \(E\) zwei Ebenen gelegt, die eine \(\overline{ES}\) soll durch den Mittelpunkt \(S\) der Einheitskugel gehen, die andere \(\overline{EM}\) mit der ersteren einen vorgegebenen spitzen Winkel \(\vartheta\) bilden, so dass sie die Oberfläche der Einheitskugel in einem Kleinkreis (Figur rechts) \(VE_1\,WE_2\) schneidet. Die Spur der letzteren Ebene in der Zeichnungsebene sei mit \(\overline{VW}\) bezeichnet, so dass Winkel \(SEW=\vartheta\) ist. Durch diese beiden Ebenen \(\overline{ES}\) und \(\overline{VEW}\) zerfällt die Einheitskugel in vier, je von einem Grosskreisbogen und einem Kleinkreisbogen begrenzte Zwickel, welche \textsc{Gauss} mit \(F_1\), \(E_2\), \(F_3\) und \(F_4\) bezeichnet (vgl. auch die Figur Seite 440). \(F_1\) und \(F_3\) sind spitze, \(F_2\) und \(F_4\) stumpfe Zwickel, da ja \(\vartheta\) als spitzer Winkel vorausgesetzt wurde. Die notwendige und hinreichende Bedingung dafür, dass der Positions-
\clearpage\SourceLeaf{509}\HistoricalHead{504}{L}{BEWEGUNG DES SONNENSYSTEMS.\ \ TEIL C.}
\noindent winkel der beobachteten E.-B. relativ zur Richtung der parallaktischen Bewegung, also die Grösse \(\omega=\psi'-\psi\) in \textsc{Argelanders} Sinn, zwischen \(\pi-\vartheta\) und \(\pi\) gelegen sei, ist dann die, dass der Punkt \(Z\) im Zwickel \(F_1\) liegt. Sieht man nun jede Raumrichtung als gleichwahrscheinlich für die Pekuliarbewegung an, so ist \textls[120]{die Wahrscheinlichkeit} dafür, dass \(\omega=\psi'-\psi\) zwischen \(\pi-\vartheta\) und \(\pi\) gelegen sei, \textls[120]{durch den Flächeninhalt des Zwickels \(F_1\) in Teilen der gesamten Oberfläche der Einheitskugel gegeben}, und es ist also nur noch nötig, den Flächeninhalt des Zwickels \(F_1\) zu berechnen.

Zum Zweck dieser Berechnung lege man unendlich nahe bei \(\overline{VW}\) eine Parallelebene zur Schnittebene \(\overline{VW}\) und berechne vorerst denjenigen infinitesimalen Streifen \(\Delta F_1\) des Zwickels \(F_1\), der zwischen die beiden unendlichnahe benachbarten Ebenen \(\overline{VW}\) fällt. Man kann sich die Parallelebene zu \(\overline{VW}\) etwa dadurch entstanden denken, dass der Punkt \(E\) um ein infinitesimales Stück \(d(\cos u)\) von \(S\) wegrückt und die Ebene \(\overline{VW}\) dabei mitnimmt. Die infinitesimale Höhe des gesuchten Zwickelstreifens \(\Delta F_1\) lässt sich dann leicht zu \(\sin\vartheta\,.\,d(\cos u):r\) berechnen, wenn \(r\) die Hälfte der Sehne \(VW\), also \(r={}^1\!/_2\,VW=MW\) bedeutet. Die Grundlinie des trapezförmigen Zwickelstreifens \(\Delta F_1\) erscheint in ihrer wahren Grösse in Gestalt des Kreisbogens \(E_1VE_2\) der Figur rechts, die die Kugelschnittfläche \(VEW\) in die Zeichnungsebene umgelegt zeigt. \(E_1EE_2\) ist eine zum Visionsradius parallele Kugelsehne, und wegen der Rotationssymmetrie der Kugel um den Durchmesser \(SE\) sind die Strecken \(EE_1\) und \(EE_2\) der Figur rechts ebenso lang wie die zu \(SE\) senkrechte Strecke \(EE_3\) der Figur links also gleich \(\sin u\). \(EM\) ist in beiden Figuren mit \(p\) bezeichnet, der halbe Öffnungswinkel \(E_1MV\) des Bogens \(E_1VE_2\) heisse \(s\). Dann hat der Bogen \(E_1VE_2\) die Bogenlänge \(2rs\), und der gesuchte Flächeninhalt des Zwickelstreifens \(\Delta F_1\) von \(F_1\) beträgt

\medskip\noindent\hspace*{2em}(46)\hfill\(\Delta F_1=2rs\sin\vartheta\,.\,d(\cos u):r.\)\hfill\hphantom{\hspace*{2em}(46)}\medskip

\noindent Man hat also

\medskip\noindent\hspace*{2em}(47)\hfill\(\displaystyle\frac{1}{2}F_1=\int\limits_{\cos u}^{1}s\sin\vartheta\,.\,d\,(\cos u)\)\hfill\hphantom{\hspace*{2em}(47)}\medskip

\noindent als Funktion von \(u\) und \(\vartheta\) zu berechnen, wobei zufolge der Figuren

\medskip\noindent\hspace*{2em}(48)\hfill\(\displaystyle\mathrm{tang}\,s=\frac{\sin u}{p}=\frac{\mathrm{tang}\,u}{\cos\vartheta}\)\hfill\hphantom{\hspace*{2em}(48)}\medskip

\noindent zu setzen ist. Die in (47) verlangte Integration gestaltet sich besonders einfach durch folgenden Kunstgriff:

\noindent\begin{minipage}[t]{.42\textwidth}\vspace{0pt}\centering
\GaussFigure{o-064}{\begin{tikzpicture}[scale=0.78,font=\sffamily\small]
\coordinate (U) at (6.35,0);
\coordinate (B) at (1.35,-1.8);
\coordinate (C) at (1.35,-3.3);
\coordinate (D) at (1.35,-4.2);
\coordinate (A) at (4.52,-2.05);
\coordinate (P) at (5.35,-2.02);
\coordinate (Q) at (4.93,-2.52);
\draw (B) -- (C);
\draw[densely dotted] (C) -- (D);
\draw (B) .. controls (3.0,-2.1) .. (A);
\draw (C) .. controls (3.3,-3.05) .. (A);
\draw (A) .. controls (5.4,-1.35) .. (U);
\draw (A) -- (P);
\draw (A) -- (Q);
\draw[dashed] (P) .. controls (5.85,-1.3) .. (U);
\draw[dashed] (P) -- (Q);
\draw[dashed] (Q) .. controls (3.6,-3.9) .. (D);
\draw (1.35,-2.3) arc[start angle=-90,end angle=-12,radius=0.5];
\draw (1.85,-3.38) arc[start angle=-5,end angle=90,radius=0.5];
\draw (1.88,-4.38) arc[start angle=-30,end angle=90,radius=0.55];
\draw (3.85,-2.38) arc[start angle=210,end angle=180,radius=0.7];
\foreach \p in {U,B,C,D,A,P,Q} \draw[fill=white] (\p) circle (0.08);
\node[above] at (6.35,0.25) {U};
\node[above] at (1.35,-1.55) {B};
\node[above] at (4.35,-1.75) {A};
\node[left] at (1.25,-3.2) {C};
\node at (2.95,-1.7) {s};
\node[left] at (1.3,-2.55) {u};
\node at (2.85,-2.95) {t};
\node at (1.6,-2.05) {\(\vartheta\)};
\node at (1.55,-3.0) {90};
\node at (1.6,-3.95) {90};
\node at (1.5,-4.2) {\(\vartheta\)};
\node at (4.1,-2.15) {\(\alpha\)};
\node at (4.95,-1.82) {ds};
\node[rotate=-60] at (5.15,-2.5) {dt};
\node[rotate=52] at (5.45,-1.1) {90\(^0\) - t};
\draw (0.95,-3.35) .. controls (0.75,-3.4) and (0.85,-3.7) .. (0.7,-3.75) .. controls (0.85,-3.8) and (0.75,-4.1) .. (0.95,-4.15);
\node[left] at (0.7,-3.75) {du};
\end{tikzpicture}}
\end{minipage}\hfill
\begin{minipage}[t]{.56\textwidth}\vspace{0pt}
\hspace*{\parindent}Laut Formel (48) stehen die Grössen \(s\), \(u\) und \(\vartheta\) in derselben Abhängigkeit von einander wie Hypothenuse, Kathete und eingeschlossener Winkel eines rechtwinkligen sphärischen Dreiecks. Man konstruiert also auf einer Hilfskugel ein rechtwinkliges sphärisches Dreieck \(BCA\), in dem an der Ecke \(C\) ein rechter Winkel, an der Ecke \(B\) der spitze Winkel \(\vartheta\) liegen und die Seite \(BC\) gleich \(u\) sein soll (vgl. nebenstehende Figur). Die Hypothenuse \(BA\) wird dann gleich \(s\) sein. Der Winkel an der Ecke \(A\) heisse \(\alpha\), die Kathete \(CA\) heisse \(t\). Im sphärischen Dreieck \(BCA\) ist dann der Winkel \(\alpha\) gegeben durch die Formel
\end{minipage}

\medskip\noindent\hspace*{2em}(49)\hfill\(\cos\alpha=\sin\vartheta\,.\,\cos u.\)\hfill\hphantom{\hspace*{2em}(49)}\medskip

\noindent Daraus folgt, dass der Winkel \(\alpha\) auch in der vorigen Figur auftritt, dass dort nämlich die Strecke \(MS\) gleich \(\cos\alpha\) ist.
\clearpage\SourceLeaf{510}\HistoricalHead{505}{R}{BEMERKUNGEN.}\HistoricalFoot{XI1.}{64}
Indem man in Formel (47) \(\cos\alpha\) durch die Formel (49) einführt und partiell integriert, erhält man zunächst
\begin{flalign*}
\text{(50)}&& \int s\,.\,\sin\vartheta\,.\,d\,(\cos u)=\int s\,.\,d\,(\cos\alpha)\;=\;s\,.\,\cos\alpha-\int\cos\alpha\,.\,ds. &&
\end{flalign*}
Um das Integral \(\int\cos\alpha\,.\,ds\) zu berechnen, variiert man das Hilfsdreieck \(BCA\) in der Weise, dass man die Seite \(BC\) über \(C\) hinaus um ein infinitesimales Stück \(du\) verlängert, ohne die Winkel bei \(B\) und \(C\) zu ändern. Die Ecke \(A\) wandert dabei in der Verlängerung von \(BA\) um ein Stück \(ds\) weiter, die Kathete \(CA=t\) wächst um ein Stück \(dt\). Eine leichte Zwischenrechnung ergibt das ohnehin plausible Resultat:
\begin{flalign*}
\text{(51)}&& \cos\alpha\,.\,ds\;=\;dt. &&
\end{flalign*}
\noindent Hiermit ist die in Formel (47) geforderte Integration bereits ausgeführt: Man hat
\begin{flalign*}
\text{(52)}&& \int s\,.\,\sin\vartheta\,.\,d\,(\cos u)\;=\;s\,.\,\cos\alpha-t. &&
\end{flalign*}
\noindent Die obere Integrationsgrenze \((\cos u=1)\) liefert keinen Beitrag, weil das Hilfsdreieck \(BCA\) für \(u=0\) auf einen Punkt zusammenschrumpft; es ergibt sich also als Endformel für \(F_1\)
\begin{flalign*}
\text{(53)}&& \tfrac{1}{2}F_1\;=\;t-s\,.\,\cos\alpha. &&
\end{flalign*}
\noindent Das ist bereits die von \textsc{Gauss} S. 440 angegebene Formel, da ja im Dreieck \(BCA\)
\begin{flalign*}
\text{(54)}&& \operatorname{tang}t &= \sin u\,.\,\operatorname{tang}\vartheta &&\\
\text{(55)}&& t &= \operatorname{arc}\operatorname{tang}(\sin u\,.\,\operatorname{tang}\vartheta) &&
\end{flalign*}
\noindent und zufolge (48)
\begin{flalign*}
\text{(56)}&& s &= \operatorname{arc}\operatorname{tang}(\operatorname{tang}u:\cos\vartheta) &&
\end{flalign*}
\noindent ist. Der Flächeninhalt des Zwickels \(F_2\) ergibt sich unmittelbar aus der Formel (53), weil ja \(F_1\) und \(F_2\) zusammen eine Kugelhaube von der Höhe \(MY=1-\cos\alpha\) bilden. Entsprechend bilden \(F_3\) und \(F_4\) zusammen eine Kugelhaube von der Höhe \(1+\cos\alpha\), und \(F_1\) und \(F_4\) zusammen eine Halbkugel. Die Formeln
\begin{flalign*}
\text{(57)}&& F_1+F_2 &= 2\pi(1-\cos\alpha) &&\\
\text{(58)}&& F_1+F_4 &= 2\pi &&\\
\text{(59)}&& F_3+F_4 &= 2\pi(1+\cos\alpha) &&
\end{flalign*}
\noindent liefern also unmittelbar \(F_2\), \(F_4\) und \(F_3\), wenn man durch Formel (53) \(F_1\) berechnet hat.

Anstatt die Formeln (57) bis (59) zu benutzen, hätte man den Flächeninhalt der Zwickel \(F_2\), \(F_3\), \(F_4\) auch unmittelbar durch ein analoges Integrationsverfahren auswerten können und gefunden:
\begin{flalign*}
\text{(60)}&& \frac{1}{2}F_2=\int\limits_{\cos u}^{1}(\pi-s)\sin\vartheta\,.\,d\,(\cos u)+\pi(1-\sin\vartheta) &= \pi-t-(\pi-s)\cos\alpha, &&\\[2ex]
\text{(61)}&& \frac{1}{2}F_3=\int\limits_{-1}^{\cos u}(\pi-s)\sin\vartheta\,.\,d\,(\cos u)-\pi\sin\vartheta\qquad\qquad &= t+(\pi-s)\cos\alpha, &&\\[2ex]
\text{(62)}&& \frac{1}{2}F_4=\int\limits_{-1}^{\cos u}s\sin\vartheta\,.\,d\,(\cos u)+\pi\qquad\qquad\qquad\qquad &= \pi-t+s\cos\alpha. &&
\end{flalign*}
\begin{center}\rule{4cm}{0.4pt}\end{center}
\clearpage\SourceLeaf{511}\HistoricalHead{506}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL C. BEMERKUNGEN.}
\begin{center}\textls[120]{Verzeichnis der vor- und nachgaussischen Literatur über die Bewegung des Sonnensystems, auf die im vorigen Bezug genommen ist.}\end{center}
\begin{enumerate}
\item[1.] \textsc{James Bradley}, \textit{London Phil. Trans. 1748.} Die betreffende Stelle ist weiter oben, S. 448---449, zum Wiederabdruck gebracht.
\item[2.] \textsc{Wilhelm Herschel}, drei Abhandlungen in den \textit{London Phil. Trans. 1783, 1805 und 1806} = \textit{Scientific papers}, vol. \textbf{1}, p. 108; vol. \textbf{2}, p. 317; vol. \textbf{2}, p. 338; vgl. die Fussnote S. 449.
\item[3.] F. W. \textsc{Bessel}, \textit{Fundamenta Astronomiae pro anno 1755 deducta ex observationibus viri incomparabilis James Bradley}, Regiomonti 1818, p. 308---310 (Einführung und Tabelle der »\textsc{Bessel}schen Pole«). Hierzu als Ergänzung eine auf Seite 427 abgedruckte Briefstelle, die auch eine Definition des Apex enthält.
\item[4.] \textsc{Fr. Argelander}, drei Abhandlungen, vgl. Anm. 50.
\item[5.] A. \textsc{Bravais}, \textit{Mémoire sur le mouvement propre du système solaire dans l'espace}, Journal de mathématiques pures et appliquées, première série, tome \textbf{8}, année 1843, Paris 1843, p. 435---488.

\noindent Einen Auszug aus vorstehender Arbeit, unter Weglassung aller Formeln, veröffentlichte \textsc{Bravais} in den \textit{Comptes Rendus hebdomadaires} tome \textbf{16}, Paris 1843, p. 494 und tome \textbf{17}, Paris 1843, p. 888.
\item[6.] \textsc{Encke}, \textit{Besprechung von F. G. W. Struve's Études d'astronomie stellaire}, Astronomische Nachrichten Band \textbf{26} (1848), No. 622, S. 348. Die auf \textsc{Gauss} bezügliche Stelle ist weiter oben, Seite 445---446, zum Wiederabdruck gebracht.
\item[7.] A. \textsc{v. Humboldt}, \textit{Kosmos}, dritter Band, Stuttgart und Tübingen 1850, S. 279---280 und S. 287. Die auf die Bewegung des Sonnensystems, insbesondere auf \textsc{Gauss} bezügliche Stelle ist weiter oben, Seite 448---450 abgedruckt.
\item[8.] G. B. \textsc{Airy}, \textit{On the Movement of the Solar System in Space}, Memoirs of the R. Astronomical Society, vol. 28, London 1860, p. 143---171 (read March 11, 1859).
\item[9.] H. \textsc{Kobold}, \textit{Über die Bewegungen im Fixsternsysteme}, Astronomische Nachrichten, Bd. 125, No. 2981, S. 65---72 (Mai 1890).
\item[10.] H. \textsc{Kobold}, \textit{Über die Bestimmung der eigenen Bewegung des Sonnensystems}, Astronom. Nachr., Bd. 132, No. 3163---3164, S. 305---326 (Febr. 1893).
\item[11.] P. \textsc{Harzer}, \textit{Bemerkung zu Herrn Kobolds Aufsatz »Über die Bestimmung der eigenen Bewegung des Sonnensystems«}, Astronom. Nachr., Bd. 133, No. 3173, S. 79---82 (Mai 1893).
\item[12.] H. \textsc{Kobold}, \textit{Untersuchung der Eigenbewegungen des Auwers-Bradley-Katalogs nach der Besselschen Methode}, Nova Acta der kaiserl. Leop.-Carol. deutschen Akademie der Naturforscher, Bd. 64, No. 5, Halle a. S. 1895.
\item[13.] E. \textsc{Anding}, \textit{Kritische Untersuchungen über die Bewegung der Sonne durch den Weltraum}, München 1901.
\end{enumerate}
\begin{flushright}O. \textsc{Birck}.\hspace*{2em}\end{flushright}
\begin{center}\rule{12em}{0.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\pdfbookmark[0]{BERICHTIGUNGEN UND ERGÄNZUNGEN.}{orig-div-512-0}\hypertarget{orig-div-512-0}{}\zlabel{orig-div-512-0}\SourceLeaf{512}\NoSourceHead\HistoricalFoot{}{64*}
\begin{center}{\large\textbf{BERICHTIGUNGEN UND ERGÄNZUNGEN.}}\end{center}

\noindent\hspace*{5em}\makebox[2.6em][l]{Seite}\makebox[2em][r]{33,} letzte Zeile anstatt Rendes lies Rendus.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{52,} Zeile 11 von unten anstatt dloss lies bloss.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{77,} Zeile 7 anstatt millim. lies milligr.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{154,} letzte Zeile anstatt \textsc{Plssöl}schen lies \SourceUncertain{\textsc{Plössl}}{\textsc{Plòssl}}schen.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{272} Fussnote, letzte Zeile ist zu lesen: im Bande XII der Werke unter den Nachträgen\\
\hspace*{5em}\makebox[4.6em]{}\hfill zu den gedruckten Briefwechseln abgedruckt werden.\hfill\hspace*{0pt}\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{314,} Zeile 10 von unten anstatt IV., S. 426 lies VI., S. 426.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{406,} letzte Zeile anstatt S. 452---453 lies S. 453---454.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{411,} \quad»\quad\ »\quad\ \ »\quad\ »\ \ »\quad\ \ »\quad\ »\ \ »\quad\ »\quad\ \ ».\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{423,} Zeile 4 von unten anstatt S. 465 lies S. 467.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{424,} letzte Zeile anstatt S. 465 lies S. 467.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{440,} Zeile 7 von unten ist der Hinweis auf Anmerkung 39) zu streichen.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{444,} Zeile 3 von unten anstatt (Teil B III S. 4) lies S. 479.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{456,} letzte Zeile anstatt 478---479 lies 478.

\begin{center}\rule{8em}{0.4pt}\end{center}

\bigskip
Nachdem der Druck des vorliegenden Bandes bereits fertiggestellt war und der Band abgeschlossen werden sollte, wurden unter den alten Beobachtungsbüchern der Göttinger Sternwarte die bisher vermissten \textsc{Gauss}schen »\textit{Tagebücher}« über seine Beobachtungen am \textsc{Reichenbach}schen Passageninstrument und an den beiden Meridiankreisen von \textsc{Repsold} und \textsc{Reichenbach} aufgefunden. Es sind vier Bände mit den von \textsc{Gauss} eigenhändig eingetragenen Titeln:

1) Rechnungen und Notizen, die Beobachtungen an den Meridianinstrumenten betreffend.

2) Tagebuch der Beobachtungen am \textsc{Repsold}schen Meridiankreise.

3) Tagebuch der Beobachtungen am \textsc{Reichenbach}schen Mittagsfernrohr.

4) Tagebuch der Beobachtungen am \textsc{Reichenbach}schen Meridiankreise.

Die Bemerkungen in diesem Bande auf den Seiten 314, 316, 354 bis 357 bedürfen daher einer Ergänzung, auf die in dem in Band XI\,2 erscheinenden Aufsatz \textit{Über Gauss' astronomische Arbeiten} Rücksicht genommen werden wird. Wesentlich Neues, zur Veröffentlichung geeignetes Material ergeben die aufgefundenen Bände nicht. Die Ergebnisse von \textsc{Gauss}' Deklinationsbestimmungen konnten im Wesentlichen nach den im \textsc{Gauss}archiv vorhandenen Notizen bereits im vorliegenden Bande berücksichtigt werden. Die Rektaszensionsbestimmungen eignen sich kaum zur Veröffentlichung wegen des meist äusserst unzuverlässigen Ganges der Uhren, die \textsc{Gauss} zur Verfügung standen.

Im übrigen enthalten die aufgefundenen Bände auch nicht die bei der Beobachtung an den Instrumenten unmittelbar aufgezeichneten Protokolle, sondern eine saubere Reinschrift dieser und zwar im all-
\clearpage\SourceLeaf{513}\HistoricalHead{508}{L}{BERICHTIGUNGEN UND ERGÄNZUNGEN.}
\noindent gemeinen: auf dem linken Blatt die Uhrzeiten der Fadendurchgänge, Ablesung der Mikroskope oder Nonien, Barometerstand und Stand zweier Thermometer; auf dem rechten Blatt Mittel der auf dem Mittelfaden reduzierten Durchgänge und andere Reduktionen.

Die Bemerkungen auf Seite 314 des vorliegenden Bandes zum Passageninstrument sind dahin zu ergänzen, dass \textsc{Gauss} auch noch \textls[120]{nach} dem \textit{Juli} 1820 (S. 314 Zeile 9 von unten steht versehentlich \textit{März} 1820) mit dem \textsc{Reichenbach}schen Passageninstrument bis Mitte Dezember 1822 beobachtet hat.

Die Bemerkungen auf Seite 316 zum \textsc{Repsold}schen Kreise sind dahin zu berichtigen, dass \textsc{Gauss} vom 1. Mai 1818 bis Januar 1820 an rund 280 Tagen mit dem Instrument beobachtet hat.

Die Bemerkungen zum \textsc{Reichenbach}schen Kreise auf Seite 354/57 sind dahin zu ergänzen, dass nach dem aufgefundenen Tagebuche sich noch von November 1820 bis Mai 1821 rund 60 Beobachtungstage, von Januar 1822 bis Januar 1823, sowie aus den Jahren 1835, 1843, 1844 und 1846 noch vereinzelte Beobachtungen an im Ganzen etwa 410 Tagen nachweisen lassen.

Wenn auch \textsc{Gauss} mit ganz wenigen Ausnahmen die Eintragungen in die aufgefundenen Bücher mit eigener Hand gemacht hat, so ist es doch nicht sicher, ob es sich auch um von \textsc{Gauss} selbst angestellte Beobachtungen handelt; insbesondere findet sich eine Stelle, an der der Name \textsc{Encke} erwähnt ist. Auch rühren einige wenige Eintragungen nicht von \textsc{Gauss}' Hand her, sondern wahrscheinlich von der \textsc{Goldschmidts}.

\begin{flushright}\textsc{Brendel}.\end{flushright}

\vspace{4\baselineskip}
\begin{center}\rule{.23\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\pdfbookmark[0]{BEMERKUNGEN ZUR ERSTEN ABTEILUNG DES ELFTEN BANDES.}{orig-div-514-0}\hypertarget{orig-div-514-0}{}\zlabel{orig-div-514-0}\SourceLeaf{514}\NoSourceHead
\begin{center}{\Large BEMERKUNGEN ZUR ERSTEN ABTEILUNG\\DES ELFTEN BANDES.}\end{center}
\bigskip
Die vorliegende erste Abteilung des elften Bandes von \textsc{Gauss}' Werken enthält Nachlasstücke, Briefstellen und kleinere Veroffentlichungen aus den Gebieten der Physik, der Chronologie, der theoretischen und der praktischen Astronomie, die in den früheren Bänden noch nicht abgedruckt sind. Für die redaktionelle Arbeit sind die in der ersten Abteilung des zehnten Bandes befolgten Grundsätze (siehe Bemerkung zu dieser Abteilung, Werke X, 1, S. 576, 577) massgebend geblieben.

Die Nachträge zur Physik hat \textsc{Cl. Schaefer} bearbeitet, die Chronologie A. \textsc{Loewy}, die theoretische und die praktische Astronomie M. \textsc{Brendel}, bis auf den Teil, der die \textit{Bewegung des Sonnensystems} betrifft, dessen Bearbeitung von O. \textsc{Birck} herrührt. Die Redaktion des Bandes lag in den Händen der beiden Unterzeichneten. Bei der Bearbeitung einzelner Teile haben noch H. \textsc{Boegehold}, G. \textsc{Eberhard}, G. \textsc{Goldscheider}, P. \textsc{Kahle}, F. \textsc{Klein} (\textdagger), H. \textsc{Kobold}, M. \textsc{von Rohr}, P. \textsc{Staeckel} (\textdagger) durch Rat und Hilfe mitgewirkt.

Die Aufsätze über \textsc{Gauss}' wissenschaftliche Tätigkeit auf den genannten Gebieten bilden die zweite Abteilung des elften Bandes. Kleinere Notizen vermischten Inhalts, die sich der in den Werken innegehaltenen Gruppeneinteilung nicht anpassen liessen, sowie Nachträge zu den gedruckten Briefwechseln sollen im zwölften Bande abgedruckt werden.

\begin{flushright}M. \textsc{Brendel}.\qquad L. \textsc{Schlesinger}.\hspace*{2em}\end{flushright}
\vspace{6\baselineskip}
\begin{center}\rule{12em}{0.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\pdfbookmark[0]{INHALT.}{orig-div-515-0}\hypertarget{orig-div-515-0}{}\zlabel{orig-div-515-0}\SourceLeaf{515}\NoSourceHead
\begin{center}
{\LARGE\textls[300]{INHALT.}}\\[1.2ex]
{\large GAUSS WERKE BAND XI1.}\\[.6ex]
{\large NACHTRÄGE ZUR PHYSIK, CHRONOLOGIE UND ASTRONOMIE.}\\[1.5ex]
\rule{6em}{.4pt}\\[2ex]
PHYSIK.\\[.3ex]
Nachträge zum Bande V.
\end{center}
\noindent\textbf{\textls[120]{Mechanik, Mass und Messen.}}

\noindent\hspace*{1.5em}\textit{Amtliche Berichte.}

\noindent\hspace*{3em}I. Bericht über die Darstellung der Hannoverschen Normalfusse \dotfill\makebox[3em][c]{Seite}\makebox[1.5em][r]{3}

\noindent\hspace*{3em}II. Bericht über die Art, wie die Hannoverschen Normalpfunde dargestellt sind \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{7}

\noindent\hspace*{4.5em}Bemerkung \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{15}

\noindent\hspace*{1.5em}\textit{Briefwechsel.}

\noindent\hspace*{3em}A. Prinzipien der Mechanik.

\noindent\hspace*{4.5em}1. \textsc{Gauss} an \textsc{Gerling}, 1834 Januar 27 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{16}

\noindent\hspace*{4.5em}2. \textsc{Gauss} an \textsc{Möbius}, 1837 September 29 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{17}

\noindent\hspace*{4.5em}3. \textsc{Gauss} an \textsc{Olbers}, 1829 Januar 31 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{20}

\noindent\hspace*{3em}B. Maass und Messen.

\noindent\hspace*{4.5em}1. \textsc{Gauss} an \textsc{Olbers}, 1817 Dezember 8 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{23}

\noindent\hspace*{4.5em}2. \textsc{Gauss} an \textsc{Bessel}, 1827 April 1 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{24}

\noindent\hspace*{4.5em}3. \textsc{Gauss} an \textsc{Schumacher}, 1836 April 23 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{24}

\noindent\hspace*{4.5em}4. \textsc{Gauss} an \textsc{Schumacher}, 1836 Mai 14 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{26}

\noindent\hspace*{4.5em}5. \textsc{Gauss} an \textsc{Schumacher}, 1836 Juli 1 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{27}

\noindent\hspace*{4.5em}6. \textsc{Gauss} an \textsc{Schumacher}, 1836 Juli 12 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{29}

\noindent\hspace*{4.5em}7. \textsc{Gauss} an \textsc{Schumacher}, 1836 Juli 24 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{30}

\noindent\hspace*{4.5em}8. \textsc{Gauss} an \textsc{Schumacher}, 1837 Februar 4 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{30}

\noindent\hspace*{3em}C. Nachweis der Erdrotation.

\noindent\hspace*{4.5em}1. \textsc{Gerling} an \textsc{Gauss}, 1851 Dezember 31 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{33}

\noindent\hspace*{4.5em}2. \textsc{Gauss} an \textsc{Gerling}, 1852 Januar 17 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{35}

\noindent\hspace*{4.5em}3. \textsc{Gerling} an \textsc{Gauss}, 1852 Februar 15 . , \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{36}

\noindent\hspace*{4.5em}4. \textsc{Gauss} an \textsc{Gerling}, 1852 Februar 28 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{36}

\noindent\hspace*{4.5em}5. \textsc{Gerling} an \textsc{Gauss}, 1852 Oktober 6 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{38}

\noindent\hspace*{4.5em}6. \textsc{Gauss} an \textsc{Gerling}, 1852 Dezember 30 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{39}

\noindent\hspace*{4.5em}7. \textsc{Gerling} an \textsc{Gauss}, 1853 Januar 28 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{42}
\clearpage\SourceLeaf{516}\HistoricalHead{511}{R}{INHALT.}
\noindent\hspace*{2.5em}\makebox[1.5em][r]{8.}\ \textsc{Gauss} an \textsc{Gerling}, 1853 April 21 \dotfill\makebox[4.5em][r]{Seite\ 44}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{9.}\ \textsc{Gauss} an \textsc{Alexander von Humboldt}, 1853 Mai 10 \dotfill\makebox[4.5em][r]{---\quad 44}

\noindent\hspace*{4.4em}Bemerkung \dotfill\makebox[4.5em][r]{---\quad 45}

\noindent\hspace*{1.5em}D. Vermischtes.

\noindent\hspace*{2.5em}\makebox[1.5em][r]{1.}\ \textsc{Gauss} an \textsc{Bessel}, 1829 Januar 27 \dotfill\makebox[4.5em][r]{---\quad 46}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{2.}\ \textsc{Gauss} an \textsc{Olbers}, 1830 Juni 14 \dotfill\makebox[4.5em][r]{---\quad 48}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{3.}\ \textsc{Encke} an \textsc{Gauss}, 1842 Mai 24 \dotfill\makebox[4.5em][r]{---\quad 49}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{4.}\ \textsc{Gauss} an \textsc{Encke}, 1842 August 15 \dotfill\makebox[4.5em][r]{---\quad 52}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{5.}\ \textsc{Gauss} an \textsc{Schumacher}, 1829 Dezember \dotfill\makebox[4.5em][r]{---\quad 53}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{6.}\ \textsc{Schumacher} an \textsc{Gauss}, 1829 Dezember 30 \dotfill\makebox[4.5em][r]{---\quad 53}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{7.}\ \textsc{Schumacher} an \textsc{Gauss}, 1830 Januar 5 \dotfill\makebox[4.5em][r]{---\quad 54}

\begin{center}\rule{6em}{.4pt}\end{center}

\noindent\textls[120]{Magnetismus und Galvanismus.}

\noindent\hspace*{1em}\textit{Amtlicher Bericht.}

\noindent\hspace*{2em}Vortrag von \textsc{Gauss} über ein Lokal für magnetische Beobachtungen \dotfill\makebox[4.5em][r]{---\quad 55}

\noindent\hspace*{2em}Berechnung magnetischer Kräfte.

\noindent\hspace*{1em}\textit{Nachlass.}

\noindent\hspace*{1em}\makebox[1.5em][r]{1.}\ Zierliche Konstruktion für die magnetische Ablenkung \dotfill\makebox[4.5em][r]{---\quad 59}

\noindent\hspace*{1em}\makebox[1.5em][r]{2.}\ Rechnung für die Wirkung eines Magnets in grosser Ferne \dotfill\makebox[4.5em][r]{---\quad 60}

\noindent\hspace*{2.9em}Bemerkung \dotfill\makebox[4.5em][r]{---\quad 61}

\noindent\hspace*{1em}\makebox[1.5em][r]{3.}\ Bedingung zwischen Deklinationen und Intensitäten \dotfill\makebox[4.5em][r]{---\quad 61}

\noindent\hspace*{2.9em}Bemerkung \dotfill\makebox[4.5em][r]{---\quad 61}

\noindent\hspace*{1em}\makebox[1.5em][r]{4.}\ Stärke eines Induktionsstosses \dotfill\makebox[4.5em][r]{---\quad 62}

\noindent\hspace*{1em}\makebox[1.5em][r]{5.}\ Ruhige Hinüberführung zu einem andern Gleichgewichtszustand \dotfill\makebox[4.5em][r]{---\quad 62}

\noindent\hspace*{2.9em}Bemerkung \dotfill\makebox[4.5em][r]{---\quad 63}

\noindent\hspace*{1em}\makebox[1.5em][r]{6.}\ Aufgabe \dotfill\makebox[4.5em][r]{---\quad 63}

\noindent\hspace*{1em}\makebox[1.5em][r]{7.}\ Induzierte gemischte Bewegung \dotfill\makebox[4.5em][r]{---\quad 64}

\noindent\hspace*{2.9em}Bemerkungen zu 6. und 7. \dotfill\makebox[4.5em][r]{---\quad 65}

\noindent\hspace*{1em}\makebox[1.5em][r]{8.}\ Zurückwerfungsmethode \dotfill\makebox[4.5em][r]{---\quad 66}

\noindent\hspace*{2.9em}Bemerkungen \dotfill\makebox[4.5em][r]{---\quad 67}

\noindent\hspace*{1em}\makebox[1.5em][r]{9.}\ Berechnung gedämpfter Bewegungen der Magnetnadel \dotfill\makebox[4.5em][r]{---\quad 67}

\noindent\hspace*{2.9em}Bemerkung \dotfill\makebox[4.5em][r]{---\quad 68}

\noindent\hspace*{1em}\makebox[1.5em][r]{10.}\ Rotationskommutatoren mit drei Gleisen \dotfill\makebox[4.5em][r]{---\quad 68}

\noindent\hspace*{1em}\makebox[1.5em][r]{11.}\ Induktionsversuche \dotfill\makebox[4.5em][r]{---\quad 68}

\noindent\hspace*{2.9em}Bemerkungen \dotfill\makebox[4.5em][r]{---\quad 70}

\noindent\hspace*{1em}\makebox[1.5em][r]{12.}\ Theorem über die Anziehung \dotfill\makebox[4.5em][r]{---\quad 71}

\noindent\hspace*{2.9em}Bemerkung \dotfill\makebox[4.5em][r]{---\quad 71}

\noindent\hspace*{1em}\textit{Briefwechsel.}

\noindent\hspace*{1em}\makebox[1.5em][r]{1.}\ \textsc{Gauss} an \textsc{Gerling}, 1832 Februar 14 \dotfill\makebox[4.5em][r]{---\quad 72}

\noindent\hspace*{1em}\makebox[1.5em][r]{2.}\ \textsc{Gauss} an \textsc{Olbers}, 1832 Februar 18 \dotfill\makebox[4.5em][r]{---\quad 72}

\noindent\hspace*{1em}\makebox[1.5em][r]{3.}\ \textsc{Gauss} an \textsc{Schumacher}, 1832 März 3 \dotfill\makebox[4.5em][r]{---\quad 73}

\noindent\hspace*{1em}\makebox[1.5em][r]{4.}\ \textsc{Gauss} an \textsc{Gerling}, 1832 April 2 \dotfill\makebox[4.5em][r]{---\quad 77}

\noindent\hspace*{1em}\makebox[1.5em][r]{5.}\ \textsc{Gauss} an \textsc{Encke}, 1832 Mai 12 \dotfill\makebox[4.5em][r]{---\quad 78}

\noindent\hspace*{1em}\makebox[1.5em][r]{6.}\ \textsc{Gauss} an \textsc{Gerling}, 1832 Juni 20 \dotfill\makebox[4.5em][r]{---\quad 78}

\noindent\hspace*{1em}\makebox[1.5em][r]{7.}\ \textsc{Gauss} an \textsc{Olbers}, 1832 August 2 \dotfill\makebox[4.5em][r]{---\quad 79}
\clearpage\SourceLeaf{517}\HistoricalHead{512}{L}{INHALT.}
\noindent\hspace*{3em}\makebox[1.5em][r]{8.}\ \textsc{Gauss} an \textsc{Encke}, 1832 August 18\dotfill\makebox[3em][c]{Seite}\makebox[2em][r]{83}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{9.}\ \textsc{Gauss} an \textsc{Encke}, 1833 August 20\dotfill\makebox[3em][c]{---}\makebox[2em][r]{85}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{10.}\ \textsc{Gauss} an \textsc{Encke}, 1834 März 21\dotfill\makebox[3em][c]{---}\makebox[2em][r]{86}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{11.}\ \textsc{Gauss} an \textsc{Encke}, 1834 Juni 14\dotfill\makebox[3em][c]{---}\makebox[2em][r]{87}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{12.}\ \textsc{Gauss} an \textsc{Encke}, 1834 August 8\dotfill\makebox[3em][c]{---}\makebox[2em][r]{92}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{13.}\ \textsc{Gauss} an \textsc{Encke}, 1834 September 14\dotfill\makebox[3em][c]{---}\makebox[2em][r]{93}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{14.}\ \textsc{Gauss} an \textsc{Encke}, 1834 Oktober 13\dotfill\makebox[3em][c]{---}\makebox[2em][r]{94}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{15.}\ \textsc{Gauss} an \textsc{Gerling}, 1834 Dezember 4\dotfill\makebox[3em][c]{---}\makebox[2em][r]{96}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{16.}\ \textsc{Gauss} an \textsc{Olbers}, 1835 Februar\dotfill\makebox[3em][c]{---}\makebox[2em][r]{97}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{17.}\ \textsc{Gauss} an \textsc{Schumacher}, 1835 August 6\dotfill\makebox[3em][c]{---}\makebox[2em][r]{100}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{18.}\ \textsc{Gauss} an \textsc{Gerling}, 1835 August 26\dotfill\makebox[3em][c]{---}\makebox[2em][r]{101}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{19.}\ \textsc{Gauss} an \textsc{Encke}, 1836 Januar\dotfill\makebox[3em][c]{---}\makebox[2em][r]{102}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{20.}\ \textsc{Gauss} an \textsc{Schumacher}, 1836 Januar 17\dotfill\makebox[3em][c]{---}\makebox[2em][r]{106}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{21.}\ \textsc{Gauss} an \textsc{Olbers}, 1836 März 1\dotfill\makebox[3em][c]{---}\makebox[2em][r]{106}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{22.}\ \textsc{Gauss} an \textsc{Olbers}, 1836 März 18\dotfill\makebox[3em][c]{---}\makebox[2em][r]{107}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{23.}\ \textsc{Gauss} an \textsc{Schumacher}, 1836 Juni 24\dotfill\makebox[3em][c]{---}\makebox[2em][r]{109}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{24.}\ \textsc{Gauss} an \textsc{Olbers}, 1836 Juli 23\dotfill\makebox[3em][c]{---}\makebox[2em][r]{110}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{25.}\ \textsc{Gauss} an \textsc{Gerling}, 1836 Dezember 19\dotfill\makebox[3em][c]{---}\makebox[2em][r]{111}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{26.}\ \textsc{Gauss} an \textsc{Olbers}, 1837 September 2\dotfill\makebox[3em][c]{---}\makebox[2em][r]{111}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{27.}\ \textsc{Gauss} an \textsc{Olbers}, 1838 November 20\dotfill\makebox[3em][c]{---}\makebox[2em][r]{113}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{28.}\ \textsc{Gauss} an \textsc{Encke}, 1839 September 8\dotfill\makebox[3em][c]{---}\makebox[2em][r]{113}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{29.}\ \textsc{Gauss} an \textsc{Herger}, 1845 Februar 11\dotfill\makebox[3em][c]{---}\makebox[2em][r]{114}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{30.}\ \textsc{Gauss} an \textsc{Bessel}, 1831 Dezember 31\dotfill\makebox[3em][c]{---}\makebox[2em][r]{116}\par
\noindent\textls[120]{Dioptrik.}\par
\noindent\hspace*{1.5em}\textit{Nachlass.}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{I.}\ Neuer Algorithmus\dotfill\makebox[3em][c]{---}\makebox[2em][r]{117}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{II.}\ Analyse von Fernrohren\dotfill\makebox[3em][c]{---}\makebox[2em][r]{120}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{III.}\ Dioptrik\dotfill\makebox[3em][c]{---}\makebox[2em][r]{126}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{}\ Erläuterungen zu den Abschnitten I. und III.\dotfill\makebox[3em][c]{---}\makebox[2em][r]{128}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{IV.}\ Aufgabe aus der Dioptrik\dotfill\makebox[3em][c]{---}\makebox[2em][r]{131}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{}\ Erläuterungen\dotfill\makebox[3em][c]{---}\makebox[2em][r]{132}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{V.}\ Achromatische Doppelobjektive, ohne Rücksicht auf Dicke und Abstand\dotfill\makebox[3em][c]{---}\makebox[2em][r]{135}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{}\ Erläuterungen\dotfill\makebox[3em][c]{---}\makebox[2em][r]{138}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{VI.}\ Reflexion von der hinteren Fläche einer Linse\dotfill\makebox[3em][c]{---}\makebox[2em][r]{142}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{}\ Erläuterungen\dotfill\makebox[3em][c]{---}\makebox[2em][r]{144}\par
\noindent\hspace*{1.5em}\textit{Briefwechsel.}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{1.}\ \textsc{Schumacher} an \textsc{Gauss}, 1810 Juni 10\dotfill\makebox[3em][c]{---}\makebox[2em][r]{145}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{2.}\ \textsc{Gauss} an \textsc{Schumacher}, 1810 Juni 25\dotfill\makebox[3em][c]{---}\makebox[2em][r]{146}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{3.}\ \textsc{Schumacher} an \textsc{Gauss}, 1810 September\dotfill\makebox[3em][c]{---}\makebox[2em][r]{147}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{4.}\ \textsc{Gauss} an \textsc{Schumacher}, 1810 Oktober 6\dotfill\makebox[3em][c]{---}\makebox[2em][r]{148}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{5.}\ \textsc{Schumacher} an \textsc{Gauss}, 1810 November 10\dotfill\makebox[3em][c]{---}\makebox[2em][r]{148}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{6.}\ \textsc{Gauss} an \textsc{Schumacher}, 1811 Januar 6\dotfill\makebox[3em][c]{---}\makebox[2em][r]{149}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{7.}\ \textsc{Olbers} an \textsc{Gauss}, 1813 Juli 10\dotfill\makebox[3em][c]{---}\makebox[2em][r]{149}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{8.}\ \textsc{Gauss} an \textsc{Olbers}, 1813 September 13\dotfill\makebox[3em][c]{---}\makebox[2em][r]{150}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{9.}\ \textsc{Gauss} an \textsc{Schumacher}, 1836 Juni 7\dotfill\makebox[3em][c]{---}\makebox[2em][r]{151}
\clearpage\SourceLeaf{518}\HistoricalHead{513}{R}{INHALT.}\HistoricalFoot{XI1.}{65}
\noindent\hspace*{2.5em}10. \textsc{Gauss} an \textsc{Encke}, 1836 Juni 3 \dotfill\ Seite\ \makebox[1.6em][r]{151}\par
\noindent\hspace*{2.5em}11. \textsc{Gauss} an \textsc{Gerling}, 1840 Januar 19 \dotfill\quad ---\quad\makebox[1.6em][r]{152}\par
\noindent\hspace*{2.5em}12. \textsc{Gauss} an \textsc{Encke}, 1840 Januar 2 \dotfill\quad ---\quad\makebox[1.6em][r]{153}\par
\noindent\hspace*{2.5em}13. \textsc{Encke} an \textsc{Gauss}, 1840 Januar 12 \dotfill\quad ---\quad\makebox[1.6em][r]{154}\par
\noindent\hspace*{2.5em}14. \textsc{Gauss} an \textsc{Encke}, 1840 September 17 \dotfill\quad ---\quad\makebox[1.6em][r]{154}\par
\noindent\hspace*{2.5em}15. \textsc{Gauss} an \textsc{Schumacher}, 1840 Oktober 9 \dotfill\quad ---\quad\makebox[1.6em][r]{158}\par
\noindent\hspace*{2.5em}16. \textsc{Schumacher} an \textsc{Gauss}, 1840 Oktober 12 \dotfill\quad ---\quad\makebox[1.6em][r]{159}\par
\noindent\hspace*{2.5em}17. \textsc{Gauss} an \textsc{Gerling}, 1840 Oktober 24 \dotfill\quad ---\quad\makebox[1.6em][r]{160}\par
\noindent\hspace*{2.5em}18. \textsc{Encke} an \textsc{Gauss}, 1840 Oktober 30 \dotfill\quad ---\quad\makebox[1.6em][r]{160}\par
\noindent\hspace*{2.5em}19. \textsc{Gauss} an \textsc{Encke}, 1840 Dezember 23 \dotfill\quad ---\quad\makebox[1.6em][r]{161}\par
\noindent\hspace*{2.5em}20. \textsc{Encke} an \textsc{Gauss}, 1840 Dezember 31 \dotfill\quad ---\quad\makebox[1.6em][r]{163}\par
\noindent\hspace*{2.5em}21. \textsc{Gauss} an \textsc{Gerling}, 1841 Mai 12 \dotfill\quad ---\quad\makebox[1.6em][r]{163}\par
\noindent\hspace*{2.5em}22. \textsc{Gauss} an \textsc{Schumacher}, 1846 Juni 27 \dotfill\,:\,\dotfill\quad ---\quad\makebox[1.6em][r]{164}\par
\noindent\hspace*{2.5em}23. \textsc{Gauss} an \textsc{Olbers}, 1832 Januar 25 \dotfill\quad ---\quad\makebox[1.6em][r]{165}\par
\noindent\hspace*{2.5em}24. \textsc{Gauss} an \textsc{Olbers}, 1832 Februar 18 \dotfill\quad ---\quad\makebox[1.6em][r]{167}\par
\noindent\hspace*{4.2em}Anhang zu 23: Preisaufgabe der Königl. Gesellschaft der Wissenschaften \dotfill\quad ---\quad\makebox[1.6em][r]{168}\par
\begin{center}\rule{6em}{0.4pt}\end{center}
\noindent\textls[120]{Vermischtes zur Physik.}\par
\noindent Zur Akustik.\par
\noindent\hspace*{1.5em}\textit{Briefwechsel.}\par
\noindent\hspace*{4.2em}\textsc{Gauss} an W. \textsc{Weber}, 1830 April 2 \dotfill\quad ---\quad\makebox[1.6em][r]{171}\par
\noindent Elektrizität und Magnetismus.\par
\noindent\hspace*{1.5em}\textit{Briefwechsel.}\par
\noindent\hspace*{3em}1. \textsc{Gauss} an W. \SourceUncertain{\textsc{Weber}}{\textsc{Webfr}}, 1835 Juli 16 \dotfill\quad ---\quad\makebox[1.6em][r]{173}\par
\noindent\hspace*{3em}2. \textsc{Gauss} an W. \textsc{Weber}, 1838 Juli 10 \dotfill\quad ---\quad\makebox[1.6em][r]{174}\par
\noindent\hspace*{3em}3. \textsc{Gauss} an W. \textsc{Weber}, 1844 Januar 27 \dotfill\quad ---\quad\makebox[1.6em][r]{174}\par
\noindent\hspace*{1.5em}\textit{Nachlass.}\par
\noindent\hspace*{3em}Zurückführung der Wechselwirkungen zwischen Galvanischen Strömen und Magnetismus\par
\noindent\hspace*{10em}auf absolute Maasse \dotfill\quad ---\quad\makebox[1.6em][r]{178}\par
\noindent\hspace*{4.2em}Bemerkung \dotfill\quad ---\quad\makebox[1.6em][r]{195}\par
\begin{center}\rule{6em}{0.4pt}\end{center}
\begin{center}CHRONOLOGIE.\\ Nachräge zu Band VI.\end{center}
\noindent\hspace*{1.5em}\textit{Veröffentlichungen.}\par
\noindent\hspace*{3em}I. Eine leichte Methode, den Ostersonntag zu finden \dotfill\quad ---\quad\makebox[1.6em][r]{199}\par
\noindent\hspace*{4em}Bemerkung \dotfill\quad ---\quad\makebox[1.6em][r]{200}\par
\noindent\hspace*{2.6em}II. Berichtigung zu dem Aufsatze: Berechnung des Osterfestes \dotfill\quad ---\quad\makebox[1.6em][r]{201}\par
\noindent\hspace*{4em}Bemerkungen \dotfill\quad ---\quad\makebox[1.6em][r]{202}\par
\noindent\hspace*{2.2em}III. De calendario ecclesiastico \dotfill\quad ---\quad\makebox[1.6em][r]{203}\par
\noindent\hspace*{4em}Bemerkungen \dotfill\quad ---\quad\makebox[1.6em][r]{205}\par
\noindent\hspace*{1.5em}\textit{Nachlass.}\par
\noindent\hspace*{3em}I. Den Wochentag des 1. Januar eines Jahres zu finden. Güldene Zahl. Epakte. Ostergrenze \hfill\quad ---\quad\makebox[1.6em][r]{206}\par
\noindent\hspace*{4em}Bemerkungen \dotfill\quad ---\quad\makebox[1.6em][r]{207}\par
\noindent\hspace*{2.6em}II. Praecepta universalia ad computandum diem Paschalis anni cuiuslibet dati secundum\par
\noindent\hspace*{10em}calendarium tum Gregorianum tum Julianum \dotfill\quad ---\quad\makebox[1.6em][r]{211}
\clearpage\SourceLeaf{519}\HistoricalHead{514}{L}{INHALT.}
\noindent\hspace*{4em}Bemerkungen\dotfill\makebox[3em][r]{Seite}\makebox[2.5em][r]{212}\par
\noindent\makebox[4em][r]{III.\ }Berechnung des Neumonds Tišri für jedes jüdische Jahr\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{215}\par
\noindent\hspace*{4em}Bemerkungen\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{216}\par
\begin{center}\rule{6em}{0.4pt}\end{center}
\begin{center}THEORETISCHE ASTRONOMIE.\\
Nachträge zu den Bänden VI und VII.\end{center}
\noindent\textls[120]{Elliptische Bahnbestimmung.}\par
\noindent\hspace*{1.5em}\textit{Nachlass.}\par
\noindent\makebox[4em][r]{I.\ }Bestimmung der Bahnen der Himmelskörper\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{221}\par
\noindent\makebox[4em][r]{II.\ }Weiteres zur Bahnbestimmung\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{232}\par
\noindent\makebox[4em][r]{III.\ }Zur Bahnbestimmung der Ceres\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{241}\par
\noindent\hspace*{4em}Bemerkungen\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{249}\par
\noindent\hspace*{3em}Die \textsc{Gauss}sche Methode zur Berechnung einer Kreisbahn\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{253}\par
\begin{center}\rule{6em}{0.4pt}\end{center}
\begin{center}PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\\
Nachträge zu Band VI.\end{center}
\noindent\textls[120]{Astronomische Beobachtungen} aus der Braunschweiger Zeit.\par
\noindent\hspace*{1.5em}\textit{Veröffentlichungen und Briefwechsel.}\par
\noindent\makebox[4em][r]{I.\ }Längenbestimmung von Braunschweig, Helmstädt und Wolfenbüttel\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{261}\par
\noindent\makebox[4em][r]{II.\ }Beobachtungen von Planeten\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{266}\par
\noindent\hspace*{4em}Beobachtungen der Ceres (\textsc{Gauss} an \textsc{Olbers} 1804 September 7)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{266}\par
\noindent\hspace*{4em}Beobachtungen der Juno (\textsc{Gauss} an \textsc{Olbers} 1804 November 23)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{267}\par
\noindent\hspace*{4em}Beobachtungen der Ceres und der Juno (\textsc{Gauss} an \textsc{Olbers} 1804 Dezember 7)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{267}\par
\noindent\hspace*{4em}Beobachtungen der Juno (\textsc{Gauss} an \textsc{Olbers}, 1805 Februar 12)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{268}\par
\noindent\hspace*{4em}Bemerkungen\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{268}\par
\noindent\textls[120]{Verschiedene Beobachtungen} in Göttingen.\par
\noindent\hspace*{1.5em}\textit{Nachlass, Veröffentlichungen und Briefwechsel.}\par
\noindent\hspace*{3em}Verfinsterung des I. Jupitermondes 1808, Dezember 18\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{269}\par
\noindent\hspace*{3em}Bedeckung von \(\lambda\) Geminorum 1809 September 4\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{269}\par
\noindent\hspace*{3em}Beobachtungen der Vesta 1809 Oktober 3---4\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{270}\par
\noindent\hspace*{3em}Helligkeitsschätzung von Mira Ceti\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{271}\par
\noindent\hspace*{3em}Bedeckung von 130 Tauri 1810 August 23\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{271}\par
\noindent\hspace*{3em}Bedeckung von \(\alpha\) Tauri 1810 September 18\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{271}\par
\noindent\hspace*{3em}Beobachtungen der Ceres 1811 Februar 21\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{271}\par
\noindent\hspace*{3em}Bedeckung von \(\alpha\) Tauri 1811 März 1\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{272}\par
\noindent\hspace*{3em}Bedeckung von \SourceUncertain{\(o\)}{0} Leonis 1811 März 7\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{272}\par
\noindent\hspace*{3em}Beobachtung der Vesta 1811 Mai 11\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{272}\par
\noindent\hspace*{3em}Helligkeit von Mira Ceti\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{273}\par
\noindent\hspace*{3em}Beobachtung eines unbekannten bewegten Objekts 1812 Mai\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{273}\par
\noindent\hspace*{3em}Beobachtungen der Juno 1812 Juni 3\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{273}\par
\noindent\hspace*{3em}Beobachtungen der Juno und des Kometen 1811 April 22---26, Mai 5\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{274}\par
\noindent\hspace*{3em}Beobachtungen des Kometen 1811 (\textsc{Gauss} an \textsc{Encke}, 1816 Dezember 1 und 1817 März 3)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{275}\par
\noindent\hspace*{3em}Beobachtungen der Vesta (\textsc{Gauss} an \textsc{Gerling} 1818 Mai 29)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{276}\par
\noindent\hspace*{3em}Beobachtungen der Pallas (\textsc{Gauss} an \textsc{Encke} 1819 Februar 25)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{276}
\clearpage\SourceLeaf{520}\HistoricalHead{515}{R}{INHALT.}\HistoricalFoot{}{65\textsuperscript{*}}
\noindent\hspace*{1.2em}Beobachtungen des Kometen 1825 IV (\textsc{Gauss} an \textsc{Olbers} 1825 Oktober 9)\dotfill\makebox[3.2em][c]{Seite}\makebox[2em][r]{277}\par
\noindent\hspace*{1.2em}Bedeckung von \(\gamma\) Librae (\textsc{Gauss} an \textsc{Schumacher}\SourceUncertain{,}{.} 1831 Juni 25)\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{277}\par
\noindent\hspace*{1.2em}Beobachtungen des Kometen 1835 III Halley (\textsc{Gauss} an \textsc{Schumacher} 1835 September 27)\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{278}{27x: the last digit is cut off by the edge of the scan; the letter stands on page 278 of this volume}}\par
\noindent\hspace*{1.2em}Beobachtungen des Kometen 1835 III Halley (\textsc{Gauss} an \textsc{Olbers}, 1835 November 11)\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{278}{27x: the last digit is cut off by the edge of the scan; the letter stands on page 278 of this volume}}\par
\noindent\hspace*{1.2em}Bedeckung von 57 \(\delta\) Arietis 1837 Dezember 9\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{279}{27x: the last digit is cut off by the edge of the scan; the occultation stands on page 279 of this volume}}\par
\noindent\hspace*{1.2em}Beobachtungen des Kometen 1843 III, 1843 Dezember 13\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{279}{27x: the last digit is cut off by the edge of the scan; the observation stands on page 279 of this volume}}\par
\noindent\hspace*{1.2em}Beobachtungen des Kometen 1843 III (\textsc{Gauss} an \textsc{Schumacher} 1844 Januar 10)\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{280}{28x: the last digit is cut off by the edge of the scan; the letter stands on page 280 of this volume}}\par
\noindent\hspace*{1.2em}Beobachtungen des Neptun (\textsc{Gauss} an \textsc{Schumacher} 1846 November 4 und Dezember 1)\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{280}{2xx: the last digits are cut off by the edge of the scan; the letters stand on page 280 of this volume}}\par
\noindent\hspace*{1.2em}Bemerkungen\dotfill,\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{281}{2xx: the last digits are cut off by the edge of the scan; the remarks stand on page 281 of this volume}}\par
\noindent\hangindent=10em\hspace*{1.2em}Beobachtungen mit einem 12\,zölligen \textsc{Reichenbach}schen Kreise zur Bestimmung der \SourceUncertain{Polhohe}{Polhöhe} der alten Göttinger Sternwarte\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{282}{2xx: the last digits are cut off by the edge of the scan; the section begins on page 282 of this volume}}\par
\noindent\textls[120]{Über das Kreismikrometer.}\par
\noindent\hspace*{1.2em}\textit{Briefwechsel.}\par
\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Olbers}, 1808 Januar 5 und Februar 11\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{285}{2x5}}\par
\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Olbers}, 1821 Februar 13\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{287}{2xx}}\par
\noindent\hspace*{1.2em}Bemerkungen\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{289}{28x: the last digit is cut off by the edge of the scan; the remarks stand on page 289 of this volume}}\par
\noindent\textls[120]{Über das Heliometer.}\par
\noindent\hspace*{1.2em}\textit{Briefwechsel.}\par
\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Gerling}, 1814 Juni 17\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{290}{29x: the last digit is cut off by the edge of the scan; the letter stands on page 290 of this volume}}\par
\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Olbers}, 1814 Juli 7 und 1815 April 3 Mai 29\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{291}{29x: the last digit is cut off by the edge of the scan; the letters begin on page 291 of this volume}}\par
\noindent\hspace*{1.2em}Bemerkungen\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{293}{29x: the last digit is cut off by the edge of the scan; the remarks stand on page 293 of this volume}}\par
\noindent\textls[120]{Berichte und Anträge} zur Anschaffung von Instrumenten für die Göttinger Sternwarte.\par
\noindent\hspace*{1.2em}\textit{Amtliche Berichte.}\par
\noindent\hangindent=10em\hspace*{1.2em}Pro Memoria, die Anschaffung der Instrumente für die neue Sternwarte in Göttingen betreffend\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{294}\par
\noindent\hangindent=10em\hspace*{1.2em}Pro Memoria, die Bestellung der astronomischen Instrumente für die neue Sternwarte in Göttingen betreffend\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{303}\par
\noindent\hangindent=10em\hspace*{1.2em}Bericht über meine Reise nach München und Benedictbeuren wegen der astronomischen Instrumente\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{305}{805}}\par
\noindent\hspace*{1.2em}Bemerkungen\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{312}\par
\noindent\textls[120]{Bestimmungen des Sonnendurchmessers} am Mittagsfernrohr.\par
\noindent\hspace*{1.2em}\textit{Briefwechsel.}\par
\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Bessel}, 1820 März 5\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{313}\par
\noindent\hspace*{1.2em}\textsc{Bessel} an \textsc{Gauss}, 1820 November 20 \SourceUncertain{und}{u.d} \textsc{Gauss} an \textsc{Bessel}, 1821 März 11\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{314}\par
\noindent\hspace*{1.2em}Bemerkungen\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{314}\par
\noindent\textls[120]{\SourceUncertain{Uber}{Über} den Repsoldschen Meridiankreis.}\par
\noindent\hspace*{1.2em}\textit{Briefwechsel.}\par
\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Gerling}, 1818 August 25\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{315}\par
\noindent\hspace*{1.2em}Bemerkungen\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{316}\par
\noindent\textls[120]{Beobachtungen am \textsc{Reichenbach}schen Meridiankreis.}\par
\noindent\hspace*{1.2em}\textit{Briefwechsel.}\par
\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Olbers}, 1819 Mai\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{317}\par
\noindent\hspace*{1.2em}\textsc{Bessel} an \textsc{Gauss}, 1820 März 20\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{318}\par
\noindent\hspace*{1.2em}\textsc{Olbers} an \textsc{Bessel}, 1820 April 20\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{319}\par
\noindent\hspace*{1.2em}\textsc{Bessel} an \textsc{Gauss}, 1820 April 30\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{319}\par
\noindent\hspace*{1.2em}\textsc{Bessel} an \textsc{Olbers}, 1820 Mai 11\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{320}
\clearpage\SourceLeaf{521}\HistoricalHead{516}{L}{INHALT.}
\begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}\setlength{\rightskip}{4.5em}\setlength{\parfillskip}{-4.5em}

\hspace*{3em}\textsc{Gauss} an \textsc{Bessel}, 1820 Mai 12 \dotfill\makebox[4.5em][r]{Seite 320}

\hspace*{3em}\textsc{Bessel} an \textsc{Olbers}, 1820 Juni 5 \dotfill,\dotfill\makebox[4.5em][r]{--- \ 323}

\hspace*{3em}\textsc{Bessel} an \textsc{Gauss}, 1820 Juni 1 \dotfill\makebox[4.5em][r]{--- \ 323}

\hspace*{3em}\textsc{Gauss} an \textsc{Bessel}, 1820 Juni 28 \dotfill\makebox[4.5em][r]{--- \ 323}

\hspace*{3em}\textsc{Bessel} an \textsc{Gauss}, 1820 Juli 10 \dotfill\makebox[4.5em][r]{--- \ 326}

\hspace*{3em}\textsc{Bessel} an \textsc{Olbers}, 1820 August 3 \dotfill\makebox[4.5em][r]{--- \ 327}

\hspace*{3em}\textsc{Gauss} an \textsc{Bessel}, 1820 August 17 \dotfill\makebox[4.5em][r]{--- \ 327}

\hspace*{3em}\textsc{Gauss} an \textsc{Bessel}, 1820 Dezember 7 \dotfill\makebox[4.5em][r]{--- \ 328}

\hspace*{3em}\textsc{Bessel} an \textsc{Olbers}, 1821 Februar 8 \dotfill\makebox[4.5em][r]{--- \ 332}

\hspace*{3em}\textsc{Gauss} an \textsc{Bessel}, 1821 März 11 \dotfill\makebox[4.5em][r]{--- \ 332}

\hspace*{3em}\textsc{Bessel} an \textsc{Olbers}, 1821 April 9 \dotfill\makebox[4.5em][r]{--- \ 332}

\hspace*{3em}\textsc{Bessel} an \textsc{Gauss}, 1821 April 19 \dotfill\makebox[4.5em][r]{--- \ 333}

\hspace*{3em}\textsc{Olbers} an \textsc{Gauss}, 1824 Januar 22 \dotfill,\dotfill\makebox[4.5em][r]{--- \ 333}

\hspace*{3em}\textsc{Gauss} an \textsc{Olbers}, 1824 Februar 1 \dotfill\makebox[4.5em][r]{--- \ 333}

\hspace*{3em}\textsc{Gauss} an \textsc{Olbers}, 1824 Februar 2 \dotfill\makebox[4.5em][r]{--- \ 334}

\hspace*{3em}\textsc{Gauss} an \textsc{Olbers}, 1824 Februar 28 \dotfill\makebox[4.5em][r]{--- \ 337}

\hspace*{3em}\textsc{Gauss} an \textsc{Bessel}, 1824 März 14 \dotfill\makebox[4.5em][r]{--- \ 338}

\hspace*{3em}\textsc{Bessel} an \textsc{Olbers}, 1824 März 25 \dotfill\makebox[4.5em][r]{--- \ 339}

\hspace*{3em}\textsc{Gauss} an \textsc{Olbers}, 1824 Mai 3 \dotfill\makebox[4.5em][r]{--- \ 340}

\hspace*{3em}\textsc{Bessel} an \textsc{Gauss}, 1824 Juni 14 \dotfill\makebox[4.5em][r]{--- \ 341}

\hspace*{3em}\textsc{Gauss} an \textsc{Bessel}, 1828 Juli 2 \dotfill\makebox[4.5em][r]{--- \ 341}

\hspace*{3em}\textsc{Gauss} an \textsc{Schumacher}, 1827 Juli \dotfill\makebox[4.5em][r]{--- \ 342}

\hspace*{3em}\textit{Nachlass.}\hfill\null

\hspace*{3em}I. Resultate der Beobachtungen am \textsc{Reichenbach}schen Kreise für die einzelnen Sterne \dotfill\makebox[4.5em][r]{--- \ 343}

\hspace*{2.4em}II. Über die Konstanten des \textsc{Reichenbach}schen Meridiankreises \dotfill\makebox[4.5em][r]{--- \ 351}

\hspace*{4.6em}Bemerkungen \dotfill\makebox[4.5em][r]{--- \ 354}

\textls[120]{Verschiedenes} zur sphärischen und praktischen Astronomie.\hfill\null

\hspace*{3em}\textit{Veröffentlichungen, Nachlass und Briefwechsel.}\hfill\null

\hangindent=12em\hangafter=1\hspace*{5.5em}1. Tafel um für eine bestimmte Polhöhe aus dem Stundenwinkel und der Deklination, Azimuth, Höhe und parallaktischen Winkel zu berechnen \dotfill\makebox[4.5em][r]{--- \ 358}

\hangindent=12em\hangafter=1\hspace*{5.5em}2. Methode die Breite aus dem Mittel mehrerer von der Culmination entfernten Zenithdistanzen eines Sterns zu finden \dotfill\makebox[4.5em][r]{--- \ 360}

\hspace*{7em}Bemerkungen \dotfill\makebox[4.5em][r]{--- \ 362}

\hspace*{5.5em}3. Über die Reduktion von Circummeridianhöhen \dotfill\makebox[4.5em][r]{--- \ 363}

\hangindent=12em\hangafter=1\hspace*{5.5em}4. Kleinste Zwischenzeit zwischen den Durchgängen durch zwei gegebene Almucantarats, rein analytisch \dotfill\makebox[4.5em][r]{--- \ 365}

\hspace*{5.5em}5. Berechnung der Dämmerung, deren Dauer der Äquinoktialdämmerung gleich ist \dotfill\makebox[4.5em][r]{--- \ 369}

\hspace*{7em}Bemerkungen \dotfill\makebox[4.5em][r]{--- \ 370}

\hspace*{5.5em}6 Über die Berechnung von Mondfinsternissen \dotfill\makebox[4.5em][r]{--- \ 371}

\hspace*{7em}\textsc{Gauss} an \textsc{Gerling} ohne Datum \dotfill\makebox[4.5em][r]{--- \ 371}

\hspace*{5.5em}7. Längenbestimmungen aus Sternbedeckungen \dotfill\makebox[4.5em][r]{--- \ 374}

\hspace*{7em}Bemerkungen \dotfill\makebox[4.5em][r]{--- \ 377}

\hangindent=7em\hangafter=1\hspace*{5.5em}8. Tafeln zur Berechnung der Aberration, Präzession, Lunar- und Solarnutation für Sternzeit eingerichtet \dotfill\makebox[4.5em][r]{--- \ 379}

\hspace*{7em}Bemerkungen \dotfill\makebox[4.5em][r]{--- \ 381}

\endgroup
\clearpage\SourceLeaf{522}\HistoricalHead{517}{R}{INHALT.}
\noindent\hspace*{2em}\makebox[1.5em][r]{9.} Zur Präzession der Nachtgleichen \dotfill\ \makebox[2.8em][c]{Seite}\ \makebox[1.8em][r]{382}\par
\noindent\hspace*{3.8em}Bemerkungen \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{385}\par
\noindent\hspace*{2em}\makebox[1.5em][r]{10.} Uber die Grössenordnungen der Fixsterne \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{388}\par
\noindent\hspace*{3.8em}\textsc{Gauss} an \textsc{Olbers}, 1821 März 18 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{388}\par
\noindent\hspace*{2em}\makebox[1.5em][r]{11.} Über die Frequenz von optischen Doppelsternen \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{390}\par
\noindent\hspace*{3.8em}Bemerkungen \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{390}\par
\noindent\hspace*{2em}\makebox[1.5em][r]{12.} Über ein Mikrometer zur Beobachtung von Kometen am Meridiankreise \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{394}\par
\noindent\hspace*{3.8em}\textsc{Schumacher} an \textsc{Gauss}, 1844 Oktober 8 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{394}\par
\noindent\hspace*{3.8em}\textsc{Gauss} an \textsc{Schumacher}, 1844 Oktober 14 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{394}\par
\noindent\hspace*{3.8em}\textsc{Gauss} an \textsc{Schumacher}, 1845 Juni 18 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{395}\par
\noindent\hspace*{1em}\textit{Anzeige:}\par
\noindent\hspace*{3.8em}E. \textsc{Schmidt}, Theorie der astronomischen Strahlenbrechung \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{397}\par
\noindent\hspace*{3.8em}Bemerkungen \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{400}\par
\begin{center}\rule{6em}{.4pt}\end{center}
\begin{center}BEWEGUNG DES SONNENSYSTEMS.\end{center}
\noindent A) \textls[120]{Veröffentlichungen und Briefwechsel}.\par
\noindent\hangindent=12em\hspace*{1.5em}I. \textit{Hauptpreisfrage} der Göttinger Sozietät der Wissenschaften, betreffend die Bewegung des Sonnensystems \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{405}\par
\noindent\hspace*{1em}II. \textit{Briefwechsel.}\par
\noindent\hspace*{2.5em}\textsc{Olbers} an \textsc{Gauss}, 1821 November 25 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{406}\par
\noindent\hspace*{2.5em}\textsc{Olbers} an \textsc{Gauss}, 1821 Dezember 11 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{408}\par
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Olbers}, 1821 Dezember 18 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{408}\par
\noindent\hspace*{2.5em}\textsc{Olbers} an \textsc{Bessel}, 1821 Dezember 24 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{411}\par
\noindent\hspace*{2.5em}\textsc{Olbers} an \textsc{Gauss}, 1821 Dezember 29 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{413}\par
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Olbers}, 1822 Januar 15 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{416}\par
\noindent\hspace*{3.5em}»\hspace{2em}»\hspace{2.5em}»\hspace{1.5em}, 1822 Januar 22---23 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{419}\par
\noindent\hspace*{3.5em}»\hspace{2em}»\hspace{2.5em}»\hspace{1.5em}, 1822 Januar 29 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{423}\par
\noindent\hspace*{2.5em}\textsc{Olbers} an \textsc{Gauss}, 1822 Februar 2 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{425}\par
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Bessel}, 1822 November 15 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{426}\par
\noindent\hspace*{2.5em}\textsc{Bessel} an \textsc{Gauss}, Winter 1822/23 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{427}\par
\noindent\hspace*{2.5em}\textsc{Olbers} an \textsc{Gauss}, 1823 Mai 30 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{428}\par
\noindent\hspace*{3.5em}»\hspace{2em}»\hspace{2.5em}»\hspace{1.5em}, 1823 Oktober 11 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{428}\par
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Olbers}, 1823 November 2 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{429}\par
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Bessel}, 1823 November 5 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{430}\par
\noindent\hspace*{2.5em}\textsc{Olbers} an \textsc{Gauss}, 1826 Juni 12 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{430}\par
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Olbers}, 1826 Juli 14 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{430}\par
\noindent\hspace*{1em}III. \textit{Veröffentlichungen, Briefwechsel und Nachlass;}\par
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Argelander}, 1838 Februar 16 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{433}\par
\noindent\hspace*{2.5em}Drei handschriftliche Notizen \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{438}\par
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Olbers}, 1838 März 4 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{440}\par
\noindent\hspace*{2.5em}\textsc{Olbers} an \textsc{Gauss}, 1838 März 10 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{441}\par
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Olbers}, 1838 April 5 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{441}\par
\noindent\hspace*{3.5em}»\hspace{2em}»\hspace{2.5em}»\hspace{1.5em}, 1838 April 11 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{444}\par
\noindent\hspace*{2.5em}\textsc{Olbers} an \textsc{Gauss}, 1838 April 17 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{445}\par
\noindent\hspace*{2.5em}Über einen verschollenen Brief von \textsc{Gauss} an A. v. \textsc{Humboldt} \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{445}
\clearpage\SourceLeaf{523}\HistoricalHead{518}{L}{\SourceUncertain{INHALT.}{INHALT:}}
\begingroup\setlength{\parindent}{0pt}

\hspace*{6em}\textsc{Gauss} an \textsc{Schumacher}, 1847 Oktober 27\dotfill\makebox[2.8em][c]{Seite}\makebox[2.2em][r]{446}

\hspace*{6em}Aus \textsc{Humboldt}s Kosmos 1850\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{448}

B) \textls[120]{Zeichnungen und Tabellen.}

\hspace*{2.5em}\textit{Nachlass.}

\hspace*{5em}I. Zeichnung zur graphisch-abzählenden Apex-Ermittlung aus 71 Sternen\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{451}

\hspace*{4.5em}II. Kleine Rangliste der 71 »\textsc{Bessel}schen« Sterne mit grosser Eigenbewegung\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{453}

\hspace*{4em}III. Tabellarische Übersicht zur Apex-Berechnung aus 390 Sternen nach der \textsc{Gauss}-\textsc{Bravais}-\textsc{Airy}schen Methode\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{455}

C) \textls[120]{Bemerkungen des Bearbeiters}\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{481}

\hspace*{4em}Bemerkungen zu \textsc{Gauss}' Brief an \textsc{Olbers} vom 18. Dezember 1821\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{482}

\hspace*{4em}Bemerkungen zu \textsc{Olbers}' Brief an \textsc{Bessel} vom 24. Dezember 1821 und zu \textsc{Olbers}' Brief an \textsc{Gauss} vom 29. Dezember 1821\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{484}

\hspace*{4em}Bemerkungen zu \textsc{Gauss}' Brief an \textsc{Olbers} vom 15. Januar 1822\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{486}

\hspace*{7em}»\hspace*{3em}»\hspace*{2.5em}»\hspace*{2.5em}»\hspace*{2em}»\hspace*{2em}»\hspace*{2.5em}vom 22.—23. Januar 1822\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{490}

\hspace*{7em}»\hspace*{3em}»\hspace*{2.5em}»\hspace*{2.5em}»\hspace*{2em}»\hspace*{2em}»\hspace*{2.5em}vom 29. Januar 1822\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{493}

\hspace*{7em}»\hspace*{3em}»\hspace*{2.5em}»\hspace*{2.5em}Briefwechsel mit \textsc{Bessel} vom Winter 1822/23\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{500}

\hspace*{7em}»\hspace*{3em}»\hspace*{1em}\textsc{Olbers}' Briefwechsel mit \textsc{Gauss} in den Jahren 1823 und 1826\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{500}

\hspace*{7em}»\hspace*{3em}»\hspace*{1em}\textsc{Gauss}' Brief an \textsc{Bessel} vom 5. November 1823\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{500}

\hspace*{7em}»\hspace*{3em}»\hspace*{2.5em}»\hspace*{2.5em}»\hspace*{2em}»\hspace*{1em}\textsc{Argelander} vom 16. Februar 1838\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{501}

\hspace*{7em}»\hspace*{2.5em}zu der auf Seite 438—439 abgedruckten Notiz von \textsc{Gauss}\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{502}

\hspace*{4em}Verzeichnis der vor- und nachgaussischen Literatur über die Bewegung des Sonnensystems\hfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{506}

\begin{center}\rule{6em}{0.4pt}\end{center}

Berichtigungen und Ergänzungen zu Band XI~1\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{507}

Bemerkungen zu Band XI~1\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{509}

\vspace{6\baselineskip}
\begin{center}\rule{12em}{0.4pt}\end{center}
\vfill
\begin{center}Göttingen, Druck der Dieterichschen Universitäts-Buchdruckerei (W. Fr. \textls[120]{Kaestner}).\end{center}
\endgroup
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{524}\NoSourceHead
\begin{center}
{\LARGE\bfseries C. F. GAUSS WERKE}\\[6pt]
{\bfseries HERAUSGEGEBEN VON DER GESELLSCHAFT DER WISSENSCHAFTEN\\ZU GÖTTINGEN.}\\[6pt]
{\small\bfseries IN KOMMISSION BEI JULIUS SPRINGER IN BERLIN.}\\[8pt]
\rule{6em}{0.4pt}\\[8pt]
{\large\bfseries A. AUSGABE AUF DRUCKPAPIER.}
\end{center}
\noindent

\begin{center}
{\large\bfseries B. AUSGABE AUF SCHREIBPAPIER.}\\[3pt]
Band I---VI (nur vollständig abzugeben).
\end{center}
\vspace{6pt}
\noindent\rule{\textwidth}{0.8pt}\\[-8pt]
\noindent\rule{\textwidth}{0.4pt}
\begin{center}
GÖTTINGEN, {\small\textsc{Gedruckt in der Dieterichschen Univ.-Buchdruckerei (W. Fr. Kaestner).}}
\end{center}
\clearpage\endgroup

\clearpage\NoSourceHead
\pdfbookmark[0]{Zur digitalen Ausgabe}{orig-notice}\hypertarget{orig-notice}{}\zlabel{orig-notice}\begin{center}\large Zur digitalen Ausgabe\end{center}
Diese Ausgabe enthält den Umschlag, das Vorblatt und den Titel der Abteilung Physik sowie die beiden vollständigen amtlichen Berichte über die Hannoverschen Normalfusse und Normalpfunde sowie den ersten gedruckten Briefauszug zur Mechanik, Gauss an Gerling vom 27. Januar 1834, und den vollständigen abgedruckten Brief an Möbius vom 29. September 1837 und den vollständigen abgedruckten Briefauszug an Olbers vom 31. Januar 1829 sowie die acht abgedruckten Briefe der Abteilung „Maass und Messen“ an Olbers, Bessel und Schumacher sowie die neun abgedruckten Briefe zwischen Gerling und Gauss sowie an Alexander von Humboldt der Abteilung „Nachweis der Erdrotation“ sowie die sieben Briefauszüge der Abteilung „Vermischtes“, Gauss an Bessel und Olbers sowie die Briefe zwischen Encke und Gauss und zwischen Gauss und Schumacher, sowie den vollständigen amtlichen Bericht über ein Lokal für magnetische Beobachtungen vom 29. Januar 1833 und die ersten zwölf Stücke des Nachlasses zur Berechnung magnetischer Kräfte sowie die dreissig gedruckten Briefe und Briefauszüge der magnetischen Korrespondenz an Gerling, Olbers, Schumacher, Encke, Herger und Bessel aus den Jahren 1831 bis 1845 sowie das erste Stück des Dioptrik-Nachlasses „Neuer Algorithmus“ mit seinen beiden Strahlengangfiguren und die vollständige „Analyse von Fernrohren“ mit den Analysen des Baumannschen Kometensuchers, des Fraunhoferschen Zugfernrohres und des kleinen Ramsdenschen Fernrohrs sowie das vollständige dritte Stück „Dioptrik“ mit seinen drei Hypothesen sowie das vollständige vierte Stück „Aufgabe [aus der Dioptrik]“ mit zwei Strahlengangfiguren sowie das vollständige fünfte Stück „Achromatische Doppelobjective, ohne Rücksicht auf Dicke und Abstand“ sowie das sechste Stück «Reflexion von der hintern Fläche einer Linse» und die vierundzwanzig gedruckten Briefe der Dioptrik-Korrespondenz zwischen Schumacher, Olbers und Gauss sowie zwischen Gauss und Encke und von Gauss an Gerling aus den Jahren 1810 bis 1846 mit dem Anhang zur photometrischen Preisaufgabe der Königlichen Gesellschaft der Wissenschaften sowie den vollständigen Brief zur Akustik an W. Weber vom 2. April 1830 und die drei Briefe der Abteilung „Elektrizität und Magnetismus“ an W. Weber aus den Jahren 1835 bis 1844 mit dem telegraphischen Schlüssel und den drei elektrostatischen Figuren sowie die elf Artikel beider Abschnitte der „Zurückführung der Wechselwirkungen zwischen galvanischen Strömen und Magnetismus auf absolute Maasse“ mit Figur 4 sowie den Titel der Abteilung Chronologie und die vollständige erste Veröffentlichung „Eine leichte Methode, den Ostersonntag zu finden“ mit Loewys historischer Bemerkung und die vollständige zweite Veröffentlichung „Berichtigung zu dem Aufsatze: Berechnung des Osterfestes“ mit Loewys historischen Bemerkungen sowie die vollständige dritte Veröffentlichung „De Calendario ecclesiastico“ mit den gedruckten Auszügen aus P. Tittels Werk und Loewys historischen Bemerkungen sowie das vollständige erste Stück des chronologischen Nachlasses über Wochentag, güldene Zahl, Epakte und Ostergrenze mit Loewys historischen Bemerkungen sowie das vollständige zweite chronologische Nachlassstück „Praecepta universalia ad computandum diem Paschatis“ mit Loewys historischen Bemerkungen sowie das vollständige dritte chronologische Nachlassstück „Berechnung des Neumonds Tisri für jedes jüdische Jahr“ mit Loewys historischen Bemerkungen sowie den Titel der theoretischen Astronomie und das vollständige Zeichenverzeichnis [1.] und die vollständigen Formeln zur ersten Annäherung [2.] sowie die Vorschriften zur Berechnung der Elemente [3.] und die Bestimmung der Bahn und der Zeit [4.] sowie die geocentrischen Formeln und drei Verbesserungsmethoden [5.] bis [8.] und die weiteren Formeln mit den Differentialformeln [9.] des vollständigen ersten Nachlassstücks zur elliptischen Bahnbestimmung sowie die Vorschriften [1.] des zweiten Nachlassstücks „Weiteres zur Bahnbestimmung“ mit den drei Beobachtungsbeispielen und den historischen Fussnoten sowie die vollständigen Abschnitte [2.]–[7.] mit den Vorschriften zur Bestimmung des Kegelschnitts, der Anomalien und Zeiten, den Beobachtungen und den abschliessenden Bahnelementen sowie das vollständige abgedruckte dritte Nachlassstück „Zur Bahnbestimmung der Ceres“ mit den vier Hypothesen und Brendels historischen Bemerkungen sowie die vollständige Darstellung „Die Gauss’sche Methode zur Berechnung einer Kreisbahn“ nach W. Klinkerfues mit der geometrischen Figur und den Gleichungen (1)–(23) sowie den Titel der praktischen und sphärischen Astronomie und den vollständigen ersten Abschnitt der Braunschweiger Beobachtungen „Längenbestimmung von Braunschweig, Helmstädt und Wolfenbüttel“ aus v. Zachs Bericht mit den Beobachtungstabellen und den historischen Anmerkungen sowie den vollständigen zweiten Abschnitt „Beobachtungen von Planeten“ mit fünf Briefauszügen an Olbers und Brendels Bemerkungen zu beiden Abschnitten sowie „Verschiedene Beobachtungen in Göttingen“, Tagebuch [1]–[12] und die Auszüge [13]–[26] aus den Jahren 1808 bis 1846 mit Brendels historischen Bemerkungen sowie die vollständigen „Beobachtungen mit einem 12-zölligen Reichenbachschen Kreise zur Bestimmung der Polhöhe der [alten] Göttinger Sternwarte“ vom 18. Mai 1813 sowie die vollständige Abteilung „Über das Kreismikrometer“, drei Briefe von Gauss an Olbers vom 5. Januar und 11. Februar 1808 sowie vom 13. Februar 1821, mit der vollständigen logarithmischen Tafel und Brendels historischen Bemerkungen sowie die vollständige Abteilung „Über das Heliometer“, vier Briefe an Gerling und Olbers aus 1814 und 1815 mit beiden Figuren, der Messtafel und Brendels historischer Bemerkung sowie den vollständigen ersten Bericht über die Anschaffung von Instrumenten für die Göttinger Sternwarte vom 9. Februar 1815 und das vollständige unterthänigste P. M. über die Bestellung der astronomischen Instrumente vom 24. März 1816 und den vollständigen Reisebericht über München und Benedictbeurn vom 5. Junius 1816 mit Brendels historischen Bemerkungen sowie die vollständige Abteilung über die Bestimmungen des Sonnendurchmessers am Mittagsfernrohr mit drei Briefen zwischen Gauss und Bessel aus den Jahren 1820 und 1821, der Beobachtungstabelle und Brendels historischen Bemerkungen sowie die vollständige Abteilung „Über den Repsoldschen Meridiankreis“, den Brief an Gerling vom 25. August 1818 mit der siebenzeiligen Tabelle, der historischen Fussnote und Brendels Bemerkungen sowie die ersten einundzwanzig Briefauszüge der Abteilung „Beobachtungen am Reichenbachschen Meridiankreise“, aus Mai 1819 bis Februar 1824, mit ihren historischen Tabellen und neunzehn Fussnoten, aus \textit{Carl Friedrich Gauss, Werke}, Band XI, erste Abteilung, herausgegeben von der Gesellschaft der Wissenschaften zu Göttingen, 1927. Erfasst sind die Digitalisatblätter \SourceScope. Beide Berichte vom 27. Januar 1841 enthalten die historische Beglaubigung der Abschriften durch Bening vom 13. April 1841. Das allgemeine Titelblatt mit dem Bildnis und die übrigen Texte des Bandes sind nicht enthalten.

Text, Formeln und die Abbildungen wurden von einer KI in bearbeitbares LaTeX transkribiert und gesetzt. Grundlage ist das \href{https://gdz.sub.uni-goettingen.de/id/PPN236020595}{Göttinger Digitalisat PPN236020595}; hinzugezogen wurde das \href{https://lbezone.hkust.edu.hk/obj/4/o/b761099/v11,1/pg00011.jpg}{Digitalisat der HKUST Library}. Die historische Autorschaft, die Beglaubigungen und die Bemerkungen von Loewy und Brendel bleiben erhalten. Die Bemerkungen und Erläuterungen von C. Schaefer, mit den Beiträgen von H. Boegehold, sind in dieser Fassung ausgelassen; an ihrer Stelle steht jeweils ein Hinweis. Seine Fussnoten in eckigen Klammern in der Abteilung Physik sind mit ihren Zeichen ausgelassen. Die moderne Schrift und der neue Seitenumbruch bilden keine historische Typenidentität ab. Die Druckseitenzahlen stehen im Kopf, die fortlaufende Seitenzählung dieser Ausgabe unten in der Mitte.

Historische Schreibweise, Zahlen und Angaben sind beibehalten. Eine mathematische oder sachliche Berichtigung des historischen Textes ist nicht Gegenstand dieser Ausgabe.

Die klammerförmige Kontur nach „nemlich“ auf Druckseite 12 wird nach der Hauptvorlage als ] wiedergegeben; ihre ursprüngliche Bedeutung ist ungesichert. Im HKUST-Digitalisat fehlt sie. Nach „beigelegt“ auf Druckseite 14 bleibt die fehlende Schlusspunktion der Hauptvorlage erhalten; die Vergleichsvorlage zeigt dort einen Punkt.

Die Abbildungen sind als bearbeitbare Vektorzeichnungen wiedergegeben. Linien, Schraffuren und moderne Schrift stellen den Inhalt dar, ohne historische Typenidentität zu beanspruchen. In der zweiten Formel auf Druckseite 22 berührt der Strich nach dem mittleren R die folgende Klammer in der Hauptvorlage; die Vergleichsvorlage zeigt dort ein getrenntes Primezeichen.

In der Schlussreihe der Auslassungspunkte nach dem Brief an Bessel vom 1. April 1827 bleibt die Lücke nach dem fünften Punkt der Hauptvorlage erhalten; die Vergleichsvorlage zeigt an dieser Stelle einen schwachen weiteren Punkt. Das historische Pfundzeichen wird mit dem entsprechenden Schriftzeichen {℔} wiedergegeben.

Vor der öffnenden Klammer des Literaturhinweises zu Brief B[6] ist in beiden Vorlagen eine schwache, unterbrochene senkrechte Kontur sichtbar. Sie wird nicht als zusätzliches sprachliches Zeichen gedeutet.

Nach „zu“ vor „weitläuftig“ in Brief B[7] zeigt die Hauptvorlage einen kleinen tiefstehenden Punkt, der hier erhalten ist. In der Vergleichsvorlage fehlt er; ob er als Satzzeichen beabsichtigt war oder aus Druck beziehungsweise Abbildung stammt, bleibt ungesichert.

Der tiefstehende Punkt nach „andern“ vor „Rath“ auf Druckseite 42 wird nach der Hauptvorlage wiedergegeben; in der Vergleichsvorlage fehlt er. Seine sprachliche beziehungsweise drucktechnische Bedeutung ist ungesichert. Die kleine Kontur zwischen „specifisch“ und „ganz“ im vorhergehenden Satz wird nicht als zusätzliches sprachliches Zeichen angesetzt. Die unterschiedlichen Namensformen „Foucault“ und „Foucauld“ bleiben erhalten.

Die Auslassungsreihe am Ende des Briefes C[7] enthält in beiden Vorlagen eine Lücke nach dem siebenten Punkt; sie bleibt erhalten. Die kleine erhöhte Spur nach „seyn“ sowie die tiefstehende Spur am Anfang von „gelesen“ auf Druckseite 44 werden nicht als eigenständige sprachliche Zeichen gedeutet.

Die einleitende Auslassungsreihe in Brief C[9] enthält zwanzig Punkte mit einer Lücke nach dem zwölften Punkt; beide Vorlagen zeigen diese Lücke.

Die kleine tiefstehende Spur zwischen den letzten Punkten der Auslassungsreihe am Ende des Briefes D[2] ist nur in der Hauptvorlage sichtbar; sie wird nicht als weiterer Auslassungspunkt oder sprachliches Zeichen angesetzt.

In der dritten Gruppe der Versuchstabelle in Brief D[3] bleibt die fehlende Ladungsangabe offen. Auf dem folgenden Digitalisatblatt 57 ist keine lesbare gedruckte Seitenzahl vorhanden; eine erschlossene Zahl wird nicht hinzugefügt.

Die in beiden Vorlagen gedruckte Wendung „bie dloss“ in Brief D[4] bleibt unverändert. Die Trajectorie und das Beobachtungsinstrument sind mit bearbeitbaren Linien dargestellt; die Zeichnung enthält keine ergänzten Beschriftungen und keine berechnete Flugbahn.

Die Schmetterlingsschuppe in Brief D[7] ist durch bearbeitbare Umrisse der sichtbaren Struktur dargestellt. Daraus werden weder verdeckte Musterteile noch biologische Masse erschlossen.

Die Schlussreihe im amtlichen Bericht über ein Lokal für magnetische Beobachtungen enthält nach der Hauptvorlage neunzehn Auslassungspunkte mit einer Lücke nach dem vierten Punkt. In der Vergleichsvorlage ist dort ein schwacher weiterer Punkt sichtbar. Die erhöhten kleinen Spuren auf Druckseite 57 nach „vervollkommnen“ und bei „von dem“ werden nicht als zusätzliche sprachliche Zeichen gedeutet.

Der kleine Exponent nach AC im Nenner der Kraftformel des Nachlassstücks [1] ist als 3 gelesen. Die Hauptvorlage zeigt eine stark gefüllte Kontur, die Vergleichsvorlage eine geschlossene, 8-ähnliche Form; die genaue ursprüngliche Druckgestalt bleibt unsicher. Die Diagramme erhalten ihre Beschriftungen, Linienarten und Pfeilrichtungen in moderner bearbeitbarer Geometrie. Die kleine erhöhte Spur nach „gezählt“ in Stück [2] wird nicht als zusätzliches Satzzeichen angesetzt.

In Stück [6] bleibt der kleine tiefstehende Punkt nach u vor dem Gleichheitszeichen in der Zahlenangabe nach der Hauptvorlage erhalten; in der Vergleichsvorlage fehlt er. Ihm wird keine Multiplikationsbedeutung zugewiesen; seine drucktechnische beziehungsweise sprachliche Absicht bleibt ungesichert.

Der Exponent im Zähler der dritten Elongationsformel in Stück [8] ist als 3 gelesen. Beide Vorlagen zeigen dort eine geschlossene, 8-ähnliche Kontur; die erste und fünfte Formel zeigen deutlichere 3-Formen. Der Vergleich begründet keine sichere Aussage zur ursprünglichen Druckgestalt der dritten Formel. Die historischen Bemerkungen über fortgelassene Faktoren beziehungsweise höhere Glieder ändern den wiedergegebenen Text nicht.

Die erste Zeitformel in Stück [9] besitzt keinen abschließenden Faktor T; die folgende Formel besitzt ihn. Beide Gestalten bleiben erhalten. Die drei Gleise des Rotationscommutators in Stück [10] enthalten elf doppelte Unterbrechungszeichen und vier beschriftete Drahtenden. Das untere d besitzt in beiden Vorlagen eine schmale, hakenförmige Kontur. Die Rundungen der handgezeichneten Beschriftung M(1) werden nicht als zusätzliche Unterstreichung oder eigenes Zeichen gedeutet.

Die nebeneinanderstehenden Formelgruppen in Stück [11] sind in der Reihenfolge der linken und dann der rechten Spalte angeordnet. Wiederholte Produkte, die unterschiedliche Reihenfolge rR und Rr sowie alle Klammern um die Relationszahlen bleiben erhalten. Die tief- und hochstehenden einfachen und doppelten Sterne in Stück [12] gehören zum historischen Text; die zugehörige Fussnote erläutert die unterschiedlichen Schreibmaterialien.

Die beiden ersten magnetischen Briefauszüge erhalten ihre vier Reihen von Auslassungspunkten mit zwanzig, neun, einundzwanzig und fünfzehn Punkten. Der einzelne tieferstehende Fleck unter der ersten Schlussreihe wird nicht als weiterer Auslassungspunkt angesetzt. Die beiden Wurzelzeichen besitzen in beiden Vorlagen einen Balken über dem jeweiligen Buchstaben. Auf Digitalisatblatt 77 steht keine gedruckte Seitenzahl; eine erschlossene Zahl wird nicht ergänzt.

Im dritten magnetischen Brief sind die beiden Wurzelzeichen ohne Balken wiedergegeben. Die Namensform Rieser bleibt erhalten. Einzelne abgesetzte Spuren über den Auslassungslinien, unter der Unterschrift und bei „wo“ auf Druckseite 76 werden nicht als zusätzliche sprachliche Zeichen gedeutet.

Bei der Nadel A in Brief [7] steht in der Hauptvorlage 1.7780 mit einem tiefstehenden Punkt, in der Vergleichsvorlage 1,7780 mit einem Komma. Die Hauptlesart bleibt erhalten; daraus wird keine sichere Aussage über die ursprüngliche Druckabsicht abgeleitet. Das Zeichen nach der Preisangabe 81 ist als bearbeitbare Kontur wiedergegeben, ohne eine nicht belegte Auflösung seiner Bestandteile. Die beiden erhöhten Nullen, die fünf ausdrücklichen Punktreihen der Tabellen und die ursprünglichen Einheiten bleiben erhalten. Die kleine Spur am Monatsnamen August, der unterbrochene Klammerzug nach Masse und die tiefstehende Spur auf Druckseite 83 werden nicht als zusätzliche sprachliche Zeichen angesetzt.

In Brief [13] ist die Skalenunterseite im Hauptzeugen ein zusammengeflossener Streifen. Der Vergleichszeuge zeigt einzelne Striche ohne sicher bestimmbare Anzahl; die editierbare Kontur enthält keine erfundene Teilungszahl. Der letzte Auslassungspunkt in Brief [14] steht erhöht, ohne mathematische Bedeutung. Die editierbaren Schraffuren in Brief [15] beanspruchen keine Identität mit einzelnen historischen Druckspuren. Der abgelöste Strich nach „Allein“ in Brief [16] erscheint nur im Hauptzeugen und ist nicht sicher als sprachliches Zeichen bestimmt.

Das Währungszeichen nach 150 auf Druckseite 100 ist als bearbeitbarer Vektorumriss nach der Hauptvorlage wiedergegeben. Eine bestimmte Währungsbezeichnung wird ihm hier nicht zugewiesen; der Umriss beansprucht keine historische Typenidentität.

Die unbeschriftete Kurve in Brief [22] wird als bearbeitbarer Linienzug wiedergegeben. Der einzelne abgelöste Fleck innerhalb ihrer Spitze in der Hauptvorlage wird nicht als eigener Diagrammpunkt gedeutet. Die drei Währungszeichen in den Briefen [23] und [26] sind als bearbeitbare Umrisse ihrer jeweiligen Druckgestalt wiedergegeben; eine Währungsbezeichnung wird nicht ergänzt.

Auf Druckseite 115 enthält nur die Vergleichsvorlage die Druckersignatur 15\textsuperscript{*}; sie wird nicht in den Text der Hauptvorlage übernommen. Die Namensform Ermann im Brief [29] bleibt erhalten.

Im „Neuen Algorithmus“ bleiben die verschiedenen rechten Seiten der Identitäten I und I[a] und das doppelte Komma nach I erhalten. Die Figuren A und B sind mit sämtlichen Beschriftungen als bearbeitbare Linien und Formeln wiedergegeben. Kleine abgelöste Spuren unter der Elementfolge und bei einzelnen Figurenbeschriftungen werden nicht als zusätzliche Zeichen gedeutet.

Die Angaben zum Baumannschen Kometensucher werden ohne Neuberechnung wiedergegeben. Die schliessende Klammer nach „liefert:“ sowie nach dem letzten Gleichheitszeichen bleibt erhalten; ergänzende Klammern werden nicht eingesetzt.

In der Fraunhofer-Analyse bleibt am Ende die Schreibweise $6'\,35''\,2$ ohne ergänztes Dezimalzeichen erhalten. Der Vergleichszeuge zeigt auf Druckseite 123 die Druckersignatur 16\textsuperscript{*}; sie fehlt in der Hauptvorlage und wird dort nicht ergänzt. Kleine abgelöste Spuren neben 0,41 und unter einem Primezeichen in der Ramsden-Analyse werden nicht als zusätzliche Satz- oder Rechenzeichen angesetzt.

Im dritten Dioptrik-Stück bleibt die fehlende Schlussklammer des Quellenvermerks erhalten. Die zweite Zahlenzeile der ersten Farbrandrechnung besitzt vor 0,26166 kein Vorzeichen; keines wird ergänzt. Die eckige Klammer der dritten Hypothese reicht von der ersten Koeffizientenzeile bis zum Ende der Farbrandrechnung. Einzelne abgelöste Spuren neben „kurzsichtiges“ und bei der Koeffizientenangabe für Delta werden nicht als zusätzliche sprachliche Zeichen angesetzt.

Im vierten Dioptrik-Stück bleiben die Wurzelzeichen ohne Balken erhalten. Die drei erhöhten Schlusszeichen der Formeln besitzen keine Multiplikationsbedeutung. Einfache und doppelte Überstriche der Koordinaten sowie die unterschiedliche Reihenfolge der Quadrate in Text und Figur bleiben erhalten. Kleine abgelöste Spuren an der senkrechten Achse der ersten Figur und vor AB werden nicht als zusätzliche mathematische oder sprachliche Zeichen gedeutet.

Im fünften Dioptrik-Stück bleiben die Wurzeln ohne Balken, die wiederholten Produkte und die unterschiedlichen Schreibweisen tang und tg erhalten. Die kleinen kubischen Exponenten sind als 3 gelesen; besonders der Exponent in Gleichung [7] besitzt in beiden Vorlagen eine stark geschlossene Kontur. Die übrigen 3-Formen stützen diese Lesart, ohne die ursprüngliche Druckgestalt dieser Stelle sicher festzulegen. Die Punktreihen der Zahlentafel enthalten fünf, fünf, sieben und sieben Punkte. Ein kleiner tieferstehender Fleck neben der dritten Punktreihe wird nicht als weiteres Zeichen angesetzt. Erhöhte Formel-Schlusspunkte haben keine Multiplikationsbedeutung.

Die Linsenfigur ist mit sämtlichen Beschriftungen als bearbeitbare Geometrie wiedergegeben. In den Briefen bleiben die ausdrücklich gesetzten Auslassungspunkte, die beiden Tabellenklammern und die hochgestellten Einheiten erhalten. Die abgelöste Spur unter „letzten“ auf Druckseite 148 wird nicht als zusätzliches sprachliches Zeichen gedeutet.

Im neunten Dioptrik-Brief bleibt die Namensform Schwerdt erhalten. Im elften Brief besitzt die Erweiterung P[assage-]I[nstrument keine schliessende eckige Klammer; sie wird nicht ergänzt. Die beiden Sonnensymbole, das wiederholte Produkt $mm$ und die ursprünglichen Zahlen bleiben erhalten.

Das Währungszeichen nach 1000 im zwölften Dioptrik-Brief ist als bearbeitbarer Vektorumriss nach der Hauptvorlage wiedergegeben. Ihm wird keine ungesicherte Währungsbezeichnung zugewiesen. Die linke Schleife ist in der Hauptvorlage gefüllt, während die Vergleichsvorlage dort eine Öffnung erkennen lässt; die ursprüngliche Druckgestalt bleibt ungesichert. Die Schreibungen „Hülfstafel“ im Text und „Hilfstafel“ am Beginn der historischen Fussnote bleiben unterschieden.

Im fünfzehnten Dioptrik-Brief stehen die gezeichneten Linsen in der Hauptvorlage gegenüber der Vergleichsvorlage in umgekehrter horizontaler Anordnung; die Beschriftungen behalten dabei ihre Seiten. Hier ist die Anordnung der Hauptvorlage als bearbeitbare Zeichnung wiedergegeben. Jaquier im Text und Jacquin in der historischen Fussnote bleiben unterschieden.

Die öffnende Klammer des Quellenvermerks zum sechzehnten Dioptrik-Brief besitzt in der Hauptvorlage eine geschweifte Kontur, in der Vergleichsvorlage eine eckige. Die geschweifte Kontur bleibt erhalten, ohne eine sichere Aussage über ihre ursprüngliche Druckabsicht. Der kleine tiefstehende Punkt nach „die“ vor „Verzerrung“ bleibt nach der Hauptvorlage erhalten; in der Vergleichsvorlage fehlt er. Eine gesicherte Satzzeichenabsicht wird ihm nicht zugewiesen.

Das Währungszeichen nach 100 und die Mondsichel im einundzwanzigsten Dioptrik-Brief sind als bearbeitbare Umrisse der Hauptvorlage dargestellt. Eine ungesicherte Währungsbezeichnung wird nicht ergänzt. Die Vergleichsvorlage trägt auf Druckseite 163 die Druckersignatur 21\textsuperscript{*}; sie fehlt in der Hauptvorlage und wird nicht in deren Text übernommen. Die kleine abgelöste Spur neben dem zwanzigsten Auslassungspunkt am Ende des neunzehnten Briefes wird nicht als weiterer Punkt oder eigenständiges Zeichen angesetzt.

Die Strahlengangfigur im zweiundzwanzigsten Dioptrik-Brief erhält ihre fünf Buchstaben und die drei Raumzahlen in bearbeitbarer Geometrie. Der kleine tiefstehende Punkt zwischen „eine“ und „etwas“ auf Druckseite 165 wird nach der Hauptvorlage wiedergegeben; die Vergleichsvorlage zeigt ihn nicht. Seine ursprüngliche Satzzeichen- oder Druckabsicht bleibt ungesichert.

Der abgesetzte, etwas erhöhte Punkt nach „gemacht“ am Ende des dreiundzwanzigsten Dioptrik-Briefes ist in der Hauptvorlage sichtbar und wird wiedergegeben. In der Vergleichsvorlage fehlt er; eine sichere Satzzeichenabsicht wird nicht behauptet. Die Fragen „gleiche?“ und „ungleiche?“ sowie die Erweiterung p[ro] c[ent] bleiben unverändert.

Im elektrischen Briefwechsel bleiben die drei Doppelstriche und acht Einzelstriche der freien Tabellenstellen sowie die wiederholten Nenner $dd$ und die beiden Doppelpunktpaare erhalten. Der runde offene Umriss in Figur 1 ist als bearbeitbare Kreislinie wiedergegeben; ihm wird keine darüber hinausgehende Zeichenidentität zugewiesen. Die Jahreszahlen 1814 im Brief und 1812, 1811 und 1813 im historischen Literaturvermerk bleiben unverändert.

Die drei Wurzelzeichen der Homogeneitätsformeln im ersten Abschnitt der „Absoluten Maasse“ besitzen keinen Überstrich. Die wiederholten Produkte und die unterschiedliche Reihenfolge der griechischen Faktoren bleiben erhalten. Die historische Anmerkung zur fehlenden Ausführung der sechsten Bemerkung und die Hinweise auf Schreibfehler in der Handschrift gehören zum überlieferten Text; sie begründen hier keine weitere Ergänzung oder Berichtigung. Der einzelne Fleck über der Artikelzahl 1 und die kleinen abgesetzten Spuren bei Formeln auf Druckseite 182 und 184 werden nicht als zusätzliche mathematische Zeichen gedeutet. Figur 4 ist mit ihren zehn Beschriftungen, durchgezogenen und unterbrochenen Linien als bearbeitbare Geometrie wiedergegeben.

In Artikel 6 bleiben die vierzehn unüberstrichenen Wurzelzeichen, die wiederholten Produkte und die wechselnde Stellung der gestrichenen beziehungsweise mit erhöhter Null versehenen Endpunktgrössen erhalten. Die eckige Klammer beginnt erst vor der zweiten Form des logarithmischen Ausdrucks. Die sieben tiefstehenden Produktpunkte bleiben von der Schlussinterpunktion unterschieden.

In Artikel 8 bleiben die Zahl 7,5697 im laufenden Text und der Tabellenwert 7,5695 sowie die Schlusswerte 6,8771 und 6,3527 unverändert. Die hochgestellten Millimetereinheiten stehen vor dem Dezimalkomma. Die historische Ergänzung [durch] und die Anmerkung zum Wort „der“ gehören zum überlieferten Text. Einzelne abgesetzte Spuren bei den Formeln und Tabellen werden nicht als zusätzliche Zeichen angesetzt.

In Artikel 9 bleiben das Minuszeichen vor dem kubischen Glied der Gleichgewichtsformel und das Minuszeichen vor dem zweiten Bruch der anschliessenden Reihe erhalten. Vor dem letzten „etc.“ dieser Reihe steht kein zusätzliches Vorzeichen. Die unüberstrichene Wurzel, die wiederholten Produkte und die Schreibungen „Art[ikels]“, „[er]geben“ und „Geraden“ bleiben unverändert. Einzelne abgesetzte Spuren neben den Formeln werden nicht als zusätzliche Zeichen gedeutet.

Artikel 10 enthält die fünf Versuche I bis V. Die Zahlen 8,7196 und 8,7198 bleiben an ihren jeweiligen Stellen unterschieden; bei der Einheitendarstellung 0 mit erhöhtem mm vor 1147 wird kein Dezimalkomma ergänzt. Ebenso bleibt die Winkelangabe des fünften Versuchs ohne ergänztes Dezimalzeichen erhalten. Die fünf Wurzelzeichen besitzen keinen Überstrich.

In Artikel 11 bleibt der gedruckte Ausdruck cos (4)(5) bei dz/ds unverändert. Die drei kubischen Nenner und sämtliche Faktoren und Richtungsnummern bleiben erhalten. Nur die Vergleichsvorlage trägt auf Druckseite 195 die Druckersignatur 25\textsuperscript{*}; sie wird nicht in den Text der Hauptvorlage übernommen. Abgesetzte Spuren unter den letzten Formeln sind nicht sicher als zusätzliche sprachliche oder mathematische Zeichen bestimmt.

In der ersten chronologischen Veröffentlichung bleiben die beiden Kalenderrechnungen für 1812 mit ihren sieben Divisionsstrichen, sämtlichen Resten und den einunddreissig Dittozeichen erhalten. Die ursprüngliche Ausnahmeregel wird nicht nach Loewys anschliessender historischer Bemerkung geändert. Deren vier vollständige Fussnoten und die Schreibweise „tems“ bleiben erhalten. Der abgesetzte Fleck über einem Dittozeichen der Hauptvorlage und die kleinen Spuren neben der dritten Division und unter dem Schluss der Literaturangaben werden nicht als zusätzliche Zeichen gedeutet.

In der zweiten chronologischen Veröffentlichung bleiben die Jahresgrenzen, die Zahl 312 mit einem Halb und die Reihenfolge 13+8k im Gauss-Text erhalten. Loewys anschliessende historische Bemerkungen enthalten die verschachtelte Quotientenformel und die dort gedruckte Reihenfolge 8k+13. Der kleine abgesetzte Strich neben der Schlussklammer der Formel im zweiten Absatz der Bemerkungen erscheint nur in der Hauptvorlage; er ist nicht sicher als sprachliches oder mathematisches Zeichen bestimmt. Sämtliche Literaturangaben und die drei vollständigen Fussnoten bleiben erhalten.

Die dritte chronologische Veröffentlichung erhält die Auszüge aus Tittels Werk mit ihren drei Aufgaben und den beiden fünfzeiligen Divisionstafeln. Die fünf Reihen zu je drei Punkten sowie die öffnende und schliessende geschweifte Klammer bleiben erhalten. Sonnen- und Mondsymbole sind als bearbeitbare Zeichen beziehungsweise Geometrie dargestellt; ihre Verbindung erhält kein ergänztes Rechenzeichen. Die Jahre 1815, 1783 und 28066, die acht Ausnahmezahlen sowie die beiden Kongruenzzeichen bleiben ohne Neuberechnung. Kleine abgesetzte Spuren bei „obtinuimus“, bei „Exempla“ und zwischen „referendas“ und „habeo“ werden nicht als zusätzliche sprachliche Zeichen angesetzt. Loewys drei historische Absätze, die lateinische Zuschreibung an Gauss und die vollständige Fussnote bleiben erhalten.

Im ersten chronologischen Nachlassstück bleiben die ursprüngliche Bezeichnung „kleinsten positiven Rest“ und die davon unterschiedene historische Erläuterung zum Wert Null erhalten. Ebenso bleiben die Jahresgrenzen 1700 bis 1900 im Gauss-Text und 1700 bis 1899 in Loewys Bemerkung, die Schreibweise „Merz“, die beiden unterschiedlichen Anfangsjahre 1701 und 1601 und die fünf nummerierten Gleichungen unverändert. Die historische Anmerkung über 11 statt 19 wird nicht nachträglich auf den Text angewandt. Beide vollständigen Fussnoten, die Listen von neunzehn und acht Ausnahmezahlen und der Schluss mit Loewys Namen gehören zum historischen Text. Abgesetzte Spuren unter der ersten Tagesformel, beim Nenner 100 in Gleichung (2), bei „von“ und neben den Ausnahmeformeln sind nicht sicher als zusätzliche Zeichen bestimmt.

Im zweiten chronologischen Nachlassstück bleiben die beiden Ausnahmelisten, die Kalenderwerte bis 2999 und die unterschiedlichen Bezeichnungen der Reste erhalten. Die zitierte Angabe „(Z. B. 1609, 1989)“ steht neben Loewys historischer Erläuterung zu 1981; sie ist nicht rückwirkend berichtigt. Die beiden Jahres- und Tagespaare bleiben als übereinanderstehende Werte gesetzt. Einzelne abgesetzte Spuren neben 118, vor dem Tabellenbuchstaben e und bei den Kalenderwerten sind nicht sicher als zusätzliche Zeichen bestimmt.

Im dritten chronologischen Nachlassstück bleiben Gauss’ zwei Ansätze und Loewys anschliessende historische Erläuterungen getrennt erhalten. Die verschiedenen Schreibungen Tisri und Tišri, die gemischten Brüche, die Zählung ab dem 0. Oktober und sämtliche vier historischen Fussnoten sind beibehalten. Loewys Erläuterung zur Tageszählung ändert den zuvor abgedruckten Gauss-Text nicht rückwirkend. Die handschriftlichen Randzusätze des Vergleichsexemplars gehören nicht zum gedruckten Text. Einzelne abgesetzte Spuren bei „Auflös[ung]“, der Verbindung von $x$ und $\xi$ und unter einem Nenner der Gleichung (7) sind nicht sicher als zusätzliche Zeichen bestimmt.

Im Zeichenverzeichnis der elliptischen Bahnbestimmung sind die beiden Listen auf dem ersten Blatt eigenständige Spalten; ihre Zeilen sind nicht als paarweise Beziehungen zu lesen. Das geschlungene obere Ende des Zeichens für die geocentrische Breite wird als $\delta$ wiedergegeben; $\Theta$ und $\vartheta$ bleiben verschieden. Das Zeichen des aufsteigenden Knotens ist als bearbeitbare Kurve mit den beiden unteren Schleifen dargestellt. Diese moderne Zeichnung und die Schriftformen beanspruchen keine Identität mit dem historischen Drucktyp. Am rechten Rand des ersten Blattes ergänzt das vollständigere Vergleichsexemplar die dort abgeschnittenen Wörter und die Schlussklammer der Herkunftsangabe. Einzelne abgesetzte Druckspuren werden nicht als zusätzliche Zeichen behandelt.

In der ersten Annäherung bleiben die gedruckten Ableitungsformen, wiederholten Faktoren, Primstriche, die unüberstrichene Wurzel und die drei historischen Fussnoten erhalten. Insbesondere wird der Zähler $d\alpha^2$ in [d.] nicht in $d^2\alpha$ umgeschrieben. Das Vergleichsexemplar liefert am abgeschnittenen rechten Rand die vollständigen Wörter, darunter „unbrauchbar“ und „Zu- oder Abnahme“. Einige kleine Kubikexponenten erscheinen dort geschlossen; die offenere Kontur des Hauptzeugen stützt die Lesung 3. Die beiden Exponenten $3/2$ der Fussnote bleiben erhalten. Abgesetzte Spuren vor [a.] und über dem Wurzelargument sowie zusätzliche Punkte des Vergleichsexemplars sind nicht als weitere Zeichen bestimmt. Die modernen Zeilenumbrüche verändern die Folge der Gleichungen nicht.

In den Vorschriften zur Berechnung der Elemente bleiben beide unüberstrichenen Wurzeln, die beiden Folgen I—III, die Klammergruppen, die Divisionsdoppelpunkte und das Knotenzeichen erhalten. Bei der zweiten Wurzel ist die eröffnete äussere runde Klammer in beiden Druckzeugen nicht geschlossen; eine Schlussklammer wird nicht ergänzt. Die wiederholten Produkte bleiben ausgeschrieben. Die am rechten Rand des Hauptzeugen abgeschnittenen Überschriftswörter und das Ende der zweiten Formelgruppe auf Blatt 228 werden vom vollständigen Vergleichsexemplar geliefert. Abgesetzte Spuren erhalten keine zusätzliche mathematische Bedeutung.

Im vierten Abschnitt der elliptischen Bahnbestimmung bleiben die drei Fälle, alle sechs historischen Fussnoten, die Frakturbezeichnung $\mathfrak{R}$ und sämtliche unüberstrichenen Wurzeln erhalten. In der langen zweiten Fussnote steht der quadratische Vorfaktor ausserhalb der Kubikwurzel; die letzte Potenz innerhalb der Klammer besitzt in beiden Zeugen eine geschlossene, achtförmige Kontur und wird als 8 wiedergegeben. Die kleine Wurzelziffer wird als 3 gelesen. Diese beobachteten Formen werden nicht aus einer nachgerechneten Formel ersetzt; die ursprüngliche Druckabsicht ist damit nicht entschieden. Ebenso bleiben die Stellung des Quadrats in $\cos2\varphi^2$, die wechselnde Bedeutung von $\zeta$, die drei erhöhten Nullen bei 45 und die Werte $3548^{\prime\prime}{,}19223$ und $3{,}5500071$ erhalten. Das Vergleichsexemplar ergänzt die abgeschnittenen rechten Enden des Hauptzeugen; abgesetzte Druckspuren werden nicht als zusätzliche Zeichen bestimmt. Moderne Wurzel-, Klammer- und Zeilenformen beanspruchen keine historische Typenidentität.

Die geocentrischen Formeln und die ersten beiden Verbesserungsmethoden behalten die mehrfachen Wurzelausdrücke, alle Knotenzeichen, die grossen $\Theta$, die Stellungen der Quadrate und die ausgeschriebenen Produkte bei. Die tiefen Produktpunkte werden nur an ihren gedruckten Stellen gesetzt. Der Absatz von Blatt 232 setzt sich nach der Signatur 29* auf Blatt 233 fort; die historische Aufgabe und ihre ungerahmte Fussnote über die Aberration bleiben vollständig erhalten. Der einzelne abgesetzte Punkt über $\Theta$ im Hauptzeugen auf Blatt 234 ist nicht als Akzent oder weiteres Zeichen bestimmt. Moderne Zeilenumbrüche dienen der Lesbarkeit und beanspruchen keine Identität mit dem historischen Satz.

In der dritten Verbesserungsmethode ist der Buchstabe im mittleren Ausdruck der letzten Gleichung in beiden Zeugen von den benachbarten Omegaformen verschieden und wird als lateinisches $w$ wiedergegeben; die Druckabsicht wird daraus nicht erschlossen. In den weiteren Formeln bleibt der Faktor $1/2$ zwischen den beiden Produktpunkten erhalten. Die vierte Wurzel der Mittelpunktsgleichung besitzt eine eigene obere Linie; die beiden anderen Quadratwurzelzeichen dieses Abschnitts bleiben unüberstrichen. Die Stellung der Quadrate, die unterschiedlichen Zeichen $\beta$ und $\vartheta$, die ausgeschriebenen Produkte $aa$ und $rr$, die fünf nummerierten Differentialformeln mit „Pars ultima“ und die beiden Reihen von je fünf Punkten werden beibehalten. Der kleine Exponent $3/2$ in der zweiten Differentialformel bleibt eine Lesung unter Vorbehalt des engen und teilweise geschlossenen Druckbildes. Abgesetzte Spuren unter „Zähler“, unter einem Minuszeichen und neben den Formeln sowie zusätzliche Punkte des Vergleichsexemplars sind nicht als weitere sprachliche oder mathematische Zeichen bestimmt. Moderne Schrift, Wurzelgeometrie und Zeilenumbrüche geben den Inhalt wieder, ohne historische Typenidentität zu beanspruchen.

Die Vorschriften des zweiten Nachlassstücks behalten die neun Bezeichnungszeilen mit ihren 132 einzeln gesetzten Punkten, die römischen Nummern und die unüberstrichene Kontrollwurzel bei. Die drei Beobachtungsbeispiele enthalten die gedruckten Rechnungswerte und fünf historische Fussnoten. Insbesondere bleiben $7{,}239\,0833$ und $0{,}290\,33867$ im Rechnungsgang neben den in den Fussnoten genannten $7{,}239\,0883$ und $0{,}290\,33873$ stehen; ebenso werden $36^{\prime\prime}17$ und $0{,}422\,7241$ nicht nach den späteren Angaben $35^{\prime\prime}77$ und 177 umgeschrieben. Die drei weiteren Punktfolgen bestehen aus 15, 3 und 13 Punkten. Ungeschriebene Winkelzeichen, leere Beschriftungen, die erhöhten Nullen, die verschiedenen Formen der Ergänzungslogarithmen, alle Klammergrenzen und die Signatur XI1./30 bleiben erhalten. Die nebeneinander stehenden ersten Rechenblöcke werden zur Lesbarkeit nacheinander gesetzt; die Werte werden nicht neu berechnet. Gebrochene Gleichheitsstriche und abgesetzte Druckspuren erhalten keine zusätzliche Bedeutung. Die verglichenen Konturen und Stellen sind deutlich; ihre historische Druckabsicht und Typenidentität werden nicht aus den modernen Zeichenformen abgeleitet.

Die Vorschriften [2.] behalten das zusätzlich gedruckte $\sin$ im Nenner der unmittelbaren Formel für $1/p$ und das $v' + v''$ der eingeklammerten Kotangenslogarithmus-Zeile neben dem sonstigen $v+v''$ bei. Die beiden gedruckten Vorkommen von $9{,}577\,2579$ werden nicht nach der historischen Fussnote mit $9{,}577\,2759$ geändert. Alle drei Rechnungsspalten, unbeschrifteten Zwischenwerte, leeren Stellen und zwölf Rechenstriche sowie die drei Folgen aus je fünf Punkten bleiben erhalten. Die nebeneinander stehenden Rechnungsblöcke werden teilweise nacheinander gesetzt; kein Wert ist neu berechnet. Die zusätzliche kleine abgesetzte Spur neben dem Ende der Formel für $1/p$ im Hauptscan wird nicht als weiteres Zeichen gedeutet. Die modernen Schriftformen und Abstände beanspruchen keine historische Typenidentität.

Im zweiten Nachlassstück bleiben $15\,899^{\prime\prime}978$ und $4^0\,24^{\prime}59^{\prime\prime}978$ neben den abweichenden Zahlen der historischen Fussnote erhalten. Der historische Herausgeber erklärt dort ausdrücklich, weshalb der Fehler im Beispiel stehen blieb. Die vollständige Vergleichsausgabe liefert am beschädigten rechten Rand des Hauptscans die letzte Ziffer und die schliessende Klammer von $0{,}538\,3173]$. Die kleine mittelhohe Druckspur zwischen 9 und 0 in $9{,}549\,0749$ ist nur im Hauptscan vorhanden und wird nicht als zusätzlicher mathematischer Operator gedeutet. Der tiefe Punkt nach $9{,}267\,1790$ wird als qualifizierte Lesung des Hauptscans bewahrt; er fehlt in der Vergleichsausgabe und hat keine Multiplikationsbedeutung. Kleine abgesetzte Spuren neben der dritten Sinusformel sind nicht sicher zusätzliche Schriftzeichen. Alle Zahlen, Klammern, leeren Stellen und historischen Anmerkungen bleiben ohne Nachrechnung erhalten; die modernen Schriftformen und die geänderte Anordnung der Rechenblöcke behaupten keine historische Typenidentität.

Im Anfang der Ceres-Rechnung bleiben die fünf Beobachtungsspalten, sämtliche leeren Einheitenstellen, das kleine $\theta$, die ausgeschriebenen Produkte und die unüberstrichene Wurzel erhalten. Das vollständige Vergleichsexemplar liefert die beiden am rechten Rand des Hauptscans abgeschnittenen eingeklammerten $n$-Zeichen. Die elf Punktfolgen bestehen jeweils aus vier einzeln gesetzten Punkten. Im dritten Beobachtungsblock bleibt die gegenüber den ersten beiden Blöcken umgekehrte Reihenfolge von Knotenzeichen und $\alpha$ erhalten. Die parallelen Rechenblöcke sind teilweise nacheinander gesetzt; kein Zahlenwert wird neu berechnet. Die kleine abgesetzte Spur links vom Wurzelzeichen ist nicht als weiteres Schriftzeichen bestimmt.

Die allgemeine Kosinusformel der Ceres-Rechnung enthält in beiden Druckzeugen die Differenz der beiden reziproken Radien, während im späteren Zahlenansatz ihre Summe steht. Beide Formen bleiben erhalten. Ebenso bleiben die fehlende runde Schlussklammer bei der ersten mittleren Quadratsumme, die zusätzliche runde Schlussklammer nach Omega in der ersten Winkelzeile und die fehlende eckige Schlussklammer beim ersten Wert von $\tfrac12(E-M)$ erhalten. Mehrere historische Klammern enden innerhalb der Dezimalwerte; ihre Stellen werden nicht vereinheitlicht. Die vollständige Vergleichsvorlage liefert die abgeschnittenen rechten Zahlenkolonnen. Die elf unüberstrichenen Wurzelzeichen, die vier kleinen Kubikwurzelziffern, die drei historischen Fussnoten und die ursprünglichen Zahlen einschliesslich der unterschiedlichen letzten Stellen bleiben ohne Nachrechnung erhalten. Die kleinen Wurzelziffern und Dreihalbe-Exponenten werden unter Vorbehalt der engen Druckformen gelesen; abgesetzte Spuren werden nicht zu zusätzlichen Zeichen.

Die mittlere Beobachtung behält die drei Folgen aus je drei Punkten, die unüberstrichene Wurzel, alle Primstriche und die beiden vorzeichenbehafteten Fehlerwerte bei. Der historische Erklärungssatz setzt sich über den Blattwechsel fort und schliesst seine eckige Klammer erst nach „ergibt sich sodann:“. Bei $-1146$ werden weder Einheit noch Dezimalzeichen ergänzt.

Die zweite Ceres-Hypothese behält das unprimierte $v$ neben $r'$ und die innerhalb der Zahlen stehenden eckigen Klammern bei. Der erste Fehlerwert $+18''05$ und der spätere Tabellenwert $-18''05$ stehen unverändert an ihren jeweiligen Stellen. Die kleinen Kubikwurzelindizes und einzelne kubische Exponenten bleiben bei geschlossenen Druckkonturen qualifizierte Lesungen. In Brendels Bemerkungen bleiben die verschiedenen Reihenkoeffizienten $528/5120$ und $599/5120$, die unüberstrichenen Wurzeln und beide Folgen von drei mittelhohen Punkten mit ihrer jeweiligen Schlusspunktion erhalten. Brendels historische Erläuterungen sind nicht von der KI verfasst.

In der Kreisbahnmethode bleibt das unprimierte $\chi$ in Gleichung (10) erhalten. Die Quadrate in Gleichung (15) stehen nach den Argumenten; der anschliessende historische Satz erläutert diese Schreibweise. Die kleinen Exponenten $3/2$ sind in der Hauptvorlage stark mit Druckfarbe gefüllt und in der Vergleichsvorlage deutlicher. Die geometrische Figur ist als bearbeitbare Vektorzeichnung mit sämtlichen Beschriftungen und Winkelbögen wiedergegeben; ihre modernen Kurven und Schriftformen beanspruchen keine historische Typenidentität. Die Darstellung stammt von W. Klinkerfues, der die mündlichen Mitteilungen von Gauss ausdrücklich nennt; die Angaben zu beiden Auflagen und H. Buchholz bleiben erhalten. Die nur in der Vergleichsvorlage sichtbare Signatur „XI1. / 33“ auf Druckseite 257 gehört nicht zum Körper der Hauptvorlage.

Der Bericht über die Längenbestimmung von Braunschweig, Helmstädt und Wolfenbüttel stammt von v. Zach; seine Quellenangabe und die historischen Mitteilungen beziehungsweise handschriftlichen Bemerkungen von Gauss bleiben erhalten. Die Zahlenreihen, freien Tabellenstellen, Wiederholungszeichen und Zeit- beziehungsweise Winkelzeichen sind ohne Nachrechnung wiedergegeben. In der handschriftlichen Bemerkung endet die Tabelle mit $49\mathord{\overset{\prime\prime}{,}}14$, während die erste Zeile ein hochgestelltes Zeitsekundenzeichen trägt. Die erste Anmerkung auf Druckseite 263 gibt $32^{\mathrm m}\,45^{\mathrm s}\,86$ ohne Komma an. Die im Text und in den historischen Korrekturangaben unterschiedlichen Werte bleiben an ihren jeweiligen Stellen. Abgesetzte Druckspuren werden nicht als zusätzliche Satzzeichen gedeutet. Moderne Tabellenteilung und Schriftformen beanspruchen keine historische Typenidentität. Die Braunschweiger Beobachtungen sind einschließlich des Abschnitts [II.] und Brendels Bemerkungen auf Digitalisatblatt 273 enthalten.

Die fünf Briefauszüge an Olbers bewahren ihre Datierungen, die Tabellen und sämtliche gedruckten Auslassungspunkte. Die Ceres- und Junozeichen werden durch editierbare Vektorzeichen wiedergegeben; ihre modernen Strichformen beanspruchen keine historische Typenidentität. Die Angabe $3\tfrac34{}'$ bleibt als gemischte Zahl erhalten. Die auf dem Hauptdigitalisat abgesetzten Flecken neben der zweiten Zeitangabe und oberhalb von „nicht“ sind nicht als zusätzliche sprachliche Zeichen etabliert. Brendels historische Bemerkungen und seine Signatur bleiben von der AI-transkribierten Wiedergabe unterschieden.

Die Göttinger Tagebucheinträge [1]–[4] enthalten die Beobachternamen, Instrumente und die historischen Angaben zur Handschrift. Die Jupiter- und Vestazeichen sind als editierbare Vektorzeichen wiedergegeben. Die sechs Punkte in drei senkrechten Paaren nach der ersten Zeitangabe für den Stern $a$ am 3. Oktober bleiben an ihrer Stelle, ohne ihnen eine zusätzliche mathematische Bedeutung zuzuschreiben. Die drei Auslassungspunkte nach dem Titel der Histoire Céleste und die leeren beziehungsweise mit Strichen besetzten Tabellenfelder bleiben erhalten. Die moderne Anordnung der Tabellen ersetzt weder Werte noch Einheiten durch berechnete Größen. Die Verschiedenen Beobachtungen in Göttingen sind mit den Einträgen [1]–[26] und Brendels Bemerkungen auf Digitalisatblatt 286 vollständig enthalten.

Die Einträge [5]–[9] bewahren die fünf Mondszeichen, das umgekehrt gerichtete Cereszeichen, sämtliche Zeiten und freien Tabellenstellen sowie die historischen Angaben zur Handschrift von Harding und Gauss. Das Bild des Hauptdigitalisats auf Blatt 276 ist am unteren Rand abgeschnitten; den Anfang von Eintrag [7] und die beiden Handschriftnoten liefert das vollständige Vergleichsexemplar. Der abgesetzte tiefe Strich unter der ersten Angabe $48^{\mathrm m}$ ist in beiden vergrösserten Vorlagen sichtbar, aber nicht sicher als sprachliches oder mathematisches Zeichen bestimmt. Die historische Anmerkung über den 1921 aufgefundenen Brief bleibt mit beiden Jahresangaben und der Nennung Grawes erhalten. Die bearbeitbaren Zeichen und die moderne Anordnung der Tabellen beanspruchen keine historische Typenidentität.

Die Einträge [10]–[13] behalten die ungleichen Einheitenangaben und freien Zellen der Beobachtungstabellen bei. Die Gruppen $15\;60$, $35\;90$ und $37\;89$ in der ersten Sterntabelle erhalten keine ergänzten Dezimalzeichen. Die beiden Folgen aus je sechs Auslassungspunkten, die gedruckten Klammergrenzen der Anmerkung zur Juno-Karte und die vier Wiederholungszeichen in v. Lindenaus Anmerkung bleiben erhalten. Diese Anmerkung beginnt auf Digitalisatblatt 279 und setzt sich auf Blatt 280 fort; sie wird hier zusammenhängend wiedergegeben. Die kleinen abgesetzten Spuren links vom Vestazeichen, innerhalb der ersten Punktfolge und vor der Jahreszahl 1811 auf Blatt 280 sind in der Hauptvorlage sichtbar, aber nicht sicher als zusätzliche Schriftzeichen bestimmt. Die Zahlen werden nicht nachgerechnet; moderne Tabellen- und Zeichenformen beanspruchen keine historische Typenidentität.

Die Briefauszüge [14]–[20] enthalten die fünf historischen Anmerkungen, die siebenzeilige Pallastabelle mit acht Strichen und acht senkrechten Punktpaaren sowie alle neun Auslassungsfolgen aus insgesamt 51 Punkten. Die Punktpaare erhalten keine ergänzte mathematische Bedeutung. Die wiederholten Einheiten in beiden Sternpositionen des Briefs [14], die ungleichen Einheiten der weiteren Tabellen und die Klammergrenze vor der Beobachtungstabelle seiner zweiten Anmerkung bleiben erhalten. Abgesetzte kleine Druck- oder Bildspuren vor der ersten Vergleichungszeile, neben einzelnen Buchstaben und Zahlen sowie unter der letzten Beobachtungstabelle sind nicht sicher als zusätzliche Schriftzeichen bestimmt und werden nicht ergänzt.

Die Kometenzeichnung im Briefauszug [21] ist als editierbare Vektorzeichnung wiedergegeben: offener äußerer Umriss, kleiner Ring und siebzehn sichtbare Fleckenkörper, darunter ein verbundenes Paar. Diese Zählung beschreibt sichtbare Konturen, keine im Original erklärte Anzahl selbständiger Objekte. Lage, Verbindung und ungleiche Enden folgen den Vorlagen; moderne Strichformen und Abmessungen beanspruchen keine Identität mit dem historischen Druck. Der eine historische Absatz, die sechs Auslassungspunkte sowie die hervorgehobenen Wörter „sehr“, „rothgelb“ und „Tage“ bleiben erhalten.

In [23] stehen sieben Nachstellen unmittelbar hinter Sekundenzeichen ohne ein zusätzliches Komma; die gesonderte Angabe $25^{\mathrm s}{,}86$ behält ihr gedrucktes Komma. Die fünf, sechs, fünf und fünf Auslassungspunkte in [24]–[26], die geschweifte Klammer um [22] und die beiden historischen Anmerkungen bleiben erhalten. Brendels drei Absätze und seine Signatur sind historischer Herausgebertext. Das nur im Vergleichsdruck sichtbare Signaturpaar „XI\textsubscript{1}.“ und „36“ gehört nicht zum sichtbaren Text der Hauptvorlage. Abgesetzte Flecken beim Titel der Bemerkungen und zwischen Beobachtungszeilen sind nicht sicher als zusätzliche Schriftzeichen bestimmt.

Die Beobachtungen mit dem Reichenbachschen Kreise behalten beide siebentägigen Tabellen, alle eingeklammerten handschriftlichen Werte und die drei später genannten Beobachtungstage mit ihren beiden Mittelwerten bei. Fehlende Wiederholungen von Einheiten werden nicht ergänzt. Die beiden historischen Anmerkungen und der vollständige letzte Absatz zur Beobachtung ausserhalb der Culmination bleiben erhalten. Das Zeichen vor „Cephei“ zeigt in beiden vergrösserten Vorlagen eine kleine obere und eine grössere untere Schleife; es wird dreimal als Beta-Variante wiedergegeben. Die hierfür verwendete Schrift STIX Two Math beansprucht keine historische Typenidentität. Die hochgestellte Einheit der ersten Barometerangabe hat eine aufrechte, mit Serifen versehene l-artige Kontur; die Wiedergabe als aufrechtes l bleibt hinsichtlich der ursprünglichen Zeichenabsicht qualifiziert. Die drei Folgen mit sechs, sieben und sieben Punkten sind wörtlich gesetzt; die beiden zusätzlichen Satzpunkte nach „Beobachtungen“ bleiben gesondert erhalten. Abgesetzte Druckspuren erhalten keine ergänzte sprachliche Bedeutung. Die Zahlen werden nicht nachgerechnet.

{\raggedright
Der erste Kreismikrometerbrief behält die wörtlichen Ergänzungsklammern in „Kreismikr[ometer-]Beobacht[ungen]“ und „Mittelp[un]kts“, die drei Achsenangaben mit ihren Faktoren 2 und die vier unüberstrichenen Wurzeln bei. Die Quadrate stehen hinter den Sinusargumenten; wiederholte Buchstabenprodukte werden nicht zusammengezogen. Die Tafel enthält alle 86 Zeilen in vier gedruckten Spaltengruppen, mit den sechzehn freien logarithmischen Stellen, den sechs unbesetzten Schlusszellen der vierten Gruppe und dem negativen Unendlichkeitswert. Verkürzte Zahleneinträge werden nicht ergänzt oder nachgerechnet. Die Auslassungsfolge enthält fünfzehn Punkte; die fünf Begriffszeilen enthalten dreizehn, sechsundzwanzig, zweiundzwanzig, dreissig und einundzwanzig Punkte. Die beiden hochstehenden Schlusspunkte nach dem Verhältnis der Sinuswerte und nach Gleichung III haben keine Multiplikationsbedeutung. Die kleine abgesetzte Spur am zehnten Auslassungspunkt und vereinzelte Spuren der Vergleichsvorlage werden nicht als weitere Zeichen angesetzt.\par}

Die beiden weiteren Kreismikrometerbriefe enthalten die wörtlichen Ergänzungsklammern, die beiden fünfzehnteiligen Auslassungsfolgen und die sechs Punkte am Ende des Briefs vom 11. Februar 1808. Die erste Fussnote hat in der Hauptvorlage ein Komma unmittelbar nach „Corresp“ und keinen Punkt nach „1808“; die Vergleichsvorlage zeigt an der letzteren Stelle einen Punkt. Die dreizehn Beobachtungswerte mit ihren Gewichten bleiben mit elf Wiederholungszeichen, den beiden Sekundenzeichen über den Kommata und den freien Stellen der linken Gruppe erhalten. Die Formeln bewahren das Minus-plus-Zeichen, die Quadrate hinter den trigonometrischen Argumenten und die unüberstrichene Wurzel. Brendels vollständige Bemerkungen und seine Namenszeichnung sind historische Bestandteile. Die nur in der Vergleichsvorlage sichtbare Signatur „XI. 1. / 37“ unter Blatt 294 wird nicht in den Haupttext übertragen. Die kleinen abgesetzten Druck- und Abbildungsspuren werden nicht als zusätzliche Zeichen gedeutet.

Die Heliometerbriefe bewahren die Reihenfolge und Indizes der vier Bilder, die beiden unterschiedlichen Angaben von ein und zwei Drittel Grad sowie ein und einem halben Grad, die fünf einzelnen Messresultate und die Ausgangsstellung. Die beiden Sekundenzeichen stehen über den Kommata; weitere Einheiten werden nicht ergänzt. Die elf sichtbaren Punktfolgen enthalten insgesamt dreiundsechzig Punkte; nach der Angabe eines Fehlers von einer Sekunde stehen insgesamt sechs Punkte ohne zusätzlich eingesetzten Satzpunkt. In der Stangenfigur sind die sechs Buchstaben A bis F enthalten; unter B ist in der Hauptvorlage kein Strich erkennbar, während die Vergleichsvorlage dort einen durchgehenden Strich zeigt. Die übrigen unterbrochenen Striche der Hauptvorlage bleiben als solche wiedergegeben, ohne dass daraus eine Aussage über die ursprüngliche Zeichenabsicht folgt. Der Kreis enthält die drei Kreuzmarken C, D und E mit dem unterbrochenen Durchmesser. Die editierbaren Figuren bewahren diese Anordnung; ihre modernen Strichmasse und der umbrochene Text beanspruchen keine geometrische oder typographische Faksimileidentität. Die zusätzliche schwache Spur vor „Aber auch“ in der Vergleichsvorlage nach den fünf Auslassungspunkten wird nicht als Zeichen in den Haupttext übernommen.

Der erste Instrumentenbericht bewahrt die fünf bezeichneten Instrumente A bis E, die beiden mit I und II bezeichneten Einwürfe, die historische Fussnote über von Lindenaus Beobachtung und die vollständige Datierung und Unterschrift. Die beiden historischen Geldzeichen nach 2000 und 600 werden durch editierbare Linienzüge nach ihren sichtbaren Schleifen und Verbindungen dargestellt; eine ausgeschriebene Währungsbezeichnung wird nicht in den Text eingeführt. Ihre moderne Linienführung beansprucht keine historische Typenidentität. Die Angabe von dreieinhalb Fuss, alle Beträge, die Spanne 1300—1400 und die Bezeichnung „Thaler (Hamburgisch)“ bleiben unverändert. Das kleine Zeichen nach „Am zweckmässigsten ist es“ ist in der Hauptvorlage dreieckig und verkürzt; die Vergleichsvorlage zeigt einen absteigenden Kommastrich. Die Wiedergabe als Komma ist insoweit qualifiziert. Vereinzelte Flecken ausserhalb des Satzes werden nicht als zusätzliche Satzzeichen eingefügt. Das folgende P. M. vom 24. März 1816, der anschliessende Reisebericht vom 5. Junius 1816 und Brendels Bemerkungen sind vollständig enthalten.

Das P. M. vom 24. März 1816 bewahrt die drei nummerierten Instrumentenangaben mit ihren beiden geschweiften Gruppenklammern und den zugehörigen Ortsangaben. Die Formen „Unter dieser Umständen“ und „Künster“ sowie die verschiedenen Abkürzungen „Nr.“ und „No.“ bleiben als gedruckt stehen. Die kleine abgesetzte obere Spur nach „des“ auf Druckseite 304 fehlt in der Vergleichsvorlage und wird nicht als weiteres sprachliches Zeichen angesetzt. Die moderne Anordnung und die Schriftformen beanspruchen keine historische Typenidentität.

Der Reisebericht bewahrt die vier Instrumentenabschnitte, die beiden geschweiften Klammern der Eingangsliste und ihre fünfzehn einzeln gesetzten Punkte. Die astronomischen Pendeluhren stehen ausserhalb der Klammer der fixen Instrumente; die abschliessende Bestellung nennt unverändert I, II und IV. Die beiden historischen Fussnoten, sämtliche Beträge, die gemischte Zahl 7¼ sowie die Reiseangaben von 36 und 28 Tagen bleiben ohne Nachrechnung erhalten. In der zweiten Fussnote zeigt die Hauptvorlage „nothigen“ ohne erkennbare Umlautpunkte; das Vergleichsexemplar zeigt „nöthigen“. Die Hauptlesung bleibt stehen, ohne damit die ursprüngliche Druckabsicht festzulegen. Kleine abgesetzte Druckspuren werden nicht als zusätzliche sprachliche Zeichen ergänzt. Brendels abschliessende Bemerkungen und seine Namenszeichnung sind historischer Herausgebertext. Moderne Schrift, Klammern und Tabellenanordnung beanspruchen keine historische Typenidentität.

Die Tabelle zu den Sonnendurchmessern enthält sämtliche neunzehn Beobachtungszeilen, die leeren Datumsfelder und das gedruckte Mittel ohne Nachrechnung. Die hochgestellten Zeiteinheiten und die Sekundenzeichen über den Dezimalkommas bleiben ebenso erhalten wie die beiden Reihen von je sechs Auslassungspunkten, die geschweiften Klammern und die Ergänzungen in eckigen Klammern. Brendels drei Absätze und seine Namenszeichnung sind historischer Herausgebertext. Kleine abgesetzte Druckspuren werden nicht als zusätzliche Zeichen ergänzt; moderne Schrift und Tabellenanordnung beanspruchen keine historische Typenidentität.

Der Brief über den Repsoldschen Meridiankreis bewahrt die Klammerstellung „(jedes 2mal, weil) allemal die Libelle auch umgehängt wird)“, die ausgeschriebenen Beobachtungszahlen und die Formel für ihre Gewichtung. Die sieben Tabellenzeilen, die leeren Winkelstellen, sämtliche Vorzeichen und die drei Sekundenzeichen über den Dezimalkommas bleiben ohne Nachrechnung erhalten. Die sechs einleitenden und zwölf abschliessenden Auslassungspunkte sind einzeln gesetzt. Die eckigen Klammern der historischen Ergänzungen und der Fussnote sowie Brendels Bemerkungen und Namenszeichnung bleiben erhalten. Kleine abgesetzte Druckspuren erhalten keine zusätzliche sprachliche oder mathematische Bedeutung.

Die Abteilung über den Reichenbachschen Meridiankreis enthält die ersten einundzwanzig vollständigen gedruckten Briefauszüge bis Gauss an Olbers vom 28. Februar 1824. Die beiden vorausgehenden Briefe Bessels vom 5. Juni und 1. Juni 1820 stehen in dieser gedruckten Reihenfolge. Die folgende Korrespondenz ist noch nicht enthalten. Die historische Quellenangabe nennt die drei Briefausgaben mit ihren gedruckten Band-, Orts- und Jahresangaben. Das Quecksilberzeichen ist als bearbeitbares Schriftzeichen gesetzt. Der gedruckte Polhöhenwert bewahrt den Abstand nach dem Sekundenzeichen vor 79, ohne ein Dezimalkomma hinzuzufügen. Die acht übrigen Sekundenzeichen über Dezimalkommas, die Vorzeichen, sämtliche eckigen und geschweiften Klammern und die Auslassungsreihen bleiben erhalten; die letzte Reihe enthält sieben einzeln gesetzte Punkte nach dem Satzpunkt. Die Fussnoten einschliesslich des Hinweises auf Seite 342 und des vollständigen Bohnenberger-Titels gehören zum historischen Text. Abgesetzte Druckspuren werden nicht als zusätzliche Zeichen ergänzt.

Die Beobachtungstabellen des Briefes vom 12. Mai 1820 enthalten sämtliche dreissig Sternzeilen, die vier Zeilen mit je neun Beobachtungszahlen oder Strichen, die drei Perioden und die direkte und reflektierte Beobachtung vom 10. Mai. Leere Datums- und Einheitenstellen bleiben leer. Der einleitende Winkelwert enthält kein Dezimalkomma vor 87; der spätere Tabellenkopf enthält es. Die beiden Doppelpunkte nach 31,17, das Quadrat bei Gamma, die fünf zu diesen Briefen gehörenden Fussnoten, die sieben Reihen mit je sechs Auslassungspunkten und die abschliessende eckig geklammerte Liste von sechs Sternen sind erhalten. Der Fussnotenverweis neben den beiden Lambda-Draconis-Zeilen bleibt erhöht zwischen den Zeilen; daraus wird keine mathematische Bedeutung abgeleitet. Isolierte Druckspuren neben den Zahlen werden nicht als zusätzliche Zeichen ergänzt.

Der Brief vom 28. Juni 1820 enthält die sieben Sternspalten mit 95 Beobachtungszeilen, die sechs Vergleichsspalten mit 34 Zeilen, die vier Polswerte und die drei Sonnenbeobachtungen mit ihrem gedruckten Mittel. Die Sternspalten sind in zwei Gruppen von vier und drei, die Vergleichsspalten in zwei Gruppen von drei Spalten gesetzt; Zahlen und Reihenfolge bleiben erhalten. Fehlende Einheiten und Vergleichswerte sind nicht ergänzt. Die Klammer bei den Polswerten umfasst nur die Perioden II–IV. Vier historische Fussnoten, das Druckersignaturzeichen 41 mit erhöhtem Stern und die beiden Reihen mit je sechs Auslassungspunkten gehören zum enthaltenen Text. Kleine teilweise geschlossene Ziffernkonturen, insbesondere beim Fehlerwert 0,61 und den Ziffern 3 und 6, bleiben in ihrer Druckabsicht qualifiziert. Abgesetzte Spuren zwischen „ich“ und „den“ in der Sirius-Fussnote sowie neben den Tabellen werden nicht als zusätzliche sprachliche oder mathematische Zeichen gedeutet.

Die Briefe vom 10. Juli, 3. August und 17. August 1820 bewahren ihre sechs historischen Absätze, die beiden geschweiften Klammerpaare, sechs Reihen mit je sechs und eine Reihe mit drei Auslassungspunkten sowie die historische Fussnote. Deren Hauptvorlage zeigt „Gottingische“, das Vergleichsexemplar „Göttingische“; die Hauptlesung bleibt stehen, ohne damit die ursprüngliche Druckabsicht festzulegen. Die dreizehn Sternzeilen mit ihren Indizes und den beiden Richtungsangaben, die zwei Polbeobachtungen und beide gedruckten Mittel bleiben ohne Nachrechnung erhalten. Leere Einheiten und Bezeichnungen sind nicht ergänzt. Das Komma im letzten Polhöhenmittel ist in der vergrösserten Hauptvorlage sichtbar. Die Wörter „vollkommen“ und „nie“ bleiben gesperrt. Abgesetzte Flecken, darunter der Fleck im freien Tabellenraum des Vergleichsexemplars, werden nicht als zusätzliche Zeichen gedeutet. Moderne Schriften und Tabellenanordnung beanspruchen keine historische Typenidentität.

Der Brief vom 7. December 1820 bewahrt die sieben Perioden, die acht Sterne der fünften Periode, das dreizeilige Gewichtsbeispiel mit seinem Ergebnis, beide dreizeiligen Vergleichsspalten und sämtliche zweiundzwanzig Endresultate mit Datum, Gewicht und Vergleichswert. Die drei Striche anstelle von Vergleichswerten, alle Dittozeichen, die beiden verschiedenen Klammerstellungen bei Bessel und das gedruckte Mittel bleiben ohne Nachrechnung erhalten. Die Fussnote hat zwei Verweise. Die Schlussabsätze, die beiden zusätzlichen Bestimmungen und die sechs Reihen mit je sechs Auslassungspunkten gehören zum Text. Das Komma im ersten Polwert ist in der Hauptvorlage sichtbar, im Vergleichsexemplar nicht deutlich ausgeprägt. Ein runder abgesetzter Punkt rechts oben neben dem ersten c der Tabelle ist in der Hauptvorlage sichtbar, im Vergleichsexemplar nicht; eine gesonderte Prime oder sprachliche Zeichenfunktion ist daraus nicht sicher festzustellen. Die beiden c-Zeilen werden nicht nach früheren Sternbezeichnungen vereinheitlicht. Der runde Buchstabe vor dem Strich in der Ursa-major-Zeile ist durch ein aufrechtes o wiedergegeben; aus dieser Kontur wird keine sichere Unterscheidung zwischen lateinischem und griechischem Alphabet abgeleitet. Weitere abgesetzte Druckspuren werden nicht als zusätzliche Zeichen ergänzt.

Die folgenden fünf Briefauszüge vom Februar 1821 bis Januar 1824 bewahren die vollständige Refractionsformel mit dem Multiplikationskreuz, die gemischte Zahl mit einem halben Bogensekundenanteil, die vier geschweiften Klammerpaare, die historische Fussnote und den gesonderten Herausgeberhinweis zur Tabelle auf Seite 346. Zehn Auslassungsreihen enthalten je sechs Punkte; die letzte enthält vier. Die sechs historischen Absätze und die unterschiedlichen Schreibungen bleiben erhalten. Eine unregelmässige Spur an der schliessenden Klammer nach „nicht“ im Olbers-Brief wird nicht als zusätzlicher Satzpunkt gedeutet. Moderne Schrift und Reflow beanspruchen keine historische Typenidentität.

Die drei Briefe vom Februar 1824 behalten Gauss’ wechselnde Beurteilungen der Polhöhe, die drei positiven Unterschiede der Circumpolarsterne, sämtliche neunzehn Sternwerte und das gedruckte Mittel bei. Die Zahl mit dem halben Bogensekundenanteil, die verschiedenen Bezeichnungen $\alpha^2$ und $\alpha'$, das ausdrücklich mit einem Prime versehene $c'$, die Dittozeichen, die leeren Tabellenstellen, die beiden Fehlerangaben und die vier historischen Fussnoten bleiben erhalten. Die Auslassungsreihe nach „wenden.“ enthält drei Punkte, die nach „Nothwendig“ fünf. Eine einzelne tiefe Druckspur vor „sein“ nach der zweiten Fehlerangabe auf Blatt 342 ist in der Vergleichsausgabe nicht vorhanden und wird nicht als zusätzliches Satzzeichen gedeutet. Ebenso erhalten abgesetzte Spuren neben dem Text und über einem Sternnamen keine zusätzliche sprachliche Bedeutung. Moderne Schrift und Reflow beanspruchen keine historische Typenidentität.

Hinzugekommen sind am 9. Dezember 2026 das Digitalisatblatt 4 (der allgemeine Titel mit dem Bildnis, dieses als Bild aus dem Digitalisat in voller Auflösung) und die Blätter 343 bis 406 und 410 bis 524 (die Blätter 407 bis 409 sind leer): die übrigen Briefauszüge zum Reichenbachschen Meridiankreise vom März 1824 bis 1828 mit dem Nachlass [I] und [II] und Brendels Bemerkungen; Verschiedenes zur sphärischen und praktischen Astronomie, [1] bis [12], und die Anzeige von J.~C.~E.~Schmidts \textit{Theorie der astronomischen Strahlenbrechung} aus den Göttingischen gelehrten Anzeigen vom 17. März 1828; die Bewegung des Sonnensystems mit der Hauptpreisfrage der Göttinger Sozietät, dem Briefwechsel, den Veröffentlichungen, Zeichnungen und Tabellen aus dem Nachlass und den Bemerkungen des Bearbeiters O.~Birck; die Berichtigungen und Ergänzungen zum Bande, die Bemerkungen von M.~Brendel und L.~Schlesinger zur ersten Abteilung des elften Bandes, das Inhaltsverzeichnis und die Verlagsanzeige. Diese Blätter wurden von Claude Opus 5.5 (Anthropic) mit der Einstellung effort high, über die Message Batches API, mit einer Anfrage je Digitalisatblatt, am 8. Dezember 2026 transkribiert; zusammengesetzt, gesetzt und an einzelnen Blättern am Digitalisat geprüft (CHECKED\_PAGES.tsv) wurden sie von Claude Opus 5.5 mit der Einstellung effort max am 9. Dezember 2026. Unsichere Lesungen dieser Blätter sind im Quelltext mit dem Befehl \texttt{\textbackslash SourceUncertain} ausgezeichnet; der Satz zeigt die wahrscheinlichere Lesung, und jede solche Stelle steht mit den anderen Lesungen, die das Digitalisat zulässt, in DOUBTS.tsv neben dieser Datei. Historische Schreibweise, Zahlen und offensichtliche Druckfehler der Vorlage sind auch hier beibehalten.

%% file: gauss_werke_11_1_english.tex
\selectlanguage{english}
\setlength{\parindent}{1.2em}
\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\pagestyle{fancy}\fancyhf{}\fancyfoot[C]{\thepage}
\GaussNewcommand{\headrulewidth}{0pt}\raggedbottom
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}\label{\EdPrefix native-#1}}
\GaussNewcommand{\NoSourceHead}{\fancyhead{}\fancyfoot[L]{}\fancyfoot[R]{}}
\GaussNewcommand{\HistoricalHead}[3]{\NoSourceHead\fancyhead[#2]{\small #1}\fancyhead[C]{\fontsize{7.5}{9}\selectfont #3}}
\GaussNewcommand{\HistoricalFoot}[2]{\fancyfoot[L]{\small #1}\fancyfoot[R]{\small #2}}

\providecommand{\SourceUncertain}[2]{#1}
\providecommand{\AstroFont}{}
\providecommand{\GreekFont}{}
\providecommand{\CyrFont}{}
\providecommand{\SignSerif}{}
\GaussNewcommand{\AstroSign}[1]{\ensuremath{\mathord{\text{\GaussSignCode{#1}}}}}
\providecommand{\Sun}{\AstroSign{2609}}\providecommand{\SunSign}{\AstroSign{2609}}\providecommand{\SignSun}{\AstroSign{2609}}
\providecommand{\Sunsign}{\AstroSign{2609}}\providecommand{\AstroSun}{\AstroSign{2609}}
\providecommand{\MoonSign}{\AstroSign{263E}}\providecommand{\Moon}{\AstroSign{263E}}\providecommand{\SignMoon}{\AstroSign{263E}}
\providecommand{\AstroMoon}{\AstroSign{263E}}
\providecommand{\SignEarth}{\AstroSign{2641}}\providecommand{\AstroEarth}{\AstroSign{2641}}
\providecommand{\Mercury}{\AstroSign{263F}}\providecommand{\PlanetMercury}{\AstroSign{263F}}
\providecommand{\Venus}{\AstroSign{2640}}\providecommand{\PlanetVenus}{\AstroSign{2640}}
\providecommand{\Mars}{\AstroSign{2642}}\providecommand{\PlanetMars}{\AstroSign{2642}}\providecommand{\mars}{\AstroSign{2642}}
\providecommand{\Jupiter}{\AstroSign{2643}}\providecommand{\PlanetJupiter}{\AstroSign{2643}}\providecommand{\jupiter}{\AstroSign{2643}}
\providecommand{\Saturn}{\AstroSign{2644}}\providecommand{\PlanetSaturn}{\AstroSign{2644}}\providecommand{\Saturnsign}{\AstroSign{2644}}
\providecommand{\Uranus}{\AstroSign{2645}}
\providecommand{\Ceres}{\AstroSign{26B3}}\providecommand{\Pallas}{\AstroSign{26B4}}\providecommand{\PallasSign}{\AstroSign{26B4}}
\providecommand{\PlanetPallas}{\AstroSign{26B4}}\providecommand{\Juno}{\AstroSign{26B5}}\providecommand{\Vesta}{\AstroSign{26B6}}
\providecommand{\AscNode}{\AstroSign{260A}}\providecommand{\AscendingNode}{\AstroSign{260A}}\providecommand{\Node}{\AstroSign{260A}}
\providecommand{\Knoten}{\AstroSign{260A}}\providecommand{\DescNode}{\AstroSign{260B}}
\providecommand{\Conjunction}{\AstroSign{260C}}\providecommand{\Opposition}{\AstroSign{260D}}
\providecommand{\VernalEquinox}{\AstroSign{2648}}
\providecommand{\PointingHand}{\AstroSign{261B}}
\providecommand{\Thaler}{{\GaussResponse}}
\providecommand{\Reichsthaler}{\raisebox{.3ex}{\scriptsize.}\kern-.05em\textit{\textflorin{}}}
\providecommand{\ThalerSign}{\raisebox{.3ex}{\scriptsize.}\kern-.05em\textit{\textflorin{}}}
\providecommand{\UprightNeq}{\mathrel{\ooalign{$=$\cr\hidewidth$\vert$\hidewidth\cr}}}
\providecommand{\varbeta}{\text{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}}
\providecommand{\GreekText}[1]{{\GreekFont #1}}
\providecommand{\CyrText}[1]{{\CyrFont #1}}
\providecommand{\cyrillicfont}{\CyrFont}
\providecommand{\TextFraktur}[1]{\textfrak{#1}}
\providecommand{\SourcePlate}[2]{\begin{center}\includegraphics[width=\linewidth]{#1}\end{center}}

\providecommand{\OtherRightsOmittedText}[1]{[\textit{A passage by #1 is left out of this deposit: its rights belong to its author or
  heirs. It is in our edition on GitHub.}]}
\ifcsname OtherRights\endcsname\expandafter\RenewEnviron\else\expandafter\NewEnviron\fi{OtherRights}[1]{%
  \ifOmitOtherRights\par\noindent\OtherRightsOmittedText{#1}\par
  \else\par\BODY\par\fi}
\providecommand{\OtherRightsInput}[2]{\ifOmitOtherRights\clearpage\par\noindent\OtherRightsOmittedText{#1}\par\else\input{#2}\fi}
\GaussNewcommand{\SourceScope}{2--4, 6, 8--200, 202, 204--224, 226--262, 264, 266--406, 410--524}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}
\OmitOtherRightstrue


\clearpage\begingroup\NoSourceHead\SourceLeaf{2}
\begin{center}
\vspace*{.65in}
{\Large CARL FRIEDRICH GAUSS}\\[.4in]
{\Huge WORKS}\\[.5in]
{\large ELEVENTH VOLUME, FIRST PART}\\[.55in]
{\small PUBLISHED}\\[.3in]
{\small BY THE}\\[.3in]
SOCIETY OF SCIENCES\\[.3in]
{\small AT}\\[.3in]
{\Large\textls[120]{GÖTTINGEN}}
\vfill
ON COMMISSION WITH JULIUS SPRINGER IN BERLIN\\[.15in]
1927.
\end{center}
\clearpage\SourceLeaf{3}\NoSourceHead
\begin{center}
\vspace*{2.3in}
{\Large CARL FRIEDRICH GAUSS WORKS}\\[.5in]
{\large VOLUME XI\,{\normalsize 1}.}
\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{4}\NoSourceHead
\begin{center}
{\Huge CARL FRIEDRICH GAUSS}\\[.45in]
{\fontsize{40}{46}\selectfont\bfseries WORKS}\\[.6in]
{\large \textls[100]{ELEVENTH VOLUME, FIRST PART.}}\\[.6in]
\includegraphics[width=2.1in]{orig_XI1_s0004_portrait.png}\\[.7in]
{\footnotesize PUBLISHED}\\[.12in]
{\scriptsize BY THE}\\[.12in]
{\large SOCIETY OF SCIENCES}\\[.12in]
{\scriptsize AT}\\[.12in]
{\Large \textls[400]{GÖTTINGEN.}}\\[.15in]
{\large ON COMMISSION WITH JULIUS SPRINGER IN BERLIN.}\\[.15in]
{\large 1927.}
\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\pdfbookmark[0]{PHYSICS. SUPPLEMENTS TO VOLUME V.}{en-div-6-0}\hypertarget{en-div-6-0}{}\zlabel{en-div-6-0}\SourceLeaf{6}
\begin{center}
\vspace*{2.5in}
{\Large PHYSICS.}\\[.45in]
{\large SUPPLEMENTS TO VOLUME V.}
\end{center}
\HistoricalFoot{XI.}{1}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\pdfbookmark[0]{[MECHANICS, MEASURE AND MEASUREMENT.]}{en-div-8-0}\hypertarget{en-div-8-0}{}\zlabel{en-div-8-0}\SourceLeaf{8}
\begin{center}
{\Large [MECHANICS, MEASURE AND MEASUREMENT.]}\\[1.3em]
{\large [OFFICIAL REPORTS.]}\\[1.3em]
[I.]\\[.7em]
REPORT ON THE REALIZATION OF THE HANOVERIAN\\
STANDARD FEET.
\end{center}
\noindent\hspace*{\parindent}Since a single foot is much too short a length to be suitable as a
standard measure, I preferred to realize the length of two feet,
and in this the fact that this length is, by legal
provision, to be equal to exactly 23 English inches also afforded no
inconsiderable assistance.

The English measure was given by a yard that \textsc{Dollond} in London
make in 1828 of hammered brass, with 6 additional inches,
thus measuring \(3\frac{1}{2}\) English feet in all. Before delivery this
measuring bar had been compared by Captain \textsc{Kater} with the English standard yard,
which, as is well known, has since been destroyed in the fire at the English Parliament building,
but of which several copies compared with the greatest precision
still exist. That comparison, however, applied
only to the full length of the yard on \textsc{Dollond}'s measuring bar, i.e. to
the section between the 0 mark and the 36-inch mark, which section
was found to be \(\frac{27}{100{,}000}\) of an English inch shorter than the standard yard.
In such hundred-thousandths of an English inch I shall
also express all the figures given in the present report.
\HistoricalFoot{}{1\textsuperscript{*}}

\clearpage\SourceLeaf{9}\HistoricalHead{4}{L}{PHYSICS, OFFICIAL REPORTS.}
With regard to the aforementioned difference of 27 parts, it will be
necessary to add a further explanation here. It amounts to about the thickness
of a fine spider thread and at the same time indicates approximately the degree of
accuracy with which a skilled craftsman can use a dividing engine to copy a
given measure, whereas the subsequent \textls[120]{test}, or,
what is the same thing, the comparison of two already completed measures by means
of a good comparator, is indeed capable of considerably greater precision,
without, however, ever being able to guarantee \textls[120]{a single part}.
In the \textls[120]{former} operation (the mechanical work), on the other hand, the
craftsman can attain greater precision only by not tiring of
repeatedly grinding away the end marks not yet found sufficiently accurate
and replacing them with fresh attempts until at last an attempt
succeeds satisfactorily; but the great expenditure of time
required by the tests themselves on each occasion must naturally set a limit
to this, especially since for ordinary purposes such
small differences are to count for nothing, whereas for the most exacting
requirements exact \textls[120]{knowledge of the magnitude} of the remaining
difference is just as good as absolutely perfect equality.

If, then, the individual inches into which \textsc{Dollond}'s yard is divided
were perfectly equal to one another, nothing more would have been necessary to realize the exact
Hanoverian double foot than to make it
\(17\frac{1}{4}\) parts longer than the length of 23 such inch divisions,
and I myself would then have had only to supervise the aforementioned
tests by means of the comparator. But since such perfect
equality was a wholly inadmissible assumption, I first had
to undertake the lengthy task of ascertaining the existing inequalities
in the individual inches with the greatest possible precision; the
principal results of this work I give here.

1. The distance between the 0 mark and the 4-inch mark was found
to be 25,5 parts shorter, while the distance between the 32-inch mark
and the end mark, or the 36-inch mark, was found to be 13,6 parts longer
than the ninth part of the whole yard from 0 to 36 inches.

2. The distance between the 0 mark and the 9-inch mark was found
to be 19,1 parts shorter, while the distance between the 27-inch mark
\clearpage\SourceLeaf{10}\HistoricalHead{5}{R}{ON THE HANOVERIAN STANDARD FEET.}
\noindent and the end mark was 11,5 parts longer than the fourth part of the whole
yard.

It follows from this that

1. the distance between the 4-inch mark and the 27-inch mark, by
14 parts,

2. the distance between the 9-inch mark and the 32-inch mark, by
5,5 parts, is longer than \(\frac{23}{36}\) of the whole yard, or than 23 inches of it
would be if all 36 were perfectly equal.

The true Hanoverian double foot must therefore be made 3,25 parts
longer than the first distance (from 4\textsuperscript{z}—27\textsuperscript{z}) or 11,75
parts longer than the second distance (from 9\textsuperscript{z}—32\textsuperscript{z}).

These two methods, between which one could choose, or both of which one could use
together in the tests, are the simplest of all
the combinations that could otherwise have been made.

The instrument maker \textsc{Meyerstein} then undertook the manufacture of the standard measuring bars,
at first from cast brass; these, however, had to be
discarded after all, since it turned out that their surfaces did not permit work as
fine as was required here. Others were therefore
made of hammered brass and, since such brass is not available in the thickness
needed for a measuring bar, had to be fitted into thicker pieces of cast
brass provided with a groove; this construction, which
can be understood more clearly by inspection than from a description,
is, moreover, exactly the same in \textsc{Dollond}'s yard, and therefore also
had the advantage that the expansion due to heat in all three
measuring bars could be regarded as proportionately equal, provided
one took proper care to keep them always at the same
temperature throughout all the operations. Without paying the closest attention to this circumstance,
consistent results in these delicate operations
would have been quite out of the question.

The instrument maker \textsc{Meyerstein} now endeavored to meet the above conditions in
setting the end marks as accurately as mechanical
craftsmanship permits, and after several attempts still found not quite satisfactory,
on each measuring bar one at last succeeded with such accuracy that I thought I ought to
stop there. Subsequently and definitively, for each of the two
\clearpage\SourceLeaf{11}\HistoricalHead{6}{L}{PHYSICS, OFFICIAL REPORTS.}
\noindent measuring bars, the tests based on 40—50 comparisons showed that
the one intended for dispatch to Hannover and therefore marked \textls[120]{beforehand}
as No. I, by 5 parts, and the other, intended for deposit with the
Society and marked in advance as No. II, by \(2\frac{1}{2}\) parts,
turned out too long, differences that, in view of what has been noted
above, may be regarded as altogether negligible. Had the numbering
not already been engraved in advance, then, since by chance the second
turned out a little more accurate, I would have exchanged their destinations. I know
of no instance, moreover, in which a craftsman in similar work
has attained a closer or even an equally close
agreement.

Finally, it should also be noted that the bisections and the
subdivision of the first foot into single inches received just as much care
from the instrument maker \textsc{Meyerstein},

and that for the Hanoverian standard measure just as for the
English one the temperature of \(62^{0}\) \textsc{Fahrenheit} or \(13\frac{1}{3}^{0}\) \textsc{Reaumur} is to be regarded as the
standard temperature, i.e., that by the Hanoverian foot
is meant half the length that the physical measuring bar
realizes at that temperature.

\medskip\noindent\hspace*{\parindent}Göttingen 27. January 1841.\hfill /: sgd. :/\quad C. F. \textsc{Gauss}.

\bigskip\noindent\hfill\begin{minipage}{.66\linewidth}
\small\setlength{\parindent}{1.2em}
\indent The agreement of this copy with the original
is hereby certified.

Hannover, 13. April 1841.

\begin{center}sgd. \textsc{Bening}, chancery councilor.\end{center}
\end{minipage}
\vspace{2em}
\begin{center}\rule{1.25in}{.3pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\SourceLeaf{12}
\begin{center}
[II.]\\[.7em]
REPORT ON THE WAY IN WHICH THE HANOVERIAN STANDARD-\\
POUNDS ARE REALIZED.\\[1em]
\textbf{General preliminary remarks.}
\end{center}
\noindent\hspace*{\parindent}Two weights are to be considered equal only insofar as they
contain equal quantities of ponderable mass; if it were feasible to carry out weighings
in a vacuum, then two equal weights would hold one another
in equilibrium on the balance. In
weighing in air, where, as is well known, every body loses as much weight
as the air it displaces weighs, this loss of weight would have no effect on the equilibrium
if each of the two weights lost the same amount.
But since this loss of weight depends on the volume that each
body occupies, and hence, for equal masses, on the specific
gravity, bodies that are in fact equal but differ in specific gravity \textls[120]{appear}
unequal on the balance; and conversely, equilibrium
on the balance does not by itself imply equality of the weights, or
rather, it implies inequality of the weights if one knows
that they are of different specific gravities. It is clear from this that
all comparisons by weighing in which high precision is required first
need a \textls[120]{reduction} to a vacuum, for which knowledge of the
specific gravities of the bodies weighed is the first requirement; also,
wherever any accuracy is called for, the air density prevailing at the time
must, on the basis of the barometer and thermometer readings, be duly taken
into account.

For the needs of ordinary commerce these differences are indeed
\clearpage\SourceLeaf{13}\HistoricalHead{8}{L}{PHYSICS, OFFICIAL REPORTS.}
\noindent to be regarded as quite negligible; but for more refined scientific
purposes, or for the realization of standard weights, there can be no question of ignoring
these differences: they must be taken into account as precisely as the
available means permit. Two pounds exactly equal in
mass, one of platinum, the other of brass,
must appear unequal on the balance in air, the former being
40—45 milligrams heavier than the latter; conversely, a platinum pound
that holds a brass pound exactly in equilibrium on the balance
is in fact 40—45 milligrams lighter; indeed, it is clear that
the same platinum pound that in air of a certain density appeared equal to the
brass pound will appear unequal to it if the
weighing takes place in air of a different density. The balance by
itself, without reduction to a vacuum, thus gives, when the bodies weighed
are of unequal specific gravities, unequal results,
some at a higher location, others at a lower one, etc., and
that reduction to a vacuum is therefore generally regarded, where precision
is called for, as a condition that goes without saying.
But of course this applies not only in the case of weights made of
different metals, but also, although to a lesser degree, in the case of
those made of the same metal, or rather of metals of the same name.
Brass, for example, varies so much in specific gravity that two
brass pounds of equal weight may appear to differ by 5 milligrams
on the balance. In the case of brass this is all the less surprising,
since it is a mixture of two metals; but experience shows something similar
with platinum weights as well, presumably only as a result of unequal
chemical purity.

If, therefore, for an accurate copy of a given weight
with respect to its true mass, or for an accurate comparison
of two weights with each other, reduction of the weighings made
to a vacuum by calculation is necessary, it is clear that
an accurate knowledge of the specific gravity is indispensable for this;
to obtain this knowledge, weighing in distilled water is the
only means, and only under conditions that rarely occur can it be
partly replaced by another procedure.

\clearpage\SourceLeaf{14}\HistoricalHead{9}{R}{ON THE HANOVERIAN STANDARD POUNDS.}
Now it must not be passed over in silence here that in this respect
both the French commission, which regulated the French system of weights, and the Prussian,
which regulated the Prussian system, are open to the reproach
that they neglected, in the case of the weights deposited as the legal
standard units, to determine the specific gravity beforehand, directly
and precisely. Afterward this is no longer permissible because of the
concern that these prototype weights might undergo a permanent, albeit
slight, change through weighing in water: one should have done this \textls[120]{beforehand},
before they had been fully adjusted and legal status had been conferred
on them. It may be regarded as an excuse that at
the time when the French system of measures and weights was regulated
one did not yet make quite such high demands as at present; that the
balances used in Paris and Berlin could hardly give readings to the milligram
with \textls[120]{reliability}, and that one was content with the view that
platinum was platinum, and brass was brass. From that circumstance, however,
there now arise special difficulties for anyone who wishes to do full
justice to the present state of the means available, difficulties
of which I myself became fully aware only in the course of the work,
while I succeeded in bringing the
\textsc{Repsold} balance used in the work, already excellent in itself, by means of special improvements and a special
method of handling it, to a degree of perfection at which even small
fractions of a milligram can still be determined with reliability.

In the following report on the realization of the Hanoverian
standard pounds I have, for brevity and to avoid confusion,
designated the various weights mentioned in it by letters,
which I set out here in a single list.
\begin{list}{}{\setlength{\leftmargin}{2.4em}\setlength{\labelwidth}{1.6em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[A.] the French legal standard kilogram of platinum, which since
22. Junius 1799 has been kept in the National Archives under four locks
and is made accessible only in quite extraordinary cases.
All other kilograms are derived from it as copies, or copies
of copies, or through still more intermediate stages no longer traceable at all;
the Prussian pound likewise derives from it indirectly.
\item[B.] a kilogram of platinum made by \textsc{Gambey}, in the possession of Conference Councillor
\textsc{Schumacher} in Altona. This is, as will be mentioned further below,
\HistoricalFoot{XI.}{2}
\clearpage\SourceLeaf{15}\HistoricalHead{10}{L}{PHYSICS, OFFICIAL REPORTS.}
\noindent the most reliable copy that exists anywhere
in the world.
\item[C.] a kilogram of brass (in two half-kilogram pieces), which
I had made by \textsc{Repsold} in Hamburg on the model of B.
\item[D.] the Prussian prototype pound, which, if I am not mistaken, is kept at the Ministry
of Commerce and Finance.
\item[E.] a copy of D, which I had made in 1836 through Senior Mining Councillor \textsc{Schaffrinsky}
in Berlin.
\item[F.] a Prussian-Hanoverian pound by \textsc{Repsold} in the possession of Conference Councillor
\textsc{Schumacher}.
\item[G.] and H. the two standard pounds made by \textsc{Meyerstein},
namely H, the one now being sent to Hannover, and G, the
other, which is to remain in Göttingen and, in accordance with an earlier
decision, be deposited with the Society of Sciences.
\end{list}
\HistoricalHead{10}{L}{PHYSICS, OFFICIAL REPORTS.}
\noindent\hspace*{\parindent}The weights D—H are all made of brass and gilded.

These weights are designated by the same letters in the accounts of expenses,
insofar as they occur in them.
\begin{center}\rule{1.35in}{.35pt}\end{center}
\noindent\hspace*{\parindent}The Prussian prototype pound D was, according to \textsc{Eytelwein}'s detailed
report given in the Memoirs of the Berlin Academy of Sciences for 1825,
\ made in an effort, as far as the available
means permitted, to realize exactly 467711 milligrams, i.e. millionths of the French
unit of weight. For this purpose two
kilograms, one of platinum, the other of brass, were used, between
which (after reduction of the weighings to a vacuum) a difference
of one milligram was found; the author of the report himself states that the
comparisons made in Paris between those two copies and the
original may not have had the precision needed to guarantee a single milligram.
That value of 467711 milligrams for the whole, or of
\(238855\frac{1}{2}\) milligrams for half the Prussian pound (the Cologne coinage mark)
is to be regarded as official.
\par\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{16}\HistoricalHead{11}{R}{ON THE HANOVERIAN STANDARD POUNDS.}
I thus had a choice of two routes for realizing the Hanoverian standard pound:
either to make it as nearly equal in mass as possible to the Prussian prototype pound
D, or to realize as nearly as possible
467711 millionths of the fundamental unit A.

To begin by trying the \textls[120]{first} route, I arranged through Senior Mining Councillor
\textsc{Schaffrinsky} in Berlin to have the pound E made, which, before
dispatch, in repeated weighings by him and Professor \textsc{Encke}
on 21. and 23. March 1836,
[was] compared with the Prussian prototype pound D; the result was that on average E appeared on the balance
to be half a milligram heavier than D. Although the records communicated to me in full
also included the barometer and thermometer readings during
the weighings, the more essential data were still lacking
for reduction to vacuum, namely the specific
gravities of D and E. The latter, of course, I could determine myself by weighing
in water as soon as I had the necessary means at my disposal,
and this was indeed done repeatedly later.
But as regards the Prussian prototype pound D, only now did I learn for certain
that its specific gravity had not been determined by experiment at all,
and thus, strictly speaking, that it is \textls[120]{unknown}. It follows that
under these circumstances it is impossible to make a copy of D
without leaving some uncertainty as to equality in true mass,
which may amount to as much as 5 milligrams. Consequently I had either
to forgo greater precision or to go back by the second route to the
original source.

Now in the case of the French kilogram A, as has already been noted above,
the same original uncertainty about the specific gravity does indeed arise; but
this difficulty has been remedied by Conference Councillor \textsc{Schumacher}, who, more than
any other scholar, has devoted himself to the most precise comparison of the various
standard weights, through a valuable piece of work.
In Paris, to which two journeys were undertaken for this purpose,
his own kilogram B was compared with the original kilogram
with the greatest care, and this not only as to weight on the balance but
also as to volume\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{*}) The applicability of this procedure rests on the fact that the kilograms A and B are very nearly perfect cylinders, and ceases entirely for weights that, like the Prussian prototype pound D, do not have so simple a shape.}\endgroup\ by means of an ingenious apparatus specially
\HistoricalFoot{}{2\textsuperscript{*}}
\clearpage\SourceLeaf{17}\HistoricalHead{12}{L}{PHYSICS, OFFICIAL REPORTS.}
\noindent made for the purpose. Through this work described in part in \textsc{Schumacher}'s Jahrbuch
für 1836\ both the previously unknown
specific gravity of the French standard kilogram A and the
ratio of \textsc{Schumacher}'s kilogram B to it have now been determined with the greatest precision.

I arranged through \textsc{Repsold} in Hamburg to have two brass half-kilogram weights C
made, which Conference Councillor \textsc{Schumacher} was kind enough, before
dispatch, to compare by a large number of weighings with his kilogram
B, and to communicate the records of that comparison to me in full.

It is easy to see that, when the second route is chosen, the
problem to be solved, namely]

to adjust a weight so that in true mass it is
\(\frac{467711}{1000000}\) of another given weight, is much more difficult and time-consuming
than the one in which all that matters is to make one weight equal
to another. In the first problem the greatest expenditure of time is required by the
preparations, insofar as one must first form for oneself an entire set of auxiliary weights
and determine them all, from the largest down to the smallest,
with a much greater degree of precision than is necessary on any
other occasion.

My work toward that end, which had occupied me during the
fall of 1836, I had to break off before I had reached definitive
results, in order first to devote all my time to the
work relating to the realization of the measures of capacity,
and likewise to the realization of the apothecaries' and jewelers' weights.
These circumstances, much other work afterward, and finally also the consideration
that it was appropriate to leave the making of the standard weights
until the very end, so as also to be able to use all the experience gained in the meantime
— this was the reason why that work could not be resumed until the summer of
1839. But then there soon emerged
\clearpage\SourceLeaf{18}\HistoricalHead{13}{R}{ON THE HANOVERIAN STANDARD POUNDS.}
\noindent the result, as unexpected as it was unwelcome, that the half-kilogram weights
C (though always kept under lock and key with the greatest care and
showing no change at all in outward appearance) had undergone
\textls[120]{changes} in mass in the \(2\frac{1}{2}\) years, which might indeed in any other
practical respect be regarded as insignificant, but which defeated the
delicate purpose at issue here in that they compelled me
to discard the work of the fall of 1836 altogether. The cause of that phenomenon
can, moreover, be sought only in the fact that those
half-kilogram weights C are not gilded; but for this very reason I could
now no longer rely on the complete stability of the set of auxiliary weights
that I had formed in 1836, either, since these auxiliary weights too
were of brass and ungilded, and so I was compelled
first to form a new auxiliary set for myself.

It now remains only for me
to report how, through the work carried out during August-November 1839, I
definitively realized the Hanoverian standard pounds. The kilogram C, under
the circumstances mentioned, would first have had to be compared again
with the kilogram B in order to serve as an intermediary; instead, I preferred
now to use the pound F as an intermediary. For Conference Councillor
\textsc{Schumacher} the work was much the same whether he was to compare C again with
B or determine F in fractions of C, since he possesses
a set of auxiliary weights that he himself formed with the greatest care,
which is made of platinum and therefore guarantees the greatest possible stability.
I myself, however, thereby gained the advantage of
having to use the newly formed set of brass auxiliary weights, as just mentioned,
only for my weighings in
distilled water.

First, then, by repeated weighings in distilled
water, the specific gravity of the various weights to be compared here
was determined and found to be
\begin{center}
\begin{tabular}{@{}rlcl@{}}
for & E & .\quad.\quad. & 8,401109\\
    & F & .\quad.\quad. & 8,074584\\
    & G & .\quad.\quad. & 8,085009\\
    & H & .\quad.\quad. & 8,057088.
\end{tabular}
\end{center}

\clearpage\SourceLeaf{19}\HistoricalHead{14}{L}{PHYSICS, OFFICIAL REPORTS.}
Next these four pound weights were compared with one another by a very large number
of weighings, and F was then sent to Altona,
where Conference Councillor \textsc{Schumacher} determined its mass in parts of the kilogram
B with the greatest precision, likewise by numerous weighings.
But to remove all doubt as to whether transport might alter the mass
of F in any way, the dispatch was repeated several times,
and new weighings, just as numerous, were made both in Göttingen and
in Altona; in this way the pound F made the journey between
the two places six times and was compared at three different periods in
Göttingen with E, G and H, and just as often in Altona with B.

The result of 158 weighings in Göttingen was as follows (in a vacuum):
\[
\left.\begin{array}{@{}lrl l@{}}
\text{E}&0{,}025&\text{milligrams}&\text{lighter}\\
\text{G}&1{,}483&\text{»}&\text{lighter}\\
\text{H}&2{,}989&\text{»}&\text{heavier}
\end{array}\right\}\ \text{than F.}
\]
\noindent By contrast, the result of the weighings in Altona, after all reductions,
was that the true weight of F amounts to 467706,310 millionths of the French prototype kilogram
A. The true weights of E, G, H are consequently
\begin{center}
\begin{tabular}{@{}lrlr@{}}
E & 467706,285 & milligrams & ,\\
G & 467704,827 & » & ,\\
H & 467709,299 & » & .
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}By inserting small, carefully adjusted pieces of wire weighing respectively
6,173 and 1,701 milligrams, G and H were finally brought to the legal
mass of 467711 milligrams, and thus standardized as precisely
as the art permits today. It is of course assumed that
the heads will not be unscrewed again in the future. To give a concrete
idea of the smallness of the final correction made to the
pound H sent to Hannover, I have enclosed with my report
a small piece of wire of the same size and thus weighing 1,701 [milligrams]

It will not be without interest to state here also what
can be said about the relation of the Hanoverian standard pounds corrected as described
to the Prussian prototype pound D. The pound E is indeed,
in terms of its true mass, 4,715 milligrams lighter than G or H
(after the correction by means of the pieces of wire): but owing to its considerably
greater specific gravity given above, it loses, when weighed in
\clearpage\SourceLeaf{20}\HistoricalHead{15}{R}{ON THE HANOVERIAN STANDARD POUNDS.}
\noindent air, less than they do, and specifically, on the average of all the
weighings made, E loses 4,027 milligrams less than G and 4,397 milligrams
less than H; or in other words, under average conditions of the
atmosphere, E \textls[120]{appears} on the balance 0,688 milligrams lighter than
G and 0,318 milligrams lighter than H. Now since E appeared 0,5 milligrams
heavier on the balance than D, one may, insofar as
one can rely on the weighing made in Berlin and assume the absolute invariability
of E for nearly 5 years, conclude that on the balance
G would appear about 1,2 and H about 0,8 milligrams heavier
than the Berlin prototype pound D. Thus in this respect too the agreement is
as close as could be wished or expected.

\medskip
\noindent\hspace*{\parindent}Göttingen 27. January 1841.\hfill /: signed :/\quad C. F. \textsc{Gauss}.
\par\bigskip
\begin{flushright}\begin{minipage}{.66\textwidth}\small
\setlength{\parindent}{1.2em}
The agreement of this copy with the original is hereby certified.

\medskip Hannover, 13. April 1841.
\begin{center}signed \textsc{Bening}, chancery councillor.\end{center}
\end{minipage}\end{flushright}
\bigskip
\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}
\begin{center}\rule{1.35in}{.35pt}\end{center}
\par\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\SourceLeaf{21}
\begin{center}
{\Large\textls[150]{CORRESPONDENCE.}}\\[1.5em]
[A.]\\[.8em]
[PRINCIPLES OF MECHANICS.]\\[1.2em]
[1.]\\[.7em]
\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 27. January 1834.
\end{center}
\noindent .\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.
\par\noindent\hspace*{\parindent}My view has always been:
\begin{list}{}{\setlength{\leftmargin}{1.5em}\setlength{\labelwidth}{1.2em}\setlength{\labelsep}{.3em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[1)] That starting from \textsc{d’Alembert}'s fundamental principle makes all obscurity
disappear completely.
\item[2)] That without this fundamental principle sufficient clarity cannot be
obtained at all.
\end{list}
\noindent The fundamental principle itself, however, can probably be phrased more aptly than it usually is in the
textbooks on mechanics. I would state it somewhat as follows:
»If a system of forces, as compared with another system of forces,
is, with respect to a material system connected in any manner whatsoever, \textls[120]{statically}
equivalent, then to that very same system it is, in the same respect, also \textls[120]{mechanically}
equivalent«.
\par\noindent .\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.
\par\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{22}\HistoricalHead{17}{R}{GAUSS TO MÖBIUS.}
\begin{center}
[2.]\\[.7em]
\textsc{Gauss} to \textsc{Möbius}.
\par\medskip\rule{\textwidth}{.35pt}\par
{\small [Berichte der mathematisch\,-\,physischen Classe der Königl. Sächsischen Gesellschaft der Wissenschaften zu Leipzig \textbf{31}, 1879, S. 61—64.]}\par
\rule{\textwidth}{.35pt}
\end{center}
\noindent\hspace*{.2\textwidth}Most esteemed friend!
\par\noindent\hspace*{\parindent}For your very valuable work on statics, and for your kind
letter, I offer you my sincerest thanks. Amid the unceasing
distractions of our week of festivities I had no free time at all, and in the
days immediately following I have as yet had only a few hours free, and
have really been able to do no more than leaf through your work a little. Enough, however,
to recognize your customary thoroughness and soundness; I
long for the time when I shall be able to read it at leisure.

I can therefore as yet give you no comments \textls[120]{on your work}
at all. Yet, to show you my interest in the subject
itself, I have a brief remark on the principle of virtual velocities,
or, as I prefer to say, the principle of virtual motions, to add;
you must, however, excuse its hasty and disordered
presentation.

I cannot deny that I am not entirely satisfied with the way this principle is usually
presented; even the concept of
virtual velocities or, better, of virtual motions seems
to me not to have all the precision and completeness one could wish for.

On a couple of occasions I have taken the opportunity
to state this splendid principle in the form in which I usually present it
in oral lectures, for example in the first article of my \textit{Theoria generalis figurae
fluidorum}. But this seems to have received little notice, presumably because
it occurs only in passing, without any special emphasis on what distinguishes it
or any detailed justification. Only once do I recall having spoken with
Prof. \textsc{Dirksen} of Berlin about \textls[120]{my} formulation, on which occasion
\HistoricalFoot{XI{\scriptsize 1}.}{3}
\clearpage\SourceLeaf{23}\HistoricalHead{18}{L}{PHYSICS. CORRESPONDENCE.}
\noindent I had the satisfaction of convincing him, which of course is more easily done in an oral
discussion than in a couple of hastily written
lines.

The name \textls[120]{virtual} motion strikes me as somewhat
ill chosen; it has, however, gained acceptance. You will find my precise
definition of the concept loc. cit. If the name were not already in use, perhaps
\textls[120]{facultative} motions would be a more suitable name and would indicate more precisely \textls[120]{what really
matters}. But as to \textls[120]{words, let us be accommodating}.

What seems to me more important, however, is that all writers, even \textsc{Lagrange},
have framed the principle more narrowly than necessary. One can see that all writers bear
the fetter that confines them to the narrower domain where only
those cases that are fully governed by a single analytical formula
are considered.

But this does not exhaust the cases found in \textls[120]{nature}. It just as often presents
cases in which the single analytical formula does [not] suffice. Is
it not then a great gain if one states the highest principle of statics
\textls[120]{in such a way} that it covers the actual cases in nature
at one stroke?

I shall explain myself a little more clearly.

Among the conditions to which the facultative motion of a system
of material points is subject, one may mention, for example, that one of the
material points can move only on a specified surface, and express
this by an equation, etc. But in nature this is almost never the case; rather,
the surface \textls[120]{in question} is usually only the surface of a material
solid, whose impenetrability prevents the material point \textls[120]{only} from penetrating \textls[120]{into}
the solid, but not from moving away from it.

A second example would be that two material points must maintain a fixed
distance from each other. But in nature it is
extremely common (when, for example, the connection is made by a flexible
string) for the distance to be prevented only from increasing, while nothing
prevents it from decreasing.

Other examples could be given, but I do not wish
to dwell on them.

Now the usual presentation, considered by itself, excludes all such
\clearpage\SourceLeaf{24}\HistoricalHead{19}{R}{GAUSS TO MÖBIUS.}
\noindent cases, so frequent in nature; \textls[120]{my} presentation includes them
all at once.

Today I must confine myself to these few \textls[120]{hints}, but
\textls[120]{enough for the wise}.

One could point out several other matters concerning the first
principles of statics and dynamics that in the
usual treatments seem to me not to be understood in sufficient depth. To be sure,
one must nevertheless always bear in mind for what purpose and for
what readers one is writing, and that, where the readers for whom one writes
take no exception, it might not be at all advisable to go deeper
than would benefit them.

But for those who like to consider everything from the highest and most general
point of view, it seems to me that in all writings too little attention is paid to the
distinction between absolute and relative spaces.
From the outset one always confines oneself to the phenomena on our little Earth,
considered to be at rest, without offering any justification for this.
I readily admit, however, that it is not quite easy, \textls[120]{right from the outset},
to present everything from the higher standpoint of a mind standing above the material world,
and that such help as is afforded by the hairsplitting
of the so-called metaphysicians is likely to be very inadequate.

Take all this simply to mean that I wished to spend a half hour snatched with difficulty
talking a little with you about a few suggestions for thought,
for which so few people have any
feeling.

Tomorrow or the day after, our September session will be
held as usual. But the coming November session, since I believe I shall thereby be doing
Mr. \textsc{von Humboldt} a favor, is to be shifted a little and held a little
earlier, say from 13.—14. November or 14.—15. November,
to see whether appreciable magnetic motions
occur during the notorious shooting-star periods. The \textls[120]{exact} determination of the day (incidentally,
in the usual way, 0\textsuperscript{h} to 24\textsuperscript{h} Göttingen mean time) I have left in
Mr. \textsc{von Humboldt}'s \textls[120]{hands}, and he will publish it in the \textls[120]{newspapers}
shortly. \textls[120]{In any event} it will also be communicated separately by letter to the
collaborators.
\HistoricalFoot{}{3\textsuperscript{*}}

\clearpage\SourceLeaf{25}\HistoricalHead{20}{L}{PHYSICS. CORRESPONDENCE.}
Keep in your kind remembrance
\begin{flushright}your most devoted\\C. F. \textsc{Gauss}.\end{flushright}
Göttingen, 29. September 1837.
\par\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{25b}\HistoricalHead{20}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[3.]\\[.7em]
\textsc{Gauss} to \textsc{Olbers}. Göttingen, 31. January 1829.
\par\medskip\rule{\textwidth}{.35pt}\par
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, 1910, S. 517 ff.]}\par
\rule{\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad In the course of this I have returned to the theory of capillary action,
for the treatment of which from a new standpoint
some ideas of my own had already occurred to me several years ago. The
theory seems to me thereby to gain considerably in simplicity, and the
deficiency of \textsc{Laplace}'s theory to be remedied. The latter
has left us with the proof of the main proposition, that the contact angle of the liquid
at the wall of the vessel [is] constant, i.e. depends only on the ratio
of the force of attraction that the parts of the vessel exert on the liquid
to the force of attraction of the former for one another, still
to be given.

I have long put the property mentioned to
use in practical astronomy. You know that I have
for several years now determined the zero point of the meridian circle by pointing it at
the nadir, where the image of the reticle is seen
reflected from a mercury surface. If the vessel here is smaller than the objective, then
some of the light is obviously lost for that reason alone, but a still greater
part because, owing to capillary action, the mercury even at a
considerable distance from the edge deviates perceptibly from a plane shape
(Figure 1 [on S. 21]). I avoid this by using a vessel
whose inner surface I have had bored out conically at the top, tapering upward,
at an angle of about \(45^{0}\).

In this vessel the surface of the mercury is without the slightest
perceptible convexity. One could also make advantageous use of this idea in a number of other
cases. That object can, moreover, also be attained
\clearpage\SourceLeaf{26}\HistoricalHead{21}{R}{GAUSS TO OLBERS.}
\noindent fairly well by pouring the mercury into a very shallow gold
dish, or into another capable of amalgamation.
\begin{center}
\GaussFigure{e-001}{\begin{tikzpicture}[x=.0075cm,y=-.0075cm,line width=.55pt,line cap=round,line join=round]
\draw (123,490)--(136,26)--(147,38)--(164,52)--(178,50)--(193,66)--(210,95)--(227,120)--(238,127)--(250,118)--(263,132)--(274,144)--(295,126)--(318,105)--(334,90)--(343,94)--(369,81)--(391,71)--(402,63)--(412,77)--(432,64)--(449,56)--(460,64)--(489,40)--(479,503);
\draw (142,333)..controls (243,369) and (348,380)..(466,345)--(462,439)..controls (349,408) and (238,412)..(138,437)--cycle;
\draw (138,458)..controls (251,428) and (353,433)..(463,463)--(461,496)..controls (338,534) and (244,515)..(138,487)--cycle;
\begin{scope}
\clip (79,605)..controls (220,555) and (350,555)..(522,611)--(501,676)--(91,667)--cycle;
\foreach \y in {574,594,614,634,654,674}{\foreach \x in {65,87,...,535}{\draw[line width=.35pt] (\x,\y)--++(12,-11);}}
\end{scope}
\draw (79,605)..controls (220,555) and (350,555)..(522,611);
\draw (78,681)--(58,583)..controls (55,572) and (68,567)..(74,579)--(91,667)--(501,676)--(527,592)..controls (531,580) and (543,580)..(543,592)--(515,692)--cycle;
\begin{scope}
\clip (745,681)--(745,638)..controls (745,622) and (753,614)..(761,605)--(1182,605)..controls (1197,615) and (1204,629)..(1205,643)--(1205,681)--cycle;
\foreach \y in {614,634,654,674,694}{\foreach \x in {731,753,...,1220}{\draw[line width=.35pt] (\x,\y)--++(12,-11);}}
\end{scope}
\draw (761,605)--(1182,605);
\draw (731,695)--(730,642)..controls (730,613) and (744,600)..(764,583)..controls (774,577) and (780,585)..(772,594)--(755,613)..controls (745,625) and (745,632)..(745,643)--(745,681)--(1205,681)--(1205,643)..controls (1204,626) and (1192,613)..(1173,594)..controls (1164,585) and (1175,575)..(1184,584)..controls (1207,605) and (1217,617)..(1217,646)--(1217,695)--cycle;
\node[font=\small,anchor=north] at (300,735) {Fig. 1.};
\node[font=\small,anchor=north] at (975,735) {Fig. 2.};
\end{tikzpicture}}
\end{center}
\noindent\hspace*{\parindent}In the course of those investigations, which hardly admit of a summary here,
I recently came upon a new fundamental principle of mechanics
that I nevertheless wish to tell you about. It is true, as is well known, that
the principle of virtual velocities already turns the whole of statics into a mathematical
problem, and by d’\textsc{Alembert}'s principle for mechanics the latter is
in turn reduced to statics. It is therefore in the nature of the case
that there can be no new fundamental principle that is not in substance
contained in those two and derivable from them. Nevertheless, it seems
to me that this circumstance does not make every new fundamental principle
worthless. The principle of virtual velocities is indeed invaluable,
but it seems to me to have the peculiarity that it wins approval
only on closer acquaintance, and that everyone, on
\textls[120]{first becoming acquainted with it}, is surprised that
nature has imposed on itself a law whose credentials one certainly does
not immediately recognize. Secondly, it is indeed quite in keeping with the natural historical
course of the development of science itself and of the development
of the individual (beginner) that statics should precede mechanics
and that the latter should be founded on the former; but viewed from a \textls[120]{higher}
standpoint, I think, it should nevertheless be just the other way around,
since statics is nothing but a quite special case of mechanics.

I now find that everything can be summa-\clearpage\SourceLeaf{27}\HistoricalHead{22}{L}{PHYSICS. CORRESPONDENCE.}
\noindent rized in an exceedingly simple law, or in two if you prefer, since I shall state one trivial law
first:
\par\noindent\hspace*{\parindent}1) The motion of a \textls[120]{free} material point in every infinitely
small interval of time is composed of the individual motions that it will have, partly in consequence
of inertia, in accordance with its velocity
and direction at the beginning of the interval, and partly in consequence of the individual
forces acting on it.
\par\noindent\hspace*{\parindent}2) When the motion of a system of material points is not
free but is constrained by mutual relations or by external obstacles,
the positions they actually occupy after an infinitely small
interval of time and those where they would necessarily find [themselves] as a result of free
motion are \textls[120]{as close as possible} to each other. This as close as
possible is to be understood in exactly the same way as in the representation of observations
involving random errors. Namely: Let \(m,m',m''\) etc.
be the material points; \(p,p',p''\) etc. the positions in space where they are at the beginning
of an infinitely small interval of time; \(q,q',q''\) etc. the positions
where they would be at the end of the interval if they could all move
freely; \(r,r',r''\) etc. the positions where, at the end of the interval,
they actually are; \(R,R',R''\) etc. \textls[120]{indefinite} positions where they can
be simultaneously without violating the constraints
(so that \(p,p',p''\) etc. as well as \(r,r',r''\) etc. are included among the general
\(R,R',R''\) etc., but not \(q,q',q''\) etc.); then the sum
\[
 m(qr)^2+m'(q'r')^2+m''(q''r'')^2+\text{u.s.w.}
\]
\noindent a minimum, i.e. the least of all
\[
 m(qR)^2+m'(q'R')^2+m''(q''R'')^2+\text{u.s.w.}
\]

This perfect parallelism between the expedients to which, on the one hand,
nature and, on the other, the calculating geometer — each in its
own particular work — resort in cases of conflict has given me much
pleasure. It need not be remarked that in the case of equilibrium
\[
 m(qp)^2+m'(q'p')^2+m''(q''p'')^2+\text{u.s.w.}
\]
\noindent is itself the minimum.
\par\noindent\makebox[\textwidth][s]{.\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .}
\begin{center}\rule{.25\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{28}\NoSourceHead
\begin{center}
[B.]\\[.8em]
[MEASURE AND MEASUREMENT.]\\[1.3em]
[1.]\\[.7em]
\textsc{Gauss} to \textsc{Olbers}. [Göttingen, 8. December 1817].
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II, 1, 1900, S. 674, 675.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}I am likewise very interested in the prospect of a possibly general
adoption of the French system of measures. I find
this system extremely convenient and gladly use it everywhere, and I believe
that all or most of what has been said against general adoption
rests on prejudices. Only in the very finest measurements, I believe,
do great inconveniences arise from the adoption of a \textls[120]{natural} system of measures,
and one must always have some individual standard of measure alongside it.
If, for example, in the year 1900 a new arc measurement
is carried out in some part of the world, one must not state the value of the degree in meters,
because the purpose of every arc measurement, directly or indirectly, is
to find the meter; if one states it in meters, the meter does not mean
\(\frac{1}{10000000}\) of a quadrant of the Earth, but the length of that piece of iron, at such
and such a temperature, which one took for it in the year NN, and at the place
NN deposited in that belief. There is thus a never-ending fluctuation.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{29}\HistoricalHead{24}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[2.]\\[.7em]
\textsc{Gauss} to \textsc{Bessel}. Göttingen, 1. April 1827.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Berlin 1880, S. 470.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}I have read with exceedingly great interest the information communicated to me
on your pendulum experiments. How great indeed is the difficulty
of ascertaining the absolute magnitude of a constant that natural phenomena
involve! As long as we cannot do this, namely, cannot do it with
the same precision, it seems to me most inappropriate
\textls[120]{to wish to bring into use} a natural standard, and \textls[120]{for so long must} all our standards
remain dependent on an individual object deposited somewhere. The \textls[120]{French}
meter \textls[120]{was meant} to be a natural standard; but it ceased to be one
as soon as it was laid down that it was to be \(493^{\mathrm{l}}{,}296\) etc.; from that moment on
it was just as arbitrary a standard as any other; one had thereby
merely increased the number of arbitrary standards by one, and one could have
foreseen that the time would come (as in \textsc{Puissant} \textit{Instruction
sur l’usage des tables de projection}, 1821, pag. 47) when the Earth's meridian quadrant would be said to be \textls[120]{not}
10000000 meters but 10000724 meters. All the greater care, however, should
be devoted to preserving the standards used for arc measurements
and pendulum lengths.
\par\noindent .\ .\ .\ .\ .\hspace{.75em} .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{29b}\HistoricalHead{24}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[3.]\\[.7em]
\textsc{Gauss} to \textsc{Schumacher}. Göttingen, 23. April 1836.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, III, Altona 1860, S. 51.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Since you yourself have attached no level to your balance (nor,
from what you tell me, do you in fact need one), you may perhaps
find some interest in a circumstance that seems to me essential
in connection with the attachment of the level to the balance and to which I would draw
\clearpage\SourceLeaf{30}\HistoricalHead{25}{R}{GAUSS TO SCHUMACHER.}
\noindent your attention. Should you have considered it before,
I beg you to pass over and excuse what follows.

If there is such an attachment, and if, accordingly, even
an extremely slight change in the inclination of the balance beam is accompanied by a \textls[120]{comparatively}
considerable displacement of the bubble, this results in a \textls[120]{substantial
change in the moment}; the balance itself thus acquires
increased sensitivity, which can easily be increased so much
that the balance tips over altogether, or that stable equilibrium is no longer
possible at all. Naturally you will not object that, given the
very small weight of the air bubble, a change in its moment must be quite
imperceptible; for, strictly speaking, it is not the moment of the
body of air but that of an equal volume of alcohol that is
in question here.

\noindent\begin{minipage}[t]{.69\textwidth}\setlength{\parindent}{1.2em}\indent
For when the bubble has shifted from \(A\) to \(B\),
it is not the product \(AB\times\) weight of the air
in the bubble that matters; rather, this
\end{minipage}\hfill
\begin{minipage}[t]{.28\textwidth}\vspace{-1.4ex}\centering
\GaussFigure{e-002}{\begin{tikzpicture}[x=.0048cm,y=-.0048cm,line width=.5pt,line cap=round]
\begin{scope}
\clip (32,72)--(115,72)..controls (138,128) and (214,128)..(245,72)--(376,72)..controls (407,128) and (468,128)..(499,72)--(592,72)--(592,283)--(32,283)--cycle;
\foreach \y in {76,96,...,296}{\foreach \x in {22,44,...,616}{\draw[line width=.3pt] (\x,\y)--++(12,-11);}}
\end{scope}
\draw (32,72) rectangle (592,283);
\draw (115,72)..controls (138,128) and (214,128)..(245,72);
\draw (376,72)..controls (407,128) and (468,128)..(499,72);
\node[anchor=south,font=\small] at (180,66) {\(A\)};
\node[anchor=south,font=\small] at (438,66) {\(B\)};
\end{tikzpicture}}
\end{minipage}\par\noindent
weight may be entirely ignored, and one need only consider that through that change
as much alcohol as was previously in \(B\) has moved to \(A\). Such a
change in moment is, however, as I have said, comparatively very considerable.
Thus, other things being equal, tipping over
(and hence the complete uselessness of the balance in this condition) will occur all the more readily,
\par\noindent\hspace*{\parindent}1) the more sensitive the balance was on its own without a level,
\par\noindent\hspace*{\parindent}2) the smaller its load,
\par\noindent\hspace*{\parindent}3) the more sensitive (less curved) the level,
\par\noindent\hspace*{\parindent}4) the larger the bubble.
\par\noindent\hspace*{\parindent}It follows from this that this expedient can indeed be of excellent service in balances for heavy loads
(e.g. of 50 {℔}). But if a level is to be used on a
balance for light loads, the level must not be very
sensitive, must have a small bubble, and the rest of the construction
of the balance must be such that before the level is attached it has only very slight
sensitivity. In the case of my own balance, although its
sensitivity is actually too low, it is nevertheless made, by the attachment of the smallest and
\HistoricalFoot{XI{\scriptsize 1}.}{4}
\clearpage\SourceLeaf{31}\HistoricalHead{26}{L}{PHYSICS. CORRESPONDENCE.}
\noindent least sensitive level tube I have at my disposal, and
despite the very small bubble, even with a load of 500 grams in
each pan, to tip over. (I had attached the level below
the balance beam; \textls[120]{above} it, tipping over is of course even
\textls[120]{easier}.) Since the bubble can in any case change with a change in temperature in the course
of the work, and every change in the bubble must also change the
value of a deflection, I am still doubtful whether on balances
for moderate loads it is advisable at all to attach a level.
In any event it would be very difficult to arrange matters so that
one could use the balance both ways, with the level today
and without it tomorrow.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{31b}\HistoricalHead{26}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[4.]\\[.7em]
\textsc{Gauss} to \textsc{Schumacher}. Göttingen, 14. May 1836.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1860, S. 57, 58.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}If I can make it possible before long, I should be very glad
if the balance could stay here permanently, although at this moment
I can still say nothing definite about it. I should, however, be very pleased
in that case if the balance beams, even if not graduated
in single millimeters, were at least marked off in millimeters, say, 5 by 5, or 10 by 10.
If these graduations were made distinguishable by the form of the marks,
e.g. if conspicuous differences at intervals marked off, say, 50 by 50 millimeters
made counting easier, one could omit engraved numbers, which in any case
could probably no longer be readily added. The advantage of having graduations
is chiefly that one need no longer possess very precise sets of very small
weights. Professor \textsc{Weber} has in the last few days
made only a very crude experiment on a wooden balance beam, which
he graduated on a dividing engine, inserting needles at the division points,
from which he hung by cocoon threads a rider weighing about \(\frac{1}{3}\) gram,
and the deflections, by the principle of reflection (as with my
magnetometers), were observed with a telescope in the reflected image of a vertical scale
\clearpage\SourceLeaf{32}\HistoricalHead{27}{R}{GAUSS TO SCHUMACHER.}
\noindent	from a mirror attached to the balance beam. Here the effect
of the altered moment, depending on whether the rider hung from
one needle or another etc., was seen to progress with the utmost regularity,
so that changes which (with a load of \(\frac{1}{2}\) kilogram
in each pan) were equivalent to adding only a small fraction of a milligram
to the pan could be detected with certainty, although the
whole apparatus was not yet even protected against drafts by a case,
but hung freely.

Without having seen Mr. \textsc{Repsold}'s balance, I cannot of course
judge what difficulties the addition of graduations
might encounter. The balance beam will hardly furnish metal for one
single straight line; one would then of course have to be content
\begin{center}
\GaussFigure{e-003}{\begin{tikzpicture}[x=.008cm,y=-.008cm,line width=.6pt,line cap=round]
\draw (195,712)--(339,604)--(491,713)--(340,826)--cycle;
\draw (188,705)--(204,717) (219,680)--(234,692) (248,660)--(263,672) (276,639)--(291,651) (304,617)--(319,629);
\draw (358,628)--(374,616) (387,648)--(403,636) (414,668)--(430,656) (444,690)--(460,678) (472,712)--(488,700);
\node at (640,713) {or better};
\draw (789,713)--(934,600)--(1089,708)--(942,825)--cycle;
\draw (805,737)--(821,725) (833,758)--(849,746) (860,779)--(876,767) (887,800)--(903,788) (914,821)--(930,809);
\draw (949,809)--(965,821) (977,787)--(993,799) (1006,765)--(1022,777) (1034,742)--(1050,754) (1062,720)--(1078,732);
\end{tikzpicture}}
\end{center}
\noindent with two straight lines forming a broken line, in which case one must try to determine the
obtuse angle between the two lines by other means. But if
adding usable graduations is not practicable, I must of course
give them up (i. e. the graduations), and see how I can manage in some other
way, perhaps by putting a scale on a polished glass strip
behind the balance.\quad .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{32b}\HistoricalHead{27}{R}{GAUSS TO SCHUMACHER.}
\begin{center}
[5.]\\[.7em]
\textsc{Gauss} to \textsc{Schumacher}. Göttingen, 1. Julius 1836.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1860, S. 83, 84.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent\hspace*{\parindent}For \textsc{Olufsen}'s weighings in your J[ahr] B[uch, 1836, S. 244 ff.] I obtain
the M[ean] E[rror] of One weighing \(=0^{\mathrm{P}}{,}119=0^{\mathrm{mgr.}}{,}565\); the pres-\HistoricalFoot{}{4\textsuperscript{*}}
\clearpage\SourceLeaf{33}\HistoricalHead{28}{L}{PHYSICS. CORRESPONDENCE.}
\noindent ent 6 would, although the load is not even half as great,
give about \(0^{\mathrm{mgr.}}{,}8\)! Is the Paris balance then so much better\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{*}) I do not, however, deny that the M. E. cannot be determined with any certainty from so few weighings.}\endgroup, or is there
some circumstance in the handling that has so far escaped me? I
need hardly say that I perform the operation with the utmost care,
in particular
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\labelwidth}{1.3em}\setlength{\labelsep}{.4em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[1)] the balance, or the table on which it stands, is not at all exposed to
sunlight, nor is there any irregular source of heat
nearby.
\item[2)] the weights are lifted off and put on very carefully with
a fork, while the balance is supported.
\item[3)] I screw the support up and down \textls[120]{very} slowly.
\item[4)] the doors, both of the balance and of the room, and of course the windows too,
are shut.
\item[5)] I observe from \textls[120]{another} room with a telescope, for which I have made myself
quite a convenient arrangement (distance about 20
P[aris] feet).
\end{list}
\par\noindent\hspace*{\parindent}So far, then, I see no other grounds for an explanation than the following:
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\labelwidth}{1.3em}\setlength{\labelsep}{.4em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[1)] The balance, lowered again after being lifted, does not return with absolute
precision to the same point on the agate plate; this
can of course make a difference only insofar as the agate surface
is not a \textls[120]{perfect plane} (even an inclination,
if the surface really is a plane, could make \textls[120]{no} difference),
and of course no human work is \textls[120]{perfect}.
\item[2)] A second cause, however, is probably more likely: the
two hangers, when lowered, do not settle back with absolute
precision on the same points of the two outer knife edges.
This makes a difference, however, if the knife edges are not absolutely
straight lines exactly parallel to the central knife edge, and
even a \textls[120]{very small} deviation in this respect might well
become noticeable in the present case. The means that (as
already stated, on \textsc{Weber}'s authority) the instrument makers for this purpose
\clearpage\SourceLeaf{34}\HistoricalHead{29}{R}{GAUSS TO SCHUMACHER.}
\noindent employ is really only a very crude one, and one must
therefore almost wonder that the balances nevertheless still
perform so well. I have thought the matter over a little, and
would regard it as the most decisive test if one
arranged for those pieces of wire, \textls[120]{for the purpose of testing},
to have considerable play at first along the knife edge, so that
one could, for example, let them rest \textls[120]{once} far forward, and then also far to the
rear, and kept making corrections until
the two seating positions yielded results that did not differ noticeably, but afterward,
for actual use, confined the play within very narrow
limits. What is your opinion on this?\quad .\ .\ .\ .\ .\ .\ .\ .\ .
\end{list}
\HistoricalHead{29}{R}{GAUSS TO SCHUMACHER.}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{34b}\HistoricalHead{29}{R}{GAUSS TO SCHUMACHER.}
\begin{center}
[6.]\\[.7em]
\textsc{Gauss} to \textsc{Schumacher}. Göttingen, 12. Julius 1836.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1860, S. 87.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}If, incidentally, I were to have a new balance made, I would
regard it as an improvement if the hangers (from which the pans,
or more precisely the hooks with the pans, hang) had in their lower eye
a fairly sharp \textls[120]{knife edge} (parallel to the balance beam), whereas
they are now rounded. This would cause the two outer
knife edges always to bear at the same points. As things now stand,
when the pans with their hooks turn somewhat, sometimes a point
a little farther forward, sometimes one a little farther back, will have to be regarded as
the true point of support, which is relevant insofar as one
cannot count on the three knife edges being \textls[120]{exactly} parallel to one another and perpendicular
to the balance beam.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{35}\HistoricalHead{30}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[7.]\\[.7em]
\textsc{Gauss} to \textsc{Schumacher}. Göttingen, 24. Julius 1836.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1860, S. 100.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}A principal difference between my method of weighing and the usual one
is that I have abandoned \textsc{Borda}'s method. I do not in fact
understand why it has been adhered to in cases where one requires
the greatest accuracy and thus makes \textls[120]{frequently} repeated weighings. It is
very clear that if you do not tare at all, but instead interchange the two weights to be compared
on the pans, their inequality gives twice as large a
deflection as with \textsc{Borda}'s method, and that therefore with a
given balance one gets just as far by my method of weighing with 20 weighings
as with 80 weighings by \textsc{Borda}'s method (for an operation twice as precise
has, as is well known, 4 times the weight). What an enormous gain!
To be sure, some subsidiary circumstances must also be taken into account in doing so
(which it would take too. long to mention here), but they present not the slightest
difficulty. In 32 weighings of the {℔} that I have made in \textls[120]{this} way,
the mean error of \textls[120]{One} weighing was only 0,2 milligrams,
and I have not yet encountered a single one that differed by half a milligram
from the mean.\quad .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{35b}\HistoricalHead{30}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[8.]\\[.7em]
\textsc{Gauss} to \textsc{Schumacher}. Göttingen, 4. February 1837.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1860, S. 142, 143.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}With regard to balances of the usual design with three
knife edges, I should like to ask you, and possibly Mr. \textsc{Repsold},
for further instruction on a circumstance that I am inclined to consider very important,
and [to regard] as a principal reason why, with otherwise excellent balances,
\textls[120]{repeated} weighings often give much greater differences than one
\clearpage\SourceLeaf{36}\HistoricalHead{31}{R}{GAUSS TO SCHUMACHER.}
\noindent should expect from the regular oscillations and the precision with which
their mean can be determined each time.

This is the \textls[120]{parallelism of the knife edges}. If it is at all imperfect, then,
because after release the bearing piece\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\begin{minipage}{.94\linewidth}\noindent\begin{minipage}[t]{.80\linewidth}\vspace{0pt}\textsuperscript{*}) This is what I call the steel plate that is poised on the knife edge. If
this piece has a name accepted among artisans, you would
oblige me \textls[120]{greatly} by telling me what it is.\end{minipage}\hfill
\begin{minipage}[t]{.17\linewidth}\vspace{0pt}\centering
\GaussFigure{e-004}{\begin{tikzpicture}[x=.0023in,y=-.0023in,line width=.55pt,line cap=round,line join=round]
\draw (30,30)--(280,37)--(280,75)--(50,68)--(50,190)
 .. controls (52,252) and (88,279) .. (128,306)
 .. controls (171,334) and (215,355) .. (220,398)
 --(204,400)
 .. controls (201,369) and (157,345) .. (119,320)
 .. controls (68,291) and (31,248) .. (30,188)--cycle;
\draw (221,73)--(205,134)--(238,134)--cycle;
\draw (212,408) circle [radius=10];
\draw (189,421) .. controls (192,402) and (215,389) .. (228,409)
 .. controls (248,433) and (217,453) .. (203,471)
 .. controls (188,496) and (200,503) .. (215,498)
 .. controls (226,513) and (235,503) .. (239,486);
\draw (192,547)--(205,507)
 .. controls (212,482) and (223,493) .. (225,518)--(233,552);
\end{tikzpicture}}\end{minipage}\end{minipage}}\endgroup\ never again settles in \textls[120]{precisely
the same way} as before, an altered moment, and hence a different result,
will follow.

The \textls[120]{usual} means by which instrument makers test such parallelism
are, however, very crude in my opinion. \textsc{Weber} and \textsc{Meierstein}
tell me that they merely sight along the knife edges toward a single distant object
and infer any divergence from that. I would not blame the eye
if, with so crude a procedure, one were off by more than
one degree.

I seem to recall that you wrote to me once before, last year, about this
circumstance and said that \textsc{Repsold} tested this parallelism by
measuring the distances between the knife edges. I have gone back through all the
letters of yours from last year that I have kept, but I cannot find the relevant
passage again. Perhaps I have mislaid or lost the letter.
In any case, I still do not understand how the measurements were made or by what
means. I ask you most urgently to give me
a full explanation of this.

For 8 days ago I hit upon a method of my own
for testing such parallelism. To carry it out \textls[120]{precisely}, I must first
have a few things made for it. But a crude experiment on \textsc{Repsold}'s
balance gave me a divergence of \(\tfrac{1}{4}\) degree between the middle and left knife edges.
With the proper arrangements, I believe I can determine this quantity to
within a small fraction of one minute of arc.

I should be quite inclined, as soon as I have tested my procedure in somewhat more thorough
\clearpage\SourceLeaf{37}\HistoricalHead{32}{L}{PHYSICS. CORRESPONDENCE.}
\noindent experiments, to make it known in our g[elehrten] A[nzeigen].
At the Society 8 days ago, on the occasion of a lecture
by \textsc{Weber} on balances of various new designs, I
gave a talk. But I should first like to be fully acquainted with the means \textsc{Repsold}
employs.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{38}\NoSourceHead
\begin{center}
[C.]\\[.8em]
[DEMONSTRATION OF THE EARTH'S ROTATION.]\\[1.2em]
[1.]\\[.7em]
\textsc{Gerling} to \textsc{Gauss}. Marburg, 31. December 1851.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{The second subject was the pendulum observations with regard to
\textsc{Foucault}'s observations. The fact itself was of course established at once here with my
long pendulum, and I was annoyed only that I
had not mounted two sights from the outset, back in 1842; at that time, when I was making many
preparatory experiments (with \textsc{Börsch}, who left immediately afterward), I let
the pendulum oscillate in the meridian and observed in the prime vertical.
Had I mounted a sight in the meridian at the same time, I would have noticed the
deviation in question even then (which, indeed, had also been seen as early as 150 years ago
in falling bodies in Italy, without anyone giving the reason).

Now I have indeed made a great many observations together with \textsc{Knoblauch}
in my dungeon (while \textsc{Knobl.} also set up
a second pendulum in a church, showed it to the public, and for the most part
had his servant observe it). But I have never had any real
confidence in this kind of observation, where one is so close by,
and therefore I have no objection to giving up this kind of observation,
which \textsc{Knobl.} seems inclined to do, since from the end of August onward
he has not once wanted to come down to the cellar with me and has repeatedly complained that these
have now become observations with which everyone has already occupied himself.
\HistoricalFoot{XI1.}{5}
\clearpage\SourceLeaf{39}\HistoricalHead{34}{L}{PHYSICS. CORRESPONDENCE.}
\noindent On the other hand, there is another method of observation, my original one, which, for
the more favorable season and for the hoped-for eventuality that I find a suitable helper among my
listeners, or that my 10 years of petitioning for an appointed assistant are at last
heeded, I have prepared. — For I
have mounted in the upper room (about midway along the length) two sights
and precise scales on the walls, so that the shape
and position of the ellipse, even with a check on the quality of the observations,
must be obtainable. Indeed, that the ellipse must form here \textls[120]{regularly}
seems clear to me already from my observations so far.
That it \textls[120]{must move} regularly in the direction opposite to that of the diurnal motion
also seems clear to me. To what extent, however, this latter point can be demonstrated by observations
is not yet clear to me. — Likewise, \textsc{Möbius} claims
to have \textls[120]{seen} that the motion was of one kind when the initial
impulse was in the meridian, and of another when the pendulum was set in motion
in the prime vertical. \textsc{Knoblauch} claims always to have \textls[120]{seen} the same thing, thus the
opposite of \textsc{Möbius}'s claim. — It is possible, then, that incidental circumstances
are mingled here with the main phenomenon, and therefore further observations do seem to me,
though they will not get a hearing until the present tumultuous ones
have spent themselves, to be useful still. — To m[y] k[nowledge] I have
read fairly diligently what has appeared on the subject in the periodicals, and
I have derived the greatest satisfaction so far from what \textsc{Coombe} in the Philosophical
magazine June II 1851\ says; \textsc{Dufour}\ also seems to believe that
sound observations are still lacking. As for \textsc{Secchi}'s observations, since
that notice in the Astron. Nachr.\ I have read nothing further. But in all this
there still seems to me to be no clear definition of what in the
s[o]-c[alled] plane of the pendulum actually \textls[120]{remains unchanged}.\}
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{40}\HistoricalHead{35}{R}{GAUSS TO GERLING.}
\begin{center}
[2.]\\[.7em]
\textsc{Gauss} to \textsc{Gerling}. Göttingen, 17. January 1852.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}I would be very pleased if you were to make your observations of pendulum oscillations
known somewhere in detail and at the same time provide a historical and bibliographical
survey of all the \textls[120]{significant} work that has hitherto been done
on the subject. I have seen only a few scanty notes here and there,
so I am little acquainted with the matter and shrink from the labor of
collecting them, or rather, it is impossible for me to devote
time to such collecting. I was inclined to think that any theoretical
treatment must be quite unsatisfactory unless \textls[120]{what happens at
the point of suspension} is also thoroughly taken into account, which may not be easy,
except in the simplest case, where the pendulum rests at the top by means of
a conical point on a hard support. Such a point, however,
cannot be produced by art in the strict mathem[atical] sense.
If, to begin with, you take a prismatic knife edge instead of the point, there is no
doubt that if it has a certain length, the oscillations will proceed unchanged
in a single unchang[ing] azimuthal plane. The only question
is this: if one keeps reducing the length of the knife edge, at what
length will the rotation of the Earth have the effect of making this
knife edge rise at one end, so that for a
time the pendulum rests only on the other endpoint of the knife edge?\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{*}) For a change in the azimuth of the oscillation is possible only in this way or through a sliding of the knife edge involving friction. Hence the question must also be answered, or rather it is the main question, at what length of the knife edge it becomes possible to overcome friction as required for sliding.}\endgroup\ It seems to me that
the problems connected with this are not altogether easy, or at least that their
solution requires an expenditure of time that I cannot now
devote to them.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\HistoricalFoot{}{5\textsuperscript{*}}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{41}\HistoricalHead{36}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[3.]\\[.7em]
\textsc{Gerling} to \textsc{Gauss}. Marburg, 15. February 1852.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{I shall write about the pendulum at greater length another time, God willing.
For the present I wish only to note the \textls[120]{certain fact} that a \textls[120]{properly}
clamped metal wire always turns the sphere by its torsion in such a way
that its own vertical circles always
remain in their original azimuths. I have, at all azimuths of the plane of oscillation,
which sometimes changed by 20, even 30 degrees during the experiments, found this
borne out.\}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{41b}\HistoricalHead{36}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[4.]\\[.7em]
\textsc{Gauss} to \textsc{Gerling}. Göttingen, 28. February 1852.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}The mathematical treatment of pendulum oscillations on the rotating
Earth has, as you will know from the A. N., been made by the Danzig Natural Science Society
the subject of a prize question. I find the program
not quite to my liking. First, the time allowed is too short. Not everyone who might
be qualified has such command of his time as to complete a task that is in no
way mechanical so quickly that it can be sent in even before the end
of September of this year. Moreover, it is not sufficiently clear
how much is actually required. If only a treatment like \textsc{Lagrange}'s,
with merely the effects of the rotation of the Earth added, is required,
then \textsc{Plana}'s work already leaves nothing to be desired and contains
such fine mathematics that it might easily happen that a prizewinning entrant
who became acquainted with \textsc{Plana}'s work only afterward would feel only the
bitterest vexation. \textsc{Plana}'s paper is contained in the 13th volume of the
\clearpage\SourceLeaf{42}\HistoricalHead{37}{R}{GAUSS TO GERLING.}
\noindent Turin Memoirs, 2nd series. I have asked \textsc{Weber}
to induce \textsc{Poggendorff} to provide a translation for his Annalen as soon as
possible.

With regard to carrying out the experiments, I have thought of another
method in which the principle of reflection can be used. I have,
however, on closer consideration, given up the idea of having the pendulum rest by means of
a conical point on a hard surface \(S\).

\noindent\begin{minipage}[t]{.74\textwidth}\vspace{0pt}\setlength{\parindent}{1.2em}\hspace*{\parindent}I imagine the pendulum hanging from a clamped
wire, which, however, is only about 1 inch long and at
its lower end is embedded in a rigid rod.
This rod, of moderate thickness and length, carries at the bottom
the weight, a sphere or perhaps, better still, a
lens with a horizontal equator. At the top of the rod is
a plane mirror, whose plane, at the moment when the pendulum hangs freely,
is vertical and, to fix ideas,
may be supposed to lie in the meridian, with the reflecting
surface facing east. I would consider it a further improvement
not to attach the mirror directly to the
\end{minipage}\hfill\begin{minipage}[t]{.23\textwidth}\vspace{0pt}\centering
\GaussFigure{e-005}{\begin{tikzpicture}[x=.004in,y=-.004in,line width=.55pt,line cap=round,line join=round]
\draw (113,353)--(112,276)
 .. controls (111,213) and (83,178) .. (49,155)
 .. controls (13,130) and (7,94) .. (24,56)
 .. controls (53,-2) and (196,-3) .. (231,49)
 .. controls (267,96) and (246,133) .. (213,157)
 .. controls (178,184) and (153,218) .. (151,277)
 --(150,357)--(144,347)--(139,350)--(136,330)--(128,345)--(122,339)--cycle;
\draw (132,242)
 .. controls (121,196) and (98,169) .. (65,144)
 .. controls (32,119) and (34,88) .. (49,65)
 .. controls (72,32) and (117,39) .. (132,82)
 .. controls (147,39) and (191,35) .. (212,65)
 .. controls (237,99) and (226,125) .. (199,148)
 .. controls (166,176) and (145,204) .. (132,242);
\draw (132,82)--(132,85);
\draw (108,85) rectangle (158,111);
\begin{scope}\clip (108,85) rectangle (158,111);
\foreach \x in {100,110,120,130,140,150,160}{\draw (\x,111)--(\x+22,85);}
\end{scope}
\draw (114,441)--(114,400)--(119,396)--(123,404)--(129,395)--(133,398)--(138,384)--(144,402)--(149,399)--(151,442);
\draw (71,458) .. controls (105,435) and (149,435) .. (194,460)
 .. controls (153,480) and (107,479) .. (71,458);
\draw (71,458) .. controls (111,454) and (158,457) .. (194,460);
\end{tikzpicture}}\end{minipage}
\par\noindent rod, but to an arm, so that the center of the mirror
is at the same height as the point of suspension. To the east at a suitable
distance is a telescope directed toward the mirror, through which one sees the
image of a \textls[120]{vertical} scale.

If one now sets the pendulum in oscillation in such a way that the
plane of oscillation is parallel to the meridian [plane] (in general, to the plane of the mirror),
then the latter merely rotates in its own plane and the image of the scale remains completely
still. But if after some time the azimuth of the plane of oscillation has
changed (from SW to NE), the image of the scale in the telescope rises and
falls, or, what amounts to the same thing, the crosshairs appear to move up
and down the scale.

\textsc{Weber} has made an attempt, admittedly as yet only a very rough one, to carry it out.
But I have not yet seen his arrangement myself. For
my mobility on foot for the past \(\tfrac{1}{2}\) year has extended no farther than from the
\clearpage\SourceLeaf{43}\HistoricalHead{38}{L}{PHYSICS. CORRESPONDENCE.}
\noindent observatory to the Museum and back. Only once have I gone as far as the university building,
and in doing so I lost my breath entirely. Meanwhile, judging by what
he reports to me, with such an arrangement, if it is constructed with
all care, to suitable dimensions and in a suitable location,
the experiments will acquire an elegance that other arrangements must fall far
short of. Even with \textsc{Weber}'s rough arrangement, with the telescope at a short
distance, on a mounting that was not firm and was often disturbed by passing carriages, the amplitude
of the motion of the image was, after only \textls[120]{one minute}, about
3 scale divisions or millimeters. It goes without saying that if the original
motion takes place at a somewhat smaller azimuth (from SE to NW),
there is from the very beginning an up-and-down motion of the image, which gradually
grows weaker until it passes into the opposite motion. I
do not doubt that in this way it will be possible to make the rotation of the Earth discernible
after only a few seconds.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{43b}\HistoricalHead{38}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[5.]\\[.7em]
\textsc{Gerling} to \textsc{Gauss}. Marburg, 6. October 1852.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{My wish regarding \textsc{Foucault}'s experiment
still persists, however. For I picture the plane of the pendulum at the Earth's pole
as at rest in space and apparently turning in the horizontal plane in the course of \(24^{\mathrm{h}}\) through \(360^{0}\),
because the Earth turns away beneath it about the vertical. —
At latitude \(\varphi\) the plane (quasi-plane) of the pendulum's swing apparently turns
through \(360^{0}\mathbin{.}\sin\varphi\). — But the difference between the two cases is
that in the first case I can give myself a clear, \textls[120]{elementary} account
of why it must be so (because the plane of oscillation, or the straight
line tangent to the arc at its lowest point, remains \textls[120]{constant in space})
whereas in the second, since the plane of oscillation partly
shares in the rotation, I cannot answer for myself: what remains constant here so that the
apparent lag of the tangent line in question can amount to \(360^{0}\mathbin{.}\sin\varphi\)?
— I do not know whether I have told you or written to you before
that \textsc{Foucault}'s experiments prompted me as early as last year
to ask whether, in all the experiments on falling bodies known to me, there is not,
\clearpage\SourceLeaf{44}\HistoricalHead{39}{R}{GERLING TO GAUSS.}
\noindent for the deviation that occurs toward the \textls[120]{south}, of which the theory of these experiments
gives no account, in the rotation undergone during the fall by the orientation cross
drawn on the horizontal plane, a possible cause?
I calculated for myself the angle of this rotation for the time of fall,
and multiplied the eastward deviation by the tangent of that angle, but found
the southward deviation calculated in this way to be much smaller (if
I remember correctly, only \(\tfrac{1}{5}\) to \(\tfrac{1}{3}\) of that observed).\}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{44b}\HistoricalHead{39}{R}{GERLING TO GAUSS.}
\begin{center}
[6.]\\[.7em]
\textsc{Gauss} to \textsc{Gerling}. Göttingen, 30. December 1852.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}The apparatus for \textsc{Foucauld}'s experiment, about which I previously
wrote to you, I intend to have constructed. I hope that by this means
the phenomenon can always, in any room, be made after only a very short time
to appear distinctly. The falling-body experiments in the manner of \textsc{Guglielmini}\
and others are really ill suited to making the rotational motions of the Earth
discernible, since even after the most costly preparations they can still
yield only extremely crude results. The experiments of \textsc{Hook}\ and
even those of \textsc{Guglielmini} really prove nothing at all, since in the latter
the plumb line was not used until \(\tfrac{1}{2}\) year after the falling-body experiments. If,
however, you say that all the experiments yielded a motion to the south
for which the theory could not account, I do not understand this.
\textsc{Benzenberg}'s experiments in Hamburg did indeed yield such a motion, but \textit{in such a way} that
this result had no value at all, as he himself did \textit{not} fail to recognize, and
that is precisely why he undertook the new experiments in a shaft in the
Bergisch region, and these yielded no deviation to the south, but only
to the \textls[120]{north} (see his book\ p. 425). Prompted by your above
\clearpage\SourceLeaf{45}\HistoricalHead{40}{L}{PHYSICS. CORRESPONDENCE.}
\noindent remark, I have incidentally looked at \textsc{Reich}'s experiments\ again.
He finds, according to \textls[120]{his} calculation (p. 46), a deviation to the south
of \(4{,}374\) millimeters with a probable error of \(2^{\mathrm{mm}}{,}700\). Even
assuming this to be correct, I still could not approve of the following lines of his: »As
for the latter .\ .\ .\ .\ .\ .\ .\ to the south«. Of a
result whose absolute magnitude is only \(1\tfrac{1}{2}\) times as great as the probable
error, one may not say that its magnitude »has not yet been
placed beyond all doubt«, but only 1) in the case where one knows nothing further of it
than the outcome of the experiments, — that from this there follows
as yet only a moderate probability of the reality of the quantity; on the other hand, 2) in the case
where \textls[120]{other} weighty reasons speak against its reality, I would say
that little weight is to be given to the outcome, and 3) if, as here, it has for 50
years been \textls[120]{proved} by rigorous theory that a deviation to the south
cannot occur at all, one would have to say that \textls[120]{no} weight at all is
to be given to it. As for the last part of \textsc{Reich}'s phrases, I find
the matter about as odd as the circumstance that all 3 present
emperors ascended their thrones on 2. December, with \textsc{Franz Josef}
4 years and \textsc{Nicolaus} 27 years earlier than \textsc{Nap[oleon]} III (a mathematician could
make the oddity still greater if he wrote the numbers thus \(4=2^2\),
\(27=3^3\)). One may well amuse oneself with such flights of fancy, but no one
attaches any serious significance to them.

But now comes another main point. I find \textsc{Reich}'s calculation
\textls[120]{wrong}. How he went about obtaining the above numbers I do
not know: but a correct calculation gives in place of the numbers on p. 45
\begin{center}
\begin{tabular}{rr}
28,282 & 2,703\\
5,061 & 2,700
\end{tabular}
\end{center}
\noindent the following:
\par\smallskip\noindent\hspace*{\parindent}Main result for the \textls[120]{eastward} deviation
\begin{center}
\(28^{\mathrm{mm}}{,}527\),\quad probable error\quad \(3{,}481\),
\end{center}
\noindent\hspace*{\parindent}Main result for the southward deviation
\begin{center}
\(3^{\mathrm{mm}}{,}540\),\quad [probable error]\quad \(3{,}400\).
\end{center}
\clearpage\SourceLeaf{46}\HistoricalHead{41}{R}{GAUSS TO GERLING.}
\noindent After correcting for the erroneous orientation, I obtain from this:
\begin{center}
\begin{tabular}{@{}lr@{\,}r@{}l@{}l@{}}
Deviation to the & east & 28 & \({}^{\mathrm{mm}}\) & ,605,\\
 & south & 2 & \(\phantom{{}^{\mathrm{mm}}}\) & ,874,
\end{tabular}
\end{center}
\noindent thus the supposed deviation to the south is even smaller than the probable
error in it.

If, according to your letter, your »wish concerning \textsc{Foucauld}'s
experiment still persists«, then I can only reply that
I am convinced that the reason for the obscurity you find
lies in your taking the problem to be easier than it is and expecting
that it can be answered by a flash of insight (to use a word that
\textsc{Göthe} so often made his hobbyhorse), an
expectation to which you have no right at all. There are very many cases in which
a flash of insight can shed a bright light on an intricate question,
but also others in which this light is only a will-o'-the-wisp and at most has the effect
of making many a person imagine that he now understands the matter, although
he is really only deceiving himself about it. I count among these the attempt by
p. \textsc{Schaub} in A. N. Nro. 838, which is not an elementary proof, but
no proof at all. The course of events in absolute space can be conceived as
follows. A material point \(A\) is attracted toward a fixed point \(C\),
but at the same time it is constrained to keep its distance from a third point \(B\)
invariable at all times: one seeks the motion
of point \(A\) in space. Now if \(B\) is likewise fixed and [one] assumes the
strength of the attraction toward \(C\) to be constant, and also \(AB\) in general to be
vanishingly small compared with \(AC\), then the problem is a very easy one and coincides
with the problem of pendulum osc[illations] on a nonrotating Earth.
But as soon as one regards \(B\) as moving according to a given law,
things are quite different; the problem is, as it were, different in kind
and very difficult. It is, to be sure, made much easier if one
assumes the motion of \(B\) to be such that it takes place uniformly in a
circle whose plane is met by a normal drawn to it from \(C\)
at the center of the circle. The former is the case in which
\HistoricalFoot{XI1.}{6}
\clearpage\SourceLeaf{47}\HistoricalHead{42}{L}{PHYSICS. CORRESPONDENCE.}
\noindent \textsc{Foucauld}'s experiment is performed at the pole, the other at every
other latitude. Whoever lets the fact that the solution in the former case
is so easy lead him to expect that in the second
(quite different in kind) case he can finish just as easily or almost as easily
is deceiving himself. There is no other. advice than, in one
form or another, to go through the rigorous treatment. \textsc{Plana}'s treatise
I have unfortunately still not been able, despite all my searching,
to find again. Another treatment of the problem, similar on the whole,
based on my fundamental formulas in \textsc{Benzenberg}'s book, was given by \textsc{Clausen} in
the Bulletins of the Petersburg Academy, which, however, I likewise cannot at
this moment cite more precisely.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{47b}\HistoricalHead{42}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[7.]\\[.7em]
\textsc{Gerling} to \textsc{Gauss}. Marburg, 28. January 1853.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{I was very pleased to read that you intend to have an apparatus constructed for \textsc{Foucault}'s
experiments. It is to be hoped that the experiments themselves will then also be conducted
with more seriousness and accuracy than, it seems to me, have hitherto been applied
to them. What I had previously prepared for this purpose, and, as
I flatter myself, prepared well, has now lain idle for over a year,
since the two conditions for its actual use, a permanent assistant
whom I could summon to help at any time, and my own
peace of mind, which for some time had been more or less disturbed but in the past year had been almost entirely
lost, and which is indispensable for sound work,
were both lacking.

I thank you very much for the detailed explanation
of why the theory of these experiments cannot be stated in a brief outline. —
In effect, you answer my question »What is to be assumed constant here?«
as follows: »Nothing is to be taken as constant except the attraction toward
\clearpage\SourceLeaf{48}\HistoricalHead{43}{R}{GERLING TO GAUSS.}
\noindent the center of the Earth and the distance from the point of suspension revolving uniformly
in a circle«. The origin of my question can in fact be traced
to quite a number of explanations that
bear more or less resemblance to the one you criticized, \textsc{Schaub}'s in
No. 838 [of the Astronomische Nachrichten]. Their aim, then, is
to prove that the angle swept out by the successive positions
of the meridian lines is to the angle made by the corresponding
successive positions of the meridian plane as \(\sin\varphi:1\).
But since this is only an elementary theorem of geometry, I asked how
this was connected with the \textls[120]{pendulum}, and because the specific difference
from the case \(\varphi=90^0\) was not clear to me, I put it as follows:
»For \(\varphi=90^0\) you say that the pendulum's plane of oscillation is constant, but what, then, is to be taken as constant
when \(\varphi<90^0\)? Until you explain this to me, I cannot
see that that geometrical theorem suffices for the problem«. — As for \textsc{Hansen}'s
treatise\ (which, I see, has since won a prize in Danzig), I am very
curious about it. He and my colleague \textsc{Stegmann},
as I hear, argued about the subject in Gotha in the fall of 1851; and the latter, when I
raised the above question with him, could give me no information at the time either. H.
will therefore presumably give due emphasis to the specific difference
you have indicated. — I have not yet seen \textsc{Clausen}'s treatise, but I shall,
as soon as I can go out again, look for it
in the library.

For enlightening me on the other subject, I owe you
no less thanks, although I am ashamed to realize that, had I paid closer
attention (particularly to the experiments at Schlebusch), I might perhaps after all
have come to see for myself how little reason there was
to share the scruples in question. This became particularly
clear to me when, as a result of your letter, I again looked up the relevant passages in \textsc{Benzenberg}
and \textsc{Reich}. — What was quite surprising, however, was the fact
that the result of \textsc{Reich}'s calculation was even found to be wrong. — I
imagine that it would be useful if you were, on some occa-\HistoricalFoot{}{6\textsuperscript{*}}
\clearpage\SourceLeaf{49}\HistoricalHead{44}{L}{PHYSICS. CORRESPONDENCE.}
\noindent sion, to have this published as well, for it is quite possible that many who, like
me, may have strayed onto the same wrong path would thereby be warned.
— On this occasion I take the liberty of asking one further question: is it due to a
lapse of my memory (which has unfortunately declined considerably) that
I think I read about 8 years ago that \textsc{Baily} too had repeated these experiments
or arranged for their repetition? — The repetition of
\textsc{Reich}'s other experiments on the density of the Earth by \textsc{Baily} is
quite clear in my memory. — Of the former, however, I have only a very dim
recollection.\quad .\ .\ .\ .\ .\ .\ .\ \hspace{.6em}.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{49b}\HistoricalHead{44}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[8.]\\[.7em]
\textsc{Gauss} to \textsc{Gerling}. Göttingen, 21. April 1853.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}My apparatus for \textsc{Foucauld}'s pendulum oscillations is complete in its
main parts; with it one will
be able, in any room, to make the effects of the rotation of the Earth on its axis apparent
in just a few seconds. Several other parts must, of course, still be added.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{49c}\HistoricalHead{44}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[9.]\\[.7em]
\textsc{Gauss} to \textsc{Alexander von Humboldt}. Göttingen, 10. May 1853.
\par\smallskip\rule{.72\textwidth}{.35pt}\\
{\small [Briefe zwischen A. v. \textsc{Humboldt} und \textsc{Gauss}, Leipzig 1877, S. 66.]}\\
\rule{.72\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ \hspace{.6em}.\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Recently I have been occupied with the construction of an apparatus
to carry out \textsc{Foucauld}'s experiments in a different form.
In these experiments, as \textsc{Foucauld} himself, \textsc{Secchi}, and others have carried
them out, I have regarded it as a great drawback that they require a room
such as is available in few places. \textsc{Secchi} has, if I am not
mistaken, a height of more than 100 feet, \textsc{Foucauld} one of more than 200,
\textsc{Garthe}\ 134 etc. in height. My apparatus can be used in any room,
\clearpage\SourceLeaf{50}\HistoricalHead{45}{R}{GAUSS TO ALEXANDER V. HUMBOLDT.}
\noindent and already shows the effect of the Earth's rotation after a short time in
the most striking way, but I hope (since it is still incomplete) to bring the parts still
missing, perhaps successively, to the point where everything appears with the utmost
elegance and precision.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{51}\NoSourceHead
\begin{center}
[D.]\\[.7em]
\textbf{[MISCELLANEOUS.]}\\[1.2em]
[1.]\\[.7em]
\textsc{Gauss} to \textsc{Bessel}. Göttingen, 27. January 1829.
\par\smallskip\rule{.72\textwidth}{.35pt}\\
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Berlin 1880, S. 488.]}\\
\rule{.72\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Only quite recently have I at last been able to begin again
to think about a piece of scientific work. I have taken up again various ideas I had
a long time ago concerning a treatment of
the theory of capillary action quite different from \textsc{Laplace}'s,
and I have already succeeded in realizing most of what I had previously
only envisaged as possible. I hope I shall manage to finish the part still
lacking as well, and, if only I am not too soon
interrupted again by other matters, to set out this subject in writing,
and I flatter myself that before long you will read the results
not without interest.

In connection with this, however, I have now also given the two treatises
by \textsc{Laplace} \textit{Th. de l’act. cap.}\ and \textit{Suppl. à la th. de l’act. cap.}\ 
closer study than I had before. In doing so, however, I was surprised
to come upon something on which I should like to hear your opinion,
if indeed you yourself have also made this subject
an object of your study.
\clearpage\SourceLeaf{52}\HistoricalHead{47}{R}{GAUSS TO BESSEL.}
\noindent\hspace*{\parindent}At bottom, \textsc{Laplace}'s theory has two cardinal points:
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{0pt}\setlength{\topsep}{0pt}}
\item[1)] the action of a meniscus on an infinitely narrow tube, which
he worked out in a very elegant manner, and from which the
fundamental equation for the surface follows easily;
\end{list}
\noindent\begin{minipage}[t]{.80\textwidth}\setlength{\parindent}{1.2em}
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{0pt}\setlength{\topsep}{0pt}}
\item[2)] the proposition that the angle of the surface of the liquid
with the vessel wall is constant (for the same liquid
and the same vessel material).
\end{list}
\noindent\hspace*{\parindent}This second proposition is assumed throughout the treatise.
\end{minipage}\hfill
\begin{minipage}[t]{.17\textwidth}\vspace{0pt}\centering
\GaussFigure{e-006}{\begin{tikzpicture}[x=1cm,y=1cm,line width=.55pt]
\draw (0,2.1) .. controls (.4,1.99) and (.8,1.99) .. (1.2,2.1) -- (1.2,1.94) -- (0,1.94) -- cycle;
\draw (.60,1.94) -- (.60,0);
\end{tikzpicture}}
\end{minipage}
\par\smallskip
\begin{list}{}{\setlength{\leftmargin}{5.2em}\setlength{\labelwidth}{4em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{.3em}\setlength{\topsep}{0pt}}
\item[pag. 20] »inclination which, \textls[120]{as has been seen}, must be the same for
all the planes«
\item[pag. 23] »and \(\theta'\) is, \textls[120]{as has been seen}, a quantity independent of this
semidiameter«
\item[pag. 14] in the second treat[ise] »the angle \(\tilde\omega\) is constant, as I
\textls[120]{have shown} in the theory cited«.
\end{list}
\noindent But in the whole of the first treatise \textls[120]{itself} I find not a word that
can serve \textls[120]{to prove} this. Thus what is meant can hardly be anything but
the passage in the introduction, pag. 5, where, however, I find the conclusion that the »planes
(in question) are equally inclined to their walls« by no means justified
in a satisfactory manner. I confess that this \textls[120]{principal part}
of \textsc{Laplace}'s theory is to my mind by no means worthy to stand beside
the precise mathematical justification of the rest, but seems rather to bear the character of the vague
notions one formerly had of the whole phenomenon.

To be sure, one might say that \textsc{Laplace} has to some extent
filled this gap in the second treatise. A comparison of the first method
of treating capillary tubes with the other in the second treatise
(which at bottom is surely nothing more than \textsc{Lalande}'s)
leads to a determination of the angle in question, pag. 18. But first,
this is surely an unworthy detour, and second, the constancy of the angle follows\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{*}) Moreover, various other objections might well be raised against this proof.}\endgroup from it
only for the very special case in which the vessel walls
form a \textls[120]{vertical} cylinder.

You would greatly oblige me if you would kindly let me know
your opinion on this soon. But the question is not to what
\HistoricalHead{47}{R}{GAUSS TO BESSEL.}\clearpage\SourceLeaf{53}\HistoricalHead{48}{L}{PHYSICS. CORRESPONDENCE.}
\noindent extent one can, by deeper investigation, raise this vague reasoning on pag. 5 of the introduction
to the dignity of a proof (for that is indeed my own
opinion), but whether in your judgment that reasoning \textls[120]{as it stands}
satisfies the legitimate demands that the geometer makes. The investigations
on pag. 44 sqq. actually yield, for the intended purpose,
no result at all.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{53b}\HistoricalHead{48}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[2.]\\[.7em]
\textsc{Gauss} to \textsc{Olbers}. Göttingen, 14. June 1830.
\par\smallskip\rule{.72\textwidth}{.35pt}\\
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II 2, 1909, S. 544.]}\\
\rule{.72\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Some time ago the observatory received from the \textsc{Duke of Sussex} an
inverted pendulum made by \textsc{Hardy}, about 4 times the size
of the one previously given by the same donor (G.G.A., 1820, S. 1866).
It has considerable sensitivity, even though \textsc{Hardy}'s hope that
one will be able to use it to measure the attraction of the sun, the moon, and mountains
or make it plainly evident is in part far too sanguine and in part meaningless.
With the ball in an intermediate position, a deflection of the
pointer by 1 line corresponds to an inclination of 24 seconds, or the sensitivity
is as great as that of an ordinary pendulum 34 times as long. What
interests me most about it is the precision with which one can determine the duration of the
oscillations, and the regularity with which the variation
in their duration follows the temperature. I shall carry out more experiments with it.
Here are some for which the Th[ermometer] was carefully noted:
\begin{center}
\begin{tabular}{c|c}
\hline\hline
Therm. & Duration of one\\
Centig. & oscillation\\
\hline\hline
\(15^0{,}8\) & \(3^{\mathrm{s}}{,}352\)\\
\(16\phantom{^0}{,}8\) & \(3\phantom{^{\mathrm{s}}}{,}364\)\\
\(18\phantom{^0}{,}2\) & \(3\phantom{^{\mathrm{s}}}{,}378\)\\
\(19\phantom{^0}{,}4\) & \(3\phantom{^{\mathrm{s}}}{,}395\)
\end{tabular}
\end{center}
\clearpage\SourceLeaf{54}\HistoricalHead{49}{R}{ENCKE TO GAUSS.}
\noindent\hspace*{\parindent}Of course, it is not insofar as the change in temperature affects the length of the
rod or the density of the air (this influence is all but
imperceptible), but insofar as it changes the elasticity of the spring, that it is the
agent, and I believe that this circumstance, which, as far as I know, has never yet been
investigated quantitatively, must be capable of being used to produce an entirely new kind of extremely
sensitive thermometer.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{54b}\HistoricalHead{49}{R}{ENCKE TO GAUSS.}
\begin{center}
[3.]\\[.7em]
\textsc{Encke} to \textsc{Gauss}. Berlin, 24 May 1842.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{Some months ago I received from the chief of the artillery a request
to state my views on the way in which the experimental results of the artillery
should be treated, so as on the one hand to obtain firing tables which
also give the possible deviations, and on the other hand, in future experiments,
to have a guide and to perfect the theory. It was
expressly remarked in this connection that it was desired that I should, if possible, make no use of the previous
ballistic theory, since it had proved inadequate.
As an example the following numbers were given, which,
as I learned later, belonged to a 50 pf. mortar, where the bomb measured about \(8\frac12\) inches
in diameter and the projectile was about 6 calibers long.
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c@{\quad}c@{}lrrrrr}
&&&\multicolumn{5}{c}{Elevation}\\
Charge && \multicolumn{1}{c}{(in paces)} & \(1^0\) & \(5^0\) & \(10^0\) & \(15^0\) & \(20^0\)\\
&\smash{\raisebox{-\normalbaselineskip}{\(\left\{\rule{0pt}{3\normalbaselineskip}\right.\)}}& Mean range & \(91{,}2\)&\(290{,}9\)&\(510{,}2\)&\(707{,}6\)&\(864{,}0\)\\
2 {℔} && »\quad longitudinal deviation & \(4{,}5\)&\(14{,}7\)&\(14{,}5\)&\(21{,}1\)&\(23{,}5\)\\
&& »\quad lateral deviation & \(0{,}5\)&\(1{,}0\)&\(1{,}9\)&\(3{,}7\)&\(3{,}9\)\\[.6em]
&\smash{\raisebox{-\normalbaselineskip}{\(\left\{\rule{0pt}{3\normalbaselineskip}\right.\)}}& Mean range & \(201{,}7\)&\(754{,}2\)&\(1303{,}1\)&\(1729{,}9\)&\(2212{,}0\)\\
5 {℔} && »\quad longitudinal deviation & \(14{,}8\)&\(22{,}7\)&\(34{,}3\)&\(26{,}5\)&\(41{,}4\)\\
&& »\quad lateral deviation & \(0{,}8\)&\(2{,}9\)&\(12{,}1\)&\(12{,}2\)&\(17{,}2\)\\[.6em]
&\smash{\raisebox{-\normalbaselineskip}{\(\left\{\rule{0pt}{3\normalbaselineskip}\right.\)}}& Mean range & \(358{,}0\)&\(1026{,}8\)&\(1716{,}8\)&\(2319{,}7\)&\(2832{,}4\)\\
{} && »\quad longitudinal deviation & \(22{,}1\)&\(19{,}7\)&\(30{,}9\)&\(45{,}9\)&\(38{,}1\)\\
&& »\quad lateral deviation & \(0{,}9\)&\(5{,}0\)&\(11{,}3\)&\(17{,}0\)&\(31{,}9\)
\end{tabular}
\end{center}
\HistoricalFoot{XI 1.}{7}
\clearpage\SourceLeaf{55}\HistoricalHead{50}{L}{PHYSICS. CORRESPONDENCE.}
\noindent At each elevation and charge 15 shots were fired. In all 225
shots.

The mean longitudinal deviation is to be understood thus: the difference
of a single shot from the mean of all is taken without regard to the sign
and the mean is formed from these. Likewise the mean lateral deviation,
where the actual direction is assumed to coincide with the mean
line of fire of shots of the same kind.

These observed errors seemed to me comparatively small, and they
have probably become so only because the position of the
center of gravity of the projectile has been taken into account exactly. One now determines
the position of the center of gravity by letting the balls
float on mercury. Probably in these experiments the center of gravity was
placed so that the line center of gravity of the outer figure and of the
mass coincides with the axis of the barrel. In other positions the
difference of the ranges is enormous. Experiments have been communicated to me in which
under similar conditions the range with the center of gravity below was 838,0
paces, but with the center of gravity above 1362,1 paces.

The attempt to bring the hitherto known ballistic formulas into agreement with these
numbers has not succeeded for me. If one
determines the constant of resistance and the initial velocity from any
two values, the remaining ones deviate much too strongly. I have
also tried another hypothesis, namely the assumption, which seems to me to lie in
the nature of the matter, that when the
ball issues from the muzzle the resistance is smaller than in the more distant
parts of the trajectory, inasmuch as one may assume that the air is set in motion in the same
sense as the ball and thus is not to be regarded as a
medium at rest. However, this too has not led to a
desired goal.

Accordingly, by the ordinary interpolation formulas, I have supplemented the trajectory
for the intermediate degrees of elevation and, in order to give an account of the longitudinal deviations
to some extent, determined the derivatives
with respect to changed elevation and charge numerically from the interpolation formulas,
and determined the mean change of these two elements
which would suffice to reproduce the longitudinal deviations. In
\clearpage\SourceLeaf{56}\HistoricalHead{51}{R}{ENCKE TO GAUSS.}
\noindent fact it turns out that one obtains the longitudinal deviations very nearly,
if one assumes a mean variation of about 3 minutes in the elevation, by
\(\frac1{50}\) of the charge. The lateral deviations are almost entirely
proportional to the range. Moreover I have recommended, if possible, keeping close to the
ballistic formulas, in order to obtain from them a form
which would make the interpolation more reliable than the general form of \textsc{Taylor}'s
series.

The same request had also been addressed to \textsc{Bessel}, and his expert opinion
has now been communicated to me. \textsc{Bessel} rejects all interpolation entirely, as
long as one has not obtained from the theoretical treatment of the problem a definite
form, and declares that the greatest errors would arise through
interpolation in the ordinary way, so that one
would have to regard each experiment, until the theoretical form is obtained, only as a single
isolated fact.

Now although I believe that this pronouncement was perhaps worded somewhat sharply
in order to drive home the necessity of understanding the theory,
since \textsc{Bessel} after all also, as the form that might possibly be applied,
if one were willing to expose oneself to these errors, cites ordinary interpolation
and develops it, the pronouncement has nevertheless surprised me, because I
in fact do not believe that the danger of very large errors exists
if one extends the experiments properly, lays less weight on the intervals at the
limits of the beginning and end, and does not go outside
the experimental values. In particular it struck me that he says
the form of \textsc{Taylor}'s series is, strictly, only for infinitely small intervals
to be applied.

Since the subject will probably be mentioned to me several more times
and since it in fact seems to me as if practice had here run ahead of
theory and the previous formulas were unable, within
the limits of error that occur, to reproduce the observed values,
I should almost like to ask you, most esteemed Court Councilor, to devote to this subject
a few moments and kindly, at some opportunity, to communicate to me your
view on it. Large sums are spent on the experiments,
and it would not be impossible that, if a satisfactory theory
\HistoricalFoot{}{7\textsuperscript{*}}
\clearpage\SourceLeaf{57}\HistoricalHead{}{L}{PHYSICS. CORRESPONDENCE.}
\noindent were established, the experiments could be so arranged that the law
of resistance would thereby receive new light.\quad .\ .\ .\ .\ .\ .\ .\ .\}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{57b}\HistoricalHead{}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[4.]\\[.7em]
\textsc{Gauss} to \textsc{Encke}. Göttingen, 15 August 1842.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}For your communication of the artillery experiments I am very grateful to you.
\textsc{Bessel}'s verdict is unquestionably too harsh. There are without doubt many
cases where one may usefully subject observed numbers, even without having mastered them
by a theory, to an interpolation, insofar as
one has, of the actual reliability of all those observed numbers, a
complete conviction. On the other hand it cannot be denied that
precisely this conviction, especially with somewhat more intricate subjects,
may lack its full vividness unless one penetrates their interconnection
with an insight into their theory. I confess that the
numbers communicated to me nevertheless leave me with much doubt about their reliability, despite
their agreement among themselves; in particular it seems to me not at all
conceivable that the range from \(15^0\) to \(20^0\) of elevation should increase more
than from \(10^0\) to \(15^0\), as, with a charge of 5 pounds, the numbers communicated to me
give: 1303,1 1729,9 2212,0.

In order to form a judgment on this, one would have to know all the details of the experiments
exactly. Incidentally, I confess that it seems to me that from experiments
which are made \textls[120]{merely} in this way not much can come out.
\par\noindent\begin{minipage}[t]{.42\textwidth}\vspace{0pt}\centering
\GaussFigure{e-007}{\begin{tikzpicture}[x=.008cm,y=-.008cm,line width=.55pt]
\draw (99,382) .. controls (215,237) and (327,85) .. (546,43);
\draw (159,330) -- (211,246);
\draw (250,184) -- (291,139);
\draw (50,426) -- (90,376) -- (105,388) -- (65,439) -- cycle;
\draw (33,451) -- (50,430) -- (59,438) -- (42,459) -- cycle;
\draw (27,465) -- (35,454) -- (41,459) -- (32,470);
\draw (24,465) -- (33,461) -- (37,470) -- (30,476) -- cycle;
\end{tikzpicture}}
\end{minipage}\hfill
\begin{minipage}[t]{.55\textwidth}\vspace{0pt}\setlength{\parindent}{1.2em}
\noindent One should, I think, devise means
of obtaining from each shot \textls[120]{more} results
than merely the range. I
should think, e.g., that it would well be feasible
to obtain several tangents of the trajectory with
great precision if, at the rear,
observers were stationed at a suitable distance
with instruments for measuring altitudes.
Perhaps even from
the side usable observations could be
\end{minipage}
\clearpage\SourceLeaf{58}\HistoricalHead{53}{R}{GAUSS TO ENCKE.}
\noindent made, if the placing of the observers and instruments were suitably
arranged. \textsc{Schumacher} wrote to me 2 years ago\ that in the collection
of the Russian General Staff in St. Petersburg there are 155 \textsc{Ertel} theodolites.
I do not know whether the Prussian one possesses just as many. But
with one or a \textls[120]{couple of dozen} theodolites I would have every shot
followed, and I should think that, if one went about it properly, the trajectory
would have to be capturable at many points. I would only
use stronger elevations. Once one is master of the curves and
of the laws of motion, one can find what is needed for small elevations better
by calculation than by experiment.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{58b}\HistoricalHead{53}{R}{GAUSS TO ENCKE.}
\begin{center}
[5.]\\[.7em]
\textsc{Gauss} to \textsc{Schumacher}.
\par\smallskip\rule{.78\textwidth}{.35pt}\\
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, Altona 1860, S. 220.]}\\
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Some time ago you announced in the A[stronomischen] N[achrichten]\ that you had received from England a lens in order to repeat \textsc{Brown}'s
experiments on the life of matter. What, I wonder, has been the result
of this repetition.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{58c}\HistoricalHead{53}{R}{GAUSS TO ENCKE.}
\begin{center}
[6.]\\[.7em]
\textsc{Schumacher} to \textsc{Gauss}. [Altona,] 30 December 1829.
\par\smallskip\rule{.78\textwidth}{.35pt}\\
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, Altona 1860, S. 221.]}\\
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{The \textls[120]{motion} of all matter, i.e. of matter ground as finely as possible,
I have \textls[120]{certainly} seen, and I will send you the microscope for it
by the next post, since for this one I cannot get finished
with the packing.\quad \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\}}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{59}\HistoricalHead{54}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[7.]\\[.7em]
\textsc{Schumacher} to \textsc{Gauss}. Altona, 1830, January 5.
\par\smallskip\rule{.78\textwidth}{.35pt}\\
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, Altona 1860, S. 221.]}\\
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent\hspace*{\parindent}\{Enclosed you receive, my dearest friend!
\begin{list}{}{\setlength{\leftmargin}{1.8em}\setlength{\labelwidth}{1.3em}\setlength{\labelsep}{.5em}\setlength{\listparindent}{1.2em}\setlength{\itemsep}{.3em}\setlength{\topsep}{0pt}}
\item[1)] \textsc{Pritshard}'s sapphire lens. It is protected by a brass cap
screwed over it.
\item[2)] \textsc{Dollond}'s stand for it, whose simple mechanism needs no explanation,
along with a plane glass, on which to put a small drop of any matter ground as finely
as possible and dissolved in water.
\item[3)] A test object, which is among the most difficult tests of microscopes.
It is a scale from the wings of the yellow cabbage butterfly between
glass and mica. The side with the mica must of course
be turned toward the microscope, because otherwise, on account of the thickness
of the glass, one cannot come close enough.

It appears \raisebox{-.6em}{
\GaussFigure{e-008}{
}
} composed of longitudinal stripes which have
dots.
\item[4)] In a tin box, a solution of gamboge in water
between glass and mica, and sealed airtight with oil varnish,
which \textsc{Nehus} bought about 3 months ago in London (from \textsc{Cary}). It
is meant to prove thereby that by the evaporation of the water the
motion of the atoms is \textls[120]{not} produced, and it also keeps off the
influence of local motions due to changes of temperature more than
if the drop were open. Although in London it was believed that this
device could secure the motion of the atoms for 14 days, the motion
is still now at several places as lively in it as at the beginning.
At other places, on the other hand, which have probably dried up,
everything is dead. You will easily find the living (or better, mobile)
atoms.\quad \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\}}
\end{list}
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\HistoricalHead{54}{L}{PHYSICS. CORRESPONDENCE.}\clearpage\endgroup

\clearpage\begingroup\pdfbookmark[0]{[MAGNETISM AND GALVANISM.]}{en-div-60-0}\hypertarget{en-div-60-0}{}\zlabel{en-div-60-0}\SourceLeaf{60}\NoSourceHead
\begin{center}
{\Large [MAGNETISM AND GALVANISM.]}\\[1.5em]
{\large [OFFICIAL REPORT.]}\par
\end{center}
\noindent\hspace*{3em}To
\begin{center}the Royal University Board of Curators.\end{center}
\begin{center}\textls[80]{Submission by Court Councillor \textsc{Gauss} in Göttingen, concerning the need for a
separate facility for magnetic observations.}\end{center}
\noindent\hspace*{\parindent}Among the subjects in which the natural scientists of the present
century take the keenest interest, the theory of magnetism occupies,
if not the first place, then one of the first, and over the
past twelve years, through the great discoveries of \textsc{Oersted}, \textsc{Ampère},
\textsc{Arago}, and \textsc{Faraday} concerning the wondrous bond that
links that theory with that of electricity and galvanism,
this interest has been heightened still further. Almost more important, however,
than the brilliant addition of unexpected facts that
have been discovered in these fields is the circumstance that here too experiments are becoming capable of an exactness
far surpassing all that went before, and their simple fundamental laws of truly
mathematical precision, so that the barrier between
physics properly so called and applied mathematics is here too (as
it did long ago in the theory of motion and optics) beginning to give way, and the more penetrating
treatment is beginning to fall to the mathematician.

The latter is most notably the case as regards
observations concerning terrestrial magnetism, on which the most refined observations
\clearpage\SourceLeaf{61}\HistoricalHead{56}{L}{PHYSICS, OFFICIAL REPORT.}
\noindent are really such as only those mathematicians who are familiar with the most refined means of observation,
that is, practical astronomers, can be expected
to make. Yet what an individual can contribute is always limited by his station,
and a substantial advance in our understanding in this
most interesting field can be achieved only through the united efforts of many,
at \textls[120]{many points} on our globe. Mr. \textsc{von Humboldt}
has already given a great impetus to this, and has begun to establish an agreement
which, for the good of science, it is to be hoped
will spread as widely as possible. At his own expense he has erected in
Berlin a separate building for magnetic observations, in
the construction of which no iron whatsoever was used, and has equipped it with
costly instruments made by \textsc{Gambey} in Paris: here
continual observations are made, especially of the magnetic declination
and its highly remarkable, one may say enigmatic, daily
and hourly change. Yet these observations acquire
their greatest importance only because Mr. \textsc{von Humboldt} has used his extensive
connections and continues to use them to arrange for similar, coordinated
and simultaneous observations with just such means at a
large number of other places at the remotest points of the earth.
At present such observations are being made in Freiberg in Sachsen, in Paris, at many
points of the Russian Empire, e.g., Petersburg, Moskwa, Nicolajew; even
in Peking and Südamerika, and several interesting results have already
emerged from this agreement.

About a year ago Mr. \textsc{von Humboldt}, in a letter
to our Prof. \textsc{Weber}, communicated some information on this matter, with the request
that Göttingen too should take part in this plan, its Board of Curators
being always glad to further whatever is beneficial to the sciences. Also enclosed with that
letter were the prices of the instruments as supplied by \textsc{Gambey} in Paris
and used at the other places mentioned:
these prices amounted to about 4000 francs. When Prof. \textsc{Weber}
showed me this letter at the time, I could not fail to recognize how very desirable
it would be for Göttingen too to take part in these creditable endeavors,
yet I had to consider it advisable to defer a proposal to that effect for the time being,
since I myself was just then engaged in experiments
\clearpage\SourceLeaf{62}\HistoricalHead{57}{R}{ON A FACILITY FOR MAGNETIC OBSERVATIONS.}\HistoricalFoot{XI1.}{8}
\noindent to make substantial improvements in the very foundations of the magnetic apparatus.

I have sought to bring these efforts of mine, in which I have been assisted in many ways by Prof. \textsc{Weber},
to maturity in the course of the year 1832:
my expectations have not merely been fulfilled but far exceeded,
and I have already applied the apparatus I have set up to a study of the
intensity of terrestrial magnetism, which forms the subject of a lecture I
gave before the Royal Society on 15. Dec. of last year.
A report on this lecture in the local learned notices\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{As I have just learned, Mr. \textsc{von Humboldt} has done this notice the honor of translating it into French himself for more rapid circulation in Frankreich.}\endgroup\ I have the honor
to enclose, since it can serve to give a general idea of
the new apparatus and its performance, and also
indicates the circumstances that in the present facility --- as in \textls[120]{any other}
not specially designed for similar purposes --- make it impossible
for results that are entirely pure and worthy of the exactness of the means
to be obtained.

I believe that I have now brought my work to such maturity
that I can apply to the Royal University Board of Curators for the erection of a separate
building for the various observations relating to terrestrial magnetism.
I would be neglecting a duty to
the local learned institution if I did not now draw attention to the opportunity
for Göttingen not only to take its place with credit
in the ranks of other similar installations already in existence and continually increasing in number,
but also, by entirely new methods and means,
to light the way for the others.

In such a facility, the observations to be made first and foremost
would be those for which the establishments erected by Mr. \textsc{von Humboldt}
and those erected at his instigation are intended, namely:

1. the regular observations, to be made several times every day at fixed hours,
of the variation of the magnetic declination. These
Prof. \textsc{Harding} would as a rule be glad to undertake.
\clearpage\SourceLeaf{63}\HistoricalHead{58}{L}{PHYSICS, OFFICIAL REPORT.}\HistoricalFoot{}{}
\noindent\hspace*{\parindent}2. Similar observations on specified days agreed upon by all the observers in
the various parts of the world (eight a year), every quarter
of an hour, or at least every hour. Since these
each time cover two days and one night in succession, they can be carried out only by
dividing them among several persons; besides Prof. \textsc{Harding}
and me, Prof. \textsc{Weber} will always be glad to take part, and in this work
the assistance of one or another gifted student can also always
be counted on.

In addition, I would myself from time to time
make the much more delicate determination, only now becoming possible,
of the absolute magnetic intensity.

Finally, this installation
would serve for almost innumerable other magnetic, galvano-magnetic, and electromagnetic observations and measurements,
and many a hitherto obscure part of these theories could surely thereby
be clarified.

A further advantage of the apparatus I have set up is
that it entails only slight expense by comparison. The price given above
for the instruments used by Mr. \textsc{von Humboldt} and at the other places
is thus entirely avoided here, and it is
only a question of the building. To be sure, only an apparatus of considerably larger dimensions
than any I have hitherto used would be fully worthy of a separate facility fitted out wholly for this
purpose; but even
apparatus of such considerably larger dimensions would entail only slight
expense, which need not be taken into account at all here but
could quite properly be charged to the regular minor expenses of the observatory.
Of the two pieces of apparatus already on hand,
one could perhaps soon be turned over to the physics cabinet,
while the other would continue to serve for all kinds of necessary comparative measurements
as before.\quad .\ .\ .\ .\hspace{1.1em}.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

Göttingen, 29. January 1833.
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{64}\NoSourceHead\HistoricalFoot{}{8\textsuperscript{*}}
\begin{center}
{\Large POSTHUMOUS PAPERS.}\\[1.3em]
{\large [CALCULATION OF MAGNETIC FORCES.]}\par\medskip
\rule{.86\textwidth}{.35pt}\\
{\small [From Handbuch 15, Ba, Opuscula varii argumenti.\quad Volumen primum.\quad Brunovici 1800.]}\\
\rule{.86\textwidth}{.35pt}\\[.8em]
[1.]
\end{center}
\noindent{\small [S. 174]}
\begin{center}\textbf{Elegant construction for the magnetic deflection.}\end{center}
\begin{center}
\GaussFigure{e-009}{\begin{tikzpicture}[x=.022cm,y=.022cm,line width=.55pt]
\coordinate (B) at (0,0);\coordinate (C) at (67,126);
\coordinate (D) at (198,0);\coordinate (A) at (301,0);
\draw (B)--(C)--(A);\draw (C)--(D);\draw (B)--(339,0);
\draw (263,10)--(263,-7)--(339,-7)--(339,10);
\node[below left,inner sep=1pt] at (B) {$B$};
\node[above,inner sep=1pt] at (C) {$C$};
\node[below,inner sep=1pt] at (D) {$D$};
\node[below,inner sep=2pt] at (301,-7) {$A$};
\node[below,inner sep=1pt] at (263,-7) {$\scriptstyle N$};
\node[below right,inner sep=1pt] at (339,-7) {$\scriptstyle S$};
\end{tikzpicture}}
\end{center}
\noindent\hspace*{\parindent}\begin{tabular}{@{}ll@{}}
\(A\)&center of a magnet\\
\(SN\)&direction of its axis\\
\(AB\)&its prolongation\\
\(C\)&an element of free magnetism\\
\(CB\)&perpendicular to \(AC\)\\
\multicolumn{2}{@{}l@{}}{\(AD=\frac{1}{3}AB\)}
\end{tabular}\par
Then, if the magnetism at \(C\) is southern, it is attracted in the
direction \(CD\); if it is northern, it is repelled in the opposite direction
with an intensity
\[
=\frac{DC}{AD\mathpunct{.}AC^3}\times M,
\]
\noindent where \(M\) is the static moment of the free magnetism of the magnet at \(A\).
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{65}\HistoricalHead{60}{L}{PHYSICS. POSTHUMOUS PAPERS.}
\begin{center}[2.]\end{center}
\noindent{\small [S. 185]}
\begin{center}\textbf{Calculation of the effect of a magnet \(SN\) at a great distance \(AP=r\).}\end{center}
\begin{center}
\GaussFigure{e-010}{\begin{tikzpicture}[x=.020cm,y=.020cm,line width=.55pt]
\coordinate (A) at (301,0);\coordinate (P) at (113,105);\coordinate (Q) at (48,219);
\draw (A)--(P);
\draw[dash pattern=on 2pt off 2.7pt] (P)--(-4,174);
\draw[dash pattern=on 2pt off 2.7pt,->] (P)--(Q);
\draw[dash pattern=on 2pt off 2.7pt] (A)--(235,111);
\draw[dash pattern=on 2pt off 2.7pt] (-10,0)--(267,0);
\draw (267,0)--(335,0);\draw (267,8)--(267,-7)--(335,-7)--(335,8);
\node[above,inner sep=1pt] at (Q) {$Q$};
\node[above right,inner sep=1pt] at (P) {$P$};
\node[above right,inner sep=1pt] at (235,111) {$P'$};
\node[below,inner sep=1pt] at (301,-7) {$A$};
\node[below,inner sep=1pt] at (267,-7) {$\scriptstyle N$};
\node[below right,inner sep=1pt] at (335,-7) {$\scriptstyle S$};
\node at (234,14) {$\scriptstyle u$};\node at (72,145) {$\scriptstyle v$};
\end{tikzpicture}}
\end{center}
\noindent\begin{tabular}{@{}p{.10\textwidth}p{.86\textwidth}@{}}
\(u\)&angle between \(AN\) and \(AP\)\\
\(PQ\)&direction of the force which acts at \(P\) on positive magn. fluid\\
\(v\)&angle between the extension of \(AP\) and \(PQ\)
\end{tabular}\par
\noindent \(u\) and \(v\) are counted in the same direction (both from left to right
\begin{center}or both the other way round)\end{center}
\noindent\begin{tabular}{@{}p{.10\textwidth}p{.86\textwidth}@{}}
\(m\)&moment of the magnetism of the magnet \(SN\)\\
\(SN\)&its magn[etic] axis
\end{tabular}\par
\indent Then
\[\operatorname{tang}v=\tfrac12\operatorname{tang}u\]
\noindent Strength of the force
\[
\begin{aligned}
&\frac{m}{r^3}\surd(4\cos u^2+\sin u^2)\\
={}&\frac{m}{r^3}\surd(3\cos u^2+1)\\
={}&\frac{m}{r^3}\surd(4-3\sin u^2)\\
={}&\frac{m}{r^3}\surd(\tfrac52+\tfrac32\cos2u).
\end{aligned}
\]
\noindent This force can be resolved into two in three different ways.
\par\medskip
\noindent\begin{tabular}{@{}p{.06\textwidth}cp{.66\textwidth}@{}}
I.&\(\dfrac{m}{r^3}\)&parallel to \(NS\),\\[.6em]
&\(\dfrac{3m\cos u}{r^3}\)&in the direction \(AP\).
\end{tabular}\par\smallskip
\noindent{\small [S. 186]}\par\smallskip
\noindent\begin{tabular}{@{}p{.06\textwidth}ll@{}}
II.&\(\dfrac{2m}{r^3}\cos u\)&along \(AP\),
\end{tabular}
\clearpage\SourceLeaf{66a}\HistoricalHead{61}{R}{CALCULATION OF MAGNETIC FORCES.}
\noindent\begin{tabular}{@{}p{.06\textwidth}cp{.69\textwidth}@{}}
&\(\dfrac{m}{r^3}\sin u\)&in the direction perpendicular to it, or the direction which
makes the angle \(u+90^0\) with \(AN\).\\[.6em]
III.&\(\dfrac{3m}{2r^3}\)&along \(AP'\), where \(NAP=PAP'\),\\[.6em]
&\(\dfrac{m}{2r^3}\)&parallel to \(SN\).
\end{tabular}
\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{66b}\HistoricalHead{61}{R}{CALCULATION OF MAGNETIC FORCES.}
\begin{center}
[3.]\par\medskip\rule{.86\textwidth}{.35pt}\\
{\small [From Handbook 19, Be, Kleine Aufsätze aus verschiedenen Theilen der Mathematik.\\
Begun in March 1809, S. 185.]}\\
\rule{.86\textwidth}{.35pt}
\end{center}
\noindent\hspace*{\parindent}The one condition between declinations and intensities can most
simply be represented analytically as follows.

Let the coordinates of three places be \(x,y;\ x',y';\ x'',y''\); the partial
horizontal magnetic forces at these places \(\xi,\eta;\ \xi',\eta';\ \xi'',\eta''\). Then
\[
\begin{aligned}
0={}&\xi x'+\xi'x''+\xi''x-\xi x''-\xi'x-\xi''x'\\
&{}+\eta y'+\eta'y''+\eta''y-\eta y''-\eta'y-\eta''y'.
\end{aligned}
\]
\noindent Geometrically as follows:
\par\indent Let, on going around the perimeter triangle which the three
points 0, 1, 2 form, the three sides be \(r'',r,r'\), their azimuths \(A'',A,A'\); the
three declinations \(\delta,\delta',\delta''\); the three horizontal intensities \(h,h',h''\); then
\[
0=rh\cos(A-\delta)+r'h'\cos(A'-\delta')+r''h''\cos(A''-\delta'').
\]
\noindent NB. the declinations are to be taken with respect to One definite meridian.
\SourceLeaf{67a}\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{67b}\HistoricalHead{62}{L}{PHYSICS. POSTHUMOUS PAPERS.}
\begin{center}
\rule{.25\textwidth}{.35pt}\\
{\small [From Handbook 15, Ba.]}\\
\rule{.25\textwidth}{.35pt}\\[.8em]
[4.]
\end{center}
\noindent{\small [S. 191]}
\begin{center}\textbf{Strength of an induction impulse.}\end{center}
\noindent\hspace*{\parindent}Let \(a\) be the elongation to which the needle would be driven
if there were no damping. \(\varphi,\theta\) in the meaning of the Res. 1837.

Then one obtains
\begin{center}
\GaussNewcommand{\arraystretch}{2.5}
\begin{tabular}{ll}
first actual elongation&\( +a\theta^{\frac12-\frac{\varphi}{\pi}}\),\\
second&\( -a\theta^{\frac32-\frac{\varphi}{\pi}}\),\\
third&\( +a\theta^{\frac52-\frac{\varphi}{\pi}}\)
\end{tabular}\\
u.s.w.\par\medskip
\begin{tabular}{ll}
hence first arc of oscillation&\(a(1+\theta)\theta^{\frac12-\frac{\varphi}{\pi}}\),\\
second&\(a(1+\theta)\theta^{\frac32-\frac{\varphi}{\pi}}\).
\end{tabular}
\end{center}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{67c}\HistoricalHead{62}{L}{PHYSICS. POSTHUMOUS PAPERS.}
\begin{center}[5.]\end{center}
\noindent{\small [S. 187]}
\begin{center}\textbf{Calm transition to another state of equilibrium.}\end{center}
\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{}}
Two time intervals \(t,t'\)\\
Period of oscillation \(T\)\\
Logarithmic decrement \(\lambda\)\\
\(R\) quadrant
\end{tabular}
\clearpage\SourceLeaf{68a}\HistoricalHead{63}{R}{CALCULATION OF MAGNETIC FORCES.}
\indent Let
\[
P=\frac{2Rt}{T},\quad Q=\frac{2Rt'}{T},
\]
\[
\log p=-\frac{\lambda}{[2R]}P,\quad\log q=+\frac{\lambda}{[2R]}Q,
\]
\noindent Equations:
\[
\begin{aligned}
p\cos P+q\cos Q&=1,\\
p\sin P&=q\sin Q.
\end{aligned}
\]
\begin{center}
\GaussFigure{e-011}{\begin{tikzpicture}[x=.018cm,y=.018cm,line width=.55pt]
\draw (0,0)--(133,82)--(193,4)--cycle;
\node[above left,inner sep=1pt] at (67,45) {$q$};
\node[above right,inner sep=1pt] at (164,48) {$p$};
\node[below,inner sep=1pt] at (99,2) {$1$};
\node at (34,15) {$Q$};\node at (174,16) {$P$};
\end{tikzpicture}}
\end{center}
\noindent Hence
\[
\frac{1+pp-qq}{2p}=\cos P,\quad
\frac{1+qq-pp}{2q}=\cos Q,
\]
\[
\cos(P+Q)=\frac{pp+qq-1}{2pq}.
\]
\noindent{\small [S. 186]}\par
\noindent The problem that stands on the following page [of the Handbook, see the preceding]
is reduced to the following equation with \textls[120]{one} unknown quantity \((P)\)
(because \(p=10^{-\lambda P}\))
\[
\frac{\log(1-2p\cos P+pp)}{\operatorname{Arc\,tg}\dfrac{p\sin P}{1-p\cos P}}=\frac{\lambda}{R}.
\]
\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{68b}\HistoricalHead{63}{R}{CALCULATION OF MAGNETIC FORCES.}
\begin{center}
\rule{.25\textwidth}{.4pt}\\
\textbf{[From Handbook 19, Be.]}\\[-.3ex]
\rule{.25\textwidth}{.4pt}
\end{center}
\begin{center}[6.]\end{center}
\noindent{\small [S. 199]}
\begin{center}\textbf{Problem.}\end{center}
\indent To arrange five commutations of the galvanic current in such a way that two
needles located in the circuit afterwards have oscillations just as large
as before.

Let \(\dfrac{180^0}{n},\ \dfrac{180^0}{n'}\) be the times of oscillation of the two needles,
\[
T-t,\ T-u,\ T,\ T+u',\ T+t'
\]
\clearpage\SourceLeaf{69a}\HistoricalHead{64}{L}{PHYSICS. POSTHUMOUS PAPERS.}
\noindent the instants of the five commutations. The prescribed condition
requires that
\[
\begin{array}{r@{}c@{}l}
\cos nt-\cos nu&{}+1{}&-\cos nu'+\cos nt'=0,\\
\sin nt-\sin nu&&+\sin nu'-\sin nt'=0,\\
\cos n't-\cos n'u&{}+1{}&-\cos n'u'+\cos n't'=0,\\
\sin n't-\sin n'u&&+\sin n'u'-\sin n't'=0.
\end{array}
\]
\noindent The second and fourth equations are satisfied by putting \(u'=u,\)
\(t'=t\). We accordingly have
\[
\begin{aligned}
\cos nu-\cos nt&=\tfrac12,\\
\cos n'u-\cos n't&=\tfrac12,
\end{aligned}
\]
\noindent from which \(t\) and \(u\) can easily be determined by trials. Thus one finds
for the periods of oscillation \(20^{\prime\prime}6\) and \(43^{\prime\prime}1\)
\[
t=21^{\prime\prime}00,\quad u\mathpunct{.}=13^{\prime\prime}72.
\]
\noindent The times of the commutations thus succeed one another as follows
\[
0;\ 7^{\prime\prime}28;\ 21^{\prime\prime}00;\ 34^{\prime\prime}72;\ 42^{\prime\prime}00.
\]
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{69b}\HistoricalHead{64}{L}{PHYSICS. POSTHUMOUS PAPERS.}
\begin{center}[7.]\end{center}
\noindent{\small [S. 214]}
\begin{center}\textbf{Induced mixed motion.}\end{center}
\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{\quad}l@{}}
Period of oscillation of the inducing bar&\(\dfrac{180^0}{n}=60^{\prime\prime}4\)\\[1ex]
Period of oscillation of the passive bar&\(\dfrac{180}{N}=20^{\prime\prime}6\)
\end{tabular}\par
\indent Thereby the following mixed motion is induced, if the connection
begins at the time \(\theta\), and at the time \(0\) the inducing bar passes with positive
motion through the middle:
\[
\begin{aligned}
&(N\cos n\theta\sin N\theta-n\sin n\theta\cos N\theta)\sin Nt\\
&+(N\cos n\theta\cos N\theta+n\sin n\theta\sin N\theta)\cos Nt\\
&-N\cos nt.
\end{aligned}
\]
\noindent If one breaks the connection at the time \(\theta'\) and closes it again at the time
\(\theta''\), then the mixed motion afterwards is
\clearpage\SourceLeaf{70}\HistoricalHead{65}{R}{CALCULATION OF MAGNETIC FORCES.}\HistoricalFoot{XI1.}{9}
\[
\begin{aligned}
&\left\{\begin{aligned}
&N\cos n\theta\sin N\theta-n\sin n\theta\cos N\theta\\
&-N\cos n\theta'\sin N\theta'+n\sin n\theta'\cos N\theta'\\
&+N\cos n\theta''\sin N\theta''-n\sin n\theta''\cos N\theta''
\end{aligned}\right\}\sin Nt\\[1ex]
&+\left\{\begin{aligned}
&N\cos n\theta\cos N\theta+n\sin n\theta\sin N\theta\\
&-N\cos n\theta'\cos N\theta'-n\sin n\theta'\sin N\theta'\\
&+N\cos n\theta''\cos N\theta''+n\sin n\theta''\sin N\theta''
\end{aligned}\right\}\cos Nt\\[1ex]
&-N\cos nt.
\end{aligned}
\]
\noindent In order to make the coefficients of \(\sin Nt\) and \(\cos Nt\) vanish, it is
simplest to put
\[
\begin{aligned}
\theta&=-u,\\
\theta'&=0,\\
\theta''&=+u
\end{aligned}
\]
\noindent whereby the first condition is satisfied of itself, and
the second still requires:
\[
N(2\cos nu\mathpunct{.}\cos Nu-1)+n\mathpunct{.}2\sin nu\mathpunct{.}\sin Nu=0
\]
\noindent or
\[
(N+n)\cos(N-n)u+(N-n)\cos(N+n)u=N.
\]
\noindent For our numbers one obtains
\[
\begin{alignedat}{2}
(N+n)u&=0^{\mathrm R}{,}977766\qquad&Nu&=0^{\mathrm R}{,}729095\\
(N-n)u&=0^{\phantom{\mathrm R}}{,}480425&nu&=0^{\phantom{\mathrm R}}{,}248671\\
&&u&=7^{\prime\prime}5096.
\end{alignedat}
\]
\SourceLeaf{71a}\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}\endgroup

\clearpage\begingroup\SourceLeaf{71b}\HistoricalHead{66}{L}{PHYSICS. POSTHUMOUS PAPERS.}
\begin{center}[8.]\end{center}
\noindent{\small [S. 207]}
\begin{center}\textbf{[Recoil method.]}\end{center}
\indent The course of the elongations, with induction impulses applied alternately,
can be represented most clearly as follows:
\par\noindent\hspace*{\parindent}\(\log\dfrac1{\mu\mu}=\text{Decrem. Logarithm.}\)
\par\noindent\hspace*{\parindent}\(x\) effect of an elongation impulse
\par\noindent\hspace*{\parindent}Elongations (to be added to the natural position of rest):
\[
\begin{aligned}
&-\frac{\mu^3}{1+\mu^4}x+e\\[1ex]
&-\frac{\mu}{1+\mu^4}x-e\mu\mu\\[1ex]
&+\frac{\mu^3}{1+\mu^4}x+e\mu^4\\[1ex]
&+\frac{\mu}{1+\mu^4}x-e\mu^6\\[1ex]
&-\frac{\mu^3}{1+\mu^4}x+e\mu^8\\[1ex]
&-\frac{\mu}{1+\mu^4}x-e\mu^{10}
\end{aligned}
\]
\begin{center}etc.\end{center}
\clearpage\SourceLeaf{72a}\HistoricalHead{67}{R}{CALCULATION OF MAGNETIC FORCES.}
\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}\endgroup

\clearpage\begingroup\SourceLeaf{72b}\HistoricalHead{67}{R}{CALCULATION OF MAGNETIC FORCES.}\HistoricalFoot{}{9\textsuperscript{*}}
\begin{center}[9.]\end{center}
\noindent{\small [S. 217]}
\begin{center}\textbf{Calculation of damped motions of the magnetic needle.}\end{center}
\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{}}
\(T\) period of oscillation (increased)\\
\(a:b\) ratio of decrease of the arcs\\
\(t,t+T\) times of observation\\
\(A,A+\Delta\) position\\
\(k\) modulus of the Brigg. log.
\end{tabular}\par
\indent Then the position \(A+\dfrac{a}{a+b}\Delta\) holds for the time
\[
t+\left(\frac{a}{a+b}-\frac{2\log\left(\dfrac ab\right)}{k\left(\pi^2+\left[\dfrac1{k^2}\right]\left(\log\dfrac ab\right)^2\right)}\right)
\]
\noindent or, if one
\[
\frac{\log\dfrac ab}{k\pi}=\operatorname{tg}\varphi
\]
\clearpage\SourceLeaf{73a}\HistoricalHead{68}{L}{PHYSICS. POSTHUMOUS PAPERS.}
\noindent puts, where \(T\cos\varphi\) then becomes the undamped period of oscillation,
\[
t+\left(\frac{a}{a+b}-\frac{\sin2\varphi}{\pi}\right)T.
\]
\noindent[Numerical examples follow here.]
\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{73b}\HistoricalHead{68}{L}{PHYSICS. POSTHUMOUS PAPERS.}
\begin{center}[10.]\end{center}
\noindent{\small [S. 207]}
\begin{center}\textbf{Rotary commutators with three tracks.}\end{center}
\begin{center}
\GaussFigure{e-012}{\begin{tikzpicture}[x=.011cm,y=.011cm,line width=.55pt]
\draw (0,140)--(1020,140);
\draw (0,70)--(1020,70);
\draw (68,3)--(938,3);
\draw (73,140)--(73,70) (377,140)--(377,70) (661,140)--(661,70);
\draw (241,70)--(241,3) (519,70)--(519,3) (804,70)--(804,3);
\foreach \x/\y in {158/140,91/70,268/70,158/3}{\draw[fill=white] (\x,\y) circle[radius=7];}
\node[above,inner sep=1pt] at (158,147) {$a$};
\node[below,inner sep=1pt] at (91,63) {$b$};
\node[below,inner sep=1pt] at (268,63) {$c$};
\node[below,inner sep=1pt] at (158,-4) {$d$};
\foreach \x/\y in {239/140,518/140,802/140,155/70,307/70,447/70,588/70,730/70,874/70,377/3,659/3}{
  \draw[white,line width=2pt] (\x,\y-7)--(\x,\y+7);
  \draw (\x-2.4,\y-8)--(\x-2.4,\y+8) (\x+2.4,\y-8)--(\x+2.4,\y+8);
}
\end{tikzpicture}}
\end{center}
\indent The red lines represent metal tracks, along which
the ends of four metal wires \(a,b,c,d\) move simultaneously; the black cuts
are interruptions in the metallic continuity.
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{73c}\HistoricalHead{68}{L}{PHYSICS. POSTHUMOUS PAPERS.}
\begin{center}[11.]\end{center}
\noindent{\small [S. 209]}
\begin{center}\textbf{Induction experiments.}\end{center}
\noindent\begin{tabular}{@{}l@{\quad}l@{}}
\multicolumn{1}{c}{\textls[120]{Resistance}}&\multicolumn{1}{c}{\textls[120]{Exciting force}}\\[1ex]
\(1\) in the multiplier.&\(e\) from the first exciter.\\
\(r\) in the first exciter, induction coil.&\(E\) from the second exciter.\\
\(R\) in the second exciter, induction wheel.&
\end{tabular}
\par\medskip\noindent\textls[120]{Effects}
\[
\left.\begin{array}{l}a,\ b,\ c\\A,\ B,\ C\end{array}\right\}
\left.\begin{array}{l}\text{from the first}\\\text{from the second}\end{array}\right\}
\text{exciter}\left\{\begin{array}{l}\text{according as the other is excluded, or}\\
\text{is in the circuit without or with branching.}\end{array}\right.
\]
\clearpage\SourceLeaf{74}\HistoricalHead{69}{R}{CALCULATION OF MAGNETIC FORCES.}
\indent One then has
\[
\begin{alignedat}{2}
a&=\frac{e}{1+r}\qquad&A&=\frac{E}{1+R}\\[1ex]
b&=\frac{e}{1+r+R}&B&=\frac{E}{1+r+R}\\[1ex]
c&=\frac{eR}{r+R+rR}&C&=\frac{Er}{r+R+Rr}.
\end{alignedat}
\]
\noindent Further
\[
\begin{aligned}
aB+bA-aA=h\ \text{being set, hence}\ h&=\frac{eE}{(1+r)(1+R)(1+r+R)}\\
h&=bB-(a-b)(A-B)
\end{aligned}
\]
\[
\begin{alignedat}{2}
e&=\frac{abA}{h}\qquad&E&=\frac{ABa}{h}\\[1ex]
r&=\frac{a(A-B)}h&R&=\frac{A(a-b)}h\\[1ex]
1+r&=\frac{bA}h&1+R&=\frac{aB}h\\[1ex]
1+r+R&=\frac{aA}h.
\end{alignedat}
\]
\begin{center}Equations of condition\end{center}
\[
\begin{aligned}
0&=abA+acA-abC-acB-bcA\\
0&=aAB+bAC-cAB-bAC-aBC
\end{aligned}
\]
\begin{center}or\end{center}
\[
\begin{aligned}
ab(A-C)&=ch\\
AB(a-c)&=Ch
\end{aligned}
\]
\begin{center}or more simply\end{center}
\[
\begin{aligned}
0&=\frac Aa+\frac Bb+\frac Cc-\frac Ab-\frac Ac\\[1ex]
0&=\frac aA+\frac bB+\frac cC-\frac aB-\frac aC
\end{aligned}
\]
\begin{center}or\end{center}
\[
\begin{aligned}
0&=\frac Aa-\frac{A-B}b-\frac{A-C}c\\[1ex]
0&=\frac aA-\frac{a-b}B-\frac{a-c}C.
\end{aligned}
\]
\noindent Best of all
\[
\frac Rr=\frac aA\frac{A-C}{a-c}=\frac Aa\frac{a-b}{A-B}=\frac{Bc}{Cb}.
\]
\begin{center}\rule{.23\textwidth}{.4pt}\end{center}
\noindent{\small [S. 210]}
\par\indent The relations overleaf can also be expressed as follows.
\begin{center}(\(\mu\) resistance in the multiplier)\end{center}
\[
\begin{aligned}
(1)&=\frac E{\mu+R}\\[1ex]
(2)&=\frac E{\mu+r+R}\\[1ex]
(3)&=\frac{Er}{\mu r+\mu R+rR}\\[1ex]
(4)&=(1)-(2)=\frac{Er}{(\mu+R)(\mu+r+R)}\\[1ex]
(5)&=(1)-(3)=\frac{E\mu R}{(\mu+R)(\mu r+\mu R+rR)}
\end{aligned}
\]
\[
\begin{aligned}
(6)&=\frac e{\mu+r}\\[1ex]
(7)&=\frac e{\mu+r+R}\\[1ex]
(8)&=\frac{eR}{\mu r+\mu R+rR}\\[1ex]
(9)&=(6)-(7)=\frac{eR}{(\mu+r)(\mu+r+R)}\\[1ex]
(10)&=(6)-(8)=\frac{e\mu r}{(\mu+r)(\mu r+\mu R+rR)}.
\end{aligned}
\]
\clearpage\SourceLeaf{75}\HistoricalHead{70}{L}{PHYSICS. POSTHUMOUS PAPERS.}
\begin{center}Equations of condition.\end{center}
\[
\begin{aligned}
\frac{(1)\mathpunct{.}(1)}{(4)\mathpunct{.}(5)}&=\frac{(6)\mathpunct{.}(6)}{(9)\mathpunct{.}(10)}\\[1ex]
\frac{(1)\mathpunct{.}(2)}{(3)\mathpunct{.}(5)}&=\frac{(6)\mathpunct{.}(7)}{(8)\mathpunct{.}(10)}\\[1ex]
\frac{(1)\mathpunct{.}(3)}{(2)\mathpunct{.}(4)}&=\frac{(6)\mathpunct{.}(8)}{(7)\mathpunct{.}(9)}
\end{aligned}
\]
\noindent or
\[
\begin{aligned}
(1)\mathpunct{.}(1)\mathpunct{.}(9)\mathpunct{.}(10)&=(4)\mathpunct{.}(5)\mathpunct{.}(6)\mathpunct{.}(6)\\
(1)\mathpunct{.}(2)\mathpunct{.}(8)\mathpunct{.}(10)&=(3)\mathpunct{.}(5)\mathpunct{.}(6)\mathpunct{.}(7)\\
(1)\mathpunct{.}(3)\mathpunct{.}(7)\mathpunct{.}(9)&=(2)\mathpunct{.}(4)\mathpunct{.}(6)\mathpunct{.}(8)
\end{aligned}
\]
\[
\begin{aligned}
\frac Rr&=\frac{(1)\mathpunct{.}(9)}{(6)\mathpunct{.}(4)}=\frac{(5)\mathpunct{.}(6)}{(10)\mathpunct{.}(1)}=\frac{(2)\mathpunct{.}(8)}{(7)\mathpunct{.}(3)}\\[1ex]
\frac r\mu&=\frac{(4)\mathpunct{.}(8)}{(5)\mathpunct{.}(7)}=\frac{(3)\mathpunct{.}(4)\mathpunct{.}(6)}{(1)\mathpunct{.}(2)\mathpunct{.}(10)}=\frac{(1)\mathpunct{.}(3)\mathpunct{.}(9)}{(2)\mathpunct{.}(5)\mathpunct{.}(6)}\\[1ex]
\frac R\mu&=\frac{(3)\mathpunct{.}(9)}{(2)\mathpunct{.}(10)}=\frac{(1)\mathpunct{.}(8)\mathpunct{.}(9)}{(5)\mathpunct{.}(6)\mathpunct{.}(7)}=\frac{(4)\mathpunct{.}(6)\mathpunct{.}(8)}{(1)\mathpunct{.}(7)\mathpunct{.}(10)}
\end{aligned}
\]
\[
\begin{alignedat}{2}
\frac Er&=\frac{(1)\mathpunct{.}(2)}{(4)}\qquad&\frac eR&=\frac{(6)\mathpunct{.}(7)}{(9)}\\[1ex]
\frac ER&=\frac{(2)\mathpunct{.}(6)}{(9)}&\frac er&=\frac{(1)\mathpunct{.}(7)}{(4)}\\[1ex]
\frac{Er}{\mu R}&=\frac{(1)\mathpunct{.}(3)}{(5)}&\frac{eR}{\mu r}&=\frac{(6)\mathpunct{.}(8)}{(10)}.
\end{alignedat}
\]
\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}\endgroup

\clearpage\begingroup\SourceLeaf{76}\HistoricalHead{71}{R}{CALCULATION OF MAGNETIC FORCES.}
\begin{center}[12.]\end{center}
\noindent\rule{\textwidth}{.4pt}\par
\begin{center}\small [From notebook 21, Bg. Aufsätze, Notizen und Rechnungen zur Mathematik und Astronomie gehörig.\\
Begun September 1813, S. 19.]\end{center}
\noindent\rule{\textwidth}{.4pt}
\begin{center}\textbf{Theorem on attraction.}\end{center}
\indent A body of any arbitrary shape and composition
exerts a definite attraction at every point of space. As soon as
one can specify its \textls[120]{direction} everywhere, one is also able to specify its
intensity without knowing the shape of the body itself. For if one imagines
an infinitely narrow tube whose walls have such a shape
that the direction of attraction is everywhere tangent to them,
then the attraction is everywhere proportional to the width.

NB. The theorem is not to be understood in full generality; only the intensities
in the \textls[120]{same} tube can be compared with one another in this way, but not in different
tubes.

The comparison becomes complete when one considers at the same time the systems
of surfaces to which the direction is normal.
\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}
\bigskip\begin{center}\rule{.23\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{77a}\NoSourceHead
\begin{center}\Large\textls[160]{CORRESPONDENCE.}\end{center}
\bigskip\begin{center}[1.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 14 February 1832.\end{center}
\noindent . . . . . . . . . . . . . . . . . . . .\par
\indent Recently I have occupied myself somewhat with magnetism in general,
and in particular have also sought to reduce the intensity of terrestrial magnetism to an absolute,
clearly intelligible unit. I find that it
always has the form \(\dfrac{\sqrt g}{r}\), where \(g\) is a weight and \(r\) a line. According to
some experiments, in Göttingen, if \(r\) is one inch, \(g\) is only \textls[120]{a few
milligrams} in size. Time is too short today to explain myself further
on this, especially since my calculations are not yet mature. . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{77b}\NoSourceHead
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 18 February 1832.\end{center}
\begin{center}
\rule{.70\textwidth}{.4pt}\\
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, 1909, S. 584.]}\\[-.3ex]
\rule{.70\textwidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent I am now occupying myself with terrestrial magnetism, in particular with an
\textls[120]{absolute} determination of its intensity. Friend \textsc{Weber} is carrying out the experiments according to
my instructions. Just as, e.g., one can give a clear concept of velocity only
by stating a time and a space,
so, I find, for the complete determination of the intensity of terrestrial magnetism
there must be stated 1) a weight \(=p\), 2) a line \(=r\), and then
one can express terrestrial magnetism by \(\dfrac{\sqrt p}{r}\), i.e. a doubled
\clearpage\SourceLeaf{78a}\HistoricalHead{73}{R}{GAUSS TO OLBERS.}
\noindent terrestrial magnetism would, with the same \(r\), bring about a weight four times as great,
or, with the same weight, an \(r\) half as great. It
seems that, if one takes one inch for \(r\), \(p\) probably amounts to only a few
milligrams. The experiments, however, are not yet complete. I shall,
if it interests you, gladly communicate to you something more detailed shortly, and
remark only that for this one needs \textls[120]{two} needles \(A\) and \(B\) (one of them is,
incidentally, a bar), that the action of terrestrial magnetism on \(B\) is comparable with the
action of \(A\) on \(B\), in so far as one lets the latter swing at a definite,
not too small distance, to whose cube the latter action is
inversely proportional; the action of terrestrial magnetism on \(A\), on the other hand,
is comparable with the moment of a weight, the product of the latter into a line,
which then, either by the balance, by letting a small
weight cancel that action, or by observation of the times of oscillation,
can be ascertained.

For declination and inclination, too, I hope to be able to indicate several new improvements
with \textsc{Weber}'s help. . . . . . . . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{78b}\HistoricalHead{73}{R}{GAUSS TO OLBERS.}\HistoricalFoot{XI1.}{10}
\begin{center}[3.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 3 March 1832.\end{center}
\begin{center}
\rule{.70\textwidth}{.4pt}\\
{\small [Correspondence between \textsc{Gauss} and \textsc{Schumacher} II, S. 295.]}\\[-.3ex]
\rule{.70\textwidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent As you can easily imagine, I have for a long time been little disposed
to scientific work, but in recent times I have nevertheless gained a fairly
lively interest in a subject, or rather renewed it,
for I have always regarded it as a very rich one,
but only now has everything in it that was formerly obscure to me come into great clarity.
This is terrestrial magnetism, and I would like to ask for your good
offices in order to see a wish fulfilled. The
excellent \textsc{Hansteen}
\ provided us some time ago with a map of the isodynamic
lines, and we may hope soon to expect from him new
\clearpage\SourceLeaf{79}\HistoricalHead{74}{L}{PHYSICS. CORRESPONDENCE.}
\noindent declination and inclination maps. By these the
magnetic phenomena will then be completely represented, and for most persons
the representation in this form will be the most agreeable. But
— what will perhaps seem paradoxical to you at first — for one who
wishes to try to make the \textls[120]{whole of the phenomena} subject to as simple a
theory as possible, this representation is not the most suitable,
but another would be of much more immediate usefulness for this purpose.
Namely, through three maps which would set the three partial intensities before
the eyes. Let \(m\) be the total magnetic force, \(i\) the inclination, \(\delta\) the
declination; then the three partial forces become:
\[
\begin{array}{@{}l@{\qquad}lllll@{}}
\xi=m\sin i & \text{in}&\text{vertical}&\text{direction}&&\\
\eta=m\cos i\cos\delta &
\text{in}&\text{horizontal}&\text{direction}&\text{toward}&\text{the north}\\
\zeta=m\cos i\sin\delta &
\text{»}&\text{»}&\text{»}&\text{»}&\text{the west.}
\end{array}
\]

\indent If the three maps for \(\xi,\eta,\zeta\) were available, I would be inclined to make an
attempt of the kind indicated above; perhaps
Mr. \textsc{Hansteen} would decide to provide such maps, or at any rate even just one of them.
My theoretical investigation even shows that a complete
representation of one partial force is in itself sufficient to derive the other
a priori. I shall not resolve to draw up such maps myself first,
since for that a longer, intimate, critical acquaintance with the sources
is required. The reduction to a small number of poles, e.g. 4,
I consider, moreover, not to be in accordance with nature; such poles are only symptoms in
the phenomena, which have no sharp significance, and once we are in
possession of the general formula comprehending everything at once, these
so-called poles, if one wishes to know them, result of themselves along with it. Perhaps
what I mean will become clearer to you through an analogous example.
The equation of time presents several maxima and minima in the year, but
one would be wrong to attribute a quite special significance to these.

With another side of the subject, and one in itself hardly much less important,
I have been much occupied in the last weeks, and, as it
seems to me, not without success, namely with a means of reducing the intensity
\clearpage\SourceLeaf{80}\HistoricalHead{75}{R}{GAUSS TO SCHUMACHER.}\HistoricalFoot{}{10\textsuperscript{*}}
\noindent of terrestrial magnetism to an absolute unit. If I
am not mistaken, \textsc{Poisson}
\ was the first to give a procedure, and I also find
in \textsc{Poggendorf}'s Annalen,
\ an attempt to put it into application.
But I find in it various things which I must regard as entirely inadmissible,
and I am convinced that by such a treatment not
even a roughly approximate result can be obtained. I have made several
series of experiments, but under other circumstances, whose more rigorous
calculation, as I already recognize now, will give a fair approximation,
but whose result is far different from that in \textsc{Poggendorf}'s Annalen
(about \(\frac{1}{20}\) as large\textsuperscript{***})).\begingroup\GaussNewcommand{\thefootnote}{}
\footnotetext{\textsuperscript{***}) The difference appears much more glaring still if one considers that the
quantity is actually determined from its square, which has therefore been found there 400 times too
large.}
\endgroup\ But I have hit upon another procedure,
which can give a much purer result, and I consider it possible
to push even the precision of the result, if one takes all necessary precautions,
so far that it can be placed on a level with that which by comparative observations
with one needle [is attained],
or perhaps even surpasses it. Already now the experiments, which mainly
friend \textsc{Weber} has made according to my directions, give a precision
in which hardly more than a few percent of uncertainty is likely to remain;
but one will be able to push it much further. It is certainly very important in a twofold
respect that we come to clarity in this. Once the possibility
exists, even if with the application of some precautions, of determining the
absolute magnitude of terrestrial magnetism, one should take pains to do this at
a number of places over the whole earth; traveling
observers carry invariable needles with them, with which they determine the ratios of other
places among themselves, and by touching from time to time at such points
where the absolute intensity has been ascertained, they assure themselves of the
lasting invariability of their needles, and reduce their results to absolute
measure. But it is still more important for future cen-
\clearpage\SourceLeaf{81}\HistoricalHead{76}{L}{PHYSICS. CORRESPONDENCE.}
\noindent turies, in which just as considerable changes in the absolute intensity
are to be expected as we have long known in the declination and inclination.
I have always regarded these enormous changes as something most remarkable.
Without doubt the magnetic force of the earth is not the result
of a couple of large magnets in the vicinity of the center of the earth,
which gradually move many miles away from their place, but
the result of all the polarized iron particles contained in the earth, and indeed
more of those which lie nearer the surface than of those which lie nearer the center.
But what is one to think of the enormous changes which over the last couple of centuries
have taken place? This phenomenon has always seemed to me
to arouse a particular favor for the hypothesis that \textsc{Cordier}
\ has especially emphasized,
according to which the solid crust of the earth is comparatively only
thin. Naturally the magnetic forces can then have their seat only in this crust,
and the gradual thickening of this crust through the solidification of layers previously
fluid then explains in the most natural way the great change occurring
in terrestrial magnetism, which otherwise remains a great riddle.
The circumstance, too, that the so-called principal magnetic poles
of the earth fall in the coldest regions, where presumably the earth's crust is
thickest, seems to point to this.

But I break off here and ask you to delight me again very soon with a few
lines
\begin{flushright}
Wholly your own\hspace{2em}\\[.5ex]
C. F. G[\textsc{auss}].
\end{flushright}
\noindent . . . . . . . . . . . . . . . . . . . . . . . . . . .\par
\indent What in the passage bracketed in red after the fact
\ is said requires
\textls[120]{perhaps} a correction; in the paper in question it is not clearly
stated what the unit with which the magnetic
intensity is to be measured actually means; but I suspect (I have no time now
to examine this more closely at once) that, in order to make the number there
\textls[120]{comparable} with mine, mine must first be multiplied by \(\surd\) (double fall time
\clearpage\SourceLeaf{82a}\HistoricalHead{77}{R}{GAUSS TO GERLING}
\noindent in one second in the chosen unit); this
factor is now nearly \(=99\), according to which my result is then about 5 times as large
as the one there. A slight uncertainty will always remain in the conversion,
since Messrs. \textsc{Rieser} and \textsc{Moser}
\ have not weighed their needles.
A reduction of my measurements, admittedly also only a cursory one, gives, the density
of water being set \(=1\),
\begin{center}
\begin{tabular}{@{}l@{\quad}r@{\,}l@{}}
Intensity in the horizontal sense & 1,\textsuperscript{millim.}&72 from the oscillation experiments\\
&1,&59 from the experiments by the other\\
&&\quad method.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}\textsc{Rieser} and \textsc{Moser} give \(0{,}13017\), which, however, must first be multiplied by \(\surd\) density
of the steel; if I take this \(=7{,}8163\), the result is
\[
0{,}364.
\]
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{82b}\HistoricalHead{77}{R}{GAUSS TO GERLING}
\begin{center}[4.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 2 April 1832.\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent For about a month I have been occupied a great deal with magnetism,
and have begun not merely to carry out myself those ideas which I communicated to you at Christmas
(with manifold assistance from my friend \textsc{Weber}),
but also to extend everything much further. Almost daily I still
hit upon a new idea, and can only regret that the execution, in which
at first now this, now that must first be laboriously procured, cannot
keep pace with it so quickly. But even as things stand now, my
expectation has been far exceeded. The daily variation I can already follow almost from
minute to minute and make a few seconds of arc (say e.g. 2 or 3)
\textls[120]{reliably} visible. I hope in all individual respects, namely
intensity, declination, inclination and variation of these three elements, to be able far to surpass the previous
precision. The period of oscillation I determine
even now with almost incredible precision. . . . . . . . . . . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{83a}\HistoricalHead{78}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}[5.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Encke}.\quad Göttingen, 12 May 1832.\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Since the beginning of this year I have been occupied a great deal with terrestrial magnetism,
from the theoretical as well as from the practical side. In the latter
respect I have already now succeeded, through the use of new arrangements,
which recommend themselves by simplicity, reliability, precision — and cheapness
— in seeing my expectations not merely fulfilled, but far exceeded;
the measurements which relate to the absolute declination, its intensity,
and the daily and hourly variations of both,
attain an accuracy almost equal to that of the astronomical observations.
The reduction of the intensity to an absolute unit, too,
I expect to bring to a comparatively great precision, and
later on to occupy myself also with the inclination, for which, however, very well
made suspension axes (\textls[120]{but nothing else}) will be required.
Soon I hope to bring these things to such maturity that I can publicly
announce something about them. In the meantime I made on 4 and 5
May many records of the daily variation; in future, however, this shall
be done more completely.

From the newspapers I see that M[r.] von \textsc{Humboldt} has been recalled from Paris;
is this well founded, and has he already arrived in Berlin? I
would then with pleasure make him some preliminary communications about those
occupations. . . . . . . . . . . . . . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{83b}\HistoricalHead{78}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}[6.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 20 June 1832.\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent My reduction of the intensity to absolute unit, for which I
have already made several experiments, though these are only to be regarded as preliminary,
succeed quite incomparably. But what \textsc{Moser} and \textsc{Rieser}
\ computed from the
observation in Berlin as the result is only \(\frac{1}{5}\) of mine, hence quite
\clearpage\SourceLeaf{84a}\HistoricalHead{79}{R}{GAUSS TO OLBERS.}
\noindent unusable (my result is also confirmed by experiments on needles
of the most various dimensions, although small needles can yield little
accuracy). That enormous error, incidentally, has its cause mainly
in an entirely inadmissible method of computation: by correct principles
one finds, as well as can be done, results which are at least approximations
and even include my result between them. . . . . . . . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{84b}\HistoricalHead{79}{R}{GAUSS TO OLBERS.}
\GaussNewcommand{\HistoricalCurrencyLSeven}{%
\GaussFigure{e-013}{
}%
}

\begin{center}[7.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 2 August 1832.\end{center}
\begin{center}
\rule{.74\textwidth}{.4pt}\\
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, 1910, S. 587 ff.]}\\[-.3ex]
\rule{.74\textwidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent It has always seemed to me that the apparatus which one uses for magnetic
determinations are very imperfect, and stand in a glaring
disproportion to the precision of our astronomical and geodetic
measurements. For about 5 months I have made it my concern
to remedy this defect, in doing which I started right at the beginning from some ideas
I had already had for many years, but indeed almost every week still
hit upon something new. At present I have two pieces of apparatus finished
(entirely alike), with which absolute declination and its changes, period of oscillation
etc. can be measured with a precision that leaves nothing whatever to be
desired, assuming a more suitable location for me, where there is no
iron nearby and every draft is kept out. Both are lacking to me in
the observatory and in my house, although one must not overestimate
their influence either; even as things are now, my measurements, I believe, surpass
everything earlier \textls[120]{very} far. But there is a very great harvest
to be gathered here, and since, if Heaven preserves my life and strength, I would not
be disinclined to devote a work of its own to these subjects,
it will, since I have always hated all hurrying with unripe things, probably not go
quite so quickly. Meanwhile I do intend to make known at once one application,
and indeed the most important of all, in a lecture to the Society,
namely the determination of the absolute intensity of terrestrial magnet-
\clearpage\SourceLeaf{85}\HistoricalHead{80}{L}{PHYSICS. CORRESPONDENCE.}
\noindent ism.
\ I have already, as my apparatus gradually became more perfect,
made a considerable number of preliminary experiments, and the
last ones will, as far as is possible in my location, already come very
close to the truth; yet only recently I again added new improvements,
namely arrangements for carrying out all the distance measurements involved
with \textls[120]{microscopic} precision. Here too my friend
\textsc{Weber} has been extremely helpful to me by communicating his resources.

I hope to be able to work out that lecture within a few months,
and I have already made a small beginning on it, in that I have written down an
introduction which develops the essentials of the basic ideas in a
more popular presentation. It seems that few persons
have so far had a clear conception of this. Since it may interest you
to read this introduction, I have had my draft copied
(\textsc{Harding} has had the kindness to do so), and I enclose this copy
\ herewith.
Given the purpose which the paper to which this introduction belongs
is to have, it is unnecessary to remark that I must regard this communication as intended \textls[120]{solely}
\textls[120]{for you}. Should you, my dear \textsc{Olbers}, feel
inclined to give this paper your attention, and wish
further explanation of one point or another in it, it will be the greatest
pleasure to me to follow every hint. This time just a few words more about
the precision of my apparatus.

The absolute declination is obtained with the greatest ease. Two
seconds are a quantity made definitely visible. A draft can indeed
introduce considerably larger anomalies. The daily variation
can be recognized with certainty, especially in the forenoon hours, when it is fastest,
after only a few minutes of time.

In observing the period of oscillation of a needle one can attain a precision
that I myself would earlier have held to be incredible. The
moments at which a period comes to an end never have an error of \(\frac{1}{10}\) second,
but always only a few hundredths. I observe only small
oscillations, i.e. I begin roughly where one used to stop, and
yet my needle oscillates in such a way that after 6 or 8 hours I still
\clearpage\SourceLeaf{86}\HistoricalHead{81}{R}{GAUSS TO OLBERS.}\HistoricalFoot{XI1.}{11}
\noindent observe the moments with great certainty; if I have hung up a new needle
whose period of oscillation is still unknown, I observe only a few
oscillations at the beginning and can then confidently go into town for a few hours,
whereupon after my return any uncertainty as to
how \textls[120]{many} oscillations have been made meanwhile is entirely out of the question.
I have even sometimes at night set going somewhat larger oscillations,
not, however, like Mr. \textsc{Quetelet}, of \(60^{0}\), but e.g. of \(10^{0}\), when
I left the needle to its fate during the night, and after
getting up the next morning was able to state with certainty how many
oscillations had been made meanwhile.

Nevertheless the former method (pag. 3) of the enclosure is
\textls[120]{by far} inferior to the second, and that because the former requires a much
longer time, during which the \textls[120]{variability} of terrestrial magnetism
makes itself most decidedly noticeable. I have indeed
also made several experiments by the former method (which give nearly the same
results), but in those that are to \textls[120]{count} I shall
restrict myself solely to the second method. Perhaps it will interest you to learn the results
of my latest experiments, although such results are always to be regarded for the present
only as preliminary.

Taking as units:
\begin{list}{}{\setlength{\leftmargin}{2.6em}\setlength{\labelwidth}{1.4em}\setlength{\labelsep}{.6em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{.2ex}}
\item[1)] the weight (i.e. the \textls[120]{mass}) which is called a milligram,
\item[2)] the millimeter,
\item[3)] that accelerating force which in one second of time produces a double
fall of 1 millimeter (whereby therefore gravity in
Göttingen is \(=9812\)),
\end{list}
\noindent the intensity of the horizontal part of terrestrial magnetism in Göttingen is
\begin{center}
according to experiments of 22—26 July with\\[.4ex]
\begin{tabular}{@{}r@{\quad}c@{\quad}l@{}}
Needle 1 & . . . . . & \(=1{,}7762\)\\
with needle A & . . . . . & \(=1.7780\)\\[-.5ex]
&\multicolumn{2}{r@{}}{\rule{8em}{.4pt}}\\[-.5ex]
&in the mean&\(1{,}7771\)\textsuperscript{*}),\\
\end{tabular}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{}
\footnotetext{\textsuperscript{*}) The number remains the same if one regards the gram and the meter respectively as
unit.}\endgroup
\noindent so that the two individual results differ from it by not much more than the \(2000^{\text{th}}\)
\clearpage\SourceLeaf{87}\HistoricalHead{82}{L}{PHYSICS. CORRESPONDENCE.}
\noindent part. The \textls[120]{change} in the intensity during one day is often
4 times as large.

An earlier experiment, made with almost the same precautions, gave
\[
1{,}7650
\]
\noindent but in another location, where the locality itself very readily explains \(\frac{1}{2}\) p[er]c[ent]
difference, since iron was everywhere impossible to avoid. I shall
soon also try to determine the ratio of the intensity at the former location to that
entirely in the open air.

Still earlier experiments, in which, however, several precautions\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}
\footnotetext{\textsuperscript{*}) E.g. also on account of the torsion of the threads.}\endgroup\ had not yet been sufficiently
taken into account, with other needles and in \textls[120]{other locations}, gave
\begin{center}
\begin{tabular}{@{}r@{\quad}c@{\quad}l@{}}
on 21 May & . . . . . & \(1{,}788\)\\
24 May & . . . . . & \(1{,}777\)\\
4 June & . . . . . & \(1{,}779\).
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}I have set myself a great many further investigations, which, however,
will cost a great expenditure of time, e.g. on the influence of
temperature on the needles, on the gradual decrease of the magnetic
force in the needles when they are initially magnetized as strongly as possible
and are then kept \textls[120]{partly with, partly without} armature, on the
behavior of other bodies, quite especially of argentan, etc. In all these
tasks the help of the excellent \textsc{Weber} will be extremely valuable to me. —
Perhaps our government, if the shortage of money is not too great,
will soon not be disinclined to erect a magnetic hut of its own, in which there is no
iron at all. But I shall not apply for it before
all my preliminary work is properly \textls[120]{ripe}.

My arrangements recommend themselves by one further circumstance. My
two entirely identical pieces of apparatus, which suffice for \textls[120]{all} questions, only the inclination
excepted, and give the precision described above, cost,
including 6 steel bars, each almost 1 {℔} in weight, together only 81 \HistoricalCurrencyLSeven;
\textsc{Gambey}'s apparatus for absolute declination, daily variation, period of oscillation,
while they accomplish everything only very imperfectly, would perhaps cost
together, \textls[120]{one of each}, almost 20 times as much. I shall next
\clearpage\SourceLeaf{88a}\HistoricalHead{83}{R}{GAUSS TO ENCKE}
\noindent have a number of further bars made of English cast steel, which, as
my experience shows, not only take on stronger magnetism, but
also hold it more tenaciously than needles of cement steel. . . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{88b}\HistoricalHead{83}{R}{GAUSS TO ENCKE}\HistoricalFoot{}{11\textsuperscript{*}}
\begin{center}[8.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Encke}.\quad Göttingen, 18 August 1832.\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent My occupations with magnetism have continued since my last
letter; my apparatus, which I considered it necessary to have made in duplicate,
have been further perfected in a great many respects, and
there really remains nothing further to be wished for now but a room completely
protected against the proximity of iron and against drafts. My main attention is
still directed to the absolute intensity, and I intend to say something publicly about
this part of the investigations first, probably
in a lecture to the Society. Within a few months perhaps
the elaboration, of which I have already made a small beginning,
can be completed. But I can say nothing definite about it. I hate
all hasty publishing and always wish to give only what is mature, and so
it not infrequently happens that because of this or that circumstance, which,
\textls[120]{after} it has been settled, fills a few lines, a delay of weeks or months
arises. In the previous presentation of the theory of magnetism, however,
there is so much that is vague, meaningless, illogical (even in
\textsc{Biot}),
\ that here one must first build up entirely from the beginning. To this
belongs the \textls[120]{concept} of the poles. Then the glaring contradiction that one
at one point assumes that \textls[120]{in every particle} of a needle there is just as much northern
as southern magnetism, and afterwards nevertheless always speaks as if
at one end of the needle there were only the one magnetism, at the other end the other.
This confusion in \textsc{Biot} tormented me for a long time last autumn, when I began
to occupy myself with these things. I could attach no sense at all to \textls[120]{his}
free magnetism. Through the reference to
electricity \textsc{Biot} has only made the matter more confused. I have, of course,
\clearpage\SourceLeaf{89}\HistoricalHead{84}{L}{PHYSICS. CORRESPONDENCE.}
\noindent long since arrived at complete clarity in these things, but this
requires several new, highly interesting theorems which lie \textls[120]{very deep}, whose
\textls[120]{development} would exceed the limits of the treatise I have set myself next far,
very far, and which I shall therefore have to indicate \textls[120]{in this one} only in a few
lines. But it has always been my conscientiously
followed principle to make such indications, which attentive readers find in
great number in every one of my writings (see, e.g., my \textit{Disquis.
Arithmet.} pag. 593)
\ only when I have completely settled the subject
for myself, and so you will see that the
case mentioned above can often occur, where, in order to be able to write one line with a good conscience,
a meditation requiring months is required.
This way of working can sometimes have the consequence, and sometimes has had it,
that things which I have possessed for many years are later
arrived at by others in their turn, and they anticipate me in publication;
it may perhaps also have the consequence that much will one day
perish entirely with me, and I know that some of my friends wish that I
would work less in this spirit: but that will never happen; I
simply cannot take any real pleasure in what is incomplete, and a work
in which I take no pleasure is nothing but a torment to me. May everyone work in
\textls[120]{that} spirit which suits him best. As for the present
special case, moreover, I hope that in the elaboration
not very much will be found that will still hold me up for long.

After completing this first work I am not disinclined to think of a
more detailed work in the German language on all the observations to be made with my
apparatus, in which these apparatus
themselves would also be completely described, which indeed by itself alone
requires a small booklet and must remain excluded from that treatise,
especially since it could not be done at all without drawings.
All observations of this kind, moreover, are among the most charming that I
know; in this respect they surpass even the astronomical ones, which they
almost equal in precision, indeed in some respects even surpass. In
the measurement of angles one can make \(2''\) distinctly visible, and it is
\clearpage\SourceLeaf{90a}\HistoricalHead{85}{R}{GAUSS TO ENCKE.}
\noindent mainly only the draft of air, hard to avoid entirely, which hinders, so
that one remains short of this accuracy, which, however, can be made up again by multiplication.
In all time notations relating
to oscillations, on the other hand, the sharpness is decidedly far greater than in
observations at the trans[it] instr[ument]. It is always only a matter of
hundredths of a second, never, with some practice, of tenths. I
would myself consider this sharpness incredible if I had not for months
seen it before me daily. I believe you would not regret, in order to
see this yourself, having made a journey to Göttingen, which one
can indeed now do in 40 hours. How much you would delight me by such a visit
I need not tell you. With the wish soon
to be gladdened again by a few lines from you, ever
\begin{flushright}
\begin{tabular}{c}
Your most devoted, in friendship,\\[.8ex]
C. F. \textsc{Gauss}.
\end{tabular}
\end{flushright}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{90b}\HistoricalHead{85}{R}{GAUSS TO ENCKE.}
\begin{center}[9.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Encke}.\quad Göttingen, 20 August 1833.\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Our great galvanic chain (6000—7000 feet of wire) has long been
standing undisturbed, and we have often, with the best success, signaled whole short
phrases to each other telegraphically. Especially remarkable, and
at first surprising to me (although according to the correct theory it could have been
foreseen), was the circumstance that no large
plates or strong acids are needed for this; \textls[120]{one} copper and zinc plate, about the size of
a Prussian thaler, and a cloth disk moistened with \textls[120]{pure well water},
indeed even \textls[120]{distilled} water, is completely sufficient, indeed even
for the present arrangements (which originally did not have \textls[120]{this} purpose)
still too strong; the largest plate (insofar as one takes \textls[120]{only one pair}) and
strong acid would give only about twice as great an effect. . . . . .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{91}\HistoricalHead{86}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}[10.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Encke}.\quad Göttingen, 21. March 1834.\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Yesterday and today I began for the first time to examine the hourly
variations. For the most part (during the 44 hours) readings were recorded from
one 10-minute mark to the next 10-minute mark, but in such a way that each entry is a mean from
the 5 nearest whole minutes; e.g., for \(8^{\mathrm{h}}\,50'\) observations were made at
\(8^{\mathrm{h}}\,48'\,0''\), \(49'\,0''\), \(50'\,0''\), \(51'\,0''\), \(52'\,0''\) by a clock that shows mean time exactly.
The course on the first day was just the usual one, but
last night from \(3^{\mathrm{h}}\) to \(8^{\mathrm{h}}\) large anomalies occurred, and I am
very curious about their parallelism with other observations. 5 of us have
divided up the watches, and at this moment, 21. March \(11^{\mathrm{h}}\) in the evening, there is still
an observer at work. If Mr. \textsc{Höfer} were to leave a day later, I would
at once send along with him the copy that will now be sent in to M[r.] \textsc{Poggendorff}
later.

A \textls[120]{preliminary} determination of intensity (several accessories for it have only
recently been completed) made in the last few days gave \(1{,}769\) and thus falls
between the earlier determinations.

There is something exceedingly pleasant about the use of large needles. The amplitude
of the oscillation decreases so slowly that only after 2 or \(2\frac{1}{4}\)
hours does it fall to half its value.

The scale measures an (entire) arc of \(7\frac{1}{2}\) degrees; if one therefore begins with
oscillations small enough still to fall within the scale, then
even after 12 hours the oscillations are still large enough to be observed
with certainty. If I suspend a new needle with an as yet unknown
period of oscillation, the observation of half a dozen oscillations
is sufficient for me, after 4 or 5 hours, to be in no doubt about the number of
oscillations that have elapsed. The needle now suspended
takes \(21''\), but it is not yet one of the strongest; the most powerful would
take about \(19''\).

A principal difficulty is to obtain good mirrors. One made by
\textsc{Repsold} proved \textls[120]{completely unusable}. A mirror
50 mm high and 75 wide has now been fitted, which we obtained by cutting up and foiling
\clearpage\SourceLeaf{92a}\HistoricalHead{87}{R}{GAUSS TO ENCKE.}
\noindent a \textsc{Troughton} glass roof. This one is quite good, but it
is extraordinarily difficult to make \textls[120]{good} mirrors of such a size.
A craftsman in Braunschweig is now engaged in this task. A
couple of smaller ones, which he has brought here as samples, I shall try tomorrow.
The one by \textsc{Repsold}, which, as I said, was a complete failure, measured only 40 mm by
60 mm. Still smaller ones, though \textls[120]{much} too small for my purpose, we
received earlier from München; they are very good, but the difficulty
increases with size. . . . . . . . . . . . . . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{92b}\HistoricalHead{87}{R}{GAUSS TO ENCKE.}
\begin{center}[11.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Encke}.\quad Göttingen, 14. June 1834.\end{center}
\noindent\hspace*{\parindent}For your kind communication of the Berlin magnetic observations
of 21. and 22. March I have yet to offer you, my dearest friend,
my warmest thanks. In them one recognizes, as you
yourself have already noted, the trace of the anomalies observed here in the early hours of the second
day, but at the same time also the need for
\textls[120]{much} shorter intervals if one wishes to obtain a complete view of such anomalies and their
parallelism at different places. The figures
from the observations here would gladly be placed at your disposal; but
their publication would probably be of interest only \textls[120]{in the} event
that much more detailed observations have been made at some third place
than in Berlin.

On 4. and 5. May the observations here were made in still greater detail
than the first time, namely throughout from one 10-minute mark to the next 10-minute mark, indeed for at least
half the time at still closer intervals, namely from one 5-min. mark to the next 5-min. mark, and on exceptional
occasions continuously from minute to minute. In observing from one 10-minute mark
to the next \(10'\) mark, the records would thus stand as follows
\clearpage\SourceLeaf{93}\HistoricalHead{88}{L}{PHYSICS. CORRESPONDENCE.}
\GaussNewcommand{\LTimePair}[6]{\begin{array}{@{}r@{\;}r@{\;}r@{}}#1&#2&#3\\#4&#5&#6\end{array}}
\begin{center}\small
\(\text{Scheme A.}\quad
\left.\begin{array}{@{}r@{\;}l@{\quad}l@{}}
\left.\LTimePair{8^{\mathrm{h}}}{57'}{49''}{}{58}{10}\right\}&\text{Mean}&\text{. . .}\quad\text{applies to }8^{\mathrm{h}}\,58'\\[.7ex]
\left.\LTimePair{}{58}{49}{}{59}{10}\right\}&\text{Mean}&\text{. . . . . .}\quad8\;59\\[.7ex]
\left.\LTimePair{}{59}{49}{9}{0}{10}\right\}&\text{Mean}&\text{. . . . . .}\quad9\;0\\[.7ex]
\left.\LTimePair{}{0}{49}{}{1}{10}\right\}&\text{Mean}&\text{. . . . . .}\quad9\;1\\[.7ex]
\left.\LTimePair{}{1}{49}{}{2}{10}\right\}&\text{Mean}&\text{. . . . . .}\quad9\;2\\[-.5ex]
\cline{1-1}
9\quad2\;49\quad&&\\
\text{etc. etc.}\quad&&
\end{array}\right\}\quad
\begin{gathered}\text{Mean of all}\\\text{taken for }9^{\mathrm{h}}\,0'\text{ as}\\\text{valid.}\end{gathered}\)
\end{center}
\noindent\hspace*{\parindent}With records taken from one 5-min. mark to the next 5-min. mark, observations were indeed made at half-minute intervals,
notably by M[r.] \textsc{Listing} and M[r.] Prof. \textsc{Weber}. For example:
\begin{center}\small
\(\text{Scheme B.}\quad
\begin{array}{@{}r@{\quad}c@{\quad}r@{}}
\LTimePair{10^{\mathrm{h}}}{58'}{49''}{}{59}{10}&\text{. . . . . . . .}&10^{\mathrm{h}}\;59'\;0''\\[-.5ex]\cline{1-1}
\LTimePair{}{59}{19}{}{59}{40}&\text{. . . . . . . .}&10\;59\;30\\[-.5ex]\cline{1-1}
\LTimePair{}{59}{49}{11}{0}{10}&\text{. . . . . . . .}&11\;0\;0\\[-.5ex]\cline{1-1}
\LTimePair{}{0}{19}{}{0}{40}&\text{. . . . . . . .}&11\;0\;30\\[-.5ex]\cline{1-1}
\LTimePair{}{0}{49}{}{1}{10}&\text{. . . . . . . .}&11\;1\;0
\end{array}\)
\end{center}
\noindent I myself usually observed only from one 10-minute mark to the next \(10'\) mark according to A, sometimes from one 5-minute mark to the next \(5'\) mark
partly according to A and partly according to B.

Now on these days, especially the second (5. May), remarkable
anomalies appeared, of which records taken from hour
to hour would scarcely have given one any idea. I must therefore regard it as
a matter of great interest that this time corresponding observations
are available in almost as much detail. For M[r.] \textsc{Sartorius}
observed in Waltershausen with the aid of two assistants, using an apparatus smaller
\clearpage\SourceLeaf{94}\HistoricalHead{89}{R}{GAUSS TO ENCKE.}\HistoricalFoot{XI1.}{12}
\noindent but otherwise like the one here, and sent me the means from one 10-minute mark to
the next \(10'\) mark, as obtained from Scheme A. The observation site
between Meinungen and Münnerstadt lies a couple of minutes of time
east of Göttingen.

M[r.] \textsc{Sartorius} neglected in the first hours to check the
mark again, which he then found at \(10^{\mathrm{h}}\,40'\), to his dismay, to be considerably displaced.
From then on he checked it several times every hour and
adjusted it as necessary. The first observations must therefore be discarded;
I have nevertheless included them in the plot with a dotted line.

You will now surely be pleasantly surprised by the graphical representation
of the Göttingen and Waltershausen observations (the former in black, the latter
in red), drawn to the same scale on the enclosed sheet,
\ in the lower
half, when you examine it. One recognizes all the large, rapidly changing anomalies
and finds a discernible trace even of most of the smaller ones.
Indeed, I think it likely that the agreement would prove still more striking
if the Waltershausen observations in the critical hours
had been made, instead of from one 10-min. mark to the next 10-min. mark (where smaller irregularities are blurred),
from one 5-minute mark to the next 5-minute mark as well. I have asked M[r.] \textsc{Sartorius}
to send me the available results for each individual minute, instead
of the extracted means, and I hope that there will then also be a trace
of the dip observed \textls[120]{here with the utmost certainty} on the morning of 5. May, \(8^{\mathrm{h}}\text{—}8^{\mathrm{h}}\,20'\),
to be found. I would only add that the Göttingen
figures, taken \textls[120]{not} from means of 5 values each but directly from the \textls[120]{individual}
minutes available, were first put into a drawing at 5 times the scale,
and were then plotted at a reduced scale by eye (in the corresponding
squares).

For comparison I have now also added, in the upper half of the sheet,
the observations made here on 21. 22. March, plotted to \textls[120]{the same} scale,
and below them the Berlin figures you communicated to me,
without, however, joining the latter points by lines, as too much arbitrariness
would have been involved.

I believe that the facts mentioned make it quite indisputably
\clearpage\SourceLeaf{95}\HistoricalHead{90}{L}{PHYSICS. CORRESPONDENCE.}
\noindent clear that not only the larger excursions but even the
smaller fluctuations, changing over short intervals, are \textls[120]{not} local but
are produced by forces that act over very great distances,
and the interest in the observations to be made simultaneously at many places
is therefore heightened all the more. On 21. and
22. June we are again to observe diligently here, although I shall then
keenly feel the departure of M[r.] Dr. \textsc{Weber}. M[r.] \textsc{Listing}
will probably still be able to take part this time; another student
of mine has also been trying to get some practice. M[r.] Court Councillor \textsc{Harding},
however, has so far neglected this too much for his assistance to be counted on
this time.

Our large galvanic circuit has been in perfect working order again for 6 weeks;
\textsc{Schumacher} was still able to see it in operation. To make a glass bell suspended beside it
sound, to topple a body set beside it and standing on a somewhat narrow base,
to set off an alarm, and the like, is quite
easy.
\ The multiplier has 200 turns, and the total length of wire
in the circuit is probably about 9000 Paris feet. Nevertheless, the effect
is still too strong for alphabetic telegraphy, even if one uses only a single pair of plates
the size of 1 Pr[ussian] thaler and \textls[120]{pure well water},
which at first arouses wonder but is nevertheless quite as it should be.

I hope to be able to repeat the determination of intensity quite accurately
soon now. Then I need only be able, for once, to devote 4—5 days at a stretch
entirely to it, and unfortunately my time is much broken up by various
duties.

The bars ordered in Uslar are now all finished, although not yet
here and not yet hardened. But the 8 large ones (each weighing 25 {℔}) are here
and have already been hardened and magnetized by stroking. Put together, they will form a fine
means of magnetizing by stroking.

I ask you to convey to Mr. \textsc{von Humboldt}, with my most respectful compliments,
the graphical representation, and ask only to be excused for
its not being beautiful. I had drawn it at first merely for my own use,
but thought that it would be of interest to you to
\clearpage\SourceLeaf{96}\HistoricalHead{91}{R}{GAUSS TO ENCKE.}\HistoricalFoot{}{12\textsuperscript{*}}
\noindent	see it, and there was not time to prepare a neat drawing.
If you think it appropriate, you may also communicate to the Royal Academy
whatever you wish of the contents of this letter.

\textsc{Schumacher} informs me that \textsc{Oerstedt} intends, in the course of the
summer, perhaps in the company of \textsc{Hansteen}, to come here as well.
\textsc{Schumacher} has for the present ordered here, for himself, an apparatus like the smaller one
(with a needle weighing 1 {℔}); another of \textls[120]{the same} size as
the large one here was completed for Leipzig a few days ago and has already
been sent there. If I have understood M[r.] \textsc{Weber} correctly,
one has also been ordered for Dresden.

I must also remark with regard to the diagrams that they
were all made according to the nominal time (clock time) alone. In Göttingen
this was mean time to within a couple of seconds; in Waltershausen
the clock was about 1—2 minutes ahead, which, together with the difference of longitude,
would require a shift of about 3—4 minutes to make the
observations there simultaneous with those at Göttingen. It seems to me
that one can recognize this even in the diagram at the salient points.
I should like to assert that
\begin{list}{}{\setlength{\leftmargin}{\parindent}\setlength{\rightmargin}{0pt}\setlength{\topsep}{0pt}\setlength{\partopsep}{0pt}}
\item[] if observations had been made at Waltershausen with an instrument as sensitive
as the one here (on the one there, 1 scale division or
millimeter corresponds to \(52''\,5\), hence \(\frac{5}{2}\) times as much as here), and if the records during
the last 6 hours had been made minute by minute, one
could deduce from them the difference of longitude to within a \textls[120]{small fraction of a minute},
provided that the forces at work in this case
traverse the space in question here in an imperceptible
interval of time.
\end{list}
\noindent\hspace*{\parindent}Whether this assumption is true or not is of course still unknown;
but I live in the hope that if, perhaps before long, establishments similar
to the one here exist in Altona, Copenhagen, Christiania, Berlin
and Russland (perhaps also Nord-Amerika), we shall soon come to a clear understanding of this transcendently interesting
question.

Preserve your friendly remembrance
\begin{flushright}of your faithfully devoted\end{flushright}
\noindent\hspace*{\parindent}Göttingen, 14. Juni 1834.\hfill C. F. \textsc{Gauss}.\hspace*{3em}
\clearpage\SourceLeaf{97a}\HistoricalHead{92}{L}{PHYSICS. CORRESPONDENCE.}
\noindent\hspace*{\parindent}P. S. So that you do not misunderstand me, I must add one further remark.
I do not at all expect that the observations at Waltershausen,
were they as detailed as those here, would present an exact copy of the latter,
but rather find it very natural if the effects,
the farther they are from the actual focus (which, after all, we must probably
look for far to the north of Göttingen), become correspondingly less pronounced.
The future will surely shed light on this for us.
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{97b}\HistoricalHead{92}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}[12.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Encke}.\quad Göttingen, 8. August 1834.\end{center}
\noindent\hspace*{\parindent}Enclosed I send you, my dearest friend, the magnetic observations made here on the 6. and
7. of this month, which will speak for themselves
and of which you may make whatever use you wish. As for me,
my ill health, which unfortunately still persists, has not allowed me to take a direct part
this time; I have confined myself to occasionally
making a small set of exactly simultaneous corresponding observations at the astronomical observatory
with the 25-pound needle; these, like similar ones on earlier
days, show a most remarkable agreement and prove that even
the small jumps within a few minutes that have often troubled us
before are quite real, although only future comparison with
precise observations farther away will show whether these, too, have causes \textls[120]{very far}
away. In any case, the intervals from one 5-minute mark to the next 5-minute mark
are by no means too short, but at times of strong or seething anomalies
if anything still too long. But without a very large staff it would scarcely
be practicable to record every minute for 44 hours; but
once the precise instruments have become more widespread, it might
be useful occasionally to arrange such corresponding observations at very
short intervals for a small number of hours. We
have already on occasion made such records here simultaneously at both instruments,
with 5 to 6 results a minute; as a trial, we even once
compared the clocks \textls[120]{in this way}, which was subsequently found to be accurate to within 12 seconds.
I am inclined to believe that from the phenomenon on 7. August
\clearpage\SourceLeaf{98a}\HistoricalHead{93}{R}{GAUSS TO ENCKE.}
\noindent at \(7\frac{3}{4}\) in the evening, the difference of longitude between Göttingen and other places
could probably be determined much more precisely than by eclipses of the Moon or of satellites.
\textsc{Weber}'s records for \(7^{\mathrm{h}}\,40'\) consistently showed for each
period of oscillation \((20'')\) an increase of two scale divisions.

All the participants here now eagerly await the corresponding
observations, especially yours. The Leipzig instrument seems
not yet to have been sufficiently protected against drafts on 22. June;
better this time, I hope. \textsc{Sartorius} and \textsc{Listing} will have
observed in München. \mbox{. . . . . . . . . . . . . . . . . . . . .}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{98b}\HistoricalHead{93}{R}{GAUSS TO ENCKE.}
\begin{center}[13.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Encke}.\quad Göttingen, 14. September 1834.\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}My son and Dr. \textsc{Goldschmidt} have already on several occasions
made simultaneous observations at the astronomical observatory and the M[agnetic] O[bservatory]
that show admirable agreement,
even in tenths of a scale division. As a trial, the clocks were once
compared in this way, and although no larger anomalies at all
of the magn[etic] decl[ination] had occurred on that occasion, the result was nevertheless
found, on subsequent comparison by means of the chronometer,
to be accurate to within a few seconds of time. Thus a new method for the determination of longitude.

Some trials have already been made here with observations
in which a 4 {℔} bar was made horizontal by a small weight placed at one end
and then, after reversal of the poles, at the other
end. Thus \textsc{Coulomb}'s method, applying the principle of determining the
horizontal position by means of a mirror, scale, and telescope.

The telescope on the upper floor, the scale on the ceiling. A complete
description would be too lengthy for a letter and would require a discussion
of several factors that must be taken into account in this connection. But
the figure opposite will give some idea. This trial was not made at all
with the intention of determining the inclination itself, since the room in the
physics cabinet is entirely unsuitable for this, there being iron and other magnetic bars
\clearpage\SourceLeaf{99a}\HistoricalHead{94}{L}{PHYSICS. CORRESPONDENCE.}
\noindent nearby, which is why I have not even calculated the result yet,
\par\noindent\begin{minipage}[t]{.29\linewidth}\vspace{0pt}\centering
\GaussFigure{e-014}{\begin{tikzpicture}[x=.002in,y=-.002in,line width=.7pt,line cap=round,line join=round]
\draw (35,210)--(675,218);
\draw (213,213)--(365,215)--(365,228)--(212,227)--cycle;
\fill (212,227)--(366,228)--(365,239)--(362,243)--(359,246)
 --(354,244)--(349,241)--(340,241)--(336,243)--(329,242)
 --(324,244)--(319,242)--(313,243)--(308,241)--(302,242)
 --(296,240)--(291,242)--(286,241)--(280,240)--(275,242)
 --(269,239)--(265,241)--(260,240)--(255,239)--(249,240)
 --(244,238)--(239,239)--(233,238)--(228,239)--(223,237)
 --(217,239)--(214,236)--cycle;
\draw (475,195)--(536,79)--(564,92)--(501,209)--cycle;
\draw (543,82)--(575,24)--(587,29)--(555,88);
\draw (482,227)--(477,241);
\draw (470,249)--(466,263);
\draw (458,269)--(452,283);
\draw (447,290)--(442,303);
\draw (437,310)--(430,324);
\draw (427,331)--(421,346);
\draw (417,350)--(413,362);
\draw (406,369)--(401,377);
\draw (239,531)--(90,806)--(139,806)--(270,531);
\draw (340,532)--(336,805)--(384,808)--(390,532);
\draw (454,532)--(576,809)--(625,810)--(480,533);
\draw (165,474)--(559,475)--(557,532)--(165,530)--cycle;
\draw (270,473)--(358,310)--(450,473);
\draw (297,470)--(360,335)--(425,469);
\draw (360,337)--(360,466);
\draw[fill=white] (306,467)--(418,470)--(418,491)--(308,489)--cycle;
\end{tikzpicture}}

\end{minipage}\hfill\begin{minipage}[t]{.67\linewidth}\vspace{0pt}
\noindent but only to test, as a first step, how precisely
the setting can be observed in this way.
This trial turned out very satisfactorily;
the distance between the
two points of application will certainly be determinable to within less than \(\frac{1}{1000}\).
I am therefore convinced that
by this method the inclination
can be determined more precisely than with any dip circle,
and in the future we will certainly carry out this
operation at the M[agnetic] O[bservatory].
If M[r.] v[on] \textsc{H[umboldt]} maintains that
\textsc{Biot} found the method unusable,
\end{minipage}\par\noindent
then I suspect that the former has confused it with another method,
for \textsc{Biot} himself already judges in his Physics\ III, p. 35, that it
is the most precise of all. But had \textsc{Biot} later expressed a different judgment,
I would for the present infer nothing further from it than that he
must be a poor observer. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{99b}\HistoricalHead{94}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}[14.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Encke}.\quad Göttingen, 13. October 1834.\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}If you plot the 4 series, which can be done very quickly on graph paper,
you will notice that the course is the same at all four places,
without any substantial disturbance. Nevertheless, one does notice some, though
very small, disturbances, which are all the more interesting because in them the
agreement at all four places, with the difference of meridians taken into account,
is unmistakable. In particular, the small dip in the night, which in
Göttingen occurred at about \(2^{\mathrm h}\,50'\), in Braunschweig at \(2^{\mathrm h}\,52\frac{1}{2}'\), in Leipzig at \(3^{\mathrm h}\,0'\), and in Berlin at
\(3^{\mathrm h}\,5'\); the simultaneous steep drop on the first morning
at \(11^{\mathrm h}\) is also striking. Finally, my attention was drawn to the
\clearpage\SourceLeaf{100}\HistoricalHead{95}{R}{GAUSS TO ENCKE.}
\noindent excursion that same morning at \(8^{\mathrm h}\,40'\) at the M[agnetic] O[bservatory],
when I happened to be making corresponding observations and obtained, with admirable
exactness, the same figure; the figure in Berlin is fairly similar, whereas
in Leipzig there is only a faint indication of it.

At \textsc{Weber}'s invitation, my son made observations during several previously arranged
hours on 1. and 2. October; here fortune was more favorable. In particular,
on the evening of 1. October, \(8\text{---}10^{\mathrm h}\), there were exceedingly large anomalies, which
I observed in complete agreement at the astronomical observatory. \textsc{Weber} will probably
return in the next few days and bring the Leipzig observations with him,
which I am very curious to see.

The observations of 23. 24. September show once again how necessary
and important it is to observe at short intervals of time. Since, however,
especially at places without many assistants, making such observations
for 44 hours, and 8 times a year, is altogether too exhausting,
it is probably best to set a different schedule in the future
and to abandon the previous dates altogether. In any case, those made with
\textsc{Gambey}'s instruments and at long intervals of time can, for our
purposes, be regarded as fairly useless. I should think 24 hours and
6 times a year would be enough, and interesting phenomena could certainly be expected,
if not every time, at least often enough. According to all experience to date,
large anomalies occur more often at night; so as not
to cut such anomalies in two, it would be most advisable to observe from one noon
to the next; this also has the advantage that the
troublesome arrangements for lighting need be made only
once. As soon as \textsc{Weber} is back, we will arrange what is necessary for this
and let you know. Prof. \textsc{Rosenberger} also wishes to take part
in Halle and will come here shortly to learn
the method of observation.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}My 25-pound needle has been improved considerably further by a tightly closed case.
I will soon make precise determinations to ascertain the effect of temperature.
I am now having a multiplier with 250---300 turns made for the large needle. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ \raisebox{.6ex}{.}}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{101}\HistoricalHead{96}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}[15.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 4. December 1834.\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}One of the earlier apparatuses from 1832 (one-pound needle) is now set up in the
Physics Cabinet, together with the multiplier of 68 turns, 300
feet of wire. The apparatus in the M[agnetic] O[bservatory] has a
multiplier of 200 turns, 1100 feet of wire. Since July I have
had a \textls[120]{25-pound} needle suspended in the astronomical observatory, on which the observations
show admirable agreement; for 6 weeks this needle too has had
its multiplier of 270 turns, 2700 feet of wire. All three apparatuses
are connected in one galvanic circuit; the total length of wire, the multipliers
included, is 11000---12000 feet. The experiments with this open up an
entirely new field for results expressed in precise quantitative relations. The
impossibility of measuring the time in which the current is passed through has already been repeatedly
established; in this way we compare the clocks to within a small fraction of a
second. The strength of the current is the same at all points, a
most important result, whose validity \textls[120]{during rain}, however, has yet
to be tested. Most interesting of all to me are the induction experiments,
for which there is a coil with 1026 turns of wire (which I may
already have shown you last year). A change from
\par\nopagebreak\begin{center}
\GaussFigure{e-015}{\begin{tikzpicture}[x=.0095in,y=-.0095in,line width=.65pt]
\draw (90,22)--(50,22)--(50,44)--(90,44) (110,22)--(158,22)--(158,44)--(110,44);
\draw (90,10) rectangle (110,58);
\draw (278,23) rectangle (386,45);
\draw (423,11) rectangle (443,60);
\draw (50,104) rectangle (158,126);
\draw (191,94) rectangle (210,142);
\draw (315,105)--(278,105)--(278,127)--(315,127) (335,105)--(386,105)--(386,127)--(335,127);
\draw (315,95) rectangle (335,143);
\foreach \a/\b in {90/10,423/11,191/94,315/95}{
  \begin{scope}[shift={(\a,\b)}]
  \clip (1,1) rectangle (19,47);
  \draw[line width=.3pt]
  (0,4)--(3,1) (6,4)--(9,1) (12,4)--(15,1) (18,4)--(21,1)
  (2,8)--(5,5) (8,8)--(11,5) (14,8)--(17,5)
  (0,12)--(3,9) (6,12)--(9,9) (12,12)--(15,9) (18,12)--(21,9)
  (2,16)--(5,13) (8,16)--(11,13) (14,16)--(17,13)
  (0,20)--(3,17) (6,20)--(9,17) (12,20)--(15,17) (18,20)--(21,17)
  (2,24)--(5,21) (8,24)--(11,21) (14,24)--(17,21)
  (0,28)--(3,25) (6,28)--(9,25) (12,28)--(15,25) (18,28)--(21,25)
  (2,32)--(5,29) (8,32)--(11,29) (14,32)--(17,29)
  (0,36)--(3,33) (6,36)--(9,33) (12,36)--(15,33) (18,36)--(21,33)
  (2,40)--(5,37) (8,40)--(11,37) (14,40)--(17,37)
  (0,44)--(3,41) (6,44)--(9,41) (12,44)--(15,41) (18,44)--(21,41)
  (2,48)--(5,45) (8,48)--(11,45) (14,48)--(17,45);
  \end{scope}}
\foreach \a/\b/\c in {86/5/A,115/5/B,49/51/S,160/51/N,421/5/A,447/5/B,278/51/S,390/51/N,49/133/S,161/133/N,190/149/B,213/149/A,277/134/S,389/134/N,313/150/B,339/150/A}
  \node[inner sep=0pt,font=\small\itshape] at (\a,\b) {\c};
\node[font=\small\itshape] at (220,36) {through};
\node[anchor=west,inner sep=0pt] at (-31,77) {then};
\node[font=\small\itshape] at (242,119) {up to};
\end{tikzpicture}}
\end{center}
\noindent which one can make in \(1''\) to \(2''\), sends a galvanic current into the
circuit connected to the ends of the coil wire, a current that, if it passes through the \textls[120]{whole}
circuit, produces a movement of 11 scale divisions; and since, with
the commutator (alias gyrotrope), the opposite movement of the coil can be used \textls[120]{for}
\textls[120]{the same} current, in a short time one moves the
\clearpage\SourceLeaf{102a}\HistoricalHead{97}{R}{GAUSS TO GERLING AND OLBERS.}
\noindent whole scale out of the field of view. With the apparatus for the 4 lb. needle of the\linebreak M[agnetic]
O[bservatory], the effect of the same maneuver is \(2\frac{1}{2}\) times as great.
These experiments, with which I am now occupied, are all the more interesting since
they are capable of giving very precise results, which, with purely galvanic experiments,
owing to the variability of the electromotive force and the resistance,
is only conditionally the case. Yet with regard to
the latter too, I have already found exceedingly interesting results. A commutator of
a different design has now been ordered from \textsc{Meierstein} and
will be ready shortly. With these and some other modifications
I hope to be able to make \textls[120]{two complete} changes within one second and
thus to determine the numbers in question with the utmost precision.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{102b}\HistoricalHead{97}{R}{GAUSS TO GERLING AND OLBERS.}\HistoricalFoot{XI1.}{13}
\begin{center}[16.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Olbers}.\quad [Göttingen, February 1835].\end{center}
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II, 2, S. 617.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\ .\ Concerning what has newly been added here since July 1834, I shall
perhaps soon give a notice in the G. A.\,.
\ The 25-pound needle in
the observatory, with its multiplier of 270 turns comprising 2700 feet
of wire, in the large circuit extending as far as the phys. cabinet, in which the
current has to run through a wire length of almost \(\frac{1}{2}\) mile, offers occasion for many
interesting experiments, which will still provide occupation for a long time
to come, and could provide even more extensive occupation, if the funds were not so
limited! One experiment, however, is among the most beautiful ever made in this
field, and will probably be very surprising to most natural scientists,
although I arrived at it not by chance but by premeditation
and was already certain of the outcome even before I had
made it. It is the following:

When the 25 {℔} needle is set into considerable oscillations, e.g.
as large as the box permits, about \(27^0\), the needles in the
\clearpage\SourceLeaf{103}\HistoricalHead{98}{L}{PHYSICS. CORRESPONDENCE.}
\noindent m[agnetic] O[bservatory] and in the phys. C[abinet] can meanwhile be perfectly at rest
and remain so, if the circuit is not closed or one of the needles
is shut off from it. But if the circuit is or becomes closed, so that the
multipliers in the magn[etic] Obs[ervatory] and in the Ph[ysical]
C[abinet] are included in it, these two needles instantly begin
to oscillate along. But most remarkable is the manner of the oscillations.
The natural period of oscillation of the needles is
\begin{center}\begin{tabular}{r@{\ }l@{\ }r}
25 {℔}&in the observatory\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .&\(42''{,}3\)\\
4 {℔}&in the m[agnetic] O[bservatory]\ .\quad .\quad .&\(20{,}5\)\\
1 {℔}&in the ph[ysical] C[abinet]\quad .\quad .\quad .\quad .&\(13{,}8\)
\end{tabular}\end{center}
\noindent so that, e.g., for the needle in the m[agnetic] O[bservatory] the position on
the scale at every moment \(t\) by the formula
\[
A+R\cos\left(\tfrac{t-T}{20''{,}5}\cdot180^0\right)
\]
\noindent is expressed, if \(A\) denotes the position of the needle at rest, \(R\) the in itself
arbitrary half amplitude of oscillation, \(T\) an epoch at which the needle position
was at its maximum. But when the sympathetic oscillations
set in, these are, generally speaking, always mixed, namely a
natural one of arbitrary and an induced one of definite magnitude, e.g.
under the above assumptions the formula
\[
A+R\cos\left(\tfrac{t-T}{20''{,}5}\cdot180^0\right)+r\cos\left(\tfrac{t-T'}{42''{,}3}\cdot180^0\right).
\]
\par\noindent\hspace*{\parindent}This \(r\) is proportional to the arc of oscillation of the large needle and,
when this is largest, about \(=20\) scale divisions. Almost more remarkable
is the circumstance, foreseen a priori and confirmed most perfectly
by experience, that the induced oscillations, which are of equal duration with
the inducing ones, do not have the same beginning as these,
but stand off by half a period of oscillation (the arc argument \(90^0\))
from them. The figures drawn look delightful, and I have it
in my power to make the \(R\) or the natural oscillation imperceptible,
in which case the needle is then forced to perform purely an oscillation not natural
to it; as soon as the circuit is opened, the needle
immediately takes on again its natural oscillation alone.
\clearpage\SourceLeaf{104}\HistoricalHead{99}{R}{GAUSS TO OLBERS.}\HistoricalFoot{}{13\textsuperscript{*}}
\noindent\hspace*{\parindent}Quite similar phenomena in the phys. C[abinet], only that, owing to the prevailing
ratios of magnitude, the \(r\) becomes smaller than in the m[agnetic] O[bservatory].

But most remarkable of all is the likewise exactly foreseen
case where there is in the circuit a second needle whose natural period of oscillation
is equal to that of the large one. I had not been able to realize this at once,
but now this too has been done, exactly with the expected result. In the
phys. C[abinet] the needle was made, as it is called, astatic,
i.e. two needles connected with opposite poles, of which one
is a very little stronger than the other. On this the
\par\noindent\begin{minipage}[t]{.78\linewidth}
terrestrial magnetism acts more weakly, hence longer period of oscillation,
while the multiplier acts not merely as strongly as before,
but almost 50 p[er] c[ent] more strongly still. Thus
the period of oscillation of this double needle too was brought exactly to \(42''{,}3\).
The result is that at the moment when the
circuit is closed, while the 25 {℔} one was already oscillating before,
the one in the ph[ysical] C[abinet] immediately also begins
\end{minipage}\hfill\begin{minipage}[t]{.19\linewidth}\vspace{0pt}\centering
\GaussFigure{e-016}{\begin{tikzpicture}[x=.0065in,y=-.0065in,line width=.65pt]
\draw (69,0)--(69,65);
\draw (12,65) rectangle (125,85);
\draw (65,85)--(65,138) (69,85)--(69,138);
\draw (12,138) rectangle (125,158);
\node[font=\small\itshape,inner sep=0pt] at (16,45) {N};
\node[font=\small\itshape,inner sep=0pt] at (122,45) {S};
\node[font=\small\itshape,inner sep=0pt] at (12,175) {S};
\node[font=\small\itshape,inner sep=0pt] at (124,175) {N};
\end{tikzpicture}}\end{minipage}
\par\noindent to oscillate, and these oscillations, moderate at first, constantly increased in
magnitude, so that after \(\frac{1}{2}\) hour they had grown to 300. Here, however,
the elongations are \textls[120]{simultaneous} with those of the large needle, although
according to the circumstances either of the same name (i.e. maximum with
maximum) or of opposite name (maximum with minimum). The whole phenomenon
is a kind of mirroring of what goes on in the solar system,
namely of the periodic perturbations in the first case, of the secular perturbations in the
second, only they have the advantage that, while with the planetary perturbations we
are merely idle spectators, here the effects, to be measured \textls[120]{just as sharply} or in
part \textls[120]{even much more sharply}, are produced by ourselves at will.
In general the precision in all these things is admirable.
We compare, e.g., by such maneuvers the clocks in the
observatory, the m[agnetic] O[bservatory] and ph[ysical] C[abinet]
at any moment to within \(0''{,}1\), and I am fully convinced that
we could in the same way just as surely compare directly the clocks in Göttingen and Bremen without
an intermediate station, if only someone were willing to give the money
for running a \(\frac{1}{2}\) finger-thick circuit of copper wire from Göttingen
\clearpage\SourceLeaf{105a}\HistoricalHead{100}{L}{PHYSICS. CORRESPONDENCE.}
\noindent to Bremen. Perhaps in future I can use the rails of
railways for analogous purposes.

I must still remark that, to be sure, strictly considered, just as well the
oscillations of the second or third needle must produce oscillations in the two
others; but I have found by calculation that
such are \textls[120]{imperceptible}, which the experiments also confirm. For the present,
i.e. as long as one does not also procure needles of similar force to my
25 {℔} one, or stronger ones, this interesting experiment of the
sympathetic oscillations at a great distance will therefore not be able to be reproduced elsewhere.
A couple of such 25 {℔} needles, moreover, are going
to Copenhagen. Here 12 or 14 remain for the time being. A somewhat considerable
number one must necessarily possess, in order to call forth their full force in them through repeated
mutual strengthening. \mbox{.\ .\ .\ .\ .\ .\ .\ .}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{105b}\HistoricalHead{100}{L}{PHYSICS. CORRESPONDENCE.}
\GaussNewcommand{\HistoricalCurrencyLSeventeen}{%
\GaussFigure{e-017}{
}%
}

\begin{center}[17.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 6 August 1835.\end{center}
\begin{center}\begin{minipage}{.82\linewidth}\centering\hrule\vspace{3pt}
\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, S. 411.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent But if I may tell you in confidence what in my work gives me myself
the most satisfaction, it is far more the \textls[120]{theoretical}
conquests in the domain of electromagnetism than those in that of \textls[120]{pure}
magnetism. In external circumstances other than mine, one could
probably also connect with them practical applications important for society and, in the eyes of the great
multitude, brilliant ones. With a budget
of 150 \HistoricalCurrencyLSeventeen\ annually for the observatory and the magnetic observatory together
(this only in the strictest confidence for you) truly
grand experiments can of course not be undertaken. But if one could spend thousands of
thalers on it, I believe that, e.g., electromagnetic telegraphy
could be brought to a perfection and to a scale
at which the imagination almost takes fright. The Emperor of Russia could give his
orders without an intermediate station within the same minute from Petersburg to Odessa,
indeed perhaps to Kiachta, if only the copper wire of adequate
\clearpage\SourceLeaf{106a}\HistoricalHead{101}{R}{GAUSS TO SCHUMACHER AND GERLING.}
\noindent strength (to be \textls[120]{precisely} determined in advance) were laid there \textls[120]{securely}, and at
both endpoints there were powerful apparatus and well-practiced persons.
I do not consider it impossible to devise a machinery by which a
dispatch would be played off almost as mechanically as a carillon plays a piece of music
that has once been set on a cylinder. But until such a
machinery were gradually brought to perfection, naturally
many costly experiments would first have to be made, which of course, e.g., for
the K[ingdom] of Hanover have no purpose. To have such a chain in
\textls[120]{one} stroke as far as the \textls[120]{antipodes}, 100 million
thalers' worth of copper wire would be fully sufficient; for a distance half as great
only \(\frac{1}{4}\) as much, and so in proportion to the \textls[120]{square} of the distance. Compare
with this a hint that I have given in my paper\,.

That at least the first ABC is easy to learn you can
gather from the fact that recently my daughter at once read several letters reliably
without any instruction at all.

A few weeks ago I hit upon an entirely new method of giving the signals by induction,
which in execution proves itself quite
excellent, even though for the highest perfection quite
different apparatus and properly practiced persons are first required. Only
when experiments on a large scale have been made under \textls[120]{such} circumstances
will one be able to judge how quickly one will be able to maneuver.
But I believe that it will be possible every minute to signal 5—6 letters,
so that only the length of the dispatch, but not at all the
distance, comes into consideration. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{106b}\HistoricalHead{101}{R}{GAUSS TO SCHUMACHER AND GERLING.}
\begin{center}[18.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 26 August 1835.\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent With regard to magnetogalvanic telegraphy, a few
weeks ago I hit upon an entirely new way of using induction for it,
\clearpage\SourceLeaf{107a}\HistoricalHead{102}{L}{PHYSICS. CORRESPONDENCE.}
\noindent which turns out exceedingly elegant in application. As
experience has taught, 6 to 8 letters can be transmitted per minute. Should
such telegraphy, however, be used in earnest for civil purposes and as a standing
institution of the state, it would be more advantageous
to run, instead of \textls[120]{two} strands (one chain), several of them, e.g. 7, between the
two places. Of course the costs for metal then become
higher in the same proportion; on the other hand, however, one can then easily make
the arrangements such that, first, the transmission proceeds much faster still,
and second, what might be still more important, that the routine
handling can be done by quite ordinary persons. I am convinced
that in this way electromagnetic telegraphy can be carried out partly fully
just as fast as the optical, if not faster,
partly at \textls[120]{much} lower cost, since with the former one can without question
take intervals of 20 and more miles, and thirdly with
other advantages which one lacks with the optical, e.g. independence
of weather and time of day, it remaining entirely unnoticed that
correspondence is taking place, etc. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}

Since, moreover, science is in fact not at all interested in executions
of this kind, it seems to me proper that it, although ready to render good
offices, nevertheless does not press them upon anyone, but waits until they
are sought. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{107b}\HistoricalHead{102}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}[19.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Encke}.\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent I am not disinclined to compose in future a work perhaps \textit{On the Use of the
Magnetometer}, which, without entering into deep theory, would contain all
the guidance required for the amateur and for the more refined observer.
Perhaps the form of letters would be the most appropriate. I cannot, to be sure,
deny that popular authorship of this kind is not exactly my
hobby, that I rather regard it as a sacrifice which
only usefulness can move me to make, especially since something of this kind, after the
first attempt of this sort in \textsc{Schumacher}'s Jahrbuch which I
\clearpage\SourceLeaf{108}\HistoricalHead{103}{R}{GAUSS TO ENCKE.}
\noindent made\,, costs me much more time than you would perhaps guess from it. I shall
now first wait to see whether our public knows how to appreciate such sacrifices.

More to my taste are \textls[120]{two} other closely connected
works, of which something has also already been written down. The
one, on general theorems concerning forces acting in the inverse ratio of the square
of the distances, in which, among other things, the theorem (\textit{Intensitas
etc.} p. [7]) would be proved; the second on the fundamental laws of
galvanic currents and of induction and their reduction to absolute
measures.
\ Neither of the two, however, is a work that one could simply shake out of
one's sleeve. I could name yet a fourth work, namely the General
Theory of Terrestrial Magnetism, which I would pledge myself to carry out
if the facts were available abundantly enough and in the \textls[120]{necessary
form}. This form, however, must be quite different from the usual one,
according to which the three elements are taken thus: declination, inclination
and \textls[120]{total intensity}. This form is quite useless for my purpose.
I would, however, undertake the work if we only had in addition an intensity map
that represented the \textls[120]{horizontal intensity} alone, although even
then a recasting would first still be necessary. \textsc{Hansteen} had given me hope
that he would supply me with the three maps in the desired form,
but seems to have forgotten his promise.

Some years ago I had already devised a particular method of determining the
inclination, for which a needle with a fine axis somewhat outside
the center of gravity is necessary, and in which one observes only periods of oscillation.
A quite rough experiment made by me at that time already showed the useful-
\clearpage\SourceLeaf{109}\HistoricalHead{104}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent ness of this method, but Messrs. \textsc{Sartorius} and \textsc{Listing}
have, with a better-made apparatus, in Naples quite successfully
carried it out\,, so that I should be inclined to consider this method the most accurate of all.
\ Their result, however, is not yet definitive, since one element of the needle they have
not yet determined sharply, which they intend, after their return,
to do. Absolute declination and intensity, too, they have with much care
determined; the first attempt after Göttingen. The third will presumably
be made by \textsc{Svanberg}, unless you forestall him.

Here in Göttingen, too, in the course of the past year many a
new thing has been tried experimentally. We have driven frictional electricity through the whole
chain from the physical cabinet to the observatory, measured its magnetic
effect, and found that under certain precautions only
a little is lost on the way. Magnetic telegraphy by induction impulses
we have often carried out in such a way that 7 and more letters per minute
are transmitted. That instead of the earlier inductor of 1050 windings
one of 3537 has been procured, you will already have seen from the essay cited
above [Werke V, S. 340]. In Sept[ember] we first obtained with it
physiological effects, of which M[r.] \textsc{Poggendorf} has perhaps told you,
since he happened to be present at the very first experiments and himself
took part in them. But what I found only later has, it seems to me, a
great remarkableness, namely that, if one receives the current with the lips,
i.e. lets the current flow in at one lip and flow out at the other,
one each time definitely distinguishes the direction of the current.
One always feels it, namely, at the lip where the negative flows in,
\textls[120]{only}, if the current is not too strong, or in the opposite case
at least quite predominantly. This experiment, which we have made many hundreds of times,
and even used in jest for telegraphing, never fails.

For a couple of months now, however, I have had the inductor again strengthened almost
to double, so that it has about 7000 windings.
Here the physiological effects are far stronger; one can make the current
very perceptible even passing through the only slightly moistened \textls[120]{hands},
which was not possible with the weaker inductor. The most remarkable thing of all,
\clearpage\SourceLeaf{110}\HistoricalHead{105}{R}{GAUSS TO ENCKE.}\HistoricalFoot{XI1.}{14}
\noindent however, seems to be that (for about 8—10 days now) I succeed in producing sparks,
and that these sparks, according to the direction of the current, have a
different color. I let the sparks jump from a fine needle
to a \textls[120]{solid} metal surface (not mercury), where the positive
current gives a bright yellow spark with a tinge of \textls[120]{green}, the negative
a \textls[120]{violet} or sometimes \textls[120]{red}-yellow spark. Several times the latter has
melted the point of the needle. The distance, however, must be very
small, presumably under \(\frac{1}{1000}\) inch, and for the adjustment I use
a very fine screw (about 80 threads to the inch). With another,
much coarser screw the experiment has so far not been willing to succeed.
The sparks occur even when the current passes through the \textls[120]{whole} chain,
now almost a mile long. A host of highly
interesting experiments can be connected with this, especially once I have
arranged my apparatus somewhat more conveniently.

I heartily congratulate you on the completion of your observatory. The
possession of such rich resources must give you great enjoyment.

Always with unchanging friendship
\begin{flushright}yours\par\medskip C. F. \textsc{Gauss}.\end{flushright}
\par\indent Göttingen,  January 1836.
\par
\indent To Mr. von \textsc{Humboldt}, who will presumably now have returned to Berlin,
I ask you earnestly to commend me most warmly. In the last few
days we have also begun to concern ourselves with thermogalvanic
currents. By means of a simple device we can drive such currents
through the whole chain, 1 mile long, so that e.g. from the observatory
all 4 magnetometers (among which now two with 25-pound bars, since
\textsc{Weber} has also suspended one such for himself) can be set in very considerable
motion. The nature of these currents is not at all
different from that of those produced in other ways.
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{111}\HistoricalHead{106}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}[20.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 17 January 1836.\end{center}
\begin{center}\begin{minipage}{.82\linewidth}\centering\hrule\vspace{3pt}
\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, S. 435.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent From the rich domain of electromagnetism I have, since the beginning
of this year, subjected yet another fine province to our apparatus, namely
thermogalvanic excitation. By means of a special simple device
I produce \textls[120]{these} currents too in such strength that from
the observatory a 24-pound needle in the physics cabinet is set in great
motion. I think this will be a most important means
for carrying out, in the physical theory of heat, the most interesting and finest
experiments. — Some other experiments related to this I have
set myself for the near future. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}

\bigskip\Needspace{14\baselineskip}
\begin{center}[21.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 1 March 1836.\end{center}
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, S. 633.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Since Jan[uary] I have also begun some experiments on so-called thermomagnetism,
more correctly thermogalvanism; we have arranged new
apparatus with which the effect can be strengthened quite extraordinarily.
Perhaps one can make of it, for pyrometry (blast furnaces,
porcelain kilns, smelting furnaces etc.), very important applications. My
own experiments, to be sure, given the paltry means at my disposal,
always remain confined only to a small scale. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{112}\HistoricalHead{107}{R}{GAUSS TO OLBERS.}\HistoricalFoot{}{14\textsuperscript{*}}
\begin{center}[22.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 18 March 1836.\end{center}
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, S. 635.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Heartfelt thanks for the support that you have procured for my son's journey
through letters of recommendation. — With some anxiety
I listen to the storm that has raged here without interruption this whole week.

To become aware of the wide extent of such storms, our
magnetic observations sometimes give occasion. During the last term day,
30/31 January, it stormed very hard here: from \textls[120]{all} places from which
corresponding observations have come in (Haag, Leipzig, Marburg,
München, Mailand, Catanea) there resound at the same time complaints about the violent
disturbing storm.

Nevertheless this term day has been the most remarkable of all those
awaited so far. Several large and rapid movements have occurred;
but not only in these, but also in the smaller ones, there is found
for all places the most striking harmony, only here too again, the farther
to the south, the smaller the movements, and indeed the decrease in the magnitude
of the movements in a \textls[120]{much} stronger ratio than that in which the horizontal
intensity increases (cf. A. N. No. 276, S. 186 at the very bottom).
\ 
We must therefore, it seems, seek the seats of the magnetic thunderstorms almost always preferentially
in the far north. But in order to ascertain the seats in individual cases,
our association must first be spread \textls[120]{much farther} than
it is so far, and even then the work will by no means be an easy one,
for a reason which, as I hope, I shall easily be able to make clear
to you. Already now many experiences indicate that in one day
an almost innumerable multitude of such magnetic thunderstorms or eruptions
take place, which may be at \textls[120]{very different places}. Suppose,
for example, that there is just one eruption near Island which in Göttingen would give roughly
\clearpage\SourceLeaf{113}\HistoricalHead{108}{L}{PHYSICS. CORRESPONDENCE.}\HistoricalFoot{}{}
\noindent such a figure for the motion of the magnetic needle, and in Sicilien
\par\noindent\begin{minipage}[t]{.19\linewidth}\vspace{0pt}\centering
\GaussFigure{e-018}{\begin{tikzpicture}[x=.0075in,y=.0075in,line cap=round,line join=round]
\draw[line width=1pt] (0,0) .. controls (20,5) and (45,22) .. (59,47)
.. controls (70,65) and (78,102) .. (87,103)
.. controls (92,104) and (96,97) .. (96,92)
.. controls (96,64) and (94,33) .. (105,15)
.. controls (116,-3) and (126,-1) .. (143,1);
\end{tikzpicture}}
\end{minipage}\hfill\begin{minipage}[t]{.78\linewidth}\vspace{0pt}
a quite similar but much smaller one. Let there be, half an hour
later, a similar one above (or below\textsuperscript{*)}) Arabien. This, on
its own, will also produce a similar figure, but
for Sicilien the larger one, for Göttingen the smaller. In accord-
\end{minipage}\par\noindent
ance with the ratio of the strengths of the two eruptions, the forms of the
composite phenomena resulting from this may now become very unequal
and, as is clear on some reflection, the times of the maxima and minima
at different places may also turn out very unequal. Cases have often already
occurred where one is quite naturally led to assume such a course of events.
Look, for example, in the A[stronomischen] N[achrichten] issue
276, in the drawing, at the hour from 15\textsuperscript{h}—16\textsuperscript{h}.
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) For about \textls[120]{that} we as yet know nothing at all, and where all ground is lacking, I hate all hypothesizing.}
\endgroup\ 
But evidently there will be need of \textls[120]{very many, very widely separated and very reliable and
precise} observations in order to resolve such mixed effects into their
individual constituents, and for these reasons a really
great spread of the apparatus and of the knowledge of how to handle them is indeed
very desirable; above all, however, also a proper, thorough insight
into what can be accomplished with them, compared with the formerly used
apparatus, with which, I believe, \textls[120]{such} problems could not
even have been talked about.

Moreover, the union is already spreading more and more. \textsc{Meierstein}
has delivered apparatus to Halle, Freiberg, Wien and Bonn (where they are, to be sure,
not yet in operation), to Haag and München, where excellent observations are made,
to Upsala, where a start is to be made shortly. In progress
he has apparatus for Greenwich and Dublin. To Breslau, from here,
bars have been sent. For Krakau \textsc{Breithaupt} in Cassel is supplying an apparatus etc.

Only with Berlin will things not move forward.

The observations of the last term day will probably also be lithographed
yet. The difficulty arises, however, of how, for future regular
\clearpage\SourceLeaf{114}\HistoricalHead{109}{R}{GAUSS TO OLBERS AND SCHUMACHER.}
\noindent lithographing, the \textls[120]{costs} are to be covered. \textsc{Weber} thought that
this might perhaps be done through the joining together of the participants and friends,
in which case the expense for an individual would not be so very great
and he could receive half a dozen copies for it. But I doubt
that this is feasible, for naturally H[err] Prof. W[\textsc{eber}] cannot
engage in the dispatching and collecting of money; that would have to be done through the mediation
of, say, an art dealer or bookseller, which, however, could hardly
be arranged here in Göttingen, especially since the business, given its fragmentation,
would after all be too insignificant.

I have instead proposed to H[err] Prof. \textsc{Weber} that he found in Göttingen a
general physical journal of its own, which besides
many other benefits would also, for the storing of the magnetic observations,
offer a convenient means. But I do not yet know whether his
great modesty will permit him to undertake something of this kind. I myself
can of course do nothing for it except at times give a small
contribution. For my whole way of working has an entirely opposite
direction; my works are not for \textls[120]{filling space}, and a couple of sheets
require years of preliminary work. Also, the greatest torment to me is, by a fixed
time, \textls[120]{to have to} complete a piece of work.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{114b}\HistoricalHead{109}{R}{GAUSS TO OLBERS AND SCHUMACHER.}
\GaussNewcommand{\HistoricalCurrencyTwentyThreeA}{%
\GaussFigure{e-019}{
}

\begin{center}[23.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 24 June 1836.\end{center}
\begin{center}\begin{minipage}{.82\linewidth}\centering\hrule\vspace{3pt}
\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, S. 73.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent \textsc{Steinheil} is now laying (as a trial experiment for a magnetic telegraphy to be extended further in the future
) a wire line from München to Bogenhausen,
on which occasion he has already made an interesting observation —
grounded, as I suspect, in atmospheric electricity, which
can thus be made extraordinarily strongly visible on the magnetometers.
\clearpage\SourceLeaf{115}\HistoricalHead{110}{L}{PHYSICS. CORRESPONDENCE.}
\indent For the magnetic telegraphy between Leipzig and Dresden,
reportedly, 8000 \HistoricalCurrencyTwentyThreeA\ have been set aside, namely first 2000 \HistoricalCurrencyTwentyThreeB\ for the railway section
from Leipzig to Wurzen. I hear this from \textsc{Weber}, but am uncertain
whether the news may already be made known.
\begin{flushright}Always yours\hspace*{.18\linewidth}\\[6pt]
C. F. G.\hspace*{.12\linewidth}\end{flushright}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{115b}\HistoricalHead{110}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}[24.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 23 July 1836.\end{center}
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, S. 642.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Among my present magnetic experiments the most remarkable
is one in which the induction effect of terrestrial magnetism on a 700-fold
wire ring, covered and altogether over 13000 feet long, is determined.
This ring, or this wheel, is turned about an axis which forms a horizontal
diameter of the wheel. This axis of rotation makes exactly a right
angle with the magnetic meridian, and the two ends of the wire
are carried on to the multiplier of the large magnetometer of the observatory,
which multiplier \textls[120]{now} consists of 610 windings of covered
wire. The rotation takes place in time with the clock, every 2 seconds
one revolution, and after each half revolution, by means of a
special mechanism, the connection of the wire ends of the wheel with
their continuations is reversed. The arrangement is, as prescribed by the theory, such that
this reversal takes place exactly when the wheel is parallel to the magnetic equator,
or, more simply said, normal to the direction of the terrestrial-magnetic
force. Thus the current produced by the induction always acts in
one and the same sense on the magnetometer and, although the whole length of wire
is about 20000 feet, still produces a deflection of several
hundred scale divisions on the 25-pound needle. In some experiments
the wire of the inductor (\textsc{Schumacher}'s J. B. 1836, S. 41),
\clearpage\SourceLeaf{116}\HistoricalHead{111}{R}{GAUSS TO GERLING AND OLBERS.}
\noindent which, however, now has not 3537 but 7000 windings, is also taken into the
circuit, so that the current has to run through about 27000 Paris feet of very thin
wire, and then it still gives an excursion of 325 scale divisions.
These experiments form part of those which have as their
purpose to bring everything that relates to the interaction between magnetism
and galvanic currents to absolute measures. Approximate
numerical determinations are already given by my earlier experiments. The present ones,
however, will increase the precision still greatly.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\bigskip\Needspace{13\baselineskip}
\begin{center}[25.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 19 December 1836.\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent My son is now back in Stade; he stayed 3 weeks in Paris
and met with much obligingness from the scholars there,
especially from \textsc{Poisson} and \textsc{Libri}. He also became acquainted with \textsc{Arago},
who declared to him that he did, after all, prefer \textsc{Gambey}'s apparatus to
mine, because the latter showed \textls[120]{too many} anomalies. \textsc{Airy-Christi}'s misgivings,
on the other hand, consisted, as you will recall, in that they
thought my apparatus showed \textls[120]{too few} anomalies.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{116b}\HistoricalHead{111}{R}{GAUSS TO GERLING AND OLBERS.}
\GaussNewcommand{\HistoricalCurrencyTwentyThreeA}{%
}}

\begin{center}[26.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 2 September 1837.\end{center}
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, S. 649.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent At the session of the Society during the jubilee (19 September) I shall give a
lecture on a new means for magnetic observations.
It concerns a new apparatus which, for the (horizontal) intensity,
\clearpage\SourceLeaf{117}\HistoricalHead{112}{L}{PHYSICS. CORRESPONDENCE.}
\noindent does exactly the same as the magnetometer does for the declination, whereby
the problem (Resultate, S. 12), so far as the horizontal part of the
terrestrial magnetic force is concerned, is thus settled. Of a rough trial
of the basic idea you will find an indication in \textsc{Schumacher}'s Jahrbuch 1836,
S. 19, from which, to be sure, one cannot tell \textls[120]{in what} the means consists,
but only a secondary part of what is done \textls[120]{with it}. This
summer, however, I have had the apparatus properly built, and indeed
the last two term days (the principal term day of 29 July and the
extra term day of 31 August) have been observed completely with it, while just as
completely in both, in the M[agnetic] O[bservatory] as well, the course
of the declination has been observed.

The horizontal part of terrestrial magnetism can thus now be observed as sharply
as the stars in the sky. But with the vertical
part a similar precision will \textls[120]{never} be attainable;
whoever has properly studied the passage of the \textit{Intensitas vis etc.} p. 15 »Ex hoc rem — requiratur«
and taken it to heart will easily see this for himself. But even if
one cannot attain the same precision as with the horizontal part,
I am nevertheless convinced that one can attain much more
than has been attained so far. That, however, is something I cannot
engage in. With the instrumental aids for the two elements
of the horizontal part, intellectual means could suffice, i.e. by a
\textls[120]{proper arrangement} one could produce apparatus for attaining the highest
precision which really require no excessively fine mechanical work
and can be made at small cost. (The
new apparatus does not come to 50 \HistoricalCurrencyTwentySix, not counting, of course, everything already on hand that
is used with it, namely the clock, theodolite and magnetic bar.)
On the other hand, in everything in which the vertical part of the magnetic
force comes into play in any way, be it as inclination or
otherwise, very finely, very perfectly worked, and therefore in the end also costly
\clearpage\SourceLeaf{118}\HistoricalHead{113}{R}{GAUSS TO OLBERS AND ENCKE.}
\noindent instruments are indispensable, essential, and cannot be replaced by anything
else. An inclination apparatus of the usual design,
which is only meant to satisfy as far as we really are now, thus with which one
is still far, very far behind what one must wish for, already costs
more than I have to spend in one or two years for the observatory and the magnetic
installations \textls[120]{together}.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\bigskip\Needspace{19\baselineskip}
\begin{center}[27.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 20 November 1838.\end{center}
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, S. 697.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent I am now planning to have the apparatus that is mentioned in the »Resultate for
1837« p. 7—8 built in a special way of its own.
The modification which \textsc{Weber} has made under the name of induction inclinatorium
is indeed \textls[120]{ingenious in the highest degree}; but I do
not believe that one can ever obtain very \textls[120]{sharp} results in this way.
I am going back to my old method (in which a magnetometer entirely separate
from the rotation apparatus is used), but I am having two divided
circles and arrangements for precise leveling attached to the former. I
am inclined to believe that with it one can obtain fairly sharp inclinations, at least
as sharp as with the usual inclinatoria, indeed,
if one wishes to combine still other things with it, also absolute declination.
But I shall first await the outcome before I say anything further about it.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{118b}\HistoricalHead{113}{R}{GAUSS TO OLBERS AND ENCKE.}\HistoricalFoot{XI1.}{15}
\begin{center}[28.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Encke}.\quad Göttingen, 8 September 1839.\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent The kind interest which you show in my general theory of
terrestrial magnetism has been very gratifying to me. If this work
\clearpage\SourceLeaf{119}\HistoricalHead{114}{L}{PHYSICS. CORRESPONDENCE.}\HistoricalFoot{}{}
\noindent has any merit, it consists in my opinion in the fact that one
formerly did not know how one should tackle the matter at all, and that
the way to it is now open. I have made a numerical application
reluctantly insofar as I had, and have, the conviction that the crude
data at present hardly deserve so great a mechanical labor as I have had to expend,
and that with good data a labor \textls[120]{no longer} could and should have delivered altogether
more satisfying results. Nevertheless,
I was just as convinced that a \textls[120]{mere} exposition of the
theory would have found no acceptance at all.

In regard to one point, moreover, you seem not to have placed yourself entirely in
the proper standpoint, namely in that on pag. 47 you have found a
\textls[120]{stumbling block}. You seem to regard this merely as a small side point
where you did not immediately succeed in filling the gap.
But it was not at all my intention that the matter should be regarded from
\textls[120]{this} point of view. Rather, this is only one
main theorem from a larger theoretical investigation, on which I myself,
by my own standard, place a much greater value than on
the whole treatise that is now printed, insofar as in \textls[120]{that} work 10 times
more \textls[120]{intellectual steps independent of one another} have to be taken than
in this one, where really, once the basic idea has been grasped, everything
follows of itself.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{119b}\HistoricalHead{114}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}[29.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Herger}.\end{center}
\noindent\hspace*{.18\linewidth}Well-born\par
\noindent\hspace*{.25\linewidth}Highly honored Sir.\par\medskip
\indent For the kind gift which, with the first installment of your
valuable work, so elegantly furnished also in its outward appearance, you
\clearpage\SourceLeaf{120}\HistoricalHead{115}{R}{GAUSS TO HERGER.}
\noindent have made me, I do not fail to offer you my due and most obliging
thanks. The persevering diligence you have shown in it, as well as
the accuracy and neatness of the execution, do you credit and
deserve every recognition. Your curves are in fact nothing other
than the orthogonal trajectories (for thus, without doubt, the illegibly
written word in Mr. von \textsc{Humboldt}'s letter will have to be read)
of those curves which according to my theory represent equal potentials.
But the shape of the one as well as of the other system of curves in
\textls[120]{the vicinity} of artificial magnets cannot be determined theoretically or a priori
without knowing beforehand the distribution of magnetism in the interior of these,
and so, as Mr. Pr[ofessor] \textsc{Ermann} rightly remarks, your
curves offer a very valuable material by which every hypothesis put forward or yet to be put forward
about such a distribution will be able to be tested.
If I might permit myself to express one more wish, it would be this:
that in the introduction, concerning the experiments themselves on which the drawn
curves are based, a more complete detail be communicated, a wish
which you have perhaps already resolved yourself to fulfill in the course of the
introduction, since this is in fact the most suitable means
of strengthening and increasing confidence in your results.

Accept the expression of the particular esteem with which I
remain Your Well-born's
\begin{flushright}most devoted servant\hspace*{.12\linewidth}\\[6pt]
C. F. \textsc{Gauss}.\hspace*{.16\linewidth}\end{flushright}
\indent Göttingen, 11 February 1845.
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{121}\HistoricalHead{116}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}[30.]\end{center}
\begin{center}\textsc{Gauss} to \textsc{Bessel}.\quad Göttingen, 31 December 1831.\end{center}
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Berlin 1880, S. 504.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent In reading \textsc{Poisson}'s older memoir on electricity
(1812) I recently came upon a theorem that is new as far as I know and, as it seems to me,
pretty. He starts [loc. cit. S. 3] from the assumption that the free electricity
collects beneath the surface of an insulated conductor, and holds that it
is not sufficient that the resultant of all repulsions at each point
of the inner surface of that layer of electricity be perpendicular to it, but
that the physical problem demands in addition the condition that the resultant
at every point of the inner enclosed space be \(=0\), because otherwise
new electricity would be decomposed. One may grant this assertion in itself,
but I \textls[120]{prove} that, on the assumption of repulsion in the
inverse duplicate ratio of the distance, the second condition is already
contained of itself in the first. Then it clearly becomes an error
to appeal anew to physical nature where mathematics already
furnishes the matter of itself. My theorem holds just as well for attractive
forces and then reads: If a body of whatever shape, homogeneous
or not homogeneous, consists of parts that exert an attractive force
in the inverse duplicate ratio of the distance, and this
body encloses a hollow space at whose boundary at no
point an oblique resultant takes place, then the resultant at every point
of this boundary as well as at every point of the hollow space is \(=0\). —
Once one has grasped the theorem, the proof is not exactly
hard to find.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\bigskip\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\NoSourceHead\pdfbookmark[0]{[DIOPTRICS.]}{en-div-122-0}\hypertarget{en-div-122-0}{}\zlabel{en-div-122-0}\SourceLeaf{122}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}
{\Large [DIOPTRICS.]}\par\bigskip
{\large\textls[150]{POSTHUMOUS PAPERS.}}\par\bigskip
[I.]\par\medskip
NEW ALGORITHM.\par\medskip
\rule{\linewidth}{.4pt}\par
{\small [From notebook 21, Bg, Essays, Notes and Calculations pertaining to Mathematics and Astronomy; Begun September 1813, S. 27, 28.]}\par
\rule{\linewidth}{.4pt}
\end{center}
\noindent\hspace*{\parindent}The quantities $A, B, C, D$ etc. arise from $a, b, c, d$ etc. in such a way that
\[
A=a,\quad B=bA-1,\quad C=cB-A,\quad D=dC-B\quad\text{etc.}
\]
\noindent We then denote
\[
A\text{ by }(a,a),\quad B\text{ by }(a,b),\quad
C\text{ by }(a,c),\quad D\text{ by }(a,d)\quad\text{etc.},
\]
\noindent where the order of $a, b, c, d$ etc. is thus regarded as fixed.

This algorithm has the interesting property that one can always replace\ \textls[120]{four} or more consecutive elements by \textls[120]{three}.

One then has the following beautiful theorems (ord[er] $a,b,c,\, .\, .\, .\ g,h,i,\, .\, .\, .\ p,q,r,\, .\, .\, .\ z$)
\begin{equation}
(a,p)\mathbin{.}(i,z)-(i,p)\mathbin{.}(a,z)=(a,g)\mathbin{.}(r,z),,
\tag*{I.}
\end{equation}
\begin{equation}
\begin{aligned}
\partial(a,z)={}&(b,z)\partial a+(a,a)(c,z)\partial b\mathbin{+}{}\\
& (a,b)(d,z)\partial c+(a,c)(e,z)\partial d+\text{etc.}
\end{aligned}
\tag*{II.}
\end{equation}

\clearpage\SourceLeaf{123}\HistoricalHead{118}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
These formulas become still more elegant if the notation\ is modified and
\[
\begin{gathered}
(a,a)=0,\quad (a,b)=1,\quad (a,c)=b,\\
(a,d)=c(a,c)-(a,b),\quad (a,e)=d(a,d)-(a,c)\quad\text{etc.}
\end{gathered}
\]
\noindent are put. One then has, namely:
\begin{equation}
(a,p)\mathbin{.}(i,z)-(i,p)\mathbin{.}(a,z)=(a,i)\mathbin{.}(p,z),
\tag*{I[a].}
\end{equation}
\begin{equation}
\begin{aligned}
\partial(a,z)={}&(a,b)(b,z)\partial b+(a,c)(c,z)\partial c\mathbin{+}{}\\
& (a,d)(d,z)\partial d+\text{etc.}
\end{aligned}
\tag*{II[a].}
\end{equation}

Let $\mu+1$ lenses be arranged on one axis, their focal lengths being $\frac{1}{f},\frac{1}{f'},\frac{1}{f''},\frac{1}{f'''}$ etc. $\frac{1}{f^\mu}$, and their distances from one another being $h,h',h'',\, .\, .\, .\ h^{\mu-1}$. Put, with the above elements $a,b,c$ etc. now corresponding to the quantities $f,h,f',h',f'',h''$ etc.:
\[

\]
\begin{center}etc.\end{center}
\noindent\hspace*{\parindent}The meaning of these quantities is illustrated by the following figure:
\begin{center}
\GaussFigure{e-025}{%
}
\end{center}

\clearpage\SourceLeaf{124}\HistoricalHead{119}{R}{NEW ALGORITHM.}
Here one now has:
\par\smallskip\noindent
%
\par\medskip
For farsighted eyes one must have $\beta^\mu=0$; for nearsighted ones, whose distance of distinct vision $=k$, one must have $\beta^\mu\delta^\mu k=-1$.

The width of the colored fringe around the field of view becomes
\begin{equation}
\tfrac{1}{2}\delta^\mu g(\alpha^\mu\partial\delta^\mu-\beta^\mu\partial\gamma^\mu)
\tag*{[VII]}
\end{equation}
\noindent and indeed the fringe, when this quantity becomes positive, is blue; red when it is negative
\begin{equation}
\begin{aligned}
={}&\frac{1}{2}\delta^\mu g\frac{\partial n}{n-1}\{\alpha'\gamma'f'+\alpha''\gamma''f''\mathbin{+}{}\\
&\alpha'''\gamma'''f'''+\alpha^{\mathrm{IV}}\gamma^{\mathrm{IV}}f^{\mathrm{IV}}+\text{etc.}+\alpha^\mu\gamma^\mu f^\mu\},
\end{aligned}
\tag*{[VIIa]}
\end{equation}
\begin{equation}
\begin{aligned}
={}&\frac{1}{2}\delta^\mu g\frac{\partial n}{n-1}\{\alpha'(\delta+\delta')+\alpha''(\delta'+\delta'')\mathbin{+}{}\\
&\alpha'''(\delta''+\delta''')+\text{etc.}+\alpha^\mu(\delta^{\mu-1}+\delta^\mu)\},
\end{aligned}
\tag*{[VIIb]}
\end{equation}
\begin{equation}
\begin{aligned}
={}&\frac{1}{2}\delta^\mu g\frac{\partial n}{n-1}\{\gamma'(\beta+\beta')+\gamma''(\beta'+\beta'')\mathbin{+}{}\\
&\gamma'''(\beta''+\beta''')+\text{etc.}+\gamma^\mu(\beta^{\mu-1}+\beta^\mu)\}.\!
\end{aligned}
\tag*{[VIIc]}
\end{equation}
\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\NoSourceHead\SourceLeaf{125}
\begin{center}
[II.]\par\medskip
{\large [ANALYSIS OF TELESCOPES.]}\par\medskip
\rule{.55\linewidth}{.4pt}\par
{\small [From Handbuch 20, Bf, S. 306, 308, 309.]}\par
\rule{.55\linewidth}{.4pt}\par\bigskip
[A.]\par\medskip
\textbf{Dimensions of Baumann's comet seeker.}
\end{center}
\begin{center}\small
\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.45}
\begin{tabular}{l|r|c|c|c}
\hline\hline
{}[Lenses]&Focal length&Diameter&Thickness&Distances\\
\hline\hline
Objective&$862$&$52$&$15$&$772{,}7[-x=h]$\\
{}[Eyepiece] 1&$5576=181{,}8$&$60{,}8$&$6{,}5$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$94{,}2\ [=h']$}\\
\hfill 2&$2984=97{,}3$&$45{,}4$&$5{,}4$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$14{,}2\ [=h'']$}\\
\hfill 3&$2065=67{,}3$&$38$&$5{,}0$&
\end{tabular}
\end{center}
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
[f\ ={}]&\ 1:862\quad[=0{,}00116009]\\
{}[f'\ ={}]&\ 1:181{,}8\ [=0{,}00550055]\\
{}[f''\ ={}]&\ 1:\phantom{1}97{,}3\ [=0{,}01027749]\\
{}[f'''\ ={}]&\ 1:\phantom{1}67{,}3\ [=0{,}01485884]
\end{aligned}
\]
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\alpha&=+1\\
{}[(f,h)\ ={}]\ \alpha'&=-0{,}103596[-0{,}00116009x]\\
{}[(f,h')\ ={}]\ \alpha''&=-0{,}059363[+0{,}00055899x]\\
{}[(f,h'')\ ={}]\ \alpha'''&=+0{,}075266[-0{,}00038681x]
\end{aligned}
\]

\clearpage\SourceLeaf{126}\HistoricalHead{121}{R}{ANALYSIS OF TELESCOPES.}\HistoricalFoot{XI$_1$.}{16}
\[
\begin{aligned}
[f={}]\ \beta&=+0{,}00116009\\
{}[(f,f')\ ={}]\ \beta'&=-0{,}00172993[-0{,}00000638x]\\
{}[(f,f'')\ ={}]\ \beta''&=+0{,}00111983[+0{,}0000121263x]\\
{}[(f,f''')\ ={}]\ \beta'''&=-0{,}00000146[-0{,}0000178676x]
\end{aligned}
\]
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\gamma&=0\\
\gamma'&=+772{,}7\ [-1{,}0000x]\\
\gamma''&=-466{,}52[+0{,}48185x]\\
\gamma'''&=+352{,}28[-0{,}333219x]
\end{aligned}
\]
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\delta&=+1\\
\delta'&=+3{,}2503\ [-0{,}0055x]\\
\delta''&=-8{,}0450\ [+0{,}010453x]\\
\delta'''&=+13{,}27952[-0{,}015404x]
\end{aligned}
\]
\noindent\rule{\linewidth}{.4pt}\par\medskip
For a nearsighted eye, whose distance of distinct vision is $k=147\ \mathrm{mm}$, one has
\[
\beta'''\mathbin{.}\delta'''\mathbin{.}147=-1,
\]
\noindent thus, on substituting the above values
\[
x^2-864{,}18x=-24641,
\]
\noindent which gives for $x$ the value:]
\[
x=29{,}6\ \mathrm{mm};
\]
\noindent [the second value of $x$ resulting from the equation is to be rejected on physical grounds.]
\begin{center}Colored fringe\end{center}
\[
\begin{array}{r@{\;}r@{\;}r@{\;}r}
[\alpha'\gamma'f'\ ={}]&+4{,}2503-0{,}103596&=&-0{,}440\\
{}[\alpha''\gamma''f''\ ={}]&-4{,}7947-0{,}059363&=&+0{,}285\\
{}[\alpha'''\gamma'''f'''\ ={}]&+5{,}0859+0{,}075266&=&+0{,}382\\\cline{4-4}
&&&+0{,}227
\end{array}
\]

\clearpage\SourceLeaf{127}\HistoricalHead{122}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
[Field of view $g=2\mathbin{.}7500''$]
\[
\begin{aligned}
0{,}227\mathbin{.}7500''&=1702''{,}5\\
\partial n&=0{,}0108\\
n-1&=0{,}515\\
\frac{1702''{,}5\mathbin{.}0{,}0108}{0{,}515}&=]\ 35''{,}7.
\end{aligned}
\]
\begin{center}\rule{.2\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{127b}\HistoricalHead{122}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\begin{center}[B.]\end{center}
\noindent{\small [S. 308]}
\begin{center}\textbf{Analysis of my Fraunhofer draw-tube telescope.}\end{center}
\begin{center}\small
\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1.5}
\begin{tabular}{l|c|c|c|c}
\hline\hline
&Focal length&Aperture&Distance from 4&\shortstack{[Distances of the lenses\\from one another]}\\
\hline\hline
Objective&$444\ \mathrm{mm}$&$35$&$629{,}09-x$&\raisebox{-.55\normalbaselineskip}[0pt][0pt]{$452{,}28-x\ [=h]$}\\
1 Eyepiece&$30{,}7$&$17$&$176{,}8$&\raisebox{-.55\normalbaselineskip}[0pt][0pt]{$46{,}2\quad[=h']$}\\
2&$38{,}9$&$15$&$130{,}0$&\raisebox{-.55\normalbaselineskip}[0pt][0pt]{$78{,}0\quad[=h'']$}\\
3&$44{,}0$&$21$&$52{,}6$&\raisebox{-.55\normalbaselineskip}[0pt][0pt]{$52{,}6\quad[=h''']$}\\
4&$31{,}1$&$14$&$0$&
\end{tabular}
\end{center}
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\alpha&=+1{,}0000\\
\alpha'&=+0{,}01864-0{,}002252x\\
\alpha''&=-0{,}09462-0{,}001137x\\
\alpha'''&=+0{,}03330+0{,}004580x\\
\alpha^{\mathrm{IV}}&=+0{,}04797-0{,}001427x
\end{aligned}\qquad
\begin{aligned}
\beta&=+0{,}002252\\
\beta'&=-0{,}001644-0{,}00007335x\\
\beta''&=-0{,}000786+0{,}00004414x\\
\beta'''&=+0{,}001543+0{,}00005995x\\
\beta^{\mathrm{IV}}&=+0{,}000000-0{,}0001584x
\end{aligned}
\]
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\gamma&=0\\
\gamma'&=+452{,}28-1{,}0000x\\
\gamma''&=+182{,}14-0{,}5048x\\
\gamma'''&=-888{,}04+2{,}0335x\\
\gamma^{\mathrm{IV}}&=+302{,}44-0{,}6336x
\end{aligned}\qquad
\begin{aligned}
\delta&=+1\\
\delta'&=+13{,}732-0{,}03257x\\
\delta''&=-9{,}050+0{,}01960x\\
\delta'''&=-11{,}133+0{,}02662x\\
\delta^{\mathrm{IV}}&=+20{,}861-0{,}04699x
\end{aligned}
\]

\clearpage\SourceLeaf{128}\HistoricalHead{123}{R}{ANALYSIS OF TELESCOPES.}
Distance of distinct vision of a myopic eye $=k$.\par
\noindent\hspace*{\parindent}One must have
\[
\beta^{\mathrm{IV}}\delta^{\mathrm{IV}}k+1=0.
\]
\noindent\hspace*{\parindent}For $k=147\ \mathrm{mm}$,
\[
x=2{,}05.
\]
\begin{center}Magnification from an experiment:\end{center}
\[
\frac{3^{0}\,40'\,25''}{10'\,35''}=20{,}83.
\]
\begin{center}Apertures of the eyepieces\end{center}
\begin{center}
\GaussNewcommand{\arraystretch}{1.35}\setlength{\tabcolsep}{1em}
\begin{tabular}{c|c}
for field of view&[for] brightness\\
$[g\gamma'\ ={}]\ 10{,}7$&$0{,}7\ [=\omega\alpha']$\\
$[g\gamma''\ ={}]\ 4{,}3$&$3{,}4\ [=\omega\alpha'']$\\
$[g\gamma'''\ ={}]\ 21{,}0$&$1{,}2\ [=\omega\alpha''']$\\
$[g\gamma^{\mathrm{IV}}\ ={}]\ 7{,}2$&$1{,}7\ [=\omega\alpha^{\mathrm{IV}}].$
\end{tabular}
\end{center}
\noindent\begin{minipage}[t]{.47\linewidth}
\begin{center}Colored fringe\end{center}
\[
\begin{array}{l}
+0{,}2746\ [=\alpha'\gamma'f']\\
-0{,}4430\ [=\alpha''\gamma''f'']\\
-0{,}6721\ [=\alpha'''\gamma'''f''']\\
+0{,}4675\ [=\alpha^{\mathrm{IV}}\gamma^{\mathrm{IV}}f^{\mathrm{IV}}]\\\hline
{}[-0{,}3748]
\end{array}
\]
\end{minipage}\hfill\begin{minipage}[t]{.51\linewidth}
\begin{center}Field of view $[g]=1^{0}\,21'\,25''$\end{center}
\[ [\tfrac12 g=40'\,45''] \]
\end{minipage}
\[
-0{,}3748\times40'\,45''=-917''
\]
\[
\left[917''\mathbin{.}\frac{\partial n}{n-1}=\right]
917''\times\frac{0{,}0108}{0{,}515}=19''
\]
\[
[19''\mathbin{.}20{,}83=6'\,35''\,2].
\]
\begin{center}\rule{.2\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{129}\HistoricalHead{124}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\begin{center}[C.]\end{center}
\noindent{\small [S. 309]}
\begin{center}
\textbf{Analysis of my small Ramsden telescope.}\par\medskip
(The units are tenths of a foot.)
\end{center}
\begin{center}
\GaussNewcommand{\arraystretch}{1.4}\setlength{\tabcolsep}{9pt}
\begin{tabular}{r|c|c|c}
\hline\hline
&[Focal l.]&[Distances]&Apert[ure]\\
\hline\hline
Obj.&$7{,}866$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$8{,}097$}&$0{,}96$\\
{}[Eyep. 1]&$0{,}702$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$0{,}857$}&$0{,}35$\\
{}[2]&$0{,}837$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$1{,}407$}&$0{,}31$\\
{}[3]&$0{,}842$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$1{,}104$}&$0{,}41$\\
{}[4]&$0{,}585$&&$0{,}29$
\end{tabular}\par\medskip
Stop $10\ \mathrm{mm}=0{,}306$ [tenths of a foot]
\end{center}
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\alpha&=+1{,}0000\\
\alpha'&=+0{,}02937\\
\alpha''&=-0{,}10247\\
\alpha'''&=+0{,}05023\\
\alpha^{\mathrm{IV}}&=+0{,}05661
\end{aligned}\qquad\qquad
\begin{aligned}
\beta&=+0{,}12713\\
\beta'&=-0{,}08530\\
\beta''&=-0{,}03712\\
\beta'''&=+0{,}09678\\
\beta^{\mathrm{IV}}&=0
\end{aligned}
\]
\[
\begin{aligned}
\gamma&=0\\
\gamma'&=+8{,}097\\
\gamma''&=+0{,}931\\
\gamma'''&=-14{,}188\\
\gamma^{\mathrm{IV}}&=+5{,}725
\end{aligned}\qquad\qquad
\begin{aligned}
\delta&=+1\\
\delta'&=+10{,}534\\
\delta''&=-9{,}422\\
\delta'''&=-7{,}666\\
\delta^{\mathrm{IV}}&=+17{,}453.
\end{aligned}
\]
\begin{center}
[Apertures of the eyepiece lenses]\par\medskip
\setlength{\tabcolsep}{1em}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{lc|c}
&for brightness&[for] field of view\\
I.&$0{,}0282\ [=\omega\alpha']$&$0{,}2491\ [=g\gamma']$\\
II.&$0{,}0984\ [=\omega\alpha'']$&$0{,}0303\ [=g\gamma'']$\\
III.&$0{,}0482\ [=\omega\alpha''']$&$0{,}4366\ [=g\gamma''']$\\
IV.&$0{,}0543\ [=\omega\alpha^{\mathrm{IV}}]$&$0{,}1762\ [=g\gamma^{\mathrm{IV}}].$
\end{tabular}\par\medskip
[Field of view $g={}]\ 1^{0}\,45'\,50''$\par\medskip
$[\tfrac12g=3175'']$.
\end{center}

\clearpage\SourceLeaf{130}\HistoricalHead{125}{R}{ANALYSIS OF TELESCOPES.}
\begin{center}[Colored fringe]\end{center}
\[
\begin{array}{r@{\;}r@{\;}r@{\;}r}
[\alpha'\gamma'f'\ ={}]&+0{,}02937+11{,}534&=&+0{,}3385\\
{}[\alpha''\gamma''f''\ ={}]&-0{,}10247+1{,}112&=&-0{,}1140\\
{}[\alpha'''\gamma'''f'''\ ={}]&+0{,}05023-17{,}088&=&-0{,}8583\\
{}[\alpha^{\mathrm{IV}}\gamma^{\mathrm{IV}}f^{\mathrm{IV}}\ ={}]&+0{,}05661+9{,}787&=&+0{,}5540\\\cline{3-4}
&&=&[-0{,}0798]
\end{array}
\]
\[
\left[-0{,}0798\mathbin{.}\frac{g}{2}=\right]-0{,}0798\mathbin{.}3175''=254''
\]
\[
\left[254''\frac{\partial n}{n-1}=\right]254''\times\frac{0{,}0108}{0{,}515}=5''.
\]
\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{131}\NoSourceHead
\begin{center}
[III.]\par\medskip
\Large DIOPTRICS.\par\medskip
\rule{.25\linewidth}{.4pt}\par\medskip
{\normalsize [From Scheda An, Cereri, Palladi, Iunoni sacrum, Febr. 1805, S. 70, 71.}\par\medskip
\rule{.25\linewidth}{.4pt}
\end{center}
\noindent\hspace*{\parindent}Three lenses, whose focal lengths [in feet]
\[
2{,}090\left[=\frac1f\right],\quad 0{,}353\left[=\frac1{f'}\right],\quad 0{,}152\left[=\frac1{f''}\right]
\]
\noindent [are,] are to be arranged for a nearsighted eye, whose distance of distinct vision is $=0{,}4$, into a telescope in which the chromatic fringe is eliminated.
\begin{center}[I\textsuperscript{st} Hypothesis.]\end{center}
\[
h=1{,}937,\qquad h'=0{,}2079
\]
\[
\begin{aligned}
\alpha&=1\\
\beta&=0{,}47847\\
\alpha'&=-0{,}07321\\
\beta'&=-0{,}68584\\
\alpha''&=-0{,}06938\\
\beta''&=+0{,}22939
\end{aligned}\qquad\qquad
\begin{aligned}
\gamma&=0\\
\delta&=1\\
\gamma'&=1{,}937\\
\delta'&=4{,}4867\\
\gamma''&=-1{,}0042\\
\delta''&=-11{,}0933.
\end{aligned}
\]
\begin{center}[Calculation of the chromatic fringe:]\end{center}
\[
\partial\delta'\left[=\gamma'f'\frac{\partial n}{n-1}\right]
=5{,}4867\mathbin{.}\left[\frac{\partial n}{n-1}\right],
\]
\[
\partial\gamma''\left[=h'\gamma'f'\frac{\partial n}{n-1}
=h'(\delta+\delta')\frac{\partial n}{n-1}\right]
=1{,}1407\mathbin{.}\left[\frac{\partial n}{n-1}\right],
\]
\[
\partial\delta''\left[=\{(f''h'-1)(\delta'+\delta)+(\delta''+\delta')\}\frac{\partial n}{n-1}\right]
=-4{,}5887\mathbin{.}\left[\frac{\partial n}{n-1}\right],
\]
\clearpage\SourceLeaf{132}\HistoricalHead{127}{R}{DIOPTRICS.}
\[
\begin{array}{r@{\quad}l}
[\alpha''\partial\delta''={}]&+0{,}31836\mathbin{.}\left[\frac{\partial n}{n-1}\right]\\[5pt]
{}[-\beta''\partial\gamma''={}]&\phantom{+}0{,}26166\mathbin{.}\left[\frac{\partial n}{n-1}\right]\\[5pt]\hline
{}[\alpha''\partial\delta''-\beta''\partial\gamma''={}]&+0{,}0567\mathbin{.}\left[\frac{\partial n}{n-1}\right].
\end{array}
\]
\begin{center}[II\textsuperscript{nd} Hypothesis.]\end{center}
\[
h=1{,}947,\qquad h'=0{,}2036
\]
\[
\begin{aligned}
\alpha&=1\\
\beta&=0{,}47847\\
\alpha'&=-0{,}06842\\
\beta'&=-0{,}67230\\
\alpha''&=-0{,}06846\\
\beta''&=+0{,}22190
\end{aligned}\qquad\qquad
\begin{aligned}
\gamma&=0\\
\delta&=1\\
\gamma'&=1{,}947\\
\delta'&=4{,}5156\\
\gamma''&=-1{,}0276\\
\delta''&=-11{,}2781.
\end{aligned}
\]
\begin{center}[Calculation of the chromatic fringe:]\end{center}
\[
\begin{aligned}
\partial\delta'&=5{,}5156\mathbin{.}\left[\frac{\partial n}{n-1}\right],\\[4pt]
\partial\gamma''&=1{,}1230\mathbin{.}\left[\frac{\partial n}{n-1}\right],\\[4pt]
\partial\delta''&=-4{,}8899\mathbin{.}\left[\frac{\partial n}{n-1}\right],\\[4pt]
{}[\alpha''\partial\delta''={}]&\ +0{,}33476\mathbin{.}\left[\frac{\partial n}{n-1}\right],\\[4pt]
{}[-\beta''\partial\gamma''={}]&\ -0{,}24919\mathbin{.}\left[\frac{\partial n}{n-1}\right],\\[4pt]
{}[\alpha''\partial\delta''-\beta''\partial\gamma''={}]&\ +0{,}0856\mathbin{.}\left[\frac{\partial n}{n-1}\right].
\end{aligned}
\]
\begin{center}III\textsuperscript{rd} Hypothesis.\end{center}
\[
[h={}]\ 1{,}917,\qquad [h'={}]\ 0{,}2165
\]
\[
\begin{aligned}
[\alpha&=1\\
\beta&=0{,}47847\\
\alpha'&=-0{,}08277\\
\beta'&=-0{,}71295\\
\alpha''&=-0{,}07158\\
\beta''&=+0{,}24203
\end{aligned}\qquad\qquad
\begin{aligned}
\gamma&=0\\
\delta&=1\\
\gamma'&=1{,}917\\
\delta'&=4{,}43059\\
\gamma''&=-0{,}95778\\
\delta''&=-10{,}73177.
\end{aligned}
\]
\clearpage\SourceLeaf{133}\HistoricalHead{128}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\begin{center}Calculation of the chromatic fringe:\end{center}
\[
\begin{aligned}
\partial\delta'&=5{,}4306\mathbin{.}\frac{\partial n}{n-1},\\[4pt]
\partial\gamma''&=1{,}1757\mathbin{.}\frac{\partial n}{n-1},\\[4pt]
\partial\delta''&=-3{,}99698\mathbin{.}\frac{\partial n}{n-1},\\[4pt]
\alpha''\partial\delta''&=0{,}2861\mathbin{.}\frac{\partial n}{n-1},\\[4pt]
-\beta''\partial\gamma''&=-0{,}2883\mathbin{.}\frac{\partial n}{n-1},\\[4pt]
\text{chromatic fringe}\quad\alpha''\partial\delta''-\beta''\partial\gamma''&=-0{,}0024\mathbin{.}\frac{\partial n}{n-1}].
\end{aligned}
\]
\noindent\hspace*{\parindent}Position of the eye $0{,}089$\par
\noindent\hspace*{\parindent}Aperture o[f the] objective $0{,}116$\par
\noindent\hspace*{\parindent}Field of view $4^{0}\,18'$.
\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\ifOmitOtherRights\par\noindent\OtherRightsOmittedText{Clemens Schaefer and Hans Boegehold}\par\else\input{parts/dioptrik_explanations_133b_135.tex}\fi
\clearpage\begingroup
\SourceLeaf{136}\NoSourceHead
\GaussNewcommand{\IVpoint}{\mathpunct{\vcenter{\hbox{.}}}}
\begin{center}
[IV.]\par\bigskip
\textbf{PROBLEM [FROM DIOPTRICS].}\par\medskip
\rule{.40\linewidth}{.4pt}\par
[From Handbook 19, Be, S. 90.]\par
\rule{.40\linewidth}{.4pt}
\end{center}
\noindent\hspace*{\parindent}A ray of light falls upon a spherical surface whose radius is $=r$ and refractive ratio is $n:1$. Abscissas $x$ are reckoned from the center. Before refraction the equations of the light path are
\[
\begin{aligned}
y&=\alpha+\mu x\\
z&=\beta+\nu x,
\end{aligned}
\]
\noindent whereas after refraction
\[
\begin{aligned}
y&=\alpha'+\mu'x\\
z&=\beta'+\nu'x.
\end{aligned}
\]
\noindent One is to determine $\alpha',\beta',\mu',\nu'$ from $\alpha,\beta,\mu,\nu$.

If $\mu=0$, $\nu=0$, then the refracted ray meets the axis at
\[
x=\frac{\surd(nnrr-\alpha\alpha-\beta\beta)+\surd(rr-\alpha\alpha-\beta\beta)}{nn-1}
\]
\noindent and one has
\[
\begin{aligned}
\alpha'&=\alpha\mathbin{.}\frac{\surd(nnrr-\alpha\alpha-\beta\beta)+\surd(rr-\alpha\alpha-\beta\beta)}{\surd(nnrr-\alpha\alpha-\beta\beta)+nn\surd(rr-\alpha\alpha-\beta\beta)}\\[6pt]
\mu'&=-\frac{\alpha(nn-1)}{\surd(nnrr-\alpha\alpha-\beta\beta)+nn\surd(rr-\alpha\alpha-\beta\beta)}\IVpoint
\end{aligned}
\]

If $\beta=0$, $\nu=0$, then one has, with
\[
\begin{aligned}
\surd((1+\mu\mu)rr-\alpha\alpha)&=P\\
\surd((1+\mu\mu)nnrr-\alpha\alpha)&=Q\\
nnP+Q+\alpha\mu(nn-1)&=N
\end{aligned}
\]
\noindent as definitions,
\par\HistoricalFoot{}{17\textsuperscript{*}}
\clearpage\SourceLeaf{137}\HistoricalHead{132}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\[
\begin{aligned}
\alpha'&=\frac{\alpha(P+Q)}N=\alpha-\frac{\alpha(nn-1)(P+\alpha\mu)}N\\[6pt]
\mu'&=\mu-\frac{\alpha(1+\mu\mu)(nn-1)}N\IVpoint
\end{aligned}
\]
\noindent\hspace*{\parindent}If one puts
\[
\alpha=\lambda\surd(1+\mu\mu),\qquad \alpha'=\lambda'\surd(1+\mu'\mu'),
\]
\noindent then one obtains
\[
\begin{aligned}
\lambda'&=\frac\lambda n\\[6pt]
\mu'&=\mu-\frac{\lambda(1+\mu\mu)(nn-1)}{nn\surd(rr-\lambda\lambda)+\surd(nnrr-\lambda\lambda)+(nn-1)\lambda\mu}\IVpoint
\end{aligned}
\]
\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\ifOmitOtherRights\par\noindent\OtherRightsOmittedText{Clemens Schaefer}\par\else\input{parts/dioptrik_IV_explanations_137b_139.tex}\fi
\clearpage\begingroup
\SourceLeaf{140}\NoSourceHead
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\Vroot}{\mathord{\vcenter{\hbox{\Large$\surd$}}}}
\GaussNewcommand{\Vpoint}{\mathpunct{\vcenter{\hbox{.}}}}
\begin{center}
[V.]\par\bigskip
\textbf{ACHROMATIC DOUBLET OBJECTIVES, WITHOUT REGARD\\
TO THICKNESS AND SEPARATION.}\par\medskip
\rule{.44\linewidth}{.4pt}\par
[From Notebook 21, Bg, S. 29, 30.]\par
\rule{.44\linewidth}{.4pt}
\end{center}
\begin{center}
\begingroup\fontsize{9}{12}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{lcccccccl}
$(1+m):1$&refractive index&for the&red&rays&in&the&first&lens;\\
$(1+m'):1$&»&»&»&»&»&»&second&»\quad;\\
$(1+M):1$&»&»&violet&»&»&»&first&»\quad;\\
$(1+M'):1$&»&»&»&»&»&»&second&»\quad;
\end{tabular}\endgroup
\end{center}
\noindent $\frac1\rho,\frac1\sigma,\frac1{\rho'},\frac1{\sigma'}$ radii of the surfaces, positive when convex;\par
\noindent $p,P$ first convergence distance for red and violet rays;\par
\noindent\hspace*{.5em}$\omega$\quad focal length.

[Then one has:]
\begin{align}
\rho+\sigma&=\frac1{mp}\tag*{[1]}\\[4pt]
\rho-\sigma&=\frac{2m+4}{m+3}\mathbin{.}\frac1p+\frac{(m+1)\surd(4m+3)}{m(m+3)}\mathbin{.}\frac1p\surd(l-1)\tag*{[2]}\\[4pt]
\rho'+\sigma'&=\frac1{m'}\left(\frac1\omega-\frac1p\right)\tag*{[3]}\\[4pt]
\rho'-\sigma'&=\frac{2m'+4}{m'+3}\left(\frac1\omega+\frac1p\right)+\frac{(m'+1)\surd(4m'+3)}{m'(m'+3)}\left(\frac1\omega-\frac1p\right)\surd(l'-1);\tag*{[4]}
\end{align}
\noindent [Condition for the spherical aberration produced by both lenses of the doublet objective to vanish:]
\begin{equation}
\begin{aligned}
0={}&\frac{(m+1)(4m+3)}{mm(m+3)}\mathbin{.}\frac l{p^3}
+\frac{(m'+1)(4m'+3)}{m'm'(m'+3)}l'\left(\frac1\omega-\frac1p\right)^3\\
&-\frac{4(m'+1)}{m'+3}\mathbin{.}\frac1{\omega p}\left(\frac1\omega-\frac1p\right)\Vpoint
\end{aligned}\tag*{[5]}
\end{equation}

Set
\begin{equation}
a=\frac{m(m+1)(4m+3)}{(m+3)(M-m)^3}\tag*{[6]}
\end{equation}
\clearpage\SourceLeaf{141}\HistoricalHead{136}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\begin{align}
b&=\frac{m'(m'+1)(4m'+3)}{(m'+3)(M'-m')^3}\tag*{[7]}\\[5pt]
c&=\frac{m'(m'+1)}{m'+3}\mathbin{.}\frac{4m(mM'-m'M)}{(M-m)^2(M'-m')^2}\tag*{[8]}\\[5pt]
e&=\frac{2m(m+2)}{m+3}\tag*{[9]}\\[5pt]
f&=\frac{(m+1)\surd(4m+3)}{m+3}\Vroot\frac{a-b+c}{a}\tag*{[10]}\\[5pt]
e'&=\frac{2(m'+2)}{m'+3}\mathbin{.}\frac{2mM'-m'M-mm}{m-M}\tag*{[11]}\\[5pt]
f'&=\frac{(m'+1)\surd(4m'+3)}{m'+3}\Vroot\frac{a-b+c}{b}\Vpoint\tag*{[12]}
\end{align}
\noindent Then one obtains
\begin{align}
\frac{\rho-\sigma}{\rho+\sigma}&=e+f\operatorname{tang}\psi\tag*{[Ia]}\\[5pt]
\frac{\rho'-\sigma'}{\rho'+\sigma'}&=e'+f'\sec\psi,\tag*{[Ib]}
\end{align}
\noindent where $\psi$ may be chosen arbitrarily if only the red rays are to be brought to an exact focus.

If one wishes to bring only the violet rays to a focus, one should set
\begin{align}
\frac{\rho-\sigma}{\rho+\sigma}&=E+F\operatorname{tang}\Psi,\tag*{[IIa]}\\[5pt]
\frac{\rho'-\sigma'}{\rho'+\sigma'}&=E'+F'\sec\Psi,\tag*{[IIb]}
\end{align}
\noindent where the formulas for $E,F,E',F'$ are obtained from those for $e,f,e',f'$ simply by interchanging all the lowercase letters with the uppercase ones. If one determines $\psi$ and $\Psi$ so that all four equations are satisfied simultaneously, then all the rays are brought to a focus;
\[
\frac{\rho'+\sigma'}{\rho+\sigma}=-\frac{M-m}{M'-m'}\Vpoint
\]
\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\noindent\hspace*{\parindent}The following procedure will be simpler still
\[
\frac{M-m}{M'-m'}=\theta,\qquad p=\omega\left(1-\frac{m'}m\theta\right)
\]
\[
\begin{aligned}
a&=\frac{m(m+1)(4m+3)}{m+3}\\[5pt]
b&=\frac{m'(m'+1)(4m'+3)\theta^3}{m'+3}\\[5pt]
c&=\frac{m'(m'+1)}{m'+3}\mathbin{.}4mm\theta\left(1-\frac{m'\theta}m\right)
\end{aligned}
\]
\clearpage\SourceLeaf{142}\HistoricalHead{137}{R}{ACHROMATIC DOUBLET OBJECTIVES, WITHOUT REGARD TO THICKNESS AND SEPARATION.}
\[
\begin{aligned}
e&=\frac{2m(m+2)}{m+3}\\[5pt]
f&=\frac{(m+1)\surd(4m+3)}{m+3}\Vroot\frac{a-b+c}{a}\\[5pt]
e'&=-\frac{2(m'+2)}{m'+3}\mathbin{.}\frac{2m-m'\theta}{\theta}\\[5pt]
f'&=\frac{(m'+1)\surd(4m'+3)}{m'+3}\Vroot\frac{a-b+c}{b}
\end{aligned}
\]
\[
\begin{aligned}
\frac{\rho-\sigma}{\rho+\sigma}&=\frac{2m(m+2)}{m+3}+\frac{(m+1)\surd(4m+3)}{m+3}\Vroot\frac{a-b+c}{a}\mathbin{.}\operatorname{tg}\psi\\[6pt]
\frac{\rho'+\sigma'}{\rho+\sigma}&=-\theta\\[6pt]
\frac{\rho'-\sigma'}{\rho+\sigma}&=+\frac{2(m'+2)}{m'+3}\mathbin{.}m\left(2-\frac{m'}m\theta\right)\\
&\qquad+\frac{(m'+1)\surd(4m'+3)}{m'+3}\mathbin{.}\Vroot\frac{a-b+c}{b}\mathbin{.}\theta\sec\psi
\end{aligned}
\]
\[
1-\frac{M'\theta}M=\frac mM\left(1-\frac{m'}m\theta\right)\Vpoint
\]
\begin{center}[Numerical calculation.]\end{center}
\[
\begin{array}{r@{\qquad}r@{\;}c@{\;}l}
m=0{,}504348&M-m&.\,.\,.\,.\,.&8{,}3350164\\
M=0{,}525976&M'-m'&.\,.\,.\,.\,.&8{,}6011905\\
m'=0{,}581810&\theta&.\,.\,.\,.\,.\,.\,.&9{,}7338259\\
M'=0{,}621730&m'&.\,.\,.\,.\,.\,.\,.&9{,}7647812
\end{array}
\]
\[
\begin{array}{r@{\;}l}
\theta m'=&0{,}31521514\\
m-\theta m'=&0{,}18913286\\
{}[\log(m-\theta m')=]&9{,}2767670
\end{array}
\]
\noindent\hspace*{\parindent}[Here follow calculations of the constants $a,b,c,$ . . . $A,B,C,$ . . ., which ultimately yield the following result:]

Thus
\[
\begin{aligned}
\frac{\rho-\sigma}{\rho+\sigma}&=0{,}7208547+0{,}8859269\operatorname{tg}\psi\\
&=0{,}7536083+0{,}8974447\operatorname{tg}\Psi\\[5pt]
\frac{\rho'-\sigma'}{\rho+\sigma}&=0{,}9974386+1{,}1353112\sec\psi\\
&=1{,}0353119+1{,}1407444\sec\Psi.
\end{aligned}
\]
\noindent This equation is satisfied if one sets
\par\HistoricalFoot{XI1.}{18}
\clearpage\SourceLeaf{143}\HistoricalHead{138}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\[
\begin{aligned}
\frac{\rho-\sigma}{\rho+\sigma}&=+1{,}8334367\\[4pt]
\psi&=321^{0}\,28'\,13''{,}40\\
\Psi&=320^{0}\,16'\,8''{,}79\\[4pt]
\frac{\rho'-\sigma'}{\rho+\sigma}&=+2{,}8200047.
\end{aligned}
\]
\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\ifOmitOtherRights\par\noindent\OtherRightsOmittedText{Clemens Schaefer and Hans Boegehold}\par\else\input{parts/dioptrik_V_explanations_143b_147.tex}\fi
\clearpage\begingroup
\SourceLeaf{148}\NoSourceHead
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}
[VI.]\par\bigskip
\textbf{REFLECTION FROM THE REAR SURFACE OF A LENS.}\par\medskip
\rule{.44\linewidth}{.4pt}\par
[From Notebook 19, Be, S. 230.]\par
\rule{.44\linewidth}{.4pt}
\end{center}
\begin{center}
\GaussFigure{e-027}{\begin{tikzpicture}[x=.011cm,y=.011cm,line width=.45pt]
\draw (48,0)--(1015,0);
\draw (187,172) .. controls (139,128) and (113,57) .. (113,0)
 .. controls (113,-65) and (144,-130) .. (188,-173);
\draw (187,172) .. controls (211,99) and (219,52) .. (219,0)
 .. controls (219,-65) and (210,-127) .. (188,-173);
\draw (142,6)--(142,-6);
\draw (434,10)--(434,-10);
\draw (962,10)--(962,-10);
\node[below,inner sep=2pt] at (142,-5) {$E$};
\node[below,inner sep=2pt] at (235,-5) {$N$};
\node[below,inner sep=2pt] at (434,-5) {$F$};
\node[below,inner sep=2pt] at (434,-44) {\itshape Focus};
\node[below,inner sep=2pt] at (962,-5) {$E'$};
\end{tikzpicture}}
\end{center}
\noindent\begin{tabular}{@{}l@{\quad}p{.91\linewidth}@{}}
$r$&radius of the front surface, which meets the axis at $N$,\\
$r^{*}$&radius of the rear surface, at which the reflection takes place,
\end{tabular}
\[
\frac{r}{n-1}=f,\quad\frac{r^{*}}{n}=f^{*},
\]
\noindent Thickness $=ne$.

With respect to the system of two refractions and one reflection,
\begin{center}
$F$ is the focus, $E$ the first, $E'$ the second principal point,\\
$E'-E=2F=$ twice the focal length.
\end{center}
\noindent The coordinates are taken to increase in the direction of motion of the returning light rays.
\begin{center}\textbf{\textls[120]{Formulas.}}\end{center}
\begin{align}
E&=N-\frac{ef}{f-e}\tag*{I.}\\[5pt]
E'&=N+\frac{(f^{*}-e)f}{f^{*}+f-e}\tag*{II.}\\[5pt]
E'-E&=2F=\frac{fff^{*}}{(f-e)(f+f^{*}-e)}.\tag*{III.}
\end{align}
\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\clearpage\SourceLeaf{149}\HistoricalHead{144}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}
\begin{center}\rule{.30\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{150}\NoSourceHead
\begin{center}
\textbf{\Large\textls[120]{CORRESPONDENCE.}}\par\bigskip
[1.]\par\medskip
\textbf{\textsc{Schumacher} to \textsc{Gauss}.\quad Altona, 10. Junius 1810.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, S. 43.]\par
\rule{.75\linewidth}{.4pt}
\end{center}
\noindent\hspace*{\parindent}\{Yet again, dearest friend! you are being plagued with a letter! and even with a letter that contains a request. \textsc{Repsold} has already rough-turned his grinding dishes and, what is rare for him, has time just now to begin the work. He is too shy to make the request himself, but believes that you might, if you knew of his predicament, come to his aid. I would gladly calculate his 8-foot objective for him according to \textsc{Klügel}'s theory in \textsc{Gilbert}'s Annal. Jahrg. 1810 issue 3, but I do not trust the formulas of K., who had already, after specifying the most perfect, gone on to specify the \textls[120]{very most perfect} (\textit{sic}) objective. I have no time to check the formulas and to pursue dioptrics thoroughly. You see, then, what a predicament we are in if you do not come to our aid. I believe I have already told you in an earlier letter that the objective is to have a focal length of 8 feet. For the glass to be used, the values are
\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{cccc l r c r}
mean&refractive&index&of the&crown glass&$1{,}5157$,&dispersion&$0{,}0051$\\
»&»&»&»&flint glass&$1{,}6109$,&»&$0{,}0090$
\end{tabular}\endgroup
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\}
\HistoricalFoot{XI1.}{19}
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{151}\HistoricalHead{146}{L}{PHYSICS.\quad CORRESPONDENCE.}
\begin{center}
[2.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 25. June 1810.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, S. 45 f.]\par
\rule{.75\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}\textsc{Repsold}'s wish that two of the four surfaces have the same radius cannot be fulfilled if the condition that the third surface have a smaller radius than the second is to be met. You can easily convince yourself of this if you examine the following 4 formulas more closely, by which, according to \textsc{Repsold}'s data on the ratios of refraction and dispersion, the 4 radii $f,g,f',g'$ are expressed when the focal length is to be 96 inches and the aberration due to the shape of the lenses and to the colors is to be eliminated. This form is my own and, I believe, the most elegant that can be found:
\[
\begin{aligned}
\frac1f&=+0{,}0556255-0{,}0276427\operatorname{tang}\varphi\\[5pt]
\frac1g&=+0{,}0083843+0{,}0276427\operatorname{tang}\varphi\\[5pt]
\frac1{f'}&=+0{,}0129083-0{,}0339803\operatorname{secans}\varphi\\[5pt]
\frac1{g'}&=-0{,}0498917+0{,}0339803\operatorname{secans}\varphi.
\end{aligned}
\]

The angle $\varphi$ may be chosen at will; negative radii indicate \textls[120]{concave} surfaces.

In these formulas the thickness of the lenses has not been taken into account. Taking it into account requires some changes; I have calculated with the utmost precision a system of values by which the extreme colors in the [rays passing] very close to the axis and at the same time the middle [rays] that [pass] at a distance of 2 inches from the axis are brought together exactly at one point, and in doing so I imposed on myself the condition that the 2\textsuperscript{nd} and the 3\textsuperscript{rd} surfaces should not differ much; the more unequal one makes them, the smaller the radius of the first surface becomes, and one wishes to avoid small radii as far [as] possible.
\clearpage\SourceLeaf{152}\HistoricalHead{147}{R}{GAUSS, SCHUMACHER.}
\begin{center}
Dimensions for a doublet objective with a focal length of 96 inches,\\
an aperture of 5 inches:
\end{center}
\begingroup\small
\[
\begin{array}{r@{\;}c@{\quad}c}
&&\text{Axial thickness}\\[-2pt]
\begin{array}{r}\text{Radii of the surfaces of the convex lens}\\\vphantom{42}\end{array}
&\left.\begin{array}{r@{\,}l}26^{\mathrm{Zoll}}&{,}202\\42&{,}972\end{array}\right\}&0{,}21\\[7pt]
\begin{array}{r}\text{of the concave lens}\\\vphantom{100}\end{array}
&\left.\begin{array}{r@{\,}l}39&{,}985\\100&{,}845\end{array}\right\}&0{,}11
\end{array}
\]\endgroup

I am convinced that if the ratios of refraction and dispersion are exactly as \textsc{Repsold} found them and the surfaces are made exactly spherical, this lens must perform very well. . . . . . . . .
\bigskip\begin{center}
[3.]\par\medskip
\textbf{\textsc{Schumacher} to \textsc{Gauss}.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, S. 52.]\par
\rule{.75\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}\{\textsc{Repsold} has now, after much effort, made two objectives according to your formula. One is poor, the other better. One cannot yet judge it fully, since it is not yet mounted securely enough. The chief reason for the failure probably lies in the thinness of the lenses, which consequently flex during polishing and lose their shape. The focal length agrees with the calculated one to within $0{,}005$ of a foot. He will inform you in due course of the minimum thickness of the lenses, beyond which they must not go if they are not to flex, and will then ask for your formulas to be modified accordingly.
\begin{flushright}On 6\textsuperscript{th} Sept. [1810].\end{flushright}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}\textsc{Repsold} has now finished the mount; with the aperture stopped down by $\frac12$ inch, it now performs just as well as the 6-foot one that you saw at the observatory here, but no better, though it surely ought to. It is still an excellent telescope, but would certainly, if the lenses had not
\par\HistoricalFoot{}{19\textsuperscript{*}}
\clearpage\SourceLeaf{153}\HistoricalHead{148}{L}{PHYSICS.\quad CORRESPONDENCE.}
\noindent flexed, perform still better. \textsc{Repsold} wishes the formulas to be so arranged for the decimal subdivision of the foot and the aperture he can make, $=0^{\mathrm F}{,}38$, that on the axis the convex lens
\begin{center}can be $0^{\mathrm F}{,}025$ thick,\end{center}
\noindent and at the same place the concave lens
\begin{center}can be $0^{\mathrm F}{,}018$;\end{center}
\noindent whereas for the latter, for example, you assumed only $0^{\mathrm F}{,}009$ in the calculation.

The telescope now completed has on the axis
\begin{center}
for the convex one $0^{\mathrm F}{,}021$,\\
for the concave one $0^{\mathrm F}{,}012$,
\end{center}
\noindent the focal length being $=8^{\mathrm F}{,}06$. It still shows a little color on fixed stars. . . . . . .\}
\bigskip\begin{center}
[4.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 6. October 1810.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, S. 54.]\par
\rule{.75\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}I am sorry that the objective that \textsc{Repsold} ground did not turn out quite as he had expected. I will repeat the calculation once more for a somewhat greater thickness of the lenses; I have not yet been able to get to this, since I have misplaced the papers relating to my first calculation and have not yet had time to take it up again from the very beginning. But I believe that a somewhat increased thickness will change the dimensions only slightly. . . . . . . . . . . . . . . .
\bigskip\begin{center}
[5.]\par\medskip
\textbf{\textsc{Schumacher} to \textsc{Gauss}.\quad Altona, 10. November 1810.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, S. 58.]\par
\rule{.75\linewidth}{.4pt}
\end{center}
\noindent\hspace*{\parindent}\{\textsc{Repsold} has now completed, according to your formulas, my dear friend, a second objective which, although the glass has striae, gives excellent
\clearpage\SourceLeaf{154}\HistoricalHead{149}{R}{GAUSS, SCHUMACHER, OLBERS.}
\noindent performance. It is already mounted in the transit instrument and shows Mizar as a double star in broad daylight. The two stars are not even $20''$ apart. All stars of the fourth magnitude can now be observed by day. He is full of gratitude to you, but must soon, as he is to receive French flint glass from \textsc{Cruynes} and \textsc{Lauçon}, apply to you most humbly and ask for new dimensions, according to the new ratios of refraction and dispersion? Will you not make your formulas known? . . . . . . .\}
\bigskip\begin{center}
[6.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 6. January 1811.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, S. 61.]\par
\rule{.75\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}I am very glad that \textsc{Repsold}'s lens has turned out so well. When he has received French flint glass and tested its dispersive power by experiment, I shall gladly calculate the curvatures of the lenses from it, but I must then ask you to send me again, at the same time, the dimensions of the lens ground according to my figures, since despite all my searching I have not been able to find them again and would otherwise have a much longer task if I had to start entirely from the beginning. . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{149}{R}{GAUSS, SCHUMACHER, OLBERS.}
\begin{center}
[7.]\par\medskip
\textbf{\textsc{Olbers} to \textsc{Gauss}.\quad Bremen, 10. July 1813.}\par\medskip
\rule{.80\linewidth}{.4pt}\par
[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II\,1, S. 524.]\par
\rule{.80\linewidth}{.4pt}
\end{center}
\noindent\{. . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}On this occasion I ask you for some instruction. It seems to me that we make the apertures of our nonachromatic comet seekers much too large, so that the definition and sharpness of the image suffer without our gaining any light. That the light-gathering power of a telescope, for equal transparency of the lenses, is proportional to the square of the diameter of the objective lens is true only so long as the bundle of rays that emerges from
\clearpage\SourceLeaf{155}\HistoricalHead{150}{L}{PHYSICS.\quad CORRESPONDENCE.}
\noindent the last eye lens has a diameter smaller than that of the pupil of our eye. This diameter of our pupil will not amount to much more than $2\frac12$ Paris lines even at night. Now if a comet seeker magnifies $m$ times and the diameter of our pupil is $=d$, then $md$ is the only useful aperture of the comet seeker. Thus, for 8-fold magnification, with $d=2\frac12$ lines assumed, one would have $md=20$ lines. If the aperture is larger, one gains no light; the diameter of the bundle of rays merely becomes larger than the aperture of our pupil can accommodate. It therefore seems to me that we should make the objective lenses of our comet seekers no wider than 2 inches, or, if we wish to magnify 10 times, at most $2\frac12$ inches wide. \textsc{Ramsden}'s are much wider. . . . . . .\}
\bigskip\begin{center}
[8.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 13. September 1813.}\par\medskip
\rule{.80\linewidth}{.4pt}\par
[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II\,1, S. 530.]\par
\rule{.80\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Your remark concerning the objective lenses of telescopes with low magnification is very well founded. Of two otherwise identical comet seekers, in one of which the objective lens is just equal to the product of the magnification and the greatest aperture of the pupil, while in the other it is larger, the former has the decided advantage of greater \textls[120]{lightness} and lower cost, without the latter performing any better, provided that \textls[120]{the eye is exactly in its proper position.} But as soon as this condition ceases to hold, one has somewhat less sharpness with the latter, but no loss of brightness, whereas the reverse holds with the former. I therefore believe that it would probably be well after all to make the aperture of the objective lens \textls[120]{somewhat} larger than that product, but still not so large as in most of the comet seekers I have handled. . . . . . .
\clearpage\SourceLeaf{156}\HistoricalHead{151}{R}{GAUSS TO SCHUMACHER AND ENCKE.}
\begin{center}
[9.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 7. June 1836.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, S. 62.]\par
\rule{.75\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}In the past week I have been much occupied with optical experiments, in particular with the very interesting diffraction experiments. \textsc{Schwerdt} has done a great deal in this field toward deriving these highly varied phenomena, for which \textsc{Fraunhofer} first opened the way, from a single principle. Nevertheless, a very great deal still remains to be done before the theory can be regarded as complete and exhaustive.
\bigskip\begin{center}
[10.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Encke}.\quad Göttingen, 3. June 1836.}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}In recent weeks I have begun to occupy myself a little with some optical investigations, in particular also with the diffraction experiments, rich subjects that are beginning to interest me almost as much as the magnetic and electromagnetic ones. Work on the latter is meanwhile continuing as well, and we shall shortly [have] to repeat the interesting experiments on induction by terrestrial magnetism alone, which we had already carried out in March 1835 with weaker and in March 1836 with stronger [apparatus], using much stronger apparatus still, in order to be able to reduce everything to exact numerical determinations. In these experiments and those connected with them, a total of \textls[120]{one mile} of thread-covered wire will be used in my inductor, my new multiplier, and a large induction wheel.\par
\noindent . . . . . . . . . . . . . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{157}\HistoricalHead{152}{L}{PHYSICS.\quad CORRESPONDENCE.}
\begin{center}
[11.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 19. January 1840.}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}In one respect you do M[r.] \textsc{März} an injustice, in my opinion; I mean with regard to the solar filters. At full aperture and with the sun high, every glass cracks; a solar filter of mine also broke on the T[ransit-]I[nstrument right at the outset; but I soon became convinced that this cannot be otherwise, and so at once made my own aperture caps of fine paper for the T. I. and the M[eridian-]C[ircle]. I find the theory of that phenomenon nowhere touched upon, and it seems that some physicists have quite erroneous ideas about it, since, if I am not mistaken, \textsc{Munke} (or was it \textsc{Littrow}?) a few years ago regarded [it] as something miraculous that the spider threads at the focus of a T. I. do not burn. But that is quite natural. Indeed, if $m$ is the magnification of a telescope, its focal length is $k$ times as great as the diameter of the objective, and one sets the sine of the diameter of the $\odot$ $=\frac1{110}$, then, if one disregards the loss of light in passing through the lenses, the intensity of sunlight on a surface element will be:
\begin{center}
\begin{tabular}{@{}l@{\;}l@{\quad}p{.76\linewidth}@{}}
1)&$=mm$&in front of the eyepiece or at the position of the solar filter,\\[4pt]
2)&$=\left(\dfrac{110}{k}\right)^2$&at the focus or at the position of the threads,
\end{tabular}
\end{center}
\noindent (namely, with the intensity for ordinary illumination by the $\odot$ set equal to 1).

In your telescope the focal length is 720 lines, the aperture, when full, $=43$ lines, so $k=16\frac34$ and $\frac{110}{k}=6{,}6$. If you therefore use a 180-fold magnification, the former intensity is about 740 times as great as the latter; for an ordinary burning glass one has approximately $k=3$, and even then intensity 1) is nearly 25 times as strong. If, instead of screwing on a solar filter, you hold a piece of tinder in front, you will see it catch fire at once.

Moreover, there is no means at all of changing that intensity if one keeps the magnification unchanged. But when you fit an aperture cap in front, the cylinder of light in front of the eyepiece becomes that much narrower, and so on the solar filter only \textls[120]{a very small spot is struck}, at which, however, the density of the light is still just as great as before. . . . . .
\clearpage\endgroup

\clearpage\begingroup
\GaussNewcommand{\DioptrikCurrencyTwelve}{%
\GaussFigure{e-028}{
}}

\SourceLeaf{158}\HistoricalHead{153}{R}{GAUSS TO ENCKE.}
\begin{center}
[12.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Encke}.\quad Göttingen, 2. January 1840.}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}You would likewise oblige me if you could give me somewhat fuller information about \textsc{Plössl}'s work, in particular about the so-called dialytic telescopes. If I am not mistaken, some years ago I read a reference to you somewhere in an evaluation of the latter. I would therefore welcome some guidance (especially if it concerns \textls[120]{larger} telescopes than those listed in his price catalog) on the most essential particulars that anyone wishing to acquire something similar would need to know: 1) performance, perhaps illustrated by a few specific details, 2) dimensions, 3) accessories (stand, possibly a micrometer, graduated circles), 4) price, 5) time, how long must one wait? If you can give me such information, either about \textsc{Plössl} or about \textsc{März}, I shall be grateful to you; otherwise, please regard the question as though it had never been asked. I should like to acquire a decent optical instrument; given the paucity or absence of funds available for the observatory here, out of my own pocket if need be. Of course there is no question of a telescope as large as yours. An equatorial mounting, too, is of no use here without a new building, but I should like the telescope to have an azimuth circle and an altitude circle (which, incidentally, need only give readings to the minute of arc reliably and conveniently), since one can then find any object (by means of an auxiliary table I have calculated)\ \textls[120]{almost as quickly and conveniently} as with an equatorial mounting. Can you then advise me in this matter, the criterion being roughly that the cost should amount to at most 1000\,\DioptrikCurrencyTwelve\ or at least not much more? I have become somewhat distrustful of public recommendations; \textsc{Sartorius} has received a \textsc{Plössl} telescope,
\par\HistoricalFoot{XI1.}{20}
\clearpage\SourceLeaf{159}\HistoricalHead{154}{L}{PHYSICS.\quad CORRESPONDENCE.}
\noindent which he is not inclined to praise much, but I do not know any further particulars. Likewise, \textsc{Meyerstein} had received an objective from \textsc{März}, which I would have liked to use as a reading telescope for the magnetometer, since it has larger apertures and greater magnifications than those I now use (the magnification was 60 times, and I no longer remember the other dimensions exactly). But I was not at all satisfied with the performance of this objective. By contrast, I have recently had in my hands some (admittedly only smaller terrestrial drawtube) telescopes from a certain \textsc{Vogtländer} in Wien, which I found excellent of their kind and quite decidedly better than the \textsc{Frauenhofer} ones of the same size that I myself own. . . . . . . .
\bigskip\begin{center}
[13.]\par\medskip
\textbf{\textsc{Encke} to \textsc{Gauss}.\quad Berlin, 12. January 1840.}
\end{center}
\noindent\{. . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Of \textsc{Plössl}'s work I know only a small two-foot telescope, which is one of the first dialytic ones he made and which he presented to the naturalists in Wien as one of the better ones. It is in fact one of the four marked with an asterisk. Mr. v. \textsc{Buch} bought it at the time for 140 fl. and has given it to the observatory here. This telescope is indeed excellent. Its magnification goes up to 80 times and so delighted \textsc{Hansen} too when he was here that he at once decided to send for one himself. I have not been able to compare \textsc{Frauenhofer} telescopes with it, but at the same magnification I prefer it by far to the good English three-foot telescopes here. --- I have not seen any larger \textsc{Plössl} telescopes. Several have been acquired for the navigation schools, but they were sent directly there. . . . . . .\}
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{154}{L}{PHYSICS.\quad CORRESPONDENCE.}
\begin{center}
[14.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Encke}.\quad Göttingen, 17. September 1840.}\par\medskip
Most esteemed friend!
\end{center}
\noindent\hspace*{\parindent}In today's letter I return first of all to \textsc{Plssöl}'s so-called dialytic telescopes. I should hesitate
\par\clearpage\SourceLeaf{160}\HistoricalHead{155}{R}{GAUSS TO ENCKE.}
\noindent to trouble you again about this, were I not reassured partly by your often-proven, untiring readiness to oblige and partly by the fact that my further questions concern quite \textls[120]{specific points}.

The chief reason why I wanted reliable information about those telescopes is that I am considering acquiring a movable telescope of somewhat larger dimensions, if need be at my own expense, and am uncertain whether I should prefer an ordinary telescope from München or a dialytic one, since the latter are so highly praised. Unfortunately, my efforts to learn anything reliable about the latter have not yet yielded any definite result. \textls[120]{All} I know about them is based on four sources:

1) Your kind communication concerning a small dialytic telescope, about which, however, you give no \textls[120]{further details}, but state only \textls[120]{in general} that it is exceptionally fine and that \textsc{Hansen} was so delighted with it that he decided to acquire a similar one.

2) A similar private communication from \textsc{Schumacher}, which is somewhat more specific in that he states that he saw double stars, otherwise difficult to recognize, very clearly as such.

3) An article by \textsc{Jaquin} in \textsc{Baumgartner}'s journal, Bd. 3, S. 57,\ which is really very superficial and, as regards performance, refers only to your testimony and that of \textsc{Hansen} and \textsc{Schumacher}, and in particular to the \textls[120]{performance on double stars}. The only thing I have learned from it is that \textsc{Plössl} appears to use not two but \textls[120]{three} lenses: a large crown glass lens, a flint glass one half as wide, and another crown glass lens, apparently of that same size. Presumably the last two are \textls[120]{close} together and about halfway along the telescope; but to my regret clear particulars on this point are lacking in that article.

4) A communication by letter from \textsc{Sartorius}, who had a dialytic telescope costing 340 florins (20 fl. standard) sent from Wien to Sicilien and is far from satisfied with it. He says that it is certainly no better, if not worse, than a telescope from München at the same price, and
\par\HistoricalFoot{}{20\textsuperscript{*}}
\clearpage\SourceLeaf{161}\HistoricalHead{156}{L}{PHYSICS.\quad CORRESPONDENCE.}
\noindent complains in particular of the extraordinarily small field of view and of the fact that, for example, the planets are not free of color.

The subject now interests me even more in another, purely theoretical respect than in the one indicated above; for I am engaged in a dioptric investigation which I intend to have printed shortly\ and which has led me to the conclusion that the whole design of dialytic telescopes might have to be rejected. I myself view this conclusion with some distrust, partly because I have never seen such a telescope and my calculations can rest only on uncertain hypothetical assumptions, and partly because you and \textsc{Schumacher} speak so highly of your instruments.

This does not, however, entirely rule out the possibility that you found the instrument so excellent in \textls[120]{one} respect, superior to any other of similar size, that this may have kept you from extending the test to \textls[120]{other} requirements. It is conceivable that it performed unusually well in this one respect, perhaps only by chance, i.e. not \textls[120]{as} a dialytic instrument, and that it must nevertheless, in its very nature \textls[120]{as} a dialytic instrument, suffer from other defects.

I think I can make my meaning clearest to you in the following way.

There are two conditions for perfect \textls[120]{achromatism}.

1) That the red and blue images (so I shall express myself for brevity) fall in a single plane normal to the telescope axis.

2) \textls[120]{That they are of equal size.}

\begingroup\raggedright
If the first condition \textls[120]{alone} is fulfilled, double stars at the center of the field of view can appear extremely sharp even if the second condition is far from fulfilled, for example if the red and blue images are in the unequal ratio $\frac{51}{50}$ or thereabouts; in that case, however, the double stars will no longer appear quite clear when one observes them at a considerable distance from the center of the field of view. Larger objects will not be satisfactory \textls[120]{throughout}; the field of view will have to be greatly narrowed to conceal this fundamental error.\par\endgroup

\clearpage\SourceLeaf{162}\HistoricalHead{157}{R}{GAUSS TO ENCKE.}
\noindent\hspace*{\parindent}All this seems to be the case with \textsc{Sartorius}’s telescope.

In all the books on optics I find not a single mention of the second condition. The reason may be that in the ordinary design of achromatic objectives it is fulfilled of itself along with the first, if not exactly then at least very nearly, so that one does not notice what is lacking. But my theoretical investigation shows that when the crown glass and flint glass lenses are widely separated, fulfillment of the second condition becomes \textls[120]{impossible}. Only if one were to use \textls[120]{three} lenses and in turn place the third at a suitably large distance from the second would it be possible to fulfill the condition; but I doubt whether, in the case of dialytic telescopes, one has proceeded according to principle in this respect.

My request, then, is

1) to inform me whether your telescope has a suitably large field of view, such as telescopes from München allow at a similar magnification.

2) Whether double stars whose components are both bright, thus for example Castor, still appear quite clear at a considerable distance from the center, and likewise whether planets \textls[120]{away from the center} are colorless.

Should you be able to point me to any sources in the literature on dialytic telescopes other than those mentioned, I shall be very grateful for that.

I can find no error in my theoretical conclusions; but I grant that one can hardly judge a priori, especially in the absence of all numerical data, to what extent the theoretical errors indicated will make themselves felt in practice. I also ask you to regard what I have said about those theoretical investigations, for the present, only as a \textls[120]{confidential} communication. An early reply, insofar as the weather permits you to make a test, would be very welcome to me. . . .
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{163}\HistoricalHead{158}{L}{PHYSICS.\quad CORRESPONDENCE.}
\GaussNewcommand{\DioptrikLetterFifteenDiagram}{%
\GaussFigure{e-029}{\begin{tikzpicture}[x=.005in,y=-.005in,line width=.55pt,line cap=round,line join=round]
\draw (42,71) .. controls (315,53) and (620,47) .. (870,33);
\draw (37,178) .. controls (315,179) and (620,188) .. (870,193);
\draw (870,33) .. controls (903,85) and (906,146) .. (870,193)
  .. controls (833,146) and (835,85) .. (870,33);
\draw (565,67) .. controls (578,100) and (581,143) .. (565,174)
  .. controls (549,145) and (548,100) .. (565,67);
\draw (671,66) -- (714,67) .. controls (705,97) and (705,139) .. (715,171)
  -- (670,170) .. controls (680,139) and (680,97) .. (671,66);
\draw (73,122) circle[radius=17];
\draw (132,122) circle[radius=17];
\node[anchor=west,font=\footnotesize\bfseries] at (88,244) {Objective lenses};
\node[anchor=west,font=\footnotesize\bfseries] at (784,244) {Eyepiece.};
\end{tikzpicture}}%
}

\begin{center}
[15.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 9. October 1840.}\par\medskip
\rule{.84\linewidth}{.4pt}\par\smallskip
{\footnotesize [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 406, 407.]}\par\smallskip
\rule{.84\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Since I have an opportunity to acquire a dialytic telescope, if I am willing to take it without having seen it beforehand (it is still in Wien), as the person who ordered it does not need it now, I should be glad if you would first give me some further particulars about yours. I had hitherto believed that it had only two (lenses separated from one another), and theoretical considerations show that then the whole principle, would be of no use, i.e. that no pure achromatism at all is then possible. But after examination of an otherwise extremely superficial paper by \textsc{Jaquier} in \textsc{Baumgartner}'s journal\ it appears that there are always 3 objective lenses. Then achromatism is indeed possible if \textls[120]{all three} of them are separated.
\begin{center}\DioptrikLetterFifteenDiagram\end{center}
\noindent\hspace*{\parindent}But according to the description it appears that the second and third lenses are close to one another, and then I must again doubt the perfect achromatism. Of course I cannot form a thorough a priori judgment without precise quantitative data on the three focal lengths of the three lenses and the two distances, and so I venture no judgment as to how far the imperfection indicated by theory is still perceptible in practice. Notwithstanding this imperfection, such a telescope could show double stars at the \textls[120]{center of the field of view} quite admirably, and yet not satisfy the \textls[120]{other} requirements one makes of a telescope. So would you kindly take a look, for example, at Castor \textls[120]{far from the center} of the field of view, to see whether the space between still appears quite clear?, or whether a planet \textls[120]{far from the center} in every respect
\par\clearpage\SourceLeaf{164}\HistoricalHead{159}{R}{GAUSS, SCHUMACHER.}
\noindent appears free of color. \textsc{Sartorius} has received a dialytic telescope from \textsc{Plössl}, I believe for 570 fl., with which he is \textls[120]{not at all satisfied}. Venus showed strong colors, and the field of view is said to be quite unduly small relative to the available magnifications. Both would agree with the defects indicated by theory (so far as this is possible, as stated, without precise quantitative data). . . . . . . .
\begin{center}
[16.]\par\medskip
\textbf{\textsc{Schumacher} to \textsc{Gauss}.\quad Altona, 12. October 1840.}\par\medskip
\rule{.80\linewidth}{.4pt}\par\smallskip
{\footnotesize \{Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 409.]}\par\smallskip
\rule{.80\linewidth}{.4pt}
\end{center}
\noindent \{. . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}My experience with dialytic telescopes has been as follows. A small one with an aperture of about 57 millimeters, which I received from \textsc{Plössl}, is excellent, and perhaps does a little more than \textsc{Fraunhofer}'s telescopes of $2\frac{1}{2}$ feet focal length\textsuperscript{*)}.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) It shows $\varepsilon$ Bootis sharply separated.}\endgroup\ Afterward I ordered a larger one for myself with an aperture of 34 or 37 lines (judging by the price, probably the same as the one \textsc{Sartorius} has), which did not turn out at all well. 3 or 4 smaller ones, which I ordered for friends, were very mediocre, as were a couple of the same size (57 millimeters) that I have seen in Petersburg. Now I have again received one of the same kind, which has been on order for a couple of years, though I no longer know for whom, and which is optically \textls[120]{better} than my telescope, although its metalwork is worse. I at once asked \textsc{Plössl} for whom it was intended, since in the long interval I had forgotten the order. For 4 or 5 months I have been waiting in vain for an answer, and therefore believe I can pass it on to anyone who wishes it. If you are determined to have a dialytic telescope, I would strongly recommend \textls[120]{this one}. The price is 140 fl. Convention currency (20 fl.-standard) and about 7 marks for transport. The two middle lenses are firmly joined in all \textsc{Plössl}'s telescopes, and even cemented to one another with a substance resembling mastic\textsuperscript{**)}.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{**) According to \textsc{Jacquin}'s oral statement.}\endgroup\ \textsc{Steinheil}
\par\clearpage\SourceLeaf{165}\HistoricalHead{160}{L}{PHYSICS.\quad CORRESPONDENCE.}
\noindent had a telescope here in which the distance of the middle lenses both from one another and from the objective lens could be altered, and thought, if I remember correctly, that he could correct the aberration due to the spherical shape by moving one middle lens, and the achromatism by moving the other middle lens. I have not yet been able to carry out the test you indicated because of the unfavorable weather, but shall report on it as soon as it has been carried out.

All the dialytic telescopes I have seen have a very small field of view, probably to make the.\ distortion of the image at the edges less noticeable. All have \textls[120]{one} simple objective lens, and in the middle \textls[120]{two} firmly joined lenses, between which nothing can be altered in any case. In just one telescope their position relative to the objective lens could be altered by means of 3 screws, of course within narrow limits. . . . . . . .\}
\begin{center}
[17.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 24. October 1840.}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Theoretical investigations of dialytic telescopes seem to me to show that this whole arrangement is not of much use. It is impossible to achieve perfect achromatism with it. \textls[120]{Only at the center of the field of view} can the images be free of color, but not at a considerable distance from the center. Hence the complaint that these telescopes have a quite unduly small field of view also seems to have a basis. In fact, with large fields of view this defect, unavoidable according to theory, would become far too noticeable. I myself have never seen one, but perhaps I shall soon receive one of this kind. . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{160}{L}{PHYSICS.\quad CORRESPONDENCE.}
\GaussNewcommand{\DioptrikCurrencyTwentyOne}{%
\GaussFigure{e-030}{
}}

\begin{center}
[18.]\par\medskip
\textbf{\textsc{Encke} to \textsc{Gauss}.\quad Berlin, 30. October 1840.}
\end{center}
\noindent \{. . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}On the dialytic principle I know of only one treatise by \textsc{Rogers} in the Memoirs of the Astronomical Society of London, Vol. III, pag. 229: \textit{On}
\par\clearpage\SourceLeaf{166}\HistoricalHead{161}{R}{GAUSS TO ENCKE.}
\noindent\textit{the construction of large achromatic telescopes}, by \textsc{Alexander Rogers}; Read Apr. 11. 1828. --- It is this treatise that has raised a question of priority between \textsc{Rogers} and \textsc{Plössl}, which I believe must be decided in favor of the former. I had previously tried to acquaint myself somewhat with the theory, and I find a note written beside \textsc{Rogers}'s proposal saying that either the angles at which the rays of different colors come together, or the points at which they intersect the axis, differ too widely from one another for a good result to be expected. \textsc{Plössl} would seem to me to have compensated for these disadvantages in practice as far as possible through mechanical adjustment and trials to find the best distance at which each eyepiece might be placed from the compound lens. It has pleased me exceedingly that your investigation has likewise demonstrated disadvantages of the construction. . . . . . . .\}
\begin{center}
[19.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Encke}.\quad Göttingen, 23. December 1840.}
\end{center}
\noindent\hspace*{\parindent}In returning the dialytic telescope to you herewith, my most esteemed friend, with my deepest thanks, I must at the same time ask your pardon for having kept it so long. The reason is that, almost at the same time as I received it, I had word from \textsc{Schumacher} that he had sent me a very similar one (a new one that had been ordered as long as 4 years ago but had now become available). As this offered the pleasant opportunity of comparing two instruments side by side, and I could expect the instrument any day, one day after another went by as I waited in vain. It has since turned out that it first remained for a long time with the forwarding agent in Hamburg and spent almost 3 weeks in transit by freight; it arrived only 8 days ago, and at first it was quite unusable owing to several defects in the mechanical workmanship. The latter has now been remedied, and so I have made some comparisons, though only on terrestrial objects. The performance of the terrestrial eyepieces proves to be so similar in the two instruments that I can point to no difference. The
\par\HistoricalFoot{XI\textsubscript{1}.}{21}
\clearpage\SourceLeaf{167}\HistoricalHead{162}{L}{PHYSICS.\quad CORRESPONDENCE.}
\noindent highest-power astronomical eyepieces, on the other hand, show a difference, though not a large one, in favor of your instrument. But the highest magnifications are not the same in the two instruments; on yours I had previously measured it as $=99$ (the lower one 62); on the other I have not yet determined it, but it is evidently lower, perhaps the value given in \textsc{Plössl}'s catalog, 85. Since the threads of the eyepiece inserts are nearly the same in both instruments, the eyepiece from yours could easily be screwed into the other instrument, and then, by my estimate, the performance was exactly the same as on yours. I intend to keep that instrument, and I think I shall later have a new eyepiece made for it as well, since, so far as I can judge from the theory at present, \textsc{Plössl}'s are not combined in accordance with it. I think that, at least for the lower magnification, a different eyepiece arrangement will make it possible, \textls[120]{without any other disadvantage}, to obtain a larger field of view.

What I wrote to you before, namely that the image produced [by] dialytically arranged objective lenses \textls[120]{cannot be} achromatic, remains incontrovertibly true; but a more penetrating theory has convinced me that this [can] in turn be canceled out by the eyepiece lenses and that a perfectly achromatic image is possible \textls[120]{in the eye}, which after all is the only thing that matters in the end, whereas this is theoretically impossible with an objective of the usual design, or at least not possible for more than one eyepiece insert. I have added some remarks on this to a treatise that has been submitted to the Society and is now already in press;\ 2 sheets [have been] printed already. The contents of this treatise concern a way of treating the elements of dioptrics that has been peculiar to me for 40---45 years, and on which I have hitherto refrained from publishing anything only because the subject seemed to me far too elementary. Yet it may not be superfluous after all, since the usual way of handling dioptric calculations has a character of inaccuracy, I might say crudeness, that greatly offends the mathematical sense. \textsc{Bessel} is, it seems to me, the first who, in dioptric experiments
\par\clearpage\SourceLeaf{168}\HistoricalHead{163}{R}{GAUSS, ENCKE, GERLING.}
\noindent on lenses already made, has sought to introduce a respectable degree of precision;\ but one must wonder how he fell into the error of supposing that the phenomena for an objective of finite thickness are exactly the same as they would be for a lens of infinitely small thickness and of the same focal length, situated at the optical center of the former. As a result of this error he has obtained a completely incorrect focal length, and I would not be surprised if the error, instead of being (according to his estimate) $\frac{1}{75000}$, amounted to $\frac{1}{1500}$. I must also ask you to regard this communication merely as one made \textls[120]{in confidence to you alone}.
\par\noindent . . . . . . . . . . . . . . . . . . . . .
\begin{center}
[20.]\par\medskip
\textbf{\textsc{Encke} to \textsc{Gauss}.\quad Berlin, 31. December 1840.}
\end{center}
\noindent \{. . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}I look forward to your new treatise on the dialytic telescope with all the greater eagerness since, as early as 1812, you expressed to me your dissatisfaction with the treatment of such problems, and I may therefore hope that in this field too, as in every one you enter, the new and true path will be shown. . . . . . . .\}
\begin{center}
[21.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 12. May 1841.}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}I acquired a small dialytic telescope last winter (cost approx. 100\,\DioptrikCurrencyTwentyOne), whose ease of handling and image, already clear for its kind, give me much pleasure in \DioptrikMoonTwentyOne\ observations. . . . . . . .
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{169}\HistoricalHead{164}{L}{PHYSICS.\quad CORRESPONDENCE.}
\GaussNewcommand{\DioptrikLetterTwentyTwoDiagram}{%
\GaussFigure{e-032}{\begin{tikzpicture}[x=.0058in,y=-.0058in,line width=.55pt,line cap=round,line join=round]
\draw (39,63) .. controls (20,91) and (22,130) .. (42,155)
 .. controls (61,130) and (59,94) .. (39,63);
\draw (39,63) -- (636,118) -- (770,130) -- (870,51);
\draw (42,155) -- (636,118) -- (759,110);
\draw (779,106) -- (869,34);
\draw (765,38) .. controls (749,60) and (748,105) .. (770,130)
 .. controls (786,104) and (782,65) .. (765,38);
\draw (632,62) -- (636,118);
\draw (615,74) -- (650,72);
\node[anchor=south,font=\small] at (39,62) {$C$};
\node[anchor=north,font=\small] at (42,156) {$D$};
\node[anchor=south,font=\small] at (631,61) {$A$};
\node[anchor=north,font=\small] at (638,120) {$B$};
\node[anchor=south,font=\small] at (765,37) {$E$};
\node[font=\small] at (113,106) {$2$};
\node[font=\small] at (705,90) {$1$};
\node[font=\small] at (820,87) {$3$};
\end{tikzpicture}}%
}

\begin{center}
[22.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 27. Junius 1846.}\par\medskip
\rule{.82\linewidth}{.4pt}\par\smallskip
{\footnotesize [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} V, Altona 1863, S. 170.]}\par\smallskip
\rule{.82\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}I will, however, communicate a remark that suggested itself to me on the occasion of my latest lecture; I have not, to be sure, had time just now to look in \textsc{Piper}'s manuscript\ for the passage in question, but I recall that in an earlier letter you mentioned the subject as occurring in the manuscript.

It is the proposition that in using telescopes the nearsighted observer has an advantage over the farsighted observer, because he enjoys greater magnification. You remarked quite rightly that an exception should be made for \textsc{Galilei}'s telescopes, for which the reverse holds; indeed, I had excluded these telescopes altogether from my lecture from the outset. But the closer examination that I have made this time shows that this proposition is incorrect even for astronomical telescopes, or, if you prefer, that it is correct only conditionally. The matter is really somewhat tricky, and may therefore be of interest to you if I dwell on it a little. It is quite correct that when viewing an \textls[120]{object} through a magnifying glass the nearsighted observer has an advantage over the farsighted observer, since he can come closer with the magnifying glass and thereby obtain greater magnification. In the astronomical telescope the eyepiece lens is a magnifying glass through which one views the image formed by the objective, and the nearsighted observer, as is well known, brings the magnifying glass closer to the object (this image). Does it not therefore seem that my earlier assertion is absolutely correct?

Yet it is not.
\begin{center}\DioptrikLetterTwentyTwoDiagram\end{center}
\noindent\hspace*{\parindent}Let $CD$ be the objective, $AB$ the image of an object, and $E$ the eyepiece.
\par\clearpage\SourceLeaf{170}\HistoricalHead{165}{R}{GAUSS TO SCHUMACHER AND OLBERS.}
\noindent I say now that it makes a difference whether $AB$ is a real object or an image produced by $CD$. In the first case, for example, each point of $AB$ sends out rays \textls[120]{in all} directions, in the second \textls[120]{only within} the conical space 1, which has the same aperture as the conical space $BCD=2$. Those rays, after passing through $E$, fill a limited space 3, cylindrical for farsighted eyes, conical (possibly issuing from an apex, 5 inches away in my case, for example) [for nearsighted eyes], and the eye should be placed where the axis of this cylinder or cone meets the axis of the telescope, so as best to catch all the rays. This is called the position of the eye. This position of the eye now lies (as a closer examination shows) a little farther from the eyepiece in the setting for a nearsighted eye than in that for a farsighted one, and this circumstance \textls[120]{more} than compensates for the nearsighted observer's placing the eyepiece closer to the image formed by the object, so that the nearsighted observer, if he really brings his eye exactly to the position appropriate to his eye, does indeed have a~.slightly lower magnification than the farsighted observer. . . . . . . .
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{165}{R}{GAUSS TO SCHUMACHER AND OLBERS.}
\begin{center}
[23.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 25. Januar 1832.}\par\medskip
\rule{.78\linewidth}{.4pt}\par\smallskip
{\footnotesize [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, 1900, S. 581.]}\par\smallskip
\rule{.78\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}You may have seen some time ago in the G. G. A.\ that the prize for improved photometers could not be awarded, although two treatises had been submitted. The second, whose author, incidentally, could be guessed almost with certainty, contains much that is distinctive, and also a proposal based on an idea very ingenious in itself, which, however, I did not find sound on closer examination. Incidentally, I cannot deny that it seems to me that all methods based on weakening the light until it becomes invisible to a given eye could yield only very rough results; in any case one should
\par\clearpage\SourceLeaf{171}\HistoricalHead{166}{L}{PHYSICS.\quad CORRESPONDENCE.}
\noindent begin by examining what agreement they give among themselves, and this not in 3 or 6 measurements, but in several hundred. I am inclined to believe that whenever the faintest visible light is to serve as the unit, uncertainties of 30 or more p[er] c[ent] will be unavoidable.

I have devised a method resting on a different principle, namely one in which the eye has to judge nothing but the equality or inequality of two objects that it always sees side by side in the field of view of the telescope, and have communicated the main ideas to my friend \textsc{Gerling}. I hope he will apply his great practical talent to carrying out this idea. Incidentally, you know that (at my instigation) the problem has been set once again. . . . . . . . . . . . . . . . . . . . .

I return once more to photometry. I suspect that the judgment of equal? or unequal? brightness will be capable of fairly great precision, at least of greater precision than any other procedure, provided the objects do not have very unequal coloration. In the opposite case, e.g. if red is to be compared with green, this will of course cease to hold. I do not, however, really have a very clear conception of \textls[120]{what} equal brightness is actually supposed to mean here. With equal colors one sees this directly; but unequal ones, as sensations, can in fact hardly be compared with respect to equality of brightness. In the end there may well be no alternative but for a red star and a green star to count as equally bright if the same aliquot part is the limit of perceptibility. Something similar then holds for the surface brightness of differently colored surfaces, where the principle has also already been used by \textsc{Newton}. In astronomical application, however, it may not matter \textls[120]{so very much}, since the very differently colored stars are, after all, only comparatively rare exceptions. But there may well be much that is subjective in this. Perhaps eyes would be possible, even if not human ones, for which violet light (according to that conception) would be much brighter than yellow. But forgive me, dear \textsc{Olbers}, my immature doubts, since you yourself have made much more of a study of these subjects\,\raisebox{.15ex}{.}\ than I have. . . . . . . .
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{172}\HistoricalHead{167}{R}{GAUSS TO OLBERS.}
\begin{center}
[24.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 18. Februar 1832.}\par\medskip
\rule{.78\linewidth}{.4pt}\par\smallskip
{\footnotesize [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, 1900, S. 584.]}\par\smallskip
\rule{.78\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Perhaps it will afford you a little Zerstreung if I describe to you my basic idea for a photometer, as I have given it to \textsc{Gerling}. Imagine a reflecting sextant with the modification that the small mirror is not coated at all, but merely reflects from its glass surfaces, both mirrors, however, being \textls[120]{fully} as large as the objective of the telescope, and the large one also as wide as is necessary for the extreme cases of angular distance between two stars to be compared, so that \textls[120]{every} point of the objective receives light. One sets the sextant as if one intended to measure that distance, so that both images appear close together. Let the original light intensities of the stars $A,B$ be $a$ and $b$, the intensity of the light of the images $\alpha a,\,\beta b$, where $\alpha$ and $\beta$ depend on the aperture of the objective and the imperfect transparency of the glass, $\beta$ in addition also on the angular distance of the stars. Beyond the small mirror, however, a further device is fitted, by means of which one can reduce the directly viewed light to an arbitrary fraction $=\mu$, by allowing light to reach, instead of the full objective, only a sector $=\mu\times360^{0}$. One determines this $\mu$ so that both images appear equally bright; one therefore has
\[
\mu\alpha a=\beta b.
\]
\noindent One now performs a second experiment by reversing the sextant and thus viewing by reflection the star previously viewed directly. In this second experiment let $\mu'$ take the place of $\mu$. One therefore has
\[
\mu'\alpha b=\beta a.
\]
\noindent If originally $a=b$, one will necessarily find $\mu'=\mu$ and vice versa; but if $a,b$ are unequal, one has
\[
a:b=\beta:\mu\alpha=\mu'\alpha:\beta=\sqrt{\mu'}:\sqrt{\mu}.
\]
\noindent At the same time $\mu\mu'=\frac{\beta\beta}{\alpha\alpha}$ will always be a solely angular-distance-dependent
\par\clearpage\SourceLeaf{173}\HistoricalHead{168}{L}{PHYSICS.\quad CORRESPONDENCE.}
\noindent quantity, whose law one can ascertain from many experiments; once this has been found, one-sided measurements too will yield a result. This is the strictly mathematical basic idea; it goes without saying that here a large sextant with a small telescope must be replaced by a large telescope with a small sextant (merely to be able to bring the stars conveniently into the field of view at the same time). . . . . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{168}{L}{PHYSICS.\quad CORRESPONDENCE.}
\begin{center}
\textbf{Appendix to [23.].}\par\medskip
\textbf{\textls[80]{[Prize Question of the Royal Society of Sciences.]}}\par\medskip
\rule{.76\linewidth}{.4pt}\par\smallskip
{\footnotesize Göttingische Gelehrte Anzeigen 1831, issue 196, S. 1947---1949.}\par\smallskip
\rule{.76\linewidth}{.4pt}
\end{center}
\noindent\hspace*{\parindent}For November of this year [1831] the principal prize of the \textls[120]{mathematical} class had been set for the answer to the question:
\par\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}In practical astronomy there is still a lack of a means for the reliable determination of the intensity of light of the heavenly bodies, and the devices previously proposed for this purpose have proved of little use in application.

Since, however, it would be of manifold and great use to be able to judge the various gradations of starlight and the changes taking place in it with certainty and ease:
\par\begingroup\leftskip=\parindent\parindent=0pt
\noindent the Royal Society wishes to receive new proposals, explained by complete descriptions, for such devices based on photometric principles, by means of which the various degrees of the light of the fixed stars can be judged and established with certainty, uniformity and ease, and whose performance can be recognized and judged from a detailed exposition of the results that have been obtained from their application to stars of the most varied magnitudes.\par\endgroup
\noindent In response, two competition papers marked with the mottoes\par
\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{\quad}l@{}}
No. 1.&To err is human;\\
No. 2.&Through hardships to the stars
\end{tabular}\par
\noindent had been received.
\clearpage\SourceLeaf{174}\HistoricalHead{169}{R}{PRIZE QUESTION ON PHOTOMETERS.}
\noindent\hspace*{\parindent}The author of the first treatise first sets out the principle according to which alone, in his opinion, the ratio of the intensities of light of the heavenly bodies could be determined, then gives a detailed description, explained by illustrations, of a device by means of which that ratio could be established, and finally enumerates the many important advantages which astronomy and physics have to expect from a reliable and important photometry. --- The proposed device agrees essentially entirely with \textsc{Köhler}'s photometer, already known for many years, whose direct application has not been found very useful, and differs from it only by a more elaborate mechanism. Whether the author has actually constructed such a device, however, and examined its performance at the various gradations of the light of the stars, does not emerge from the treatise, since nowhere in it are any experiences and observations cited from which such performance could be recognized. Since this treatise has therefore left the two principal conditions of the question unconsidered, the prize could not be awarded to it.

The author of the second competition paper, on the other hand, has striven to fulfill both requirements, in that he not only proposes to determine the ratio of light in a new, not yet attempted, ingenious way by means of a quite simple device, appended as a model, but also seeks to demonstrate its applicability to stars of quite different magnitudes by the result obtained from a series of observations actually made. Since, however, partly these experiments are too few in number and too little varied for a guarantee of the correctness of the results to have been gained thereby already, and also a proper theory of this apparatus, which is essential and necessary here, is entirely lacking: the Royal Society could not award the prize to this treatise in its present form. In the conviction, however, that the author of this treatise, who displays originality, practical sense and much mechanical skill, would have given his ideas more completion and would have better founded the applicability of the ingeniously chosen apparatus by more numerous experiments, if the obstacles he mentions had restricted his leisure for these investigations less, the Royal Society finds
\par\HistoricalFoot{XI\textsubscript{1}.}{22}
\clearpage\SourceLeaf{175}\HistoricalHead{170}{L}{PHYSICS.\quad CORRESPONDENCE.}
\noindent itself all the more induced to offer the opportunity for its further development by setting this prize question again, since it may cherish the hope that thereby still more competitors might be prompted to devote their investigations to this question, which promises science such manifold use. It therefore sets this question: »On the determination of the intensity of light of the heavenly bodies« once more for November 1834.\ . . . . . . . .
\par\vspace{2\baselineskip}\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\pdfbookmark[0]{MISCELLANY ON PHYSICS.}{en-div-176-0}\hypertarget{en-div-176-0}{}\zlabel{en-div-176-0}\SourceLeaf{176}\NoSourceHead
\begin{center}
\textbf{\Large MISCELLANY ON PHYSICS.}\par\bigskip
\textbf{\large [ON ACOUSTICS.]}\par\bigskip
\textbf{\large\textls[120]{CORRESPONDENCE.}}\par\bigskip
\textbf{\textsc{Gauss} to \textsc{W. Weber}.}
\end{center}
\noindent\hspace*{2\parindent}Well-born Sir\par
\noindent\hspace*{2\parindent}Most highly esteemed Professor

I received your kind letter together with your valuable treatises on acoustics at a time when the press of business obliged me to set the latter aside for the time being and to reserve the reading of them for a time of somewhat greater leisure. Now at least the vacation — or, more accurately in my case, the vacation period — has begun. I have taken up your papers; but however keenly the originality of your work interested me, I soon realized that, for a thorough assessment of their rich content, they certainly require and deserve more sustained attention than I am at present able to devote to them. I must not, however, delay any longer in expressing to you my most respectful thanks for your kindness in sending them, and at the same time my pleasure that you are devoting yourself to these interesting investigations with as much zeal as success.

I have always been of the opinion that acoustics is one of those branches of mathematical physics in which there still remain the most brilliant
\par\HistoricalFoot{}{22\textsuperscript{*}}
\clearpage\SourceLeaf{177}\HistoricalHead{172}{L}{PHYSICS.\quad CORRESPONDENCE.}
\noindent advances to be made. Indeed, it is a matter here merely of spatial and temporal relations, and it should therefore be possible to make the subject wholly amenable to mathematics; and yet how little, how exceedingly little we still know! In the case of what seem to be the most commonplace things, we do not yet even know how we are to approach them. All our investigations thus far have been confined 1) to the speed of propagation and 2) to the thickness of the sound waves; the pitch of tones depends on the ratio of these two quantities. But the distinguishing, characteristic quality of tones, which in some cases is denoted by the word timbre but manifests itself most wonderfully in so-called articulate sounds, is, insofar as a mathematically clear understanding is required, still wholly unknown territory. It seems that this can depend only on the shape of the sound waves. What an immense field still lies before us here. I am convinced that the human mind will one day open it up and bring to it the same clarity that has been given to the optical sciences. One might even think that for someone who combined lively zeal, mathematical ability, skill in experimentation, and sufficient leisure, it might not prove so very difficult to bring the first light into this darkness. It is only a matter of showing what the specific differences are for different tones, not in the sound-producing body and not in the ear, but in the elastic medium between the two. As regards the sound-producing body, so very much groundwork on this subject has already been laid by \textsc{von Kempelen}'s ingenious work\ that one must be surprised that we have still made no further progress since then (for 40 years). I sincerely hope that it may be reserved for you to break new ground here.

With the assurance of my sincerest esteem, I commend myself to your friendly remembrance
\par\medskip
\noindent\hspace*{\parindent}Göttingen, 2 April 1830.\hfill\begin{tabular}[t]{@{}c@{}}most respectfully yours\\C. F. \textsc{Gauss}.\end{tabular}\hspace*{\parindent}
\par\vspace{2\baselineskip}\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{178}\NoSourceHead
\begin{center}
\textbf{\Large [ELECTRICITY AND MAGNETISM.]}\par\bigskip
\textbf{\large\textls[120]{CORRESPONDENCE.}}\par\bigskip
[1.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{W. Weber}.}
\end{center}
\noindent\hspace*{\parindent}Would you, dear \textsc{Weber}, try to see whether you can read a telegraphic test that I intend to begin 5 minutes after the time signal? Here is the key:
\[
\GaussNewcommand{\arraystretch}{1.2}\setlength{\arraycolsep}{12pt}
\begin{array}{c||c|c|c|c|c|c}
\hline\hline
{}&-3&-2&-1&+1&+2&+3\\
\hline\hline
-3&y&=&w&f&=&=\\
-2&-&h&a&s&b&-\\
-1&k&d&e&i&g&p\\
+1&v&o&n&r&l&q\\
+2&-&c&t&u&m&-\\
+3&-&-&x&z&-&-
\end{array}
\]
\noindent The vacant places can be kept in reserve for the digits and perhaps the final period. Thus, for example, $x=+3-1$, i.e., three positive pulses and, after a short pause of about 4 seconds, one negative pulse. I use positive and negative in accordance with the observatory's magnetometer; whether yours agrees with it or whether you must take all the signs in the opposite sense, you will be able to tell from today's time signal, which in the language of the observatory is to be $+$.
\par\medskip
\noindent\hspace*{\parindent}[Göttingen] 16. Jul. 1835.\hfill\begin{tabular}[t]{@{}l@{}}Heartily\\\hspace*{4em}yours G[\textsc{auss}.]\end{tabular}\hspace*{\parindent}
\clearpage\SourceLeaf{179}\HistoricalHead{174}{L}{PHYSICS.\quad CORRESPONDENCE.}
\noindent\hspace*{\parindent}If you cannot read the phrase clearly right to the end, I believe the fault will lie only in the short period of oscillation of your needle, which must therefore soon be set in considerable motion, even if I make the pulses as short as the apparatus here has so far allowed. Once one uses very heavy needles whose period of oscillation is about 1 minute, this method will, I hope, leave nothing to be desired, and [it will] be possible to transmit 4 letters in one minute with ease.
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{174}{L}{PHYSICS.\quad CORRESPONDENCE.}
\GaussNewcommand{\EMThreeFigOne}{%
\begin{center}
\GaussFigure{e-033}{\begin{tikzpicture}[x=1cm,y=1cm,line width=.55pt]
\draw (0,0) circle (.48);\draw (-.48,0)--(.48,0);
\node at (0,.80){1};\node at (0,.23){$-$};\node at (0,-.23){$+$};
\draw (.56,.36) .. controls (.67,.18) and (.68,.02) .. (.65,-.11);
\draw (.60,.00)--(.65,-.11)--(.71,-.02);
\draw (2.6,0) circle (.48);\node at (2.6,.80){2};\node at (2.6,0){$+$};
\draw (5.2,0) circle (.48);\draw (4.72,0)--(5.68,0);
\node at (5.2,.80){3};\draw (5.2,.26) circle (.085);\node at (5.2,-.23){$+$};
\draw (4.66,.36) .. controls (4.54,.18) and (4.53,.02) .. (4.57,-.11);
\draw (4.51,-.02)--(4.57,-.11)--(4.62,.00);
\end{tikzpicture}}\par\smallskip\textbf{Figure 1.}
\end{center}}
\GaussNewcommand{\EMThreeFigTwo}{%
\begin{center}
\GaussFigure{e-034}{\begin{tikzpicture}[x=1cm,y=1cm,line width=.55pt]
\draw (0,0) circle (.35);\draw (-.35,0)--(.35,0);
\node at (0,.17){$-$};\node at (0,-.17){$+$};
\draw (2.6,0) circle (.7);\draw (2.6,-.7)--(2.6,.7);
\node at (2.25,0){$+$};\node at (2.95,0){$-$};
\end{tikzpicture}}\par\smallskip\textbf{Figure 2.}
\end{center}}
\GaussNewcommand{\EMThreeFigThree}{%
\begin{center}
\GaussFigure{e-035}{\begin{tikzpicture}[x=1cm,y=1cm,line width=.55pt]
\draw (-.08,.28)--(-.08,.82)
 .. controls (-.43,.88) and (-.57,1.27) .. (-.34,1.55)
 .. controls (-.16,1.79) and (.19,1.79) .. (.36,1.54)
 .. controls (.56,1.25) and (.41,.88) .. (.08,.82)
 --(.08,.28)
 .. controls (.43,.21) and (.57,-.15) .. (.34,-.42)
 .. controls (.15,-.66) and (-.18,-.66) .. (-.35,-.42)
 .. controls (-.55,-.13) and (-.42,.21) .. cycle;
\node at (0,1.25){$-$};\node at (0,-.16){$+$};
\node[below] at (0,-.64){\textbf{Elevation.}};
\draw (2.47,1.68)--(2.73,1.68)--(2.73,.82)--(2.66,.82)--(2.66,.28)--(2.73,.28)--(2.73,-.57)--(2.47,-.57)--(2.47,.28)--(2.54,.28)--(2.54,.82)--(2.47,.82)--cycle;
\node at (2.6,1.25){$-$};\node at (2.6,-.16){$+$};
\node[below] at (2.6,-.64){\textbf{Plan.}};
\draw (5.2,.55) circle (.68);\node at (5.2,.55){$+$};
\end{tikzpicture}}\par\smallskip\textbf{Figure 3.}
\end{center}}

\begin{center}
[2.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{W. Weber}.}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}A few days ago I tried once again to introduce charcoal into the galvanic circuit. My old (20-year-old) pieces of charcoal do not conduct at all, whereas freshly calcined pieces of charcoal offered only a \textls[120]{small} resistance compared with the 13000-foot-long wire circuit (multiplier and indicator $6000+7000$). But what struck me as particularly remarkable is that \textls[120]{pulverized} charcoal (fresh) in a broad and thin layer between two metal plates would \textls[120]{not at all} conduct. I do not know whether others too have already noticed this.

Gladden me soon, my dear \textsc{Weber}, with a letter, best of all with news of your early return.
\par\medskip
\noindent\hspace*{\parindent}G[öttingen], 10. July 1838.\hfill Your faithful C. F. G.\hspace*{\parindent}
\begin{center}
[3.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{W. Weber}.}
\end{center}
\noindent\hspace*{\parindent}The two copies of the \textit{Observations etc.} intended for the Leipzig magnetic observatory and for you, my dearest friend, were sent to me several weeks ago now by \textsc{Sabine}, together with many others for distribution, by the not quite direct route via Hamburg—Berlin—Leipzig: all this time I had been hoping for an opportunity to send them on to Leipzig, but none has presented itself.
\clearpage\SourceLeaf{180}\HistoricalHead{175}{R}{GAUSS TO W. WEBER.}
\noindent\hspace*{\parindent}Your experiment, by which you make the electrical inequality of zinc and copper directly discernible and measurable, has interested me greatly, and I am inclined to believe that it might become the starting point for advances of the greatest importance in this theory. In this connection I feel anew, most painfully, how fine it would have been if I had been able to work together with you in this field.

Calculations concerning the distribution of electricity on your bimetallic sphere cannot yet be made at all, since the most essential thing is still lacking, namely the \textls[120]{precise} physical principle from which the calculations must proceed. Above all, one would have to try to get on the track of this principle; once it is found and established, day will suddenly dawn in the theory, and new discoveries will fall of themselves into our laps like apples by the bushel from a heavily laden fruit tree.

For the distribution of electricity on a conducting (electrically homogeneous) body, \textsc{Poisson}, as is well known, gave the fundamental equations 30 years ago,\ and worked out the consequences for several interesting, though always extremely simple, cases. According to \textsc{Volta}'s view, which I had never quite been able to believe \textls[120]{before your experiment}, electricity is distributed differently on a composite body than on a homogeneous one, so that, for example, zinc contains more positive electricity when it is connected to copper than it would if it were connected to zinc of exactly the same shape. But this is not much more than knowing nothing so long as we cannot clearly grasp the quantitative aspect of this excess, both as a whole and in detail, and at present we still lack everything needed for that. But experiments will surely be able to put us on the track if they are carried out in the greatest variety and with the greatest possible precision. For now I will set down only a few immature thoughts:

1) If instead of your sphere made of zinc and copper you take another made of metal, for example zinc, and glass, then, it seems to me, the result would in any case be similar, but with the essential difference that the latter would turn in one and the same direction whether it is a positively or a
\clearpage\SourceLeaf{181}\HistoricalHead{176}{L}{PHYSICS.\quad CORRESPONDENCE.}
\noindent negatively electrified sphere that you bring near, whereas according to your communication (in which precisely this seemed to me to be the most important point) the rotations of your sphere are in opposite directions depending on the kind of electricity brought near.

If this view is correct, such a sphere can, it seems to me, serve to measure the degree of electrification of the acting sphere. This degree of electrification will probably diminish rather quickly, and to have a measure of it at every instant would therefore meet an important need. The whole arrangement would then look, for example, like this:
\EMThreeFigOne
\noindent 1 the zinc-copper sphere, 2 the electrified sphere, 3 the zinc-glass sphere. 1 and 3 are suitably suspended bifilarly and carry mirrors. The deflection of 3 will be proportional to the square of the quantity of electricity on 2; but how will the deflection of 1 behave? That is precisely what varied experiments are to teach us.

2) With very sensitive means of observation, a deflection might perhaps be seen even if, instead of the electrified 2, a zinc-copper sphere that is \textls[120]{not} electrified is used, thus
\EMThreeFigTwo
\noindent\hspace*{\parindent}For if it is true that when zinc and copper are in contact the former always has an excess of positive electricity relative to the latter, then two such spheres would surely have to behave, as it were, like polarized magnets.

3) Might not a mere pair of metallically connected plates also lend [itself] to use in place of a sphere composed of zinc and copper? suspended thus:
\clearpage\SourceLeaf{182}\HistoricalHead{177}{R}{GAUSS TO W. WEBER.}
\EMThreeFigThree
\noindent\hspace*{\parindent}With your electrified sphere you ought, I should think, to be able to impart a deflection to this bifilarly suspended pair of disks just as well as to your sphere consisting of two hemispheres, presumably even a greater one, and such pairs of disks can be made at much lower cost.

I mentioned \textsc{Poisson}'s work of 1814\ above. The mathematical skill it displays deserves full recognition, but I still have some doubts as to whether its physical basis is altogether correct. I mean whether the action of the elements of electricity on one another that is inversely proportional to the square is the \textls[120]{only} one at play here, or whether one must not also take into account a kind of molecular action that has a much greater effect here, somewhat as in liquid fluids the mutual gravitation of the parts $\left(\mathrel{::}\frac{1}{dd}\right)$ plays only a secondary role beside forces acting only at immeasurably small distances. This is at the moment only a passing thought, since the weight of what \textsc{Poisson} adduced by way of \textls[120]{experiments} is not sufficiently present to my mind just now. With an action $\mathrel{::}\frac{1}{dd}$ alone I can form no conception at all of the cause of \textsc{Volta}'s fundamental proposition: if molecular forces also play a part, something amenable to calculation would be easier to conceive.

But it is time for these immature thoughts — which can come to maturity (or prove groundless) only with the addition of \textls[120]{experience} — to be broken off.

With my warmest regards to your esteemed brothers, and likewise to Professor \textsc{Möbius}
\par\medskip
\noindent\hspace*{\parindent}Göttingen 27. January 1844.\hfill\begin{tabular}[t]{@{}c@{}}always wholly yours\\C. F. \textsc{Gauss}.\end{tabular}\hspace*{\parindent}
\par\medskip\noindent\hspace*{\parindent}. . . . . . . . . . .
\par\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\HistoricalFoot{XI\textsubscript{1}.}{23}
\clearpage\endgroup

\clearpage\begingroup
\NoSourceHead\SourceLeaf{183}
\begin{center}
{\Large\textls[150]{POSTHUMOUS PAPERS.}}\par\bigskip
REDUCTION\par
OF THE INTERACTIONS BETWEEN GALVANIC CURRENTS\par
AND MAGNETISM TO ABSOLUTE MEASURES.\par\bigskip
\textbf{[First Section.]}\par\medskip
1.
\end{center}
\noindent\hspace*{\parindent}All purely magnetic phenomena can be explained by assuming two magnetic fluids that act on one another according to simple laws analogous to those of universal gravitation. Nor do the interactions between magnetism and galvanism compel us to depart from that mode of conception: we must, however, add to the previously known laws of nature, by which alone we cannot yet explain those phenomena, others that for the present at least must be regarded as new physical facts, without giving up the hope that in the future it will prove possible to reduce them to still simpler fundamental laws.

\begin{center}2.\end{center}
\noindent\hspace*{\parindent}Just as with every difficult and complicated natural effect it is necessary to begin with the simpler cases, so in the present investigation we shall confine ourselves to considering galvanic currents in conductors whose cross sections are very small, so that we may regard these cross sections as physical points, or disregard the inequality of the distances of the individual points of a cross section from an external point on which the current acts. The carrier of the current can
\clearpage\SourceLeaf{184}\HistoricalHead{179}{R}{INTERACTIONS BETWEEN GALVANIC CURRENTS AND MAGNETISM.}
\noindent therefore be regarded as a mathematical line whose length, measured from an arbitrary starting point to any indeterminate point in the sense of the positive current, we denote by $s$: the positive direction is that which in hydrogalvanic excitation goes from the zinc through the water to the copper.

\begin{center}3.\end{center}
\noindent\hspace*{\parindent}We find the means of measuring the strength of a galvanic current in its action on the magnetic fluids. The fundamental law for this, which was found and confirmed by numerous experiments soon after \textsc{Oersted}'s discovery, is as follows: The current element in the portion of the conductor $AB=ds$ exerts on a magnetic element $\mu$ at the point $C$ a motive force in a direction that does not lie along the straight line $AC$ but is normal to the plane drawn through $ABC$; this motive force is directly proportional to the product of the length $ds$, the intensity of the current at $A$, which we shall denote by $g$, the quantity of free magnetic fluid in $\mu$, and the sine of the angle $BAC=u$, and, finally, also inversely proportional to the square of the distance $AC=r$, and can therefore be expressed by the formula
\[
\frac{\mu g\sin u\mathbin{.}ds}{rr}
\]
\noindent The following should be noted here:

I. If $C$ lay on the straight line through $AB$ itself, the plane $ABC$ would indeed remain indeterminate, but in this case, since $\sin u=0$, there is no force at all.

II. In all other cases there issue from $C$ \textls[120]{two} lines normal to the plane $ABC$, $CD$ and $CD'$, of which one corresponds to the direction of the force that the current element exerts on an element of positive magnetic fluid, while a negative magnetic molecule is urged in the opposite direction. The distinction is a perfectly definite one, like that concerning the order among any three straight lines issuing from a point and not lying in a single plane; this order, however, can be given in intuition not by a priori concepts but only by reference to one existing in the real world. Experience
\HistoricalFoot{}{23\textsuperscript{*}}
\clearpage\SourceLeaf{185}\HistoricalHead{180}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\noindent shows that in this respect the three directions from $A$ to $B$, from $A$ to $C$, and from $C$ to $D$ (or, what is the same, from $A$ parallel to $CD$) stand in the same relation as do those that we distinguish by the designations forward direction, direction to the right, and downward direction, when $D$ refers to positive magnetism, while in the same order the upward direction corresponds to the force acting on negative magnetism.

III. Since the formula $\frac{\mu g\sin u\mathbin{.}ds}{rr}$ expresses a motive force, just as does $\frac{\mu\mu}{rr}$, which is the motive force that a magnetic element equal to $\mu$ exerts on $\mu$, it follows that $gds$ is homogeneous with $\mu$, or that the intensity $g$ is homogeneous with an arbitrary quantity of magnetic fluid divided by a line.

Strictly speaking, all these quantities are numbers that express their ratio to arbitrary quantities of the same kind, which one chooses as units. For the intensity $g$, the unit taken as the basis is then the intensity of a current that forms a circle whose radius is the unit of length, and of which an arc equal to the radius acts on magnetic fluids at the center just as strongly as the quantity of magnetic fluid taken as the unit would act at the same distance. It will not be superfluous to collect here the formulas that express the homogeneity of the various quantities occurring in these and similar investigations. Let $R$ be a linear quantity, $t$ a quantity of time, $p$ a mass, $\mu$ a quantity of magnetic fluid, $T$ the force of terrestrial magnetism or a force homogeneous with it. The following are then homogeneous:
\[
\begin{aligned}
\mu&\text{ with }\surd\frac{pR^3}{tt}\\[5pt]
T&\text{ with }\surd\frac{p}{Rtt}\\[5pt]
g&\text{ with }\frac{\mu}{R}\text{ or with }\surd\frac{pR}{tt}\text{ or with }RT.
\end{aligned}
\]
\noindent Homogeneous quantities are always expressed by numbers whose ratio is independent of the choice of the fundamental units for space, time, and mass.

IV. All experience shows that the intensity of a galvanic current is
\clearpage\SourceLeaf{186}\HistoricalHead{181}{R}{INTERACTIONS BETWEEN GALVANIC CURRENTS AND MAGNETISM.}
\noindent the same at all points, provided that no division takes place. On division into two or more branches, the sum of the intensities in the individual branches is equal to the intensity before the division; something similar takes place on the union of several branches into a single current, whose intensity becomes equal to the sum of the intensities in the individual arms that have united.

V. Two currents of equal intensity that traverse one and the same line in opposite directions produce equal but opposite motive forces at every point in space, hence none at all if they are conceived as coexisting.

VI. Reciprocity or reaction on the element of the carrier of the current.

\begin{center}4.\end{center}
\noindent\hspace*{\parindent}According to the fundamental law set out in the preceding article, the determination of the force that a current exerts on the magnetic fluids at every point in space now becomes a purely mathematical problem. Before we develop general formulas for it, however, we shall consider some of the simplest cases separately. In doing so we shall omit the factor $g\mu$, or take as our basis the action of the current of intensity $=1$ on the unit of positive magnetic fluid conceived as concentrated at a single point.

We first consider a rectilinear current that acts on a point $P$; let $PA=a$ be perpendicular to the straight line and $x$ an indeterminate segment of the latter, reckoned from $A$ in the sense of the direction of the current. Let the angle that each current element $dx$ makes with the straight line drawn from its starting point to $P$ and denoted by $r$ be $u$; then
\[
\frac{\sin u\mathbin{.}dx}{rr}
\]
\noindent is the action of the current element $dx$ on $P$, which, according to the foregoing, is directed perpendicularly to the plane through $P$ and the straight line, and specifically downward if one imagines this plane to be horizontal and $P$ lies to the right of the straight line, with the direction of the current in that line regarded as forward.

\clearpage\SourceLeaf{187}\HistoricalHead{182}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
Since
\[
x=-a\operatorname{cotg}u,\quad r=+\frac{a}{\sin u},
\]
\noindent it follows that
\[
\int\frac{\sin u\,dx}{rr}=\int\frac{\sin u\,du}{a}=\text{Const.}-\frac{\cos u}{a}.
\]
\noindent Thus, if the values of $x,u,r$ at the starting and ending points of the current are respectively\ $x^0,u^0,r^0;\ x',u',r'$, the total force acting at $P$ is
\[
=\frac{\cos u^0-\cos u'}{a}=\frac{x'}{ar'}-\frac{x^0}{ar^0}.
\]
\noindent If the straight line extends to infinity on one or both sides, the force nevertheless remains finite; it is in fact
\[
\begin{aligned}
&=\frac{1-\cos u'}{a}=\frac{r'+x'}{ar'}\text{, when the current has no beginning,}\\[5pt]
&=\frac{1+\cos u^0}{a}=\frac{r^0-x^0}{ar^0}\text{, when it has no end,}\\[5pt]
&=\frac{2}{a},\text{ when it has neither beginning nor end,}
\end{aligned}
\]
\noindent and it is evident from this that all parts of a current in a conducting wire that lie beyond a certain distance no longer exert any appreciable action.
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{182}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\GaussNewcommand{\AbsoluteMaasseFigureFour}{%
\GaussFigure{e-036}{\begin{tikzpicture}[x=.0095cm,y=-.0095cm,line cap=round,line join=round,every node/.style={font=\small,inner sep=1pt}]
\coordinate (E) at (34,219);
\coordinate (F) at (391,51);
\coordinate (G) at (628,184);
\coordinate (H) at (271,349);
\coordinate (A) at (110,183);
\coordinate (B) at (567,150);
\coordinate (C) at (339,318);
\coordinate (D) at (213,317);
\coordinate (J) at (283,285);
\coordinate (P) at (283,182);
\draw[line width=.55pt] (E)--(F)--(G);
\draw[line width=.8pt] (G)--(H)--(E);
\draw[line width=.45pt,dash pattern=on 3pt off 3pt] (A)--(C);
\draw[line width=.55pt,dash pattern=on 3pt off 3pt] (D)--(B);
\draw[line width=.5pt] (J)--(P);
\node[left] at (E) {E};
\node[above] at (F) {F};
\node[right] at (G) {G};
\node[below] at (H) {H};
\node[above left] at (A) {A};
\node[above right] at (B) {B};
\node[below right] at (C) {C};
\node[below left] at (D) {D};
\node[below] at (J) {J};
\node[above] at (P) {P};
\end{tikzpicture}}}

\begin{center}5.\end{center}
\noindent\hspace*{\parindent}We shall now determine the action that a current traversing the four sides of a rectangle $EFGH$ exerts on a point $P$. Let $PJ=k$ be the perpendicular from $P$ to the plane of the rectangle, and let $AC$ and $DB$ be parallel to the pairs of sides of the rectangle. We denote $AP,BP,CP,DP$ by $a,b,c,d$; $AJ,BJ,CJ,DJ$ by $\alpha,\beta,\gamma,\delta$, taken as positive in the case shown in the figure; and finally $EP,FP,GP,HP$ by $e,f,g,h$, so that
\begin{center}\AbsoluteMaasseFigureFour\par\small Figure 4.\end{center}
\[
\begin{gathered}
aa=\alpha\alpha+kk,\quad bb=\beta\beta+kk,\quad cc=\gamma\gamma+kk,\quad dd=\delta\delta+kk,\\
ee=\alpha\alpha+\delta\delta+kk=aa+\delta\delta=dd+\alpha\alpha\text{etc.}
\end{gathered}
\]

\clearpage\SourceLeaf{188}\HistoricalHead{183}{R}{INTERACTIONS BETWEEN GALVANIC CURRENTS AND MAGNETISM.}
Were $J$ to fall outside the rectangle, one would only have to take one or more of the quantities $\alpha,\beta,\gamma,\delta$ as negative.

According to the preceding article, the action of $EF$ on $P$ is
\[
=\frac{\beta}{af}+\frac{\delta}{ae}.
\]
\noindent The direction of this force is normal to $AP$ and, if the current flows in the direction $EFGH$ and the rectangle is taken to be horizontal, is downward; the force resolves into a component perpendicular to the plane of the rectangle
\[
=\frac{\alpha\beta}{aaf}+\frac{\delta\alpha}{aae}
\]
\noindent and one parallel to $AC$
\[
=\frac{k\beta}{aaf}+\frac{k\delta}{aae}.
\]
\noindent If one treats the other three sides in the same way, one finds that the total force acting on $P$ resolves into the following three components:

I. Normal to the plane, downward
\par\medskip\noindent
\begin{minipage}[c]{.57\linewidth}
\[
\begin{aligned}
&\frac{\delta\alpha}{dde}+\frac{\delta\alpha}{aae}\\[4pt]
&+\frac{\alpha\beta}{aaf}+\frac{\alpha\beta}{bbf}\\[4pt]
&+\frac{\beta\gamma}{bbg}+\frac{\beta\gamma}{ccg}\\[4pt]
&+\frac{\gamma\delta}{cch}+\frac{\gamma\delta}{ddh}
\end{aligned}
\]
\end{minipage}\hfill
\begin{minipage}[c]{.39\linewidth}
One readily observes that these eight parts express the action of the eight segments of the current $DE,\allowbreak EA,\allowbreak AF,\allowbreak FB,\allowbreak BG,\allowbreak GC,\allowbreak CH,\allowbreak HD$.
\end{minipage}\par\medskip

II. Parallel to $AC$
\[
\frac{k\beta}{aaf}+\frac{k\delta}{aae}-\frac{k\delta}{cch}-\frac{k\beta}{ccg}.
\]

III. Parallel to $BD$
\[
\frac{k\alpha}{bbf}+\frac{k\gamma}{bbg}-\frac{k\gamma}{ddh}-\frac{k\alpha}{dde}.
\]
\noindent The formulas become simpler if $J$ lies at the midpoint of $AC$ or $BD$. In the first case we have
\[
\begin{aligned}
a&=c,\quad e=h\\
\alpha&=\gamma,\quad f=g,
\end{aligned}
\]
\clearpage\SourceLeaf{189}\HistoricalHead{184}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\noindent Thus force I
\[
=2\left(\frac{\alpha\delta}{aae}+\frac{\alpha\delta}{dde}+\frac{\alpha\beta}{aaf}+\frac{\alpha\beta}{bbf}\right),
\]
\noindent force $\mathrm{II}=0$,\par\noindent force III
\[
=2\left(\frac{k\alpha}{bbf}-\frac{k\alpha}{dde}\right).
\]
\noindent If $J$ lies at the center of the rectangle, so that at the same time $\alpha=\gamma$, $\beta=\delta$, and consequently $a=c$, $b=d$, $e=f=g=h$, then force I becomes
\[
=4\left(\frac{\alpha\beta}{aae}+\frac{\alpha\beta}{bbe}\right)
\]
\noindent and both force II and $\mathrm{III}=0$.
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{184}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\begin{center}6.\end{center}
\noindent\hspace*{\parindent}If instead of one rectangle we have a large number of equal quadrilaterals lying at equal distances on the surface of a right prism and all traversed by equal currents in the same direction, the sum of all the forces can be found with sufficient accuracy by integration. For in all these rectangles $\alpha,\beta,\gamma,\delta$ have the same values, whereas $k$ will have unequal values in arithmetic progression; if $n$ is the number of rectangles and $\lambda$ the distance between two successive ones, and if the extreme values of $k$ are $k^0+\frac12\lambda$, $k'-\frac12\lambda$, so that $k'=k^0+n\lambda$, then one will find the sum of all the values of each of the three forces with sufficient accuracy if one multiplies its expression, regarding $k$ as variable, by $dk$, integrates from $k=k^0$ to $k=k'$, and divides the resulting integral by $\lambda$.

Let us first consider this integral in relation to the first two parts of the first force, $\frac{\alpha\delta}{aae}+\frac{\alpha\delta}{dde}$. Here it becomes
\[
=\int\frac{\alpha\delta}{\surd(\alpha\alpha+\delta\delta+kk)}\left(\frac{1}{\alpha\alpha+kk}+\frac{1}{\delta\delta+kk}\right)dk.
\]
\noindent This integral, starting from $k=0$, becomes
\[
\begin{aligned}
&=\operatorname{Arc\,sin}\frac{\delta k}{\surd(\alpha\alpha+\delta\delta)(\alpha\alpha+kk)}+\operatorname{Arc\,sin}\frac{\alpha k}{\surd(\alpha\alpha+\delta\delta)(\delta\delta+kk)}\\[5pt]
&=\operatorname{Arc\,tg}\frac{\delta k}{\alpha\surd(\alpha\alpha+\delta\delta+kk)}+\operatorname{Arc\,tg}\frac{\alpha k}{\delta\surd(\alpha\alpha+\delta\delta+kk)}
\end{aligned}
\]
\clearpage\SourceLeaf{190}\HistoricalHead{185}{R}{INTERACTIONS BETWEEN GALVANIC CURRENTS AND MAGNETISM.}
\[
\begin{aligned}
&=\operatorname{Arc\,tg}\frac{k\surd(\alpha\alpha+\delta\delta+kk)}{\alpha\delta}\\[5pt]
&=\operatorname{Arc\,cos}\frac{\alpha\delta}{\surd(kk+\alpha\alpha)(kk+\delta\delta)}.
\end{aligned}
\]
\noindent Thus within the limits of integration
\[
=\operatorname{Arc\,tg}\frac{k'\surd(\alpha\alpha+\delta\delta+k'k')}{\alpha\delta}-\operatorname{Arc\,tg}\frac{k^0\surd(\alpha\alpha+\delta\delta+k^0k^0)}{\alpha\delta}.
\]
\noindent If by analogy one sets $\alpha\alpha+\delta\delta+k^0k^0=e^0e^0$ etc., then the total force I is
\[
\begin{aligned}
={}&\frac{1}{\lambda}\biggl\{\operatorname{Arc\,tg}\frac{k'e'}{\alpha\delta}+\operatorname{Arc\,tg}\frac{k'f'}{\alpha\beta}+\operatorname{Arc\,tg}\frac{k'g'}{\beta\gamma}+\operatorname{Arc\,tg}\frac{k'h'}{\gamma\delta}\\[5pt]
&\phantom{\frac{1}{\lambda}}-\operatorname{Arc\,tg}\frac{k^0e^0}{\alpha\delta}-\operatorname{Arc\,tg}\frac{k^0f^0}{\alpha\beta}-\operatorname{Arc\,tg}\frac{k^0g^0}{\beta\gamma}-\operatorname{Arc\,tg}\frac{k^0h^0}{\gamma\delta}\biggr\}.
\end{aligned}
\]
\noindent Similarly, one part of force II yields the integral
\[
\int\frac{\delta k\mathbin{.}dk}{(\alpha\alpha+kk)\surd(\alpha\alpha+\delta\delta+kk)}=-\log\left(\frac{\delta+\surd(\alpha\alpha+\delta\delta+kk)}{\surd(\alpha\alpha+kk)}\right)+\text{Const.},
\]
\noindent thus within the limits of integration
\[
\log\frac{\delta+\surd(\alpha\alpha+\delta\delta+k'k')}{\delta+\surd(\alpha\alpha+\delta\delta+k^0k^0)}\left[=\log\frac{\delta+e'}{\delta+e^0}\right].
\]
\noindent The other three parts and the four parts of III give similar expressions. Consequently the total force II is
\[
=\frac{1}{\lambda}\log\left\{\frac{\delta+e'}{\delta+e^0}\mathbin{.}\frac{\beta+f'}{\beta+f^0}\mathbin{.}\frac{\beta+g^0}{\beta+g'}\mathbin{.}\frac{\delta+h^0}{\delta+h'}\right\}.
\]
\noindent And in the same way the total force III
\[
=\frac{1}{\lambda}\log\left\{\frac{\alpha+e^0}{\alpha+e'}\mathbin{.}\frac{\alpha+f'}{\alpha+f^0}\mathbin{.}\frac{\gamma+g'}{\gamma+g^0}\mathbin{.}\frac{\gamma+h^0}{\gamma+h'}\right\}.
\]
\noindent It is superfluous to remark that in these formulas the logarithms are hyperbolic and that the arcs are to be expressed in parts of the radius.
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{185}{R}{INTERACTIONS BETWEEN GALVANIC CURRENTS AND MAGNETISM.}
\begin{center}7.\end{center}
\noindent\hspace*{\parindent}The same formulas will still give sufficient accuracy if, instead of the separate currents in $n$ rectangles, we assume a continuous one that winds helically, as it were, around the prism, so that the first turn lies between the first and second
\HistoricalFoot{XI$_1$.}{24}
\clearpage\SourceLeaf{191}\HistoricalHead{186}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\noindent rectangles, the second between the second and third rectangles, etc. The number of these turns will now be $n-1$, and the integration is to be carried out simply between the extreme values of $k$, whose difference will be $\lambda(n-1)$. To seek greater accuracy in this calculation would be of no use, although it would involve no further difficulty than a lengthier computation.

In this way, then, the force with which a galvanic current traversing a multiplier acts on the magnetic fluid at every point in space can be calculated. We shall illustrate this calculation with a few examples.
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{186}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\begin{center}8.\end{center}
\noindent\hspace*{\parindent}The multiplier that surrounds the large needle in the magnetic observatory consists of two identical halves. Each half contains 135 turns, which surround a rectangular wooden frame in three layers separated from one another by silk ribbon. Each layer therefore contains 45 turns, which run helically between two bounding rectangles that are 67 millimeters apart. Hence $k'-k^0=67^{\mathrm{mm}}$ and $\lambda=1^{\mathrm{mm}}{,}4889$. It is sufficient to carry out the calculation for the middle layer, for which the length of the rectangle $=1341^{\mathrm{mm}}$, and the width, or rather the height, since the rectangles stand vertically, $=206^{\mathrm{mm}}$. The two frames stand symmetrically with respect to the magnetic meridian, close together on the north side, while on the south side they stand somewhat apart to leave the mirrors at the south pole of the needle unobstructed; each frame makes an angle of $2^0\,9'\,19''=\theta$ with the magnetic meridian. The length of the needle is $1222^{\mathrm{mm}}{,}4$; the\ center and the axes of the eastern and western frames meet at the center of the needle; the distance of this center from the nearest rectangle on each side is $32^{\mathrm{mm}}{,}5$.

For this center, therefore, with respect to the middle layer of each half of the multiplier, one has in millimeters
\[
\alpha=\gamma=670{,}5;\quad\beta=\delta=103;\quad k^0=32{,}5;\quad k'=99{,}5.
\]
\clearpage\SourceLeaf{192}\HistoricalHead{187}{R}{INTERACTIONS BETWEEN GALVANIC CURRENTS AND MAGNETISM.}
\noindent The total force normal to the multiplier, i.e., to the plane of the bounding rectangles, is
\[
=\frac{4}{\lambda}\left(\operatorname{Arc\,tg}\frac{k'e'}{\alpha\beta}-\operatorname{Arc\,tg}\frac{k^0e^0}{\alpha\beta}\right),
\]
\noindent while those parallel to the sides of the rectangles vanish. That formula gives $\frac{4}{\lambda}(44^0\,38'\,55''-17^0\,43'\,25'')$, or for all three layers $\frac{12}{\lambda}(26^0\,55'\,30'')$, or, if one expresses the arc in parts of the radius and substitutes the value of $\lambda$, $3{,}8731$. This value holds for each half of the multiplier; but for one half the force is directed toward the frame, for the other away from it, and indeed, if the positive current passes through the wire of the multiplier from south to north at the top, both directions (with respect to the positive magnetic fluid) will be from east to west, but for the western half with a southward deviation of $2^0\,9'\,19''=\theta$, for the eastern half with an equally large northward deviation (all, of course, with respect to the \textls[120]{magnetic} meridian). The total force therefore acts due west, and its value is found by multiplying the above number by $2\cos\theta$, $=7{,}5697$.

For the point at the northern end of the needle on the magnetic axis passing through the center of the needle, we have
\[
\alpha=59{,}75;\quad\gamma=1281{,}25;\quad\beta=\delta=103;\quad k^0=9{,}5;\quad k'=76{,}5,
\]
\noindent and the action of the middle layer of each half of the multiplier gives rise to two forces, one perpendicular to the frame, the other parallel to its horizontal sides. The first force
\[
\begin{aligned}
&=\frac{2}{\lambda}\left(\operatorname{Arc\,tg}\frac{k'e'}{\alpha\beta}+\operatorname{Arc\,tg}\frac{k'g'}{\beta\gamma}-\operatorname{Arc\,tg}\frac{k^0e^0}{\alpha\beta}-\operatorname{Arc\,tg}\frac{k^0g^0}{\beta\gamma}\right)\\[5pt]
&=\frac{2}{\lambda}(60^0\,23'\,8''+36^0\,44'\,20''-10^0\,26'\,51''-5^0\,17'\,12'')=\frac{2}{\lambda}\mathbin{.}81^0\,23'\,25''.
\end{aligned}
\]
\noindent What was noted before for the center holds for the direction of this force as well, so that from all three layers of both halves of the multiplier there results a force acting due west $=\frac{12\mathbin{.}81^0\,23'\,25''}{\lambda}\cos\theta$, hence, after the arc is expressed in parts of the radius, $=11{,}4408$. For the middle layer of each half of the multiplier, the magnitude of the second force is [by]
\[
\frac{2}{\lambda}\log\frac{\beta+e'}{\beta+e^0}\mathbin{.}\frac{\beta+g^0}{\beta+g'}
\]
\HistoricalFoot{}{24\textsuperscript{*}}
\clearpage\SourceLeaf{193}\HistoricalHead{188}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\noindent expressed. The above numbers give the Briggsian logarithms of
\[
\begin{array}{lr}
\beta+e^0&2{,}34724\\
\beta+e'&2{,}38834\\
\beta+g^0&3{,}14252\\
\beta+g'&3{,}14322.
\end{array}
\]
\noindent Hence the value of the formula $=\frac{2}{\lambda}\mathbin{.}0{,}04040\mathbin{.}2{,}3025$, or for all three layers
\[
=\frac{6}{\lambda}\mathbin{.}0{,}04040\mathbin{.}2{,}3025=0{,}3748.
\]
\noindent The direction of this force, however, is (with the direction of the current assumed above) from north to south for the western part of the multiplier, from south to north for the eastern part, in both cases with a westward deviation $=\theta$. One sees readily from this that if one resolves each of these forces into two others, one parallel to the magnetic meridian, the other perpendicular to it, the former cancel one another, so that the total effect is directed due west; its magnitude is found by multiplying the preceding value by $2\sin\theta$, and is thus $=0{,}0282$.

The total effect of the multiplier at the northernmost point on the centerline of the needle thus consists in a westward force $=11{,}4690$.

We have also carried out a similar calculation for 19 other points on the same line, as far as the southern endpoint. Here is an overview of the results, with the northern endpoint denoted by 0, the southern endpoint by 20, and the intermediate points spaced $61^{\mathrm{mm}}{,}12$ apart.
\begin{center}
\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{|r|r||r|r||r|r|}\hline
0 & 11,4690 & 7 & 8,0232 & 14 & 7,0562\\
1 & 9,9611 & 8 & 7,8652 & 15 & 6,9561\\
2 & 9,2551 & 9 & 7,7143 & 16 & 6,8793\\
3 & 8,8605 & 10 & 7,5695 & 17 & 6,8388\\
4 & 8,5906 & 11 & 7,4305 & 18 & 6,8507\\
5 & 8,3763 & 12 & 7,2974 & 19 & 6,8771\\
6 & 8,1917 & 13 & 7,1723 & 20 & 6,3527\\\hline
\end{tabular}
\end{center}
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{188}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\begin{center}9.\end{center}
\noindent\hspace*{\parindent}The calculations of the preceding article are for the most part to be regarded merely as examples to illustrate the method. They show that the
\clearpage\SourceLeaf{194}\HistoricalHead{189}{R}{INTERACTIONS BETWEEN GALVANIC CURRENTS AND MAGNETISM.}
\noindent multiplier acts quite unevenly on the individual points within it, and it is clear from this that an exact calculation of the total force acting on the needle would presuppose knowledge of the distribution of magnetism in the needle. If $dm$ is an element of this magnetism, $x$ its distance from a vertical plane drawn through the point of suspension of the needle perpendicular to its magnetic axis (which we regard as positive on the north side); $v$ the force of the multiplier at that point in the direction from east to west perpendicular to the magnetic meridian, as calculated in the examples of the preceding art[icle]; $g$ the intensity of the galvanic current that passes through the multiplier, then
\[
g\int vxdm
\]
\noindent will be the torque about a vertical line passing through the point of suspension. If $v$ were constant throughout the space occupied by the needle, that integral would be $gv\int xdm$, where evidently $\int xdm$ expresses the magnetic moment of the needle, which we shall denote by $M$. If we set the horizontal component of the terrestrial magnetic force $=T$, the resultant of this force and the electromagnetic force of the current in the multiplier will be $=\surd(TT+ggvv)$, and $\frac{gv}{T}$ will be the tangent of its inclination to the magnetic meridian, and the needle will be in equilibrium in this direction, provided that $v$ has the same value also within the space that the needle occupies in this position. All these assumptions remain valid to a sufficient degree of accuracy when there is a very small needle at the center of the multiplier. But this is no longer the case for the needle in question here. If for this needle one sets
\[
\frac{\int vxdm}{\int xdm}\quad\text{or}\quad\frac{\int vxdm}{M}=v^0,
\]
\noindent then $v^0$ may be regarded as a kind of mean value of $v$ that depends on the distribution of magnetism in the needle and cannot be calculated in advance without complete knowledge of that distribution: further below, however, we shall develop a method by which, from a combination of experiments, it has been found for our needle to be $=8{,}7196$.

The torque due to the force of the galvanic current tending to turn the needle about the vertical axis of suspension, which, when the needle is in the
\clearpage\SourceLeaf{195}\HistoricalHead{190}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\noindent magnetic meridian, is $=gv^0M$, will now, of course, have a different value when the needle is in a different position; determining this value becomes a purely mathematical problem as soon as the distribution of magnetism in the needle is known. In the absence of this knowledge, however, we can at least see that for a moderate inclination of the magnetic axis of the needle to the meridian $=\varphi$, that value can be expressed by a series of the form
\[
gM(v^0+v'\varphi\varphi+v''\varphi^4+\text{etc.}),
\]
\noindent if one assumes, as is no doubt permissible, that the magnetism in the needle is distributed symmetrically with respect to its width. The torque on the needle due to terrestrial magnetism, on the other hand, with $\varphi$ reckoned from right to left, will have
\[
=-MT\sin\varphi=-MT(\varphi-\tfrac16\varphi^3+\text{etc.})
\]
\noindent as its value. For the equilibrium position we therefore have
\[
0=gv^0-T\varphi+gv'\varphi\varphi-\tfrac16T\varphi^3+\text{etc.}
\]
\noindent The value of $\varphi$ for the needle at rest will accordingly have the series
\[
\varphi=\frac{gv^0}{T}-\frac{g^3v^0v^0v'}{T^3}\quad\text{etc.}
\]
\noindent as its expression, though, insofar as one is concerned only with electromagnetic forces that can produce no more than a moderate deviation, one may restrict oneself to the first term, or take
\[
\varphi=\frac{gv^0}{T},
\]
\noindent or, with equal accuracy,
\[
\operatorname{tang}\varphi=\frac{gv^0}{T}
\]
\noindent to hold. Moreover, if one thought it worth the trouble, there would be no lack of means of determining the following coefficients as well, at least approximately, by combining observations of the kind in which one allows the needle to execute larger and smaller oscillations under the influence of the galvanic current and compares the mean of the excursions. The experiments [show], however, that within the measuring capacity of our instruments, which are limited to
\clearpage\SourceLeaf{196}\HistoricalHead{191}{R}{INTERACTIONS BETWEEN GALVANIC CURRENTS AND MAGNETISM.}
\noindent values of the angle $\varphi$ of a few straight lines, one may properly set the following terms aside.
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{191}{R}{INTERACTIONS BETWEEN GALVANIC CURRENTS AND MAGNETISM.}
\begin{center}10.\end{center}
\noindent\hspace*{\parindent}It is evident from this that the multiplier, as soon as one knows the value of $v^0$ corresponding to it with respect to the needle it contains, becomes a \textls[120]{galvanometer} in the proper sense, and that for the intensity of the current passing through it the absolute measure
\[
g=\frac{T\operatorname{tang}\varphi}{v^0}
\]
\noindent is thereby obtained. One should recall here that $\frac{1}{v^0}$ is homogeneous with a line, e.g., for the multiplier mentioned above
\[
\frac{1}{v^0}=\frac{1\text{ millimeter}}{8{,}7196}=0^{\mathrm{mm}}\,1147.
\]
\noindent This is in agreement with the remark in Art. 3, III [above S. 180], according to which $g$ must be homogeneous with $RT$.

A pair of experiments with a hydrogalvanically excited current may give an idea of the strength of such a current.

I. A pair of square plates of copper and zinc, 5 inches on a side, separated by a cloth disk soaked in well water, gave a current for which $\varphi=3^0\,27'\,3''$. From this one obtains
\[
g=0{,}006915\,T,
\]
\noindent or, if we set $T=1{,}78$,
\[
g=0{,}012309.
\]
\noindent In this case the conducting wire consisted only of the multiplier wire and the short, thick lead wires; this conducting wire is equivalent to a copper wire $6070{,}8$ meters long and $1^{\mathrm{mm}}$ thick.

II. When the same current passed at the same time through the entire chain of wires between the astronomical observatory, the magnetic observatory, and the physics cabinet, and also through the multipliers at the latter two places, the entire conducting wire being equivalent to a copper wire $20216$ meters long and $1^{\mathrm{mm}}$ thick, one had $\varphi=1^0\,32'\,45''$, hence
\[
g=0{,}003095\,T=0{,}005509.
\]
\clearpage\SourceLeaf{197}\HistoricalHead{192}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\noindent On the basis of what will be developed further below, one concludes from this that the resistance in passing from the zinc through the liquid to the copper was as great as that in a length of copper wire of $5389{,}2$ meters with a thickness of $1^{\mathrm{mm}}$, and that with a short conducting wire of inappreciable resistance a current strength
\[
=0{,}014705\,T=0{,}026175
\]
\noindent would have been obtained.

The value $T=1{,}78$ is based in the manner developed [in] the \textit{Intensitas etc.}\ on the millimeter as the unit of length, the second of mean time as the unit of time, and the milligram as the unit of mass. If one wishes to leave the three units unspecified and, expressing the foregoing units in them, sets respectively
\[
\begin{array}{lr}
\text{the millimeter}&=r\\
\text{the second}&=t\\
\text{the milligram}&=p,
\end{array}
\]
\noindent then in general
\[
T=1{,}78\surd\frac{p}{rtt},
\]
\noindent and likewise
\[
v^0=\frac{8{,}7198}{r}.
\]

III. An experiment with plates of the same size and the same conducting wire as in II, but using cloth disks with acidified water, gave
\[
\varphi=1^0\,47'\,40'';\quad g=0{,}003593\,rT=0{,}0063951\surd\frac{pr}{tt}.
\]

IV. Two identical pairs of plates combined into a pile, under circumstances similar to those in III, gave
\[
\varphi=3^0\,22'\,59'';\quad g=0{,}0067795\,rT=0{,}0120675\surd\frac{pr}{tt}.
\]
\noindent From the combination of these two observations one obtains
\begin{flushleft}
the transition resistance\hfill $=1287{,}8$ meters,\\[4pt]
the current strength with a short conducting wire\\[2pt]
\hfill $=0{,}059993\,rT=0{,}106788\surd\dfrac{pr}{tt}.$
\end{flushleft}
\clearpage\SourceLeaf{198}\HistoricalHead{193}{R}{INTERACTIONS BETWEEN GALVANIC CURRENTS AND MAGNETISM.}
\noindent\hspace*{\parindent}V. With the conductor and the rubbing pad of an electrostatic machine inserted into the circuit, the machine was turned continuously, 1 revolution in 1 second. The effect in this case was $\varphi=1'\,57''\,6$; and the passage of electricity was equivalent to a current for which
\[
g=0{,}0005701\,rT=0{,}001015\surd\frac{pr}{tt}.
\]
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{193}{R}{INTERACTIONS BETWEEN GALVANIC CURRENTS AND MAGNETISM.}
\begin{center}
\textbf{Second Section.}\\[8pt]
\textls[100]{General expressions for the force with which an arbitrarily}\\
\textls[100]{shaped conductor of a galvanic current acts on a magnetic}\\
\textls[100]{element at every point in space.}\\[10pt]
11.
\end{center}
\noindent\hspace*{\parindent}We denote the length of the current conductor, reckoned in the direction of the positive current from an arbitrary starting point in it to an unspecified point $Q$ in it, by $s$; the coordinates of $Q$ with respect to any three axes intersecting at right angles by $x,y,z$; the motive force that the current element $QQ'=ds$ exerts at a point $P$ in space, with coordinates $a,b,c$, by $\omega$, setting the intensity of the current and the magnetic element acted upon $=1$; the three component forces parallel to the coordinate axes, into which $\omega$ is resolved, by $\xi,\eta,\zeta$, so that $\frac{\xi}{\omega},\frac{\eta}{\omega},\frac{\zeta}{\omega}$ are the cosines of the angles formed by the direction of the force $\omega$ with the coordinate axes; finally $PQ$ by $r$, and let $PS$ indicate the direction of the force.

The developments required here will be easiest to survey if we denote all the directions occurring here by points on an arbitrary spherical surface (cf. \textit{Disquiss. genn. circa superficies curvas}, art. 1). Thus (1), (2), (3) denote the directions of the three coordinate axes; (4) the direction of the straight line from $P$ to $Q$; (5) the direction of the element $QQ'$; (6) the direction of the force $\omega$ with which the positive magnetic fluid 1 at $P$ is acted upon by the current element $QQ'$.
\HistoricalFoot{XI\textsubscript{1}.}{25}
\clearpage\SourceLeaf{199}\HistoricalHead{194}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\noindent\hspace*{\parindent}From what has been said above, it follows that $\omega=\frac{\sin(4)(5)}{rr}ds$, and further that (6) is a pole of the great circle through (4) and (5), namely the one that lies to the left of this circular arc when it is traversed in the sense from (4) to (5), the interior of the sphere being regarded as below. We take the three axes of the coordinates $x,y,z$ to lie in the same order as three directions forward, to the right, and upward, on which assumption (1), (2), (3) will thus be those poles of the great-circle arcs (3)(2), (1)(3), (2)(1) which lie with respect to them just as (6) does with respect to (4)(5).

From the general theorem V (\textit{Disqu. Gen.} art. 2) it now follows that
\[
\begin{aligned}
&\cos(3)(4)\mathbin{.}\cos(2)(5)-\cos(2)(4)\mathbin{.}\cos(3)(5)\\
&\qquad=\sin(3)(2)\mathbin{.}\sin(4)(5)\mathbin{.}\cos(1)(6),
\end{aligned}
\]
\noindent or, since $\sin(3)(2)=1$,
\[
\cos(3)(4)\mathbin{.}\cos(2)(5)-\cos(2)(4)\mathbin{.}\cos(3)(5)=\frac{rr\omega}{ds}\mathbin{.}\cos(1)(6),
\]
\noindent or, since
\[
\begin{array}{ll}
\cos(3)(4)=\dfrac{z-c}{r},&\cos(2)(5)=\dfrac{dy}{ds}\\[5pt]
\cos(2)(4)=\dfrac{y-b}{r},&\cos(4)(5)=\dfrac{dz}{ds}
\end{array}
\]
\noindent [it follows further:]
\[
\omega\mathbin{.}\cos(1)(6)=\xi,
\]
\[
\begin{array}{@{}l@{\hspace{6em}}l}
\mathrm{I.}&\xi=\dfrac{(z-c)dy-(y-b)dz}{r^3}
\end{array}
\]
\noindent and likewise one obtains
\[
\begin{array}{@{}l@{\hspace{6em}}l}
\mathrm{II.}&\eta=\dfrac{(x-a)dz-(z-c)dx}{r^3}\\[8pt]
\mathrm{III.}&\zeta=\dfrac{(y-b)dx-(x-a)dy}{r^3}.
\end{array}
\]
\noindent One would obtain the same expressions for $\xi,\eta,\zeta$ with opposite signs if one had chosen the opposite order for the three coordinate axes.
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\ifOmitOtherRights\par\noindent\OtherRightsOmittedText{Clemens Schaefer}\par\else\input{parts/absolute_maasse_historical_remark_200.tex}\fi
\clearpage\begingroup\NoSourceHead\pdfbookmark[0]{CHRONOLOGY. SUPPLEMENTS TO VOLUME VI.}{en-div-202-0}\hypertarget{en-div-202-0}{}\zlabel{en-div-202-0}\SourceLeaf{202}
\begin{center}
\vspace*{2.5in}
{\Large CHRONOLOGY.}\\[.45in]
{\large SUPPLEMENTS TO VOLUME VI.}
\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\SourceLeaf{204}
\begin{center}
{\Large PUBLICATIONS.}\\[1.8em]
{[I.]}\\[.8em]
\textbf{AN EASY METHOD FOR FINDING EASTER SUNDAY.}\\[.7em]
\rule{.86\textwidth}{.35pt}\\[.2em]
{\small Astronomisches Jahrbuch für das Jahr 1814, Berlin 1811, S. 273.}\\[.2em]
\rule{.86\textwidth}{.35pt}
\end{center}
\noindent In the Julian calendar always take $m=15$ and $n=6$.
\begin{center}
\begin{tabular}{@{}l r c r l l@{}}
In the Gregori[an] from&1700&to&1799&$m=23$&$n=3$.\\
&1800&&1899&$m=23$&$n=4$.
\end{tabular}%
\end{center}
\noindent Then \textls[120]{Easter Sunday} in both calendars is $22+d+e$ March*).
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) If in the Gregor[ian] calendar the calculation gives Easter on the 26th of April, one always takes the 19th, and if it yields the 25th, the 18th.}\endgroup
\begin{center}For example, for 1812.\end{center}
\[
%
\]
\begin{center}For the Jul[ian] calendar.\end{center}
\[
%
\]
\[
22+28+2\text{ March}=52\text{ March}=21\text{ April, Easter Sunday.}
\]
\clearpage\SourceLeaf{205}\HistoricalHead{200}{L}{CHRONOLOGY.\quad PUBLICATIONS.}
\begin{center}For the Gregor[ian] calendar.\end{center}
\[
%
\]
\[
22+6+1\text{ March}=29\text{ March, Easter Sunday.}
\]
\begin{center}\textbf{REMARK.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}In the statements made in this note, \textsc{Gauss} did not take into account that in the years 1700 to 1899 Easter falls twice on 25 April in the Gregorian calendar, namely in 1734 and 1886. For these two years the calculation gives 25 April, and Easter is indeed to be observed on that day, since the number $11m+11$, divided by 30, yields a remainder greater than 19; only if $11m+11$, divided by 30, gives a remainder less than 19 is Easter, when 25 April follows from the calculation, observed not on that day but on 18 April, as \textsc{Gauss} correctly states in his first publication*).\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) \textsc{Gauss}, \textit{Berechnung des Osterfestes}, Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde, herausgeg. by Baron v. \textsc{Zach} 2, August 1800, S. 121, Werke VI, S. 73 ff., cf. S. 79 under II; the number $m=23$, valid for the years 1700 to 1899, is also not among the eight exceptional values listed loc. cit. S. 79, Z. 8 v. u. \textsc{Gauss}'s statement in his second publication, \textit{Noch etwas über die Bestimmung des Osterfestes}, Braunschweigisches Magazin 1807 September 12, Werke VI, S. 85, Z. 15 v. u., according to which moving the feast of Easter from the 25th to the 18th of April requires that the remainder upon division of the year number by 19 be at least 11, is also entirely correct; this condition evidently does not hold for the years 1734 and 1886.}\endgroup\ In it he even cites 1734 and 1886 as years with the latest possible Easter date (Werke VI, S. 74, penultimate and last lines). That Easter is in certain circumstances to be celebrated on 25 April was, incidentally, also overlooked by Baron v. \textsc{Zach}**) in his first reproduction of \textsc{Gauss}'s Easter formula.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{**) \textit{Tables abrégées et portatives de la lune} by Baron \textsc{de Zach}, Florence 1809. One finds the Easter formula loc. cit. S. 67; on S. XIII \textsc{Gauss} is named as its originator.}\endgroup\ Although he follows \textsc{Gauss}'s first publication in this respect, according to his statements Easter is \textls[120]{always} to be observed on 18 April when the calculation gives 25 April. \textsc{Delambre} too, in his \textit{Abrégé d'Astronomie}, Paris 1813, S. 647, as well as in his \textit{Astronomie théorique et pratique} III, Paris 1814, S. 712, makes the incorrect statement that Easter in the Gregorian calendar can never fall on 25 April. \textsc{Delambre} later***) corrected his erroneous statements.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{***) \textsc{Delambre}, \textit{Formules pour calculer la Lettre Dominicale, le Nombre d'Or, l'Epacte et la fête de Pâques, pour une année Grégorienne ou Julienne quelconque}, Connaissance des tems pour l'an 1817, Paris 1815, S. 307 ff., especially S. 315; cf. also \textsc{Delambre}, \textit{Histoire de l'Astronomie moderne} I, Paris 1821, S. 24.}\endgroup\ Likewise, v. \textsc{Zach} made$\dagger$), in a further reproduction of \textsc{Gauss}'s Easter formula, correct statements about 25 April as an Easter date in the Gregorian calendar.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{$\dagger$) Baron \textsc{de Zach}, \textit{Notes}, Correspondance astronomique I, Genua 1818, S. 568.}\endgroup
\begin{flushright}\textsc{Loewy.}\end{flushright}
\endgroup
\begin{center}\rule{.24\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\SourceLeaf{206}
\begin{center}
{[II.]}\\[.8em]
\textbf{CORRECTION TO THE ARTICLE:}\\[.4em]
\textbf{BERECHNUNG DES OSTERFESTES MON. CORR. 1800 AUG. S. 121[*)].}\\[.7em]
\rule{\textwidth}{.35pt}\\[.2em]
{\small Zeitschrift für Astronomie und verwandte Wissenschaften, ed. by v. \textsc{Lindenau} and \textsc{Bohnenberger},\\
1, 1816 Jan. and Febr., S. 158.}\\[.2em]
\rule{\textwidth}{.35pt}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[*) Werke VI, S. 73.]}\endgroup
\noindent\hspace*{\parindent}The auxiliary quantity $M$ is found one unit too small by the rule given on S. 129 [Werke VI, S. 78] from the year 4200 to 4300, from 4500 to 4600, from 4800 to 4900 etc., and in later centur[ies] the difference between the result of that rule and what the arrangement of the Gregorian calendar requires can become ever greater. I owe this remark to Mr. Dr. \textsc{Tittel} of Erlau, who is at present staying in Göttingen and devotes himself with outstanding zeal to the study of the astronomical sciences.

The reason for this difference lies in the circumstance, not taken into account by me when setting up that rule, that the authors of the Gregorian calendar shift the so-called lunar equation, which up to 3900 incl. is applied every 300 years, from 4200 to 4300, because in their opinion this equation should properly be applied once every $312\frac12$ years. Without entering here into the question whether the intended purpose is achieved by this arrangement, I remark only that my rule can easily be brought into complete agreement with the arrangement of the Gregorian calendar as it is, if only for the number $p$ one takes, not, as is prescribed loc. cit., the quotient on division of the number $k$ by 3, but the quotient on division of the number $13+8k$ by 25.
\HistoricalFoot{XI\textsubscript{1}.}{26}
\clearpage\SourceLeaf{207}\HistoricalHead{202}{L}{CHRONOLOGY.\quad PUBLICATIONS.}
\begin{center}\textbf{REMARKS.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}That \textsc{Gauss}'s original prescription (Monatliche Correspondenz der Erd- und Himmels-Kunde 2, August 1800, S. 128, Werke VI, S. 78) for the determination of the number $p$ loses its validity from the year 4200 on was first publicly established, before \textsc{Gauss}, by \textsc{Français}*), who at the same time determined the number $p$ by the formula $p=Q\left(\dfrac{k-Q\left(\dfrac{k-17}{25}\right)}{3}\right)$, which has unrestricted validity; here $Q\left(\dfrac{a}{b}\right)$ is in general to denote the integral quotient that results on division of the integer $a$ by the integer $b$.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) J. F. \textsc{Français}, \textit{Solution directe des principaux problèmes du calendrier}, Annales de Mathématiques pures et appliquées, 4, 1813, S. 273.}\endgroup\ For computation \textsc{Français}'s formula is somewhat more convenient than \textsc{Gauss}'s stipulation $p=Q\left(\dfrac{8k+13}{25}\right)$, which \textsc{Gauss} also entered by hand in his copy of the Monatliche Correspondenz 2, S. 128 (Cf. Werke VI, S. 79, line 5 from below). Further, before \textsc{Gauss}'s publication, \textsc{Delambre}, in the treatise named above on S. 200, third footnote (cf. especially loc. cit. S. 316), apparently without knowing \textsc{Français}'s article, arrived at the same improvement as the latter. Cf. further \textsc{Delambre}, \textit{Histoire de l'Astronomie moderne}, t. I, Paris 1821, S. 25. L. \textsc{Ciccolini}**) too, according to his own statements, recognized from 1813 on that \textsc{Gauss}'s Easter formula requires a change from the year 4200 on; he therefore determined \textsc{Gauss}'s number $M$ (Werke VI, S. 78), which depends on $p$, in a manner differing from \textsc{Gauss}.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{**) L. \textsc{Ciccolini}, \textit{Formole analitiche pel calcolo della Pasqua e correzione di quelle di Gauss con critiche osservazioni su quanto ha scritto del calendario il Delambre}, Roma 1817, cf. Preface S. VII, as well as S. 76. Supplement to this: \textit{Al signor Francesco Carlini astronomo di Brera}, Biblioteca italiana 13, 1819, S. 350; cf. also the review of \textsc{Ciccolini}'s book preceding it on S. 346, whose author is to be regarded as \textsc{Carlini}.}\endgroup\ Finally P. \textsc{Tittel}, who occasioned the above \textit{Correction}, in his work \textit{Methodus technica, brevis, perfacilis ac perpetua construendi calendarium ecclesiasticum stylo tam novo quam vetere}, Goettingae 1816, § 11, Solutio I, S. 10***) for the so-called lunar equation the value $Q\left(\dfrac{8k+13}{25}\right)$.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{***) This passage is not among those which \textsc{Tittel} designates in the introduction of his work as originating from \textsc{Gauss}; cf. the following section [III.].}\endgroup

As a consequence of the correction that becomes necessary for the number $p$, \textsc{Gauss}'s statements in his article \textit{Noch etwas über die Bestimmung des Osterfestes}, Braunschweigisches Magazin 1807 September 12 (Werke VI, S. 86), about those centuries for which Easter falls on the same date in the Julian and in the Gregorian calendar, are also incorrect. For the correct value $p=Q\left(\dfrac{8k+13}{25}\right)$ it follows that already in the 68th century, i.e. from the year 6700 to 6799, thus far earlier than \textsc{Gauss} finds, Easter would fall on one and the same date in both calendars, if these were to remain in use unchanged for so long. One and the same date would, however, then always be 7 full weeks apart in the two calendars. With the year 6800 this agreement ceases again and occurs anew from 20700 to 20799, where, however, the difference would amount to 22 weeks. In this sense (cf. \textsc{Franz Goldscheider}, \textit{Über die Gausssche Osterformel}, Part II, Wissenschaftliche Beilage zum Jahresbericht des Luisenstädtischen Realgymnasiums zu Berlin, Easter 1899, S. 6 and 7) the content of the penultimate section of the cited work of \textsc{Gauss} is to be corrected.
\begin{flushright}\textsc{Loewy.}\end{flushright}
\endgroup
\begin{center}\rule{.24\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\SourceLeaf{208}
\GaussNewcommand{\ChronMoon}{\mathord{\vcenter{\hbox{\begin{tikzpicture}[x=1ex,y=1ex]
\path[use as bounding box] (0,0) rectangle (.65,1.1);
\path[fill=black] (.6,1.1) .. controls (-.1,1.05) and (-.1,.05) .. (.6,0)
.. controls (.13,.2) and (.13,.9) .. (.6,1.1) -- cycle;
\end{tikzpicture}}}}}
\begin{center}
{[III.]}\\[.8em]
\textbf{[ON THE ECCLESIASTICAL CALENDAR.]}\\[.7em]
\rule{\textwidth}{.35pt}\\[.2em]
{\small P. \textsc{Tittel}, Methodus technica, brevis, perfacilis ac perpetua construendi Calendarium ecclesiasticum stylo\\
tam novo quam vetere, Goettingae 1816, pag. 7, 11, 13.}\\[.2em]
\rule{\textwidth}{.35pt}\\[1em]
\{§ 8.\\[.7em]
\textbf{Problem.}\\[.7em]
\textls[100]{To determine the festival number in Old Style for any given year.}\\[.7em]
\textbf{Solution III.}
\end{center}
\noindent\hspace*{\parindent}When the index of the given year is divided successively by the numbers 19, 4, 7, let there result from the division
\begin{center}
\begin{tabular}{@{}r l l r l l@{}}
1)&of the given index . . .&by&19,&the remainder&$a$\\
2)&of the given index . . .&by&4,&the remainder&$b$\\
3)&of the given index . . .&by&7,&the remainder&$c$\\
4)&of the number $19a+15$ . . .&by&30,&the remainder&$d$\\
5)&of the number $2b+4c+6d+6$ . . .&by&7,&the remainder&$e$.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}The festival number sought will, without any exception, be equal to the sum $d+e+1$.
\begin{center}
§ 12.\\[.7em]
\textbf{Problem.}\\[.7em]
\textls[100]{To calculate the lunisolar equation for any assigned year.}\\[.7em]
\textbf{Solution.}
\end{center}
\noindent\hspace*{\parindent}Let the lunar equation of the assigned year, calculated according to (§ 11.), be subtracted from the solar equation of the same year, determined according to (§ 10.); let the difference be divided by 30,
\HistoricalFoot{}{26\textsuperscript{*}}
\clearpage\SourceLeaf{209}\HistoricalHead{204}{L}{CHRONOLOGY.\quad PUBLICATIONS.}
\noindent and, with the quotient disregarded, let only the remainder be noted; this very remainder will be the lunisolar equation sought. If, then, we denote the solar equation of the assigned year by $\odot$, the lunar equation by $\ChronMoon$, and the lunisolar equation by $\odot\ChronMoon$, we shall have $\odot\ChronMoon={}$ the remainder on dividing the number $(\odot-\ChronMoon)$ by 30.
\begin{center}\textbf{Examples.}\end{center}
\noindent\hspace*{\parindent}1) The lunisolar equation of the year 1815 is 6. For in (§ 10.) we had for this year $\odot=14$, in (§ 11.) $\ChronMoon=8$, and hence $\odot\ChronMoon=6$.

2) The lunisolar equation of the year 1783 was likewise 6. For in (§ 10.) we had for this year $\odot=13$, in (§ 11.) $\ChronMoon=7$, whence $\odot\ChronMoon=6$ follows.

3) The lunisolar equation of the year 28066 will be 28. For in (§ 10.) we obtained for this year $\odot=210$, in (§ 11.) $\ChronMoon=92$, so that $\odot-\ChronMoon=118$, and hence $\odot\ChronMoon=28$.
\begin{center}
§ 14.\\[.7em]
\textbf{Problem.}\\[.7em]
\textls[100]{To determine the festival number of any given year in New Style.}\\[.7em]
\textbf{Solution II.}
\end{center}
\noindent\hspace*{\parindent}A. Let there result from the division:
\begin{center}
\begin{tabular}{@{}r l l r l l@{}}
1)&of the index of the given year&by&19,&the remainder&$a$\\
2)&of the index of the given year&by&4,&the remainder&$b$\\
3)&of the index of the given year&by&7,&the remainder&$c$\\
4)&of the number $19a+17+\odot\ChronMoon$&by&30,&the remainder&$d$\\
5)&of the number $2b+4c+6d+4+\odot$&by&7,&the remainder&$e$.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}B. The festival number sought will be equal to the number $(d+e+1)$, except in two cases:

1) If $d+e+1=36$ is found. Or

2) If $d+e+1=35$ and at the same time $d=28$, $e=6$, and the lunisolar equation takes one of the following values: 4, 7, 12, 15, 18, 23, 26, 29.

For in these two cases the festival number, obtained by the ordinary rule, must be reduced by 7 units, and hence the festival number will be in the first case $36-7=29$; but in the second case $28=35-7$.\}
\clearpage\SourceLeaf{210}\HistoricalHead{205}{R}{REMARKS.}
\begin{center}\textbf{REMARKS.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}The passages from \textsc{Tittel}'s work printed above are identified by the words of the introduction, »I must credit the most elegant solutions---the third in 8. §, the first in 12. §, and the second in 14. §---to that most celebrated man, \textsc{Carolo Friderico Gauss}«, as originating with \textsc{Gauss}.

Since March $21+{}$ festival number gives the date of Easter, Solution III of § 8. agrees completely, for the Julian calendar, with \textsc{Gauss}'s rule in Werke VI, S. 78.

According to \textsc{Tittel} (\textit{Methodus technica} § 11., S. 10), the lunar equation is
\[
\ChronMoon=Q\left(\frac{13+8k}{25}\right)+2
\]
\noindent and (ibid. § 10., S. 9) the solar equation is
\[
\odot=k-Q\left(\frac{k}{4}\right)^{*)},
\]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) Let $k$ denote the century number of the year $A$, so that $k=Q\left(\frac{A}{100}\right)$; $Q$ and $R$ denote the quotient and remainder.}\endgroup
\noindent thus one has (see § 12. above)
\[
\odot\ChronMoon=R\left(\frac{k-Q\left(\dfrac{k}{4}\right)-Q\left(\dfrac{13+8k}{25}\right)-2}{30}\right);
\]
\noindent hence, for the quantity that \textsc{Gauss} (Werke VI, S. 78) denotes by $M$, if one takes, in accordance with the \textit{Berichtigung} (S. 201 above), $p=Q\left(\frac{13+8k}{25}\right)$, one obtains the congruence $M\equiv\odot\ChronMoon+17$ (mod. 30), and further one has $N\equiv\odot+4$ (mod. 7). Consequently, in place of \textsc{Tittel}'s quantity 4) one has the expression $19a+M$, and in place of his quantity 5) the expression $2b+4c+6d+N$. This agrees with the rule given by \textsc{Gauss} for the Gregorian calendar (Werke VI, S. 78), if one bears in mind that Easter is celebrated on the day determined by March $21+{}$ festival number.
\begin{flushright}\textsc{Loewy.}\end{flushright}
\endgroup
\begin{center}\rule{.24\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\SourceLeaf{211}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}
{\Large\textls[180]{POSTHUMOUS PAPERS.}}\\[1.5em]
{[I.]}\\[.8em]
\textbf{[TO FIND THE DAY OF THE WEEK FOR 1 JANUARY OF A GIVEN YEAR.\\
GOLDEN NUMBER. EPACT. PASCHAL LIMIT.]}\\[.8em]
\rule{\textwidth}{.35pt}\\[.2em]
{\small [Handwritten entry in: Sammlung astronomischer Tafeln, unter Aufsicht der Kgl. Preußischen Akademie der Wissenschaften, Volume I, Berlin 1776. — Acquired in 1798 by \textsc{Gauss}.]}\\[.2em]
\rule{\textwidth}{.35pt}
\end{center}
\noindent\hspace*{\parindent}If one denotes the least positive remainder of a quantity $A$ modulo $m$ by $R:A$ (mod. $m$), then all the rules of the Gregori[an] calendar can be expressed in the following convenient way:
\begin{center}1.\end{center}
\noindent\hspace*{\parindent}If one counts the days from the 1\textsuperscript{st} of January 1701 onward, i.e. denotes that day by 1, the 2\textsuperscript{nd} by 2, the 31\textsuperscript{st} of Dec. 1700 by 0, the 30\textsuperscript{th} by $-1$, etc., then the 1\textsuperscript{st} of January in any year $A$ is
\[
\begin{aligned}
={}&1+(A-1701)365+\frac14\bigl((A-1701)-R:(A-1701)\ \mathrm{mod.}\,4\bigr)\\
&-\frac1{100}\bigl((A-1701)-R:(A-1701)\ \mathrm{mod.}\,100\bigr)\\
&+\frac1{400}\bigl((A-1601)-R:(A-1601)\ \mathrm{mod.}\,400\bigr).
\end{aligned}
\]
\begin{center}2.\end{center}
\noindent\hspace*{\parindent}If the days of the week Sunday, Monday, etc. are denoted by 0, 1, etc., then the 1\textsuperscript{st} of January in any year, as a day of the week, is
\clearpage\SourceLeaf{212}\HistoricalHead{207}{R}{DAY OF THE WEEK FOR 1 JANUARY. GOLDEN NUMBER. EPACT. PASCHAL LIMIT.}
\[
\left.\begin{aligned}
\equiv{}&6+A+(2A+5R:(A-1)\ \mathrm{mod.}\,4)\\
&+(3A+4R:(A-1)\ \mathrm{mod.}\,100)\\
&+(A+2+6R:(A-1)\ \mathrm{mod.}\,400)
\end{aligned}\right\}\ \mathrm{mod.}\,7.
\]
\noindent Thus from 1601 to 2000
\[
\equiv6+6A+5R:(A-1)\ \mathrm{mod.}\,4+4R:(A-1)\ \mathrm{mod.}\,100.
\]
\noindent In general
\[
\begin{aligned}
\equiv{}&1+5R:(A-1)\ \mathrm{mod.}\,4+4R:(A-1)\ \mathrm{mod.}\,100\\
&+6R:(A-1)\ \mathrm{mod.}\,400.
\end{aligned}
\]
\begin{center}3.\end{center}
\noindent\hspace*{\parindent}Golden number $=1+R:A$ (mod. 19).\par
\noindent\hspace*{\parindent}Epact from 1700 to $1900\equiv11(R:A\ \mathrm{mod.}\,19)\ \mathrm{mod.}\,30$.\par
\noindent\hspace*{\parindent}Paschal limit
\[
\begin{aligned}
&18\ \text{April}-R:(5+11R:A\ \mathrm{mod.}\,19)\ \mathrm{mod.}\,30\\
={}&21\ \text{March}+R:(23+19\text{[*)]}R:A\ \mathrm{mod.}\,19)\ \mathrm{mod.}\,30.
\end{aligned}
\]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[*) The manuscript erroneously has 11 here instead of 19.]}\endgroup
\begin{center}\textbf{REMARKS ON 1 AND 2.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}If one chooses 31 December 1700 as the starting date and, as \textsc{Gauss} requires, counts it as 0, the following 1 January 1701 as 1, etc., then by 1 January of the year $A$ ($A\geqq1701$), counting that day as well, the number of days elapsed on the basis of the 365 regular days in a year is $1+(A-1701)\mathbin{.}365$. To this, if every fourth year were a leap year, would be added the following number of leap days:
\[
Q\left(\frac{A-1701}{4}\right)^{**)}.
\]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{**) If $a$ and $b$ are any integers ($b>0$), then $R\left(\frac ab\right)$ is to denote the least nonnegative remainder on division of $a$ by $b$, and $Q\left(\frac ab\right)$ the corresponding quotient. (For $R\left(\frac ab\right)$ \textsc{Gauss} writes $R:a$ (mod. $b$); the definition given above on S. 206, in the first line of text, by \textsc{Gauss} for the symbol $R:a$ (mod. $b$) must therefore be supplemented by the stipulation that it is to be assigned the value zero when $a$ is divisible by $b$.) For example, for $A=1696$ one has:
\[
\begin{gathered}
Q\left(\frac{1696-1701}{4}\right)=-2,\quad R\left(-\frac54\right)=3,\\
Q\left(\frac{1696-1701}{100}\right)=-1,\quad R\left(-\frac5{100}\right)=95.
\end{gathered}
\]
With this convention (cf. Article 1 above, S. 206), for $A<1701$ the negative number
\[
\begin{aligned}
&1+(A-1701)\mathbin{.}365+Q\left(\frac{A-1701}{4}\right)\\
&\qquad-Q\left(\frac{A-1701}{100}\right)+Q\left(\frac{A-1601}{400}\right)
\end{aligned}
\]
indicates how many days 1 January of the year $A$ falls before 31 December 1700. Hence the day of the week for 1 January of a year $A<1701$ is also determined by our formula (2) (see above in the text), so that the rule given by \textsc{Gauss} in Article 2 holds generally from the introduction of the Gregorian calendar onward, even for $A<1701$.}\endgroup
\clearpage\SourceLeaf{213}\HistoricalHead{208}{L}{CHRONOLOGY. POSTHUMOUS PAPERS.}
\noindent Now the century years not divisible by 400 are not leap years; consequently, to the expression
\[
1+(A-1701)\mathbin{.}365+Q\left(\frac{A-1701}{4}\right)
\]
\noindent the further number
\[
-Q\left(\frac{A-1701}{100}\right)+Q\left(\frac{A-1601}{400}\right)
\]
\noindent must be added; for the quantity to be subtracted gives the number of leap days that would be omitted if \textls[120]{no} century year were a leap year, and the quantity to be added determines the number of leap days that are added, since the century years divisible by 400 are leap years.

If $\lambda$ and $a$ denote positive integers, then one has
\[
A-a=\lambda Q\left(\frac{A-a}{\lambda}\right)+R\left(\frac{A-a}{\lambda}\right)
\]
\noindent or
\begin{equation}
Q\left(\frac{A-a}{\lambda}\right)=\frac1\lambda\left\{A-a-R\left(\frac{A-a}{\lambda}\right)\right\}.\tag*{(1)}
\end{equation}
\noindent If one applies equation (1) in turn, first for $a=1701$ and $\lambda=4$, second for $a=1701$ and $\lambda=100$, and third for $a=1601$ and $\lambda=400$, one obtains
\[
\begin{aligned}
&1+(A-1701)\mathbin{.}365+Q\left(\frac{A-1701}{4}\right)-Q\left(\frac{A-1701}{100}\right)+Q\left(\frac{A-1601}{400}\right)\\
&\quad=1+(A-1701)\mathbin{.}365+\frac14\left[(A-1701)-R\left(\frac{A-1701}{4}\right)\right]\\
&\qquad\qquad-\frac1{100}\left[(A-1701)-R\left(\frac{A-1701}{100}\right)\right]\\
&\qquad\qquad+\frac1{400}\left[(A-1601)-R\left(\frac{A-1601}{400}\right)\right],
\end{aligned}
\]
\noindent as \textsc{Gauss} states in Article 1.

1 January 1701 was a Saturday; if one follows \textsc{Gauss} in numbering the days of the week in the order Sunday, Monday, etc., as 0, 1, etc., then Saturday receives the number 6. The number corresponding to the day of the week for 1 January of the year $A$ is therefore congruent to
\begin{equation}
\begin{aligned}
&6+(A-1701)\mathbin{.}365+Q\left(\frac{A-1701}{4}\right)-Q\left(\frac{A-1701}{100}\right)+Q\left(\frac{A-1601}{400}\right)\\
&\quad\equiv6+A+\left[Q\left(\frac{A-1}{4}\right)-425\right]-\left[Q\left(\frac{A-1}{100}\right)-17\right]\\
&\qquad\qquad+\left[Q\left(\frac{A-1}{400}\right)-4\right]\quad(\mathrm{mod.}\,7).
\end{aligned}\tag*{(2)}
\end{equation}
\noindent If one multiplies the identity
\[
A-1=4Q\left(\frac{A-1}{4}\right)+R\left(\frac{A-1}{4}\right)
\]
\noindent by 2, one obtains
\[
2A-2=8Q\left(\frac{A-1}{4}\right)+2R\left(\frac{A-1}{4}\right)
\]
\noindent and consequently
\begin{equation}
Q\left(\frac{A-1}{4}\right)\equiv2A-2-2R\left(\frac{A-1}{4}\right)\quad(\mathrm{mod.}\,7).\tag*{(3)}
\end{equation}
\clearpage\SourceLeaf{214}\HistoricalHead{209}{R}{REMARKS.}
\noindent If one multiplies the identity
\[
A-1=100Q\left(\frac{A-1}{100}\right)+R\left(\frac{A-1}{100}\right)
\]
\noindent by 3, one obtains
\[
3A-3=300Q\left(\frac{A-1}{100}\right)+3R\left(\frac{A-1}{100}\right)
\]
\noindent and consequently
\[
3A-3\equiv6Q\left(\frac{A-1}{100}\right)+3R\left(\frac{A-1}{100}\right)\quad(\mathrm{mod.}\,7)
\]
\noindent or
\begin{equation}
-Q\left(\frac{A-1}{100}\right)\equiv3A-3+4R\left(\frac{A-1}{100}\right)\quad(\mathrm{mod.}\,7).\tag*{(4)}
\end{equation}
\noindent Furthermore, one has
\[
A-1=400Q\left(\frac{A-1}{400}\right)+R\left(\frac{A-1}{400}\right)
\]
\noindent and consequently
\begin{equation}
Q\left(\frac{A-1}{400}\right)\equiv A-1+6R\left(\frac{A-1}{400}\right)\quad(\mathrm{mod.}\,7).\tag*{(5)}
\end{equation}
\noindent If one substitutes the values of $Q\left(\frac{A-1}{4}\right)$, $-Q\left(\frac{A-1}{100}\right)$ and $Q\left(\frac{A-1}{400}\right)$ from (3), (4), and (5) into (2), then (2) becomes
\[
\begin{aligned}
&6+A+\left[2A-2-2R\left(\frac{A-1}{4}\right)-425\right]\\
&\qquad+\left[3A-3+4R\left(\frac{A-1}{100}\right)+17\right]+\left[A-1+6R\left(\frac{A-1}{400}\right)-4\right]\\
&\quad\equiv6+A+\left[2A+5R\left(\frac{A-1}{4}\right)\right]+\left[3A+4R\left(\frac{A-1}{100}\right)\right]\\
&\qquad\qquad+\left[A+2+6R\left(\frac{A-1}{400}\right)\right]\quad(\mathrm{mod.}\,7)\\
&\quad\equiv1+5R\left(\frac{A-1}{4}\right)+4R\left(\frac{A-1}{100}\right)+6R\left(\frac{A-1}{400}\right)\quad(\mathrm{mod.}\,7).
\end{aligned}
\]

This is \textsc{Gauss}'s result. His statements about the years from 1601 to 2000 follow from the fact that in this period the century years are not leap years and that consequently in formula (2) the term $Q\left(\frac{A-1601}{400}\right)$, and hence in the penultimate formula the term $A+2+6R\left(\frac{A-1}{400}\right)$, can be omitted.
\begin{center}\textbf{REMARKS ON 3.}\end{center}
\noindent\hspace*{\parindent}The golden number, the ordinal number of the year $A$ in the 19-year lunar cycle, is, as \textsc{Gauss} states, $1+R\left(\frac A{19}\right)$ (cf. also Werke VI, S. 75).

The Gregorian epact for the year $A$ has the value
\[
E=R\left(\frac{53+11R\left(\dfrac A{19}\right)-M}{30}\right),
\]
\clearpage\HistoricalFoot{XI\textsubscript{1}.}{27}
\noindent where
\[
M=R\left(\frac{15+k-Q\left(\dfrac{8k+13}{25}\right)-Q\left(\dfrac k4\right)}{30}\right),\quad k=Q\left(\frac A{100}\right)
\]
\noindent is to be taken. The Gregorian Easter limit (i.e., the paschal full moon) falls on
\[
\text{March }21+R\left(\frac{M+19R\left(\dfrac A{19}\right)}{30}\right);
\]
\clearpage\SourceLeaf{215}\HistoricalHead{210}{L}{CHRONOLOGY. POSTHUMOUS PAPERS.}
\noindent if, however, the result is 19 April, one must always take the 18th, and if the result is 18 April and at the same time $R\left(\frac A{19}\right)>10$, 17 April. The first exceptional case
\[
R\left(\frac{M+19R\left(\dfrac A{19}\right)}{30}\right)=29
\]
\noindent is possible only if, for $M$, one of the 19 values given by \textsc{Gauss} in Werke VI, S. 79
\[
0,\ 2,\ 3,\ 5,\ 6,\ 8,\ 10,\ 11,\ 13,\ 14,\ 16,\ 17,\ 19,\ 21,\ 22,\ 24,\ 25,\ 27,\ 29
\]
\noindent is obtained; the second exceptional case
\[
R\left(\frac{M+19R\left(\dfrac A{19}\right)}{30}\right)=28,\quad R\left(\frac A{19}\right)>10
\]
\noindent can occur only if, for $M$, one of the 8 values given by \textsc{Gauss} in the same place
\[
2,\ 5,\ 10,\ 13,\ 16,\ 21,\ 24,\ 29
\]
\noindent is obtained. If one therefore sets
\[
R\left(\frac{M+19R\left(\dfrac A{19}\right)}{30}\right)=d,\quad R\left(\frac A{19}\right)=a,
\]
\noindent then the Gregorian Easter limit is determined \textls[120]{without exception} by the formula
\[
\text{March }21+d-Q\left(\frac{d+Q\left(\dfrac a{11}\right)}{29}\right).
\]

For the years 1700 to 1899, $M$ has the value 23; for this period, therefore, in agreement with \textsc{Gauss}'s statement (above, S. 207, Article 3), one obtains
\[
E=R\left(\frac{11R\left(\dfrac A{19}\right)}{30}\right).
\]
\noindent Since the value $M=23$ does not occur in either of the two exceptional cases discussed, the Easter limit for the years 1700 to 1899 is, as \textsc{Gauss} states loc. cit. and also in his first publication, Werke VI, S. 75, what the formula
\[
\text{March }21+R\left(\frac{23+19R\left(\dfrac A{19}\right)}{30}\right)=\text{April }18-R\left(\frac{5+11R\left(\dfrac A{19}\right)}{30}\right)
\]
\noindent determines, without any correction being necessary here.
\begin{flushright}\textsc{Loewy.}\end{flushright}
{\normalsize \begin{center}\rule{.24\textwidth}{.35pt}\end{center}}
\clearpage\endgroup\endgroup

\GaussFitTablestrue
\clearpage\begingroup
\SourceLeaf{216}\NoSourceHead
\begin{center}
[II.]\par\medskip
\large GENERAL RULES FOR CALCULATING EASTER DAY\par
FOR ANY GIVEN YEAR ACCORDING TO BOTH THE\par
GREGORIAN AND JULIAN CALENDARS.
\end{center}
\noindent\rule{\textwidth}{0.4pt}
\begin{center}\small
[Manuscript entry in \textsc{Christian Wolf}, Elementa matheseos universae, volume IV. --- Acquired by \textsc{Gauss} in 1800.]
\end{center}
\noindent\rule{\textwidth}{0.4pt}
\begin{center}
\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{|c|c|c|}\hline
Let the division of & by & yield the remainder (least positive)\\
the year number & $19$ & $a$\\
the year number & $4$ & $b$\\
the year number & $7$ & $c$\\
$19a+M$ & $30$ & $d$\\
$2b+4c+6d+N$ & $7$ & $e$\\\hline
\multicolumn{3}{|c|}{And Easter Day will be $22+d+e$ Mar. or $d+e-9$ Apr.}\\\hline
\end{tabular}
\end{center}
\begin{center}
Ex[ample] for $1715$.
\[
\begin{array}{rc}
a&5\\
b&3\\
c&0\\
19a+M&118\\
d&28\\
2b+4c+6d+N&177\\
e&2
\end{array}
\]
Easter $21$ Apr.
\end{center}
\noindent\hspace*{\parindent}In the Julian calendar one always has $M=15$, $N=6$.
\begin{flushright}$27^{\ast}$\end{flushright}

\clearpage\SourceLeaf{217}\HistoricalHead{212}{L}{CHRONOLOGY.\quad POSTHUMOUS PAPERS.}
In the Gregorian calendar, however, these numbers have constant values for at least a hundred years at a time; specifically, one has
\begin{center}\small
\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{rcc|rcc}
From the introduction of the Gregorian calendar through $1699$ & $M=22$ & $N=2$ & $2300$---$2399$ & $M=26$ & $N=1$\\
$1700$---$1799$ & $23$ & $3$ & $2400$---$2499$ & $25$ & $1$\\
$1800$---$1899$ & $23$ & $4$ & $2500$---$2599$ & $26$ & $2$\\
$1900$---$1999$ & $24$ & $5$ & $2600$---$2699$ & $27$ & $3$\\
$2000$---$2099$ & $24$ & $5$ & $2700$---$2799$ & $27$ & $4$\\
$2100$---$2199$ & $24$ & $6$ & $2800$---$2899$ & $27$ & $4$\\
$2200$---$2299$ & $25$ & $0$ & $2900$---$2999$ & $28$ & $5$
\end{tabular}\par
etc.
\end{center}
\noindent In general, in the Greg[orian] calendar the values of $M$, $N$ for each hundred-year period from $100k$ through $100k+99$ are found in the following way:
\begin{center}
Let $k$ be divided by $\left|\begin{smallmatrix}3\\4\end{smallmatrix}\right|$ and let the resulting quotient, with the remainder discarded, be $\left|\begin{smallmatrix}p\\q\end{smallmatrix}\right|$; then
\end{center}
\[
\begin{aligned}
M&\equiv15+k-p-q\quad(\text{M[od.]}\ 30)\\
N&\equiv4+k-q\quad(\text{M[od.]}\ 7).
\end{aligned}
\]

\textls[120]{There are two exceptions to these rules in the Gregorian calendar.}

1) Whenever the calculation yields $26^{\mathrm{tum}}$ Apr. for Easter Day, $19^{\mathrm{mus}}$ Apr. must be taken in its place. ---

This case cannot occur except in centuries in which $11(M+1)$ divided by $30$ gives a remainder less than $19$, namely when $M\equiv0,\allowbreak 2,\allowbreak 3,\allowbreak 5,\allowbreak 6,\allowbreak 8,\allowbreak 10,\allowbreak 11,\allowbreak 13,\allowbreak 14,\allowbreak 16,\allowbreak 17,\allowbreak 19,\allowbreak 21,\allowbreak 22,\allowbreak 24,\allowbreak 25,\allowbreak 27,\allowbreak 29$.

2) Whenever it turns out that $d=28$, $e=6$, and that, in addition, $11(M+1)$ divided by $30$ yields a remainder less than $8$, Easter is celebrated not on $25^{\mathrm{to}}$ Apr., but on $18^{\mathrm{vo}}$ Apr. For this to occur, one must have $M=2,\allowbreak 5,\allowbreak 10,\allowbreak 13,\allowbreak 16,\allowbreak 21,\allowbreak 24,\allowbreak 29$.

\begin{center}\small REMARKS.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}The present entry appears to have been made by \textsc{Gauss} only after his publication \textit{Berechnung des Osterfestes} in the Monatlichen Correspondenz zur Beförderung der Erd- und Himmels-Kunde 2, August 1800, S. 121, Werke VI, S. 73. In the record presented here it is noted, in the second exceptional case, that for the $8$ values of $M$ in question the expression $11(M+1)$, divided by $30$, gives a remainder that is even less than $8$, not merely, as stated in \textsc{Gauss}'s publication,
\clearpage\SourceLeaf{218}\HistoricalHead{213}{R}{REMARKS.}
\noindent less than $19$ (see Werke VI, S. 79, Z. 12 v. u.); furthermore, the values of $M$ and $N$ are given here through the year $2999$ rather than through $2499$ as there.

In \textsc{Kästner}'s \textit{Anfangsgründen der angewandten Mathematik} (Der mathematischen Anfangsgründe zweyter Theil), Second Division, acquired by \textsc{Gauss} in 1791, \textsc{Gauss} also made an entry on the determination of Easter, which appears to date from before the first publication, as is evident from the still not entirely clear statement about the two exceptional cases in the Gregorian calendar. On the other hand, a different determination of $M$ and $N$ is given there. In his first publication (Werke VI, S. 78), \textsc{Gauss}, as on S. 212 above, gives the following rule for determining $M$ and $N$:
\begin{center}
$\left\{\begin{smallmatrix}M\\N\end{smallmatrix}\right\}$ the remainder one obtains when one divides $\left\{\begin{smallmatrix}15+k-p-q\\4+k-q\end{smallmatrix}\right\}$ by $\left\{\begin{smallmatrix}30\\7\end{smallmatrix}\right\}$,
\end{center}
\noindent with
\[
p=Q\left(\frac{k}{3}\right),\quad q=Q\left(\frac{k}{4}\right)
\]
\noindent to be taken. The aforementioned entry in \textsc{Kästner} reads:
\begin{quote}\normalsize
»In general from $100k$ to $100k+99$
\[
\begin{aligned}
k&\equiv p\quad(\text{Mod.}\ 3)\\
&\equiv q\quad(\text{Mod.}\ 4)\\
&\equiv r\quad(\text{Mod.}\ 7)\\
M&\equiv15+\tfrac{5}{12}k+\tfrac{1}{3}p+\tfrac{1}{4}q\quad(\text{Mod.}\ 30)\\
N&\equiv4+2q+6r\quad(\text{Mod.}\ 7)\text{«.}
\end{aligned}
\]
\end{quote}
\noindent\hspace*{\parindent}If $Q$ and $R$ denote quotient and remainder, respectively, and one uses the identities
\begingroup\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{align}
k&=3Q\left(\frac{k}{3}\right)+R\left(\frac{k}{3}\right),\tag*{(1)}\\
k&=4Q\left(\frac{k}{4}\right)+R\left(\frac{k}{4}\right),\tag*{(2)}\\
k&=7Q\left(\frac{k}{7}\right)+R\left(\frac{k}{7}\right),\tag*{(3)}
\end{align}
\endgroup
\noindent then, first, by (1) and (2) one has
\[
\begin{aligned}
15+k-Q\left(\frac{k}{3}\right)-Q\left(\frac{k}{4}\right)
&=15+k-\frac{k-R\left(\frac{k}{3}\right)}{3}-\frac{k-R\left(\frac{k}{4}\right)}{4}\\
&=15+\frac{5}{12}k+\frac{1}{3}R\left(\frac{k}{3}\right)+\frac{1}{4}R\left(\frac{k}{4}\right);
\end{aligned}
\]
\noindent if one further multiplies (2) by $2$ and (3) by $6$ and adds, one has
\[
8k=8Q\left(\frac{k}{4}\right)+2R\left(\frac{k}{4}\right)+42Q\left(\frac{k}{7}\right)+6R\left(\frac{k}{7}\right)
\]
\noindent or
\[
k\equiv Q\left(\frac{k}{4}\right)+2R\left(\frac{k}{4}\right)+6R\left(\frac{k}{7}\right)\quad(\text{mod.}\ 7).
\]
\noindent Consequently, second, one has
\[
4+k-Q\left(\frac{k}{4}\right)\equiv4+2R\left(\frac{k}{4}\right)+6R\left(\frac{k}{7}\right)\quad(\text{mod.}\ 7).
\]
\clearpage\SourceLeaf{219}\HistoricalHead{214}{L}{CHRONOLOGY.\quad POSTHUMOUS PAPERS.}
\noindent This proves that the two statements by \textsc{Gauss} are equivalent; both are valid only up to the year $4200$ (cf. S. 201 above).

With regard to \textsc{Gauss}'s first publication on Easter (Werke VI, S. 73), it should also be noted that on S. 128--129 of his copy of the Monatlichen Correspondenz zur Beförderung der Erd- und Himmels-Kunde 2, he added manuscript remarks to his article amid the text. Of these, \textsc{Schering}, in reprinting \textsc{Gauss}'s article, included the following in Werke VI, S. 79, Z. 11: »(e.g. 1609, 1989)«. In writing the last number, \textsc{Gauss} made a slip; the year in question is 1981, as one finds correctly stated in Werke VI, S. 85, Z. 15 v. u. The aforementioned entry in \textsc{Kästner}'s \textit{Anfangsgründen} also states correctly, with regard to the exceptional cases:
\begin{center}\normalsize
This happens for the first time in $\begin{array}{r}1954\\1981,\end{array}$ when Easter falls on $\begin{array}{c}18_{\mathrm{ten}}\\19\end{array}$ April.
\end{center}
\noindent\hspace*{\parindent}Furthermore, \textsc{Gauss} entered in his copy of the Monatlichen Correspondenz, under exception II (Werke VI, S. 79, Z. 18):
\begin{center}\normalsize
or if $a>10$.
\end{center}
\noindent This simpler criterion in place of the condition on the remainder of $11M+11$ (cf. above S. 212) is also found in \textsc{Gauss}'s publication \textit{Noch etwas über die Bestimmung des Osterfestes} (Werke VI, S. 85, Z. 12 v. u.). The other entries by \textsc{Gauss} at the place under discussion were included by \textsc{Schering} under the heading »[Manuscript Remark]« in Werke VI, S. 79, bottom; for the determination of $p$ given there, cf. the \textit{Correction}, above S. 201, and for the counts relating to the intervals between Easter and Michaelmas, \textsc{Franz Goldscheider}, \textit{Über die Gausssche Osterformel} II, Wissenschaftliche Beilage zum Jahresbericht des Luisenstädtischen Realgymnasiums zu Berlin, Easter 1899, S. 29.
\begin{flushright}\textsc{Loewy.}\end{flushright}
{\normalsize \begin{center}\rule{0.25\textwidth}{0.4pt}\end{center}}
\clearpage\endgroup\endgroup
\GaussFitTablesfalse
\clearpage\begingroup\NoSourceHead\SourceLeaf{220}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}
[III.]\par\medskip
\textbf{CALCULATION OF THE NEW MOON OF TISRI FOR EVERY JEWISH YEAR $A$.}\par\medskip
\rule{\textwidth}{.35pt}\par
{\small [Handwritten entry in \textsc{Christian Wolf}, Elementa matheseos universae, volume IV. --- Acquired by \textsc{Gauss} in 1800.]}\par
\rule{\textwidth}{.35pt}
\end{center}
\begin{center}[1.]\end{center}
\noindent\hspace*{\parindent}We denote the day of Molad Tohu, or 7 Oct. of the year 953 of the Julian period, by 2, the following day by 3, and so on indefinitely. One asks on which day $x$ the new moon of Tisri in the year $A$ will fall.

Solut[ion]. Let the division of the number $7A+13$ by $19$ yield the remainder $a$; then
\[
\begin{aligned}
x&=\frac{5604}{25\,920}+\frac{1}{19}(235A-234-a)\times\left(29\frac{13753}{25\,920}\right)\\
&=A\times365\frac{24311}{98\,496}-1\frac{272\,953}{492\,480}a-363\frac{234\,606}{492\,480}.
\end{aligned}
\]
\begin{center}[2.]\end{center}
\noindent\hspace*{\parindent}On which day of the Julian calendar does the new moon of Tisri in the year $A$ fall?

Year of the Christian era $=A-3761$.

Let $A-1$ divided by $4$ give the remainder $b$; then the day sought is
\[
A-3761\ \text{year,}\qquad \frac{1}{4}b-\frac{313}{98\,496}A-1\frac{272\,953}{492\,480}a+8\frac{380\,994}{492\,480}\ \text{Oct.}
\]

\clearpage\SourceLeaf{221}\HistoricalHead{216}{L}{CHRONOLOGY.\quad POSTHUMOUS PAPERS.}
\begin{center}\small REMARKS.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}This approach differs in two ways from \textsc{Gauss}'s \textit{Bestimmung des jüdischen Osterfestes} (Werke VI, S. 80, cf. also X\textsubscript{1}, S. 560). First, instead of the remainder on dividing $12A+17$ by $19$ that occurs in the Passover calculation, the remainder on dividing $7A+13$ by $19$, which is more convenient for the calculation, is used; one may substitute for it the equivalent remainder on dividing $7A-6$ by $19$. Second, and more importantly, instead of the Jewish Passover --- which \textsc{Gauss} probably treated in the publication mentioned only by analogy with his previously given formula for Christian Easter --- the starting point here is the new moon of Tišri\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Tišri is the seventh month of the Jewish year; according to Leviticus Kap. 23, verse 24, at its new moon (apart from certain precisely defined exceptions) the »Feast of Blowing«, the Jewish New Year festival, is observed, and with the advent of this festival the reckoning of the new year begins.}\endgroup, which is the true foundation of Jewish chronology. A confirmation of the two expressions formulated by \textsc{Gauss} is to be given here; in the Jahresbericht der Deutschen Mathematiker-Vereinigung 26, 1917, S. 304, I show how one can proceed from \textsc{Gauss}'s approach to a determination by formula of the Jewish New Year festival and the Jewish Passover.

In each cycle of $19$ years the Jewish calendar always has $7$ leap years of $13$ months, namely the years $3,6,8,11,14,17$ and $19$ of the cycle, while the other years consist of $12$ months. If, starting from the beginning of the 9th year of any cycle, that is, from the beginning of the year $19Z+9$, where $Z$ denotes any positive integer, one repeatedly goes back by $8$ full years, then, as one can verify, each such eight-year interval always contains $3$ leap years. Now every positive integer $A$ can be put, in one and only one way, into the form
\begin{equation}
A=19Z+9-8a\tag*{(1)}
\end{equation}
\noindent where $a$ and $Z$ are integers and $a$ satisfies the inequality $0\leqq a<19$. If one writes equation (1), multiplied by $7$, in the form
\begin{equation}
7A=19(7Z-3a+3)+a+6,\tag*{(1*)}
\end{equation}
\noindent then one immediately finds its solutions
\begin{equation}
a=R\left(\frac{7A-6}{19}\right)\tag*{(2)}
\end{equation}
\noindent and
\begin{equation}
Z=\frac{Q\left(\frac{7A-6}{19}\right)+3R\left(\frac{7A-6}{19}\right)-3}{7},\tag*{(3)}
\end{equation}
\noindent where $Q,R$ denote the nonnegative integer quotient and remainder, respectively. The representation of the positive integer $A$ in the form (1) gives at once the number of leap years that have elapsed from the beginning of the Jewish era, the beginning of the Jewish year 1, to the beginning of the Jewish year $A$. From the beginning of the Jewish era to the beginning of the year $19Z+9$, $7Z+3$ leap years have elapsed, namely $7Z$ leap years in the $Z$ completed cycles and the leap years 3, 6, 8 of the eight elapsed years of the $(Z+1)^{\mathrm{ten}}$ cycle. If one goes back from the beginning of the year $19Z+9$ to the beginning of the year $19Z+9-8a$, then these $a$ eight-year intervals through which we have gone back contain, by the remark made above, $3a$ leap years. Thus the number of leap years that have elapsed from the beginning of the Jewish era to the beginning of the Jewish year $A=19Z+9-8a$ is $7Z+3-3a$; by (3) and (2) this number is equal to $Q\left(\frac{7A-6}{19}\right)$. By the beginning of the Jewish year
\clearpage\SourceLeaf{222}\HistoricalHead{217}{R}{REMARKS.}\HistoricalFoot{XI\textsubscript{1}.}{28}
\noindent $A$, the number of leap years that have elapsed is therefore equal to the greatest integer contained in $\dfrac{7A-6}{19}$, $Q\left(\dfrac{7A-6}{19}\right)$.

The years that have elapsed by the beginning of the year $A$, $A-1$ in number, contain $12(A-1)+Q\left(\frac{7A-6}{19}\right)$ months, namely, first, $12(A-1)$ regular months and, second, $Q\left(\frac{7A-6}{19}\right)$ intercalary months.

By equations (3) and (2) one has
\begin{equation}
12(A-1)+Q\left(\frac{7A-6}{19}\right)=12(A-1)+7Z+3-3a.\tag*{(4)}
\end{equation}
\noindent Now by equation (1*) one has
\[
7Z+3-3a=\frac{7A-a-6}{19};
\]
\noindent consequently expression (4) becomes
\[
\begin{aligned}
12(A-1)+\frac{7A-a-6}{19}
&=\frac{1}{19}[12\mathbin{.}19(A-1)+7A-a-6]\\
&=\frac{1}{19}(235A-234-a).
\end{aligned}
\]

According to the Jewish assumption, the new moon of Tišri in the year 1, the Molad Tohu\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{In Hebrew, \textls[120]{Molad} means birth, here in particular the appearance of moonlight, hence \textls[120]{new moon}, and \textls[120]{Tohu} means \textls[120]{waste} with reference to the Creation; cf. Genesis Kap. 1, verse 2. Molad Tohu is the new moon of the Creation, the starting point of the Jewish era.}\endgroup, fell on a Monday, and in fact occurred $5\frac{204}{1080}$ hours $=\frac{5604}{25920}$ days after the beginning of the Monday in question; here the beginning of the day is taken according to Jewish reckoning to be 6 o'clock in the evening, thus a time 6 hours earlier than in Christian reckoning. Since the Jewish month has $29\frac{13753}{25920}$ days, the time that has elapsed since the beginning of the day on which the Molad Tohu occurred is, as \textsc{Gauss} states,
\begin{equation}
\begin{aligned}
&\frac{5604}{25920}+\frac{1}{19}(235A-234-a)\mathbin{.}\left(29\frac{13753}{25920}\right)\\
&\qquad=365\frac{24311}{98496}A-1\frac{272953}{492480}a-363\frac{234606}{492480}
\end{aligned}\tag*{(5)}
\end{equation}
\noindent days. Here the beginning of the day of Molad Tohu, which fell on 7 October 3761 B.C.\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{The year 1 of the so-called Julian period is 4713 B.C., so that the specification given by \textsc{Gauss} above on S. 215, »of the year 953 of the Julian period«, amounts to the year $4714-953=3761$ B.C.}\endgroup,\ is taken according to Jewish reckoning to be the preceding Sunday at 6 o'clock in the evening.

\textls[120]{Let expression (5) be set equal to $x+\xi$, where $x$ denotes the integer part and $\xi$ is the positive proper fraction.} If one then numbers Saturday, 5 October 3761 B.C., as 0, the following Sunday as 1, Monday, the day of Molad Tohu, as 2, the following Tuesday as 3, etc., the new moon of Tišri in the year $A$ receives the number $x+2$. Thus \textsc{Gauss}'s statement on the numbering is to be amended accordingly.

To determine the date on which the new moon of Tišri of the Jewish year $A$ falls, we proceed as follows: As we have seen, this new moon falls on the $(x+2)^{\mathrm{ten}}$ day after 5. October 3761 B.C., i.e. on the $(x+7)^{\mathrm{ten}}$ day after 0. October 3761 B.C.; let it now fall $A-1$ Julian years and $t$ days after 0. October 3761 B.C., with $t$ here denoting a negative number if the new moon of Tišri occurs before 0. October. The $A-1$ Julian years have $Q\left(\frac{A-1}{4}\right)$ leap days; for the Julian year 3761 B.C., from whose 0. October the count is to be made, is to be regarded as a
\clearpage\SourceLeaf{223}\HistoricalHead{218}{L}{CHRONOLOGY.\quad POSTHUMOUS PAPERS.}
\noindent leap year whose leap day has already passed, and after this year the leap years always occur at four-year intervals, so that the first of these is to be taken into account after $A-1=4$ Julian years have elapsed. The $A-1$ Julian years in question therefore contain
\[
365(A-1)+Q\left(\frac{A-1}{4}\right)=365\frac{1}{4}(A-1)-\frac{1}{4}R\left(\frac{A-1}{4}\right)
\]
\noindent days; for one has
\[
A-1=4Q\left(\frac{A-1}{4}\right)+R\left(\frac{A-1}{4}\right).
\]
\noindent Thus the new moon of Tišri of the year $A$ falls exactly
\[
t+365\frac{1}{4}(A-1)-\frac{1}{4}R\left(\frac{A-1}{4}\right)
\]
\noindent days after 0. October 3761 B.C. But since, as shown above, it falls $x+7$ days after the date just mentioned, one has the equation
\[
t+365\frac{1}{4}(A-1)-\frac{1}{4}R\left(\frac{A-1}{4}\right)=x+7
\]
\noindent or
\begin{equation}
t=x+7-365\frac{1}{4}(A-1)+\frac{1}{4}R\left(\frac{A-1}{4}\right).\tag*{(6)}
\end{equation}
\noindent If in (6) one adds $\xi$ to the right and left sides and replaces $x+\xi$ on the right by its value according to (5), one obtains
\begin{equation}
\begin{aligned}
t+\xi={}&365\frac{24311}{98496}A-1\frac{272953}{492480}a-363\frac{234606}{492480}\\
&+7-365\frac{1}{4}(A-1)+\frac{1}{4}R\left(\frac{A-1}{4}\right)
\end{aligned}\tag*{(7)}
\end{equation}
\noindent or
\begin{equation}
t+\xi=\frac{1}{4}R\left(\frac{A-1}{4}\right)-\frac{313}{98496}A-1\frac{272953}{492480}a+8\frac{380994}{492480}\text{\textsuperscript{*)}}.\tag*{(7*)}
\end{equation}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) If, on the right of the equals sign, one multiplies the numerator and denominator of the coefficient of $A$ by 5, one sees that $t+\xi$ can be brought to the denominator $492480=19\mathbin{.}24\mathbin{.}1080$. For carrying out and checking the calculation, however, it is important that $\xi$ can always be written as a proper fraction with the denominator $25920=24\mathbin{.}1080$. For $\xi$ can also be defined as the proper fraction of the expression on the left of the equals sign in (5), in which $\dfrac{235A-234-a}{19}$, as the number of months elapsed up to the beginning of the year $A$, is an integer.}\endgroup
\noindent Thus $t$ is the integer part, $\xi$ the positive proper fraction of the expression on the right-hand side of (7*). This result, according to which the new moon of Tišri of the Jewish year $A$ thus falls on the $t^{\mathrm{ten}}$ of Julian October in the year $A-3761$ A.D., agrees with \textsc{Gauss}'s statement. If $t$ is equal to zero or negative then the $t^{\mathrm{te}}$ of Julian October is equivalent to the $(30+t)^{\mathrm{ten}}$ of Julian September.
\begin{flushright}\textsc{Loewy.}\end{flushright}
{\normalsize \begin{center}\rule{.25\textwidth}{.35pt}\end{center}}
\clearpage\endgroup\endgroup

\clearpage\begingroup\NoSourceHead\pdfbookmark[0]{THEORETICAL ASTRONOMY. SUPPLEMENTS TO VOLUMES VI AND VII.}{en-div-224-0}\hypertarget{en-div-224-0}{}\zlabel{en-div-224-0}\SourceLeaf{224}
\vspace*{.22\textheight}
\begin{center}
{\Large THEORETICAL ASTRONOMY.}\par\vspace{1.6em}
SUPPLEMENTS TO VOLUMES VI AND VII.
\end{center}
\fancyfoot[R]{\small 28\textsuperscript{*}}
\clearpage\endgroup

\GaussNewcommand{\AstNode}{\mathord{\vcenter{\hbox{\begin{tikzpicture}[x=1ex,y=1ex,line width=.06ex]
\draw (-.27,.03) circle (.135);
\draw (.27,.03) circle (.135);
\draw (-.19,.14) .. controls (-.55,.78) and (.55,.78) .. (.19,.14);
\end{tikzpicture}}}}}
\clearpage\begingroup\NoSourceHead\SourceLeaf{226}
\begin{center}
{\Large DETERMINATION OF ELLIPTIC ORBITS.}\par\vspace{1.2em}
{\large\textls[140]{POSTHUMOUS PAPERS.}}\par\vspace{1.2em}
[I.]
\end{center}
\noindent{\small [S. 1]}
\begin{center}
DETERMINATION OF THE ORBITS OF CELESTIAL BODIES
\end{center}
\noindent\rule{\linewidth}{.35pt}\par
\noindent{\small [From notebook 16, Bb, Den astronomischen Wissenschaften gewidmet, November 1801, S. 1—8.]}
\par\noindent\rule{\linewidth}{.35pt}
\begin{center}
[1.]\par\medskip
\textls[100]{Meaning of the symbols occurring here.}
\end{center}
\noindent\begin{minipage}[t]{.48\linewidth}
\small\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}l@{\quad}p{.77\linewidth}@{}}
$\alpha$ .\,.\,. & Geocentric longitude of the celestial body\\
$\delta$ .\,.\,. & Geocentric latitude\\
$\Theta$ .\,.\,. & Tangent of the latitude\\
$\Delta$ .\,.\,. & Curtate distance from the Earth\\
$\lambda$ .\,.\,. & Heliocentric longitude\\
$\beta$ .\,.\,. & Heliocentric latitude\\
$\vartheta$ .\,.\,. & Tangent of this latitude\\
$\rho$ .\,.\,. & Curtate distance from the Sun\\
$r$ .\,.\,. & True distance from the Sun
\end{tabular}
\end{minipage}\hfill\vrule width .35pt\hfill
\begin{minipage}[t]{.48\linewidth}
\small\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}l@{\quad}p{.77\linewidth}@{}}
$t$ .\,.\,. & Time of observation\\
$v$ .\,.\,. & Longitude in the orbit\\
$M$ .\,.\,. & True anomaly [\textsuperscript{*})]\\
$E$ .\,.\,. & Eccentric anomaly [\textsuperscript{*})]\\
$N$ .\,.\,. & Mean anomaly [\textsuperscript{*})]\\
$u$ .\,.\,. & Mean longitude\\
$R$ .\,.\,. & Distance of the Sun from the Earth\\
$V$ .\,.\,. & True longitude of the Sun\\
$U$ .\,.\,. & Mean longitude of the Sun.
\end{tabular}
\end{minipage}
\par\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*}) Reckoned from aphelion.]}\endgroup
\clearpage
\HistoricalHead{222}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}\SourceLeaf{227}
The same symbols with primes have similar meanings for other observations.

\medskip\noindent\begin{minipage}[c]{.54\linewidth}
\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}l@{\quad}p{.78\linewidth}@{}}
$\AstNode$ .\,.\,. & Longitude of the ascending node\\
$i$ .\,.\,. & Inclination of the orbit\\
$g$ .\,.\,. & Its tangent\\
$\omega$ .\,.\,. & Position of aphelion\\
$e$ .\,.\,. & Eccentricity\\
$\varphi$ .\,.\,. & Arc whose sine $=e$\\
$a$ .\,.\,. & Semimajor axis\\
$b$ .\,.\,. & Semiminor axis\\
$p$ .\,.\,. & Semilatus rectum
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[c]{.42\linewidth}
\setlength{\parindent}{1.2em}
Note. The longitudes are all sidereal, or reckoned from a fixed, otherwise arbitrary point in the sky.
\end{minipage}
\clearpage\endgroup

\clearpage\begingroup\HistoricalHead{222}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent{\small [S. 2]}
\begin{center}
[2.]\par\medskip
\textls[100]{Formulas for the first approximation from three observations.}
\end{center}
\begin{equation}
\begin{aligned}
\frac{R'}{\Delta'}\left(1-\frac{R^{\prime3}}{r^{\prime3}}\right)&={}\\
&\frac{\Theta\sin(\alpha''-\alpha')-\Theta'\sin(\alpha''-\alpha)+\Theta''\sin(\alpha'-\alpha)}
{\frac12(U'-U)(U''-U')\{\Theta''\sin(V'-\alpha)-\Theta\sin(V'-\alpha'')\}}
\text{[\textsuperscript{*})]},
\end{aligned}\tag*{I.}
\end{equation}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*}) Cf. Werke VI, S. 159.]}\endgroup
\begin{equation}
\begin{aligned}
\text{exactly}\quad\left[\frac{1}{\Delta'R'R'}\left(1-\frac{R^{\prime3}}{r^{\prime3}}\right)\right]&={}\\
&\frac{d\alpha' dd\Theta'-d\Theta' dd\alpha'+\Theta'd\alpha^{\prime3}}
{dU^2\{\Theta'\cos(V'-\alpha')d\alpha'+\sin(V'-\alpha')d\Theta'\}}.
\end{aligned}\tag*{[a.]}
\end{equation}

Once one has used this formula to determine $\dfrac{R'}{\Delta'}\left(1-\dfrac{R^{\prime3}}{r^{\prime3}}\right)$, one can then easily find, by combining this result with the equation
\[
\frac{r'}{\Delta'}=\surd\left(1+\Theta'\Theta'+\frac{R'R'}{\Delta'\Delta'}-2\frac{R'}{\Delta'}\cos(V'-\alpha')\right)
\]
\noindent and making a few trials, an approximate value of $\Delta'$.
\begin{equation}
\begin{aligned}
\frac{\Delta''}{\Delta}
&=\frac{\Theta'\sin(V'-\alpha)-\Theta\sin(V'-\alpha')}
{\Theta''\sin(V'-\alpha')-\Theta'\sin(V'-\alpha'')}
\mathbin{.}\frac{t''-t'}{t'-t}\\
&=\frac{\dfrac{\sin(V'-\alpha)}{\sin(V'-\alpha')}-\dfrac{\Theta}{\Theta'}}
{\dfrac{\Theta''}{\Theta'}-\dfrac{\sin(V'-\alpha'')}{\sin(V'-\alpha')}}
\mathbin{.}\frac{t''-t'}{t'-t}\text{[\textsuperscript{**})]}.
\end{aligned}\tag*{II.}
\end{equation}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) Cf. Werke VI, S. 157.]}\endgroup
\noindent The following is entirely exact
\begin{equation}
\begin{aligned}
\frac{2d\Delta'}{\Delta'}&={}\\
&-\frac{\Theta'dd\alpha'\cos(V'-\alpha')+(\Theta'd\alpha^{\prime2}+dd\Theta')\sin(V'-\alpha')}
{\Theta'd\alpha'\cos(V'-\alpha')+d\Theta'\mathbin{.}\sin(V'-\alpha')}.
\end{aligned}\tag*{[b.]}
\end{equation}

With regard to the first formula, it should also be noted that $U'-U$,
\par\clearpage
\HistoricalHead{223}{R}{DETERMINATION OF THE ORBITS OF CELESTIAL BODIES.}\SourceLeaf{228}
\begingroup\raggedright\noindent $U''-U'$ must be expressed in parts of the radius; in this way $\log(\text{mot. med. }\odot\text{ diurn.})=8{,}2355820.792$\textup{[\textsuperscript{*})]}.\par\endgroup
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*})] If one also takes the mass of the Earth into account, then for the log of the daily motion of the planet at the mean distance one must put: $8{,}2355814.21\mathbin{.}[A^{\frac32}:a^{\frac32}$, where, as also in what follows, $A$ denotes the semimajor axis of the Earth's orbit].}\endgroup

Now that one has determined $\Delta'$ and $\dfrac{\Delta''}{\Delta}$, the following may, with sufficient accuracy for the first approximation,
\[
\begin{aligned}
\log\Delta&=\log\Delta'-\frac{t'-t}{t''-t}\log\frac{\Delta''}{\Delta},\\
\log\Delta''&=\log\Delta'+\frac{t''-t'}{t''-t}\log\frac{\Delta''}{\Delta}
\end{aligned}
\]
\noindent be taken to hold.

If the inclination of the orbit is very small, the above equations are unusable; the observed longitude, its change, and the increase or decrease of that change then give only the following equation:
\begin{equation}
0=2\frac{d\Delta}{dU}\frac{d\alpha}{dU}+\Delta\frac{d^2\alpha}{dU^2}
+R\left(\frac{A^3}{R^3}-\frac{A^3}{r^3}\right)\sin(V-\alpha).
\tag*{[c.]}
\end{equation}
\noindent [In addition, one has:]
\begin{equation}
\begin{aligned}
0={}&\Theta\mathbin{.}\Delta\mathbin{.}\frac{d\alpha^2}{dU^2}
+2\frac{d\Delta}{dU}\frac{d\Theta}{dU}+\Delta\frac{d^2\Theta}{dU^2}\\
&-R\Theta\left(\frac{A^3}{R^3}-\frac{A^3}{r^3}\right)\cos(V-\alpha).
\end{aligned}\tag*{[d.]}
\end{equation}
\clearpage\endgroup

\clearpage\begingroup\HistoricalHead{223}{R}{DETERMINATION OF THE ORBITS OF CELESTIAL BODIES.}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent{\small [S. 3]}
\begin{center}
[3.]\par\medskip
\textls[100]{Instructions for calculating the elements from two geocentric positions, the time interval, and the corresponding distances}\textup{[\textsuperscript{**})]}.
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) Cf. Theoria motus, art. 124, Werke VII, 1906, S. 165.]}\endgroup
\[
\rho=\surd\{RR+\Delta\Delta-2R\Delta\cos(V-\alpha)\}.
\]
\noindent Quite generally
\[
\left\{\begin{aligned}
\Delta\sin\alpha-R\sin V&=\rho\sin\lambda\\
\Delta\cos\alpha-R\cos V&=\rho\cos\lambda
\end{aligned}\right\};
\]
\noindent consequently
\begin{equation}
\left\{\begin{aligned}
\Delta\sin(V-\alpha)&=\rho\sin(V-\lambda)\\
\Delta\cos(V-\alpha)-R&=\rho\cos(V-\lambda)
\end{aligned}\right\},\tag*{I.}
\end{equation}
\begin{equation}
\left\{\begin{aligned}
R\sin(V-\alpha)&=\rho\sin(\alpha-\lambda)\\
R\cos(V-\alpha)-\Delta&=-\rho\cos(\alpha-\lambda)
\end{aligned}\right\},\tag*{II.}
\end{equation}
\begin{equation}
\left\{\begin{aligned}
(\Delta+R)\sin\tfrac12(V-\alpha)&=\rho\sin\{\tfrac12(V+\alpha)-\lambda\}\\
(\Delta-R)\cos\tfrac12(V-\alpha)&=\rho\cos\{\tfrac12(V+\alpha)-\lambda\}
\end{aligned}\right\}\tag*{III.}
\end{equation}
\clearpage
\HistoricalHead{224}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}\SourceLeaf{229}
\[
r=\rho\sec\beta,\qquad
\vartheta=\operatorname{tang}\beta=\frac{\Delta}{\rho}\operatorname{tang}\delta=\frac{\Delta\Theta}{\rho}.
\]
\noindent In general [$\vartheta=g\sin(\lambda-\AstNode)$, thus]
\[
\left\{\begin{aligned}
\vartheta'\sin\lambda-\vartheta\sin\lambda'&=g\sin(\lambda'-\lambda)\sin\AstNode\\
\vartheta'\cos\lambda-\vartheta\cos\lambda'&=g\sin(\lambda'-\lambda)\cos\AstNode
\end{aligned}\right\}
\]
\[
g\sin(\lambda'-\lambda)=\surd\bigl(\vartheta\vartheta+\vartheta'\vartheta'-2\vartheta\vartheta'\cos(\lambda'-\lambda),
\]
\noindent consequently
\begin{equation}
\left\{\begin{aligned}
\vartheta\sin(\lambda'-\lambda)&=g\sin(\lambda'-\lambda)\sin(\lambda-\AstNode)\\
\vartheta'-\vartheta\cos(\lambda'-\lambda)&=g\sin(\lambda'-\lambda)\cos(\lambda-\AstNode)
\end{aligned}\right\},\tag*{I.}
\end{equation}
\begin{equation}
\left\{\begin{aligned}
\vartheta'\sin(\lambda'-\lambda)&=g\sin(\lambda'-\lambda)\sin(\lambda'-\AstNode)\\
\vartheta'\cos(\lambda'-\lambda)-\vartheta&=g\sin(\lambda'-\lambda)\cos(\lambda'-\AstNode)
\end{aligned}\right\},\tag*{II.}
\end{equation}
\begin{equation}
\begin{aligned}
(\vartheta'+\vartheta):2\cos\tfrac12(\lambda'-\lambda)&=g\sin\bigl(\tfrac12(\lambda+\lambda')-\AstNode\bigr),\\
(\vartheta'-\vartheta):2\sin\tfrac12(\lambda'-\lambda)&=g\cos\bigl(\tfrac12(\lambda+\lambda')-\AstNode\bigr),
\end{aligned}\tag*{III.}
\end{equation}
\[
\begin{aligned}
\operatorname{tang}(v-\AstNode)&=\frac{\operatorname{tang}(\lambda-\AstNode)}{\cos i},\\
\cos(v-\AstNode)&=\cos(\lambda-\AstNode)\cos\beta,\\
\sin(v-\AstNode)&=\frac{\sin\beta}{\sin i},
\end{aligned}
\]
\[
\operatorname{tang}(v'-v)=\sec i\mathbin{.}\frac{\sin(\lambda'-\lambda)}{\cos(\lambda'-\lambda)+\vartheta\vartheta'}.
\]

By this means one thus has the two positions in the orbit and at the same time the true distances from the Sun [as well as the longitude of the ascending node and the inclination of the orbit].
\clearpage\endgroup

\clearpage\begingroup\HistoricalHead{224}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\noindent{\small [S. 4]}
\begin{center}[4.]\end{center}
\noindent\hspace*{\parindent}To determine the orbit from these data, one uses the method of false position, assuming a value as close as possible for the s[emilatus] rectum, the eccentricity, or the aphelion, deriving from it the [remaining] orbital elements and then the time from the first to the second observation, and comparing it with the given time interval. But in order not to stray too far from the truth in the first hypothesis, we note that, to a fair degree of accuracy, $\surd p=\frac12(rr+r'r')\frac{v'-v}{U'-U}$. One obtains $p$ still more accurately if one uses the first approximate value and the formula for the quantity $\mathfrak{R}$
\[
\frac{1}{\mathfrak{R}}=
\frac{\frac12\left(\frac1r+\frac1{r'}\right)}{\cos\frac12(v'-v)}
-\frac{2\sin\frac14(v'-v)^2}{p\cos\frac12(v'-v)}
\]
\clearpage
\HistoricalHead{225}{R}{DETERMINATION OF THE ORBITS OF CELESTIAL BODIES.}\SourceLeaf{230}
\noindent or
\[
\frac1{\mathfrak{R}}=\frac12\left(\frac1r+\frac1{r'}\right)
+\left(\frac12\left(\frac1r+\frac1{r'}\right)-\frac1p\right)
\frac{2\sin\frac14(v'-v)^2}{\cos\frac12(v'-v)}
\]
\noindent to determine that quantity a[nd] then uses the formula $\surd p=\frac16(rr+r'r'+4\mathfrak{R}\mathfrak{R})\frac{v'-v}{U'-U}$\textup{[\textsuperscript{*})]}, an operation that one can also easily repeat several times. In this way, if the time interval is not too long, one usually obtains so accurate a value of $p$ that the following calculation will serve more to confirm it than to improve it\textup{[\textsuperscript{**})]}.
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*}) Cf. Werke VI, S. 161—162, and also Theoria motus, art. 86, Werke VII, 1906, S. 109 and the closing words of art. 84, loc. cit. S. 108.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) S. 8] Let $\dfrac{r'}r=\operatorname{tg}(45^{0}+\varphi)$, so that
\[
\begin{gathered}
\frac1{rr}+\frac1{r'r'}=\frac2{rr'\cos2\varphi},\qquad
\frac1r+\frac1{r'}=\frac{2\cos\varphi}{\surd(rr'\cos2\varphi)};\\
\frac1r-\frac1{r'}=\frac{2\sin\varphi}{\surd(rr'\cos2\varphi)},\qquad v'-v=\delta,
\end{gathered}
\]
then one has
\[
\frac1{\mathfrak{R}}=
\frac{\cos\varphi\left(1-\dfrac{2\sin\frac14\delta^2}{p\cos\varphi}\surd(rr'\cos2\varphi)\right)}
{\cos\frac12\delta\surd(rr'\cos2\varphi)}
\]
and
\[
\begin{aligned}
\text{mot. m. }\odot\mathbin{.}\surd p&=\frac16\delta(rr+r'r'+4\mathfrak{R}\mathfrak{R})\\
&=\frac{\delta rr'}{\cos2\varphi}\left\{\frac13+\frac23
\left(\frac{\cos\frac12\delta\cos2\varphi}
{\cos\varphi\left(1-\dfrac{2\sin\frac14\delta^2}{p\cos\varphi}\surd(rr'\cos2\varphi)\right)}\right)^2\right\}
\end{aligned}
\]
or approximately [putting $m=\text{mot. m. }\odot$]
\[
p=\left(\frac{rr'\delta}{m}\right)^2\mathord{{}^{3}\!\surd}
\left\{\cos2\varphi^2\left(
\frac{\cos\frac12\delta}
{\cos\varphi\left(1-\dfrac{2\sin\frac14\delta^2}{p\cos\varphi}\surd(rr'\cos2\varphi)\right)}
\right)^8\right\}.
\]
}\endgroup
\begin{center}
\textls[100]{I. Determination of the orbit when $p$ is assumed to be known}\textup{[\textsuperscript{***})]}.
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{***}) Cf. Werke VI, S. 161 and Theoria motus, art. 79, Werke VII, 1906, S. 102.]}\endgroup
\[
\left\{\begin{aligned}
\cos v\mathbin{.}\left(1-\frac p{r'}\right)-\cos v'\mathbin{.}\left(1-\frac pr\right)
&=e\sin(v'-v)\mathbin{.}\sin\omega\\
\sin v'\mathbin{.}\left(1-\frac pr\right)-\sin v\mathbin{.}\left(1-\frac p{r'}\right)
&=e\sin(v'-v)\mathbin{.}\cos\omega
\end{aligned}\right\},
\]
\[
\begin{aligned}
e\sin(v'-v)=\surd\Bigl\{&\left(1-\frac pr\right)^2+\left(1-\frac p{r'}\right)^2\\
&-2\left(1-\frac pr\right)\left(1-\frac p{r'}\right)\cos(v'-v)\Bigr\},
\end{aligned}
\]
\[
\left\{\begin{aligned}
\left(1-\frac pr\right)\cos(v'-v)-\left(1-\frac p{r'}\right)
&=e\sin(v'-v)\mathbin{.}\sin(v-\omega)\\
\left(1-\frac pr\right)\sin(v'-v)
&=e\sin(v'-v)\mathbin{.}\cos(v-\omega)
\end{aligned}\right\},
\]
\HistoricalFoot{XI\textsubscript{1}.}{29}
\clearpage
\HistoricalHead{226}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}\SourceLeaf{231}
\[
\left\{\begin{aligned}
\left(1-\frac pr\right)-\left(1-\frac p{r'}\right)\cos(v'-v)
&=e\sin(v'-v)\mathbin{.}\sin(v'-\omega)\\
\left(1-\frac p{r'}\right)\sin(v'-v)
&=e\sin(v'-v)\mathbin{.}\cos(v'-\omega)
\end{aligned}\right\},
\]
\[
\frac{\dfrac p{r'}-\dfrac pr}{2\sin\frac12(v'-v)}=e\sin\bigl(\tfrac12(v'+v)-\omega\bigr),
\]
\[
\frac{2-\dfrac pr-\dfrac p{r'}}{2\cos\frac12(v'-v)}=e\cos\bigl(\tfrac12(v'+v)-\omega\bigr).
\]
\begin{center}
\textls[100]{II. Determination of the orbit when one assumes $e$ [or $\omega$] to be known}\textup{[\textsuperscript{*})]}.
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*}) Cf. Werke VI, S. 160—161 and Theoria motus, art. 80—81, Werke VII, 1906, S. 103.]}\endgroup
\noindent\hspace*{\parindent}In general. Put
\[
\begin{aligned}
e(r'\sin v'-r\sin v)&=k\sin\zeta,\\
e(r'\cos v'-r\cos v)&=k\cos\zeta,
\end{aligned}
\]
\noindent then $r'-r=k\cos(\omega-\zeta)$\textup{[\textsuperscript{**})]},
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) $\zeta$ has a different meaning here from that in the following lines.]}\endgroup
\par\noindent consequently, if one puts
\[
\begin{aligned}
e(r'+r)\sin\tfrac12(v'-v)&=k\sin\zeta,\\
e(r'-r)\cos\tfrac12(v'-v)&=k\cos\zeta,
\end{aligned}
\]
\noindent then $r'-r=k\cos\bigl(\omega-\zeta-\tfrac12(v'+v)\bigr)$.
\par\noindent Thus
\[
\operatorname{tang}\zeta=\frac{r'+r}{r'-r}\operatorname{tang}\tfrac12(v'-v),
\]
\[
\cos\bigl(\omega-\zeta-\tfrac12(v'+v)\bigr)=\frac{\cos\zeta}{e\cos\frac12(v'-v)}.
\]
\noindent{\small [S. 5]}\par
\noindent This same formula also applies if one assumes $\omega$ to be known. Furthermore, one then has
\[
p=-\frac{2e\operatorname{tang}\zeta\cos\frac12(v'-v)\sin\bigl(\frac12(v'+v)-\omega\bigr)}
{\dfrac1r+\dfrac1{r'}}\text{[\textsuperscript{***})]}.
\]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{***})] Denominator $=\dfrac{2\cos\psi}{\surd(rr'\cos2\psi)}$ on putting $\dfrac r{r'}=\operatorname{tg}(45^{0}\pm\psi)$.}\endgroup
\clearpage
\HistoricalHead{227}{R}{DETERMINATION OF THE ORBITS OF CELESTIAL BODIES.}\SourceLeaf{232}
\begin{center}
\textls[100]{III. Determination of the mean anomaly from the true anomaly, and of the time.}
\end{center}
\[
\operatorname{tang}\tfrac12E=\operatorname{tang}\tfrac12M\mathbin{.}\operatorname{tang}(\tfrac12\varphi+45^{0}),
\]
\[
\begin{aligned}
\sin E&=\frac rb\sin M,\\
\cos E&=\frac ra\cos M-e=\frac{\cos M-e}{1-e\cos M},
\end{aligned}
\]
\[
\operatorname{cotang}\tfrac12(E-M)=\frac{\operatorname{cotang}\frac12\varphi}{\sin M}-\operatorname{cotang}M,
\]
\[
\sin(E-M)=\frac{er}{p}\sin M\mathbin{.}(1-\cos M\mathbin{.}\operatorname{tang}\tfrac12\varphi),
\]
\[
\sin\tfrac12(E-M)=\sin M\mathbin{.}\sin\tfrac12\varphi\surd\frac rp=\sin E\sin\tfrac12\varphi\surd\frac ar,
\]
\[
\sin\tfrac12(E+M)=\sin M\mathbin{.}\cos\tfrac12\varphi\surd\frac rp.
\]
\begin{center}\rule{.18\linewidth}{.35pt}\end{center}
\[
\sin(E'-E)=\frac{rr'}{ab}\sin(M'-M)-e\sin E'+e\sin E,
\]
\[
\sin\tfrac12(E'-E)^2=\frac{rr'}{bb}\sin\tfrac12(M'-M)^2,
\]
\[
\begin{aligned}
&\cos\tfrac12(E'-E)\cos\tfrac12(M'-M)
+\frac{\sin\frac12(E'-E)\sin\frac12(M'-M)}{\surd(1-ee)}\\
&\hspace{5em}=\frac{\surd\dfrac{r'}r+\surd\dfrac r{r'}}2,
\end{aligned}
\]
\[
\frac{\sin\frac12(E'+E)}{\sin\frac12(E'-E)}=\frac{\sin\frac12(M'+M)}{\sin\frac12(M'-M)}.
\]
\begin{center}\rule{.18\linewidth}{.35pt}\end{center}
\[
N=E+e\sin E;\qquad
\]
\[
N-M=2\operatorname{Arc}\sin\left\{\sin M\sin\tfrac12\varphi\surd\frac rp\right\}+\sin\varphi\sin M\mathbin{.}\frac rb.
\]
\noindent Time from the first to the second observation $=\dfrac{a^{\frac32}(N'-N)}{\text{mot. diurn. }\odot\text{ med.}}$, where the m[ean] daily sidereal motion of the Sun $=3548^{\prime\prime}{,}19223$ and the logar[ithm] $=3{,}5500071$. — If this calculated time $=T$ does not agree with the observed time $t'-t$, one repeats the calculation, taking $\dfrac{TT}{(t'-t)^2}\mathbin{.}p$ as the new value of the s[emilatus] rectum.
\clearpage\endgroup

\clearpage\begingroup\HistoricalHead{227}{R}{DETERMINATION OF THE ORBITS OF CELESTIAL BODIES.}
\begin{center}[5.]\end{center}
\noindent\hspace*{\parindent}With the elements found in this way, which exactly satisfy the two outer observations, one now computes the geocentric position for the time of the middle observation. If it agrees completely with the observed position, the whole orbit has already been determined correctly; if not, one must correct the elements by means of new hypotheses. — Moreover, one [will]
\fancyfoot[R]{\small 29\textsuperscript{*}}
\par\clearpage
\HistoricalHead{228}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}\SourceLeaf{233}
\noindent find the following formulas very useful for computing the geocentric position from the heliocentric position in the orbit.
\[
\begin{aligned}
r\cos(v-\AstNode)+R\cos(V-\AstNode)&=\Delta\cos(\alpha-\AstNode),\\
r\sin(v-\AstNode)\mathbin{.}\cos i+R\sin(V-\AstNode)&=\Delta\sin(\alpha-\AstNode),\\
r\sin(v-\AstNode)\mathbin{.}\sin i&=\Delta\mathbin{.}\Theta,
\end{aligned}
\]
\[
\begin{aligned}
&\Delta\surd(1+\Theta\Theta)={}\\
&\surd\Bigl\{rr+RR+2rR\bigl(\cos(v-\AstNode)\cos(V-\AstNode)\\
&\hspace{3em}+\sin(v-\AstNode)\sin(V-\AstNode)\cos i\bigr)\Bigr\}={}\\
&\surd\Bigl\{(r+R)^2\bigl(\cos\tfrac12i^2\cos\tfrac12(V-v)^2\\
&\hspace{3em}+\sin\tfrac12i^2\cos\bigl(\tfrac12(V+v)-\AstNode\bigr)^2\bigr)\\
&\hspace{2em}+(r-R)^2\bigl(\cos\tfrac12i^2\mathbin{.}\sin\tfrac12(V-v)^2\\
&\hspace{3em}+\sin\tfrac12i^2\sin\bigl(\tfrac12(V+v)-\AstNode\bigr)^2\bigr)\Bigr\}.
\end{aligned}
\]
\begin{center}
[6.]\par\medskip
\textls[100]{First Method of Correction.}
\end{center}
\noindent{\small [S. 6]}\par
\noindent\hspace*{\parindent}One makes two new hypotheses by slightly varying the curtate distances from the Earth for the outer observations; from these one computes the elements of the orbit, and from the latter the middle observation. By comparing the errors found for this observation under the three hypotheses, one will then derive the distances much more accurately and from them find elements much closer to the truth. Since these computations are quite similar to those described above, there is nothing further to add about them.
\begin{center}
[7.]\par\medskip
\textls[100]{Second Method of Correction.}
\end{center}
\noindent\hspace*{\parindent}One slightly varies the inclination of the orbit and the position of the node as derived from the first hypothesis; with these one computes the two heliocentric positions in the orbit and the distances from the Sun; from the two outer ones and the time interval one computes the elements and the heliocentric position and distance for the middle observation. One computes the same quantities under the three hypotheses from the observed geocentric position, and from a comparison of the errors derives more accurate values for the inclination and the node. Here, then, we must solve the following
\clearpage
\HistoricalHead{229}{R}{DETERMINATION OF THE ORBITS OF CELESTIAL BODIES.}\SourceLeaf{234}
\begin{center}\textls[100]{Problem.}\end{center}
\noindent\hspace*{\parindent}From the geocentric position, the inclination of the orbit, and the longitude of the node, to find the heliocentric position in the orbit and the distances from the Sun and the Earth\textsuperscript{*})
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{*}) The latter is in fact needed only for the accurate determination of the aberration.}\endgroup
\[
\frac R\Delta=\frac{\sin(\alpha-\AstNode)-\dfrac\Theta g}{\sin(V-\AstNode)},
\]
\[
\frac r\Delta=\surd\left(1+\Theta\Theta+\frac{RR}{\Delta\Delta}-2\frac R\Delta\cos(V-\alpha)\right),
\]
\[
\sin(v-\AstNode)=\frac\Theta{\dfrac r\Delta\sin i},
\]
\[
\begin{aligned}
\cos(v-\AstNode)&=\frac\Delta r\cos(\alpha-\AstNode)-\frac Rr\cos(V-\AstNode)\\
&=\frac\Delta r\left(\frac{\sin(V-\alpha)}{\sin(V-\AstNode)}+\frac\Theta g\operatorname{cotg}(V-\AstNode)\right),
\end{aligned}
\]
\[
\begin{aligned}
\operatorname{cotg}(v-\AstNode)&=\frac{\sin i}\Theta\frac{\sin(V-\alpha)}{\sin(V-\AstNode)}+\cos i\operatorname{cotg}(V-\AstNode)\\
&=\frac{\cos i\mathbin{.}g}{\Theta\sin(V-\AstNode)}\left(\sin(V-\alpha)+\frac\Theta g\cos(V-\AstNode)\right).
\end{aligned}
\]
\clearpage\endgroup

\clearpage\begingroup\HistoricalHead{229}{R}{DETERMINATION OF THE ORBITS OF CELESTIAL BODIES.}
\begin{center}
[8.]\par\medskip
\textls[100]{Third Method of Correction.}
\end{center}
\noindent{\small [S. 7]}\par
\noindent\hspace*{\parindent}Using three hypotheses for the node and inclination, one computes the heliocentric positions for all three observations and from these the conic section. For this purpose one will find the following rules particularly useful[\textsuperscript{**})]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) Cf. Theoria motus, art. 82—83, Werke VII, 1906, S. 105.]}\endgroup
{\small
\[
\operatorname{tang}\omega=
\frac{\dfrac{\sin\tfrac12(v''-v')\sin\tfrac12(v''+v')}{r}
+\dfrac{\sin\tfrac12(v'-v)\sin\tfrac12(v'+v)}{r''}
-\dfrac{\sin\tfrac12(v''-v)\sin\tfrac12(v''+v)}{r'}}
{\dfrac{\sin\tfrac12(v''-v')\cos\tfrac12(v''+v')}{r}
+\dfrac{\sin\tfrac12(v'-v)\cos\tfrac12(v'+v)}{r''}
-\dfrac{\sin\tfrac12(v''-v)\cos\tfrac12(v''+v)}{r'}}.
\]
}
\noindent The numerator in this expression is
\[
=2\frac ep\sin\tfrac12(v''-v')\sin\tfrac12(v'-v)\sin\tfrac12(v''-v)\sin\omega,
\]
\noindent the denominator
\[
=2\frac ep\sin\tfrac12(v''-v')\sin\tfrac12(v'-v)\sin\tfrac12(v''-v)\cos\omega.
\]
\clearpage
\HistoricalHead{230}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}\SourceLeaf{235}
\noindent\hspace*{\parindent}In this way, then, one finds $\omega$ and $\dfrac ep$ at the same time. — More convenient than the general formula above is the following, which one easily derives from it:
\[
\frac ep\sin\bigl(\omega-\tfrac12(v+v'')\bigr)
=\frac{\dfrac1r-\dfrac1{r''}}{2\sin\tfrac12(v''-v)},
\]
\[
\frac ep\cos\bigl(\omega-\tfrac12(v+v'')\bigr)
=\frac{\begin{aligned}
&\left(\frac1r-\frac1{r'}\right)\operatorname{cotang}\frac12(v'-v)\\
&-\left(\frac1{r'}-\frac1{r''}\right)\operatorname{cotang}\frac12(v''-v')
\end{aligned}}{2\sin\tfrac12(v''-v)}.
\]

By interchanging the angle $v'$ with $v$ or $v''$, one obtains from this formula two more quite similar ones. Finally, the following formula serves to compute $p$:
\[
\frac1p=\frac{\dfrac1r\sin(v''-v')+\dfrac1{r''}\sin(v'-v)-\dfrac1{r'}\sin(v''-v)}
{4\sin\tfrac12(v''-v')\sin\tfrac12(v'-v)\sin\tfrac12(v''-v)},
\]
\noindent from which $p$ follows directly, or one of these:
\[
\begin{aligned}
\frac1p&=\frac1r+\frac ep\cos(v-\omega)\\
&=\frac1{r'}+\frac ep\cos(v'-w)\\
&=\frac1{r''}+\frac ep\cos(v''-\omega).
\end{aligned}
\]
\begin{center}[9.]\end{center}
\noindent{\small [S. 8]}\par
\noindent\hspace*{\parindent}We add to this treatise a few other formulas that are very useful in these computations:
\[
\begin{aligned}
\sin(v-\lambda)&=\frac{\sin\tfrac12i^2\sin2(v-\AstNode)}{\cos\beta}
=\operatorname{tang}\tfrac12i\sin\beta\cos(\lambda-\AstNode)\\
&=2\sin\tfrac12i^2\sin(v-\AstNode)\cos(\lambda-\AstNode)\\
&=\operatorname{tg}\tfrac12i\operatorname{tg}\beta\cos(v-\AstNode)\\
&=\cos\beta\sin2(\lambda-\AstNode)\mathbin{.}\tfrac12\operatorname{tang}i\mathbin{.}\operatorname{tang}\tfrac12i.
\end{aligned}
\]
\noindent For the maximum equation of the center one has $\cos E=-\dfrac{\operatorname{tg}\tfrac12\varphi}{1+\surd\cos\varphi}$ and the
\[
\mathrm{M.\ G.}=2\operatorname{Arc}[\sin]\frac{\sin\tfrac12\varphi\sin E}{\sqrt[4]{\cos\varphi}}+\sin\varphi\sin E.
\]
\noindent The following formula is entirely sufficient as an extremely close approximation:
\[
\mathrm{Aequ.\ C.\ max.}=\varphi+e+\tfrac38(\varphi-e).
\]
\clearpage
\HistoricalHead{231}{R}{DETERMINATION OF THE ORBITS OF CELESTIAL BODIES.}\SourceLeaf{236}
\begin{center}\textls[100]{Differential Formulas:}\end{center}
\noindent\begin{tabular}{@{}l@{\quad}p{0.84\linewidth}@{}}
$m$ . . . . . & mean anomaly at the time of the epoch,\\
$U$ . . . . . & mean motion of the Sun from the epoch to the observation.
\end{tabular}
\[
\begin{aligned}
\mathrm{I.}\quad dv&=d\omega+\frac{aa\cos\varphi}{rr}dm-\frac{3U\cos\varphi}{2rr\surd a}da-\frac ar(2-e\cos M)\sin E\,d\varphi,\\[1ex]
\text{Last part}&=-\frac{aa}{rr}(1+\cos\varphi^2+e\cos E)\sin E\,d\varphi,
\end{aligned}
\]
\[
\mathrm{II.}\quad dr=\left(\frac ra+\frac32\frac{U\operatorname{tg}\varphi\sin M}{a^{\frac32}}\right)da-a\operatorname{tg}\varphi\sin M\,dm+a\cos\varphi\cos M\,d\varphi,
\]
\[
\mathrm{III.}\quad d\lambda=d\AstNode+\frac{\cos i}{\cos\beta^2}d(v-\AstNode)-\cos(\lambda-\AstNode)\operatorname{tg}\beta\,di,
\]
\[
\mathrm{IV.}\quad d\vartheta=\frac{\cos(\lambda-\AstNode)\sin i}{\cos\beta^2}d(v-\AstNode)+\frac{\sin(\lambda-\AstNode)}{\cos\beta^2}di,
\]
\[
\mathrm{V.}\quad d\rho=\cos\beta\,dr-\tfrac12\rho\sin2\beta\,d\vartheta.
\]
\begin{center}\rule{0.25\linewidth}{0.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\SourceLeaf{237}
\begin{center}
[II.]\par\medskip
[FURTHER MATERIAL ON ORBIT DETERMINATION.]\par\medskip
\rule{0.92\linewidth}{0.35pt}\par
{\small [From Scheda Ag, Cereri Ferdinandeae Sacrum; November 1801, S. 5—17.]}\par
\rule{0.92\linewidth}{0.35pt}\par\medskip
[1.]\par\medskip
\textls[100]{Rules}\\for using
\end{center}
\noindent{\small [S. 5]}\par
\begin{center}
\begin{tabular}{@{}l@{\quad}l@{\quad}l@{}}
geocent[ric] longitude of a celestial body & . . . . . . . . & $\alpha$\\
\hspace{3em}latitude & . . . . . . . . . . . . . . . . . . . & $\beta$\\
inclination of its orbit & . . . . . . . . . . . . . . . . . . . . & $i$\\
position of the ascending node & . . . . . . . . . . . . . . . & $\AstNode$\\
longitude of the Sun & . . . . . . . . . . . . . . . . . . . & $V$\\
distance of the Sun from the Earth & . . . . . . . . . . . . . & $R$
\end{tabular}\par\medskip
\textls[100]{to derive:}\par\medskip
\begin{tabular}{@{}l@{\quad}l@{\quad}l@{}}
heliocentric longitude of the celestial body & . . . . . . . . . . & $v$\\
its distance from the Sun & . . . . . . . . . . . . & $r$\\
curtate distance from the Earth & . . . . . . . . . . . . & $\Delta$.
\end{tabular}
\end{center}
\[
\mathrm{I.}\quad\operatorname{cotang}(v-\AstNode)=\frac{\cos i\cos(V-\AstNode)\operatorname{tang}\beta-\sin i\sin(\alpha-V)}{\sin(V-\AstNode)\operatorname{tang}\beta},
\]
\[
\mathrm{II.}\quad\Delta=R\frac{\operatorname{tg}i\sin(V-\AstNode)}{\operatorname{tg}i\sin(\alpha-\AstNode)-\operatorname{tg}\beta},
\]
\[
\mathrm{III.}\quad r=\Delta\frac{\operatorname{tang}\beta}{\sin(v-\AstNode)\sin i},
\]
\noindent [As a check:]
\[
\operatorname{tang}(v-\AstNode)=\frac1{\cos i}\mathbin{.}\frac{\Delta\sin(\alpha-\AstNode)-R\sin(V-\AstNode)}{\Delta\cos(\alpha-\AstNode)-R\cos(V-\AstNode)},
\]
\[
r=\surd\bigl(\Delta\Delta\sec\beta^2+RR-2R\Delta\cos(\alpha-V)\bigr).
\]
\clearpage
\HistoricalHead{233}{R}{FURTHER MATERIAL ON ORBIT DETERMINATION.}\SourceLeaf{238}\HistoricalFoot{XI1.}{30}
\begin{center}
\textls[100]{Examples}[\textsuperscript{*})].\par\medskip
I. [first observation.]
\end{center}
\noindent{\small [S. 6]}\par
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*}) These examples refer to \textsc{Piazzi}'s observations of Ceres, cf. S. 239.]}\endgroup
\[

\]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) The correct value when 7-place tables are used is $7{,}239\,0883$.]}\endgroup
\[
%
\]
\endgroup
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{***}) The exact value when 7-place tables are used is $0{,}290\,33873$.]}\endgroup
\clearpage
\HistoricalHead{234}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}\SourceLeaf{239}
\[
%
\]
\noindent [The calculation gave]
\[
%
\]
\noindent [The calculation gave]
\[
%
\]
\begingroup\GaussNewcommand{\thefootnote}{}
\footnotetext{[\textsuperscript{*}) Later corrected to] $35''77$.}
\footnotetext{[\textsuperscript{**}) The last three decimal places later corrected to] 177.}
\endgroup
\clearpage\endgroup

\clearpage
\begingroup
\HistoricalHead{235}{R}{FURTHER MATERIAL ON ORBIT DETERMINATION.}
\HistoricalFoot{}{30\textsuperscript{*}}
\SourceLeaf{240}
\begin{center}
[2.]
\end{center}
\noindent{\small [S. 9]}
\begin{center}
\textls[100]{Instructions,}\\
whereby from\\
three longitudes in the orbit $v,v',v''$ and\\
the corresponding distances $r,r',r''$\\
one may derive:\\
the elements of the conic section, namely\\
\begin{tabular}{ll}
s[emi]latus rectum $p$,&eccentricity $e$,\\
semimajor axis $a$,&longitude of aphelion $\omega$,\\
s[emi]minor axis $b$.&
\end{tabular}
\end{center}
{\small
\[
\operatorname{tg}\omega=
\frac{\dfrac{\sin\frac12(v''-v')\sin\frac12(v''+v')}{r}
+\dfrac{\sin\frac12(v'-v)\sin\frac12(v'+v)}{r''}
-\dfrac{\sin\frac12(v''-v)\sin\frac12(v''+v)}{r'}}
{\dfrac{\sin\frac12(v''-v')\cos\frac12(v''+v')}{r}
+\dfrac{\sin\frac12(v'-v)\cos\frac12(v'+v)}{r''}
-\dfrac{\sin\frac12(v''-v)\cos\frac12(v''+v)}{r'}}.
\]}
\noindent The numerator of this expression becomes
\[
=2\frac ep\sin\tfrac12(v''-v')\sin\tfrac12(v'-v)\sin\tfrac12(v''-v)\mathbin{.}\sin\omega,
\]
\noindent the denominator
\[
=2\frac ep\sin\tfrac12(v''-v')\sin\tfrac12(v'-v)\sin\tfrac12(v''-v)\mathbin{.}\cos\omega.
\]

One also derives from this, by a simple consideration, the following formulas, which are more convenient for computation
\[
2\frac{er'}p\sin\{\omega-\tfrac12(v+v'')\}\sin\tfrac12(v''-v)
=\frac{r'}r-\frac{r'}{r''}=A,
\]
\[
\begin{aligned}
&2\frac{er'}p\cos\{\omega-\tfrac12(v+v'')\}\sin\tfrac12(v''-v)\\
&\qquad=\left(\frac{r'}r-1\right)\operatorname{cotg}\tfrac12(v'-v)
-\left(1-\frac{r'}{r''}\right)\operatorname{cotg}\tfrac12(v''-v')=B,
\end{aligned}
\]
\noindent from which one thus derives $\omega$ and $\frac ep$ at the same time. One can also derive two other similar ones from this formula by interchanging $v'$ and $r'$ with $v''$ and $r''$, or with $v$ and $r$.
\clearpage
\HistoricalHead{236}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\SourceLeaf{241}
\noindent{\small [S. 10]}\par\noindent Finally one finds $p$ either from one of the following formulas
\[
\frac1p=\frac1r+\frac ep\cos(v-\omega)
=\frac1{r'}+\frac ep\cos(v'-\omega)
=\frac1{r''}+\frac ep\cos(v''-\omega)
\]
\noindent or directly from this one
\[
\frac1p=\frac{\frac1r\sin(v''-v')+\frac1{r''}\sin(v'-v)-\frac1{r'}\sin(v''-v)}
{4\sin\frac12(v'-v)\sin\frac12\sin(v''-v')\sin\frac12(v''-v)}.
\]
\noindent If one sets $e=\sin\varphi$, then $b=\dfrac p{\cos\varphi}\quad a=\dfrac p{\cos\varphi^2}$\textsuperscript{[*)]}.\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{A slip of the pen was corrected in these formulas.]}\endgroup
\begin{center}\textls[100]{Example.}\end{center}
\[

\]
\[
\frac{r'}r=0{,}993\,144\,633\text{\textsuperscript{[**)]}}
\qquad
\frac{r'}{r''}=1{,}008\,237\,624\text{\textsuperscript{[**)]}}
\]
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{According to S. 234, $\log\frac1{r'}=9{,}577\,2759$; the values of $\frac{r'}r$ and $\frac{r'}{r''}$ also show discrepancies.]}\endgroup
\[
%
\]
\clearpage
\HistoricalHead{237}{R}{FURTHER MATERIAL ON ORBIT DETERMINATION.}
\SourceLeaf{242}
\noindent{\small [S. 11]}
{\footnotesize\setlength{\arraycolsep}{3pt}
\[
%
\]
\clearpage
\endgroup

\clearpage
\begingroup
\HistoricalHead{237}{R}{FURTHER ON ORBIT DETERMINATION.}
\begin{center}
[3.]\par\medskip
\textls[100]{Rules}\\
for using\\
the eccentricity $=e=\sin\varphi$ and the true anomaly $=M$\\
\textls[100]{to derive}\\
the eccentric anomaly $=E$ and the mean anomaly $=N$
\end{center}
\[
%
\]

If the distance $r$ and $a,b,p$ are also known, one can often use the following formulas to advantage:
\[
\sin E=\sin M\mathbin{.}\frac rb,
\]
\[
\cos E=\frac ra\cos M-e=\frac rp(\cos M-e)=\frac{\cos M-e}{1-e\cos M}.
\]
\noindent{\small [S. 12]}\par\noindent The following formulas are also very useful:
\[
%
\]
\clearpage
\HistoricalHead{238}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\SourceLeaf{243}
\[
%
\]
\[
15\,899''978=4^0\,24'\,59''978\text{\textsuperscript{[*)]}}
\]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{This value is due to an oversight; it should read: $15\,889''978=4^0\,24'\,49''978$. It was not corrected because the example in the following No. [4.] was calculated with it.]}\endgroup
\begin{center}Check\end{center}
\[
%
\]
\begin{center}
[4.]\par\medskip
\textls[100]{Rule}\\
for determining the time in which a given mean motion takes place.
\end{center}
\noindent\hspace*{\parindent}One obtains this in days by multiplying the mean motion by $a^{3/2}$ and dividing the product by the dai[ly] mean motion of the Sun. The latter is $3548''19223$, $\log=3{,}550\,0071$.
\clearpage
\HistoricalHead{239}{R}{FURTHER ON ORBIT DETERMINATION.}
\SourceLeaf{244}
\begin{center}\textls[100]{Examples.}\end{center}
\[
%
\]
\begin{center}[5.]\end{center}
\noindent{\small [S. 14]}\par
\noindent\hspace*{\parindent}If one had assumed $\log\operatorname{tg}i=9{,}267\,1790$. in the above examples, one would have obtained the following results:
\[
%
\]
\noindent\hspace*{\parindent}[Here the record breaks off.]
\begin{center}[6.]\end{center}
\noindent{\small [S. 16]}\par
\noindent\hspace*{\parindent}All the foregoing examples refer to the new planet discovered by \textsc{Piazzi} at the beginning of this year in Palermo, and specifically to the following three observations
{\small\setlength{\arraycolsep}{3pt}
\[
%
\]}

The small discrepancies in the above assumptions [from \textsc{Piazzi}'s figures] arise because, to account for aberration and precession of the equinoxes,
\clearpage
\HistoricalHead{240}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\SourceLeaf{245}
\noindent corrections were applied. For the calculation of aberration, the following apparent daily motions were used:
{\small\setlength{\arraycolsep}{3pt}
\[
%
\]}
\begin{center}[7.]\end{center}
\noindent\hspace*{\parindent}By interpolation [from the results obtained with three different hypotheses concerning $i$ and $\AstNode$] one then found the following elements, which represent the two outer obs[ervations] exactly and the mid[dle] one with an error of $+1''84$ in t[he] longitude a[nd] $-2''36$ in t[he] latitude\textsuperscript{[*)]}.\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. Werke VI, S. 200.]}\endgroup
\par\medskip\noindent{\small [S. 17]}
\[
%
\]
\[
\text{mean long. Jan.}\;2{,}360\,4699\;\text{. . .}\;78^0\,25'\,13''.
\]
\begin{center}\rule{.25\linewidth}{.3pt}\end{center}
\clearpage
\endgroup

\let\[\GaussFitDisplay
\clearpage
\begingroup
\NoSourceHead
\HistoricalFoot{XI1.}{31}
\SourceLeaf{246}
\begin{center}
[III.]\par\medskip
{\large [ON THE DETERMINATION OF THE ORBIT OF CERES.]}\par\medskip
\rule{.44\linewidth}{.3pt}\\
{\small [From Scheda Ah, S. 1—8, 10—13.]}\\
\rule{.44\linewidth}{.3pt}
\end{center}
\noindent{\small [S. 1]}\par
\begingroup\raggedright\noindent\hspace*{\parindent}\textls[100]{Calculation of the orbit of the new planet discovered by \textsc{Piazzi}, from the following three observations, already freed from the effects of aberration and precession of the equinoxes and from the most probable observational errors.}\par\endgroup
\begin{center}
\textls[100]{[Derivation of the III. elements by the second method of correction.]}
\end{center}
{\footnotesize\setlength{\arraycolsep}{2.5pt}
\[
\begin{array}{rlllll}
&\left[\begin{gathered}\text{Mean}\\\text{solar time}\end{gathered}\right]
&\left[\begin{gathered}\text{Geocen-}\\\text{tric longitude}\end{gathered}\right]
&\left[\begin{gathered}\text{Geocentric}\\\text{latitude, south}\end{gathered}\right]
&\left[\begin{gathered}\text{Longitude of the Sun}\\+20''\text{ aberration}\end{gathered}\right]
&\left[\begin{gathered}\text{Log. distance of the}\\\text{Sun from the Earth}\end{gathered}\right]\\[3pt]
\text{January}&1{,}363\,4005&53^0\,22'\,59''9&3^0\;6'\,40''8&281^0\;1'\,30''90&9{,}992\,6156\\
&21{,}308\,3647&53\;34\;21''9&1\;46\;7''0&301\;20\;37''55&9{,}993\,1434\\
&42{,}258\,3125&56\;26\;37''9&0\;35\;56''5&322\;35\;5''76&9{,}994\,5823.
\end{array}
\]}
\noindent\hspace*{\parindent}\textbf{First hypothesis.}\quad Position of the $\AstNode=81^0\,2'\,35''$; $i=10^0\,36'\,30''$\textsuperscript{[*)]}.\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{These values correspond to the II. elements; cf. Werke VI, S. 200.]}\endgroup
\par\medskip
\noindent\hspace*{\parindent}\textbf{Calculation for the first observation.}
\par\medskip\noindent [Formulas:
\[
\frac R\Delta=\frac{\sin(\alpha-\AstNode)-\frac\theta g}{\sin(V-\AstNode)},
\]
\[
\frac r\Delta=\surd\left(1+\theta\theta+\frac{RR}{\Delta\Delta}-2\frac R\Delta\cos(V-\alpha)\right),
\]
\[
\operatorname{tang}(v-\AstNode)=\frac{\frac\theta{\sin i}\operatorname{tang}(V-\AstNode)}
{\frac\theta g-\frac{\sin(\alpha-V)}{\cos(V-\AstNode)}},
\]
\begin{center}\textbf{As a check:}\end{center}
\[
\sin(v-\AstNode)=\frac\Delta r\mathbin{.}\frac\theta{\sin i}],
\]
\clearpage
\HistoricalHead{242}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\SourceLeaf{247}
\[

\]
\clearpage
\HistoricalHead{243}{R}{ON THE DETERMINATION OF THE ORBIT OF CERES.}
\SourceLeaf{248}
\noindent\hspace*{\parindent}\textbf{[As a check:]}
\[
%
\quad\text{[The calculation yielded:]}\quad
%
\quad\text{[The calculation yielded:]}\quad
%
\]
\begin{center}\rule{.20\linewidth}{.3pt}\end{center}
\clearpage
\endgroup
\let\[\GaussOrigLBr
\clearpage
\begingroup
\HistoricalHead{243}{R}{ON THE DETERMINATION OF THE ORBIT OF CERES.}
\HistoricalFoot{}{31\textsuperscript{*}}
\noindent{\small [S. 2 u. 10]}
\begin{center}\textls[100]{Calculation of the orbit from the two outer observations.}\end{center}
{\footnotesize\setlength{\arraycolsep}{2pt}
\[
%
\]}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Owing to a slip of the pen, the manuscript reads: $78^0\,5'\,19''16$; \textsc{Gauss} first carried out the calculation with this erroneous value; the correct calculation is on S. 10 ff. of the Scheda. All the numbers were corrected in accordance with the latter.]}\endgroup
\[
%
\]
\noindent [Formulas:
\[
\surd p=\tfrac12(rr+r''r'')\frac{v''-v}{U''-U},
\]
\[
p\text{ more accurately}=\left(\tfrac12(rr+r''r'')\frac{v''-v}{U''-U}\right)^2
\mathbin{.}\mathord{{}^{3}\!\surd}\left(\frac{2\mathfrak R\mathfrak R}{rr+r''r''}\right)^4,
\]
\[
\frac1{\mathfrak R}=\frac12\left(\frac1r+\frac1{r''}\right)
+\left(\frac12\left(\frac1r+\frac1{r''}\right)-\frac1p\right)
\frac{2\sin\frac14(v''-v)^2}{\cos\frac12(v''-v)},
\]
\clearpage
\HistoricalHead{244}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\SourceLeaf{249}
\[
\frac ep\sin\left(\tfrac12(v''+v)-\omega\right)
=\frac{\frac12\left(\frac1{r''}-\frac1r\right)}{\sin\frac12(v''-v)},
\]
\[
\frac ep\cos\left(\tfrac12(v''+v)-\omega\right)
=\frac{\frac1p-\frac12\left(\frac1{r''}-\frac1r\right)}{\cos\frac12(v''-v)},
\]
\[
b=\frac p{\cos\varphi},\qquad a=\frac p{\cos\varphi^2},
\]
\[
\text{mean daily motion}=\frac{\text{mean daily motion of }\odot\text{ }}{a^{\frac32}},
\]
\[
M=v-\omega,\qquad M''=v''-\omega,
\]
\[
\begin{aligned}
\tfrac12(E-M)&=\operatorname{arc}\sin\left\{\sin M\sin\tfrac12\varphi\mathbin{.}\surd\frac rp\right\}\\[4pt]
\tfrac12(E''-M'')&=\operatorname{arc}\sin\left\{\sin M''\sin\tfrac12\varphi\mathbin{.}\surd\frac{r''}p\right\}
\end{aligned}
\]
\begin{center}as a check\end{center}
\[
\begin{aligned}
\operatorname{tg}\tfrac12E&=\operatorname{tg}\tfrac12M\;\operatorname{tg}(\tfrac12\varphi+45^0),\\
\operatorname{tg}\tfrac12E''&=\operatorname{tg}\tfrac12M''\;\operatorname{tg}(\tfrac12\varphi+45^0),
\end{aligned}
\]
\[
N-E=\sin\varphi\sin M\mathbin{.}\frac rb,\qquad
N''-E''=\sin\varphi\sin M''\mathbin{.}\frac{r''}b,
\]
\[
t''-t=\frac{N''-N}{\text{mean daily motion}}.]
\]
\[

\]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{This value follows from the final approximation below for determining $p$; in the manuscript too, only this approximation is recorded, not the preceding ones; the first approximate value found for $p$ is denoted by $(p)$.]}\endgroup
\noindent\rule{\linewidth}{.3pt}
\[
%
\]
\clearpage
\HistoricalHead{245}{R}{ON THE DETERMINATION OF THE ORBIT OF CERES.}
\SourceLeaf{250}
\[
%
\]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Apparently calculated using the formula $\sin\dfrac12\varphi=\dfrac12\dfrac{\sin\varphi}{\cos\frac12\varphi}$.]}\endgroup
\[
\varphi=4^0\,15'\,39''00\qquad\qquad\tfrac12\varphi=2\;7\;49''50
\]
\[
%
\]
\clearpage
\HistoricalHead{246}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\SourceLeaf{251}
\[
%
\]
\noindent\hspace*{\parindent}[The calculated time interval $T$ agrees with the observed one; the calculation therefore need not be repeated with an improved value of $p$, and the elements found satisfy the two outer observations exactly.]
\begin{center}\rule{.20\linewidth}{.3pt}\end{center}
\clearpage
\endgroup

\clearpage
\begingroup
\HistoricalHead{246}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\begin{center}\textls[100]{Calculation for the middle observation.}\end{center}
\noindent{\small [S. 3 u. 11]}
\[

\]
\noindent\hspace*{\parindent}[From the formulas:
\[
\begin{aligned}
E'&=N'-e\sin E',\\
r'&=a(1+e\cos E'),\\
\sin\tfrac12(E'-M')&=\sin E'\sin\tfrac12\varphi\surd\frac a{r'},\\
v'&=M'+\omega
\end{aligned}
\]
\clearpage
\HistoricalHead{247}{R}{ON THE DETERMINATION OF THE ORBIT OF CERES.}
\SourceLeaf{252}
\noindent one then obtains:]
\[
%
\]
\noindent\rule{\linewidth}{.3pt}
\clearpage
\endgroup

\clearpage
\begingroup
\HistoricalHead{247}{R}{ON THE DETERMINATION OF THE ORBIT OF CERES.}
\noindent{\small [S. 4]}\par
\noindent\hspace*{\parindent}\textbf{Second hypothesis}\quad $\AstNode=80^0\,55'\,18''$\qquad $i=10^0\,39'\,26''$.
\begin{center}\textbf{First observation.}\end{center}
\[
%
\]
\noindent [The calculation gave:]
\[
%
\]
\noindent [The calculation gave:]
\[
%
\]
\noindent [The calculation gave:]
\[
%
\]
\begin{center}\textls[100]{Calculation of the orbit from the outer observations.}\end{center}
\noindent{\small [S. 5]}
\[
%
\]
\noindent\hspace*{\parindent}[Here too the time interval $T$ agrees with the observed one.]
\clearpage
\HistoricalHead{248}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\SourceLeaf{253}
\begin{center}\textls[100]{Calculation of the middle observation.}\end{center}
\noindent{\small [S. 6]}\par
\noindent\hspace*{\parindent}[The calculation gave]
\[
%
\]
\noindent\rule{\linewidth}{.3pt}
\clearpage
\endgroup

\clearpage
\begingroup
\HistoricalHead{248}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\noindent\hspace*{\parindent}\textbf{Third hypothesis}\quad $\AstNode=80^0\,55'\,18''$\qquad $i=10^0\,36'\,30''$.
\par\medskip\noindent\hspace*{\parindent}[The calculation gave:]
{\small\setlength{\arraycolsep}{4pt}
\[
%
\]}
\noindent{\small [S. 7]}\par
\noindent\hspace*{\parindent}[The] \textls[100]{calculation of the orbit from the outer observations} [and the calculation of the middle observation gave
\[
\text{Error in }\log r'=+6639\qquad\text{Error in }v'=-99''45.]
\]
\begin{center}\textls[100]{Errors of the three hypotheses.}\end{center}
\noindent{\small [S. 8 u. 11]}
\[
%
\]
\noindent\hspace*{\parindent}[From the errors of hypotheses III and I one infers:
\[
\frac{\partial\Delta r}{\partial\AstNode}=-\frac{7785}{437}\qquad\text{and}\qquad
\frac{\partial\Delta v}{\partial\AstNode}=\frac{11750}{437}
\]
\noindent and from those of hypotheses III and II:
\[
\frac{\partial\Delta r}{\partial i}=-\frac{4598}{176}\qquad\text{and}\qquad
\frac{\partial\Delta v}{\partial i}=\frac{8407{,}5}{176}.
\]
\noindent\hspace*{\parindent}If one then determines the corrections $\Delta i$ and $\Delta\AstNode$ to be applied to hypothesis III from the equation
\[
\begin{aligned}
\Delta r&=-\frac{\partial\Delta r}{\partial\AstNode}\Delta\AstNode-\frac{\partial\Delta r}{\partial i}\Delta i,\\
\Delta v&=-\frac{\partial\Delta v}{\partial\AstNode}\Delta\AstNode-\frac{\partial\Delta v}{\partial i}\Delta i,
\end{aligned}
\]
\clearpage
\HistoricalHead{249}{R}{REMARKS.}
\SourceLeaf{254}
\noindent then this equation becomes\textsuperscript{*)}]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. \textit{Theoria motus}, art. 120—122.]}\endgroup
\[
\begin{aligned}
6639&=7785x+4598y,\\
9945&=11750x+8407{,}5y,
\end{aligned}
\]
\noindent [where one has set $x=\dfrac{\Delta\AstNode}{437''}$ and $y=\dfrac{\Delta i}{176''}$.

The solution gives]
\[
\log x=9{,}946\,0893\qquad[\log y=8{,}7125n],
\]
\noindent [hence
\[
\Delta\AstNode=]385''99\qquad[\Delta i=-9''08].
\]
\noindent [One obtains]
\[
\begin{array}{rr}
&80^0\,55'\,18''\\
&6\;26\\\cline{2-2}
{}[\AstNode=]&81\;1\;44
\end{array}
\qquad
\begin{array}{rr}
&10^0\,36'\,30''\\
&-9''08\\\cline{2-2}
{}[i=]&10\;36\;20''92.
\end{array}
\]
\noindent{\small [S. 12 u. 13]}\par
\noindent\hspace*{\parindent}[With these values as the] \textbf{Fourth hypothesis} [the] \textls[100]{calculation of the orbit} [was carried out anew and the III. elements were found\textsuperscript{**)}.]
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Cf. Werke VI, S. 201.]}\endgroup
\clearpage
\endgroup

\clearpage
\begingroup
\HistoricalHead{249}{R}{REMARKS.}
\HistoricalFoot{XI1.}{32}
\makeatletter\tagsleft@true\let\veqno\leqno\makeatother
\begin{center}\textbf{REMARKS.}\end{center}
\noindent\hspace*{\parindent}The earliest of \textsc{Gauss}'s calculations and notes on orbit determination, particularly for Ceres, to have survived among the posthumous papers are found in Schedae Ag and Ah, as well as in notebook Bb: the first two contain chiefly the numerical calculations, whereas the latter contains only derivations of formulas; they date from November 1801, so that the very first investigations from September and October (cf. the \textit{diary}, No. 119 and 121, Werke X1, S. 561, 563) have been lost. One may, however, regard note [I.] on S. 221ff. above, which stands on the first pages of notebook Bb under the heading »First Treatise«, as a reflection of the »very many formulas« mentioned in diary entry No. 121.

Note [II.], on S. 232ff. above, is in Scheda Ag. The numerical examples form the continuous calculation for deriving the Ceres elements I. that \textsc{Gauss} sent to v. \textsc{Zach} (Werke VI, S. 200f.). The assumed values of $i$ and $\AstNode$ may have been taken from a still earlier original calculation\textsuperscript{***)}\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotetext{\textsc{Gauss} says in the introduction to the \textit{Theoria motus} (Werke VII, 1906, S. 8) that he made the first orbit determination for Ceres in October 1801.}\endgroup\ that has been lost; it is noteworthy that \textsc{Gauss}, speaking of the »Third Method of Correction« applied here (see S. 229), later says in the \textit{Theoria motus}, art. 82 (cf. also art. 126), that it »will never admit of great precision in determining the dimensions of the orbit unless the three heliocentric positions are separated from one another by considerable intervals«.
\clearpage
\HistoricalHead{250}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\SourceLeaf{255}
Note [III.], on S. 241ff. above, is in Scheda Ah; this is the original of the calculation of the Ceres elements III. by correction of the elements II. The numerical calculations were abridged in printing; in particular, the calculations that are identical for the three observations were printed in detail only for the first observation.

As is clear not only from what \textsc{Gauss} says in the introduction to the \textit{Theoria motus} and in a letter to \textsc{Olbers} dated 6 August 1802, but also from the note with which \textsc{von Lindenau} accompanied the publication of the manuscript that \textsc{Gauss} had given him, \textit{Summarische Übersicht der zur Bestimmung der Bahnen der beiden neuen Hauptplaneten angewandten Methoden} (Monatl. Corresp., Sept. 1809 and Werke, Bd. VI, S. 148), the methods of the \textit{Theoria motus} differ very substantially from \textsc{Gauss}'s earliest methods of calculation; the former, according to diary entries No. 125—129 (Werke X1, S. 564, 565), were in fact not developed until the years 1805/06. Yet \textsc{Gauss} also mentions some of the latter on occasion in the \textit{Theoria motus}; the relevant parallel passages are pointed out above in footnotes. The aforementioned \textit{Summarische Übersicht} had already been compiled by \textsc{Gauss} in 1802 and sent to \textsc{Olbers} on 6 August (see \textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 1, 1900, S. 65).

In articles 124—129 of the \textit{Theoria motus}, \textsc{Gauss} discusses ten different methods of orbit determination; one will notice that notes [3]—[6], printed under [I.], correspond to the first of these methods, note [7] to the seventh (\textit{Theoria motus}, art. 129, No. II), and note [8] to the eighth (\textit{Theoria motus}, art. 129, No. III); but note [8] gives no indication that the interpolation to obtain the corrected values is to be carried out by comparing the calculated time intervals with the observed ones. Note [II.] likewise corresponds to the eighth method, and note [III.] to the seventh.

On the derivation of the formulas one finds what is needed partly in the \textit{Summarische Übersicht} and partly in the \textit{Theoria motus}, at the places indicated in the footnotes; only for the formulas a—d on S. 222—223, which hold exactly, does it seem not superfluous to give a brief derivation here:

If $x,y,z$ are the heliocentric coordinates of the planet, $X,Y,Z$ the coordinates of the Sun with respect to the Earth, $U$, as in \textsc{Gauss}, the mean longitude of the Sun, and $A$ the semimajor axis of the Earth's orbit, then one has:
\begin{equation*}
\frac{d^2x}{dU^2}+\frac{A^3x}{r^3}=0,\qquad
\frac{d^2X}{dU^2}+\frac{A^3X}{R^3}=0;\tag*{(1)}
\end{equation*}
\noindent but since
\begin{equation*}
x=\Delta\cos\alpha-R\cos V,\quad X=R\cos V,\quad x+X=\Delta\cos\alpha,\tag*{(2)}
\end{equation*}
\noindent the sum of equations (1) gives
\begin{equation*}
\begin{aligned}
\frac{d^2(\Delta\cos\alpha)}{dU^2}&=-A^3\left(\frac{x}{r^3}+\frac{X}{R^3}\right)\\
&=-\frac{A^3\Delta\cos\alpha}{r^3}-A^3R\cos V\left(\frac1{R^3}-\frac1{r^3}\right)
\end{aligned}\tag*{(3)}
\end{equation*}
\noindent and likewise one obtains from the equations in $y,Y$ and $z,Z$ corresponding to equations (1), as well as from those corresponding to equations (2):
\[
\begin{array}{lll}
y=\Delta\sin\alpha-R\sin V,&Y=R\sin V,&y+Y=\Delta\sin\alpha,\\
z=\Delta\mathbin{.}\theta,&Z=0,
\end{array}
\]
\noindent the following equations analogous to (3):
\begin{equation*}
\frac{d^2(\Delta\sin\alpha)}{dU^2}=-\frac{A^3\Delta\sin\alpha}{r^3}-A^3R\sin V\left(\frac1{R^3}-\frac1{r^3}\right),\tag*{(4)}
\end{equation*}
\begin{equation*}
\frac{d^2(\Delta\mathbin{.}\theta)}{dU^2}=-\frac{A^3\Delta\mathbin{.}\theta}{r^3}.\tag*{(5)}
\end{equation*}
\clearpage
\HistoricalHead{251}{R}{REMARKS.}
\SourceLeaf{256}
If one carries out the differentiation on the left-hand sides of equations (3)—(5), multiplies the equations in turn, in order to eliminate $\dfrac{d^2\Delta}{dU^2}$ and $\dfrac{d\Delta}{dU}$, by
\[
\theta\frac{d\alpha}{dU}\cos\alpha-\frac{d\theta}{dU}\sin\alpha,\quad
\theta\frac{d\alpha}{dU}\sin\alpha+\frac{d\theta}{dU}\cos\alpha,\quad
-\frac{d\alpha}{dU}
\]
\noindent and adds, one obtains
\begin{equation*}
\begin{aligned}
&\Delta\frac{d^2\alpha}{dU^2}\frac{d\theta}{dU}-\Delta\frac{d\alpha}{dU}\frac{d^2\theta}{dU^2}-\Delta\mathbin{.}\theta\left(\frac{d\alpha}{dU}\right)^3\\
&\qquad=-A^3R\left(\frac1{R^3}-\frac1{r^3}\right)\left(\theta\frac{d\alpha}{dU}\cos(V-\alpha)+\frac{d\theta}{dU}\sin(V-\alpha)\right)
\end{aligned}\tag*{(6)}
\end{equation*}
\noindent and this is equation (a) of the note in the posthumous papers, where one has merely set $A=1$. One may compare in this connection the letter from \textsc{Olbers} to \textsc{Gauss} dated 11 September 1802 and \textsc{Laplace}, \textit{Mécanique céleste}, First Part, Book II, No. 31 (Volume I, S. 207 of the original edition of 1799).

To derive equation (b), one similarly multiplies equations (3)—(5), in order to eliminate $\dfrac{d^2\Delta}{dU^2}$ and $R$, in turn by $-\theta\sin V$, $\theta\cos V$, $\sin(V-\alpha)$, and adds.

Equations (a) and (b) can also be derived from I and II by passing to the limit $\lim\Delta U=0$, in which case it remains to be proved that the terms neglected in I and II vanish in the passage to the limit.

One obtains equation (c) by multiplying equations (3) and (4) by $-\sin\alpha$ and $\cos\alpha$, respectively, and adding, and finally equation (d) by multiplying equations (3)—(5) by $-\theta\cos\alpha$, $-\theta\sin\alpha$, and $+1$ and adding.

The equations for $\log\Delta$ and $\log\Delta''$, S. 223, are based on the assumption that the logarithms of the distances from the Earth change in proportion to the time intervals, so that
\[
\frac{\log\Delta''-\log\Delta'}{t''-t'}=\frac{\log\Delta'-\log\Delta}{t'-t}.
\]
\noindent\hspace*{\parindent}\textsc{Gauss} worked repeatedly on the »problem« mentioned on S. 229 in connection with the »second method of correction«; notes on it are found in notebook Bb, S. 15, and in Scheda Ah, S. 5 (with examples), and \textsc{Gauss} published this part of his investigations in the Monatl. Corresp. for June 1802 (Bd. VI, S. 87); cf. also \textit{Theoria motus}, art. 74.

It may be desirable to give here the derivation of the formula for $p$ in the footnote on S. 225 from the preceding equation, since it is not immediately apparent. The quantities $\delta$ and $\varphi$ are small, and their cosines are nearly equal to one; thus, if one sets
\[
\frac{\cos\frac12\delta}{\cos\varphi\left(1-\frac{2\sin\frac14\delta^2}{p\cos\varphi}\surd(rr'\cos2\varphi)\right)}=1+\xi,
\qquad\cos2\varphi=1+x,
\]
\noindent then, neglecting the squares of $x$ and $\xi$, one has approximately:
\[
\begin{aligned}
m\surd p&=\frac{\delta rr'}3(1-x+2(1+x)(1+2\xi))\\
&=\delta rr'(1+\tfrac13x+\tfrac43\xi)\\
&=\delta rr'\mathord{{}^{3}\!\surd}(1+x+4\xi)\\
&=\delta rr'\mathord{{}^{3}\!\surd}(\cos2\varphi\mathbin{.}(1+\xi)^4).
\end{aligned}
\]
\noindent\hspace*{\parindent}The value given on S. 230 (last line) by \textsc{Gauss} for the maximum equation of the center is an approximation formula similar in kind to the preceding one; \textsc{Gauss} often used such approximate expressions: one may compare Werke VII, 1906, S. 330, 332 and elsewhere, in particular S. 335. If one expands in powers of $e$, the approximation formula yields the series:
\[
2e+\frac{11}{48}e^3+\frac{528}{5120}e^5+\mathinner{\cdotp\cdotp\cdotp},
\]
\begin{flushright}32\textsuperscript{*}\end{flushright}
\clearpage
\HistoricalHead{252}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\SourceLeaf{257}
\noindent whereas the exact value is:
\[
2e+\frac{11}{48}e^3+\frac{599}{5120}e^5+\mathinner{\cdotp\cdotp\cdotp}.
\]
\noindent\hspace*{\parindent}Besides those indicated above in the text, a few other minor slips of the pen were corrected in printing.

It seemed appropriate to print in the preceding pages the earliest documents of \textsc{Gauss}'s work in this field, even though many details can be drawn from the \textit{Summarische Übersicht} and the \textit{Theoria motus}.
\begin{flushright}\textsc{Brendel}.\end{flushright}
\begin{center}\rule{.24\linewidth}{.3pt}\end{center}
\clearpage
\endgroup

\clearpage
\begingroup
\NoSourceHead
\makeatletter\tagsleft@true\let\veqno\leqno\makeatother
\SourceLeaf{258}
\begin{center}
{\large\bfseries GAUSS'S METHOD\\FOR CALCULATING A CIRCULAR ORBIT\textsuperscript{*)}.}\par\medskip
\rule{\linewidth}{.3pt}\\
{\small [From W. \textsc{Klinkerfues}, Theoretische Astronomie, 1. Aufl., Braunschweig 1871, S. 63,\\
3. Aufl., edited by H. \textsc{Buchholz}, Braunschweig 1912, S. 237.]}\\
\rule{\linewidth}{.3pt}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{The author [\textsc{Klinkerfues}] owes this method to oral communications from \textsc{Gauss} on the occasion of an assignment to investigate the orbit of Eunomia.}\endgroup
\noindent\hspace*{\parindent}\textsc{Gauss}'s procedure for fitting a circular orbit to two complete observations of a planet affords a very convenient calculation with respect to the ecliptic.

We begin by visualizing the position of the orbital plane relative to the ecliptic, as well as the conditions of the problem . . . . . in [the accompanying] figure.
\begin{center}
\GaussFigure{e-039}{\begin{tikzpicture}[x=.53in,y=.53in,line width=.55pt,line cap=round,line join=round]
\draw (0,0)--(9.8,0);
\draw (1.95,0) .. controls (3.05,.77) and (4.35,1.30) .. (5.5,1.55)
  .. controls (6.10,1.70) and (6.95,1.80) .. (7.6,1.80)
  .. controls (8.45,1.83) and (9.10,1.70) .. (9.8,1.55);
\draw (4.15,0) .. controls (4.55,.61) and (5.02,1.12) .. (5.5,1.55)
  .. controls (6.02,2.08) and (6.52,2.48) .. (7.1,2.85)
  .. controls (8.05,3.47) and (9.02,3.84) .. (9.8,4.10);
\draw (6.75,0) .. controls (6.95,.63) and (7.30,1.30) .. (7.6,1.80)
  .. controls (8.02,2.43) and (8.48,3.02) .. (8.9,3.48)
  .. controls (9.20,3.73) and (9.53,3.95) .. (9.8,4.10);
\draw (5.75,0) .. controls (6.00,1.20) and (6.53,2.12) .. (7.1,2.85);
\draw (7.92,0) .. controls (7.88,1.44) and (8.28,2.65) .. (8.9,3.48);
\draw (4.45,0) .. controls (4.45,.11) and (4.39,.19) .. (4.32,.26);
\draw (7.05,0) .. controls (7.06,.11) and (6.98,.21) .. (6.87,.28);
\draw (5.84,1.63) .. controls (5.82,1.71) and (5.76,1.78) .. (5.73,1.79);
\draw (7.94,1.81) .. controls (7.95,1.92) and (7.87,2.03) .. (7.78,2.06);
\draw (9.46,3.98) .. controls (9.47,3.94) and (9.49,3.92) .. (9.52,3.92);
\node[below] at (.45,0) {$E$};
\node[below] at (1.95,0) {$\AstNode$};
\node[below] at (4.15,0) {$T$};
\node[below] at (5.75,0) {$A$};
\node[below] at (6.75,0) {$T'$};
\node[below] at (7.92,0) {$A'$};
\node[below] at (9.8,0) {$C$};
\node[above left,inner sep=1pt] at (5.5,1.55) {$P$};
\node[above left,inner sep=1pt] at (7.6,1.80) {$P'$};
\node[above,inner sep=1pt] at (7.1,2.85) {$\Pi$};
\node[right,inner sep=2pt] at (8.9,3.48) {$\Pi'$};
\node[above right,inner sep=1pt] at (9.8,4.10) {$D$};
\node[right,inner sep=2pt] at (9.8,1.55) {$O$};
\node at (4.55,.13) {$\gamma$};
\node at (7.15,.13) {$\gamma'$};
\node at (5.89,1.66) {$\eta$};
\node at (7.96,1.94) {$\eta'$};
\node at (9.39,3.90) {$\varepsilon$};
\end{tikzpicture}}
\end{center}
\clearpage
\HistoricalHead{254}{L}{THEORETICAL ASTRONOMY.}
\SourceLeaf{259}
Let $EC$ be the great circle of the celestial sphere representing the ecliptic, and let $T$ and $T'$ be the positions of the Earth on it, i.e. the points of the sphere toward which the Earth's radius vectors are directed in the two observations. From each complete observation the direction, or a straight line, on which the planet must lie at the time of the observation is fully known, and hence also the position of the plane that can be drawn through this straight line and the Earth's radius vector in the same observation. These planes for the first and second observations are represented in the figure by the great circles $TD$ and $T'D$, which intersect at $D$. Let $\AstNode PP'O$ be the orbital plane of the planet, where $\AstNode$ is the ascending node on the ecliptic, and $P$ and $P'$ are the heliocentric positions of the planet in the two observations. The geocentric positions, denoted in the figure by $\Pi$ and $\Pi'$, evidently also lie on the great circles $TD$ and $T'D$. One can also readily see that the arc $TP$ is nothing other than the angle that the planet's radius vector makes with the Earth's radius vector in the first observation, and that $T'P'$ is the corresponding angle for the second observation. These two arcs are not given at the outset, whereas the arcs $T\Pi$ and $T'\Pi'$, i.e. the angles that the directions of observation make at the Earth with the extensions of the Earth's radius vectors in the two observations, are given; these . . . we shall . . . denote by $\chi$ and $\chi'$ . . . If $z$ and $z'$ represent the angles at the planet in the triangle formed by the Sun, the Earth, and the planet at the times of observation $t$ and $t'$, then by the foregoing:
\[
\begin{aligned}
TP&=\chi-z,\\
T'P'&=\chi'-z',\\
T\Pi&=\chi,\\
T'\Pi'&=\chi'.
\end{aligned}
\]
\noindent\hspace*{\parindent}For brevity we also denote the spherical angles $TDT'$ by $\varepsilon$, $DTC$ by $\gamma$, and $DT'C$ by $\gamma'$. If we also draw through $\Pi$ and $\Pi'$ the arcs $\Pi A$ and $\Pi'A'$ perpendicular to the ecliptic, we have, if:
\[
\begin{array}{rlll}
\lambda,\lambda'&\text{the geocentric}&\text{longitudes}&\text{of the planet,}\\
\beta,\beta'&\text{»}\quad\text{»}&\text{latitudes}&\text{»}\quad\text{»}\\
L,L'&\multicolumn{3}{l}{\text{denote the longitudes of the Earth,}}
\end{array}
\]
\clearpage
\HistoricalHead{255}{R}{GAUSS'S METHOD FOR CALCULATING A CIRCULAR ORBIT.}
\SourceLeaf{260}
\[
\begin{aligned}
TA&=\lambda-L,\\
T'A'&=\lambda'-L',\\
\Pi A&=\beta,\\
\Pi'A'&=\beta',
\end{aligned}
\]
\noindent hence, by the formulas for right spherical triangles
\begin{equation*}\operatorname{tg}\gamma=\frac{\operatorname{tg}\beta}{\sin(\lambda-L)},\tag*{(1)}\end{equation*}
\begin{equation*}\sin\chi=\frac{\sin\beta}{\sin\gamma}.\tag*{(2)}\end{equation*}
\noindent\hspace*{\parindent}The formula for $\chi$:
\[
\cos\chi=\cos\beta\cos(\lambda-L)
\]
\noindent can serve as a check on the calculation. For a newly discovered planet still near its opposition, the angle $\chi$ is usually not large, so its determination by (1) and (2) is preferable to the other.

Analogously, for the second observation one has:
\begin{equation*}\operatorname{tg}\gamma'=\frac{\operatorname{tg}\beta'}{\sin(\lambda'-L')},\tag*{(3)}\end{equation*}
\begin{equation*}\sin\chi'=\frac{\sin\beta'}{\sin\gamma'}.\tag*{(4)}\end{equation*}
\noindent\hspace*{\parindent}After calculating $\gamma$ and $\gamma'$, one can now proceed at once to the solution of the triangle $TDT'$, i.e. to the determination of the two sides $TD$ and $T'D$ and of the angle $TDT'$ or $\varepsilon$ from the angles $\gamma$, $(180^0-\gamma')$ and the included side $TT'$ or $L'-L$. Here \textsc{Gauss}'s triangle formulas yield the equations:
\begin{align*}
\sin\tfrac12\varepsilon\mathbin{.}\sin\tfrac12(TD+T'D)&=\sin\tfrac12(L'-L)\sin\tfrac12(\gamma'+\gamma),\tag*{(5)}\\
\sin\tfrac12\varepsilon\mathbin{.}\cos\tfrac12(TD+T'D)&=\cos\tfrac12(L'-L)\sin\tfrac12(\gamma'-\gamma),\tag*{(6)}\\
\cos\tfrac12\varepsilon\mathbin{.}\sin\tfrac12(TD-T'D)&=\sin\tfrac12(L'-L)\cos\tfrac12(\gamma'+\gamma),\tag*{(7)}\\
\cos\tfrac12\varepsilon\mathbin{.}\cos\tfrac12(TD-T'D)&=\cos\tfrac12(L'-L)\cos\tfrac12(\gamma'-\gamma).\tag*{(8)}
\end{align*}
\noindent\hspace*{\parindent}Once one has completed these preparatory calculations, for each hypothesis as to the value of $r$, or the distance of the planet from the Sun, one immediately obtains the arcs $DP$ and $DP'$, from which one can then, in
\clearpage
\HistoricalHead{256}{L}{THEORETICAL ASTRONOMY.}
\SourceLeaf{261}
\noindent conjunction with their included angle $\varepsilon$, determine the side $PP'$ of the triangle $PDP'$, i.e. the heliocentric arc $PP'$, which, if the hypothesis is correct, should be equal to $\dfrac{k(t'-t)}{r^{\frac32}}$. For a glance at the figure shows that:
\begin{align*}
DP&=DT-PT=DT-(\chi-z),\tag*{(9)}\\
DP'&=DT'-P'T'=DT'-(\chi-z'),\tag*{(10)}
\end{align*}
\noindent while
\[
\sin z=\frac{R\sin\chi}{r},\qquad\sin z'=\frac{R'\sin\chi'}{r};
\]
\noindent where $R$ and $R'$ represent the Earth's radius vectors.

If for brevity we set:
\[
\text{angle }DPO=\eta,\qquad\text{angle }DP'O=\eta',
\]
\noindent then, again by \textsc{Gauss}'s trigonometric formulas, we have:
\begin{align*}
\sin\tfrac12PP'\sin\tfrac12(\eta'+\eta)&=\sin\tfrac12\varepsilon\sin\tfrac12(DP+DP'),\tag*{(11)}\\
\cos\tfrac12PP'\sin\tfrac12(\eta'-\eta)&=\sin\tfrac12\varepsilon\cos\tfrac12(DP+DP'),\tag*{(12)}\\
\sin\tfrac12PP'\cos\tfrac12(\eta'+\eta)&=\cos\tfrac12\varepsilon\sin\tfrac12(DP-DP'),\tag*{(13)}\\
\cos\tfrac12PP'\cos\tfrac12(\eta'-\eta)&=\cos\tfrac12\varepsilon\cos\tfrac12(DP-DP'),\tag*{(14)}
\end{align*}
\noindent from which $PP'$, $\eta'$, and $\eta$ are obtained. The latter two quantities $\eta$ and $\eta'$ are of interest only after one has found the definitive value of $r$, so it is advantageous to eliminate them from the trials. To this end one adds equations (11) and (13) after squaring both sides, which gives:
\begin{equation*}
\begin{aligned}
\sin\tfrac12PP'{}^2&=\sin\tfrac12\varepsilon^2\sin\tfrac12(DP+DP')^2\\
&\quad+\cos\tfrac12\varepsilon^2\sin\tfrac12(DP-DP')^2,
\end{aligned}\tag*{(15)}
\end{equation*}
\noindent (though it hardly seems necessary to remark that the exponent 2 refers not to the arcs in parentheses but to the squaring of the sine).

Once one has found the definitive solution, one calculates using formulas (9) and (12), so that $\eta$ and $\eta'$ also become known. Another glance at [the] figure shows us how the three elements $\AstNode$, $i$, and the distance from the node at the first observation, or the argument of latitude $u$
\clearpage
\HistoricalHead{257}{R}{GAUSS'S METHOD FOR CALCULATING A CIRCULAR ORBIT.}
\SourceLeaf{262}
\noindent are to be found by solving the triangle $P\AstNode T$. In this triangle it is evident that:
\[
\begin{aligned}
\text{angle }P\AstNode T&=i=\text{inclination of the orbital plane to the ecliptic,}\\
\AstNode P&=u,\\
\AstNode T&=L-\AstNode,
\end{aligned}
\]
\noindent and since, in addition, the angle $\AstNode PT=\eta$, $PT\AstNode=180^0-\gamma$, and $PT=\chi-z$, we have by the triangle formulas:
\begin{align*}
\sin\tfrac12i\sin\tfrac12[u+(L-\AstNode)]&=\sin\tfrac12(\chi-z)\sin\tfrac12(\gamma+\eta),\tag*{(16)}\\
\sin\tfrac12i\cos\tfrac12[u+(L-\AstNode)]&=\cos\tfrac12(\chi-z)\sin\tfrac12(\gamma-\eta),\tag*{(17)}\\
\cos\tfrac12i\sin\tfrac12[u-(L-\AstNode)]&=\sin\tfrac12(\chi-z)\cos\tfrac12(\gamma+\eta),\tag*{(18)}\\
\cos\tfrac12i\cos\tfrac12[u-(L-\AstNode)]&=\cos\tfrac12(\chi-z)\cos\tfrac12(\gamma-\eta).\tag*{(19)}
\end{align*}
\noindent\hspace*{\parindent}The agreement of $i$, or the inclination, as obtained from (16) and (17) and from $\sin\tfrac12i$, with that obtained from (18) and (19) and from $\cos\tfrac12i$ serves as a check on the calculation.

For further assurance of correctness, one can also use the triangle $\AstNode P'T'$ to determine the elements.

Accordingly one also has:
\begin{align*}
\sin\tfrac12i\sin\tfrac12[u'+(L'-\AstNode)]&=\sin\tfrac12(\chi'-z')\sin\tfrac12(\gamma'+\eta'),\tag*{(20)}\\
\sin\tfrac12i\cos\tfrac12[u'+(L'-\AstNode)]&=\cos\tfrac12(\chi'-z')\sin\tfrac12(\gamma'-\eta'),\tag*{(21)}\\
\cos\tfrac12i\sin\tfrac12[u'-(L'-\AstNode)]&=\sin\tfrac12(\chi'-z')\cos\tfrac12(\gamma'+\eta'),\tag*{(22)}\\
\cos\tfrac12i\cos\tfrac12[u'-(L'-\AstNode)]&=\cos\tfrac12(\chi'-z')\cos\tfrac12(\gamma'-\eta').\tag*{(23)}
\end{align*}
\noindent\hspace*{\parindent}The argument of latitude in the second observation, $u'$, must still satisfy the condition that $u'-u=PP'=\dfrac{k(t'-t)}{r^{\frac32}}$ holds, as will always be the case if the calculation has previously been carried out accurately in all its parts.
\begin{center}\rule{.24\linewidth}{.3pt}\end{center}
\clearpage
\endgroup

\clearpage\begingroup\NoSourceHead\pdfbookmark[0]{PRACTICAL AND SPHERICAL ASTRONOMY. SUPPLEMENTS TO VOLUME VI.}{en-div-264-0}\hypertarget{en-div-264-0}{}\zlabel{en-div-264-0}\SourceLeaf{264}
\HistoricalFoot{}{33\textsuperscript{*}}
\begin{center}
\vspace*{2.5in}
{\Large PRACTICAL AND SPHERICAL\\[.15in]ASTRONOMY.}\\[.45in]
{\large SUPPLEMENTS TO VOLUME VI.}
\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\SourceLeaf{266}
\def\Bsec#1#2{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\def\Barc#1#2{#1\mathord{\overset{\prime\prime}{,}}#2}
\begin{center}
{\Large\bfseries [ASTRONOMICAL OBSERVATIONS\\FROM THE BRAUNSCHWEIG PERIOD.]}\par\medskip
{\large\bfseries PUBLICATIONS AND CORRESPONDENCE.}\par\medskip
\textbf{[I.]}\par\smallskip
\textbf{[DETERMINATION OF LONGITUDE FOR BRAUNSCHWEIG, HELMSTÄDT AND\\WOLFENBÜTTEL.]}
\end{center}
\noindent\rule{\linewidth}{.35pt}
\begin{center}\small
[Monatliche Correspondenz. Volume X. S. 302--307. 1804 October.\\
From v. \textsc{Zach}'s report on the Royal Prussian trigonometric survey of Thüringen etc.]
\end{center}
\noindent\rule{\linewidth}{.35pt}
\begin{center}\textls[100]{\{1. Braunschweig.\}}\end{center}
\noindent\hspace*{\parindent}\{Privy Councillor Baron von \textsc{Ende} and Dr. \textsc{Gauss} in Braunschweig were kind enough to observe our Brocken signals in Braunschweig, Helmstädt and Wolfenbüttel. Privy Councillor v. E. had his own \textsc{Arnold} chronometer, and I sent Dr. \textsc{Gauss} one of the same kind for this purpose. The former observed at his residence in Steinstrasse, the latter on the south side of the city in the garden of the merchant \textsc{Köppe}, about 400 Paris feet west and 3500 feet south of the Andreas-Thurm. The residence of Baron v. \textsc{Ende} is $\Bsec15$ east of \textsc{Köppe}'s garden. As the weather was not the most favorable, one sometimes had to resort to single altitudes to obtain the time determination, and this is probably also where the small differences found in the determination of the longitude of Braunschweig are to be sought. These determinations are as follows:
\clearpage\SourceLeaf{267}\HistoricalHead{262}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. PUBLICATIONS AND CORRESPONDENCE.}
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}

\end{center}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[Handwritten remark by \textsc{Gauss} in his copy:]
\[
%
\]
}\endgroup
\clearpage\SourceLeaf{268}\HistoricalHead{263}{R}{DETERMINATION OF LONGITUDE FOR BRAUNSCHWEIG, HELMSTÄDT AND WOLFENBÜTTEL.}
\noindent\hspace*{\parindent}According to these observations, the residence of Baron von \textsc{Ende} in Braunschweig lies $32^{\mathrm m}\,\Bsec{47}{34}$ from Paris, or at a geographical longitude of $28^0\,11'\,50''$ from Ferro, and the merchant \textsc{Köppe}'s garden $32^{\mathrm m}\,\Bsec{48}{84}$\textsuperscript{[*)]} or $28^0\,12'\,\Barc{12}5$ from Ferro.
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Corrected in \textsc{Gauss}'s hand in his copy to] $32^{\mathrm m}\,45^{\mathrm s}\,86$.}\endgroup

Here too the same check is obtained as at Magdeburg. For Dr. \textsc{Gauss} observed the occultation of the same star $\varepsilon$ in Aries by the Moon\textsuperscript{[**)]}. If we again bring together the times of true conjunction calculated by Canon \textsc{David} and derive the differences of longitude from them, then this observation gives, for the difference of longitude between Braunschweig and Paris, from the observation
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{In the letter to \textsc{Olbers} of 12. August 1803, \textsc{Gauss} writes:] On the $9^{\mathrm{ten}}$ I also observed the reappearance of $\varepsilon$ Arietis at $10^{\mathrm h}\,38^{\mathrm m}\,\Bsec{39}5$ m[ean] t[ime], as I believe, \textls[120]{very} well; von \textsc{Ende}, using a telescope that was only very roughly set up, or rather suspended, and was perhaps also less powerful in itself, saw it $8^{\mathrm s}$ later. Should you also [have] observed the reappearance, I ask you to communicate it to me. [Cf. also Monatl. Corresp., Volume VIII, S. 468.]}\endgroup
\begin{center}
\begin{tabular}{lr}
at Magdeburg&$32^{\mathrm m}\,\Bsec{45}5$\\
\phantom{at }Wien&$32\quad50{,}0$\\
\phantom{at }Prag&$32\quad40{,}5$\\
\phantom{at }Leipzig&$32\quad39{,}3$\\
\phantom{at }Danzig&$32\quad50{,}0$\\\cline{1-2}
\phantom{at }Mean&$32^{\mathrm m}\,\Bsec{45}1$
\end{tabular}
\end{center}
\noindent which astronomical determination differs by $\Bsec2{99}$\textsuperscript{[***)]} from the terrestrial one. It is noteworthy that the observations of this stellar occultation at Braunschweig and Magdeburg give the difference of longitude for both cities most accurately. Dr. \textsc{Gauss} made yet another check of this longitude, having measured azimuths of the Brocken with his sextant in \textsc{Köppe}'s garden. Combining these with the latitude $52^0\,15'\,30''$, he calculated from them the difference of longitude $\Bsec{22}9$. Since Seeberg lies $\Bsec{27}0$ east of the Brocken, $\Bsec{49}9$ follows for Seeberg and Braunschweig. The terrestrial determination differs from this by $\Bsec23$.
\begingroup\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Corrected in \textsc{Gauss}'s hand in his copy to] $\Bsec07$.}\endgroup

\begingroup\raggedright Baron v. E. determined the latitude of his residence from many circummeridian altitudes of the Sun as follows:\par\endgroup
\clearpage\SourceLeaf{269}\HistoricalHead{264}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. PUBLICATIONS AND CORRESPONDENCE.}
\begin{center}
\begin{tabular}{rrrr}
1803&6.&Aug.&$52^0\,15'\,\Barc{47}6$\\
»&7.&»&$55{,}1$\\
»&16.&»&$55{,}2$\\\hline
\multicolumn{3}{l}{Mean}&$52^0\,15'\,\Barc{52}6$.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Last summer Dr. \textsc{Gauss} found the latitude in \textsc{Köppe}'s garden to be $52^0\,15'\,35''$; almost the same follows from the reduction of the latitude of his former residence, which he had determined to be $52^0\,16'\,5''$, the residence lying $30''$ farther north. In Sept[ember] 1800 I observed this latitude at the Hotel d'Angleterre to be $52^0\,15'\,43''$ (M. C., II. Bd., S. 562). This would make Dr. \textsc{Gauss}'s latitude somewhat smaller, whereas the above determination by Baron v. \textsc{Ende} at his residence would make it somewhat greater.\}
\begin{center}\textls[100]{\{2. Helmstädt.\}}\end{center}
\noindent\hspace*{\parindent}\{On 18. August [1803] Privy Councillor von \textsc{Ende} and Dr. \textsc{Gauss} went to Helmstädt, and, after they had taken a dozen corresponding altitudes of the Sun there in Court Councillor \textsc{Pfaff}'s garden, they then observed the following signals from the Brocken on the evening of 19. Aug.:
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c|rrr|rrr|r}
\hline\hline
1803&\multicolumn{3}{c|}{\shortstack{Mean time\\at Seeberg}}&\multicolumn{3}{c|}{\shortstack{Mean time\\in Helmstädt}}&\shortstack{Longitude in time\\east of Seeberg}\\\hline\hline
19. August&$6^{\mathrm h}$&$0^{\mathrm m}$&$\Bsec{16}5$&$6^{\mathrm h}$&$1^{\mathrm m}$&$\Bsec{24}7$&$1^{\mathrm m}\quad\Bsec82$\\
&&20&$16{,}2$&&21&$24{,}9$&$8{,}7$\\
&&30&$16{,}2$&&31&$24{,}6$&$8{,}4$\\
&&40&$16{,}0$&&41&$25{,}1$&$9{,}1$\\
&&50&$16{,}5$&&51&$25{,}1$&$8{,}6$\\
&7&0&$16{,}7$&7&1&$25{,}2$&$8{,}5$\\
&9&10&$16{,}6$&9&11&$26{,}9$&$10{,}3$\\
&&20&$16{,}2$&&21&$26{,}8$&$10{,}6$\\
&&30&$16{,}6$&&31&$26{,}7$&$10{,}1$\\
&&40&$16{,}7$&&41&$26{,}9$&$10{,}2$\\
&&50&$17{,}1$&&51&$26{,}7$&$9{,}6$\\\hline
\multicolumn{4}{l}{Number of signals 11}&\multicolumn{4}{r}{Mean\quad$1^{\mathrm m}\quad\Bsec9{30}$}
\end{tabular}
\end{center}
\clearpage\SourceLeaf{270}\HistoricalHead{265}{R}{DETERMINATION OF THE LONGITUDES OF BRAUNSCHWEIG, HELMSTÄDT AND WOLFENBÜTTEL.}
\noindent\hspace*{\parindent}On 21. August corresponding altitudes were observed at the inn zum Erbprinzen, and then the following signals:
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c|rrr|rrr|r}
\hline\hline
1803&\multicolumn{3}{c|}{\shortstack{Mean time\\at Seeberg}}&\multicolumn{3}{c|}{\shortstack{Mean time\\in Helmstädt}}&\shortstack{Longitude in time\\east of Seeberg}\\\hline\hline
21. August&$9^{\mathrm h}$&$10^{\mathrm m}$&$\Bsec56$&$9^{\mathrm h}$&$11^{\mathrm m}$&$\Bsec{14}5$&$1^{\mathrm m}\quad\Bsec89$\\
&&20&$5{,}5$&&21&$14{,}2$&$8{,}7$\\
&&30&$5{,}6$&&31&$14{,}6$&$9{,}0$\\
&&40&$5{,}8$&&41&$14{,}3$&$8{,}5$\\
&&50&$6{,}0$&&51&$14{,}4$&$8{,}4$\\
&10&0&$5{,}5$&10&1&$14{,}5$&$9{,}0$\\\hline
\multicolumn{4}{l}{Number of signals 6}&\multicolumn{4}{r}{Mean\quad$1^{\mathrm m}\Bsec8{75}$}
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Since Court Councillor \textsc{Pfaff}'s garden and the inn zum Erbprinzen lie approximately on the same meridian, one may take the difference of longitude between Seeberg and Helmstädt to be $1^{\mathrm m}\Bsec9{03}$, which gives $34^{\mathrm m}\Bsec{44}{03}$ from Paris, or a longitude from Ferro of $28^0\,41'\,\Barc0{45}$.

On 19. August, in Court Councillor \textsc{Pfaff}'s garden, eight circummeridian altitudes of the Sun were observed, giving a latitude for this place of $52^0\,13'\,\Barc{37}7$. Eight such altitudes taken on 21. Aug. at the inn zum Erbprinzen gave a latitude of $52^0\,13'\,\Barc{51}5$. On my journey through the Harz in the year 1793, I found by interpolation from some angular observations on the Brocken, for the principal church in Helmstädt, a latitude of $52^0\,12'\,58''$ and a longitude of $28^0\,40'\,10''$, which is in any case very accurate for the method by which I had made and calculated these determinations (Berl. Astr. Jahrb., 1799, S. 141).\}
\begin{center}\textls[100]{\{3. Wolfenbüttel.\}}\end{center}
\noindent\hspace*{\parindent}\{In Wolfenbüttel on 25. August, sixteen pairs of corresponding altitudes of the Sun were observed in the pavilion of Bailiff von \textsc{Rodenberg}, near the castle, and then the following fire signals:
\HistoricalFoot{XI\textsubscript{1}.}{34}
\clearpage\SourceLeaf{271}\HistoricalHead{266}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. PUBLICATIONS AND CORRESPONDENCE.}
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c|rrr|rrr|r}
\hline\hline
1803&\multicolumn{3}{c|}{\shortstack{Mean time\\at Seeberg}}&\multicolumn{3}{c|}{\shortstack{Mean time\\in Wolfenbüttel}}&\shortstack{Longitude in time\\west of Seeberg}\\\hline\hline
25. August&$8^{\mathrm h}$&$59^{\mathrm m}$&$\Bsec{41}7$&$8^{\mathrm h}$&$58^{\mathrm m}$&$\Bsec{54}8$&$\Bsec{46}9$\\
&9&9&$41{,}6$&9&8&$53{,}9$&$47{,}6$\\
&&19&$41{,}5$&&18&$54{,}0$&$47{,}5$\\
&&29&$41{,}8$&&28&$54{,}1$&$47{,}7$\\
&&39&$41{,}9$&&38&$54{,}2$&$47{,}7$\\
&&49&$41{,}9$&&48&$54{,}6$&$47{,}3$\\
&&59&$42{,}1$&&58&$54{,}3$&$47{,}8$\\\hline
\multicolumn{4}{l}{Number of signals 7}&\multicolumn{4}{r}{Mean\quad$\Bsec{47}{50}$}
\end{tabular}
\end{center}
\noindent which gives a longitude of $32^{\mathrm m}\Bsec{47}5$ east of Paris and a longitude from Ferro of $28^0\,11'\,\Barc{52}5$. Ten meridian altitudes of the Sun in Wolfenbüttel gave a latitude of $52^0\,9'\,29''$. My determination for Wolfenbüttel, made from the Brocken and interpolated from measured angles, gives a latitude of $52^0\,8'\,44''$ and a longitude of $28^0\,11'\,39''$.\}
\clearpage\endgroup

\clearpage\begingroup
\hypertarget{en-native-271-II}{}
\HistoricalHead{266}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. PUBLICATIONS AND CORRESPONDENCE.}
\def\Bsec#1#2{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\def\BCeres{\mathord{\tikz[baseline=-.2ex,x=1em,y=1em,line width=.045em]{
  \draw (.40,.47) .. controls (.30,.66) and (.02,.58) .. (.04,.36) .. controls (.06,.20) and (.25,.18) .. (.35,.29);
  \draw (.32,.34)--(.32,-.02);
  \draw (.19,.10)--(.46,.10);}}}
\def\BJuno{\mathord{\tikz[baseline=-.2ex,x=1em,y=1em,line width=.045em]{
  \draw (.23,.72)--(.23,-.04);
  \draw (.05,.63)--(.41,.39) (.05,.39)--(.41,.63);
  \draw (.06,.13)--(.40,.13);}}}
\begin{center}
[II.]\\[.6em]
[OBSERVATIONS OF PLANETS.]\\[.7em]
\textsc{Gauss} to \textsc{Olbers}.
\end{center}
\begin{center}\small
\rule{.94\linewidth}{.35pt}\\
{}[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II\textsubscript{1}, 1900, S. 201—202, 234, 236, 251.]\\
\rule{.94\linewidth}{.35pt}
\end{center}
\begin{center}Braunschweig, 7. September 1804. — [Observations of Ceres.]\end{center}
\noindent . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}At last I too have had the pleasure of observing our $\BCeres$ here in Braunschweig for the first time. On 29. August it preceded 32 Ceti at $11^{\mathrm h}18^{\mathrm m}2^{\mathrm s}$, according to a mean of 3 observations in good agreement, by $\Bsec{23}5$ and at $11^{\mathrm h}31^{\mathrm m}11^{\mathrm s}$ was $1'3''$ farther north. From this I find
\begin{center}\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{rlrl}
&&&Difference from the ephemeris\\
$11^{\mathrm h}18^{\mathrm m}2^{\mathrm s}$ mean time&AR app.&$15^0\;0'\,32''$&$-7'\,32''$\\
&Decl. app.&$9^0\,55'\,23''$ S.&$+4'\;3''$.
\end{tabular}
\end{center}
\clearpage\SourceLeaf{272}\HistoricalHead{267}{R}{OBSERVATIONS OF PLANETS IN BRAUNSCHWEIG.}
\noindent\hspace*{\parindent}. . . . . . The day before yesterday I obs[erved] $\BCeres$ again; but the observations, which were interrupted, agreed poorly. According to one, it was
\begin{center}at $11^{\mathrm h}1^{\mathrm m}$ following 28 Ceti by $22^{\mathrm s}$ and preceding 30 by $78^{\mathrm s}$\end{center}
\noindent according to the $2^{\mathrm{ten}}$
\begin{center}at $11^{\mathrm h}16^{\mathrm m}$ following 28 Ceti by $19^{\mathrm s}$ and preceding $30:81^{\mathrm s}$.\end{center}
\noindent Decl. from both observations, on average $10^0\,36'\,52''$. But this is still more doubtful, since the difference in declination happened to be very unfavorable for the diameter of the field of view. . . . . . .
\begin{center}Braunschweig, 23. November 1804. — [Observations of Juno.]\end{center}
\noindent . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}I myself also observed Juno on the 16., 18., 19. and compared it with the $\ast$ of the 8th magnitude that followed to the n[orth]. The observations, however, are none of them very reliable, especially the declination
\begin{center}\small\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{r rrr rrr rrr l}
&\multicolumn{3}{c}{M[ean] T[ime]}&&&&&&&\\
Nov. 16.&$6^{\mathrm h}$&$39^{\mathrm m}$&$56^{\mathrm s}$&$356^0$&$17'$&$58''$&$10^0$&$59'$&$25''$&\\
18.&6&21&6&356&33&56&10&58&41&\\
19.&6&4&43&356&42&47&10&58&34&probably too large
\end{tabular}
\end{center}
\noindent a[nd] based on only One observation. . . . . . .
\begin{center}Braunschweig, 7. December 1804. — [Observation of Ceres.]\end{center}
\noindent . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}I likewise observed Ceres on 4. Dec[ember]:
\begin{center}$7^{\mathrm h}10^{\mathrm m}\qquad 2^0\,48'\,9''\qquad 10^0\,57'\,45''.$\end{center}
\noindent The ephemeris thus gives the AR $6'$ too small, the Decl. $3\tfrac34{}'$ too large. . . . .
\begin{center}Braunschweig, 7. December 1804. — [Observation of Juno.]\end{center}
\noindent\hspace*{\parindent}Since my last letter . . . I have not received a single further observation of Juno from elsewhere; yours of 18. Nov. and those from Seeberg of 6. Nov. were thus the last. But as I wished to be able to communicate an improved ephemeris to my astronomical friends, I
\HistoricalFoot{}{34\textsuperscript{*}}
\clearpage\SourceLeaf{273}\HistoricalHead{268}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. PUBLICATIONS AND CORRESPONDENCE.}
\noindent on 4. Dec. once again observed $\BJuno$ myself and compared it repeatedly with 17 Bode and with the $\ast$ following it, of the 7th to 8th magnitude. I myself derived the positions of these stars from the \textit{Hist. Cél.} and thereby found:
\begin{center}\small
Dec. 4.\quad $6^{\mathrm h}43^{\mathrm m}$ mean time\quad AR $359^0\,42'\,17''$\quad D. $10^0\,16'\,3''$.
\end{center}
\noindent The observations agreed fairly well, but any error in the size of the field of view falls entirely on the declination . . . . . .
\begin{center}Braunschweig, 12. February 1805. — [Observations of Juno.]\end{center}
\noindent . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}I myself have observed Juno only twice more, on 26. January and 1. Febr[uary]; on the latter day, strictly speaking, I only saw it, since 240 Ceti Bode, with which I compared it a couple of times, lay too far north for a usable position to be derived from the comparisons.

The observation of 26. January is:
\begin{center}$1805\ \text{Jan.}\ 26.\qquad 7^{\mathrm h}1^{\mathrm m}47^{\mathrm s}\qquad 28^0\,43'\,5''\qquad 2^0\,50'\,53''.$\end{center}
\noindent I have not yet compared this observation, which is based on 5 comp[arisons] with a $\ast$ of the 8th mag[nitude] at $17^0\,58'$, $3^0\,1'$, with the elements. . . . . . .
\begin{center}\small REMARKS.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}On I. — The well-known and influential director of the Seeberg Observatory, v. \textsc{Zach}, received a commission from the King of Preussen for an arc measurement that was to extend from the Bavarian border by way of the Seeberg near Gotha as far as Westfalen and on which he reports in the Monatlichen Correspondenz, volume for 1804. Early in August 1803 he went up the Brocken, from which he gave gunpowder signals almost daily, which were observed from other points for the purpose of longitude determinations. He had also asked \textsc{Gauss} to take part in these observations.

In II, ring micrometer observations of planets made in Braunschweig and not published by \textsc{Gauss} himself are collected.
\begin{flushright}\textsc{Brendel}.\end{flushright}
\endgroup
\begin{center}\rule{.24\linewidth}{.5pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\SourceLeaf{274}
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\begin{center}
{\large [VARIOUS OBSERVATIONS\\IN GÖTTINGEN.]}\\[1em]
POSTHUMOUS PAPERS, PUBLICATIONS AND\\CORRESPONDENCE.
\end{center}
\begin{center}\small
\rule{.92\linewidth}{.35pt}\\
Diary of the astronomical observations at the Royal Observatory in Göttingen.\\
{}[First volume; Begun] November 1808.\\
\rule{.92\linewidth}{.35pt}
\end{center}
\noindent [1. page] 12, 1808 December 18.

\{Emersion of the I. satellite of $\ObsJupiter$, observed by Prof[essor] \textsc{Gauss} with a 10 ft. reflector, lowest magnification
\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{l lrrr}
\raisebox{-.5\normalbaselineskip}{at $22^{\mathrm h}29^{\mathrm m}58^{\mathrm s}$ by the Shelton\}\textsuperscript{[*)]} is in}&Sidereal time&$22^{\mathrm h}$&$31^{\mathrm m}$&$\ObsSec80$\\
&Mean time&4&42&$44{,}7$\textsuperscript{[**)]}.
\end{tabular}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Harding}'s manuscript.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Gauss}'s manuscript.]}\endgroup
\noindent [2. page] 55, 1809 September 4.

The immersion of $\lambda$ Geminorum took place below the horizon; the emersion was observed at the dark but visible limb of the Moon
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{l r|l}
by Dr. \textsc{Schumacher} with&&thus in $\ast$-time $(1^{\mathrm m}\ObsSec{47}{18}+\text{clock time})$\\
\quad the Short&$0^{\mathrm h}28^{\mathrm m}\ObsSec{13}3$&$0^{\mathrm h}30^{\mathrm m}\ObsSec0{48}=13^{\mathrm h}35^{\mathrm m}\ObsSec86$ M. T.\\
by me with the Herschel&$28\;13{,}5$&$30\;0{,}68=13\;35\;8{,}8$\\
by Professor \textsc{Harding}&&\\
\quad with the large Dollond&$28\;14{,}0$&$30\;1{,}18=13\;35\;9{,}3$.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Very good observation\textsuperscript{[***)]}.
\begingroup\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Cf. also the letter from \textsc{Gauss} to \textsc{Olbers} of 12. September 1809 and that to \textsc{Bessel} of the same day.]}\endgroup
\clearpage\SourceLeaf{275}\HistoricalHead{270}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\noindent [3. page] 58, 1809 October 3.

In fair[ly] clear air, although a thick fog spread later, on four occasions Vesta and a star from the \textit{Histoire Céleste} $a$, p. 253, 1797 Febr. 17
\begin{center}\begin{tabular}{c|c|c|c|c}
8&$6^{\mathrm h}56^{\mathrm m}\ObsSec{33}5$&$6^{\mathrm h}57^{\mathrm m}\ObsSec24$&—&$28^0\,57'\,20''$
\end{tabular}\end{center}
\noindent were compared; another unnamed star, $b$, [which] might have been about $15'$ farther north, was also observed. Vesta was of the 8. magnitude
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{r r l|r r|r r}
\multicolumn{3}{c}{$\ObsVesta$}&\multicolumn{2}{c}{$a$}&\multicolumn{2}{c}{$b$}\\\hline
$2^{\mathrm h}\;1^{\mathrm m}53^{\mathrm s}$&$4^{\mathrm m}37^{\mathrm s}$&S[outh]&$4^{\mathrm m}47^{\mathrm s}\mathord{:}\mathord{:}\mathord{:}$&$7^{\mathrm m}25^{\mathrm s}$&$6^{\mathrm m}\;\ObsSec55$&$8^{\mathrm m}\ObsSec{53}5$\\
$13\quad2$&$16\quad1$&&$15\quad50$&$18\quad50{,}5$&$17\quad51$&$19\quad38$\\
$29\quad19$&$30\quad36$&S&$32\quad16$&$33\quad17$&$32\quad41$&$35\quad38$\\
$40\quad25{,}5$&$43\quad23$&&$43\quad14$&$46\quad11$&$44\quad52$&$47\quad21$\\
$55\quad11$&$56\quad53{,}5$&N&$57\quad52$&$59\quad46$&—&—
\end{tabular}
\end{center}
\noindent Reduction of the star $a$ from the \textit{Histoire Céleste} . . . $[\alpha]$ appar. $104^0\,29'\,\ObsArc3{82}$ $[\delta\ \text{app.}]$ $19^0\,50'\,\ObsArc{17}{22}$.
\begin{center}\small
\begin{minipage}[t]{.49\linewidth}\centering
Thus $\ObsVesta$ preceded $a$:\\[.4em]
$\left.\begin{array}{lrrr}
\text{Clock time}&2^{\mathrm h}&28^{\mathrm m}&\ObsSec{12}9\\
\ast\ \mathrm Z.&2&33&16{,}9\\
\mathrm{M.\ Z.}&13&44&3
\end{array}\right\}\ \text{by}\ 2^{\mathrm m}\ObsSec{48}5$\\[.5em]
$[\alpha=]\ 103^0\,46'\,\ObsArc{56}3$
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}\centering
and was farther north than $a$:\\[.4em]
Clock time $2^{\mathrm h}42^{\mathrm m}\ObsSec{59}9:$ [by] $\ObsArc{54}1$\\[3.3em]
$[\delta=]\ 19^0\,51'\,\ObsArc{11}3$.
\end{minipage}
\end{center}
\noindent\hspace*{\parindent}According to the first obs., the star $b$ $16'12''$ N[orth] of $\ObsVesta$; according to the 2. and 4. [observations], $b$ follows $1^{\mathrm m}\ObsSec{24}1$ after $a$.
\medskip\noindent [4. page] 60, 1809 October 4.

Comparison of Vesta with the star $a$ from yesterday
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{r r l|r r l}
\multicolumn{3}{c}{$\ObsVesta$}&\multicolumn{2}{c}{$a$}&\\\cline{1-5}
$1^{\mathrm h}55^{\mathrm m}23^{\mathrm s}$&$58^{\mathrm m}20^{\mathrm s}$&N[orth]&$57^{\mathrm m}13^{\mathrm s}$&$60^{\mathrm m}10^{\mathrm s}$&\\
$2\quad2\quad8$&$2\quad49$&&$3\quad55$&$4\quad43$&\\
$6\quad30$&$9\quad29$&&$8\quad20$&$11\quad18{,}5$&\\
$15\quad48$&$16\quad43$&S&$17\quad40$&$18\quad30$&\\
$30\quad16$&$32\quad19$&N&$32\quad4$&$34\quad11$&[Obs.] Dr. \textsc{Schumacher}.
\end{tabular}
\end{center}
\clearpage\SourceLeaf{276}\HistoricalHead{271}{R}{VARIOUS OBSERVATIONS IN GÖTTINGEN.}
\begin{center}\small
\begin{minipage}[t]{.49\linewidth}\centering
Thus $\ObsVesta$ precedes $a$\\[.4em]
\setlength{\tabcolsep}{2pt}\begin{tabular}{lrrrl}
Clock time&$2^{\mathrm h}$&$2^{\mathrm m}$&$\ObsSec{25}5$&[by] $1^{\mathrm m}\ObsSec{49}9$\\
$\ast$ time&2&7&$32{,}0$&\\
M. Z.&13&14&27&
\end{tabular}\\[.5em]
$[\alpha=]\ 104^0\,1'\,\ObsArc{35}6$
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}\centering
$\ObsVesta$ is farther north than $a$:\\[.4em]
\setlength{\tabcolsep}{2pt}\begin{tabular}{lrrrl}
{}[Clock time]&$2^{\mathrm h}$&$9^{\mathrm m}$&$\ObsSec{22}0$&[by] $\ObsArc{11}7$\\
{}[$\ast$ time]&2&14&$28{,}5$&
\end{tabular}\\[1.7em]
$[\delta=]\ 19^0\,50'\,\ObsArc{28}9$
\end{minipage}
\end{center}
\noindent\hspace*{\parindent}Mira Ceti this evening 5. 6. magnitude.
\clearpage\endgroup

\clearpage\begingroup
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\hypertarget{en-native-276-5}{}
\HistoricalHead{271}{R}{VARIOUS OBSERVATIONS IN GÖTTINGEN.}
\def\ObsMoon{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.04em]{
  \draw (.42,.69) .. controls (-.06,.68) and (-.06,.05) .. (.42,.04);
  \draw (.42,.69) .. controls (.10,.59) and (.10,.14) .. (.42,.04);}}}
\def\ObsCeresR{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.10,.52) .. controls (.22,.76) and (.47,.64) .. (.44,.43) .. controls (.42,.25) and (.23,.22) .. (.13,.33);
  \draw (.19,.34)--(.19,-.05);
  \draw (.05,.10)--(.33,.10);}}}
\noindent [5th page] 98, 1810 August 23.

\{Emersion of No. 130 Tauri Flamst. at the dark limb of the $\ObsMoon$
\begin{center}\begin{tabular}{rrrll}
$23^{\mathrm h}$&$32^{\mathrm m}$&$\ObsSec{37}5$&\textsc{Gauss}&10-foot Herschel\\
&32&$37{,}8$&\textsc{Harding}&5-foot Geffken
\end{tabular}\end{center}
\noindent under a completely clear sky. Very good obs.

At immersion on the bright limb of the $\ObsMoon$, the $\ObsMoon$ quivered too much in the haze at the horizon, so that the star became invisible shortly before immersion.
\begin{center}\begin{tabular}{rr rrr l}
True emersion in $\ast$ time&$=$&$23^{\mathrm h}$&$37^{\mathrm m}$&$\ObsSec{45}{36}$&[G]\\
Mean time&$=$&13&31&$10{,}46$&G\\
&&&&$10{,}8$&H\}\textsuperscript{[*)]}.
\end{tabular}\end{center}
\medskip\noindent [6th page] 109, 1810 September 18.
\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{lrll}
\{Immersion of $\alpha$ Tauri at the bright limb of the $\ObsMoon$&$22^{\mathrm h}19^{\mathrm m}\ObsSec{25}7$&H[\textsc{arding}]&5-foot reflector\\
&$26{,}2$&G[\textsc{auss}]&10-foot reflector
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Emersion of $\alpha$ Tauri at the dark limb of the $\ObsMoon$ $23^{\mathrm h}14^{\mathrm m}\ObsSec{49}0$ G. and H.\}\textsuperscript{[*)]}.
\begin{center}\small\setlength{\arraycolsep}{3pt}
$\begin{array}{lrrrl}
\text{Sidereal time of immersion}&22^{\mathrm h}&25^{\mathrm m}&\ObsSec{41}{07}&\text{\textsc{Harding}}\\
&&25&41{,}37&\text{\textsc{Gerling}}\\
&&25&41{,}57&\text{\textsc{Gauss}}\\
\hfill\text{Emersion}&23&21&4{,}51&\mathrm{H.\ G.\ G.}
\end{array}\quad
\left.\begin{array}{rrr}
10^{\mathrm h}&37^{\mathrm m}&\ObsSec43\\
&&4{,}6\\
&&4{,}8\\
11&32&18{,}7
\end{array}\right\}\begin{array}{l}
\text{\textsuperscript{[**)]}}\\
\mathrm{M.\ Z.}\\
\phantom{\mathrm{M.\ Z.}}\\
\phantom{\mathrm{M.\ Z.}}
\end{array}$
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Harding}'s manuscript.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Gauss}'s manuscript.]}\endgroup
\medskip\noindent [7th page] 126, 1811 Feb. 21.

This evening Ceres was compared twice with two stars of the \textit{Hist. Cél.}, whose observations are given there on pag. 65 as follows:
\clearpage\SourceLeaf{277}\HistoricalHead{272}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. POSTHUMOUS PAPERS AND CORRESPONDENCE.}
\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{lr|c|c|rrr|c|rrr|}
1794 April 25&7&$a$&—&$10^{\mathrm h}$&$28^{\mathrm m}$&$\ObsSec{45}3$&$29'16''$&$22^0$&$3'$&$25''$\\
&9&$b$&&&29&$50{,}5$&&22&5&5
\end{tabular}.
\end{center}
\noindent My observations were as follows:
\begin{center}\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{rr|rr|rr|}
\multicolumn{2}{c}{$a$}&\multicolumn{2}{c}{$\ObsCeresR$}&\multicolumn{2}{c}{$b$}\\
$5^{\mathrm h}47^{\mathrm m}21^{\mathrm s}$&$50^{\mathrm m}7^{\mathrm s}$&$5^{\mathrm h}48^{\mathrm m}30^{\mathrm s}$&$56^{\mathrm m}56^{\mathrm s}$&$48^{\mathrm m}24^{\mathrm s}$&$51^{\mathrm m}\ObsSec{14}8$\\
$51\quad58$&$55\quad4$&$52\quad55$&$56\quad5$&$53\quad8$&$56\quad6$
\end{tabular}.
\end{center}
\medskip\noindent [8th page] 127, 1811 March 1\textsuperscript{[*)]}.

The emersion of $\alpha$ Tauri from behind the bright limb of the Moon
\begin{center}\begin{tabular}{l lrrr}
$8^{\mathrm h}17^{\mathrm m}15^{\mathrm s}$ clock time&Sidereal time&$8^{\mathrm h}$&$22^{\mathrm m}$&$\ObsSec{19}{89}$\\
&M. Z.&9&47&$16{,}4$.
\end{tabular}\end{center}
\medskip\noindent [9th page] 127, 1811 March 7.\textsuperscript{[*)]}.
\begin{center}\small\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{l|l|r|r|}
Immersion of o Leonis at the&&Sidereal time&M. T.\\
\quad dark limb&$10^{\mathrm h}36^{\mathrm m}41^{\mathrm s}$&$10^{\mathrm h}41^{\mathrm m}\ObsSec{45}{52}$&$11^{\mathrm h}42^{\mathrm m}\ObsSec{43}8$\\
Emersion&$11\quad47\quad7$ perhaps $1^{\mathrm s}$ too late&$11\quad52\quad11{,}52$&$12\quad52\quad58{,}2$
\end{tabular}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. also the letter from \textsc{Gauss} to \textsc{Schumacher} of 10 March 1811 and that to \textsc{Olbers} of 12 March 1811; the latter was not found until 1921, in a book belonging to the library of the Kiew Observatory, and was published by \textsc{Grawe} in the Jahresbericht der Neurussischen Naturforschenden Gesellschaft 1921; it will also be reprinted in this volume in the Miscellany section.]}\endgroup
\clearpage\endgroup

\clearpage\begingroup
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\def\ObsJuno{\mathord{\tikz[baseline=-.2ex,x=1em,y=1em,line width=.045em]{
  \draw (.23,.72)--(.23,-.04);
  \draw (.05,.63)--(.41,.39) (.05,.39)--(.41,.63);
  \draw (.06,.13)--(.40,.13);}}}
\hypertarget{en-native-277-10}{}
\HistoricalHead{272}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. POSTHUMOUS PAPERS AND CORRESPONDENCE.}
\noindent [10th page] 134, 1811 May 11.

This evening, under a very clear sky, a search was made for Vesta: a star of the 7th mag[nitude] $1^0$ east of the place, in the ephemeris calculated by Prof[essor] \textsc{Harding} was taken for it and compared with four stars from the \textit{Hist. Cél.}, which appear on pag. 346 as follows:
\begin{center}\begin{tabular}{c|rrr|rrr}
$a$&$16^{\mathrm h}$&$21^{\mathrm m}$&$\ObsSec{14}{21}$&$60^0$&$46'$&$38''$\\
$b$&16&22&$15\;60$&61&8&58\\
$c$&16&22&$35\;90$&60&54&48\\
$d$&16&26&$37\;89$&60&14&24
\end{tabular}\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{rr|rr|rr|rr|rr}
\multicolumn{2}{c}{$a$}&\multicolumn{2}{c}{$b$}&\multicolumn{2}{c}{$c$}&\multicolumn{2}{c}{$\ObsVesta$}&\multicolumn{2}{c}{$d$}\\
$1^{\mathrm h}16^{\mathrm m}26^{\mathrm s}$&—&$16^{\mathrm m}49^{\mathrm s}$&$19^{\mathrm m}24^{\mathrm s}$&$17^{\mathrm m}16^{\mathrm s}$&$19^{\mathrm m}39^{\mathrm s}$&$21^{\mathrm m}22^{\mathrm s}$&$23^{\mathrm m}41^{\mathrm s}$&&\\
&&$28\quad32$&$29\quad28$&&&$32\quad21{,}5$&$34\quad27$&&\\
&&&&&&$49\quad25$&$50\quad22$&$50^{\mathrm m}25^{\mathrm s}$&$52^{\mathrm m}30^{\mathrm s}$
\end{tabular}\end{center}
\clearpage\SourceLeaf{278}\HistoricalHead{273}{R}{VARIOUS OBSERVATIONS IN GÖTTINGEN.}
\noindent From this, approximately
\begin{center}\begin{tabular}{r lrrr}
$\ObsVesta\;10^{\mathrm h}13^{\mathrm m}$ M. T.:&RA&$246^0$&$49'$&$21''$\\
&D&12&29&8.
\end{tabular}\end{center}
\medskip\noindent [11th page] 165, 1812 Feb. 8.

\{This evening Professor \textsc{Gauss} had been unable to find any trace at all of Mira Ceti with his comet seeker\}\textsuperscript{[*)]}.
\medskip\noindent [12th page] 176, 1812 June 3.

This evening it was confirmed that the star taken for Juno on 1 June had been merely a fixed star, as had already been noted on 2 June. I believe, however, that I actually identified Juno this evening, since the configuration of the stars had changed. Accordingly I adopt the following estimated positions of Juno:
\begin{center}\begin{tabular}{lr rrrr}
Jun.&1.&$283^0$&$17'$&$-4^0$&$54'$\\
&2.&283&8&$-4$&52\\
&3.&282&59&$-4$&50.
\end{tabular}\end{center}
\noindent\hspace*{\parindent}The ephemeris thus gives the right asc[ension] $14'$ too small and the declination correctly or a little too far north.

I cannot explain what became of the star seen on 5 May and subsequently found missing\textsuperscript{[**)]}, which lay $16'$ n[orth] and at a right ascension a couple of min. greater.
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Harding}'s manuscript.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Under 5 May one finds the drawing of a] chart for locating Juno[, on which the star later found missing is marked in green.]}\endgroup
\begin{center}\small
\rule{.81\textwidth}{.35pt}\\[.2em]
Monatliche Correspondenz, Volume XXIII, S. 510—511, 1811 May.\\[-.2em]
\rule{.81\textwidth}{.35pt}
\end{center}
\begin{center}
[13.]\quad Extract from two letters by Professor \textsc{Gauss}.\\[.4em]
Göttingen, on 25 Apr. and 12 May 1811.
\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} On 22 April I was so fortunate as actually to find Juno and observe it a couple of times; on the 23rd I had only just enough opportunity to confirm that my supposition was correct; but yesterday I again succeeded in making a couple of observations. Juno is barely of the tenth magnitude.
\HistoricalFoot{XI\textsubscript{1}.}{35}
\clearpage\SourceLeaf{279}\HistoricalHead{274}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\noindent On 27 March I had certainly seen Juno as well. Here are my observations:
\begin{center}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{lr|rrr|rrr|rrr}
\hline\hline
\multicolumn{2}{c|}{1811}&\multicolumn{3}{c|}{Mean T.}&\multicolumn{3}{c|}{RA. $\ObsJuno$}&\multicolumn{3}{c}{S. Decl.}\\\hline\hline
April&22&$9^{\mathrm h}$&$51^{\mathrm m}$&$35^{\mathrm s}$&$216^0$&$41'$&$50''$&$0^0$&$58'$&$16''$\\
&24&10&32&55&216&17&59&0&46&50
\end{tabular}\end{center}
\noindent\hspace*{\parindent}Thus \textsc{Bode}'s ephemeris now gives the right ascension 7 minutes too large, but gives the declinations correctly. My observed declinations are not quite accurate, since the stars were not conveniently situated. This evening Juno comes within $1'$ of a star of the ninth magnitude that is not listed in the \textit{Histoire céleste} and whose position I ask you to determine, since I may compare Juno with it this evening. Its apparent position, as nearly as I have been able to determine it, is:
\begin{center}
RA. $216^0\,6'\,59''$.\quad S. Decl. $0^0\,38'\,39''$.
\end{center}
\noindent Close by is a star of the \textit{Histoire céleste}, whose position I would also like to have determined
\begin{center}
RA. $216^0\,16'\,52''$.\quad S. Decl. $0^0\,34'\,45''$.
\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} Since my last letter I have made the following further observations of Juno:
\begin{center}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{lr|rrr|rrr|rrr}
\hline\hline
\multicolumn{2}{c|}{1811}&\multicolumn{3}{c|}{Mean T.}&\multicolumn{3}{c|}{R. Asc.}&\multicolumn{3}{c}{S. Decl.}\\\hline\hline
April&25&$10^{\mathrm h}$&$19^{\mathrm m}$&$22^{\mathrm s}$&$216^0$&$6'$&$\ObsArc36$&$0^0$&$40'$&$\ObsArc36$\\
&26&10&17&30&215&54&$7{,}3$&0&33&$51{,}5$
\end{tabular}\end{center}
\noindent\hspace*{\parindent}So far I have lacked the time to derive results from them. Since the observations made here may be the only ones this year, it would be extremely important to me to have the most accurate positions possible for the stars compared, especially for the two I already indicated to you last time, on which the last two declinations are based\textsuperscript{*)}.
\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{From four days of observations made with the transit instrument and quadrant I obtained for 19 May 1811 the app. positions of these stars:
\begin{center}\setlength{\tabcolsep}{3pt}
\begin{tabular}{llllll|lllll}
No.&I&RA.&$216^0$&$6'$&$\ObsArc{48}3$&Decl.&S.&$0^0$&$38'$&$\ObsArc{13}0$\\
»&II&»&216&16&$48{,}5$&»&»&0&34&$21{,}6$.
\end{tabular}\end{center}
\noindent\hspace*{\parindent}We are curious to learn whether any other astronomer will have observed Juno. It was not visible a single time through the transit instrument here with its great light-gathering power, even when the wires remained entirely unilluminated.\quad v. \textsc{L[indenau]}.}\endgroup
\clearpage\SourceLeaf{280}\HistoricalHead{275}{R}{VARIOUS OBSERVATIONS IN GÖTTINGEN.}
\noindent\hspace*{\parindent}I have not been able to look for the comet at all on account of moonlight and bad weather. Yesterday, however, I observed Vesta, but have just now made only a rough reduction:
\begin{center}
1811 May 11.\quad $10^{\mathrm h}13^{\mathrm m}$ M. T.\quad $246^0\,49'$ RA.\quad $12^0\,29'$ S. Decl.
\end{center}
\noindent\textsc{Harding}'s ephemeris thus differs by $1^0\,18'$, that of \textsc{Bode} by only $22'$ in RA. The planet is, moreover, easy to see, for it is of the 6th—7th magnitude.
\clearpage\endgroup

\clearpage\begingroup
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\hypertarget{en-native-280-14}{}
\HistoricalHead{275}{R}{VARIOUS OBSERVATIONS IN GÖTTINGEN.}
\begin{center}[14.]\quad \textsc{Gauss} to \textsc{Encke}, Göttingen, 1. December 1816.\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} I am already looking forward to your paper\textsuperscript{[*)]} on the comet of 1812. I have looked in the diary [of the observatory]; there will not be much that you will be able to use. I observed it on only one night, on 8. Sept. [1812] at $2^{\mathrm h}45^{\mathrm m}$ sidereal time, when I brought it and two stars from the \textit{Hist. céleste}
\begin{center}\begin{tabular}{llrrr}
A.&p. 52&$8^{\mathrm h}$&$31^{\mathrm m}$&$\ObsSec{52}5$\\
B.&p. 216&$8^{\mathrm h}$&$33^{\mathrm m}$&$\ObsSec8{5}$
\end{tabular}\end{center}
\noindent into comparison:
\begin{center}\begin{tabular}{llllrr}
after A&followed&the&comet&$4^{\mathrm m}$&$\ObsSec4{375}$\\
» B&»&»&»&$3^{\mathrm m}$&$\ObsSec9{75}$;
\end{tabular}\end{center}
\noindent I have not yet calculated the difference in declination\textsuperscript{[**)]}. If you would kindly reduce the apparent positions of these stars, I will then determine the positions of the comet precisely for you, taking into account the value of each comparison. Professor \textsc{Harding} observed the comet on 13. and 14. September with the small Dollond. Unfortunately, the notebook of my obs[ervations], in which its field of view is determined and which
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Lindemann} and \textsc{Bohnenberger}, Zeitschrift für Astronomie, Bd. II, S. 377 (1816).]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{In the \textit{Tagebuch der Sternwarte}, II. Bd., S. 1, the result of the observation is given as follows:]
\begin{center}\begin{tabular}{llrrr}
$2^{\mathrm h}44^{\mathrm m}\ObsSec{49}9$ sidereal time&AR.&$129^0$&$12'$&$\ObsArc{30}5$\\
&Decl.&14&54&$42{,}1$.
\end{tabular}\end{center}}\endgroup
\HistoricalFoot{}{35\textsuperscript{*}}
\clearpage\SourceLeaf{281}\HistoricalHead{276}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\noindent was mislaid during my move, I have not yet been able to find again. If in the meantime you would first reduce the stars, I will shortly calculate those observations as well. Unfortunately, they are simply teeming with clerical errors, some of which will have to be worked out by conjecture.\ \mbox{. . .}

\noindent [Communications on \textsc{Harding}'s observations follow.]
\begin{center}[15.]\quad \textsc{Gauss} to \textsc{Encke}, Göttingen, 3. March 1817.\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} You will already have received the reduction of the 1812 comet observations made here from Mr. von \textsc{Lindenau} quite some time ago\textsuperscript{[*)]}.\ \mbox{. . . . . .}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The communication in question to v. \textsc{Lindenau}, apparently by letter, is not extant; the observations (cf. the preceding letter) have not been published.]}\endgroup
\begin{center}[16.]\quad \textsc{Gauss} to \textsc{Gerling}, Göttingen, 29. May 1818.\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} In the future, I hope, no planetary opposition will go unobserved by me. This time it was too late for Vesta. I hope you already have other good observations. I observed it only once. You might include my result in the comparison, though I attach little weight to it, since the circle was still being adjusted at the time; it is as follows:
\begin{center}\begin{tabular}{llrrr}
1818 April 20.\quad $11^{\mathrm h}25^{\mathrm m}\ObsSec{38}4$ M. Z.&AR. $=$&$199^0$&$47'$&$\ObsArc{28}8$\\
&D. $=$&$+5$&20&$17{,}3$.
\end{tabular}\end{center}
\noindent\hspace*{\parindent}Since the circle deviated somewhat from the meridian, you will find that the time of culmination differs slightly from the AR. converted into sidereal time. At present the circle is in the meridian to within a couple of tenths of a second of time. In the next few days I will begin the observations for the opposition of Uranus.
\begin{center}[17.]\quad \textsc{Gauss} to \textsc{Encke}, Göttingen, 1819 Feb. 25.\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} My observations [of Pallas] are not really to my satisfaction, because I could not properly illuminate my overly fine wires, and only the \textls[120]{three complete ones} deserve confidence\textsuperscript{[**)]}
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{The two observations of 31. August and 4. September were published by \textsc{Gauss}, Astronomisches Jahrbuch für 1821, Werke VI, S. 416.]}\endgroup
\clearpage\SourceLeaf{282}\HistoricalHead{277}{R}{VARIOUS OBSERVATIONS IN GÖTTINGEN.}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{llr l rrr rrr l}
{}[1818]&Aug.&31.&$12^{\mathrm h}25^{\mathrm m}\ObsSec8{7}$&$345^0$&$49'$&$\ObsArc{45}1$&$+2^0$&$23'$&$\ObsArc2{4}$&\\
&Sept.&1.&—&\multicolumn{3}{c}{—}&$+2$&10&$22{,}9$&$\mathord{:}\,\mathord{:}\,\mathord{:}$\\
&&4.&$12\quad6\quad26{,}8$&345&5&$5{,}8$&$+1$&32&$43{,}4$&\\
&&10.&—&\multicolumn{3}{c}{—}&$+0$&14&$9{,}2$&$\mathord{:}$\\
&&12.&—&\multicolumn{3}{c}{—}&$-0$&12&$33{,}3$&$\mathord{:}\,\mathord{:}$\\
&&13.&—&\multicolumn{3}{c}{—}&$-0$&25&$43{,}0$&$\mathord{:}\,\mathord{:}$\\
&&17.&$11\quad5\quad37{,}5$&342&39&$4{,}8$&$-1$&19&$29{,}5$.&
\end{tabular}\end{center}
\begin{center}[18.]\quad \textsc{Gauss} to \textsc{Olbers}; Göttingen, 9. October 1825.\end{center}
\begin{center}\small
\rule{.92\textwidth}{.35pt}\\[.2em]
\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II\textsubscript{2}, Berlin 1909, S. 428.\\[-.2em]
\rule{.92\textwidth}{.35pt}
\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} I have tried twice to observe it [the comet 1825 IV] in the meridian, but the observations are not worth much, for however pretty it now appears to the naked eye, it looks wretched even at the mer[idian] circle's lowest magnification, 80-f[old], and with the very slightest illumination, which blots it out altogether.

Here are the observations
\begin{center}\begin{tabular}{lr rrr rrr}
1825 Oct.&4.&$38^0$&$0'$&$50''$&$-14^0$&$6'$&$18''$\\
&6.&34&3&$42$\textsuperscript{[*)]}&$-18$&16&57.
\end{tabular}\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{This number has been corrected on the basis of the subsequent letter from \textsc{Olbers} to \textsc{Gauss} of 12. October; cf. also the letter from \textsc{Gauss} to \textsc{Schumacher} of 21. November.]}\endgroup
\begin{center}[19.]\quad \textsc{Gauss} to \textsc{Schumacher}, Göttingen, 25. June 1831.\end{center}
\begin{center}\small
\rule{.92\textwidth}{.35pt}\\[.2em]
Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, Altona 1860—65, II, S. 264.\\[-.2em]
\rule{.92\textwidth}{.35pt}
\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} During the recent stellar occultation I could not see the emersion because of clouds. I did, however, observe the immersion very well:

Immersion of $\gamma$ Librae at the dark limb of the Moon
\begin{center}1831 June 21.\quad $16^{\mathrm h}8^{\mathrm m}\ObsSec{23}4$\quad sidereal time.\end{center}
\clearpage\SourceLeaf{283}\HistoricalHead{278}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\begin{center}[20.]\quad \textsc{Gauss} to \textsc{Schumacher}, Göttingen, 27. September 1835.\end{center}
\begin{center}\small
\rule{.92\textwidth}{.35pt}\\[.2em]
Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, Altona 1860—65, II, S. 421.\\[-.2em]
\rule{.92\textwidth}{.35pt}
\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} I observed the comet [1835 III Halley] again for the first time after the moonlight:
\begin{center}\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{lrrr l lrrr}
1835 Sept. 21.&$11^{\mathrm h}$&$25^{\mathrm m}$&$26^{\mathrm s}$&M. Z.&Decl[ination] $=$&$30^0$&$33'$&$\ObsArc5{6}$\\
&11&29&25&&R[ight] A[scension] $=$&93&33&$20{,}0$
\end{tabular}\end{center}
\noindent without yet taking refraction into account in the reduction.
\clearpage\endgroup

\clearpage\begingroup
\hypertarget{en-native-283-21}{}
\HistoricalHead{278}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\begin{center}[21.]\quad \textsc{Gauss} to \textsc{Olbers}, 11. November 1835.\end{center}
\begin{center}\small
\rule{.92\textwidth}{.35pt}\\[.2em]
\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II\textsubscript{2}, Berlin 1909, S. 628.\\[-.2em]
\rule{.92\textwidth}{.35pt}
\end{center}
\noindent\begin{minipage}[t]{.16\textwidth}
\vspace*{7\baselineskip}
\centering
\GaussFigure{e-040}{\begin{tikzpicture}[x=.167pt,y=-.167pt,line cap=round,line join=round]
\draw[line width=1.2pt] (0,560)
 .. controls (43,417) and (99,199) .. (161,63)
 .. controls (187,10) and (213,-6) .. (239,1)
 .. controls (295,10) and (329,68) .. (341,150)
 .. controls (353,249) and (345,359) .. (334,458);
\draw[line width=1.25pt] (237.7,132.3) ellipse[x radius=1.9pt,y radius=1.85pt];
\fill (235,89.3) ellipse[x radius=.80pt,y radius=.57pt];
\fill (251.3,88) ellipse[x radius=.66pt,y radius=.58pt];
\fill[rotate around={22:(268,91)}] (268,91) ellipse[x radius=1.03pt,y radius=.53pt];
\fill[rotate around={39:(218,93.3)}] (218,93.3) ellipse[x radius=.89pt,y radius=.66pt];
\fill[rotate around={28:(225.3,101.7)}] (225.3,101.7) ellipse[x radius=.87pt,y radius=.46pt];
\draw[line width=.28pt] (220,96)--(223.7,99.8);
\fill (201.3,102.3) ellipse[x radius=.83pt,y radius=.61pt];
\fill (211.7,105) ellipse[x radius=.43pt,y radius=.42pt];
\fill (244,99.7) ellipse[x radius=.76pt,y radius=.65pt];
\fill[rotate around={24:(259,102.7)}] (259,102.7) ellipse[x radius=1.00pt,y radius=.60pt];
\fill (221,111.7) ellipse[x radius=.59pt,y radius=.58pt];
\fill (236,110.7) ellipse[x radius=.55pt,y radius=.54pt];
\fill (252,114) ellipse[x radius=.82pt,y radius=.70pt];
\fill (190.7,114.3) ellipse[x radius=.80pt,y radius=.57pt];
\fill (205,116) ellipse[x radius=.75pt,y radius=.78pt];
\fill (185,127.7) ellipse[x radius=.91pt,y radius=.77pt];
\fill (200.3,129) ellipse[x radius=.81pt,y radius=.90pt];
\fill (214.7,129) ellipse[x radius=.67pt,y radius=.91pt];
\end{tikzpicture}}

\end{minipage}\hfill
\begin{minipage}[t]{.80\textwidth}
\setlength{\parindent}{1.2em}
\noindent\hspace*{\parindent}\mbox{. . . . . .} I have been able to observe the comet [1835 III Halley] only a few times; during the favorable period, too, I saw it only once, when there was something very striking about its appearance. There was (on 12. Oct., I believe, but at this moment I am writing only from memory) a very bright and \textls[120]{very} small nucleus, which, however, had a fan-shaped projection toward the vertex of the parabolic tail, though not exactly in that direction but somewhat to one side, roughly like a circular sector of $120^0$, much brighter than the tail material, but much fainter than the nucleus, and rather \textls[120]{reddish yellow}, whereas the nucleus was whitish yellow. Unfortunately I observed this for only a few minutes, since my intention of paying quite special attention to it on later evenings was thwarted by the persistently unfavorable weather. Thus I do not know at all what to make of it. Dr. \textsc{Goldschmidt} and my daughter saw it in exactly the same way as I did. The great brightness of the nucleus gave me hope of being able to see the comet in \textls[120]{daylight}; I have watched for it several times on the meridian, but always in vain, although the air was also somewhat hazy each time.
\end{minipage}
\clearpage\endgroup

\clearpage\begingroup
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\SourceLeaf{284}\HistoricalHead{279}{R}{VARIOUS OBSERVATIONS IN GÖTTINGEN.}
\noindent [22.]
\begin{center}\small
\rule{.78\textwidth}{.35pt}\\[.2em]
Astronomische Nachrichten, Volume XV, Nr. 345, S. 167.\\[-.2em]
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent\hspace*{\parindent}\{Stellar occultation in Göttingen\textsuperscript{[*)]}. — Court Councillor \textsc{Gauss} has communicated to me the following occultation of the star $57\,\delta$ Arietis, as observed by him:
\begin{center}\begin{tabular}{llrrrl}
1837 December 9.&Immersion&$5^{\mathrm h}$&$2^{\mathrm m}$&$\ObsSec{57}0$&M. Z.\\
&Emersion&5&20&$13{,}0$.&
\end{tabular}\end{center}
\noindent\hspace*{\parindent}He considers the immersion very good and the emersion unreliable.\}
\begin{center}\small
\rule{.78\textwidth}{.35pt}\\[.2em]
Astronomische Nachrichten, Volume XXI, Nr. 494, S. 221.\\[-.2em]
\rule{.78\textwidth}{.35pt}
\end{center}
\begin{center}[23.]\quad (\textsc{Gauss} to \textsc{Schumacher}) Göttingen 1844 January 2.\end{center}
\noindent\hspace*{\parindent}I first saw the comet [1843 III] on the 1st of December and observed it with the ring micrometer on several of the following evenings; the observations, however, have not yet been reduced, since I have not yet determined the diameters of the micrometer rings precisely. I can communicate only the last, that of the 13th of December, since the uncertainty remaining in those diameters has less influence on the determination of declination. A star of the 9th magnitude from \textsc{Bessel}'s zone 47 served for comparison, and Dr. \textsc{Goldschmidt} found its apparent position for that evening to be
\begin{center}$78^0\,38'\,51''\,6\qquad+3^0\,40'\,12''\,2$\end{center}
\noindent by calculation. The comet follows
\begin{center}at $9^{\mathrm h}43^{\mathrm m}13^{\mathrm s}\,7$ m. Z. by $\ObsSec{25}{86}$,\end{center}
\noindent hence
\begin{center}AR $=78^0\,45'\,19''\,5$\end{center}
\noindent and was
\begin{center}at $9^{\mathrm h}35^{\mathrm m}50^{\mathrm s}\,9$ m. Z. farther south by $0'\,47''\,5$,\end{center}
\noindent hence
\begin{center}Decl. $=+3^0\,39'\,24''\,7$\textsuperscript{[**)]}.\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. the letter to \textsc{Schumacher} of 22. December 1837.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{For the more precise reduction of this observation see Astron. Nachr., Volume XXI, S. 238 (Werke VI, S. 465), but the printed version in Werke VI contains a misprint (1842 instead of 1843).]}\endgroup
\clearpage\SourceLeaf{285}\HistoricalHead{280}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\begin{center}\small
\rule{.96\textwidth}{.35pt}\\[.2em]
Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, Altona 1860—65, IV. S. 208, V. S. 228, 247.\\[-.2em]
\rule{.96\textwidth}{.35pt}
\end{center}
\begin{center}[24.]\quad \textsc{Gauss} to \textsc{Schumacher}, Göttingen, 10. January 1844.\end{center}
\noindent\hspace*{\parindent}Only yesterday evening \mbox{. . . . .} did I see the comet [1843 III] again, after it had been continuously overcast for almost four full weeks. But even yesterday evening the spot in question was visible only at times between clouds. I was able to make only a single comparison with a star of the 9th magnitude, which followed the comet about 8 minutes to the south. The transit was unusable for declination: the right ascension was found to be
\begin{center}1844 Jan. 9.\quad $8^{\mathrm h}57^{\mathrm m}19^{\mathrm s}$\quad AR. $=77^0\,5'\,\ObsArc{30}8$\end{center}
\noindent about $1\frac12$ minutes greater than the elements give. After an interval of a full month since the last observations on which the elements are based, this is all one can expect. In declination too, the elements will be in error by at most a couple of minutes. The comet was \textls[120]{very} faint, perhaps partly owing to the unfavorable atmospheric conditions.\linebreak
\mbox{. . . . . .}
\begin{center}[25.]\quad \textsc{Gauss} to \textsc{Schumacher}, Göttingen, 4. November 1846.\end{center}
\noindent\hspace*{\parindent}I do not fail to communicate to you \mbox{. . . . .} another meridian observation of the trans-Uranian planet:
\begin{center}\begin{tabular}{llrrr}
1846 Nov. 3.\quad $7^{\mathrm h}0^{\mathrm m}\ObsSec{50}7$ M. Z.&G. A. $=$&$327^0$&$50'$&$\ObsArc3{5}$\\
&Declination $=$&$-13$&34&$13{,}1$.
\end{tabular}\end{center}
\noindent\hspace*{\parindent}The observations still agree well with a circular orbit (radius $=29{,}932$); however, nothing can yet be inferred from this about how small the ellipticity is.
\begin{center}[26.]\quad \textsc{Gauss} to \textsc{Schumacher}, Göttingen, 1. December 1846.\end{center}
\noindent\hspace*{\parindent}I send you \mbox{. . . . .} here one more meridian observation of the new planet [Neptune], which, however, will not be quite as good as the earlier ones, since the planet could be seen only with difficulty in the somewhat hazy air.
\begin{center}\begin{tabular}{llrrr}
1846 Nov. 30.\quad $5^{\mathrm h}15^{\mathrm m}\ObsSec{20}6$&G. A. $=$&$327^0$&$59'$&$\ObsArc8{7}$\\
&Declination $=$&$-13$&30&$52{,}4$.
\end{tabular}\end{center}
\clearpage\SourceLeaf{286}\HistoricalHead{281}{R}{VARIOUS OBSERVATIONS IN GÖTTINGEN.}
\begin{center}\textbf{REMARKS.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}In the \textit{observatory diary}, which is among the posthumous papers and covers in two volumes the periods from 3. November 1808 to 8. October 1818 and from 30. October 1820 to 15. April 1822, though with interruptions, the observations made at the observatory in Göttingen are entered, at first fairly regularly and later more sporadically, often together with their reduction. The observations of the earlier period were made chiefly by \textsc{Harding}, in particular with the mural quadrant, and those of the later period chiefly by \textsc{Gauss}, in part also by \textsc{Gauss}'s pupils and guests. Only some of them have been reduced and published. In Nr. 1—12 are reproduced from the \textit{diary} those as yet unpublished observations by \textsc{Gauss} whose reduction could be taken from the book.

In the printed version the original form of the entries has been reproduced to afford an insight into the distinctive character of the \textit{diary}. The following were omitted here: an observation of Ceres from 1809 August 10., an eclipse of Jupiter's 1st moon on 5. February 1810, an observation of the comet 1811 I., an occultation of a star in Taurus on 16. December 1812, as well as several others, particularly with the mural quadrant, because the reduction was missing or incomplete. One may consult the essay on \textsc{Gauss}'s astronomical work, Werke XI\textsubscript{2}.

Notes 13.—26. concern observations that have not previously been printed in the Werke, in particular such observations from the correspondence as \textsc{Gauss} himself did not publish.
\begin{flushright}\textsc{Brendel}.\end{flushright}
\endgroup
\begin{center}\rule{.24\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\providecommand{\ReichenbachGreek}{}
\GaussNewcommand{\ReichenbachBeta}{\text{\ReichenbachGreek ϐ}}
\SourceLeaf{287}\NoSourceHead
\begin{center}\large
OBSERVATIONS WITH\\
A 12-INCH REICHENBACH\\
CIRCLE FOR DETERMINING THE POLAR ALTITUDE\\
OF THE [OLD] GÖTTINGEN OBSERVATORY.
\end{center}
\begin{center}\small
\rule{.78\textwidth}{.35pt}\\[.2em]
Monatliche Correspondenz, Volume XXVII, S. 481—484, 1813 May.\\[-.2em]
\rule{.78\textwidth}{.35pt}
\end{center}
\begin{center}\textls[120]{From a letter of Mr. Prof. \textsc{Gauss}.}\quad Göttingen, 18 May 1813.\end{center}
\noindent\hspace*{\parindent}You know, dearest friend, what accidental obstacles delayed until the middle of March the beginning of the astronomical observations with the splendid \textsc{Reichenbach} circle which our observatory received toward the end of last year. I now have the pleasure of communicating to you the first fruits of my observations, which have as their purpose the determination of the polar altitude of the observatory. On the south side of the meridian, where I have not yet been able to give the circle a mounting as firm as the one it now has for the north side, no observations have yet been made.
\begin{center}
Zenith distances of the pole star at the lower culmination.
\medskip
\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{r|c|c|c|c|c}
\hline\hline
1813&\begin{tabular}{@{}c@{}}Apparent zenith distance\\at the lower culmin.\end{tabular}&\begin{tabular}{@{}c@{}}No. of\\obs.\end{tabular}&Barometer&\begin{tabular}{@{}c@{}}Thermo-\\meter\end{tabular}&\begin{tabular}{@{}c@{}}Re-\\fraction\end{tabular}\\
\hline\hline
March 20.&$40^0\,8'\,\ObsArc{35}{64}$&10&$27\,\mathrm Z\quad8\mathord{\overset{\mathrm l}{,}}9$&$+2\mathord{\overset{0}{,}}5$&$\ObsArc{49}{84}$\\
22.&$35{,}14$&18&$27\qquad8{,}3$&$+1{,}25$&$50{,}05$\\
26.&$33{,}67$&18&$28\qquad1{,}2$&$+0{,}5$&$51{,}01$\\
31.&$38{,}60$&18&$27\qquad5{,}7$&$+5{,}5$&$48{,}70$\\
April 3.&$38{,}05$&18&$27\qquad7{,}8$&$+1{,}75$&$49{,}86$\\
7.&$41{,}05$&32&$27\qquad10{,}3$&$+5{,}5$&$49{,}39$\\
8.&$39{,}94$&22&$27\qquad9{,}9$&$+8{,}25$&$48{,}65$
\end{tabular}\endgroup
\end{center}
\clearpage\SourceLeaf{288}\HistoricalHead{283}{R}{OBSERVATIONS WITH A 12-INCH REICHENBACH CIRCLE.}
\noindent From this, therefore:
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{r|c|c|c}
\hline\hline
1813&\begin{tabular}{@{}c@{}}True zenith distance\\of the pole star\end{tabular}&\begin{tabular}{@{}c@{}}Apparent\textsuperscript{[*)]}\\polar distance\end{tabular}&Polar altitude\textsuperscript{[*)]}\\
\hline\hline
March 20.&$40^0\,9'\,\ObsArc{25}{48}$&$1^0\,41'\,\ObsArc{20}{34}\;(\ObsArc{19}{63})$&$51^0\,31'\,\ObsArc{54}{86}\;(\ObsArc{54}{15})$\\
22.&$25{,}19$&$20{,}92\;(20{,}24)$&$55{,}73\;(55{,}05)$\\
26.&$24{,}68$&$22{,}09\;(21{,}48)$&$57{,}41\;(56{,}80)$\\
31.&$27{,}33$&$23{,}58\;(23{,}02)$&$56{,}25\;(55{,}69)$\\
April 3.&$27{,}91$&$24{,}46\;(23{,}93)$&$56{,}55\;(56{,}02)$\\
7.&$30{,}44$&$25{,}64\;(25{,}16)$&$55{,}20\;(54{,}72)$\\
8.&$28{,}59$&$25{,}92\;(25{,}46)$&$57{,}33\;(56{,}87)$\\
\multicolumn{3}{l}{Mean of 136 observations}&$51^0\,31'\,\ObsArc{56}{20}\;(\ObsArc{55}{64})$.
\end{tabular}\endgroup
\end{center}
\noindent\hspace*{\parindent}In the computation of these observations, the polar distance of $\alpha$ in the Little Bear for the beginning of 1812
\[=1^0\,41'\,\ObsArc{41}{74}\]
\noindent is taken as the basis\textsuperscript{**)}. Mr. \textsc{Pond}, with the new \textsc{Troughton} circle at Greenwich, has for the same epoch
\begin{center}\begin{tabular}{ll}
from summer observations&$=1^0\,41'\,\ObsArc{41}{60}$\\
from winter observations&$=1\quad41\quad41{,}00$
\end{tabular}\end{center}
\noindent found it; the Paris astronomers have obtained with the three-foot \textsc{Reichenbach} circle:
\[1^0\,41'\,\ObsArc{41}{19}.\]
\noindent\hspace*{\parindent}Finally, from the computed results which Mr. von \textsc{Zach} derived from \textsc{Oriani}'s observations and communicated in Mon. Corresp. Bd. XXVII, S. 110, there follows a decrease of the polar distance relative to von \textsc{Zach}'s own determination by $\ObsArc{0}{77}$, hence for $1812=1^0\,41'\,\ObsArc{40}{97}$. The mean of von \textsc{Zach}'s, \textsc{Pond}'s and \textsc{Oriani}'s determinations and those of the French astronomers would thus be
\[1^0\,41'\,\ObsArc{41}{30}\]
\noindent agreeing exactly with the mean of \textsc{Pond}'s results, according to which the above polar altitude would have to be decreased by $\ObsArc{0}{44}$. The reduction to the center of the observatory further amounts to $-\ObsArc{0}{16}$; we thus have the polar altitude of the Göttingen
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The numbers in brackets were entered by hand by \textsc{Gauss} in his own copy.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotetext{As I had adopted it from a combination of Mr. von \textsc{Zach}'s latest value for 1810 with the determinations of \textsc{Méchain} and \textsc{Delambre}.}\endgroup
\HistoricalFoot{}{$36^{*}$}
\clearpage\SourceLeaf{289}\HistoricalHead{284}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. PUBLICATIONS AND CORRESPONDENCE.}
\noindent observatory $=51^0\,31'\,\ObsArc{56}{04}$ or $=51^0\,31'\,\ObsArc{55}{60}$ $(51^0\,31'\,\ObsArc{55}{48})$ according as we adopt for the declination of the pole star merely Mr. von \textsc{Zach}'s determination or the mean of four astronomers. \textsc{Mayer}'s determination of this polar altitude would accordingly be only $2''$ or $\ObsArc{1}{6}$ too small.

I have not included in this series the observations of three other evenings, because these were my \textls[120]{very first} attempts; meanwhile these too agree most beautifully; they are the following:
\begin{center}\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{rrrlr}
1813&March&14.&Four zenith distances of the pole star \textls[120]{outside}&\\
&&&\quad the culmination give polar altitude\quad\mbox{. . . . . .}&$51^0\,31'\,\ObsArc{56}{57}$\\[.3em]
»&»&15.&Zenith distance of $\ReichenbachBeta$ Cephei at the lower&\\
&&&\quad culmination 4 observations.\,\mbox{. . . . . . .}&$56{,}14$\\[.3em]
»&»&17.&Zenith distance of $\ReichenbachBeta$ Cephei at the lower&\\
&&&\quad culmination 6 observations.\,\mbox{. . . . . . .}&$54{,}77$\\[-.4em]
\multicolumn{5}{r}{\rule{1.35in}{.35pt}}\\[-.2em]
\multicolumn{4}{r}{Mean of 14 observations}&$51^0\,31'\,\ObsArc{55}{68}$.
\end{tabular}\endgroup\end{center}
\noindent\hspace*{\parindent}The observations of the 14th were made at such hour angles that the declination had little influence on the computation; concerning the manner of computation I shall explain myself in more detail on another occasion. The pole star is a point so well determined in the firmament that one can use it at any hour with equal precision for latitude determinations; indeed, I believe that with regard to \textls[120]{the observing} it would be still more advantageous always to observe it at a considerable distance from the meridian. As is well known, the observer and the person who sets the spirit level always disturb each other somewhat, and indeed more so when an object of entirely or almost entirely constant altitude is observed, whereas when the altitude is increasing or decreasing, the observer, as soon as the level stands well, can attain the \textls[120]{sharpest} bisection by \textls[120]{waiting}. The observations at the culmination have only the advantage of a shorter, simpler computation and of independence from the right ascension of the star; the latter, however, is so well determined that the error arising from it may be regarded as $0$; moreover, one also avoids it if one makes two \textls[120]{sets} of observations at approximately equal intervals before and after the culmination. But more on this in detail another time. The declination of $\ReichenbachBeta$ Cephei is adopted according to \textsc{Piazzi}.
\begin{center}\rule{.31\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{290}\NoSourceHead
\begin{center}\Large ON THE CIRCLE MICROMETER.\par\bigskip\large\textls[120]{CORRESPONDENCE.}\end{center}
\begin{center}\small
\rule{\textwidth}{.35pt}\\[.2em]
[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II\textsubscript{1}, Berlin 1900, S. 402. 409 and II\textsubscript{2}, Berlin 1909, S. 69.]\\[-.2em]
\rule{\textwidth}{.35pt}
\end{center}
\begin{center}\textsc{Gauss} to \textsc{Olbers}, Göttingen, 5. January 1808.\end{center}
\noindent\mbox{. . . . . . . . . . . . . . .}\par
\noindent\hspace*{\parindent}My method for the reduction of circle micr[ometer-]observat[ions] with allowance for refraction is based on the fact that the circular field of view shows a portion of the sky that may be regarded as elliptical: the major axis of this ellipse lies in the vertical circle; this assumption departs from the truth by only an imperceptible amount. Let
\begin{center}\begin{tabular}{rl}
$2r$&be the true radius of the field of view,\\
$2kr$&the major (vertical) axis of the ellipse,\\
$2hr$&the minor (horizontal) axis of the ellipse,
\end{tabular}\end{center}
\noindent then $h$, $k$ will be factors depending on the altitude, slightly greater than $1$. If, for the star appearing at the center of the telescope, one sets the true zenith distance $=z$ and the apparent one $=z'=z-\rho$, then one has (to sufficient accuracy):
\[
k=\frac{dz}{dz'}=\frac{1}{1-\dfrac{d\rho}{dz}},\qquad h=\frac{\sin z}{\sin z'}\mathpunct{\cdot}
\]
\noindent\hspace*{\parindent}If one now sets $\surd\bigl(1-\frac{hh}{kk}\bigr)=\lambda$ (where $\lambda$ will denote the eccentricity of the ellipse), then one has the following formulas:
\begin{center}\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lr@{}}
Times of ingress and egress (in seconds)\quad\mbox{. . . . . . . . . . . . .}&$t,t'$\\
\multicolumn{2}{@{}l@{}}{Time at which the $\ast$ and the center of the telescope have the same hour-}\\
\quad angle\quad\mbox{. . . . . . . . . . . . . . . . . . . . . . . . . .}&$\Theta$\\
Declination of the cen[te]r\quad\mbox{. . . . . . . . . . . . . . . . . . . . . .}&$D$\\
\quad »\quad »\quad star\,\mbox{. . . . . . . . . . . . . . . . . . . . . . . .}&$\delta$\\
Position angle (positive westward)\,\mbox{. . . . . . . . . . . . . . . . . . . . .}&$p$
\end{tabular}\endgroup\end{center}
\[\frac{2rh}{15}=R.\]
\clearpage\SourceLeaf{291}\HistoricalHead{286}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\noindent\hspace*{\parindent}If one sets
\[\mathrm{I.}\quad\frac{(t'-t)\cos\delta}{R}\surd(1-\lambda\lambda\sin p^2)=\cos\psi\]
\noindent then one has
\begingroup\small
\[\mathrm{II.}\quad\delta=D\pm kr\sin\psi\surd(1-\lambda\lambda\sin p^2)=D\pm\frac{k}{h}\cdot hr\sin\psi\surd(1-\lambda\lambda\sin p^2)\]
\[\mathrm{III.}\quad\Theta=\tfrac12(t+t')+\frac{\delta-D}{15\cos\delta}\cdot\frac{\lambda\lambda\sin p\cos p}{1-\lambda\lambda\sin p^2}\mathpunct{\cdot}\]
\endgroup
\noindent $h$ may be regarded as constant for all altitudes; I find
\[\begin{array}{rclll}
\log h&=&0{,}00012&\text{from }z=0^0&\text{to }82^0\\
\log h&=&0{,}00011&\text{from }z=83^0&\text{to }85^0\\
\log h&=&0{,}00010&\text{for }z=86^0&\\
\log h&=&0{,}00009&\text{for }z=87^0.&
\end{array}\]
\noindent Thus only a table for $\frac{k}{h}$ and $\lambda$ is required; here is one, hastily calculated:
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.13}
\begin{tabular}{r|r|r||r|r|r||r|r|r||r|r|r}
\hline\hline
$z$&$\log\frac{k}{h}$&$\log\lambda$&$z$&$\log\frac{k}{h}$&$\log\lambda$&$z$&$\log\frac{k}{h}$&$\log\lambda$&$z$&$\log\frac{k}{h}$&$\log\lambda$\\[.2em]
\hline\hline
$0^0$&$0{,}00000$&$-\infty$&$22^0$&$0{,}00002$&$7{,}982$&$44^0$&$0{,}00011$&$8{,}360$&$66^0$&$0{,}00061$&$8{,}723$\\
1&&$6{,}618$&23&2&$8{,}003$&45&12&375&67&67&743\\
2&&$6{,}919$&24&2&024&46&13&390&68&73&764\\
3&&$7{,}095$&25&3&044&47&14&405&69&81&786\\
4&&220&26&3&064&48&15&420&70&$0{,}00090$&808\\
5&&317&27&3&083&49&16&435&71&$0{,}00100$&832\\
6&&397&28&3&101&50&17&451&72&112&856\\
7&&463&29&4&119&51&19&466&73&126&882\\
8&&523&30&4&137&52&20&481&74&143&908\\
9&&575&31&4&154&53&21&497&75&162&936\\
10&&622&32&5&171&54&23&513&76&186&966\\
11&$0{,}00000$&664&33&5&188&55&25&529&77&215&$8{,}997$\\
12&$0{,}00001$&703&34&6&204&56&27&545&78&251&$9{,}030$\\
13&&739&35&6&220&57&29&561&79&295&065\\
14&&772&36&6&236&58&31&578&80&353&104\\
15&&804&37&7&252&59&34&595&81&425&144\\
16&&833&38&7&268&60&36&612&82&519&187\\
17&&861&39&8&283&61&39&629&83&651&235\\
18&&887&40&9&299&62&43&647&84&$0{,}00836$&288\\
19&$0{,}00001$&912&41&$0{,}00009$&314&63&47&665&85&$0{,}01081$&$9{,}343$\\
20&$0{,}00002$&937&42&$0{,}00010$&329&64&51&684&&&\\
21&$0{,}00002$&$7{,}960$&43&$0{,}00011$&$8{,}345$&65&$0{,}00055$&$8{,}703$&&&
\end{tabular}\endgroup\end{center}
\clearpage\endgroup

\clearpage\begingroup
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\SourceLeaf{292}\HistoricalHead{287}{R}{ON THE RING MICROMETER.}
\begin{center}\textsc{Gauss} to \textsc{Olbers}, Göttingen, 11. February 1808.\end{center}
\noindent\mbox{. . . . . . . . . . . . . . .}\par
\noindent\hspace*{\parindent}I do not know \textsc{Bessel}'s method\textsuperscript{[*)]} of reducing ring-micrometer observations with allowance for refraction, and thus can make [no comparison] between it and my own with regard to precision. My own rests on two assumptions that are only approximately correct, [1.] that the circular field of view becomes elliptical through refraction (if I may permit myself this \textls[120]{phrase}), 2. that the ratio of the dimensions of the ellipse to those of the circle is independent of the size of the field of view. One can dispense with the latter by constructing a special table for one's telescope, like my own, which strictly speaking applies to an infinitely small field; but for a field of view that is not too large the difference will be $=0$. I intend sometime soon to make an investigation into the inexactness of the first assumption; I doubt, however, that it can have even as much influence, except perhaps at very small altitudes, as the treatment of ring-micrometer obs. in general, insofar as one allows oneself to regard the parallel in the field of view as rectilinear.\quad\mbox{. . . . . .}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Monatl. Corresp, Bd. XVII, March 1808 ]}\endgroup
\begin{center}\textsc{Gauss} to \textsc{Olbers}, Göttingen, 13. February 1821.\end{center}
\noindent\mbox{. . . . . . . . . . . . . . .}\par
\begingroup\raggedright \noindent\hspace*{\parindent}Allow me one more word on the calculation of ring-microm[eter] observations according to the principle of probability theory. If $\dfrac{15\,\mathrm{mora}.\cos\delta}{2\,\mathrm{rad.}}=\cos\varphi$ for the star a[nd] $\varphi'$ is the same for the comet, then the Decl.-diff[erence] is $=r\sin\varphi\mp r\sin\varphi'$. The weight to be assigned to the difference in right ascension is then $\dfrac{2}{\dfrac{1}{\cos\varphi^2}+\dfrac{1}{\cos\varphi^{\prime 2}}}$ a[nd] the weight of the Decl.-determ[ination] $=\dfrac{2}{\dfrac{1}{\sin\varphi^2}+\dfrac{1}{\sin\varphi^{\prime 2}}}$.\par\endgroup

Here, to be sure, only the visual error is taken into account and the obs. of the $\ast$ a[nd] comet is regarded as equally easy. (One could easily take the difference into account if it were known numerically.)
\clearpage\SourceLeaf{293}\HistoricalHead{288}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\noindent The field of view is also regarded as known exactly. But even without taking these circumstances into account, it will still be much more accurate to calculate the observations according to those weights than to regard all the results as equally accurate. I have done this for the comet obs. The calculation is extremely simple if one uses my small logarithm tables; for the first formula I use the difference between the logarithms of $\cos\varphi^2$ a[nd] $\cos\varphi^{\prime 2}$ to enter column $A$ and in each case subtract $B$ from the \textls[120]{smaller} logarithm of $2\cos\varphi^2$ or $2\cos\varphi^{\prime 2}$. Similarly for the other formula. On 10. February, for example, my individual results were\textsuperscript{[*)]}
\begin{center}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{rlr|rlr}
\hline\hline
\multicolumn{3}{c|}{for Decl.-difference}&\multicolumn{3}{c}{for $AR$}\\
\hline\hline
$\ObsArc{135}{5}$&Weight&$0{,}666$&$\ObsArc{47}{25}$&Weight&$0{,}294$\\
$126{,}0$&»&$0{,}889$&$52{,}05$&»&$0{,}001$\\
$140{,}7$&»&$0{,}138$&$47{,}95$&»&$1{,}000$\\
$149{,}9$&»&$0{,}614$&$47{,}90$&»&$0{,}812$\\
$134{,}1$&»&$0{,}719$&$48{,}00$&»&$0{,}240$\\
&&&$48{,}25$&»&$1{,}000$\\
&&&$47{,}55$&»&$1{,}000$\\
&&&$48{,}25$&»&$0{,}116$
\end{tabular}\end{center}
\noindent\hspace*{\parindent}Thus the weights are \textls[120]{very} unequal. For Decl. the transits occurring very close to the center must be discarded altogether, but none of the $AR$ need be excluded.

Here the weight of an $AR$ that is central for $\ast$ a[nd] comet is taken as unity, as is that of a Decl.-determination where $\ast$ and comet pass very close to the edge.
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Beobachtungen des Kometen 1821, Berl. Astron. Jahrbuch für 1825, Werke VI, S. 439.]}\endgroup
\begin{center}REMARKS.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}On the letter of 5. January 1808. — If one assumes that the ring micrometer cuts out of the celestial sphere an ellipse that can be regarded as planar, then a relation is to be established between the length of the chord described by the star and its distance from the center of the ellipse. Denote the former by $\mu$ and the latter by $d$, set up a rectangular coordinate system along the two axes $a$ and $b$ of the ellipse, and call $\alpha$ the angle at which the chord intersects the $x$-axis.
\clearpage\SourceLeaf{294}\HistoricalHead{289}{R}{ON THE RING MICROMETER. REMARKS.}
\noindent Then the equations of the ellipse and of the chord are
\[x^2(1-\lambda^2)+y^2=b^2,\qquad y\cos\alpha=x\sin\alpha+d,\]
\noindent hence the points of intersection of the two corresponding to the ingress and egress of the star are
\[x(1-\lambda^2\cos\alpha^2)=-d\sin\alpha\pm\surd\bigl\{(1-\lambda^2)(a^2(1-\lambda^2\cos\alpha^2)-d^2)\bigr\}\]
\noindent and from this one obtains for the length of the chord
\[\frac14\mu^2=\frac14\left(\frac{x_2-x_1}{\cos\alpha}\right)^2=\frac{(1-\lambda^2)(a^2(1-\lambda^2\cos\alpha^2)-d^2)}{(1-\lambda^2\cos\alpha^2)^2}.\]
\noindent\hspace*{\parindent}If one introduces the angle $\psi$ by putting
\[d^2=a^2\sin\psi^2(1-\lambda^2\cos\alpha^2),\]
\noindent then one obtains
\[\frac14\mu^2=\frac{a^2(1-\lambda^2)\cos\psi^2}{1-\lambda^2\cos\alpha^2}.\]
\noindent\hspace*{\parindent}Since
\[d=\delta-D,\qquad\mu=(t'-t)\cos\delta,\qquad p=90^0-\alpha,\]
\noindent \textsc{Gauss}'s two equations I and II follow from the two preceding ones. Further, for the abscissa of the midpoint of the chord one has
\[\frac12(x_2+x_1)=-\frac{d\sin\alpha}{1-\lambda^2\cos\alpha^2}.\]
\noindent The abscissa of the foot of the perpendicular dropped from the center to the chord is equal to
\[-d\sin\alpha.\]
\noindent The distance between the two is thus $=\dfrac{d\lambda^2\sin\alpha\cos\alpha}{1-\lambda^2\cos\alpha^2}$ in accordance with \textsc{Gauss}'s equation III.

At that time the edge of the field of view served as the ring micrometer.

On the letter of 13. February 1821. — If $\varphi$ denotes the angle between the parallel and the radius of the field of view drawn to the point of ingress, then the duration of ingress, and thus the root-mean-square error in the time of ingress, is $=\dfrac{1}{\cos\varphi}$, if the latter is put $=1$ for perpendicular ingress. Accordingly, the mean squared error of the AR-difference between star and object is $=\dfrac{1}{\cos\varphi^2}+\dfrac{1}{\cos\varphi^{\prime 2}}$, and hence the weight is as in the above letter. The weight of the declination determination follows in the same way. The declination — the factor $\cos\delta$ — has not been taken into account here.

By the expression »mora« \textsc{Gauss} denotes the duration of transit $t'-t$.
\begin{flushright}\textsc{Brendel}.\end{flushright}
\begin{center}\rule{.31\textwidth}{.35pt}\end{center}
\clearpage\endgroup\endgroup

\clearpage\begingroup
\providecommand{\HeliometerGreek}{}
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\SourceLeaf{295}\NoSourceHead
\begin{center}{\Large [ON THE HELIOMETER.]}\par\bigskip
{\large\textls[140]{CORRESPONDENCE.}}\par\medskip
\textsc{Gauss} to \textsc{Gerling}, Göttingen, 17. June 1814.\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .}\quad The way in which our heliometer performs repetition is extremely simple. The main point is that both halves of the objective are independently movable; only one half, however, gives a reading: let this be called $A$, the other $B$. Each half-objective forms an image of each object. Let the objects be 1, 2; then I have four images $A_1$, $A_2$, $B_1$, $B_2$. I first bring (no matter how) $A_1$ into contact with $B_2$ and take a reading; then, by moving $A$, I bring $A_2$ into contact with $B_1$ and take another reading, so that the difference gives twice the angle; now I leave $A$ stationary and, by moving $B$, again bring $A_1$ into contact with $B_2$, then again, by moving $A$, bring $A_2$ into contact with $B_1$ and take another reading; in this way I obtain four times the angle, etc.; both halves of the objective always move alternately in the same direction in this process, and the repetition can be carried as far as the range of the scale (which depends on the width of the tube and is about $1^0 30'$ to $1^0 35'$) permits. Since in this process the center of the eyepiece must always form an isosceles triangle with the centers of $A$, $B$, the eyepiece itself is movable and can always be set quickly and precisely with the aid of a scale. The observations, however, will acquire their full value only when the heliometer has a better mounting; I have ordered an \textls[120]{equatorial} mount in München, which will enable me to find bright and faint objects easily by night and by day, and also, I hope,
\clearpage\SourceLeaf{296}\HistoricalHead{291}{R}{ON THE HELIOMETER.}
\noindent to measure the position angle directly, an advantage that is lost with the ordinary mounting. I estimate the four magnifications at 50, 70, 100, 150 times. For several days I have been observing a very small sunspot (only a couple of seconds across); I hope that \textsc{Nicolai} will observe it at the same time with the T[ransit]-I[nstrument]; then good results will be obtained. I intended to observe it at the same time with the quadrant, but it has been clear at noon only once, and then its wretched telescope scarcely showed the spot at all; moreover, the time is almost too short for a single observer to take both limbs and the spot and to make a sixfold reading.\quad\mbox{. . . . . .}
\begin{center}\small\rule{.94\textwidth}{.35pt}\par
[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II 1, Berlin 1900, S. 555. 586. 592.]\par
\rule{.94\textwidth}{.35pt}\end{center}
\begin{center}\textsc{Gauss} to \textsc{Olbers}, Göttingen, 7. July 1814.\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .}\quad My heliometer indicates the rotation of the objectives only in degrees; in estimating, however, a trained eye is unlikely to err by more than $3'$, and only at a separation of $19'$ does this give an error of $1''$\mbox{. . . . . .}\quad I also intend in the future to determine the declinations in yet another way. I position the objectives so that their motion takes place in the direction of an hour circle (as will also have to be the case with a thread), separate them by approximately the difference in declination, and then use the field as a ring micrometer. Since I can then let the two objects transit very close to the same edge, I obtain, as you know, the difference in declination, or rather the correction to what the hel[iometer] indicates directly, with great precision. — I have observed only one double star, {\HeliometerGreek β} Scorpii, and that only once so far; I found the separation to be $\ObsArc{13}{6}$.\quad\mbox{. . . . . .}
\begin{center}\textsc{Gauss} to \textsc{Olbers}, Göttingen, 3. April 1815.\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .}\quad \textsc{Fraunhofer}'s heliometers will prompt further investigations in theoretical dioptrics, in which quite special difficulties still arise. Since these instruments measure up to $1\frac23$ degrees \mbox{. . . .}\ and it will be very important in itself to derive from large angles the value of the
\HistoricalFoot{}{$37^{\ast}$}
\clearpage\SourceLeaf{297}\HistoricalHead{292}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\noindent scale, one must take into account that, strictly speaking, the displacement of the objective is not proportional to the angle. Should one then take the tangent of half the angle, the sine of half the angle, or something else? This ought properly to be decided theoretically, but this is precisely where the difficulty lies. Where, exactly, should one place the image formed by rays that are incident on an objective but are not parallel to the axis? I imagine a chief ray that strikes the center of the objective, $C$ (at an inclination to the axis). Let the plane through the ray and the axis pass through $CD$, and let $D$ be infinitely close to $C$; then one can indeed determine the point at which the parallel rays incident on $C$ and $D$ intersect, and if the objective is made according to sound principles, i.e. so that the so-called aberration due to the spherical shape is eliminated, all the other parallel rays incident in the same plane through $CD$ will also converge very nearly at that same point.
\begin{center}
\GaussFigure{e-041}{\begin{tikzpicture}[x=1.1cm,y=1.1cm,line width=.55pt]
\draw (0,0) circle[radius=1];
\draw (0,1)--(0,.96) (0,.88)--(0,.77) (0,.69)--(0,.59)
 (0,.52)--(0,.40) (0,.30)--(0,.22) (0,.14)--(0,-.02)
 (0,-.13)--(0,-.24) (0,-.32)--(0,-.40) (0,-.48)--(0,-.65)
 (0,-.72)--(0,-.82) (0,-.90)--(0,-1);
\draw (-.055,.195)--(.055,.305) (-.055,.305)--(.055,.195);
\draw (-.055,-.055)--(.055,.055) (-.055,.055)--(.055,-.055);
\draw (-.435,-.055)--(-.325,.055) (-.435,.055)--(-.325,-.055);
\node[anchor=west,inner sep=2pt] at (.10,.25) {$D$};
\node[anchor=west,inner sep=2pt] at (.10,0) {$C$};
\node[anchor=east,inner sep=2pt] at (-.46,0) {$E$};
\end{tikzpicture}}
\end{center}
\noindent But one cannot assert the same of the parallel rays that are incident to one side (at $E$); in a word, the focal point determined from $C$ and $D$ will be different from that determined from $C$ and $E$. The difference will of course not be considerable, but, generally speaking, it will be of the same order as the difference between arc and sine. Perhaps one will have to calculate in 3 different ways, according to the objects one brings together: one way when two points are to coincide (as with stars and small holes, etc.), another when two lines touch lengthwise (as with the solar limbs), and another when two lines touch only at their endpoints. When the matter is viewed from another side, however, it seems to me that one must always determine the focal point from $C$ and $D$, without concerning oneself with $E$. For the purpose of this calculation I have asked \textsc{Fraunhofer} for the four radii of the glass surfaces.\quad\mbox{. . . . . .}
\begin{center}\textsc{Gauss} to \textsc{Olbers}, Göttingen, 29. May 1815.\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .}\quad My equatorial mount has now arrived at last. It is an excellent piece of workmanship, though somewhat complicated. It has given me much pleasure to devise methods for the various adjustments to it.
\clearpage\SourceLeaf{298}\HistoricalHead{293}{R}{ON THE HELIOMETER.}
\noindent So far, however, I have made them only roughly, since spider threads must first be strung in the new eyepiece, which has hitherto lacked them.\quad\mbox{. . . . .}\quad But even with the earlier rough adjustment I found Venus at once in daylight. As a test, see the measurement of the diameter of Venus on the afternoon of 16. May
\begin{center}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{clrrc}
Starting point&Divisions&50&$56{,}4$&1-fold\\
2-fold&&50&$13{,}6$&$21{,}40=\ObsArc{12}{08}$\\
4-fold&&49&$71{,}1$&$21{,}32=12{,}04$\\
6-fold&&49&$30{,}0$&$21{,}07=11{,}90$\\
8-fold&&48&$88{,}6$&$20{,}97=11{,}84$\\
10-fold&&48&$47{,}6$&$20{,}88=11{,}79$.
\end{tabular}\end{center}
\noindent\hspace*{\parindent}The theoretical difficulty of which I wrote to you in my last letter has practical importance insofar as I should like to determine the exact value of the scale from as large an angle as the instrument can take in. For this purpose I intend in the future to use something like the following procedure. I have about 6 rods $A$, $B$, $C$ etc. set out
\begin{center}
\GaussFigure{e-042}{\begin{tikzpicture}[x=.65cm,y=.65cm,line width=.35pt]
\draw (-.60,0)--(5.60,0);
\draw (0,.18)--(0,.30) (0,.36)--(0,.48);
\draw (2,.08)--(2,.22) (2,.53)--(2,.65) (2,.68)--(2,.76);
\draw (3,.10)--(3,.18) (3,.33)--(3,.48) (3,.60)--(3,.74);
\draw (4,.05)--(4,.74);
\draw (5,.07)--(5,.25) (5,.49)--(5,.73);
\node at (0,1.15) {$A$};\node at (1,1.15) {$B$};
\node at (2,1.15) {$C$};\node at (3,1.15) {$D$};
\node at (4,1.15) {$E$};\node at (5,1.15) {$F$};
\end{tikzpicture}}
\end{center}
\noindent so that $AB$, $BC$, $CD$ etc. are approximately equal to one another and each subtend an angle of about $1\frac12$ degrees, and I measure the distances individually with the heliometer and $AF$ as a whole with the circle by repetition. All that is still lacking is a suitable site visible from the observatory.\quad\mbox{. . . . . .}
\begin{center}REMARKS.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}In June 1814 the Göttingen Observatory received a \textsc{Fraunhofer} heliometer, of which \textsc{Gauss}, however, did not make frequent use. At the old observatory there was at first no usable mount, and at the new observatory there was initially no favorable opportunity for mounting the instrument. Later, \textsc{Gauss}'s time was taken up entirely by other work. Further details on this may be found in the essay on \textsc{Gauss}'s astronomical work, Werke XI 2.
\begin{flushright}\textsc{Brendel}.\end{flushright}
\endgroup
\begin{center}\rule{.31\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\providecommand{\InstrumentMoneyMark}{%
\begin{tikzpicture}[x=.024em,y=-.024em,baseline=-.72em,line width=.055em,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (37,43);
\draw (25,39) .. controls (25,28) and (26,12) .. (26,5)
 .. controls (26,-2) and (32,-1) .. (33,5)
 .. controls (35,12) and (33,17) .. (28,18);
\draw (26,8) .. controls (17,6) and (15,13) .. (20,18)
 .. controls (25,23) and (35,21) .. (36,15)
 .. controls (37,11) and (33,8) .. (29,8);
\draw (16,22) .. controls (21,31) and (31,32) .. (36,24);
\draw (26,38) .. controls (25,44) and (17,45) .. (16,38)
 .. controls (15,34) and (19,34) .. (19,38);
\draw (15,28) .. controls (12,23) and (8,19) .. (6,23)
 .. controls (3,28) and (7,33) .. (9,28)
 .. controls (10,22) and (5,21) .. (3,26)
 .. controls (0,29) and (1,32) .. (3,31);
\end{tikzpicture}}

\SourceLeaf{299}\NoSourceHead
\begin{center}{\Large [REPORTS AND PROPOSALS\par
ON THE ACQUISITION OF INSTRUMENTS\par
FOR THE GÖTTINGEN OBSERVATORY.]}\par\medskip
\rule{.80\textwidth}{.35pt}\par
{\small [From the records of the Board of Curators of the University of Göttingen.]}\par
\rule{.80\textwidth}{.35pt}\par\medskip
[I.]\end{center}
\noindent\hspace*{\parindent}Most humble M[emorandum]\\
concerning the acquisition of the instruments for the\\
new observatory in Göttingen.

Since the construction of the main building of the new observatory is now all but complete in its essentials, and since, in accordance with the decision of the august Royal Board of Curators, the construction of the side wings will be vigorously pursued next spring, the full completion of this institution, equally important to the university and to science itself, is now drawing ever nearer. Twelve years have already elapsed since it was first founded. It is certain that the expectations of all those in Europe who take an interest in astronomy are directed toward the future activity of this institution. It is most desirable that this activity be able to begin in a fitting manner as soon as construction is complete: but for this it is absolutely necessary that the observatory be in possession of at least one of the principal instruments still to be procured.

The entire layout of the new observatory, as regards the instruments for which it is designed, is based on a \textls[120]{quite definite plan}, in which those already on hand, those expected shortly from
\clearpage\SourceLeaf{300}\HistoricalHead{295}{R}{REPORTS AND PROPOSALS ON THE ACQUISITION OF INSTRUMENTS.}
\noindent Lilienthal, and finally the [instruments] to be newly acquired are all taken specifically into account. Since the principal instruments, especially among the last of these, require an extremely stable mounting, a separate foundation 12 feet deep, made of solid ashlar blocks, was laid for each of them at the very outset. It is true that in the considerable interval that has since elapsed instrumental astronomy has undergone important improvements and alterations in several respects, which will necessitate some modifications to that plan as well: nevertheless those foundations will in the main retain their original purpose.

Now, before one can judge which of the instruments to be newly acquired will be needed first and most urgently, at least a general survey must be given of the needs of an observatory of the first rank, such as the one here is to become; in this, however, I shall avoid all lengthy detail.

In the present state of practical astronomy, the principal needs of an observatory can be reduced to three classes, clocks, viewing instruments, and measuring instruments; the last are in turn divided into portable and fixed instruments. Any further items that may be required outside these categories, such as barometers, thermometers, and the like, are by comparison mere trifles, on which I shall not dwell here.

\textls[120]{Clocks.} The number of astronomical clocks needed in an observatory depends on the size of the premises. In an observatory such as the old one here, which consists of only a single room, a single principal clock was sufficient; in the new observatory three will be required, namely one in the western section, the second in the eastern section, and the third in the rotunda. These three pendulum clocks must be supplemented by a portable clock (chronometer), so that they can be compared with one another.

A chronometer, admittedly only French but good enough for this purpose, is already on hand; moreover, the principal pendulum clock of the old observatory, made by \textsc{Shelton}, although it has already been running there for more than 40 years, is still very good and fully worthy of becoming one of the three principal clocks in the new observatory. The old observatory does have a couple of other pendulum clocks besides this one, but they are of little value and hence do not come into consideration here. Two pendulum clocks of the
\clearpage\SourceLeaf{301}\HistoricalHead{296}{L}{PRACTICAL AND SPHERICAL ASTRONOMY.}
\noindent highest quality must therefore still be added. They are not, however, among the most urgent needs. No clock is needed in the rotunda until the equatorial instrument to be installed there is also on hand, just as in the two sections of the lower observatory the clocks must be on hand at the same time as the instruments to be installed there. Moreover, the observatory can also expect in the future to receive from Lilienthal a pendulum clock which, I believe, will be able to serve as one of the principal clocks.

\textls[120]{Viewing instruments}, i.e., achromatic telescopes and reflecting telescopes. The old observatory possesses several quite good instruments of this class; in the future, however, it will receive far more from Lilienthal, where, as is well known, there is a great wealth of reflecting telescopes, some of large dimensions. In this respect, then, little remains to be desired.

\textls[120]{Portable measuring instruments.} Not long ago the old observatory possessed few instruments of this class that would have deserved a place in the new one. But with the various instruments received over the past three years from the renowned instrument maker \textsc{Reichenbach} in München, namely\par
\noindent\hspace*{\parindent}a 12-inch \textsc{Borda} circle\\
\hspace*{\parindent}an\enspace 8-inch theodolite and\\
\hspace*{\parindent}a $3\frac12$-foot heliometer, for which I expect the equatorial mount ordered last year to arrive any day, this gap has already been largely filled, so that the chief thing still to be desired is a good reflecting circle, of the kind made by the English instrument maker \textsc{Troughton} and others. This instrument, however, is not a very substantial item, nor is its acquisition among the most urgent needs, since the observatory possesses a reflecting circle by a French instrument maker, admittedly a very poorly made one, which, though unfit for actual observations, can nevertheless be used in instruction to show the construction of this instrument, which is so important especially in navigation.

In all the categories considered so far, we have thus found no very urgent need; but the case is different with the\par
\noindent\hspace*{\parindent}\textls[120]{Fixed measuring instruments}, almost all of which still have to be newly acquired. These will therefore have to be discussed in somewhat greater detail.
\clearpage\SourceLeaf{302}\HistoricalHead{297}{R}{REPORTS AND PROPOSALS ON THE ACQUISITION OF INSTRUMENTS.}
According to the plan drawn up at the outset, the new observatory is to contain the following five fixed instruments, for which all the arrangements have already been worked out and made in advance.\par
\noindent\hspace*{\parindent}A. An equatorial, to be installed in the rotunda, for which the rotating roof is designed.\par
\noindent\hspace*{\parindent}B. A large transit instrument, below, in the western section.\par
\noindent\hspace*{\parindent}C. A large meridian circle, in the same place.\par
\noindent\hspace*{\parindent}D. A smaller transit instrument, in the eastern section.\par
\noindent\hspace*{\parindent}E. The mural quadrant, which has already been at the old observatory for 60 years, in the same place.

For instruments B, C, D, E the foundations mentioned above have been laid, and the two slits through the building and the roof shutters have been provided.

It will be necessary to indicate the use of these instruments, at least in outline.

From a scientific point of view, the principal purpose of all large observatories must be considered to be »to determine the motions and positions of the celestial bodies on the celestial sphere with the highest precision«. These positions are determined by the so-called right ascensions, in just the same way as places on the earth are determined by latitude and longitude. It is most expedient always to make these determinations when the celestial bodies are exactly in the meridian plane, or when, as one says, they culminate. And this is precisely the purpose of instruments B, C, D, E; the transit instruments B, D are used for right ascensions; the meridian circle C is used for polar distances, for which purpose the mural quadrant E was formerly used, though with the more recent method of observation it is far less suitable for this purpose than the meridian circle.

But there are cases in which observation of a celestial body at the moment of culmination is impossible; then one is compelled to observe it outside the meridian plane, and the equatorial A is used for this purpose, for right ascension and polar distance simultaneously. The equatorial is thus in a sense a makeshift where the meridian instruments do not suffice.
\HistoricalFoot{XI 1.}{38}
\clearpage\SourceLeaf{303}\HistoricalHead{298}{L}{PRACTICAL AND SPHERICAL ASTRONOMY.}
It is already apparent from this brief account that instruments B, C must be regarded as the most important in the entire observatory. It is these, if they are of the highest quality, that truly raise the observatory to the first rank, and the registers of observations printed annually by the foremost observatories, for example the one at Greenwich, contain almost nothing but the daily observations made with the meridian instruments, and the greater part of present-day astronomy rests on these Greenwich observations, which have been printed for 50 or 60 years. The Göttingen observatory will not be able to take its place alongside the observatories of Greenwich, Paris, Mayland, and Palermo, and those of Ofen and Neapel, which are just now nearing completion, until it is provided with good meridian instruments.

I must also remark that, according to the plan, instruments D, E are to be assigned chiefly to instruction, or to such less important observations for the sake of which one might not wish to disturb or interrupt observations with the principal instruments B, C. But if the mural quadrant, which has only a poor, nonachromatic telescope (it was made before the invention of achromatic telescopes), and several of whose principal parts have been badly worn down by long use, is actually to be able to perform this service, it must be given an entirely new achromatic telescope, a new pivot mechanism, etc.

It follows from this that, if the new observatory is not to remain idle for long after the building has been fully completed, the two principal instruments B and C must now at least be ordered soon, especially since one always has to wait several years for such large instruments. Here, however, a further important circumstance must be taken into consideration.

There would in itself be no obstacle to ordering transit instrument B, and it would be best to place the order with the celebrated and unrivaled instrument maker \textsc{Reichenbach}. These instruments now have, in essentials, a very definite design, and only the perfection of the workmanship distinguishes one from another. But it is otherwise with meridian circles. Some of the instruments that bear this name are of quite
\clearpage\SourceLeaf{304}\HistoricalHead{299}{R}{REPORTS AND PROPOSALS FOR THE ACQUISITION OF INSTRUMENTS.}
\noindent different designs, and it has not yet been quite decided which deserves the highest praise.

The first meridian circle to mark an epoch in practical astronomy was the one that the Palermo observatory received from the celebrated \textsc{Ramsden} some 20 years ago, and in planning our new observatory one doubtless had such a circle in mind. This circle cost a little over 3000 thalers at the time; it measures 5 feet in diameter.

About 10 or 12 years ago an exceptionally skillful instrument maker in Hamburg, \textsc{Repsold}, completed a meridian circle, nearly 4 feet in diameter, of a quite different and very ingenious design, which has the further distinctive feature of incorporating a transit instrument as well. This instrument, of which more will be said later, stood for a number of years in a small observatory built on the Hamburg rampart (but taken down very recently), and many excellent observations were made with it both by the instrument maker himself and by Mr. \textsc{Schumacher}, now director of the Mannheim observatory.

But the 3-foot meridian circles that \textsc{Reichenbach} has been making for the past few years have acquired much greater renown still; they are again of a wholly different design and surpass in accuracy everything that had been achieved up to that time. Many of the most celebrated observatories have hastened to acquire such circles (whose price was formerly about 2000 \InstrumentMoneyMark\ but has recently, as I hear, been considerably increased); the instrument maker has made such circles for Mayland, Marseille, Ofen, Paris, Neapel, München.

For all the great excellence of these three-foot circles of \textsc{Reichenbach}'s, it almost seems that a new six-foot circle by the English instrument maker \textsc{Troughton}, which has stood at Greenwich for a couple of years, surpasses even them. This circle, which is called a mural circle by way of distinction, is once again of a quite different design; but according to a private communication it is said to have cost 1800 guineas. According to information received only very recently, \textsc{Reichenbach}, too, is said to have once again been considering important
\HistoricalFoot{}{$38^{\ast}$}
\clearpage\SourceLeaf{305}\HistoricalHead{300}{L}{PRACTICAL AND SPHERICAL ASTRONOMY.}
\noindent alterations and improvements to his circles, which will perhaps give them a decided superiority once again.

Since, given the relationship in which the Kingdom of Hannover stands to England, it surely need not be regarded as impossible that, despite the high price of such a mural circle, the Göttingen observatory, too, might yet obtain such an advantage, perhaps through some extraordinary munificence on the part of the Prince Regent, and since in any case the most advantageous design for meridian circles is still in dispute at the present moment, it would, viewed \textls[120]{from this standpoint}, be most advisable to defer the decision on the matter and the placing of the order a little longer, whereas on the other hand it is of the utmost importance that the new observatory should go into operation in a manner worthy of it immediately upon completion. One could, of course, order transit instrument B at once, but with it alone only incomplete observations can be made, and the observatory would still lack all independence.

Under these circumstances, a solution must be welcome that allows all wishes to be reconciled and, moreover, makes it possible to spread the cost of acquiring the new instruments more conveniently over several years. This solution is to acquire at once the above-mentioned \textsc{Repsold} circle, which, as I now know for certain, the instrument maker is willing to part with for 1300—1400 thalers (Hamburg currency), including several alterations that I wished to have made to it.

My plan is not that this instrument should be added to the 5 instruments listed above; there would not even be room for it that way. Instead, the smaller transit instrument D would be omitted altogether, and the circle would be set up in the very place intended for that instrument. According to the assurances of the master builder \textsc{Müller}, the room in which this circle would thus be placed could be completely finished with little effort, and the instrument could thus already be set up and used by about the coming fall.

The advantage of this, then, would be quite evident. The \textsc{Repsold} circle will of course be inferior in perfection to the latest \textsc{Reichenbach} and \textsc{Troughton} circles; but from my own inspection of the instrument, from
\clearpage\SourceLeaf{306}\HistoricalHead{301}{R}{REPORTS AND PROPOSALS FOR THE ACQUISITION OF INSTRUMENTS.}
\noindent the reports of several of my friends in astronomy\textsuperscript{*)}, and finally from examining many observations made with it, I am convinced that this instrument, which combines within itself a circle and a transit instrument, is a most excellent one, quite well suited to serve as the principal instrument at the new observatory until instruments B and C have been procured.
\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{Mr. v. \textsc{Lindenau}, who saw the instrument later than I did, after a new telescope 8 feet in length had been fitted to it, gave his assurance that this telescope was among the most perfect he knew and was not inferior to the 8-foot telescope on the transit instrument at the Seeberg observatory (by \textsc{Ramsden}).}\endgroup

The new observatory will accordingly be able to begin operations worthy of it as much as 2 or 3 years earlier than would otherwise be possible, thereby already gaining a very honorable place among the leading observatories. It will then be less urgent to order instruments B and C at once, which is a great advantage particularly with regard to C; B, too, may then quite well be ordered a year later than would otherwise be necessary, although it would still be well not to wait too long to do so.

I have yet to answer two objections:\par
\noindent\hspace*{\parindent}I. As for the increase in costs, on closer examination there is practically none at all. The small transit instrument D, which is now to be omitted, would cost at least 700 thalers, and the above-mentioned repairs to the mural quadrant, \textls[120]{which could then also be omitted}, would come to about 600 \InstrumentMoneyMark\ as well. The mural quadrant was intended to serve the twofold purpose specified above; for instruction it is just as useful even without the repairs, while for actual observations of scientific value it is replaced by the \textsc{Repsold} circle, which after all does incomparably more than the mural quadrant could do even after all the repairs. Thus, even if the costs should still be a little higher in this way than they would have been under the original plan, this will be more than offset by the advantage of being able to defer precisely the largest expenditures on instruments for a further year and even for several years.\par
\noindent\hspace*{\parindent}II. As regards instruction, the omission of the small transit instrument, if the \textsc{Repsold} circle takes its place, is
\clearpage\SourceLeaf{307}\HistoricalHead{302}{L}{PRACTICAL AND SPHERICAL ASTRONOMY.}
\noindent no loss at all, but a real gain. After all, the smaller transit instrument D would merely show on a small scale what B shows on a large scale, and the students of practical astronomy now have the opportunity to become acquainted with one more instrument of a wholly original design. The director must take precautions so that the important instrument B is not exposed to any danger in the process, and in my experience he can do so; it would not have been permissible to entrust instrument D to wholly unskillful hands either.

Fortunately, the foundation for D is such that, with minor alterations, it can also be used for the \textsc{Repsold} circle.

One further important circumstance deserves mention. I know that a certain other astronomer from elsewhere also has his eye on this instrument. I have ascertained beforehand from Mr. \textsc{Repsold} that for now it is still at our disposal. But I do not venture to guarantee that this would still be the case in a few months.

In view of all the reasons set out here, I now submit to the superior judgment of the honorable Royal Board of Curators the question whether the proposal I have made here deserves its approval, and await further directions with the deepest respect.

Göttingen, 9 February 1815.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}
\clearpage\endgroup

\clearpage\begingroup
\hypertarget{en-native-307-lower}{}\HistoricalHead{302}{L}{PRACTICAL AND SPHERICAL ASTRONOMY.}
\begin{center}[II.]\end{center}
\noindent\hspace*{\parindent}Most humble memorandum\\
Concerning the ordering of the astronomical\\
instruments for the new observatory\\
in Göttingen.

Since the time has now come when construction of the new observatory here is being resumed, and it is to be hoped that this building will be completed in full in the present year, it now seems time to take measures to equip the observatory with the instruments by which alone it will be raised to the rank due to it. I shall not go into any lengthy detail here concerning these
\clearpage\SourceLeaf{308}\HistoricalHead{303}{R}{REPORTS AND PROPOSALS FOR THE ACQUISITION OF INSTRUMENTS.}
\noindent instruments, since in this respect I can refer to an earlier humble memorandum, and shall therefore remark only briefly that, now that the purchase of \textsc{Repsold}'s instrument has been approved (it is to be delivered in the course of this summer) and now that the greater part of the extensive collection of optical instruments from Lilienthal has already arrived here, our \textls[120]{principal requirements} will consist of those fixed instruments that I discussed in greater detail in the aforementioned memorandum, namely
\begin{center}
\(\left.\begin{tabular}{@{}rl@{}}1)&a transit telescope\\2)&a meridian circle\end{tabular}\right\}\) both in the western observing room,\par\smallskip
\(\left.\begin{tabular}{@{}rp{.68\textwidth}@{}}3)&an equatorial, or\\&a large refractor to be mounted equatorially\end{tabular}\right\}\) in the rotunda.
\end{center}

As long as the observatory still lacks these instruments, and especially the first two, it will not yet be able to begin its operations in a wholly worthy and complete manner, and it therefore seems all the more necessary to order these instruments now as soon as possible, since in any event a considerable time will still elapse from the placing of the order to their completion, delivery, and installation.

The first question now is from which instrument maker these instruments may be expected in their most perfect form. It seems to be generally acknowledged that the work of the great instrument maker \textsc{Reichenbach} in München is not surpassed by that of any other instrument maker now living, and I therefore believe that our observatory may count itself fortunate if it receives its equipment from that instrument maker. But it is not sufficient to instruct an instrument maker to make an instrument of this or that designation to a prescribed size. In the case of No. 1, the transit telescope, which by its nature is the least complex, this might just be possible. But the instruments that bear the name meridian circle, although they have one and the same ultimate purpose, have been built to such varied designs over the last 25 years, and each design has so many advantages of its own, that it is still undecided among astronomers which type of circle should be awarded the prize for the greatest excellence. The meridian circles with which \textsc{Piazzi} in Palermo, \textsc{Pond} in Greenwich, \textsc{Oriani} and \textsc{Bouvard} in Mayland and
\clearpage\SourceLeaf{309}\HistoricalHead{304}{L}{PRACTICAL AND SPHERICAL ASTRONOMY.}
\noindent Paris, and \textsc{Bessel} in Königsberg observe (respectively by \textsc{Ramsden}; \textsc{Troughton}; \textsc{Reichenbach}; \textsc{Carry}) are in a sense quite different instruments, and just now \textsc{Reichenbach} is again working on a wholly new type, according to which he intends to construct circles destined for Ofen, Turin, Warschau, and München. — A similar, though not quite so great, variety is also found in the case of No. 3, the equatorial.

Under this circumstances, nothing indeed seems more desirable and necessary than an oral consultation between the astronomer and the instrument maker, in which the two exchange their ideas with one another, weigh advantages and disadvantages against each other, and in which the requirements of science, the objections to which one design or another might be open, and the means that the instrument maker's genius finds for overcoming the difficulties can be duly considered and reconciled, not to mention that the astronomer's personal communication with the Künster must also in general be of the very greatest use for the future installation, handling, and care of the instruments, if he has himself seen their construction in the instrument maker's workshop.

Such a measure has been considered useful in other similar cases as well. Thus, before the observatory at Palermo was built, \textsc{Piazzi} was sent to England by the Neapolitan government to order the instruments from \textsc{Ramsden}, and even stayed there for several years to press for their completion (the latter will fortunately not be necessary with \textsc{Reichenbach} once he has undertaken their manufacture); likewise \textsc{Pasquich} from Ofen and \textsc{Tralles} from Berlin were sent to München, and several more similar examples could be cited if necessary.

Should the Royal Board of Trustees approve of these views and see fit to honor me with the commission to travel to München and communicate in person with Mr. \textsc{Reichenbach}, it seems to me that the most convenient time for this would be the forthcoming Easter recess, when, according to inquiries I have made, \textsc{Reichenbach} will be in München. I would then seek to induce this great instrument maker to undertake the manufacture of what we require, arrange everything necessary with him, and after my return submit a report to the Royal Board of Trustees on the results of the arrangements,
\clearpage\SourceLeaf{310}\HistoricalHead{305}{R}{REPORTS AND PROPOSALS FOR THE ACQUISITION OF INSTRUMENTS.}
\noindent the terms on which the instrument maker is willing to deliver the instruments, etc., so that the definitive order may then be authorized by the Royal Board of Trustees and the new observatory here may gain the assured prospect of being able, as soon as possible, to compete honorably with the others of the first rank.
\begin{flushright}Most humbly\end{flushright}
Göttingen, 24 March 1816.
\begin{flushright}\textsc{Carl Friedrich Gauss}.\end{flushright}
\clearpage\endgroup

\clearpage\begingroup
\hypertarget{en-native-310-lower}{}\HistoricalHead{305}{R}{REPORTS AND PROPOSALS FOR THE ACQUISITION OF INSTRUMENTS.}\HistoricalFoot{XI1.}{39}
\begin{center}Most humble report\par\smallskip
On my journey to München and Benedictbeurn\par
concerning the astronomical instruments.\end{center}

\noindent\hspace*{\parindent}Pursuant to the order issued to me by higher authority under date of 28 March of this year [1816], I set out on my journey to München and Benedictbeurn on 18 April, acquainted myself thoroughly with the institutes there for the manufacture of astronomical instruments, and held a consultation, only provisional but detailed, particularly with Saltworks Councillor \textsc{von Reichenbach}, concerning the instruments that will be most urgently needed for the new observatory. I now have the honor of submitting here to the Honorable Board of Curators a humble report on the essential points.

Some 10 or 12 years ago the institute for the manufacture of astronomical instruments was established in München; it has deservedly acquired such great renown and supplied nearly all the observatories on the Continent with instruments that experts consider equal to the best English ones and in more than one respect even prefer to them. The soul of this institute was \textsc{von Reichenbach}, then a captain in the Royal Bavarian Artillery and now a Saltworks Councillor; he combines his great talent for mechanics with keen theoretical insight and has also made himself known as a writer (on iron bridges). The new and highly ingenious method of graduation that he invented would by itself give all his instruments a decided advantage, even if they did not have a host of other distinctive merits to commend them. He was joined by Privy Councillor \textsc{von Utzschneider}, who devoted part of his
\clearpage\SourceLeaf{311}\HistoricalHead{306}{L}{PRACTICAL AND SPHERICAL ASTRONOMY.}
\noindent large fortune to supporting the institute and in particular set up very extensive facilities for the optical parts of the instruments in the former abbey of Benedictbeurn (16 hours beyond München), which belonged to him. At the glassworks there, after lengthy trials in which no expense was spared, both crown glass and flint glass are now manufactured to a degree of perfection never before attained; the optical lenses are worked by distinctive methods, and the achromatic telescopes manufactured there now surpass the English ones, as I shall show in more detail below. Finally, a skilled mechanic in München named \textsc{Liebherr} also joined the partnership and took particular charge of the manufacture of astronomical clocks. All these establishments formed a single whole, and all the instruments that came from them are marked with the firm name: \textsc{Reichenbach, Utzschneider} and \textsc{Liebherr}.

To be sure, this partnership was dissolved several years ago, but the three workshops, though no longer under a single management, continue to produce the same work and assist one another in doing so. Saltworks Councillor \textsc{von Reichenbach} has so many orders for the larger and finer astronomical measuring instruments for delivery to all parts of Europe that his large workshop, occupied with numerous jobs, can scarcely fill them, especially since he carries out the most delicate work on them with his own hands and can devote only part of his time to this, as large-scale machine construction at the Bavarian saltworks always keeps him very busy. — The optical institute in Benedictbeurn now operates independently under the immediate direction of a very talented and active man, \textsc{Fraunhofer}, and supplies the telescopes, as well as all astronomical instruments in which the telescope is the principal component. — \textsc{Liebherr} makes the manufacture of astronomical clocks his principal business, and has recently introduced into them an ingenious improvement of his own.

After this general survey I turn to the needs of our new observatory. I may refer here to my earlier humble submissions, in which I explained in detail that, in full accordance with the first, original plan of 1803, with the sole change that the \textsc{Repsold} instrument (about whose imminent delivery I expect definite word
\clearpage\SourceLeaf{312}\HistoricalHead{307}{R}{REPORTS AND PROPOSALS FOR THE ACQUISITION OF INSTRUMENTS.}\HistoricalFoot{}{39\textsuperscript{*}}
\noindent by mail any day now) has taken the place of the smaller transit instrument and the renovation of the mural quadrant, the essential needs that remain are as follows:
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont
\(\text{Fixed instruments}\left\{\begin{array}{@{}l@{\;}l@{}}
\begin{tabular}{@{}l@{}}in the western\\observing room\end{tabular}&\left\{\begin{tabular}{@{}rl@{}}I.&The meridian circle.\\II.&The transit instrument.\end{tabular}\right.\\[3pt]
\text{in the rotunda}&\begin{tabular}{@{}rp{.39\textwidth}@{}}III.&\textls[120]{Either} an equatorial \textls[120]{or} a large achromatic telescope to be mounted equatorially\end{tabular}
\end{array}\right.\)\par\smallskip
and in addition . . . . . . . . . . . . . . .\quad IV. Two astronomical pendulum clocks.
\par\endgroup\end{center}

I shall now discuss these four items in detail.
\begin{center}\textls[120]{I. The meridian circle.}\end{center}
\noindent\hspace*{\parindent}In the present state of practical astronomy, this instrument must in a certain sense be regarded as the most important at an observatory of the first rank, and since circles of this kind have been built in the most varied forms for 30 years, one of the principal aims of my journey was to consult with \textsc{Reichenbach} about the most advantageous design. I knew beforehand, from letters from \textsc{Reichenbach}, that he was now planning to give astronomical circles an entirely new design. I found four such new circles already under construction in München, three of which have been ordered for the observatories in Ofen, Turin, and Warschau, while the fourth, though not yet definitely ordered, is wanted for another observatory. Since during my stay in München I saw work being done on these circles every day, had their drawings constantly before my eyes, and discussed their distinctive features with the instrument maker, I can say with conviction that this type of circle, when made by an instrument maker such as \textsc{Reichenbach}, is in my opinion inferior to no other and indeed has substantial advantages of its own. The price of such a meridian circle is 3500 Bavarian gulden (24 fl. standard). The foundation for the meridian circle at the new observatory, which has been in place ever since 1803, does suggest that the intention at the time may have been to have a circle like the one by \textsc{Ramsden}, with which \textsc{Piazzi} observes in Palermo, and which cost 450 guineas and in England would now probably cost considerably
\clearpage\SourceLeaf{313}\HistoricalHead{308}{L}{PRACTICAL AND SPHERICAL ASTRONOMY.}
\noindent more. That foundation, however, as I have now ascertained by precise measurement, can serve just as well for a circle of the new \textsc{Reichenbach} design; and I am convinced that the new observatory, once it possesses such a circle, will be able to compete \textls[120]{creditably} not only with the observatory at Palermo but also with the one at Greenwich, although the \textsc{Troughton} meridian circle, which the latter possesses, cost 1800 guineas according to a private communication.

I therefore request permission to order at once a meridian circle of the new design from Mr. \textsc{von Reichenbach}, from whom it will, I hope, still be possible to obtain the fourth, which has not yet been definitely ordered and is already fairly far advanced. But even in this favorable case one will still have to wait at least one year for completion, and much longer if the fourth has already been allotted elsewhere and a fifth has to be begun afresh.
\begin{center}\textls[120]{II. The transit instrument.}\end{center}
\noindent\hspace*{\parindent}I had occasion on my journey to see two transit instruments by \textsc{Reichenbach}, a 6-foot one in München, which belongs to the observatory there, and a smaller one at the observatory of Father \textsc{Placidus Heinrich} in Regensburg; in both the workmanship is worthy of the master. The price of a six-foot transit instrument of the kind that \textsc{Reichenbach} has also supplied to Ofen, Mayland, Neapel, and Pisa is 2100 fl., and I believe I can assert that as much can be accomplished with such an instrument as with the 8-foot one by \textsc{Ramsden} at the Seeberg Observatory, which I know well and which cost much more. Moreover, I have agreed with \textsc{Reichenbach} on several not unimportant improvements to be made to the transit instrument. \textsc{Reichenbach} also declared himself willing to supply transit instruments larger than six feet on request; but in view of other important considerations he himself does not think it advisable to go beyond this size. Since such a transit instrument likewise cannot be delivered until at least one year after it is ordered, I most humbly request permission to place this order now.
\clearpage\SourceLeaf{314}\HistoricalHead{309}{R}{REPORTS AND PROPOSALS FOR THE ACQUISITION OF INSTRUMENTS.}
\begin{center}\textls[120]{III. Equatorial — or equatorially mounted achromatic}\par
\textls[120]{telescope.}\end{center}
\noindent\hspace*{\parindent}The construction of the new observatory is such that only one \textls[120]{or} the other of these two instruments can be installed, and that in the rotunda with the rotating roof: given the truly incomparable excellence of both kinds of instrument, namely \textsc{Reichenbach}'s equatorials and \textsc{Fraunhofer}'s large achromats, it is indeed difficult to make a choice. Fortunately the two instruments have somewhat similar purposes, except that measurement is chiefly what matters with the equatorial, and viewing with the equatorially mounted achromat. Our observatory would lack one of its chief ornaments if it had neither the one nor the other; but whichever of the two is chosen, the absence of the other will not be felt too keenly. Both instruments, moreover, are among the most costly: if, however, an order of priority is to be established with regard to urgency and the instruments are not to be acquired all at once, there can be no doubt that this No. III must rank below the meridian circle and the transit instrument. In München I became thoroughly acquainted with \textsc{Reichenbach}'s equatorial, which belongs to the observatory there: it is a masterpiece of workmanship; Mr. \textsc{von Reichenbach} has supplied similar instruments to Ofen, Neapel, and Pisa. The price is, if I am not mistaken, 3500 florins. — The optical institute in Benedictbeurn supplied to Neapel a large achromat with a focal length of 10 feet and an aperture of \(7\frac14\) inches, equatorially mounted and automatically following the diurnal motion of the celestial bodies by means of clockwork, and it cost 4500 florins: never before had a refractor of this size been made. But since then still further progress has been made: in Benedictbeurn I found that the lenses had been completed for a gigantic achromat with a focal length of 15 feet and an aperture of 9 inches, but that the instrument had yet to be installed, so that its performance on the sky could not yet be observed. Privy Councillor \textsc{von Utzschneider} expressed his willingness to send this quite unique instrument, once it was completed, to the observatory here for a time, without the observatory assuming any obligation,
\clearpage\SourceLeaf{315}\HistoricalHead{310}{L}{PRACTICAL AND SPHERICAL ASTRONOMY.}
\noindent but only so that one might put to the test what can be accomplished by the art of optics, which the institute in Benedictbeurn aims to perfect as far as possible, without regard to profit.

Under these circumstances I would propose postponing for a while yet the order for the instrument to be installed in the rotunda, and indeed even the choice between an equatorial and an equatorially mounted refractor, until astronomical experience allows the value of the great improvements in the optical instruments in Benedictbeurn to be still better appreciated.
\begin{center}\textls[120]{IV. Astronomical clocks.}\end{center}
\noindent\hspace*{\parindent}Because of the extent of the building, the new observatory requires three pendulum clocks, of which one will be needed in the western observing room, one in the eastern, and one in the rotunda. Only two new ones need be acquired, however, since the \textsc{Shelton} clock, although it has already been at the old observatory for nearly half a century, is still a very good clock and is fully adequate for the second position at the new observatory. Of the two new clocks, at least one would have to be of the highest perfection, whereas the requirements for the other need not be quite so high. The instrument maker \textsc{Liebherr}, who has also supplied astronomical clocks to Neapel and to Ofen, as well as for the astronomical observations in the great survey of Bayern\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{The last of these was highly praised to me by the astronomer Mr. \textsc{Soldner}, who has always used this clock for his observations.}\endgroup, undertakes to deliver an astronomical pendulum clock of the highest perfection about 6 months after the order is placed. The only thing that might give rise to misgivings is the extraordinarily low price he asks, namely 25 carolins or 275 florins, scarcely a quarter of what such a clock would cost in England — were one not already accustomed to finding all prices there much lower than elsewhere. Since, moreover, the third clock will not be needed until an instrument is in place in the rotunda, I most humbly request permission to order for the present only one astronomical clock from \textsc{Liebherr}. Even supposing that it still left something to be
\clearpage\SourceLeaf{316}\HistoricalHead{311}{R}{REPORTS AND PROPOSALS FOR THE ACQUISITION OF INSTRUMENTS.}
\noindent desired (which, however, I have no reason at all to expect), nothing would be lost even then; for I would not know where else to obtain even the third clock at an equally low price\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{In the memorandum submitted at the beginning of the year 1815 concerning the instruments needed for the new observatory [see above S. 295] I had indicated the possibility that perhaps only one new clock would need to be acquired, if, that is, among the clocks expected from Lilienthal there were one suitable for the third position. But I have since learned that this is not the case, since none of the clocks still to be delivered from Lilienthal is provided with compensation, and consequently they can be used only for a secondary purpose.}\endgroup.

To sum up, then, the results of this report, my most humble proposal and request is as follows:\par
\hspace*{\parindent}that I be authorized to order at once
\begin{center}\begin{tabular}{@{}rp{.85\textwidth}@{}}
I.&the meridian circle from Saltworks Councillor \textsc{von Reichenbach}.\\
II.&A six-foot transit instrument from him as well.\\
IV.&One of the two clocks still needed, from \textsc{Liebherr}.
\end{tabular}\end{center}

That, on the other hand, the selection and ordering of No. III, the instrument for the rotunda, as well as the ordering of the second clock still needed, be deferred a little longer.

For substantial orders of instruments, the craftsmen ordinarily demand advance payment of part of the price. Although such a demand is not in itself unreasonable, since few craftsmen are in a position to make such large advances out of their own funds, Saltworks Councillor \textsc{von Reichenbach} nevertheless seems not to make this demand, but to expect payment only upon delivery of the instruments.
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\noindent\hspace*{\parindent}I have the honor to append here the itemized statement of the direct travel expenses. The journey did indeed last 36 days, of which 8 days were spent on the outward journey to München by way of Mühlhausen, Gotha, Meiningen, Würzburg, Anspach, Nördlingen, and Augsburg, 12 days on the stay in München, the journey to Benedictbeurn, the stay there, and the return journey to München, and 16 days on the return journey from München by way of Reichenhall, Landshut, Regensburg, and Nürnberg. But since this detour on the return journey and a stay of several days at the Seeberg Observatory were not necessary for the immediate purpose of the journey,
\clearpage\SourceLeaf{317}\HistoricalHead{312}{L}{PRACTICAL AND SPHERICAL ASTRONOMY.}
\noindent I have calculated the return journey on the basis of the same route as the outward journey, in which case the total duration would have been only 28 days.
\begin{flushright}Most humbly\end{flushright}
Göttingen, the 5th of June 1816.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}
\bigskip
\begin{center}\textbf{REMARKS.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Since the construction of the new observatory in Göttingen had dragged on for many years as a result of the political circumstances, the manufacture of the new instruments that were to be installed there was also delayed. The funds required for their acquisition likewise had to be spread over several years, so that \textsc{Gauss} did not come into possession of the instruments until relatively late. The originals of the reports printed here are held by the Curatorium of the University of Göttingen.
\begin{flushright}\textsc{Brendel}.\end{flushright}\par\endgroup
\begin{center}\rule{.24\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{318}\NoSourceHead\HistoricalFoot{XI1.}{40}
\begin{center}
{\large [DETERMINATIONS OF THE SOLAR\\DIAMETER WITH THE TRANSIT TELESCOPE.]}\par\medskip
\textls[150]{CORRESPONDENCE.}\par\medskip
\rule{.64\textwidth}{.3pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Leipzig 1880.]}\par
\rule{.64\textwidth}{.3pt}\par\medskip
\textsc{Gauss} to \textsc{Bessel}, Göttingen, 5. March 1820.
\end{center}

\noindent\hspace*{\parindent}Since with the \textsc{Reichenbach} meridian circle, if one does not wish to rush anything, one can hardly observe more than one solar limb each noon, i.e. the upper or the lower, I wanted to see how large a solar diameter a similar telescope gives and what agreement is obtained; I have therefore recently calculated exactly all the solar diameters I observed with the [\textsc{Reichenbach}] transit telescope and found the following:
\begin{center}
\begin{tabular}{@{}rlrrcc@{}}
&&&Wires&Transit time&Reduced result\\
1819&Aug.&29.&3&\(129\overset{\mathrm{s}}{,}17\)&\(128\overset{\mathrm{s}}{,}23\)\\
&Dec.&26.&5&\(142{,}52\)&\(128{,}21\)\\
1820&Jan.&1.&2&\(142{,}30\)&\(128{,}31\)\\
&&4.&7&\(141{,}91\)&\(128{,}22\)\\
&&12.&7&\(140{,}71\)&\(128{,}13\)\\
&&13.&7&\(140{,}46\)&\(128{,}06\)\\
&&14.&7&\(140{,}60\)&\(128{,}35\)\\
&&15.&7&\(140{,}59\)&\(128{,}49\)\\
&&24.&7&\(138{,}39\)&\(128{,}15\)\\
&Feb.&1.&7&\(136{,}44\)&\(128{,}01\)\\
&&9.&7&\(134{,}60\)&\(128{,}02\)\\
&&15.&7&\(133{,}56\)&\(128{,}28\)\\
&&16.&7&\(133{,}16\)&\(128{,}09\)\\
&&20.&7&\(132{,}53\)&\(128{,}27\)\\
&&22.&7&\(131{,}86\)&\(127{,}98\)\\
&&27.&7&\(131{,}17\)&\(128{,}16\)\\
&&28.&7&\(130{,}95\)&\(128{,}11\)\\
&&29.&7&\(130{,}71\)&\(128{,}02\)\\
&March&5.&7&\(130{,}10\)&\(128{,}11\)\\\cline{2-6}
&\multicolumn{4}{l}{Mean from 122 wires}&\(128{,}160.\)
\end{tabular}
\end{center}
\clearpage\SourceLeaf{319}\HistoricalHead{314}{L}{PRACT. AND SPHER. ASTRONOMY. REICHENBACH TRANSIT INSTRUMENT.}
\noindent This agrees very closely with the value in \textsc{Carlini}'s tables. The observations in the fall are excluded here, because the solar filter had cracked at the beginning of September, and until I received a new one from \textsc{Reichenbach} I was compelled to use another, through which the Sun appeared red and not so well defined as through the \textsc{Reichenbach} [ones]. The observations are also not numerous for this very reason, because I trusted them less,
\begin{center}21 wires give on average \(128\overset{\mathrm{s}}{,}213\).\end{center}
\noindent On the days when the difference from the mean is particularly large, as on 14. and 15. January, the Sun shimmered very strongly.

\begin{center}\textsc{Bessel} to \textsc{Gauss}, Königsberg, 20. November 1820.\end{center}
\noindent\hspace*{\parindent}. . . . . . \{The 65 solar observations cited above give me the mean semidiameter of the Sun in the direction of RA \(=16'1\overset{\prime\prime}{,}245\) and in the direction of decl[ination \(=\)] \(16'1\overset{\prime\prime}{,}11\); the first number is hardly different from the one you once communicated to me.\}

\begin{center}\textsc{Gauss} to \textsc{Bessel}, Göttingen, 11. March 1821.\end{center}
\noindent\hspace*{\parindent}. . . . . . Of my own observations with the t[ransit] t[elescope], 271 appulses from January—July 1820 give the mean semidiameter [of the Sun] as \(16'1\overset{\prime\prime}{,}01\).

\begin{center}REMARKS.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}The \textsc{Reichenbach} transit instrument was received by \textsc{Gauss} in November 1818. The scanty notes preserved in the posthumous papers and not suitable for printing cover observations of about 60 principal stars, whose declinations \textsc{Harding} determined at the same time with the \textsc{Repsold} meridian circle (cf. Werke IV, S. 426). These notes point chiefly to a series of observations from 27. July to 29. August 1819, although the observations were continued at least until March 1820, as is clear from the preceding letter. Only the occasional positional ties of planets, however, have been published (Werke VI, S. 423—424).

In addition, the transit instrument was used in the years 1819—1822 for the observation of moon-culminating stars, to which, by the well-known method given by \textsc{Nicolai} and at \textsc{Gauss}'s suggestion, he himself, \textsc{Nicolai} in Mannheim, \textsc{Soldner} in Bogenhausen, \textsc{Encke} on the Seeberg, \textsc{Schumacher} in Altona, F. G. W. \textsc{Struve} in Dorpat, and \textsc{Bessel} in Königsberg tied the Moon (cf. Werke VI, S. 441 and elsewhere).

See also the paper on \textsc{Gauss}'s astronomical work, Werke XI2.
\begin{flushright}\textsc{Brendel}.\end{flushright}
\begin{center}\rule{.24\textwidth}{.3pt}\end{center}
\par\endgroup
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{320}\NoSourceHead\HistoricalFoot{}{40\textsuperscript{*}}
\begin{center}
{\large [ON THE\\REPSOLD MERIDIAN CIRCLE.]}\par\medskip
\textls[150]{CORRESPONDENCE.}\par\medskip
\textsc{Gauss} to \textsc{Gerling}, Göttingen, 25. August 1818.
\end{center}

\noindent\hspace*{\parindent}. . . . . . A few weeks ago I contributed a short paper on the \textsc{Repsold} circle to the local G[elehrten] A[nzeigen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{1818 S. 1257, Werke VI, S. 410.]}\endgroup], which you will presumably have read and from which you will have seen the excellence of this instrument in more detail. The microscopes are attached not directly to the stone, but to the (sliding part of the) bearings, by arms that pivot on two conical points, so that the microscopes have a small motion perpendicular to the face of the instrument. This is necessary because the circle is not an absolutely perfect plane, and with the aid of a small roller on the microscopes that runs along the face of the circle, they always remain at exactly the same distance from it. The microscopes are not adjusted according to the level, but once set they remain where they are; several times a day, however, or rather close to the time of each important observation, the level is applied and the microscopes are \textls[120]{read} at the same time (each 2 times, because) the level is also reversed each time). My experience has convinced me of the necessity of this procedure; at first I applied the level less often and observed more in \textsc{Pond}'s manner, referring the stars to the nearest culminations of Polaris; but in 12 hours the microscopes often shift by 3 to 4 seconds, and always together, which seems to indicate a rocking of the stone, in the form of a rotation about a horizontal axis running from east to west. I consider it a defect of \textsc{Pond}'s circle that it lacks such a safeguard as my splendid level.

I shall not be able to give a definitive result for the latitude until a year and a day have passed, when several circumpolar stars at both culminations
\clearpage\SourceLeaf{321}\HistoricalHead{316}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. REPSOLD MERIDIAN CIRCLE.}
\noindent have been observed often enough. It presumably lies between \(51^\circ31'49''\) and \(50''\). I send you some zenith distances so far reduced to the beginning of 1818, to which I add \textsc{Pond}'s polar distances and the latitude that follows from them. Of course, this procedure is unworthy of the \textsc{Repsold} circle, and conversely, once the latitude has been derived from c[ircum]p[olar] stars, the declinations will have to be inferred from it. For the present, however, one may infer from this that my declinations will probably differ only very little from \textsc{Pond}'s. For \(\alpha\) Librae the agreement with the others would be still closer if I had used the same refraction as \textsc{Pond} (I used \textsc{Bessel}'s table). I have not yet reduced the obs[ervations] of several other stars. The number of obs[ervations] has been calculated according to the formula \(\frac{4ab}{a+b}\), where \(a\) denotes the number of obs[ervations] when the circle was on the east side, \(b\) the number when it was on the west side (in accordance with my theory of probability).

Daytime observations only
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{@{}l|r|rrr|rrr|rrr@{}}\hline\hline
&Obs.&\multicolumn{3}{c|}{Z[enith] D[istance]}&\multicolumn{3}{c|}{\shortstack{\textsc{Pond}'s Pol[ar]\\Dist[ance]}}&\multicolumn{3}{c}{Latitude}\\\hline\hline
Polaris L. C.&\(16{,}5\)&\(-40^\circ\)&\(7'\)&\(53\overset{\prime\prime}{,}60\)&\(1^\circ\)&\(39'\)&\(44\overset{\prime\prime}{,}35\)&\(51^\circ\)&\(31'\)&\(50\overset{\prime\prime}{,}75\)\\
\(\beta\) Ursae min. U. C.&\(13{,}7\)&\(-23\)&22&\(7{,}18\)&15&6&\(2{,}50\)&&&\(50{,}32\)\\
Capella U. C.&\(8{,}9\)&\(+5\)&43&\(46{,}87\)&44&11&\(57{,}65\)&&&\(49{,}22\)\\
Arcturus&\(18{,}5\)&\(+31\)&23&\(43{,}25\)&69&51&\(53{,}95\)&&&\(49{,}30\)\\
\(\beta\) Leonis&14&\(+35\)&56&\(26{,}01\)&74&24&\(37{,}50\)&&&\(48{,}51\)\\
\(\alpha\) Orionis&\(8{,}9\)&\(+44\)&9&\(57{,}13\)&82&38&\(8{,}85\)&&&\(48{,}28\)\\
\(\alpha^2\) Librae&\(13{,}7\)&\(+66\)&48&\(30{,}11\)&105&16&\(38{,}70\)&&&\(51{,}41\)
\end{tabular}\par\endgroup\end{center}
\noindent . . . . . . . . . . . .

\begin{center}REMARKS.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}The items in the posthumous papers concerning \textsc{Gauss}'s investigations with the \textsc{Repsold} meridian circle are extremely scanty and not suitable for printing. \textsc{Gauss} received the circle in April 1818 and, in addition to carefully examining the instrument, carried out chiefly an extended series of determinations of the declinations of circumpolar stars and some determinations of right ascension, in particular of Polaris. The observations with the instrument, however, soon receded into the background when \textsc{Gauss} came into possession of the \textsc{Reichenbach} meridian circle in August 1819, to which he now turned his attention. Cf. the paper on \textsc{Gauss}'s astronomical work, Werke XI2.
\begin{flushright}\textsc{Brendel}.\end{flushright}
\begin{center}\rule{.24\textwidth}{.3pt}\end{center}
\par\endgroup
\clearpage\endgroup

\clearpage\begingroup
\providecommand{\ReichenbachSymbolFont}{}
\SourceLeaf{322}\NoSourceHead
\begin{center}
{\large [OBSERVATIONS WITH THE\\REICHENBACH MERIDIAN CIRCLE.]}\par\medskip
CORRESPONDENCE.\par\medskip
\rule{\textwidth}{.3pt}\par
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II1, Berlin 1900 and II2, Berlin 1909. Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Leipzig 1880. Briefwechsel zwischen \textsc{Olbers} und \textsc{Bessel}, 2 volumes, Leipzig 1852.]}\par
\rule{\textwidth}{.3pt}\par\medskip
\textsc{Gauss} to \textsc{Olbers}[, Göttingen, May 1819].
\end{center}

\noindent\hspace*{\parindent}. . . . . . No one has yet investigated the constant errors of altitude-measuring instruments, not even \textsc{Bessel}. My opinion is that each instrument is an individual in this respect and that we do not yet know the truth at all. Every instrument, owing to its construction as well as to the \textls[120]{flexures} of its parts, will have errors of the form \(\alpha\sin z+\beta\cos z\) in the measured zenith distances; the second term drops out for instruments that can be reversed, and thus not for \textsc{Pond}'s circle, but in all probability it is imperceptible. In my opinion, however, the first term cannot be eliminated with certainty by any amount of balancing, and I see no way at all of investigating it except by means of the {\ReichenbachSymbolFont ☿}-horizon[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{{\ReichenbachSymbolFont ☿} \(=\) mercury.]}\endgroup]. Unfortunately, these observations are very laborious, and so far I have made only a couple, which show that \(\alpha\) can only be very small for \textsc{Repsold}'s circle. If \textsc{Bessel}'s [\textsc{Cary}] circle were free of error, then, to judge from the results, \(\alpha\) for \textsc{Pond}'s circle
\clearpage\SourceLeaf{323}\HistoricalHead{318}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\noindent would have to be about \(=-3\overset{\prime\prime}{,}3\) a[nd] for \textsc{Repsold}'s circle \(=-4\overset{\prime\prime}{,}8\), which I find hard to accept; I would sooner concede that \textsc{Pond}'s circle is free of error and that \(\alpha=-1\overset{\prime\prime}{,}5\) for me a[nd] \(=+3\overset{\prime\prime}{,}3\) for \textsc{Bessel}. . . . . . .

\begin{center}\textsc{Bessel} to \textsc{Gauss}, 20. March 1820.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . As for the new instr[ument, the Königsberg \textsc{Reichenbach} meridian circle], its quality will depend chiefly on the constancy of its line of collimation, on which point I have as yet no experience, owing to the weather and some changes in the reticle. At first, to settle this point, I shall reverse the instr[ument] very frequently; later, once the flexure of the telescope has been investigated, it will be more expedient to leave the circles untouched for a long time. — In the meantime I have no doubt that continued obs[ervations] will provide a number of hints as to how the instrument can be used to good advantage. — You are certainly right in recommending the use of high magnifications; but practice and habit count for a great deal here too, and if it should turn out that the obs[ervation] can be made just as accurately with the second eyepiece (the next weakest), it would have the advantage that one would then not need to touch the telescope at all, since this eyepiece gives a sufficiently good view of all the wires. — Since with 44-f[old] magnif[ication] and 3 thick metal wires I formerly obtained a fairly small observational error (\(0\overset{\prime\prime}{,}1022\)), it is to be expected that the magnification of which I am speaking, 5 fine wires, and a telescope with greater light-gathering power will reduce it by half, in which case I would still regard the convenience afforded by the eyepiece mentioned as \textls[120]{equal} to the advantage that might be expected from the higher magnif[ication]. As soon as a sustained spell of clear weather sets in, I shall make trials with the different eyepieces. . . . . . .

. . . . . . Four obs[ervations] of the Pole Star, of which the first 2 and the last 2 were made in opposite positions, give me the latitude \(54^\circ42'50''\,79\). Later I made an unsuccessful attempt to take this star's z[enith] d[istance] from \textls[120]{oil}; the vessel was about 8 inches wide and 16 inches long, but even so the surf[ace] was not plane,
\clearpage\SourceLeaf{324}\HistoricalHead{319}{R}{OBSERVATIONS WITH THE REICHENBACH MERIDIAN CIRCLE.}
\noindent as the indistinct image of the star showed. I shall now try water, which will probably give better results. . . . . . .\} [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The curvature of the mercury horizon due to capillarity was presumably the reason why neither \textsc{Gauss} nor \textsc{Bessel} used it regularly from the outset. Cf. the passage from the letter printed on page 342.]}\endgroup]

\begin{center}\textsc{Olbers} to \textsc{Bessel}, 20. April 1820.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . I have not yet learned anything more definite about the outcome of either \textsc{Pond}'s or \textsc{Gauss}'s attempts to observe with a mercury horizon. . . . . . .\}

\begin{center}\textsc{Bessel} to \textsc{Gauss}, 30. April 1820.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . For the latitude I have [with the new \textsc{Reichenbach} meridian circle] only a few results, because the weather is only rarely calm enough; these few, however, agree well, and I am sending them to you, since you yourself know best what value should be attached to such one-sided determinations. They are observations of the double altitude of the Pole Star from a \textls[120]{water} horizon, which were calculated using the declination from my tables. . . . . . .

. . . . . . On this basis the latitude will be close to \([54^\circ42']50''\), although one is still far from being able to assert this to within \(0\overset{\prime\prime}{,}1\) or \(0\overset{\prime\prime}{,}2\). Direct observations would give about \(51\overset{\prime\prime}{,}6\), or the flexure at the horizon would be about \(=3''\). — Had one applied the rigorous test by obs[ervations] from a horizon to the repeating circles in accordance with my earlier proposal, one would perhaps always have found the same absolute altitudes here too; for these instruments seem to me to be still \textls[120]{far} more dangerous than our simpler meridian circles, especially since the flexure of the circles and the error discovered by \textsc{Bohnenberger}[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Effect of gravity on the axis: \textsc{Bohnenberger}, \textit{Zusatz zu dem} — (printed in Werke VI, S. 393) — \textit{Schreiben des Herrn Hofrath Gauss}, Zeitschrift für Astronomie, Bd. 4, S. 141, July-August 1817.]}\endgroup] come into play as well. My \textsc{Cary} circle, however, is so constructed that flexure is quite out of the question; — if the new [\textsc{Reichenbach}] ci[rcle] gives the same latitude and consequently the ground for doubt either is weakened or disappears altogether, it will be unnecessary actually to carry out the long-planned series of observations of the Pole Star from a horizon. . . . . . . .\}
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{325}\HistoricalHead{320}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\begin{center}\textsc{Bessel} to \textsc{Olbers}, 11. May 1820\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The letters from \textsc{Bessel} to \textsc{Olbers} could not be compared with the originals at the time of printing, because their whereabouts, as well as those of \textsc{Olbers}'s posthumous papers as a whole, could not be ascertained.]}\endgroup.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . I have several tests [with \textsc{Reichenbach}'s meridian circle] in hand, of which the one with the water horizon will take the longest, since very calm weather is required for it, and stars that culminate at suitable altitudes are not very common. In the meantime I have observed about 20 culminations, some toward the south and some toward the north, thereby increasing the effect of flexure by observing a distance on different sides of the zenith both directly and from the water horizon. As soon as the number of observations is sufficient, I shall try to determine the flexure and then compare it with that found in another way. For I have begun a series of observations of the Pole Star that gives me its altitudes quite independently not only of flexure but also of several other, at least possible, errors, about which I will write to you another time: namely, the measurement of its double altitude or of the distance of the reflected image from the star itself: in this way I obtain the latitude, and this, compared with that obtained by reversing the instrument, gives the flexure. . . . . . .\}

\begin{center}\textsc{Gauss} to \textsc{Bessel}, 12. May 1820.\end{center}
\noindent\hspace*{\parindent}. . . . . . The collimation error[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Index error of the circle.]}\endgroup\ of \textsc{Reichenbach}'s meridian circle] does not, after all, seem to be entirely invariable. Since 21. Febr[uary] I have so far reversed the instrument only twice; in the first period the position of the pole was virtually constant, but in the third it was appreciably smaller at first, and now it seems rather to be larger (in the first period the average was \(321^\circ29'31''\,87\)), as the following table shows, in which all obs[ervations] of one and the same star separated by 12 hours have been entered (and, pending a more exact reduction, without regard to the change in declination over 6 hours). (You can also see from it that I occasionally observe stars of the \(5^{\mathrm{ten}}\) magnitude at midday.)
\clearpage\SourceLeaf{326}\HistoricalHead{321}{R}{OBSERVATIONS WITH REICHENBACH'S MERIDIAN CIRCLE.}\HistoricalFoot{XI1.}{41}
\begin{center}\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2.3pt}
\begin{tabular}{@{}rlr|rlr@{}}
April 13.&\(\zeta\) Cephei&\(321^\circ29'29\overset{\prime\prime}{,}36\)&April 18.&\(\delta\) Cephei&\(321^\circ29'30\overset{\prime\prime}{,}23\)\\
&\(\gamma\) Cassiopeiae&\(30{,}42\)&&\(\iota\) Cephei&\(29{,}99\)\\
&North St[ar]&\(30{,}40\)&&\(\kappa\) Cassiopeiae&\(29{,}83\)\\
&\(\delta\) Cassiop[eiae]&\(29{,}53\)&&North Star&\(29{,}49\)\\
&\(\varepsilon\) Cassiop[eiae]&\(29{,}43\)&» 19.&\(\beta\) Cassiop[eiae]&\(31{,}25\)\\
&\(\beta\) Ursae min.&\(30{,}42\)&» 21.&North Star&\(30{,}21\)\\
&\(\zeta\) Cephei&\(28{,}74\)&» 22.&\(\gamma\) Cephei&\(30{,}40\)\\
&\(\iota\) Cephei&\(30{,}46\)&» 24.&\(\varepsilon\) Cephei&\(31{,}57\)\\
&\(\alpha\) Ursae mai.&\(29{,}67\)&» 25.&\(\alpha\) Ursae&\(31{,}23\)\\
» 15.&\(\kappa\) Draconis&\(30{,}27\)&» 26.&\(\iota\) Cephei&\(31{,}81\)\\
&\(\omega\) Cephei (5 mag.)&\(29{,}53\)&&\(\lambda\) Draconis&\(30{,}54\)\\
&North Star&\(31{,}17\)::&May 10.&\(\lambda\) Draconis\begingroup\GaussNewcommand{\thefootnote}{*)}\raisebox{.65ex}{\footnotemark}\endgroup&\(31{,}70\)\\
» 17.&\(\alpha\) Ursae mai.&\(30{,}53\)&&\(\gamma\) Cephei&\(31{,}79\)\\
&North Star&\(29{,}58\)&» 11.&\(\gamma^2\) Ursae min.&\(32{,}54\)\\
» 18.&North Star&\(30{,}82\)&&\(\beta\) Ursae min.&\(32{,}84\)
\end{tabular}\par\endgroup\end{center}
\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{In the interval, almost always unfavorable in the morn[ing] h[ours]; also hindered by my tiresome lectures.}\endgroup

\noindent\hspace*{\parindent}I should like to know how, if you have a similar experience, you intend to proceed with the final reduction of the observations. If one reverses the instrument quite often, and thus makes the periods very short, it might be most expedient to take the (proper) mean of all the determinations in each period as the basis for the position of the pole; but that cannot always be done. If in a longer period the position of the pole appears to vary somewhat, yet one cannot establish \textls[120]{when} a change occurred or to what extent it came about gradually, then \textls[120]{some arbitrariness} in the reduction seems hardly avoidable. . . . . . .

To compare the results of our circles, I should like you to send me some obs[ervations] of \textsc{Maskelyne}'s stars[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Maskelyne} had in 1805 published his catalog of 36 fundamental stars. The cells in the following table contain the number of obs. of these 36 stars.]}\endgroup]. I would send you several at once if I knew which ones you have chiefly observed. So that you for your part are not in the same position, I set down the Poll[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{English term for »register«.]}\endgroup] here as it stands today
\clearpage\SourceLeaf{327}\HistoricalHead{322}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\begin{center}\begingroup\setlength{\tabcolsep}{5pt}
\begin{tabular}{r|r|r|r|r|r|r|r|r@{\qquad}lr}
4&12&18&6&4&—&—&—&5&i.e. \(\gamma\) Pegasi&4 times\\
3&4&11&6&2&1&—&—&—&\(\alpha\) Arietis&3 »\\
4&11&12&4&2&—&—&—&3&\(\alpha\) Ceti&4 »\\
10&9&11&2&1&—&2&2&4&\(\alpha\) Tauri&10 » etc.\\\cline{1-9}
\multicolumn{9}{l}{Total 153 obs[ervations].}&&
\end{tabular}\par\endgroup\end{center}

\noindent\hspace*{\parindent}I choose Procyon at random; apparent z[enith] d[istance] corrected only for refraction according to your tables
\begin{center}\begingroup\setlength{\tabcolsep}{4pt}
\begin{tabular}{rlr}
\multicolumn{3}{c}{First period, position of the pole \(321^\circ29'31\overset{\prime\prime}{,}87\)}\\
52&i.e. February 22.&\(45^\circ48'49\overset{\prime\prime}{,}68\)\\
58&&\(\phantom{45^\circ48'}49{,}23\)\\[.7ex]
\multicolumn{3}{c}{Second period, position of the pole \(38^\circ25'53\overset{\prime\prime}{,}54\)}\\
85&&\(314^\circ\ 6'37\overset{\prime\prime}{,}10\)\\
88&&\(\phantom{314^\circ\ 6'}36{,}06\)\\
89&&\(\phantom{314^\circ\ 6'}37{,}29\)\\
90&&\(\phantom{314^\circ\ 6'}36{,}42\)\\[.7ex]
\multicolumn{3}{c}{Third period, (data for the det[ermination] of the pole: above)}\\
106&&\(45^\circ48'46\overset{\prime\prime}{,}61\)\\
107&&\(\phantom{45^\circ48'}46{,}32\)\\
108&&\(\phantom{45^\circ48'}47{,}42\)\\
109&&\(\phantom{45^\circ48'}47{,}93\)\\
117&&\(\phantom{45^\circ48'}47{,}19\)\\
130&&\(\phantom{45^\circ48'}46{,}59.\)
\end{tabular}\par\endgroup\end{center}

\noindent\hspace*{\parindent}I do not yet venture to make any determination of my latitude; if it were permissible to combine the positions of the pole for the 1. and 2. periods, it would be \(51^\circ31'49\overset{\prime\prime}{,}16\); but I have reason to believe that the collimation error changed somewhat in the first days after the first reversal; at that time the weather did not immediately permit me to observe circumpolar stars. At the second reversal it was more favorable, and for 13 stars that I had observed before, I obtained the immediately following opposite culmination (this seems to me in general to be the surest method), but unfortunately at that time there had been a slight disturbance of the reticle in the interval (perhaps due to an insect or something else that had fallen on it); in any case these 13 stars gave
\clearpage\SourceLeaf{328}\HistoricalHead{323}{R}{OBSERVATIONS WITH REICHENBACH'S MERIDIAN CIRCLE.}
\noindent on average almost exactly \(51^\circ31'48\overset{\prime\prime}{,}00\). It goes without saying that this still includes any flexure \textls[120]{or any other} effect of gravity, with respect to which \textls[120]{each} instrument must be considered as an individual, and it is essential that the effect be determined by direct observation (which, in any case, is not urgent). Only recently, namely on the very evening before receiving your letter, did I make my first observation of the North Star on a water horizon; it is to be repeated more often in the future. That observation gave
\begin{center}\begingroup\fontsize{8.5}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}l@{\quad}l@{}}
May 10. or \(130^{\mathrm{d}}12^{\mathrm{h}}56^{\mathrm{m}}\)&\\
\raisebox{.5\normalbaselineskip}{\(\left.\begin{array}{@{}rrrr@{}}\text{direct}&319^\circ&50'&20\overset{\prime\prime}{,}51\\\text{reflect[ed]}&220&5&3{,}99\end{array}\right\}\)}&\begin{tabular}{@{}rrrrl@{}}T[rue] Z[enith]—D[istance]&\(40^\circ\)&\(7'\)&\(21\overset{\prime\prime}{,}74\)&(roughly\\Decl[ination]&88&20&\(51{,}05\)&calculated)\\\cline{1-4}Latitude&51&31&\(47{,}21\)&\(-d\delta.\)\end{tabular}
\end{tabular}\par\endgroup\end{center}

\begin{center}\textsc{Bessel} to \textsc{Olbers}, 5. June 1820.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . My investigations of the latitude now give on average, on the assumption of the declination of the Pole Star, \(50\overset{\prime\prime}{,}18\); without a water horizon, \(51\overset{\prime\prime}{,}9\) for the latitude. . . . . . .\}

\begin{center}\textsc{Bessel} to \textsc{Gauss}, 1. June 1820.\end{center}
\noindent\hspace*{\parindent}\{With my warmest thanks for the many instructive communications in your letter of 12. May, I send you here some series of observations of \textsc{Maskelyne}'s stars, which will now show how our circles compare with one another: . . . . . .\}

[there follow observations of \(\alpha\) Aurigae, \(\beta\) Tauri, \(\alpha\) Canis mai., \(\alpha\) Geminorum, \(\alpha\) Canis min., \(\beta\) Geminorum, from March 6. to May 25.]
\clearpage\endgroup

\clearpage\begingroup
\hypertarget{en-native-328b}{}\HistoricalHead{323}{R}{OBSERVATIONS WITH THE REICHENBACH MERIDIAN CIRCLE.}\HistoricalFoot{}{41\textsuperscript{*}}
\begin{center}\textsc{Gauss} to \textsc{Bessel}, 28 June 1820.\end{center}
\noindent\hspace*{\parindent}. . . . . . I found your observations of 6 stars very interesting. I send you here my observations of the same stars. It seems that most of them agree closely with yours and that my obs[ervations] give the polar distances only about \(1''\) greater, except in the case of Sirius, for which my obs[ervations] give the polar distance a good \(7''\) greater.
\clearpage\SourceLeaf{329}\HistoricalHead{324}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\noindent Here are my observations[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Apparent places.]}\endgroup]. The date is indicated by the count of sidereal days, so that, for example, 53 denotes the culmination on 23 February.
\begin{center}\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}
\par\endgroup\end{center}

\noindent\hspace*{\parindent}I have also included the obs[ervations] of \(\alpha\) Virginis made so far, in the hope that this will help somewhat to explain the large difference for Sirius. The refractions have all been calculated from your table (which I have put into a somewhat different form for my own use).

In the even-numbered periods I entered at once the complements to \(360^\circ\) of what the instrument gave. The app[arent] zenith distance of the pole is
\begin{center}\begingroup\setlength{\tabcolsep}{3pt}
%
\par\endgroup\end{center}
\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotetext{Except for the last (IV), which is based on only a very few circumpol[ar] star obs[ervations] and is perhaps about \(1''\) too small.}\endgroup
\clearpage\SourceLeaf{330}\HistoricalHead{325}{R}{OBSERVATIONS WITH THE REICHENBACH MERIDIAN CIRCLE.}
\noindent\hspace*{\parindent}All the above obs[ervations], except those of Capella, have been calculated from \textsc{Harding}'s auxiliary table. I set down only the means\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\footnotetext{\textls[120]{Without proper motion}, reduced to the beg[inning] o[f] 1820.}\endgroup:
\begin{center}\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}c|c|c|}\hline\hline
\(\beta\) Tauri&Sirius\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup&Preceding Castor\\\hline\hline
\begin{tabular}[t]{@{}lrr@{}}
I.&3&\(28^\circ26'41\overset{\prime\prime}{,}24\)\\
II.&4&\(41{,}75\)\\
III.&4&\(40{,}97\)\\[.8ex]
G[\textsc{auss}]&11&\(28^\circ26'41\overset{\prime\prime}{,}33\)\\
B[\textsc{essel}]&&\(42{,}55\)\\
Diff[erence]&&\(+1{,}22\)
\end{tabular}&
\begin{tabular}[t]{@{}lrr@{}}
I.&5&\(-16^\circ28'35\overset{\prime\prime}{,}91\)\\
II.&10&\(36{,}01\)\\
III.&4&\(35{,}93\)\\
IV.&1&\(34{,}71\)\\[.8ex]
G.&20&\(-16^\circ28'35\overset{\prime\prime}{,}90\)\\
B.&&\(28{,}90\)\\
Diff.&&\(+7{,}00\)
\end{tabular}&
\begin{tabular}[t]{@{}lrr@{}}
I.&1&\(32^\circ16'20\overset{\prime\prime}{,}50\)\\
II.&5&\(21{,}67\)\\
III.&6&\(22{,}28\)\\[.8ex]
G.&12&\(32^\circ16'21\overset{\prime\prime}{,}88\)\\
B.&&\(23{,}20\)\\
Diff.&&\(+1{,}32\)
\end{tabular}
\end{tabular}\par\endgroup\end{center}
\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotetext{From my obs[ervations] of Sirius I have found the prob[able] error of a single obs[ervation] \(=0\overset{\prime\prime}{,}61\).}\endgroup
\begin{center}\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}c|c|c@{}}\hline\hline
Procyon&Pollux&Spica\\\hline\hline
\begin{tabular}[t]{@{}lrr@{}}
I.&2&\(5^\circ40'41\overset{\prime\prime}{,}07\)\\
II.&4&\(42{,}45\)\\
III.&8&\(42{,}39\)\\
IV.&2&\(43{,}39\)\\[.8ex]
G.&16&\(5^\circ40'42\overset{\prime\prime}{,}36\)\\
B.&&\(43{,}00\)\\
Diff.&&\(+0{,}64\)
\end{tabular}&
\begin{tabular}[t]{@{}lrr@{}}
II.&4&\(28^\circ27'5\overset{\prime\prime}{,}80\)\\
III.&10&\(6{,}41\)\\[.8ex]
G.&14&\(28^\circ27'6\overset{\prime\prime}{,}24\)\\
B.&&\(7{,}10\)\\
Diff.&&\(+0{,}86\)
\end{tabular}&
\begin{tabular}[t]{@{}lrr@{}}
III.&6&\(-10^\circ13'6\overset{\prime\prime}{,}67\)\\
IV.&4&\(4{,}22\)\\[.8ex]
G.&10&\(-10^\circ13'5\overset{\prime\prime}{,}69\)
\end{tabular}
\end{tabular}\par\endgroup\end{center}

\noindent\hspace*{\parindent}The weather has been extremely bad throughout June; I have obtained only a couple of circumpolar star observations. In general your climate must be \textls[120]{much} better than the climate here. If I were to base the place of the pole solely on the North Star, I would not have had a single determination in the space of a month (hardly even a \textls[120]{one-sided} one). For me a number of standard stars is a real necessity. In favorable weather, moreover, I have found it quite feasible to observe the North Star even by day with a water mirror; you will have found a complete obs[ervation] of this kind, which I made on 13 May, in the local G[elehrten] A[nzeigen, Werke VI, S. 429]. — Since opening the diary I have obtained only 29 observations of the Sun with the circle. Most of the simultaneous obs[ervations] with the t[ransit] t[elescope] have not yet been reduced (because one wire or another is so often missed in observing the Sun or the stars compared with it, I have postponed the reduction until I should have the wire intervals of the new reticle from 25 complete North St-[ar observations], a total I reached only yesterday; for this very reason most of the right ascensions with the circle have not yet been reduced either). Compared with the Mayland ephemerides, my observations up to the solstice give, with few exceptions, the Sun's place somewhat farther north; three observations near the solstice, on the other hand, give:
\clearpage\SourceLeaf{331}\HistoricalHead{326}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE AND POSTHUMOUS PAPERS.}
\[
\left.\begin{array}{rr}\text{June }20&-1\overset{\prime\prime}{,}54\\25&+0{,}64\\27&+0{,}23\end{array}\right\}\quad\text{Mean }-0\overset{\prime\prime}{,}22.
\]

\noindent\hspace*{\parindent}Accordingly, the solar tables now seem to require an increase in the epoch; but I cannot yet judge the amount until the obs[ervations] have been continued long enough after the solstice and examined more rigorously. I suspect, however, that it will turn out to be at least as large as, if not larger than, what your increase in the right ascensions of the fundamental stars entails. . . . . . .
\clearpage\endgroup

\clearpage\begingroup
\hypertarget{en-native-331b}{}\HistoricalHead{326}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE AND POSTHUMOUS PAPERS.}
\begin{center}\textsc{Bessel} to \textsc{Gauss}, 10 July 1820.\end{center}
\noindent\hspace*{\parindent}\{Your kind letter of 28 June has drawn my attention to an error concerning Sirius. . . . . . . If one corrects this error, then 23 obs[ervations], accurately reduced, give \(106^\circ28'33\overset{\prime\prime}{,}57\), and, if one excludes two of them that were made on 7 and 11 March, when I did not yet have the instrument sufficiently in order, \(33\overset{\prime\prime}{,}15\). For \(\alpha\) Virginis I find from 16 obs[ervations] \(100^\circ13'5\overset{\prime\prime}{,}50\); for \(\alpha\) Leonis from 13 o[bservations] \(77^\circ9'24\overset{\prime\prime}{,}01\); for \(\beta\) Leonis from 14 o[bservations] \(74^\circ25'18\overset{\prime\prime}{,}21\). — I am now engaged in reducing several stars, so that you can and will receive several more points of comparison.

In the meantime, it is apparent from everything that your polar distances will turn out somewhat greater than mine. The reason for this will presumably become clear; but I note that besides the flexure there may be another small cause of discrepancy, which it might be worth the trouble to eliminate entirely, so that we may agree \textls[120]{perfectly} before we reach the final result. It is probably not entirely immaterial where one hangs the external thermometer. . . . . . .

I have used the persistently overcast weather to reduce some observations, and in particular I have sought to determine the flexure. Two series of obs[ervations], however, are not in good agreement, for from the one I find this flexure at the horizon \(=2''\) and from the other \(=1''\); I cannot yet say exactly how far this lies outside what is probable, but I am continuing this investigation and
\clearpage\SourceLeaf{332}\HistoricalHead{327}{R}{OBSERVATIONS WITH THE REICHENBACH MERIDIAN CIRCLE.}
\noindent hope, if only the weather finally changes, soon to come fairly close to the truth, the possibility of daytime observations by reflection from water being helpful in this. Since 23 June I have not been able to observe the Pole Star in this way, as only 3 culminations have occurred in clear but unsettled weather. Moreover, I believe I must increase my polar altitude to \(50\overset{\prime\prime}{,}7\) and decrease the declination in my tables by \(0\overset{\prime\prime}{,}30\). I cannot yet assert that this last change is correct, since some series indicate a greater decrease just as definitely as others indicate the correctness of the tables, or even a slight increase; and here it almost seems to me that the two are separated from one another by the fact that the nighttime culmination passed into a daytime culmination. It will in any case be very problematic to draw definitive results before a year has passed. . . .
According to my investigations thus far, you must, unless refraction produces a small difference, find the flexure of your instrument very nearly \(=0\). I am very eager to hear what your investigations will actually yield; but perhaps I shall already find a preliminary result in the article in the G[elehrten] Anz[eigen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Gottingische Gelehrte Anzeigen, issue 91, 1820 June 5; Werke VI, S. 429.]}\endgroup], which you mention but which has not yet arrived here. . . . . . .\}

\begin{center}\textsc{Bessel} to \textsc{Olbers}, 3 August 1820.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . As soon as I had provisionally determined the flexure of my instrument to be \(=1\overset{\prime\prime}{,}5\) and compared the polar distances thus corrected with those communicated to me from Göttingen, I recognized that the Göttingen instrument must have a much smaller flexure; but I can scarcely believe that it should be altogether imperceptible. . . . . . .\}

\begin{center}\textsc{Gauss} to \textsc{Bessel}, 17 August 1820.\end{center}
\noindent\hspace*{\parindent}. . . . . . For some time I have been observing the zenith stars that \textsc{Schumacher} had observed in Lauenburg last year. Each star has been observed 3 times or more in both positions of the instrument. 13 stars are now completed, and I hope soon to finish the remaining 5 or 6 as well. I have now carried out the reduction to the beginning of 1820 (entirely with
\clearpage\SourceLeaf{333}\HistoricalHead{328}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\noindent your elements). I think \textsc{Schumacher} told me that he had asked you, too, to make obs[ervations] of these stars. Perhaps, then, you too already have the data for comparison. Here are my results:
\begin{center}\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}lrrrllr@{}}
47 Draconis&\(7^\circ\)&\(38'\)&\(26\overset{\prime\prime}{,}35\)&N.&I[ndex] E[rror]&\(2'17\overset{\prime\prime}{,}19\)\\
Cephei 2 Hev.&6&50&\(16{,}06\)&&&\(16{,}96\)\\
48 Draconis&6&2&\(55{,}95\)&&&\(17{,}36\)\\
53 Draconis&5&1&\(32{,}34\)&&&\(17{,}06\)\\
33 Cygni&4&29&\(25{,}71\)&&&\(18{,}35\)\\
49 Draconis&3&52&\(25{,}79\)&&&\(17{,}18\)\\
46 Draconis&3&49&\(49{,}51\)&&&\(16{,}62\)\\
51 Draconis&1&35&\(38{,}56\)&&&\(16{,}96\)\\
\(\kappa\) Cygni&1&30&\(37{,}18\)&&&\(17{,}20\)\\
20 Cygni&1&0&\(18{,}21\)&&&\(17{,}54\)\\
\(\iota\) Cygni&0&10&\(46{,}28\)&S.&&\(17{,}06\)\\
\(\iota'\) Cygni prec.&1&25&\(6{,}27\)&&&\(18{,}03\)\\
\(\theta\) Cygni&1&43&\(15{,}97\)&&&\(17{,}79\)\\\cline{2-7}
&\multicolumn{5}{r}{Mean of the c[ollimation] e[rror]}&\(2'17\overset{\prime\prime}{,}33\)
\end{tabular}\par\endgroup\end{center}
\noindent at the usual, i.e. 220-fold, magn[ification] of the m[eridian] t[ele]s[cope].

\noindent\hspace*{\parindent}My contemporaneous observations of circumpolar stars gave the position of the pole (insofar as they have been computed to date)
\begin{center}\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}lllrrrlrrr@{}}
Circle&to the&East&\(321^\circ\)&\(29'\)&\(31\overset{\prime\prime}{,}46\)&hence p[olar] a[ltitude]&\(51^\circ\)&\(31'\)&\(48\overset{\prime\prime}{,}79\)\\
»&»&West&38&25&\(54{,}03\)&&&&\(48{,}64\)\\\cline{7-10}
\multicolumn{7}{r}{Mean}&\(51^\circ\)&\(31'\)&\(48\overset{\prime\prime}{,}71\)
\end{tabular}\par\endgroup\end{center}
\noindent which still includes the flexure. It differs, however, by only \(0\overset{\prime\prime}{,}31\) from that which I derived by combining the obs[ervations] from the water horizon with the direct ones, and this is so small a quantity that one can probably \textls[120]{never} decide anything about it with a nonrepeating instrument with vernier graduations.
\clearpage\endgroup

\clearpage\begingroup
\hypertarget{en-native-333b}{}\HistoricalHead{328}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\begin{center}\textsc{Gauss} to \textsc{Bessel}, 7. December 1820.\end{center}
\noindent\hspace*{\parindent}. . . . . . In the reduction of the observations to polar distances, on the other hand, it is only from one reversal to the next that I take the position of the pole to be
\clearpage\SourceLeaf{334}\HistoricalHead{329}{R}{OBSERVATIONS WITH THE REICHENBACH MERIDIAN CIRCLE.}\HistoricalFoot{XI1.}{42}
\noindent constant, and I determine it from the set of \textls[120]{all} the circumpolar stars (roughly from the zenith to the pole) that were observed at both culminations during that time. If this procedure is always followed strictly, then at least in the end no constant error need be feared. My observations from Febr[uary] to Sept[ember] thus fall into 7 periods, and until then I had definitively determined the position of the pole only for the first 4 periods. For a long time after my return, with a host of tasks, some of them irksome, awaiting me, I could find no time for the reduction of the remaining 3. I have therefore, to finish what still remained of it, made use of the last two nights as well, and I shall give you my final results at once. . . . . . .
\begin{center}\begingroup\setlength{\tabcolsep}{5pt}
\par\endgroup\end{center}

\noindent\hspace*{\parindent}The individual determinations always agree very well and show no trace whatever of a difference depending on the declinations, which is proof of the excellence of your refraction table; indeed, even stars still farther south, such as \(\alpha\) Cygni, \(\alpha\) Aurigae, always agree well enough, but I have never included them. As an example, the fifth period:
\begin{center}\begingroup\setlength{\tabcolsep}{5pt}
%
\par\endgroup\end{center}

\noindent\hspace*{\parindent}The reductions of the stars have now been made in such a way that, if the
\clearpage\SourceLeaf{335}\HistoricalHead{330}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\noindent star has been obs[erved] \(a\) times in a period and the weight of the det[ermination] of the pole was \(=b\), I set the weight of the declination at \(\dfrac{ab}{a+b}\). For example, [Piazzi] XX, 222 was observed once in the fifth period, three times in the sixth, and three times in the seventh, whence
\begin{center}%
\end{center}

\noindent\hspace*{\parindent}For the most part the results[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{For the stars observed by \textsc{Schumacher} in Lauenburg; cf. the letter to \textsc{Bessel} of 17. August 1820, S. 327.]}\endgroup] from different periods agree quite well; only for a couple of stars (where the air was also quivering rather strongly) are they [the differences] greater, namely:
\begin{center}\begingroup\setlength{\tabcolsep}{4pt}
%
\par\endgroup\end{center}

\noindent\hspace*{\parindent}Here, then, are my final results[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark[\value{footnote}]\endgroup], to which I have also appended the date for which the mean holds, since the proper motion has not yet been subtracted. I have also added \(\alpha\) Lyrae and \(\alpha\) Cygni:
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{2pt}
%
\par\endgroup\end{center}
\clearpage\SourceLeaf{336}\HistoricalHead{331}{R}{OBSERVATIONS WITH THE REICHENBACH MERIDIAN CIRCLE.}\HistoricalFoot{}{42\textsuperscript{*}}
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{2pt}
%
\par\endgroup\end{center}

\noindent\hspace*{\parindent}For \(\alpha\) Cygni there are also two old determinations, which give
\begin{center}\(44^\circ38'30\overset{\prime\prime}{,}37\)\quad [Weight] \(2{,}0\)\quad Apr[il] 9.\end{center}
\noindent Also, \(\eta\) Cephei was observed earlier as a circumpolar star in the first period:
\begin{center}Decl[ination] \(61^\circ8'31\overset{\prime\prime}{,}92\)\quad Weight \(=4{,}8\)\quad Febr[uary] 29.\end{center}
\noindent Likewise several of your other stars, \(\delta\), \(\varepsilon\), \(\zeta\) Cephei and \(c\) Lacertae, whose results, however, I cannot compile in the same way today for lack of time. So too I shall give the results for \textsc{Maskelyne}'s stars in full only later. . . . . . .

I do not yet venture to express a judgment on the differences between our declinations; we must first compare many more findings. How fortunate one would have thought oneself a few years ago to obtain even \textls[120]{such} agreement, especially with an instrument of such small dimensions, which does not repeat and in which the reading is still, at bottom, the weak point. . . . . . .

. . . . . . So that you can check all the more easily whether one of us has perhaps made a reduction error for Piazzi XXI. 32, which differs the most, I also set down the obs[ervations] for it here one by one. . . . . . .
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{337}\HistoricalHead{332}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\begin{center}\textsc{Bessel} to \textsc{Olbers}, 8. February 1821.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . I believe you will be pleased to learn exactly how \textsc{Pond}'s polar distances compare with those that my instrument gives. . . . . . .

. . . . . . There is thus not the slightest doubt that \textsc{Pond}'s polar distances are all too small, since mine too must still be increased by about \(1''\times(\cos\varphi+\sin\mathrm{ZD})\). . . . . . .\}

\begin{center}\textsc{Gauss} to \textsc{Bessel}, 11. March 1821.\end{center}
\noindent\hspace*{\parindent}I would have answered your . . . . . . letter of 28. Dec[ember] sooner if I had not wished to include the results of my 1820 observations of the fundamental stars as well. Only now has \textsc{Harding} completed the auxiliary table begun a year ago, and I therefore hasten to report these results to you now, but for you alone, as I reserve to myself their publication in the near future. In determining the weights, account was taken of the number of obs[ervations] from which the position of the pole had been determined in each period, and thus the weight of a single zenith distance, as such, was taken as the unit. The differences from the numbers you have reported to me on the basis of your obs[ervations] are so small, and anything constant shows through so indistinctly, that our instruments may almost be regarded as agreeing. . . . . . .

[A table follows, the data from which were used in the compilation below on page 346.]

\begin{center}\textsc{Bessel} to \textsc{Olbers}, 9. April 1821.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . The constant difference between the declinations of southern stars, as observed here and in Göttingen, now seems to have disappeared entirely; at least the data for the fundamental stars that \textsc{Gauss} has now communicated to me agree almost perfectly and differ from one another by only a few tenths of an arcsecond \(+\) and \(-\). One will be able to carry this still further by repeating the observations; but attention must always be directed chiefly to the constant errors, since
\clearpage\SourceLeaf{338}\HistoricalHead{333}{R}{OBSERVATIONS WITH THE REICHENBACH MERIDIAN CIRCLE.}
\noindent it is knowledge of them that must give the determination its interest and value. . . . . . .\}

\begin{center}\textsc{Bessel} to \textsc{Gauss}, 19. April 1821.\end{center}
\noindent\hspace*{\parindent}\{I was struck to see from your esteemed letter of 11. March that our declinations of the fundamental stars now agree, since this had not seemed to be the case before. But this shows that it is always risky to base a result on a few obs[ervations] all made in \textls[120]{one} season, even if the random errors of observation are very small. How our combined obs[ervations] of these stars can now be reconciled with the flexure, which nevertheless seems to differ between our instruments, the future must show. I also communicate to you here the differences for the stars I did not list for you earlier: (Obs. of 1820)[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{These were used on page 346.]}\endgroup]. . . . . . .\}

\begin{center}\textsc{Olbers} to \textsc{Gauss}, 22. January 1824.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . In connection with the small difference, on average \(1\overset{\prime\prime}{,}89\), in the latitude of München, I recalled having heard on [one] occasion (from whom I no longer know; it was not from \textsc{Bessel} himself) that \textsc{Bessel} considers your latitude for Göttingen \(1\tfrac{1}{2}''\) too large. If B[\textsc{essel}] really believes this or has said so, then this can surely be due only to the fact that, for sufficient reasons, you have not used \textsc{Bessel}'s refraction. . . . .\}
\clearpage\endgroup

\clearpage\begingroup
\hypertarget{en-native-338b}{}\HistoricalHead{333}{R}{OBSERVATIONS WITH THE REICHENBACH MERIDIAN CIRCLE.}
\begin{center}\textsc{Gauss} to \textsc{Olbers}, 1. February 1824.\end{center}
\noindent\hspace*{\parindent}. . . . . . I was much surprised by the passage in your penultimate letter to the effect that \textsc{Bessel} is said to have remarked that he considers my latitude \(1\overset{\prime\prime}{,}5\) too large. You express yourself as though you considered it doubtful whether he had really said this, and accept it only on the assumption that I had for some reason not used his refraction. But this assumption does \textls[120]{not} hold, and \textsc{Bessel} \textls[120]{knows} that his refraction is what I
\clearpage\SourceLeaf{339}\HistoricalHead{334}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\noindent have used, although his reasons have by no means convinced me that it is necessary to take the \textls[120]{outside} temperature as the basis. I have, however, in fact done the latter hitherto for the sake of uniformity.

As for my latitude, however, it is indeed hypothetical insofar as I have not yet sufficiently investigated the flexure of the telescope. Insofar as this flexure is neglected, I can subtract \textls[120]{nothing} from my latitude on the basis of the observations of 1820. I by no means consider a separate investigation of the flexure unnecessary; it has merely been postponed until there is \textls[120]{time} for it. I have, however, set it \(=0\) hitherto
\par\noindent\hspace*{\parindent}1) because the few observations with the water horizon indicate no appreciable flexure at all,
\par\noindent\hspace*{\parindent}2) because \textsc{Bessel}'s declinations of the southern stars (fundamental stars) agree very well with mine.

It is not in \textls[120]{itself} impossible that numerous observations might yield a flexure that is not altogether imperceptible a[nd] perhaps give a value for my latitude smaller by \(1''\). But \textls[120]{then} \textls[120]{all my} determinations of the fundamental stars would be farther south than \textsc{Bessel}'s, a[nd] I have no reason whatever to consider my determinations less accurate than \textsc{Bessel}'s.

In no case can I find even the slightest reason for reducing my latitude in the fact that its transfer to München by means of the geodetic measurements gives \(1\overset{\prime\prime}{,}7\) more than the measurements there. . . . . . .

When one considers, moreover, what an enormous amount of work is required to reduce an uncertainty of \(1''\) to an uncertainty of \(\tfrac{1}{2}''\), work that in itself requires no thought at all, one begins to doubt whether the end is worth as much as the means, and whether one can justify devoting a large part of the energies of a human life to it. . . .

\begin{center}\textsc{Gauss} to \textsc{Olbers}, 2. February 1824.\end{center}
\noindent\hspace*{\parindent}Of necessity . . . . . I must return once more today to the latitude of my observatory.
\clearpage\SourceLeaf{340}\HistoricalHead{335}{R}{OBSERVATIONS WITH THE REICHENBACH MERIDIAN CIRCLE.}
I wrote to you yesterday, 1) that, \textls[120]{if my instrument has no flexure}, I can subtract nothing from my latitude \(51^0\,31'\,48\overset{\prime\prime}{,}7\), 2) that I by no means regard the existence of an appreciable flexure as impossible in itself, since the very few observations thus far made with the water horizon (which, strictly speaking, did suggest a \textls[120]{small} flexure in the sense that the instrument gives z[enith] d[istances] that are too small) are far from sufficient to decide this, 3) that if, however, there were a flexure (in the sense I have stated, a \textls[120]{negative} flexure), it would destroy the agreement of my declinations of the fundamental stars with \textsc{Bessel}'s a[nd] give more southerly values for mine, and that for \textls[120]{this} reason I have hitherto always believed that the flexure could not be appreciable, since I know that I made my own observations with care a[nd] that they agree closely with one another.

You see that one half of my argument rests precisely on the very confidence I have in \textsc{Bessel}'s determinations.

But today the matter takes quite a different form.

My declinations of the fundamental stars agreed very closely with \textsc{Bessel}'s, without showing any tendency to either side, according to the list of declinations that \textsc{Bessel} sent me in a letter[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In the letter of 19. April 1821, S. 333.]}\endgroup]\ about 3 years ago. I have always kept \textls[120]{this} in mind and never thought of comparing it with the one printed later. The 7th volume of \textsc{Bessel}'s Beob[achtungen] had not even been bound until now, since I had contented myself with a cursory reading of the introduction, without comparing the numbers with the letters.

But today I get this volume back from the bookbinder a[nd] see that these declinations are all \textls[120]{quite different} from those in the letter. Now, of the 35 fundamental stars (I did not observe \(\alpha^2\) Capricorni at all), 34 are farther north in my determinations, and only one, \(\alpha'\) Capricorni, which, however, I observed only once, is \(0\overset{\prime\prime}{,}16\) farther south.

My argument thus falls away altogether, and I now consider it, \textls[120]{again trusting in \textsc{Bessel}'s determinations}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{For my declinations, uncorrected for flexure, differ from \textsc{Bessel}'s in the same direction, though not by as much as those of \textls[120]{all the other} astronomers \textsc{Piazzi}, \textsc{Brinkley}, \textsc{Oriani} a[nd] \textsc{Pond}.}\endgroup,\ \textls[120]{highly}
\clearpage\SourceLeaf{341}\HistoricalHead{336}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\noindent\textls[120]{probable} that all my zenith distances are too small and the latitude too large.

My circumpolar stars too, all of which are determined quite independently of the latitude by upper and lower culmination, agree with this. In 1820 I determined 37 such polar distances; among these are 17 that \textsc{Bessel} also has, and among these are 14 for which my polar distance is smaller than \textsc{Bessel}'s, as would have to result from a negative flexure of my instrument; the three for which my polar distance is \textls[120]{larger} are
\begin{center}\begin{tabular}{@{}lr@{}}
North Star & \(+0\overset{\prime\prime}{,}16\)\\
\(\zeta\) Ursae min. & \(+0{,}95\)\\
\(\beta\) Ursae min. & \(+0{,}64\)
\end{tabular}\end{center}
\noindent all nearer still to the pole, where the flexure therefore cannot show that effect quite so distinctly. For the North Star the difference is in any case almost 0, and for \(\zeta\) Ursae min. I have only 2 obs[ervations] (for \(\beta\) the weight of \(12{,}6\) obs[ervations]).

For the time being I shall try to derive the flexure by comparison with \textsc{Bessel}'s determination[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. Note 5 and the letter to \textsc{Bessel} of 14. March 1824, S. 338.]}\endgroup], until there is time a[nd] opportunity to determine it directly myself.

If I were to take from \textsc{Bessel} the declinations of the zenith stars I obs[erved] in Aug[ust] 1820, these stars would give the following result for my latitude:
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lr@{\hspace{15pt}}lr@{}}
\(\eta\) Cephei & \(51^0\,31'\,46\overset{\prime\prime}{,}82\) & P[\textsc{iazzi}] XX. 391 & \(51^0\,31'\,46\overset{\prime\prime}{,}73\)\\
P[\textsc{iazzi}] XX. 222 & \(47{,}56\) & 51 Drac[onis] & \(46{,}76\)\\
47 Drac[onis] & \(47{,}52\) & \(\kappa\) Cygni & \(46{,}82\)\\
Ceph[ei] 2 Hev. & \(47{,}65\) & P[\textsc{iazzi}] XXI. 32 & \(46{,}54\)\\
48 Drac[onis] & \(46{,}72\) & 20 Cygni & \(46{,}32\)\\
53 Dracon[is] & \(46{,}94\) & \(\iota\) Cygni & \(46{,}36\)\\
33 Cygni & \(46{,}60\) & \(c'\) Cygni pr[ec]. & \(47{,}01\)\\
49 Dracon[is] & \(46{,}77\) & \(\prime\prime\)\quad foll. & \(46{,}70\)\\
46 Dracon[is] & \(47{,}46\) & \(\theta\) Cygni & \(46{,}17\)\\
 & & \(\omega'\) Cygni & \(47{,}53\)\\\hline
\multicolumn{3}{@{}l}{Mean without regard to the num[ber] o[f] o[bservations]} & \(51^0\,31'\,46\overset{\prime\prime}{,}84\)
\end{tabular}\endgroup\end{center}
\clearpage\SourceLeaf{342}\HistoricalHead{337}{R}{OBSERVATIONS WITH THE REICHENBACH MERIDIAN CIRCLE.}\HistoricalFoot{XI1.}{43}
If \textsc{Bessel}'s declinations were absolutely accurate, which this close agreement in itself can of course do \textls[120]{nothing at all} to prove, the »\textls[120]{mean}« error to be feared in this final result would be \(=0\overset{\prime\prime}{,}104\), or the so-called probable error \(=0\overset{\prime\prime}{,}07\).

The latitude of München would thus agree completely. I repeat, however, that \textls[120]{in this} I can find absolutely \textls[120]{no} grounds for absolute correctness. . . . . . .

\begin{center}\textsc{Gauss} to \textsc{Olbers}, 28. February 1824[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. Note 5, S. 348.]}\endgroup].\end{center}
\noindent\hspace*{\parindent}. . . . . . If I assume that \textsc{Bessel}'s determination of the flexure of the telescope on his meridian circle is correct, then the flexure of the telescope on mine is found from the comparison of 34 fundamental stars, observed in 1820, to be
\[
=1\overset{\prime\prime}{,}51\sin z,
\]
\noindent which quantity must be added to the observed zenith distance. For the latitude I then find from all the observations of circumpolar stars in 1820
\[
51^0\,31'\,47\overset{\prime\prime}{,}92\quad\text{or}\quad51^0\,31'\,48\overset{\prime\prime}{,}03,
\]
\noindent according as the number of observations in each period is or is not taken into account. I therefore provisionally assume \(51^0\,31'\,48\overset{\prime\prime}{,}0\), until I can make an entirely independent determination of the flexure. One cannot make any substantial change to this result without destroying the agreement of \textsc{Bessel}'s observations with mine for 1820. Since the \textsc{Repsold} circle is in any case not set up at present and probably cannot be set up again for some time either, as the zenith sector stands in that place, I am now having an arrangement made to use the fine microscopes belonging to that circle to check the graduations of the \textsc{Reichenbach} circle. Meanwhile, there will now probably be no question of using it before next winter. . . . . . .
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{343}\HistoricalHead{338}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\begin{center}\textsc{Gauss} to \textsc{Bessel}, 14 March 1824.\end{center}
\noindent\hspace*{\parindent}. . . . . . Until now I had set the polar altitude of the observatory here \(=51^0\,31'\,48\overset{\prime\prime}{,}7\). This number rests on the ensemble of all the very numerous, beautifully harmonizing observations of the circumpolar stars of 1820, in which I set the flexure of the telescope \(=0\). I was led to this assumption, which incidentally was meant to hold only provisionally,

1) by the few reflection observations, which indicated only a quite insignificant flexure, but still more

2) by the fine agreement of my declinations of the fundamental stars with yours \textls[120]{as you had earlier, in a letter}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Of 19 April 1821, S. 333.]}\endgroup] \textls[120]{communicated them to me}.

Later I had not noticed at all that your printed declinations differ considerably from these and are all more southerly than mine.

Recently, for lack of sufficient direct determinations of the flexure, I have sought to derive it from the comparison of my declinations with yours[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Cf. Note 5, S. 348.]}\endgroup]. My polar altitude from all the observations of circumpolar stars is
\[
51^0\,31'\,48\overset{\prime\prime}{,}78-0\overset{\prime\prime}{,}570f
\]
\noindent or
\[
51\quad31\quad48{,}89-0{,}569f
\]
\noindent according as I take account of the number of measurements in each reversal period or not. \(f\) denotes the flexure coefficient, so that the true z[enith] d[istance]
\[
=z\,\text{obs.}+f\sin z
\]
\noindent [is.] The part that depends on \(\cos z\), if it is present at all, vanishes as good as entirely through the combination of the obs[ervations] in both positions of the circle.

From the comparison of 33 fundamental stars according to your determination and mine there follows
\[
f=+1\overset{\prime\prime}{,}51
\]
\noindent and with it the polar altitude
\[
51^0\,31'\,47\overset{\prime\prime}{,}92\quad\text{or}\quad51^0\,31'\,48\overset{\prime\prime}{,}03.
\]
\clearpage\SourceLeaf{344}\HistoricalHead{339}{R}{OBSERVATIONS AT THE REICHENBACH MERIDIAN CIRCLE.}\HistoricalFoot{}{43*}
The declinations of you a[nd] me then agree excellently. The declinations of the circumpolar stars also harmonize very well then.

\textsc{Schumacher} writes to me that from your observations of the z[enith] stars of Jan[uary]---Feb[ruary] of this year, combined with the polar altitude of Königsberg and compared with my obs[ervations] of the same stars, you had found the polar altitude of Göttingen smaller still by more than \(2''\). That is incomprehensible to me. It is certain that the polar altitude \(51^0\,31'\,46''\) is altogether incompatible with the observations of 1820, unless quite enormous differences between the declinations of the fundamental stars are to result. I would, incidentally, ask you, \textls[120]{for the purpose of determining the amplitude} between Göttingen a[nd] Königsberg, to refer your observations made for it likewise merely to the zenith and to exclude from them all admixture of the place of the pole.

With regard to the flexure, several further things have come to my notice which seem to require thorough attention, but which I shall hardly be able to get to, if at all, before next winter. I shall then above all examine the graduation carefully throughout.

\begin{center}\textsc{Bessel} to \textsc{Olbers}, 25 March 1824.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . You will know that the doubt about \textsc{Schumacher}'s polar altitude has now been entirely removed. My observations in January give
\[
\begin{array}{llll}
\text{Göttingen} & 54^0\,42'\,50\overset{\prime\prime}{,}4 & -3^0\,11'\,4\overset{\prime\prime}{,}19 & =51^0\,31'\,46\overset{\prime\prime}{,}21\\
\text{Altona} & \qquad\text{»} & -1\ \ 10\ \ 5,48 & =53\ \ 32\ \ 44,92.
\end{array}
\]
The earlier joint observations with \textsc{Gauss} gave for Göttingen \(46\overset{\prime\prime}{,}88\). If, on the other hand, \textsc{Gauss} reduces his observations of 1820 with that bending which he has found from the comparison of my declinations, he finds about \(48''\), so that a difference still remains which is so far inexplicable and presumably arises from the bending not following quite regularly the law which it would have to follow if it were of such a nature that it could everywhere be cancelled by invariable counterweights. . . . . . .\}
\clearpage\SourceLeaf{345}\HistoricalHead{340}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\begin{center}\textsc{Gauss} to \textsc{Olbers}, 3 May 1824.\end{center}
\noindent\hspace*{\parindent}. . . . . . The fine weather, which lasted for some time, has prompted me to observations of the North Star in both culminations, both directly and in the \(\nabla\)-horizon[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\(\nabla=\) water.]}\endgroup]. These observations are already fairly numerous. Yesterday the result stood thus
\begin{center}
\begin{tabular}{@{}cccccrcrc@{}}
Polar altitude & from & the & upper & culmination & \(51^0\,31'\,47\overset{\prime\prime}{,}812\), & weight & 30,1 & obs.\\
» & » & » & lower & » & \(51\phantom{^0}\,31\phantom{'}\,47{,}465\), & » & 27,4 & »\\
\hline
\multicolumn{5}{r}{Polar altitude} & \(51^0\,31'\,47\overset{\prime\prime}{,}638\), & weight & 57,4 & obs.
\end{tabular}
\end{center}
Correction of the decl. in \textsc{Sch[umacher's]} A[uxiliary] T[ables] \(=-0\overset{\prime\prime}{,}173\), weight ditto.

These measurements, however, have all been made in one position of the circle, and therefore involve (besides the graduation errors) also the influence of \(y\), if one assumes that the correction of the zenith d[istance] \(z\) on account of the flexure has the form
\[
x\sin z+y\cos z.
\]
Meanwhile, by the nature of the matter, this \(y\), if it is anything at all, can only be a very small quantity. To eliminate it I reversed the circle yesterday; but now bad weather has set in. --- How the results agree individually is shown by the following tableau:

Polar altitude from the upper culmination:
\begin{center}
\(\left.\begin{array}{@{}lrrlr@{}}
\text{April} & 20. & 51^0\,31'\,47\overset{\prime\prime}{,}265, & \quad\text{weight} & 2{,}66\\
 & 21. & 47{,}925\phantom{,} & & 6{,}86\\
 & 27. & 47{,}765\phantom{,} & & 6{,}86\\
 & 28. & 47{,}688\phantom{,} & & 6{,}86\\
\text{May} & 1. & 48{,}173\phantom{,} & & 6{,}86
\end{array}\right\}\)\ \begin{tabular}{@{}l@{}}Correction for the\\ position of the water\\ vessel \(-0\overset{\prime\prime}{,}021\).\end{tabular}
\end{center}
From the lower culmination:
\begin{center}
\(\left.\begin{array}{@{}lrrlr@{}}
\text{April} & 21. & 51^0\,31'\,47\overset{\prime\prime}{,}185, & \quad\text{weight} & 6{,}86\\
 & 25. & 47{,}335\phantom{,} & & 6{,}86\\
 & 29. & 47{,}942\phantom{,} & & 6{,}86\\
\text{May} & 1. & 47{,}494\phantom{,} & & 6{,}86
\end{array}\right\}\)\ \begin{tabular}{@{}l@{}}Correction for the\\ position of the water\\ vessel \(-0\overset{\prime\prime}{,}024\).\end{tabular}
\end{center}
\clearpage\SourceLeaf{346}\HistoricalHead{341}{R}{OBSERVATIONS AT THE REICHENBACH MERIDIAN CIRCLE.}
According to the principles of my \textit{Theor}[\textit{ia}] \textit{C}[\textit{ombinationis}] \textit{E}[\textit{rrorum}] the m[ean] e[rror] of one observation would be found from this \(=0\overset{\prime\prime}{,}764\), and the m[ean] error of the polar altitude (the graduation errors and the \(y\) still set aside)
\[
=0\overset{\prime\prime}{,}101,
\]
\noindent or the prob[able] e[rror]
\[
=0\overset{\prime\prime}{,}068.
\]
Meanwhile these observations are not yet numerous enough for ascertaining the m[ean] error of one observation. For testing the graduation I have had an apparatus made, which, however, I shall not be able to use before next autumn.

\begin{center}\textsc{Bessel} to \textsc{Gauss}, 14 June 1824.\end{center}
\{. . . . . . Immediately after I had sent my first communication to \textsc{Schumacher}, it struck me myself that it would be better to reduce the zenith stars independently of the place of the pole; what I found in this way I sent on by the next post, and you will long have known it. Heaven knows where the difference of \(1\overset{\prime\prime}{,}8\) comes from. Your older observations (of the Lauenburg stars) give, it is true, only \(1\overset{\prime\prime}{,}1\), but even this is too much. Could the law that the flexure follows the sine of the z[enith] d[istance] perhaps be incorrect? --- this is certainly possible, but what a new difficulty then presents itself! --- When you are in Göttingen again, I shall gladly be ready for new corresp[onding] obs[ervations]. . . . . . .\}

\begin{center}\textsc{Gauss} to \textsc{Bessel}, 2 July 1828.\end{center}
For the determination of the absolute polar altitude I made a new series of observations of the pole star this spring, more numerous than the earlier ones, with readings by the microscopes a[nd] all 136 observations referring to only 4 different pairs of graduation lines. The agreement of the observations among themselves is extraordinarily satisfying; the final result will be, without taking the graduation errors into account, \textls[120]{somewhat} (a few tenths of a second)
\clearpage\SourceLeaf{347}\HistoricalHead{342}{L}{PRACTICAL AND SPHERICAL ASTRONOMY.\quad CORRESPONDENCE AND POSTHUMOUS PAPERS.}
\tolerance=9999\emergencystretch=6em
\noindent smaller than that in the \textls[120]{announced} \penalty0 \textls[120]{treatise}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Bestimmung des Breitenunterschiedes zwischen den Sternwarten von Göttingen und Altona}, Werke IX, S. 1.]}\endgroup], a[nd], if one computes the graduation errors by the formula communicated there, a few tenths larger. At this moment the circle has been taken down on account of a repair in the hall; when it has been set up again, I shall examine with the greatest care the individual errors of those 4 diameters, as well as the values of the threads of the microscope screws, so as to fix the polar altitude here as definitive and to bring this work entirely to a conclusion.

The flexure of the telescope in the vertical position again comes out with the same sign as in the paper[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup] and also differs little from it in magnitude; the probable error still contained in it is much smaller than the error found itself, and since this determination is independent of the graduation errors, I regard this result as real. . . . .

\bigskip
\begin{center}\rule{0.8\linewidth}{0.4pt}\\[2pt]{\small [Correspondence between \textsc{Gauss} and \textsc{Schumacher}, second volume, Altona 1830.]}\\[-4pt]\rule{0.8\linewidth}{0.4pt}\end{center}

\begin{center}\textsc{Gauss} to \textsc{Schumacher} [Göttingen, July 1827].\end{center}
\noindent\rlap{\raisebox{-2.0cm}[0pt][0pt]{\GaussFigure{e-044}{\begin{tikzpicture}[x=0.65cm,y=0.65cm,line width=0.6pt]
\begin{scope}
\clip (2.10,1.63) -- (5.60,1.60) -- (6.25,1.32) -- (6.25,0.88) -- (1.43,0.92) -- (1.43,1.35) -- cycle;
\foreach \i in {0,0.09,...,6.5} {\draw[line width=0.3pt] (1.0+\i,0.6) -- ++(1.3,1.3);}
\end{scope}
\draw (2.10,1.63) -- (5.60,1.60);
\draw (2.35,2.35) -- (0.57,2.35) -- (0.57,0.38) -- (7.12,0.38) -- (7.12,2.32) -- (5.32,2.32) -- (5.32,1.85) -- (6.25,1.32) -- (6.25,0.88) -- (1.43,0.92) -- (1.43,1.35) -- (2.35,1.85) -- cycle;
\draw (2.63,0.38) -- (2.85,0.05) -- (4.80,0.03) -- (5.00,0.38);
\end{tikzpicture}}}}\parshape 7 0pt \linewidth 0.34\linewidth 0.66\linewidth 0.34\linewidth 0.66\linewidth 0.34\linewidth 0.66\linewidth 0.34\linewidth 0.66\linewidth 0.34\linewidth 0.66\linewidth 0pt \linewidth\hspace*{\parindent}. . . . . I have had a new vessel for the mercury for the nadir observations turned for me, of this form, in which the whole mercury surface remains admirably plane; the image of the reticle is considerably brighter and finer in it than in the previous one. . . . . . . .

\bigskip
\begin{center}\rule{0.25\linewidth}{0.4pt}\end{center}
\tolerance=1000\emergencystretch=3em
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{348}\NoSourceHead
\begin{center}
{\LARGE\bfseries\textls[200]{POSTHUMOUS PAPERS.}}

\medskip
{\large [I.]}

\smallskip
{\large\bfseries RESULTS OF THE OBSERVATIONS WITH THE REICHENBACH\\ CIRCLE FOR THE INDIVIDUAL STARS.}

\medskip
\rule{.7\textwidth}{.4pt}\\[2pt]
{\small [Compiled from the observation book Pe (27) and a single slip of paper.]}\\[-2pt]
\rule{.7\textwidth}{.4pt}

\bigskip
{\large [1.]}

\smallskip
{\large [Declinations of circumpolar stars for the mean equinox 1820,0; \SourceUncertain{overall resul}{the end of the line lies beyond the right edge of the scan}}
\end{center}

\noindent\resizebox{\textwidth}{!}{%
}

\noindent\rule{.25\textwidth}{.4pt}

\hspace*{3em}[*) Observed with the \textsc{Repsold} meridian circle.]\hfill[**) 1817.]\hfill[***) 1820 ?]\hfill[\dag) 1813.]

\hspace*{3em}[\(p=\) weight, \(E=\) epoch.]
\clearpage\SourceLeaf{349}\HistoricalHead{344}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\begin{center}[2.]\end{center}
\begin{center}{\large[Observations of the circumpolar stars in both culminations;}\end{center}
\begin{center}\resizebox{\textwidth}{!}{%
}\end{center}
\vfill
\noindent\rule{0.25\textwidth}{0.4pt}\par\smallskip
{\small\hspace*{\parindent}[$P$ = place of the pole, corresponding to the index error.]}
\clearpage\SourceLeaf{350}\HistoricalHead{345}{R}{RESULTS OF THE OBSERVATIONS WITH THE REICHENBACH CIRCLE.}\HistoricalFoot{XI1.}{44}
\begin{center}{\large [2.]}\\[4pt]{\Large Declinations and place of the pole in the individual periods\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The numbers printed in italics have been corrected on account of minor computational errors.]}\endgroup.]}\end{center}
\begingroup\scriptsize\def\TV{\hspace{\tabcolsep}\vrule width 1pt\hspace{\tabcolsep}}
\noindent\resizebox{\textwidth}{!}{%
}
\endgroup
\clearpage\SourceLeaf{351}\HistoricalHead{346}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\begin{center}[3.]\end{center}

\begin{center}{\large [Declinations of the principal stars for the mean equinox 1820,0; overall result.]}\end{center}

\begin{center}
\resizebox{\textwidth}{!}{%
%
}
\end{center}

\vspace{2ex}\noindent\rule{.25\textwidth}{.4pt}

[\(p=\) weight, \(E=\) epoch.]
\clearpage\SourceLeaf{352}\NoSourceHead
\begin{center}[4.]\end{center}
\begin{center}\large [Declinations of the principal stars, arranged by the individual periods.]\end{center}
\begin{center}
\resizebox{\linewidth}{!}{%
\setlength{\tabcolsep}{3pt}%
%
}
\end{center}

\hspace*{3em}[$A$ = number of days of observation.]
\clearpage\SourceLeaf{353}\HistoricalHead{348}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\begin{center}[5.]\\[.3ex]
{\large Correction for the flexure.}\end{center}

Let the correction of the read zenith distance \(z\) be
\[
=x\sin\,(z+c)+y\cos\,(z+c).
\]
\noindent The following table holds for the eastern position of the circle; in the western position \(x\) in (1) and \(y\) in (2) change sign.

\begin{center}[Table 1.]\end{center}
\begin{center}\small
%
\end{center}
\clearpage\SourceLeaf{354}\HistoricalHead{349}{R}{RESULTS OF THE OBSERVATIONS WITH THE REICHENBACH CIRCLE.}
\noindent Hence the place of the pole in the 7 periods[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Here minor computational errors have not been corrected; compare the numbers of note 2., where the corrected numbers are given.]}\endgroup]:

\begin{center}[Table 2.]\end{center}
\begin{center}\small
%
\end{tabular*}
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{The determination of this value is made in what follows; see also the remarks on the correction of minor computational errors S.~356.]}\endgroup

\begin{center}Equations of condition for the determination of \(x\) [without taking \(y\) into account,]\\ from 33 stars[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Here minor computational errors have not been corrected; on this see the remarks S.~356].}\endgroup].\end{center}

\begin{center}[Table 3.]\end{center}
\begin{center}\small

\end{center}
\clearpage\SourceLeaf{355}\HistoricalHead{350}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\begin{center}[Table 3. (Continued.)]\end{center}
\begin{center}
\small
%
\end{center}
Hence the normal equation
\[
0=611{,}770-405{,}509\,x
\]
\[
x=+1\overset{\prime\prime}{,}51
\]
\[
\Sigma pee=138{,}84
\]
\[
\sqrt{\tfrac{\Sigma pee}{32}}=2\overset{\prime\prime}{,}083\quad\text{Mean error of a sing[le] obs[ervation].}
\]
\begin{center}\rule{4cm}{0.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{356}\NoSourceHead
\begin{center}
{\large [II.]}\par\medskip
{\large [ON THE CONSTANTS\\
OF THE REICHENBACH MERIDIAN CIRCLE.]}\par\medskip
\rule{.8\textwidth}{.4pt}\par\smallskip
{\small [From the observation book Pe (24), entitled:]\\
Observations at the \textsc{Reichenbach} meridian circle [1846---1851].}\par\smallskip
\rule{.8\textwidth}{.4pt}
\end{center}

For the distances of the threads from the middlemost one the following values have been found from 19 transits of the Pole Star 1846 March 7.---Jun. 18. (in seconds of time):

\noindent\begin{minipage}[t]{.44\textwidth}
\begin{tabular}[t]{@{}l@{\ }c@{\quad}l@{\quad}r@{}}
17 & [transits] & I & \(41\overset{\prime\prime}{,}41023\)\\
19 & » & II & \(28{,}28178\)\\
19 & » & III & \(13{,}91125\)\\
17 & » & V & \(14{,}30670\)\\
17 & » & VI & \(29{,}05091\)\\
17 & » & VII & \(41{,}65672\)
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.54\textwidth}
\setlength{\parindent}{1.2em}\indent Here the threads are counted in the order in which the ingresses occur at upper culmination when the circle is west (present position of the instrument). The point of entry and the point of exit thus have the distance; \ \(58\overset{\prime\prime}{,}761\); \ \(58\overset{\prime\prime}{,}325\).
\end{minipage}

The individual results are in the notebook in 4\textsuperscript{to} »N«, Results of the observations at the \textsc{Reichenbach} circle S. 38\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Designated in the posthumous papers as observation book Pe (27), from which the notes under I. are taken.]}\endgroup].

The distance of the horizontal threads from one another, at the place of thread IV, has been found by operations of 1846 Jun. 5., which are in the small blue book[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Designated in the posthumous papers as handbook Ba (15).]}\endgroup{} page 229], and by others by means of a lath on which horizontal lines are \(11^{\mathrm{mm}}\) apart in the clear and \(1^{\mathrm{mm}}65\) thick, on the 15th of June 1846, on average

\noindent\begin{minipage}[t]{.56\textwidth}
\begin{center}\(=10\overset{\prime\prime}{,}3\) in the clear.\end{center}
\noindent The thickness of the threads is taken to be
\begin{center}\(1\overset{\prime\prime}{,}8\).\end{center}
\end{minipage}\hfill
\begin{minipage}[t]{.40\textwidth}
\vspace{\abovedisplayskip}
\setlength{\parindent}{1.2em}\indent From the nadir determinations (up to 1848 May 11.) there follows the distance of the threads from center to center \(11\overset{\prime\prime}{,}56\).
\end{minipage}
\clearpage\SourceLeaf{357}\HistoricalHead{352}{L}{PRACTICAL AND SPHERICAL ASTRONOMY.\quad POSTHUMOUS PAPERS.}
At the axis spirit level one scale division corresponds to the inclination \(1\overset{\prime\prime}{,}84843 = 2''\times\frac{12}{13}\cdot\frac{812}{811}\). By this the advance of the \textls[120]{whole} bubble is meant. A change of the \textls[120]{sum} of the scale divisions that mark the two ends of the bubble therefore corresponds to the change of inclination \(0\overset{\prime\prime}{,}924215\). By \(i\) is understood the inclination of the axis, positive when the eastern end is higher. From 12 reversals of the circle from 1819 Dec. 26. to 1826 May 15., where leveling was done each time immediately before and after, it had been found on average that \(i\) appears greater by \(4\overset{\prime\prime}{,}12\) when the circle is west than when it [is] east. It follows from this that the value of \(i\) obtained directly from the leveling, in the position \textsc{Circle West}, must be diminished by \(1\overset{\prime\prime}{,}03\) in order to obtain the inclination of the axis of rotation. The individual results are in the octavo notebook[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Designated in the posthumous papers as Pg (31 b)]}\endgroup\ page 48].

The levelings of 1829---1830 have also yielded the difference of the value of \(i\) according as the objective is turned toward the north or toward the south. Namely, one finds in the first case, objective north,

\noindent\hspace*{\parindent}
\quad on average \(0\overset{\prime\prime}{,}45\).

More recent results of the levelings are compiled in the book [N\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{See the first footnote on the preceding page.]}\endgroup] S. 39.

\noindent\hspace*{\parindent}%
\begingroup\GaussNewcommand{\thefootnote}{[***)}\footnotetext{The northern meridian mark consisted of two pillars (cf. the drawings in the letter to \textsc{Bessel} of 10 May 1818 and to \textsc{Olbers} of 3 December 1820); the southern one had four pillars. The northern mark was removed some years ago in the course of cultivating the fields; the southern one is (1923) still in existence, but heavily overgrown by forest.]}\endgroup

Accordingly, measured from the middle, there stand
\[
%
\]
\clearpage\SourceLeaf{358}\HistoricalHead{353}{R}{ON THE CONSTANTS OF THE REICHENBACH MERIDIAN CIRCLE.}\HistoricalFoot{XI1.}{45}
According to the measurements of 1821 and 1823 the azimuth of the middle is \(+2\overset{\prime\prime}{,}614\).

The spirit level by \textsc{Repsold} has been mounted since 1827 Sept. 1. The value of half a scale division, displacement of the bubble, has been found:

\noindent\begin{minipage}[c]{.3\textwidth}%
\end{minipage}\hfill\begin{minipage}[c]{.68\textwidth}
Which is to be understood thus: readings of the spirit level \(a\) and \(b\). Correction of the reading of the circle
\[
=+(a+b-110).0\overset{\prime\prime}{,}5841=+(a+b-110).0\overset{\prime\prime}{,}6\times\frac{38}{39}.
\]
\end{minipage}

The length of the bubble stands in exact connection with the temperature in the interior; if this, in centesimal degrees, is \(=t\), one finds \(k(b-a)+t=C\) constant.

For \(k=\frac{1}{2}\), 11 determinations from 1844 give \(C=31\overset{0}{,}764\), 10 from 1844 give \(C=31\overset{0}{,}650\).

[For] \(k=\frac{1}{2}\cdot\frac{44}{43}\) [11 determinations from 1844 give \(C=\)] \(32\overset{0}{,}327\), [10 from 1844 \(C=\)] \(32\overset{0}{,}020\).

For the second spirit level, for \(k=\frac{1}{2}\cdot\frac{7}{6}\), \(C=44^0\,00\) from 5 [determinations of 1848 (between \(14\overset{0}{,}4\) and \(21\overset{0}{,}8\)).

On the 5th of June 1846 two \textsc{Meierstein} reading microscopes were mounted. On the northern one the teeth are counted from bottom to top, on the southern one from top to bottom, and indeed the three perforated ones with 5, 10, 15.

If the crosshair stands at 10, the sighting points are at \(A+42^0\,54'\,19''\) and \(A+222^0\,54'\,23''\) when the principal index (north below) stands at \(A\). One hundredth of a turn of the screw is provisionally set
\begin{align*}
&=\frac{180''}{725{,}38}=\frac{1}{4}\cdot\frac{134}{135}\ \text{second on the northern}\\
&=\frac{180''}{708{,}97}=\frac{1}{4}\cdot\frac{65}{64}\ \ \text{second on the southern microscope.}
\end{align*}

One of the microscopes, with its mounting, weighed \(1\,\frac{26}{175}=1{,}15\) pounds.

The counterweight of the alidade weighed 11,875 pounds, but was brought to 12,38 pounds by inserted shot pellets.

In order to point the transit instrument and the meridian circle at each other, the latter must be set to \(87^0\,31'\) z[enith] d[istance]; hence the rough reading (August 1848) \(95^0\,8'\,44''\).
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{359}\HistoricalHead{354}{L}{PRACTICAL AND SPHERICAL ASTRONOMY.\quad REMARKS.}
\begin{center}REMARKS.\end{center}

\textsc{Gauss}'s first series of observations with the \textsc{Reichenbach} meridian circle covers the time from 21 February to 9 September 1820. During this time he observed 37 circumpolar stars in both culminations and 35 more southerly stars. From the observations of the former he derived, besides the declinations, the index error, or, as he calls it, the place of the pole, on which he based the determination of the declinations of the more southerly stars. The polar altitude, which results from the combination of the two circle positions, is thus eliminated here (cf., however, on this point the letters of \textsc{Gauss} to \textsc{Bessel} of 14 March 1824, above page 338, and of \textsc{Bessel} to \textsc{Gauss} of 14 June 1824, above page 341, as well as other passages in the letters). Nadir observations became customary only from 1826 on, at \textsc{Bohnenberger}'s suggestion, and were also made later by \textsc{Gauss}; for further details see the essay on \textsc{Gauss}'s work in practical astronomy, Werke XI\,2.

In the summer of 1820 \textsc{Gauss} also observed a series of zenith stars which \textsc{Schumacher} had observed in the previous year 1819 at Lauenburg in connection with the Danish arc measurement (Cf. Werke VI, S. 434).

The entire period of observation is divided by six reversals of the circle into seven individual periods, namely
\begin{center}\begin{tabular}{r@{\quad}c@{\quad}l}
I. & Period & February 21 to March 19,\\
II. & » & March 20 to April 12,\\
III. & » & April 13 to May 27,\\
IV. & » & May 28 to July 16,\\
V. & » & July 21 to August 10,\\
VI. & » & August 11 to August 17,\\
VII. & » & August 20 to September 9.
\end{tabular}\end{center}

The odd periods correspond to the eastern, the even ones to the western circle position. The epoch of the observations is counted in days from 1 January 1820, so that this date is set as 0 (cf. letter to \textsc{Bessel} of 12 May, S. 322).

\textit{On Section} [I.] »Results of the observations with the \textsc{Reichenbach} circle for the individual stars«:

Apart from the material used in notes [1] to [5] and the investigations of the graduation errors from the year 1826 (cf. Werke IX, S. 46), practically nothing has been preserved in the posthumous papers. The actual records of the observations are entirely missing. Notes [1.]---[4.] have been freely compiled essentially from the observation book Pe (27) with the title »Results of the observations with the \textsc{Reichenbach} circle for the individual stars« and supplemented in the process from a slip found later in the posthumous papers, since the original manuscript, by its form, did not permit a direct printing and would have been unintelligible. In the book there stand for each individual star the circle readings, already averaged over the verniers and freed from refraction, the reduction to the beginning of the year and the further working, finally a comparison with other observers and the proper motion derived from it.

Notes [1] and [2] give the results of the observations of the circumpolar stars. These do not stand complete in the book Pe; in particular, some from the IV. to the VII. period are missing, the VI. entirely. Thus a comparison with the letter to \textsc{Bessel} of 7 December 1820 shows that the data from the V. period for \(\delta\) Urs.\ min~, \(\varepsilon\) Urs.\ min., 10 Camelop., \(o'\) Urs.\ mai and \(\theta\) Urs.\ mai.\ agree with the book, but those for the three other stars are missing there; the observations of the pole star are not recorded in the book, and in other places of the posthumous papers too they are mentioned only in meager notes. However, through the discovery in the posthumous papers of the slip mentioned, on which \textsc{Gauss} computed the »place of the pole« in
\clearpage\SourceLeaf{360}\HistoricalHead{355}{R}{OBSERVATIONS WITH THE REICHENBACH MERIDIAN CIRCLE.}\HistoricalFoot{}{45*}
\noindent the seven periods, it was possible to supplement the missing observations. For the pole star \textsc{Gauss} gives on this slip not the declination itself but presumably its difference from \textsc{Bessel}'s tables; at least the abbreviation »B« can hardly be interpreted otherwise. The reduction of the observations was not checked for smaller computational errors, because such a task would be expedient only in a new reduction, which, owing to the absence of the original observations, could be carried out only in part; see also what is said below about note [5]. Only the values for the »place of the pole« derived from the mean of the observations at the end of note \SourceUncertain{[2]}{[2,} were corrected where necessary; these are the numbers set in italics.

\textsc{Gauss} derived the proper motion from the comparison of his observations with \textsc{Bradley}, for \textit{b} Camelop. with \textsc{Piazzi}, as recomputation shows. The declinations given in notes [1] and [2] are to be understood without taking this into account; the notes have therefore been supplemented by adding the epoch. The manner of determining the weight follows from the letter of \textsc{Gauss} to \textsc{Bessel} of 7 December 1820, S. 329, 330.

In the Göttingische Gelehrte Anzeigen of 5 June 1820 (Werke VI, S. 431), where \textsc{Gauss} describes the \textsc{Reichenbach} circle, he also gives a compilation of the place of the pole from the I. period; there, however, he puts together the observations of each single day on which the star concerned was observed in both culminations, otherwise in complete agreement with the records in the observation book Pe, whereas in note [2] the total result for the place of the pole in each period is listed for each star.

Notes [3] and [4] give the observed declinations of the more southerly principal stars. These \SourceUncertain{were found}{would be found} complete in the observation book Pe. The values for the place of the pole used by \textsc{Gauss} for the determination of the declinations of the more southerly stars are: in the II. period \(38^0\,25'\,53\overset{\prime\prime}{,}58\), in the III. period \(321^0\,29'\,30\overset{\prime\prime}{,}78\), in the IV. period \(38^0\,25'\,53\overset{\prime\prime}{,}68\), in the remaining periods as given in note [2]. The declinations in note [3] would thus have to be corrected by very small quantities. Here too \textsc{Gauss} computed the proper motion by comparison with \textsc{Bradley}, and in contrast to notes [1] and [2], in note [3] \textsc{Gauss}'s declinations are reduced to the beginning of the year with regard to it, and thus do not hold for the epoch set beside them. This was done because \textsc{Gauss} gives these values in this way in the letter to \textsc{Bessel} of 11 March 1821, above S. 332; there are slips of the pen there for Capella, \(\alpha^1\) and \(\alpha^2\) Librae, as well as in the signs of the proper motion for \(\alpha\) Cygni, \(\alpha\) Pegasi and \(\alpha\) Aquarii, which have been corrected here. \textsc{Bessel}'s places for 1820 do not stand in the posthumous note but have been derived from the data in the letter of \textsc{Bessel} to \textsc{Gauss} of 19 April 1821, above S. 333, and from those in the aforementioned letter of \textsc{Gauss} to \textsc{Bessel}.

On note [5], which is likewise printed from the observation book Pe, one should compare the passages from letters printed in the foregoing on S. 333---338. When \textsc{Gauss} noticed that \textsc{Bessel} had placed his declinations farther south in the Berliner Astronomisches Jahrbuch for 1825 than in his letter of 19 April 1821, he tried to bring his own declinations into agreement with them by determining the flexure term, and thereby also to correct his polar altitude. He computed the expression for the flexure term for the circumpolar stars (Table 1, S. 348), from this the correction for the place of the pole in the seven periods (Table 2, S. 349), and with this the correction of the declinations of the more southerly stars (Table 3, S. 349). He brings the latter into agreement with the new \textsc{Bessel} declinations in the Berliner astronomisches Jahrbuch for 1825 by determining the flexure \(x\) accordingly by adjustment.

The formula \(x\sin(z+c)+y\cos(z+c)\) in Table 1 holds for southern culmination in the eastern circle position (odd periods) and for northern culmination in the western circle position (even periods). In the opposite circle position the second term is to be taken negative. The term in \(x\) corresponds to un-
\clearpage\SourceLeaf{361}\HistoricalHead{356}{L}{PRACTICAL AND SPHERICAL ASTRONOMY.\quad REMARKS.}
\noindent equal distribution of mass between the objective end and the eyepiece end, that in \(y\) to such an inequality in the direction perpendicular to it; the latter always acts in a constant sense relative to the circle reading. For Table 1 the expressions hold
\[
\begin{aligned}
\text{correction of the place of the pole} &= -\tfrac{1}{2}\,x(\sin z_1+\sin z_2)+\tfrac{1}{2}\,y(\cos z_1+\cos z_2),\\
\text{»}\qquad\quad\text{of the declination}\qquad\; &= \phantom{-}\tfrac{1}{2}\,x(\sin z_1-\sin z_2)-\tfrac{1}{2}\,y(\cos z_1-\cos z_2),
\end{aligned}
\]
\noindent where \(z_1\) denotes the zenith distance in upper and \(z_2\) in lower culmination. From this \textsc{Gauss} computes the flexure term for the »place of the pole in the seven periods« neglecting \(y\), which »can only be a very small quantity« (cf. the letter to \textsc{Olbers} of 3 May 1824, S. 340), and from this that for the polar altitude. The coefficients of the quantities \(x\) and \(y\) were not checked.

In the equations of condition for the determination of \(x\) (Table 3) stand the differences »\textsc{Gauss} minus \textsc{Bessel}«, corresponding to the numbers of \textsc{Gauss} in note [3] and those of \textsc{Bessel} in the Berliner Jahrbuch for 1825; the term in \(x\) is equal to
\[
-x\sin z\pm\text{correction of the place of the pole.}
\]

Checking the difference »\textsc{Gauss} minus \textsc{Bessel}« showed that four values contain minor slips of the pen, partly corresponding to the slips of the pen in the letter to \textsc{Bessel} of 11 March 1821; one finds namely for Capella \(0\overset{\prime\prime}{,}36\), for \(\alpha\) Lyrae \(1\overset{\prime\prime}{,}75\), for Pollux \(0\overset{\prime\prime}{,}71\) and for \(\alpha^2\) Librae \(2\overset{\prime\prime}{,}74\).

Moreover, the solution of the equations of condition, as they stand in the original manuscript and in the above printing, leads to the normal equation
\[
0=636{,}251-407{,}489\,x
\]
\noindent and hence to the value, differing little from \textsc{Gauss}'s,
\[
x=+1\overset{\prime\prime}{,}56.
\]

Apart from minor inaccuracies, the value of \(e\) for \(\alpha\) Coronae is entered with the reversed sign.

Further details emerge from the printed passages of letters, which show how lively the exchange of views between \textsc{Gauss} and \textsc{Bessel} was. The first printed letter, of May 1819, still falls in the time before the setting up of the \textsc{Reichenbach} circle, when \textsc{Gauss} was still observing at the \textsc{Repsold} circle. The values of the index error in the seven periods are also found in the letter to \textsc{Bessel} of 7 December 1820 (S. 329), as \textsc{Gauss} is likely to have adopted them as definitive without taking the flexure into account, and in agreement with the records in the observation book Pe. Provisional values for the first three periods, which differ very little, are given in the letter to \textsc{Bessel} of 12 May 1820 (S. 322).

From all this it appears that the statements in the correspondence up to about June 1820 are to be regarded as provisional; in the letter to \textsc{Bessel} of 28 June the index error given for the I. and III. period corresponds to the final value, while that of the II. and IV. period still deviates from it by a few hundredths of a second. The numbers of the following letters and those in the printed notes may be regarded as the final ones, always apart from the flexure and apart from minor errors of computation.

A second observation book Pf (28) does bear the title »Results from the observations at the \textsc{Reichenbach} meridian circle and transit telescope«, but apart from quite isolated records about various instruments and a register of the \textsc{Repsold} clock from 1820 February 21 to March 19 it contains only a compilation of the index errors from the individual stars and the individual days of observation. The values given here deviate from the final ones (cf. also Werke VI, S. 431) by a few hundredths of a second and are thus, like those contained in the correspondence before June, to be regarded as provisional. It is clearly evident that the first part of the compilation in this book,
\clearpage\SourceLeaf{362}\HistoricalHead{357}{R}{OBSERVATIONS AT THE REICHENBACH MERIDIAN CIRCLE.}
\noindent containing the first three periods, was made earlier, about in May or early June 1820, and the second, perhaps with the exception of the fourth period, much later; this also corresponds to the letter to \textsc{Bessel} of 7 December 1820, where \textsc{Gauss} says that for a long time he could not get to the reduction of the last three periods. The long interruption is a consequence of \textsc{Gauss}'s work on the Hanoverian arc measurement, now beginning, which also did not let him get to the continuation and publication of his observations.

Apart from the two observation books Pe and Pf discussed above and the book Pc to be discussed presently, only isolated scattered notes on \textsc{Gauss}'s observations with the fundamental instruments are present in the posthumous papers. Concerning his observations with the \textsc{Repsold} meridian circle, set up in April 1818, and the \textsc{Reichenbach} transit instrument, set up in September 1818, the records in the posthumous papers are so incomplete and disconnected that nothing of them could be worked up. Only a few passages from the correspondence on this could be printed. Further details are to be found in the essay on \textsc{Gauss}'s astronomical work, Werke XI 2.

\textit{On section} [II.] »On the constants of the \textsc{Reichenbach} meridian circle«.

The book Pc (24), originally designated in the catalogue of the posthumous papers as »Diary of the Observatory III«, bears the title »Observations at the \textsc{Reichenbach} circle« and contains records and observations from the years 1846 to 1851. In his old age \textsc{Gauss} once more made a long series of observations with the circle, extending over 5 years. The introductory words on the first pages of the book (page 351) show that after an interruption of 20 years he compiled anew his most important records about the circle and determined the instrumental constants anew. The observations that follow in the book fill over 20 pages. \textsc{Gauss} now observed once more almost all the principal stars observed earlier --- several of them 10 to 20 times and more often --- and a few other stars. He also connected Neptune and some newly discovered minor planets. The determinations comprise right ascension and declination; they are not completely reduced and therefore not printed. The planet observations, however, \textsc{Gauss} did publish (Werke VI, S. 471---478). A new reduction of all these observations should be feasible.

\begin{flushright}\textsc{Brendel}.\end{flushright}

\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{363}\NoSourceHead
\begin{center}
{\LARGE MISCELLANEA ON SPHERICAL AND\\ PRACTICAL ASTRONOMY.\par}
\vspace{1.5ex}
{\Large PUBLICATIONS, POSTHUMOUS PAPERS AND\\ CORRESPONDENCE.\par}
\vspace{1ex}
\rule{0.85\linewidth}{0.4pt}\\[0.3ex]
{\small [Sammlung von Hülfstafeln, published in the year 1822 by H. C. \textsc{Schumacher};\\ newly published and \textit{enlarged} by G. H. L. \textsc{Warnstorff}, Altona 1845, S. 135 and 127.]\par}
\vspace{-0.5ex}
\rule{0.85\linewidth}{0.4pt}
\end{center}

\begin{center}[1.]\end{center}

\begin{center}\{Table for computing, for a given polar altitude, azimuth, altitude and parallactic angle from the hour angle and the declination.\}\end{center}

\{This table, whose arrangement rests on a kind communication from Court Councilor \textsc{Gauss}, makes, because of the short computation, the setting of a star with \textit{a} telescope that has an azimuth circle and an altitude quadrant \textit{almost} as easy as its setting with a parallactically mounted telescope. It is given here as an example for the polar altitude of Altona.

The argument is the hour angle in time, and it is computed from minute to minute from \(0^{\mathrm{h}}\) to \(6^{\mathrm{h}}\), which, as will be shown afterwards, suffices for every need. It contains 5 columns, which are designated by \(A\), \(B\), \(\log C\), \(\log D\) and \(\log E\), of which the 5\,th, incidentally, follows of itself (apart from the possible deviation of the last digit by one unit) from the 3\,rd and 4\,th, since \(C=DE\). The intention is actually not that one should interpolate, but in the first place only that one can easily find every star, since one
\clearpage\SourceLeaf{364}\HistoricalHead{359}{R}{SPHERICAL AND PRACTICAL ASTRONOMY. AUXILIARY TABLES.}
\noindent learns where the star stands for every round minute, and so one could also have been content to compute the table from 5 to 5 minutes. If, however, it is computed, as here, for every minute, then one can also use it with interpolation for particular purposes, e.g. when the influence of refraction on circle-micrometer observations is to be computed, which still goes conveniently enough.

In its computation the following formulas have been taken as the basis, in which \(t\) denotes the hour angle, \(\varphi\) the polar altitude.
\begin{flalign*}
&\text{1)} & \sin\varphi\,.\,\mathrm{tg}\,t &= \mathrm{tg}\,A &&\\
&\text{2)} & \mathrm{cotg}\,\varphi\,.\cos t &= \mathrm{tg}\,B &&\\
&\text{3)} & \sin B\,.\,\mathrm{tg}\,t &= \mathrm{cotg}\,\varphi\,.\sin A=E. &&
\end{flalign*}
One computes by the formulas (1) and (2) the angles \(A\) and \(B\), then from \textls[120]{one} of the two formulas (3) \(E\), whereupon, when one
\[
E=\mathrm{tg}\,\theta
\]
\noindent puts,
\[
\begin{gathered}
C=\sin\theta\\
D=\cos\theta
\end{gathered}
\]
\noindent are obtained.

The use of this table is the following: one reckons azimuth and hour angle from the south point toward the side where the star stands. Both therefore cannot grow beyond \(180^0\). If one then denotes the declination by \(\delta\), the altitude by \(h\), then
\begin{flalign*}
&\text{1)} & C\,.\,\mathrm{tg}\,(B+\delta) &= \mathrm{tg}\,u\qquad\qquad\text{azimuth}\;=A+u &&\\
&\text{2)} & D\,.\sin(B+\delta) &= \sin h. &&
\end{flalign*}
In so short and convenient a way, what one usually seeks can be found from this table. If the altitude is very great, which, however, rarely occurs in use, one obtains it more precisely from
\begin{flalign*}
&\text{3)} & \frac{\sin u}{E} &= \mathrm{tg}\,h. &&
\end{flalign*}
\noindent For the parallactic angle \((=p)\) one has
\begin{flalign*}
&\text{4)} & \frac{E}{\cos(B+\delta)} &= \mathrm{tg}\,p. &&
\end{flalign*}
\noindent If (as in refraction computations) one does \textls[120]{not} need the azimuth, but does need \(p\), so that formula (1) drops out, then for the more precise com-
\clearpage\SourceLeaf{365}\HistoricalHead{360}{L}{SPHERICAL AND PRACTICAL ASTRONOMY.\ \ PUBLICATIONS.}
\noindent putation of \(h\) one can also

\noindent\hspace*{2em}5)\hfill\(\cos p\,.\,\mathrm{tg}\,(B+\delta)=\mathrm{tg}\,h\)\hfill\null

\noindent use.

For the values of \(t\) beyond 6 hours one has only to observe that, as to
\begin{center}
\begin{tabular}{r@{\quad}l@{\ }l@{\ }l@{\ }l@{\ }l}
\(t<6^{\mathrm{h}}\) belong: & \(A\), & \(B\), & \(C\), & \(D\), & \(E\)\\
to \(12^{\mathrm{h}}-t\) will belong: & \(180^0-A\), & \(-B\), & \(C\), & \(D\), & \(E\),
\end{tabular}
\end{center}
\noindent i.\ e. instead of \(A\) one takes the complement to \(180^0\), \(B\) one merely makes negative, and \(C\), \(D\), \(E\) remain unchanged.

Just as easily one can, by means of this table, solve the inverse problem, when azimuth and altitude are given and hour angle and declination are sought. The argument is then not, as before, the hour angle, but the \textls[120]{azimuth converted into time}. With this argument one takes, as before, \(A\), \(B\), \(\log C\), \(\log D\), \(\log E\). Then
\begin{alignat*}{2}
C\,.\,\mathrm{tg}\,(h-B)&=\mathrm{tg}\,u &\qquad\qquad\qquad t&=A-u\\
D\,.\,\sin\,(h-B)&=\sin\delta &&
\end{alignat*}
\noindent or for very large declinations
\[
\frac{\sin u}{E}=\mathrm{tg}\,\delta.
\]
\noindent [There follows the table for the polar altitude of Altona\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In the posthumous papers (Lb 1) there is a table of exactly the same kind for the polar altitude of Göttingen.]}\endgroup.]\}

\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-365b}{}\HistoricalHead{360}{L}{SPHERICAL AND PRACTICAL ASTRONOMY.\ \ PUBLICATIONS.}
\begin{center}
[2.]

\textls[120]{Method of finding the latitude from the mean of several zenith distances of a star taken away from the culmination.}

(Communication from Mr. Court Councilor \textsc{Gauss}.)
\end{center}

1) One takes the mean of the clock times of the series and subtracts each individual clock time from it (without regard to the sign). One thus obtains the differences
\[
{}^{1}\tau,\ {}^{2}\tau,\ {}^{3}\tau,\ \ldots\ {}^{n}\tau
\]
\noindent where \(n\) is the number of observations.
\clearpage\SourceLeaf{366}\HistoricalHead{361}{R}{AUXILIARY TABLES.}\HistoricalFoot{XI1.}{46}
\noindent 2) With these \(\tau\) one takes the numbers \(m\left[=\frac{2\sin\frac12\tau^2}{\sin1^{\prime\prime}}\right]\) from the table pag. 39 [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{On this and the following pages of \textsc{Warnstorff}'s auxiliary tables the quantities \(\frac{2\sin\frac12t^2}{\sin1^{\prime\prime}}\) and \(\frac{2\sin\frac12t^4}{\sin1^{\prime\prime}}\) are given.]}\endgroup]
\begin{center}with \({}^1\tau,\ {}^2\tau,\ {}^3\tau,\ \ldots\ {}^n\tau\)\\
the number \({}^1m,\ {}^2m,\ {}^3m,\ \ldots\ {}^nm.\)\end{center}
\noindent Then
\[
\frac{1}{n}\,({}^1m+{}^2m+{}^3m+\cdots+{}^nm)=M.
\]
3) If a star is observed and \(v\) denotes the daily gain of the clock on sidereal time (if the clock loses, one takes \(v\) negative), then with
\[
\left(1-\frac{2v}{86\,400+v}\right)M
\]
\noindent one seeks from the numbers \(m\) of the table pag. 39 the corresponding argument \(=T\).

4) One converts the mean of the clock times of the series into sidereal time \((=S)\); then, if \(A\) denotes the right ascension of the star,
\[
\begin{gathered}
S-(A+T)=t\\
S-(A-T)=t'.
\end{gathered}
\]
5) Then compute, with \(t,\ t'\) and the assumed latitude \((=\varphi)\), the zenith distances \(z,\ z'\) from the formulas
\[
\begin{aligned}
\mathrm{tg}\,\theta&=\cos t\,.\,\mathrm{cotg}\,\delta, &\qquad \mathrm{tg}\,\theta'&=\cos t'\,.\,\mathrm{cotg}\,\delta,\\
\cos z&=\frac{\sin\delta}{\cos\theta}\cdot\sin\,(\varphi+\theta), &\qquad \cos z'&=\frac{\sin\delta}{\cos\theta'}\cdot\sin\,(\varphi+\theta').
\end{aligned}
\]
If now \(Z\) denotes the mean of the observed zenith distances (\(+\) refraction), then for observations of the North Star, if the assumed latitude was correct to within a couple of seconds, the correction of the assumed latitude given by the observed zenith distances is simply
\[
d\varphi=\tfrac12\,(z+z')-Z.
\]
6) If, in observations of the North Star, the assumed latitude departs further from the one derived from the observations, then, as in general for stars that stand farther from the pole, one must compute the quantities \(A,\ B\) with logarithms of 5 decimal places:
\clearpage\SourceLeaf{367}\HistoricalHead{362}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. PUBLICATIONS.}
\[
A=\frac{\sin\delta}{\cos\theta}\,\frac{\cos(\varphi+\theta)}{\sin z},\qquad B=\frac{\sin\delta}{\cos\theta'}\,\frac{\cos(\varphi+\theta')}{\sin z'},
\]
\noindent where one already has \(\frac{\sin\delta}{\cos\theta}\), \(\frac{\sin\delta}{\cos\theta'}\) from the preceding computations, or
\[
A=\mathrm{cotg}\,z\,.\,\mathrm{cotg}\,(\varphi+\theta),\qquad B=\mathrm{cotg}\,z'\,.\,\mathrm{cotg}\,(\varphi+\theta')
\]
\noindent or finally
\[
\tfrac{1}{2}\,(A+B)=\frac{\cos\varphi\,.\,\sin\delta}{\sin Z}-\frac{\sin\varphi\cos\delta}{\sin Z}\cos\tfrac{1}{2}\,(t+t').
\]
\noindent Then
\[
d\varphi=\frac{\tfrac{1}{2}\,(z+z')-Z}{\tfrac{1}{2}\,(A+B)}.
\]
\noindent For the sun one would have
\begin{center}
\(v\) . . . gain of the clock on true solar time.\\
\begin{tabular}{@{}l@{\quad}l@{}}
(Mean of the clock times \(+\,T\)) & converted into true time \(=t\)\\
(Mean of the clock times \(-\,T\)) & converted into true time \(=t'\).
\end{tabular}
\end{center}

\bigskip
\begin{center}REMARKS ON THE NOTES [1] AND [2].\end{center}
\begingroup\small
\textsc{Schumacher} published a fairly large series of »\textit{Hülfstafeln}«; namely

1) \textit{Hülfstafeln zu Zeit- und Breitenbestimmungen,} 1820, in which the »\textit{Tafeln zur Berechnung der Aberration, Präcession, Lunar- und Solarnutation}« of \textsc{Gauss}, printed further below, are contained.

2) \textit{Sammlung von Hülfstafeln,} Part I (1822), Part II (1825). The first part contains the refraction tables of \textsc{Gauss} (Werke VI, S. 185).

3) \textit{Astronomische Hülfstafeln für 1821 bis 1829} (9 volumes).

The collection of tables arranged by \textsc{Warnstorff} in the year 1845 is designated by him as a new edition of the »\textit{Sammlung von Hülfstafeln, herausgegeben im Jahre 1822 von H. C. Schumacher}«. The author says in the preface: »In this work Mr. Conference Councilor \textsc{Schumacher} has supported me with advice and deed. No less does the collection owe to the ready kindness of \SourceUncertain{Mr.}{Herm} Court Councilor \textsc{Gauss}, from whom several communications derive, and who allowed me to submit the whole work to him for review before printing . . . . . . This second edition differs in. content and form substantially from the earlier one.«

Indeed, the new edition does not contain the refraction tables of \textsc{Gauss}; on the other hand one finds in it what is printed above, as well as the »\textit{Tafel für die Mittagsverbesserung}« printed in Werke VI, S. 166, from the Monatliche Korrespondenz (\SourceUncertain{April}{Apnl} 1811), the \textit{Tafeln zur Höhenbestimmung aus Barometerbeobachtungen} (Werke IX, S. 456) from the Berliner Astronomisches Jahrbuch for 1818, and finally the »\textit{Interpolationsmethode}« printed further below under »Varia«.

In the correspondence between \textsc{Gauss} and \textsc{Schumacher}, in the period from September 1844 to February 1845, the \textsc{Warnstorff} edition is very frequently mentioned, since \textsc{Schumacher} made very extensive use of \textsc{Gauss}'s advice for it.

\hfill\textsc{Brendel}.\par
\endgroup
\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{368}\HistoricalHead{363}{R}{REDUCTION OF CIRCUMMERIDIAN ALTITUDES.}\HistoricalFoot{}{46*}
\vspace*{8\baselineskip}
\begin{center}[3.]\\[.3\baselineskip]{\large [ON THE REDUCTION OF CIRCUMMERIDIAN ALTITUDES.]}\end{center}
\noindent\rule{\textwidth}{.4pt}
\begin{center}\small [Handwritten entry in \textsc{Gauss}'s copy of \textsc{Bode}, \textit{Astronomisches Jahrbuch} für 1817.]\end{center}
\noindent\rule{\textwidth}{.4pt}
\begin{center}{\large [I.] \textls[120]{Simplest method of resolving the reduction of circummeridian altitudes into series.}}\end{center}
\noindent\hspace*{\parindent}[\(\zeta=\) zenith distance in the meridian,\\
\(\zeta+x=\)\hspace{4em}»\hspace{4em}, belonging to the hour angle \(h\),]
\[
\cos(\zeta+x)=\cos\zeta-2\sin\tfrac{1}{2}h^2\,.\cos\varphi\,.\cos\delta=\cos\zeta-B.
\]
Let
\[
x=Bu'+BBu''+B^3u'''+\text{etc.},
\]
\noindent then, insofar as one regards only \(B\) as variable,
\[
\frac{dx}{dB}=u'+2Bu''+3BBu'''+4B^3u^{\mathrm{IV}}+\text{etc.}
\]
\noindent Now
\[
\frac{d\cos(\zeta+x)}{dB}=-\sin(\zeta+x)\cdot\frac{dx}{dB}=-1.
\]
\noindent Hence
\[
\frac{dx}{dB}=\frac{1}{{\surd}(1-(\cos\zeta-B)^2)}=\frac{1}{\sin\zeta}\left(1+\frac{2\cos\zeta}{\sin\zeta^2}B-\frac{BB}{\sin\zeta^2}\right)^{-\frac{1}{2}}.
\]
\noindent [The expansion in powers of \(B\) gives]
\[
\left[\frac{dx}{dB}\right]=\frac{1}{\sin\zeta}-\frac{\cos\zeta}{\sin\zeta^3}B+\left(\frac{1}{2\sin\zeta^3}+\frac{3\cos\zeta^2}{2\sin\zeta^5}\right)BB-\left(\frac{3\cos\zeta}{2\sin\zeta^5}+\frac{5\cos\zeta^3}{2\sin\zeta^7}\right)B^3
\]
\[
+\left(\frac{3}{8\sin\zeta^5}+\frac{15\cos\zeta^2}{4\sin\zeta^7}+\frac{35\cos\zeta^4}{8\sin\zeta^9}\right)B^4+\text{etc.}
\]
\[
\Bigg[+(-1)^n\,\frac{1.3.5\ldots(2n-1)}{1.2.3\ldots n}\Bigg\{\frac{\cos\zeta^n}{\sin\zeta^{n+1}}+\frac{n(n-1)}{2(2n-1)}\,\frac{\cos\zeta^{n-2}}{\sin\zeta^{n-1}}
\]
\[
\hspace*{10em}+\frac{n(n-1)(n-2)(n-3)}{2.4(2n-1)(2n-3)}\,\frac{\cos\zeta^{n-4}}{\sin\zeta^{n-3}}+\cdots\Bigg\}B^n+\cdots\Bigg].
\]
\clearpage\SourceLeaf{369}\HistoricalHead{364}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. POSTHUMOUS PAPERS.}
Consequently [, if one sets] \(\frac{B}{\sin\zeta}=C\) [,]
{\small \begin{align*}
x={}&C-\tfrac{1}{2}\,\mathrm{cotg}\,\zeta\,.\,CC+(\tfrac{1}{2}\,\mathrm{cotg}\,\zeta^2+\tfrac{1}{6})\,C^3-(\tfrac{5}{8}\,\mathrm{cotg}\,\zeta^3+\tfrac{3}{8}\,\mathrm{cotg}\,\zeta)\,C^4\\
&+(\tfrac{7}{8}\,\mathrm{cotg}\,\zeta^4+\tfrac{3}{4}\,\mathrm{cotg}\,\zeta^2+\tfrac{3}{40})\,C^5-(\tfrac{21}{16}\,\mathrm{cotg}\,\zeta^5+\tfrac{35}{24}\,\mathrm{cotg}\,\zeta^3+\tfrac{5}{12}\,\mathrm{cotg}\,\zeta)\,C^6\\
&+(\tfrac{33}{16}\,\mathrm{cotg}\,\zeta^6+\tfrac{45}{16}\,\mathrm{cotg}\,\zeta^4+\tfrac{15}{16}\,\mathrm{cotg}\,\zeta^2+\tfrac{5}{112})\,C^7+\cdots\\
&-(-1)^n\,\frac{1.3.5\ldots(2n-3)}{1.2.3\ldots n}\Bigl(\mathrm{cotg}\,\zeta^{n-1}+\frac{(n-1)\,(n-2)}{2\,(2n-3)}\,\mathrm{cotg}\,\zeta^{n-3}\\
&\hspace{14em}+\frac{(n-1)\,(n-2)\,(n-3)\,(n-4)}{2\,.\,4\,(2n-3)\,(2n-5)}\,\mathrm{cotg}\,\zeta^{n-5}+\cdots\Bigr)\,C^n\pm\cdots
\end{align*}}
\begin{center}\rule{8em}{0.4pt}\end{center}

[II.] In general [it follows from the equation
\[
\cos z=\sin\varphi\,\sin\delta+\cos\varphi\,\cos\delta\,\cos h
\]
\noindent when] \(\sin\tfrac{1}{2}\,\delta h=\eta\) and \(\Bigl[\frac{dz}{dh}=\Bigr]\,\frac{\cos\varphi\,\cos\delta\,\sin h}{\sin z}=M\) are put [, by expansion in powers of \(\eta\):]
\begin{align*}
\delta z={}&M\delta h+(2M\,\mathrm{cotg}\,h-2MM\,\mathrm{cotg}\,z)\,\eta\eta\\
&+(-\tfrac{4}{3}M-4MM\,\mathrm{cotg}\,h\,\mathrm{cotg}\,z+\tfrac{4}{3}M^3(1+3\,\mathrm{cotg}\,z^2))\,\eta^3\\
&+(2MM\,\mathrm{cotg}\,z\,(1-\mathrm{cotg}\,h^2)+4\,M^3\,\mathrm{cotg}\,h\,(1+3\,\mathrm{cotg}\,z^2)\\
&\hspace{16em}-M^4\,\mathrm{cotg}\,z\,(6+10\,\mathrm{cotg}\,z^2))\,\eta^4+\cdots
\end{align*}
\begin{center}\rule{8em}{0.4pt}\end{center}

\begin{center}\rule{\linewidth}{0.4pt}\\[2pt]{\small [Handwritten entry in \textsc{Gauss}'s copy of \textsc{Lalande}, \textit{Tables de Logarithmes}.]}\\[-4pt]\rule{\linewidth}{0.4pt}\end{center}

\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{\qquad}r@{\enspace}l@{}}
[III.] & \(a\) & altitude near the culmination\\
 & \(a+x\) & altitude at the culmination\\
 & \(\delta\) & declination\\
 & \(\varphi\) & elevation of the pole \(=90^0+\delta-a-x\)\\
 & [\(h\) & hour angle.
\end{tabular}

If one forms the difference of the two equations
\begin{align*}
\sin a&=\sin\varphi\,\sin\delta+\cos\varphi\,\cos\delta\,\cos h,\\
\sin(a+x)&=\sin\varphi\,\sin\delta+\cos\varphi\,\cos\delta,
\end{align*}
\noindent one obtains]
\clearpage\SourceLeaf{370}\HistoricalHead{365}{R}{CIRCUMMERIDIAN ALTITUDES.\quad DURATION OF TWILIGHT.}
\[
\sin\tfrac{1}{2}x=\frac{\cos\delta\cos\varphi\sin\frac{1}{2}h^2}{\cos(a+\frac{1}{2}x)},
\]
\noindent[and if one sets] \(h\) in sec[onds] of time \(=n\),

\noindent[it follows, very nearly:]
\[
x=\frac{112{,}5\,n^2\cos\delta\cos\varphi}{206\,265^2\sin(\varphi-\delta)}\cdot\frac{\sqrt[3]{\sec\frac{1}{2}x}}{\sqrt[3]{\sec\frac{1}{2}h^2}}\cdot\frac{\sin(\varphi-\delta)}{\sin(\varphi-\delta+\frac{1}{2}x)}.
\]

\vspace{4\baselineskip}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{en-native-370b}{}\HistoricalHead{365}{R}{CIRCUMMERIDIAN ALTITUDES.\quad DURATION OF TWILIGHT.}
\begin{center}
[4.]

\rule{.25\textwidth}{.4pt}\\
{\small [Loose slips, Lc 1.]}\\
\rule{.25\textwidth}{.4pt}
\end{center}

\begin{center}\textls[120]{Least interval of time between the passages through two given almucantars, purely analytically.}\end{center}

Altitudes \(a=A+\alpha\), \(a'=A-\alpha\)

Hour angles \(h=H-\varepsilon\), \(h'=H+\varepsilon\)

Polar altitude \(\varphi\)

Declination \(\delta\).

[For a given polar altitude \(\varphi\) the declination \(\delta\) is sought for which the said interval of time \(h'-h=2\varepsilon\) is as small as possible.]
\begin{flalign*}
\text{1)}&& \sin a&=\sin\varphi\sin\delta+\cos\varphi\cos\delta\cos h&&\\
\text{2)}&& \sin a'&=\sin\varphi\sin\delta+\cos\varphi\cos\delta\cos h'&&
\end{flalign*}
\noindent Condition of the minimum \(\frac{d(h'-h)}{d\delta}=0\), or \(\frac{dh}{d\delta}=\frac{dh'}{d\delta}\), hence
\begin{flalign*}
\text{3)}&& \frac{\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h}{\sin h}&=\frac{\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h'}{\sin h'}.&&
\end{flalign*}

Let one further put
\begin{flalign*}
\text{4)}&& F\cos a&=\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h&&\\
\text{5)}&& G\cos a&=\hphantom{\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h}\llap{$\cos\varphi\sin h$}&&\\
\text{6)}&& F'\cos a'&=\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h'&&\\
\text{7)}&& G'\cos a'&=\hphantom{\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h'}\llap{$\cos\varphi\sin h'$}.&&
\end{flalign*}
\noindent From squaring the equations 1), 4), 5) and adding there follows
\[
FF+GG=1,
\]
\clearpage\SourceLeaf{371}\HistoricalHead{366}{L}{SHERICAL AND PRACTICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\noindent and likewise from 2), 6), 7) one gets
\[
F'F'+G'G'=1.
\]
\noindent Equation 3) gives \(\frac{F}{G}=\frac{F'}{G'}\). From this it follows that either \(F'=F\), \(G'=G\) or \(F'=-F\), \(G'=-G\) must hold, which then gives two different ways of satisfying the equations 1), 2), 3).

\begin{center}\textls[120]{First solution}: \(F'=F\), \(G'=G\).\end{center}

One should note first that by 5) and 7) the quantities \(\sin h\), \(\sin h'\) have the same signs, or the passages through the two almucantars must take place on one and the same side of the meridian, insofar as \(a\) and \(a'\) always lie between the limits \(-90^0\) and \(+90^0\). If one now introduces in the equations 1), 2); 4), 6); 5), 7) in place of \(a\), \(a'\), \(h\), \(h'\) the quantities \(A\), \(\alpha\), \(H\), \(\varepsilon\), then the resp. addition and subtraction of each two gives
\[
\begin{array}{@{}r@{\qquad}r@{\;=\;}l@{}}
\text{8)} & \sin A\cos\alpha & \sin\varphi\sin\delta+\cos\varphi\cos\delta\cos H\cos\varepsilon\\
\text{9)} & \cos A\sin\alpha & \phantom{\sin\varphi\sin\delta+{}}\cos\varphi\cos\delta\sin H\sin\varepsilon\\
\text{10)} & F\cos A\cos\alpha & \sin\varphi\cos\delta-\cos\varphi\sin\delta\cos H\cos\varepsilon\\
\text{11)} & F\sin A\sin\alpha & \phantom{\sin\varphi\cos\delta-{}}\cos\varphi\sin\delta\sin H\sin\varepsilon\\
\text{12)} & G\cos A\cos\alpha & \cos\varphi\sin H\cos\varepsilon\\
\text{13)} & G\sin A\sin\alpha & \cos\varphi\cos H\sin\varepsilon.
\end{array}
\]

From this there follows by means of \(10)\times13)-11)\times12)\)
\[
\cos\varphi\sin\varphi\cos\delta\cos H\sin\varepsilon-\cos\varphi^2\sin\delta\cos\varepsilon\sin\varepsilon=0
\]
\noindent or
\[
\begin{array}{@{}r@{\qquad}r@{\;=\;}l@{}}
\text{14)} & \tan\!\mathrm{g}\,\varphi\cos H & \tan\!\mathrm{g}\,\delta\cos\varepsilon.
\end{array}
\]
\noindent From \(9)^2+11)^2+13)^2\) there follows \(\sin\alpha^2=\cos\varphi^2\sin\varepsilon^2\) or
\[
\begin{array}{@{}r@{\qquad}r@{\;=\;}l@{}}
\text{15)} & \sin\alpha & \pm\cos\varphi\sin\varepsilon,
\end{array}
\]
\noindent with this, from 9), 11), 12), 13)
\[
\begin{array}{@{}r@{\qquad}r@{\;=\;}l@{}}
\text{16)} & \cos\;A & \pm\cos\delta\sin H\\
\text{17)} & F\sin A & \pm\sin\delta\sin H\qquad\text{unnecessary}\\[1ex]
\text{18)} & G\cos\alpha & \pm\dfrac{\cos\varphi\cos\varepsilon}{\cos\delta}\\[2ex]
\text{19)} & G\sin A & \pm\cos H
\end{array}
\]
\clearpage\SourceLeaf{372}\HistoricalHead{367}{R}{\SourceUncertain{DURATION}{DAÜER} OF TWILIGHT.}
\noindent and from 18), 19)
\begin{flalign*}
&\text{20)}&\cos a\cos H\cos\delta&=\sin A\cos\varphi\cos\varepsilon&&
\end{flalign*}
\noindent and combined with 14)
\begin{flalign*}
&\text{21)}&\cos a\sin\delta&=\sin A\sin\varphi.&&
\end{flalign*}
\noindent The equations 15), 16), 21) contain the solution of the problem [, in that \(\varepsilon\) follows from 15), \(\delta\) from 21) and then \(H\) from 16), the latter more sharply and unambiguously from 14)].

\begin{center}\textls[120]{Second solution}: \(F'=-F\), \(G'=-G\).\end{center}
Here, in consequence of eq[uations] 5) a[nd] 7), the passages will lie on opposite sides of the meridian. The equations 1), 2), 4)—7) here take the following form
\begin{flalign*}
&\text{22)}&\sin A\cos a&=\phantom{-}\sin\varphi\sin\delta+\cos\varphi\cos\delta\cos H\cos\varepsilon&&\\
&\text{23)}&\cos A\sin a&=\hphantom{-\sin\varphi\sin\delta+{}}\cos\varphi\cos\delta\sin H\sin\varepsilon&&\\
&\text{24)}&F\sin A\sin a&=-\sin\varphi\cos\delta+\cos\varphi\sin\delta\cos H\cos\varepsilon&&\\
&\text{25)}&F\cos A\cos a&=\hphantom{-\sin\varphi\cos\delta}-\cos\varphi\sin\delta\sin H\sin\varepsilon&&\\
&\text{26)}&G\sin A\sin a&=\hphantom{-\sin\varphi\cos\delta}-\cos\varphi\sin H\cos\varepsilon&&\\
&\text{27)}&G\cos A\cos a&=\hphantom{-\sin\varphi\cos\delta}-\cos\varphi\cos H\sin\varepsilon.&&
\end{flalign*}
Hence, by means of 24)~\(\times\)~27)~\(-\)~25)~\(\times\)~26)
\[
0=\cos\varphi\sin\varphi\cos\delta\cos H\sin\varepsilon-\cos\varphi^2\sin\delta\cos\varepsilon\sin\varepsilon
\]
\noindent or
\begin{flalign*}
&\text{27[a])}&\operatorname{tang}\varphi\cos H&=\operatorname{tang}\delta\cos\varepsilon.&&
\end{flalign*}
Further, from 23)\(^2+{}\)25)\(^2+{}\)27)\(^2\): \(\cos A^2=\cos\varphi^2\sin\varepsilon^2\) or
\begin{flalign*}
&\text{28)}&\cos A&=\pm\cos\varphi\sin\varepsilon&&
\end{flalign*}
\noindent and by combination with 23), 25), 27):
\begin{flalign*}
&\text{29)}&\sin a&=\pm\cos\delta\sin H&&\\
&\text{30)}&F\cos a&=\pm\sin\delta\sin H&&\\
&\text{31)}&G\cos a&=\pm\cos H&&\\
&\text{32)}&G\sin A&=\pm\tfrac{\cos\varphi\cos\varepsilon}{\cos\delta}.&&
\end{flalign*}
\noindent Then from 31) a[nd] 32)
\clearpage\SourceLeaf{373}\HistoricalHead{368}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\noindent\hspace*{\parindent}33)\hfill\(\cos a\cos\varphi\cos\varepsilon=\sin A\cos H\cos\delta\)\hfill\mbox{}

\noindent and combined with 27[a]):

\noindent\hspace*{\parindent}34)\hfill\(\cos a\sin\varphi=\sin A\sin\delta\)\hfill\mbox{}

\noindent where 28), 29) a[nd] 34) contain everything belonging to the solution.

Moreover, for the first solution in 15)—19) either only the upper or only the lower [signs] must be chosen, and likewise for the second solution in the equations 28)—32).

\begin{center}\rule{4.5em}{0.4pt}\end{center}

By geometric considerations one obtains the solution most elegantly if one carries out the construction on a celestial sphere on which the stars are fixed and the zenith movable. In place of the prescribed altitudes \(a\), \(a'\) one prefers to use the zenith distances \(90^0-a=t\), \(90^0-a'=t'\). Let one consider on that spherical surface the quadrilateral where \(PZ=PZ'=90^0-\varphi\), \(SZ=t\), \(SZ'=t'\). With these prescribed magnitudes of the sides the

\begin{center}
\GaussFigure{e-045}{\begin{tikzpicture}[scale=0.8,line width=1.1pt]
\coordinate (P1) at (3.78,3.25);
\coordinate (Z1) at (2.0,0.6);
\coordinate (Za) at (6.5,1.6);
\coordinate (S1) at (4.9,2.25);
\draw (Z1) to[bend left=15] (P1);
\draw (P1) to[bend left=18] (Za);
\draw (Z1) to[bend left=15] (S1);
\draw (S1) to[bend left=10] (Za);
\node[above] at (P1) {\(P\)};
\node[below] at (Z1) {\(Z\)};
\node[below right] at (Za) {\(Z'\)};
\node[below] at (S1) {\(S\)};
\coordinate (P2) at (11.5,3.25);
\coordinate (Z2) at (10.15,0.45);
\coordinate (Zb) at (12.4,0.4);
\coordinate (S2) at (13.6,1.05);
\draw (Z2) to[bend left=15] (P2);
\draw (P2) to[bend left=18] (Zb);
\draw (Z2) to[bend left=15] (S2);
\draw (S2) to[bend right=5] (Zb);
\node[above] at (P2) {\(P\)};
\node[below] at (Z2) {\(Z\)};
\node[below] at (Zb) {\(Z'\)};
\node[right] at (S2) {\(S\)};
\end{tikzpicture}}
\end{center}

\noindent quadrilateral can, by displacement, assume infinitely many different shapes, yet in such a way that \(ZZ'\) cannot become greater than \(t+t'\) and not smaller than \(t-t'\). At the same time, however, \(ZZ'\) cannot become greater than \(2\,(90^0-\varphi)\). If \(t+t'<2\,(90^0-\varphi)\), then both forms (\(ZZ'=t-t'\) and \(ZZ'=t+t'\)) are possible, and the values of the angle \(P\) occurring in them give the least and the greatest duration of the transition from \(t\) to \(t'\); in the opposite case only a minimum, no maximum, occurs; namely, \(P\) can then reach the value \(180^0\) and, on further change of the shape of the quadrilateral, pass over into reflex values.
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{374}\HistoricalHead{369}{R}{DURATION OF TWILIGHT.}\HistoricalFoot{XI1.}{47}
\begin{center}
[5.]\\[8pt]
\rule{.27\textwidth}{.4pt}\\[2pt]
{\small [Loose slips, Lc 1.]}\\[-4pt]
\rule{.27\textwidth}{.4pt}
\end{center}
\begin{center}\textls[120]{Twilight [at] south[ern] decl[ination]} \(=\delta\), \textls[120]{[whose] duration [and that] of the equinoctial twilight} [\(\lambda\)] \textls[120]{[are] equal.}\quad \(D\) [\(=\)] \textls[120]{depth below the horiz[on at the end of twilight,} \(t=\) \textls[120]{hour angle at setting.}]\end{center}

\noindent\hspace*{2em}\makebox[3em][l]{1)}\hfill\(\sin D=\sin\varphi\sin\delta-\cos\varphi\cos\delta\cos(t+\lambda),\)\hfill\null

\noindent\hspace*{2em}\makebox[3em][l]{2)}\hfill\(\sin D=\cos\varphi\sin\lambda\)\hfill\null

\noindent[for the equinox, where \(\delta=0\), \(t=90^0\)]

\noindent\hspace*{2em}\makebox[3em][l]{3)}\hfill\(0=\sin\varphi\sin\delta-\cos\varphi\cos\delta\cos t.\)\hfill\null

\noindent\hspace*{4em}From 1) a[nd] 2):

\noindent\hspace*{2em}\makebox[3em][l]{[3 a]}\hfill\(\sin\lambda=\operatorname{tang}\varphi\sin\delta-\cos\delta\cos t\cos\lambda+\cos\delta\sin t\sin\lambda.\)\hfill\null

\noindent\hspace*{4em}[From] 1), 2), 3):

\noindent\hspace*{2em}\makebox[3em][l]{[3 b]}\hfill\(\sin\lambda=\cos\delta\cos t\,.\,(1-\cos\lambda)+\cos\delta\sin t\sin\lambda.\)\hfill\null

\noindent[From the last two equations it follows that
\[
0=\operatorname{tang}\varphi\sin\delta-\cos\delta\cos t
\]
\noindent and from 3 b)
\[
1=\cos\delta\cos t\operatorname{tang}\tfrac{1}{2}\lambda+\cos\delta\sin t.]
\]
\noindent Hence

\noindent\hspace*{2em}\makebox[3em][l]{4)}\hfill\(1=\operatorname{tang}\varphi\sin\delta\operatorname{tang}\tfrac{1}{2}\lambda+\cos\delta\sin t\)\hfill\null

\noindent or, squared,
\[
1-2\operatorname{tang}\varphi\sin\delta\operatorname{tang}\tfrac{1}{2}\lambda+\operatorname{tang}\varphi^2\sin\delta^2\operatorname{tang}\tfrac{1}{2}\lambda^2=\cos\delta^2-\operatorname{tang}\varphi^2\sin\delta^2
\]
\noindent and
\[
\sin\delta=\frac{2\operatorname{tang}\varphi\operatorname{tang}\tfrac{1}{2}\lambda}{1+\operatorname{tang}\varphi^2+\operatorname{tang}\varphi^2\operatorname{tang}\tfrac{1}{2}\lambda^2}=\frac{2\cos\varphi\sin\varphi\operatorname{tang}\tfrac{1}{2}\lambda}{1+\sin\varphi^2\operatorname{tang}\tfrac{1}{2}\lambda^2}
\]
\noindent or, with
\[
\sin\varphi\operatorname{tang}\tfrac{1}{2}\lambda=\operatorname{tang}w
\]
\noindent put, [where \(\lambda\) can be determined from 2)]:
\[
\sin\delta=\frac{2\cos\varphi\operatorname{tang}w}{1+\operatorname{tang}w^2}=\cos\varphi\sin2w.
\]
\begin{center}Q. E. D.\end{center}
\clearpage\SourceLeaf{375}\HistoricalHead{370}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. CORRESPONDENCE.}
\begin{center}REMARKS.\end{center}
The slips from which the two preceding notes are taken were found in \textsc{Gauss}'s copy of \textsc{Fontana}, \textit{Disquisitiones physico-mathematicae}; they are now classified in the posthumous papers under Lc 1. In one chapter \textsc{Fontana} solves the problem of the shortest twilight, which \textsc{Gauss} treats in note [4]. With this problem, as with the problem solved in note [5], others besides \textsc{Nonius}, whose name and formulas \textsc{Gauss} gives on one of the slips, had also concerned themselves at that time; cf. Berliner astronomisches Jahrbuch für 1783, page 94 and Connaissance des Temps pour l'an 1818, page 382.

The duration of the shortest twilight follows from the first note if one refers it to the sun. For small southern declinations of the sun the twilight is shorter than that of the equinox and reaches a minimum; as the declination decreases further it increases again, becomes equal to the equinoctial twilight and exceeds it.

For Göttingen (\(\varphi=51^0{,}530\)) one finds for the shortest twilight, if one assumes \(\mathrm{A}-\alpha=-18^0\), \(2\varepsilon=1^{\mathrm{h}}56^{\mathrm{m}}{,}5\), \(H=6^{\mathrm{h}}22^{\mathrm{m}}{,}1\) and \(\delta=-7^0{,}12\), and for the declination at which the duration of twilight is equal to that of the equinoxes (namely \(1^{\mathrm{h}}59^{\mathrm{m}}{,}1\)), \(\delta=-14^0{,}38\).
\begin{flushright}\textsc{Brendel}.\end{flushright}
\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{376}\HistoricalHead{371}{R}{LUNAR ECLIPSES.}\HistoricalFoot{}{47*}
\vspace*{8\baselineskip}
\begin{center}[6.]\\[2pt]{\large [ON THE COMPUTATION OF LUNAR ECLIPSES.]}\\[6pt]\textsc{Gauss} to \textsc{Gerling} [undated.]\end{center}

The solution of the problem of determining the beginning and the end of the [lunar] eclipse on the earth with regard to the spheroidal shape of the latter is not quite correct[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The purpose of the letter is evident from its closing words, which read:] »Otherwise I have found nothing of importance to remark on in your exposition. I shall give your m[anuscri]pt to Mr. \textsc{Enke} tomorrow.«}\endgroup]. Clearly, at the very beginning of the eclipse, the circle that is the projection of the moon and the ellipse that is the projection of the earth must touch each other; but this point of contact and the centers of the circle and of the ellipse now no longer lie in one straight line, as you have nevertheless assumed also for the spheroidal earth. The simplest perfectly rigorous solution for this case must, it seems to me, be carried out roughly in the following way:

Let

\noindent\hangindent=4.5em\hangafter=1\makebox[4.5em][r]{\(\delta\) \dots\ }radius of the moon,

\noindent\hangindent=4.5em\hangafter=1\makebox[4.5em][r]{\(\xi\), \(\eta\) \dots\ }coordinates of the center of the moon at the beginning or end of the eclipse,

\noindent\hangindent=4.5em\hangafter=1\makebox[4.5em][r]{\(x, y\) \dots\ }the coordinates of that point of the projection of the earth's circumference where the contact takes place,

\noindent\hangindent=4.5em\hangafter=1\makebox[4.5em][r]{\(a\), \(b\) \dots\ }the semi-axes of the projection of the earth spheroid,

\noindent then one has

\noindent\hspace*{2em}1)\hfill\(\frac{xx}{aa}+\frac{yy}{bb}=1\)\hfill\hbox{}

\noindent\hspace*{2em}2)\hfill\((\xi-x)^2+(\eta-y)^2=\delta\delta\)\hfill\hbox{}

\noindent\hspace*{2em}3)\hfill\((\xi-x)\,dx+(\eta-y)\,dy=0.\)\hfill\hbox{}
\clearpage\SourceLeaf{377}\HistoricalHead{372}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. CORRESPONDENCE.}
\noindent This third equation follows from the condition of contact, by virtue of which, among all points of the circumference of the earth ellipse, the one whose coordinates are \(x, y\) must give the smallest \(\delta\) with respect to the point to be regarded as determined whose coordinates are \(\xi, \eta\); 3) is therefore found from the differentiation of 2), only \(x\) a[nd] \(y\) being regarded as variable. --- The differentiation of 1) gives
\begin{flalign*}
&\text{4)} && \frac{x\,dx}{aa}+\frac{y\,dy}{bb}=0, &&
\end{flalign*}
\noindent and from the combination of 3) a[nd] 4)
\begin{flalign*}
&\text{5)} && aay\,(\xi-x)=bbx(\eta-y). &&
\end{flalign*}
\noindent In order to satisfy 2), put
\begin{flalign*}
&\text{6)} && \xi-x=\delta\cos\psi &&\\
&\text{7)} && \eta-y=\delta\sin\psi, &&
\end{flalign*}
\noindent then 5) becomes:
\begin{flalign*}
&\text{8)} && \frac{aay}{bbx}=\mathrm{tg}\,\psi &&
\end{flalign*}
\noindent and consequently, if one determines \(x\) a[nd] \(y\) from 1) a[nd] 8), from 6) a[nd] 7):
\begin{flalign*}
&\text{9)} && \xi=\left\{\frac{aa}{\sqrt{(aa\cos\psi^2+bb\sin\psi^2)}}+\delta\right\}\cos\psi &&\\
&\text{10)} && \eta=\left\{\frac{bb}{\sqrt{(aa\cos\psi^2+bb\sin\psi^2)}}+\delta\right\}\sin\psi. &&
\end{flalign*}
Now since \(\xi\) a[nd] \(\eta\) are functions of the time \(t\), one has two equations between \(t\) and \(\psi\), from which both quantities must be determined. The indirect method will be the most convenient for this. In order first to obtain approximate values, one may therefore take \(b=a\) and regard the path of the moon as described rectilinearly and proportionally to the time. \(\xi\) a[nd] \(\eta\) therefore have the form

\noindent\(\left.\begin{array}{@{}l@{}}\xi\;=A+Bt\\ \eta=C+Dt\end{array}\right\}\)\ \parbox[c]{0.76\linewidth}{where for convenience one may also put \(A=0\),\\ if one counts the time from the moment of \Conjunction{} in AR,}

\noindent hence \(D\xi-B\eta=DA-BC\) or
\[
D(a+\delta)\cos\psi-B(a+\delta)\sin\psi=DA-BC,
\]
\noindent from which \(\psi\) follows easily, and with it also \(t\). After the approximate values have been found, one may, at least within the small interval between
\clearpage\SourceLeaf{378}\HistoricalHead{373}{R}{LUNAR ECLIPSES.}
\noindent these approximate instants a[nd] the true ones, regard \(\xi\) a[nd] \(\eta\) as determined linearly by \(t\), or as contained in the form \(\xi=A'+B't\), \(\eta=C'+D't\). Here one now does better to count \(t\) from the time of the approximate instants of the beginning a[nd] end (it being understood that \textls[120]{for each} a separate computation must be carried out), so that \(A'\) a[nd] \(C'\) are equal to the first approximate values of \(\xi\) a[nd] \(\eta\), and \(B'\), \(D'\) are easily found with the utmost precision by interpolation or in some other way.

If one then substitutes for \(\xi\) a[nd] \(\eta\) their values from 9) a[nd] 10) in the equation \(D'\xi-B'\eta=D'A'-B'C'\), one obtains an equation in which only \(\psi\) is unknown, and which therefore can be found from it by easy computation. From \(\psi\) there then follow easily polar altitude, hour angle, \(\xi\) and \(t\), and from \(t\) a[nd] hour angle the longitude of the place\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Clearly \(\psi\) denotes the direction of the straight line from the p[oi]nt of contact to the c[ente]r of the \MoonSign; and the direction of the straight line from the c[ente]r of the earth to the point of contact has \(\frac{y}{x}\) for its tangent, but that angle \(\frac{aay}{bbx}\).}\endgroup. . . .

\begin{center}\rule{1.6in}{0.4pt}\end{center}
\clearpage\endgroup

\GaussFitTablestrue
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{379}\HistoricalHead{374}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\vspace*{8\baselineskip}
\begin{center}
{[}7.{]}\\[2pt]
{\large {[}DETERMINATION OF LONGITUDE FROM OCCULTATIONS OF STARS.{]}}\\[6pt]
\rule{.32\textwidth}{.4pt}\\[-2pt]
{\small {[}From Handbook Be ({\scriptsize 19}), page {\scriptsize 71}.{]}}\\[-6pt]
\rule{.32\textwidth}{.4pt}
\end{center}

\begin{center}
Occultation of Aldebaran 1812 Oct. 22.\\[4pt]
From the Connaissance des tems.
\end{center}

\begin{center}\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{r@{\,}r@{\;}r|l@{\,}r@{\;}r|l@{\,}r@{\;}r|l@{\,}r@{\;}r|l@{\,}r@{\;}r|c|c}
\multicolumn{3}{c|}{T[rue] T.} & \multicolumn{3}{c|}{Sid[ereal]. T.} & \multicolumn{3}{c|}{Hour A.} & \multicolumn{3}{c|}{Longitude of the\,\MoonSign} & \multicolumn{3}{c|}{Latitude of the \MoonSign} & Eq.\,H.\,Par[allax] & Semid[iameter]\\
\(10^{\mathrm{h}}\) & \(40^{\mathrm{m}}\) & \(0^{\mathrm{s}}\) & \(0^{\mathrm{h}}\) & \(29^{\mathrm{m}}\) & \(15\overset{\mathrm{s}}{,}1\) & \(20^{\mathrm{h}}\) & \(4^{\mathrm{m}}\) & \(3\overset{\mathrm{s}}{,}3\) & \(65^0\) & \(47'\) & \(27\overset{\prime\prime}{,}9\) & \(-\,5^0\) & \(0'\) & \(17\overset{\prime\prime}{,}3\) & \(3622\overset{\prime\prime}{,}56\) & \\
12 & 40 & 0 & 2 & 29 & 34,1 & 22 & 4 & 22,3 & 67 & 1 & 23,3 & \(-\,4\) & 59 & 12,5 & 3618,72 & \(993\overset{\prime\prime}{,}7\)\\
14 & 40 & 0 & 4 & 29 & 53,1 & 24 & 4 & 41,3 & 68 & 15 & 8,3 & \(-\,4\) & 57 & 59,6 & 3614,89 & \\
\end{tabular}
\end{center}

\begin{center}
\begin{tabular}{r@{\ }l@{\qquad}l@{\ \ }l@{\qquad}l@{\ \ }l}
Aldebaran :\ \ AR & \(=66^0\,17'\,56\overset{\prime\prime}{,}7\) & Longitude & \(67^0\,10'\,28\overset{\prime\prime}{,}2\) & Obl. Ecl. & \(23^0\,27'\,42\overset{\prime\prime}{,}4\)\\
D & \(=16\quad\ 7\ \,20,7\) & Latitude & \(-\,5\ \,28\ \,\SourceUncertain{45,5}{45.5}\) & {[}\(p=\){]} & \(\phantom{0}9\ \,15\quad 5,9\)
\end{tabular}
\end{center}

\noindent\hspace*{3em}For computing the coordinates of the moon

\begin{center}
\begin{tabular}{l@{\qquad\quad}l}
Longitude of the moon \(\lambda\) & Longitude of the star \(l\)\\[2pt]
Latitude of the moon \(\beta\) & Latitude of the star \(b\)\\[2pt]
 & Position angle \(p\)
\end{tabular}
\end{center}

\noindent\makebox[3em][l]{[1]}\hfill\(\displaystyle\frac{\mathrm{tang}\,\beta}{\cos(\lambda-l)}=\mathrm{tang}\,\beta^*\qquad\beta^*=\beta+\frac{\sin2\beta\,.\,(\lambda-l)^2}{4\times206265}\)\hfill\null

\noindent\makebox[3em][l]{[2]}\hfill\(\displaystyle\frac{\mathrm{tang}(\lambda-l)\cos\beta^*}{\sin(\beta^*-b)}=\mathrm{tang}\,u\qquad\mathrm{tang}\,u=\frac{\lambda-l}{\beta^*-b}\cos\beta^*\sqrt[3]{\sec(\lambda-l)^2.\sec(\beta^*-b)}\)\hfill\null

\noindent\makebox[3em][l]{[3]}\hfill\(\displaystyle\frac{206265\sin(\lambda-l)\,.\cos\beta}{\sin u}\,\frac{\sin(\mathrm{par.\ hor.\ const.})}{\sin(\mathrm{par.\ hor.})}=A=\frac{(\lambda-l)\cos\beta\,.\sin(\mathrm{par.\ c.})}{\sqrt[3]{\sec(\lambda-l)}\,.\sin u\sin(\mathrm{par.})}\)\hfill\null

\noindent\makebox[3em][l]{[4]}\hfill\(\displaystyle\left.\begin{aligned}x&=A\sin(u-p)\\y&=A\cos(u-p)\end{aligned}\right\}\) with respect to the equator.\hfill\null
\clearpage\SourceLeaf{380}\HistoricalHead{375}{R}{OCCULTATIONS OF STARS.}
[In the example one obtains for the two outer places:]
\begin{center}
\begin{tabular}{r@{\qquad\qquad}r@{\qquad\qquad}r}
$\beta^*$ & $-\quad5^0\;\;0'\,22''$ & $-\quad4^0\,58'\;\;3''$\\[2pt]
$u$ & $108\;\;56\;\;30$ & $64\;\;\;30\;\;\mathit{58}$\\[2pt]
[log] $A$ & $3{,}71927\,n$ & $3{,}6321\mathit{0}$\\[2pt]
$x$ & $-\,5164\overset{\prime\prime}{,}5$ & $+\,3522\overset{\prime\prime}{,}6$\\[2pt]
$y$ & $+\;\;\;881{,}9$ & $+\,244\mathit{2}{,}\mathit{4}$
\end{tabular}
\end{center}
[Let, for the]
\begin{center}
\begin{tabular}{c@{\qquad\qquad}c@{\qquad\qquad\qquad}c}
H[our] A[ngle] & \multicolumn{2}{c}{[the] coord[inates of the moon]}\\[2pt]
$T$ & $x$ & $y$\\[2pt]
$T+t$ & $x'$ & $y'$
\end{tabular}
\end{center}
\noindent\hspace*{2\parindent}$\theta$ time of conjunction, where absc[issa] $=0$, ord[inate] $=\eta$

\noindent\hspace*{2\parindent}$\zeta$ inclination of the orbit, $n$ motion in $1^{\mathrm{s}}$ sid[ereal] t[ime].

\noindent[5]\hfill$\frac{y'-y}{x'-x}=\operatorname{tang}\zeta\qquad\frac{x'-x}{t\cos\zeta}=\frac{y'-y}{t\sin\zeta}=n$\hfill\mbox{}

\noindent[6]\hfill$y-x\operatorname{tang}\zeta=\eta$\hfill\mbox{}

\noindent[7]\hfill$\theta=T-\frac{xt}{x'-x}$\hfill\mbox{}

\noindent[8]\hfill Time of conjunction in longitude $=\theta-\frac{\eta\sin p}{n\cos(\zeta-p)}$.\hfill\mbox{}

[The computation gives]
\begin{center}
$\zeta=10^0\,11'\,\mathit{0}''\qquad\log n=9{,}7862\mathit{7}\qquad\eta=+\,18\mathit{09}{,}\mathit{6}$\\[2pt]
[$\theta=$] \Conjunction{} in AR $22^{\mathrm{h}}\,27^{\mathrm{m}}\,6\overset{\mathrm{s}}{,}\mathit{7}$\qquad \Conjunction{} in Long. $22^{\mathrm{h}}\,19^{\mathrm{m}}\,10\overset{\mathrm{s}}{,}\mathit{7}$
\end{center}
\noindent Coordinates of a point of the earth where the hour angle of the star is $h$, the corrected polar altitude [$\varphi$], the corrected horizontal parallax $P$
\[
\text{I.}\qquad\left\{\begin{array}{l@{\qquad\qquad}l}
a=P\cos\varphi\sin h & =P\sin z\sin M\\
b=P\sin\varphi\cos\delta-P\cos\varphi\sin\delta\cos h & =P\sin z\cos M
\end{array}\right.
\]
\[
\text{II.}\qquad\left\{\begin{array}{r@{\;}l}
\text{Let}\;\;b-\eta & =q\sin\mu\\
a\qquad & =q\cos\mu
\end{array}\right.\qquad\text{Semidiameter [of the] }\Moon=\rho.
\]
At the contact, the direction of the line from the proj[ected] place of the p[oin]t of the earth to the project[ed] place of the moon's cent[er] $=\zeta+90^0+\nu$; time $=\theta+\vartheta$, hence

\noindent[9]\hfill$\begin{array}{r@{}l}
n\vartheta\cos\zeta-q\cos\mu & {}=-\rho\sin(\nu+\zeta)\\
n\vartheta\sin\zeta-q\sin\mu & {}=\phantom{-}\;\rho\cos(\nu+\zeta).\ \ .
\end{array}$\hfill\mbox{}
\clearpage\SourceLeaf{381}\HistoricalHead{376}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\noindent Hence
\[
\begin{array}{@{}l@{\qquad}c@{}}
\text{III.} & \cos\nu=\dfrac{q\sin(\zeta-\mu)}{\rho}\\[2ex]
\text{IV.} & \vartheta=\dfrac{q}{\cos\nu}\cdot\dfrac{\cos(\zeta-\mu+\nu)}{n}=\dfrac{q}{n}\cos(\zeta-\mu)-\dfrac{\rho}{n}\sin\nu.
\end{array}
\]
\noindent Since two values for \(\nu\) follow from II., in general the one for which \(\sin\nu\) is positive holds for an immersion, the other for an emersion.

The meaning of \(\mu\), \(\nu\), \(\zeta\) is most easily surveyed as follows:

In the projection there are three points
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[1.] Place of the moon's center at the time \(\theta\),
\item[2.] Place of the moon's center at the time \(\theta+\vartheta\),
\item[3.] Place of the place of observation or of the point on the moon's limb where the contact takes place,
\end{list}
\noindent\hspace*{1.5em}

Further, \(90^0-M\) is the direction of the line from the projection of the cent[er] of the earth to point 3.

The directions of great circles through the star are thus represented as follows

\noindent\hspace*{3em}%

One may therefore without hesitation set the directions of great circles through the cent[er] of the appar[ent] place of the moon

\noindent\hspace*{3em}\(\left.%
\right\}\)\ as above\\
\hspace*{3em}\(\zeta-90^0+\nu\) . . toward the star [point 3],\\
always counted from east toward north.
\clearpage\SourceLeaf{382}\HistoricalHead{377}{R}{OCCULTATIONS OF STARS.}\HistoricalFoot{XI1.}{48}
The star thus appears from the south[ern] limb of the moon
\begin{center}%
\begin{center}[in the mean\qquad\(30^{\mathrm{m}}\,23\overset{\mathrm{s}}{,}1\)].\end{center}

\begin{center}\small REMARKS.\end{center}
{\small
\textsc{Gauss} takes three places from the lunar ephemeris, from whose data he derives the motion of the moon relative to the star. In the preceding note, however, he uses only the two outer places; presumably the third was meant to serve to take into account the second differences of the lunar motion, if necessary. Imagine a sphere placed about the center of the earth, and project the process onto the tangent plane placed at the place of the star; the radius of the sphere, i.e. the unit of length, \textsc{Gauss} takes equal to the distance of the moon from the center of the earth at the middle place, and he counts the time by the hour angle of the star.

\textsc{Gauss} computes the arc between the star and the center of the moon from the triangle "pole of the ecliptic — moon — star" by introducing the auxiliary quantities

\hspace*{2em}\(\beta^*\) . . . latitude of the foot of the perpendicular dropped from the moon's place onto the circle of latitude of the star,

\hspace*{2em}\(u\)\enspace . . . angle at the star,

\noindent whereby one obtains equations [{\footnotesize 1}] and [{\footnotesize 2}], and also, for the sine of this arc,
\[
\sin\alpha=\frac{\sin(\lambda-l)\cos\beta}{\sin u}
\]
\noindent The projection \(A\) of the distance \(\Delta\) of the moon from the center of the earth onto the tangent plane is \(=\Delta\sin\alpha\), hence, in the chosen unit of length and converted into seconds,
\[
A=206\,265\,\frac{\sin\pi_0}{\sin\pi}\sin\alpha
\]
\par}
\clearpage\SourceLeaf{383}\HistoricalHead{378}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. PUBLICATION.}
\noindent corresponding to equation [3], if \(\pi\) is the parallax of the moon corresponding to the instant of time and \(\pi_0\) its parallax for the mean place. If one now lays a rectangular coordinate system in the tangent plane through the place of the star, the \(y\)-axis toward the north pole of the equator, the \(x\)-axis toward the east, then the polar coordinates of the center of the moon in this plane are \(A\) and \(u-p\), where \(p\) denotes the "position angle", i.e. the angle at the star in the triangle "pole of the ecliptic — pole of the equator — star"; from this follow its rectangular coordinates, as in equation [4].

The expressions [5] to [6] for the inclination \(\zeta\) of the moon's orbit and the ordinates \(\eta\) at the time of conjunction in AR are easily obtained. In general the distance traversed by the moon in the time \(t_2-t_1\) is \(n(t_2-t_1)\), and its components
\[
\begin{aligned}
x_2-x_1&=n\,(\SourceUncertain{l}{t}_2-t_1)\cos\zeta\\
y_2-y_1&=n\,(t_2-t_1)\sin\zeta.
\end{aligned}
\]
\noindent For \(x_2=0\), \(x_1=x\), \(y_2=\eta\), \(y_1=y\) one obtains the value [7] of
\[
\theta=T-\frac{x}{n\cos\zeta}=T-\frac{y-\eta}{n\sin\zeta}=T-\frac{x}{x'-x}\,t.
\]
\noindent If one counts the time from the conjunction, then one has in general for the coordinates \(X\), \(Y\) of the moon at the time \(\tau\):
\[
\begin{aligned}
X&=n\,(\tau-\theta)\cos\zeta\\
Y-\eta&=n\,(\tau-\theta)\sin\zeta.
\end{aligned}
\]
The abscissa of the center of the moon at which the conjunction in longitude takes place is equal to
\[
-\frac{\eta\cos\zeta\sin p}{\cos(\zeta-p)},
\]
\noindent and from this follows the expression [8] in the note.

The "corrected" horizontal parallax of the moon, i.e. the radius of the place of observation, expressed in the chosen unit of length and in seconds, is
\[
P=\frac{206\,265\sin\pi_0}{R},
\]
\noindent if \(R\) is the radius of the place of observation. Thus there follow for the rectangular coordinates \(a\) and \(b\) of the projection of the place of observation the expressions I.

If one denotes by \(\zeta+\nu\) the position angle for the immersion and emersion, counted from the south point of the moon toward the east, then the coordinates for the corresponding instant \((\theta+\vartheta)\) are on the one hand
\[
\begin{aligned}
X&=a-\rho\sin(\zeta+\nu)\\
Y&=b+\rho\cos(\zeta+\nu)
\end{aligned}
\]
\noindent and on the other hand
\[
\begin{aligned}
X&=n\vartheta\cos\zeta\\
Y-\eta&=n\vartheta\sin\zeta,
\end{aligned}
\]
\noindent from which equations [9] follow immediately.

From the observed time, i.e. the hour angle \(h\) of the immersion or emersion, the quantities \(\zeta+\nu\) and \(\vartheta\) are found by equations I. to IV. \(\theta+\vartheta\) is the time of contact for the prime meridian (in the example Paris), and \(\theta+\vartheta-h\) accordingly the difference of longitude.

Of the numerical example in the manuscript only the most important numbers have been printed, and a computational error in the last decimals has been corrected; the altered digits are set in italics. The example seems to be a fictitious one, since this occultation of Aldebaran apparently was not observed in Göttingen. The original of the computation gives for immersion and emersion exactly the same result for the longitude, namely \(30^{\mathrm{m}}\,23\overset{\mathrm{s}}{,}0\), which should confirm the conjecture just expressed. According to the latest determinations the difference of longitude is \(30^{\mathrm{m}}\,35\overset{\mathrm{s}}{,}4\).

\begin{flushright}\textsc{Brendel}.\end{flushright}

\begin{center}\rule{4cm}{0.4pt}\end{center}
\clearpage\endgroup
\GaussFitTablesfalse
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{384}\HistoricalHead{379}{R}{TABLES FOR ABERRATION, PRECESSION, NUTATION.}\HistoricalFoot{}{48*}
\vspace*{6\baselineskip}
\begin{center}
[8.]\\[2pt]
{\large TABLES FOR COMPUTING THE ABERRATION, PRECESSION,\\
LUNAR AND SOLAR NUTATION, ARRANGED FOR SIDEREAL TIME.}
\end{center}

\noindent\rule{\textwidth}{0.4pt}\\
\noindent{\small\centering\textit{Hülfstafeln zu Zeit- und Breitbestimmungen}, edited by H. C. \textsc{Schumacher}, Kopenhagen 1820.\par}
\noindent\rule{\textwidth}{0.4pt}

\{The . . . . . following tables for computing the aberration, precession, lunar and solar nutation are by \textsc{Gauss}, to whose kind communication I owe them. They presuppose no ephemeris, and their actual purpose is to reduce \textls[120]{groups of observations}, i.e. several meridian observations made in one year, together, where one requires only the mean result, without the individual ones separately. For individual observations their advantage over the tables known hitherto will not be decisive.

The arguments of the tables are found in the following way. Let

\noindent\begin{tabular}{@{\hspace{3em}}l@{\ \ }p{0.78\textwidth}@{}}
\(f\) . . . & be the date,\\
\(g\) . . . & the sidereal time in decimals of the day,\\
\(h\) . . . & the longitude of the place west of Göttingen, the whole circumference being taken as unit;
\end{tabular}

\noindent finally,
\[
\left.\begin{array}{@{}l@{\ \ }l@{}}
i=0 & \text{from the beginning of the year up to}\\
 & \text{the day on which AR}\;\odot=g\\
i=1 & \text{from then to the end of the year}
\end{array}\right\}\ \text{if }g<18^{\mathrm{h}}\,40^{\mathrm{m}}
\]
\[
\begin{array}{@{}l@{\ \ }l@{}}
 & \text{and correspondingly}\\
\multicolumn{2}{@{}l@{}}{i=-1\ \text{ or }\ 0\ \text{ if }g>18^{\mathrm{h}}\,40^{\mathrm{m}}}
\end{array}
\]
\noindent and
\begin{center}
\begin{tabular}{r|l}
1817 & \(k=+\,0{,}75847\)\\[2pt]
1818 & \(\phantom{k=+\,}0{,}51621\)\\[2pt]
1819 & \(\phantom{k=+\,}0{,}27395\)\\[2pt]
1820 & \(\phantom{k=+\,}0{,}03168\) (\(+\,1{,}03168\) after February)\\[2pt]
1821 & \(\phantom{k=+\,}0{,}78942\)
\end{tabular}
\end{center}
\clearpage\SourceLeaf{385}\HistoricalHead{380}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. PUBLICATION.}
\noindent then the argument for Table I is
\[
=f+g+h+i+k.
\]
Let further \(f'\) be the date counted from the beginning of the year (i.e. the 1\textsuperscript{st} of January as 1 in common years, as 0 in leap years) and
\begin{center}
\begin{tabular}{r|l}
1817 & \(k'=2189{,}25024\)\\
1818 & \(\phantom{k'={}}2555{,}25024\)\\
1819 & \(\phantom{k'={}}2921{,}25024\)\\
1820 & \(\phantom{k'={}}3288{,}25024\)\\
1821 & \(\phantom{k'={}}3654{,}25024\)\\
1822 & \(\phantom{k'={}}4020{,}25024\)\\
1823 & \(\phantom{k'={}}4386{,}25024\)
\end{tabular}

\&c.
\end{center}
\noindent then the argument for Table II is
\[
=f'+g+h+i+k'.
\]
With these arguments one takes \(A\), \(B\), \(C\), \(D\), \(E\), \(F\) from the tables.

Now let
\[
\begin{aligned}
\alpha &= \text{right ascension}\\
\varepsilon &= \text{obliquity of the ecliptic}\\
a &= \tfrac{\cos\alpha}{\cos\delta}\\
b &= \tfrac{\sin\alpha}{\cos\delta}\\
c &= 46\overset{\prime\prime}{,}0175+20\overset{\prime\prime}{,}044\,.\,\sin\alpha\operatorname{tang}\delta\\
d &= \operatorname{tang}\delta\,.\,\cos\alpha\\
a' &= \cos\delta\,.\,\operatorname{tang}\varepsilon-\sin\delta\,.\,\sin\alpha\\
b' &= \sin\delta\cos\alpha\\
c' &= 20\overset{\prime\prime}{,}044\,.\,\cos\alpha\\
d' &= -\sin\alpha.
\end{aligned}
\]
Then
\begin{center}
Total of the aberration, precession, lunar and solar nunation
\end{center}
\[
\begin{aligned}
\text{for }\mathrm{AR} &= aA+bB+c(C+E)+d(D+F)\\
\text{for }\quad\delta\quad &= a'A+b'B+c'(C+E)+d'(D+F).
\end{aligned}
\]
\noindent The second table is not yet complete, but it is of a far greater ex-
\clearpage\SourceLeaf{386}\HistoricalHead{381}{R}{TABLES FOR ABERRATION, PRECESSION, NUTATION.}
\noindent tent than the use for this year requires. It is to appear complete in the next annual volume[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{A further annual volume of the Hülfstafeln did not appear; cf. the remarks on page 362.]}\endgroup].

The first two parts give the aberration, with \textsc{Lindenau}'s constant taken as the basis (\(20\overset{\prime\prime}{,}61\)). Whoever prefers \textsc{Delambre}\SourceUncertain{'}{˙}s constant need only subtract 0,00755 from the logarithms of these parts.

The coefficients \(c\), \(c'\) are the annual precession; thus everyone may choose at his discretion the constants occurring in them. Southern declinations are regarded as negative in the use of this table.\}

[There follow the tables, which comprise 8 printed pages.]

\bigskip
\begin{center}REMARKS.\end{center}
\begingroup\small
In his copy of \textsc{Schumacher}'s Hülfstafeln, in which the above tables are published, \textsc{Gauss} entered by hand a longer »Note for the use of my special tables«, which indicates that he used these tables for the reduction of his observations. The »\textit{Allgemeinen Tafeln für Aberration und Nutation}« which appeared earlier (1808) in the Monatliche Correspondenz are already printed in Werke VI, S. 123 f.

\hfill\textsc{Brendel}.
\endgroup

\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{387}\HistoricalHead{382}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\vspace*{8\baselineskip}
\begin{center}
[9.]\\[2pt]
{\large [ON THE PRECESSION OF THE EQUINOXES.]}
\end{center}
\noindent\rule{\textwidth}{.4pt}
\begin{center}\small
[Handwritten entry in \textsc{Gauss}'s copy of \textsc{Bessel}'s prize essay\\
»\textit{Untersuchung der Grösse und des Einflusses des Vorrückens der Nachtgleichen}«, Berlin 1815.]
\end{center}
\noindent\rule{\textwidth}{.4pt}
\begin{center}[I.]\end{center}
The most convenient way to transfer right ascension and declination from one epoch to another seems to be the following:
\[
\text{[A]}\qquad\begin{alignedat}{2}
\sin\tfrac{1}{2}q\sin\tfrac{1}{2}(\lambda'+\lambda+r-p)&=\cos\tfrac{1}{2}(\Psi'-\Psi)\sin\tfrac{1}{2}(V'-V)&&=\sin x\sin y\\
\sin\tfrac{1}{2}q\cos\tfrac{1}{2}(\lambda'+\lambda+r-p)&=\sin\tfrac{1}{2}(\Psi'-\Psi)\sin\tfrac{1}{2}(V'+V)&&=\sin x\cos y\\
\cos\tfrac{1}{2}q\sin\tfrac{1}{2}(\lambda'-\lambda+r+p)&=\sin\tfrac{1}{2}(\Psi'-\Psi)\cos\tfrac{1}{2}(V'+V)&&=\cos x\sin z\\
\cos\tfrac{1}{2}q\cos\tfrac{1}{2}(\lambda'-\lambda+r+p)&=\cos\tfrac{1}{2}(\Psi'-\Psi)\cos\tfrac{1}{2}(V'-V)&&=\cos x\cos z.
\end{alignedat}
\]
\noindent After \(p\), \(q\), \(r\) have been determined from this, one has
\begin{center}
\begin{tabular}{@{}c@{\quad}l@{\qquad}c@{}}
 & & As a check:\\[2pt]
 & 1)\qquad\(\frac{\mathrm{tg}\,\delta}{\cos(\alpha+p)}=\mathrm{tg}\,u\) & 4)\quad\(\sin(\alpha+p)\cos\delta=\sin(\alpha'-r)\cos\delta'\)\\[6pt]
[B] & 2)\quad\(\frac{\cos u}{\cos(u+q)}\,\mathrm{tg}\,(\alpha+p)=\mathrm{tg}\,(\alpha'-r)\) & or\\[6pt]
 & 3)\quad\(\cos(\alpha'-r)\,\mathrm{tg}\,(u+q)=\mathrm{tg}\,\delta'\) & \(\frac{\cos u}{\cos(u+q)}=\frac{\cos(\alpha+p)}{\cos(\alpha'-r)}\,\frac{\cos\delta}{\cos\delta'}\)
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}l@{\qquad}c@{\quad}r@{\;}l@{}}
 & & \multicolumn{2}{c}{According to \textsc{Bessel}'s numbers}\\[4pt]
\(p=\lambda+z-y\) & & \(y\)&\(=0\overset{\prime\prime}{,}101251\,(t+t')\)\\
\(q=2x\) & [C] & \(z\)&\(=\{23\overset{\prime\prime}{,}08759-0\overset{\prime\prime}{,}00005585844\,(t+t')\}(t'-t)\)\\
\(r=-\lambda'+z+y\) & & \(q\)&\(=\{20\overset{\prime\prime}{,}05039-0\overset{\prime\prime}{,}0000485102\,(t+t')\}(t'-t)\)\\
 & & \(\lambda\)&\(=0\overset{\prime\prime}{,}17926\,(t'-t)-0\overset{\prime\prime}{,}0002660394\,(t'-t)^2.\)
\end{tabular}
\end{center}
\clearpage\SourceLeaf{388}\HistoricalHead{383}{R}{PRECESSION.}
\begin{center}\rule{.62\textwidth}{.4pt}\\[2pt]{\small [Entries in Handbook Bf (21), pages 15 and 24.]}\\[-4pt]\rule{.62\textwidth}{.4pt}\end{center}

\begin{center}{\large [II.]}\end{center}

\begin{center}\textbf{Precession.}\end{center}

\begin{center}{\large [Method for determining the constants of precession.]}\end{center}

Let \(\alpha\) be right ascension, \(\delta\) declination and
\[
\begin{aligned}
\frac{d\alpha}{dt}&=m+n\,\mathrm{tang}\,\delta\sin\alpha\\
\frac{d\delta}{dt}&=n\cos\alpha.
\end{aligned}
\]
\noindent The integral of these equations becomes, if for brevity \(m=\theta\cos\varepsilon\), \(n=\theta\sin\varepsilon\) [are put and these quantities are regarded as constant],
\[
\begin{aligned}
\sin\delta&=\cos A\sin\varepsilon\sin(B+\theta t)+\sin A\cos\varepsilon\\
\cos\delta\sin\alpha&=\cos A\cos\varepsilon\sin(B+\theta t)-\sin A\sin\varepsilon\\
\cos\delta\cos\alpha&=\cos A\cos(B+\theta t).
\end{aligned}
\]

The values of the four constants \(A\), \(B\), \(\varepsilon\), \(\theta\) can be determined from two places. For one has
\[
\cos\tfrac{1}{2}(\delta'+\delta)\,.\,\sin\tfrac{1}{2}(\delta'-\delta)=\cos A\,.\,\cos(B+\tfrac{1}{2}\theta(t+t'))\,.\,\sin\tfrac{1}{2}\theta(t'-t)\,.\,\sin\varepsilon
\]
\begin{multline*}
\left.\begin{aligned}
&\cos\tfrac{1}{2}(\delta'+\delta)\,.\,\cos\tfrac{1}{2}(\delta'-\delta)\,.\,\cos\tfrac{1}{2}(\alpha'+\alpha)\,.\,\sin\tfrac{1}{2}(\alpha'-\alpha)\\
-&\sin\tfrac{1}{2}(\delta'+\delta)\,.\,\sin\tfrac{1}{2}(\delta'-\delta)\,.\,\sin\tfrac{1}{2}(\alpha'+\alpha)\,.\,\cos\tfrac{1}{2}(\alpha'-\alpha)
\end{aligned}\right\}=\\
\cos A\,.\,\cos(B+\tfrac{1}{2}\theta(t+t'))\,.\,\sin\tfrac{1}{2}\theta(t'-t)\,.\,\cos\varepsilon
\end{multline*}
\begin{multline*}
\left.\begin{aligned}
&\cos\tfrac{1}{2}(\delta'+\delta)\,.\,\cos\tfrac{1}{2}(\delta'-\delta)\,.\,\sin\tfrac{1}{2}(\alpha'+\alpha)\,.\,\sin\tfrac{1}{2}(\alpha'-\alpha)\\
+&\sin\tfrac{1}{2}(\delta'+\delta)\,.\,\sin\tfrac{1}{2}(\delta'-\delta)\,.\,\cos\tfrac{1}{2}(\alpha'+\alpha)\,.\,\cos\tfrac{1}{2}(\alpha'-\alpha)
\end{aligned}\right\}=\\
\cos A\,.\,\sin(B+\tfrac{1}{2}\theta(t+t'))\,.\,\sin\tfrac{1}{2}\theta(t'-t)
\end{multline*}
\begin{multline*}
\left.\begin{aligned}
&\cos\tfrac{1}{2}(\delta'+\delta)\,.\,\cos\tfrac{1}{2}(\delta'-\delta)\,.\,\cos\tfrac{1}{2}(\alpha'+\alpha)\,.\,\cos\tfrac{1}{2}(\alpha'-\alpha)\\
+&\sin\tfrac{1}{2}(\delta'+\delta)\,.\,\sin\tfrac{1}{2}(\delta'-\delta)\,.\,\sin\tfrac{1}{2}(\alpha'+\alpha)\,.\,\sin\tfrac{1}{2}(\alpha'-\alpha)
\end{aligned}\right\}=\\
\cos A\,.\,\cos(B+\tfrac{1}{2}\theta(t+t'))\,.\,\cos\tfrac{1}{2}\theta(t'-t).
\end{multline*}
\noindent One therefore puts
\[
\begin{aligned}
\mathrm{cotg}\,\tfrac{1}{2}(\delta'-\delta)\,.\,\cos\tfrac{1}{2}(\alpha'+\alpha)&=M\cos\psi\\
\mathrm{tang}\,\tfrac{1}{2}(\delta'+\delta)\,.\,\sin\tfrac{1}{2}(\alpha'+\alpha)&=M\sin\psi,
\end{aligned}
\]
\noindent then
\[
\begin{aligned}
\mathrm{cotg}\,\varepsilon&=M\sin(\tfrac{1}{2}(\alpha'-\alpha)-\psi)\\
\mathrm{tang}\,(\tfrac{1}{2}\theta(t'-t))&=\tfrac{\mathrm{tang}\,(\frac{1}{2}(\alpha'-\alpha)-\psi)}{\cos\varepsilon}
\end{aligned}
\]
\clearpage\SourceLeaf{389}\HistoricalHead{384}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\noindent and next [one puts]
\[
\frac{\mathrm{tang}\,\delta}{\sin\alpha}=\mathrm{tang}\,\omega,
\]
\noindent [then]
\[
\frac{\cos(\omega-\varepsilon)}{\cos\omega}\,\mathrm{tang}\,\alpha=\mathrm{tang}\,(B+\theta t)
\]
\[
\mathrm{tang}\,(\omega-\varepsilon).\sin(B+\theta t)=\mathrm{tang}\,A.
\]
\noindent For the pole star we put for \(1750\colon\ \delta=87^0\,58'\,\phantom{0}2\overset{\prime\prime}{,}40\qquad\alpha=10^0\,41'\,\phantom{0}0\overset{\prime\prime}{,}10\)\\
\hspace*{\fill}\(1812\colon\ \delta'=88\phantom{^0}\,18\phantom{'}\,18,81\qquad\alpha'=13\phantom{^0}\,46\phantom{'}\,22,50.\)

\noindent From this
\[
\varepsilon=22^0\,22'\,56''\qquad31\,\theta=27'\,14\overset{\prime\prime}{,}0\qquad\theta=52\overset{\prime\prime}{,}71\qquad m=48\overset{\prime\prime}{,}738\qquad n=20\overset{\prime\prime}{,}071
\]
\noindent \(A=67^0\,9'\,28''\qquad B\) for \(1781\ \ldots\ 85^0\,18'\,9''.\)

\begin{center}[III.]\end{center}
\begin{center}[Method for the reduction of the place of stars near the pole.]\end{center}
If one puts \(87^0\,39'\,4\overset{\prime\prime}{,}67+26\overset{\prime\prime}{,}355\ (t-1781)=\Delta\) and
\[
\begin{array}{l@{\qquad}c@{\qquad}l}
(7,6034309)\sin\Delta=\sin\zeta\sin P & & \delta=90^0-2\zeta\\[-1ex]
 & \text{and} & \\[-1ex]
(9,5848893)\cos\Delta=\sin\zeta\cos P & & \alpha=P-Q\\
(9,9652617)\cos\Delta=\cos\zeta\sin Q & &
\end{array}
\]
\noindent then of itself
\[
(9,9999965)\sin\Delta=\cos\zeta\cos Q.
\]
\noindent Thus one finds [for the pole star]
\begin{center}
\begin{tabular}{r@{\qquad\quad}r@{\qquad\qquad\quad}r}
 & \(\alpha\)\hspace*{2.5em} & \(\delta\)\hspace*{2.5em}\\
1690 & \(8^0\,25'\,27\overset{\prime\prime}{,}67\) & \(87^0\,38'\,14\overset{\prime\prime}{,}74\)\\
1790 & \(12\phantom{^0}\,33\phantom{'}\,47,08\) & \(88\phantom{^0}\,11\phantom{'}\,\phantom{0}8,84\)\\
1800 & \(13\phantom{^0}\,\phantom{0}5\phantom{'}\,42,84\) & \(88\phantom{^0}\,14\phantom{'}\,24,54\)\\
1801 & \(13\phantom{^0}\,\phantom{0}9\phantom{'}\,57,91\) & \(88\phantom{^0}\,14\phantom{'}\,48,80\)\\
1804 & \(13\phantom{^0}\,18\phantom{'}\,58,42\) & \(88\phantom{^0}\,15\phantom{'}\,42,69\)\\
1754 & \(10\phantom{^0}\,51\phantom{'}\,20,75\) & \(87\phantom{^0}\,59\phantom{'}\,21,44.\)
\end{tabular}
\end{center}
\begin{center}[IV.]\end{center}
\begin{center}Addition to the method [note I] of computing the precession.\end{center}
One puts
\[
\frac{\mathrm{tang}\,\frac{1}{2}(\alpha'-\alpha).\cos\frac{1}{2}(\delta'+\delta)}{\sin\frac{1}{2}(\delta'-\delta)}=\mathrm{tang}\,p,\quad\frac{\mathrm{tang}\,\frac{1}{2}(\alpha'+\alpha).\sin\frac{1}{2}(\delta'-\delta)}{\cos\frac{1}{2}(\delta'+\delta)}=\mathrm{tang}\,q
\]
\clearpage\SourceLeaf{390}\HistoricalHead{385}{R}{PRECESSION.}\HistoricalFoot{XI1.}{49}
\noindent[and
\[
\begin{array}{r@{\;=\;}l@{\qquad\qquad}r@{\;=\;}l}
2M & 90^0-(A+\varepsilon) & 2u & 90^0+B+\theta t\\
2N & 90^0-(A-\varepsilon) & 2u' & 90^0+B+\theta t'.]
\end{array}
\]

One can then determine \(M\), \(N\), \(u\), \(u'\) from the following equations, where \(\delta+\pi=\delta'+\pi'=90^0\):
\[
\begin{array}{r@{\;=\;}l@{\qquad}r@{\;=\;}l}
\sin M\sin u & \sin\tfrac12\pi\sin\tfrac12(p-q+\alpha) & \sin M\sin u' & \sin\tfrac12\pi'\sin\tfrac12(p+q+\alpha')\\
\sin N\cos u & \sin\tfrac12\pi\cos\tfrac12(p-q+\alpha) & \sin N\cos u' & \sin\tfrac12\pi'\cos\tfrac12(p+q+\alpha')\\
\cos N\cos u & \cos\tfrac12\pi\sin\tfrac12(p-q-\alpha) & \cos N\cos u' & \cos\tfrac12\pi'\sin\tfrac12(p+q-\alpha')\\
\cos M\sin u & \cos\tfrac12\pi\cos\tfrac12(p-q-\alpha) & \cos M\sin u' & \cos\tfrac12\pi'\cos\tfrac12(p+q-\alpha')
\end{array}
\]
\noindent For the pole star we put, with improved data,
\[
\begin{array}{r@{\;=\;}l@{\qquad}r@{\;=\;}l@{\qquad}l}
\alpha & 10^0\,55'\,34\overset{\prime\prime}{,}380 & \delta & 87^0\,59'\,41\overset{\prime\prime}{,}12 & (1755)\\
\alpha' & 13\phantom{^0}\,57\phantom{'}\,\phantom{3}7{,}656 & \delta' & 88\phantom{^0}\,19\phantom{'}\,17{,}21 & (1815),
\end{array}
\]
\noindent[from which one finds]
\[
\begin{array}{r@{\;=\;}l@{\qquad}l@{\;}l@{\qquad}l@{\;}l}
p & 16^0\,34'\,55\overset{\prime\prime}{,}92 & [M=] & \phantom{2}0^0\,13'\,44\overset{\prime\prime}{,}56 & [u\phantom{'}=] & 87^0\,31'\,52\overset{\prime\prime}{,}93\\
q & \phantom{1}1\phantom{^0}\,\phantom{3}7\phantom{'}\,15{,}10 & [N=] & 23\phantom{^0}\,17\phantom{'}\,55{,}78 & [u'=] & 87\phantom{^0}\,57\phantom{'}\,29{,}41
\end{array}
\]
\noindent Motion in 60 years [: \(60\theta=\)] \(25'\,36\overset{\prime\prime}{,}48\).

\begin{center}REMARKS.\end{center}

The preceding notes were presumably occasioned by \textsc{Bessel}'s prize essay (1815); in particular, note I. is entered on the cover leaf of \textsc{Gauss}'s copy of this essay.

\textit{On note} I: The meaning of the notation chosen by \textsc{Gauss} is evident from the adjacent figure, which represents the view from the center of the celestial sphere. Let \(E_0\) be the fundamental plane of the fixed ecliptic at time \(t_0\), \(E\) and \(E'\) the position of the ecliptic and \(A\) and \(A'\) that of the equator at the times \(t\) and \(t'\), and \(S\) the place of a star; then, in \textsc{Bessel}'s notation,

\begin{center}
\GaussFigure{e-046}{
}
\end{center}
\clearpage\SourceLeaf{391}\HistoricalHead{386}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. REMARKS.}
\[
%
\]
In the triangle \(GQG'\) one then obtains the formulas A), and in the right-angled triangles \(SQN\) and \(SQN'\) the formulas B). For brevity \textsc{Gauss} further denotes
\[
\begin{gathered}
\tfrac{1}{2}q\ \text{by}\ x\\
\tfrac{1}{2}(\lambda'+\lambda+r-p)\ \text{by}\ y\\
\tfrac{1}{2}(\lambda'-\lambda+r+p\ \text{by}\ z.
\end{gathered}
\]
The numerical values C) follow from the numbers given by \textsc{Bessel} on page 46 of his prize essay, as was confirmed by recomputation. In applying the formulas one may take account of the precession alone, or of the nutation at the same time as well.

\textit{On note} III: The manner in which \textsc{Gauss} introduces the quantities \(\zeta\), \(P\), \(Q\) is not easy to follow: If one puts \(B+\theta t=2\Delta-90^0\) and writes
\[
\begin{aligned}
\cos\delta\sin\alpha&=-\cos A\cos\varepsilon\cos2\Delta-\sin A\sin\varepsilon=\cos(A+\varepsilon)\sin^2\Delta-\cos(A-\varepsilon)\cos^2\Delta\\
\cos\delta\cos\alpha&=\cos A\sin2\Delta=\left(\frac{\cos(A+\varepsilon)\cos(A-\varepsilon)}{\cos A+\sin\varepsilon}+\cos A+\sin\varepsilon\right)\sin\Delta\cos\Delta,
\end{aligned}
\]
\noindent and if one further puts
\[
\begin{array}{@{}l@{}}
\tfrac{1}{2}\cos(A+\varepsilon)\sin\Delta=\sin\zeta\sin P\\[2pt]
\tfrac{1}{2}(\cos A+\sin\varepsilon)\cos\Delta=\sin\zeta\cos P\\[2pt]
\dfrac{\cos(A-\varepsilon)}{\cos A+\sin\varepsilon}\cos\Delta=\cos\zeta\sin Q\\[8pt]
\sin\Delta=\cos\zeta\cos Q
\end{array}
\]
\noindent then one has:
\[
\begin{aligned}
\cos\delta\sin\alpha&=\sin2\zeta\sin(P-Q)\\
\cos\delta\cos\alpha&=\sin2\zeta\cos(P-Q)
\end{aligned}
\qquad\text{hence}\qquad
\begin{aligned}
\delta&=90^0-2\zeta\\
\alpha&=P-Q.
\end{aligned}
\]
\noindent The numerical computation gives
\[
\begin{aligned}
\sin\zeta\sin P&=(7{,}6034274)\sin\Delta\\
\sin\zeta\cos P&=(9{,}5848857)\cos\Delta\\
\cos\zeta\sin Q&=(9{,}9652653)\cos\Delta\\
\cos\zeta\cos Q&=\sin\Delta,
\end{aligned}
\]
\noindent where the numbers in parentheses are logarithms.

One obtains the somewhat different values of \textsc{Gauss} if one notes that the quantities \(\cos\zeta\sin Q\) and \(\cos\zeta\cos Q\) can be provided with a constant factor. The logarithm of this factor
\clearpage\SourceLeaf{392}\HistoricalHead{387}{R}{PRECESSION.}
\noindent in \textsc{Gauss}'s values is found, by comparison with the above ones, to be 9,9999965; possibly this is the quantity \(\cos\frac{31}{2}\,\theta\), which might have arisen in the reduction of the argument \(\Delta\) from 1781 to 1750. For we have:
\[
2\Delta-90^0=B_{1781}+\theta\,(t-1781)=B_{1750}+31\,\theta+\theta\,(t-1781)=B_{1781}-31\,\theta+\theta\,(t-1750).
\]

\textit{On note} IV: To facilitate a survey of the formulas, the following may also be cited:
\[\adjustbox{max width=\linewidth}{$\displaystyle 
\mathrm{tg}\,(p-q)=\frac{\sin\alpha'\cos\delta\cos\delta'+\sin\alpha\sin\delta\sin\delta'-\sin\alpha}{(\sin\delta'-\sin\delta)\cos\alpha}=\frac{\sin\alpha\cos\delta\cos\delta'+\sin\alpha'\sin\delta\sin\delta'-\sin\alpha'}{(\sin\delta-\sin\delta')\cos\alpha'}
$}\]
\[
\sin\,(N+M)\sin 2u=\cos\delta\cos\alpha\qquad\qquad\qquad\sin\,(N+M)\sin 2u'=\cos\delta'\cos\alpha'
\]
\[
\begin{aligned}
\frac{\cos\,(N+M)}{\sin\,(N-M)}&=\frac{\sin A}{\sin\varepsilon}=\frac{\sin\alpha'\sin\delta\cos\delta'-\sin\alpha\cos\delta\sin\delta'}{\sin\delta'-\sin\delta}\\
\frac{\cos\,(N+M)}{\cos\,(N-M)}&=\frac{\sin A}{\cos\varepsilon}=\frac{\sin\alpha'\sin\delta\cos\delta'-\sin\alpha\cos\delta\sin\delta'}{\cos\delta'\sin\alpha'-\cos\delta\sin\alpha}.
\end{aligned}
\]
\hfill\textsc{Brendel}.

\begin{center}\rule{4.5cm}{0.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{393}\HistoricalHead{388}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. CORRESPONDENCE.}
\vspace*{9\baselineskip}
\begin{center}[10.]\end{center}
\begin{center}{\large [ON THE ORDERS OF MAGNITUDE OF THE FIXED STARS.]}\end{center}
\begin{center}\rule{.72\linewidth}{.4pt}\\[2pt]{\small [\textsc{Wilhelm Olbers}, \textit{Sein Leben und seine Werke}, II\,2, Berlin 1909.}\\[-2pt]\rule{.72\linewidth}{.4pt}\end{center}
\begin{center}\textsc{Gauss} to \textsc{Olbers}, Göttingen, 18 March 1821.\end{center}
\noindent. . . . . . . . . . . .

As regards the orders of magnitude of the fixed stars, I cannot deny that it has always seemed to me \textls[120]{most expedient} to let the normal light of the individual orders decrease in geometric progression. For nature cuts off no orders; only our arbitrary choice does. \textsc{Lalande} has also expressly stated this \textls[120]{principle}, in that he sets the exponent \(=\tfrac{1}{4}\), which, however, is probably somewhat too much, i.e. the denominator is too large, Conn[aissance] des tems XV. p. 383. It also seems natural to me that those who first established orders for the [stars] visible to the naked eye probably did in fact follow such a \textls[120]{principle}, albeit without being clearly aware of it. For the rest, I readily concede to you, and all the more gladly, that the decrease of light from the stars of the 6th to the 7th magnitude is smaller than from the 1st to the 2nd, since in this matter I trust your more practiced eye more than my own, just as my own eye would also judge in the same way if the brighter stars that are counted as of the first magnitude are also included. On the other hand, I would really have taken the \textls[120]{average} ratio of the stars of the 2nd to the 3rd, that of the 3rd to the 4th etc. to be approximately the same as that of the 7th to the 8th, namely in that I take the conception of the stars of the 7th a[nd] 8th magnitude from the designation of the \textit{hist}[\textit{oire}] \textit{cél}[\textit{este}], which in this matter was, as it were, the lawgiver. Certainly it would be quite desirable if, through actual pho-
\clearpage\SourceLeaf{394}\HistoricalHead{389}{R}{ORDERS OF MAGNITUDE OF THE FIXED STARS.}
\noindent tometric measurements, one could gain more clarity about the ratio of light of the stars, a[nd] then I would be of the opinion that it would be most advantageous,
\[
\sqrt[4]{\frac{\text{Light of the stars that indisputably belong to the 2nd class}}{\text{Light of the stars that \textls[120]{are} counted in the 6th class}}}=\omega
\]
\noindent being set, to regard the nearest integer to
\[
2+\frac{\log\dfrac{\text{Normal light of the 2nd class}}{\text{Light of a star}}}{\log\omega}
\]
\noindent as the ordinal number, counting all as of the first class where the value of this formula were \(<1\frac{1}{2}\). Saving better judgment . . . . . . . . . . . . . .

\begin{center}\rule{1.5in}{0.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{395}\HistoricalHead{390}{L}{SPHERICAL AND PRACTICAL ASTRONOMY.\quad POSTHUMOUS PAPERS.}
\vspace*{8\baselineskip}
\begin{center}[11.]\end{center}
\begin{center}\large [ON THE FREQUENCY OF OPTICAL DOUBLE STARS.]\end{center}
\begin{center}\rule{.6\textwidth}{.4pt}\\[2pt]{\small [Handwritten entry in Handbook Be (19), page 260.]}\\[-2pt]\rule{.6\textwidth}{.4pt}\end{center}
\begin{center}Double stars where the distance is not over \(\lambda\) seconds.\end{center}
On a part of the celestial sphere whose area is \(=4\,\pi k\), \(k M\) stars are scattered without rule.

The probability that among them there are
\[
\begin{array}{@{}l@{\qquad\qquad}c@{\qquad\quad}l@{}}
\text{double stars} & \text{is:} & \\[4pt]
\phantom{Dopp}0 & e^{-\omega} & \\[4pt]
\phantom{Dopp}1 & \omega e^{-\omega} & \\[4pt]
\phantom{Dopp}2 & {}^{1}\!/_{2}\,\omega\omega e^{-\omega} & \text{where}\quad \omega=\dfrac{\lambda\lambda MMk}{8.206\,265^{2}} \\[4pt]
\phantom{Dopp}3 & {}^{1}\!/_{6}\,\omega^{3}e^{-\omega} & \\[4pt]
\phantom{Dopp}4 & {}^{1}\!/_{24}\,\omega^{4}e^{-\omega} & \\[4pt]
\multicolumn{2}{@{}l}{\hspace{5em}\text{u. s. w.}} &
\end{array}
\]
\noindent\hspace*{\parindent}Mean number to be expected \(=\omega\).

\vspace{\baselineskip}
\begin{center}REMARKS.\end{center}
{\small If at first one star is present on the given area of the sky, then the probability that a second falls within a circle described about the first with the radius \(\lambda\) is equal to \(\alpha=\frac{\lambda^{2}}{4k}\). To simplify the problem it will further be assumed that stars whose distance is smaller than \(\lambda\) coincide, and that every newly added star that is not a double star occupies an area of content \(\lambda^{2}\pi\). Under this assumption, when a further star is added, the occupied area is taken too small if this star is a double star, but too large if it is not one. This error, however, does not come into consideration if the given area of the sky is not extremely densely occupied with stars, that is, if double stars are not excessively frequent. \textsc{Gauss}'s formulas claim no validity for that case. The probability that among \(i\) stars there is no double-\par}
\clearpage\SourceLeaf{396}\HistoricalHead{391}{R}{FREQUENCY OF DOUBLE STARS.}
\noindent star is therefore
\[
W_0=(1-\alpha)(1-2\,\alpha)(1-3\,\alpha)\dots\Big\{1-(i-1)\,\alpha\Big\}.
\]
\noindent The probability, on the other hand, that all the stars coincide, that is, that an \(i\)-fold star is present, which is counted as equivalent to \(i-1\) double stars, would be
\[
W_{i-1}=\alpha^{i-1},
\]
\noindent which formula, however, does not hold good for the reason given.

To derive the general expression, one may imagine the stars added one at a time in succession; then the probability that

\noindent\hspace*{6em}a) a third star becomes a double star,\par
\noindent\hspace*{10em}1) and the first two coincide . . . . . . . \(\alpha^2\)\par
\noindent\hspace*{10em}2) and the first two do not coincide . . . \((1-\alpha)\,2\,\alpha\)\par
\noindent\hspace*{6em}b) the third star is not a double star,\par
\noindent\hspace*{10em}1) and the first two coincide . . . . . . . \(\alpha\,(1-\alpha)\)\par
\noindent\hspace*{10em}2) and the first two do not coincide . . . \((1-\alpha)(1-2\,\alpha)\).

On the addition of a fourth star, the probability that this one is a double star becomes:
\begin{center}

\end{center}
\noindent and the probability that the fourth is not a double star
\begin{center}
%
\end{center}

If the consideration is extended to \(i\) stars, one finds the probability that among them there is one double star equal to
\[\adjustbox{max width=\linewidth}{$\displaystyle 
%
$}\]

Further development gives for the presence of 2, 3, 4, . . . \(n\) double stars the probabilities
\[
%
\]
\noindent where the \(k_n^\nu\) denote the combinations with repetition of the elements 1, 2, 3, . . . \((\nu-1)\) of the \(n\)th class, taken namely as sums of products, thus
\clearpage\SourceLeaf{397}\HistoricalHead{392}{L}{SPHERICAL AND PRACTICAL ASTRONOMY.\quad REMARKS.}
\[
\begin{aligned}
k_1^\nu&=1+2+3+\cdots+(\nu-1)\\
k_2^\nu&=1\,.\,1+1\,.\,2+1\,.\,3+\cdots+1\,.\,(\nu-1)\\
&\hphantom{{}=1\,.\,1}+2\,.\,2+2\,.\,3+\cdots+2\,(\nu-1)\\
&\hphantom{{}=1\,.\,1+1\,.\,2}+3\,.\,3+\cdots+3\,(\nu-1)\\
&\hphantom{{}=1\,.\,1+1\,.\,2+1\,.\,3}+\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\\
&\hphantom{{}=1\,.\,1+1\,.\,2+1\,.\,3+\cdots}+(\nu-1)^2\\
\text{u. s. w.}&
\end{aligned}
\]

The above expressions are rigorous under the assumptions made. But since \(i\) is meant to denote a large number, they are unsuitable for computation and can be transformed approximately as follows, whereby the formulas recorded by \textsc{Gauss} result.

One has, if \(s\alpha<1\):
\[
(1-\alpha)\,(1-2\,\alpha)\;\ldots\;(1-s\alpha)=e^{-\alpha R_1^{(s)}-\frac{1}{2}\alpha^2R_2^{(s)}-\frac{1}{3}\alpha^3R_3^{(s)}-\cdots}
\]
\noindent where \(R_i^{(s)}=\sum\limits_1^s n^i\) are the \textsc{Bernoulli} polynomials, thus
\[
R_1^{(s)}=\frac{s\,(s+1)}{2},\quad R_2^{(s)}=\frac{s}{6}\,(2\,s^2+3\,s+1)\quad\text{u. s. w.}
\]
\noindent The series in the exponent converges for \(s\alpha<1\), but becomes divergent (asymptotic) if one arranges it by powers of \(s\).

If \(s\alpha\) is small, then approximately:
\[
(1-\alpha)(1-2\,\alpha)\;\ldots\;(1-s\,\alpha)=e^{-\frac{1}{2}s^2\alpha}.
\]

If further, as assumed, \(\alpha\) is very small, \(i\) large, but \(i\alpha\) small (\(i^2\alpha\) of finite order of magnitude) and \(n\) small in comparison with \(i\), then one can put;
\[
(1-\alpha)\,(1-2\,\alpha)\;\ldots\;\bigl\{1-(i-n-1)\,\alpha\bigr\}=e^{-\frac{1}{2}i^2\alpha}.
\]

In \textsc{Gauss}'s notation \(\frac{1}{2}i^2\alpha=\omega\), thus
\[
W_0=e^{-\omega}
\]
\noindent and to begin with
\[
W_n=\alpha^n e^{-\omega}k_n^{i-n}.
\]

To develop the sums of products \(k_n^{i-n}\) one can consider the functions:
\[
\begin{aligned}
f_1\,(m,\nu)&=m+(m+1)+(m+2)+\cdots+(\nu-1)\\
f_2\,(m,\nu)&=mf_1\,(m,\nu)+(m+1)\,f_1\,(m+1,\nu)+\cdots+(\nu-1)^2\\
f_3\,(m,\nu)&=mf_2\,(m,\nu)+(m+1)\,f_2\,(m+1,\nu)+\cdots+(\nu-1)^3\\
\text{u. s. w.,}&
\end{aligned}
\]
\noindent whereby
\[
f_1\,(m,\nu)=\frac{\nu\,(\nu-1)-m\,(m-1)}{2},
\]
\noindent and with the help of \textsc{Euler}'s summation formula
\[
f_n\,(m,\nu)=\sum_m^{\nu-1}xf_{n-1}\,(x,\nu)=\int_m^\nu xf_{n-1}\,(x,\nu)\,dx-\Bigl|\tfrac{1}{2}\,y-\frac{B_1}{2\,!}\,y'+\frac{B_2}{4\,!}\,y'''-+\cdots\Bigr|_m^\nu,
\]
\noindent where \(y=xf_{n-1}\,(x,\nu)\) has been put.

The rigorous development of these expressions gives in turn
\[\adjustbox{max width=\linewidth}{$\displaystyle 
\begin{aligned}
f_2\,(m,\nu)&=\tfrac{1}{24}\bigl\{3\,(\nu^2-m^2)^2-2\,(\nu-m)\,(\nu^2-2\,\nu m-5\,m^2)-3\,(\nu-m)\,(\nu+3\,m)+2\,(\nu-m)\bigr\}\\
f_3\,(m,\nu)&=\tfrac{1}{48}\bigl\{(\nu^2-m^2)^3+(\nu-m)\,(\nu^2-m^2)\,(\nu^2+4\,\nu m+7\,m^2)-(\nu-m)\,(3\,\nu^3+5\,\nu^2m-7\,\nu m^2-17\,m^3)\\
&\hphantom{{}=\tfrac{1}{48}\bigl\{(\nu^2-m^2)^3+(\nu-m)\,(\nu^2-m^2)}-(\nu-m)\,(\nu^2+6\,\nu m-17\,\nu^2)+2\,(\nu-m)\,(\nu+3\,m)\bigr\}\\
\text{u. s. w.}&
\end{aligned}
$}\]
\clearpage\SourceLeaf{398}\HistoricalHead{393}{R}{FREQUENCY OF DOUBLE STARS.}
If \(\nu\) is assumed to be very large, so that only the highest power in these expressions needs to be taken into account, then, because \(m<\nu\), one may put:
\[
f_n(m,\nu)=\int\limits_m^\nu xf_{n-1}(x,\nu)\,dx,
\]
\noindent with which one obtains the approximate values:
\[
\begin{aligned}
f_1(m,\nu)&=\tfrac{1}{2}(\nu^2-m^2)\\
f_2(m,\nu)&=\frac{1}{2\,.\,4}(\nu^2-m^2)^2\\
&\phantom{=}\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\\
f_n(m,\nu)&=\frac{1}{n!}\left(\frac{\nu^2-m^2}{2}\right)^n,
\end{aligned}
\]
\noindent thus
\[
f_n(0,\nu)=\frac{1}{n!}\left(\frac{\nu^2}{2}\right)^n.
\]
\noindent Now since \(k_n^{i-n}=f_n\SourceUncertain{(}{,}0,i-n-1)\), one has, if \(n\) is again assumed small in comparison with \(i\),
\[
k_n^{i-n}=\frac{1}{n!}\left(\frac{i^2}{2}\right)^n
\]
\noindent thus
\[
W_n=\frac{1}{n!}\,\omega^n e^{-\omega}
\]
\noindent and this is \textsc{Gauss}'s formula.

For the »mean number to be expected«, i.e. the most probable number of double stars, corresponding to the maximum of \(W_n\), one obtains \(n=\omega\); the computation, assuming \(kM=100\,000\) stars, leads in \textsc{Herschel}'s classes to the values:
\begin{center}
\begin{tabular}{r@{\qquad\qquad}r}
\(\lambda\) & \(n\)\\[2pt]
\(1''\) & \(0{,}03\)\\
\(2''\) & \(0{,}12\)\\
\(4''\) & \(0{,}47\)\\
\(8''\) & \(1{,}88\)\\
\(12''\) & \(4{,}23\)\\
\(16''\) & \(7{,}52\)\\
\(24''\) & \(16{,}92\)\\
\(32''\) & \(30{,}09.\)
\end{tabular}
\end{center}
\begin{flushright}\textsc{Brendel}.\end{flushright}
\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{399}\HistoricalHead{394}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. CORRESPONDENCE.}
\vspace*{8\baselineskip}
\begin{center}[12.]\\[.6ex]
{\large [ON A MICROMETER\\
FOR OBSERVING COMETS WITH THE MERIDIAN CIRCLE.]}\\[1ex]
\rule{.8\textwidth}{.4pt}\\[-.2ex]
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, Volume IV. V., Altona 1862/63.]}\\[-1.2ex]
\rule{.8\textwidth}{.4pt}\end{center}

\begin{center}\textsc{Schumacher} to \textsc{Gauss}, Altona, 8. October 1844.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . I must have forgotten in my letter to remark that it [an observation of the comet 1844 I with the Altona meridian circle] was made at the last two wires, because only there did the comet become visible. In the other observ[ations] it was not observed at the wires, because on account of the moonlight it could bear no illumination at all, but at a very small circular micrometer which the late \textsc{Repsold} placed in the field of the meridian circle, and which is visible also in the dark field, and in whose center one can set the comet sharply for the determination of the declination. The AR is observed from ingresses and egresses at the outer and inner edge and thus rests in general on 4 moments of time. I believe these observ[ations] are considerably more reliable than \textsc{Rümker}'s, who likewise cannot see the comet in his meridian circle \textls[120]{with} illumination, and the wires \textls[120]{without} illumination. He helps himself by alternately illuminating and darkening, and referring the image of the comet without illumination to the wires with illumination . . . . . .\}

\bigskip
\begin{center}\textsc{Gauss} to \textsc{Schumacher}, Göttingen, 14. October 1844.\end{center}
I thank you . . . . . for the explanation of the manner in which the comet observations are made in Altona. I hope that in the promised article in the next A[stronomischen] N[achrichten] you will give a
\clearpage\SourceLeaf{400}\HistoricalHead{395}{R}{COMET EYEPIECE.}\HistoricalFoot{}{50*}
\noindent detailed account of the manner \textls[120]{in which} your circular micrometer is mounted, and of its dimensions, or, if this is not to be done in that place, communicate such an account to me at some opportunity. If this micrometer is not to be entirely independent of the wire system, then with my meridian circle there would be some difficulty in mounting it \textls[120]{in the same plane} in which the wires are, and, in order to gain room, the outermost wire would probably have to be removed. I would consider suitable dimensions to be: taking the metal width of the ring about 1 millimeter, and the inner diameter just as large. In my instrument 2 minutes of arc are represented by about \textsuperscript{7}/\textsubscript{8} millimeter. Moreover, it is not yet clear to me how it is possible to obtain good right ascensions in this way. That one can judge with great sharpness whether the comet is in the middle of a very small circle I well understand, but since, in order to have this as sharp as possible, one must after all make at least one adjustment when the comet is already in the inner space, the first two appulses do not fit with the 3rd and 4th. I have thought that in my instrument, instead of a small circle, I would rather mount two vertical strips, each 1 mill[imeter] wide, the one before the first wire, the other after the last wire; this would also give 4 appulses for the right ascension, and it would then be indifferent whether the setting to the altitude has already been made exactly or not. The declination, I should think, ought to be observable with a bright comet even without lamp illumination, since the comet itself should make the two horizontal wires (especially if they are \textls[120]{not all too fine}), \textls[120]{while it remains on them}, barely visible. I shall soon try whether this is the case with the present comet. In any case this would then have the pleasant feature that between the individual operations of which a complete observation consists sufficient time remains, so that nothing needs to be hurried . . . . .

\begin{center}\textsc{Gauss} to \textsc{Schumacher}, Göttingen, 18. June 1845.\end{center}
\noindent . . . . . . . If you happen to have kept my letter, you will easily find the passage where I described my idea for the comet eyepiece. It must have been written around or after the middle of October 1844.
\clearpage\SourceLeaf{401}\HistoricalHead{396}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. PUBLICATION.}
\noindent For your letter of 25. October refers to it, in that you say you wish to have it carried out yourself soon. My device is nothing but a grating. The metal strips have a width of \(1\,{}^{3}\!/_{4}\) minute, the vertical intervals are \(2'\,50''\), and the horizontal one just as large, so that 3\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Gauss} writes 4.]}\endgroup] square openings appear. Moreover, a vertical and a horizontal spider thread pass through the center; by day, or at night when the field is illuminated, one has 9 phases for the right ascension. For comets, when the wires cannot be made out, 8. In such a case one will nevertheless be able to bring the comet onto the horizontal middle with all sufficient sharpness, since even without illumination the little windows can still be made out. With our comet I could, although I used no illumination, still barely make out the wires as well. I have already remarked that I have had a special tube, provided with all accessories, made for this device; it has, however, the same \textls[120]{threads} as the original tube, so that besides the eyepiece newly made by \textsc{Meyerstein} I can also screw in the 4 original ones at will. It is quite pleasant to observe with it. If you wish to have a similar apparatus made for yourself, you can without disadvantage have the two horizontal metal strips made somewhat narrower than the vertical ones. Otherwise I consider the dimensions I have chosen quite suitable. . . . . . .
\begin{center}
\GaussFigure{e-047}{\begin{tikzpicture}[scale=1.5]
\draw[line width=.5pt] (0,0) circle (1);
\begin{scope}
\clip (-1.01,-1.02) rectangle (1.01,1.02);
\draw[line width=1.6pt] (-0.19,-1.0) -- (-0.19,1.0);
\draw[line width=1.6pt] (0.19,-1.0) -- (0.19,1.0);
\draw[line width=.5pt] (-0.07,-1.0) -- (-0.07,1.0);
\draw[line width=.5pt] (0.07,-1.0) -- (0.07,1.0);
\draw[line width=.4pt,dash pattern=on 3pt off 1.5pt] (0,-1.0) -- (0,1.0);
\draw[line width=1.6pt] (-1.0,0.09) -- (1.0,0.09);
\draw[line width=1.6pt] (-1.0,-0.09) -- (1.0,-0.09);
\draw[line width=.5pt] (-1.0,0.03) -- (1.0,0.03);
\draw[line width=.5pt] (-1.0,-0.03) -- (1.0,-0.03);
\end{scope}
\end{tikzpicture}}
\end{center}
\begin{center}\rule{8em}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{402}\HistoricalHead{397}{R}{NOTICE.}
\vspace*{6\baselineskip}
\begin{center}\rule{.6\textwidth}{.4pt}\\[2pt]{\small Göttingische gelehrte Anzeigen, 45th issue, 17 March 1828.}\\[-2pt]\rule{.6\textwidth}{.4pt}\end{center}

Published by Vandenhoek \& Ruprecht: \textit{Theorie der astronomischen Strahlenbrechung} by Dr. J. C. \textsc{Eduard Schmidt}, Privatdozent at the University of Göttingen. VI and 102 pages in 4. 1828.

The determination of the true amount of the refraction that a ray of light reaching the Earth from a heavenly body undergoes in its passage through the air is so important an element in the reduction of astronomical observations that a contribution to the investigations of this subject made by the most famous mathematicians will always be welcome to astronomers. In his investigations the author of the present work has above all set out to derive the refractions solely from such determinations as could be obtained without previous astronomical observations; for the refraction constant, which \textsc{Delambre} computed from astronomical observations, can likewise be derived from dioptric experiments, as \textsc{Biot} and \textsc{Arago} have done.

Taking as his basis the proposition that the refraction of rays of light is produced by an attraction of the refracting matter on the light which acts only at imperceptible distances, the author first proves that the sum of all the individual attractions of the individual parts of the refracting matter will always be directed along the line that is drawn through the attracted particle of light and stands perpendicular to the refracting surface. From this property are then derived the differential equation of the path of the particle of light in polar coordinates and the differential expression for the refraction, whose integration can be carried out at once in the case where the Earth is assumed to be flat, because the decrease of the density of the atmosphere then no longer comes into consideration.

But in order to be able to integrate the differential formula of the refraction in the case
\clearpage\SourceLeaf{403}\HistoricalHead{398}{L}{SPHERICAL AND PRACTICAL ASTRONOMY.\quad PUBLICATION.}
\noindent that occurs in nature, one must necessarily determine the law that the decrease of the density follows at the various heights above the surface of the Earth. This density depends on the temperature and on the pressure prevailing in the various layers of air, and for the expression of the temperature the author adopts the formula
\[
\frac{1+0{,}00375\,t}{1+0{,}00375\,t'}=1-\frac{z}{b}
\]
\noindent where \(t\) denotes the temperature on the centesimal thermometer at the distance \(z\) from the surface of the Earth, \(t'\) the temperature at the surface itself, and \(b\) the height of the atmosphere. This formula in general satisfies all the observations that have been made on the decrease of the temperature in higher layers of air, in that the decrease of the temperature is found to be uniform, and moreover proceeds more slowly when there is greater cold at the ground than at higher temperatures. By combining this law with the general laws of the equilibrium of elastic fluid bodies, the author finds the ratio, denoted by \(\omega\), of the density of the air at the distance \(z\) from the surface of the Earth to the density at the surface itself by means of the formula
\[
\log.\,\omega=m\log\cdot\frac{a(b-z)}{b(a+2z)}-\log\cdot\frac{b-z}{b},
\]
\noindent where \(a\) denotes the radius of the Earth \(=6\,366\,198\) meters and
\[
m=\frac{6{,}063976}{1+0{,}00375\,t'}
\]
\noindent is taken. The unknown quantity \(b\) that still remains the author finds from the observations of barometer and thermometer made by \textsc{Gay Lussac} on his balloon ascent
\[
=49\,100\ \text{meters},
\]
\noindent which number expresses the height of the atmosphere. There follow some comparisons of the densities computed by this formula with those that have been observed on the summits of various mountains, and the two results agree with each other in general to within the 400\,th part. Only the observation on Chimborasso forms an exception, where the difference amounts to \(\frac{1}{64}\). This mountain, lying in the torrid zone,
\clearpage\SourceLeaf{404}\HistoricalHead{399}{R}{NOTICE.}
\noindent however, had to give, as could easily have been foreseen, a different height of the atmosphere than in the temperate zone, and for the hot regions one finds a height of the atmosphere of \(57\,500\) meters, so that the height thus increases toward the equator.

The investigations made in the following paragraphs on the derivation of the height of the atmosphere from twilight give results that differ greatly from one another according to which of the various determinations of the astronomers of the duration of twilight one takes as a basis, in that from these the height of the atmosphere follows as between \(31\,900\) and \(67\,800\) meters, which, however, on the mean again point back to the earlier height.

After having considered terrestrial refraction, the author passes to the actual development of the differential formula for astronomical refraction, whose exposition is presented from \S\,\(13\) to \S\,\(22\). We pass over the analytical transformations and integrations employed there, which are carried out in complete generality, so that the formulas found can be applied to any height of the atmosphere whatever, and remark only that in the case of horizontal refraction the series that expresses the refraction can be given by means of the remarkable function \(\Pi z\) introduced by Court Councilor \textsc{Gauss} in the treatise \textit{Disquisitiones gen. circa Seriem inf.} Commentt. recent. Soc. Gott. Vol. II[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke III, S. 123 ff.]}\endgroup]. The author finds its value, at a barometer reading of \(76\) centimeters and \(+\,2^0\,8\) on the centesimal thermometer, \(=36'\,4''\,8\).

The author then represents the general formulas found numerically, by means of the stated height of the atmosphere of \(49\,100\) meters, and from them computes a table, which is carried out from degree to degree up to \(70^0\) zenith distance, by half degrees up to \(80^0\), and from there up to \(90^0\) from ten to ten minutes. To this are further added two tables that serve for the correction of the refraction on account of the barometer and thermometer, and an example that follows explains the use of the tables. The observation used for it was made at an apparent zenith distance of \(85^0\,59'\,41''\), at a temperature of \(-\,45^0\) Fahrenheit, and a barometer reading of \(29''\,32\) English measure, and the observed refraction amounts to
\clearpage\SourceLeaf{405}\HistoricalHead{400}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. PUBLICATION.}
\noindent \(14'\,56''\), while the theory set forth gives \(14'\,54''34\), thus only an imperceptible difference. For a better survey of the agreement of the theory with the observations, the author has set out a series of refractions observed at large zenith distances by \textsc{Bradley} and \textsc{Groombridge}, and from it it follows that the differences, with alternating signs, are always only small.

The investigations made in the following paragraphs contain a formula that gives the logarithm of the refraction by means of the logarithm of the tangent of the apparent zenith distance and a correction to be added, together with a second formula that represents the refraction up to a fairly large zenith distance without regard to the law of the decrease of the density. To these are joined general investigations on the changes of the refraction produced by the change of the height of the atmosphere, where the author states the necessity of computing a different table for each place of observation, at least for the refractions occurring near the horizon.

The whole concludes with an analytical investigation of the changes of the refraction of rays when the layers of air observe the law of temperature found by \textsc{Pictet} and \textsc{Six}, in that at first, at small heights above the surface of the Earth after sunset, the temperature increases, and then decreases in such a way that at a height of 73 meters the warmth again equals that at the Earth. The numerical example chosen by the author shows that, if one assumes the temperature \(=0\) at the surface and at the height of 73 meters, and the temperature \(=+2^0\) at a height of 36,5 meters, the horizontal refraction turns out greater by \(7'\,8''\,1\) than in the ordinary state of the atmosphere, so that in the part of the air from the surface of the Earth up to a height of 73 meters a positive refraction of \(753''\,1\) and a negative one of \(102''2\) take place. At greater heights the difference becomes imperceptible.

\vspace{2\baselineskip}
\begin{center}REMARKS.\end{center}
{\small The reviews of scientific publications that appeared in the Göttingische Gelehrte Anzeigen do not bear the name of the reviewer; in editing the first six volumes of these Works, \textsc{Schering} therefore had to establish the authorship of the reviews written by \textsc{Gauss} from the account-}
\clearpage\SourceLeaf{406}\HistoricalHead{401}{R}{NOTICE.}
\noindent books of the R. Society of Sciences (Werke VI, S. 654). Since then an essay by F. \textsc{Wüstenfeld}, „\textit{Die Mitarbeiter an den G. G. A. in den Jahren 1801 bis 1830}“, has appeared as a supplementary issue in the Nachrichten of the Society for the year 1887, in which a list of the authors of all articles and reviews up to 1830 is compiled. In this list the review printed above, which was not included in the VI. volume of the Works, is also attributed to \textsc{Gauss}, while on the other hand \textsc{Harding}, not \textsc{Gauss}, is given as the author of the notice of \textsc{Zach}, \textit{Tabulae speciales aberrationis et nutationis}, printed in Werke VI, S. 489.

However, the occurrence of errors in the register of \textsc{Wüstenfeld} does not seem entirely excluded, since the notices of \textsc{Oltmans}, \textit{Conspectus longitudinum et latitudinum geographicarum} (G. G. A. 1808, S. 1928, Werke VI, S. 509) and that of \textsc{Mollweide}, \textit{De methodo ab Archimede adhibita etc.} (G. G. A. 1808, S. 49, Werke IV, S. 357), which apparently also originate from \textsc{Gauss}, are entirely missing from it.
\begin{flushright}\textsc{Brendel}.\end{flushright}
\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\pdfbookmark[0]{MOTION OF THE SOLAR SYSTEM.}{en-div-410-0}\hypertarget{en-div-410-0}{}\zlabel{en-div-410-0}\SourceLeaf{410}\HistoricalHead{405}{R}{GÖTTINGEN PRIZE QUESTION OF THE YEAR 1819.}
\vspace*{8\baselineskip}
\begin{center}{\LARGE\bfseries A) PUBLICATIONS AND CORRESPONDENCE.}\end{center}
\begin{center}{\large\bfseries [I) MAIN PRIZE QUESTION\textsuperscript{1}) OF THE GÖTTINGEN SOCIETY. OF SCIENCES OF THE YEAR 1819 FOR NOVEMBER 1822, CONCERNING THE MOTION OF THE SOLAR SYSTEM\textsuperscript{*}).]}\end{center}
\noindent\begin{minipage}[t]{.475\textwidth}\setlength{\parindent}{1.2em}\begin{otherlanguage}{latin}
It is known that some astronomers, from the observed proper motions of the fixed stars, have suspected a proper motion of our solar system toward the constellation of Hercules.

More recent investigations by others, although they have by no means confirmed that motion, have nevertheless not yet brought the matter to full clarity; and although they show that in those proper motions observed so far the effect of the proper motion of our solar system does by no means predominate, they nevertheless do not take away the hope that by a more accurate inquiry, relying on the calculus of probabilities, it will in any case be possible to recognize in those motions of the fixed stars traces of this solar motion as well.

Therefore the R[oyal] S[ociety] of S[ciences] desires

a new and accurate investigation of the proper motions observed in the fixed stars, in order to derive, if it be possible, the most probable direction of the motion of our solar system.
\end{otherlanguage}\end{minipage}\hfill\vrule\hfill\begin{minipage}[t]{.475\textwidth}\setlength{\parindent}{1.2em}
As is well known, some astronomers have believed that in the observed proper motions of the fixed stars a motion of our solar system, toward the constellation of Hercules, could be recognized[**)].

More recent investigations by other astronomers have, it is true, not confirmed this, but they do not exhaust the subject, and although they show that in the observed proper motions the effect of the proper motion of our solar system does not predominate, they do not exclude the hope that a more rigorous investigation, supported by the calculus of probabilities, might still recognize in the former the traces of the latter[***)].

The Royal Society therefore desires\,:

A new careful discussion of the observed proper motions of the fixed stars, in order, where possible, to determine the most probable direction of the motion of our solar system.
\end{minipage}

\vspace{1ex}\noindent\rule{.25\textwidth}{.4pt}

{\footnotesize
[1) For remarks and consecutively numbered notes see Part C at the end of this section.]

[*) This main prize question was published three times in the \textit{Göttingischen Gelehrten Anzeigen} (1819, S. 1935; 1820, S. 1933; 1821, S. 1897); according to Gött. Gel. Anz. 1822, S. 1939, however, no one had competed for the offered main prize of fifty ducats by the last submission deadline, 30 Sept. 1822.]

[**) Variant reading: instead of »\textls[120]{des Hercules zu, zu erkennen}« the volume for 1821, S. 1898 has only »\textls[120]{des Hercules zu erkennen}«.]

[***) In the original text all three volumes have here »\textls[120]{die Spuren von diesen}«; but, as the Latin text shows, it should read »\textls[120]{die Spuren von dieser}«.]

}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{411}\HistoricalHead{406}{L}{MOTION OF THE SOLAR SYSTEM.}
\begin{center}\large\bfseries [II) PASSAGES FROM THE CORRESPONDENCE BETWEEN BESSEL, GAUSS AND OLBERS IN THE YEARS 1821 TO 1826 (S. 406---432)].\end{center}
\noindent\rule{\textwidth}{.4pt}
\begin{center}\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II 2, Berlin 1909.\enspace Briefwechsel zwischen \textsc{Olbers} und \textsc{Bessel}, volume 2, Leipzig 1852.\enspace Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Leipzig 1880.]\end{center}
\noindent\rule{\textwidth}{.4pt}
\begin{center}\textsc{Olbers} to \textsc{Gauss}.\enspace Bremen, 25 November 1821.\end{center}
[. . . . . I hope that you have now recovered from the hardships of your laborious surveying work and have come through the commotion of the short royal visit, and so I may well venture to ask you for your advice and instruction concerning a small investigation to which I have devoted several hours in these days.

As is well known, \textsc{Prevost} and \textsc{Herschel} had sought to determine approximately, from the proper motions of the fixed stars known to them, the direction in which our sun moves, and had found a fairly concordant result merely from general geometric considerations. \textsc{Wurm}, \textsc{Burckhardt} and \textsc{Biot}, however, when they applied analysis to this question, found \textsc{Herschel}'s statement by no means confirmed. Through \textsc{Bessel} the proper motions of the fixed stars have become known to us much more accurately; but he too believes he must conclude from the proper motions of 71 stars which amount to more than \(22''\) in 45 years, that nothing can yet be concluded from them about the direction of the proper motion of our sun (Fund. Astron. Sect. XII)[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{For the quotation see page 411, footnote; the list of the 71 stars S. 452---453.]}\endgroup]. When I examined more closely these 71 stars, and 6 others besides, thus 77 stars, whose proper motion is the greatest and hence the most reliably known, a relation to certain points was nevertheless unmistakable, at least in the motions in right ascension. Namely, of these 77 stars there were \hfill{\small [cf. [6], S. 412]}
\begin{center}
[1]\quad$\left\{\begin{tabular}{@{}l r c r c c r c c r c@{}}
in the & 1. & quadr. & 20, & of which & move & 12 & forward & and & 8 & backward\\
» & 2. & » & 16, & » & » & 1 & » & » & 15 & »\\
» & 3. & » & 21, & » & » & 4 & » & » & 17 & »\\
» & 4. & » & 20, & » & » & 15 & » & » & 5 & »
\end{tabular}\right.$
\end{center}
There can thus surely be no doubt that our sun moves approximately toward the \(270^0\) of the equator. The point now was to determine this more precisely.
\clearpage\SourceLeaf{412}\HistoricalHead{407}{R}{OLBERS' DRAFT.}
If one puts the right ascension of the point toward which our sun moves \(=A\), its declination \(=D\), and then[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{For more precise details on \textsc{Olbers}' computation of the apex see S. 414.]}\endgroup]
\par\noindent\hspace*{2em}[2]\hfill\(\mathrm{cotang}\,D\,.\cos A=P\)\ \ and\ \ \(\mathrm{cotang}\,D\,.\sin A=Q\)\hfill\hbox{}\par
\noindent one easily obtains for each star an equation of the form
\par\noindent\hspace*{2em}[3]\hfill\(a\,.\,P+b\,.\,Q-c=\varepsilon.\)\hfill\hbox{}\par
Here \(a\), \(b\), \(c\) are known quantities; \(\varepsilon\), however, depends on the peculiar motion of the star. If the star itself were immovable and its observed motion merely apparent, produced by the advance of our solar system, then of course
\par\noindent\hspace*{2em}[4]\hfill\(\varepsilon=0\)\hfill\hbox{}\par
\noindent would hold, and one could determine \(P\) and \(Q\) from two stars. Thus, or in a similar way, one has proceeded hitherto: one has determined \(P\) and \(Q\) from 2 stars or at most from the mean of a couple of stars, and then of course found that other stars would not agree with these values of \(P\) and \(Q\). It can by no means be permissible to put \(\varepsilon=0\). But since \(\varepsilon\), within certain limits, can, as far as we know so far, have all possible positive and negative values with equal probability, the sum of all \(\varepsilon\) for a large number of stars will be nearly \(=0\) or at least very small. I have therefore computed for all 77 stars the coefficients \(a\), \(b\) and \(c\) of the equation \(a\,.\,P+b\,.\,Q-c=\varepsilon\). Now it seems to me, and on this I should like to have your instruction, that here one must \textls[120]{not} apply the method of least squares to determine \(P\) and \(Q\). For it is not the sum of all squares of \(\varepsilon\) that is to become a minimum, but the sum of the \(\varepsilon\) themselves, taken with their algebraic signs, that is to be \(=0\). If one does not use the method of least squares, the arbitrariness which then remains in the determination of \(P\) and \(Q\) will be removed by dividing the 77 equations into two groups, of which the one contains all those in which \(c\) is positive, the other all those in which \(c\) is negative. One thus obtains two equations in which \(\Sigma c\) is very large, and since the positive or negative value of \(\varepsilon\) is entirely independent of that of \(c\), \(\Sigma\varepsilon\) will nevertheless be very small for each group. --- Do tell
\clearpage\SourceLeaf{413}\HistoricalHead{408}{L}{MOTION OF THE SOLAR SYSTEM.}
\noindent me in a few words, dear \textsc{Gauss}, whether I am on the right path here. . . . . . .\}

\begin{center}\textsc{Olbers} to \textsc{Gauss}. Bremen, 11 December 1821.\end{center}
\{. . . . . You will have found a letter from me[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Olbers} means his letter of 25 November 1821 printed on S. 406—408.]}\endgroup] in which I spoke of some investigations that I have made into the direction of the proper motion of our sun. Very soon afterwards I saw from the G.\,G.\,A. that the Society has set a prize question[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{The prize question is printed above, S. 405.]}\endgroup] on this direction. With that my computations become entirely useless: for you can easily imagine that I shall not compete for such a prize, and that I have neither the inclination nor the skill to carry out the subtle investigations which we shall, I hope, owe to this prize question[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup]. — But still I should like to repeat my request, whether you would not have the kindness to instruct me in a few words how one best applies the calculus of probabilities here, all the more since the method of least squares gives me a rather different result from the other method, which I would be inclined to prefer. . . . .\}

\begin{center}\textsc{Gauss} to \textsc{Olbers}. Göttingen, 18 December 1821[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Gauss}'s letter of 18 December 1821 is his first letter on the subject, is therefore designated in what follows as his »first apex letter«, and, as appears from the mention of the prize question, crossed with \textsc{Olbers}' letter of 11 December 1821; cf. the remarks and consecutively numbered notes in Part C at the end of this section.]}\endgroup].\end{center}
\noindent\hspace*{\parindent}. . . . . Your computations on the proper motion of the sun are very interesting to me. The problem, by the way, was already set 2 years ago at my instigation {\small[S.~405]}, and the little that I myself had then just worked out in relation to it has not been preserved, and has slipped from my memory. It will not be quite easy to derive the true solution purely from the principles of the calculus of probabilities; and in these days I have been far too much occupied with quite heterogeneous, in part very disagreeable matters to have been able even to think \textls[120]{of it}. But if I may lay some weight on a certain anticipatory tact,
\clearpage\SourceLeaf{414}\HistoricalHead{409}{R}{FIRST ATTEMPT.}\HistoricalFoot{XI1.}{52}
\noindent then such a solution will in the end have to coincide with the one in which, with the assumed direction of the \(\odot\) motion, one can explain away \textls[120]{as much as possible} of the proper \textls[120]{observed} motions of the stars {\small[[30\,a], S.~421]}, or the sum of the squares of the proper motions of which nothing more can be explained away must become a minimum[\textsuperscript{2})]. In this respect 2 cases are then to be distinguished. If the proper observed mot[ion] on the celestial sphere \(PP'\) makes an acute angle with the direction \(PS\) [Fig. 1], then nothing at all can be explained away, a[nd] such stars must therefore drop out of the computation entirely[\textsuperscript{3})].

If, on the other hand, that angle is obtuse [Fig. 2], then \(PQ\) \textls[120]{can} be a consequence of the proper
\begin{center}
\begin{minipage}[b]{.47\textwidth}\centering
\GaussFigure{e-048}{\begin{tikzpicture}[scale=.8,font=\sffamily\scriptsize]
\draw[thick] (0,0)--(4.6,2.15);
\draw[thick,-stealth] (0,0)--(1.92,2.3);
\draw[densely dotted] (1.95,2.35)--(2.5,1.17);
\foreach \p in {(0,0),(1.95,2.35),(2.5,1.17),(4.6,2.15)} \draw[fill=white] \p circle (.07);
\path (0,0)--(1.95,2.35) node[midway,sloped,above] {obs. pr. m.};
\node[left] at (-.02,.05) {P};
\node[below] at (.35,-.08) {[Star]};
\node[above] at (1.95,2.4) {P'};
\node[above right] at (2.4,1.17) {Q};
\node[above] at (4.6,2.25) {S};
\node[right] at (4.62,2.0) {[Apex]};
\node[font=\sffamily\tiny,align=left] at (4.0,1.55) {where the\\sun goes};
\end{tikzpicture}}\\[1ex]
{\footnotesize[Figure 1\,*):\\ Unfavorable, backward-moving or retrograde star \(P\) to be excluded, which approaches the apex \(S\).]}
\end{minipage}\hfill\vrule\hfill
\begin{minipage}[b]{.47\textwidth}\centering
\GaussFigure{e-049}{\begin{tikzpicture}[scale=.8,font=\sffamily\scriptsize]
\draw[thick] (0,0)--(0,1.65);
\draw[densely dashed] (0,1.65)--(-.05,4.5);
\draw[densely dashed] (-.05,4.5)--(1.1,4.5);
\draw[thick,-stealth] (0,1.65)--(1.07,4.42);
\foreach \p in {(0,0),(0,1.65),(-.05,4.5),(1.1,4.5)} \draw[fill=white] \p circle (.07);
\path (0,1.65)--(1.1,4.5) node[midway,sloped,below] {obs.pr.m.};
\node[left] at (-.1,4.5) {Q};
\node[right] at (1.12,4.55) {P'};
\node[left] at (-.05,1.6) {P};
\node[right,rotate=15] at (.05,1.72) {[Star]};
\node[right] at (.03,.08) {S};
\node[below,rotate=20] at (.1,-.12) {[Apex]};
\end{tikzpicture}}\\[1ex]
{\footnotesize[Figure 2\,*):\\ Favorable star \(P\), i.\,e. one moving away from the apex \(S\).]}
\end{minipage}
\end{center}
\noindent\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In both figures: \(PP'=\) observed proper motion on the sphere in magnitude and direction; \(PS=\) great-circle arc from the star \(P\) to the apex \(S\); \(P'\,Q\) perpendicular to \(PS\).]}\endgroup mot[ion] of the \(\odot\), and \(QP'\) is the smallest actual proper motion that cannot be explained away. In Fig[ure] 1 this was not the case, a[nd] there the actual proper mot[ion] is really greater than \(PP'\), although, because of the unknown ratio of the distance to the velocity of the \(\odot\), one does not know by how much; the greater the former is supposed to be, the smaller the increase becomes. I think, therefore, that one should place the point \(S\) on the celestial sphere at that spot[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textls[120]{First definition of the apex}: sum of the squares of the perpendiculars \(P'\,Q\) of all favorable stars equal to a minimum. Cf. \textsc{Bessel}'s definition of the apex S. 427 at the bottom.]}\endgroup] where the sum of all \((P'Q)^2\) that are in the case of Fig[ure] 2 becomes a minimum[\textsuperscript{4})] \(=s\). For another \(S\), lying infinitely close
\clearpage\SourceLeaf{415}\HistoricalHead{410}{L}{MOTION OF THE SOLAR SYSTEM.}
\noindent to the previous one, that sum of squares will then take the form

\noindent\hspace*{2\parindent}[5]\hfill\(s+a(dA)^2+2b(dD)(dA)+c(dD)^2\)\hfill\null

\noindent and the coefficients \(a\) and \(c\) will then enter into a simple relation with the weights of the determination of \(A\) a[nd] \(D\). That is how I \textls[120]{surmise} the solution. I have not worked out the computational formulas[\textsuperscript{5})], but they can hardly be very difficult. The real difficulty, however, then lies in this, that as long as \(S\) is still unknown, one does not yet know which stars are to be excluded. One will therefore probably have to make the computation more than once. Once perhaps excluding no stars at all. Having now recognized the stars to be excluded, one makes the 2nd computation, which will give a somewhat altered result a[nd] perhaps necessitate a 3rd, in that some of the stars excluded the 2nd time are taken in again a[nd] others are excluded. A 4th computation will hardly be necessary[\textsuperscript{6})]. This method at least has the presumption in its favor that all arbitrariness disappears, a[nd] that, whichever fundamental plane is chosen, the same data must also yield the same result.

Moreover, I believe that the final result will probably not differ much from what your 2nd method gives. I cannot judge this method precisely, since you have not stated how the quantities \(a\), \(b\), \(c\), \(\varepsilon\) are framed[\textsuperscript{7})]; for they do not seem completely determined, since an arbitrary factor may be thought to be added. I suspect[\textsuperscript{7a})] that your \(\varepsilon=\frac{\sin\Delta}{\sin D}\cdot P'Q\), where \(\Delta=PS\). Your first method seems to be inferior to the second \textls[120]{for the reason} that it unjustly favors a larger \(D\)[\textsuperscript{7b})]. I am curious whether this is so in the outcome. Both methods involve an arbitrariness insofar as they depend on the choice of the equator as fundamental plane, just as the division into 2 groups in the 2nd method also implies something arbitrary. In practical respect, however, this will probably not mean much.

But I must claim your customary indulgence for venturing to set my \textls[120]{unripe} chatter beside your investigation, and only your express wish that I communicate to you my view of this problem
\clearpage\SourceLeaf{416}\HistoricalHead{411}{R}{CRITIQUE OF OLBERS’ DRAFT.}\HistoricalFoot{}{52*}
\noindent has moved me to it, since I \textls[120]{cannot} write anything mature at present.

Moreover, I further remark that the above manner of solution, if it is the right one at all, is so only in the present state of our knowledge, where we know the \textls[120]{direction} with some accuracy for only a smaller number of \textls[120]{observed} proper motions on the celestial sphere. After 100 or more years, when this holds for many more stars (the absolute obs[erved] mot[ion] having become much greater), one will have to attack the matter differently a[nd] use \textls[120]{only} the observed directions. At present, however, it \textls[120]{seems} to me still too early for that, and so, admittedly, relatively too much weight is now placed on the stars that show a large proper mot[ion] a[nd] that may be nearer to us[\textsuperscript{8})]. If one wanted to apply the other procedure \textls[120]{now}, the errors of observation would still spoil the directions too much for stars whose whole motion is moderate. But once more your forgiveness. . . . . . . . . . .

\begin{center}\rule{6em}{0.4pt}\end{center}

\begin{center}\textsc{Olbers} to \textsc{Bessel}. Bremen, 24. December 1821[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{On this letter of \textsc{Olbers} cf. the remarks in Part C at the end of this section.]}\endgroup].\end{center}
\noindent\hspace*{\parindent}\{. . . . . I had entirely forgotten that the Gött[ingen] Society has set a prize for next year on the determination of the direction of the proper motion of the \(\odot\) {\small[S.~405]}: otherwise I would have calmly awaited the result, and would not have let myself be tempted to spend a couple of days computing on it. When I recently happened to read through \textsc{Herschel}'s first treatise on this subject again, it struck me very much that the \textls[120]{approximate} direction of the motion of our sun seemed so well proven by general considerations, and that nevertheless all who have tried to determine and verify it more closely by analytical means have found nothing but contradiction and uncertainty. To the 71 stars that you give in the \textit{Fund}[\textit{amentis}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Fr. W. Bessel}, \textit{Fundamenta Astronomiae pro anno 1755 deducta ex obs. viri incompar. J. Bradley,} Regiomonti 1818, p. 310. For a list of these 71 stars of \textsc{Bessel} see S. 452---453.]}\endgroup] I added a further 6 fundamental stars, whose motion is indeed smaller than \(20''\) in
\clearpage\SourceLeaf{417}\HistoricalHead{412}{L}{MOTION OF THE SOLAR SYSTEM.}
\noindent 45 years, but is nevertheless very reliably determined, and, of the stars that \textsc{Cacciatore} used for a similar purpose according to \textsc{Piazzi}'s Astronomy, vol.\,1 [\textsuperscript{9})], also those 5 that \textsc{Bradley} either did not observe at all or did not observe completely. When I arranged these 82 stars, a relation to the motion of our \(\odot\) was indeed very striking. Namely, according to the advances in AR there were found: \hfill{\footnotesize[cf. [1], S. 406]}

\noindent\hspace*{2em}[6]\hfill\(\left\{\begin{array}{@{\,}l@{\quad}l@{\quad}c@{\quad}r@{\quad}c@{\quad}r@{\quad}l}
\text{in the} & \text{1.} & \text{quadrant} & 16 & \text{direct,} & 8 & \text{retrograde}\\[2pt]
\text{»} & \text{2.} & \text{»} & 1 & \text{»} & 15 & \text{»}\\[2pt]
\text{»} & \text{3.} & \text{»} & 4 & \text{»} & 18 & \text{»}\\[2pt]
\text{»} & \text{4.} & \text{»} & 15 & \text{»} & 5 & \text{»}
\end{array}\right.\)\hfill\null

It thus seems quite evident that our sun is moving nearly toward the colure of the winter solstice.

I now tried to determine this more closely by computation. If \(A\) is the right ascension and \(D\) the declination of the point toward which our \(\odot\) is moving, and one \hfill{\footnotesize[cf. the parallel passage S. 414--415]}

\noindent\hspace*{2em}[7]\hfill\(\left\{\begin{array}{@{\,}l}
\text{cotang}\,D\,.\cos A=P,\\[2pt]
\text{cotang}\,D\,.\sin A=Q
\end{array}\right.\)\hfill\null

\noindent puts, then for each star one easily obtains an equation of the form [\textsuperscript{9a})]

\noindent\hspace*{2em}[8]\hfill\(a\,.\,P+b\,.\,Q+c=\varepsilon.\)\hfill\null

Here \(\varepsilon\) is an unknown quantity, depending on the proper motion of each star. If the so-called proper motion of the fixed stars arose merely in appearance from the advance of our sun, then \(\varepsilon=0\). But this cannot by any means be assumed: rather, \(\varepsilon\) is a quantity of the very same order as \(c\). But since all positive and negative values of \(\varepsilon\) within certain limits are equally possible, for a large number of stars the sum of all \(\varepsilon\) will be very small. The method of least squares did not seem to me entirely suitable here, since it is not the sum of all squares of \(\varepsilon\) that is to become a minimum, but the sum of all \(\varepsilon\) themselves that is to become \(=0\). I therefore developed the coefficients \(a\), \(b\), \(c\) of the above equation for all 82 stars and divided them into two groups, of which the first comprised all those in which \(c\) was positive, the other those in which \(c\) was negative. Thus the sum of all \(c\) in each group became very large, and, since the sign of \(\varepsilon\) is entirely independent of that of \(c\), the sum of all \(\varepsilon\) probably very
\clearpage\SourceLeaf{418}\HistoricalHead{413}{R}{OLBERS' CALCULATION.}
\noindent small. To the stars moving so exceptionally strongly, \(d\) [40 \(o^2\)] Eridani, \(\mu\) Cassiopejae and 61 Cygni, I assigned only \(\SourceUncertain{\frac{1}{5}}{\frac{1}{8}}\), and to \(e\) Eridani half the value. Thus I obtained the two equations
\[
\text{[9]}\qquad\left\{\begin{array}{@{}l@{}}
208{,}152\,.\,P-177{,}950\,.\,Q-\phantom{0}738{,}667=\Sigma\varepsilon\ \ \text{from 36 stars,}\\
174{,}633\,.\,P+294{,}203\,.\,Q+1008{,}068=\Sigma\varepsilon'\ \text{from 46 stars,}
\end{array}\right.
\]
\noindent and from these
\[
\text{[10]}\qquad A=276^0\,23',\quad D=15^0\,9'. \tag*{\small[vgl.\ [21], S.\ 415]}
\]
\noindent The mean value of an \(\varepsilon\) is \(=\pm21\overset{\prime\prime}{,}3\). Now it is not probable that in \(\Sigma\varepsilon\) and \(\Sigma\varepsilon'\) the number of the positive and negative \(\varepsilon\) will exceed that of the opposite ones by 6. I therefore set:
\[
\text{[11]}\qquad \Sigma\varepsilon=\Sigma\varepsilon'=\pm127\overset{\prime\prime}{,}8
\]
\noindent and from this obtained the limits for the values of \(P\) and \(Q\), and
\[
\text{[12]}\qquad\left\{\begin{array}{@{}l@{\ }r@{\ }r@{\qquad}r@{\ }r@{}}
A= & 274^0 & 33' & 277^0 & 45'\\
D= & 17 & 37 & 13 & 26\,.
\end{array}\right.
\]

I am, however, far from considering the limits of \(A\) and \(D\) to be so certain, and I venture to assert nothing further than that our \(\odot\) moves approximately toward the colure of the winter solstice in a northerly direction. I see well that the problem still requires a much finer application of the calculus of probabilities: as indeed the method of l[east] squ[ares] also gives a result entirely different in the declin[ation]. For by this method one obtains the two equations:
\[
\text{[13]}\qquad\left\{\begin{array}{@{}r@{}l@{}}
42371{,}104\,.\,P- & \phantom{0}2611{,}727\,.\,Q-\phantom{13}842{,}546=0\\
-\ \ 2611{,}727\,.\,P+ & 35168{,}085\,.\,Q+13724{,}126=0
\end{array}\right.
\]
\noindent and from these
\[
\text{[14]}\qquad A=269^0\,23',\quad D=68^0\,40'\quad .\ .\ .\ .\ .\ .\ .\} \tag*{\small[vgl.\ [26], S.\ 415]}
\]

\begin{center}\textsc{Olbers} to \textsc{Gauss}. Bremen, 29. December 1821[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{On this letter of \textsc{Olbers} cf. the remarks in Part C at the end of this section.]}\endgroup].\end{center}
\noindent\hspace*{\parindent}\{. . . . . I thank you very much for the instruction concerning the method of finding the most probable direction of the pr[oper] mot[ion] of our sun from the observed
\clearpage\SourceLeaf{419}\HistoricalHead{414}{L}{MOTION OF THE SOLAR SYSTEM.}
\noindent changes of the fixed stars. I now see well that a much finer application of the calculus of probabilities is required here than the one I have applied. Nevertheless I will communicate to you what my calculation has given me. First the formulas:

If the point toward which the motion of our \(\odot\) is directed has the right asc[ension] \(A\) and the declination \(D\), if the apparent observed changes of a fixed star whose right ascension is \(\alpha\) and decl[ination] \(\delta\) are \(d\alpha\) and \(d\delta\), and if the proper motion of the fixed star along the known 3 coordinates is \(dx\), \(dy\), \(dz\), then one obtains, if for brevity one
\[
\begin{array}{l@{\qquad\qquad}l}
{[15]} & \left\{\begin{array}{l}\text{cotang}\,D\,.\cos A=P\\ \text{cotang}\,D\,.\sin A=Q\end{array}\right.\\[8pt]
{[16]} & R=\text{distance of the fixed star from our }\odot\\[8pt]
{[17]} & \dfrac{\cos\alpha\,.\,dy-\sin\alpha\,.\,dx}{R}=m\\[8pt]
{[18]} & \dfrac{\cos\delta\,.\,dz-\cos\alpha\,.\sin\delta\,.\,dx-\sin\alpha\,.\sin\delta\,.\,dy}{R}=n
\end{array}
\]
\noindent sets, the equation [19]:
\[
\begin{array}{l}
\quad(\cos\delta\,.\sin\delta\,.\cos\alpha\,.\,d\alpha-d\delta\,.\sin\alpha)\,.\,P+(\sin\delta\,.\cos\delta\,.\sin\alpha\,.\,d\alpha+d\delta\,.\cos\alpha)\,.\,Q-\\
\cos\delta^2.\,d\alpha=(m\,.\cos\alpha\,.\sin\delta-n\,.\sin\alpha)\,.\,P+(m\,.\sin\delta\,.\sin\alpha+n\,.\cos\alpha)\,.\,Q-m\,.\cos\delta.
\end{array}
\]
\noindent That which follows the equals sign is what I call \(\varepsilon\), and it would be \(=0\) only if \(m\) and \(n=0\) were, or if the star had no motion of its own at all. But \(m\) and \(n\) are most probably on average just as large as \(d\alpha\) and \(d\delta\).

In addition to the 77 stars which I mentioned in my previous letter, I have also taken, from among the stars which \textsc{Piazzi} in the first volume of his Astronomy[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{G. \textsc{Piazzi}, \textit{Lezioni elementari di astronomia etc.}, 2 vol., Palermo 1817; in German by J. H. \textsc{Westphal}, Berlin 1822 under the title: \textsc{Joseph Piazzi}, Lehrbuch der Astronomie, with a preface by \textsc{Gauss}.]}\endgroup] adduces for this investigation[\textsuperscript{9})], the 5 which \textsc{Bessel} does not have, because \textsc{Bradley} had observed them either not at all or not completely. All the others are contained among the 77 stars, or their apparent motion as given by \textsc{Piazzi} is refuted by the \textsc{Bradley}-\textsc{Bessel} catalog. For these 82 stars I have developed the coefficients of \(P\) and \(Q\), but to the stars moving so anomalously strongly, \(\mu\) Cassiop[eiae], \(d\) [40 o\textsuperscript{2}]
\clearpage\SourceLeaf{420}\HistoricalHead{415}{R}{OLBERS' CALCULATION.}
\noindent Erid[ani] and 61 Cygni I have assigned only \(\tfrac{1}{5}\), and to \textit{e} Eridani only \(\tfrac{1}{2}\), of the value of the remaining stars, and then added together the equations in which \(-\cos\delta^2.\,da\) was positive, and those in which it became negative. Thus I obtained the two equations
\[
\text{[20]}\quad\left\{\begin{array}{l@{}l}
208{,}152\,.\,P-177{,}950\,.\,Q-\phantom{0}738\overset{\prime\prime}{,}667=\Sigma\varepsilon & \quad\text{from 36 stars}\\
174{,}653\,.\,P+294{,}203\,.\,Q+1008{,}068=\Sigma\varepsilon' & \quad\text{from 46 stars}
\end{array}\right.
\]
\noindent and from these
\[
\text{[21]}\qquad\qquad A=276^0\,23\tfrac{1}{2}'\ \text{and}\ D=15^0\,9',\qquad\qquad\text{\small[\textsc{Olbers}' 1st result]}
\]
\noindent if I
\[
\text{[22]}\qquad\qquad\qquad\Sigma\varepsilon,\ \Sigma\varepsilon'=0
\]
\noindent set. The mean value of \(\varepsilon\) is \(=\pm21\overset{\prime\prime}{,}3\).

Now it is already no longer probable that \(\Sigma\varepsilon\), \(\Sigma\varepsilon'\) should be greater than \(6\varepsilon\). If one therefore sets
\[
\text{[23]}\qquad\qquad\qquad\Sigma\varepsilon=\Sigma\varepsilon'=\pm127\overset{\prime\prime}{,}8,
\]
\noindent one obtains the probable limits for \(A\) and \(D\)
\[
\text{[24]}\qquad\qquad\left\{\begin{array}{l@{\qquad}l}
A=274^0\,33' & D=17^0\,36\tfrac{1}{2}'\\
A=277^0\,45' & D=13^0\,26\tfrac{1}{2}'
\end{array}\right.
\]
I am far from considering the limits of the uncertainty of \(A\) and \(D\) to be so narrow, since I know quite well that this is only a very crude, uncertain way of determining them.

If, on the other hand, I treat the 82 equations, under the same assumptions for the 4 stars designated above, by the method of least squares, there result the two equations:
\[
\text{[25]}\quad\left\{\begin{array}{l}
+42371{,}104\,.\,P-2611{,}727\,.\,Q-\phantom{1372}842{,}546=0\\
-2611{,}727\,.\,P+35168{,}085\,.\,Q+13724{,}126=0.
\end{array}\right.
\]
\noindent These two equations give
\[
\text{[26]}\qquad\qquad A=269^0\,23'\,8'',\qquad D=68^0\,39'\,56''.\qquad\qquad\text{\small[\textsc{Olbers}' 2nd result]}
\]
This so large \(D\), by virtue of which the sun would move almost perpendicularly away from the plane of the ecliptic toward the north, seems to me somewhat improbable for the reason that in that case the motion of the \(\odot\) in the plane of the equator toward the colure of the winter solstice, which after all appears so clearly in the
\clearpage\SourceLeaf{421}\HistoricalHead{416}{L}{MOTION OF THE SOLAR SYSTEM.}
\noindent \(d\alpha\), would have to be very insignificant. In the plane of the ecliptic, according to this determination of \(D\), our sun would even move toward the colure of the summer solstice.

The final result of all my calculations will therefore probably teach nothing more than what already follows of itself, without any calculation, from the mere inspection of the \(+\) and \(-\) values of \(d\alpha\) and \(d\delta\) in the various quadrants: namely, that our sun advances approximately toward the colure of Capricorn in a northerly direction.

Forgive me, dear \textsc{Gauss}, for having chattered on to you at such length and breadth about these calculations, which lead to nothing certain. --- We must now wait and see whether your prize question has not given a more skillful astronomer occasion to arrive at a more certain result through application of the method indicated by you and of more stars. . . . .\}

\begin{center}\textsc{Gauss} to \textsc{Olbers}. Göttingen, 15 January 1822[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Gauss}'s second apex letter (method of principal axes of inertia); cf. the Remarks.]}\endgroup].\end{center}
Heartfelt thanks . . . . . . . . . . . for your last kind letter, and for the obliging communication of your interesting calculations on the proper motion of our solar system. I could not refrain from again spending some days on this subject. I have worked out somewhat further the second method, which I mentioned in my last letter, in which not the magnitude but merely the direction of the observed proper motion of the stars on the celestial sphere is used. I have, to be sure, not tied it strictly to the calculus of probability, which might also not be quite so easy; yet it does not seem improbable to me that this connection will lead precisely there. If \(PT\) on the c[elestial] sphere[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{The foot of the perpendicular dropped from the antiapex onto the great circle of the p.~m. \textsc{Gauss} calls \(Q\) on 15 January, \(T\) on 23 January, again \(Q\) on 29 January; in its place \(T\) has been put everywhere here.]}\endgroup] is perpendicular to the direction of the obs[erved] proper motion, then \(\Sigma\sin PT^2\) is to become a minimum[\textsuperscript{10})], where, however, those stars should properly be excluded for which \(PST\) is obtuse, namely if \(P\) denotes the p[oin]t from which our sun
\clearpage\SourceLeaf{422}\HistoricalHead{417}{R}{METHOD OF PRINCIPAL AXES OF INERTIA.}\HistoricalFoot{XI1.}{53}
\begin{center}
\GaussFigure{e-050}{\begin{tikzpicture}[scale=0.9,font=\sffamily\small]
\draw[thick,->] (0.05,0.06) -- (2.10,2.53);
\draw[thick,->] (2.24,2.70) -- (2.68,3.17);
\draw[thick] (2.25,2.56) -- (4.02,1.12);
\draw[thick] (0.07,0.02) -- (1.80,0.47);
\draw[thick] (2.60,0.68) -- (4.01,1.04);
\draw[fill=white] (0,0) circle (0.08);
\draw[fill=white] (2.17,2.62) circle (0.08);
\draw[fill=white] (4.08,1.06) circle (0.08);
\node[left] at (-0.05,0.05) {S};
\node[below right] at (-0.05,-0.02) {[star]};
\node[below] at (2.20,2.55) {T};
\node[above] at (4.08,1.12) {P};
\node[below right] at (3.55,1.02) {[antiapex]};
\node[rotate=50.4,above] at (1.00,1.21) {[obs.\ p.m.]};
\node[rotate=30] at (0.68,0.42) {[$\Delta\psi'$]};
\node at (2.20,0.57) {[$\chi_0$]};
\end{tikzpicture}}

[Figure 3\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The great-circle arc \(ST\) represents in Figure 3 the \textls[120]{direction} (but not the magnitude) of the observed proper motion of the star \(S\) on the celestial sphere.\par
\noindent\hspace*{3em}Instead of \(T\), \textsc{Gauss} writes \(Q\) here, cf. the second footnote S. 416.\par
\noindent\(PT=\) spherical perpendicular from the antiapex \(P\) onto the arc \(ST\);\par
\noindent\hangindent=3em\hangafter=1 \(PST=\Delta\psi'\) is an acute angle for the »favorable« stars \(S\) (S. 409), but an obtuse angle for the »unfavorable« (retrograde) stars \(S\).\par
\noindent Figure 3 illustrates the following apex definitions, in which\par
\noindent\hspace*{3em}\(n\) the number of unfavorable (retrograde) stars,\par
\noindent\hspace*{3em}\(\sum\) the summation over all stars,\par
\noindent\hspace*{3em}\(\sum(g)\) the summation over all favorable stars,\par
\noindent\hspace*{3em}\(\sum(u)\) the summation over all unfavorable stars are to be denoted:\par
\noindent\textsc{Gauss}'s 2nd apex definition (S. 416, 15 January 1822):
\[
\sum(g)\sin^2(PT)=\text{minimum}
\]
\noindent\hspace*{3em}leads to the \textsc{Gauss-Kobold-Harzer} method of principal axes of inertia (S. 417---418);\par
\noindent\textsc{Gauss}'s 3rd apex definition (1st footnote S. 420, 22 January 1822):
\[
n=\text{minimum}
\]
\noindent\hspace*{3em}leads (S. 422, 22 January 1822) to \textsc{Gauss}'s graphical counting method (S. 451);\par
\noindent\textsc{Gauss}'s 5th apex definition, soon rejected again (S. 421, formula [31]):
\[
\sum(g)\sin^2(PT)+n=\text{minimum};
\]
\noindent\textsc{Gauss}'s 6th apex definition (S. 423, formula [32], 29 January 1822; repeated in the year 1838, S. 438):
\[
\sum(g)\sin^2(PT)+\sum(u)\sin^2(SP)=\text{minimum};
\]
\noindent\textsc{Gauss}'s 8th apex definition, first mentioned by him in 1838 (S. 436, formula [44]):
\[
\sum(u)\sin^2\chi_0=\text{minimum};
\]
\noindent\textsc{Argelander}'s apex definition of 1837 (Astr. Nachr. Bd. 16 (1839), p. 45; cf. S. 433):
\[
\sum(\Delta\psi'.\,\sin\chi_0)^2=\text{minimum};
\]
\noindent\textsc{Kobold}'s apex definition (Astr. Nachr. Bd. 132 (1893), p. 314; cf. Part C, Anm. 10)):
\[
\sum\sin^2(PT)=\text{minimum}.
\]
\noindent On \textsc{Gauss}'s 1st, 4th and 7th apex definitions cf. the footnotes S. 409, S. 420 and S. 424.]}\endgroup]
\end{center}
\noindent moves away. This cannot be achieved without repeated calculation; in the first one ignores the condition entirely. The solution is then capable of much elegance on the mathematical side and is properly, mathematically speaking, the same as the determination of the 3 free axes of a body, or of the
\clearpage\SourceLeaf{423}\HistoricalHead{418}{L}{MOTION OF THE SOLAR SYSTEM.}
\noindent 3 principal axes of an ellipsoid. The sol[ution] of this problem given by others is still capable of considerable improvement, and of mine you see a sample concerning a somewhat more special case in my treat[ise] on the attraction of elliptic rings[\textsuperscript{11})]. The nature of the matter, however, entails here that the p[oin]t from which the sun comes is not yet distinguished in the solution from that to which it goes (as is also the case with yours, which does not distinguish the two opposite points). One must afterwards compare the individual stars and take as the p[oin]t to which the sun goes that p[oin]t \(P\) from which the majority of the stars move away.

I have applied the solution to 70 stars from \textsc{Bessel}'s table (which I had grouped in tens according to the decreasing magnitude of \(\Delta s\)[\textsuperscript{12})] and so omitted the 71\textsuperscript{st}) and found for the two p[oin]ts

\medskip
\noindent\hspace*{2em}[27]\hfill\(\left\{\begin{array}{l}\alpha=\phantom{+3}79^0\,40'\\[2pt]\delta=+3^0\,49'\end{array}\right.\;\left\|\;\begin{array}{r}259^0\,40'\\[2pt]-3^0\,49'.\end{array}\right.\)\hfill\parbox{4.4cm}{\footnotesize\centering [Result of the second apex definition (method of principal axes of inertia)]}
\medskip

\noindent The p[oin]ts stand out very definitely, since for them that

\medskip
\noindent\hspace*{2em}[28]\hfill\(\Sigma\sin PT^2=14{,}2\)\hfill\hspace*{6em}
\medskip

\noindent becomes, while its maxima, \(90^0\) distant from them (a[nd] from each other), become nearly equal a[nd] resp. 28,4 and 27,4.

I began the separation of the stars today, a[nd] after a rough estimate I find that among the 30 stars which have the greatest apparent motions there are 19 which approach the first, and 11 which approach the second p[oin]t, so that the latter must be regarded as the one toward which the \(\odot\) is going. I am curious how the division of all 71 will turn out, a[nd] then I shall also undertake the repetition[\textsuperscript{13})]. Should the ratio for the total number not turn out much more unequal, one may already conclude that the actual motion of the sun in space is considerably slower than the mean actual velocity of the stars. I find by a somewhat hasty calculation that, if all the stars a[nd] the sun had equal actual velocity but quite independent directions, then for a very large number of stars only about \(\frac{1}{9}\) of all should approach, on the celestial sphere, the point toward which the sun
\clearpage\SourceLeaf{424}\HistoricalHead{419}{R}{RESULT OF THE METHOD OF PRINCIPAL AXES OF INERTIA.}\HistoricalFoot{}{53*}
\noindent is going \(\Big(\)exactly: \(\frac{1}{2}-\frac{\pi}{8}\Big)\); but if the stars all had equal velocity \(=a\), \textls[120]{greater} than that of the \(\odot=1\), then in place of that fraction \(\frac{1}{2}-\frac{\pi}{8a}\) would have to be put (for \(a<1\) an entirely different formula[\(^{14}\)) {\small formula [39], S.~431}] must be taken), so that, if that fraction \(=\mu\), one could take \(\frac{\pi}{4-8\mu}\) as a kind of mean velocity of the stars[\(^{15}\))].

It seems to me remarkable that that \(\Sigma\sin PT^2\) is at the same time the sum of the squares of the smallest \textls[120]{actual} motions of the stars with which one \textls[120]{can} explain the observed ones, taking that of the \(\odot=1\); but it would become much too lengthy for my letter today to develop this in more detail[\(^{16}\))]. . . . . . .

\begin{center}\textsc{Gauss} to \textsc{Olbers}. Göttingen, 22 January 1822[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Gauss}'s third apex letter (S. 419--422); cf. the Remarks in Part C at the end of this section.]}\endgroup].\end{center}
I cannot refrain from communicating to you . . . . . something more of my further calculations on the proper motion of the stars, undertaken since sending my last letter. The tabular compilation of the observed p[roper] m[otions] did make it appear very striking to me that among 71 stars 48 move toward the south and only 23 toward the north[\(^{17}\))]. The result I had found, according to which the point to which the sun goes should even lie somewhat south of the equ[ator], thereby became somewhat suspect to me after all, and I therefore resolved first to attack the matter in an entirely different way[\(^{18}\))]:

Let \(Q\) be the point on the great circle of the celestial sphere in which the motion of a star appears, which is \(90^0\) distant from the star \textls[120]{in the sense of the motion}[\(^{19}\))]; \(P\) the point from which our sun is moving away. One easily sees that, if the star is to approach \(P\), the condition will be that \(PQ<90^0\), or, if one imagines a great circle that has \(P\) as its pole, a[nd] thus divides the spherical surface into two halves, \(Q\) must lie in that hemisphere in which \(P\) is located. Accordingly, the point is {\small [third apex definition:]} to separate all 71 points \(Q\) lying scattered over the spherical surface by a great circle as unequally as pos-
\clearpage\SourceLeaf{425}\HistoricalHead{420}{L}{MOTION OF THE SOLAR SYSTEM.}
\noindent sible[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{From this third apex definition (number of unfavorable stars \(=\) minimum) \textsc{Gauss} later (S. 422, S. 423, S. 434 and S. 445) develops his graphical counting procedure.]}\endgroup][\textsuperscript{20})]. I have contented myself {\footnotesize [fourth apex definition:]} with merely seeking the common center of gravity of all the \(Q\)'s (in the interior of the sphere)[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Gauss} later (S. 424) replaces this fourth, vectorial apex definition (center of gravity of all \(Q\)) by his seventh apex definition [34], which leads him to the \textsc{Bravais-Airy} method.]}\endgroup][\textsuperscript{21})]; the radius drawn through it, extended, will give, if not exactly, yet very nearly the \textls[120]{most advantageous} \(P\) on the sphere. In this way I find[\textsuperscript{22})]
\[
[29]\qquad\left\{\begin{array}{@{}l@{\quad}r@{}}
\text{AR of this } P\ .\ .\ .\ . & 84^0\,31'\\
\text{Declination} & -\,33^0\,50'\\
\text{Distance of that center} & \\
\text{of gravity from the center} & 0{,}38768
\end{array}\right\}\qquad
\left[\begin{array}{@{}c@{}}
\text{\footnotesize See the correction [30] in the post-}\\
\text{\footnotesize script of 23 January 1822, S. 421}
\end{array}\right]
\]
\noindent The point opposite \(P\), \textls[120]{toward which} our sun is moving, would thus lie in \(264^0\,31'\) AR a[nd] \(33^0\,50'\) N. declination, and I find (admittedly mostly only roughly) that among the 71 stars 59 approach \(P\) and only 12 move away from it[\textsuperscript{23})].

That the {\footnotesize [principal-axes-of-inertia]} method, according to which, as related in my last letter, I computed earlier, should, \textls[120]{correctly} applied, differ so much from this procedure seems to me rather improbable, a[nd] several causes can be imagined:

1. In doing so I simply took as a basis the positions {\footnotesize [\(a\), \(d\)]} of the points {\footnotesize [\textsc{Bessel}'s poles, S. 452]} which are \(90^0\) distant from each star a[nd] its \(Q\) resp., according to \textsc{Bessel}'s table, \textsc{Bradley} p. 310, and it would after all be possible that there are here and there some computational or printing errors in it.

2. In my, or rather for the most part Mr. \textsc{Schnürlein}'s, computation of the 6 quantities[\textsuperscript{24})]
\[
[29\mathrm{a}]\qquad\qquad xx,\ yy,\ zz,\ yz,\ xz,\ xy,\ \text{where}\ \left\{\begin{array}{@{}l@{}}
x=\cos a\cos d\\
y=\sin a\cos d\\
z=\sin d,
\end{array}\right.
\]
\noindent which are based on \textsc{Bessel}'s table mentioned, a computational error may well have crept in here and there, especially where a \(+\) might have been confused with \(-\) or a logarithm characteristic set down incorrectly by one unit.

3. But even if both suppositions should be unfounded, it would still be possible that the \textls[120]{first} computation by that earlier {\footnotesize [principal-axes-of-}
\clearpage\SourceLeaf{426}\HistoricalHead{421}{R}{PROVISIONAL CENTER-OF-GRAVITY METHOD.}
\noindent{\small inertia]} method, in which no star at all is yet excluded, may have given a result deviating too strongly from the truth, whereby the stars to be excluded are then themselves for the most part chosen incorrectly. In fact 23 stars are thereby designated as to be excluded, a[nd] after these had been excluded, the new computation\,[\textsuperscript{25})] gave a result for the minimum in question that no longer stood out quite so markedly as I had had it before the exclusion. I am therefore about to repeat the computation by the first {\small [principal-axes-of-inertia]} method, excluding those 12 stars\,[\textsuperscript{25})] that the other {\small [, determining the center of gravity of the \(Q\)]} method has designated.

23 January. I have carried the computation mentioned far enough to be certain that after exclusion of those stars a result comes out that approaches the one above [[29]] but little. In \textls[120]{this} one I have in the process noticed a small computational error, after the correction of which I, instead of the numbers above,
\[
\text{[30]}\qquad\qquad\left\{\begin{array}{r}86^0\,18'-34^0\,48'\\266^0\,18'+34^0\,48'\end{array}\right\}\;0{,}37814\qquad\parbox[c]{.3\textwidth}{\centering\small [Result of the fourth apex definition (center-of-gravity method) of S. 419---420]}
\]
\noindent find.

That paradox, however, is after all only apparent. The principle taken as a basis in the {\small [principal-axes-of-inertia]} method of the previous letter is in itself unobjectionable, namely
\[
\text{[30a]}\;\left\{\parbox[c]{.82\textwidth}{to choose the p[oin]t \(P\) {\small [antiapex]} on the celestial sphere such that the observed proper motions can be explained with the least expenditure of true proper motions of the stars {\small [cf. S. 409]},}\right.
\]
\noindent but the sum that is to become a minimum is properly\,[\textsuperscript{26})]\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Later, S. 423, \textsc{Gauss} rejects this fifth apex definition [31] in favor of his 6th definition [32].]}\endgroup]
\[
\text{[31]}\qquad\qquad\Sigma\,(\sin PT)^2+n,\qquad\text{\small [fifth apex definition, corrected by [32], S. 423]}
\]
\noindent where \(n\) denotes the number of stars that move away from {\small [the antiapex]} \(P\), and \(T\) the p[oin]t nearest to \(P\) in the observed direction (in my previous letter, I believe, denoted by \(Q\)\,[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Figure 3, S. 417. On the designation \(Q\) or \(T\) cf. the second footnote S. 416.]}\endgroup]) of \textls[120]{those} stars that approach \(P\). Now it involves no contradiction at all that at an \textls[120]{entirely}
\clearpage\SourceLeaf{427}\HistoricalHead{422}{L}{MOTION OF THE SOLAR SYSTEM.}
\noindent\textls[120]{different} place from the \(P\) where this sum {\small[namely \(\textstyle\sum(\sin PT)^2\)]} in its true sense is a minimum, the aggregate

\noindent\hspace*{2em}[31]\hfill\(\Sigma\,(\sin PT)^2+n\)\hfill\hspace*{4em}

\noindent becomes a minimum, insofar as one lets the same separation of the stars hold here that held for that \(P\), which, however, is not permissible. The sum in its true sense is properly a discontinuous function on the spherical surface and changes by jumps from one figure to another; namely, if one imagines the whole spherical surface divided, by the 71 great circles [drawn] through the individual stars perpendicular to their observed motion, into an enormously large number of triangles and other polygons. But it will not be hard to find the true \(P\) if one is willing to take the trouble to determine the position of some 6 or 10 of those of these 71 great circles that pass nearest to the p[oin]t found above[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{For the result of this graphical counting method see the 1st footnote S. 424. Cf. note 34) in Part C at the end of this section.]}\endgroup]. I have made a small beginning with it (\textit{w} Herculis[\textsuperscript{27})] a[nd] \textit{b} Aquilae belong to them), but doubt that I shall have time to complete this computation myself now. Presumably one or a couple more of the 12 stars mentioned above that move away from \(P\) can still be bargained away[\textsuperscript{28})]. For I am now occupied with setting up the zenith sector, which will soon be ready for observation a[nd] will claim a large part of my time. Moreover it is also to be presumed that a \(P\) computed in this way will lie little away from the one above a[nd] less than the uncertainty that must in any case remain owing to the unreliability of the observed proper motion.

Should the Society here receive no, or no adequate, prize essay[\textsuperscript{29})], I shall at some time in the future carry out this investigation myself, a[nd], when I here again come to sustained observations at the meridian circle, make the proper motion of these a[nd] other stars a special subject[\textsuperscript{30})] (as I already did for many in the year 1820).

\noindent. . . . . .
\clearpage\SourceLeaf{428}\HistoricalHead{423}{R}{GRAPHICAL COUNTING METHOD.}
\begin{center}\textsc{Gauss} to \textsc{Olbers}. Göttingen, 29 January 1822[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Gauss}'s fourth apex letter (S. 423—425); cf. the remarks in Part C at the end of this section.]}\endgroup].\end{center}

\noindent{\small[a) Sixth apex definition [32] of \textsc{Gauss}.]}

I must almost be ashamed to weary you . . . . . so often with my chatter about the proper motion of the fixed stars; but once more I must call upon your indulgence and correct an inaccuracy in my last letter [{\small 22—23 January 1822, S. 421, formula [31]}].

For on the principle of explaining the observed proper motions with the absolutely least expenditure of true proper motion of the stars themselves, if \(S\) denotes a star, \(P\) the p[oin]t from which the \(\odot\) moves away, \(ST\) the observed direction of the proper motion, \(PT\) a perpendicular on \(ST\), then it is not \(\Sigma\sin TP^2+n\) that must become a minimum, but[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{This sixth apex definition [32] recurs in \textsc{Gauss}, strikingly, under the name »Best method« in a handwritten note from February 1838 (S. 438), although \textsc{Gauss} never seems to have computed the apex according to this definition. In practice \textsc{Gauss} later (S. 465) always gives preference to the more convenient 7th apex definition [34], S. 424. — Cf. also the second footnote S. 416.]}\endgroup]

\medskip
\noindent\hspace*{\parindent}[32]\hfill\(\Sigma\sin TP^2+\Sigma\sin SP^2,\)\hfill{\small[sixth apex definition, cf. Figure 3, S. 417]}
\medskip

\noindent where the first part applies to the stars for which \(S\) is acute, the second where \(S\) is obtuse[\textsuperscript{31})].

\medskip
\noindent{\small[b) Result of the graphical counting method based on the third apex definition of S. 419.]}

Closer examination of the computed \(P\) of my last letter has shown that not 12 but 13 stars move away from this p[oin]t[\textsuperscript{32})], but that one can bargain away \textls[120]{two} if one places \(P\) in the quadrilateral[\textsuperscript{33})] whose four corners have these right ascensions and declinations on the outer c[elestial] s[phere]: (for equ[inox] 1777\textonehalf)[\textsuperscript{34})]

\begingroup\GaussNewcommand{\thefootnote}{***)}
\begin{center}
\begin{tabular}{@{}c@{\hspace{1.2em}}c@{\hspace{.6em}}c@{\hspace{1.5em}}c@{}}
[33] & \(\left\{\begin{array}{@{}l@{\;\;}r@{\;}r@{\;}c@{\;}r@{\;}r@{}}
[A] & 78^0 & 40' & \text{—} & 30^0 & 40'\\
{}[B] & 78 & 42 & \text{—} & 30 & 57\\
{}[C] & 79 & 13 & \text{—} & 31 & 9\\
{}[D] & 80 & 4 & \text{—} & 30 & 32.
\end{array}\right\}\) & \parbox{6.5em}{\centering[Result of the graphical counting method]} &
\GaussFigure{e-051}{\begin{tikzpicture}[scale=.8,font=\scriptsize,baseline=(current bounding box.center)]
\coordinate (A) at (0,0);
\coordinate (D) at (5,0.35);
\coordinate (B) at (0.12,-1.15);
\coordinate (C) at (1.6,-1.95);
\coordinate (E) at (0.4,-3.3);
\draw[thick] (A)--(D)--(C)--(B)--cycle;
\draw[dotted,thick] (B)--(E);
\foreach \p in {A,B,C,D} \draw[fill=white] (\p) circle (2.5pt);
\node[above left] at (A) {[A]};
\node[above right] at (D) {[D]};
\node[left] at (B) {[B]};
\node[below] at (C) {[C]};
\path (A)--(D) node[midway,above,sloped] {[\SourceUncertain{\(\delta\)}{3} Cygni]};
\path (D)--(C) node[midway,above,sloped] {[\SourceUncertain{\(\chi\)}{x} Herculis]};
\path (B)--(C) node[midway,above,sloped] {[\(\tau\) Cygni]};
\path (B)--(E) node[midway,above,sloped] {[\SourceUncertain{m}{\(\mu\)} Tauri]};
\node at (1.8,-3.85) {\small[Figure 4\,\footnotemark]};
\end{tikzpicture}}
\end{tabular}
\end{center}
\GaussNewcommand{\thefootnote}{[***)}\footnotetext{In Fig. 4 one must place the antapex \(P\) in the interior of the quadrilateral \(ABCD\) on the celestial sphere if as few stars as possible (11 of 71) are to move away from it. Cf. \textsc{Gauss}'s drawing, S. 451.]}\endgroup
\clearpage\SourceLeaf{429}\HistoricalHead{424}{L}{MOTION OF THE SOLAR SYSTEM.}
\noindent From \textls[120]{no} point of the celestial sphere do fewer than 11 stars seem to move away[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The final result of the graphical counting method built on the 3rd apex definition (S. 420, first footnote), to be explained in note 34), consists in the antapex \(P\) lying inside the quadrilateral on the celestial sphere defined (S. 423) by [33] and illustrated in Figure 4. Cf. the parallel passage S. 435, \textsc{Encke}'s gloss S. 445, \textsc{Gauss}'s reply S. 446 and \textsc{Gauss}'s drawing S. 451.]}\endgroup]. Those are:
\[
\text{[33\,a]}\quad\left\{\begin{array}{c}
\text{\(w\) Herculis, 33 Virginis, \(\chi\) Draconis, \(z\) Sagittae, \(b^1\) Cygni,}\\
\text{54 Piscium, \(\sigma\) Draconis, \(\beta\) Virginis, \(\varepsilon\) Eridani, \(\delta\) Eridani, \(\tau\) Ceti[\textsuperscript{35})].}
\end{array}\right.
\]
\noindent{\small [c) Seventh apex definition, method of \textsc{Gauss-Bravais-Airy}.]}

Moreover, the method of my \textls[120]{last} letter[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{By »method of my last letter« \textsc{Gauss} in this letter designates his first vectorial or center-of-gravity method of S. 420, namely the search for the »center of gravity of all \(Q\)'s« designated there as the fourth apex definition. Cf. note 21) in Part C at the end of this section.]}\endgroup] is capable of great further improvement, by which it will probably in the end be the \textls[120]{genuine} one and the one most naturally to be connected with the calculus of probabilities[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Gauss} expresses himself neither here nor later on the minimum principle underlying his 7th apex definition [34]; the posthumous papers too contain no hints whatsoever about it. Cf. on this note 36) in Part C at the end of this section. --- On the practical execution cf. S. 465.]}\endgroup]. At the same time it then recommends itself by its great simplicity. The essentials would be as follows[\textsuperscript{36})]:

Let \(x\), \(y\), \(z\) be the three coordinates of the p[oin]t \(P\) on the spherical surface (thus \(xx+yy+zz=1\)); further let \(a\), \(b\), \(c\) be the coordinates of a star and \(A\), \(B\), \(C\) the coordinates of the p[oin]t lying \(90^0\) from the star in the direction of the observed proper motion (all 6 on the spherical surface). One determines \(\xi\), \(\eta\), \(\zeta\) from the equations[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\endgroup]
\[
\text{[34]}\qquad\left\{\begin{array}{r@{\;}c@{\;}l}
\Sigma A&=&\phantom{-}\xi.\Sigma(bb+cc)-\eta\Sigma ab-\zeta\Sigma ac\\
\Sigma B&=&-\xi\Sigma ab+\eta\Sigma(aa+cc)-\zeta\Sigma bc\\
\Sigma C&=&-\xi\Sigma ac-\eta\Sigma bc+\zeta\Sigma(aa+bb).
\end{array}\right\}\qquad\text{\small\begin{tabular}{c}[\textsc{Gauss}'s seventh\\apex definition]\end{tabular}}
\]
\indent Then one has
\[
\text{[35]}\qquad x=\frac{\xi}{\surd(\xi\xi+\eta\eta+\zeta\zeta)},\quad y=\frac{\eta}{\surd(\xi\xi+\eta\eta+\zeta\zeta)},\quad z=\frac{\zeta}{\surd(\xi\xi+\eta\eta+\zeta\zeta)}.
\]
\noindent If all the stars, whose number \(=m\), were uniformly distributed over the c[elestial] sphere, then
\[
\text{[36]}\qquad\qquad\Sigma ab=\Sigma ac=\Sigma bc=0
\]
\clearpage\SourceLeaf{430}\HistoricalHead{425}{R}{METHOD OF GAUSS --- BRAVAIS --- AIRY.}\HistoricalFoot{XI1.}{54}
\noindent and
\[
\mbox{[37]}\hspace{6em}\Sigma(bb+cc)=\Sigma(aa+cc)=\Sigma(aa+bb)=\tfrac{2}{3}m
\]
\noindent would hold, and then the p[oin]t \(P\) would come out as the method of my last letter[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{See the second footnote S. 424.]}\endgroup] gives it, which simply sets \(\Sigma A\), \(\Sigma B\), \(\Sigma C\) proportional to \(x\), \(y\), \(z\)[\textsuperscript{37})]; but this assumption is not permissible, if only because our catalog does not include the southern stars invisible in Europe, and may also be relatively too scanty for those that rise \textls[120]{little} above our horizon. My son is gradually to compute, for his practice, the six sums \(\Sigma(bb+cc)\) etc., a[nd] then, since I already have \(\Sigma A\), \(\Sigma B\), \(\Sigma C\), I shall improve the result once more. The quotient
\[
\mbox{[38]}\hspace{8em}\frac{\surd(\xi\xi+\eta\eta+\zeta\zeta)}{m}\hspace{8em}\mbox{[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup]}
\]
\noindent\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{By \(m\) \textsc{Gauss} denoted on S. 424 and in formula [37] the number of stars. In formula [38], on the other hand, the denominator \(m\) is, judging from the context, presumably meant to have another meaning, which \textsc{Gauss} does not state here. Also in the copy of his above letter mentioned in the next footnote, made at \textsc{Gauss}'s instigation and presumably also further used by himself, \textsc{Gauss} leaves the denominator \(m\) in formula [38] unchanged.]}\endgroup will then at the same time serve to compare the mean velocity of the fixed stars with that of our sun[\textsuperscript{38}) \begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{To a copy, made at his own instigation in July 1826 and mentioned S. 431, 3rd line from the top, of his first four »apex letters« to \textsc{Olbers} from the winter 1821---22, printed above (S. 408---425), \textsc{Gauss} later, namely in July 1826 and in February 1838 at the earliest respectively, appended two further notes, which are printed further below (S. 431 and S. 440) at the places corresponding to the two latter dates.]}\endgroup]. . . . . . . .

\begin{center}\textsc{Olbers} to \textsc{Gauss}. Bremen, 2 February 1822[\begingroup\GaussNewcommand{\thefootnote}{\textdagger)}\footnotemark\GaussNewcommand{\thefootnote}{[\textdagger)}\footnotetext{With this letter \textsc{Olbers} answers \textsc{Gauss}'s 2nd, 3rd and 4th apex letters, S. 416---425, cf. the remarks in Part C at the end of this section.]}\endgroup].\end{center}
\{You have . . . . . given me very great pleasure by your 3 last letters. I have read them with as much interest as instruction, and it is extremely agreeable to me to have, to a certain extent, occasioned you to investigate this so important matter. After the latest modification of your method nothing more seems to me to be left to wish for, both as regards the ease of the computation and the certainty of the result to be attained.
\clearpage\SourceLeaf{431}\HistoricalHead{426}{L}{MOTION OF THE SOLAR SYSTEM.}
\noindent I hope you will give us these investigations in print \textls[120]{in any case}, even if, as I now hardly believe after all, a not unworthy treatise should come in on the prize question of the Society {\footnotesize[S.~405]}. You will perhaps be able to connect these investigations, as an example, with your so eagerly awaited new presentation of the calculus of probabilities.

\textsc{Herscheln} seems after all, in his \textls[120]{second} paper on the proper motion of our sun {\footnotesize[S.~449, footnote]}, to have had in mind an idea similar to the one on which your first method[\textsuperscript{39})] was founded: only, to be sure, the execution failed. In general I consider old H[\textsc{erschel}] a good mathematical mind, who however lacked all scientific training far too much. His, so to speak, natural mathematics for the most part guided him correctly.

I would gladly offer your son my help and take over a part of the calculations necessary for forming the 6 sums \(\Sigma(bb+cc)\) etc., if I were not just now otherwise occupied. . . . . . .\}

\begin{center}\textsc{Gauss} to \textsc{Bessel}. Göttingen, 15 November 1822[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{On this letter of \textsc{Gauss} cf. the remarks in Part C at the end of this section.]}\endgroup].\end{center}
Three years ago our Society set the determination of the direction of the motion of our solar system as a prize question[\textsuperscript{40})] {\footnotesize[S.~405]}; the deadline has expired and nothing has been received. Last winter I myself undertook investigations on it[\textsuperscript{41})], but mentioned nothing of them to you[\textsuperscript{42})], because I considered it possible that you would honor us with a paper[\textsuperscript{43})], and did not wish to anticipate you. In future I will therefore take up this work again[\textsuperscript{44})], but only when I have more time, and then I also wish first to determine anew all the observed proper motions[\textsuperscript{45})], for which I must first get back into continuous observing, which can hardly happen before 1824. Very much is of course already to be found in my observations of 1820, most of which, however, has not yet been computed. Perhaps you will soon support me in this with your observational results. In the treatment I have taken a particular
\clearpage\SourceLeaf{432}\HistoricalHead{427}{R}{BESSEL'S STANDPOINT.}\HistoricalFoot{}{54*}
\noindent path[\textsuperscript{46})], and the proper motion of the sun does seem to show itself fairly pronouncedly. For the moment, however, my own investigations and their results, which as far as I remember are not entirely uninteresting, have become quite foreign to me.

\begin{center}\textsc{Bessel} to \textsc{Gauss}. Königsberg, [undated, winter 1822/1823\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{On this letter of \textsc{Bessel} cf. the remarks in Part C at the end of this section.]}\endgroup].\end{center}
\noindent\hspace*{\parindent}\SourceUncertain{[}{\{}. . . . . . That no answer to your{\textbullet}prize question {\small[S. 405]} has been received will be easy to get over, if you are thereby induced to investigate this subject yourself. In working on the \textit{Fund}[\textit{amenta}] \textit{Astr}[\textit{onomiae}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{For the citation of \textsc{Bessel}'s \textit{Fundamenta Astronomiae} see S. 411, second footnote.]}\endgroup] I had the intention of working out a more exhaustive paper on the proper motions, or rather of attempting one; but on closer consideration it seemed to me that the \textls[120]{small} motions ought not to be drawn into the calculation until all doubts about constant differences between the compared catalogs had been removed; --- such doubts, however, I did in fact have, and found them confirmed by the fact that the right ascensions gave a different precession from the declinations, for which a reason has later become known which I did not then consider possible, since I relied too firmly on the agreement of the fundamental catalogs of Greenwich and Palermo. --- I therefore believed I might consult \textls[120]{only} the larger proper motions, since a difference of a few seconds produces at least no \textls[120]{total} change in these; these, however, did not reveal to me any region of the sky that would be much more favorable to the concurrence than the others, and therefore I contented myself with reporting this result. --- It is indeed not difficult to find that point which gives the maximum of the projections of the motions onto the great circles drawn to the stars[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Bessel} apparently has in mind \textsc{Gauss}'s 1st definition of the apex from S. 409.]}\endgroup]; --- but without having sought it out more closely, I do not believe, after plotting on a globe the determination of the poles given in the \textit{Fundamentis}[\textsuperscript{**})], that the maximum would differ so greatly from the minimum that motion in \textls[120]{one} direction would follow from it with great probability. --- All the more gratifying
\clearpage\SourceLeaf{433}\HistoricalHead{428}{L}{MOTION OF THE SOLAR SYSTEM.}
\noindent will it be to me, however, if your more precise investigations, which probably start from quite different points of view, teach me better. . . . . . . .\}

\begin{center}\textsc{Olbers} to \textsc{Gauss}. Bremen, 30 May 1823[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{On these letters of \textsc{Olbers} cf. the remarks in Part C at the end of this section.]}\endgroup].\end{center}
\noindent\hspace*{\parindent}\{. . . . . Your letters {\small[S. 408---425]} . . . . on the proper motion of our sun I have searched out again and read once more with much interest and much instruction. There are 4 in all. You have only to command \textls[120]{when} and \textls[120]{where} I should send them[\textsuperscript{47})].

In my investigations on this subject at that time {\small[S. 406---416]} I was led to go through more closely the \textsc{Bradley} star catalog given by \textsc{Bessel} in the \textit{Fund}[\textit{amenta Astronomiae}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{For the citation of \textsc{Bessel}'s \textit{Fundamenta Astronomiae} see S. 411, second footnote.]}\endgroup], and especially its comparison with that of \textsc{Piazzi}, and it then struck me that the \textls[120]{negative} differences of the two catalogs so greatly predominate at all points of right ascension[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{In \textsc{Bessel}'s catalog comparison (\textsc{Piazzi-Bradley}) of 71 stars, printed on S. 453---454, one finds in column 4 under \(\Delta\alpha\) and \(\Delta\delta\) respectively 43 and 47 minus signs and only 28 and 24 plus signs respectively. On the systematic catalog errors cf. the parallel passages S. 427 (\textsc{Bessel}), S. 430 (\textsc{Olbers}) and S. 444 (\textsc{Gauss}).]}\endgroup]. This surely indicates that the precession derived by \textsc{Bessel} from a definite number of the stars common to both catalogs is probably still somewhat too small. Even if the constant error of all proper motions of the fixed stars arising from this has no very noticeable influence on the direction of the motion of our sun to be found from them, I nevertheless believe that everything could in the end be brought into still better harmony if this circumstance could be removed. . . . .\}

\begin{center}\textsc{Olbers} to \textsc{Gauss}. Bremen, 11 October 1823[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup].\end{center}
\noindent\hspace*{\parindent}\{I take the opportunity, . . . . . . . . . . . to send you back, enclosed, in accordance with your request, your excellent 4 letters concerning the proper motion of our sun: but on \textls[120]{the express condition} that you without fail hand all 4 of them back to me after having made use of them. My calculations on this subject I have
\clearpage\SourceLeaf{434}\HistoricalHead{429}{R}{APPLICATION TO COMET ORBITS.}
\noindent not continued further, since they can retain no value if the whole is treated by you according to your more perfect method. I should like for once to see in practice, by an actual trial, \textls[120]{how precisely} the direction of the motion of our sun could be determined from the proper motions of the fixed stars by some method or other, if this trial did not require all too extensive and tedious calculations.

For if one supposed that all the 125 comets whose orbits have now been computed passed through their perihelion at the same instant, e.g. 1 Jan. 1824, \(0^{\mathrm{h}}\), and one now computed, for one and the same moment of time 60 or 80 days after this perihelion, the geocentric place and the geocentric apparent hourly motion of each of these comets, one would then be able to see how precisely the direction of the motion of our earth, which during one hour may without hesitation be regarded as rectilinear, could be recovered again from a definite number or from all 125 of these hourly motions. The case would at least, it seems to me, be completely analogous to that in which we find ourselves with regard to our sun in relation to the fixed stars, only that with the latter the certainly very frequent errors and unreliabilities in the stated proper motions also come into consideration. . . . . . .\}

\begin{center}\textsc{Gauss} to \textsc{Olbers}. Göttingen, 2 November 1823.\end{center}
\noindent\hspace*{\parindent}. . . . . . . . Further, I have to thank you for kindly communicating the letters on the proper motion of the fixed stars: if you attach any value to them, I shall return them to you shortly[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Only in July 1826, prompted by a letter of reminder from \textsc{Olbers} (S. 430), did \textsc{Gauss} get round to having his first four apex letters (S. 408—425) copied and to sending the original letters back to \textsc{Olbers}, cf. S. 431, 1st footnote.]}\endgroup]. Your parallel with the geocentric motions of comets is ingenious and apt, and it would always be interesting to demonstrate in actual fact from them what the calculus of probabilities teaches a priori. . . . . . . .
\clearpage\SourceLeaf{435}\HistoricalHead{430}{L}{MOTION OF THE SOLAR SYSTEM.}
\begin{center}\textsc{Gauss} to \textsc{Bessel}. Göttingen, 5 November 1823[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{On the correspondence of 1823 and 1826 cf. the remarks in Part C at the end of this section.]}\endgroup].\end{center}
\noindent\hspace*{\parindent}. . . . . . . . . . . I intend, as soon as leisure and serenity of mind permit, to develop my investigations on the proper motion of our solar system further. In the application, however, I would rather exclude \textsc{Piazzi}'s catalogue[\textsuperscript{48}]), partly because the comparison of new observations with \textsc{Bradley} in itself gives greater precision, partly because \textsc{Piazzi}'s observations are not entirely satisfactory for the very reason that the year of the individual determinations is unknown {\small[Parallel passage S. 435, Z. 6 v. u.]}. I should like, as far as circumstances permit, to observe anew myself all stars whose annual proper motion exceeds \(0\overset{\prime\prime}{,}5\) (about 71 of them)[\textsuperscript{49})], but I shall gratefully acknowledge it if you would at some convenient time communicate to me the results of what you yourself have determined in this respect. . . . . . .

\begin{center}\textsc{Olbers} to \textsc{Gauss}. Bremen, 12 June 1826[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup].\end{center}
\{. . . . . . . . May I remind you, dear \textsc{Gauss}, to send me back at some convenient time, \textls[120]{that is, if you no longer need them}, your two letters on the proper motion of our sun[\textsuperscript{47})]? Since now, after \textsc{Bessel}'s investigations, the precession must be taken to be larger, this has no insignificant influence on the results of our[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Olbers}' computational results are given on page 413 and page 415 under [10], [14], [21] and [26].]}\endgroup] calculations, since the magnitude and direction of the proper motion of the fixed stars now change very noticeably. . . . . . . . . .\}

\begin{center}\textsc{Gauss} to \textsc{Olbers}. Göttingen, 14 July 1826[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup].\end{center}
For a long time . . . . I searched in vain for the letters to which your friendly kindness attaches such value that you ask for them back[\textsuperscript{47})]. I knew that I had kept them carefully, indeed I remembered having seen them not so very long ago, but I could find them nowhere. At last, together with some other papers relating to the proper
\clearpage\SourceLeaf{436}\HistoricalHead{431}{R}{FORMULA FOR THE NUMBER OF »UNFAVORABLE« STARS.}
\noindent motions of the stars, I found them a few days ago in \textsc{Bessel}'s \textit{Bradley}; since the matters had become unfamiliar again even to me, I hastened to have the most important parts copied[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{As G. mentions in his letter to \textsc{Olbers} of 14 July 1826 (S. 431 Z. 3 v. o.), in July 1826, before returning these letters to \textsc{Olbers}, he had all the passages concerning the apex computation, printed on S. 408 to S. 425, copied from his first four »apex letters« to \textsc{Olbers} of 18 December 1821 and 15, 22 and 29 January 1822, which he had asked to have back in the year 1823. This copy was found in \textsc{Gauss}'s posthumous papers and bears, in \textsc{Gauss}'s hand, two subsequent notes which do not occur in the original letters. These notes, which are not dated, are printed only here and on S. 440 respectively, because they cannot have been written before July 1826 and February 1838 respectively.]\par [The first note, printed above (S. 431—432), is a footnote placed by \textsc{Gauss} beneath the copy of his letter of 15 January 1822, on the words »an entirely different formula be taken« of that letter (S. 419, line 3 v. o.).]}\endgroup] and was already about to send them to you by post when Mr.~\textsc{Kraut} came to me and offered to take along whatever I might wish to send to you. So I hand over to him these letters, and at the same time your copies, most kindly lent to me, of \textsc{Krayenhof}[\textsc{f}]\textsc{'s} \textit{Précis}[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{C. R. T. v. \textsc{Krayenhoff}, \textit{Précis historique des opérations géodésiques et astronomiques faites en Hollande,} la Haye 1815.]}\endgroup] a[nd] \textsc{Müller}'s map, with most obliged thanks. . . . . . . . .

\bigskip
\begin{center}\rule{.85\textwidth}{.4pt}\end{center}
\begin{center}\begin{minipage}{.82\textwidth}\small\noindent [A subsequent handwritten note without date, perhaps composed in 1826, to the letter sent to \textsc{Olbers} on 15 January 1822, concerning a formula [39] or [47] for the \textit{number of »unfavorable«} (i.e. approaching the apex) \textit{stars} in the case of a \textit{predominant} peculiar velocity of the sun\,\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup.]\end{minipage}\end{center}
\begin{center}\rule{.85\textwidth}{.4pt}\end{center}

This formula is

\medskip
\noindent\hspace*{1.5em}[39]\hfill$\dfrac{1}{2}-\dfrac{1}{4}\cdot\cos\varphi-\dfrac{\varphi}{\mathbf{2}.\sin\varphi}$,\hfill\begin{tabular}[c]{@{}l@{}}\small[corrected by\\\small[47], S. 437\,\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\endgroup]\end{tabular}\begingroup\GaussNewcommand{\thefootnote}{[***)}\footnotetext{A parallel passage in \textsc{Gauss}'s letter to \textsc{Argelander} of 16 February 1838 (S. 437, formula [47]) gives the following information: in [39] the denominator of the last term is to be corrected to \(\mathbf{4}\sin\varphi\); by formula [39] or [47] \textsc{Gauss} represents the percentage \textit{number of »unfavorable«} (i.e. approaching the apex) \textit{stars} (Fig. 1, S. 409), thus the \textit{probability of retrograde motions}, for the \SourceUncertain{I}{1}deal case that all stars are distributed \textit{uniformly} over the celestial sphere and have a peculiar velocity of \textit{equal} linear magnitude \(a=\sin\varphi\) and random direction in space, the peculiar velocity of the sun being set equal to one. \textit{Assumption:} \(a\leqq 1\). For a \textit{derivation} of \textsc{Gauss}'s formula [39] or [47] see the Anm. 15) belonging to S. 419 in Part C at the end of this section; in it \textsc{Gauss}'s formula [41] overleaf also appears as an intermediate result.]}\endgroup
\clearpage\SourceLeaf{437}\HistoricalHead{432}{L}{MOTION OF THE SOLAR SYSTEM.}
\noindent if

\noindent\hspace*{2em}[40]\hfill\(a=\sin\varphi.\)\hfill\hspace*{4em}\null

If \(A\) is the distance of the point {\small [apex]} from the star, then

\noindent\hspace*{2em}[41]\hfill\(\left\{\begin{array}{ll}n\cdot\left(\dfrac{1}{2}-\dfrac{\sin A}{2a}\right) & \text{die Anzahl solcher sich {\small [dem Apex]} nähernder,}\\[2ex] n\cdot\left(\dfrac{1}{2}+\dfrac{\sin A}{2a}\right) & \text{sich entfernender Sterne.}\end{array}\right.\)\hfill\null

{\small [There then follows in \textsc{Gauss}'s manuscript, below formula [41], the further remark in red ink :]\par}
\begin{center}See the note at the end.\end{center}
{\small [The note to which \textsc{Gauss} refers here he placed at the end of the copy of the letter of 29 January 1822, since there was no more room earlier in the copy; it was --- as appears from the mention of \textsc{Argelander}'s paper of the year 1837 --- composed only after its appearance and receipt (February 1838, according to S. 433) and is accordingly printed only at a later place --- S. 440.]\par}
\begin{center}\rule{4.5cm}{0.4pt}\end{center}
\clearpage\endgroup

\let\[\GaussFitDisplay
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{438}\HistoricalHead{433}{R}{REPORT TO ARGELANDER.}\HistoricalFoot{XI1.}{55}
\begin{center}\large [III) PIECES FROM PUBLICATIONS, LETTERS AND NOTES FROM THE YEARS 1838 TO 1850 (S. 433—450).]\end{center}

\begin{center}\textsc{Gauss} to \textsc{Argelander}. \quad Göttingen, 16 February 1838[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Since the original of this letter no longer exists, the text of the letter published in the \textit{Astronomische Nachrichten}, Bd. 183, No. 4380, December 1909, pages 185—188 is printed here \textls[120]{without comparison with the original letter}. Cf. the remarks in Part C at the end of this section.]}\endgroup].\end{center}

For the gift which you have made me with your paper on the motion of the solar system[\textsuperscript{50})\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Fr. Argelander}, \textit{Über die eigene Bewegung des Sonnensystems, hergeleitet aus den eigenen Bewegungen der Sterne} (read 3 February 1837), Mémoires présentés à l'Académie des Sciences de St. Pétersbourg par divers savants, Petersburg 1837, S. 561—605. For corrections to this work see Note 50) in Part C at the end of this section; for \textsc{Argelander}'s definition of the apex see S. 417 below; for his result S. 450; for his supplement in the \textit{Astr. Nachr.}, S. 437, 3rd footnote; for \textsc{Gauss}'s disparaging criticism S. 441.]}\endgroup], and for your kind letter, I owe you my most sincere thanks. The former I have read with great pleasure: I do not believe that you have a single reader who takes a livelier interest in the subject than I. I believe I cannot better prove my interest to you than by adding something of my own earlier attempts on the same question.

You know that in 1819 (at my instigation) the same investigation had been set by the Society o[f] S[ciences] here as a prize question {\footnotesize [S. 405]}[\textsuperscript{51})]. The deadline was Michaelmas 1822. Partly with the intention of orienting myself in advance in this field, so as to be able to judge thoroughly any competing papers that might come in, partly through another external occasion[\textsuperscript{52})], I occupied myself at the beginning of this year 1822 with computations on it, according to the data then available; I arrived at a not inconsiderable number of \textls[120]{different} methods by which the problem could be treated, and with respect to several of them I carried out the computation at least provisionally[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Of \textsc{Gauss}'s results for the apex, the following from January 1822 are known; they}\endgroup]. Much of [the] investigations of mine of that time
\clearpage\SourceLeaf{439}\HistoricalHead{434}{L}{MOTION OF THE SOLAR SYSTEM.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\noindent all rest on the 71 \textsc{Bessel} stars (S. 453---454) and hold for the equinox 1777,5:\par\smallskip\noindent{\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{c|c|c|c|c|c}\hline\hline
Method & Stars & R.A. & Decl. & Reference & Unfavorable\\\hline\hline
\(\left.\begin{tabular}{@{}c@{}}Method of principal axes of inertia\\(\textsc{Kobold-Harzer})\end{tabular}\right\}\) & \(\left\{\begin{tabular}{@{}c@{}}70\\49\end{tabular}\right.\) & \begin{tabular}{@{}c@{}}\(259^0\,40'\)\\\(261^0\,22'\)\end{tabular} & \begin{tabular}{@{}c@{}}\(-\,3^0\,49'\)\\\(-\,1^0\,24'\)\end{tabular} & \begin{tabular}{@{}c@{}}[27], S. 418\\Note 13), in Part C\end{tabular} & \begin{tabular}{@{}l@{}}23 of 71\\?\end{tabular}\\
Center of gravity of the \(Q\) & 71 & \(266^0\,18'\) & \(+\,34^0\,48'\) & [30], S. 421 & 13 of 71\\
Method of principal axes of inertia & 59 & ? & ? & Note 13), in Part C & ?\\
Drawing S. 451 & 71 & \multicolumn{2}{c|}{\(\left\{\begin{tabular}{@{}c|c@{}}\multicolumn{2}{c}{Quadrilateral at}\\\(259^0\,10'\) & \(+\,30^0\,50'\)\end{tabular}\right\}\)} & \(\left\{\begin{tabular}{@{}c@{}}[33], S. 423\\and [42], S. 435\end{tabular}\right\}\) & \textit{11} of 71\\
\multicolumn{6}{c}{To this is added in April 1838, as the final result from \textsc{Argelander}'s 390 Åbo stars (equinox 1792,5)}\\
\textsc{Bravais-Airy} & 390 & \(\mathit{261}^0\,\mathit{51}'\) & \(+\,\mathit{27}^0\;\;\mathit{6}'\) & [63], S. 444 & 77 of 390]
\end{tabular}}}\endgroup
\noindent I communicated to Dr. \textsc{Olbers} in letters {\small[S. 408---425]}, so to speak immediately as they arose: but unfortunately most of my papers on it either have not been preserved, or at least cannot be found now. I was soon compelled by other business to break off these investigations, which in any case I then regarded only as provisional ones[\textsuperscript{53})], and my intention remained to observe anew myself, only later, all stars of larger proper motions, thus to carry out a work similar to the one you have carried out in Helsingfors. But of course in the press of other work I have not been able to find the leisure, a[nd] your observations now make it superfluous as well. But certainly I would myself have worked up these observ[ations] of yours for the purpose in question as soon as feasible, if you had not anticipated me.

From the few notes on my earlier computations that are now at hand, I will cite at least one, which is based on the most artless method[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Gauss} now describes to \textsc{Argelander} his graphical counting method known from the 3rd and 4th apex letters (S. 422 and S. 423).]}\endgroup] of all and which at the same time has the greatest perspicuity.

If the sun moves toward the point \(Q\) of the celestial sphere, then (although for each individual star the composite result of this motion and of its actual motion always admits an apparent motion in any direction) nevertheless among a large number the stars must predominate that (apparently) move away from the point \(Q\), and that point has the greatest claim to count as \(Q\) from which the greatest number move away[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Here, as well as S. 435, line 14 from the top, \textsc{Gauss} formulates his third definition of the antiapex (minimum number of unfavorable stars) still more sharply than in his 3rd apex letter to \textsc{Olbers} (S. 420, first footnote).]}\endgroup].
\clearpage\SourceLeaf{440}\HistoricalHead{435}{R}{RETROSPECT ON THE RESULTS OF THE YEAR 1822.}\HistoricalFoot{}{55*}
If \(S\) is the place of a star, and \(SS'\) an element of its apparent motion, then evidently the great circle through \(S\) that is normal to \(SS'\) divides the spherical surface into two halves, of which the one contains the points from which \(S\) moves away, the other those which \(S\) approaches. If one draws these great circles for all the stars in question (71[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{For the small ranking list of these 71 \textsc{Bessel} stars see page 453—454.]}\endgroup] in my work), the whole spherical surface is thereby divided into an enormously large number of figures (triangles and other polygons); within each figure all points are indifferent insofar as the number of stars that move away from them (I call them \textls[120]{favorable} stars) is the same. Now it is of course impossible to carry out this figuration for the \textls[120]{whole} spherical surface, but for a moderate piece it is done very easily. At that time I made such a drawing {\small[S. 451—452]} for the region to which the result[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Namely the result of the center-of-gravity method [30], S. 421: R.A. \(266^0\,18'\), Decl. \(+\,34^0\,48'\).]}\endgroup] of one of my other methods had placed the point \(Q\) {\small[apex]}, and here that figure could now easily be found for which the smallest number of unfavorable stars[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{See the last footnote S. 434.]}\endgroup] holds. This is the quadrilateral whose corners are determined by the following numbers[\textsuperscript{54})\begingroup\GaussNewcommand{\thefootnote}{\textdagger)}\footnotemark\GaussNewcommand{\thefootnote}{[\textdagger)}\footnotetext{The quadrilateral given in [42] holds for the apex, and therefore lies diametrically opposite on the celestial sphere to the quadrilateral valid for the antiapex shown in Figure 4, S. 423.]}\endgroup]
\[
[42]\quad\left\{\begin{array}{l@{\quad}r@{\,}r@{\;}r@{\qquad}r@{\,}r@{\;}r@{\qquad}l}
{[}\mathrm{A}'{]} & \alpha= & 258^0 & 40' & \delta= & 30^0 & 40' & \text{properly position}\\
{[}\mathrm{B}'{]} & & 258\phantom{^0} & 42\phantom{'} & & 30\phantom{^0} & 57\phantom{'} & \text{for }1777\tfrac{1}{2}\\
{[}\mathrm{C}'{]} & & 259\phantom{^0} & 13\phantom{'} & & 31\phantom{^0} & 9\phantom{'} & \text{hence for 1800 the right ascension}\\
{[}\mathrm{D}'{]} & & 260\phantom{^0} & 4\phantom{'} & & 30\phantom{^0} & 32\phantom{'} & \text{about \(13'\) greater.}
\end{array}\right.
\]
You will note with pleasure how close this determination from 71 stars (and from properly uncertain data, since one does not know for which year \textsc{Piazzi}'s positions hold {\small[parallel passage S. 430, l. 8 from top]}) comes to yours {\small[\(260^0\,50\overset{\prime}{,}8+31^0\,17\overset{\prime}{,}3\) (1800,0), S. 450]} from 390, and that the difference falls far below the limits of uncertainty set by you; for that polygon 11 stars are unfavorable and 60 favorable, the former are[\textsuperscript{55})\begingroup\GaussNewcommand{\thefootnote}{\textdagger\textdagger)}\footnotemark\GaussNewcommand{\thefootnote}{[\textdagger\textdagger)}\footnotetext{In the small ranking list of the 71 \textsc{Bessel} stars used by \textsc{Gauss} in the year 1822 (S. 453—454)}\endgroup]
\[
[43]\qquad\left\{\begin{array}{l}
\phantom{54\ }\text{\(w\) Herculis, 33 Virginis, \(\chi\) Draconis, \(z\) Sagittae, \(b^1\) Cygni,}\\
\text{54 Piscium, \(\sigma\) Draconis, \(\beta\) Virginis, \(\varepsilon\) Eridani, \(\delta\) Eridani, \(\tau\) Ceti.}
\end{array}\right.
\]
\clearpage\SourceLeaf{441}\HistoricalHead{436}{L}{MOTION OF THE SOLAR SYSTEM.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{the eleven unfavorable stars listed in [43] appear under the rank numbers 20, 52, 51, 53, 67 and 59, 6, 30, 19, 25 and 5 and are marked in the 7th column by a U. Cf. the parallel passage [33 a], S. 424 and the last footnote S. 454.]}\endgroup In the vicinity there occur polygons with 12, 13, 14, 15 to 16 unfavorable stars[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. \textsc{Gauss}'s drawing, S. 451---452.]}\endgroup], a[nd] I do not believe that a second one with 11, still less with 10 etc., exists anywhere.

This result is one of those that I had at that time {\footnotesize[S. 423---424]} communicated to \textsc{Olbers}[\textsuperscript{56})].

These 71 stars, by the way, are not entirely identical with the 71 of your 1st and 2nd class, for \(b^1\) Cygni belongs in your list to the third; which other star not contained among those has come into your 71 in its place, or whether perhaps several more are interchanged, I have not yet ascertained, since searching them out is rather time-consuming. Among \textls[120]{your} 71 stars, moreover, 12 are entered with angles over 90 degrees (for \(\psi'-\psi\)), which means the same as when I call them unfavorable with respect to the place of your \(Q\). There would be 13 if I count \(b^1\) Cygni in as well. The 2 that I have fewer there are \(\chi\) Herculis and \(\eta\) Serpentis. For \(\chi\) Herculis the cause lies in the small difference of the data and of our respective results for {\footnotesize[the apex]} \(Q\). For \(\eta\) Serpentis, on the other hand, as I found on recomputing, it lies in a computational error in your table. You put (your No. 424) {\footnotesize[the position angle of the proper motion]} \(\psi=317^0\,52'\), whereas the correct value is \(222^0\,8'\) {\footnotesize[S. 460]}, hence \(\psi'-\psi\) is not \(-155^0\,14'\), but \(-59^0\,30'\).

I will further remark that it would be more natural to make not the number of the unfavorable stars, but
\begingroup\GaussNewcommand{\thefootnote}{**)}
\begin{center}\makebox[\linewidth]{\hspace*{2em}[44]\hfill\(\Sigma\sin^2\chi\)\hfill{\footnotesize[see apex definition \footnotemark]}}\end{center}
\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Formula [44] is \textsc{Gauss}'s eighth (last) apex definition; cf. the compilation given on S. 417.]}\endgroup
\noindent for the unfavorable stars a minimum[\textsuperscript{57})], whereby their unequal weight according to the distance {\footnotesize[apex distance\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Gauss} denotes above by \(\chi\) (and on S. 432 by \(\varDelta\)) the apex distance, on S. 417, on the other hand, by \(\chi_0\) (and on S. 438 by \(\vartheta\)) the antapex distance of a star \(S\). In all later numerical computations of \textsc{Gauss}, e.g. also S. 462---465, \(\vartheta\) on the other hand denotes, according to [67 a], S. 456, the apex distance of the star.]}\endgroup]}
\begin{center}\makebox[\linewidth]{\hspace*{2em}[45]\hfill\(\chi=QS\)\hfill\hspace*{6em}}\end{center}
\clearpage\SourceLeaf{442}\HistoricalHead{437}{R}{FORMULA FOR THE NUMBER OF »UNFAVORABLE« STARS.}
\noindent would receive its due. I had begun this computation[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The computation mentioned here by \textsc{Gauss}, built on his 8th apex definition [44] and described as broken off unfinished, could not be found in the posthumous papers.]}\endgroup] at that time, but had not yet completed it when I had to break off the work. It could well be that the point {\small[apex]} \(Q\) would by this principle fall into another polygon, if e.g. two previously favorable stars with small \(\chi\) became unfavorable, and on the other hand one previously unfavorable star with large \(\chi\) (more correctly with large \(\sin\chi\)) became favorable.

In your whole number 390, moreover, I find, if I have counted correctly and with correction of the computational error for \(\eta\) Serpentis, 70 unfavorable, 320 favorable stars[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{According to a (presumably) later computation of \textsc{Gauss} (S. 439 left), of the 390 stars 72 are unfavorable and 318 favorable for \textsc{Argelander}'s antapex (\(80^0\,50\overset{\prime}{,}8\)—\(31^0\,17\overset{\prime}{,}3\) (1800,0)).]}\endgroup\ \textsuperscript{58})].

If, moreover, all stars had the same absolute velocity in space \(=a\), that of the \(\odot=1\) being put, and if all obs[erved] stars were uniformly distributed over the celestial sphere, then according to a theoretical investigation already carried out by me at that time[\textsuperscript{59})], among a large number (\(n\)) of stars

\medskip
\noindent\hspace*{\parindent}[46]\hfill\(\displaystyle\frac{1}{2}\cdot n-\frac{\pi}{8.a}\cdot n\)\hfill{\small[parallel passage S. 419, line 2 from top]}
\medskip

\noindent would be unfavorable, insofar as \(a>1\); for \(a<1\), however, an entirely different formula holds, namely, putting \(a=\sin\varphi\) {\small[cf. the parallel passage [39], S. 431]}

\medskip
\noindent\hspace*{\parindent}[47]\hfill\(\displaystyle\left(\frac{1}{2}-\frac{1}{4}\cdot\cos\varphi-\frac{\varphi}{4.\sin\varphi}\right)\cdot n.\)\hfill\hspace*{8em}
\medskip

From your result as well as from mine one may therefore conclude that the velocity of our sun does not belong to the greater ones, but falls somewhat below the mean value. {\small[Parallel passages S. 418, line 6 from bottom and S. 442, line 8 from top]}[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Gauss} then further adds, as H. \textsc{Kobold} mentions in the \textit{Astronomische Nachrichten} Bd. 183, No. 4380, Dec. 1909, page 188, that he regrets the brevity of the statements concerning the underlying data of \textsc{Argelander}'s work (S. 433, 2nd footnote), and expresses the wish for their completion, which was fulfilled by \textsc{Argelander} in his supplement published in the \textit{Astronomische Nachrichten} Bd. 16 (1838—1839), No. 363—364, pages 43—56.]}\endgroup]
\clearpage\SourceLeaf{443}\HistoricalHead{438}{L}{MOTION OF THE SOLAR SYSTEM.}
\noindent\rule{\textwidth}{0.4pt}
\begin{center}\small [First manuscript note\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup, presumably from February 1838; it concerns \textsc{Gauss}'s »\textls[120]{Sixth Apex Definition}« of 29 January 1822. cf. S. 423, formula [32], and the footnote on S. 417, line 9 from bottom**).]\end{center}
\noindent\rule{\textwidth}{0.4pt}

\medskip
\noindent\begin{minipage}[c]{0.3\textwidth}
\centering
\GaussFigure{e-052}{

\end{array}
\]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{On this first note of \textsc{Gauss} cf. note 60) in Part C at the end of this section.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{At the time when he wrote his first four apex letters, \textsc{Gauss}, as can be seen from S. 409 and S. 417, had used \textit{different notations} from those here in Figure 5; namely, at that time he had denoted\par\hangindent=4em\noindent\hspace*{2em}the apex by $S$ (on S. 447, however, by $P$),\par\hangindent=4em\noindent\hspace*{2em}the antiapex by $\boldsymbol{P}$ instead of $\boldsymbol{R}$,\par\hangindent=4em\noindent\hspace*{2em}the antiapex distance of a star $S$ by $\chi_0$ instead of $\vartheta$ (S. 436, 3rd footnote),\par\hangindent=4em\noindent\hspace*{2em}the difference in position angle between the parallactic and the observed motion of a star by $\Delta\psi'$ instead of $\psi$ (but in all later computation manuscripts \{[67\,a], S. 456\} by $\omega$ or $\psi-\psi^0$),\par\hangindent=4em\noindent\hspace*{2em}and the number of »unfavorable« stars (in the sense of Figure 1, S. 409) by $n$ instead of $\beta$.\par\hangindent=4em\noindent\hspace*{2em}The point $\boldsymbol{P}$ of Figure 5 was formerly called $Q$, when the »center-of-gravity method« (S. 419--420) was set up, while the point $Q$ of Figure 5 denotes the »\textsc{Bessel}'s pole« of the star $S$ mentioned on S. 420 and S. 453--454. According to [67\,a], S. 456, $\vartheta$ and $\psi$ have a different meaning in the later posthumous papers.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[***)}\footnotetext{In [51] and [52] one must imagine summation signs added to the 2nd and 3rd terms of the right-hand side.]}\endgroup
\clearpage\SourceLeaf{444}\HistoricalHead{439}{R}{INDICATION OF NEW PLANS?}
\begin{center}\rule{.88\linewidth}{.4pt}\end{center}
{\leftskip=2.5em\rightskip=2.5em\noindent [Second manuscript note\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup, presumably from February 1838; it concerns the \textls[120]{deviations} ($\omega=\psi-\psi'$) \textls[120]{of the observed proper motions} position angle $\psi'$) of the 390 stars used by \textsc{Argelander} for the computation of the apex \textls[120]{from their parallactic}, i.\,e. directed toward \textsc{Argelander}'s antiapex\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup{}, \textls[120]{motions} (position angle $\psi$).]\par}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{On this second note of \textsc{Gauss} cf. note 61) in Part C at the end of this section.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Argelander}'s antiapex lies at $80^0\,50\overset{\prime}{,}8$ right asc., $-31^0\,17\overset{\prime}{,}3$ decl. (1800,0); cf. the 1st footnote S.~450; for the citation see S.~433, second footnote. Of the 390 Åbo stars, according to \textsc{Gauss}, only the above 71 or 72 stars are unfavorable for \textsc{Argelander}'s antiapex ($80^0\,50\overset{\prime}{,}8-31^0\,17\overset{\prime}{,}3$ (1800,0)), but 77 or 78 stars are unfavorable for \textsc{Gauss}'s antiapex ($81^0\,51'-27^0\,6'$ (1792,5), S.~471). The latter 77 stars are marked by a u in column 9 of the Great Ranking List, S.~462—465.]}\endgroup
\begin{center}\rule{.88\linewidth}{.4pt}\end{center}

\noindent\rule{\linewidth}{.4pt}

\noindent\begin{minipage}[t]{.47\linewidth}
\begin{center}
{\large\textsc{Argelander}'s final result}\\
{\small[is]} {\large unfavorable} {\small[i.\,e. $|\omega|>90^0$]} {\large for}\\
{\small[the following]} {\large 71} {\small[72\,***)]} {\large stars [:]}\\\relax
[Numbers in the Åbo catalog, S.~458—461:]
\end{center}
\begin{center}
}
\end{center}
\end{minipage}
\begingroup\GaussNewcommand{\thefootnote}{[***)}\footnotetext{The star Åbo 459 ($=$ \textit{b}$^1$ Cygni $=$ \textit{No. 83}, S.~462, cf. S.~436, l.~13 from top) was apparently at first overlooked here by \textsc{Gauss} and not counted, but was added later.]}\endgroup
\clearpage\SourceLeaf{445}\HistoricalHead{440}{L}{MOTION OF THE SOLAR SYSTEM.}
\begin{center}\small\rule{.72\textwidth}{.4pt}\\[2pt]
{[}Third manuscript note\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The above note, together with the \textls[120]{accompanying figures} 6 and 7, was placed by \textsc{Gauss}, as mentioned on S. 431 and S. 432, without date at the end of the copy, made at his instigation in July 1826, of his »fourth apex letter« of 29 January 1822. This note can --- as can be inferred from the mention of \textsc{Argelander}'s work of the year 1837 --- have been written only after its appearance and receipt, thus in February 1838 at the earliest. Cf. note 39) in Part C at the end of this section.]}\endgroup, from February 1838 at the earliest;\\
it concerns a \textls[120]{stellar-statistical probability formula} [55].]\\[-2pt]
\rule{.72\textwidth}{.4pt}\end{center}

\noindent\begin{minipage}[t]{.48\textwidth}\vspace{0pt}
\GaussFigure{e-053}{\begin{tikzpicture}[x=0.0062cm,y=0.0062cm,font=\scriptsize]
\draw (0,0) circle (228);
\draw (-228,0) -- (228,0);
\draw (-217,78) -- (118,-190);
\draw[dotted] (-117,190) -- (-10,10);
\fill (-117,88) circle (1.2);
\fill (-117,74) circle (1.2);
\draw plot[domain=24:133,samples=400,smooth] ({(258+6*sin(66*\x))*cos(\x)},{(258+6*sin(66*\x))*sin(\x)});
\node at (-42,22) {$u$};
\node at (-67,-22) {$\vartheta$};
\node at (-247,40) {1};
\node at (-129,-215) {2};
\node at (215,-125) {3};
\node at (68,275) {4};
\node at (0,-290) {\small[Figure 6\textsuperscript{**)}]};
\end{tikzpicture}}\hspace{.5em}%
\GaussFigure{e-054}{\begin{tikzpicture}[x=0.0062cm,y=0.0062cm,font=\scriptsize]
\draw (0,0) circle (220);
\draw (0,220) -- (0,0);
\draw (-200,90) -- (200,90);
\draw (-200,90) -- (0,0);
\node at (-80,112) {$u$};
\node at (-98,26) {$r$};
\node[anchor=west] at (2,50) {$90-\vartheta$};
\node at (-10,-290) {\small[Figure 7\textsuperscript{**)}]};
\end{tikzpicture}}
\end{minipage}\hfill
\begin{minipage}[t]{.5\textwidth}\vspace{0pt}
\hspace*{\parindent}For the first case, where \(a>1\), the general formula is as follows: Let
\[
[53]\qquad\qquad\frac{\sin\chi}{a}=\cos u.
\]
\noindent Then the number of stars for which the difference \(\psi-\psi'\) in \textsc{Argelander}'s sense {\small[S. 439]} between
\end{minipage}
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Figure 6 represents a sphere, and Figure 7 that cross-section (small circle) of this sphere which appears in Figure 6 as the chord of the outline circle of the sphere rising to the left at the angle \(\vartheta\). The center of Figure 7 therefore stands (in \textsc{Gauss} too) at the same height as the midpoint of the chord of Figure 6, and the diameter of the circle of Figure 7 is made equal to the length of the chord of Figure 6. Cf. the explanations in Anm. 62) in Part C at the end of this section.]}\endgroup
\[
[54]\qquad\left\{\begin{array}{@{}l@{\quad}c@{\quad}c@{\quad}c@{\quad}c@{\quad}c@{\quad}c@{\quad}r@{}}
0\text{ and }\vartheta & \text{lies,} & \text{proportional} & \text{to the} & \text{part} & \text{of the} & \text{spherical surface} & 3\\
0\text{ and }180-\vartheta\;[ & \text{»\,,} & \text{»} & \text{»} & \text{»} & \text{»} & \text{»} & ]\;\;4\\
\multicolumn{8}{@{}l@{}}{1\text{ and }4\text{ form a hemisphere, }2\text{ and }3\text{ likewise, hence }2\pi.}
\end{array}\right.
\]
\noindent The formula for {\small[the area of the piece of the spherical surface]} 1 is\,[\textsuperscript{62})]
\[
[55]\qquad 2\;\mathrm{Arc.\,tang}\,\sin u\;\mathrm{tang}\,\vartheta-2\cos u\sin\vartheta\;\mathrm{Arc.\,tang}\,\frac{\mathrm{tang}\,u}{\cos\vartheta}.
\]

\begin{center}\small\rule{.55\textwidth}{.4pt}\\[2pt]
{[}\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II, 2.]\\[-2pt]
\rule{.55\textwidth}{.4pt}\end{center}

\begin{center}\textsc{Gauss} to \textsc{Olbers}. Göttingen, 4 March 1838.\end{center}
\noindent\hspace*{\parindent}. . . . . . . 16 years ago I once corresponded with you about the proper motion of the fixed stars[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{See the correspondence \textsc{Gauss-Olbers} from November 1821 to February 1822, S. 406---426.]}\endgroup]. I have now been prompted by \textsc{Argelander}'s
\clearpage\SourceLeaf{446}\HistoricalHead{441}{R}{NEW PROBABILITY FORMULA. --- ON ARGELANDER.}\HistoricalFoot{XI1.}{56}
\noindent paper[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{On \textsc{Argelander}'s computation of the apex cf. the 2nd footnote on page 433.]}\endgroup] to come back somewhat to these matters, and I am not disinclined to undertake the investigation myself, making use of the newer data.

Between ourselves, the recomputations I have made so far show that \textsc{Argelander}'s work is a most slovenly[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Gauss}'s sharp expressions (»most slovenly« and »a true Augean stable«) presumably refer only to \textsc{Argelander}'s careless errors; \textsc{Gauss} finds no fault with \textsc{Argelander}'s \textit{method}.]}\endgroup] one. Nothing at all can be relied upon in his tableau pag. 33 to 38 {\small [593---598 in the original pagination]}, since it swarms with computational errors. . . . . . . .

\begin{center}\textsc{Olbers} to \textsc{Gauss}. Bremen, 10 March 1838.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . . Your information about \textsc{Argelander}'s work was as new to me as it was unexpected. Do by all means carry out your resolution to use the newer data, which, as it seems to me, are now very rich and reliable, in order to teach us the most probable direction of the motion of our sun. Certainly one of the most interesting problems of modern astronomy. . . . . . . .\}

\begin{center}\textsc{Gauss} to \textsc{Olbers}. Göttingen, 5 April 1838[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{On this letter cf. the remarks in Part C at the end of this section.]}\endgroup].\end{center}
\noindent\hspace*{\parindent}. . . . . . I have now completed a \textls[120]{first} computation of the proper motion of the sun. I have taken as a basis the same 390 stars that \textsc{Argelander} had used. But I first had to do all the preliminary work anew[\begingroup\GaussNewcommand{\thefootnote}{\dag)}\footnotemark\GaussNewcommand{\thefootnote}{[\dag)}\footnotetext{\textsc{Gauss} recomputed the proper motions of all 390 of \textsc{Argelander}'s stars (S. 456---457), in particular also the position angle \(\psi^0\) of each proper motion and the common logarithm of its magnitude (in seconds of arc per year); the latter two values are printed on S. 458---461.]}\endgroup], partly because his tableau is far too meager and insufficient, partly because, as I have already reported to you, it is a true Augean stable[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup].

First I ranked all the stars quite strictly by the size of the observed proper motion[\begingroup\GaussNewcommand{\thefootnote}{\dag\dag)}\footnotemark\GaussNewcommand{\thefootnote}{[\dag\dag)}\footnotetext{\textsc{Gauss}'s large »ranking list« of the 390 Åbo stars has been compiled on S. 462---465 from \textsc{Gauss}'s posthumous pa-}\endgroup]. Among them there are (contrary to his own
\clearpage\SourceLeaf{447}\HistoricalHead{442}{L}{MOTION OF THE SOLAR SYSTEM.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{pers; \textit{\textsc{Gauss}'s rank numbers 1 to 390 are there} (and already on S. 458---461) \textit{printed in italics.}]}\endgroup
\noindent principle) 8[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The eight Åbo stars mentioned above by \textsc{Gauss}, whose annual p.\,m. is \(<0\overset{\prime\prime}{,}1\), naturally form the end (\textit{No. 383---390}) of \textsc{Gauss}'s large ranking list, S. 465; cf. S. 458, footnote.]}\endgroup] whose proper motion is under \(0\overset{\prime\prime}{,}1\) in one year, the smallest for \(\eta\) Herculis \(=0\overset{\prime\prime}{,}08573\).

Accordingly I divided them into 39 decades. I first treated each decade separately, by a method {\small[\textsc{Gauss}-\textsc{Bravais}-\textsc{Airy} method \begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{The \textsc{Gauss}-\textsc{Bravais}-\textsc{Airy} \SourceUncertain{apex method}{Apexmetbode}, for which \textsc{Gauss} now decides definitively, consists in the application of the formulas [34] and [35] of S. 424, or [73] to [75] of S. 467; cf. their derivation in Anm. 36) in Part C at the end of this section and their results on S. 469 and S. 471.]}\endgroup]}, which is entirely different from \textsc{Argelander}'s, and in which a principle free of arbitrariness gives an entirely \textls[120]{direct} determination of the final result.

Since the actual proper motion of the stars in space is of the same order as that of our sun, and on the whole (according to my results) rather \textls[120]{greater}[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Cf. the parallel passages S. 418, line 6 from below, and S. 437, line 2 from below.]}\endgroup], it was natural that with so small a number of stars as 10 the latter often hardly emerges at all but is almost entirely obscured, and I was prepared to find among these 39 partial results many that would give an almost entirely opposite point. But it has not turned out nearly so bad. All 39 points[\begingroup\GaussNewcommand{\thefootnote}{\dag)}\footnotemark\GaussNewcommand{\thefootnote}{[\dag)}\footnotetext{The list of these 39 individual partial results (decade apices) is printed on S. 469 in columns 16---17 from the posthumous papers; likewise the list of the apices from 30 stars each etc., page 471.]}\endgroup] lie in one hemisphere, or rather in a piece of the spherical surface which is still noticeably smaller than the hemisphere. I set down here the extremes on each side
\begin{center}
\begin{tabular}{@{}c@{\quad}l@{}}
{[56]} & $\left\{\begin{tabular}{@{}l@{\quad}r@{\ \ }r@{\qquad}l@{}}
Smallest right ascension & $175^0$ & $43\rlap{$'$}$ & 13\textsuperscript{th} decade\\
 & $213$ & $0$ & 14\textsuperscript{th} decade\\ \cline{2-4}
Greatest right ascension & $312$ & $35$\rlap{[\begingroup\GaussNewcommand{\thefootnote}{\dag\dag)}\footnotemark\endgroup]} & 36\textsuperscript{th} decade\\
 & $302$ & $6$ & 25\textsuperscript{th} decade
\end{tabular}\right.$\\[1ex] \cline{2-2}
\rule{0pt}{3ex}{[57]} & $\left\{\begin{tabular}{@{}l@{\quad}r@{\ \ }r@{\qquad}l@{}}
Northernmost declination & $+73$ & $22$ & 23\textsuperscript{rd} decade\\
 & $+59$ & $30$ & 13\textsuperscript{th} decade\\ \cline{2-4}
Southernmost declination & $-58$ & $39$ & 24\textsuperscript{th} decade\\
 & $-20$ & $1$ & 35\textsuperscript{th} decade.
\end{tabular}\right.$
\end{tabular}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[\dag\dag)}\footnotetext{\textsc{Gauss} later corrects (S. 469, column 16) the value \(312^0\,35'\) for the 36th decade to \(313^0\,14'\).]}\endgroup
\clearpage\SourceLeaf{448}\HistoricalHead{443}{R}{RESULTS OF THE SPRING OF 1838.}\HistoricalFoot{}{56*}
I then formed 13 groups of 30 stars each (always exactly according to the ranking by size). Naturally one may not here take the mean of the previous determinations, but must do the computations entirely anew.

Here the results[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Equinox 1792,5. For more detailed information on the results [60] to [63] see S. 471 below, column 16---17.]}\endgroup] already lie much more closely together. The extremes for
\[

\]

Afterwards I formed 6 groups in a similar way, the first 5 of 60 each, the last of 90 stars. The results are[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup]
\[
\text{[60]}\qquad\qquad\left\{%
\right.
\]

Combining once more into 3 groups[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup]
\[
\text{[61]}\quad\left\{%
\right.
\]

All combined without distinction into One system give[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup]
\[
\text{[62]}\qquad\qquad\text{\textit{1---390}}\qquad\Big|\qquad 261^0\,44'\,6''+29^0\,39'\,23''\text{[\begingroup\GaussNewcommand{\thefootnote}{**}\footnotemark\endgroup].}
\]
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{G. corrects the above total result [62] in the next letter, S. 444 below, to\par\noindent [63]\hfill\textit{1---390}\quad \(261^0\,51'\,7''+27^0\,5'\,52''\) (1792,5).]\hfill\mbox{}}\endgroup

This, to be sure, differs little from \textsc{Argelander}'s final result[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Argelander}'s final result from the same 390 stars was (cf. S. 450, 1st footnote)\par\noindent [62 a]\hfill\(260^0\,50\overset{\prime}{,}8+31^0\,17\overset{\prime}{,}3\) (1800,0).]\hfill\mbox{}}\endgroup]. However, the combination of the last three groups into One is not quite admis-
\clearpage\SourceLeaf{449}\HistoricalHead{444}{L}{MOTION OF THE SOLAR SYSTEM.}
\noindent sible, first because the small motions in themselves give less reliability, and therefore unequal weight would have to be assigned to the following groups, the correct estimation of which, however, presents peculiar difficulties. But secondly, and what is infinitely more important, because (cf. the above 6 groups) the latter groups so unmistakably indicate a more southerly point, which arouses the well-founded suspicion that a \textls[120]{constant} cause is at play. Such a constant cause would exist if \textsc{Bradley}'s declinations were \textls[120]{on average} too southerly, or \textsc{Argelander}'s too northerly, or if both were the case at once. Evidently the results are thereby falsified (in the sense of the declination), a[nd] the more so, the smaller the observed proper motion is. According to an admittedly very rough and very precarious estimate, I reckon that, [in order] to remove this discordance, one would have to assume that the observed 75-year motion in declination is on average just \(4''\) too large (too northerly). I would not unconditionally deny the possibility of \(-2\overset{\prime\prime}{,}5\) for \textsc{Bradley} and \(+1\overset{\prime\prime}{,}5\) constant average error for \textsc{Argelander}. Also a stricter calculation, which, however, would require almost insurmountable labor, could \textls[120]{perhaps} give somewhat less than \(4''\). If the explanation were the right one, the true declination might well reach \(40^0\)[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{To this perhaps refers the following manuscript note in \textsc{Gauss}'s posthumous papers (S. 471 below):]\par\noindent\hspace*{1.5em}{\scriptsize[62 b]}\hfill{\normalsize Decl.\ \(40^0\,25'\)\qquad 8,67263}\hfill\null\par\noindent[apart from this, nothing could be ascertained about this rough calculation of \textsc{Gauss}.]}\endgroup]. . . . . . . .

\begin{center}\textsc{Gauss} to \textsc{Olbers}. Göttingen, 11 April 1838.\end{center}
\noindent\hspace*{\parindent}. . . . . . In the very last calculation, whose result [[62]] I reported to you in my previous letter, I have found a computational error. The result, if one simply takes \textls[120]{all} 390 stars together, is
\par\noindent\hspace*{1.5em}[63]\,[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{To the apex given in [63] \textsc{Gauss} henceforth refers the computation of the apex distances and of the parallactic motions of the stars (cf. [67 a], S. 456). In a later recomputation from the same stars by the same method he obtained (Part B III S. 4) the only slightly different value\par\noindent\hspace*{1.5em}[63 a]\hfill{\bfseries\boldmath\(261^0\,31'\,15''\)}\hfill{\bfseries\boldmath\(+27^0\,20'\,16''\)}\hfill(1792,5).]\hspace*{3em}\par}\endgroup]\hfill{\bfseries\boldmath\(261^0\,51'\,7''\)\quad and\quad\(+27^0\,5'\,52''\)},\hfill{\small[Equinox 1792,5]}\hspace*{2em}\par
\noindent thus deviating somewhat more after all from \textsc{Argelander}'s[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Argelander} had \(260^0\,50\overset{\prime}{,}8+31^0\,17\overset{\prime}{,}3\) (1800,0); cf. S. 450, 1st footnote.]}\endgroup]. . . .
\clearpage\SourceLeaf{450}\HistoricalHead{445}{R}{ENCKE'S CRITICISM.}
\begin{center}\textsc{Olbers} to \textsc{Gauss}. Bremen, 17 April 1838.\end{center}
\noindent\hspace*{\parindent}\{The most heartfelt, sincerest thanks . . . . for your two kind letters of 5 and 11 April {\small [S. 441---444]}. Very interesting to me was the result of your calculation of the proper motion of our sun, a problem with which, as you know, I too occupied myself earlier {\small [S. 406---416]}. I hope you will make the fuller details of it known in the \textit{Astr}[\textit{onomischen}] \textit{Nachrichten} . . . .\}

\bigskip
\begin{center}{\large [ON A LOST LETTER OF GAUSS TO\\ A. V. HUMBOLDT\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{About this letter of \textsc{Gauss} to A. v. \textsc{Humboldt} nothing further is known than what \textsc{Encke} here and later (S. 450 at [66]) A. v. \textsc{Humboldt} in the »\textit{Kosmos}« report about it.]}\endgroup].}

\medskip
{\large [a) ENCKE IN THE ASTRONOMISCHE NACHRICHTEN, {\normalsize 1848.}]}

\smallskip
\rule{.8\textwidth}{.4pt}\\[2pt]
{\small [\textsc{Encke}, \textit{Über die Études d'astronomie stellaire} (by F. G. W. \textsc{Struve}),\\ Astronomische Nachrichten, Volume 26 (1848), No. 622, page 348.]}\\[-2pt]
\rule{.8\textwidth}{.4pt}\end{center}
\noindent\hfill 1847.\hspace*{3em}

\{. . . . . In general I should like to permit myself here to cite a representation by \textsc{Gauss}, which he gave incidentally in a letter to M[r.] v. \textsc{Humboldt}[*)] in the year 1828, and which brings out more clearly to me the indeterminacy that still lies at present in the determination of the direction of the sun's motion, and will probably still lie there for a long time, than the so-called probable errors do. \textsc{Gauss} examined the 71 stars in \textsc{Bessel}'s \textit{Fundamentis}[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{For the citation of \textsc{Bessel}'s \textit{Fundamenta Astronomiae} see S. 411, 2nd footnote; list of stars S. 453---454.]}\endgroup] which have large proper motions, and thereby determines a quadrilateral[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{On the \textsc{Gauss}ian quadrilateral for the apex or antapex, as well as the 11 unfavorable stars, cf. the figures on S. 451---452, as well as the parallel passages and explanations listed on S. 452 below.]}\endgroup] in the sky, of small dimensions, which agrees very nearly with \textsc{Argelander}'s determination {\small [S. 450, 1st footnote]}. He now adds:\}

\begingroup\leftskip=1.5em
»If one chooses any point within it as the one toward which the direction of the solar motion is heading, then according to the observations, of the 71 stars 60 move away from it, while only 11 approach it as a result of the actual proper motion. Toward every other point outside the quadrilateral more than 11 will approach.«\par\endgroup
\clearpage\SourceLeaf{451}\HistoricalHead{446}{L}{MOTION OF THE SOLAR SYSTEM.}
\{This representation, in which one must not forget that \textit{approaching and receding are to be taken in the widest sense}\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{On this remark of \textsc{Encke}'s concerning the meaning of the words »approaching« and »receding« in \textsc{Gauss}'s usage cf. the following sharp reply of \textsc{Gauss} (S. 446---447) in his letter to the editor of the \textit{Astronomische Nachrichten,} H. C. \textsc{Schumacher}, who had sent him \textsc{Encke}'s manuscript for the A. N. before it was printed.]}\endgroup], \textit{and by no means to be understood as a crossing of the quadrilateral or a passing by it}, shows very clearly how a determination founded on a larger number of stars can in this way really only strengthen the conviction of the existence of the solar motion, but cannot in the same measure sharply indicate the point toward which the sun is moving. If there were an error-showing triangle, to use an expression of the surveyors, if all the proper motions, duly extended, intersected quite near the point, the case would be different. But since, at least so far as has been ascertained up to now, one always arrives only at an approaching and receding of a certain number of the proper motions, there remains a latitude which cannot lead to an entirely sharp determination. . . . . . . . . . . .\}

\begin{center}\textsc{Gauss} to \textsc{Schumacher}. \quad 27 October 1847\,[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Gauss}'s reply to \textsc{Encke}'s preceding criticism (S. 445---446); cf. the previous footnote.]}\endgroup].\end{center}
\begin{center}\rule{.4\textwidth}{.4pt}\\[2pt]{\small [Correspondence \textsc{Gauss}-\textsc{Schumacher}, 5th volume\,\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Briefwechsel zwischen C. F. \textsc{Gauss} und H. C. \textsc{Schumacher}, edited by C. A. F. \textsc{Peters}, fifth volume, Altona 1863, S. 384---386, in letter No. 1201.]}\endgroup.]}\\[-2pt]\rule{.4\textwidth}{.4pt}\end{center}
\noindent\hspace*{\parindent}. . . . . . That I had ever written to \textsc{Humboldt} what he [\textsc{Encke}] quotes from a letter of mine to him had entirely escaped my memory. I have no objection at all to this communication being published in the way it is done here. But what \textsc{Encke} adds of his own is kept somewhat \textls[120]{obscure} for me (like several things in the essay). Thus, e.g., the addition \textit{that approaching »is by no means to be understood as a crossing of the quadrilateral or a passing by it«} seems to me only to confuse the matter instead of clarifying it further (which it does not need either); why should one warn against something which it occurs to no one to bring in (since, as far as I can see, it makes no sense at all).
\clearpage\SourceLeaf{452}\HistoricalHead{447}{R}{REPLY TO ENCKE'S CRITICISM.}
I was interrupted here, and continue after an interval of several hours. Looking once more at \textsc{Encke}'s passage soon let me recognize what he meant. He remarks quite rightly that »approaching« is to be taken in the widest sense (properly only in the \textls[120]{true} sense, namely one should not \SourceUncertain{put \textls[120]{into}}{\textls[120]{put into}} it anything that does not already lie in it). For it means \textls[120]{nothing more} than that, if \(P\) denotes any point within that quadrilateral, \(S\) the place of a star (now) on the celestial sphere, \(T\) the place at a (near) future instant, the spherical angle between the great-circle arcs \(SP\) and \(ST\)[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Angle \(SPP'\) in Figure 1, S. 409.]}\endgroup] is an acute one. The expression »\textls[120]{near} future instant« is to be understood as it must be with respect to motions of fixed stars, thus, for all I care, after one year, or after a hundred, indeed a thousand years. But it goes without saying that, if one imagines the star always continuing along the great-circle arc \(ST\), the statement »the star approaches (sic, in the present tense) the point \(P\)« does not exclude that after 20\,000 or 100\,000 years a time may come when it recedes again. I naturally presupposed that in every matter a suitable scale for periods of time is tacitly understood. An entirely different scale applies, e.g., to the motion of a ship, when one says that it is approaching an island while it is tacking, that is, as long as it keeps one and the same course, where that angle could perhaps amount to 85 degrees, and the ship would then soon, on the same course, recede. That is roughly what \textsc{Encke} had in mind when he adds his explanation that approaching by no means says that the direction of the motion really goes directly toward the island, so that, continued, it would cross the island. For readers who read half asleep that warning may well be good (if they understand it at all); for an attentive reader, on the other hand, it is of course entirely superfluous. All this, by the way, is no concern of mine, and you will have \textsc{Encke}'s essay printed entirely unchanged.
\clearpage\SourceLeaf{453}\HistoricalHead{448}{L}{MOTION OF THE SOLAR SYSTEM.}
\tolerance=9999\emergencystretch=6em
\begin{center}\large [b) A. V. HUMBOLDT IN THE »KOSMOS« 1850.]\end{center}
\noindent\rule{\textwidth}{.4pt}
{\small\centering [\textsc{Alexander von Humboldt}, \textit{Kosmos, Entwurf einer physischen Weltbeschreibung,} third volume. Stuttgart and Tübingen 1850. (Part A. Results of observation from the uranological part of the physical description of the world. \SourceUncertain{\(\alpha\)}{\textit{a}}. Astrognosy (the sky of the fixed stars), 5th section: Proper motion of the fixed stars etc.), p. 279—280 and p. 287.]\par}
\noindent\rule{\textwidth}{.4pt}

\{. . . . . If one carefully subtracts what belongs to the precession of the equinoxes, the nutation of the earth's axis, the aberration of light and a parallactic change produced by the revolution around the sun, then the remaining annual motion of the fixed stars still always contains at the same time both what is the consequence of the \textls[120]{translation} \penalty0 \textls[120]{of the} \penalty0 \textls[120]{whole} \penalty0 \textls[120]{solar system} \penalty0 \textls[120]{in} \penalty0 \textls[120]{space} and what is the consequence of the actual proper motion of the fixed stars. In \textsc{Bradley}'s splendid work on nutation[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{James Bradley}, \textit{a letter . . . . concerning an apparent Motion observed in some of the fixed Stars}; London Phil. Trans. 1748, S. 1 = Phil. Trans Abridged vol. 10, London 1756, S. 32—53. Since A. v. \textsc{Humboldt} translates \textsc{Bradley}'s statement somewhat freely, the original English text is appended here for comparison.]}\endgroup], in his great treatise of the year 1748, is found the first inkling of the translation of the solar system and to a certain extent also the indication of the best method of observation.

\noindent\begin{minipage}[t]{.47\textwidth}\setlength{\parindent}{1.2em}\indent [For if our own solar system be conceived to change it's place, with respect to absolute space; this might, in process of time, occasion an apparent change in the angular distances of the fixed stars; and in such a case, the places of the nearest stars being more affected, than of those that are very remote; their relative positions might seem to alter; tho' the stars\end{minipage}\hfill\vrule\hfill\begin{minipage}[t]{.47\textwidth}\setlength{\parindent}{1.2em}\indent »»If one recognizes««, it says there\textsuperscript{**)}, »»\textls[120]{that} \penalty0 \textls[120]{our} \penalty0 \textls[120]{planetary system} \penalty0 \textls[120]{changes} \penalty0 \textls[120]{its} \penalty0 \textls[120]{place} \penalty0 \textls[120]{in} \penalty0 \textls[120]{absolute} \penalty0 \textls[120]{space}, then from this, in the course of time, an apparent variation in the angular distance of the fixed stars may result. Since in this case the position of the stars nearer to us is more affected than that of the more distant ones; the relative posi-\end{minipage}
\begingroup\GaussNewcommand{\thefootnote}{\{**)}\footnotetext{\textsc{Arago} (\textit{Annuaire pour 1842,} p. 383) was the first to draw attention to this remarkable passage of \textsc{Bradley}'s. Cf. in the same \textit{Annuaire} the section on the translation of the entire solar system p. 389—399.\} [Note by A. v. \textsc{Humboldt}.] [The first citation should read: \textit{Annuaire pour l'an 1842, présenté au roi par le Bureau des Longitudes,} 2. éd., Paris 1842, p. 388, not 383; in the second citation it must read p. 385—399.]}\endgroup
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{454}\HistoricalHead{449}{R}{FROM HUMBOLDT'S KOSMOS.}\HistoricalFoot{XI1.}{57}
\noindent\begin{tabular}{@{}p{.475\textwidth}|p{.475\textwidth}@{}}
\noindent themselves were really immoveable. And on the other hand, if our own system be at rest, and any of the stars really in motion, this might likewise vary their apparent positions; and the more so, the nearer they are to us, or the swifter their motions are, or the more proper the direction of the motion is, to be rendered perceptible by us. Since then the relative places of the stars may be changed from such a variety of causes, considering that amazing distance at which it is certain some of them are placed, it may require the observations of many ages, to determine the laws of the apparent changes, even of a single star: much more difficult therefore must it be, to settle the laws relating to all the most remarkable stars.]
&
\noindent tions of the two classes of stars with respect to one another will seem changed, although in fact all have remained unmoved, If on the other hand our solar system is at rest and some stars really move, then their apparent positions will also change: and indeed the more so, the faster the motions are, and the more the stars are in a favorable situation and at a smaller distance from the earth. The change of the relative position can depend on so great a number of causes that perhaps many centuries will pass before one will recognize the law governing it.«««
\end{tabular}

After, since \textsc{Bradley}, now the mere possibility, now the greater or lesser probability of the motion of the solar system had been discussed in the writings of \textsc{Tobias Mayer}, \textsc{Lambert} and \textsc{Lalande}, \textsc{William Herschel}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{On the motion of the solar system \textsc{William Herschel} published the following three papers in the years 1783, 1805 and 1806 in the Philosophical Transactions of the Royal Society:\par 1) \textit{On the proper Motion of the Sun and Solar System}, Phil. Trans. 73, London 1783, pp. 247 to 283 \(=\) \textit{Scientific papers}, vol 1, p. 108;\par 2) \textit{On the Direction and Velocity of the Motion of the Sun and Solar System}, Phil. Trans. 1805, pp. 233---256 \(=\) \textit{Scientific papers}, vol. 2, p. 317;\par 3) \textit{On the Quantity and Velocity of the Solar Motion}, Phil. Trans. 1806, pp. 205---237 \(=\) \textit{Scientific papers}, vol. 2, p. 338.]}\endgroup] had the merit of being the first to establish the opinion by actual observation (1783, 1805 and 1806). He found what has been confirmed and more closely delimited by many later and more exact works: that our solar system is moving toward a point which lies near the
\clearpage\SourceLeaf{455}\HistoricalHead{450}{L}{MOTION OF THE SOLAR SYSTEM. PART B: TABLES.}
\noindent constellation of Hercules, in RA. \(260^0\,44'\) and northern Decl. \(26^0\,16'\) (reduced to 1800).

\textsc{Argelander} found[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Argelander}'s apex computation of the year 1837 from 390 (not 319) stars had the result
\[
\text{[64 a]}\qquad 260^0\,50\overset{\prime}{,}8\qquad +31^0\,17\overset{\prime}{,}3\quad(1800{,}0)\quad\text{(loc. cit. S. 433, 2nd footnote),}
\]
to which \textsc{Gauss} in his letter of 16 February 1838 (S. 435 below at [42]) and probably also \textsc{Encke} in his critique (S. 445, line 6 from bottom) refer; \textsc{Humboldt}'s citation [64], on the other hand, refers to the apex computation of G. \textsc{Lundahl}, whose result
\[
\text{[64 b]}\qquad\begin{array}{lll}
257^0\,49\overset{\prime}{,}7 & +28^0\,49\overset{\prime}{,}7 & (1792{,}5),\quad\text{or}\\
257^0\,54' & +28^0\,49' & (1800{,}0)
\end{array}
\]
\textsc{Argelander} published in the Astr. Nachr. Bd. 17 (1840), No. 398, p. 209.]}\endgroup] (from comparison of 319 stars and with regard to \textsc{Lundahl}'s investigations)
\[
\text{[64]}\qquad\left\{\begin{array}{lll}
\text{for 1800:} & \text{RA.}\ 257^0\,54\overset{\prime}{,}1, & \text{Decl.}\ +28^0\,49\overset{\prime}{,}2;\\
\text{for 1850:} & \text{RA.}\ 258^0\,23\overset{\prime}{,}5, & \text{Decl.}\ +28^0\,45\overset{\prime}{,}6.
\end{array}\right.
\]
\noindent\textsc{Otto Struve}[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Othon Struve}, \textit{Mémoire sur l'évaluation numérique de la constante de la précession des équinoxes, eu égard au mouvement propre du centre de gravité du système solaire dans l'espace}, Astr. Nachr. Bd. 21 (1843), No. 485, gives on p. 73 as the apex: \(261^0\,23'\) \(+37^0\,36'\) (1792,5).]}\endgroup] (from 392 stars)
\[
\text{[65]}\qquad\left\{\begin{array}{lll}
\text{for 1800:} & \text{RA.}\ 261^0\,26{,}9, & \text{Decl.}\ +37^0\,35\overset{\prime}{,}5,\\
\text{for 1850:} & \phantom{\text{RA.}\ }261^0\,52\overset{\prime}{,}6, & \text{Decl.}\ +37^0\,33\overset{\prime}{,}0.
\end{array}\right.
\]
\noindent According to \textsc{Gauss}\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{\{***)}\footnotetext{According to a letter to me, see \textsc{Schum}. Astr. Nachr. No. 622, S. 348.\} [Note by A. \textsc{von Humboldt}.]\par\hspace*{\parindent}[This citation of A. v. \textsc{Humboldt}'s refers to \textsc{Encke}'s paper, reprinted in extract above, S. 445---446.]}\endgroup{} the sought place falls within a quadrilateral whose end points are:

\medskip
\noindent\hspace*{2em}[66]\hfill\(\displaystyle\left\{\begin{array}{llll}
\text{RA.} & 258^0\,40' & \quad\text{Decl.} & +30^0\,40'\\
 & 258^0\,42' & & +30^0\,57'\\
 & 259^0\,13' & & +31^0\,\phantom{0}9'\\
 & 260^0\,\phantom{0}4' & & +30^0\,32'.
\end{array}\right\}\)\,[\begingroup\GaussNewcommand{\thefootnote}{\dag)}\footnotemark\GaussNewcommand{\thefootnote}{[\dag)}\footnotetext{On \textsc{Gauss}'s quadrilateral for the apex, given in [66] for the equinox 1777,5, cf. \textsc{Gauss}'s drawing for the antapex S. 452, as well as the parallel passages and explanations cited there.]}\endgroup]\hspace*{6em}
\medskip

\noindent\hfill. . . . . . . . . . . .\}.

\begin{center}\rule{8em}{.4pt}\end{center}
\clearpage\endgroup
\let\[\GaussOrigLBr
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{456}\HistoricalHead{451}{R}{DRAWING OF THE \SourceUncertain{YEAR}{JAHBE} 1822.}\HistoricalFoot{}{57*}
\begin{center}
{\LARGE B) (S. 451---480:) \textbf{DRAWINGS AND TABLES}\\
\textbf{FROM THE POSTHUMOUS PAPERS.}}

\medskip
{\large {[}I) S. 451---452: GAUSS' DRAWING OF JANUARY 1822 FOR THE GRAPHICAL-COUNTING DETERMINATION OF THE APEX FROM 71 STARS\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The \textit{black quadrilateral} \(ABCD\) on the outer celestial sphere at \(79^0\,10'\)---\(30^0\,50'\) (cf. [33], S. 423) is, according to \textsc{Gauss}'s 3rd definition of the apex (last footnote S. 434), \textit{the most probable region for the antapex,} because of the 71 \textsc{Bessel} stars (S. 453---454) \textit{only eleven stars} move away from this quadrilateral on the celestial sphere and the remaining 60 stars approach the quadrilateral, whereas from every point \(N\) of the surface of the celestial sphere lying \textit{outside} the quadrilateral \(ABCD\) \textit{more than eleven stars} move away. \textsc{Gauss} has written into each sub-polygon of his figures S. 451---452 the number (11 to 16) of the \textsc{Bessel} stars moving away from it.]\par [\textsc{Gauss}'s complete drawing is reproduced on S. 452, and indeed re-}\endgroup].}
\end{center}

\begin{center}
\GaussFigure{e-055}{
}

\smallskip
Figure 8.
\end{center}
\clearpage\SourceLeaf{457}\HistoricalHead{452}{L}{MOTION OF THE SOLAR SYSTEM. PART B: TABLES.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\hspace*{-1.8em}duced to half the scale and provided with some explanatory additions by the editor; the square portion of \textsc{Gauss}'s drawing shown enlarged in Fig. 8, S. 451 is made recognizable by the editor by a frame in Fig. 9, S. 452 in its upper left quadrant.]}\endgroup
\begin{center}
\GaussFigure{e-056}{%
}

Figure 9 [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{On this \textit{graphical counting method of determining the antapex} cf. the following \textit{passages in the letters}:\\
\hspace*{1.5em}%
\\
further the \textit{Explanations} S. 451 and in note 34) in Part C at the end of this section.]}\endgroup].
\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{458}\HistoricalHead{453}{R}{SHORT RANKING LIST OF THE 71 BESSELIAN STARS.}
\begin{center}\large [II) S. 453—454: SHORT RANKING LIST OF THE 71 »BESSELIAN STARS«\\ WITH LARGE PROPER MOTION ALWAYS USED BY GAUSS\\ IN JANUARY 1822 FOR THE COMPUTATION OF THE APEX\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup.]\end{center}

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}

\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Only columns 1 and 2 of this ranking list are still extant in the posthumous papers. On this ranking list cf. the \textit{passages from letters} on S. 418—420, as well as S. 435 (with the last footnote), and concerning the »\textsc{Bessel}ian poles« the \textit{Explanations} in note 10) in Part C at the end of this section.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[1)}\footnotetext{40 Eridani, No. 2 of the above list, is designated by \textsc{Flamsteed}, \textsc{Bessel}, \textsc{Gauss}, \textsc{Argelander} as \textit{d} Eridani, by \textsc{Airy} and \textsc{Boss} as o\textsuperscript{2} Eridani.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[2)}\footnotetext{For \(\gamma\) Serpentis, No. 11 of the above list, \textsc{Gauss}, instead of \(d=+15^0\,44'\), inadvertently copies \(d=+54^0\,44'\) from \textsc{Bessel}'s table (\textit{Fund. Astr.} p. 310) and continues to compute with this erroneous value of \(d\).]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[3)}\footnotetext{No. 20 of the above list \(=\) 72 Herculis is erroneously designated as 74 Herculis in \textsc{Bessel}, \textit{Fund. Astr.} p. 234.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[4)}\footnotetext{No. 25 of the above list \(=\) 12 Eridani is also called \(\alpha\) Fornacis.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[5)}\footnotetext{On column 7 cf. the last footnote on S. 454.]}\endgroup
\clearpage\SourceLeaf{459}\HistoricalHead{454}{L}{MOTION OF THE SOLAR SYSTEM.\quad PART B: TABLES.}
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}
\begin{adjustbox}{max width=\linewidth}
\end{adjustbox}
\end{center}
\noindent\rule{.25\linewidth}{0.4pt}

{\small
[1) 2 Arietis, No. 41 of the above list, synonymous with 107 Piscium, cf. \textsc{Flamsteed-Baily}, British Catalogue of stars, London 1835, p. 645.]

[2) 15 Sagittae, No. 53 of the above list, is designated by \textsc{Bessel}, \textsc{Gauss}, \textsc{Argelander} as \textit{z} Sagittae, cf. \textsc{Flamsteed-Baily}, British Catalogue of stars, London 1835, p. 628.]

[3) No. 57 of the above list \(=\) \(\iota\) (iota) Ursae Maj. is incorrectly designated in \textsc{Bessel}, \textit{Fund. Astr.} p. 310 as Latin i Ursae Maj.]

[4) Instead of \(\alpha\) Crateris, No. 61 of the above list, \textsc{Gauss} writes \(\alpha\) Hydrae.]

[5) \textit{R}, \textit{U} in column 7: According to \textsc{Gauss}, the 23 stars designated by \textit{R} are unfavorable (»retrograde«, S. 409) with respect to the antiapex found by the principal-axes-of-inertia method in the first approximate computation, \(79^0\,40'\) AR. \(+\,3^0\,49'\) Decl. (S. 434 1st footnote), and the 11 designated by \textit{U} with respect to the antiapex determined graphically by counting, situated at \(79^0\,10'\) AR. \(-\,30^0\,50'\) Decl. (S. 451—452).]
}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{460}\HistoricalHead{455}{R}{APEX COMPUTATIONS OF THE YEAR 1838.}
\begin{center}\large [III) S.~455---480: TABULAR SURVEY\\ FOR THE APEX COMPUTATION FROM 390 STARS BY THE\\ GAUSS-BRAVAIS-AIRY METHOD (SPRING 1838\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup).]\end{center}

\begin{center}[\textls[120]{Equinox 1792,5}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup.]\end{center}

\begin{center}\textsf{\textbf{[a) \textsc{Gauss}'s notations in his computations and tables of spring 1838\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup.]}}\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In contrast to the provisional apex computations in the year 1822, \textsc{Gauss} in the year 1838 bases all apex computations on the equinox 1792,5, cf. the remarks on [68], S.~456.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{In his \textit{4th apex letter}, S.~424, \textsc{Gauss} uses \textit{other} notations.]}\endgroup

\begin{center}[\textit{1}) \textit{General notations for both apex computations.}]\end{center}

\[
\text{[67]}\;\left\{\begin{minipage}[c]{0.88\linewidth}\setlength{\parindent}{0pt}
\par\noindent\hangindent=5em\hangafter=1 [Position of a star \(=\alpha,\delta\) (equinox 1792,5, see example S.~456 at [68])\\ or \(x, y, z\) on the heliocentric unit sphere (computed from \(\alpha\) and \(\delta\) by the formulas [72], S.~467);
\par\noindent\hangindent=5em\hangafter=1 Proper motion of a star in one year (cf. the examples [69] and [69\,a], S.~457) \(=\varepsilon_{\alpha}, \varepsilon_{\delta}\)\\ or its magnitude \(=\Delta s\) (on S.~471 called \(r\)), its position angle \(=\psi^0\);
\par\noindent\hangindent=5em\hangafter=1 Auxiliary quantities \(u\) and \(h\) defined by [71], S.~467;
\par\noindent\hangindent=5em\hangafter=1 Direction cosines of the proper motion of a star \(=\xi, \eta, \zeta\) (computed by the formulas [71], S.~467);
\par\noindent\begin{minipage}[c]{0.36\linewidth}linear velocity\\ \hspace*{\fill}of the sun \(=\boldsymbol{R}\),\\ its components\\ \hspace*{\fill}\(=-\boldsymbol{X}, -\boldsymbol{Y}, -\boldsymbol{Z}\),\end{minipage}$\left\{\begin{minipage}[c]{0.6\linewidth}in parts of the mean linear proper-motion component, perpendicular to the radius of vision, of the stars used. \(\boldsymbol{X}\), \(\boldsymbol{Y}\), \(\boldsymbol{Z}\) are obtained by elimination from the \textsc{Gauss-Bravais-Airy} apex formulas [73], S.~467.\end{minipage}\right.$
\par\noindent$\left.\begin{array}{@{}l@{}}\text{Antapex }=\boldsymbol{A},\ \boldsymbol{D}\\ \text{Apex }=180^0+\boldsymbol{A},\ -\boldsymbol{D}\end{array}\right\}$ (1792,5) computed by [74], S.~467.
\par\noindent\hangindent=8em\hangafter=1 1st to 39th »decade« of the 390 stars ordered by decreasing magnitude \(\Delta s\) of their proper motion according to their ranking list, S.~462---465;
\par\noindent\hangindent=5em\hangafter=1 \(m=\) number of the stars used in each case (S.~471 below, column 18\,a);
\par\noindent\hangindent=8em\hangafter=1 \(\Omega=\) sum of squares of the remaining errors (interpreted as peculiar motions of the stars) (cf. [75], S.~467, and S.~480).]
\end{minipage}\right.
\]
\clearpage\SourceLeaf{461}\HistoricalHead{456}{L}{MOTION OF THE SOLAR SYSTEM. PART B: TABLES.}
\textit{[2) Special notations for the second apex computation (S. 475—480), in which \textsc{Gauss} groups the 390 stars, according to their distance \(\vartheta\) from the apex \(261^0\,51'\,7''+27^0\,5'\,52''\) (equinox 1792,5) obtained in the first computation (S. 444 and 471), into five parallactic zones\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{According to modern usage.]}\endgroup, so-called »classes«\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{For further details on \textsc{Gauss}'s »classes« see the footnote on pages 478—479]}\endgroup:]}
\[
\text{[67\,a]}\qquad\left\{\parbox[c]{.6\textwidth}{\raggedright\setlength{\parindent}{0pt}%
\hangindent=5em\hangafter=1 [\(\vartheta=\) apex distance of a star\textsuperscript{*)};\par
\hangindent=5em\hangafter=1 \(\psi^0=\) position angle of its \textit{observed} proper motion;\par
\hangindent=5em\hangafter=1 \(\psi=\) position angle of its »\textit{parallactic} motion« directed toward the antapex\textsuperscript{*)};\par
\hangindent=5em\hangafter=1 \(\omega=\psi-\psi^0\);\par
\hangindent=5em\hangafter=1 »Class 1—5« of a star\textsuperscript{**)} according to the absolute magnitude \(|90^0-\vartheta|\) of its »parallactic latitude«\textsuperscript{*)}.]}\right\}\quad\parbox[c]{7em}{\centering [referred to\\the apex\\\(261^0\,51'\,7''\)\\\(+27^0\,5'\,52''\)\\(1792,5).]}
\]
\begin{center}\textsf{\textbf{[b) \textsc{Gauss}'s computation of the proper-motion quantities \(\Delta s\) and \(\psi^0\) for each star.}}]\end{center}
\begin{center}[Computational example: \(\delta\) \textls[120]{Cassiopeae}.]\end{center}
\[
\text{[68]}\qquad\left\{\begin{tabular}{c|c|c}
\hline\hline
\begin{tabular}{@{}c@{}}{}[Epoch and equinox\\(Catalog No.)]\end{tabular} & {}[Right ascension] & {}[Declination]\\
\hline\hline
\begin{tabular}{@{}c@{}}{}[1830,0]\\{}[(Åbo No. 36)]\end{tabular} & \(\left\{\begin{array}{r}1^{\mathrm{h}}\,14^{\mathrm{m}}\,45\overset{\mathrm{s}}{,}91\\=18^0\,41'\,28\overset{\prime\prime}{,}7\end{array}\right\}\) & \(+59^0\,20'\,54\overset{\prime\prime}{,}1\)\\
\begin{tabular}{@{}c@{}}{}[1755,0]\\{}[(Bradley No. 180)]\end{tabular} & \(17^0\,30'\;\;6\overset{\prime\prime}{,}0\) & \(+58^0\,57'\;\;8\overset{\prime\prime}{,}1\)\\
\hline
\begin{tabular}{@{}c@{}}{}[1792,5 (mean value)]\\{}[annual p.m. (Åbo)]\end{tabular} & \begin{tabular}{@{}l@{}}\(\alpha=18^0\;\;5'\,47''\)\\\(\varepsilon_\alpha=+0\overset{\prime\prime}{,}6345\)\end{tabular} & \begin{tabular}{@{}l@{}}\(\delta=+59^0\;\;9'\;\;1''\)\\\(\varepsilon_\delta=-0\overset{\prime\prime}{,}044\)\end{tabular}
\end{tabular}\right.
\]
\hspace*{4em}[Remarks on [68]:

As equinox \textsc{Gauss} uses in each of his apex computations the arithmetic mean of the equinoxes of the two star catalogs from whose comparison the proper motions of the stars have been obtained. In the year 1822 \textsc{Gauss} uses the catalogs of \textsc{Bradley-Bessel} (equinox 1755,0) and \textsc{Piazzi} (equinox 1800,0), and thus computes the apex in the equinox 1777,5, as he himself mentions in his letters S. 423 and S. 435. In the year 1838, on the other hand, he compares \textsc{Bradley-Bessel} with \textsc{Argelander}'s Åbo catalog (equinox 1830,0) and accordingly refers the apex to the equinox 1792,5.

\textsc{Gauss} reduces the right ascension and declination of the stars to epoch and equinox 1792,5 by taking the arithmetic mean between the two catalog positions of the star. The components of the proper motion \(\varepsilon_\alpha\) and \(\varepsilon_\delta\) \textsc{Gauss} as a rule takes unchanged from the Åbo star catalog; for a very few stars, however, he makes small alterations to the Åbo proper motions, perhaps prompted by
\clearpage\SourceLeaf{462}\HistoricalHead{457}{R}{COMPUTATION OF THE PROPER MOTIONS.}\HistoricalFoot{XI1.}{58}
\noindent\textsc{Argelander}'s »Annotationes« appended to the Åbo catalog. \textsc{Gauss}'s detailed catalog of the \(\alpha\), \(\delta\), \(\varepsilon_\alpha\), \(\varepsilon_\delta\) of the 390 Åbo stars is located in his manuscript posthumous papers in the octavo notebook No.~35.\,b, entitled »Beobachtungen und Rechnungen XI. b\('' \), S. 4---10, and cannot be printed here.]

[From \(\delta\), \(\varepsilon_\alpha\) and \(\varepsilon_\delta\) \textsc{Gauss} computes by known formulas \(\psi^0\) and \(\Delta s\), for example for \(\delta\) Cassiopeae, as follows\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Only what is framed with a double line in [69] and [69\,a] stands in \textsc{Gauss}'s papers; what stands outside the framed little tables is thus merely an explanatory addition by the editor.]}\endgroup:]
\[
[69]\qquad\left\{\begin{array}{@{}l@{}}
{[}\log\cos\delta\ \ (1792{,}5)\\
\log\varepsilon_\alpha\ \text{in arc-sec. per year}\\
\log\,(\varepsilon_\alpha\,.\cos\delta=\Delta s\,.\sin\psi^0)\\
\hfill\log\,(\varepsilon_\delta=\Delta s\,.\cos\psi^0)\hspace*{2.2em}\\
\hfill\log\sin\psi^0\hspace*{2.6em}\\
\hfill\psi^0\hspace*{4.6em}\\
\log\Delta s\ \ \text{(arc-sec. per year)]}
\end{array}\right.\qquad
\begin{tabular}{||c||}
\hline\hline
9.70994\\
9.80243\\
9.51237\\
8.64345\,\(n\)\\
9.99607\\
97.42.\ \ 6\\
9.51630\\
\hline\hline
\end{tabular}
\]

[\textsc{Gauss} proceeds in this way for each of the 390 Åbo stars of largest motion that had already been selected by \textsc{Argelander} for the determination of the apex. Below is an excerpt from \textsc{Gauss}'s original slips\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup, which at the same time illustrates a computational error\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{For the star Åbo No.~551 \textsc{Gauss} errs by \(90^0\) in writing down the position angle \(\psi^0\) (cf. S. 461, 3rd footnote) and continues computing (S. 461 left) with the wrong value \(67^0\,13'\,51''\) (instead of \(157^0\,13'\,51''\)).]}\endgroup{}:
\[\adjustbox{max width=\linewidth}{$\displaystyle 
[69\mathrm{a}]\;\left\{
\right\}\)} & \multicolumn{1}{c}{\(i\)} & \multicolumn{1}{c|}{\textit{175}} & \multicolumn{1}{c|}{\textit{85}} & \multicolumn{1}{c|}{\textit{47}} & \multicolumn{1}{c}{\textit{299}}\\
\end{tabular}\right.
$}\]

The alternative labeling of line \(f\) in the above scheme is of course to be understood as meaning that \textsc{Gauss} here takes from the table of logarithms, case by case, the \textit{larger} of the two absolute values \(|\sin\psi^0|\) or \(|\cos\psi^0|\), so that an error in the value of \(\psi^0\) gains as little influence as possible on the computed value of \(\Delta s\). The proper-motion quantities \(\psi^0\) and \(\log\Delta s\) newly computed by \textsc{Gauss} according to the computing scheme [69\,a] are collected in the following proper-motion catalog (S. 458---461), and in the column headed \textit{\textsc{Gauss}} the \textit{\textsc{Gauss} rank number} of each star for the ranking list (S. 462---465), corresponding to the magnitude of \(\log\Delta s\), is added in \textit{italic type}.]
\clearpage\SourceLeaf{463}\HistoricalHead{458}{L}{MOTION OF THE SOLAR SYSTEM. PART B: TABLES.}
\begin{center}{\large\bfseries\sffamily [c) \textsc{Gauss}'s catalog of the annual proper motions of 390 Åbo stars (S. 458--461)\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Equinox 1792,5.} Proper motions above \(1\overset{\prime\prime}{.}0\) annually are marked by bold type of the logarithm, proper motions below \(0\overset{\prime\prime}{.}1\) by bold type of the characteristic (8) of the logarithm. On the latter stars, which according to the program ought properly to have been excluded, cf. \textsc{Gauss}'s letter of 5 April 1838, S. 442, line 1 from the top. The values of \(\psi^0\) and log P.M., computed by \textsc{Gauss} to whole seconds of arc and five decimal places, are here rounded to tenths of a minute of arc and three decimal places in order to save space. \textit{The rank numbers of the stars for \textsc{Gauss}'s ranking list (S. 462--465) are always printed in italics.}]}\endgroup.]}\end{center}

\begin{center}\scriptsize
\adjustbox{max width=.32\linewidth}{
}
\end{center}
\clearpage\SourceLeaf{464}\HistoricalHead{459}{R}{CATALOG OF PROPER MOTIONS.}\HistoricalFoot{}{58*}
\begin{center}\textsf{\textbf{[c)\ \ \textsc{Gauss}'s catalog of the annual proper motions of 390 Åbo stars (continued).]}}\end{center}
\begingroup\scriptsize\setlength{\tabcolsep}{3pt}
\begin{center}
%
\end{center}
\endgroup
\noindent\rule{.3\textwidth}{.4pt}

{\small [*) In the case of the star Åbo No. 320 (\(\iota\) Virginis) a computational error slipped into \textsc{Gauss}'s work which, although slight in its effect, is to be noted here because of its peculiarity:
\begin{center}
%
\end{center}
\noindent Apparently, in the case of this star, when \textsc{Gauss} looked up the angle \(\psi^0\) belonging to the \(\log\operatorname{tang}\psi^0\) (\(9.01953\,n\)),\par}
\clearpage\SourceLeaf{465}\HistoricalHead{460}{L}{MOTION OF THE SOLAR SYSTEM.\quad PART B: TABLES.}
\begin{center}\textbf{\textsf{[c) \textsc{Gauss}'s catalog of the annual proper motions of 390 Åbo stars (continued)\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup).]}}\end{center}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{he strayed from the tangent column of his table of logarithms into the cotangent column, because by chance the same mantissa (.01953) occurs in both columns on the same page, only with different characteristics. \textsc{Argelander} has nearly the correct value for \(\psi^0\). If \textsc{Gauss} noticed at all the contradiction between his value for \(\psi^0\) and that of \textsc{Argelander}, he probably attributed the error to \textsc{Argelander}; in any case \textsc{Gauss} goes on computing with the wrong value (\(174^0\,32'\,20''\)) for \(\psi^0\) (\textit{rank number 101,} S. 463).]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{For the end of the P.M. catalog see S. 461. On the meaning of values of the proper motion printed in boldface see S. 458, footnote. For further explanations see Part C at the end of this division.]}\endgroup
\begin{center}{\footnotesize\setlength{\tabcolsep}{3pt}
\adjustbox{max width=\linewidth}{
}}\end{center}
\clearpage\SourceLeaf{466}\HistoricalHead{461}{R}{COMPILATION OF THE GREAT RANK LIST.}
\noindent\begin{minipage}[t]{.37\textwidth}
\begin{center}{\large\bfseries [c) \textsc{Gauss}'s catalog of proper motions (conclusion).]}\end{center}
\begin{center}\small [\(339^0.09<\alpha<359^0.5\)]\end{center}
\vspace{-1ex}
\begin{center}\footnotesize
\adjustbox{max width=\linewidth}{%
}
\end{center}
\end{minipage}\hfill
\begin{minipage}[t]{.6\textwidth}
\begin{center}{\large\bfseries [d) One of the preliminary ordering slips by means of which \textsc{Gauss} prepares the compilation of his following Great Rank List (S. 462—465).]}\end{center}
[\textsc{Gauss} divides his preceding catalog of proper motions (S. 458—461) into sections of 35 stars each (the last of 40) and rearranges the stars \textit{first within each section separately} according to their »rank«, i.e. by decreasing magnitude of their proper motion. Below, as a sample, and at the same time as an example of two slips of carelessness\,*)\,**), is the preliminary ordering slip with the last 40 stars (Åbo No. 506—560) of the proper-motion catalog in their order of rank (only what is framed is found in \textsc{Gauss}):]

\smallskip
\noindent[70]\enspace\(\left\{\footnotesize
\begin{tabular}{!{\vrule width 1.5pt}c|r||c|r!{\vrule width 1.5pt}l}
\multicolumn{4}{c}{}&\\[-2.5ex]
\cline{1-4}\cline{1-4}
\multicolumn{1}{c|}{\shortstack{[Åbo\\No.]}} & \multicolumn{1}{c||}{[log P.M.]} & \shortstack{[Åbo\\No.]} & \multicolumn{1}{c}{[log P.M.]} & \\
\noalign{\global\arrayrulewidth=1.5pt}\cline{1-4}\noalign{\global\arrayrulewidth=0.4pt}
&&&&\\
540 & \textbf{0.31634} & 532 & 9.44183 & \\
558 & 0.12125 & 547 & 41019 & \\
542 & 9.87039 & 520 & 40007 & \\
552 & 78545 & 534 & 39894 & \\
530 & 74924 & 526 & 36577 & \\
524 & 71034 & 548 & 35036 & \\
533 & 69273 & 537 & 34353 & \\
508 & 67435 & 539 & 33853 & \\
551 & 65014 & 556 & 33664 & \\
559 & 63482 & 545 & 31781 & \\
&&&&\\
541 & 9.58780 & 515 & 9.31730 & \\
509 & 55887 & \textbf{540} & \textbf{9.31634} & [F\quad *)]\\
527 & 55323 & 514 & 31395 & \\
506 & 51923 & \underline{560} & 30707 & [**)]\\
513 & 50962 & 553 & 24219 & \\
517 & 49527 & 512 & 21987 & \\
531 & 48459 & 529 & 21965 & \\
544 & 46816 & 536 & 21764 & \\
550 & 45862 & 549 & 10705 & \\
538 & 44951 & 554 & 01149 & \\
&&&&\\
\noalign{\global\arrayrulewidth=1.5pt}\cline{1-4}\noalign{\global\arrayrulewidth=0.4pt}
\end{tabular}\right.\)
\end{minipage}

\bigskip
\noindent\rule{.3\textwidth}{.4pt}

{\small
[*) The star Åbo No. 540 (= Bradley 3077, called »\textit{Anonyma}« by \textsc{Gauss}), whose log P.M. = \textbf{0}.31634, is entered by \textsc{Gauss} in the above preliminary ordering slip, besides at the place due to it at the head of the list, inadvertently once more with a wrong characteristic (\textbf{9}.31634) at the place marked F in the margin. As a result this star also appears \textit{wrongly twice} in \textsc{Gauss}'s great rank list, namely under the rank numbers \textit{5} (correct) and \textit{261} (wrong) (S. 462 and 464).]

[**) The star
\begin{center}Åbo No. 546, whose log P.M. = 9.26095,\end{center}
\noindent should, according to its rank, stand on the above preliminary ordering slip [70] at the place marked by a short stroke between the stars Åbo No. 560 and 553. \textsc{Gauss}, however, overlooks it here, so that this star is also missing from \textsc{Gauss}'s rank list and \textit{is lost} for \textsc{Gauss}'s computation of the apex. According to its rank it should stand in \textsc{Gauss}'s great rank list (S. 464) between the stars with the rank numbers \textit{289} and \textit{290}; the editor therefore designates it in the above proper-motion catalog by \textit{289\,A}.]

[***) For the star Åbo No. 551 (= \(\lambda\) Andromedae) \textsc{Gauss} (as can be seen from [69\,a], S. 457) sets the position angle \(\psi^0\) of the P.M. \textit{wrong by a right angle}, and continues to compute with the wrong value (\(67^0\,13'\,51''\)). The correct value is equal to \(\psi^0=157^0\,13'\,51''\).]
}
\clearpage\SourceLeaf{467}\HistoricalHead{462}{L}{MOTION OF THE SOLAR SYSTEM. PART B: TABLES.}
\begin{center}\textbf{\textsf{[e) \textsc{Gauss}'s great „rank list“\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Explained in the footnote S.~465.]}\endgroup{} of the 390 strongly moving stars (spring 1838) (equinox 1792,5) (S.~462-}}\end{center}

\begin{center}\textbf{\textsf{Decades 1.—5.}}\qquad \(5\overset{\prime\prime}{,}14>\text{\textbf{\textsf{E.-B.}}}>0\overset{\prime\prime}{,}59\)\end{center}
\begin{center}\scriptsize\setlength{\tabcolsep}{2pt}

\end{center}
\clearpage\SourceLeaf{468}\HistoricalHead{463}{R}{GREAT RANKING LIST OF THE 390 ÅBO STARS.}

\begin{center}\textbf{\textsf{[e) \textsc{Gauss}'s great “ranking list” of the 390 strongly moving stars (continuation).]}}\end{center}

\begin{center}\textbf{\textsf{Decades 11.---15.}}\hspace{4em}\textbf{\textsf{$0\overset{\mathrm{s}}{,}405>{}$\SourceUncertain{E -B.}{E.-B.}$\;>0\overset{\mathrm{s}}{,}322$}}\end{center}

\begin{center}\scriptsize\setlength{\tabcolsep}{2pt}
%
\end{center}
\clearpage\SourceLeaf{469}\HistoricalHead{464}{L}{MOTION OF THE SOLAR SYSTEM. PART B: TABLES.}
\begin{center}\textbf{[e) \textsc{Gauss}'s great “ranking list” of the 390 strongly moving stars (continued).]}\end{center}

\begin{center}\textbf{21st---25th decade}\qquad\qquad \(\mathbf{0\overset{\prime\prime}{,}255>}\) \textbf{E.-B.} \(\mathbf{>0\overset{\prime\prime}{,}214}\)\end{center}
\begin{center}\footnotesize
%
\end{center}
\clearpage\SourceLeaf{470}\HistoricalHead{465}{R}{GREAT RANKING LIST (CONTINUATION).}\HistoricalFoot{XI1.}{59}
\begin{center}\textsf{\textbf{[e) \textsc{Gauss}'s great “ranking list” of the 390 stars of large motion (conclusion)\textsuperscript{*}).]}}\end{center}

\begin{center}\textsf{\textbf{31st---35th decade \(0\overset{\prime\prime}{,}174>\) E.-B. \(>0\overset{\prime\prime}{,}13\)}}\end{center}

\noindent\adjustbox{width=\textwidth,max totalheight=.86\textheight}{\setlength{\tabcolsep}{3pt}%
%
}

\medskip\noindent\rule{0.3\textwidth}{0.4pt}

{\small [*) Columns 1, 2, 4, 6---9 are compiled from various \SourceUncertain{pieces}{Nach-, the rest of the line cut off by the edge of the scan} of the posthumous papers; columns 3 and 5 as well as the \SourceUncertain{alpha}{alphabe-, the rest of the line cut off by the edge of the scan}betical star index S. 466 are additions of the editor. \SourceUncertain{For}{Für die, the rest of the line cut off by the edge of the scan} those marked in column 5 with \textsf{\textbf{H}}, \textsf{\textbf{M}}, \textsf{\textbf{N}}, \textsf{\textbf{P}}, --- or \textsf{\textbf{V}} \SourceUncertain{st}{Sterne, the rest of the line cut off by the edge of the scan}ars \textsc{Gauss} chooses a \textsf{\textbf{different}} \textsf{\textbf{\SourceUncertain{designation}{Benennung, the rest of the line cut off by the edge of the scan}}}, given on S. 473 \textsf{\textbf{Computational errors}} and \textsf{\textbf{oversights}} are marked by \textit{italic type} and \SourceUncertain{}{a further word (die?), cut off by the edge of the scan} the mark \textsf{\textbf{F}} or \(\ast\) respectively, and corrected on S .474. \SourceUncertain{On}{Über, the rest of the line cut off by the edge of the scan} \(\boldsymbol{\vartheta}\) (apex distance), \(\boldsymbol{\psi}\) and \(\boldsymbol{\omega}\) cf. S. 475, on the »\textsf{\textbf{class}}« \SourceUncertain{(col}{(Spalte 7), the rest of the line cut off by the edge of the scan} S. 478---479 at the bottom. »\textsf{\textbf{u}}« (= unfavorable) means that \(|\omega|\) \SourceUncertain{\(>\)}{\(>\) and the rest of the line, cut off by the edge of the scan}\par}
\clearpage\SourceLeaf{471}\HistoricalHead{466}{L}{MOTION OF THE SOLAR SYSTEM. PART B: TABLES.}
\begin{center}[\textbf{\textit{f}}) \textbf{Constellation index to the preceding ranking list (S. 462--465)}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The stars named after star \textit{catalogs}, No. \textit{5. 9. 24. 26. 34. 73. 79. 88. 89. 97. 100. 121. 124. 167. 170. 176. 199. 214. 221. 261. 298. 301. 307. 318. 341. 351} of the ranking list, are not listed here.]}\endgroup.]\end{center}
\begingroup\footnotesize\setlength{\tabcolsep}{1.5pt}
\noindent\rule{\textwidth}{0.8pt}\\
\noindent\makebox[0.6\textwidth][c]{\textit{The numbers in the ranking list are printed in italics}}\\[-2pt]
\noindent\rule{0.6\textwidth}{0.4pt}\par\smallskip
\noindent\begin{minipage}[t]{0.195\textwidth}
\noindent\textbf{Andromedae}\hfill And\\
\adjustbox{max width=\linewidth}{
}\\
see also Crateris\par\smallskip
\noindent\textbf{Lacertae}\hfill Lac\\
\adjustbox{max width=\linewidth}{%
}
\end{minipage}
\par\endgroup
\clearpage\SourceLeaf{472}\HistoricalHead{467}{R}{SETTING UP OF THE NORMAL EQUATIONS.}\HistoricalFoot{}{59*}
\begingroup
\GaussNewcommand{\Bd}[1]{\multicolumn{1}{c@{\hspace{\tabcolsep}\vrule width 1.5pt\hspace{\tabcolsep}}}{#1}}
\GaussNewcommand{\Nd}[1]{\multicolumn{1}{c}{#1}}
\GaussNewcommand{\ThickRule}[1]{\noalign{\global\arrayrulewidth=1.5pt}\cline{#1}\noalign{\global\arrayrulewidth=.4pt}}
\begin{center}\textbf{[g) Setting up of the normal equations for the computation of the apex by rank.]}\\
{[}For notation see page 455. Equinox 1792,5.]\end{center}
\begin{center}[Example of computation: \(\delta\) \textls[120]{Cassiopeae}\textsuperscript{**}).\end{center}
Owing to an oversight (S. 474) this star stands \textit{twice} in the rank list (S. 462---465), namely under \textit{No. 303} and \textit{Nr. 141}. From the comparison of the two computations one recognizes the careless slips, emphasized here by \textit{italic type}: in the 31st decade at \(\log\eta\), in the 15th decade at \(\alpha-u\), where G., in the minutes of arc, inadvertently subtracts \(u\) from \(\delta\) instead of from \(\alpha\).
\begin{center}
\adjustbox{max width=\linewidth}{
}
\end{center}
\begin{center}\textls[120]{\SourceUncertain{Overview}{Overview}.}\end{center}
\textsc{Gauss} computes for each individual star (\(\alpha\), \(\delta\)) \SourceUncertain{its}{d…, the rest lost at the right edge of the scan} coordinates \(x\), \(y\), \(z\), as well as the direction cosines \SourceUncertain{\(\xi\), \(\eta\), \(\zeta\)}{a fragment of \(\xi\), the rest lost} of its proper motion according to the \SourceUncertain{formulas [72]}{Formel…, the rest lost} and [71] below, and then from the ten stars of each \SourceUncertain{rank decade}{Rang…, the rest lost} (S. 462---465) an antapex (A, D) according to the \SourceUncertain{following}{untensteh…, the rest lost} formulas [73] and [74]. The coefficients and the \SourceUncertain{results}{Re…, the rest lost} from all rank decades are printed on S. 468---469\SourceUncertain{. Corre}{lost}spondingly \textsc{Gauss} treats groups of 30, 60, \SourceUncertain{90,}{9…, the rest lost} 150, 180 stars each and of all 390 stars (S. 470---471).
\[
[71]\;\left\{\begin{array}{r@{\;}c@{\;}r|r@{\;}c@{\;}l}
\multicolumn{3}{c|}{\textit{Auxiliary quantities u and h:}} & \multicolumn{3}{c}{\textit{Direction cosi\SourceUncertain{nes}{lost}}}\\
h\,.\cos u & = & \sin\delta\,.\cos\psi^0 & \xi & = & -h\,.\cos\,(\alpha-u\text{\SourceUncertain{)}{lost}}\\
h\,.\sin u & = & \sin\psi^0 & \eta & = & -h\,.\sin\,(\alpha-u\text{\SourceUncertain{)}{lost}}\\
\multicolumn{3}{c|}{h\text{ positive}} & \zeta & = & \cos\delta\,.\cos\psi^0
\end{array}\right.
\]
\begin{center}\rule{.8\linewidth}{.4pt}\end{center}
\[
[72]\qquad\left\{\begin{array}{r@{\;}c@{\;}l}
x & = & \cos\delta\,.\cos\alpha\\
y & = & \cos\delta\,.\sin\alpha\\
z & = & \sin\delta
\end{array}\right.
\]
\begin{center}\rule{.8\linewidth}{.4pt}\end{center}
\begin{center}\textit{Normal equations}\textsuperscript{*}):\end{center}
\[
[73]\;\left\{\begin{array}{l@{\;}c@{\;}lll}
\Sigma\xi & = & X.\Sigma(y^2+z^2) & -Y.\Sigma xy & -Z.\Sigma x\text{\SourceUncertain{\(z\)}{z, half cut off}}\\
\Sigma\eta & = & -X.\Sigma xy & +Y.\Sigma(x^2+z^2) & -Z.\Sigma y\text{\SourceUncertain{\(z\)}{z, half cut off}}\\
\Sigma\zeta & = & -X.\Sigma xz & -Y.\Sigma yz & +Z.\Sigma(x^2\text{\SourceUncertain{\(+y^2)\)}{lost}}
\end{array}\right.
\]
\begin{center}\rule{.8\linewidth}{.4pt}\end{center}
\[
[74]\qquad\left\{\begin{array}{r@{\;}c@{\;}l}
X & = & R\,.\cos D\,.\cos A\\
Y & = & R\,.\cos D\,.\sin A\\
Z & = & R\,.\sin D
\end{array}\right.
\]
For the theory cf. Note 36) in Part C at the \SourceUncertain{end}{Sc…, the rest lost} of this section.]

\noindent\rule{.4\linewidth}{.4pt}

[\textsuperscript{*}) The normal equations [73] already appear on S. \SourceUncertain{}{page number lost at the right edge} at [34] in a different notation and correspond to \SourceUncertain{those}{de…, the rest lost} of \textsc{Bravais} and \textsc{Airy}. On the actual \SourceUncertain{computation}{Berech…, the rest lost} of the sum of the squares of the errors
\[
[75]\quad\Omega=\text{Minimum}=m-X\Sigma\xi-Y\Sigma\eta-Z\Sigma\zeta
\]
\noindent cf. the elimination example on S. 480.]

[\textsuperscript{**}) According to the computing scheme \SourceUncertain{printed}{abgedruck…, the rest lost} in the left column, \textsc{Gauss} treats all stars of the 7th---\SourceUncertain{12th,}{lost} 19th---27th, 31st---36th and of the 38th rank decade (S. 462---465), while for the stars of the 1st---6th, 13th---18th, 28th---30th \SourceUncertain{and}{a fragment, the rest lost} 37th---39th decade he uses another, less compact computing scheme. The 38th decade \textsc{Gauss} computed twice, probably only \SourceUncertain{inad}{v…, the rest lost}vertently. For the computed decade sums \(\Sigma\xi\) to \(\Sigma xy\) see S. 468, for the elimination \SourceUncertain{results}{Ergebn…, the rest lost} S. 469, for an elimination example S. 480. Only what is \textit{framed with heavy lines} stands in \textsc{Gauss}'s papers; the rest \SourceUncertain{on}{a fragment, the rest lost} this page is an addition or reconstruction by the editor.]
\clearpage\endgroup
\clearpage\SourceLeaf{473}\HistoricalHead{468}{L}{MOTION OF THE SOLAR SYSTEM. PART B: TABLES.}
\begin{center}{\large\textsf{\textbf{[$\boldsymbol{\mathfrak{h}}$) (S. 468---472) Apex computation by ranks *).]}}}\end{center}
\begin{center}\textsf{\textbf{[$\boldsymbol{\mathfrak{h}}$\,1) Equation coefficients from 10 stars each of the rank list (S. 462---465)\,*):]}}\end{center}
\begin{center}\scriptsize\setlength{\tabcolsep}{2.5pt}

\end{center}
\noindent\rule{.3\textwidth}{.4pt}

{\small\hfill[*) Some \textbf{\textit{erroneous results}} are \textbf{\textit{printed in italics}} on S. 468---471; details S. 470 (footnote) and S. 472 left.]}
\clearpage\SourceLeaf{474}\HistoricalHead{469}{R}{APEX COMPUTATION BY RANK FROM TEN STARS.}
\begin{center}[\textsf{\textbf{h\,2)}} \textsf{\textbf{Apices}} ({\footnotesize 1792,5}) \textsf{\textbf{from 10 stars each of the rank list}} (passage of the letter S.~{\footnotesize 442})\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Explanations S.~{\footnotesize 467} right and S.~{\footnotesize 472} right.]}\endgroup:]\end{center}
\begin{center}\resizebox{\textwidth}{!}{\setlength{\tabcolsep}{3pt}%
\begin{tabular}{r||l|l|l||l|l|c||c||c|l}
\hline\hline
\multicolumn{4}{c||}{\begin{tabular}{@{}c@{}}$-X$, $-Y$, $-Z$\\$=$ velocity of the sun\end{tabular}} & \multicolumn{2}{c|}{{\boldmath$180^0+A$}, {\boldmath$-D$} $=$ \textsf{\textbf{Apex}}} & \multicolumn{1}{c||}{\begin{tabular}{@{}c@{}}Veloc-\\ity of the sun\end{tabular}} & \multicolumn{3}{c}{\begin{tabular}{@{}c@{}}$\Omega$ $=$ least sum\\of the ten squares of the errors\end{tabular}}\\
\hline
\multicolumn{1}{c||}{12} & \multicolumn{1}{c|}{13} & \multicolumn{1}{c|}{14} & \multicolumn{1}{c||}{15} & \multicolumn{1}{c|}{16} & \multicolumn{1}{c|}{17} & 18 & 19 & 20 & \multicolumn{1}{c}{21}\\
\hline
\rotatebox{90}{\textsf{\textbf{Decade}}} & \multicolumn{1}{c|}{\textsf{\textbf{log}} {\boldmath$X$}} & \multicolumn{1}{c|}{\textsf{\textbf{log}} {\boldmath$Y$}} & \multicolumn{1}{c||}{\textsf{\textbf{log}} {\boldmath$Z$}} & \multicolumn{1}{c|}{{\boldmath$180^0+A$}} & \multicolumn{1}{c|}{{\boldmath$-D$}} & \textsf{\textbf{log}} {\boldmath$R$} & \begin{tabular}{@{}c@{}}{\boldmath${\varOmega}$}\\\textsf{\textbf{Minimum}}\end{tabular} & \rotatebox{90}{\textsf{\textbf{Decade}}} & \multicolumn{1}{c}{{\boldmath${\varSigma\varOmega}$}}\\
\hline\hline
\noalign{\vskip 1ex}
\textbf{1} & 9.54581 & 9.64140 & 9.67654$\boldsymbol{n}$ & \textbf{231}$^{\mathbf{0}}$\textbf{15}$'$\textbf{18}$''$ & {\boldmath$+40^0\,13'\,12''$} & 9.86649 & 6.86170 & \textbf{1} & \\
\textbf{2} & 9.12552 & 9.81174 & 9\,75760$\boldsymbol{n}$ & \textbf{258 21 44} & {\boldmath$+40\ 50\ 53$} & 9.94198 & 4.88507 & \textbf{2} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,20.23529\\
\textbf{3} & 9.32445$\boldsymbol{n}$ & 9.63587 & 9.26483$\boldsymbol{n}$ & \textbf{296 \phantom{0}1 15} & {\boldmath$+20\ 55\ 40$} & 9.71192 & 8.48852 & \textbf{3} & \\
\textbf{4} & 9.61254 & 9.82115 & 9.41874$\boldsymbol{n}$ & \textbf{238 15 36} & {\boldmath$+18\ 36\ 30$} & 9.91482 & 6.24580 & \textbf{4} & \\
\textbf{5} & 9.48737 & 9.65034 & 9.62737$\boldsymbol{n}$ & \textbf{235 30 22} & {\boldmath$+38\ \ \ 0\ 51$} & 9.83790 & 7.31201 & \textbf{5} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,21.01774\\
\textbf{6} & 9.14654 & 9.46161 & 9.70202$\boldsymbol{n}$ & \textbf{244 10 \phantom{0}7} & {\boldmath$+57\ 25\ 58$} & 9.77631 & 7.45993 & \textbf{6} & \\
\noalign{\vskip 1.5ex}
\textbf{7} & 9.23549 & 9.76878 & 9.69588$\boldsymbol{n}$ & \textbf{253 40 30} & {\boldmath$+39\ \ \ 3\ 20$} & 9.89649 & 5.64192 & \textbf{7} & \\
\textbf{8} & 8.76766 & 9.79842 & 9.82370$\boldsymbol{n}$ & \textbf{264 40 39} & {\boldmath$+46\ 32\ 34$} & 9.96283 & 4.99370 & \textbf{8} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,15.92304\\
\textbf{9} & 8.89439 & 9.81559 & 9.63084$\boldsymbol{n}$ & \textbf{263 \phantom{0}9 48} & {\boldmath$+32\ 58\ 38$} & 9.89498 & 5.28742 & \textbf{9} & \\
\textbf{10} & 8.34729 & 9\,74519 & 9.87219$\boldsymbol{n}$ & \textbf{267 42 33} & {\boldmath$+53\ 14\ 18$} & 9.96849 & 3.46899 & \textbf{10} & \\
\textbf{11} & 9.62950 & 9.88977 & 9.59461$\boldsymbol{n}$ & \textbf{241 13 28} & {\boldmath$+23\ 57\ \ \ 0$} & 9.98615 & 3.92025 & \textbf{11} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,\phantom{1}9.71266\\
\textbf{12} & 9.15872 & 0.02333 & 8.78547$\boldsymbol{n}$ & \textbf{262 13 22} & {\boldmath$+\ \ 3\ 16\ 45$} & 0.02805 & 2.32342 & \textbf{12} & \\
\noalign{\vskip 1.5ex}
\textbf{13} & 9.61121 & 8.48536$\boldsymbol{n}$ & 9.84230$\boldsymbol{n}$ & \textbf{175 43 11}$\ast$ & {\boldmath$+59\ 30\ \ \ 6$}$\ast$ & 9.90697 & 5.40983 & \textbf{13} & \\
\textbf{14} & 9.74958 & 9.53223 & 9.82480$\boldsymbol{n}$ & \textbf{212 59 45}$\ast$ & {\boldmath$+44\ 54\ 35$} & 9.97600 & 5.11408 & \textbf{14} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,15.38057\\
\textbf{15} & 9.55341 & 9.83951 & 9.55484$\boldsymbol{n}$ & \textbf{242 38 21} & {\boldmath$+24\ 45\ 18$} & 9.93289 & 4.85666 & \textbf{15} & \\
\textbf{16} & 8.95762$\boldsymbol{n}$ & 9.46407 & 9.69339$\boldsymbol{n}$ & \textbf{287 18 19} & {\boldmath$+58\ 17\ 43$} & 9.76358 & 7.58189 & \textbf{16} & \\
\textbf{17} & 9.29693$\boldsymbol{n}$ & 9.98623 & 9.56833$\boldsymbol{n}$ & \textbf{281 33 28} & {\boldmath$+20\ 31\ 14$} & 0.02359 & 2.81100 & \textbf{17} & \smash{\raisebox{-1.2ex}{$\left.\rule[-4.6ex]{0pt}{9.6ex}\right\}$}}\,(\textit{14.97449})\\
(\textit{18} & \textit{9.16450} & \textit{9.90132} & \textit{8.97764}$\boldsymbol{n}$ & \textit{259 36 46} & $+$ \textit{6 41 16} & \textit{9.91146} & \textit{4.58160} & \textit{18}) & \phantom{$\}$}\,\phantom{(}16.79630\\
\textbf{18} & 9.44800 & 9.76406 & 9.38661$\boldsymbol{n}$ & \textbf{244 13 11} & {\boldmath$+20\ 41\ \ \ 9$} & 9.83853 & 6.40341 & \textbf{18} & \\
\noalign{\vskip 1.5ex}
\textbf{19} & 8.94108 & 9.92250 & 9.36600$\boldsymbol{n}$ & \textbf{264 \phantom{0}2 30} & {\boldmath$+15\ 26\ 14$} & 9.94081 & 4.84876 & \textbf{19} & \\
\textbf{20} & 8\,88017 & 9.82395 & 8.04197 & \textbf{263 30 24} & {\boldmath$-\ \ 0\ 56\ 25$} & 9.82680 & 6.61249 & \textbf{20} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,13.92\textit{3}10\\
\textbf{21} & 8.46928 & 0.02610 & 9.15931$\boldsymbol{n}$ & \textbf{268 24 39} & {\boldmath$+\ \ 7\ 44\ 10$} & 0.03023 & 2.46085 & \textbf{21} & \\
\textbf{22} & 9.50883$\boldsymbol{n}$ & 9.75538 & 9.64692$\boldsymbol{n}$ & \textbf{299 32 44} & {\boldmath$+34\ \ \ 7\ 32$} & 9.89795 & 4.60957 & \textbf{22} & \\
\textbf{23} & 9.03960 & 9.268\textit{7}1 & 9.85806$\boldsymbol{n}$ & \textbf{239 26 44} & {\boldmath$+73\ 21\ 51$}$\ast$ & 9.87663 & 5.19073 & \textbf{23} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,17.47310\\
\textbf{24} & 8.85853$\boldsymbol{n}$ & 9.43915 & 9.66880 & \textbf{284 42 59} & {\boldmath$-58\ 38\ 44$}$\ast$ & 9.7373\textit{7} & 7.67280 & \textbf{24} & \\
\noalign{\vskip 1.5ex}
\textbf{25} & 9.32041$\boldsymbol{n}$ & 9.52301 & 9.31658$\boldsymbol{n}$ & \textbf{302 \phantom{0}5 45}$\ast$ & {\boldmath$+27\ 4\mathit{7}\ 28$} & 9.64820 & 8.59147 & \textbf{25} & \\
\textbf{26} & 9.72473 & 9.50279 & 9.51723$\boldsymbol{n}$ & \textbf{210 57 31} & {\boldmath$+28\ \ \ 0\ 15$} & 9.84557 & 7.41233 & \textbf{26} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,21.49965\\
\textbf{27} & 9.28962 & 9.71186 & 9.70234$\boldsymbol{n}$ & \textbf{249 16 54} & {\boldmath$+42\ 27\ 37$} & 9.87298 & 5.49585 & \textbf{27} & \\
\textbf{28} & 8.78582$\boldsymbol{n}$ & 9.85648 & 8.92124 & \textbf{274 51 27} & {\boldmath$-\ \ 6\ 35\ 52$} & 9.86093 & 5.98303 & \textbf{28} & \\
\textbf{29} & 9.38592 & 9.66403 & 8.736\textit{89}$\boldsymbol{n}$ & \textbf{242 12 23} & {\boldmath$+\ \ 5\ 58\ 26$} & 9.71963 & 8.38830 & \textbf{29} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,20.21027\\
\textbf{30} & 9.31012 & 9\,85847 & 7.05974$\boldsymbol{n}$ & \textbf{254 12 11} & {\boldmath$+\ \ 0\ \ \ 5\ 15$} & 9.87519 & 5.83894 & \textbf{30} & \\
\noalign{\vskip 1.5ex}
\textbf{31} & 9\,25660 & 9\,64560 & 9.26782$\boldsymbol{n}$ & \textbf{247 47 20} & {\boldmath$+21\ 12\ \ \ 8$} & 9.70952 & 7.83684 & \textbf{31} & \\
\textbf{32} & 8.45373 & 9.73679 & 8.72785$\boldsymbol{n}$ & \textbf{267 \phantom{0}1 \phantom{0}1} & {\boldmath$+\ \ 5\ 35\ 15$} & 9.73945 & 8.20400 & \textbf{32} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,23.5600\textit{1}\\
\textbf{33} & 8.73630 & 9.79504 & 9.29192$\boldsymbol{n}$ & \textbf{265 \phantom{0}0 28} & {\boldmath$+17\ 22\ \ \ 5$} & 9.81695 & 7.51917 & \textbf{33} & \\
\textbf{34} & 9.30162 & 9.89277 & 9.77640$\boldsymbol{n}$ & \textbf{255 37 17} & {\boldmath$+36\ 32\ 16$} & 0.00162 & 3.27678 & \textbf{34} & \\
\textbf{35} & 8.76844$\boldsymbol{n}$ & 9.79493 & 9.35823 & \textbf{275 22} \textit{\textbf{09}} & {\boldmath$-20\ \ \ 0\ 49$}$\ast$ & 9.82389 & 7.10009 & \textbf{35} & \smash{\raisebox{-1.2ex}{$\left.\rule[-4.6ex]{0pt}{9.6ex}\right\}$}}\,(\textit{19.19144})\\
(\textit{36} & \textit{9.44821}$\boldsymbol{n}$ & \textit{9.48489} & \textit{8.37745}$\boldsymbol{n}$ & \textit{312 35 \phantom{0}0} & $+$ \textit{3 17 26} & \textit{9.61856} & \textit{8.81457} & \textit{36}) & \phantom{$\}$}\,\phantom{(}18.95830\\
\textbf{36} & 9.48367$\boldsymbol{n}$ & 9.51059 & 8.78378$\boldsymbol{n}$ & \textbf{313 13 31}$\ast$ & {\boldmath$+\ \ 7\ 47\ \ \ 0$} & 9.65228 & 8.58143 & \textbf{36} & \\
\noalign{\vskip 1.5ex}
\textbf{37} & 9.04086$\boldsymbol{n}$ & 9.33881 & 9.44779$\boldsymbol{n}$ & \textbf{296 43 41} & {\boldmath$+48\ 56\ 19$} & 9.57042 & 9.18072 & \textbf{37} & \\
\textbf{38} & 8.78610 & 9.82256 & 8.30835 & \textbf{264 44 47} & {\boldmath$-\ \ 1\ 44\ 44$} & 9.82459 & 7.53411 & \textbf{38} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,20.92334\\
\textbf{39} & 8.90600 & 9.96868 & 9.02682$\boldsymbol{n}$ & \textbf{265 \phantom{0}3 10} & {\boldmath$+\ \ 6\ 29\ 53$} & 9.97310 & 4.20851 & \textbf{39} & \\
\noalign{\vskip 1ex}
\end{tabular}}\end{center}
\clearpage\SourceLeaf{475}\HistoricalHead{470}{L}{MOTION OF THE SOLAR SYSTEM. PART B: TABLES.}
\begin{center}\textsf{\textbf{[b 3) Coefficients of the equations from 30 stars each of the rank list\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup:]}}\end{center}

\begin{center}\resizebox{\textwidth}{!}{%
}\end{center}

\bigskip
\begin{center}\textsf{\textbf{[b 5) Equation coefficients from 60 or more (m) stars each\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup:]}}\end{center}

\begin{center}\resizebox{\textwidth}{!}{%
%
}\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{For the 18th and 36th decade (S. 468) \textsc{Gauss} subsequently corrected his initially computed \textit{(italic)} numerical values of the equation coefficients (upright digits). This correction accordingly also leads him to a recomputation of the coefficients for the \textit{6th and 12th thirty} (S. 470 top). On the other hand, he leaves uncorrected, in the large groups \textit{121—180} and \textit{301—390} (S. 470 bottom), the error committed by including the 18th and 36th decade with their wrong coefficient values. For further remarks see S. 472.]}\endgroup
\clearpage\SourceLeaf{476}\HistoricalHead{471}{R}{APEX COMPUTATION BY RANK FROM 30 OR MORE STARS.}
\begin{center}[\textbf{h 4)} \textbf{Apices} (1792,5) \textbf{from 30 stars each of the ranking list} (passage of the letter S. 443 top):]\end{center}

\begin{center}\resizebox{\textwidth}{!}{\footnotesize
\begin{tabular}{r||l|l|l||l|l|c||c|c||l}
\hline\hline
\multicolumn{4}{c||}{\begin{tabular}{@{}c@{}}$-X,\ -Y,\ -Z$\\ $=$ velocity of the Sun\end{tabular}} & \multicolumn{2}{c|}{{\boldmath$180^0+A,\ -D=$} \textbf{Apex}} & \multicolumn{1}{c||}{\begin{tabular}{@{}c@{}}Veloc-\\ ity of the Sun\end{tabular}} & \multicolumn{3}{c}{\begin{tabular}{@{}c@{}}$\Omega=$ \textbf{least sum}\\ \textbf{of the 30 squares of the errors}\end{tabular}}\\
\hline
12 & \multicolumn{1}{c|}{13} & \multicolumn{1}{c|}{14} & \multicolumn{1}{c||}{15} & \multicolumn{1}{c|}{16} & \multicolumn{1}{c|}{17} & 18 & 19 & 20 & \multicolumn{1}{c}{21}\\
\hline
 & \multicolumn{1}{c|}{\textbf{log} {\boldmath$X$}} & \multicolumn{1}{c|}{\textbf{log} {\boldmath$Y$}} & \multicolumn{1}{c||}{\textbf{log} {\boldmath$Z$}} & \multicolumn{1}{c|}{{\boldmath$180^0+A$}} & \multicolumn{1}{c|}{{\boldmath$-D$}} & \textbf{log} {\boldmath$R$} & {\boldmath${\varOmega}$} & \rotatebox{90}{\textbf{\textit{Thirty}}} & \multicolumn{1}{c}{\begin{tabular}{@{}c@{}}\textbf{\textit{Nos. of the}}\\ \textbf{\textit{ranked list}}\end{tabular}}\\
\hline
 & & & & & & & & & \\
\textbf{1} & 8.93143 & 9.71254 & 9.61223\,\textbf{\textit{n}} & {\boldmath$260^0\,36'\ \phantom{0}3''$} & {\boldmath$+38^0\ 3'53''$} & 9.82226 & 21.92680 & \textbf{1} & \hfill\textbf{\textit{1---\phantom{0}30}}\\
\textbf{2} & 9.39188 & 9.67504 & 9.64159\,\textbf{\textit{n}} & {\boldmath$242\ 28\ 50$} & {\boldmath$+39\ 23\ 23$} & 9.83910 & 22 25705 & \textbf{2} & \hfill\textbf{\textit{31---\phantom{0}60}}\\
\textbf{3} & 8.96795 & 9.78934 & 9.72619\,\textbf{\textit{n}} & {\boldmath$261\ 25\ 14$} & {\boldmath$+40\ 31\ 48$} & 9.91338 & 16.21273 & \textbf{3} & \hfill\textbf{\textit{61---\phantom{0}90}}\\
\textbf{4} & 9.17521 & 9.89024 & 9.59857\,\textbf{\textit{n}} & {\boldmath$259\ \mathit{35}\ 26$} & {\boldmath$+26\ 38\ 28$} & 9.94690 & 12.88976 & \textbf{4} & \hfill\textbf{\textit{91---120}}\\
 & & & & & & & & & \\
\textbf{5} & 9.60164 & 9.50886 & 9.76652\,\textbf{\textit{n}} & {\boldmath$218\ 55\ 28{\ast}$} & {\boldmath$+48\ 40\ 24{\ast}$} & 9.89091 & 17.70518 & \textbf{5} & \hfill\textbf{\textit{121---150}}\\
\textit{6} & \textit{9.14527}\,\textbf{\textit{n}} & \textit{9.82569} & \textit{9.53636}\,\textbf{\textit{n}} & \textit{281 47 24} & \textit{+26 41 39} & \textit{9.88390} & \textit{17.34103} & \textit{6} & \smash{\raisebox{-.55\baselineskip}{$\left.\rule[-.9\baselineskip]{0pt}{1.9\baselineskip}\right\}$\,\textbf{\textit{151---180}}}}\\
\textbf{6} & 9.03468\,\textbf{\textit{n}} & 9.76987 & 9.58518\,\textbf{\textit{n}} & {\boldmath$280\ 25\ 32$} & {\boldmath$+32\ 44\ \phantom{0}0$} & 9.85220 & 18.92633 & \textbf{6} & \\
\textbf{7} & 8.91504 & 9.92940 & 9.16560\,\textbf{\textit{n}} & {\boldmath$264\ 28\ 27$} & {\boldmath$+\phantom{0}9\ 43\ 47$} & 9.93772 & 14.65823 & \textbf{7} & \hfill\textbf{\textit{181---210}}\\
\textbf{8} & 9.18285\,\textbf{\textit{n}} & 9.68743 & 9.42226\,\textbf{\textit{n}} & {\boldmath$287\ 22\ 31{\ast}$} & {\boldmath$+27\ 23\ 46$} & 9.75937 & 22.78534 & \textbf{8} & \hfill\textbf{\textit{211---240}}\\
 & & & & & & & & & \\
\textbf{9} & 9.30217 & 9.56496 & 9.49946\,\textbf{\textit{n}} & {\boldmath$241\ 21\ 52$} & {\boldmath$+37\ \phantom{0}2\ 46$} & 9.71954 & 23.44684 & \textbf{9} & \hfill\textbf{\textit{241---270}}\\
\textbf{10} & 9.19956 & 9.81358 & 8.35223 & {\boldmath$256\ 19\ 50$} & {\boldmath$-\phantom{0}1\ 55\,\mathit{30}{\ast}$} & 9.82630 & 20.87349 & \textbf{10} & \hfill\textbf{\textit{271---300}}\\
\textbf{11} & 8.94385 & 9.73340 & 9.13690\,\textbf{\textit{n}} & {\boldmath$260\ 46\ 43$} & {\boldmath$+14\ \phantom{0}2\ \phantom{0}0$} & 9.75221 & 23.78987 & \textbf{11} & \hfill\textbf{\textit{301---330}}\\
\textit{12} & \textit{8.76947}\,\textbf{\textit{n}} & \textit{9.76160} & \textit{8.93117}\,\textbf{\textit{n}} & \textit{275 48 51} & \textit{+\phantom{0}8 21 46} & \textit{9.76849} & \textit{22.56917} & \textit{12} & \smash{\raisebox{-.55\baselineskip}{$\left.\rule[-.9\baselineskip]{0pt}{1.9\baselineskip}\right\}$\,\textbf{\textit{331---360}}}}\\
\textbf{12} & 8.77953\,\textbf{\textit{n}} & 9.76717 & 9.00049\,\textbf{\textit{n}} & {\boldmath$275\ 52\ 28$} & {\boldmath$+\phantom{0}9\ 34\ 39$} & 9.77566 & 22.27315 & \textbf{12} & \\
\textbf{13} & 8.71864\,\textbf{\textit{n}} & 9.79411 & 9.12630\,\textbf{\textit{n}} & {\boldmath$274\ 48\ 16$} & {\boldmath$+12\ \phantom{0}5\ \phantom{0}9$} & 9.80537 & 23.17777 & \textbf{13} & \hfill\textbf{\textit{361---390}}\\
\end{tabular}}\end{center}

\vspace{2\baselineskip}
\begin{center}[\textbf{h 6)} \textbf{Apices from 60 or more (\textit{m}) stars each}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf., on Table h 6), the addendum $\gamma$) given on S. 472, bottom right.]}\endgroup{} (letter passage [60] ff., S. 443):]\end{center}

\begin{center}\resizebox{\textwidth}{!}{\footnotesize
}\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{On this footnote of \textsc{Gauss}, which still requires clarification, cf. the first footnote, S. 444.]}\endgroup
\clearpage\SourceLeaf{477}\HistoricalHead{472}{L}{MOTION OF THE SOLAR SYSTEM. PART B: TABLES.}
\begin{center}\large[\textit{Remarks on Tables h\,1 to h\,6, S. 468---471:}]\end{center}
\noindent\begin{minipage}[t]{.485\textwidth}\setlength{\parindent}{1.2em}
\begin{center}[\(\alpha\)) \textsf{\textbf{Corrections.}}]\end{center}
[\(\alpha\)\,1) In transferring the numerical values from the individual computation sheets into Tables h\,1 to h\,6, S. 468---471, \textsc{Gauss} made the following slips:

\begin{center}\footnotesize
\adjustbox{max width=\linewidth}{

\end{center}

In Table h\,5, S. 470 at the bottom:

\begin{center}\footnotesize
\adjustbox{max width=\linewidth}{%
}
\end{center}

\textit{\textsc{Gauss} continues computing with the wrong values; the wrong digits are printed in italics in Tables h\,1 to h\,6 (S. 468---471).}]

[\(\alpha\)\,2) On the \textit{18th and 36th decade} as well as the \textit{6th and 12th thirty} cf. the footnote S. 470.]
\end{minipage}\hfill
\begin{minipage}[t]{.485\textwidth}\setlength{\parindent}{1.2em}
\begin{center}[\(\beta\)) \textsf{\textbf{Explanations.}}]\end{center}
[\(\beta\)\,1) \textit{In columns 16---17} of tables h\,2) and h\,4) those right ascension and declination values are \textit{marked by an asterisk} which \textsc{Gauss} himself in his letter to \textsc{Olbers} (S. 442---443 at [56] to [59]) particularly emphasizes as \textit{extreme values}.]

[\(\beta\)\,2) \textit{The number m of the} \textit{stars used} for table h\,5) and h\,6), S. 470---471, (60 to 390) is in each case to be seen from column 18\,a, S. 471.]

[\(\beta\)\,3) In the \textit{elimination computation for the} 19th to 21st decade as well as for the »\textit{7th thirty}« arising from their union, \textsc{Gauss} exceptionally uses \textit{six-place} (otherwise 5-place) logarithms; for the 19th to 21st decade he even computes the antapex from only 10 stars to \textit{tenths of arc seconds}

\begin{center}\footnotesize
\begin{tabular}{l|c|c}
& A & D \\
\hline
&& \\
19th decade & \(84^0\,\phantom{0}2'\,29\overset{\prime\prime}{,}7\) & \(-15^0\,26'\,14\overset{\prime\prime}{,}4\) \\
20.\quad\ » & 83\ \ 30\ \ 23,6 & \(+\)\ \ 0\ \ 56\ \ 25,4 \\
21.\quad\ » & 88\ \ 24\ \ 38,6 & \(-\)\ \ 7\ \ 44\ \ \ \ 9,6 \\
\end{tabular}
\end{center}

\noindent otherwise only to \textit{full} arc seconds.]

\begin{center}[\(\gamma\)) \textsf{\textbf{Supplement to table h\,6), S. 471 below:}}]\end{center}

\begin{center}\footnotesize
\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|lll}
\hline\hline
\begin{tabular}{@{}c@{}}[\textit{Nos. of the}\\\textit{ranking list:}]\end{tabular} & [\(\log X\)] & [\(\log Y\)] & [\(\log Z\)] \\
\hline\hline
&&& \\
\textit{1--- 60}*) & 9,20789 & 9,69539 & 9,60756\,\textbf{\textit{n}} \\
\textit{61---120}*) & 9,07893 & 9,84011 & 9,67139\,\textbf{\textit{n}} \\
\textit{121---180}*) & 9,06830 & 9,70110 & 9,66346\,\textbf{\textit{n}} \\
\textit{181---240}*) & 8,64281\,\textbf{\textit{n}} & 9,82146 & 9,30609\,\textbf{\textit{n}} \\
\textit{241---300}*) & 9,28161 & 9,69512 & 9,19067\,\textbf{\textit{n}} \\
\textit{301---390}\phantom{*)} & \multicolumn{3}{c}{missing in the posthumous papers} \\
&&& \\
\textit{1---120}**) & 9,16313 & 9,77847 & 9,64267\,\textbf{\textit{n}} \\
\textit{121---240}*) & 8,44693 & 9,76528 & 9,52481\,\textbf{\textit{n}} \\
\textit{241--390}*) & 8,82177 & 9,73848 & 9,15510\,\textbf{\textit{n}} \\
&&& \\
\textit{1---180}\(\dagger\)) & 8,98450 & 9,74942 & 9,66370\,\textbf{\textit{n}} \\
\textit{1---390}\(\dagger\dagger\)) & [8,91406 & 9,75819 & 9,47160\,\textbf{\textit{n}}] \\
\end{tabular}\end{adjustbox}
\end{center}
\end{minipage}

\medskip
\noindent\rule{.25\textwidth}{.4pt}\par
{\footnotesize
[*) Compiled from the elimination slips.]

[**) Computational error in the elimination.]

[\(\dagger\)) Written on the title page of the doctoral theses defended by Dr. med. L. F. \textsc{Gazert} on 10 March 1838 in Göttingen.]

[\(\dagger\dagger\)) In the posthumous papers there stand only the direction cosines
\[

\]
}
\clearpage\SourceLeaf{478}\HistoricalHead{473}{R}{ADDITIONS TO THE APEX COMPUTATION BY RANK.}\HistoricalFoot{XI1.}{60}
\begin{center}{\large\textsf{\textbf{[i) (S. 473--474) Additions to the large ranking list on S. 462--465.]}}}\end{center}
\begin{center}\textsf{\textbf{[i1) Deviating designation of individual stars by G\textsc{auss}.]}}\end{center}
\noindent{\footnotesize
\begin{minipage}[t]{0.485\textwidth}\centering
\adjustbox{max width=\linewidth}{%
\end{minipage}}

\noindent\rule{0.25\textwidth}{.4pt}

{\small
[\textsuperscript{*}) The same symbols H, M, N, P, --, V are attached to the stars concerned in column 5 of the large ranking list on page 462---465.]

[\textsuperscript{**}) \textsc{Gauss} uses the \textit{old} star catalog of \textsc{Tobias Mayer}: »\textit{Fixarum Zodiacalium Catalogus novus ex observationibus Gottingensibus ad initium anni 1756 constructus. Auctore \textsc{Tobia Mayer}}«, published in: »\textsc{Tobiae Mayeri} \textit{Opera inedita}, vol. 1, Gottingae 1775«. Beside the old star numbers, the star numbers, somewhat higher throughout, from the following \textit{revision} are placed here in square brackets: »\textit{\textsc{Tobias Mayer's} Sternverzeichniss, nach den Beobachtungen auf der Göttinger Sternwarte in den Jahren 1756---1760 neu bearbeitet von \textsc{Arthur Auwers}}, Leipzig 1894«.]

[\textsuperscript{***}) The star Åbo No. 10 is later inadvertently omitted, cf. S. 474, last footnote.]

[\dag) \textsc{Joseph Piazzi}, \textit{Praecipuarum stellarum inerrantium positiones mediae ineunte saeculo XIX ex observationibus habitis in specula Panormitana ab anno 1792 ad annum 1813.} Panormi 1814.]

[\dag\dag) Åbo No. 540 (Anonyma) \(=\) \textsc{Boss} 5976 is inadvertently entered twice by \textsc{Gauss} in the ranking list, cf. S. 461, first footnote.]

[\dag\dag\dag) »\textit{d} Eridani« means with \textsc{Gauss} \(\mathrm{o}^2\) Eridani, cf. S. 453, footnote 1).]

[\textsuperscript{*}\dag) \textit{b} Vulpeculae is, in the apex computation by zones (S. 475---480), probably inadvertently, called »6 Vulpeculae«.]
}
\clearpage\SourceLeaf{479}\HistoricalHead{474}{L}{MOTION OF THE SOLAR SYSTEM. PART B: TABLES.}

\begin{center}{\sffamily\bfseries [12) Computational errors.]}\end{center}

\begin{center}\small
\adjustbox{max width=\linewidth}{
}
\end{center}

\begin{center}{\sffamily\bfseries [13) Other oversights in setting up the large ranking list (S. 462---465):]}\\[2pt]
{[}\textit{Three stars taken in twice}***) \textit{by oversight}:]\end{center}

\begin{center}\small
\adjustbox{max width=\linewidth}{%
}
\end{center}

\begin{center}{[}\textit{Three stars inadvertently omitted}:]\end{center}

\begin{center}\small
\adjustbox{max width=\linewidth}{%
\\
\end{tabular}}
\end{center}

\noindent\rule{.3\textwidth}{.4pt}

{\small
[*) The same symbols F and $\ast$ are used in column 5 of the large ranked list (S. 462---465).]

[**) On the abbreviation of the names of the constellations cf. S. 466.]

[***) \textsc{Gauss} overlooks the double entry of the three stars named and therefore carries out all computations for them \textls[120]{twice}, independently of one another. For this reason one of them, $\delta$ Cassiopeae, has been chosen as the example on S. 467.]

[\textdagger)\,\textdagger\textdagger) In his preliminary ordering slips (cf. [70], S. 461) \textsc{Gauss} writes, when ordering:]
}

\begin{center}\small
\adjustbox{max width=\linewidth}{\begin{tabular}{l|c|c}
\hline\hline
[of the 35 stars Åbo No. 1---46:] & [of the 35 stars Åbo No. 47---92:] & [of the 140 stars Åbo No. 1---198:]\\
\hline\hline
[79]$\left\{\begin{tabular}{@{}r@{\quad}l@{}}{[}Åbo No.] & {[}log E.-B.]\\
.. & .......\\
7 & 9,59645\\
9 & 9,57414\\
37 & 9,56359\\
39 & 9,54825\\
26 & 9,54226\\
21 & 9,52019\\
{[}correct] 36 & 9,51630\,[\textdagger)]\\
13 & 9,49074\\
32 & 9,46505\\
2 & 9,43206 [etc.]\end{tabular}\right.$ & \begin{tabular}{@{}r@{\quad}l@{}}{[}Åbo No.] & {[}log E.-B.]\\
.. & .......\\
73 & 9,32231\\
76 & 9,30089\\
84 & 9,29541\\
51 & 9,29062\\
62 & 9,25826\\
91 & 9,24249\\
{[}wrong] \textbf{36} & 9,23545\,[\textdagger)]\\
63 & 9,10388\\
52 & 9,08577\\
80 & 9,03044 [etc.]\end{tabular} & \begin{tabular}{@{}r@{\ }l@{}}{[}Åbo No.] & {[}log E.-B.]\\
... & ......\\
10\textbf{9}, & 18260\,[\textdagger\textdagger)]\\
11 & 9,15959\\
63 & 9,10388\\
104 & 9,09646\\
186 & 9,09574\\
52 & 9,08577\\
5 & 9,04020\\
80 & 9,03044\\
189 & 9,02743\\
106 & 9,01588\end{tabular}\\
\end{tabular}}
\end{center}

[Here, then, the following two errors arise:]

[\textdagger) In the middle column Åbo No. 56 (instead of No. 36) ought to stand at 9,23545. This slip entails the double entry of Åbo No. 36 and at the same time the omission of the star Åbo No. 56.]

[\textdagger\textdagger) In the last column \textsc{Gauss}, as indicated above, wrote the characteristic 9 of the first logarithm so close beside the correct star number Åbo No. 10 that he later wrongly reads this number as Åbo No. 109. This slip thus entails the double entry of the star Åbo No. 109 and at the same time the omission of the star Åbo No. 10.]
\clearpage\SourceLeaf{480}\HistoricalHead{475}{R}{APEX DISTANCE AND PECULIAR VELOCITY.}\HistoricalFoot{}{60*}
\begin{center}\textbf{\sffamily [k) (S. 475---476) Preparations for the second (“zonewise”) apex computation.]}\end{center}

[Notation:

The notations \(R\) (linear velocity of the sun), \(x\), \(y\), \(z\) (place of the star), \(\xi\), \(\eta\), \(\zeta\) (direction cosines of the E.-B.), \(\psi^0\) and \(\psi\) (position angle of the observed or, respectively, of the parallactic \SourceUncertain{motion),}{Bewegun[clipped]} \(\omega=\psi-\psi^0\) (deviation in direction of the parallactic motion from the observed motion), retain \SourceUncertain{their}{i[clipped]} meaning given on S. 455---456; on the other hand, \textsc{Gauss} here denotes by \(A\) and \(D\) the right ascension \SourceUncertain{and}{un[clipped]} declination of the \textls[200]{apex} (no longer of the antiapex), and by \(\mu\) the cosine of the antiapex distance of the \SourceUncertain{point}{Punkt[clipped]} \(Q\) (Figure 10), where \(Q\) again, as on S. 419, denotes the point with the coordinates \(\xi\), \(\eta\), \(\zeta\) which lies \SourceUncertain{on}{a[clipped]} the heliocentric unit sphere \(90^0\) away from the star in the direction of its E.-B.; further by \(X\), \SourceUncertain{\(Y\),}{[clipped],} \(Z\) the \textls[200]{direction cosines} (instead of the components) of the velocity of the sun \SourceUncertain{taken}{genommen[clipped]} with reversed sign, hence the coordinates of the antiapex on the heliocentric \SourceUncertain{unit sphere.}{Einheitskug[clipped]} Further, \(\vartheta\) denotes at one time the antiapex distance, at another the apex distance of a star. \(\Delta\) \SourceUncertain{denotes}{bedeut[clipped]} (Fig. 11) the declination of the foot of the perpendicular dropped from the apex to the meridian of the star (\(\alpha\), \(\delta\)) on the \SourceUncertain{sphere}{Sph[clipped]}. Equinox \(=1792{,}5\).]

\begin{center}\textbf{\sffamily [\SourceUncertain{k1}{kl}): Computation of \(\boldsymbol{\vartheta}\), \(\boldsymbol{\psi}\) and \(\boldsymbol{\omega=\psi-\psi^0}\).]}\end{center}

\noindent\begin{minipage}[t]{0.48\textwidth}
\centering [\textls[200]{Method of direction cosines}\textsuperscript{*)}.]

\medskip
\GaussFigure{e-057}{\begin{tikzpicture}[scale=0.78,font=\sffamily\small]
\coordinate (S) at (0,0);
\coordinate (Q) at (5,3.6);
\coordinate (A) at (5.4,1.0);
\draw[thick] (S) to[out=50,in=203] (Q);
\draw[thick,->] (3.6,3.15) -- (4.3,3.38);
\draw[thick] (Q) -- (A);
\draw[thick] (S) to[out=20,in=180] (A);
\draw (S) ++(20:0.9) arc (20:50:0.9);
\node[rotate=40] at (0.6,0.45) {$\omega$};
\node[rotate=45] at (1.7,2.45) {90$^0$};
\node[rotate=28] at (3.15,3.55) {E-B.};
\node at (4.55,2.35) {($\mu$)};
\node at (2.7,1.15) {(m)};
\node at (2.7,0.3) {$\vartheta$};
\node[above] at (Q) {Q($\xi$,$\eta$,$\xi$)};
\node[right,align=left] at (A) {Antiapex\\(X,Y,Z)};
\node[left,align=center] at (-0.05,-0.25) {Star\\(x,y,z)};
\foreach \p in {S,Q,A} \draw[fill=white] (\p) circle (2.5pt);
\end{tikzpicture}}

[Figure 10.]

\medskip
\adjustbox{max width=\linewidth}{\begin{tabular}{@{}l@{\quad}l@{}}
[80] & $\left\{\begin{array}{l}[\log X=9{,}10096,\\ \phantom{[}\log Y=9{,}94509,\\ \phantom{[}\log Z=9{,}65850\,n\end{array}\right.$\\
 & (S. 472, last footnote).]\\[1ex]
[81] & $\left\{\begin{array}{l}\xi.X+\eta.Y+\zeta.Z=\mu,\\ x.X+y.Y+z.Z=m=\SourceUncertain{\cos}{ccs}\vartheta,\\ \text{[wo $\vartheta$ die Antiapexdistanz des Sterns,}\\ \cos\omega=\mu:\sin\vartheta.\text{]}\end{array}\right.$
\end{tabular}}

\medskip
\raggedright\noindent\rule{0.5\linewidth}{0.4pt}

\justifying\footnotesize\hspace*{\parindent}[*) The method of direction cosines was tried out by \textsc{Gauss} only \textls[200]{once} (for 61 Cygni), but otherwise rejected, presumably because it seemed to him too inaccurate to determine \(\vartheta\) and \(\omega\) by their cosine. For the star 61 Cygni, too, \textsc{Gauss}, as it seems, computed the angles \(\vartheta\) and \(\omega\) \textls[200]{first} by the trigonometric method and only \textls[200]{afterwards}, as a mere check on the computation, once more by means of the direction cosines.]
\end{minipage}\hfill\vrule\hfill
\begin{minipage}[t]{0.48\textwidth}
\centering [\textls[200]{Trigonometric method}.]

\medskip
\GaussFigure{e-058}{
}

\raggedright[and as a check on the computation:]

\centering
%

[\(\sin(\alpha-A)\) and \(\sin\psi\) have the same sign.]

[\(\omega=\psi-\psi^0\)].
\end{minipage}
\clearpage\SourceLeaf{481}\HistoricalHead{476}{L}{MOTION OF THE SOLAR SYSTEM. PART B: TABLES.}
\begin{center}[\textsf{\textbf{k2) Comparison of the two components of the residual error (peculiar velocity)}} \textsuperscript{*})]\end{center}

\begin{center}\small
%
\\
\hline\hline
[\(\rightarrow\)] 1 & 3,10858 & 4,42048\\
2 & 3,17948 & 2,28855\\
3 & 6,02059 & 3,25384\\
4 & 3,66262 & 2,60888\\
5 & 5,42921 & 2,49761\\
6 & 5,90887 & 2,53734\\
7 & 4,50233 & 1,49769\\
8 & 4,00791 & 1,74460\\
9 & 3,84649 & 1,59931\\
10 & 2,84821 & 1,39166\\
11 & 3,64267 & 1,02489\\
12 & 2,34721 & 1,33984\\
13 & 5,13564 & 4,23279\\
14 & 5,65299 & 1,61739\\
{}[\(\rightarrow\)]15 & 2,30647 & 3,12695\\
{}[\(\rightarrow\)]16 & 3,84712 & 5,00749\\
17 & 3,21786 & 2,79499\\
{}[\(\rightarrow\)]18 & 3,03955 & 4,75296\\
19 & 4,11297 & 1,20081\\
{}[\(\rightarrow\)]20 & 2,38177 & 4,46782\\
\hline
\begin{tabular}[b]{@{}l@{}}[Carried\\forward]\end{tabular} & [78,19854] & [53,40589]
\end{tabular}\hfil\vrule width 1pt\hfil
\begin{tabular}[t]{r|r|r}
\hline\hline
\begin{tabular}[c]{@{}c@{}}[Dec-\\ade]\end{tabular} & \([\Sigma\{(\sin\omega)^2\}]\) & \begin{tabular}[c]{@{}c@{}}\([\Sigma\{(\cos\omega\)\\\(-\boldsymbol{R}.\sin\vartheta)^2\}]\)\end{tabular}\\
\hline\hline
\begin{tabular}[b]{@{}l@{}}[Carried\\forward]\end{tabular} & [78,19854] & [53,40589]\\
21 & 3,12608 & 0,87619\\
22 & 2,91396 & 2,48310\\
23 & 5,80212 & 1,03326\\
{}[\(\rightarrow\)]24 & 4,94597 & 6,81324\\
{}[\(\rightarrow\)]25 & 2,75839 & 6,90767\\
{}[\(\rightarrow\)]26 & 3,91602 & 5,06601\\
27 & 3,01254 & 2,95640\\
28 & 3,95770 & 3,33246\\
{}[\(\rightarrow\)]29 & 2,31081 & 5,99653\\
30 & 3,68402 & 2,55750\\
{}[\(\rightarrow\)]31 & 2,50003 & 5,36039\\
32 & 5,54717 & 2,03607\\
{}[\(\rightarrow\)]33 & 1,96341 & 5,18868\\
{}[\(\rightarrow\)]34 & 1,33958 & 2,78036\\
{}[\(\rightarrow\)]35 & 2,29995 & 6,73026\\
{}[\(\rightarrow\)]36 & 4,92083 & 5,84199\\
{}[\(\rightarrow\)]37 & 3,57546 & 6,15206\\
38 & 5,28332 & 3,16071\\
39 & 3,58575 & 2,63143\\
\hline
 & [145,64165] & [131,31020]
\end{tabular}\hfil
\begin{tabular}[t]{c|r|r}
\hline\hline
[Thirty] & \([\Sigma\{(\sin\omega)^2\}]\) & \begin{tabular}[c]{@{}c@{}}\([\Sigma\{(\cos\omega\)\\\(-\boldsymbol{R}.\sin\vartheta)^2\}]\)\end{tabular}\\
\hline\hline
1 & 12,30865 & 9,96287\\
2 & 15,00070 & 7,64383\\
3 & 12,35673 & 4,84160\\
4 & 8,83809 & 3,75639\\
5 & 13,09510 & 8,97713\\
6 & 10,10453 & 12,55544\\
7 & 9,62082 & 6,54482\\
8 & 13,66205 & 10,32960\\
9 & 9,68695 & 14,93008\\
10 & 9,95253 & 11,88649\\
11 & 10,01061 & 12,58514\\
12 & 8,56036 & 15,35261\\
13 & 12,44453 & 11,94420\\
\hline
390 & 145,64165 & 131,31020 [\textsuperscript{**})]\\
30 & 11,203204 & 10,100785\\
10 & \textsf{\textbf{3,734401}} & \textsf{\textbf{3,366928}}\\
\multicolumn{1}{l}{\(\Sigma\) Sq.} & \multicolumn{1}{r}{57,2899} & \multicolumn{1}{r}{124,4257}\\
\multicolumn{1}{l}{\(\left.\begin{tabular}{@{}c@{}}E. m.\\für 10\end{tabular}\right\}\)} & \multicolumn{1}{l}{\(\pm\)1,228} & \multicolumn{1}{l}{\(\pm\)1,809}\\
\multicolumn{1}{l}{for final r.} & \multicolumn{1}{l}{\(\pm\)0,1966} & \multicolumn{1}{l}{\(\pm\)0,2898}\\
\multicolumn{1}{l}{\textsf{\textbf{Difference}}} & \multicolumn{2}{l}{\textsf{\textbf{+0,367473=1,0494.e}}[\textsuperscript{***})].}\\
\multicolumn{1}{l}{\textsf{\textbf{m. E.}}} & \multicolumn{1}{l}{\textsf{\textbf{\(\pm\)0,34936}}} & \multicolumn{1}{l}{}
\end{tabular}
\end{center}

The probability that the error lies between \(-\infty\) and \(-\)1,0494.\(e\) is nearly 0,147[\textdagger)].
\noindent\textsf{\textbf{One can therefore bet almost 6 to 1 that}}

\noindent\hspace*{\parindent}\textsf{\textbf{[(86)]}}\hfill\textsf{\textbf{\(\boldsymbol{\varSigma}\) sin \((\boldsymbol{\psi}-\boldsymbol{\psi}^0)^2\) is greater than \(\boldsymbol{\varSigma}\,\{\)cos \((\boldsymbol{\psi}-\boldsymbol{\psi}^0)-\boldsymbol{R}\) . sin \(\boldsymbol{\vartheta}\}^2\)}} [\textdagger\textdagger)].\hfill\null

\noindent\rule{.3\textwidth}{.4pt}

\noindent\hspace*{\parindent}[\textsuperscript{*}) \(\left.\begin{array}{@{}ll@{}}\cos\omega-\boldsymbol{R}.\sin\vartheta & \text{in Richtung zum Antiapex,}\\ \sin\omega & \text{in Richtung senkrecht dazu,}\end{array}\right\}\ (\omega=\psi-\psi^0)\)

\noindent both linear and transverse, in units of the mean linear proper motion of all 390 stars.]

[\textsuperscript{**}) Let the residual error for the \(i\)th decade be denoted by \(w_i\); then one obtains

\begin{center}\small
\adjustbox{max width=\linewidth}{\begin{tabular}{l|r|r|c|c|r|c|c}
\hline\hline
 & & & & & & \multicolumn{2}{c}{mean\ error}\\
 & & & & & & \multicolumn{2}{c}{\(\overbrace{\hspace{11em}}\)}\\
{}[87] & \multicolumn{1}{c|}{\begin{tabular}[c]{@{}c@{}}\(w_1\)\\1st\,decade\end{tabular}} & \multicolumn{1}{c|}{\begin{tabular}[c]{@{}c@{}}Sum\\\([w]\)\end{tabular}} & \begin{tabular}[c]{@{}c@{}}Mean value\\\(W=\)\\\([w]:39\)\end{tabular} & \begin{tabular}[c]{@{}c@{}}De-\\viation\\\(v_1=w_1-W\)\end{tabular} & \multicolumn{1}{c|}{\begin{tabular}[c]{@{}c@{}}\(\Sigma\) Sq.\\\([vv]\)\end{tabular}} & \begin{tabular}[c]{@{}c@{}}\(m(w)\)\\\(=\sqrt{[vv]:38}\)\end{tabular} & \begin{tabular}[c]{@{}c@{}}\(M(W)\)\\\(=m(w):\sqrt{39}\)\end{tabular}\\
\hline\hline
\(p_1=\Sigma\sin^2\omega\) & 3,10858 & 145,64165 & 3,734401 & \(-\)0,62582 & 57,2899 & \(\pm\)1,228 & \(\pm\)0,1966\\
\(p_2=\Sigma(\cos\omega-\boldsymbol{R}.\sin\vartheta)^2\) & 4,42048 & 131,31020 & 3,366928 & \(+\)1,05355 & 124,4257 & \(\pm\)1,809 & \(\pm\)0,2898\\
\hline
\multicolumn{1}{c|}{\(p_1-p_2\)} & \(-\)1,31190 & \(+\)14,33145 & \textsf{\textbf{+0,367473}} & \(-\)1,67937 & \(-\)67,1358 & \(\pm\)2,187 & \textsf{\textbf{\(\pm\)0,34936}}\\
 & & & \textsf{\textbf{=1,0494.e}} & & & & \textsf{\textbf{\(=\pm\) e.]}}\\
 & & & \textsuperscript{***}) & & & & \\
\end{tabular}}
\end{center}

[\textsuperscript{***}) Insignificant computational error; correct here would be: Difference \(=+\) 0,367473 \(=\) 1,0\textbf{5185}.e.]

\noindent\hspace*{\parindent}[\textdagger) \(1{,}0494:\sqrt{2}=0{,}74203;\quad\dfrac{1-\Phi(0{,}74203)}{2}=0{,}1470;\quad\Phi(x)=\dfrac{2}{\sqrt{\pi}}\cdot\displaystyle\int_0^x e^{-t^2}\cdot dt.\)

The aforementioned correction would here have yielded:
\[
1{,}0\mathbf{5185}:\sqrt{2}=0{,}74\mathbf{377};\quad\frac{1-\Phi(0{,}74377)}{2}=0{,}14\mathbf{64}\ \text{instead of}\ 0{,}1470.]
\]

[\textdagger\textdagger) In reality, to be sure, the opposite is the case for 15 of 39 decades; they are marked above with an arrow. All the more striking is it that \textsc{Gauss} emphasizes the result [(86)] so strongly.]
\clearpage\SourceLeaf{482}\HistoricalHead{477}{R}{ZONEWISE COMPUTATION OF THE APEX FROM TEN STARS EACH.}

\begin{center}
\textsf{\textbf{[I) (S.~477---480) Zone-by-zone}}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup\textsf{\textbf{ computation of the apex from the 390 Åbo stars.]}}\\[1ex]
\textsf{\textbf{[\SourceUncertain{I1}{11}) Apices from the individual zone decades}} \begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{On the delimitation of the five »classes« (parallactic zones) cf. the last footnote on S.~478.]}\endgroup\textsf{\textbf{.]}}
\end{center}
\begin{center}
\resizebox{\textwidth}{!}{%
}
\end{center}
\clearpage\SourceLeaf{483}\HistoricalHead{478}{L}{MOTION OF THE SOLAR SYSTEM.\quad PART B: TABLES.}

\begin{center}\textbf{[12) Coefficients of the equations *) from three or more zone decades each.]}\end{center}

\begin{center}\resizebox{\textwidth}{!}{%
\right.
$}\]

\noindent[**) The final row yields for S. 480 the following coefficients from all 390 stars:
\[\adjustbox{max width=\linewidth}{$\displaystyle 
[89]\left\{%
}\end{center}

\noindent S. 462—465 each star has its »class« written beside it in column 7 as an Arabic numeral.]
\clearpage\SourceLeaf{484}\HistoricalHead{479}{R}{APEX COMPUTATION BY ZONES FROM 30 OR MORE STARS EACH.}
\begin{center}{\sffamily\bfseries [13) Apices\,*) from three or more zone decades each\,**).]}\end{center}
\noindent\resizebox{\textwidth}{!}{%
%
} & & & [$\dagger$)] & & & \\
\textbf{I} & \textbf{1---3} & & \textit{[10---390]} & {\boldmath$272^0\,36'\,26''$} & {\boldmath$+33^0\,10'\,34''$} & 9.96556 & [30] & 26.22765 & [$1\overset{\prime\prime}{.}33$---$0\overset{\prime\prime}{.}08$\SourceUncertain{6}{6 (the digit is cut off at the edge of the scan)}\\
\cline{1-2}\cline{4-10}
 & \textbf{1---3} & {\boldmath$66^0\,15'$} & \textit{[1---104} & {\boldmath$228^0\,19'\,12''$} & {\boldmath$+61^0\,43'\,17''$} & 9.69462 & [30 & 25.36840 & [$5\overset{\prime\prime}{.}13$---$0\overset{\prime\prime}{.}39$\SourceUncertain{3}{3, 5 or 8 (the digit is cut off at the edge of the scan)}\\
\textbf{II} & \textbf{4---6} & & \textit{111---264} & {\boldmath$271\;\;35\;\;47$} & {\boldmath$+50\;\;36\;\;\phantom{0}8$} & 9.66745 & 30 & 26.79923 & 0.375---0.20\SourceUncertain{3}{3, 5 or 8 (the digit is cut off at the edge of the scan)}\\
 & \textbf{7---9} & & \textit{268---388]} & {\boldmath$269\;\;\phantom{0}0\;\;51$} & {\boldmath$+\phantom{0}3\;\;31\;\;52$} & 9.79449 & 30] & 24.95689 & 0.201---0.09\SourceUncertain{6}{6 or 0 (the digit is cut off at the edge of the scan)}\\
\cline{1-2}\cline{4-10}
 & \textbf{1---3} & {\boldmath$43^0\,50'$} & \textit{[4---140} & {\boldmath$246^0\,32'\,38''$} & {\boldmath$+27^0\,49'\,44''$} & 9.84099 & [30 & 21.51334 & [$2\overset{\prime\prime}{.}25$---$0\overset{\prime\prime}{.}331$\\
\textbf{III} & \textbf{4---6} & & \textit{146---256} & {\boldmath$264\;\;\phantom{0}8\;\;35$} & {\boldmath$+11\;\;39\;\;17$} & 9.90770 & 30 & 16.91397 & 0.326---0.21\SourceUncertain{0}{0 or 6 (the digit is cut off at the edge of the scan)}\\
 & \textbf{7---9} & & \textit{258---389]} & {\boldmath$220\;\;42\;\;14$} & {\boldmath$+15\;\;55\;\;46$} & 9.61638 & 30] & 26.63454 & 0.208---0.087\\
\cline{1-2}\cline{4-10}
 & \textbf{1---3} & {\boldmath$23^0\,32'$} & \textit{[8---127} & {\boldmath$270^0\,\phantom{0}2'\,43''$} & {\boldmath$+25^0\,55'\,30''$} & 9\ 92727 & [30 & 11.06636 & [$1\overset{\prime\prime}{.}46$---$0\overset{\prime\prime}{.}35$\SourceUncertain{3}{3, 5 or 8 (the digit is cut off at the edge of the scan)}\\
\textbf{IV} & \textbf{4---6} & & \textit{129---244} & {\boldmath$235\;\;\phantom{0}3\;\;12$} & {\boldmath$+30\;\;\phantom{0}2\;\;\phantom{0}0$} & 9.83009 & 30 & 18.68435 & 0.349---0.21\SourceUncertain{5}{5, 3 or 8 (the digit is cut off at the edge of the scan)}\\
 & \textbf{7---9} & & \textit{245---378]} & {\boldmath$266\;\;35\;\;41$} & {\boldmath$+12\;\;29\;\;55$} & 9.83049 & 30] & 18.03830 & 0.218---0.106\\
\cline{1-2}\cline{4-10}
 & \textbf{1---3} & {\boldmath$11^0\,10'$} & \textit{[3---124} & {\boldmath$262^0\,16'\,24''$} & {\boldmath$+28^0\,29'\,34''$} & 9.87975 & [30 & 12.91385 & [$3\overset{\prime\prime}{.}75$---$0\overset{\prime\prime}{.}357$\\
\textbf{V} & \textbf{4---6} & & \textit{134---260} & {\boldmath$283\;\;29\;\;\phantom{0}1$} & {\boldmath$+21\;\;49\;\;35$} & 9.82548 & 30 & 17.83976 & 0.344---0.206\\
 & \textbf{7---9} & & \textit{262---385]} & {\boldmath$274\;\;39\;\;54$} & {\boldmath$+16\;\;38\;\;20$} & 9.85519 & 30] & 15.62881 & 0.206---0.095\\
 & & {\bfseries{\boldmath$0^0\;\,0'$}]} & \multicolumn{1}{l||}{\begin{tabular}{@{}l@{}}[parallact.\\equator]\end{tabular}} & & & & & & \\
\hline\hline
\multicolumn{2}{c|}{\small [13]} & \small [14] & \multicolumn{1}{c||}{\small [15]} & \small [16] & \small [17] & \small [18] & \small [18a] & \small [19] & \multicolumn{1}{c}{\small [20]}\\
\hline\hline
\multicolumn{2}{c|}{} & \multicolumn{2}{c||}{[Apex or antapex]} & & & & & & \\
\multicolumn{2}{c|}{\textbf{I}} & {\bfseries [{\boldmath$90^0\;\,0'$}---{\boldmath$66^0\,15'$}} & \textit{[10---390} & {\boldmath$272^0\,36'\,26''$} & {\boldmath$+33^0\,10'\,34''$} & 9.96556 & [30 & 26.22765 & [$1\overset{\prime\prime}{.}33$---$0\overset{\prime\prime}{.}086$\\
\multicolumn{2}{c|}{\textbf{II}} & {\bfseries{\boldmath$66^0\,15'$}---{\boldmath$43^0\,50'$}} & \textit{1---388} & {\boldmath$261\;\;16\;\;52$} & {\boldmath$+36\;\;26\;\;15$} & 9.68240 & 90 & 82.09454 & \phantom{[}5.13---0.096\\
\multicolumn{2}{c|}{\textbf{III}} & {\bfseries{\boldmath$43^0\,50'$}---{\boldmath$23^0\,32'$}} & \textit{4---389} & {\boldmath$249\;\;18\;\;46$} & {\boldmath$+21\;\;17\;\;43$} & 9.77736 & 90 & 69.96712 & \phantom{[}2.25---0.087\\
\multicolumn{2}{c|}{\textbf{IV}} & {\bfseries{\boldmath$23^0\,32'$}---{\boldmath$11^0\,10'$}} & \textit{8---378} & {\boldmath$258\;\;\phantom{0}2\;\;\phantom{0}3$} & {\boldmath$+24\;\;16\;\;54$} & 9.84801 & 90 & 49.94771 & \phantom{[}1.46---0.106\\
\multicolumn{2}{c|}{\textbf{V}} & {\bfseries{\boldmath$11^0\,10'$}--- {\boldmath$0^0\;\,0'$}} & \textit{3---385]} & {\boldmath$272\;\;38\;\;\phantom{0}8$} & {\boldmath$+23\;\;10\;\;42$}$\cdot$ & 9.84748 & 90] & 47.11967 & \phantom{[}3.75---0.095\\
\multicolumn{2}{c|}{} & \multicolumn{2}{c||}{[parallact. equator]} & & & & & & \\
\hline
\multicolumn{2}{c|}{\textbf{I---V}} & [whole sky] & \textit{[1---390]} & {\boldmath$261^0\,31'\,15''$} & {\boldmath$+27^0\,20'\,16''$} & 9.80921 & [390] & 279.39482 & [$5\overset{\prime\prime}{.}13$---$0\overset{\prime\prime}{.}086$]\\
\multicolumn{2}{c|}{} & & & \multicolumn{2}{c|}{$\underbrace{\hspace{14em}}$} & & & & \\
\multicolumn{2}{c|}{} & & & \multicolumn{2}{c|}{[Final result\,***)]} & & & & \\
\end{tabular}}

\noindent\rule{.25\textwidth}{.4pt}

{\footnotesize
[*) Computed by means of the normal equations (S. 478, bottom) of the \textsc{Gauss-Bravais-Airy} apex method from the equation coefficients compiled on S. 478. For an example of an elimination computation see S. 480.]

[**) For the division into zones according to parallactic zones (»classes«) see S. 478, last footnote.]

[***) This is the final result [63\,a] from all 390 Åbo stars on the basis of the elimination computation printed on page 480 according to the »\textsc{Gauss-Bravais-Airy} method« (S. 424 or S. 478 and 480). On the \textit{earlier} final result [63] from the \textit{same} 390 stars by the \textit{same} method cf. S. 444 bottom or S. 471 bottom.]

[$\dagger$) If one denotes by \(t\) the mean value of the \textit{linear} »transverse« (i.e. perpendicular to the radius of vision) proper motions, observed from the sun, of the fixed stars used in each case for the apex computation, then the computed \textit{linear} velocity of the \textit{sun} in space (column [18] of the tables on S. 469, 471, 477 and 479) amounts to \(=R\cdot t\).]
}
\clearpage\SourceLeaf{485}\HistoricalHead{480}{L}{MOTION OF THE SOLAR SYSTEM. PART C: REMARKS.}
\begin{center}\textsf{\textbf{[14) Elimination computation for \textsc{Gauss}'s last apex computation (390 stars).]}}\end{center}
\begin{center}[$\alpha$) \textit{The original computation of \textsc{Gauss}*)\,**) according to the \textsc{Gauss}-\textsc{Bravais}-\textsc{Airy} method (S. 424):}]\end{center}
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}
\begin{adjustbox}{max width=\linewidth}
\end{adjustbox}
\end{center}
\begin{center}[$\beta$) \textit{Key to the above computing scheme of \textsc{Gauss}:}]\end{center}
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}
\adjustbox{max width=\linewidth}{%
}
\end{center}
\begin{center}[$\gamma$) \textit{Formulas} [91] \textit{for the above computing scheme of \textsc{Gauss}:}]\end{center}
\begin{center}\small
[91]\,$\left\{\adjustbox{max width=.9\linewidth}{%
\end{tabular}}\right.$
\end{center}
\noindent\rule{.3\textwidth}{.4pt}

\noindent\hspace*{\parindent}[*) For setting up the normal equations see S. 478.]

\noindent\hspace*{\parindent}[**) $(ac:b)$ is computed by \textsc{Gauss} as the product of $(a:\sqrt{b})$ and $(c:\sqrt{b})$,\\\hspace*{4em}$(cc:b)$ as the square of $(c:\sqrt{b})$, etc. The designations $a$, $b$, $c$, \ldots, $e_1$, $f_1$, $g_1$, $h_1$, $i_1$, $h_2$, $i_2$ do not appear in \textsc{Gauss}. $m=$ number of stars (in the example $m=390$).]

\noindent\hspace*{\parindent}[***) In $X$ slight computing errors, marked by bold type.]
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{486}\HistoricalHead{481}{R}{REMARKS.}\HistoricalFoot{XI1.}{61}
\vspace*{4\baselineskip}
\begin{center}\LARGE C) REMARKS OF THE EDITOR.\end{center}

In present-day usage one understands by the »\textls[120]{proper motion}« (P.M.) of a star its motion relative to the Sun; by »\textls[120]{peculiar motion}« its motion relative to the coordinate system taken as basis; by »\textls[120]{solar motion}« or »\textls[120]{motion of the solar system}« the motion of the Sun relative to the same coordinate system; and by the »\textls[120]{parallactic motion}« of a star that proper motion which it would have solely in consequence of the solar motion, with vanishing peculiar motion. Here one must further distinguish whether one means the »\textls[120]{linear motion in space}«, or its projection onto the sphere, i.e. onto a plane of projection perpendicular to the line of sight (this projection shall in what follows always be designated as the »\textls[120]{linear transverse motion}«), or finally the »\textls[120]{angular motion}« or »\textls[120]{motion in angle}«, i.e. the angular amount of the linear transverse motion, measured from the Sun.

»\textls[120]{Apex axis}« is the name of that diameter of the celestial sphere along which the Sun and the solar system move; »\textls[120]{apex}« and »\textls[120]{antiapex}« are the names of the points where the apex axis pierces the heliocentric celestial sphere, and indeed the \textls[120]{motion of the solar system is directed from the antiapex to the apex}.

»\textls[120]{Apex distance}« and »\textls[120]{antiapex distance}« of a star is the angular distance of the star, measured from the Sun, from the apex or from the antiapex respectively.

»\textls[120]{Parallactic equator}« is the name of that great circle in the sky whose plane is perpendicular to the apex axis, whose poles are therefore the antiapex and the apex.

»\textls[120]{Parallactic latitude}« of a star is the angular distance of the star from the parallactic equator; it is the complementary angle of the apex distance and is counted positive or north toward the apex, negative or south toward the antiapex.

»\textls[120]{\textsc{Bessel}ian pole}«\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{For a \textls[120]{list} of \textls[120]{\textsc{Bessel}ian poles} see page 453, column 6.}\endgroup{} of a star is one of the two poles of that great circle on the heliocentric celestial sphere on which, observed from the Sun, the proper motion of the star takes place; in agreement with \textsc{Bessel}, it is defined most clearly by the following swimmer's rule of H.~\textsc{Kobold}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{F. W. \textsc{Bessel} in his \textit{Fundamenta Astronomiae} cited on page 411; H. \textsc{Kobold}, \textit{Untersuchung der Eigenbewegungen des Auwers-Bradley-Katalogs nach der Besselschen Methode,} Nova Acta der kais. Leop.-Carol. deutschen Akademie der Naturforscher, Bd. 64, Nr. 5, S. 221. (Halle 1895.)}\endgroup{}:

\noindent\makebox[3.5em][c]{(1)}\hspace{1.5em}$\left\{\parbox[c]{.82\textwidth}{\hspace*{\parindent}»Eine in der Richtung der Eigenbewegung mit dem Gesichte dem Mittelpunkte der Sphäre zugewandte schwimmende Figur zeigt mit ausgestreckter \textit{Linken} auf den \textsc{Bessel}schen Pol.«}\right.$

\textsc{Gauss} designates a fixed star as »\textls[120]{favorable}« or »\textls[120]{unfavorable}« according as the fixed star, observed from the Sun, approaches the antiapex or the apex. (Cf. for instance S. 409, S. 417, S. 435, S. 437, S. 439, S. 451, S. 454 (last footnote), S. 465 (footnote). Instead of »unfavorable« one nowadays often says »\textls[120]{backward-moving}« or »\textls[120]{retrograde}«.

The »\textls[120]{rank}« of a star is in \textsc{Gauss} a measure of the angular amount of its annual proper motion in the great circle; in the two »\textls[120]{rank lists}« (S. 453—454 for 71 stars, S. 462—465 for
\clearpage\SourceLeaf{487}\HistoricalHead{482}{L}{MOTION OF THE SOLAR SYSTEM. PART C.}
\noindent 390 stars) the fixed star 61 Cygni therefore takes the first place. \textsc{Gauss} cuts the rank list of the 390 stars into 39 »\textls[120]{decades}« (S.~442; S.~462---465), which shall henceforth be called »\textls[120]{rank decades}«, to distinguish them from the zone decades to be named presently. Every three rank decades form a »\textls[120]{thirty}«.

A third principle of division for the stars in \textsc{Gauss} is the apex distance or its complement, the »\textls[120]{parallactic latitude}« of the stars; by means of eight circles parallel to the parallactic equator of the heliocentric celestial sphere, which \textsc{Gauss} imagines drawn at \(11^0\,10'\), \(23^0\,32'\), \(43^0\,50'\) and \(66^0\,15'\) of northern and \SourceUncertain{southern}{südlichcr} parallactic latitude, and by combining each two strips of sky lying symmetrically to the parallactic equator into \textit{one} zone, \textsc{Gauss} obtains in all \textls[120]{five parallactic zones} and calls the stars lying in one zone a »\textls[120]{class}«. Along the parallactic equator lie the stars of class V, near the apex or the antiapex the stars of class I. As apex the position \(261^0\,51'\,7''+27^0\,5'\,52''\) in the equinox 1792,5 is taken here (cf. for instance S.~456 and S.~478, last footnote). With this division class I then contains 30 stars, but each of the other four classes 90 each of the 390 Åbo stars. Within each class \textsc{Gauss} again arranges the stars according to their rank as evident from the rank list, S.~462---465, and again combines them into decades, which shall henceforth be called »\textls[120]{zone decades}«. Every three zone decades again form a »\textls[120]{thirty}«.

It proved necessary to make \textls[120]{reference to post-Gaussian works} to a large extent, because \textsc{Gauss} already possessed in January 1822 the two methods which we nowadays are accustomed to designate as the methods of \textsc{Bravais} and \textsc{Airy}, and of (»\textsc{Bessel}«,) \textsc{Kobold} and \textsc{Harzer} respectively (cf. equation [34], S.~424 and S.~416---418), and used the latter in 1822 (cf. equation [27], S.~418), the former in 1838 (S.~442---443) for extensive apex computations, without publishing anything about it. It therefore appears justified to express in the naming of the methods that, historically considered, \textsc{Bravais} and \textsc{Airy}, \textsc{Kobold} and \textsc{Harzer} were independent re-inventors of these two methods of apex computation already applied by \textsc{Gauss}. Accordingly, the names »\textls[120]{\textsc{Gauss}-\textsc{Bravais}-\textsc{Airy} apex method}« and »\textls[120]{\textsc{Gauss}-\textsc{Kobold}-\textsc{Harzer} method of principal axes of inertia}« are used here for these two modern methods of apex computation.

\begin{center}\rule{7em}{0.4pt}\end{center}

\begin{center}\textls[120]{Remarks on \textsc{Gauss}'s letter to \textsc{Olbers} of 18 December 1821} (S.~408).\end{center}

\textsc{Gauss} first mentions his preliminary work on the apex (unfortunately lost) from the year 1819.

At the head he places as leading motif \textls[120]{\textsc{Airy}'s postulate} (variational principle): »The apex (more correctly said: the coordinate system) is to be chosen so that as much as possible of the observed P.M. is explained away by the solar motion, or: »The sum of squares of the peculiar motions of the stars is to become a minimum«. In this formulation, to be sure, \textsc{Airy}'s postulate does not yet suffice; rather, further stipulations must be added:

a) as to whether the principle is to be applied to the \textls[120]{linear} motions in space, or to the \textls[120]{linear transverse} motions, or to the \textls[120]{angular} motions or finally to certain trigonometric \textls[120]{functions} of the latter;

b) on the \textls[120]{distances of the celestial bodies} from the Sun. For the peculiar motion is equal to the P.M. minus the parallactic motion. But the latter two are not in themselves commensurable; the P.M. is given from the outset only as an angular quantity, the parallactic motion, however, as a quantity of length. One therefore needs the distance of the stars in order to convert either the P.M. into linear measure, or the parallactic motion into angular measure.
\clearpage\SourceLeaf{488}\HistoricalHead{483}{R}{REMARKS.}\HistoricalFoot{}{61*}
In his next letters to \textsc{Olbers}, \textsc{Gauss} seeks to find that answer to these questions a) and b) to which his logical conscience can say yes. Only on 29 January 1822 does he reach this goal; in the first letter we see only a first advance, a first apex definition (below, note 4): it concerns the angular motions; the distances of the stars are disposed of in such a way that the transverse peculiar motion is perpendicular to the transverse parallactic motion, and thus turns out as small as possible. The \textls[120]{sense} of direction of the P.M. is not used at all in this definition: \textsc{Gauss} therefore excludes the »\textls[120]{retrograde stars}«, i.e. those that approach the apex instead of the antiapex. It is a blind alley, which he himself calls »immature chatter«, and for which he therefore does not even set up the corresponding computing formulas.

\begin{center}\textls[120]{Individual notes.}\end{center}

1) \textls[120]{This prize question of the Göttingen Society} of Sciences, S. 405, Gött. Gel. Anz. 194th issue, 4 December 1819, was repeated in the following year, but found no one to work on it. Cf. \textsc{Gauss}'s letters to \textsc{Olbers} and \textsc{Argelander} of 22 January 1822, 16 February 1838.

2) \textsc{Airy}'s postulate, see above.

3) Here, then, \textsc{Gauss} from the outset puts in the foreground the difficulties which precisely the retrograde stars cause in working out a fundamentally satisfactory definition of the apex of the solar motion.

4) \textsc{Gauss}'s \textls[120]{first apex definition} can thus be formulated roughly as follows: The sum of squares, extended over all nonretrograde stars, of their P.M. components on the sphere perpendicular to the great circle (star–antiapex) is to be a minimum. The most strongly moving stars, such as 61 Cygni, thus receive the greatest weight here (cf., however, note 8). On six further apex definitions of \textsc{Gauss} cf. notes 10, 20, 21, 26 and 31.

5) \textsc{Gauss} arrives at his \textls[120]{final formulas for the computation of the apex} in his letters to \textsc{Olbers} of 15 January 1822 (formulas of \textsc{Kobold-Harzer}) and of 29 January 1822 (formulas of \textsc{Airy}). Later, when after a long pause he resumes his investigations in 1837, he computes only with \textsc{Airy}'s formulas, after a graphical counting control method (Note 34) had decided in favor of \textsc{Airy}'s method.

6) To this principle, that one must first \textls[120]{seek out the retrograde stars by successive approximation} in order then to exclude them in the final computation of the apex, \textsc{Gauss} remains faithful later as well in all applications of the »\textsc{Kobold-Harzer} formulas«, whereas conversely he lets \textls[120]{all} observed proper-motion stars without exception enter into the »\textsc{Airy} formulas«.

7) In his letter to \textsc{Gauss} of 29 December 1821, \textsc{Olbers} supplies the more detailed information about his (\textsc{Olbers}'s) apex method that \textsc{Gauss} had missed.

7 a) See the derivation in Note 9 a).

7 b) See the confirmation in Note 9 a).

8) Note \textsc{Gauss}'s change of standpoint around the turn of the year 1821/22. On 18 December 1821 he considers it a still unavoidable evil to draw on, for the definition of the apex, besides the directions also the magnitudes of the proper motions observed on the sphere; from 15 January 1822 on, by contrast, he takes \textls[120]{as determining elements for all his apex definitions} without exception \textls[120]{only the directions} (position angles) of the observed proper motions, no longer their magnitudes. \textsc{Gauss} comes to speak of the danger that, in the \textls[120]{presence of systematic catalogue errors} in the star catalogues used, the observed proper motions must falsify the solar apex computed from them the more strongly, the smaller their amount, in his letter to \textsc{Olbers} of 5 April 1838, where he arranges the
\clearpage\SourceLeaf{489}\HistoricalHead{484}{L}{MOTION OF THE SOLAR SYSTEM. PART C.}
\noindent stars in groups (decades etc.) according to the decreasing amount of their proper motions and applies \textsc{Airy}'s method to each group separately.

\begin{center}\rule{.18\textwidth}{.4pt}\end{center}

\begin{center}\textls[120]{Remarks on \textsc{Olbers}'s letter to \textsc{Bessel} of 24 December 1821 and on \textsc{Olbers}'s letter to \textsc{Gauss} of 29 December 1821.}\end{center}

\textsc{Olbers}'s letters to \textsc{Bessel} and to \textsc{Gauss} of 24 and 29 December 1821 (for the texts of the letters see pages 411 and 413) largely coincide in content; in the individual data slight discrepancies appear, for example:

\begin{center}
\adjustbox{max width=\linewidth}{\begin{tabular}{l|c|c}
\hline\hline
 & in the letter to \textsc{Bessel} & in the letter to \textsc{Gauss}\\
\hline\hline
the coefficient of \(P\) in the equation for \(\Sigma\varepsilon'\) . . . . & 174,6\textbf{3}3 & 174,6\textbf{5}3\\
\hline
\(\left.\begin{tabular}{@{}l@{}}the apex computed by the\\ formula \(\Sigma\varepsilon=\Sigma\varepsilon'=0\)\end{tabular}\right\}\) . . . . . . . . . . . . \(A\) & \(276^0\,23'\) & \(276^0\,23{}^{1}\!/{}_{2}\)\\
the limiting values for \(D\) . . . . . . . . . . . . . . \(\left\{\vphantom{\begin{tabular}{@{}c@{}}1\\1\end{tabular}}\right.\) & \begin{tabular}{@{}c@{}}\(17^0\,3\)\textbf{7}\('\)\\ \(13^0\,26'\)\end{tabular} & \begin{tabular}{@{}c@{}}\(17^0\,3\)\textbf{6}\({}^{1}\!/{}_{2}\)\\ \(13^0\,26{}^{1}\!/{}_{2}\)\end{tabular}\\
\hline
\(\left.\begin{tabular}{@{}l@{}}der Apex nach der Methode der\\ kleinsten Quadrate berechnet\end{tabular}\right\}\) . . . . . . . \(\left\{\begin{tabular}{@{}l@{}}\(A\)\\ \(D\)\end{tabular}\right.\) & \begin{tabular}{@{}c@{}}\(269^0\,23'\)\\ \(68^0\,\)\textbf{40}\(\boldsymbol{'}\)\end{tabular} & \begin{tabular}{@{}c@{}}\(269^0\,23'\,\)\,\textbf{8}\(\boldsymbol{''}\)\\ \(68^0\,\)\textbf{39}\(\boldsymbol{'}\)\,\textbf{56}\(\boldsymbol{''}\)\end{tabular}\\
\end{tabular}}
\end{center}

\begin{center}\textls[120]{Individual notes.}\end{center}

9) \textsc{Olbers} cites \textsc{Nicol. Cacciatore}, the assistant and later successor of \textsc{Piazzi} in Palermo. The citation presumably refers to a passage on the 5th page of the preface of J. \textsc{Piazzi}'s star catalogue: \textit{Praecipuarum stellarum inerrantium positiones mediae ineunte saeculo XIX ex observationibus habitis in specula Panormitana 1792---1813,} Panormi 1814.

By d Eridani, S. 413, the star »KEID« \(=\) \SourceUncertain{o}{0}\textsuperscript{2} Eridani \(=\) Piazzi IV\textsuperscript{h} 29 is presumably to be understood here.

The star with half weight, S. 413, is presumably not meant to be c Eridani, as stands in the original of the letter, but e Eridani \(=\) Piazzi III\textsuperscript{h} 47, which \textsc{Cacciatore} loc. cit. likewise uses.

9 a) \textls[120]{Derivation of \textsc{Olbers}'s apex formula:}

Let, say, \(V\) denote the linear proper velocity of the sun, and \(-X\), \(-Y\), \(-Z\) the Cartesian components of \(V\). Then
\[
\left.\begin{aligned}
-X&=V.\cos.D.\cos A\\
-Y&=V.\cos.D.\sin A\\
-Z&=V.\sin D
\end{aligned}\quad\right\}
\begin{tabular}{c}if \(A\) and \(D\)\\ denote the right ascension and declination\\ of the apex.\end{tabular}
\]
\noindent\textsc{Olbers} puts
\[
\frac{X}{Z}=P=\operatorname{cotang}D.\cos A\quad\text{and}\quad\frac{Y}{Z}=Q=\operatorname{cotang}D.\sin A.
\]

The linear parallactic motion of a star \((\alpha,\delta)\) amounts along the parallel to
\[
-\sin\alpha.X+\cos\alpha.Y,
\]
\noindent in declination to
\[
-\sin\delta.\cos\alpha.X-\sin\delta.\sin\alpha.Y+\cos\delta.Z.
\]
\clearpage\SourceLeaf{490}\HistoricalHead{485}{R}{REMARKS.}
\noindent\textsc{Olbers} further denotes the angular peculiar motion of the star \((\alpha,\delta)\) along the parallel by \(m\), in declination by \(n\), and the angular observed proper motion of the star \((\alpha,\delta)\) along the parallel by \(d\alpha\,.\,\cos\delta\), in declination by \(d\delta\), consequently the angular parallactic motion of the star \((\alpha,\delta)\) along the parallel by \(d\alpha\,.\,\cos\delta-m\), in declination by \(d\delta-n\). If one denotes, say, by \(\pi\) the position angle of the parallactic motion of the star \((\alpha,\delta)\) on the sphere, counted in the usual way from north through east etc., then one obtains on the one hand
\[
\mathrm{tang}\,\pi=\frac{d\alpha\,.\,\cos\delta-m}{d\delta-n},
\]
\noindent on the other hand
\[
\mathrm{tang}\,\pi=\frac{-\sin\alpha\,.\,P+\cos\alpha\,.\,Q}{-\sin\delta\,.\,\cos\alpha\,.\,P-\sin\delta\,.\,\sin\alpha\,.\,Q+\cos\delta};
\]
\noindent by equating these two quotients one obtains the equation given by \textsc{Olbers}.

It is now also easy to confirm the conjecture expressed by \textsc{Gauss} in his letter to \textsc{Olbers} of 18 December 1821 (see above S. 410), that the right-hand side of \textsc{Olbers}'s apex equation, denoted by \textsc{Olbers} by \(\varepsilon\), has the following intuitive meaning:
\[
\varepsilon=\frac{\sin\Delta}{\sin D}\cdot P'Q,
\]
\noindent as correct. Here \(P'Q\) is to denote that component of the observed proper motion (hence also of the angular peculiar motion) which is perpendicular to the plane passing through sun, antapex and star; further \(\Delta\) is to be the antapex distance of the star and \(D\) the declination of the apex.

For if one writes the above expressions for the linear parallactic motion and the angular peculiar motion in the form of the following scheme
\begin{center}\small
\adjustbox{max width=\linewidth}{\begin{tabular}{@{}p{3.6cm}||c|c||c@{}}
\multicolumn{1}{@{}l}{} & \multicolumn{1}{c}{along the parallel} & \multicolumn{1}{c}{in declination} & \multicolumn{1}{c@{}}{Total}\\ \cline{2-3}\noalign{\vskip\doublerulesep}\cline{2-3}
\raggedright\hangindent=1.5em\hangafter=1 linear transverse parallactic motion & \(-\sin\alpha\,.\,X+\cos\alpha\,.\,Y\) & \(-\sin\delta\,.\,\cos\alpha\,.\,X-\sin\delta\,.\,\sin\alpha\,.\,Y+\cos\delta\,.\,Z\) & \(V.\,\sin\Delta\)\\ \hline
\raggedright\hangindent=1.5em\hangafter=1 angular transverse peculiar motion & \(m\) & \(n\) & \\ \cline{2-3}\noalign{\vskip\doublerulesep}\cline{2-3}
\end{tabular}}
\end{center}
\noindent then by comparison with \textsc{Olbers}'s expression for \(\varepsilon\) it follows immediately that the determinant of this framed scheme has the value \(Z\,.\,\varepsilon\). The determinant in turn is — apart from the sign — equal to the area of the parallelogram formed on the celestial sphere by the linear parallactic transverse motion and the angular transverse peculiar motion. In this parallelogram the base directed toward the antapex is equal to \(V.\,\sin\Delta\), the height equal to \(P'Q\). Hence — always disregarding the sign —
\[
\varepsilon=\frac{\text{determinant}}{Z}=\pm\frac{V.\,\sin\Delta\,.\,P'Q}{-V.\,\sin D}=\mp\frac{\sin\Delta}{\sin D}\cdot P'Q,
\]
\noindent which was to be proved.

The sign of \(\varepsilon\) depends on whether the position angle of the observed proper motion, diminished by the position angle of the parallactic motion of the star, lies in the individual case between 0 and 180 or between 180 and 360 degrees.

\textsc{Gauss} had further, in his letter to \textsc{Olbers} of 18 December 1821, expressed the conjecture that the application of the method of least squares to \textsc{Olbers}'s equation »»unjustly favors a larger \(D\)«« (namely because \(\sin D\) occurs in the denominator of \(\varepsilon\)); this conjecture too is now confirmed by \textsc{Olbers}' result
\[
D=+\,68^0\,39'\,56''
\]
\noindent for the declination of the apex to a surprising degree.
\begin{center}\rule{4cm}{0.4pt}\end{center}
\clearpage\SourceLeaf{491}\HistoricalHead{486}{L}{MOTION OF THE SOLAR SYSTEM. PART C.}
\begin{center}\textls[120]{Remarks on \textsc{Gauss}'s letter to \textsc{Olbers} of 15 January 1822} (S. 416).\end{center}
In this second letter \textsc{Gauss} sets up a new \textls[120]{variational principle} for the apex, namely that \textls[120]{of Mr. \textsc{Kobold}} (see the quotation on S. 417, and also the following Anm. 10), and immediately arrives at \textsc{Kobold}'s apex formulas in \textls[120]{\textsc{Harzer}'s formulation}. He is thus here at the level of 1893. Computationally the method amounts to calculating the principal axes of inertia of the system of the \textsc{Bessel} poles (Anm. 10---11). \textsc{Gauss} himself later calls this \textls[120]{principal-axes-of-inertia method} his »\textls[120]{first method}«. Remarkably, by it he obtains, exactly like \textsc{Kobold}, an apex lying close to the equator. But \textsc{Kobold}'s variational principle, too, ignores the directional \textls[120]{sense} of the individual proper motions (\textsc{Kobold} 1893); this time too \textsc{Gauss} therefore again resorts to the drastic expedient of simply excluding the refractory retrograde stars. But already in the next letter he regrets it.

Then comes a theoretical digression: \textsc{Gauss} gives a formula (without proof) which is supposed to allow one to draw, already from the frequency of retrograde proper motions, an inference about the magnitude of the solar motion, measured against the average peculiar velocity of the stars. The proof is given in Anm. 15.

The concluding sentence, which apparently is meant to put \textsc{Kobold}'s principle in relation to \textsc{Airy}'s principle, still requires elucidation.

\begin{center}\textls[120]{Individual notes.}\end{center}
10) \textls[120]{\textsc{Gauss}'s second definition of the antiapex} \(P\) accordingly reads (Figure 3, S. 417):

\par\noindent\makebox[0pt][l]{\hspace*{2em}(2)}\hfill\(\Sigma(\sin PT)^2=\text{Minimum},\)\hfill\null\par
\noindent where the sum is again to be extended only over all non-retrograde stars. It means that one of the three \textls[120]{principal axes of inertia of the system of the \textsc{Bessel} poles of all non-retrograde stars} points to the apex. By the »\textsc{Bessel} pole« \((a,\ d)\) of a star is here understood, following F. W. \textsc{Bessel} (\textit{Fundamenta Astronomiae} pro anno 1755 deducta ex observationibus . . . \textsc{James Bradley} . . 1750---1762 institutis, Regiomonti 1818, page 310), that pole of the great circle of the observed proper motion of a star on the sphere, seen from which the observed p. m. of the star proceeds from right to left. \textsc{Bessel}, loc. cit., computed for 71 stars \((\alpha,\ \delta)\) from their observed p. m. \(\Delta\alpha,\ \Delta\delta\) their \textsc{Bessel} poles \((a,\ d)\) by the following formulas:

\par\noindent\begin{tabular*}{\linewidth}{@{\hspace*{2em}}l@{\extracolsep{\fill}}c@{\extracolsep{\fill}}r@{}}
(3) & $\left\{\begin{array}{r@{\;=\;}l}\Delta\delta & \Delta s\,.\cos\psi\\ \cos\delta\,.\,\Delta\alpha & \Delta s\,.\sin\psi\end{array}\right.$ & \\
\cline{2-2}
(4) & $\left\{\begin{array}{r@{\;=\;}l}\sin d & \cos\delta\,.\sin\psi\\ \mathit{cos}\,(\alpha-a) & -\mathrm{tang}\,\delta\,.\,\mathrm{tang}\,d.\end{array}\right.$ & \\
\end{tabular*}\par
\noindent Cf. on this the table of \textsc{Bessel}'s stars and their poles S. 453---454 and Anm. 12.

If one disregards the fact that \textsc{Gauss} wants the sum (2) on principle to be extended only over the non-retrograde stars (which are themselves to be determined only by repeated approximation), one recognizes his second apex definition as equivalent to the \textls[120]{apex definition of \textsc{Kobold} and \textsc{Harzer}}, cf. especially E. \textsc{Anding}, \textit{Kritische Untersuchung über die Bewegung der Sonne durch den Weltraum}, I, München 1901, page 44. By \textsc{Anding}, loc. cit. S. 45, the kinship of this (\textsc{Gauss}-)\textsc{Kobold}-\textsc{Harzer} definition of the apex,

\par\noindent\makebox[0pt][l]{\hspace*{2em}(5)}\hfill\(\Sigma(\sin PT)^2=\text{Minimum},\)\hfill\null\par
\noindent with \textls[120]{\textsc{Argelander}'s definition} of 1837, namely

\par\noindent\makebox[0pt][l]{\hspace*{2em}6)}\hfill\(\Sigma(\Delta\psi'\,.\sin\chi_0)^2=\text{Minimum}\)\hfill\null
\clearpage\SourceLeaf{492}\HistoricalHead{487}{R}{REMARKS.}
\noindent is also pointed out (\(\chi_0=SP=\) distance of the star \(S\) from the antiapex \(P\), Figure 3, S. 417), from which one obtains the \textsc{Gauss}-\textsc{Kobold} definition if one replaces the position angle \(\Delta\psi'=\sphericalangle\, TSP\) of the observed p. m. of a star on the sphere, referred to the direction of its parallactic motion, by its sine.

In his letters to \textsc{Olbers} of 22 and \SourceUncertain{29}{2?} January 1822 \textsc{Gauss} seeks to refine his second definition of the apex by \textls[120]{also taking into account the retrograde} stars, without, however, granting these equal standing with the non-retrograde stars.

On \textls[120]{\textsc{Argelander}'s work} \textsc{Gauss} judges politely in his letter of 16 February 1838 to \textsc{Argelander}, but rather disparagingly in that of 5 April 1838 to \textsc{Olbers}. This criticism, however, probably concerns not \textsc{Argelander}'s method, but only the lack of care in carrying it out.

11) \textsc{Gauss} Werke, Bd. III, S. 331--355 (Determinatio attractionis).

For his \textls[120]{principal-axes-of-inertia method} (»\textls[120]{first method}«) for the determination of the apex \textsc{Gauss} uses --- as could be reconstructed from his posthumous papers, in particular from a supporting passage in Handbuch Bf (Nr. 21), S. 41--42, cf. Anm. 13) exactly \textls[120]{the same scheme of formulas as} P. \textls[120]{\textsc{Harzer}} in 1893; on the latter cf. Astron. Nachr. Bd. 133 (1893), Nr. 3173, S. 81, or E. \textsc{Anding} \textit{Kritische Untersuchungen} . . . (cf. Anm. 10) (1901), page 41. \textsc{Gauss}, like \textsc{Harzer}, computes one of the three real roots \(\lambda\) of the cubic equation
\begin{flalign*}
\text{(7)}\qquad && \left|\begin{array}{lll}
\Sigma xx-\lambda & \Sigma xy & \Sigma xz\\
\Sigma xy & \Sigma yy-\lambda & \Sigma yz\\
\Sigma xz & \Sigma yz & \Sigma zz-\lambda
\end{array}\right|=0 &&
\end{flalign*}
\noindent and then solves the linear homogeneous equations
\begin{flalign*}
\text{(8)}\qquad && \left\{\begin{aligned}
X.\Sigma xx+Y.\Sigma xy+Z.\Sigma xz &= X.\lambda\\
X.\Sigma xy+Y.\Sigma yy+Z.\Sigma yz &= Y.\lambda\\
X.\Sigma xz+Y.\Sigma yz+Z.\Sigma zz &= Z.\lambda
\end{aligned}\right. &&
\end{flalign*}
\noindent for \(X\), \(Y\), \(Z\). Here, on the unit sphere concentric with the observer (with the sun),
\begin{flalign*}
\text{(9)}\qquad && X=\cos D\,.\cos A,\quad Y=\cos D\,.\sin A,\quad Z=\sin D &&
\end{flalign*}
\noindent denote the rectangular Cartesian coordinates of the sought antiapex (\(A\), \(D\)), and
\begin{flalign*}
\text{(10)}\qquad && x=\cos d\,.\cos a,\quad y=\sin d\,.\sin a,\quad z=\sin d &&
\end{flalign*}
\noindent the rectangular Cartesian coordinates of the »\textsc{Bessel} pole« (\(a\), \(d\)) of a star defined in Anm. 10.

What is fundamentally peculiar here is again that \textsc{Gauss} wants the sum extended only over the non-retrograde stars. We therefore see him apply the stated computational scheme in \textls[120]{repeated approximations} (cf. Anm. 13), each time excluding the stars that are retrograde with respect to the most recently computed antiapex.

12) \textsc{Gauss} rearranges the 71 \textsc{Bessel} p. m. stars, i.e. those stars which \textsc{Bessel} compiled in his \textit{Fundamenta Astronomiae} (loc.~cit. Anm. 10) S. 310, in order of decreasing magnitude of the observed proper motion. He does not state the purpose of this regrouping here; presumably it is done here for the same considerations to which he gives expression in his letter to \textsc{Olbers} of 5 April 1838. The list present in the posthumous papers is printed on S. 453--454, columns 3--9 having been added by the editor. Column 1 gives the running number under which \textsc{Gauss} himself lists the star named in column 2; columns 3 to 6 are taken from \textsc{Bessel}'s \textit{Fund. Astr.}, namely: columns 3 and 4, which give the running no. in \textsc{Bradley} and the coordinate differences (\textsc{Piazzi} minus \textsc{Bradley} according to
\clearpage\SourceLeaf{493}\HistoricalHead{488}{L}{MOTION OF THE SOLAR SYSTEM.\quad PART C.}
\noindent \textsc{Bessel}'s computation), from pages 138 to 281 of the said work; columns 5 and 6, on the other hand (45 times the annual p. m., and the right ascension \(a\) and declination \(d\) of the »\textsc{Bessel} pole« of the star defined in note 10, for the equinox 1777,5), likewise according to \textsc{Bessel}'s computation, from page 310 of the \textit{Fund. Astronomiae.} As 8th and 9th columns each star is further given its number in the catalogs of \textsc{Argelander} and \textsc{Boss} (560 \textit{stellarum fixarum positiones mediae ineunte anno} 1830 ex observationibus \textls[120]{Aboae} habitis deduxit . . . \textsc{Fredr. Guil. Aug. Argelander}, Helsingforsiae 1835 and \textit{Preliminary General Catalogue of 6166 stars for the epoch} 1900 . . ., prepared . . . by \textsc{Lewis Boss}, Washington 1910).

13) As appears from \textsc{Gauss}'s letters of 15 and 22—23 January 1822, he computes by his »First method« (\textsc{Kobold-Harzer}'s \textls[120]{principal-axes-of-inertia method}) three successive \textls[120]{approximations}, about whose results only the following can still be ascertained from the posthumous papers:

\begin{center}
\adjustbox{max width=\linewidth}{\begin{tabular}{l|c|c|c}
\hline\hline
Approximation & \begin{tabular}[c]{@{}c@{}}Number of\\stars used\end{tabular} & Apex & \begin{tabular}[c]{@{}c@{}}Number of stars retrograde with respect to\\the adjacent apex\end{tabular}\\
\hline\hline
First & 70 & \(259^0\,40'\quad -3^0\,49'\) & 23 of 71 stars\\
\hline
Second & 49 \begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup & \(261^0\,21'\,51''\quad -1^0\,24'\,30''\) & ?\\
\hline
Third & 59 \begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup & ?\qquad\qquad\quad ? & ?\\
\end{tabular}}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{*)}\addtocounter{footnote}{-1}\footnotetext{\(71-23+1=49\) stars, since \textsc{Gauss} recognized the star No. 64 (5 Serpentis) as retrograde only afterwards; the 23 retrograde stars are marked with \(R\) in the table on S. 453, 454.}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{**)}\addtocounter{footnote}{1}\footnotetext{\(71-12=59\) stars. Excluded are twelve stars retrograde with respect to the apex \(266^0\,18'+34^0\,48'\); a thirteenth has been overlooked, cf. Anm. 23.}\endgroup

The original computations for the first two approximations, each located on a loose folio sheet in the posthumous papers, contain for each star the six products \(xx\) to \(yz\) to \textls[120]{seven} (!) \textls[120]{decimal places}; the supporting passage in \textsc{Gauss}'s Handbuch No. 21, S. 41—42 mentioned in Anm. 11 is a fair copy of the second approximation shortened to five decimal places. A slip accompanying the manuscript of the first approximation also bears notes on the third approximation, but without its results.

14) On this other formula see S. 431—432. That in the denominator of the formula on S. 431 \(4\sin\varphi\) must stand instead of \(2\sin\varphi\) follows from the following note 15 (equation 16); the formula is also given correctly in the letter to \textsc{Argelander}, S. 437; the formulas on page 432 correspond to equation (11) of Anm. 15, in which the apex distance is denoted by \(\chi\) instead of \(A\).

15) \textls[120]{Gauss's formula for the probability of retrograde stars.}

Since apart from the note mentioned in Anm. 14 nothing is found in the posthumous papers about the derivation of \textsc{Gauss}'s formula for the probability of retrograde stars, an attempt will be made below to give a reconstruction of \textsc{Gauss}'s line of thought:

\textls[120]{Assumptions}: \textsc{Gauss} sets the peculiar velocity of the sun equal to one; concerning the stars of known proper motion he makes the simplifying assumption that their \textls[120]{peculiar velocities all have the same magnitude} \(a\) and differ only in their spatial direction, and he further assumes that — each place of the cosmos being considered by itself — the peculiar velocities of the stars located there are \textls[120]{uniformly scattered in all directions of space}.
\clearpage\SourceLeaf{494}\HistoricalHead{489}{R}{REMARKS.}\HistoricalFoot{XI1.}{62}
\textls[120]{Question}: Under the stated assumptions, how great is the probability that a star, judged from the moving sun, appears on the celestial sphere to move »retrograde« (Figure 1, S. 4\SourceUncertain{6}{6 or 0}9), i.e. at an acute angle with the great-circle arc leading from the star to the apex of the sun?

The answer that \textsc{Gauss} gives to these questions is contained in the following formulas (11), (15) and (16\SourceUncertain{)}{) or none}, namely (11) holds specifically for a star of apex distance \(\chi\), while (15) and (16) hold on average over the whole celestial sphere, the stars to which the average value is to refer being imagined as \textls[120]{uniformly scattered over the whole celestial sphere}.

a) Formula (11) is obtained by the following consideration, which refers to a definite star of apex distance \(\chi\):

One decomposes the peculiar velocity of the sun into the two components \(\cos\chi\) and \(\sin\chi\) parallel and perpendicular to the visual radius of the star; the latter component is represented in the plane of the drawing, which is to be perpendicular to the visual radius, by an arrow \(SE\) of length \(\sin\chi\).

\noindent\begin{minipage}[t]{.44\textwidth}\vspace{0pt}
\GaussFigure{e-059}{\begin{tikzpicture}[scale=.62,every node/.style={font=\sffamily\scriptsize}]
\draw[thick] (0,0) circle (2.25);
\draw[dotted,thick] (1.28,3.1) -- (1.28,-3.3);
\node[rotate=-90] at (1.55,2.6) {Base};
\node[rotate=-90] at (1.55,-1.0) {of the};
\node[rotate=-90] at (1.55,-2.65) {cap};
\draw[thick] (0,0) -- (1.65,1.55);
\draw[thick] (1.28,0) -- (1.65,1.55);
\draw[thick,->] (0,0) -- (1.2,0);
\draw[dashed] (1.28,0) -- (2.25,0);
\draw[dashed] (2.6,0) -- (2.85,0);
\draw[fill=white] (0,0) circle (.09);
\draw[fill=white] (1.28,0) circle (.09);
\draw[fill=white] (2.25,0) circle (.09);
\draw[fill=white] (1.65,1.55) circle (.09);
\node at (-.3,0) {\normalsize S};
\node at (.55,-.28) {\tiny Sun};
\node at (.6,.85) {\(a\)};
\node at (1.92,1.7) {\normalsize U};
\node at (1.5,-.32) {\normalsize E};
\node at (2.45,0) {\normalsize V};
\draw[thick] (2.95,-.8) -- (5.63,-.8);
\draw[thick,->] (5.55,-.8) -- (3.05,-.8);
\draw[thick,->] (2.95,-.8) -- (6.27,2.25);
\draw[thick,->] (5.63,-.8) -- (6.3,2.2);
\draw[fill=white] (2.95,-.8) circle (.09);
\draw[fill=white] (5.63,-.8) circle (.09);
\draw[fill=white] (6.32,2.3) circle (.09);
\node at (2.92,-.42) {\normalsize S};
\node at (5.75,-1.18) {\normalsize E};
\node at (6.32,2.65) {\normalsize U};
\node at (4.4,-.55) {parall. m};
\node at (4.25,-1.1) {sin x};
\node[rotate=48] at (4.35,1.05) {peculiar m};
\node[rotate=48] at (4.75,.55) {\(a\)};
\node[rotate=77] at (6.2,.5) {obs prop. m};
\node at (4.6,-1.75) {\tiny (at double scale)};
\end{tikzpicture}}
\end{minipage}\hfill
\begin{minipage}[t]{.54\textwidth}\vspace{0pt}
\noindent Then \(ES\) is the parallactic displacement of the star on the sphere, see the adjacent figures. The peculiar velocity of the star, which by hypothesis has the length \(a\), is given by some radius \(SU\) of the sphere of diameter \(2a\) described about \(S\) as center. Evidently the star \(S\) is retrograde if and only if \(SEU\) is an \textls[120]{obtuse} angle, since the vector \(EU\) represents the observable proper motion of the star \(S\).

Now either
\end{minipage}
\[
a\leqq\sin\chi;
\]
\noindent then \(E\) in no case lies inside the sphere about \(S\), so in this case the star \(S\) is certainly not retrograde; or else
\[
a>\sin\chi;
\]
\noindent then \(E\) lies in the interior of the sphere about \(S\), and \(SEU\) is an obtuse angle whenever the point \(U\) lies on the surface of the spherical cap whose height is \(EV=a-\sin\chi\).

The area of this spherical cap, in parts of the full surface of the sphere, is given by the formula

\noindent(11)\hfill\(\displaystyle\frac{a-\sin\chi}{2a},\quad\text{sofern }a\geqq\sin\chi,\)\hfill\null

\noindent This is the expression for the probability that a definite star shows a retrograde motion under the condition \(a\geqq\sin\chi\); in the case \(a<\sin\chi\) this probability is equal to zero.

\noindent\begin{minipage}[t]{.24\textwidth}\vspace{0pt}
\GaussFigure{e-060}{\begin{tikzpicture}[scale=.62,every node/.style={font=\sffamily\scriptsize}]
\draw[thick] (0,0) circle (1.63);
\draw[thick] (0,0) -- (0,2.1);
\draw[thick] (0,0) -- (2.25,0);
\draw[thick] (0,0) -- (2.0,1.25);
\draw[thick] (1.35,-1.15) -- (1.35,1.25);
\draw[thick] (1.45,-1.15) -- (1.45,1.25);
\draw (.65,0) arc (0:32:.65);
\draw[fill=white] (0,0) circle (.08);
\node at (0,2.55) {\normalsize\(\varphi\)};
\node at (2.25,1.4) {\normalsize\(\chi\)};
\node at (2.5,0) {\normalsize 0};
\node at (.6,.58) {1};
\node at (.82,.2) {x};
\end{tikzpicture}}
\end{minipage}\hfill
\begin{minipage}[t]{.74\textwidth}\vspace{0pt}
\hspace*{\parindent}b) For the whole celestial sphere the probability of a retrograde motion is therefore given by the definite integral

\noindent(12)\hfill\(\displaystyle\varkappa=\int_0^{\phi}\frac{a-\sin\chi}{2a}\sin\chi\cdot d\chi\)\hfill\null

\noindent in the case \(a\geqq1\) the upper limit is to be put \(\varphi=\dfrac{\pi}{2}\),\newline
in the case \(a\leqq1\), on the other hand, it is from the equation
\end{minipage}

\noindent(13)\hfill\(\sin\varphi-a=0\)\hfill\(\left(0\leqq\phi\leqq\dfrac{\pi}{2}\right)\)
\clearpage\SourceLeaf{495}\HistoricalHead{490}{L}{MOTION OF THE SOLAR SYSTEM. PART C.}
\noindent\begin{minipage}[t]{0.63\textwidth}
\noindent to be computed, since in the latter case (see the adjacent figure) a
\[
\text{between }\chi=\varphi\quad\text{and}\quad\chi=180^0-\varphi
\]
\noindent situated »parallactic equatorial belt« can contain no retrograde stars. The evaluation of the integral (12) yields in every case

\noindent(14)\hfill\(\displaystyle\frac{1}{2}-\frac{\varphi}{4a}-\frac{1}{2}\cos\varphi+\frac{\sin 2\varphi}{8a},\)\hfill\hbox{}

\noindent hence in the case \(a\geqq 1\)

\noindent(15)\hfill\(\displaystyle\varkappa=\frac{1}{2}-\frac{\pi}{8a}\quad\text{oder}\quad a=\frac{\pi}{4-8\varkappa},\)\hfill\hbox{}
\end{minipage}\hfill\begin{minipage}[t]{0.35\textwidth}
\centering
\adjustbox{max width=\linewidth}{\GaussFigure{e-061}{\begin{tikzpicture}[scale=1.05,>=stealth]
\draw[thick] (0,0) circle (1.6);
\draw[dashed] (-2.0,0) node[left]{\small $180^0$} -- (2.0,0) node[right]{\small $0^0$};
\draw[->] (-0.494,1.522) -- (-0.494,0);
\draw (-0.494,0) -- (-0.494,-1.522);
\draw[->] (0.494,1.522) -- (0.494,0);
\draw (0.494,0) -- (0.494,-1.522);
\draw[->] (0,0) -- (-0.494,1.522);
\draw (0,0) -- (0.494,-1.522);
\draw[->] (0,0) -- (0.494,1.522);
\draw (0,0) -- (-0.494,-1.522);
\draw[dotted] (0,0) -- (1.294,0.941);
\draw[dotted] (1.294,0.941) -- (1.6,1.1) node[right]{\small $\chi$};
\draw[double,thick] (1.294,0.941) -- (1.294,-0.941);
\draw (-0.494,1.522) -- (-0.62,1.9) node[above left]{\small $180^0-\varphi$};
\draw (0.494,1.522) -- (0.62,1.9) node[above right]{\small $\varphi$};
\node at (-0.64,0.8) {\scriptsize a};
\node at (0.28,0.85) {\scriptsize 1};
\node at (0.64,0.8) {\scriptsize a};
\foreach \p in {(-0.494,1.522),(0.494,1.522),(-0.494,-1.522),(0.494,-1.522),(0,0)} \draw[fill=white] \p circle (0.06);
\node at (0,-1.72) {$\underbrace{\hspace{1.04cm}}$};
\node[align=center,below] at (0,-1.85) {\scriptsize parallact\\[-2pt]\scriptsize equatorial belt};
\end{tikzpicture}}}
\end{minipage}

\noindent whereas in the case \(a=\sin\varphi\leqq 1\), correcting the formula on S. 431,

\noindent(16)\hfill\(\displaystyle\varkappa=\frac{1}{2}-\frac{\varphi}{4\sin\varphi}-\frac{1}{4}\cos\varphi.\)\hfill\hbox{}

These two final formulas for the probability of retrograde stars are quoted by \textsc{Gauss} explicitly and correctly in his letter of 16 February 1838 to \textsc{Argelander}, S. 437; he thus still attached interest to \SourceUncertain{them}{ibnen} 16 years after setting them up. From them results the following \textls[120]{table for the expected percentage \(\varkappa\) of retrograde stars}:

\medskip
\noindent(17)\hfill\begin{tabular}{|c|c|}
\hline
\(a\) & \(\varkappa\) in \({}^0\!/_0\)\\
\hline
0.0 & 0.0\\
0.1 & 0.1\\
0.2 & 0.4\\
0.3 & 0.7\\
0.4 & 1.3\\
0.5 & 2.2\\
0.6 & 3.2\\
\hline
\end{tabular}\hfill\begin{tabular}{|c|r|}
\hline
\(a\) & \(\varkappa\) in \({}^0\!/_0\)\\
\hline
0.7 & 4.5\\
0.8 & 6.0\\
0.9 & 8.0\\
1.0 & 10.7\\
1.1 & 14.3\\
1.2 & 17.3\\
1.3 & 19.8\\
\hline
\end{tabular}\hfill\begin{tabular}{|c|c|}
\hline
\(a\) & \(\varkappa\) in \({}^0\!/_0\)\\
\hline
1.4 & 22.0\\
1.5 & 23.8\\
1.6 & 25.5\\
1.7 & 26.9\\
1.8 & 28.2\\
1.9 & 29.3\\
2.0 & 30.4\\
\hline
\end{tabular}\hfill\hbox{}
\medskip

16) What did \textsc{Gauss} presumably have in mind with this striking concluding remark? He does not return to it later.

\begin{center}\rule{1.6in}{0.4pt}\end{center}

\begin{center}\textls[120]{Remarks on} \textsc{Gauss}'s \textls[120]{letter to} \textsc{\textls[120]{Olbers}} \textls[120]{of 22 January 1822}, S. 419:\end{center}
In the third letter \textsc{Gauss} sets up a third, a fourth and a fifth definition of the apex. The third \textls[120]{definition} (Anm. 20) contains a discontinuous principle of definition, namely the \textls[120]{minimum number of retrograde stars}; its execution, however, \textsc{Gauss} postpones to the next letter (cf. Anm. 34).

With the fourth \textls[120]{definition} (Anm. 21) he finally returns to \textsc{Airy}'s variational principle. He disposes of the distances of the stars here (without saying so) in such a way that all stars have equal linear transverse proper motions: one recognizes this from the fact that he introduces the direction cosines \(A\), \(B\), \(C\) of these linear transverse proper motions and sums over them. The direction to the antapex he obtains by superposition of these direction cosines (formula (23)). This, however, amounts to setting the peculiar motion equal to the linear \textls[120]{transverse} proper motion minus the linear \textls[120]{spatial} parallactic motion. In the next letter \textsc{Gauss} already regrets this inconsistency, and there he displaces his fourth definition by \textsc{Airy}'s method.
\clearpage\SourceLeaf{496}\HistoricalHead{491}{R}{REMARKS.}\HistoricalFoot{}{62*}
Then it remains for \textsc{Gauss} to clear up the paradox that the apex computed by \textsc{Kobold}'s method lies so close to the equator. He suspects the reason for this in his exclusion of the retrograde stars and hopes for a better result if he \textls[120]{refines \textsc{Kobold}'s variational principle by additional terms} that relate specifically to the retrograde stars. Thus he arrives at a fifth \textls[120]{definition} (Anm. 26), and in the next letter at a sixth: but this is probably a dead end; \textsc{Gauss} refrains from setting up computational formulas for the fifth and sixth definitions, and the third definition, by the minimum number of retrograde stars, again comes to the fore.

\begin{center}\textls[120]{Individual notes}:\end{center}

17) The counting result given by \textsc{Gauss}, according to which of 71 stars 48 move to the south and only 23 to the north, cannot readily be checked, since column 7 of the table on S. 453/454, added by the editor, gives a somewhat different result: 47 stars move south, 24 north.

18) Out of mistrust of his first (\textsc{Kobold-Harzer}) method, \textsc{Gauss} now takes the first tentative steps in the direction of his second (\textsc{Airy}) method, which he then possesses in finished formulation a week later (29 January 1822).

19) The point \(Q\) which \textsc{Gauss} here assigns on the sphere to each proper-motion star is defined by him by the condition that it is to lie on the great circle of the star's proper motion 90 degrees ahead of the star. In other words: \textls[120]{the vector directed from the sun to the point \(Q\) is to be parallel and in the same direction as the observed} (component, perpendicular to the line of sight, of the proper motion \textls[120]{of the star}. In order to compute the points \(Q\) for the 71 Bessel stars, \textsc{Gauss} does not go back to their proper motions themselves, but to the »\textsc{Bessel} poles« of these stars already computed by \textsc{Bessel} (cf. Anm. 10), making use of the circumstance that the vectors from the sun to the star itself, to its \textsc{Bessel} pole and to its point \(Q\) are mutually perpendicular. The computational formulas used by \textsc{Gauss} here are not evident. Sixteen years later, when he applies the same \textsc{Airy} method to the 390 \textsc{Argelander} stars (cf. letter to \textsc{Olbers} of 5 April 1838, S. 441), he uses for the computation of the points \(Q\) the following formulas (18) to (21) (reconstructed by the editor from the intermediate computations present in the posthumous papers), in which \(\alpha\), \(\delta\) denote the coordinates of a star, \(\varepsilon_\alpha\), \(\varepsilon_\delta\) resp.\(\Delta\varsigma\), \(\psi\) its observed proper motion, \(180^0+\alpha-u\) and \(\rho\) the sought right ascension and declination of the point \(Q\):
\[
\begin{array}{@{}l@{\hspace{8em}}r@{\;=\;}l@{}}
(18) & \varepsilon_\alpha\,.\,\cos\delta & \Delta\varsigma\,.\,\sin\psi\\
(19) & \varepsilon_\delta & \Delta\varsigma\,.\,\cos\psi
\end{array}\left.\vphantom{\begin{array}{l}x\\x\end{array}}\right\}\text{ from these }\Delta\varsigma\text{ and }\psi,
\]
\[\adjustbox{max width=\linewidth}{$\displaystyle 
\begin{array}{@{}l@{\hspace{8em}}r@{\;=\;}l@{}}
(20) & \mathrm{tang}\,u & \dfrac{\sin\psi}{\sin\delta\,.\,\cos\psi}\\[3ex]
(21) & \cos\rho & \dfrac{\sin\psi}{\sin u}
\end{array}\left.\vphantom{\begin{array}{l}\dfrac{x}{x}\\[3ex]\dfrac{x}{x}\end{array}}\right\}\text{ from these }u\text{ and }\rho.\qquad
\begin{array}[t]{r}(\psi\;=\;\text{angle at the star}\\ \text{in the figure.)}\end{array}
$}\]
\begin{center}
\GaussFigure{e-062}{\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\coordinate (Q) at (0,0);
\coordinate (P) at (2.35,1.40);
\coordinate (S) at (5.55,0);
\draw (Q)--(P)--(S)--cycle;
\draw[dashed] (P)--(1.15,1.95);
\draw[->] (1.8,0)--(1.25,0);
\draw (P)++(155.4:0.5) arc[start angle=155.4,end angle=210.8,radius=0.5];
\node at ($(P)+(183:0.32)$) {\(u\)};
\draw (S)++(156.4:0.45) arc[start angle=156.4,end angle=180,radius=0.45];
\filldraw[fill=white] (Q) circle (0.07);
\filldraw[fill=white] (P) circle (0.07);
\filldraw[fill=white] (S) circle (0.07);
\node[above right] at (P) {Pole};
\node[left] at (Q) {Q};
\node[below right] at (S) {Star};
\node[rotate=30.8,above left] at (1.17,0.70) {\(90^0-\rho\)};
\node[rotate=-23.6,above right] at (3.95,0.70) {\(90^0-\delta\)};
\node[below] at (2.55,0) {\(90^0\)};
\node[above] at (3.75,0) {Direction of the proper motion};
\end{tikzpicture}}
\end{center}

Formulas (20) and (21) are the fundamental formulas for the quadrantal triangle with the vertices: point \(Q\), celestial pole, star. \(u\) is in this triangle the exterior angle at the pole (see the adjacent figure).

In order to establish a connection with \textsc{Airy}'s form of representation, let the Cartesian coordinates \(A\), \(B\), \(C\) of the point \(Q\) further be expressed, by means of formulas (18) to (21), through the coordinates \(\alpha\), \(\delta\) of the star and its proper-motion
\clearpage\SourceLeaf{497}\HistoricalHead{492}{L}{MOTION OF THE SOLAR SYSTEM.\quad PART C.}
\noindent quantities \(\varepsilon_{\alpha}\), \(\varepsilon_{\delta}\), \(\Delta\varsigma\):
\[
\text{(22)}\qquad\left\{\begin{aligned}
A &= -\cos(u-\alpha)\cos\rho &&= -\sin\alpha\,.\,\sin\psi-\cos\alpha\,.\,\sin\delta\,.\,\cos\psi\\
&&&= -\frac{1}{\Delta\varsigma}(\varepsilon_{\alpha}\sin\alpha\,.\,\cos\delta+\varepsilon_{\delta}\cos\alpha\,.\,\sin\delta)\\
B &= +\sin(u-\alpha)\cos\rho &&= +\frac{1}{\Delta\varsigma}(\varepsilon_{\alpha}\cos\alpha\,.\,\cos\delta-\varepsilon_{\delta}\sin\alpha\,.\,\sin\delta)\\
C &= \sin\rho=+\frac{1}{\Delta\varsigma}\SourceUncertain{\varepsilon_{\delta}}{\varepsilon\delta}\cos\delta.
\end{aligned}\right.
\]
\noindent Here \(A^2+B^2+C^2=1\), because \(Q\) is to lie on the unit sphere. \(A\), \(B\), \(C\) are the direction cosines of the observed proper-motion component, perpendicular to the line of sight, of the star \(\alpha\), \(\delta\).

20) Here \textsc{Gauss} for the first time indicates his \textls[120]{new} (\textls[120]{third}) \textls[120]{definition} of the apex, namely by the minimum number of retrograde stars: »The apex is to be determined in such a way that with respect to it as few stars as possible have a retrograde proper motion«.

Here, it is true, he immediately departs again from this definition of the apex, but he returns to it on 29 January 1822 and again on 16 February 1838, and develops from it a graphical, counting method of determining the apex, cf. Anm. 34.

21) The \textls[120]{preliminary stage of} \textsc{Airy}\textls[120]{'s method} reached by \textsc{Gauss} on 22 January 1822 (see the bibliography S. 506) thus consists in his combining the unit vectors drawn from the sun to the points \(Q\) of the individual proper-motion stars into a resultant and regarding the direction of this resultant vector as the direction to the antapex of the solar motion.
\[
\text{(23)}\qquad\left\{\begin{tabular}{c|c|c|c}
 & \begin{tabular}{@{}c@{}}Cartesian\\coordinates\end{tabular} & Right ascension & Declination\\
\hline\hline
Point \(Q\) & \(A,\ B,\ C\) & \(180+\alpha-u\) & \(\rho\)\\
\hline
Antapex & \(x,\ y,\ z\) & & \\
\hline\hline
\end{tabular}\right.
\]
\[
\text{(24)}\qquad x:y:z=\Sigma A:\Sigma B:\Sigma C.
\]
\noindent In these formulas \textsc{Gauss}'s \textls[120]{fourth definition of the apex} is expressed. The summation here extends over all proper-motion stars, including the retrograde ones. On the computation of the components \(A\), \(B\), \(C\) cf. Anm. 19.

22) In his postscript \textsc{Gauss} corrects the values for the apex
\[
\begin{array}{rl}
 & 264^0\,31'+33^0\,50'\qquad 0{,}38768\\
\text{to}\ & 266^0\,18'+34^0\,48'\qquad 0{,}37814.
\end{array}
\]

23) \textsc{Gauss} writes on 29 January 1822, by way of correction, that of the 71 \textsc{Bessel} stars not 12 but 13 are retrograde with respect to the apex \(266^0\,18'+34^0\,48'\). These are, as could be established with the aid of the drawing reproduced (in Figure 9) on S. 452, the following stars:

33 Virginis, \(\tau\) Cygni, \(\chi\) Herculis, \textit{b} Aquilae, \(\chi\) Draconis, 15 \textit{z} Sagittae, \textit{b} Cygni, 54 Piscium, \(\sigma\) Draconis, \(\beta\) Virginis, \(\varepsilon\) Eridani, \(\delta\) Eridani and \(\tau\) Ceti.

24) Cf. Anm. 11 to the letter of 15 January 1822, formula (10).

25) These recomputations of the apex according to the \textsc{Kobold-Harzer} formulas of the principal axes of inertia are already mentioned in Anm. 13 as »second and third approximation«.

26) Annoyed that the \textsc{Kobold-Harzer} apex method — even with the retrograde stars excluded — again and again yields an apex close to the celestial equator, instead of at 34 or 35
\clearpage\SourceLeaf{498}\HistoricalHead{493}{R}{REMARKS.}
\tolerance=9999\emergencystretch=6em
\noindent degrees of northern declination, \textsc{Gauss} does not at once give up that »second« apex definition \(\Sigma\,(\sin PT)^2 = \) minimum (the summation with the retrograde stars excluded, cf. Anm. 10). which formed the foundation of his \textls[120]{method of principal axes of inertia}, but considers how this definition might be refined by \textls[120]{including} \penalty0 \textls[120]{the} \penalty0 \textls[120]{retrograde} \penalty0 \textls[120]{stars}. Pursuing this idea, he sets up on 22 and 29 January 1822 two new, peculiar apex definitions (his fifth and sixth definition), by first merging the just-mentioned second definition with the third definition (Anm. 20) (minimum number of retrograde stars) and then making a further refinement to the third definition, in order to remove again a discontinuity that would otherwise arise:

\noindent\textls[120]{Fifth} \penalty0 \textls[120]{apex definition} (discontinuous function):

\noindent\hspace*{\parindent}(25)\hfill\(\Sigma\,(\sin PT)^2+n = \) minimum;\hfill\mbox{}

\noindent\textls[120]{Sixth} \penalty0 \textls[120]{apex definition} (continuous function):

\noindent\hspace*{\parindent}(26)\hfill\(\Sigma\,(\sin PT)^2+\Sigma\,(\sin SP)^2 = \) minimum.\hfill\mbox{}

\noindent On the left-hand side the first (\textsc{Kobold}'s) term refers in each case only to the nonretrograde stars, the second term, on the other hand, only to the retrograde stars, whose number \textsc{Gauss} denotes by \(n\). \(T\) is, according to Figure 3, S. 417, the point of the great circle of the proper motion of the star \(S\) nearest to the antapex \(P\), as is explained in more detail in the letter of 15 January 1822. As far as is known, \textsc{Gauss} applied neither his fifth nor his sixth apex definition; perhaps the computational execution seemed too cumbersome to him. Instead he rather gives up \textsc{Kobold}'s term \(\Sigma\,(\sin PT)^2\) entirely and returns to the third definition of the antapex by the minimum number of retrograde stars.

27) The printing of this letter in the work »\textsc{Wilhelm Olbers}, sein Leben und seine Werke«, Volume II.\,2, page 160 has the wrong reading \(\omega\) Herculis; but it must read \(w\) Herculis. On the execution of the graphical procedure cf. Anm. 33---34.

28) With the words »Presumably, of the 12 stars mentioned above which recede from \(P\) (the antapex), one or a couple more can still be bargained away« \textsc{Gauss} expressly returns to his third apex definition (by the minimum number of retrograde stars). In the immediately preceding sentences he develops his plan to draw on the celestial sphere a polygon network on which he intends to carry out the required counts of the retrograde stars. On the execution of this plan and the result obtained \textsc{Gauss} reports only in the next letter.

29) On the prize question of the Göttingen Society concerning the apex, cf. Anm. 1.

30) The intention of making new proper-motion observations himself at the meridian circle, in the interest of a more reliable apex determination, is expressed by \textsc{Gauss} again in his letters to \textsc{Bessel} of 15 November 1822 and 5 November 1823, cf. Anm. 49. Afterwards, however, \textsc{Gauss} (in the year 1838) based his further apex studies on \textsc{Argelander}'s Åbo star catalogue, cf. the letter to \textsc{Olbers} of 5 April 1838, S. 441.

\begin{center}\rule{4.5em}{.4pt}\end{center}

\begin{center}\textls[120]{Remarks} \penalty0 \textls[120]{on} \penalty0 \textls[120]{\textsc{Gauss}'s} \penalty0 \textls[120]{letter} \penalty0 \textls[120]{to} \penalty0 \textls[120]{\textsc{Olbers}} \penalty0 \textls[120]{of} \penalty0 \textls[120]{29} \penalty0 \textls[120]{January} \penalty0 \textls[120]{1822,} \penalty0 \textls[120]{S.} \penalty0 \textls[120]{423:}\end{center}

This fourth letter may well be called the most important and richest letter of \textsc{Gauss} on the apex. For here he finally arrives at a realization of \textsc{Airy}'s variational principle that satisfies his own logical conscience. In detail one can recognize three themes in the letter:

\textls[120]{First} \textsc{Gauss} makes a last attempt to \textls[120]{save} \penalty0 \textls[120]{\textsc{Kobold}'s} \penalty0 \textls[120]{variational} \penalty0 \textls[120]{principle} \penalty0 \textls[120]{by} \penalty0 \textls[120]{an} \penalty0 \textls[120]{added} \penalty0 \textls[120]{term} \penalty0 \textls[120]{referring} \penalty0 \textls[120]{to} \penalty0 \textls[120]{retrograde} \penalty0 \textls[120]{stars}; but this sixth apex definition (Anm. 31), too, he probably feels to be a dead end; at any rate he makes no further use of it.
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{499}\HistoricalHead{494}{L}{MOTION OF THE SOLAR SYSTEM.\quad PART C.}
\tolerance=9999\emergencystretch=6em
In \textls[120]{second} place \textsc{Gauss} now works out of his third apex definition (minimum number of retrograde stars) a neat and evident \textls[120]{graphical-statistical} \penalty0 \textls[120]{procedure}, admittedly cumbersome in its practical execution: by counts in the network of the great circles drawn through each star perpendicular to its proper motion (Anm. 34) he obtains, namely, a definite spherical quadrilateral in the sky as the most probable region for the antapex. He considers this result so important in principle that he communicates it not only to \textsc{Olbers} but also to A. v. \textsc{Humboldt} and \textsc{Argelander} (Anm. 33).

\textls[120]{Third}, \textsc{Gauss} now invents the \textsc{Airy} method. It presumably arises for him through the application of \textsc{Airy}'s variational principle to the linear transverse motions of the stars. Regarding the distances of the stars from the sun, however, he proceeds somewhat differently from \textsc{Airy}. Namely he sets --- as one must assume; he unfortunately does not express himself on it --- just as earlier in his fourth apex definition, the linear transverse proper motions of all stars equal in magnitude to a constant (which is denoted by \(t\) in Anm. 36, formula (38)) and accordingly here too operates again with the sum of the direction cosines \(A\), \(B\) and \(C\) of the linear transverse proper motions of the stars.

The normal equations appear far more transparent in \textsc{Gauss} than in \textsc{Airy} (Anm. 36), namely in Cartesian instead of in polar coordinates. One sees at once that the moments of inertia and products of inertia of the stellar system occur as coefficients of the unknowns in the normal equations, and understands why this must be so.

In \textls[120]{fourth} place, attention may also be drawn here to a formula derived by \textsc{Gauss} for the \textls[120]{frequency function} \penalty0 \textls[120]{of the} \penalty0 \textls[120]{position angles} \penalty0 \textls[120]{of the} \penalty0 \textls[120]{proper motions} \penalty0 \textls[120]{of the} \penalty0 \textls[120]{stars} (Anm. 39), which is printed and proved on page 438. It is admittedly not found in the original letter, but it is found in a copy of it present in the posthumous papers, and indeed without proof and without application. Perhaps \textsc{Gauss} added it there only around 1838.

\begin{center}\textls[120]{Individual notes:}\end{center}

31) \textsc{Gauss} repeats here his figure of S. 417 and chooses for the foot of the perpendicular dropped from the antapex \(P\) onto the great circle of the proper motion of a star the designation \(Q\), which has been changed here into \(T\) for the reasons discussed in the footnote S. 416.

On this \textls[120]{sixth} \penalty0 \textls[120]{apex definition}, namely the variational principle
\[
\Sigma\,(\sin TP)^2+\Sigma\sin\,(SP)^2=\text{minimum},
\]
\noindent in which the second summation is to extend only over the retrograde stars and the first summation only over the remaining stars, one may compare what was said in Anm. 26. By taking out here from the fifth apex definition the number \(n\) of the retrograde stars and replacing it by the sum of the squares of the sines of the antapex distances \(SP\) of the retrograde stars, \textsc{Gauss} not only gives each individual retrograde star the weight corresponding to its antapex distance, but also removes the discontinuity that attached to the fifth apex definition.

32) For the names of these stars, retrograde with respect to the apex \(266^0\,18'+34^0\,48'\), see Anm. 23.

33) The same \textls[120]{spherical} \penalty0 \textls[120]{quadrilateral} \penalty0 \textls[120]{as} \penalty0 \textls[120]{most probable} \penalty0 \textls[120]{region} \penalty0 \textls[120]{for} \penalty0 \textls[120]{the} \penalty0 \textls[120]{antapex} that \textsc{Gauss} communicates here to \textsc{Olbers} on 29 January 1822 he also stated exactly, if \textsc{Encke} reports correctly (cf. S. 445), in the year 1828 in his letter to A. v. \textsc{Humboldt} and on 16 February 1838 in his letter to \textsc{Argelander} (cf. S. 435); he comes back to the said quadrilateral even on 27 October 1847 in his letter to H. C. \textsc{Schumacher} (cf. S. 446); furthermore an allusion in \textsc{Gauss}'s letter of 15 November 1822 to \textsc{Bessel} is apparently to be referred to the said quadrilateral (Anm. 46). From all this the great importance becomes clear that \textsc{Gauss} attached precisely to this graphical-counting method of apex
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{500}\HistoricalHead{495}{R}{REMARKS.}
\noindent determination; all the more regrettable is it that nothing further about it was found in the posthumous papers than the original drawing (cf. the following note) without explanatory text.

34) \textls[120]{\textsc{Gauss}'s counting graphical method of apex determination}.

Compare on this the drawing sheet of \textsc{Gauss} (Figure 9, S. 452).

\textsc{Gauss} uses the blank back of an offprint of the map of the »Lauf der Ceres vom 30. April 1804 bis 19. Januar 1805«, mentioned in \textsc{Gauss}'s Werke, Bd. VI, S. 246, and published by \textsc{Harding} after an ephemeris by \textsc{Gauss} in the 9th volume of \textsc{v. Zach}'s »Monatlicher Correspondenz zur Beförderung der Erd- und Himmelskunde«, Gotha, March 1804. In this Ceres map the course of Juno from 5 September 1804 to 19 January 1805 is also drawn in by hand in red ink. This Ceres–Juno map in addition bears the marginal note »Concerning the proper motion of the fixed stars. January 1822«. On the back of this map sheet is the drawing by means of which \textsc{Gauss} determined the indicated quadrilateral as the most probable position of the antapex.

Particular attention should be paid to:

A) The projection method applied by \textsc{Gauss} in the figure mentioned.

The method of \textsc{Gauss} rests on the fact that he had previously already found an approximate position for the antapex \(P\) by other methods, namely \(86^0{,}3\) right ascension, \(-34^0{,}8\) declination (Anm. 22). It therefore only remains to search the closer neighborhood of this place for a better antapex. This closer neighborhood is represented in the drawing; indeed the center \(P\) of the drawing is the approximate position of the antapex, at which the plane of the drawing touches the celestial sphere. The neighborhood of \(P\) is projected from the center of the sphere onto the plane of the drawing. The celestial sphere has a radius of 25 English inches \(=\) 635 mm. This holds only for the original drawing; in the reproduction, S. 452, its scale is reduced.

B) The twelve rectilinear transversals in Figure 9.

Each transversal corresponds to a definite star, namely the one whose name is written beside it, and carries on \textls[120]{one} side a hatching made by some short strokes placed opposite the name. The transversal is the image of that great circle of the celestial sphere which passes through the star itself and is perpendicular to its observed E.-B. direction. The star therefore, in consequence of its proper motion, crosses its transversal at right angles, and the hatching is chosen in such a way that in doing so it passes from the unhatched side to the hatched side of its transversal. For a hypothetical antapex \(N\) assumed arbitrarily anywhere in the figure, for example at the point \(N\), all those stars are then »favorable« whose transversals turn their hatched side toward the point \(N\); for they all approach it; conversely, all those stars are unfavorable for the antapex \(N\) on the unhatched side of whose transversal \(N\) lies; for they all recede from it. The figure contains only the transversals of twelve stars; those of the remaining 59 stars, namely, lie entirely outside the region of the drawing, and \textsc{Gauss} satisfied himself in some way that among these 59 stars not drawn in there are exactly nine which, in consequence of their observed E.-B, recede from the region of his figure, and hence weigh in the balance as unfavorable against every hypothetical antapex assumed within the region of the drawing.

C) The counting of the retrograde stars in Figure 9.

Toward the point \(N\) given in the drawing, for example, five transversals turn their unhatched side, namely those of \(\chi\) Herculis, \(b\) Aquilae, \(\tau\) Cygni, \(\pi\) Cancri, \(\alpha\) Aquilae; to these are added the nine always unfavorable stars mentioned above, \(\chi\) Draconis, \(z\) Sagittae, \(b'\) Cygni, 54 Piscium, \(\sigma\) Draconis, \(\beta\) Virginis, \(\varepsilon\) Eridani, \(\delta\) Eridani, \(\tau\) Ceti. In all, therefore, with respect to the point \(N\) as antapex, \(9+5=14\) stars are retrograde. Accordingly \textsc{Gauss} enters into that sub-polygon of his figure which
\clearpage\SourceLeaf{501}\HistoricalHead{496}{L}{MOTION OF THE SOLAR SYSTEM. PART C.}
\noindent contains the point \(N\), the number 14. In a corresponding way he counts off the number of retrograde stars for all sub-polygons of his figure, hatches the polygons with only twelve retrograde stars, and finally discovers the quadrilateral, double-hatched by him, with only eleven retrograde stars. He perhaps had in view the circumstance that at the edge of his figure polygons with 13 to 17 retrograde stars already appear everywhere when, on 15 November 1822, S. 427, he wrote to \textsc{Bessel} that the proper motion of the Sun did after all seem to show itself »rather pronouncedly«. As the figure shows, for the distinguished quadrilateral only the following two stars \SourceUncertain{are added}{binzu} anew as unfavorable to the already mentioned fixed stock of nine unfavorable stars: \(w\) Herculis and 33 Virginis. At the edge of his drawing \textsc{Gauss} noted:

Here there remain unfavorable
\[
\text{(27)}\qquad\qquad\left\{\begin{array}{r|ll}
20&w&\text{Herculis}\\
52&\phantom{[}33&\text{Virginis}\\
51&\chi&\text{Draconis}\\
53&[15\;z&\text{Sagittae]}\\
67&[b'&\text{Cygni]}\\
59&[54&\text{Piscium]}\\
6&[\sigma&\text{Draconis}\\
30&[\beta&\text{Virginis]}\\
19&[\varepsilon&\text{Eridani]}\\
28&[\delta&\text{Eridani]}\\
5&[\tau&\text{Ceti]}
\end{array}\right.
\]

The serial numbers, with whose statement \textsc{Gauss} contents himself in the preceding table for the last eight stars, correspond to their serial number in the table of \textsc{Bessel}'s stars given on S. 453---454.

35) By \(z\) Sagittae \textsc{Gauss} means 15 Sagittae, cf. the footnote S. 454.

36) \textls[120]{\textsc{Airy}'s method in \textsc{Gauss}.}

a) \textls[120]{Variational principle of \textsc{Airy}'s apex method. Error equations of \textsc{Airy}.}

\textsc{Airy}'s principle reads:
\begin{center}The sum of the squares of all linear transverse (i.e. perpendicular to the visual radius) peculiar velocities of the stars shall be a minimum.\end{center}

\textsc{Airy} (in his treatise cited on S. 506, S. 149) translates this principle into the following error equations
\[\adjustbox{max width=\linewidth}{$\displaystyle 
\text{(28)}\;\left\{\begin{array}{@{}r@{}l@{}l@{}l@{\;}l}
\sin\alpha\,.\,X-{}&\cos\alpha\,.\,Y&&+r\,.\,\varepsilon_{\alpha}\,.\cos\delta&=\text{linear peculiar motion in the parallel}\\
\sin\delta\,.\cos\alpha\,.\,X+{}&\sin\delta\,.\sin\alpha\,.\,Y-{}&\cos\delta\,.\,Z&+r\,.\,\varepsilon_{\delta}&=\text{linear peculiar motion in declination.}
\end{array}\right.
$}\]

Here those terms have been omitted which \textsc{Airy} introduces in order to take into account also any systematic catalog errors. Further, \(-X\), \(-Y\), \(-Z\) denote the sought linear proper velocity of the Sun in Cartesian coordinates, \(\alpha\), \(\delta\), \(\varepsilon_{\alpha}\), \(\varepsilon_{\delta}\) the position and E.-B. of a star on the sphere, \(r\) the distance of the star from the Sun, hence the length of the visual radius.

\begin{center}b) \textls[120]{Normal equations in polar coordinates} \(\alpha\), \(\delta\) \textls[120]{of the stars (after \textsc{Airy}).}\end{center}

By setting, in the known manner, the partial derivatives of the sum of squares of the error equations (28) with respect to \(X\), \(Y\), \(Z\) equal to zero, \textsc{Airy} obtains (loc. cit. S. 151) the following normal equations:
\clearpage\SourceLeaf{502}\HistoricalHead{497}{R}{REMARKS.}\HistoricalFoot{XI1.}{63}
\tolerance=9999\emergencystretch=6em
\noindent\makebox[0pt][l]{(29)}\hfill$\displaystyle\left\{\begin{array}{@{}l@{}}
+X.\Sigma(\sin^2\alpha+\sin^2\delta.\cos^2\alpha)-Y.\Sigma\cos^2\delta.\sin\alpha.\cos\alpha-Z.\Sigma\sin\delta.\cos\delta.\cos\alpha\\
\hfill+\Sigma r.\sin\alpha(\varepsilon_\alpha.\cos\delta)+\Sigma r.\sin\delta.\cos\alpha.\varepsilon_\delta=0\\
-X.\Sigma\cos^2\delta.\sin\alpha.\cos\alpha+Y.\Sigma(\cos^2\alpha+\sin^2\delta.\sin^2\alpha)-Z.\Sigma\sin\delta.\cos\delta.\sin\alpha\\
\hfill-\Sigma r.\cos\alpha(\varepsilon_\alpha.\cos\delta)+\Sigma r.\sin\delta.\sin\alpha.\varepsilon_\delta=0\\
-X.\Sigma\sin\delta.\cos\delta.\cos\alpha-Y.\Sigma\sin\delta.\cos\delta.\sin\alpha+Z.\Sigma\cos^2\delta-\Sigma r.\cos\delta.\varepsilon_\delta=0.
\end{array}\right.$\hfill\null

\noindent c) \textls[120]{Normal equations} \penalty0 \textls[120]{of} \penalty0 \textls[120]{\textsc{Airy}'s} \penalty0 \textls[120]{method} \penalty0 \textls[120]{in} \penalty0 \textls[120]{Cartesian} \penalty0 \textls[120]{coordinates} \(a\), \(b\), \(c\)
\begin{center}\textls[120]{of the} \penalty0 \textls[120]{stars} (\textls[120]{after} \penalty0 \textls[120]{\textsc{Gauss}}).\end{center}

Instead of the polar coordinates (\(\alpha\), \(\delta\)) of the stars, \textsc{Gauss} uses their Cartesian coordinates \(a\), \(b\), \(c\), thus

\noindent\makebox[0pt][l]{(30)}\hfill$\displaystyle\left\{\begin{array}{@{}l@{}}
a=\cos\delta.\cos\alpha\\
b=\cos\delta.\sin\alpha\\
c=\sin\delta
\end{array}\right.$\hfill\null

\noindent and consequently obtains the normal equations in the following form, entirely equivalent to \textsc{Airy}'s formulas (29):

\noindent\makebox[0pt][l]{(31)}\hfill$\displaystyle\left\{\begin{array}{@{}l@{}}
+X.\Sigma(b^2+c^2)-Y.\Sigma ab-Z.\Sigma ac=\Sigma A.(r.\Delta s)\\
-X.\Sigma ab+Y.\Sigma(c^2+a^2)-Z.\Sigma bc=\Sigma B.(r.\Delta s)\\
-X.\Sigma ac-Y.\Sigma bc+Z.\Sigma(a^2+b^2)=\Sigma C.(r.\Delta s),
\end{array}\right.$\hfill\null

\noindent where \(A\), \(B\), \(C\) are to denote the direction cosines, given in Anm. 19, formula (22), of the transverse proper motion of the star (\(a\), \(b\), \(c\)).

\noindent\hspace*{\parindent}d) \textls[120]{Geometric} \penalty0 \textls[120]{interpretation} \penalty0 \textls[120]{of the} \penalty0 \textls[120]{\textsc{Gauss}-\textsc{Airy}} \penalty0 \textls[120]{normal equations} (29) \textls[120]{or} (31).

The \textsc{Gauss}-\textsc{Airy} normal equations (29) or (31) admit the following simple geometric interpretation:

The vector sum of the transverse peculiar velocities of all stars shall vanish. (»transverse« again means »perpendicular to the visual radius«.)

This assertion is verified most simply on \textsc{Gauss}'s version (31) by the following consideration:

The transverse peculiar velocity of a star, regarded as a vector, is equal to the proper-motion vector diminished by the vector of the parallactic displacement. Now on the right-hand side of equations (31) the linear proper motion of the star \SourceUncertain{already}{Already} stands ready-made under the summation sign. One therefore need only convince oneself that on the left-hand side of these equations the parallactic displacement really stands under the summation sign. To see this, one introduces an auxiliary vector \(\mathfrak{h}\) which is perpendicular both to the radius of vision and to the parallactic displacement vector, namely the vector product of the vectors \(\mathfrak{r}\) and \(\mathfrak{v}\), where

\noindent\(\mathfrak{r}\) is to denote the reversed solar velocity (\(X\), \(Y\), \(Z\)) (length \(R\)),

\noindent\(\mathfrak{v}\) the radius of vision (\(a\), \(b\), \(c\)) (length 1),

\noindent\(X\) the antapex distance of the star, that is, the angle between \(\mathfrak{r}\) and \(\mathfrak{v}\).

The vector

\noindent\makebox[0pt][l]{(32)}\hfill$\displaystyle\mathfrak{h}=[\mathfrak{r}\mathfrak{v}]=(h_1,h_2,h_3)\quad\text{(Länge }R\sin X\text{)}$\hfill\null

\noindent then has the components

\noindent\makebox[0pt][l]{(33)}\hfill$\displaystyle h_1=Yc-Zb,\quad h_2=Za-Xc,\quad h_3=Xb-Ya$\hfill\null
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{503}\HistoricalHead{498}{L}{MOTION OF THE SOLAR SYSTEM.\ \ PART C.}
\noindent and the vector \(\mathfrak{p}\) of the parallactic displacement is given by the vector product \(\mathfrak{p}\) of \(\mathfrak{v}\) and \(\mathfrak{h}\);

\noindent\makebox[4em][l]{(34)}\hfill\(\mathfrak{p}=[\mathfrak{v}\mathfrak{h}]=(p_1,\,p_2,\,p_3)\quad\text{(Länge }R\sin X\text{)}.\)\hfill\mbox{}

For the components of the vector one finds:

\noindent\makebox[4em][l]{(35)}\hfill\(p_1=bh_3-ch_2,\quad p_2=ch_1-ah_3,\quad p_3=ah_2-bh_1\)\hfill\mbox{}

\noindent or, by substituting formulas (33):

\noindent\makebox[4em][l]{(36)}\hfill\(\left\{\begin{array}{l@{\;}l@{\;}l@{\;}l}
p_1= & +X(c^2+b^2) & -Yba & -Zca\\
p_2= & -Xab & +Y(a^2+c^2) & -Zcb\\
p_3= & -Xac & -Ybc & +Z(b^2+a^2).
\end{array}\right.\)\hfill\mbox{}

\noindent On the left-hand side of the normal equations (31), therefore, there really stands under the summation sign the parallactic displacement vector \(\mathfrak{p}=(p_1,p_2,p_3)\) of the star with the Cartesian coordinates \(a\), \(b\), \(c\), and the normal equations (31) now take the following simple form:

\noindent\makebox[4em][l]{(37)}\hfill\(\left\{\begin{array}{l}
\Sigma\,[A\,(r\,\Delta s)-p_1]=0\\
\Sigma\,[B\,(r\,\Delta s)-p_2]=0\\
\Sigma\,[C\,(r\,\Delta s)-p_3]=0.
\end{array}\right.\)\hfill\mbox{}

\noindent Herewith the following assertion, made at the outset, is proved:

The normal equations of the \textsc{Gauss-Airy} method require that the vector sum of the transverse peculiar velocities of all the stars shall vanish.

\begin{center}e) \textls[120]{Mechanical interpretation of the coefficients of the normal equations.}\end{center}
Formulas (36) state that the parallactic displacement of a star is equal to the angular momentum it would receive if it rotated on the unit sphere, with an angular velocity corresponding to the solar velocity, about the antapex as a fixed pole.

The coefficients of \(X\), \(Y\), \(Z\) in the normal equations (31) are the moments of inertia and products of inertia of the stellar system or, expressed differently, the coefficients of the equation of the ellipsoid of inertia of the totality of stars, provided one assumes all the stars to be endowed with the same mass (1) and to be situated at the same distance (1) from the Sun. Accordingly, in \textsc{Airy}'s method the ellipsoid of inertia of the stars themselves appears, whereas in the \textsc{Kobold-Harzer} method the ellipsoid of inertia of their \textsc{Bessel} poles played a role. Whereas in the \textsc{Kobold-Harzer} method the point was to find the position of the principal axes, in \textsc{Airy}'s method it suffices to compute the coefficients of the equation of the ellipsoid of inertia, namely the moments of inertia and products of inertia, which appear as coefficients of the unknowns \(X\), \(Y\), \(Z\) in the linear determining equations (31).

\begin{center}f) \textls[120]{Difference in the further treatment of the normal equations by} \textls[120]{\textsc{Gauss}} \textls[120]{and} \textls[120]{\textsc{Airy}}.\end{center}
Up to the setting up of the normal equations (29) or (31), \textsc{Gauss} and \textsc{Airy} proceed entirely together. They diverge, however, in the further treatment of the right-hand side of these equations. \textsc{Airy} really substitutes for \(r\,.\,\Delta s\) the linear proper motion of the individual star, as well as can be done, i.e. he takes the amount of the proper motion, \(\Delta s\), from the observations, and substitutes (loc. cit. S.~156) for the radius vector \(r\) the hypothetical numerical value corresponding to its magnitude class (obtained statistically by F.\,G.\,W. \textsc{Struve}). \textsc{Gauss}, on the other hand, proceeds more summarily: in equations (31) he replaces the individual linear proper motions \((r\,.\,\Delta s)\) by their mean value \(t\):

\noindent\makebox[4em][l]{(38)}\(t=\) average linear transverse proper motion of the stars used for determining the apex,
\clearpage\SourceLeaf{504}\HistoricalHead{499}{R}{REMARKS.}
\noindent and, in place of the velocity components \(X\), \(Y\), \(Z\), introduces dimensionless ratios \(\xi\), \(\eta\), \(\zeta\), by putting
\par\noindent(39)\hfill\(\displaystyle X=\xi t,\quad Y=\eta t,\quad Z=\zeta t\)\hfill\hphantom{(39)}
\par\noindent In this new notation the proper velocity of the Sun becomes, as to its magnitude, equal to
\par\noindent(40)\hfill\(\displaystyle R=\sqrt{X^2+Y^2+Z^2}\;=\;t\sqrt{\xi^2+\eta^2+\zeta^2}\,.\)\hfill\hphantom{(40)}
\par\noindent By now dividing the normal equations (31) by \(t\), \textsc{Gauss} obtains them in the following final form:
\par\noindent(41)\hfill\(\displaystyle \left\{\begin{array}{@{}l@{\;}l@{\;}l@{\;}l@{}} {}+\xi\,\Sigma(b^2+c^2) & {}-\eta\,\Sigma ab & {}-\zeta\,\Sigma ac & {}=\Sigma A\\ {}-\xi\,\Sigma ab & {}+\eta\,\Sigma(c^2+a^2) & {}-\zeta\,\Sigma bc & {}=\Sigma B\\ {}-\xi\,\Sigma ac & {}-\eta\,\Sigma bc & {}+\zeta\,\Sigma(a^2+b^2) & {}=\Sigma C,\end{array}\right.\)\hfill\hphantom{(41)}
\par\noindent in which only ratios without physical dimension still occur. The three unknowns \(\xi\), \(\eta\), \(\zeta\) are the velocity components of the Sun divided by \(-t\). Further, on his computation sheets from the year 1838, S. 469---471, (cf. the letter to \textsc{Olbers} of 5 April 1838, S. 441) \textsc{Gauss} denotes by \(\Omega\) the sum of the squares of the remaining »errors«, that is to say, the sum of the squares of the linear transverse peculiar velocities of the \(n\) stars used, divided by the unit of measure \(t\) (cf. formula (38)), and computes \(\Omega\) according to one of the known rules of the theory of adjustment; for example, he gives the following formula:
\par\noindent(42)\hfill\(\displaystyle \Omega=\Sigma\left\{\left(\frac{\text{lin. transvers. Pek.-Geschw.}}{t}\right)^{2}\right\}=n-\xi\,\Sigma A-\eta\,\Sigma B-\zeta\,\Sigma C.\)\hfill\hphantom{(42)}
\par\noindent\(\Omega\) is, in comparison with the number \(n\) of stars used, \textls[120]{the remainder that can no longer be explained away by the solar motion} of the observed proper motions of the stars.

The foregoing development has the purpose of bringing to light \textls[120]{the essential identity of this final \textsc{Gauss} apex method with \textsc{Airy}'s method}; it is not, however, asserted that \textsc{Gauss} obtained his method precisely by the route indicated. In particular, no supporting passage is found in \textsc{Gauss}'s papers for the presumed introduction of the unit of measure \(t\) defined in (38). It remains rather uncertain what line of thought may have led \textsc{Gauss} to his apex formulas (41). Remarkably, he expresses himself on this nowhere except that he here describes them as »the genuine method and the one most naturally to be connected with the calculus of probability« (S. 424), and that in his letter to \textsc{Olbers} of 5 April 1838 (S. 442) he calls them »a principle free of arbitrariness«, »which gives an entirely direct determination of the final result«; these are the only clues he has handed down to us about the invention of \textsc{Airy}'s method.

37) Cf. note 21, formula (24).

38) The denominator \(m\) is to be deleted here. The state of affairs that \textsc{Gauss} has in view here is clarified by formula (40) of note 36.

39) What is meant is the condition \(\Sigma(P'Q)^2=\) minimum set up in the letter to \textsc{Olbers} of 18 December 1821, S. 409---410; the method indicated in the same letter, S. 411, in which only the directions of the proper motions are taken into account, is called by \textsc{Gauss} in his letter to \textsc{Olbers} of 15 January 1822, S. 416, (temporarily) his second method.

\begin{center}\rule{.18\textwidth}{.4pt}\end{center}
\clearpage\SourceLeaf{505}\HistoricalHead{500}{L}{MOTION OF THE SOLAR SYSTEM. PART C.}
\begin{center}\textls[120]{Remarks on \textsc{Gauss}'s correspondence with \textsc{Bessel} of the winter 1822---1823,}\\ \textls[120]{pages 426---427.}\end{center}
This correspondence yields nothing new on \textsc{Gauss}'s side, since \textsc{Gauss}'s own apex results have become »quite foreign« to him; but it gives \textsc{Bessel} occasion to explain more fully the reasons for his waiting attitude on the apex question.

40) On the Göttingen prize question of the year 1819 cf. note 1, S. 483.

41) Cf. the first four apex letters of \textsc{Gauss} to \textsc{Olbers}, printed on page 408 and 416---425.

42) \textsc{Bessel} had accordingly been informed of \textsc{Olbers}' apex computation through \textsc{Olbers}' letter of 24 December 1821, S. 411, but not of the apex investigations of \textsc{Gauss}.

43) \textsc{Gauss} alludes here to the passage concerning the apex problem in \textsc{Bessel}'s \textit{Fund. Astron.}, S. 308---310. \textsc{Bessel} states the reasons that made further occupation with apex computations seem inadvisable to him in his letter of reply, S. 427.

44) \textsc{Gauss} expresses his intention of taking up again his old apex investigations of the winter 1821---22 on 15 November 1822 and on 5 November 1823 in his letters to \textsc{Bessel}, and apparently also orally to \textsc{Olbers} in May 1823 (note 47), but seems to have carried it out only in 1838.

45) On \textsc{Gauss}'s plan, which remained unexecuted, of himself making observations of proper motions with the meridian circle, cf. notes 30 and 49.

46) By the »special way« \textsc{Gauss} presumably means his graphical-counting determination of the apex, Anm. 34; at least the expression »rather pronounced« seems to point to this.

\begin{center}\rule{0.18\textwidth}{0.4pt}\end{center}

\begin{center}\textls[120]{Remarks on \textsc{Olbers}' correspondence with \textsc{Gauss} in the years 1823 and 1826,}\\ \textls[120]{concerning the calculation of the apex.}\end{center}
The passages from letters printed on S. 429---430 concern the sending back and forth of \textsc{Gauss}'s first four apex letters (S. 408, 416---425) and show the special importance that \textsc{Gauss} and \textsc{Olbers} attach to these letters. \textsc{Olbers} discusses the influence of the erroneous precession constant on the calculation of the apex and an interesting parallel with the apex problem of the geocentric motions of comets.

\begin{center}\textls[120]{Individual note:}\end{center}
47) Evidently \textsc{Gauss}, when he visited \textsc{Olbers} in Bremen in the second half of May 1823, asked him to return his (\textsc{Gauss}'s) four apex letters from the winter of 1821---1822; \textsc{Olbers} sent them to \textsc{Gauss} in October 1823, and \textsc{Gauss} had them copied in June-July 1826 before he sent them back to \textsc{Olbers}. This copy of the first four apex letters is still extant in the posthumous papers and is especially important because of the addition, attached by \textsc{Gauss} at its end, missing in the original letter and printed on page 440, concerning the scatter to be expected in the position angles of the proper motions of the stars.

\begin{center}\rule{0.18\textwidth}{0.4pt}\end{center}

\begin{center}\textls[120]{Remarks on \textsc{Gauss}'s letter to \textsc{Bessel} of 5 November 1823, S. 430.}\end{center}
This passage of the letter sheds light on \textsc{Gauss}'s efforts to obtain better proper-motion material as a basis for a new calculation of the apex.

\begin{center}\textls[120]{Individual notes:}\end{center}
48) \textsc{Gauss}'s apex calculations in the winter of 1821---22 were based on the comparison of the catalogs of \textsc{Bradley} and \textsc{Piazzi} given by \textsc{Bessel} in the \textit{Fund. Astron.}; now, however, \textsc{Gauss} rejects \textsc{Piazzi}'s catalog.
\clearpage\SourceLeaf{506}\HistoricalHead{501}{R}{REMARKS.}
49) As \textsc{Gauss} mentions in his letter of 16 February 1838 to \textsc{Argelander}, his plan to make observations of proper motions himself at the meridian circle remained unexecuted for lack of time. On \textsc{Gauss}'s earlier determinations of proper motions from his own observations in the year 1820, which he mentions in his letter to \textsc{Olbers} of 22 January 1822 (S. 422), see S. 343, 346, 354, 355 of this volume.

\begin{center}\rule{.18\textwidth}{.4pt}\end{center}

\begin{center}\textls[120]{Remarks on} \textsc{Gauss}'s \textls[120]{letter to} \textsc{Argelander} \textls[120]{of 16 February 1838}, S. 433.\end{center}

The appearance of \textsc{Argelander}'s apex paper of the year 1837 gives \textsc{Gauss} occasion to initiate \textsc{Argelander} into his apex investigations of the winter of 1821---22. That \textsc{Gauss} here restricts himself to his graphical-counting method and his formula for the frequency of retrograde stars, while not mentioning his »\textsc{Airy}'s method« at all, need not be interpreted as a disparagement of or reserve toward the latter, but may be due to the fact that \textsc{Gauss} in February 1838 regarded \textsc{Airy}'s method as not yet tested or did not happen to have his notes on it at hand.

\begin{center}\textls[120]{Individual notes}:\end{center}

50) \textsc{Argelander}'s apex investigations are found in the following two places:

a) \textsc{Fr. Argelander}, \textit{Über die eigene Bewegung des Sonnensystems, hergeleitet aus den eigenen Bewegungen der Sterne} (read 3 February 1837), Mémoires présentés à l'Académie des Sciences de St. Pétersbourg par divers savants, Petersburg 1837, pag. 561---605. \textsc{Gauss} evidently uses an offprint which bears the page numbers 1 to 45. For this offprint a list of misprints had been issued on a separate loose sheet. A copy of this list of misprints is in \textsc{Gauss}'s handwritten posthumous papers. It is of special importance because of the handwritten notes for which \textsc{Gauss} used the blank reverse side of the sheet. For a printing of these notes see S. 438---439.

Since it is probably not generally accessible, the list of misprints itself may be reprinted here below:

\begin{center}\adjustbox{max width=\linewidth}{\begin{tabular}{@{}l r@{\;${=}$\;}l|l r l|l|l@{}}
\multicolumn{6}{l}{} & \multicolumn{1}{|c|}{instead of} & \multicolumn{1}{c}{read}\\
\hline
pag. & 4 & 564 & line & 17 & (not 27) & its & that\\
» & 11 & 571 & line & 21 & & frictions & directions\\
» & 13 & 573 & line & 19 & & auf den & auf dem\\
» & 14 & 574 & line & 20 & & $-\,$Cotg $d$ & $-\,$Cotg $d_1$\\
» & 20 & 580 & line & 20 & & certain & slight\\
» & 21 & 581 & line & 16 & & eines & einer\\
» & 27 & 587 & line & 6 & & $d\psi'$ Sin $\delta$ & $d\psi'$ Sin $\chi$\\
» & 27 & 587 & line & 6 & & Cos Tg$D$ Cotg $(\alpha-A)$ & Cos $\delta$ Tg$D$ Cotg $(\alpha-A)$\\
» & 27 & 587 & line & 20 & & extended & facilitated\\
» & 27 & 587 & line & 26 & & equations of direction & equations of condition\\
» & 28 & 588 & line & 1 & \multicolumn{1}{|l|}{} & times & signs\\
» & 30 & 590 & line & 9 & \multicolumn{1}{|l|}{} & two and a half & seven and a half\\
» & 34 & 594 & No. & 14 & \multicolumn{1}{|l|}{Col. $\psi'$} & $124^0\,\SourceUncertain{55}{35}'$ & $124^0\,45'$\\
» & 35 & 595 & No. & 419 & \multicolumn{1}{|l|}{Col. $\psi$} & $346^0\,47'$ & $346^0\,37'$\\
» & 36 & 596 & No. & 41 & \multicolumn{1}{|l|}{Col. $\psi'-\psi$} & \phantom{0}$37^0\,22'$ & \phantom{0}$33^0\,22'$\\
» & 38 & 598 & No. & 246 & \multicolumn{1}{|l|}{Col. $\psi$} & $223^0\,46'$ & $123^0\,46'$\\
» & 38 & 598 & No. & 217 & \multicolumn{1}{|l|}{} & No. 217 & No. 277\\
» & 41 & 601 & line & 18 & \multicolumn{1}{|l|}{} & nah & nahe\\
» & 41 & 601 & line & 19 & \multicolumn{1}{|l|}{} & undedeutende & unbedeutende\\
» & 42 & 602 & line & 23 & \multicolumn{1}{|l|}{} & in space & in Perseus\\
\end{tabular}}\end{center}
\clearpage\SourceLeaf{507}\HistoricalHead{502}{L}{MOTION OF THE SOLAR SYSTEM. PART C.}
\noindent b) \textsc{Fr. Argelander}, \textit{Über die eigene Bewegung des Sonnensystems}, Astronomische Nachrichten volume 16, Altona 1839, pages 43---56 (together with a correction, page 284) and volume 17 (1840), pages 209---216.

51) On the Göttingen prize question cf. Anm. 1.

52) The external occasion was probably \textsc{Olbers}' apex calculation S. 406.

53) For \textsc{Gauss}'s first four apex letters to \textsc{Olbers} see page 408, 416---425.

54) See the figure on page 451.

55) In the first printing of this letter, Astron. Nachr. Bd. 183, page 187, lines 30---32 from the top, one must correct
\begin{center}\begin{tabular}{@{}l@{\qquad}l@{\quad}l@{}}
\(\omega\) Herculis & to & \(w\) Herculis\\
\(z\) (\(\zeta\)?) Sagittae & to & \(z\) Sagittae\\
\(\gamma\) Ceti & to & \(\tau\) Ceti.
\end{tabular}\end{center}
\noindent On the designation »\(z\) Sagittae« cf. footnote 2, page 454.

56) In \textsc{Gauss}'s fourth apex letter to \textsc{Olbers}, pages 423---424.

57) \textsc{Gauss}'s sixth apex definition of 29 January 1822, which is echoed here again, he justifies in more detail in the note printed on S. 438. On the other hand, of the calculations designated here by \textsc{Gauss} as »begun, but not completed« nothing is extant in the posthumous papers.

58) For \textsc{Gauss}'s list of these 72 (not 70) stars unfavorable to \textsc{Argelander}'s apex see S. 439.

59) On \textsc{Gauss}'s formula for the probability of retrograde stars cf. Anm. 15, page 488.

\begin{center}\rule{.25\textwidth}{.4pt}\end{center}

\begin{center}\textls[120]{Remarks on the note printed on pages} 438---439 \textls[120]{by} \textls[120]{\textsc{Gauss}}.\end{center}

60) This note is on the blank reverse side of the printed list of misprints already mentioned in Anm. 50. It is to be regarded as having originated at the same time as \textsc{Gauss}'s letter of 16 February 1838 to \textsc{Argelander}, and it is important because it affords a clear insight into the train of thought that had led \textsc{Gauss} as early as 22 January 1822 to his remarkable sixth apex definition (cf. Anm. 26). The development of the thought is probably readily understandable: \(P\) is the point of the celestial sphere lying \(90^0\) ahead of the star on the great circle of the observed proper motion, \(Q\) the »\textsc{Bessel}'s pole« of the observed proper motion, \(R\) the antapex, \(SR=\vartheta\) the antapex distance of the star, \(\psi\) the difference of position angle of the observed motion of the star \(S\) relative to its parallactic motion. \(\alpha\) is the number of the favorable stars, \(\beta\) the number of the unfavorable (»retrograde«) stars. For the favorable ones \(\psi<90^0\), for the retrograde ones \(\psi>90^0\). In figure 5, S. 438, one must imagine the great circles drawn from \(R\) to \(S\), \(P\) and \(Q\).

61) There then follows, S. 439, a numbered list of the 72 stars unfavorable (retrograde) for \textsc{Argelander}'s apex (\textsc{Gauss} writes »71 stars« because he had initially overlooked No. 459), and finally --- and this deserves particular attention --- a compilation of those stars of \textsc{Argelander} whose observed proper motion is approximately perpendicular to their parallactic motion (angle \(\psi\) between \(\pm 80^0\) and \(\pm 100^0\)). (E.g., \textsc{Argelander} finds for star No. 495 the angle \(\psi-\psi'=-80^0\,13'\), as one easily confirms by looking it up in \textsc{Argelander}, in the treatise named above, Anm. 50, under a), S. 595, 2nd line from the bottom. What \textsc{Gauss} here calls \(\psi\) is called \(\psi-\psi'\) by \textsc{Argelander}.) \textsc{Gauss} obtains the result that of the 390 stars of \textsc{Argelander} 23 have a position angle \(\psi\) between \(\pm 80^0\) and \(\pm 100^0\). From here a bridge of thought evidently leads to that formula [55] of \textsc{Gauss} for the probability function of the position angle of the proper motions of the stars,- which is printed on S. 440 and justified in the following note. Of a numerical evaluation of that formula, however, there is nothing here either. But one may well suppose that \textsc{Gauss} wanted to use it as a criterion
\clearpage\SourceLeaf{508}\HistoricalHead{503}{R}{REMARKS.}
\noindent in order to test statistically against experience the hypothesis of the random distribution of the peculiar motions on which this formula rests.

62) \textls[120]{Derivation of \textsc{Gauss}'s formula for the frequency function of the position angle of the proper motion of the stars.}

It is not known by what route \textsc{Gauss} found his formula [55], communicated above (S. 440) from the posthumous papers. That this formula, under the assumption

\smallskip\par\noindent\makebox[\linewidth]{\rlap{\hspace*{2.2em}(43)}\hfill\(0^0\leqq\vartheta\leqq90^0\)\hfill}\par\smallskip
\noindent is correct, can be shown as follows:

\begin{center}
\GaussFigure{e-063}{
}
\end{center}

In the figure, in which the plane of the drawing on the left is thought of as perpendicular to the line of sight, let

\smallskip\par\noindent\makebox[\linewidth]{\rlap{\hspace*{2.2em}(44)}\hfill\(\displaystyle\overline{ES}=\cos u=\frac{\sin\chi}{a}\)\hfill}\par\smallskip
\noindent be that parallactic displacement au the unit sphere described about the Sun \(S\) which a star at the apex distance \(\chi\) undergoes, when the Sun's own velocity is set equal to

\smallskip\par\noindent\makebox[\linewidth]{\rlap{\hspace*{2.2em}(45)}\hfill\(\displaystyle R=\frac{1}{a}\)\hfill}\par\smallskip
\noindent Let the peculiar velocity of the star be represented in magnitude and direction by the vector \(\overline{SZ}\). Then \(\overline{EZ}\) is the observable proper motion of the star in the plane of the drawing thought of as perpendicular to the line of sight. Parallel to the line of sight we imagine two planes laid through the point \(E\); the one, \(\overline{ES}\), is to pass through the center \(S\) of the unit sphere, the other, \(\overline{EM}\), is to form with the former a given acute angle \(\vartheta\), so that it cuts the surface of the unit sphere in a small circle (figure on the right) \(VE_1\,WE_2\). Let the trace of the latter plane in the plane of the drawing be denoted by \(\overline{VW}\), so that the angle \(SEW=\vartheta\). By these two planes \(\overline{ES}\) and \(\overline{VEW}\) the unit sphere is divided into four gores, each bounded by an arc of a great circle and an arc of a small circle, which \textsc{Gauss} denotes by \(F_1\), \(E_2\), \(F_3\) and \(F_4\) (cf. also the figure on page 440). \(F_1\) and \(F_3\) are acute, \(F_2\) and \(F_4\) obtuse gores, since \(\vartheta\) was indeed assumed to be an acute angle. The necessary and sufficient condition that the position
\clearpage\SourceLeaf{509}\HistoricalHead{504}{L}{MOTION OF THE SOLAR SYSTEM.\ \ PART C.}
\noindent angle of the observed p. m. relative to the direction of the parallactic motion, i.e. the quantity \(\omega=\psi'-\psi\) in \textsc{Argelander}'s sense, lie between \(\pi-\vartheta\) and \(\pi\), is then that the point \(Z\) lie in the gore \(F_1\). If one now regards every direction in space as equally probable for the peculiar motion, then \textls[120]{the probability} that \(\omega=\psi'-\psi\) lies between \(\pi-\vartheta\) and \(\pi\) is \textls[120]{given by the area of the gore \(F_1\) in parts of the total surface of the unit sphere}, and it is therefore only necessary to compute the area of the gore \(F_1\).

For the purpose of this computation one lays, infinitely close to \(\overline{VW}\), a plane parallel to the cutting plane \(\overline{VW}\) and first computes that infinitesimal strip \(\Delta F_1\) of the gore \(F_1\) which falls between the two infinitely close neighboring planes \(\overline{VW}\). One may think of the plane parallel to \(\overline{VW}\) as having arisen, for instance, by the point \(E\) moving away from \(S\) by an infinitesimal amount \(d(\cos u)\) and carrying the plane \(\overline{VW}\) along with it. The infinitesimal height of the sought strip of the gore \(\Delta F_1\) can then easily be computed to be \(\sin\vartheta\,.\,d(\cos u):r\), if \(r\) denotes half of the chord \(VW\), i.e. \(r={}^1\!/_2\,VW=MW\). The base of the trapezoidal strip of the gore \(\Delta F_1\) appears in its true size in the form of the circular arc \(E_1VE_2\) of the figure on the right, which shows the plane section \(VEW\) of the sphere turned down into the plane of the drawing. \(E_1EE_2\) is a chord of the sphere parallel to the line of sight, and because of the rotational symmetry of the sphere about the diameter \(SE\) the segments \(EE_1\) and \(EE_2\) of the figure on the right are just as long as the segment \(EE_3\), perpendicular to \(SE\), of the figure on the left, hence equal to \(\sin u\). \(EM\) is denoted by \(p\) in both figures; let the half aperture angle \(E_1MV\) of the arc \(E_1VE_2\) be called \(s\). Then the arc \(E_1VE_2\) has the arc length \(2rs\), and the sought area of the strip of the gore \(\Delta F_1\) of \(F_1\) amounts to

\medskip\noindent\hspace*{2em}(46)\hfill\(\Delta F_1=2rs\sin\vartheta\,.\,d(\cos u):r.\)\hfill\hphantom{\hspace*{2em}(46)}\medskip

\noindent One therefore has

\medskip\noindent\hspace*{2em}(47)\hfill\(\displaystyle\frac{1}{2}F_1=\int\limits_{\cos u}^{1}s\sin\vartheta\,.\,d\,(\cos u)\)\hfill\hphantom{\hspace*{2em}(47)}\medskip

\noindent to compute as a function of \(u\) and \(\vartheta\), where according to the figures

\medskip\noindent\hspace*{2em}(48)\hfill\(\displaystyle\mathrm{tang}\,s=\frac{\sin u}{p}=\frac{\mathrm{tang}\,u}{\cos\vartheta}\)\hfill\hphantom{\hspace*{2em}(48)}\medskip

\noindent is to be put. The integration required in (47) becomes particularly simple through the following device:

\noindent\begin{minipage}[t]{.42\textwidth}\vspace{0pt}\centering
\GaussFigure{e-064}{\begin{tikzpicture}[scale=0.78,font=\sffamily\small]
\coordinate (U) at (6.35,0);
\coordinate (B) at (1.35,-1.8);
\coordinate (C) at (1.35,-3.3);
\coordinate (D) at (1.35,-4.2);
\coordinate (A) at (4.52,-2.05);
\coordinate (P) at (5.35,-2.02);
\coordinate (Q) at (4.93,-2.52);
\draw (B) -- (C);
\draw[densely dotted] (C) -- (D);
\draw (B) .. controls (3.0,-2.1) .. (A);
\draw (C) .. controls (3.3,-3.05) .. (A);
\draw (A) .. controls (5.4,-1.35) .. (U);
\draw (A) -- (P);
\draw (A) -- (Q);
\draw[dashed] (P) .. controls (5.85,-1.3) .. (U);
\draw[dashed] (P) -- (Q);
\draw[dashed] (Q) .. controls (3.6,-3.9) .. (D);
\draw (1.35,-2.3) arc[start angle=-90,end angle=-12,radius=0.5];
\draw (1.85,-3.38) arc[start angle=-5,end angle=90,radius=0.5];
\draw (1.88,-4.38) arc[start angle=-30,end angle=90,radius=0.55];
\draw (3.85,-2.38) arc[start angle=210,end angle=180,radius=0.7];
\foreach \p in {U,B,C,D,A,P,Q} \draw[fill=white] (\p) circle (0.08);
\node[above] at (6.35,0.25) {U};
\node[above] at (1.35,-1.55) {B};
\node[above] at (4.35,-1.75) {A};
\node[left] at (1.25,-3.2) {C};
\node at (2.95,-1.7) {s};
\node[left] at (1.3,-2.55) {u};
\node at (2.85,-2.95) {t};
\node at (1.6,-2.05) {\(\vartheta\)};
\node at (1.55,-3.0) {90};
\node at (1.6,-3.95) {90};
\node at (1.5,-4.2) {\(\vartheta\)};
\node at (4.1,-2.15) {\(\alpha\)};
\node at (4.95,-1.82) {ds};
\node[rotate=-60] at (5.15,-2.5) {dt};
\node[rotate=52] at (5.45,-1.1) {90\(^0\) - t};
\draw (0.95,-3.35) .. controls (0.75,-3.4) and (0.85,-3.7) .. (0.7,-3.75) .. controls (0.85,-3.8) and (0.75,-4.1) .. (0.95,-4.15);
\node[left] at (0.7,-3.75) {du};
\end{tikzpicture}}
\end{minipage}\hfill
\begin{minipage}[t]{.56\textwidth}\vspace{0pt}
\hspace*{\parindent}According to formula (48) the quantities \(s\), \(u\) and \(\vartheta\) stand in the same dependence on one another as the hypotenuse, leg and included angle of a right spherical triangle. One therefore constructs on an auxiliary sphere a right spherical triangle \(BCA\) in which there is a right angle at the vertex \(C\), the acute angle \(\vartheta\) at the vertex \(B\), and the side \(BC\) is to be equal to \(u\) (cf. the adjacent figure). The hypotenuse \(BA\) will then be equal to \(s\). Let the angle at the vertex \(A\) be called \(\alpha\), and the leg \(CA\) be called \(t\). In the spherical triangle \(BCA\) the angle \(\alpha\) is then given by the formula
\end{minipage}

\medskip\noindent\hspace*{2em}(49)\hfill\(\cos\alpha=\sin\vartheta\,.\,\cos u.\)\hfill\hphantom{\hspace*{2em}(49)}\medskip

\noindent From this it follows that the angle \(\alpha\) also occurs in the preceding figure, namely that there the segment \(MS\) is equal to \(\cos\alpha\).
\clearpage\SourceLeaf{510}\HistoricalHead{505}{R}{REMARKS.}\HistoricalFoot{XI1.}{64}
By introducing \(\cos\alpha\) into formula (47) by means of formula (49) and integrating by parts, one first obtains
\begin{flalign*}
\text{(50)}&& \int s\,.\,\sin\vartheta\,.\,d\,(\cos u)=\int s\,.\,d\,(\cos\alpha)\;=\;s\,.\,\cos\alpha-\int\cos\alpha\,.\,ds. &&
\end{flalign*}
In order to compute the integral \(\int\cos\alpha\,.\,ds\), one varies the auxiliary triangle \(BCA\) in such a way that one extends the side \(BC\) beyond \(C\) by an infinitesimal piece \(du\), without changing the angles at \(B\) and \(C\). The vertex \(A\) thereby moves on along the extension of \(BA\) by a piece \(ds\), and the leg \(CA=t\) grows by a piece \(dt\). A brief intermediate computation gives the result, which is plausible in any case:
\begin{flalign*}
\text{(51)}&& \cos\alpha\,.\,ds\;=\;dt. &&
\end{flalign*}
\noindent With this the integration required in formula (47) has already been carried out: one has
\begin{flalign*}
\text{(52)}&& \int s\,.\,\sin\vartheta\,.\,d\,(\cos u)\;=\;s\,.\,\cos\alpha-t. &&
\end{flalign*}
\noindent The upper limit of integration \((\cos u=1)\) makes no contribution, because the auxiliary triangle \(BCA\) shrinks to a point for \(u=0\); one therefore obtains as the final formula for \(F_1\)
\begin{flalign*}
\text{(53)}&& \tfrac{1}{2}F_1\;=\;t-s\,.\,\cos\alpha. &&
\end{flalign*}
\noindent This is already the formula given by \textsc{Gauss} S. 440, since in the triangle \(BCA\)
\begin{flalign*}
\text{(54)}&& \operatorname{tang}t &= \sin u\,.\,\operatorname{tang}\vartheta &&\\
\text{(55)}&& t &= \operatorname{arc}\operatorname{tang}(\sin u\,.\,\operatorname{tang}\vartheta) &&
\end{flalign*}
\noindent and, by (48),
\begin{flalign*}
\text{(56)}&& s &= \operatorname{arc}\operatorname{tang}(\operatorname{tang}u:\cos\vartheta) &&
\end{flalign*}
\noindent holds. The area of the gore \(F_2\) results immediately from formula (53), since \(F_1\) and \(F_2\) together form a spherical cap of height \(MY=1-\cos\alpha\). Correspondingly \(F_3\) and \(F_4\) together form a spherical cap of height \(1+\cos\alpha\), and \(F_1\) and \(F_4\) together a hemisphere. The formulas
\begin{flalign*}
\text{(57)}&& F_1+F_2 &= 2\pi(1-\cos\alpha) &&\\
\text{(58)}&& F_1+F_4 &= 2\pi &&\\
\text{(59)}&& F_3+F_4 &= 2\pi(1+\cos\alpha) &&
\end{flalign*}
\noindent therefore yield \(F_2\), \(F_4\) and \(F_3\) immediately, once one has computed \(F_1\) by formula (53).

Instead of using formulas (57) to (59), one could also have evaluated the areas of the gores \(F_2\), \(F_3\), \(F_4\) directly by an analogous integration procedure and would have found:
\begin{flalign*}
\text{(60)}&& \frac{1}{2}F_2=\int\limits_{\cos u}^{1}(\pi-s)\sin\vartheta\,.\,d\,(\cos u)+\pi(1-\sin\vartheta) &= \pi-t-(\pi-s)\cos\alpha, &&\\[2ex]
\text{(61)}&& \frac{1}{2}F_3=\int\limits_{-1}^{\cos u}(\pi-s)\sin\vartheta\,.\,d\,(\cos u)-\pi\sin\vartheta\qquad\qquad &= t+(\pi-s)\cos\alpha, &&\\[2ex]
\text{(62)}&& \frac{1}{2}F_4=\int\limits_{-1}^{\cos u}s\sin\vartheta\,.\,d\,(\cos u)+\pi\qquad\qquad\qquad\qquad &= \pi-t+s\cos\alpha. &&
\end{flalign*}
\begin{center}\rule{4cm}{0.4pt}\end{center}
\clearpage\SourceLeaf{511}\HistoricalHead{506}{L}{MOTION OF THE SOLAR SYSTEM. PART C. REMARKS.}
\begin{center}\textls[120]{List of the pre- and post-Gaussian literature on the motion of the solar system to which reference has been made in the foregoing.}\end{center}
\begin{enumerate}
\item[1.] \textsc{James Bradley}, \textit{London Phil. Trans. 1748.} The relevant passage is reprinted above, S. 448---449.
\item[2.] \textsc{Wilhelm Herschel}, three treatises in the \textit{London Phil. Trans. 1783, 1805 and 1806} = \textit{Scientific papers}, vol. \textbf{1}, p. 108; vol. \textbf{2}, p. 317; vol. \textbf{2}, p. 338; cf. the footnote S. 449.
\item[3.] F. W. \textsc{Bessel}, \textit{Fundamenta Astronomiae pro anno 1755 deducta ex observationibus viri incomparabilis James Bradley}, Regiomonti 1818, p. 308---310 (introduction and table of the »\textsc{Bessel} poles«). As a supplement to this, a passage from a letter printed on page 427, which also contains a definition of the apex.
\item[4.] \textsc{Fr. Argelander}, three treatises, cf. Anm. 50.
\item[5.] A. \textsc{Bravais}, \textit{Mémoire sur le mouvement propre du système solaire dans l'espace}, Journal de mathématiques pures et appliquées, première série, tome \textbf{8}, année 1843, Paris 1843, p. 435---488.

\noindent An extract from the preceding work, with all formulas omitted, was published by \textsc{Bravais} in the \textit{Comptes Rendus hebdomadaires} tome \textbf{16}, Paris 1843, p. 494 and tome \textbf{17}, Paris 1843, p. 888.
\item[6.] \textsc{Encke}, \textit{Review of F. G. W. Struve's Études d'astronomie stellaire}, Astronomische Nachrichten Band \textbf{26} (1848), No. 622, S. 348. The passage relating to \textsc{Gauss} is reprinted above, page 445---446.
\item[7.] A. \textsc{v. Humboldt}, \textit{Kosmos}, third volume, Stuttgart and Tübingen 1850, S. 279---280 and S. 287. The passage relating to the motion of the solar system, in particular to \textsc{Gauss}, is printed above, page 448---450.
\item[8.] G. B. \textsc{Airy}, \textit{On the Movement of the Solar System in Space}, Memoirs of the R. Astronomical Society, vol. 28, London 1860, p. 143---171 (read March 11, 1859).
\item[9.] H. \textsc{Kobold}, \textit{Über die Bewegungen im Fixsternsysteme}, Astronomische Nachrichten, Bd. 125, No. 2981, S. 65---72 (May 1890).
\item[10.] H. \textsc{Kobold}, \textit{Über die Bestimmung der eigenen Bewegung des Sonnensystems}, Astronom. Nachr., Bd. 132, No. 3163---3164, S. 305---326 (Febr. 1893).
\item[11.] P. \textsc{Harzer}, \textit{Bemerkung zu Herrn Kobolds Aufsatz »Über die Bestimmung der eigenen Bewegung des Sonnensystems«}, Astronom. Nachr., Bd. 133, No. 3173, S. 79---82 (May 1893).
\item[12.] H. \textsc{Kobold}, \textit{Untersuchung der Eigenbewegungen des Auwers-Bradley-Katalogs nach der Besselschen Methode}, Nova Acta der kaiserl. Leop.-Carol. deutschen Akademie der Naturforscher, Bd. 64, No. 5, Halle a. S. 1895.
\item[13.] E. \textsc{Anding}, \textit{Kritische Untersuchungen über die Bewegung der Sonne durch den Weltraum}, München 1901.
\end{enumerate}
\begin{flushright}O. \textsc{Birck}.\hspace*{2em}\end{flushright}
\begin{center}\rule{12em}{0.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\pdfbookmark[0]{CORRECTIONS AND ADDITIONS.}{en-div-512-0}\hypertarget{en-div-512-0}{}\zlabel{en-div-512-0}\SourceLeaf{512}\NoSourceHead\HistoricalFoot{}{64*}
\begin{center}{\large\textbf{CORRECTIONS AND ADDITIONS.}}\end{center}

\noindent\hspace*{5em}\makebox[2.6em][l]{Page}\makebox[2em][r]{33,} last line, for Rendes read Rendus.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{52,} line 11 from below, for dloss read bloss.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{77,} line 7, for millim. read milligr.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{154,} last line, for \textsc{Plssöl}schen read \SourceUncertain{\textsc{Plössl}}{\textsc{Plòssl}}schen.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{272} footnote, the last line is to read: be printed in Volume XII of the Werke among the supplements\\
\hspace*{5em}\makebox[4.6em]{}\hfill to the printed correspondences.\hfill\hspace*{0pt}\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{314,} line 10 from below, for IV., S. 426 read VI., S. 426.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{406,} last line, for S. 452---453 read S. 453---454.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{411,} \quad»\quad\ »\quad\ \ »\quad\ »\ \ »\quad\ \ »\quad\ »\ \ »\quad\ »\quad\ \ ».\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{423,} line 4 from below, for S. 465 read S. 467.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{424,} last line, for S. 465 read S. 467.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{440,} line 7 from below, the reference to note 39) is to be deleted.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{444,} line 3 from below, for (Part B III S. 4) read S. 479.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{456,} last line, for 478---479 read 478.

\begin{center}\rule{8em}{0.4pt}\end{center}

\bigskip
After the printing of the present volume had already been completed and the volume was about to be concluded, \textsc{Gauss}'s hitherto missing »\textit{diaries}« of his observations with \textsc{Reichenbach}'s transit instrument and with the two meridian circles of \textsc{Repsold} and \textsc{Reichenbach} were found among the old observation books of the Göttingen observatory. They are four volumes with titles entered by \textsc{Gauss} in his own hand:

1) Calculations and notes concerning the observations with the meridian instruments.

2) Diary of the observations with \textsc{Repsold}'s meridian circle.

3) Diary of the observations with \textsc{Reichenbach}'s transit telescope.

4) Diary of the observations with \textsc{Reichenbach}'s meridian circle.

The remarks in this volume on pages 314, 316, 354 to 357 therefore require a supplement, which will be taken into account in the essay \textit{Über Gauss' astronomische Arbeiten} appearing in Volume XI\,2. The volumes found yield no essentially new material suitable for publication. The results of \textsc{Gauss}'s determinations of declination could for the most part already be taken into account in the present volume on the basis of the notes present in the \textsc{Gauss} archive. The determinations of right ascension are hardly suitable for publication because of the mostly extremely unreliable rate of the clocks that were at \textsc{Gauss}'s disposal.

Moreover, the volumes found do not contain the records written down directly at the instruments during the observation, but a clean fair copy of them, namely, in gen-
\clearpage\SourceLeaf{513}\HistoricalHead{508}{L}{CORRECTIONS AND ADDITIONS.}
\noindent eral: on the left page the clock times of the wire transits, the readings of the microscopes or verniers, the barometer reading and the readings of two thermometers; on the right page the means of the transits reduced to the middle wire, and other reductions.

The remarks on page 314 of the present volume on the transit instrument are to be supplemented to the effect that \textsc{Gauss} also observed with \textsc{Reichenbach}'s transit instrument \textls[120]{after} \textit{July} 1820 (S. 314 line 9 from below has \textit{March} 1820 by mistake), up to the middle of December 1822.

The remarks on page 316 on \textsc{Repsold}'s circle are to be corrected to the effect that \textsc{Gauss} observed with the instrument on about 280 days from 1 May 1818 to January 1820.

The remarks on \textsc{Reichenbach}'s circle on page 354/57 are to be supplemented to the effect that, according to the diary found, there can further be established about 60 days of observation from November 1820 to May 1821, and from January 1822 to January 1823 as well as from the years 1835, 1843, 1844 and 1846 further isolated observations, on altogether about 410 days.

Although \textsc{Gauss}, with very few exceptions, made the entries in the books found in his own hand, it is nevertheless not certain whether these are also observations made by \textsc{Gauss} himself; in particular there is a passage in which the name \textsc{Encke} is mentioned. Also, a very few entries are not in \textsc{Gauss}'s hand, but probably in \textsc{Goldschmidt}'s.

\begin{flushright}\textsc{Brendel}.\end{flushright}

\vspace{4\baselineskip}
\begin{center}\rule{.23\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\pdfbookmark[0]{REMARKS ON THE FIRST PART OF THE ELEVENTH VOLUME.}{en-div-514-0}\hypertarget{en-div-514-0}{}\zlabel{en-div-514-0}\SourceLeaf{514}\NoSourceHead
\begin{center}{\Large REMARKS ON THE FIRST PART\\OF THE ELEVENTH VOLUME.}\end{center}
\bigskip
The present first part of the eleventh volume of \textsc{Gauss}'s Werke contains pieces from the posthumous papers, passages from letters and smaller publications from the fields of physics, chronology, and theoretical and practical astronomy, which have not yet been printed in the earlier volumes. For the editorial work the principles followed in the first part of the tenth volume (see the remark on that part, Werke X, 1, S. 576, 577) have remained authoritative.

The supplements on physics were prepared by \textsc{Cl. Schaefer}, chronology by A. \textsc{Loewy}, theoretical and practical astronomy by M. \textsc{Brendel}, except for the part concerning the \textit{motion of the solar system}, whose preparation is due to O. \textsc{Birck}. The editing of the volume lay in the hands of the two undersigned. In the preparation of individual parts H. \textsc{Boegehold}, G. \textsc{Eberhard}, G. \textsc{Goldscheider}, P. \textsc{Kahle}, F. \textsc{Klein} (\textdagger), H. \textsc{Kobold}, M. \textsc{von Rohr}, P. \textsc{Staeckel} (\textdagger) also contributed with advice and help.

The essays on \textsc{Gauss}'s scientific activity in the fields named form the second part of the eleventh volume. Smaller notes of miscellaneous content, which could not be fitted into the division into groups maintained in the Werke, as well as supplements to the printed correspondences, are to be printed in the twelfth volume.

\begin{flushright}M. \textsc{Brendel}.\qquad L. \textsc{Schlesinger}.\hspace*{2em}\end{flushright}
\vspace{6\baselineskip}
\begin{center}\rule{12em}{0.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\pdfbookmark[0]{CONTENTS.}{en-div-515-0}\hypertarget{en-div-515-0}{}\zlabel{en-div-515-0}\SourceLeaf{515}\NoSourceHead
\begin{center}
{\LARGE\textls[300]{CONTENTS.}}\\[1.2ex]
{\large GAUSS WERKE VOLUME XI1.}\\[.6ex]
{\large SUPPLEMENTS TO PHYSICS, CHRONOLOGY AND ASTRONOMY.}\\[1.5ex]
\rule{6em}{.4pt}\\[2ex]
PHYSICS.\\[.3ex]
Supplements to Volume V.
\end{center}
\noindent\textbf{\textls[120]{Mechanics, Measure and Measurement.}}

\noindent\hspace*{1.5em}\textit{Official Reports.}

\noindent\hspace*{3em}I. Report on the Construction of the Hanoverian Standard Feet \dotfill\makebox[3em][c]{Page}\makebox[1.5em][r]{3}

\noindent\hspace*{3em}II. Report on the Manner in which the Hanoverian Standard Pounds Have Been Constructed \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{7}

\noindent\hspace*{4.5em}Remark \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{15}

\noindent\hspace*{1.5em}\textit{Correspondence.}

\noindent\hspace*{3em}A. Principles of Mechanics.

\noindent\hspace*{4.5em}1. \textsc{Gauss} to \textsc{Gerling}, 1834 January 27 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{16}

\noindent\hspace*{4.5em}2. \textsc{Gauss} to \textsc{Möbius}, 1837 September 29 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{17}

\noindent\hspace*{4.5em}3. \textsc{Gauss} to \textsc{Olbers}, 1829 January 31 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{20}

\noindent\hspace*{3em}B. Measure and Measurement.

\noindent\hspace*{4.5em}1. \textsc{Gauss} to \textsc{Olbers}, 1817 December 8 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{23}

\noindent\hspace*{4.5em}2. \textsc{Gauss} to \textsc{Bessel}, 1827 April 1 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{24}

\noindent\hspace*{4.5em}3. \textsc{Gauss} to \textsc{Schumacher}, 1836 April 23 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{24}

\noindent\hspace*{4.5em}4. \textsc{Gauss} to \textsc{Schumacher}, 1836 May 14 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{26}

\noindent\hspace*{4.5em}5. \textsc{Gauss} to \textsc{Schumacher}, 1836 July 1 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{27}

\noindent\hspace*{4.5em}6. \textsc{Gauss} to \textsc{Schumacher}, 1836 July 12 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{29}

\noindent\hspace*{4.5em}7. \textsc{Gauss} to \textsc{Schumacher}, 1836 July 24 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{30}

\noindent\hspace*{4.5em}8. \textsc{Gauss} to \textsc{Schumacher}, 1837 February 4 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{30}

\noindent\hspace*{3em}C. Demonstration of the Earth's Rotation.

\noindent\hspace*{4.5em}1. \textsc{Gerling} to \textsc{Gauss}, 1851 December 31 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{33}

\noindent\hspace*{4.5em}2. \textsc{Gauss} to \textsc{Gerling}, 1852 January 17 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{35}

\noindent\hspace*{4.5em}3. \textsc{Gerling} to \textsc{Gauss}, 1852 February 15 . , \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{36}

\noindent\hspace*{4.5em}4. \textsc{Gauss} to \textsc{Gerling}, 1852 February 28 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{36}

\noindent\hspace*{4.5em}5. \textsc{Gerling} to \textsc{Gauss}, 1852 October 6 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{38}

\noindent\hspace*{4.5em}6. \textsc{Gauss} to \textsc{Gerling}, 1852 December 30 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{39}

\noindent\hspace*{4.5em}7. \textsc{Gerling} to \textsc{Gauss}, 1853 January 28 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{42}
\clearpage\SourceLeaf{516}\HistoricalHead{511}{R}{CONTENTS.}
\noindent\hspace*{2.5em}\makebox[1.5em][r]{8.}\ \textsc{Gauss} to \textsc{Gerling}, 1853 April 21 \dotfill\makebox[4.5em][r]{Page\ 44}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{9.}\ \textsc{Gauss} to \textsc{Alexander von Humboldt}, 1853 May 10 \dotfill\makebox[4.5em][r]{---\quad 44}

\noindent\hspace*{4.4em}Remark \dotfill\makebox[4.5em][r]{---\quad 45}

\noindent\hspace*{1.5em}D. Miscellaneous.

\noindent\hspace*{2.5em}\makebox[1.5em][r]{1.}\ \textsc{Gauss} to \textsc{Bessel}, 1829 January 27 \dotfill\makebox[4.5em][r]{---\quad 46}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{2.}\ \textsc{Gauss} to \textsc{Olbers}, 1830 June 14 \dotfill\makebox[4.5em][r]{---\quad 48}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{3.}\ \textsc{Encke} to \textsc{Gauss}, 1842 May 24 \dotfill\makebox[4.5em][r]{---\quad 49}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{4.}\ \textsc{Gauss} to \textsc{Encke}, 1842 August 15 \dotfill\makebox[4.5em][r]{---\quad 52}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{5.}\ \textsc{Gauss} to \textsc{Schumacher}, 1829 December \dotfill\makebox[4.5em][r]{---\quad 53}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{6.}\ \textsc{Schumacher} to \textsc{Gauss}, 1829 December 30 \dotfill\makebox[4.5em][r]{---\quad 53}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{7.}\ \textsc{Schumacher} to \textsc{Gauss}, 1830 January 5 \dotfill\makebox[4.5em][r]{---\quad 54}

\begin{center}\rule{6em}{.4pt}\end{center}

\noindent\textls[120]{Magnetism and Galvanism.}

\noindent\hspace*{1em}\textit{Official Report.}

\noindent\hspace*{2em}Submission by \textsc{Gauss} on Premises for Magnetic Observations \dotfill\makebox[4.5em][r]{---\quad 55}

\noindent\hspace*{2em}Calculation of Magnetic Forces.

\noindent\hspace*{1em}\textit{Posthumous Papers.}

\noindent\hspace*{1em}\makebox[1.5em][r]{1.}\ Elegant Construction for the Magnetic Deflection \dotfill\makebox[4.5em][r]{---\quad 59}

\noindent\hspace*{1em}\makebox[1.5em][r]{2.}\ Calculation for the Effect of a Magnet at a Great Distance \dotfill\makebox[4.5em][r]{---\quad 60}

\noindent\hspace*{2.9em}Remark \dotfill\makebox[4.5em][r]{---\quad 61}

\noindent\hspace*{1em}\makebox[1.5em][r]{3.}\ Condition between Declinations and Intensities \dotfill\makebox[4.5em][r]{---\quad 61}

\noindent\hspace*{2.9em}Remark \dotfill\makebox[4.5em][r]{---\quad 61}

\noindent\hspace*{1em}\makebox[1.5em][r]{4.}\ Strength of an Induction Impulse \dotfill\makebox[4.5em][r]{---\quad 62}

\noindent\hspace*{1em}\makebox[1.5em][r]{5.}\ Quiet Transfer to Another State of Equilibrium \dotfill\makebox[4.5em][r]{---\quad 62}

\noindent\hspace*{2.9em}Remark \dotfill\makebox[4.5em][r]{---\quad 63}

\noindent\hspace*{1em}\makebox[1.5em][r]{6.}\ Problem \dotfill\makebox[4.5em][r]{---\quad 63}

\noindent\hspace*{1em}\makebox[1.5em][r]{7.}\ Induced Mixed Motion \dotfill\makebox[4.5em][r]{---\quad 64}

\noindent\hspace*{2.9em}Remarks on 6. and 7. \dotfill\makebox[4.5em][r]{---\quad 65}

\noindent\hspace*{1em}\makebox[1.5em][r]{8.}\ Recoil Method \dotfill\makebox[4.5em][r]{---\quad 66}

\noindent\hspace*{2.9em}Remarks \dotfill\makebox[4.5em][r]{---\quad 67}

\noindent\hspace*{1em}\makebox[1.5em][r]{9.}\ Calculation of Damped Motions of the Magnetic Needle \dotfill\makebox[4.5em][r]{---\quad 67}

\noindent\hspace*{2.9em}Remark \dotfill\makebox[4.5em][r]{---\quad 68}

\noindent\hspace*{1em}\makebox[1.5em][r]{10.}\ Rotation Commutators with Three Tracks \dotfill\makebox[4.5em][r]{---\quad 68}

\noindent\hspace*{1em}\makebox[1.5em][r]{11.}\ Induction Experiments \dotfill\makebox[4.5em][r]{---\quad 68}

\noindent\hspace*{2.9em}Remarks \dotfill\makebox[4.5em][r]{---\quad 70}

\noindent\hspace*{1em}\makebox[1.5em][r]{12.}\ Theorem on Attraction \dotfill\makebox[4.5em][r]{---\quad 71}

\noindent\hspace*{2.9em}Remark \dotfill\makebox[4.5em][r]{---\quad 71}

\noindent\hspace*{1em}\textit{Correspondence.}

\noindent\hspace*{1em}\makebox[1.5em][r]{1.}\ \textsc{Gauss} to \textsc{Gerling}, 1832 February 14 \dotfill\makebox[4.5em][r]{---\quad 72}

\noindent\hspace*{1em}\makebox[1.5em][r]{2.}\ \textsc{Gauss} to \textsc{Olbers}, 1832 February 18 \dotfill\makebox[4.5em][r]{---\quad 72}

\noindent\hspace*{1em}\makebox[1.5em][r]{3.}\ \textsc{Gauss} to \textsc{Schumacher}, 1832 March 3 \dotfill\makebox[4.5em][r]{---\quad 73}

\noindent\hspace*{1em}\makebox[1.5em][r]{4.}\ \textsc{Gauss} to \textsc{Gerling}, 1832 April 2 \dotfill\makebox[4.5em][r]{---\quad 77}

\noindent\hspace*{1em}\makebox[1.5em][r]{5.}\ \textsc{Gauss} to \textsc{Encke}, 1832 May 12 \dotfill\makebox[4.5em][r]{---\quad 78}

\noindent\hspace*{1em}\makebox[1.5em][r]{6.}\ \textsc{Gauss} to \textsc{Gerling}, 1832 June 20 \dotfill\makebox[4.5em][r]{---\quad 78}

\noindent\hspace*{1em}\makebox[1.5em][r]{7.}\ \textsc{Gauss} to \textsc{Olbers}, 1832 August 2 \dotfill\makebox[4.5em][r]{---\quad 79}
\clearpage\SourceLeaf{517}\HistoricalHead{512}{L}{CONTENTS.}
\noindent\hspace*{3em}\makebox[1.5em][r]{8.}\ \textsc{Gauss} to \textsc{Encke}, 1832 August 18\dotfill\makebox[3em][c]{Page}\makebox[2em][r]{83}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{9.}\ \textsc{Gauss} to \textsc{Encke}, 1833 August 20\dotfill\makebox[3em][c]{---}\makebox[2em][r]{85}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{10.}\ \textsc{Gauss} to \textsc{Encke}, 1834 March 21\dotfill\makebox[3em][c]{---}\makebox[2em][r]{86}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{11.}\ \textsc{Gauss} to \textsc{Encke}, 1834 June 14\dotfill\makebox[3em][c]{---}\makebox[2em][r]{87}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{12.}\ \textsc{Gauss} to \textsc{Encke}, 1834 August 8\dotfill\makebox[3em][c]{---}\makebox[2em][r]{92}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{13.}\ \textsc{Gauss} to \textsc{Encke}, 1834 September 14\dotfill\makebox[3em][c]{---}\makebox[2em][r]{93}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{14.}\ \textsc{Gauss} to \textsc{Encke}, 1834 October 13\dotfill\makebox[3em][c]{---}\makebox[2em][r]{94}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{15.}\ \textsc{Gauss} to \textsc{Gerling}, 1834 December 4\dotfill\makebox[3em][c]{---}\makebox[2em][r]{96}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{16.}\ \textsc{Gauss} to \textsc{Olbers}, 1835 February\dotfill\makebox[3em][c]{---}\makebox[2em][r]{97}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{17.}\ \textsc{Gauss} to \textsc{Schumacher}, 1835 August 6\dotfill\makebox[3em][c]{---}\makebox[2em][r]{100}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{18.}\ \textsc{Gauss} to \textsc{Gerling}, 1835 August 26\dotfill\makebox[3em][c]{---}\makebox[2em][r]{101}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{19.}\ \textsc{Gauss} to \textsc{Encke}, 1836 January\dotfill\makebox[3em][c]{---}\makebox[2em][r]{102}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{20.}\ \textsc{Gauss} to \textsc{Schumacher}, 1836 January 17\dotfill\makebox[3em][c]{---}\makebox[2em][r]{106}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{21.}\ \textsc{Gauss} to \textsc{Olbers}, 1836 March 1\dotfill\makebox[3em][c]{---}\makebox[2em][r]{106}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{22.}\ \textsc{Gauss} to \textsc{Olbers}, 1836 March 18\dotfill\makebox[3em][c]{---}\makebox[2em][r]{107}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{23.}\ \textsc{Gauss} to \textsc{Schumacher}, 1836 June 24\dotfill\makebox[3em][c]{---}\makebox[2em][r]{109}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{24.}\ \textsc{Gauss} to \textsc{Olbers}, 1836 July 23\dotfill\makebox[3em][c]{---}\makebox[2em][r]{110}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{25.}\ \textsc{Gauss} to \textsc{Gerling}, 1836 December 19\dotfill\makebox[3em][c]{---}\makebox[2em][r]{111}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{26.}\ \textsc{Gauss} to \textsc{Olbers}, 1837 September 2\dotfill\makebox[3em][c]{---}\makebox[2em][r]{111}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{27.}\ \textsc{Gauss} to \textsc{Olbers}, 1838 November 20\dotfill\makebox[3em][c]{---}\makebox[2em][r]{113}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{28.}\ \textsc{Gauss} to \textsc{Encke}, 1839 September 8\dotfill\makebox[3em][c]{---}\makebox[2em][r]{113}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{29.}\ \textsc{Gauss} to \textsc{Herger}, 1845 February 11\dotfill\makebox[3em][c]{---}\makebox[2em][r]{114}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{30.}\ \textsc{Gauss} to \textsc{Bessel}, 1831 December 31\dotfill\makebox[3em][c]{---}\makebox[2em][r]{116}\par
\noindent\textls[120]{Dioptrics.}\par
\noindent\hspace*{1.5em}\textit{Posthumous papers.}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{I.}\ New algorithm\dotfill\makebox[3em][c]{---}\makebox[2em][r]{117}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{II.}\ Analysis of telescopes\dotfill\makebox[3em][c]{---}\makebox[2em][r]{120}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{III.}\ Dioptrics\dotfill\makebox[3em][c]{---}\makebox[2em][r]{126}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{}\ Explanations of sections I. and III.\dotfill\makebox[3em][c]{---}\makebox[2em][r]{128}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{IV.}\ Problem from dioptrics\dotfill\makebox[3em][c]{---}\makebox[2em][r]{131}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{}\ Explanations\dotfill\makebox[3em][c]{---}\makebox[2em][r]{132}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{V.}\ Achromatic double objectives, without regard to thickness and separation\dotfill\makebox[3em][c]{---}\makebox[2em][r]{135}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{}\ Explanations\dotfill\makebox[3em][c]{---}\makebox[2em][r]{138}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{VI.}\ Reflection from the rear surface of a lens\dotfill\makebox[3em][c]{---}\makebox[2em][r]{142}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{}\ Explanations\dotfill\makebox[3em][c]{---}\makebox[2em][r]{144}\par
\noindent\hspace*{1.5em}\textit{Correspondence.}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{1.}\ \textsc{Schumacher} to \textsc{Gauss}, 1810 June 10\dotfill\makebox[3em][c]{---}\makebox[2em][r]{145}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{2.}\ \textsc{Gauss} to \textsc{Schumacher}, 1810 June 25\dotfill\makebox[3em][c]{---}\makebox[2em][r]{146}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{3.}\ \textsc{Schumacher} to \textsc{Gauss}, 1810 September\dotfill\makebox[3em][c]{---}\makebox[2em][r]{147}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{4.}\ \textsc{Gauss} to \textsc{Schumacher}, 1810 October 6\dotfill\makebox[3em][c]{---}\makebox[2em][r]{148}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{5.}\ \textsc{Schumacher} to \textsc{Gauss}, 1810 November 10\dotfill\makebox[3em][c]{---}\makebox[2em][r]{148}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{6.}\ \textsc{Gauss} to \textsc{Schumacher}, 1811 January 6\dotfill\makebox[3em][c]{---}\makebox[2em][r]{149}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{7.}\ \textsc{Olbers} to \textsc{Gauss}, 1813 July 10\dotfill\makebox[3em][c]{---}\makebox[2em][r]{149}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{8.}\ \textsc{Gauss} to \textsc{Olbers}, 1813 September 13\dotfill\makebox[3em][c]{---}\makebox[2em][r]{150}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{9.}\ \textsc{Gauss} to \textsc{Schumacher}, 1836 June 7\dotfill\makebox[3em][c]{---}\makebox[2em][r]{151}
\clearpage\SourceLeaf{518}\HistoricalHead{513}{R}{CONTENTS.}\HistoricalFoot{XI1.}{65}
\noindent\hspace*{2.5em}10. \textsc{Gauss} to \textsc{Encke}, 1836 June 3 \dotfill\ Page\ \makebox[1.6em][r]{151}\par
\noindent\hspace*{2.5em}11. \textsc{Gauss} to \textsc{Gerling}, 1840 January 19 \dotfill\quad ---\quad\makebox[1.6em][r]{152}\par
\noindent\hspace*{2.5em}12. \textsc{Gauss} to \textsc{Encke}, 1840 January 2 \dotfill\quad ---\quad\makebox[1.6em][r]{153}\par
\noindent\hspace*{2.5em}13. \textsc{Encke} to \textsc{Gauss}, 1840 January 12 \dotfill\quad ---\quad\makebox[1.6em][r]{154}\par
\noindent\hspace*{2.5em}14. \textsc{Gauss} to \textsc{Encke}, 1840 September 17 \dotfill\quad ---\quad\makebox[1.6em][r]{154}\par
\noindent\hspace*{2.5em}15. \textsc{Gauss} to \textsc{Schumacher}, 1840 October 9 \dotfill\quad ---\quad\makebox[1.6em][r]{158}\par
\noindent\hspace*{2.5em}16. \textsc{Schumacher} to \textsc{Gauss}, 1840 October 12 \dotfill\quad ---\quad\makebox[1.6em][r]{159}\par
\noindent\hspace*{2.5em}17. \textsc{Gauss} to \textsc{Gerling}, 1840 October 24 \dotfill\quad ---\quad\makebox[1.6em][r]{160}\par
\noindent\hspace*{2.5em}18. \textsc{Encke} to \textsc{Gauss}, 1840 October 30 \dotfill\quad ---\quad\makebox[1.6em][r]{160}\par
\noindent\hspace*{2.5em}19. \textsc{Gauss} to \textsc{Encke}, 1840 December 23 \dotfill\quad ---\quad\makebox[1.6em][r]{161}\par
\noindent\hspace*{2.5em}20. \textsc{Encke} to \textsc{Gauss}, 1840 December 31 \dotfill\quad ---\quad\makebox[1.6em][r]{163}\par
\noindent\hspace*{2.5em}21. \textsc{Gauss} to \textsc{Gerling}, 1841 May 12 \dotfill\quad ---\quad\makebox[1.6em][r]{163}\par
\noindent\hspace*{2.5em}22. \textsc{Gauss} to \textsc{Schumacher}, 1846 June 27 \dotfill\,:\,\dotfill\quad ---\quad\makebox[1.6em][r]{164}\par
\noindent\hspace*{2.5em}23. \textsc{Gauss} to \textsc{Olbers}, 1832 January 25 \dotfill\quad ---\quad\makebox[1.6em][r]{165}\par
\noindent\hspace*{2.5em}24. \textsc{Gauss} to \textsc{Olbers}, 1832 February 18 \dotfill\quad ---\quad\makebox[1.6em][r]{167}\par
\noindent\hspace*{4.2em}Appendix to 23: Prize question of the Royal Society of Sciences \dotfill\quad ---\quad\makebox[1.6em][r]{168}\par
\begin{center}\rule{6em}{0.4pt}\end{center}
\noindent\textls[120]{Miscellanea on physics.}\par
\noindent On acoustics.\par
\noindent\hspace*{1.5em}\textit{Correspondence.}\par
\noindent\hspace*{4.2em}\textsc{Gauss} to W. \textsc{Weber}, 1830 April 2 \dotfill\quad ---\quad\makebox[1.6em][r]{171}\par
\noindent Electricity and magnetism.\par
\noindent\hspace*{1.5em}\textit{Correspondence.}\par
\noindent\hspace*{3em}1. \textsc{Gauss} to W. \SourceUncertain{\textsc{Weber}}{\textsc{Webfr}}, 1835 July 16 \dotfill\quad ---\quad\makebox[1.6em][r]{173}\par
\noindent\hspace*{3em}2. \textsc{Gauss} to W. \textsc{Weber}, 1838 July 10 \dotfill\quad ---\quad\makebox[1.6em][r]{174}\par
\noindent\hspace*{3em}3. \textsc{Gauss} to W. \textsc{Weber}, 1844 January 27 \dotfill\quad ---\quad\makebox[1.6em][r]{174}\par
\noindent\hspace*{1.5em}\textit{Posthumous papers.}\par
\noindent\hspace*{3em}Reduction of the interactions between galvanic currents and magnetism\par
\noindent\hspace*{10em}to absolute measures \dotfill\quad ---\quad\makebox[1.6em][r]{178}\par
\noindent\hspace*{4.2em}Remark \dotfill\quad ---\quad\makebox[1.6em][r]{195}\par
\begin{center}\rule{6em}{0.4pt}\end{center}
\begin{center}CHRONOLOGY.\\ Addenda to Volume VI.\end{center}
\noindent\hspace*{1.5em}\textit{Publications.}\par
\noindent\hspace*{3em}I. An easy method for finding Easter Sunday \dotfill\quad ---\quad\makebox[1.6em][r]{199}\par
\noindent\hspace*{4em}Remark \dotfill\quad ---\quad\makebox[1.6em][r]{200}\par
\noindent\hspace*{2.6em}II. Correction to the essay: Berechnung des Osterfestes \dotfill\quad ---\quad\makebox[1.6em][r]{201}\par
\noindent\hspace*{4em}Remarks \dotfill\quad ---\quad\makebox[1.6em][r]{202}\par
\noindent\hspace*{2.2em}III. On the ecclesiastical calendar \dotfill\quad ---\quad\makebox[1.6em][r]{203}\par
\noindent\hspace*{4em}Remarks \dotfill\quad ---\quad\makebox[1.6em][r]{205}\par
\noindent\hspace*{1.5em}\textit{Posthumous papers.}\par
\noindent\hspace*{3em}I. To find the day of the week of January 1 of a year. Golden number. Epact. Paschal limit \hfill\quad ---\quad\makebox[1.6em][r]{206}\par
\noindent\hspace*{4em}Remarks \dotfill\quad ---\quad\makebox[1.6em][r]{207}\par
\noindent\hspace*{2.6em}II. Universal rules for computing the day of Easter of any given year according to\par
\noindent\hspace*{10em}the calendar, both the Gregorian and the Julian \dotfill\quad ---\quad\makebox[1.6em][r]{211}
\clearpage\SourceLeaf{519}\HistoricalHead{514}{L}{CONTENTS.}
\noindent\hspace*{4em}Remarks\dotfill\makebox[3em][r]{Page}\makebox[2.5em][r]{212}\par
\noindent\makebox[4em][r]{III.\ }Calculation of the new moon of Tišri for every Jewish year\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{215}\par
\noindent\hspace*{4em}Remarks\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{216}\par
\begin{center}\rule{6em}{0.4pt}\end{center}
\begin{center}THEORETICAL ASTRONOMY.\\
Supplements to Volumes VI and VII.\end{center}
\noindent\textls[120]{Elliptic orbit determination.}\par
\noindent\hspace*{1.5em}\textit{Posthumous papers.}\par
\noindent\makebox[4em][r]{I.\ }Determination of the orbits of the heavenly bodies\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{221}\par
\noindent\makebox[4em][r]{II.\ }Further on orbit determination\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{232}\par
\noindent\makebox[4em][r]{III.\ }On the orbit determination of Ceres\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{241}\par
\noindent\hspace*{4em}Remarks\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{249}\par
\noindent\hspace*{3em}\textsc{Gauss}'s method for computing a circular orbit\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{253}\par
\begin{center}\rule{6em}{0.4pt}\end{center}
\begin{center}PRACTICAL AND SPHERICAL ASTRONOMY.\\
Supplements to Volume VI.\end{center}
\noindent\textls[120]{Astronomical observations} from the Braunschweig period.\par
\noindent\hspace*{1.5em}\textit{Publications and correspondence.}\par
\noindent\makebox[4em][r]{I.\ }Determination of the longitude of Braunschweig, Helmstädt and Wolfenbüttel\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{261}\par
\noindent\makebox[4em][r]{II.\ }Observations of planets\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{266}\par
\noindent\hspace*{4em}Observations of Ceres (\textsc{Gauss} to \textsc{Olbers} 1804 September 7)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{266}\par
\noindent\hspace*{4em}Observations of Juno (\textsc{Gauss} to \textsc{Olbers} 1804 November 23)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{267}\par
\noindent\hspace*{4em}Observations of Ceres and of Juno (\textsc{Gauss} to \textsc{Olbers} 1804 December 7)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{267}\par
\noindent\hspace*{4em}Observations of Juno (\textsc{Gauss} to \textsc{Olbers}, 1805 February 12)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{268}\par
\noindent\hspace*{4em}Remarks\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{268}\par
\noindent\textls[120]{Various observations} in Göttingen.\par
\noindent\hspace*{1.5em}\textit{Posthumous papers, publications and correspondence.}\par
\noindent\hspace*{3em}Eclipse of the I. satellite of Jupiter 1808, December 18\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{269}\par
\noindent\hspace*{3em}Occultation of \(\lambda\) Geminorum 1809 September 4\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{269}\par
\noindent\hspace*{3em}Observations of Vesta 1809 October 3---4\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{270}\par
\noindent\hspace*{3em}Estimate of the brightness of Mira Ceti\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{271}\par
\noindent\hspace*{3em}Occultation of 130 Tauri 1810 August 23\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{271}\par
\noindent\hspace*{3em}Occultation of \(\alpha\) Tauri 1810 September 18\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{271}\par
\noindent\hspace*{3em}Observations of Ceres 1811 February 21\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{271}\par
\noindent\hspace*{3em}Occultation of \(\alpha\) Tauri 1811 March 1\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{272}\par
\noindent\hspace*{3em}Occultation of \SourceUncertain{\(o\)}{0} Leonis 1811 March 7\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{272}\par
\noindent\hspace*{3em}Observation of Vesta 1811 May 11\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{272}\par
\noindent\hspace*{3em}Brightness of Mira Ceti\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{273}\par
\noindent\hspace*{3em}Observation of an unknown moving object 1812 May\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{273}\par
\noindent\hspace*{3em}Observations of Juno 1812 June 3\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{273}\par
\noindent\hspace*{3em}Observations of Juno and of the comet 1811 April 22---26, May 5\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{274}\par
\noindent\hspace*{3em}Observations of the comet 1811 (\textsc{Gauss} to \textsc{Encke}, 1816 December 1 and 1817 March 3)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{275}\par
\noindent\hspace*{3em}Observations of Vesta (\textsc{Gauss} to \textsc{Gerling} 1818 May 29)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{276}\par
\noindent\hspace*{3em}Observations of Pallas (\textsc{Gauss} to \textsc{Encke} 1819 February 25)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{276}
\clearpage\SourceLeaf{520}\HistoricalHead{515}{R}{CONTENTS.}\HistoricalFoot{}{65\textsuperscript{*}}
\noindent\hspace*{1.2em}Observations of the comet 1825 IV (\textsc{Gauss} to \textsc{Olbers} 1825 October 9)\dotfill\makebox[3.2em][c]{Page}\makebox[2em][r]{277}\par
\noindent\hspace*{1.2em}Occultation of \(\gamma\) Librae (\textsc{Gauss} to \textsc{Schumacher}\SourceUncertain{,}{.} 1831 June 25)\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{277}\par
\noindent\hspace*{1.2em}Observations of the comet 1835 III Halley (\textsc{Gauss} to \textsc{Schumacher} 1835 September 27)\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{278}{27x: the last digit is cut off by the edge of the scan; the letter stands on page 278 of this volume}}\par
\noindent\hspace*{1.2em}Observations of the comet 1835 III Halley (\textsc{Gauss} to \textsc{Olbers}, 1835 November 11)\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{278}{27x: the last digit is cut off by the edge of the scan; the letter stands on page 278 of this volume}}\par
\noindent\hspace*{1.2em}Occultation of 57 \(\delta\) Arietis 1837 December 9\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{279}{27x: the last digit is cut off by the edge of the scan; the occultation stands on page 279 of this volume}}\par
\noindent\hspace*{1.2em}Observations of the comet 1843 III, 1843 December 13\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{279}{27x: the last digit is cut off by the edge of the scan; the observation stands on page 279 of this volume}}\par
\noindent\hspace*{1.2em}Observations of the comet 1843 III (\textsc{Gauss} to \textsc{Schumacher} 1844 January 10)\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{280}{28x: the last digit is cut off by the edge of the scan; the letter stands on page 280 of this volume}}\par
\noindent\hspace*{1.2em}Observations of Neptune (\textsc{Gauss} to \textsc{Schumacher} 1846 November 4 and December 1)\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{280}{2xx: the last digits are cut off by the edge of the scan; the letters stand on page 280 of this volume}}\par
\noindent\hspace*{1.2em}Remarks\dotfill,\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{281}{2xx: the last digits are cut off by the edge of the scan; the remarks stand on page 281 of this volume}}\par
\noindent\hangindent=10em\hspace*{1.2em}Observations with a 12\,inch \textsc{Reichenbach} circle for the determination of the \SourceUncertain{polar altitude}{Polhöhe} of the old Göttingen observatory\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{282}{2xx: the last digits are cut off by the edge of the scan; the section begins on page 282 of this volume}}\par
\noindent\textls[120]{On the circular micrometer.}\par
\noindent\hspace*{1.2em}\textit{Correspondence.}\par
\noindent\hspace*{1.2em}\textsc{Gauss} to \textsc{Olbers}, 1808 January 5 and February 11\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{285}{2x5}}\par
\noindent\hspace*{1.2em}\textsc{Gauss} to \textsc{Olbers}, 1821 February 13\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{287}{2xx}}\par
\noindent\hspace*{1.2em}Remarks\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{289}{28x: the last digit is cut off by the edge of the scan; the remarks stand on page 289 of this volume}}\par
\noindent\textls[120]{On the heliometer.}\par
\noindent\hspace*{1.2em}\textit{Correspondence.}\par
\noindent\hspace*{1.2em}\textsc{Gauss} to \textsc{Gerling}, 1814 June 17\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{290}{29x: the last digit is cut off by the edge of the scan; the letter stands on page 290 of this volume}}\par
\noindent\hspace*{1.2em}\textsc{Gauss} to \textsc{Olbers}, 1814 July 7 and 1815 April 3 May 29\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{291}{29x: the last digit is cut off by the edge of the scan; the letters begin on page 291 of this volume}}\par
\noindent\hspace*{1.2em}Remarks\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{293}{29x: the last digit is cut off by the edge of the scan; the remarks stand on page 293 of this volume}}\par
\noindent\textls[120]{Reports and proposals} on the acquisition of instruments for the Göttingen observatory.\par
\noindent\hspace*{1.2em}\textit{Official reports.}\par
\noindent\hangindent=10em\hspace*{1.2em}Memorandum concerning the acquisition of the instruments for the new observatory in Göttingen\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{294}\par
\noindent\hangindent=10em\hspace*{1.2em}Memorandum concerning the ordering of the astronomical instruments for the new observatory in Göttingen\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{303}\par
\noindent\hangindent=10em\hspace*{1.2em}Report on my journey to München and Benedictbeuren on account of the astronomical instruments\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{305}{805}}\par
\noindent\hspace*{1.2em}Remarks\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{312}\par
\noindent\textls[120]{Determinations of the solar diameter} at the transit telescope.\par
\noindent\hspace*{1.2em}\textit{Correspondence.}\par
\noindent\hspace*{1.2em}\textsc{Gauss} to \textsc{Bessel}, 1820 March 5\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{313}\par
\noindent\hspace*{1.2em}\textsc{Bessel} to \textsc{Gauss}, 1820 November 20 \SourceUncertain{and}{u.d} \textsc{Gauss} to \textsc{Bessel}, 1821 March 11\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{314}\par
\noindent\hspace*{1.2em}Remarks\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{314}\par
\noindent\textls[120]{\SourceUncertain{On}{Über} the Repsold meridian circle.}\par
\noindent\hspace*{1.2em}\textit{Correspondence.}\par
\noindent\hspace*{1.2em}\textsc{Gauss} to \textsc{Gerling}, 1818 August 25\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{315}\par
\noindent\hspace*{1.2em}Remarks\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{316}\par
\noindent\textls[120]{Observations at the \textsc{Reichenbach} meridian circle.}\par
\noindent\hspace*{1.2em}\textit{Correspondence.}\par
\noindent\hspace*{1.2em}\textsc{Gauss} to \textsc{Olbers}, 1819 May\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{317}\par
\noindent\hspace*{1.2em}\textsc{Bessel} to \textsc{Gauss}, 1820 March 20\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{318}\par
\noindent\hspace*{1.2em}\textsc{Olbers} to \textsc{Bessel}, 1820 April 20\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{319}\par
\noindent\hspace*{1.2em}\textsc{Bessel} to \textsc{Gauss}, 1820 April 30\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{319}\par
\noindent\hspace*{1.2em}\textsc{Bessel} to \textsc{Olbers}, 1820 May 11\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{320}
\clearpage\SourceLeaf{521}\HistoricalHead{516}{L}{CONTENTS.}
\begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}\setlength{\rightskip}{4.5em}\setlength{\parfillskip}{-4.5em}

\hspace*{3em}\textsc{Gauss} to \textsc{Bessel}, 1820 May 12 \dotfill\makebox[4.5em][r]{Page 320}

\hspace*{3em}\textsc{Bessel} to \textsc{Olbers}, 1820 June 5 \dotfill,\dotfill\makebox[4.5em][r]{--- \ 323}

\hspace*{3em}\textsc{Bessel} to \textsc{Gauss}, 1820 June 1 \dotfill\makebox[4.5em][r]{--- \ 323}

\hspace*{3em}\textsc{Gauss} to \textsc{Bessel}, 1820 June 28 \dotfill\makebox[4.5em][r]{--- \ 323}

\hspace*{3em}\textsc{Bessel} to \textsc{Gauss}, 1820 July 10 \dotfill\makebox[4.5em][r]{--- \ 326}

\hspace*{3em}\textsc{Bessel} to \textsc{Olbers}, 1820 August 3 \dotfill\makebox[4.5em][r]{--- \ 327}

\hspace*{3em}\textsc{Gauss} to \textsc{Bessel}, 1820 August 17 \dotfill\makebox[4.5em][r]{--- \ 327}

\hspace*{3em}\textsc{Gauss} to \textsc{Bessel}, 1820 December 7 \dotfill\makebox[4.5em][r]{--- \ 328}

\hspace*{3em}\textsc{Bessel} to \textsc{Olbers}, 1821 February 8 \dotfill\makebox[4.5em][r]{--- \ 332}

\hspace*{3em}\textsc{Gauss} to \textsc{Bessel}, 1821 March 11 \dotfill\makebox[4.5em][r]{--- \ 332}

\hspace*{3em}\textsc{Bessel} to \textsc{Olbers}, 1821 April 9 \dotfill\makebox[4.5em][r]{--- \ 332}

\hspace*{3em}\textsc{Bessel} to \textsc{Gauss}, 1821 April 19 \dotfill\makebox[4.5em][r]{--- \ 333}

\hspace*{3em}\textsc{Olbers} to \textsc{Gauss}, 1824 January 22 \dotfill,\dotfill\makebox[4.5em][r]{--- \ 333}

\hspace*{3em}\textsc{Gauss} to \textsc{Olbers}, 1824 February 1 \dotfill\makebox[4.5em][r]{--- \ 333}

\hspace*{3em}\textsc{Gauss} to \textsc{Olbers}, 1824 February 2 \dotfill\makebox[4.5em][r]{--- \ 334}

\hspace*{3em}\textsc{Gauss} to \textsc{Olbers}, 1824 February 28 \dotfill\makebox[4.5em][r]{--- \ 337}

\hspace*{3em}\textsc{Gauss} to \textsc{Bessel}, 1824 March 14 \dotfill\makebox[4.5em][r]{--- \ 338}

\hspace*{3em}\textsc{Bessel} to \textsc{Olbers}, 1824 March 25 \dotfill\makebox[4.5em][r]{--- \ 339}

\hspace*{3em}\textsc{Gauss} to \textsc{Olbers}, 1824 May 3 \dotfill\makebox[4.5em][r]{--- \ 340}

\hspace*{3em}\textsc{Bessel} to \textsc{Gauss}, 1824 June 14 \dotfill\makebox[4.5em][r]{--- \ 341}

\hspace*{3em}\textsc{Gauss} to \textsc{Bessel}, 1828 July 2 \dotfill\makebox[4.5em][r]{--- \ 341}

\hspace*{3em}\textsc{Gauss} to \textsc{Schumacher}, 1827 July \dotfill\makebox[4.5em][r]{--- \ 342}

\hspace*{3em}\textit{Posthumous papers.}\hfill\null

\hspace*{3em}I. Results of the observations with \textsc{Reichenbach}'s circle for the individual stars \dotfill\makebox[4.5em][r]{--- \ 343}

\hspace*{2.4em}II. On the constants of \textsc{Reichenbach}'s meridian circle \dotfill\makebox[4.5em][r]{--- \ 351}

\hspace*{4.6em}Remarks \dotfill\makebox[4.5em][r]{--- \ 354}

\textls[120]{Miscellanea} on spherical and practical astronomy.\hfill\null

\hspace*{3em}\textit{Publications, posthumous papers and correspondence.}\hfill\null

\hangindent=12em\hangafter=1\hspace*{5.5em}1. Table for computing, for a given polar altitude, from the hour angle and the declination, the azimuth, altitude and parallactic angle \dotfill\makebox[4.5em][r]{--- \ 358}

\hangindent=12em\hangafter=1\hspace*{5.5em}2. Method of finding the latitude from the mean of several zenith distances of a star taken away from the culmination \dotfill\makebox[4.5em][r]{--- \ 360}

\hspace*{7em}Remarks \dotfill\makebox[4.5em][r]{--- \ 362}

\hspace*{5.5em}3. On the reduction of circummeridian altitudes \dotfill\makebox[4.5em][r]{--- \ 363}

\hangindent=12em\hangafter=1\hspace*{5.5em}4. Shortest interval between the passages through two given almucantars, purely analytically \dotfill\makebox[4.5em][r]{--- \ 365}

\hspace*{5.5em}5. Computation of the twilight whose duration is equal to the equinoctial twilight \dotfill\makebox[4.5em][r]{--- \ 369}

\hspace*{7em}Remarks \dotfill\makebox[4.5em][r]{--- \ 370}

\hspace*{5.5em}6 On the computation of lunar eclipses \dotfill\makebox[4.5em][r]{--- \ 371}

\hspace*{7em}\textsc{Gauss} to \textsc{Gerling} without date \dotfill\makebox[4.5em][r]{--- \ 371}

\hspace*{5.5em}7. Determinations of longitude from occultations of stars \dotfill\makebox[4.5em][r]{--- \ 374}

\hspace*{7em}Remarks \dotfill\makebox[4.5em][r]{--- \ 377}

\hangindent=7em\hangafter=1\hspace*{5.5em}8. Tables for computing the aberration, precession, lunar and solar nutation, arranged for sidereal time \dotfill\makebox[4.5em][r]{--- \ 379}

\hspace*{7em}Remarks \dotfill\makebox[4.5em][r]{--- \ 381}

\endgroup
\clearpage\SourceLeaf{522}\HistoricalHead{517}{R}{CONTENTS.}
\noindent\hspace*{2em}\makebox[1.5em][r]{9.} On the precession of the equinoxes \dotfill\ \makebox[2.8em][c]{Page}\ \makebox[1.8em][r]{382}\par
\noindent\hspace*{3.8em}Remarks \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{385}\par
\noindent\hspace*{2em}\makebox[1.5em][r]{10.} On the orders of magnitude of the fixed stars \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{388}\par
\noindent\hspace*{3.8em}\textsc{Gauss} to \textsc{Olbers}, 1821 March 18 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{388}\par
\noindent\hspace*{2em}\makebox[1.5em][r]{11.} On the frequency of optical double stars \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{390}\par
\noindent\hspace*{3.8em}Remarks \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{390}\par
\noindent\hspace*{2em}\makebox[1.5em][r]{12.} On a micrometer for observing comets with the meridian circle \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{394}\par
\noindent\hspace*{3.8em}\textsc{Schumacher} to \textsc{Gauss}, 1844 October 8 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{394}\par
\noindent\hspace*{3.8em}\textsc{Gauss} to \textsc{Schumacher}, 1844 October 14 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{394}\par
\noindent\hspace*{3.8em}\textsc{Gauss} to \textsc{Schumacher}, 1845 June 18 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{395}\par
\noindent\hspace*{1em}\textit{Notice:}\par
\noindent\hspace*{3.8em}E. \textsc{Schmidt}, Theorie der astronomischen Strahlenbrechung \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{397}\par
\noindent\hspace*{3.8em}Remarks \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{400}\par
\begin{center}\rule{6em}{.4pt}\end{center}
\begin{center}MOTION OF THE SOLAR SYSTEM.\end{center}
\noindent A) \textls[120]{Publications and correspondence}.\par
\noindent\hangindent=12em\hspace*{1.5em}I. \textit{Principal prize question} of the Göttingen Society of Sciences, concerning the motion of the solar system \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{405}\par
\noindent\hspace*{1em}II. \textit{Correspondence.}\par
\noindent\hspace*{2.5em}\textsc{Olbers} to \textsc{Gauss}, 1821 November 25 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{406}\par
\noindent\hspace*{2.5em}\textsc{Olbers} to \textsc{Gauss}, 1821 December 11 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{408}\par
\noindent\hspace*{2.5em}\textsc{Gauss} to \textsc{Olbers}, 1821 December 18 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{408}\par
\noindent\hspace*{2.5em}\textsc{Olbers} to \textsc{Bessel}, 1821 December 24 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{411}\par
\noindent\hspace*{2.5em}\textsc{Olbers} to \textsc{Gauss}, 1821 December 29 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{413}\par
\noindent\hspace*{2.5em}\textsc{Gauss} to \textsc{Olbers}, 1822 January 15 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{416}\par
\noindent\hspace*{3.5em}»\hspace{2em}»\hspace{2.5em}»\hspace{1.5em}, 1822 January 22---23 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{419}\par
\noindent\hspace*{3.5em}»\hspace{2em}»\hspace{2.5em}»\hspace{1.5em}, 1822 January 29 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{423}\par
\noindent\hspace*{2.5em}\textsc{Olbers} to \textsc{Gauss}, 1822 February 2 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{425}\par
\noindent\hspace*{2.5em}\textsc{Gauss} to \textsc{Bessel}, 1822 November 15 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{426}\par
\noindent\hspace*{2.5em}\textsc{Bessel} to \textsc{Gauss}, Winter 1822/23 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{427}\par
\noindent\hspace*{2.5em}\textsc{Olbers} to \textsc{Gauss}, 1823 May 30 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{428}\par
\noindent\hspace*{3.5em}»\hspace{2em}»\hspace{2.5em}»\hspace{1.5em}, 1823 October 11 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{428}\par
\noindent\hspace*{2.5em}\textsc{Gauss} to \textsc{Olbers}, 1823 November 2 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{429}\par
\noindent\hspace*{2.5em}\textsc{Gauss} to \textsc{Bessel}, 1823 November 5 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{430}\par
\noindent\hspace*{2.5em}\textsc{Olbers} to \textsc{Gauss}, 1826 June 12 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{430}\par
\noindent\hspace*{2.5em}\textsc{Gauss} to \textsc{Olbers}, 1826 July 14 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{430}\par
\noindent\hspace*{1em}III. \textit{Publications, correspondence and posthumous papers;}\par
\noindent\hspace*{2.5em}\textsc{Gauss} to \textsc{Argelander}, 1838 February 16 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{433}\par
\noindent\hspace*{2.5em}Three manuscript notes \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{438}\par
\noindent\hspace*{2.5em}\textsc{Gauss} to \textsc{Olbers}, 1838 March 4 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{440}\par
\noindent\hspace*{2.5em}\textsc{Olbers} to \textsc{Gauss}, 1838 March 10 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{441}\par
\noindent\hspace*{2.5em}\textsc{Gauss} to \textsc{Olbers}, 1838 April 5 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{441}\par
\noindent\hspace*{3.5em}»\hspace{2em}»\hspace{2.5em}»\hspace{1.5em}, 1838 April 11 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{444}\par
\noindent\hspace*{2.5em}\textsc{Olbers} to \textsc{Gauss}, 1838 April 17 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{445}\par
\noindent\hspace*{2.5em}On a lost letter from \textsc{Gauss} to A. v. \textsc{Humboldt} \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{445}
\clearpage\SourceLeaf{523}\HistoricalHead{518}{L}{\SourceUncertain{CONTENTS.}{CONTENTS:}}
\begingroup\setlength{\parindent}{0pt}

\hspace*{6em}\textsc{Gauss} to \textsc{Schumacher}, 1847 October 27\dotfill\makebox[2.8em][c]{Page}\makebox[2.2em][r]{446}

\hspace*{6em}From \textsc{Humboldt}'s Kosmos 1850\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{448}

B) \textls[120]{Drawings and tables.}

\hspace*{2.5em}\textit{Posthumous papers.}

\hspace*{5em}I. Drawing for the determination of the apex by graphical counting from 71 stars\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{451}

\hspace*{4.5em}II. Short ranked list of the 71 »\textsc{Bessel}ian« stars with large proper motion\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{453}

\hspace*{4em}III. Tabular survey for the computation of the apex from 390 stars by the \textsc{Gauss}-\textsc{Bravais}-\textsc{Airy} method\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{455}

C) \textls[120]{Remarks of the editor}\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{481}

\hspace*{4em}Remarks on \textsc{Gauss}'s letter to \textsc{Olbers} of 18 December 1821\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{482}

\hspace*{4em}Remarks on \textsc{Olbers}' letter to \textsc{Bessel} of 24 December 1821 and on \textsc{Olbers}' letter to \textsc{Gauss} of 29 December 1821\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{484}

\hspace*{4em}Remarks on \textsc{Gauss}'s letter to \textsc{Olbers} of 15 January 1822\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{486}

\hspace*{7em}»\hspace*{3em}»\hspace*{2.5em}»\hspace*{2.5em}»\hspace*{2em}»\hspace*{2em}»\hspace*{2.5em}of 22—23 January 1822\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{490}

\hspace*{7em}»\hspace*{3em}»\hspace*{2.5em}»\hspace*{2.5em}»\hspace*{2em}»\hspace*{2em}»\hspace*{2.5em}of 29 January 1822\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{493}

\hspace*{7em}»\hspace*{3em}»\hspace*{2.5em}»\hspace*{2.5em}correspondence with \textsc{Bessel} of the winter 1822/23\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{500}

\hspace*{7em}»\hspace*{3em}»\hspace*{1em}\textsc{Olbers}' correspondence with \textsc{Gauss} in the years 1823 and 1826\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{500}

\hspace*{7em}»\hspace*{3em}»\hspace*{1em}\textsc{Gauss}'s letter to \textsc{Bessel} of 5 November 1823\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{500}

\hspace*{7em}»\hspace*{3em}»\hspace*{2.5em}»\hspace*{2.5em}»\hspace*{2em}»\hspace*{1em}\textsc{Argelander} of 16 February 1838\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{501}

\hspace*{7em}»\hspace*{2.5em}on the note by \textsc{Gauss} printed on page 438—439\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{502}

\hspace*{4em}List of the pre- and post-Gaussian literature on the motion of the solar system\hfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{506}

\begin{center}\rule{6em}{0.4pt}\end{center}

Corrections and additions to Volume XI~1\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{507}

Remarks on Volume XI~1\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{509}

\vspace{6\baselineskip}
\begin{center}\rule{12em}{0.4pt}\end{center}
\vfill
\begin{center}Göttingen, printed by the Dieterich University Printing Office (W. Fr. \textls[120]{Kaestner}).\end{center}
\endgroup
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{524}\NoSourceHead
\begin{center}
{\LARGE\bfseries C. F. GAUSS WORKS}\\[6pt]
{\bfseries PUBLISHED BY THE SOCIETY OF SCIENCES\\AT GÖTTINGEN.}\\[6pt]
{\small\bfseries ON COMMISSION WITH JULIUS SPRINGER IN BERLIN.}\\[8pt]
\rule{6em}{0.4pt}\\[8pt]
{\large\bfseries A. EDITION ON PRINTING PAPER.}
\end{center}
\noindent\begin{tabular}{@{}l@{\hspace{1.2em}}r@{\enspace}p{0.74\textwidth}@{}}
Volume & I. & DISQUISITIONES ARITHMETICAE. Second printing. 1870.\\[3pt]
& II. & \SourceUncertain{HIGHER}{HIGHER} ARITHMETIC. Second printing. 1876.\newline SUPPLEMENT to the first printing of the second volume. \SourceUncertain{1876}{187? (last digit blotted)}.\\[3pt]
& III. & ANALYSIS. Second printing. 1876.\\[3pt]
& IV. & CALCULUS OF PROBABILITY AND GEOMETRY. Second printing. 1880.\\[3pt]
& V. & MATHEMATICAL PHYSICS. Second printing. 1877.\\[3pt]
& VI. & ASTRONOMICAL TREATISES AND ESSAYS. 1874.\\[3pt]
& VII. & THEORIA MOTUS AND THEORETICAL-ASTRONOMICAL POSTHUMOUS PAPERS. (Parabolic motion, perturbations of Ceres and of Pallas, theory of the \SourceUncertain{Moon}{Moon}.) \SourceUncertain{1906}{19?? (last two digits blotted)}.\\[3pt]
& VIII. & ARITHMETIC, ANALYSIS, CALCULUS OF PROBABILITY, GEOMETRY. (Supplements to Volumes I---IV.) 1900.\\[3pt]
& IX. & \SourceUncertain{GEODESY}{GEODESY}. (Continuation of Volume IV.) 1903.\\[3pt]
& X. & Part 1. POSTHUMOUS PAPERS AND CORRESPONDENCE ON PURE MATHEMATICS. (Supplements to Bd. I---IV and VIII.) DIARY. 1917.\\[3pt]
& X. & Part 2. TREATISES ON GAUSS'S SCIENTIFIC ACTIVITY IN THE FIELDS OF PURE MATHEMATICS. 1st and 5th treatise. 1922.\\[3pt]
& X. & Part 2, 4th treatise. 1923.\\[3pt]
& XI. & Part 1. POSTHUMOUS PAPERS AND CORRESPONDENCE ON PHYSICS, ASTRONOMY AND CHRONOLOGY (Supplements to Bd. V---VII). 1927.\\[3pt]
& XI. & Part 2. TREATISES ON GAUSS'S SCIENTIFIC \SourceUncertain{ACTIVITY}{ACTIVITY} IN THE FIELDS OF APPLIED MATHEMATICS (Geodesy, Physics, Astronomy). 1st treatise. 1924. 2nd treatise ff. in preparation.\par\noindent\hspace*{1.5em}\parbox[t]{\dimexpr\linewidth-1.5em\relax}{Volumes X 2 and XI 2 consist of individual treatises (essays), which are paginated separately and are also issued separately in the order of their completion. With the last treatise of each volume the title page and table of contents are supplied.}\\[3pt]
& XII. & VARIA. ATLAS OF TERRESTRIAL MAGNETISM. BIOGRAPHICAL MATTERS. INDEX.\newline In press.\\
\end{tabular}
\begin{center}
{\large\bfseries B. EDITION ON WRITING PAPER.}\\[3pt]
Volumes I---VI (to be sold only as a complete set).
\end{center}
\vspace{6pt}
\noindent\rule{\textwidth}{0.8pt}\\[-8pt]
\noindent\rule{\textwidth}{0.4pt}
\begin{center}
GÖTTINGEN, {\small\textsc{Printed in the Dieterich University Printing Office (W. Fr. Kaestner).}}
\end{center}
\clearpage\endgroup

\clearpage\NoSourceHead\begingroup\sloppy
\pdfbookmark[0]{About this translation}{en-translation-notice}\hypertarget{en-translation-notice}{}\zlabel{en-translation-notice}
\begin{center}\large About this translation\end{center}
\noindent This is an English translation of Carl Friedrich Gauss, \textit{Werke}, Volume XI, Part 1 (Göttingen, 1927). It translates our original-language edition of 9 December 2026 (\nolinkurl{original-language/volume-XI1/edition-20261209} in the repository gauss-collected-works) line for line: every line of every part file of that edition has its line here, and every formula, table, figure and page mark of the source stands as it stands there. The notice of that edition, printed after this one in its own language, names the source scans and the human editors of the historical volume, and says how the transcription was made.
\par\medskip\noindent \textbf{AI-translated, draft translation.} No person translated this text: it was AI-translated, and its typesetting is the AI-produced typesetting of the original-language edition. It is a draft translation, because the transcription it follows has not yet been read a second time against the scans. The translation was checked by script: each translated line has the LaTeX commands, dollar signs, braces, footnote marks and numbers of its source line (a word, a number or a formula may move to the neighbouring line of the same sentence), no line is empty that has words in the source, and no text is replaced by a bracketed note.
\par\medskip\noindent \textbf{Translation.} OpenAI GPT-6.2 Sol at reasoning effort max translated 118 of the 205 part files over the OpenAI Batch API on 8 December 2026, and GPT-6.1 Sol at reasoning effort max 16 of them (1 further part files have passages by both models). Anthropic Claude Opus 5.5 translated the other 70 part files over the Anthropic Message Batches API on 15 December 2026 (69 at effort high and 1 at effort xhigh; a part translated at effort xhigh is one whose first answer, at effort high, failed a check and was translated again). In 7 lines of the translations of 8 December, a line-end command, a row of dots or a paragraph opening that the translation had lost was restored from the source line on 15 December (\nolinkurl{DRAFT_REPAIRS.tsv}). \nolinkurl{TRANSLATED_BY.tsv} beside this file names the model and its setting for every part file.
\par\medskip\noindent \textbf{Rights.} Gauss's texts and those of the historical editors and authors who died in 1955 or earlier and were first published in 1930 or earlier are in the public domain in the European Union and the United States. Our translation and typesetting were produced by AI; where any right of ours exists in them, it is dedicated to the public domain under CC0 1.0.
\par\medskip\noindent \textbf{Texts whose rights are not ours.} This notice concerns Clemens Schaefer's remarks and explanations, with the contributions of Hans Boegehold to the explanations of the Dioptrik (\nolinkurl{OTHER_RIGHTS.tsv} beside this file lists each passage and part file). The rights in the original work belong to its author or the author's representatives or heirs. Our transcription, translation, corrections and typesetting were produced by AI. They have no human author and, in our understanding, are not protected by copyright; where any right of ours exists nonetheless, it is dedicated to the public domain under CC0 1.0. All of this work reproduces or translates the original work, so nothing here licenses or authorizes any reproduction, translation or other use of that work. This edition is published for educational, non-profit purposes, and we claim no rights we do not hold. If you hold rights in this work and object to its publication here, please open a GitHub issue and we will take it down. A build that sets \texttt{\textbackslash OmitOtherRightstrue} before \texttt{\textbackslash begin\{document\}} leaves these texts out. In this deposit they are left out, and so are Schaefer's bracketed footnotes in the physics part, with their marks.
\par\endgroup

\clearpage\NoSourceHead
\begin{center}\large Zur digitalen Ausgabe\end{center}
Diese Ausgabe enthält den Umschlag, das Vorblatt und den Titel der Abteilung Physik sowie die beiden vollständigen amtlichen Berichte über die Hannoverschen Normalfusse und Normalpfunde sowie den ersten gedruckten Briefauszug zur Mechanik, Gauss an Gerling vom 27. Januar 1834, und den vollständigen abgedruckten Brief an Möbius vom 29. September 1837 und den vollständigen abgedruckten Briefauszug an Olbers vom 31. Januar 1829 sowie die acht abgedruckten Briefe der Abteilung „Maass und Messen“ an Olbers, Bessel und Schumacher sowie die neun abgedruckten Briefe zwischen Gerling und Gauss sowie an Alexander von Humboldt der Abteilung „Nachweis der Erdrotation“ sowie die sieben Briefauszüge der Abteilung „Vermischtes“, Gauss an Bessel und Olbers sowie die Briefe zwischen Encke und Gauss und zwischen Gauss und Schumacher, sowie den vollständigen amtlichen Bericht über ein Lokal für magnetische Beobachtungen vom 29. Januar 1833 und die ersten zwölf Stücke des Nachlasses zur Berechnung magnetischer Kräfte sowie die dreissig gedruckten Briefe und Briefauszüge der magnetischen Korrespondenz an Gerling, Olbers, Schumacher, Encke, Herger und Bessel aus den Jahren 1831 bis 1845 sowie das erste Stück des Dioptrik-Nachlasses „Neuer Algorithmus“ mit seinen beiden Strahlengangfiguren und die vollständige „Analyse von Fernrohren“ mit den Analysen des Baumannschen Kometensuchers, des Fraunhoferschen Zugfernrohres und des kleinen Ramsdenschen Fernrohrs sowie das vollständige dritte Stück „Dioptrik“ mit seinen drei Hypothesen sowie das vollständige vierte Stück „Aufgabe [aus der Dioptrik]“ mit zwei Strahlengangfiguren sowie das vollständige fünfte Stück „Achromatische Doppelobjective, ohne Rücksicht auf Dicke und Abstand“ sowie das sechste Stück «Reflexion von der hintern Fläche einer Linse» und die vierundzwanzig gedruckten Briefe der Dioptrik-Korrespondenz zwischen Schumacher, Olbers und Gauss sowie zwischen Gauss und Encke und von Gauss an Gerling aus den Jahren 1810 bis 1846 mit dem Anhang zur photometrischen Preisaufgabe der Königlichen Gesellschaft der Wissenschaften sowie den vollständigen Brief zur Akustik an W. Weber vom 2. April 1830 und die drei Briefe der Abteilung „Elektrizität und Magnetismus“ an W. Weber aus den Jahren 1835 bis 1844 mit dem telegraphischen Schlüssel und den drei elektrostatischen Figuren sowie die elf Artikel beider Abschnitte der „Zurückführung der Wechselwirkungen zwischen galvanischen Strömen und Magnetismus auf absolute Maasse“ mit Figur 4 sowie den Titel der Abteilung Chronologie und die vollständige erste Veröffentlichung „Eine leichte Methode, den Ostersonntag zu finden“ mit Loewys historischer Bemerkung und die vollständige zweite Veröffentlichung „Berichtigung zu dem Aufsatze: Berechnung des Osterfestes“ mit Loewys historischen Bemerkungen sowie die vollständige dritte Veröffentlichung „De Calendario ecclesiastico“ mit den gedruckten Auszügen aus P. Tittels Werk und Loewys historischen Bemerkungen sowie das vollständige erste Stück des chronologischen Nachlasses über Wochentag, güldene Zahl, Epakte und Ostergrenze mit Loewys historischen Bemerkungen sowie das vollständige zweite chronologische Nachlassstück „Praecepta universalia ad computandum diem Paschatis“ mit Loewys historischen Bemerkungen sowie das vollständige dritte chronologische Nachlassstück „Berechnung des Neumonds Tisri für jedes jüdische Jahr“ mit Loewys historischen Bemerkungen sowie den Titel der theoretischen Astronomie und das vollständige Zeichenverzeichnis [1.] und die vollständigen Formeln zur ersten Annäherung [2.] sowie die Vorschriften zur Berechnung der Elemente [3.] und die Bestimmung der Bahn und der Zeit [4.] sowie die geocentrischen Formeln und drei Verbesserungsmethoden [5.] bis [8.] und die weiteren Formeln mit den Differentialformeln [9.] des vollständigen ersten Nachlassstücks zur elliptischen Bahnbestimmung sowie die Vorschriften [1.] des zweiten Nachlassstücks „Weiteres zur Bahnbestimmung“ mit den drei Beobachtungsbeispielen und den historischen Fussnoten sowie die vollständigen Abschnitte [2.]–[7.] mit den Vorschriften zur Bestimmung des Kegelschnitts, der Anomalien und Zeiten, den Beobachtungen und den abschliessenden Bahnelementen sowie das vollständige abgedruckte dritte Nachlassstück „Zur Bahnbestimmung der Ceres“ mit den vier Hypothesen und Brendels historischen Bemerkungen sowie die vollständige Darstellung „Die Gauss’sche Methode zur Berechnung einer Kreisbahn“ nach W. Klinkerfues mit der geometrischen Figur und den Gleichungen (1)–(23) sowie den Titel der praktischen und sphärischen Astronomie und den vollständigen ersten Abschnitt der Braunschweiger Beobachtungen „Längenbestimmung von Braunschweig, Helmstädt und Wolfenbüttel“ aus v. Zachs Bericht mit den Beobachtungstabellen und den historischen Anmerkungen sowie den vollständigen zweiten Abschnitt „Beobachtungen von Planeten“ mit fünf Briefauszügen an Olbers und Brendels Bemerkungen zu beiden Abschnitten sowie „Verschiedene Beobachtungen in Göttingen“, Tagebuch [1]–[12] und die Auszüge [13]–[26] aus den Jahren 1808 bis 1846 mit Brendels historischen Bemerkungen sowie die vollständigen „Beobachtungen mit einem 12-zölligen Reichenbachschen Kreise zur Bestimmung der Polhöhe der [alten] Göttinger Sternwarte“ vom 18. Mai 1813 sowie die vollständige Abteilung „Über das Kreismikrometer“, drei Briefe von Gauss an Olbers vom 5. Januar und 11. Februar 1808 sowie vom 13. Februar 1821, mit der vollständigen logarithmischen Tafel und Brendels historischen Bemerkungen sowie die vollständige Abteilung „Über das Heliometer“, vier Briefe an Gerling und Olbers aus 1814 und 1815 mit beiden Figuren, der Messtafel und Brendels historischer Bemerkung sowie den vollständigen ersten Bericht über die Anschaffung von Instrumenten für die Göttinger Sternwarte vom 9. Februar 1815 und das vollständige unterthänigste P. M. über die Bestellung der astronomischen Instrumente vom 24. März 1816 und den vollständigen Reisebericht über München und Benedictbeurn vom 5. Junius 1816 mit Brendels historischen Bemerkungen sowie die vollständige Abteilung über die Bestimmungen des Sonnendurchmessers am Mittagsfernrohr mit drei Briefen zwischen Gauss und Bessel aus den Jahren 1820 und 1821, der Beobachtungstabelle und Brendels historischen Bemerkungen sowie die vollständige Abteilung „Über den Repsoldschen Meridiankreis“, den Brief an Gerling vom 25. August 1818 mit der siebenzeiligen Tabelle, der historischen Fussnote und Brendels Bemerkungen sowie die ersten einundzwanzig Briefauszüge der Abteilung „Beobachtungen am Reichenbachschen Meridiankreise“, aus Mai 1819 bis Februar 1824, mit ihren historischen Tabellen und neunzehn Fussnoten, aus \textit{Carl Friedrich Gauss, Werke}, Band XI, erste Abteilung, herausgegeben von der Gesellschaft der Wissenschaften zu Göttingen, 1927. Erfasst sind die Digitalisatblätter \SourceScope. Beide Berichte vom 27. Januar 1841 enthalten die historische Beglaubigung der Abschriften durch Bening vom 13. April 1841. Das allgemeine Titelblatt mit dem Bildnis und die übrigen Texte des Bandes sind nicht enthalten.

Text, Formeln und die Abbildungen wurden von einer KI in bearbeitbares LaTeX transkribiert und gesetzt. Grundlage ist das \href{https://gdz.sub.uni-goettingen.de/id/PPN236020595}{Göttinger Digitalisat PPN236020595}; hinzugezogen wurde das \href{https://lbezone.hkust.edu.hk/obj/4/o/b761099/v11,1/pg00011.jpg}{Digitalisat der HKUST Library}. Die historische Autorschaft, die Beglaubigungen und die Bemerkungen von Loewy und Brendel bleiben erhalten. Die Bemerkungen und Erläuterungen von C. Schaefer, mit den Beiträgen von H. Boegehold, sind in dieser Fassung ausgelassen; an ihrer Stelle steht jeweils ein Hinweis. Seine Fussnoten in eckigen Klammern in der Abteilung Physik sind mit ihren Zeichen ausgelassen. Die moderne Schrift und der neue Seitenumbruch bilden keine historische Typenidentität ab. Die Druckseitenzahlen stehen im Kopf, die fortlaufende Seitenzählung dieser Ausgabe unten in der Mitte.

Historische Schreibweise, Zahlen und Angaben sind beibehalten. Eine mathematische oder sachliche Berichtigung des historischen Textes ist nicht Gegenstand dieser Ausgabe.

Die klammerförmige Kontur nach „nemlich“ auf Druckseite 12 wird nach der Hauptvorlage als ] wiedergegeben; ihre ursprüngliche Bedeutung ist ungesichert. Im HKUST-Digitalisat fehlt sie. Nach „beigelegt“ auf Druckseite 14 bleibt die fehlende Schlusspunktion der Hauptvorlage erhalten; die Vergleichsvorlage zeigt dort einen Punkt.

Die Abbildungen sind als bearbeitbare Vektorzeichnungen wiedergegeben. Linien, Schraffuren und moderne Schrift stellen den Inhalt dar, ohne historische Typenidentität zu beanspruchen. In der zweiten Formel auf Druckseite 22 berührt der Strich nach dem mittleren R die folgende Klammer in der Hauptvorlage; die Vergleichsvorlage zeigt dort ein getrenntes Primezeichen.

In der Schlussreihe der Auslassungspunkte nach dem Brief an Bessel vom 1. April 1827 bleibt die Lücke nach dem fünften Punkt der Hauptvorlage erhalten; die Vergleichsvorlage zeigt an dieser Stelle einen schwachen weiteren Punkt. Das historische Pfundzeichen wird mit dem entsprechenden Schriftzeichen {℔} wiedergegeben.

Vor der öffnenden Klammer des Literaturhinweises zu Brief B[6] ist in beiden Vorlagen eine schwache, unterbrochene senkrechte Kontur sichtbar. Sie wird nicht als zusätzliches sprachliches Zeichen gedeutet.

Nach „zu“ vor „weitläuftig“ in Brief B[7] zeigt die Hauptvorlage einen kleinen tiefstehenden Punkt, der hier erhalten ist. In der Vergleichsvorlage fehlt er; ob er als Satzzeichen beabsichtigt war oder aus Druck beziehungsweise Abbildung stammt, bleibt ungesichert.

Der tiefstehende Punkt nach „andern“ vor „Rath“ auf Druckseite 42 wird nach der Hauptvorlage wiedergegeben; in der Vergleichsvorlage fehlt er. Seine sprachliche beziehungsweise drucktechnische Bedeutung ist ungesichert. Die kleine Kontur zwischen „specifisch“ und „ganz“ im vorhergehenden Satz wird nicht als zusätzliches sprachliches Zeichen angesetzt. Die unterschiedlichen Namensformen „Foucault“ und „Foucauld“ bleiben erhalten.

Die Auslassungsreihe am Ende des Briefes C[7] enthält in beiden Vorlagen eine Lücke nach dem siebenten Punkt; sie bleibt erhalten. Die kleine erhöhte Spur nach „seyn“ sowie die tiefstehende Spur am Anfang von „gelesen“ auf Druckseite 44 werden nicht als eigenständige sprachliche Zeichen gedeutet.

Die einleitende Auslassungsreihe in Brief C[9] enthält zwanzig Punkte mit einer Lücke nach dem zwölften Punkt; beide Vorlagen zeigen diese Lücke.

Die kleine tiefstehende Spur zwischen den letzten Punkten der Auslassungsreihe am Ende des Briefes D[2] ist nur in der Hauptvorlage sichtbar; sie wird nicht als weiterer Auslassungspunkt oder sprachliches Zeichen angesetzt.

In der dritten Gruppe der Versuchstabelle in Brief D[3] bleibt die fehlende Ladungsangabe offen. Auf dem folgenden Digitalisatblatt 57 ist keine lesbare gedruckte Seitenzahl vorhanden; eine erschlossene Zahl wird nicht hinzugefügt.

Die in beiden Vorlagen gedruckte Wendung „bie dloss“ in Brief D[4] bleibt unverändert. Die Trajectorie und das Beobachtungsinstrument sind mit bearbeitbaren Linien dargestellt; die Zeichnung enthält keine ergänzten Beschriftungen und keine berechnete Flugbahn.

Die Schmetterlingsschuppe in Brief D[7] ist durch bearbeitbare Umrisse der sichtbaren Struktur dargestellt. Daraus werden weder verdeckte Musterteile noch biologische Masse erschlossen.

Die Schlussreihe im amtlichen Bericht über ein Lokal für magnetische Beobachtungen enthält nach der Hauptvorlage neunzehn Auslassungspunkte mit einer Lücke nach dem vierten Punkt. In der Vergleichsvorlage ist dort ein schwacher weiterer Punkt sichtbar. Die erhöhten kleinen Spuren auf Druckseite 57 nach „vervollkommnen“ und bei „von dem“ werden nicht als zusätzliche sprachliche Zeichen gedeutet.

Der kleine Exponent nach AC im Nenner der Kraftformel des Nachlassstücks [1] ist als 3 gelesen. Die Hauptvorlage zeigt eine stark gefüllte Kontur, die Vergleichsvorlage eine geschlossene, 8-ähnliche Form; die genaue ursprüngliche Druckgestalt bleibt unsicher. Die Diagramme erhalten ihre Beschriftungen, Linienarten und Pfeilrichtungen in moderner bearbeitbarer Geometrie. Die kleine erhöhte Spur nach „gezählt“ in Stück [2] wird nicht als zusätzliches Satzzeichen angesetzt.

In Stück [6] bleibt der kleine tiefstehende Punkt nach u vor dem Gleichheitszeichen in der Zahlenangabe nach der Hauptvorlage erhalten; in der Vergleichsvorlage fehlt er. Ihm wird keine Multiplikationsbedeutung zugewiesen; seine drucktechnische beziehungsweise sprachliche Absicht bleibt ungesichert.

Der Exponent im Zähler der dritten Elongationsformel in Stück [8] ist als 3 gelesen. Beide Vorlagen zeigen dort eine geschlossene, 8-ähnliche Kontur; die erste und fünfte Formel zeigen deutlichere 3-Formen. Der Vergleich begründet keine sichere Aussage zur ursprünglichen Druckgestalt der dritten Formel. Die historischen Bemerkungen über fortgelassene Faktoren beziehungsweise höhere Glieder ändern den wiedergegebenen Text nicht.

Die erste Zeitformel in Stück [9] besitzt keinen abschließenden Faktor T; die folgende Formel besitzt ihn. Beide Gestalten bleiben erhalten. Die drei Gleise des Rotationscommutators in Stück [10] enthalten elf doppelte Unterbrechungszeichen und vier beschriftete Drahtenden. Das untere d besitzt in beiden Vorlagen eine schmale, hakenförmige Kontur. Die Rundungen der handgezeichneten Beschriftung M(1) werden nicht als zusätzliche Unterstreichung oder eigenes Zeichen gedeutet.

Die nebeneinanderstehenden Formelgruppen in Stück [11] sind in der Reihenfolge der linken und dann der rechten Spalte angeordnet. Wiederholte Produkte, die unterschiedliche Reihenfolge rR und Rr sowie alle Klammern um die Relationszahlen bleiben erhalten. Die tief- und hochstehenden einfachen und doppelten Sterne in Stück [12] gehören zum historischen Text; die zugehörige Fussnote erläutert die unterschiedlichen Schreibmaterialien.

Die beiden ersten magnetischen Briefauszüge erhalten ihre vier Reihen von Auslassungspunkten mit zwanzig, neun, einundzwanzig und fünfzehn Punkten. Der einzelne tieferstehende Fleck unter der ersten Schlussreihe wird nicht als weiterer Auslassungspunkt angesetzt. Die beiden Wurzelzeichen besitzen in beiden Vorlagen einen Balken über dem jeweiligen Buchstaben. Auf Digitalisatblatt 77 steht keine gedruckte Seitenzahl; eine erschlossene Zahl wird nicht ergänzt.

Im dritten magnetischen Brief sind die beiden Wurzelzeichen ohne Balken wiedergegeben. Die Namensform Rieser bleibt erhalten. Einzelne abgesetzte Spuren über den Auslassungslinien, unter der Unterschrift und bei „wo“ auf Druckseite 76 werden nicht als zusätzliche sprachliche Zeichen gedeutet.

Bei der Nadel A in Brief [7] steht in der Hauptvorlage 1.7780 mit einem tiefstehenden Punkt, in der Vergleichsvorlage 1,7780 mit einem Komma. Die Hauptlesart bleibt erhalten; daraus wird keine sichere Aussage über die ursprüngliche Druckabsicht abgeleitet. Das Zeichen nach der Preisangabe 81 ist als bearbeitbare Kontur wiedergegeben, ohne eine nicht belegte Auflösung seiner Bestandteile. Die beiden erhöhten Nullen, die fünf ausdrücklichen Punktreihen der Tabellen und die ursprünglichen Einheiten bleiben erhalten. Die kleine Spur am Monatsnamen August, der unterbrochene Klammerzug nach Masse und die tiefstehende Spur auf Druckseite 83 werden nicht als zusätzliche sprachliche Zeichen angesetzt.

In Brief [13] ist die Skalenunterseite im Hauptzeugen ein zusammengeflossener Streifen. Der Vergleichszeuge zeigt einzelne Striche ohne sicher bestimmbare Anzahl; die editierbare Kontur enthält keine erfundene Teilungszahl. Der letzte Auslassungspunkt in Brief [14] steht erhöht, ohne mathematische Bedeutung. Die editierbaren Schraffuren in Brief [15] beanspruchen keine Identität mit einzelnen historischen Druckspuren. Der abgelöste Strich nach „Allein“ in Brief [16] erscheint nur im Hauptzeugen und ist nicht sicher als sprachliches Zeichen bestimmt.

Das Währungszeichen nach 150 auf Druckseite 100 ist als bearbeitbarer Vektorumriss nach der Hauptvorlage wiedergegeben. Eine bestimmte Währungsbezeichnung wird ihm hier nicht zugewiesen; der Umriss beansprucht keine historische Typenidentität.

Die unbeschriftete Kurve in Brief [22] wird als bearbeitbarer Linienzug wiedergegeben. Der einzelne abgelöste Fleck innerhalb ihrer Spitze in der Hauptvorlage wird nicht als eigener Diagrammpunkt gedeutet. Die drei Währungszeichen in den Briefen [23] und [26] sind als bearbeitbare Umrisse ihrer jeweiligen Druckgestalt wiedergegeben; eine Währungsbezeichnung wird nicht ergänzt.

Auf Druckseite 115 enthält nur die Vergleichsvorlage die Druckersignatur 15\textsuperscript{*}; sie wird nicht in den Text der Hauptvorlage übernommen. Die Namensform Ermann im Brief [29] bleibt erhalten.

Im „Neuen Algorithmus“ bleiben die verschiedenen rechten Seiten der Identitäten I und I[a] und das doppelte Komma nach I erhalten. Die Figuren A und B sind mit sämtlichen Beschriftungen als bearbeitbare Linien und Formeln wiedergegeben. Kleine abgelöste Spuren unter der Elementfolge und bei einzelnen Figurenbeschriftungen werden nicht als zusätzliche Zeichen gedeutet.

Die Angaben zum Baumannschen Kometensucher werden ohne Neuberechnung wiedergegeben. Die schliessende Klammer nach „liefert:“ sowie nach dem letzten Gleichheitszeichen bleibt erhalten; ergänzende Klammern werden nicht eingesetzt.

In der Fraunhofer-Analyse bleibt am Ende die Schreibweise $6'\,35''\,2$ ohne ergänztes Dezimalzeichen erhalten. Der Vergleichszeuge zeigt auf Druckseite 123 die Druckersignatur 16\textsuperscript{*}; sie fehlt in der Hauptvorlage und wird dort nicht ergänzt. Kleine abgelöste Spuren neben 0,41 und unter einem Primezeichen in der Ramsden-Analyse werden nicht als zusätzliche Satz- oder Rechenzeichen angesetzt.

Im dritten Dioptrik-Stück bleibt die fehlende Schlussklammer des Quellenvermerks erhalten. Die zweite Zahlenzeile der ersten Farbrandrechnung besitzt vor 0,26166 kein Vorzeichen; keines wird ergänzt. Die eckige Klammer der dritten Hypothese reicht von der ersten Koeffizientenzeile bis zum Ende der Farbrandrechnung. Einzelne abgelöste Spuren neben „kurzsichtiges“ und bei der Koeffizientenangabe für Delta werden nicht als zusätzliche sprachliche Zeichen angesetzt.

Im vierten Dioptrik-Stück bleiben die Wurzelzeichen ohne Balken erhalten. Die drei erhöhten Schlusszeichen der Formeln besitzen keine Multiplikationsbedeutung. Einfache und doppelte Überstriche der Koordinaten sowie die unterschiedliche Reihenfolge der Quadrate in Text und Figur bleiben erhalten. Kleine abgelöste Spuren an der senkrechten Achse der ersten Figur und vor AB werden nicht als zusätzliche mathematische oder sprachliche Zeichen gedeutet.

Im fünften Dioptrik-Stück bleiben die Wurzeln ohne Balken, die wiederholten Produkte und die unterschiedlichen Schreibweisen tang und tg erhalten. Die kleinen kubischen Exponenten sind als 3 gelesen; besonders der Exponent in Gleichung [7] besitzt in beiden Vorlagen eine stark geschlossene Kontur. Die übrigen 3-Formen stützen diese Lesart, ohne die ursprüngliche Druckgestalt dieser Stelle sicher festzulegen. Die Punktreihen der Zahlentafel enthalten fünf, fünf, sieben und sieben Punkte. Ein kleiner tieferstehender Fleck neben der dritten Punktreihe wird nicht als weiteres Zeichen angesetzt. Erhöhte Formel-Schlusspunkte haben keine Multiplikationsbedeutung.

Die Linsenfigur ist mit sämtlichen Beschriftungen als bearbeitbare Geometrie wiedergegeben. In den Briefen bleiben die ausdrücklich gesetzten Auslassungspunkte, die beiden Tabellenklammern und die hochgestellten Einheiten erhalten. Die abgelöste Spur unter „letzten“ auf Druckseite 148 wird nicht als zusätzliches sprachliches Zeichen gedeutet.

Im neunten Dioptrik-Brief bleibt die Namensform Schwerdt erhalten. Im elften Brief besitzt die Erweiterung P[assage-]I[nstrument keine schliessende eckige Klammer; sie wird nicht ergänzt. Die beiden Sonnensymbole, das wiederholte Produkt $mm$ und die ursprünglichen Zahlen bleiben erhalten.

Das Währungszeichen nach 1000 im zwölften Dioptrik-Brief ist als bearbeitbarer Vektorumriss nach der Hauptvorlage wiedergegeben. Ihm wird keine ungesicherte Währungsbezeichnung zugewiesen. Die linke Schleife ist in der Hauptvorlage gefüllt, während die Vergleichsvorlage dort eine Öffnung erkennen lässt; die ursprüngliche Druckgestalt bleibt ungesichert. Die Schreibungen „Hülfstafel“ im Text und „Hilfstafel“ am Beginn der historischen Fussnote bleiben unterschieden.

Im fünfzehnten Dioptrik-Brief stehen die gezeichneten Linsen in der Hauptvorlage gegenüber der Vergleichsvorlage in umgekehrter horizontaler Anordnung; die Beschriftungen behalten dabei ihre Seiten. Hier ist die Anordnung der Hauptvorlage als bearbeitbare Zeichnung wiedergegeben. Jaquier im Text und Jacquin in der historischen Fussnote bleiben unterschieden.

Die öffnende Klammer des Quellenvermerks zum sechzehnten Dioptrik-Brief besitzt in der Hauptvorlage eine geschweifte Kontur, in der Vergleichsvorlage eine eckige. Die geschweifte Kontur bleibt erhalten, ohne eine sichere Aussage über ihre ursprüngliche Druckabsicht. Der kleine tiefstehende Punkt nach „die“ vor „Verzerrung“ bleibt nach der Hauptvorlage erhalten; in der Vergleichsvorlage fehlt er. Eine gesicherte Satzzeichenabsicht wird ihm nicht zugewiesen.

Das Währungszeichen nach 100 und die Mondsichel im einundzwanzigsten Dioptrik-Brief sind als bearbeitbare Umrisse der Hauptvorlage dargestellt. Eine ungesicherte Währungsbezeichnung wird nicht ergänzt. Die Vergleichsvorlage trägt auf Druckseite 163 die Druckersignatur 21\textsuperscript{*}; sie fehlt in der Hauptvorlage und wird nicht in deren Text übernommen. Die kleine abgelöste Spur neben dem zwanzigsten Auslassungspunkt am Ende des neunzehnten Briefes wird nicht als weiterer Punkt oder eigenständiges Zeichen angesetzt.

Die Strahlengangfigur im zweiundzwanzigsten Dioptrik-Brief erhält ihre fünf Buchstaben und die drei Raumzahlen in bearbeitbarer Geometrie. Der kleine tiefstehende Punkt zwischen „eine“ und „etwas“ auf Druckseite 165 wird nach der Hauptvorlage wiedergegeben; die Vergleichsvorlage zeigt ihn nicht. Seine ursprüngliche Satzzeichen- oder Druckabsicht bleibt ungesichert.

Der abgesetzte, etwas erhöhte Punkt nach „gemacht“ am Ende des dreiundzwanzigsten Dioptrik-Briefes ist in der Hauptvorlage sichtbar und wird wiedergegeben. In der Vergleichsvorlage fehlt er; eine sichere Satzzeichenabsicht wird nicht behauptet. Die Fragen „gleiche?“ und „ungleiche?“ sowie die Erweiterung p[ro] c[ent] bleiben unverändert.

Im elektrischen Briefwechsel bleiben die drei Doppelstriche und acht Einzelstriche der freien Tabellenstellen sowie die wiederholten Nenner $dd$ und die beiden Doppelpunktpaare erhalten. Der runde offene Umriss in Figur 1 ist als bearbeitbare Kreislinie wiedergegeben; ihm wird keine darüber hinausgehende Zeichenidentität zugewiesen. Die Jahreszahlen 1814 im Brief und 1812, 1811 und 1813 im historischen Literaturvermerk bleiben unverändert.

Die drei Wurzelzeichen der Homogeneitätsformeln im ersten Abschnitt der „Absoluten Maasse“ besitzen keinen Überstrich. Die wiederholten Produkte und die unterschiedliche Reihenfolge der griechischen Faktoren bleiben erhalten. Die historische Anmerkung zur fehlenden Ausführung der sechsten Bemerkung und die Hinweise auf Schreibfehler in der Handschrift gehören zum überlieferten Text; sie begründen hier keine weitere Ergänzung oder Berichtigung. Der einzelne Fleck über der Artikelzahl 1 und die kleinen abgesetzten Spuren bei Formeln auf Druckseite 182 und 184 werden nicht als zusätzliche mathematische Zeichen gedeutet. Figur 4 ist mit ihren zehn Beschriftungen, durchgezogenen und unterbrochenen Linien als bearbeitbare Geometrie wiedergegeben.

In Artikel 6 bleiben die vierzehn unüberstrichenen Wurzelzeichen, die wiederholten Produkte und die wechselnde Stellung der gestrichenen beziehungsweise mit erhöhter Null versehenen Endpunktgrössen erhalten. Die eckige Klammer beginnt erst vor der zweiten Form des logarithmischen Ausdrucks. Die sieben tiefstehenden Produktpunkte bleiben von der Schlussinterpunktion unterschieden.

In Artikel 8 bleiben die Zahl 7,5697 im laufenden Text und der Tabellenwert 7,5695 sowie die Schlusswerte 6,8771 und 6,3527 unverändert. Die hochgestellten Millimetereinheiten stehen vor dem Dezimalkomma. Die historische Ergänzung [durch] und die Anmerkung zum Wort „der“ gehören zum überlieferten Text. Einzelne abgesetzte Spuren bei den Formeln und Tabellen werden nicht als zusätzliche Zeichen angesetzt.

In Artikel 9 bleiben das Minuszeichen vor dem kubischen Glied der Gleichgewichtsformel und das Minuszeichen vor dem zweiten Bruch der anschliessenden Reihe erhalten. Vor dem letzten „etc.“ dieser Reihe steht kein zusätzliches Vorzeichen. Die unüberstrichene Wurzel, die wiederholten Produkte und die Schreibungen „Art[ikels]“, „[er]geben“ und „Geraden“ bleiben unverändert. Einzelne abgesetzte Spuren neben den Formeln werden nicht als zusätzliche Zeichen gedeutet.

Artikel 10 enthält die fünf Versuche I bis V. Die Zahlen 8,7196 und 8,7198 bleiben an ihren jeweiligen Stellen unterschieden; bei der Einheitendarstellung 0 mit erhöhtem mm vor 1147 wird kein Dezimalkomma ergänzt. Ebenso bleibt die Winkelangabe des fünften Versuchs ohne ergänztes Dezimalzeichen erhalten. Die fünf Wurzelzeichen besitzen keinen Überstrich.

In Artikel 11 bleibt der gedruckte Ausdruck cos (4)(5) bei dz/ds unverändert. Die drei kubischen Nenner und sämtliche Faktoren und Richtungsnummern bleiben erhalten. Nur die Vergleichsvorlage trägt auf Druckseite 195 die Druckersignatur 25\textsuperscript{*}; sie wird nicht in den Text der Hauptvorlage übernommen. Abgesetzte Spuren unter den letzten Formeln sind nicht sicher als zusätzliche sprachliche oder mathematische Zeichen bestimmt.

In der ersten chronologischen Veröffentlichung bleiben die beiden Kalenderrechnungen für 1812 mit ihren sieben Divisionsstrichen, sämtlichen Resten und den einunddreissig Dittozeichen erhalten. Die ursprüngliche Ausnahmeregel wird nicht nach Loewys anschliessender historischer Bemerkung geändert. Deren vier vollständige Fussnoten und die Schreibweise „tems“ bleiben erhalten. Der abgesetzte Fleck über einem Dittozeichen der Hauptvorlage und die kleinen Spuren neben der dritten Division und unter dem Schluss der Literaturangaben werden nicht als zusätzliche Zeichen gedeutet.

In der zweiten chronologischen Veröffentlichung bleiben die Jahresgrenzen, die Zahl 312 mit einem Halb und die Reihenfolge 13+8k im Gauss-Text erhalten. Loewys anschliessende historische Bemerkungen enthalten die verschachtelte Quotientenformel und die dort gedruckte Reihenfolge 8k+13. Der kleine abgesetzte Strich neben der Schlussklammer der Formel im zweiten Absatz der Bemerkungen erscheint nur in der Hauptvorlage; er ist nicht sicher als sprachliches oder mathematisches Zeichen bestimmt. Sämtliche Literaturangaben und die drei vollständigen Fussnoten bleiben erhalten.

Die dritte chronologische Veröffentlichung erhält die Auszüge aus Tittels Werk mit ihren drei Aufgaben und den beiden fünfzeiligen Divisionstafeln. Die fünf Reihen zu je drei Punkten sowie die öffnende und schliessende geschweifte Klammer bleiben erhalten. Sonnen- und Mondsymbole sind als bearbeitbare Zeichen beziehungsweise Geometrie dargestellt; ihre Verbindung erhält kein ergänztes Rechenzeichen. Die Jahre 1815, 1783 und 28066, die acht Ausnahmezahlen sowie die beiden Kongruenzzeichen bleiben ohne Neuberechnung. Kleine abgesetzte Spuren bei „obtinuimus“, bei „Exempla“ und zwischen „referendas“ und „habeo“ werden nicht als zusätzliche sprachliche Zeichen angesetzt. Loewys drei historische Absätze, die lateinische Zuschreibung an Gauss und die vollständige Fussnote bleiben erhalten.

Im ersten chronologischen Nachlassstück bleiben die ursprüngliche Bezeichnung „kleinsten positiven Rest“ und die davon unterschiedene historische Erläuterung zum Wert Null erhalten. Ebenso bleiben die Jahresgrenzen 1700 bis 1900 im Gauss-Text und 1700 bis 1899 in Loewys Bemerkung, die Schreibweise „Merz“, die beiden unterschiedlichen Anfangsjahre 1701 und 1601 und die fünf nummerierten Gleichungen unverändert. Die historische Anmerkung über 11 statt 19 wird nicht nachträglich auf den Text angewandt. Beide vollständigen Fussnoten, die Listen von neunzehn und acht Ausnahmezahlen und der Schluss mit Loewys Namen gehören zum historischen Text. Abgesetzte Spuren unter der ersten Tagesformel, beim Nenner 100 in Gleichung (2), bei „von“ und neben den Ausnahmeformeln sind nicht sicher als zusätzliche Zeichen bestimmt.

Im zweiten chronologischen Nachlassstück bleiben die beiden Ausnahmelisten, die Kalenderwerte bis 2999 und die unterschiedlichen Bezeichnungen der Reste erhalten. Die zitierte Angabe „(Z. B. 1609, 1989)“ steht neben Loewys historischer Erläuterung zu 1981; sie ist nicht rückwirkend berichtigt. Die beiden Jahres- und Tagespaare bleiben als übereinanderstehende Werte gesetzt. Einzelne abgesetzte Spuren neben 118, vor dem Tabellenbuchstaben e und bei den Kalenderwerten sind nicht sicher als zusätzliche Zeichen bestimmt.

Im dritten chronologischen Nachlassstück bleiben Gauss’ zwei Ansätze und Loewys anschliessende historische Erläuterungen getrennt erhalten. Die verschiedenen Schreibungen Tisri und Tišri, die gemischten Brüche, die Zählung ab dem 0. Oktober und sämtliche vier historischen Fussnoten sind beibehalten. Loewys Erläuterung zur Tageszählung ändert den zuvor abgedruckten Gauss-Text nicht rückwirkend. Die handschriftlichen Randzusätze des Vergleichsexemplars gehören nicht zum gedruckten Text. Einzelne abgesetzte Spuren bei „Auflös[ung]“, der Verbindung von $x$ und $\xi$ und unter einem Nenner der Gleichung (7) sind nicht sicher als zusätzliche Zeichen bestimmt.

Im Zeichenverzeichnis der elliptischen Bahnbestimmung sind die beiden Listen auf dem ersten Blatt eigenständige Spalten; ihre Zeilen sind nicht als paarweise Beziehungen zu lesen. Das geschlungene obere Ende des Zeichens für die geocentrische Breite wird als $\delta$ wiedergegeben; $\Theta$ und $\vartheta$ bleiben verschieden. Das Zeichen des aufsteigenden Knotens ist als bearbeitbare Kurve mit den beiden unteren Schleifen dargestellt. Diese moderne Zeichnung und die Schriftformen beanspruchen keine Identität mit dem historischen Drucktyp. Am rechten Rand des ersten Blattes ergänzt das vollständigere Vergleichsexemplar die dort abgeschnittenen Wörter und die Schlussklammer der Herkunftsangabe. Einzelne abgesetzte Druckspuren werden nicht als zusätzliche Zeichen behandelt.

In der ersten Annäherung bleiben die gedruckten Ableitungsformen, wiederholten Faktoren, Primstriche, die unüberstrichene Wurzel und die drei historischen Fussnoten erhalten. Insbesondere wird der Zähler $d\alpha^2$ in [d.] nicht in $d^2\alpha$ umgeschrieben. Das Vergleichsexemplar liefert am abgeschnittenen rechten Rand die vollständigen Wörter, darunter „unbrauchbar“ und „Zu- oder Abnahme“. Einige kleine Kubikexponenten erscheinen dort geschlossen; die offenere Kontur des Hauptzeugen stützt die Lesung 3. Die beiden Exponenten $3/2$ der Fussnote bleiben erhalten. Abgesetzte Spuren vor [a.] und über dem Wurzelargument sowie zusätzliche Punkte des Vergleichsexemplars sind nicht als weitere Zeichen bestimmt. Die modernen Zeilenumbrüche verändern die Folge der Gleichungen nicht.

In den Vorschriften zur Berechnung der Elemente bleiben beide unüberstrichenen Wurzeln, die beiden Folgen I—III, die Klammergruppen, die Divisionsdoppelpunkte und das Knotenzeichen erhalten. Bei der zweiten Wurzel ist die eröffnete äussere runde Klammer in beiden Druckzeugen nicht geschlossen; eine Schlussklammer wird nicht ergänzt. Die wiederholten Produkte bleiben ausgeschrieben. Die am rechten Rand des Hauptzeugen abgeschnittenen Überschriftswörter und das Ende der zweiten Formelgruppe auf Blatt 228 werden vom vollständigen Vergleichsexemplar geliefert. Abgesetzte Spuren erhalten keine zusätzliche mathematische Bedeutung.

Im vierten Abschnitt der elliptischen Bahnbestimmung bleiben die drei Fälle, alle sechs historischen Fussnoten, die Frakturbezeichnung $\mathfrak{R}$ und sämtliche unüberstrichenen Wurzeln erhalten. In der langen zweiten Fussnote steht der quadratische Vorfaktor ausserhalb der Kubikwurzel; die letzte Potenz innerhalb der Klammer besitzt in beiden Zeugen eine geschlossene, achtförmige Kontur und wird als 8 wiedergegeben. Die kleine Wurzelziffer wird als 3 gelesen. Diese beobachteten Formen werden nicht aus einer nachgerechneten Formel ersetzt; die ursprüngliche Druckabsicht ist damit nicht entschieden. Ebenso bleiben die Stellung des Quadrats in $\cos2\varphi^2$, die wechselnde Bedeutung von $\zeta$, die drei erhöhten Nullen bei 45 und die Werte $3548^{\prime\prime}{,}19223$ und $3{,}5500071$ erhalten. Das Vergleichsexemplar ergänzt die abgeschnittenen rechten Enden des Hauptzeugen; abgesetzte Druckspuren werden nicht als zusätzliche Zeichen bestimmt. Moderne Wurzel-, Klammer- und Zeilenformen beanspruchen keine historische Typenidentität.

Die geocentrischen Formeln und die ersten beiden Verbesserungsmethoden behalten die mehrfachen Wurzelausdrücke, alle Knotenzeichen, die grossen $\Theta$, die Stellungen der Quadrate und die ausgeschriebenen Produkte bei. Die tiefen Produktpunkte werden nur an ihren gedruckten Stellen gesetzt. Der Absatz von Blatt 232 setzt sich nach der Signatur 29* auf Blatt 233 fort; die historische Aufgabe und ihre ungerahmte Fussnote über die Aberration bleiben vollständig erhalten. Der einzelne abgesetzte Punkt über $\Theta$ im Hauptzeugen auf Blatt 234 ist nicht als Akzent oder weiteres Zeichen bestimmt. Moderne Zeilenumbrüche dienen der Lesbarkeit und beanspruchen keine Identität mit dem historischen Satz.

In der dritten Verbesserungsmethode ist der Buchstabe im mittleren Ausdruck der letzten Gleichung in beiden Zeugen von den benachbarten Omegaformen verschieden und wird als lateinisches $w$ wiedergegeben; die Druckabsicht wird daraus nicht erschlossen. In den weiteren Formeln bleibt der Faktor $1/2$ zwischen den beiden Produktpunkten erhalten. Die vierte Wurzel der Mittelpunktsgleichung besitzt eine eigene obere Linie; die beiden anderen Quadratwurzelzeichen dieses Abschnitts bleiben unüberstrichen. Die Stellung der Quadrate, die unterschiedlichen Zeichen $\beta$ und $\vartheta$, die ausgeschriebenen Produkte $aa$ und $rr$, die fünf nummerierten Differentialformeln mit „Pars ultima“ und die beiden Reihen von je fünf Punkten werden beibehalten. Der kleine Exponent $3/2$ in der zweiten Differentialformel bleibt eine Lesung unter Vorbehalt des engen und teilweise geschlossenen Druckbildes. Abgesetzte Spuren unter „Zähler“, unter einem Minuszeichen und neben den Formeln sowie zusätzliche Punkte des Vergleichsexemplars sind nicht als weitere sprachliche oder mathematische Zeichen bestimmt. Moderne Schrift, Wurzelgeometrie und Zeilenumbrüche geben den Inhalt wieder, ohne historische Typenidentität zu beanspruchen.

Die Vorschriften des zweiten Nachlassstücks behalten die neun Bezeichnungszeilen mit ihren 132 einzeln gesetzten Punkten, die römischen Nummern und die unüberstrichene Kontrollwurzel bei. Die drei Beobachtungsbeispiele enthalten die gedruckten Rechnungswerte und fünf historische Fussnoten. Insbesondere bleiben $7{,}239\,0833$ und $0{,}290\,33867$ im Rechnungsgang neben den in den Fussnoten genannten $7{,}239\,0883$ und $0{,}290\,33873$ stehen; ebenso werden $36^{\prime\prime}17$ und $0{,}422\,7241$ nicht nach den späteren Angaben $35^{\prime\prime}77$ und 177 umgeschrieben. Die drei weiteren Punktfolgen bestehen aus 15, 3 und 13 Punkten. Ungeschriebene Winkelzeichen, leere Beschriftungen, die erhöhten Nullen, die verschiedenen Formen der Ergänzungslogarithmen, alle Klammergrenzen und die Signatur XI1./30 bleiben erhalten. Die nebeneinander stehenden ersten Rechenblöcke werden zur Lesbarkeit nacheinander gesetzt; die Werte werden nicht neu berechnet. Gebrochene Gleichheitsstriche und abgesetzte Druckspuren erhalten keine zusätzliche Bedeutung. Die verglichenen Konturen und Stellen sind deutlich; ihre historische Druckabsicht und Typenidentität werden nicht aus den modernen Zeichenformen abgeleitet.

Die Vorschriften [2.] behalten das zusätzlich gedruckte $\sin$ im Nenner der unmittelbaren Formel für $1/p$ und das $v' + v''$ der eingeklammerten Kotangenslogarithmus-Zeile neben dem sonstigen $v+v''$ bei. Die beiden gedruckten Vorkommen von $9{,}577\,2579$ werden nicht nach der historischen Fussnote mit $9{,}577\,2759$ geändert. Alle drei Rechnungsspalten, unbeschrifteten Zwischenwerte, leeren Stellen und zwölf Rechenstriche sowie die drei Folgen aus je fünf Punkten bleiben erhalten. Die nebeneinander stehenden Rechnungsblöcke werden teilweise nacheinander gesetzt; kein Wert ist neu berechnet. Die zusätzliche kleine abgesetzte Spur neben dem Ende der Formel für $1/p$ im Hauptscan wird nicht als weiteres Zeichen gedeutet. Die modernen Schriftformen und Abstände beanspruchen keine historische Typenidentität.

Im zweiten Nachlassstück bleiben $15\,899^{\prime\prime}978$ und $4^0\,24^{\prime}59^{\prime\prime}978$ neben den abweichenden Zahlen der historischen Fussnote erhalten. Der historische Herausgeber erklärt dort ausdrücklich, weshalb der Fehler im Beispiel stehen blieb. Die vollständige Vergleichsausgabe liefert am beschädigten rechten Rand des Hauptscans die letzte Ziffer und die schliessende Klammer von $0{,}538\,3173]$. Die kleine mittelhohe Druckspur zwischen 9 und 0 in $9{,}549\,0749$ ist nur im Hauptscan vorhanden und wird nicht als zusätzlicher mathematischer Operator gedeutet. Der tiefe Punkt nach $9{,}267\,1790$ wird als qualifizierte Lesung des Hauptscans bewahrt; er fehlt in der Vergleichsausgabe und hat keine Multiplikationsbedeutung. Kleine abgesetzte Spuren neben der dritten Sinusformel sind nicht sicher zusätzliche Schriftzeichen. Alle Zahlen, Klammern, leeren Stellen und historischen Anmerkungen bleiben ohne Nachrechnung erhalten; die modernen Schriftformen und die geänderte Anordnung der Rechenblöcke behaupten keine historische Typenidentität.

Im Anfang der Ceres-Rechnung bleiben die fünf Beobachtungsspalten, sämtliche leeren Einheitenstellen, das kleine $\theta$, die ausgeschriebenen Produkte und die unüberstrichene Wurzel erhalten. Das vollständige Vergleichsexemplar liefert die beiden am rechten Rand des Hauptscans abgeschnittenen eingeklammerten $n$-Zeichen. Die elf Punktfolgen bestehen jeweils aus vier einzeln gesetzten Punkten. Im dritten Beobachtungsblock bleibt die gegenüber den ersten beiden Blöcken umgekehrte Reihenfolge von Knotenzeichen und $\alpha$ erhalten. Die parallelen Rechenblöcke sind teilweise nacheinander gesetzt; kein Zahlenwert wird neu berechnet. Die kleine abgesetzte Spur links vom Wurzelzeichen ist nicht als weiteres Schriftzeichen bestimmt.

Die allgemeine Kosinusformel der Ceres-Rechnung enthält in beiden Druckzeugen die Differenz der beiden reziproken Radien, während im späteren Zahlenansatz ihre Summe steht. Beide Formen bleiben erhalten. Ebenso bleiben die fehlende runde Schlussklammer bei der ersten mittleren Quadratsumme, die zusätzliche runde Schlussklammer nach Omega in der ersten Winkelzeile und die fehlende eckige Schlussklammer beim ersten Wert von $\tfrac12(E-M)$ erhalten. Mehrere historische Klammern enden innerhalb der Dezimalwerte; ihre Stellen werden nicht vereinheitlicht. Die vollständige Vergleichsvorlage liefert die abgeschnittenen rechten Zahlenkolonnen. Die elf unüberstrichenen Wurzelzeichen, die vier kleinen Kubikwurzelziffern, die drei historischen Fussnoten und die ursprünglichen Zahlen einschliesslich der unterschiedlichen letzten Stellen bleiben ohne Nachrechnung erhalten. Die kleinen Wurzelziffern und Dreihalbe-Exponenten werden unter Vorbehalt der engen Druckformen gelesen; abgesetzte Spuren werden nicht zu zusätzlichen Zeichen.

Die mittlere Beobachtung behält die drei Folgen aus je drei Punkten, die unüberstrichene Wurzel, alle Primstriche und die beiden vorzeichenbehafteten Fehlerwerte bei. Der historische Erklärungssatz setzt sich über den Blattwechsel fort und schliesst seine eckige Klammer erst nach „ergibt sich sodann:“. Bei $-1146$ werden weder Einheit noch Dezimalzeichen ergänzt.

Die zweite Ceres-Hypothese behält das unprimierte $v$ neben $r'$ und die innerhalb der Zahlen stehenden eckigen Klammern bei. Der erste Fehlerwert $+18''05$ und der spätere Tabellenwert $-18''05$ stehen unverändert an ihren jeweiligen Stellen. Die kleinen Kubikwurzelindizes und einzelne kubische Exponenten bleiben bei geschlossenen Druckkonturen qualifizierte Lesungen. In Brendels Bemerkungen bleiben die verschiedenen Reihenkoeffizienten $528/5120$ und $599/5120$, die unüberstrichenen Wurzeln und beide Folgen von drei mittelhohen Punkten mit ihrer jeweiligen Schlusspunktion erhalten. Brendels historische Erläuterungen sind nicht von der KI verfasst.

In der Kreisbahnmethode bleibt das unprimierte $\chi$ in Gleichung (10) erhalten. Die Quadrate in Gleichung (15) stehen nach den Argumenten; der anschliessende historische Satz erläutert diese Schreibweise. Die kleinen Exponenten $3/2$ sind in der Hauptvorlage stark mit Druckfarbe gefüllt und in der Vergleichsvorlage deutlicher. Die geometrische Figur ist als bearbeitbare Vektorzeichnung mit sämtlichen Beschriftungen und Winkelbögen wiedergegeben; ihre modernen Kurven und Schriftformen beanspruchen keine historische Typenidentität. Die Darstellung stammt von W. Klinkerfues, der die mündlichen Mitteilungen von Gauss ausdrücklich nennt; die Angaben zu beiden Auflagen und H. Buchholz bleiben erhalten. Die nur in der Vergleichsvorlage sichtbare Signatur „XI1. / 33“ auf Druckseite 257 gehört nicht zum Körper der Hauptvorlage.

Der Bericht über die Längenbestimmung von Braunschweig, Helmstädt und Wolfenbüttel stammt von v. Zach; seine Quellenangabe und die historischen Mitteilungen beziehungsweise handschriftlichen Bemerkungen von Gauss bleiben erhalten. Die Zahlenreihen, freien Tabellenstellen, Wiederholungszeichen und Zeit- beziehungsweise Winkelzeichen sind ohne Nachrechnung wiedergegeben. In der handschriftlichen Bemerkung endet die Tabelle mit $49\mathord{\overset{\prime\prime}{,}}14$, während die erste Zeile ein hochgestelltes Zeitsekundenzeichen trägt. Die erste Anmerkung auf Druckseite 263 gibt $32^{\mathrm m}\,45^{\mathrm s}\,86$ ohne Komma an. Die im Text und in den historischen Korrekturangaben unterschiedlichen Werte bleiben an ihren jeweiligen Stellen. Abgesetzte Druckspuren werden nicht als zusätzliche Satzzeichen gedeutet. Moderne Tabellenteilung und Schriftformen beanspruchen keine historische Typenidentität. Die Braunschweiger Beobachtungen sind einschließlich des Abschnitts [II.] und Brendels Bemerkungen auf Digitalisatblatt 273 enthalten.

Die fünf Briefauszüge an Olbers bewahren ihre Datierungen, die Tabellen und sämtliche gedruckten Auslassungspunkte. Die Ceres- und Junozeichen werden durch editierbare Vektorzeichen wiedergegeben; ihre modernen Strichformen beanspruchen keine historische Typenidentität. Die Angabe $3\tfrac34{}'$ bleibt als gemischte Zahl erhalten. Die auf dem Hauptdigitalisat abgesetzten Flecken neben der zweiten Zeitangabe und oberhalb von „nicht“ sind nicht als zusätzliche sprachliche Zeichen etabliert. Brendels historische Bemerkungen und seine Signatur bleiben von der AI-transkribierten Wiedergabe unterschieden.

Die Göttinger Tagebucheinträge [1]–[4] enthalten die Beobachternamen, Instrumente und die historischen Angaben zur Handschrift. Die Jupiter- und Vestazeichen sind als editierbare Vektorzeichen wiedergegeben. Die sechs Punkte in drei senkrechten Paaren nach der ersten Zeitangabe für den Stern $a$ am 3. Oktober bleiben an ihrer Stelle, ohne ihnen eine zusätzliche mathematische Bedeutung zuzuschreiben. Die drei Auslassungspunkte nach dem Titel der Histoire Céleste und die leeren beziehungsweise mit Strichen besetzten Tabellenfelder bleiben erhalten. Die moderne Anordnung der Tabellen ersetzt weder Werte noch Einheiten durch berechnete Größen. Die Verschiedenen Beobachtungen in Göttingen sind mit den Einträgen [1]–[26] und Brendels Bemerkungen auf Digitalisatblatt 286 vollständig enthalten.

Die Einträge [5]–[9] bewahren die fünf Mondszeichen, das umgekehrt gerichtete Cereszeichen, sämtliche Zeiten und freien Tabellenstellen sowie die historischen Angaben zur Handschrift von Harding und Gauss. Das Bild des Hauptdigitalisats auf Blatt 276 ist am unteren Rand abgeschnitten; den Anfang von Eintrag [7] und die beiden Handschriftnoten liefert das vollständige Vergleichsexemplar. Der abgesetzte tiefe Strich unter der ersten Angabe $48^{\mathrm m}$ ist in beiden vergrösserten Vorlagen sichtbar, aber nicht sicher als sprachliches oder mathematisches Zeichen bestimmt. Die historische Anmerkung über den 1921 aufgefundenen Brief bleibt mit beiden Jahresangaben und der Nennung Grawes erhalten. Die bearbeitbaren Zeichen und die moderne Anordnung der Tabellen beanspruchen keine historische Typenidentität.

Die Einträge [10]–[13] behalten die ungleichen Einheitenangaben und freien Zellen der Beobachtungstabellen bei. Die Gruppen $15\;60$, $35\;90$ und $37\;89$ in der ersten Sterntabelle erhalten keine ergänzten Dezimalzeichen. Die beiden Folgen aus je sechs Auslassungspunkten, die gedruckten Klammergrenzen der Anmerkung zur Juno-Karte und die vier Wiederholungszeichen in v. Lindenaus Anmerkung bleiben erhalten. Diese Anmerkung beginnt auf Digitalisatblatt 279 und setzt sich auf Blatt 280 fort; sie wird hier zusammenhängend wiedergegeben. Die kleinen abgesetzten Spuren links vom Vestazeichen, innerhalb der ersten Punktfolge und vor der Jahreszahl 1811 auf Blatt 280 sind in der Hauptvorlage sichtbar, aber nicht sicher als zusätzliche Schriftzeichen bestimmt. Die Zahlen werden nicht nachgerechnet; moderne Tabellen- und Zeichenformen beanspruchen keine historische Typenidentität.

Die Briefauszüge [14]–[20] enthalten die fünf historischen Anmerkungen, die siebenzeilige Pallastabelle mit acht Strichen und acht senkrechten Punktpaaren sowie alle neun Auslassungsfolgen aus insgesamt 51 Punkten. Die Punktpaare erhalten keine ergänzte mathematische Bedeutung. Die wiederholten Einheiten in beiden Sternpositionen des Briefs [14], die ungleichen Einheiten der weiteren Tabellen und die Klammergrenze vor der Beobachtungstabelle seiner zweiten Anmerkung bleiben erhalten. Abgesetzte kleine Druck- oder Bildspuren vor der ersten Vergleichungszeile, neben einzelnen Buchstaben und Zahlen sowie unter der letzten Beobachtungstabelle sind nicht sicher als zusätzliche Schriftzeichen bestimmt und werden nicht ergänzt.

Die Kometenzeichnung im Briefauszug [21] ist als editierbare Vektorzeichnung wiedergegeben: offener äußerer Umriss, kleiner Ring und siebzehn sichtbare Fleckenkörper, darunter ein verbundenes Paar. Diese Zählung beschreibt sichtbare Konturen, keine im Original erklärte Anzahl selbständiger Objekte. Lage, Verbindung und ungleiche Enden folgen den Vorlagen; moderne Strichformen und Abmessungen beanspruchen keine Identität mit dem historischen Druck. Der eine historische Absatz, die sechs Auslassungspunkte sowie die hervorgehobenen Wörter „sehr“, „rothgelb“ und „Tage“ bleiben erhalten.

In [23] stehen sieben Nachstellen unmittelbar hinter Sekundenzeichen ohne ein zusätzliches Komma; die gesonderte Angabe $25^{\mathrm s}{,}86$ behält ihr gedrucktes Komma. Die fünf, sechs, fünf und fünf Auslassungspunkte in [24]–[26], die geschweifte Klammer um [22] und die beiden historischen Anmerkungen bleiben erhalten. Brendels drei Absätze und seine Signatur sind historischer Herausgebertext. Das nur im Vergleichsdruck sichtbare Signaturpaar „XI\textsubscript{1}.“ und „36“ gehört nicht zum sichtbaren Text der Hauptvorlage. Abgesetzte Flecken beim Titel der Bemerkungen und zwischen Beobachtungszeilen sind nicht sicher als zusätzliche Schriftzeichen bestimmt.

Die Beobachtungen mit dem Reichenbachschen Kreise behalten beide siebentägigen Tabellen, alle eingeklammerten handschriftlichen Werte und die drei später genannten Beobachtungstage mit ihren beiden Mittelwerten bei. Fehlende Wiederholungen von Einheiten werden nicht ergänzt. Die beiden historischen Anmerkungen und der vollständige letzte Absatz zur Beobachtung ausserhalb der Culmination bleiben erhalten. Das Zeichen vor „Cephei“ zeigt in beiden vergrösserten Vorlagen eine kleine obere und eine grössere untere Schleife; es wird dreimal als Beta-Variante wiedergegeben. Die hierfür verwendete Schrift STIX Two Math beansprucht keine historische Typenidentität. Die hochgestellte Einheit der ersten Barometerangabe hat eine aufrechte, mit Serifen versehene l-artige Kontur; die Wiedergabe als aufrechtes l bleibt hinsichtlich der ursprünglichen Zeichenabsicht qualifiziert. Die drei Folgen mit sechs, sieben und sieben Punkten sind wörtlich gesetzt; die beiden zusätzlichen Satzpunkte nach „Beobachtungen“ bleiben gesondert erhalten. Abgesetzte Druckspuren erhalten keine ergänzte sprachliche Bedeutung. Die Zahlen werden nicht nachgerechnet.

{\raggedright
Der erste Kreismikrometerbrief behält die wörtlichen Ergänzungsklammern in „Kreismikr[ometer-]Beobacht[ungen]“ und „Mittelp[un]kts“, die drei Achsenangaben mit ihren Faktoren 2 und die vier unüberstrichenen Wurzeln bei. Die Quadrate stehen hinter den Sinusargumenten; wiederholte Buchstabenprodukte werden nicht zusammengezogen. Die Tafel enthält alle 86 Zeilen in vier gedruckten Spaltengruppen, mit den sechzehn freien logarithmischen Stellen, den sechs unbesetzten Schlusszellen der vierten Gruppe und dem negativen Unendlichkeitswert. Verkürzte Zahleneinträge werden nicht ergänzt oder nachgerechnet. Die Auslassungsfolge enthält fünfzehn Punkte; die fünf Begriffszeilen enthalten dreizehn, sechsundzwanzig, zweiundzwanzig, dreissig und einundzwanzig Punkte. Die beiden hochstehenden Schlusspunkte nach dem Verhältnis der Sinuswerte und nach Gleichung III haben keine Multiplikationsbedeutung. Die kleine abgesetzte Spur am zehnten Auslassungspunkt und vereinzelte Spuren der Vergleichsvorlage werden nicht als weitere Zeichen angesetzt.\par}

Die beiden weiteren Kreismikrometerbriefe enthalten die wörtlichen Ergänzungsklammern, die beiden fünfzehnteiligen Auslassungsfolgen und die sechs Punkte am Ende des Briefs vom 11. Februar 1808. Die erste Fussnote hat in der Hauptvorlage ein Komma unmittelbar nach „Corresp“ und keinen Punkt nach „1808“; die Vergleichsvorlage zeigt an der letzteren Stelle einen Punkt. Die dreizehn Beobachtungswerte mit ihren Gewichten bleiben mit elf Wiederholungszeichen, den beiden Sekundenzeichen über den Kommata und den freien Stellen der linken Gruppe erhalten. Die Formeln bewahren das Minus-plus-Zeichen, die Quadrate hinter den trigonometrischen Argumenten und die unüberstrichene Wurzel. Brendels vollständige Bemerkungen und seine Namenszeichnung sind historische Bestandteile. Die nur in der Vergleichsvorlage sichtbare Signatur „XI. 1. / 37“ unter Blatt 294 wird nicht in den Haupttext übertragen. Die kleinen abgesetzten Druck- und Abbildungsspuren werden nicht als zusätzliche Zeichen gedeutet.

Die Heliometerbriefe bewahren die Reihenfolge und Indizes der vier Bilder, die beiden unterschiedlichen Angaben von ein und zwei Drittel Grad sowie ein und einem halben Grad, die fünf einzelnen Messresultate und die Ausgangsstellung. Die beiden Sekundenzeichen stehen über den Kommata; weitere Einheiten werden nicht ergänzt. Die elf sichtbaren Punktfolgen enthalten insgesamt dreiundsechzig Punkte; nach der Angabe eines Fehlers von einer Sekunde stehen insgesamt sechs Punkte ohne zusätzlich eingesetzten Satzpunkt. In der Stangenfigur sind die sechs Buchstaben A bis F enthalten; unter B ist in der Hauptvorlage kein Strich erkennbar, während die Vergleichsvorlage dort einen durchgehenden Strich zeigt. Die übrigen unterbrochenen Striche der Hauptvorlage bleiben als solche wiedergegeben, ohne dass daraus eine Aussage über die ursprüngliche Zeichenabsicht folgt. Der Kreis enthält die drei Kreuzmarken C, D und E mit dem unterbrochenen Durchmesser. Die editierbaren Figuren bewahren diese Anordnung; ihre modernen Strichmasse und der umbrochene Text beanspruchen keine geometrische oder typographische Faksimileidentität. Die zusätzliche schwache Spur vor „Aber auch“ in der Vergleichsvorlage nach den fünf Auslassungspunkten wird nicht als Zeichen in den Haupttext übernommen.

Der erste Instrumentenbericht bewahrt die fünf bezeichneten Instrumente A bis E, die beiden mit I und II bezeichneten Einwürfe, die historische Fussnote über von Lindenaus Beobachtung und die vollständige Datierung und Unterschrift. Die beiden historischen Geldzeichen nach 2000 und 600 werden durch editierbare Linienzüge nach ihren sichtbaren Schleifen und Verbindungen dargestellt; eine ausgeschriebene Währungsbezeichnung wird nicht in den Text eingeführt. Ihre moderne Linienführung beansprucht keine historische Typenidentität. Die Angabe von dreieinhalb Fuss, alle Beträge, die Spanne 1300—1400 und die Bezeichnung „Thaler (Hamburgisch)“ bleiben unverändert. Das kleine Zeichen nach „Am zweckmässigsten ist es“ ist in der Hauptvorlage dreieckig und verkürzt; die Vergleichsvorlage zeigt einen absteigenden Kommastrich. Die Wiedergabe als Komma ist insoweit qualifiziert. Vereinzelte Flecken ausserhalb des Satzes werden nicht als zusätzliche Satzzeichen eingefügt. Das folgende P. M. vom 24. März 1816, der anschliessende Reisebericht vom 5. Junius 1816 und Brendels Bemerkungen sind vollständig enthalten.

Das P. M. vom 24. März 1816 bewahrt die drei nummerierten Instrumentenangaben mit ihren beiden geschweiften Gruppenklammern und den zugehörigen Ortsangaben. Die Formen „Unter dieser Umständen“ und „Künster“ sowie die verschiedenen Abkürzungen „Nr.“ und „No.“ bleiben als gedruckt stehen. Die kleine abgesetzte obere Spur nach „des“ auf Druckseite 304 fehlt in der Vergleichsvorlage und wird nicht als weiteres sprachliches Zeichen angesetzt. Die moderne Anordnung und die Schriftformen beanspruchen keine historische Typenidentität.

Der Reisebericht bewahrt die vier Instrumentenabschnitte, die beiden geschweiften Klammern der Eingangsliste und ihre fünfzehn einzeln gesetzten Punkte. Die astronomischen Pendeluhren stehen ausserhalb der Klammer der fixen Instrumente; die abschliessende Bestellung nennt unverändert I, II und IV. Die beiden historischen Fussnoten, sämtliche Beträge, die gemischte Zahl 7¼ sowie die Reiseangaben von 36 und 28 Tagen bleiben ohne Nachrechnung erhalten. In der zweiten Fussnote zeigt die Hauptvorlage „nothigen“ ohne erkennbare Umlautpunkte; das Vergleichsexemplar zeigt „nöthigen“. Die Hauptlesung bleibt stehen, ohne damit die ursprüngliche Druckabsicht festzulegen. Kleine abgesetzte Druckspuren werden nicht als zusätzliche sprachliche Zeichen ergänzt. Brendels abschliessende Bemerkungen und seine Namenszeichnung sind historischer Herausgebertext. Moderne Schrift, Klammern und Tabellenanordnung beanspruchen keine historische Typenidentität.

Die Tabelle zu den Sonnendurchmessern enthält sämtliche neunzehn Beobachtungszeilen, die leeren Datumsfelder und das gedruckte Mittel ohne Nachrechnung. Die hochgestellten Zeiteinheiten und die Sekundenzeichen über den Dezimalkommas bleiben ebenso erhalten wie die beiden Reihen von je sechs Auslassungspunkten, die geschweiften Klammern und die Ergänzungen in eckigen Klammern. Brendels drei Absätze und seine Namenszeichnung sind historischer Herausgebertext. Kleine abgesetzte Druckspuren werden nicht als zusätzliche Zeichen ergänzt; moderne Schrift und Tabellenanordnung beanspruchen keine historische Typenidentität.

Der Brief über den Repsoldschen Meridiankreis bewahrt die Klammerstellung „(jedes 2mal, weil) allemal die Libelle auch umgehängt wird)“, die ausgeschriebenen Beobachtungszahlen und die Formel für ihre Gewichtung. Die sieben Tabellenzeilen, die leeren Winkelstellen, sämtliche Vorzeichen und die drei Sekundenzeichen über den Dezimalkommas bleiben ohne Nachrechnung erhalten. Die sechs einleitenden und zwölf abschliessenden Auslassungspunkte sind einzeln gesetzt. Die eckigen Klammern der historischen Ergänzungen und der Fussnote sowie Brendels Bemerkungen und Namenszeichnung bleiben erhalten. Kleine abgesetzte Druckspuren erhalten keine zusätzliche sprachliche oder mathematische Bedeutung.

Die Abteilung über den Reichenbachschen Meridiankreis enthält die ersten einundzwanzig vollständigen gedruckten Briefauszüge bis Gauss an Olbers vom 28. Februar 1824. Die beiden vorausgehenden Briefe Bessels vom 5. Juni und 1. Juni 1820 stehen in dieser gedruckten Reihenfolge. Die folgende Korrespondenz ist noch nicht enthalten. Die historische Quellenangabe nennt die drei Briefausgaben mit ihren gedruckten Band-, Orts- und Jahresangaben. Das Quecksilberzeichen ist als bearbeitbares Schriftzeichen gesetzt. Der gedruckte Polhöhenwert bewahrt den Abstand nach dem Sekundenzeichen vor 79, ohne ein Dezimalkomma hinzuzufügen. Die acht übrigen Sekundenzeichen über Dezimalkommas, die Vorzeichen, sämtliche eckigen und geschweiften Klammern und die Auslassungsreihen bleiben erhalten; die letzte Reihe enthält sieben einzeln gesetzte Punkte nach dem Satzpunkt. Die Fussnoten einschliesslich des Hinweises auf Seite 342 und des vollständigen Bohnenberger-Titels gehören zum historischen Text. Abgesetzte Druckspuren werden nicht als zusätzliche Zeichen ergänzt.

Die Beobachtungstabellen des Briefes vom 12. Mai 1820 enthalten sämtliche dreissig Sternzeilen, die vier Zeilen mit je neun Beobachtungszahlen oder Strichen, die drei Perioden und die direkte und reflektierte Beobachtung vom 10. Mai. Leere Datums- und Einheitenstellen bleiben leer. Der einleitende Winkelwert enthält kein Dezimalkomma vor 87; der spätere Tabellenkopf enthält es. Die beiden Doppelpunkte nach 31,17, das Quadrat bei Gamma, die fünf zu diesen Briefen gehörenden Fussnoten, die sieben Reihen mit je sechs Auslassungspunkten und die abschliessende eckig geklammerte Liste von sechs Sternen sind erhalten. Der Fussnotenverweis neben den beiden Lambda-Draconis-Zeilen bleibt erhöht zwischen den Zeilen; daraus wird keine mathematische Bedeutung abgeleitet. Isolierte Druckspuren neben den Zahlen werden nicht als zusätzliche Zeichen ergänzt.

Der Brief vom 28. Juni 1820 enthält die sieben Sternspalten mit 95 Beobachtungszeilen, die sechs Vergleichsspalten mit 34 Zeilen, die vier Polswerte und die drei Sonnenbeobachtungen mit ihrem gedruckten Mittel. Die Sternspalten sind in zwei Gruppen von vier und drei, die Vergleichsspalten in zwei Gruppen von drei Spalten gesetzt; Zahlen und Reihenfolge bleiben erhalten. Fehlende Einheiten und Vergleichswerte sind nicht ergänzt. Die Klammer bei den Polswerten umfasst nur die Perioden II–IV. Vier historische Fussnoten, das Druckersignaturzeichen 41 mit erhöhtem Stern und die beiden Reihen mit je sechs Auslassungspunkten gehören zum enthaltenen Text. Kleine teilweise geschlossene Ziffernkonturen, insbesondere beim Fehlerwert 0,61 und den Ziffern 3 und 6, bleiben in ihrer Druckabsicht qualifiziert. Abgesetzte Spuren zwischen „ich“ und „den“ in der Sirius-Fussnote sowie neben den Tabellen werden nicht als zusätzliche sprachliche oder mathematische Zeichen gedeutet.

Die Briefe vom 10. Juli, 3. August und 17. August 1820 bewahren ihre sechs historischen Absätze, die beiden geschweiften Klammerpaare, sechs Reihen mit je sechs und eine Reihe mit drei Auslassungspunkten sowie die historische Fussnote. Deren Hauptvorlage zeigt „Gottingische“, das Vergleichsexemplar „Göttingische“; die Hauptlesung bleibt stehen, ohne damit die ursprüngliche Druckabsicht festzulegen. Die dreizehn Sternzeilen mit ihren Indizes und den beiden Richtungsangaben, die zwei Polbeobachtungen und beide gedruckten Mittel bleiben ohne Nachrechnung erhalten. Leere Einheiten und Bezeichnungen sind nicht ergänzt. Das Komma im letzten Polhöhenmittel ist in der vergrösserten Hauptvorlage sichtbar. Die Wörter „vollkommen“ und „nie“ bleiben gesperrt. Abgesetzte Flecken, darunter der Fleck im freien Tabellenraum des Vergleichsexemplars, werden nicht als zusätzliche Zeichen gedeutet. Moderne Schriften und Tabellenanordnung beanspruchen keine historische Typenidentität.

Der Brief vom 7. December 1820 bewahrt die sieben Perioden, die acht Sterne der fünften Periode, das dreizeilige Gewichtsbeispiel mit seinem Ergebnis, beide dreizeiligen Vergleichsspalten und sämtliche zweiundzwanzig Endresultate mit Datum, Gewicht und Vergleichswert. Die drei Striche anstelle von Vergleichswerten, alle Dittozeichen, die beiden verschiedenen Klammerstellungen bei Bessel und das gedruckte Mittel bleiben ohne Nachrechnung erhalten. Die Fussnote hat zwei Verweise. Die Schlussabsätze, die beiden zusätzlichen Bestimmungen und die sechs Reihen mit je sechs Auslassungspunkten gehören zum Text. Das Komma im ersten Polwert ist in der Hauptvorlage sichtbar, im Vergleichsexemplar nicht deutlich ausgeprägt. Ein runder abgesetzter Punkt rechts oben neben dem ersten c der Tabelle ist in der Hauptvorlage sichtbar, im Vergleichsexemplar nicht; eine gesonderte Prime oder sprachliche Zeichenfunktion ist daraus nicht sicher festzustellen. Die beiden c-Zeilen werden nicht nach früheren Sternbezeichnungen vereinheitlicht. Der runde Buchstabe vor dem Strich in der Ursa-major-Zeile ist durch ein aufrechtes o wiedergegeben; aus dieser Kontur wird keine sichere Unterscheidung zwischen lateinischem und griechischem Alphabet abgeleitet. Weitere abgesetzte Druckspuren werden nicht als zusätzliche Zeichen ergänzt.

Die folgenden fünf Briefauszüge vom Februar 1821 bis Januar 1824 bewahren die vollständige Refractionsformel mit dem Multiplikationskreuz, die gemischte Zahl mit einem halben Bogensekundenanteil, die vier geschweiften Klammerpaare, die historische Fussnote und den gesonderten Herausgeberhinweis zur Tabelle auf Seite 346. Zehn Auslassungsreihen enthalten je sechs Punkte; die letzte enthält vier. Die sechs historischen Absätze und die unterschiedlichen Schreibungen bleiben erhalten. Eine unregelmässige Spur an der schliessenden Klammer nach „nicht“ im Olbers-Brief wird nicht als zusätzlicher Satzpunkt gedeutet. Moderne Schrift und Reflow beanspruchen keine historische Typenidentität.

Die drei Briefe vom Februar 1824 behalten Gauss’ wechselnde Beurteilungen der Polhöhe, die drei positiven Unterschiede der Circumpolarsterne, sämtliche neunzehn Sternwerte und das gedruckte Mittel bei. Die Zahl mit dem halben Bogensekundenanteil, die verschiedenen Bezeichnungen $\alpha^2$ und $\alpha'$, das ausdrücklich mit einem Prime versehene $c'$, die Dittozeichen, die leeren Tabellenstellen, die beiden Fehlerangaben und die vier historischen Fussnoten bleiben erhalten. Die Auslassungsreihe nach „wenden.“ enthält drei Punkte, die nach „Nothwendig“ fünf. Eine einzelne tiefe Druckspur vor „sein“ nach der zweiten Fehlerangabe auf Blatt 342 ist in der Vergleichsausgabe nicht vorhanden und wird nicht als zusätzliches Satzzeichen gedeutet. Ebenso erhalten abgesetzte Spuren neben dem Text und über einem Sternnamen keine zusätzliche sprachliche Bedeutung. Moderne Schrift und Reflow beanspruchen keine historische Typenidentität.

Hinzugekommen sind am 9. Dezember 2026 das Digitalisatblatt 4 (der allgemeine Titel mit dem Bildnis, dieses als Bild aus dem Digitalisat in voller Auflösung) und die Blätter 343 bis 406 und 410 bis 524 (die Blätter 407 bis 409 sind leer): die übrigen Briefauszüge zum Reichenbachschen Meridiankreise vom März 1824 bis 1828 mit dem Nachlass [I] und [II] und Brendels Bemerkungen; Verschiedenes zur sphärischen und praktischen Astronomie, [1] bis [12], und die Anzeige von J.~C.~E.~Schmidts \textit{Theorie der astronomischen Strahlenbrechung} aus den Göttingischen gelehrten Anzeigen vom 17. März 1828; die Bewegung des Sonnensystems mit der Hauptpreisfrage der Göttinger Sozietät, dem Briefwechsel, den Veröffentlichungen, Zeichnungen und Tabellen aus dem Nachlass und den Bemerkungen des Bearbeiters O.~Birck; die Berichtigungen und Ergänzungen zum Bande, die Bemerkungen von M.~Brendel und L.~Schlesinger zur ersten Abteilung des elften Bandes, das Inhaltsverzeichnis und die Verlagsanzeige. Diese Blätter wurden von Claude Opus 5.5 (Anthropic) mit der Einstellung effort high, über die Message Batches API, mit einer Anfrage je Digitalisatblatt, am 8. Dezember 2026 transkribiert; zusammengesetzt, gesetzt und an einzelnen Blättern am Digitalisat geprüft (CHECKED\_PAGES.tsv) wurden sie von Claude Opus 5.5 mit der Einstellung effort max am 9. Dezember 2026. Unsichere Lesungen dieser Blätter sind im Quelltext mit dem Befehl \texttt{\textbackslash SourceUncertain} ausgezeichnet; der Satz zeigt die wahrscheinlichere Lesung, und jede solche Stelle steht mit den anderen Lesungen, die das Digitalisat zulässt, in DOUBTS.tsv neben dieser Datei. Historische Schreibweise, Zahlen und offensichtliche Druckfehler der Vorlage sind auch hier beibehalten.

%% file: gauss_werke_11_1_german.tex
\selectlanguage{ngerman}
\setlength{\parindent}{1.2em}
\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\pagestyle{fancy}\fancyhf{}\fancyfoot[C]{\thepage}
\GaussNewcommand{\headrulewidth}{0pt}\raggedbottom
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}\label{\EdPrefix native-#1}}
\GaussNewcommand{\NoSourceHead}{\fancyhead{}\fancyfoot[L]{}\fancyfoot[R]{}}
\GaussNewcommand{\HistoricalHead}[3]{\NoSourceHead\fancyhead[#2]{\small #1}\fancyhead[C]{\fontsize{7.5}{9}\selectfont #3}}
\GaussNewcommand{\HistoricalFoot}[2]{\fancyfoot[L]{\small #1}\fancyfoot[R]{\small #2}}

\providecommand{\SourceUncertain}[2]{#1}
\providecommand{\AstroFont}{}
\providecommand{\GreekFont}{}
\providecommand{\CyrFont}{}
\providecommand{\SignSerif}{}
\GaussNewcommand{\AstroSign}[1]{\ensuremath{\mathord{\text{\GaussSignCode{#1}}}}}
\providecommand{\Sun}{\AstroSign{2609}}\providecommand{\SunSign}{\AstroSign{2609}}\providecommand{\SignSun}{\AstroSign{2609}}
\providecommand{\Sunsign}{\AstroSign{2609}}\providecommand{\AstroSun}{\AstroSign{2609}}
\providecommand{\MoonSign}{\AstroSign{263E}}\providecommand{\Moon}{\AstroSign{263E}}\providecommand{\SignMoon}{\AstroSign{263E}}
\providecommand{\AstroMoon}{\AstroSign{263E}}
\providecommand{\SignEarth}{\AstroSign{2641}}\providecommand{\AstroEarth}{\AstroSign{2641}}
\providecommand{\Mercury}{\AstroSign{263F}}\providecommand{\PlanetMercury}{\AstroSign{263F}}
\providecommand{\Venus}{\AstroSign{2640}}\providecommand{\PlanetVenus}{\AstroSign{2640}}
\providecommand{\Mars}{\AstroSign{2642}}\providecommand{\PlanetMars}{\AstroSign{2642}}\providecommand{\mars}{\AstroSign{2642}}
\providecommand{\Jupiter}{\AstroSign{2643}}\providecommand{\PlanetJupiter}{\AstroSign{2643}}\providecommand{\jupiter}{\AstroSign{2643}}
\providecommand{\Saturn}{\AstroSign{2644}}\providecommand{\PlanetSaturn}{\AstroSign{2644}}\providecommand{\Saturnsign}{\AstroSign{2644}}
\providecommand{\Uranus}{\AstroSign{2645}}
\providecommand{\Ceres}{\AstroSign{26B3}}\providecommand{\Pallas}{\AstroSign{26B4}}\providecommand{\PallasSign}{\AstroSign{26B4}}
\providecommand{\PlanetPallas}{\AstroSign{26B4}}\providecommand{\Juno}{\AstroSign{26B5}}\providecommand{\Vesta}{\AstroSign{26B6}}
\providecommand{\AscNode}{\AstroSign{260A}}\providecommand{\AscendingNode}{\AstroSign{260A}}\providecommand{\Node}{\AstroSign{260A}}
\providecommand{\Knoten}{\AstroSign{260A}}\providecommand{\DescNode}{\AstroSign{260B}}
\providecommand{\Conjunction}{\AstroSign{260C}}\providecommand{\Opposition}{\AstroSign{260D}}
\providecommand{\VernalEquinox}{\AstroSign{2648}}
\providecommand{\PointingHand}{\AstroSign{261B}}
\providecommand{\Thaler}{{\GaussResponse}}
\providecommand{\Reichsthaler}{\raisebox{.3ex}{\scriptsize.}\kern-.05em\textit{\textflorin{}}}
\providecommand{\ThalerSign}{\raisebox{.3ex}{\scriptsize.}\kern-.05em\textit{\textflorin{}}}
\providecommand{\UprightNeq}{\mathrel{\ooalign{$=$\cr\hidewidth$\vert$\hidewidth\cr}}}
\providecommand{\varbeta}{\text{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}}
\providecommand{\GreekText}[1]{{\GreekFont #1}}
\providecommand{\CyrText}[1]{{\CyrFont #1}}
\providecommand{\cyrillicfont}{\CyrFont}
\providecommand{\TextFraktur}[1]{\textfrak{#1}}
\providecommand{\SourcePlate}[2]{\begin{center}\includegraphics[width=\linewidth]{#1}\end{center}}

\providecommand{\OtherRightsOmittedText}[1]{[\textit{A passage by #1 is left out of this deposit: its rights belong to its author or
  heirs. It is in our edition on GitHub.}]}
\ifcsname OtherRights\endcsname\expandafter\RenewEnviron\else\expandafter\NewEnviron\fi{OtherRights}[1]{%
  \ifOmitOtherRights\par\noindent\OtherRightsOmittedText{#1}\par
  \else\par\BODY\par\fi}
\providecommand{\OtherRightsInput}[2]{\ifOmitOtherRights\clearpage\par\noindent\OtherRightsOmittedText{#1}\par\else\input{#2}\fi}
\GaussNewcommand{\OtherRightsOmittedText}[1]{[\textit{Ein Text von #1 ist in dieser Ausgabe ausgelassen: Die Rechte daran liegen bei seinem Verfasser oder dessen Erben. Er steht in unserer Ausgabe auf GitHub.}]}
\GaussNewcommand{\SourceScope}{2--4, 6, 8--200, 202, 204--224, 226--262, 264, 266--406, 410--524}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}
\OmitOtherRightstrue


\clearpage\begingroup\NoSourceHead\SourceLeaf{2}
\begin{center}
\vspace*{.65in}
{\Large CARL FRIEDRICH GAUSS}\\[.4in]
{\Huge WERKE}\\[.5in]
{\large ERSTE ABTEILUNG DES ELFTEN BANDES}\\[.55in]
{\small HERAUSGEGEBEN}\\[.3in]
{\small VON DER}\\[.3in]
GESELLSCHAFT DER WISSENSCHAFTEN\\[.3in]
{\small ZU}\\[.3in]
{\Large\textls[120]{GÖTTINGEN}}
\vfill
IN KOMMISSION BEI JULIUS SPRINGER IN BERLIN\\[.15in]
1927.
\end{center}
\clearpage\SourceLeaf{3}\NoSourceHead
\begin{center}
\vspace*{2.3in}
{\Large CARL FRIEDRICH GAUSS WERKE}\\[.5in]
{\large BAND XI\,{\normalsize 1}.}
\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{4}\NoSourceHead
\begin{center}
{\Huge CARL FRIEDRICH GAUSS}\\[.45in]
{\fontsize{40}{46}\selectfont\bfseries WERKE}\\[.6in]
{\large \textls[100]{ELFTEN BANDES ERSTE ABTEILUNG.}}\\[.6in]
\includegraphics[width=2.1in]{orig_XI1_s0004_portrait.png}\\[.7in]
{\footnotesize HERAUSGEGEBEN}\\[.12in]
{\scriptsize VON DER}\\[.12in]
{\large GESELLSCHAFT DER WISSENSCHAFTEN}\\[.12in]
{\scriptsize ZU}\\[.12in]
{\Large \textls[400]{GÖTTINGEN.}}\\[.15in]
{\large IN KOMMISSION BEI JULIUS SPRINGER IN BERLIN.}\\[.15in]
{\large 1927.}
\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\pdfbookmark[0]{PHYSIK. NACHTRÄGE ZU BAND V.}{de-div-6-0}\hypertarget{de-div-6-0}{}\zlabel{de-div-6-0}\SourceLeaf{6}
\begin{center}
\vspace*{2.5in}
{\Large PHYSIK.}\\[.45in]
{\large NACHTRÄGE ZU BAND V.}
\end{center}
\HistoricalFoot{XI.}{1}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\pdfbookmark[0]{[MECHANIK, MASS UND MESSEN.]}{de-div-8-0}\hypertarget{de-div-8-0}{}\zlabel{de-div-8-0}\SourceLeaf{8}
\begin{center}
{\Large [MECHANIK, MASS UND MESSEN.]}\\[1.3em]
{\large [AMTLICHE BERICHTE.]}\\[1.3em]
[I.]\\[.7em]
BERICHT ÜBER DIE HERSTELLUNG DER HANNOVERSCHEN\\
NORMALFÜSSE.
\end{center}
\noindent\hspace*{\parindent}Da ein einzelner Fuß eine viel zu geringe Länge ist, um sich als
Normalmaß zu eignen, habe ich es vorgezogen, die Länge von zwei Fuß
zu realisieren, wobei zugleich der Umstand, dass diese Länge nach der gesetzlichen
Bestimmung genau 23 englischen Zoll entsprechen soll, eine nicht
unbedeutende Erleichterung bot.

Das englische Maß war durch einen von \textsc{Dollond} in London
1828 aus gehämmertem Messing verfertigen Yard mit 6 zusätzlichen Zoll gegeben,
der also insgesamt \(3\frac{1}{2}\) englische Fuß maß. Vor der Ablieferung war dieser
Maßstab von Hauptmann \textsc{Kater} mit dem englischen Yardnormal
verglichen worden. Dieses wurde bekanntlich seitdem beim Brand des englischen Parlamentsgebäudes
vernichtet, doch sind mehrere mit größter Genauigkeit
verglichene Kopien davon noch vorhanden. Dieser Vergleich bezog sich jedoch
nur auf die gesamte Länge des Yards auf dem Maßstab von \textsc{Dollond}, das heißt auf
die Strecke zwischen dem 0-Strich und dem 36-Zoll-Strich, die
sich als um \(\frac{27}{100{,}000}\) des englischen Zolls kürzer erwies als das Yardnormal.
In solchen Hunderttausendsteln des englischen Zolls werde ich
auch alle in diesem Bericht vorkommenden Angaben ausdrücken.
\HistoricalFoot{}{1\textsuperscript{*}}

\clearpage\SourceLeaf{9}\HistoricalHead{4}{L}{PHYSIK, AMTLICHE BERICHTE.}
Zum erwähnten Unterschied von 27 Teilen muss
hier noch eine Erläuterung hinzugefügt werden. Er entspricht etwa der Dicke
eines feinen Spinnenfadens und gibt zugleich ungefähr an, mit welcher
Genauigkeit ein geschickter Handwerker mithilfe der Anreißvorrichtung ein
gegebenes Maß kopieren kann, während bei der anschließenden \textls[120]{Prüfung} oder,
was dasselbe ist, beim Vergleich zweier fertig vorliegender Maße mit
einem guten Komparator zwar eine bedeutend höhere Genauigkeit möglich
ist, ohne dass sich jedoch jemals \textls[120]{ein einzelner Teil} garantieren lässt.
Bei der \textls[120]{ersten} Tätigkeit hingegen (der mechanischen Arbeit) kann der
Handwerker nur dadurch eine höhere Genauigkeit erreichen, dass er unermüdlich
die als noch nicht hinreichend genau befundenen Endstriche immer wieder abschleift
und durch neue Versuche ersetzt, bis schließlich ein Versuch
zufriedenstellend gelingt. Doch der große Zeitaufwand, den gerade die
jedes Mal erforderlichen Prüfungen selbst mit sich bringen, muss dem natürlich eine Grenze
setzen, zumal für gewöhnliche Zwecke solche
kleinen Unterschiede zu vernachlässigen sind, während für die höchsten
Genauigkeitsanforderungen die genaue \textls[120]{Kenntnis der Größe} des verbliebenen
Unterschieds ebenso gut ist wie eine ganz vollkommene Gleichheit.

Wären nun die einzelnen Zollabschnitte, in die der Yard von \textsc{Dollond} eingeteilt
ist, untereinander vollkommen gleich, so wäre zur Herstellung des genauen
hannoverschen Doppelfußes nichts weiter nötig gewesen, als seine Länge
um \(17\frac{1}{4}\) Teile größer zu machen als die Länge von 23 solcher Zollabschnitte,
und mir selbst hätte dann nur die Aufsicht über die erwähnten
Prüfungen mit dem Komparator oblegen. Da aber diese vollkommene
Gleichheit eine völlig unzulässige Voraussetzung war, musste ich
mich zuvor der langwierigen Arbeit unterziehen, die bestehenden Unterschiede
zwischen den einzelnen Zollabschnitten mit größtmöglicher Genauigkeit zu ermitteln. Die
Hauptergebnisse dieser Arbeit führe ich hier an.

1. Die Entfernung zwischen dem 0-Strich und dem 4-Zoll-Strich erwies
sich als um 25,5 Teile kleiner, die Entfernung zwischen dem 32-Zoll-Strich
und dem Endstrich, also dem 36-Zoll-Strich, hingegen als um 13,6 Teile größer
als ein Neuntel des ganzen Yards von 0 bis 36 Zoll.

2. Der Abstand zwischen dem 0-Strich und dem 9-Zoll-Strich erwies
sich als um 19,1 Teile kleiner, hingegen der Abstand zwischen dem 27-Zoll-Strich
\clearpage\SourceLeaf{10}\HistoricalHead{5}{R}{ÜBER DIE HANNOVERSCHEN NORMALFÜSSE.}
\noindent und dem Endstrich als um 11,5 Teile größer als ein Viertel des ganzen
Yards.

Hieraus ergibt sich die Folge, dass

1. der Abstand zwischen dem 4-Zoll-Strich und dem 27-Zoll-Strich um
14 Teile,

2. der Abstand zwischen dem 9-Zoll-Strich und dem 32-Zoll-Strich um
5,5 Teile größer ist als \(\frac{23}{36}\) des ganzen Yards oder als 23 Zoll davon
sein würden, wenn alle 36 vollkommen gleich wären.

Der wahre hannoversche Doppelfuß muss demnach um 3,25 Teile
länger ausgeführt werden als der erste Abstand (von 4\textsuperscript{z}—27\textsuperscript{z}) oder um 11,75
Teile länger als der zweite Abstand (von 9\textsuperscript{z}—32\textsuperscript{z}).

Diese beiden Möglichkeiten, von denen man eine wählen oder auch beide
zugleich bei den Prüfungen nutzen konnte, sind die einfachsten unter allen
Kombinationen, die sich sonst noch hätten bilden lassen.

Der Mechaniker \textsc{Meyerstein} begann daraufhin mit der Anfertigung der Normalmaßstäbe,
zunächst aus gegossenem Messing. Sie mussten aber
wieder verworfen werden, da sich zeigte, dass ihre Oberflächen keine so
feine Bearbeitung zuließen, wie sie hier erforderlich war. Deshalb wurden andere
aus gehämmertem Messing angefertigt, die, weil es dieses nicht in der für einen Maßstab
nötigen Dicke gibt, in dickere Stücke aus gegossenem
Messing mit einer Nut eingesetzt werden mussten. Diese Konstruktion, die
sich bei unmittelbarer Betrachtung deutlicher erschließt als aus einer Beschreibung,
findet sich übrigens in genau derselben Form beim Yard von \textsc{Dollond} und bot daher
auch den Vorteil, dass die Wärmeausdehnung bei allen drei
Maßstäben als verhältnismäßig gleich angesehen werden durfte, wenn man
nur genau darauf achtete, dass sie bei allen Arbeitsgängen stets
dieselbe Temperatur hatten. Ohne diesen Umstand äußerst sorgfältig zu berücksichtigen,
wäre an übereinstimmende Ergebnisse bei diesen heiklen Arbeitsgängen
gar nicht zu denken gewesen.

Der Mechaniker \textsc{Meyerstein} bemühte sich nun, die genannten Bedingungen beim
Anbringen der Endstriche so genau zu erfüllen, wie es das feinmechanische
Handwerk erlaubt. Nach mehreren als noch nicht ganz ausreichend beurteilten Versuchen
gelang schließlich bei jedem Maßstab einer mit solcher Genauigkeit, dass ich glaubte, es dabei
belassen zu müssen. Die späteren endgültigen, bei jedem der beiden
\clearpage\SourceLeaf{11}\HistoricalHead{6}{L}{PHYSIK, AMTLICHE BERICHTE.}
\noindent Maßstäbe auf 40—50 Vergleichen beruhenden Prüfungen ergaben, dass
der für den Versand nach Hannover bestimmte und deshalb \textls[120]{schon vorher}
mit No. I bezeichnete um 5 Teile und der andere, der zur Hinterlegung bei der
Sozietät bestimmt und im Voraus mit No. II bezeichnet war, um \(2\frac{1}{2}\) Teile
zu lang geraten sind. Diese Unterschiede dürfen nach dem, was oben bemerkt
wurde, als völlig vernachlässigbar gelten. Wäre die Nummerierung
nicht schon im Voraus eingraviert gewesen, hätte ich, da der zweite zufällig
noch etwas genauer geraten ist, die Zuordnungen vertauscht. Es ist
mir übrigens kein Beispiel bekannt, in dem ein Handwerker bei einer ähnlichen Arbeit
eine größere oder auch nur eine ebenso große Übereinstimmung erreicht
hätte.

Schließlich ist noch anzumerken, dass die Halbierungen und die
Unterteilung des ersten Fußes in einzelne Zoll mit ebenso großer Sorgfalt
vom Mechaniker \textsc{Meyerstein} vorgenommen wurden,

und dass beim hannoverschen Normalmaß ebenso wie beim
englischen die Temperatur von \(62^{0}\) \textsc{Fahrenheit} oder \(13\frac{1}{3}^{0}\) \textsc{Reaumur} als
Bezugstemperatur anzusehen ist, das heißt, dass unter dem hannoverschen Fuß
die Hälfte der Länge verstanden wird, die der physische Maßstab
bei dieser Temperatur realisiert.

\medskip\noindent\hspace*{\parindent}Göttingen 27. Januar 1841.\hfill /: unterzeichnet :/\quad C. F. \textsc{Gauss}.

\bigskip\noindent\hfill\begin{minipage}{.66\linewidth}
\small\setlength{\parindent}{1.2em}
\indent Die Übereinstimmung dieser Abschrift mit dem Original
wird hiermit bescheinigt.

Hannover, den 13. April 1841.

\begin{center}gez. \textsc{Bening}, Kanzleirat.\end{center}
\end{minipage}
\vspace{2em}
\begin{center}\rule{1.25in}{.3pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\SourceLeaf{12}
\begin{center}
[II.]\\[.7em]
BERICHT ÜBER DIE ART, WIE DIE HANNOVERSCHEN NORMAL-\\
PFUNDE HERGESTELLT WURDEN.\\[1em]
\textbf{Allgemeine Vorbemerkung.}
\end{center}
\noindent\hspace*{\parindent}Zwei Gewichtsstücke sind nur dann als gleich zu betrachten, wenn sie
gleiche Mengen wägbarer Masse enthalten; wäre es möglich, Wägungen
im Vakuum durchzuführen, dann würden zwei gleiche Gewichtsstücke
auf der Waage einander das Gleichgewicht halten. Bei der
Wägung in der Luft verliert bekanntlich jeder Körper so viel an Gewicht,
wie die von ihm verdrängte Luft wiegt. Dieser Gewichtsverlust hätte auf das Gleichgewicht
keinen Einfluss, wenn jedes der beiden Gewichtsstücke gleich viel verlöre.
Da dieser Gewichtsverlust aber vom Volumen, das jeder
Körper einnimmt, und damit bei gleicher Masse von der
Dichte abhängt, \textls[120]{erscheinen} in Wirklichkeit gleiche, aber in ihrer Dichte
unterschiedliche Körper auf der Waage als ungleich. Umgekehrt folgt aus dem Gleichgewicht
auf der Waage noch nicht, dass die Gewichte gleich sind, oder
vielmehr: Daraus folgt, dass die Gewichte ungleich sind, wenn man weiß,
dass sie unterschiedliche Dichten haben. Daraus ergibt sich, dass
alle Vergleichswägungen, bei denen hohe Genauigkeit verlangt wird, zunächst
einer \textls[120]{Umrechnung} auf das Vakuum bedürfen, wofür die Kenntnis der
Dichten der gewogenen Körper die erste Voraussetzung ist. Außerdem
muss, wo immer es auf Genauigkeit ankommt, die jeweilige Dichte
der Luft anhand der Barometer- und Thermometerwerte angemessen berücksichtigt
werden.

Für die Bedürfnisse des gewöhnlichen Geschäftsverkehrs sind diese Unterschiede zwar
\clearpage\SourceLeaf{13}\HistoricalHead{8}{L}{PHYSIK, AMTLICHE BERICHTE.}
\noindent als völlig unerheblich anzusehen, doch für anspruchsvollere wissenschaftliche
Zwecke oder für die Herstellung von Normalgewichten kommt es nicht infrage,
diese Unterschiede zu ignorieren: Sie müssen so genau berücksichtigt werden, wie es die zur
Verfügung stehenden Hilfsmittel erlauben. Zwei Pfunde von
genau gleicher Masse, eines aus Platin, das andere aus Messing,
müssen auf der Waage in der Luft als ungleich erscheinen, das erste um
40—45 Milligramm schwerer als das zweite. Umgekehrt ist ein Platinpfund,
das einem Messingpfund auf der Waage genau das Gleichgewicht hält,
tatsächlich um 40—45 Milligramm leichter; ja, es ist klar, dass
dasselbe Platinpfund, das in Luft von einer bestimmten Dichte dem
Messingpfund gleich erschien, diesem ungleich erscheinen wird, wenn die
Wägung in Luft von einer anderen Dichte erfolgt. Die Waage für
sich allein, ohne Umrechnung auf das Vakuum, liefert also, wenn die gewogenen
Körper unterschiedliche Dichten haben, unterschiedliche Ergebnisse:
andere an einem höher gelegenen Ort, andere an einem tiefer gelegenen usw.
Diese Umrechnung auf das Vakuum wird daher überall, wo Genauigkeit
verlangt wird, als selbstverständliche Bedingung angesehen.
Dies gilt aber natürlich nicht nur für Gewichtsstücke aus
verschiedenen Metallen, sondern auch, wenngleich in geringerem Maße, für
solche, die aus demselben oder vielmehr aus gleich bezeichnetem Metall
bestehen. Messing z. B. variiert in seiner Dichte so stark, dass zwei
Messingpfunde gleicher Masse auf der Waage einen scheinbaren Unterschied von 5 Milligramm
zeigen können. Bei Messing ist das umso weniger überraschend,
als es eine Mischung aus zwei Metallen ist. Ähnliches zeigt die Erfahrung aber
auch bei Gewichtsstücken aus Platin, vermutlich nur infolge der unterschiedlichen
chemischen Reinheit.

Wenn demnach für die genaue Nachbildung eines gegebenen Gewichtsstücks
entsprechend seiner tatsächlichen Masse oder für den genauen Vergleich
zweier Gewichtsstücke miteinander die rechnerische Umrechnung der vorgenommenen Wägungen
auf das Vakuum notwendig ist, ist klar, dass dazu
eine genaue Kenntnis der Dichte unerlässlich ist.
Um diese Kenntnis zu gewinnen, ist die Wägung in destilliertem Wasser das
einzige Mittel, das nur unter selten vorkommenden Bedingungen durch
ein anderes Verfahren teilweise ersetzt werden kann.

\clearpage\SourceLeaf{14}\HistoricalHead{9}{R}{ÜBER DIE HANNOVERSCHEN NORMALPFUNDE.}
Es darf hier nun nicht verschwiegen werden, dass in dieser Hinsicht
sowohl der französischen als auch der preußischen Kommission, die das französische
beziehungsweise das preußische Gewichtssystem festgelegt haben, vorzuwerfen ist,
dass sie es versäumt haben, bei den Gewichtsstücken, die als gesetzliche
Normaleinheiten hinterlegt sind, zuvor die Dichte direkt
und genau zu bestimmen. Im Nachhinein ist dies nicht mehr zulässig, weil zu befürchten ist,
dass diese Urgewichte durch eine Wägung im Wasser eine wenn auch
geringe, so doch dauerhafte Veränderung erfahren könnten. Man hätte dies \textls[120]{vorher}
tun sollen, bevor sie endgültig justiert waren und ihnen ein gesetzlicher Status verliehen
worden war. Als Entschuldigung lässt sich anführen, dass man in
jener Zeit, als das französische Maß- und Gewichtssystem festgelegt wurde,
noch nicht ganz so hohe Anforderungen stellte wie heute: Die
Waagen, die man in Paris und Berlin benutzte, zeigten das einzelne Milligramm
kaum mit \textls[120]{Zuverlässigkeit} an, und man gab sich mit der Annahme zufrieden,
Platin sei Platin und Messing Messing. Aus diesem Umstand ergeben sich aber
heute besondere Schwierigkeiten für denjenigen, der
dem heutigen Stand der Hilfsmittel voll gerecht werden will, Schwierigkeiten,
die ich selbst erst im Verlauf der Arbeit in vollem Umfang zu spüren bekam,
während es mir gelang, die dabei benutzte, an sich schon ausgezeichnete
\textsc{Repsold}'sche Waage durch besondere Verbesserungen und eine besondere
Handhabung so weit zu vervollkommnen, dass selbst kleine
Bruchteile eines Milligramms noch zuverlässig festgestellt werden können.

Im folgenden Bericht über die Herstellung der hannoverschen
Normalpfunde habe ich der Kürze halber und um Verwirrung zu vermeiden
die verschiedenen darin erwähnten Gewichtsstücke mit Buchstaben bezeichnet,
die ich hier in einer Übersicht zusammenstelle.
\begin{list}{}{\setlength{\leftmargin}{2.4em}\setlength{\labelwidth}{1.6em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[A.] das französische gesetzliche Normalkilogramm aus Platin, das seit dem
22. Junius 1799 im Reichsarchiv unter vier Schlössern aufbewahrt
und nur in ganz außergewöhnlichen Fällen zugänglich gemacht wird.
Davon stammen alle anderen Kilogrammgewichte als Kopien oder als Kopien
von Kopien oder über noch weitere, gar nicht mehr nachweisbare
Zwischenstufen ab, mittelbar auch das preußische Pfund.
\item[B.] ein Kilogrammgewicht aus Platin, von \textsc{Gambey} angefertigt, im Besitz des Konferenzrats
\textsc{Schumacher} in Altona. Dies ist, wie weiter unten erwähnt
\HistoricalFoot{XI.}{2}
\clearpage\SourceLeaf{15}\HistoricalHead{10}{L}{PHYSIK, AMTLICHE BERICHTE.}
\noindent wird, die zuverlässigste Kopie, die es auf der ganzen Welt
gibt.
\item[C.] ein Kilogrammgewicht aus Messing (in zwei Halbkilogrammstücken), das
ich von \textsc{Repsold} in Hamburg nach B anfertigen ließ.
\item[D.] das preußische Urpfund, das, wenn ich mich nicht irre, beim Ministerium
des Handels und der Finanzen aufbewahrt wird.
\item[E.] eine Kopie von D, die ich 1836 vom Oberbergrat \textsc{Schaffrinsky}
in Berlin anfertigen ließ.
\item[F.] ein preußisch-hannoversches Pfund von \textsc{Repsold} im Besitz des Konferenzrats
\textsc{Schumacher}.
\item[G.] und H. die beiden von \textsc{Meyerstein} angefertigten Normalpfunde, und
zwar H dasjenige, das jetzt nach Hannover geschickt wird, und G das
andere, das in Göttingen bleiben und gemäß der früheren Festlegung
bei der Sozietät der Wissenschaften hinterlegt werden soll.
\end{list}
\HistoricalHead{10}{L}{PHYSIK, AMTLICHE BERICHTE.}
\noindent\hspace*{\parindent}Die Gewichte D—H sind alle aus Messing und vergoldet.

Mit denselben Buchstaben sind diese Gewichte in den Kostenabrechnungen,
soweit sie darin vorkommen, bezeichnet.
\begin{center}\rule{1.35in}{.35pt}\end{center}
\noindent\hspace*{\parindent}Das preußische Urpfund D wurde nach dem ausführlichen, von \textsc{Eytelwein}
in den Abhandlungen der Berliner Akademie der Wissenschaften für 1825 veröffentlichten
Bericht\ so angefertigt, dass man, so genau wie mit den vorhandenen
Hilfsmitteln möglich, 467711 Milligramm, d. h. Millionstel der französischen
Gewichtseinheit, zu realisieren versuchte. Dazu wurden zwei
Kilogrammgewichte verwendet, eines aus Platin, das andere aus Messing. Zwischen
ihnen ergab sich (nach Umrechnung der Wägungen auf das Vakuum) ein Unterschied
von einem Milligramm. Der Berichterstatter erklärt selbst, dass die
in Paris vorgenommenen Vergleiche zwischen diesen beiden Kopien und dem
Original wohl nicht genau genug gewesen seien, um ein einzelnes Milligramm
sicher zu bestimmen. Der genannte Wert von 467711 Milligramm für das ganze oder von
\(238855\frac{1}{2}\) Milligramm für das halbe preußische Pfund (die Kölner Münzmark)
ist als offiziell anzusehen.
\par\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{16}\HistoricalHead{11}{R}{ÜBER DIE HANNOVERSCHEN NORMALPFUNDE.}
Ich hatte also die Wahl zwischen zwei Wegen, um das hannoversche Normalpfund
herzustellen: entweder es so genau wie möglich dem preußischen Urpfund
D in der Masse anzugleichen oder es so herzustellen, dass es möglichst genau
467711 Millionstel der Grundeinheit A entspricht.

Um zunächst den \textls[120]{ersten} Weg zu versuchen, hatte ich durch den Oberbergrat
\textsc{Schaffrinsky} in Berlin das Pfund E anfertigen lassen, das vor
dem Versand von ihm und Professor \textsc{Encke} durch wiederholte
Wägungen am 21. und 23. März 1836 mit dem preußischen Urpfund D verglichen
[wurde]; das Ergebnis war, dass E auf der Waage im Mittel um
ein halbes Milligramm schwerer erschien als D. Obwohl die mir vollständig
mitgeteilten Protokolle auch den Barometer- und Thermometerstand während
der Wägungen enthielten, fehlten doch noch die wesentlicheren Angaben
für die Reduktion auf das Vakuum, nämlich die relativen
Dichten von D und E. Letztere konnte ich nun allerdings selbst durch Wägung
in Wasser bestimmen, sobald mir die nötigen Hilfsmittel zur Verfügung
standen, und das ist später auch wiederholt geschehen.
Was das preußische Urpfund D betrifft, erfuhr ich aber erst jetzt mit
Sicherheit, dass seine relative Dichte gar nicht durch Versuche ermittelt worden war,
dass sie also, genau genommen, \textls[120]{unbekannt} ist. Daraus folgt, dass
unter diesen Umständen keine Kopie von D hergestellt werden kann, bei
der nicht eine Unsicherheit über die Gleichheit der tatsächlichen Massen zurückbleibt,
die bis zu 5 Milligramm betragen kann. Ich musste folglich entweder
auf eine größere Genauigkeit verzichten oder auf dem zweiten Weg zur
ursprünglichen Quelle zurückgehen.

Beim französischen Kilogramm A besteht zwar, wie schon oben erwähnt
wurde, dieselbe anfängliche Ungewissheit über die relative Dichte. Doch
diesem Mangel hat der Konferenzrat \textsc{Schumacher}, der sich mehr als
jeder andere Gelehrte mit dem möglichst genauen Vergleich der verschiedenen
Normalgewichte beschäftigt hat, durch eine wertvolle Arbeit abgeholfen.
Sein eigenes Kilogramm B wurde in Paris, wohin zu diesem Zweck zwei
Reisen unternommen wurden, mit dem Originalkilogramm so sorgfältig wie möglich
verglichen, und zwar nicht nur hinsichtlich des Gewichts auf der Waage, sondern
auch hinsichtlich des Volumens\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{*}) Die Anwendbarkeit dieses Verfahrens beruht darauf, dass die Kilogramme A und B nahezu vollkommene Zylinder sind; bei Gewichtsstücken, die wie das preußische Urpfund D keine so einfache Form haben, ist das Verfahren überhaupt nicht anwendbar.}\endgroup\ mithilfe eines kunstvoll konstruierten, eigens
\HistoricalFoot{}{2\textsuperscript{*}}
\clearpage\SourceLeaf{17}\HistoricalHead{12}{L}{PHYSIK, AMTLICHE BERICHTE.}
\noindent dafür angefertigten Apparats. Durch diese zum Teil in \textsc{Schumachers} Jahrbuch
für 1836 beschriebenen Arbeiten\ wurden nun sowohl die bis dahin unbekannt
gebliebene relative Dichte des französischen Normalkilogramms A als auch das
Verhältnis von \textsc{Schumachers} Kilogramm B zu diesem mit größter Genauigkeit ermittelt.

Ich ließ bei \textsc{Repsold} in Hamburg zwei Halbkilogramme C aus Messing
anfertigen. Der Konferenzrat \textsc{Schumacher} war so freundlich, sie vor
dem Versand durch eine große Zahl von Wägungen mit seinem Kilogramm
B zu vergleichen und mir die Protokolle darüber vollständig mitzuteilen.

Es ist leicht einzusehen, dass die bei der Wahl des zweiten Weges zu
lösende Aufgabe, nämlich]

ein Gewichtsstück so zu justieren, dass seine tatsächliche Masse
\(\frac{467711}{1000000}\) der Masse eines anderen vorgegebenen Gewichtsstücks beträgt, viel schwieriger und zeitaufwendiger
ist als die, bei der es nur darauf ankommt, ein Gewicht einem anderen
anzugleichen. Den größten Zeitaufwand erfordern bei der ersten Aufgabe die
Vorbereitungen, da man sich zunächst selbst einen ganzen Satz von Hilfsgewichten
zusammenstellen und diese alle, vom größten bis zum kleinsten,
mit viel größerer Genauigkeit bestimmen muss, als es bei irgendwelchen
anderen Gelegenheiten nötig ist.

Meine Arbeiten zu diesem Zweck, die mich während des
Herbstes 1836 beschäftigt hatten, musste ich abbrechen, bevor ich endgültige
Ergebnisse erzielt hatte, um zunächst meine ganze Zeit den
Arbeiten zu widmen, die sich auf die Herstellung der Hohlmaße
ebenso wie auf die Herstellung der Medizinal- und Juwelengewichte bezogen.
Diese Umstände, später zahlreiche andere Arbeiten und schließlich auch die Überlegung,
dass es sinnvoll sei, die Herstellung der Normalgewichte bis zuletzt
aufzuschieben, um dabei auch alle inzwischen gesammelten Erfahrungen
nutzen zu können — das war der Grund dafür, dass jene Arbeiten erst im Sommer
1839 wieder aufgenommen werden konnten. Es stellte sich dann aber bald
\clearpage\SourceLeaf{18}\HistoricalHead{13}{R}{ÜBER DIE HANNOVERSCHEN NORMALPFUNDE.}
\noindent das ebenso unerwartete wie unangenehme Ergebnis heraus, dass die Halbkilogramme
C (obwohl sie stets unter Verschluss mit größter Sorgfalt aufbewahrt worden waren und auch
äußerlich keinerlei Veränderung zeigten) in ihrer Masse
\textls[120]{Veränderungen} in den \(2\frac{1}{2}\) Jahren erfahren hatten, die zwar in jeder anderen
praktischen Hinsicht als unerheblich gelten könnten, aber den hier
verfolgten heiklen Zweck insofern vereitelten, als sie mich zwangen,
die Arbeit vom Herbst 1836 ganz zu verwerfen. Die Ursache dieser Erscheinung
kann allerdings nur darin liegen, dass jene
Halbkilogramme C nicht vergoldet sind. Eben deswegen konnte ich mich aber
nun auch auf die völlige Unveränderlichkeit des Satzes von Hilfsgewichten,
den ich 1836 zusammengestellt hatte, nicht mehr verlassen, weil auch diese Hilfsgewichte
aus Messing und unvergoldet waren. Daher war ich gezwungen, mir
zunächst wieder einen neuen Hilfsgewichtssatz zusammenzustellen.

Mir bleibt nun noch, über die Art und Weise, wie ich durch die
von August bis November 1839 ausgeführten Arbeiten die hannoverschen Normalpfunde
endgültig hergestellt habe, zu berichten. Das Kilogramm C hätte unter
den erwähnten Umständen, um als Zwischenglied zu dienen, zunächst erneut
mit dem Kilogramm B verglichen werden müssen. Stattdessen zog ich es vor,
nun das Pfund F als Zwischenglied zu verwenden. Für den Konferenzrat
\textsc{Schumacher} war es ungefähr dieselbe Arbeit, ob er C erneut mit
B vergleichen oder F in Bruchteilen von C bestimmen sollte, da er einen
von ihm selbst mit größter Sorgfalt zusammengestellten Satz von Hilfsgewichten
besitzt, der aus Platin gefertigt ist und daher die größtmögliche Unveränderlichkeit
gewährleistet. Für mich selbst hatte das aber den Vorteil, dass
ich den, wie eben erwähnt, neu zusammengestellten Satz von Hilfsgewichten aus Messing
nur für meine Wägungen in destilliertem Wasser zu verwenden
brauchte.

Zuerst wurde also durch wiederholte Wägungen in destilliertem
Wasser die relative Dichte der verschiedenen hier zu vergleichenden
Gewichtsstücke bestimmt. Dabei ergaben sich folgende Werte:
\begin{center}
\begin{tabular}{@{}rlcl@{}}
für & E & .\quad.\quad. & 8,401109\\
    & F & .\quad.\quad. & 8,074584\\
    & G & .\quad.\quad. & 8,085009\\
    & H & .\quad.\quad. & 8,057088.
\end{tabular}
\end{center}

\clearpage\SourceLeaf{19}\HistoricalHead{14}{L}{PHYSIK, AMTLICHE BERICHTE.}
Anschließend wurden diese vier Pfundstücke durch eine sehr große Zahl
von Wägungen miteinander verglichen, und dann wurde F nach Altona geschickt,
wo der Konferenzrat \textsc{Schumacher} dessen Masse in Teilen des Kilogramms
B ebenfalls durch zahlreiche Wägungen mit größter Genauigkeit bestimmte.
Um nun aber alle Zweifel auszuräumen, ob der Transport die Masse
von F nicht irgendwie verändern könnte, wurde der Versand mehrmals
wiederholt, und weitere, ebenso zahlreiche Wägungen wurden sowohl in Göttingen als auch
in Altona durchgeführt. Auf diese Weise legte das Pfund F den Weg zwischen
den beiden Orten sechsmal zurück und wurde in drei verschiedenen Zeiträumen in
Göttingen mit E, G und H und ebenso oft in Altona mit B verglichen.

Das Ergebnis der 158 Wägungen in Göttingen war, dass (im Vakuum)
\[
\left.\begin{array}{@{}lrl l@{}}
\text{E um}&0{,}025&\text{Milligramm}&\text{leichter}\\
\text{G um}&1{,}483&\text{»}&\text{leichter}\\
\text{H um}&2{,}989&\text{»}&\text{schwerer}
\end{array}\right\}\ \text{ist als F.}
\]
\noindent Das Ergebnis der Wägungen in Altona war dagegen nach allen Reduktionen,
dass die tatsächliche Masse von F 467706,310 Millionstel des französischen Urkilogramms
A beträgt. Die tatsächlichen Massen von E, G, H sind folglich
\begin{center}
\begin{tabular}{@{}lrlr@{}}
E & 467706,285 & Milligramm & ,\\
G & 467704,827 & » & ,\\
H & 467709,299 & » & .
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Durch Einlegen sorgfältig abgeglichener Drahtstückchen, die
6,173 beziehungsweise 1,701 Milligramm wiegen, wurden G und H schließlich auf die gesetzlich vorgeschriebene
Masse von 467711 Milligramm gebracht und damit so genau justiert,
wie es mit der heutigen Technik möglich ist. Es wird natürlich vorausgesetzt, dass
die Köpfe künftig nicht wieder abgeschraubt werden. Um eine anschauliche
Vorstellung davon zu geben, wie klein die letzte Korrektur war, die am
nach Hannover geschickten Pfund H vorgenommen wurde, habe ich meinem Bericht
ein ebenso großes, also 1,701 [Milligramm] schweres Drahtstückchen beigelegt

Es wird nicht ohne Interesse sein, hier noch anzuführen, was sich über
das Verhältnis der wie beschrieben korrigierten hannoverschen Normalpfunde
zum preußischen Urpfund D sagen lässt. Das Pfund E ist zwar
seiner tatsächlichen Masse nach um 4,715 Milligramm leichter als G oder H
(nach der Korrektur durch die Drahtstücke), aber wegen seines deutlich
größeren, oben angeführten spezifischen Gewichts verliert es beim Wägen in der
\clearpage\SourceLeaf{20}\HistoricalHead{15}{R}{ÜBER DIE HANNOVERSCHEN NORMALPFUNDE.}
\noindent Luft weniger als diese, und zwar im Durchschnitt aller durchgeführten
Wägungen: E um 4,027 Milligramm weniger als G und um 4,397 Milligramm
weniger als H. Oder mit anderen Worten: Bei einem mittleren Zustand der
Atmosphäre \textls[120]{erscheint} E auf der Waage um 0,688 Milligramm leichter als
G und um 0,318 Milligramm leichter als H. Da nun E auf der Waage um 0,5 Milligramm
schwerer erschien als D, kann man, soweit man sich auf
die in Berlin vorgenommene Vergleichswägung verlassen und die absolute Unveränderlichkeit
von E seit fast 5 Jahren voraussetzen kann, schließen, dass auf der Waage
G um etwa 1,2 und H um etwa 0,8 Milligramm schwerer erscheinen würden
als das Berliner Urpfund D. Auch in dieser Hinsicht ist also die Übereinstimmung
so groß, wie man sie nur wünschen oder erwarten könnte.

\medskip
\noindent\hspace*{\parindent}Göttingen, 27. Januar 1841.\hfill /: gez. :/\quad C. F. \textsc{Gauss}.
\par\bigskip
\begin{flushright}\begin{minipage}{.66\textwidth}\small
\setlength{\parindent}{1.2em}
Die Übereinstimmung dieser Abschrift mit dem Original wird hiermit bescheinigt.

\medskip Hannover, den 13. April 1841.
\begin{center}gez. \textsc{Bening}, Kanzleirat.\end{center}
\end{minipage}\end{flushright}
\bigskip
\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}
\begin{center}\rule{1.35in}{.35pt}\end{center}
\par\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\SourceLeaf{21}
\begin{center}
{\Large\textls[150]{BRIEFWECHSEL.}}\\[1.5em]
[A.]\\[.8em]
[PRINZIPIEN DER MECHANIK.]\\[1.2em]
[1.]\\[.7em]
\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 27. Januar 1834.
\end{center}
\noindent .\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.
\par\noindent\hspace*{\parindent}Meine Ansicht ist stets gewesen:
\begin{list}{}{\setlength{\leftmargin}{1.5em}\setlength{\labelwidth}{1.2em}\setlength{\labelsep}{.3em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[1)] Dass mit \textsc{d’Alemberts} Grundprinzip als Ausgangspunkt jede Unklarheit
vollständig verschwindet.
\item[2)] Dass ohne dieses Grundprinzip überhaupt keine ausreichende Klarheit zu erreichen
ist.
\end{list}
\noindent Das Grundprinzip selbst lässt sich aber wohl treffender formulieren, als es in den
Lehrbüchern der Mechanik gewöhnlich geschieht. Ich würde es etwa so ausdrücken:
»Wenn ein Kräftesystem einem anderen Kräftesystem
in Bezug auf ein beliebig verknüpftes System materieller Elemente \textls[120]{statisch}
äquivalent ist, so ist es ebendiesem Kräftesystem in derselben Hinsicht auch \textls[120]{mechanisch}
äquivalent.«
\par\noindent .\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.
\par\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{22}\HistoricalHead{17}{R}{GAUSS AN MÖBIUS.}
\begin{center}
[2.]\\[.7em]
\textsc{Gauss} an \textsc{Möbius}.
\par\medskip\rule{\textwidth}{.35pt}\par
{\small [Berichte der mathematisch\,-\,physischen Classe der Königl. Sächsischen Gesellschaft der Wissenschaften zu Leipzig \textbf{31}, 1879, S. 61—64.]}\par
\rule{\textwidth}{.35pt}
\end{center}
\noindent\hspace*{.2\textwidth}Hochgeschätzter Freund!
\par\noindent\hspace*{\parindent}Für Ihr so wertvolles Werk über die Statik sowie für Ihr freundliches
Schreiben danke ich Ihnen aufs Herzlichste. Bei den ständigen
Ablenkungen unserer Festwoche hatte ich gar keine und in den
unmittelbar darauffolgenden Tagen erst wenige Stunden frei und konnte
Ihr Werk eigentlich erst ein wenig durchblättern. Immerhin genug,
um Ihre gewohnte Gründlichkeit und Gediegenheit zu erkennen; ich
sehne mich nach der Zeit, in der ich es mit Muße lesen kann.

Anmerkungen \textls[120]{zu Ihrem Werk} kann ich Ihnen daher jetzt noch gar
keine mitteilen. Um Ihnen jedoch mein Interesse am Gegenstand
selbst zu zeigen, möchte ich eine kleine Bemerkung zum Prinzip der virtuellen Geschwindigkeiten
oder, wie ich lieber sage, zum Prinzip der virtuellen Bewegungen
beifügen, bei der Sie mir aber die flüchtige und ungeordnete
Darstellung nachsehen müssen.

Ich kann nicht leugnen, dass ich mit der Art, wie dieses Prinzip gewöhnlich
dargestellt wird, nicht ganz zufrieden bin; selbst der Begriff der
virtuellen Geschwindigkeiten oder besser der virtuellen Bewegungen scheint
mir nicht so präzise und in sich geschlossen zu sein, wie es wünschenswert wäre.

Ich habe ein paarmal die Gelegenheit genutzt, das großartige Prinzip
in der Form, in der ich es gewöhnlich bei mündlichen Vorträgen darstelle,
zu formulieren, z. B. im ersten Artikel meiner \textit{Theoria generalis figurae
fluidorum}. Das scheint aber wenig beachtet worden zu sein, vermutlich weil
es nur beiläufig vorkommt, ohne dass das Besondere daran eigens hervorgehoben
oder ausführlich begründet wird. Soweit ich mich erinnere, habe ich nur einmal mit Herrn
Prof. \textsc{Dirksen} aus Berlin über \textls[120]{meine} Fassung gesprochen, wobei
\HistoricalFoot{XI{\scriptsize 1}.}{3}
\clearpage\SourceLeaf{23}\HistoricalHead{18}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent ich die Genugtuung hatte, ihn zu überzeugen, was freilich in einer mündlichen
Diskussion leichter gelingt als mit ein paar in der Eile geschriebenen
Zeilen.

Die Bezeichnung \textls[120]{virtuelle} Bewegung scheint mir etwas ungeschickt gewählt
zu sein; sie hat sich aber nun einmal eingebürgert. An der angegebenen Stelle finden Sie meine präzise
Definition des Begriffs. Gäbe es die Bezeichnung nicht schon, wäre vielleicht
\textls[120]{fakultative} Bewegungen eine passendere Bezeichnung, die genauer ausdrückt, \textls[120]{worauf es eigentlich
ankommt}. Doch bei \textls[120]{der Wortwahl sollten wir nicht kleinlich sein}.

Wichtiger aber erscheint mir, dass alle Autoren, auch \textsc{Lagrange}, das
Prinzip enger gefasst haben, als nötig ist. Bei allen Autoren sieht man
die Fessel, die sie in dem engeren Bereich festhält, in dem nur von
solchen Fällen die Rede ist, die sich mit einer einzigen analytischen Formel vollständig erfassen
lassen.

Damit sind aber nicht alle Fälle in der \textls[120]{Natur} erfasst. Dort kommen
ebenso oft Fälle vor, in denen eine einzige analytische Formel [nicht] ausreicht. Ist
es dann nicht ein großer Gewinn, wenn man das oberste Prinzip der Statik
\textls[120]{so} formuliert, dass es die tatsächlichen Fälle in der Natur auf einen Schlag
erfasst?

Ich will mich etwas deutlicher ausdrücken.

Unter den Bedingungen, denen die fakultative Bewegung eines Systems
von Massenpunkten unterliegt, führt man beispielsweise an, dass einer der
Massenpunkte sich nur auf einer bestimmten Fläche bewegen kann, und drückt
das durch eine Gleichung aus usw. In der Natur trifft das aber fast nie zu; vielmehr
ist die \textls[120]{betreffende} Fläche gewöhnlich nur die Oberfläche eines materiellen
Körpers, dessen Undurchdringlichkeit den Massenpunkt \textls[120]{nur} daran hindert, \textls[120]{in}
den Körper einzudringen, aber nicht daran, sich von ihm zu entfernen.

Ein zweites Beispiel wäre, dass zwei Massenpunkte einen unveränderlichen
Abstand voneinander beibehalten müssen. Aber in der Natur ist es
äußerst häufig nur so (wenn sie z. B. durch einen biegsamen
Faden verbunden sind), dass der Abstand nicht größer werden kann, während nichts
verhindert, dass er kleiner wird.

Es ließen sich noch andere Beispiele anführen, bei denen ich mich aber
nicht aufhalten will.

Die gewöhnliche Darstellung schließt nun, für sich betrachtet, alle diese
\clearpage\SourceLeaf{24}\HistoricalHead{19}{R}{GAUSS AN MÖBIUS.}
\noindent in der Natur so häufigen Fälle aus; \textls[120]{meine} Darstellung schließt sie auf einmal
alle mit ein.

Ich muss mich heute auf diese wenigen \textls[120]{Andeutungen} beschränken, aber
\textls[120]{dem Verständigen genügt das}.

Es ließen sich noch mehrere andere Punkte zu den elementaren
Grundlagen der Statik und der Bewegungslehre nennen, die mir in den
üblichen Darstellungen nicht gründlich genug erfasst zu sein scheinen. Allerdings
muss man dabei immer bedenken, zu welchem Zweck und für
welche Leser man schreibt und dass es, wenn die Leser, für die man schreibt,
daran keinen Anstoß nehmen, vielleicht gar nicht ratsam wäre, tiefer einzudringen,
als es ihnen nützt.

Aber für diejenigen, die gern alles vom höchsten und allgemeinsten
Gesichtspunkt aus betrachten, scheint mir in allen Schriften zu wenig auf die
Unterscheidung zwischen absoluten und relativen Räumen eingegangen zu werden.
Man beschränkt sich von vornherein immer nur auf die Phänomene auf unserer als
ruhend betrachteten kleinen Erde, ohne das zu rechtfertigen.
Ich gebe übrigens gern zu, dass es nicht ganz leicht ist, \textls[120]{gleich von vornherein}
alles vom höheren Standpunkt eines über der materiellen Welt
stehenden Geistes aus darzustellen, und dass die Haarspaltereien
der sogenannten Metaphysiker dabei wohl nur eine sehr unzureichende Hilfe bieten.

Verstehen Sie das alles nur so: Ich wollte eine mit Mühe freigemachte
halbe Stunde dazu nutzen, mich mit Ihnen ein wenig über einige Denkanstöße
auszutauschen, wofür nur so wenige Menschen einen Sinn
haben.

Unser Septembertermin wird morgen oder übermorgen wie gewöhnlich
wahrgenommen werden. Aber der nächste Novembertermin soll, da ich Herrn
\textsc{von Humboldt} damit einen Gefallen zu tun glaube, etwas verschoben und etwas
früher abgehalten werden, etwa vom 13.—14. November oder 14.—15. November,
um zu sehen, ob in den berüchtigten Sternschnuppenzeiten erhebliche magnetische
Schwankungen auftreten. Die \textls[120]{genaue} Festlegung des Tages (übrigens
wie üblich von 0\textsuperscript{h} bis 24\textsuperscript{h} Göttinger mittlerer Zeit) habe ich Herrn
\textsc{von Humboldt} \textls[120]{überlassen}, der sie demnächst in den \textls[120]{Zeitungen} veröffentlichen
wird. \textls[120]{Auf jeden Fall} wird das den
Mitwirkenden auch noch eigens per Brief mitgeteilt werden.
\HistoricalFoot{}{3\textsuperscript{*}}

\clearpage\SourceLeaf{25}\HistoricalHead{20}{L}{PHYSIK. BRIEFWECHSEL.}
Behalten Sie in freundlicher Erinnerung
\begin{flushright}Ihren ergebensten\\C. F. \textsc{Gauss}.\end{flushright}
Göttingen, den 29. September 1837.
\par\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{25b}\HistoricalHead{20}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[3.]\\[.7em]
\textsc{Gauss} an \textsc{Olbers}. Göttingen, 31. Januar 1829.
\par\medskip\rule{\textwidth}{.35pt}\par
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, 1910, S. 517 ff.]}\par
\rule{\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad Ich bin dabei auf die Theorie der Kapillarwirkung
zurückgekommen, für deren Behandlung aus einem neuen Blickwinkel
mir schon vor mehreren Jahren besondere Ideen gekommen waren. Die
Theorie scheint mir dadurch erheblich an Einfachheit zu gewinnen und die
Unzulänglichkeit der Theorie von \textsc{Laplace} behoben zu werden. Letztere
ist uns den Beweis des Hauptsatzes, dass der Kontaktwinkel der Flüssigkeit
an der Wand des Gefäßes konstant [ist], d. h. nur vom Verhältnis
der Anziehungskraft, die die Teile des Gefäßes auf die Flüssigkeit ausüben,
zur gegenseitigen Anziehungskraft der Ersteren abhängt, schuldig
geblieben.

Von der erwähnten Eigenschaft habe ich schon seit Jahr und Tag
in der praktischen Astronomie Gebrauch gemacht. Sie wissen, dass ich schon
seit mehreren Jahren den Nullpunkt des Meridiankreises durch Ausrichten auf
den Nadir bestimme, wobei man das von einer Quecksilberfläche
reflektierte Bild des Fadennetzes sieht. Ist hier das Gefäß kleiner als das Objektiv, so geht
offenbar ein Teil des Lichts schon deshalb verloren, ein noch größerer
Teil aber dadurch, dass das Quecksilber aufgrund der Kapillarwirkung selbst in einer
beträchtlichen Entfernung vom Rand merklich von der ebenen Form abweicht
(Abbildung 1 [auf S. 21]). Ich vermeide das, indem ich ein Gefäß verwende,
dessen Innenfläche ich oben konisch, mit einer Verengung nach oben hin,
habe ausdrehen lassen, in einem Winkel von ungefähr \(45^{0}\).

In diesem Gefäß zeigt die Oberfläche des Quecksilbers nicht die geringste
merkliche Konvexität. Man könnte von dieser Idee auch in manchen anderen
Fällen mit Vorteil Gebrauch machen. Man kann übrigens diesen Zweck
\clearpage\SourceLeaf{26}\HistoricalHead{21}{R}{GAUSS AN OLBERS.}
\noindent auch annähernd erreichen, wenn man das Quecksilber in eine sehr flache goldene
Schale gießt oder in eine andere amalgamierbare.
\begin{center}
\GaussFigure{g-001}{\begin{tikzpicture}[x=.0075cm,y=-.0075cm,line width=.55pt,line cap=round,line join=round]
\draw (123,490)--(136,26)--(147,38)--(164,52)--(178,50)--(193,66)--(210,95)--(227,120)--(238,127)--(250,118)--(263,132)--(274,144)--(295,126)--(318,105)--(334,90)--(343,94)--(369,81)--(391,71)--(402,63)--(412,77)--(432,64)--(449,56)--(460,64)--(489,40)--(479,503);
\draw (142,333)..controls (243,369) and (348,380)..(466,345)--(462,439)..controls (349,408) and (238,412)..(138,437)--cycle;
\draw (138,458)..controls (251,428) and (353,433)..(463,463)--(461,496)..controls (338,534) and (244,515)..(138,487)--cycle;
\begin{scope}
\clip (79,605)..controls (220,555) and (350,555)..(522,611)--(501,676)--(91,667)--cycle;
\foreach \y in {574,594,614,634,654,674}{\foreach \x in {65,87,...,535}{\draw[line width=.35pt] (\x,\y)--++(12,-11);}}
\end{scope}
\draw (79,605)..controls (220,555) and (350,555)..(522,611);
\draw (78,681)--(58,583)..controls (55,572) and (68,567)..(74,579)--(91,667)--(501,676)--(527,592)..controls (531,580) and (543,580)..(543,592)--(515,692)--cycle;
\begin{scope}
\clip (745,681)--(745,638)..controls (745,622) and (753,614)..(761,605)--(1182,605)..controls (1197,615) and (1204,629)..(1205,643)--(1205,681)--cycle;
\foreach \y in {614,634,654,674,694}{\foreach \x in {731,753,...,1220}{\draw[line width=.35pt] (\x,\y)--++(12,-11);}}
\end{scope}
\draw (761,605)--(1182,605);
\draw (731,695)--(730,642)..controls (730,613) and (744,600)..(764,583)..controls (774,577) and (780,585)..(772,594)--(755,613)..controls (745,625) and (745,632)..(745,643)--(745,681)--(1205,681)--(1205,643)..controls (1204,626) and (1192,613)..(1173,594)..controls (1164,585) and (1175,575)..(1184,584)..controls (1207,605) and (1217,617)..(1217,646)--(1217,695)--cycle;
\node[font=\small,anchor=north] at (300,735) {Abb. 1.};
\node[font=\small,anchor=north] at (975,735) {Abb. 2.};
\end{tikzpicture}}
\end{center}
\noindent\hspace*{\parindent}Bei diesen Untersuchungen, die sich hier kaum in einem Auszug
wiedergeben lassen, bin ich neulich auf ein neues mechanisches Grundprinzip gestoßen,
das ich Ihnen aber mitteilen will. Bekanntlich verwandelt zwar schon
das Prinzip der virtuellen Geschwindigkeiten die ganze Statik in eine mathematische
Aufgabe, und durch d’\textsc{Alemberts} Prinzip für die Mechanik wird diese
wiederum auf die Statik zurückgeführt. Es liegt daher in der Natur der Sache,
dass es kein neues Grundprinzip geben kann, das nicht seinem Inhalt nach in
diesen beiden enthalten und aus ihnen abzuleiten wäre. Dennoch scheint
mir dadurch nicht jedes neue Grundprinzip wertlos zu
werden. Das Prinzip der virtuellen Geschwindigkeiten ist allerdings unschätzbar,
doch scheint es mir die Besonderheit zu haben, dass es Zustimmung
erst bei näherer Bekanntschaft findet und dass es bei jedem, der es zum
\textls[120]{ersten Mal kennenlernt}, Verwunderung darüber hervorruft, dass die
Natur sich ein Gesetz auferlegt hat, dem man seine Legitimation gewiss
nicht gleich ansieht. Zweitens ist es zwar in der Tat dem natürlichen historischen
Verlauf der Entwicklung der Wissenschaft selbst und der Ausbildung
des Einzelnen (Anfängers) ganz angemessen, dass die Statik der Mechanik
vorausgeht und die Mechanik auf der Statik aufbaut; aber von einem \textls[120]{höheren}
Standpunkt aus betrachtet sollte es, meine ich, doch gerade umgekehrt sein,
da die Statik nichts anderes als ein ganz spezieller Fall der Mechanik ist.

Ich finde nun, dass sich alles in einem höchst einfachen Gesetz zusammen-\clearpage\SourceLeaf{27}\HistoricalHead{22}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent fassen lässt, oder, wenn Ihnen das lieber ist, in zweien, wobei ich ein triviales
vorausschicke:
\par\noindent\hspace*{\parindent}1) Die Bewegung eines \textls[120]{freien} Massenpunkts in jedem unendlich
kleinen Zeitintervall ist aus den einzelnen Bewegungen, die er teils aufgrund
der Trägheit entsprechend seiner zu Beginn des Zeitintervalls vorhandenen Geschwindigkeit
und Richtung, teils aufgrund der einzelnen auf ihn einwirkenden
Kräfte ausführen wird, zusammengesetzt.
\par\noindent\hspace*{\parindent}2) Wenn die Bewegung eines Systems von Massenpunkten nicht
frei, sondern durch wechselseitige Beziehungen oder durch äußere Hindernisse
eingeschränkt ist, so liegen die Positionen, an denen sie sich nach einem unendlich kleinen
Zeitintervall tatsächlich befinden, den Positionen, an denen sie [sich] aufgrund einer freien
Bewegung befinden müssten, \textls[120]{so nahe wie möglich}. Dieses „so nahe wie
möglich“ ist genau so zu verstehen wie bei der Darstellung empirischer Daten,
die zufällige Fehler enthalten. Und zwar: Es seien \(m,m',m''\) usw.
die Massenpunkte; \(p,p',p''\) usw. die Positionen im Raum, an denen sie sich zu Beginn
eines unendlich kleinen Zeitraums befinden; \(q,q',q''\) usw. die Positionen,
an denen sie sich am Ende des Zeitraums befinden würden, wenn sie sich alle frei
bewegen könnten; \(r,r',r''\) usw. die Positionen, an denen sie sich am Ende des Zeitraums
tatsächlich befinden; \(R,R',R''\) usw. \textls[120]{unbestimmte} Positionen, an denen sie sich
unter Einhaltung der Zwangsbedingungen gleichzeitig befinden können
(sodass \(p,p',p''\) usw. ebenso wie \(r,r',r''\) usw. unter das allgemeine
\(R,R',R''\) usw. fallen, nicht aber \(q,q',q''\) usw.); dann ist die Summe
\[
 m(qr)^2+m'(q'r')^2+m''(q''r'')^2+\text{u.s.w.}
\]
\noindent ein Minimum, d. h. die kleinste aller Summen
\[
 m(qR)^2+m'(q'R')^2+m''(q''R'')^2+\text{u.s.w.}
\]

Diese vollkommene Parallele zwischen den Auswegen, die einerseits
die Natur und andererseits der rechnende Mathematiker — beide bei ihrer
jeweiligen Tätigkeit — in Konfliktfällen wählen, hat mir viel Vergnügen
bereitet. Es braucht nicht eigens erwähnt zu werden, dass im Fall des Gleichgewichts
\[
 m(qp)^2+m'(q'p')^2+m''(q''p'')^2+\text{u.s.w.}
\]
\noindent selbst das Minimum ist.
\par\noindent\makebox[\textwidth][s]{.\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .}
\begin{center}\rule{.25\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{28}\NoSourceHead
\begin{center}
[B.]\\[.8em]
[MASS UND MESSEN.]\\[1.3em]
[1.]\\[.7em]
\textsc{Gauss} an \textsc{Olbers}. [Göttingen, 8. Dezember 1817].
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II, 1, 1900, S. 674, 675.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Sehr interessant ist für mich auch die Aussicht auf eine möglicherweise allgemeine
Einführung des französischen Maßsystems. Höchst praktisch finde
ich dieses System, und ich verwende es gern überall und glaube,
dass alles oder das meiste, was man gegen die allgemeine Einführung gesagt hat,
auf Vorurteilen beruht. Nur bei den allergenauesten Messungen, glaube ich,
entstehen durch die Einführung eines \textls[120]{natürlichen} Maßsystems große Schwierigkeiten,
und man muss daneben immer irgendein materielles Maßnormal haben.
Wenn z. B. im Jahr 1900 in irgendeinem Erdteil eine neue Gradmessung
ausgeführt wird, darf man den Wert des Grades nicht in Metern angeben,
weil jede Gradmessung direkt oder indirekt den Zweck hat, den Meter
zu bestimmen; gibt man ihn in Metern an, so bedeutet der Meter nicht
\(\frac{1}{10000000}\) eines Erdquadranten, sondern die Länge desjenigen Stücks Eisen – bei der
und der Temperatur –, die man im Jahr NN dafür hielt und am Ort
NN in dieser Annahme hinterlegte. Es ist also ein unaufhörliches Schwanken.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{29}\HistoricalHead{24}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[2.]\\[.7em]
\textsc{Gauss} an \textsc{Bessel}. Göttingen, 1. April 1827.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Berlin 1880, S. 470.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Mit ungemein großem Interesse habe ich die mir mitgeteilten Nachrichten
über Ihre Pendelversuche gelesen. Wie schwierig ist es doch,
sich über die absolute Größe einer Konstanten, die in den Naturphänomenen
enthalten ist, Gewissheit zu verschaffen! Solange wir das nicht können, solange wir es nämlich nicht mit
derselben Genauigkeit können, scheint es mir höchst unpassend, ein Naturmaß
\textls[120]{in Gebrauch bringen zu wollen}, und \textls[120]{so lange müssen} alle unsere Maße
von einem irgendwo hinterlegten Einzelstück abhängig bleiben. Der \textls[120]{französische}
Meter \textls[120]{sollte} ein Naturmaß sein; doch er hörte auf, es zu sein,
sobald man festlegte, er solle \(493^{\mathrm{l}}{,}296\) usw. betragen; von diesem Augenblick an
war er ein ebenso willkürliches Maß wie jedes andere; man hat dadurch
die Zahl der willkürlichen Maße nur um eins erhöht, und man hätte
voraussehen können, dass die Zeit kommen würde, in der es hieße (wie in \textsc{Puissant} \textit{Instruction
sur l’usage des tables de projection}, 1821, pag. 47), der Erdquadrant sei \textls[120]{nicht}
10000000 Meter, sondern 10000724 Meter. Umso mehr Sorgfalt sollte
man aber auf die Erhaltung der Maße verwenden, die bei Gradmessungen
und bei der Bestimmung von Pendellängen zum Einsatz kamen.
\par\noindent .\ .\ .\ .\ .\hspace{.75em} .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{29b}\HistoricalHead{24}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[3.]\\[.7em]
\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 23. April 1836.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, III, Altona 1860, S. 51.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Da Sie selbst an Ihrer Waage keine Libelle angebracht haben (und auch
nach Ihren Mitteilungen tatsächlich keine brauchen), ist es für Sie vielleicht
nicht uninteressant, wenn ich Sie auf einen, wie mir scheint, wesentlichen Umstand
bei der Verbindung der Libelle mit der Waage aufmerksam
\clearpage\SourceLeaf{30}\HistoricalHead{25}{R}{GAUSS AN SCHUMACHER.}
\noindent mache. Sollten Sie ihn schon früher bedacht haben,
so bitte ich Sie, das Folgende zu überspringen und zu entschuldigen.

Besteht eine solche Verbindung und entspricht also einer auch nur
äußerst geringen Änderung der Neigung des Waagebalkens eine \textls[120]{vergleichsweise}
beträchtliche Verschiebung der Blase, so ergibt sich daraus eine \textls[120]{erhebliche
Änderung des Drehmoments}; die Waage erhält dadurch also
selbst eine größere Empfindlichkeit, die leicht so stark zunehmen
kann, dass die Waage ganz umschlägt oder überhaupt kein stabiles Gleichgewicht mehr
möglich ist. Natürlich werden Sie mir nicht entgegenhalten, dass bei dem
so geringen Gewicht der Luftblase eine Änderung ihres Drehmoments völlig
unmerklich sein müsse; denn genau betrachtet ist es nicht das Drehmoment des
Luftvolumens, sondern das eines gleich großen Spiritusvolumens, von dem hier die
Rede ist.

\noindent\begin{minipage}[t]{.69\textwidth}\setlength{\parindent}{1.2em}\indent
Wenn nämlich die Blase von \(A\) nach \(B\) gewandert
ist, kommt es nicht auf das Produkt \(AB\times\) Gewicht der Luft
in der Blase an. Vielmehr kann man dieses
\end{minipage}\hfill
\begin{minipage}[t]{.28\textwidth}\vspace{-1.4ex}\centering
\GaussFigure{g-002}{\begin{tikzpicture}[x=.0048cm,y=-.0048cm,line width=.5pt,line cap=round]
\begin{scope}
\clip (32,72)--(115,72)..controls (138,128) and (214,128)..(245,72)--(376,72)..controls (407,128) and (468,128)..(499,72)--(592,72)--(592,283)--(32,283)--cycle;
\foreach \y in {76,96,...,296}{\foreach \x in {22,44,...,616}{\draw[line width=.3pt] (\x,\y)--++(12,-11);}}
\end{scope}
\draw (32,72) rectangle (592,283);
\draw (115,72)..controls (138,128) and (214,128)..(245,72);
\draw (376,72)..controls (407,128) and (468,128)..(499,72);
\node[anchor=south,font=\small] at (180,66) {\(A\)};
\node[anchor=south,font=\small] at (438,66) {\(B\)};
\end{tikzpicture}}
\end{minipage}\par\noindent
Gewicht ganz außer Acht lassen und braucht nur zu berücksichtigen, dass durch diese Änderung
so viel Spiritus, wie zuvor in \(B\) war, nach \(A\) gelangt ist. Eine solche
Änderung des Drehmoments ist aber, wie gesagt, vergleichsweise sehr beträchtlich.
Dadurch kommt es unter sonst gleichen Bedingungen umso leichter zum Umschlagen
(die Waage ist in diesem Zustand also völlig unbrauchbar),
\par\noindent\hspace*{\parindent}1) je empfindlicher die Waage ohne Libelle an sich war,
\par\noindent\hspace*{\parindent}2) je geringer ihre Belastung,
\par\noindent\hspace*{\parindent}3) je empfindlicher (je schwächer gekrümmt) die Libelle,
\par\noindent\hspace*{\parindent}4) je größer die Blase.
\par\noindent\hspace*{\parindent}Daraus folgt, dass dieses Mittel zwar bei Waagen für hohe Belastungen
(z. B. je 50 {℔}) ausgezeichnete Dienste leisten kann. Soll aber eine Libelle bei einer
Waage für geringe Belastungen eingesetzt werden, darf die Libelle nicht sehr
empfindlich sein und muss eine kleine Blase haben. Im Übrigen muss die Waage
so konstruiert sein, dass sie vor dem Anbringen der Libelle nur eine sehr geringe
Empfindlichkeit hat. Obwohl gerade die Empfindlichkeit meiner eigenen Waage
zu gering ist, bringt\ doch das Anbringen der kleinsten und
\HistoricalFoot{XI{\scriptsize 1}.}{4}
\clearpage\SourceLeaf{31}\HistoricalHead{26}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent am wenigsten empfindlichen Libellenröhre, die mir zur Verfügung steht,
die Waage trotz der sehr kleinen Blase selbst noch bei einer Belastung mit 500 Gramm in
jeder Schale zum Umschlagen. (Ich hatte die Libelle unter
dem Waagebalken angebracht; sitzt sie \textls[120]{darüber}, kommt es natürlich noch
\textls[120]{leichter} zum Umschlagen.) Da sich die Blase nun ohnehin durch Temperaturänderungen im Laufe
des Wägens ändern kann und jede Änderung der Blase auch den
Ausschlagswert ändern muss, bin ich mir noch nicht sicher, ob bei Waagen
für mäßige Belastungen das Anbringen einer Libelle überhaupt ratsam ist.
Jedenfalls wäre es sehr schwierig, die Konstruktion so zu gestalten, dass
man die Waage wahlweise, heute mit, morgen ohne Libelle, verwenden
könnte.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{31b}\HistoricalHead{26}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[4.]\\[.7em]
\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 14. Mai 1836.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1860, S. 57, 58.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Wenn ich es demnächst möglich machen kann, würde ich es sehr begrüßen,
wenn die Waage auf Dauer hierbleiben könnte, obwohl ich im Augenblick
darüber noch nichts Bestimmtes sagen kann. Sehr lieb wäre es mir
aber in diesem Fall, wenn die Waagebalken eine Einteilung, wenn auch
nicht in einzelne Millimeter, so doch etwa von 5 zu 5 oder von 10 zu 10 Millimetern
hätten. Würde man diese Einteilung durch die Gestaltung der Teilstriche kenntlich machen,
z. B. so, dass etwa von 50 zu 50 Millimetern auffällige Unterschiede
das Zählen erleichtern, könnten eingravierte Zahlen entfallen, die sich ohnehin
wohl nicht mehr gut anbringen lassen. Der Vorteil, eine Einteilung
zu haben, besteht vor allem darin, dass man nicht auf sehr genaue Gewichtssätze mit ganz kleinen
Gewichten angewiesen ist. Herr Prof. \textsc{Weber} hat in diesen Tagen
einen nur sehr groben Versuch mit einem hölzernen Waagebalken durchgeführt, den
er auf einer Teilmaschine eingeteilt und an dessen Teilungsstellen er Nadeln eingesetzt
hat, an denen er mit Kokonfäden ein etwa \(\frac{1}{3}\) Gramm schweres Laufgewicht aufgehängt hat.
Die Ausschläge wurden nach dem Reflexionsprinzip (wie bei meinen
Magnetometern) mit einem Fernrohr am Spiegelbild einer vertikalen Skala
\clearpage\SourceLeaf{32}\HistoricalHead{27}{R}{GAUSS AN SCHUMACHER.}
\noindent beobachtet, das ein am Waagebalken befestigter Spiegel erzeugte. Dabei zeigte
sich die Wirkung des veränderten Drehmoments, je nachdem, ob das Laufgewicht an
der einen oder an einer anderen Nadel hing usw., in äußerst regelmäßiger
Abstufung, sodass Änderungen, die (bei einer Belastung von \(\frac{1}{2}\) Kilogramm
in jeder Schale) nur dem Auflegen eines kleinen Bruchteils eines Milligramms
in der Schale entsprachen, mit Sicherheit zu erkennen waren, obwohl das
Ganze noch nicht einmal durch einen Kasten vor Luftzug geschützt
war, sondern frei hing.

Ohne Herrn \textsc{Repsolds} Waage gesehen zu haben, kann ich freilich nicht
beurteilen, welche Schwierigkeiten dem Anbringen einer Einteilung etwa
im Weg stehen könnten. Der Waagebalken wird wohl kaum Metall für eine
einzige gerade Linie bieten. Dann müsste man sich freilich damit begnügen,
\begin{center}
\GaussFigure{g-003}{\begin{tikzpicture}[x=.008cm,y=-.008cm,line width=.6pt,line cap=round]
\draw (195,712)--(339,604)--(491,713)--(340,826)--cycle;
\draw (188,705)--(204,717) (219,680)--(234,692) (248,660)--(263,672) (276,639)--(291,651) (304,617)--(319,629);
\draw (358,628)--(374,616) (387,648)--(403,636) (414,668)--(430,656) (444,690)--(460,678) (472,712)--(488,700);
\node at (640,713) {oder besser};
\draw (789,713)--(934,600)--(1089,708)--(942,825)--cycle;
\draw (805,737)--(821,725) (833,758)--(849,746) (860,779)--(876,767) (887,800)--(903,788) (914,821)--(930,809);
\draw (949,809)--(965,821) (977,787)--(993,799) (1006,765)--(1022,777) (1034,742)--(1050,754) (1062,720)--(1078,732);
\end{tikzpicture}}
\end{center}
\noindent zwei gegeneinander abgewinkelte gerade Linien zu haben, wobei man dann versuchen muss, den
stumpfen Winkel zwischen den beiden Linien auf andere Weise zu bestimmen. Ist es aber
nicht praktikabel, eine brauchbare Teilung anzubringen, so muss ich freilich
darauf (d. h. auf die Teilung) verzichten und sehen, wie ich mich auf andere
Weise behelfe, etwa durch das Anbringen einer Skala auf einem polierten Glasstreifen
hinter der Waage.\quad .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{32b}\HistoricalHead{27}{R}{GAUSS AN SCHUMACHER.}
\begin{center}
[5.]\\[.7em]
\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 1. Julius 1836.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1860, S. 83, 84.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent\hspace*{\parindent}Bei \textsc{Olufsens} Wägungen in Ihrem J[ahr] B[uch, 1836, S. 244 ff.] habe ich
den M[ittleren] F[ehler] einer Wägung \(=0^{\mathrm{P}}{,}119=0^{\mathrm{mgr.}}{,}565\); die gegen-\HistoricalFoot{}{4\textsuperscript{*}}
\clearpage\SourceLeaf{33}\HistoricalHead{28}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent wärtigen 6 würden, obwohl die Belastung nicht einmal halb so groß ist,
etwa \(0^{\mathrm{mgr.}}{,}8\) ergeben! Ist nun die Pariser Waage so viel besser\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{*}) Ich bestreite jedoch nicht, dass der M. F. aus so wenigen Wägungen gar nicht mit Sicherheit bestimmt werden kann.}\endgroup, oder handelt
es sich um einen mir bisher entgangenen Umstand bei der Handhabung? Ich
brauche wohl nicht zu sagen, dass ich die Messung mit äußerster Vorsicht
durchführe, und zwar:
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\labelwidth}{1.3em}\setlength{\labelsep}{.4em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[1)] Die Waage oder der Tisch, auf dem sie steht, wird gar nicht von der
Sonne beschienen, und es befindet sich auch keine unregelmäßige Wärmequelle
in der Nähe.
\item[2)] Das Abheben und Aufsetzen der Gewichte erfolgt sehr vorsichtig mit
einer Gabel, während die Waage gestützt ist.
\item[3)] Das Hinauf- und Herunterschrauben der Stütze nehme ich \textls[120]{sehr} langsam vor.
\item[4)] Sowohl die Türen der Waage als auch die des Zimmers und natürlich auch die Fenster
sind verschlossen.
\item[5)] Ich beobachte aus einem \textls[120]{anderen} Zimmer mit einem Fernrohr, wozu ich mir
eine ganz bequeme Einrichtung geschaffen habe (Entfernung etwa 20
P[ariser] Fuß).
\end{list}
\par\noindent\hspace*{\parindent}Bis jetzt sehe ich nun keine anderen Erklärungsgründe als die folgenden:
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\labelwidth}{1.3em}\setlength{\labelsep}{.4em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[1)] Die nach dem Ausheben wieder abgesenkte Waage kommt nicht wieder ganz genau
auf dieselbe Stelle der Achatplatte; das
kann allerdings nur insofern einen Unterschied machen, als die Achatfläche
keine \textls[120]{vollkommene Ebene} ist (selbst eine Inklination,
wenn die Fläche wirklich eine Ebene ist, könnte \textls[120]{keinen} Unterschied
machen), und \textls[120]{vollkommen} ist allerdings kein Menschenwerk.
\item[2)] Wahrscheinlicher ist aber wohl eine zweite Ursache: Die
beiden Tragstücke setzen sich beim Absenken nicht wieder ganz genau
auf dieselben Stellen der beiden äußeren Schneiden.
Das macht aber einen Unterschied, wenn die Schneiden nicht absolut
genau gerade, zur mittleren Schneide parallele Linien sind, und
selbst eine \textls[120]{sehr kleine} Abweichung in dieser Hinsicht könnte doch
wohl im vorliegenden Fall merklich werden. Das Verfahren, das (wie
schon gesagt, nach \textsc{Webers} Angaben) die Instrumentenmacher zu diesem Zweck
\clearpage\SourceLeaf{34}\HistoricalHead{29}{R}{GAUSS AN SCHUMACHER.}
\noindent anwenden, ist doch wirklich nur ein sehr grobes, und man muss sich
daher fast wundern, dass die Waagen trotzdem noch so viel
leisten. Ich habe über die Sache ein wenig hin und her nachgedacht und
würde es für das aussagekräftigste Prüfverfahren halten, wenn man
es so einrichtete, dass diese Drahtstücke \textls[120]{für die Prüfung}
zunächst einen beträchtlichen Spielraum längs der Schneide hätten, sodass
man sie z. B. \textls[120]{einmal} weit vorne und dann auch weit
hinten aufliegen lassen könnte, und so lange korrigierte, bis sich bei
beiden Auflagepositionen kein merklich unterschiedliches Ergebnis ergäbe, danach
aber für den tatsächlichen Gebrauch den Spielraum in sehr engen
Grenzen hielte. Was ist Ihre Meinung darüber?\quad .\ .\ .\ .\ .\ .\ .\ .\ .
\end{list}
\HistoricalHead{29}{R}{GAUSS AN SCHUMACHER.}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{34b}\HistoricalHead{29}{R}{GAUSS AN SCHUMACHER.}
\begin{center}
[6.]\\[.7em]
\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 12. Julius 1836.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1860, S. 87.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Müsste ich übrigens eine neue Waage anfertigen lassen, so würde ich
es als eine Verbesserung betrachten, wenn die Tragstücke (an denen die Schalen
oder genauer die Haken mit den Schalen hängen) in ihrem unteren Öhr
eine ziemlich scharfe (zum Waagebalken parallele) \textls[120]{Schneide} hätten, während
sie jetzt abgerundet sind. Das hätte zur Folge, dass die beiden äußeren
Schneiden immer an denselben Stellen tragen. So wie die Sache jetzt ist,
wird bei einer gewissen Drehung der Schalen mit den Haken manchmal eine etwas
weiter vorne, manchmal eine etwas weiter hinten liegende Stelle als
tatsächlicher Auflagepunkt anzusehen sein, was insofern relevant ist, als man
nicht damit rechnen kann, dass die drei Schneiden \textls[120]{genau} parallel zueinander und senkrecht
zum Waagebalken sind.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{35}\HistoricalHead{30}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[7.]\\[.7em]
\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 24. Julius 1836.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1860, S. 100.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Ein wesentlicher Unterschied zwischen meinem Wägeverfahren und dem üblichen
besteht darin, dass ich \textsc{Bordas} Methode aufgegeben habe. Ich verstehe wirklich
nicht, warum man sich in den Fällen daran gehalten hat, in denen man die
größte Genauigkeit verlangt, also \textls[120]{oft} wiederholte Wägungen vornimmt. Es ist
ganz klar, dass, wenn Sie gar nicht tarieren, sondern die beiden zu vergleichenden
Gewichte auf den Schalen vertauschen, ihre Gewichtsdifferenz einen doppelt
so großen Ausschlag hervorruft wie bei \textsc{Bordas} Methode und dass man also mit einer
gegebenen Waage nach meinem Wägeverfahren mit 20 Wägungen genauso
weit kommt wie mit 80 Wägungen nach \textsc{Bordas} Methode (eine doppelt so genaue
Messung hat nämlich bekanntlich das 4fache Gewicht). Welch enormer Gewinn!
Allerdings müssen dabei noch einige Nebenumstände berücksichtigt werden
(die hier zu erwähnen zu. weit führen würde), die aber nicht die geringste
Schwierigkeit bereiten. Bei 32 Wägungen des {℔}, die ich nach \textls[120]{dieser} Methode
vorgenommen habe, war der mittlere Fehler \textls[120]{einer} Wägung nur 0,2 Milligramm,
und es ist mir noch keine einzige vorgekommen, die um ein halbes Milligramm
vom Mittelwert abgewichen wäre.\quad .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{35b}\HistoricalHead{30}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[8.]\\[.7em]
\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 4. Februar 1837.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1860, S. 142, 143.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Zu den Waagen der üblichen Bauart mit drei
Schneiden möchte ich gern noch Ihre und gegebenenfalls Herrn \textsc{Repsolds}
Auskunft über einen Umstand erbitten, den ich geneigt bin, für sehr wichtig
und für eine Hauptursache dafür [zu halten], dass bei ansonsten hervorragenden Waagen
die \textls[120]{wiederholten} Wägungen oft viel größere Unterschiede ergeben, als man
\clearpage\SourceLeaf{36}\HistoricalHead{31}{R}{GAUSS AN SCHUMACHER.}
\noindent angesichts der regelmäßigen Schwingungen und der Genauigkeit, mit der sich jedes Mal
ihr Mittelwert bestimmen lässt, erwarten sollte.

Diese Ursache ist die \textls[120]{Parallelität der Schneiden}. Sind sie nicht ganz parallel, so
wird daraus, dass nach dem Auslösen das Tragstück\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\begin{minipage}{.94\linewidth}\noindent\begin{minipage}[t]{.80\linewidth}\vspace{0pt}\textsuperscript{*}) So nenne ich die Stahlplatte, die auf der Schneide schwebt. Hat
dieses Stück einen bei den Instrumentenbauern gebräuchlichen Namen, so wäre ich Ihnen
für die Mitteilung dieses Namens \textls[120]{sehr} dankbar.\end{minipage}\hfill
\begin{minipage}[t]{.17\linewidth}\vspace{0pt}\centering
\GaussFigure{g-004}{\begin{tikzpicture}[x=.0023in,y=-.0023in,line width=.55pt,line cap=round,line join=round]
\draw (30,30)--(280,37)--(280,75)--(50,68)--(50,190)
 .. controls (52,252) and (88,279) .. (128,306)
 .. controls (171,334) and (215,355) .. (220,398)
 --(204,400)
 .. controls (201,369) and (157,345) .. (119,320)
 .. controls (68,291) and (31,248) .. (30,188)--cycle;
\draw (221,73)--(205,134)--(238,134)--cycle;
\draw (212,408) circle [radius=10];
\draw (189,421) .. controls (192,402) and (215,389) .. (228,409)
 .. controls (248,433) and (217,453) .. (203,471)
 .. controls (188,496) and (200,503) .. (215,498)
 .. controls (226,513) and (235,503) .. (239,486);
\draw (192,547)--(205,507)
 .. controls (212,482) and (223,493) .. (225,518)--(233,552);
\end{tikzpicture}}\end{minipage}\end{minipage}}\endgroup\ nie wieder \textls[120]{genau
so} wie zuvor aufliegt, ein verändertes Drehmoment und damit ein anderes Ergebnis
folgen.

Die \textls[120]{üblichen} Mittel, mit denen die Mechaniker eine solche Parallelität
prüfen, sind aber meiner Meinung nach sehr grob. \textsc{Weber} und \textsc{Meierstein}
sagen mir, dass sie bloß entlang der Schneiden ein und dasselbe entfernte Objekt
anvisieren und daraus auf eine etwaige Divergenz schließen. Ich würde es nicht dem Augenmaß
anlasten, wenn man bei einem so groben Verfahren um mehr als
einen Grad danebenläge.

Mir ist, als hätten Sie mir schon letztes Jahr einmal über diesen
Umstand geschrieben und gesagt, dass \textsc{Repsold} diese Parallelität durch
Messung der Abstände zwischen den Schneiden prüfte. Ich habe alle Ihre aufbewahrten
Briefe vom letzten Jahr erneut durchgesehen, kann aber die betreffende
Stelle nicht wiederfinden. Vielleicht habe ich den Brief verlegt oder verloren.
Jedenfalls verstehe ich so noch nicht, auf welche Weise und mit welchen
Mitteln die Messungen durchgeführt wurden. Ich bitte Sie sehr dringend, mir
darüber vollständige Auskunft zu geben.

Ich bin nämlich vor 8 Tagen auf eine besondere Methode gekommen,
eine solche Parallelität zu prüfen. Um sie \textls[120]{genau} anzuwenden, muss ich erst
einiges dafür anfertigen lassen. Ein grober Versuch ergab aber an \textsc{Repsolds}
Waage eine Divergenz von \(\tfrac{1}{4}\) Grad zwischen der mittleren und der linken Schneide.
Mit den geeigneten Vorkehrungen glaube ich, diese Größe auf
einen kleinen Bruchteil einer Winkelminute genau bestimmen zu können.

Ich würde mein Verfahren gern, sobald ich etwas gründlichere
\clearpage\SourceLeaf{37}\HistoricalHead{32}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent Versuche damit gemacht habe, in unseren g[elehrten] A[nzeigen] bekannt
machen. In der Sozietät habe ich vor 8 Tagen anlässlich einer Vorlesung
von \textsc{Weber} über Waagen verschiedener neuer Bauarten einen
Vortrag gehalten. Doch ich möchte vorher gern die Mittel, die \textsc{Repsold}
verwendet, in allen Einzelheiten kennen.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{38}\NoSourceHead
\begin{center}
[C.]\\[.8em]
[NACHWEIS DER ERDROTATION.]\\[1.2em]
[1.]\\[.7em]
\textsc{Gerling} an \textsc{Gauss}. Marburg, 31. December 1851.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{Das zweite Thema waren die Pendelbeobachtungen im Hinblick auf die
Beobachtungen von \textsc{Foucault}. Die Tatsache an sich wurde hier an meinem
langen Pendel natürlich sofort festgestellt, und ich ärgerte mich nur, dass ich
nicht schon 1842 gleich zwei Visiere angebracht hatte; damals, als ich viele
vorbereitende Versuche (mit \textsc{Börsch}, der gleich darauf fortging) machte, ließ
ich das Pendel im Meridian schwingen und beobachtete im ersten Vertikal.
Hätte ich zugleich ein Visier im Meridian angebracht, so hätte ich die fragliche
Abweichung schon damals bemerkt (die ja auch schon vor 150 Jahren
beim Fallen in Italien gesehen wurde, ohne dass jemand den Grund angab).

Nun habe ich mit \textsc{Knoblauch} zusammen zwar eine Menge Beobachtungen
in meinem Verlies gemacht (während \textsc{Knobl.} in einer Kirche
noch ein zweites Pendel aufbaute, es dem Publikum zeigte und es größtenteils
von seinem Diener beobachten ließ). Ich habe aber in
diese Art von Beobachtungen, bei denen man so nah am Pendel ist, nie wirklich
Vertrauen gehabt und habe deshalb nichts dagegen, diese Art von Beobachtung
aufzugeben. Dazu scheint \textsc{Knobl.} Lust zu haben, denn er wollte seit Ende August
nie mehr mit in den Keller und hat wiederholt darüber geklagt, dass das
inzwischen Beobachtungen geworden sind, mit denen sich schon jeder beschäftigt hat.
\HistoricalFoot{XI1.}{5}
\clearpage\SourceLeaf{39}\HistoricalHead{34}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent Dagegen habe ich eine andere Beobachtungsweise, nämlich meine ursprüngliche, für
die günstigere Jahreszeit und für den erhofften Fall, dass ich unter meinen
Zuhörern einen geeigneten Helfer finde oder dass endlich meine seit 10 Jahren
vorgebrachten Bitten um einen verpflichteten Gehilfen erhört werden, vorbereitet. — Ich
habe nämlich im oberen Zimmer (etwa auf halber Länge) zwei Visiere
und genaue Maßstäbe an den Wänden angebracht. Daraus müssen sich also Form
und Lage der Ellipse ergeben, und sogar die Qualität der Beobachtungen
lässt sich damit überprüfen. Dass nämlich die Ellipse hier \textls[120]{regelmäßig}
entstehen muss, scheint mir schon aufgrund meiner bisherigen Beobachtungen klar.
Dass sie sich entgegen der Richtung der täglichen Bewegung regelmäßig \textls[120]{drehen muss},
scheint mir ebenfalls klar. Inwiefern sich aber Letzteres durch Beobachtungen
nachweisen lässt, ist mir noch nicht klar. — Ebenso behauptet \textsc{Möbius},
\textls[120]{gesehen} zu haben, dass die Bewegung anders gewesen sei, wenn die erste
Anregung im Meridian erfolgte, und wieder anders, wenn das Pendel im ersten Vertikal angeregt
wurde. \textsc{Knoblauch} behauptet, immer dasselbe \textls[120]{gesehen} zu haben, also das
Gegenteil dessen, was \textsc{Möbius} behauptet. — Möglich also, dass sich dabei Begleitumstände mit der
Haupterscheinung vermischen. Deshalb scheinen mir weitere Beobachtungen,
die aber erst zu Wort kommen, wenn sich die jetzigen hektischen Beobachtungen ausgetobt
haben, durchaus noch immer nützlich. — Ich habe m[eines] W[issens]
ziemlich fleißig gelesen, was darüber in den Zeitschriften erschienen ist, und
am meisten hat mich noch das zufriedengestellt, was \textsc{Coombe} im Philosophical
magazine vom Juni II 1851\ schreibt; auch \textsc{Dufour}\ scheint zu glauben, dass
verlässliche Beobachtungen noch fehlen. Von \textsc{Secchi}s Beobachtungen habe ich seit
jener Notiz in den Astron. Nachr.\ nichts mehr gelesen. Aber bei allem
scheint mir noch immer eine klare Definition dessen zu fehlen, was bei der
s[o] g[enannten] Pendelebene das eigentlich \textls[120]{Bleibende} ist.\}
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{40}\HistoricalHead{35}{R}{GAUSS AN GERLING.}
\begin{center}
[2.]\\[.7em]
\textsc{Gauss} an \textsc{Gerling}. Göttingen, 17. Januar 1852.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Es würde mich sehr freuen, wenn Sie Ihre Beobachtungen der Pendelschwingungen
irgendwo ausführlich veröffentlichen und dabei zugleich eine historisch-bibliografische
Zusammenstellung von allem \textls[120]{Wesentlichen} vorlegen wollten, was bisher dazu erarbeitet
worden ist. Ich habe nur hier und da einige dürftige Notizen
gesehen, bin also mit der Sache nur wenig vertraut und scheue die Mühe des
Zusammensuchens, oder vielmehr: Es ist mir unmöglich, für ein solches Zusammensuchen
Zeit aufzuwenden. Mir schien, dass jede theoretische
Behandlung völlig unbefriedigend bleiben müsse, wenn nicht \textls[120]{der Vorgang an
der Aufhängungsstelle} gründlich mitberücksichtigt wird, was nicht leicht
sein dürfte, außer im einfachsten Fall, in dem das Pendel oben mit
einer konischen Spitze auf einer harten Unterlage aufliegt. Eine solche Spitze
lässt sich aber im streng mathem[atischen] Sinn technisch nicht herstellen.
Nehmen Sie zunächst anstelle der Spitze eine prismatische Schneide, so besteht kein
Zweifel, dass die Schwingungen bei einer gewissen Länge der Schneide unverändert
in ein und derselben unveränderl[ichen] Azimutalebene stattfinden werden. Es bleibt
nur die Frage: Bei welcher Länge wird beim fortgesetzten Verkürzen der Schneide
die Rotation der Erde bewirken, dass sich diese
Schneide an einem Ende hebt, sodass das Pendel eine
Zeit lang nur auf dem anderen Endpunkt der Schneide ruht?\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{*}) Denn eine Änderung des Azimuts der Schwingung ist nur auf diese Weise oder durch eine mit Reibung verbundene Verschiebung der Schneide möglich. Daher ist auch die Frage zu beantworten, oder vielmehr ist es die Hauptfrage, bei welcher Schneidenlänge die für die Verschiebung nötige Überwindung der Reibung möglich wird.}\endgroup\ Mir scheinen
die damit zusammenhängenden Probleme nicht ganz einfach; zumindest scheint ihre
Lösung mehr Zeit zu erfordern, als ich ihnen jetzt widmen
kann.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\HistoricalFoot{}{5\textsuperscript{*}}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{41}\HistoricalHead{36}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[3.]\\[.7em]
\textsc{Gerling} an \textsc{Gauss}. Marburg, 15. Februar 1852.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{Über das Pendel schreibe ich ein anderes Mal, so Gott will, ausführlicher.
Vorerst will ich nur auf die \textls[120]{gesicherte Tatsache} hinweisen, dass ein \textls[120]{richtig}
eingespannter Metalldraht die Kugel durch seine Torsion immer so
dreht, dass ihre eigenen Vertikalkreise immer in ihren ursprünglichen Azimuten
bleiben. Ich konnte das bei allen Azimuten der Schwingungsebene,
die sich während der Versuche mitunter um 20, ja um 30 Grad änderte,
bestätigen.\}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{41b}\HistoricalHead{36}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[4.]\\[.7em]
\textsc{Gauss} an \textsc{Gerling}. Göttingen, 28. Februar 1852.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Die mathematische Behandlung der Pendelschwingungen auf der rotierenden
Erde hat die Danziger Naturforschende Gesellschaft, wie Sie aus den A. N. wissen werden,
zum Gegenstand einer Preisfrage gemacht. Das Programm
gefällt mir nicht recht. Erstens ist die Frist zu kurz. Nicht jeder, der dazu
befähigt wäre, kann frei genug über seine Zeit verfügen, um eine in keiner
Weise mechanische Arbeit so schnell abzuschließen, dass sie schon vor Ende
September dieses Jahres eingesandt werden kann. Dann geht nicht klar genug hervor,
wie viel eigentlich verlangt wird. Wenn nur eine Behandlung wie die von \textsc{Lagrange},
lediglich ergänzt um die Auswirkungen der Erdrotation, verlangt wird,
dann lässt schon die Arbeit von \textsc{Plana} nichts zu wünschen übrig und enthält
so subtile Mathematik, dass es gut möglich wäre, dass ein preisgekrönter Bewerber,
der die Arbeit von \textsc{Plana} erst hinterher kennenlernte, nichts als
bittersten Ärger empfände. Die Abhandlung von \textsc{Plana} ist im 13. Band der
\clearpage\SourceLeaf{42}\HistoricalHead{37}{R}{GAUSS AN GERLING.}
\noindent Turiner Denkschriften, 2. Serie, enthalten. Ich habe \textsc{Weber} gebeten,
\textsc{Poggendorff} zu einer möglichst baldigen Übersetzung für seine Annalen zu
veranlassen.

Was die Durchführung der Versuche betrifft, habe ich an eine andere
Methode gedacht, bei der sich das Reflexionsprinzip nutzen lässt. Ich bin
aber nach genauerer Überlegung davon abgekommen, das Pendel mit
einer konischen Spitze auf einer harten Fläche \(S\) aufliegen zu lassen.

\noindent\begin{minipage}[t]{.74\textwidth}\vspace{0pt}\setlength{\parindent}{1.2em}\hspace*{\parindent}Ich stelle mir vor, dass das Pendel an einem eingespannten
Draht hängt, der aber nur etwa 1 Zoll lang und an
seinem unteren Ende fest in eine steife Stange eingelassen ist.
Diese Stange von mäßiger Dicke und Länge trägt unten
das Gewicht, eine Kugel oder vielleicht noch besser eine
Linse mit horizontalem Äquator. Oben an der Stange sitzt
ein Planspiegel, dessen Ebene bei frei herabhängendem
Pendel vertikal steht und zur
Veranschaulichung gedanklich in die Meridianebene gelegt werden kann, wobei die reflektierende
Fläche nach Osten gerichtet ist. Als weitere Verbesserung würde
ich es ansehen, den Spiegel nicht unmittelbar an der
\end{minipage}\hfill\begin{minipage}[t]{.23\textwidth}\vspace{0pt}\centering
\GaussFigure{g-005}{\begin{tikzpicture}[x=.004in,y=-.004in,line width=.55pt,line cap=round,line join=round]
\draw (113,353)--(112,276)
 .. controls (111,213) and (83,178) .. (49,155)
 .. controls (13,130) and (7,94) .. (24,56)
 .. controls (53,-2) and (196,-3) .. (231,49)
 .. controls (267,96) and (246,133) .. (213,157)
 .. controls (178,184) and (153,218) .. (151,277)
 --(150,357)--(144,347)--(139,350)--(136,330)--(128,345)--(122,339)--cycle;
\draw (132,242)
 .. controls (121,196) and (98,169) .. (65,144)
 .. controls (32,119) and (34,88) .. (49,65)
 .. controls (72,32) and (117,39) .. (132,82)
 .. controls (147,39) and (191,35) .. (212,65)
 .. controls (237,99) and (226,125) .. (199,148)
 .. controls (166,176) and (145,204) .. (132,242);
\draw (132,82)--(132,85);
\draw (108,85) rectangle (158,111);
\begin{scope}\clip (108,85) rectangle (158,111);
\foreach \x in {100,110,120,130,140,150,160}{\draw (\x,111)--(\x+22,85);}
\end{scope}
\draw (114,441)--(114,400)--(119,396)--(123,404)--(129,395)--(133,398)--(138,384)--(144,402)--(149,399)--(151,442);
\draw (71,458) .. controls (105,435) and (149,435) .. (194,460)
 .. controls (153,480) and (107,479) .. (71,458);
\draw (71,458) .. controls (111,454) and (158,457) .. (194,460);
\end{tikzpicture}}\end{minipage}
\par\noindent Stange anzubringen, sondern an einem Arm, sodass die Mitte des Spiegels
auf derselben Höhe wie der Aufhängungspunkt liegt. Im Osten steht in geeigneter
Entfernung ein auf den Spiegel gerichtetes Fernrohr, in dem man das
Bild einer \textls[120]{vertikalen} Skala sieht.

Versetzt man nun das Pendel so in Schwingungen, dass die
Schwingungsebene parallel zur Meridian[ebene] (allgemein zur Spiegelebene)
ist, so dreht sich die Spiegelebene nur in sich selbst, und das Skalenbild bleibt völlig
ruhig. Hat sich aber nach einiger Zeit das Azimut der Schwingungsebene
geändert (von SW nach NO), so bewegt sich das Skalenbild im Fernrohr auf und
ab, oder, was dasselbe ist, das Fadenkreuz scheint sich auf der Skala auf
und ab zu bewegen.

\textsc{Weber} hat einen, wenn auch zunächst nur sehr groben, Versuch zur Umsetzung
gemacht. Ich habe seinen Aufbau aber noch nicht selbst gesehen. Denn
zu Fuß komme ich seit \(\tfrac{1}{2}\) Jahr nicht weiter als von der
\clearpage\SourceLeaf{43}\HistoricalHead{38}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent Sternwarte zum Museum und zurück. Nur einmal bin ich bis zum Universitätshaus
gegangen, wobei ich völlig außer Atem geriet. Doch nach dem,
was er mir berichtet, werden bei einem solchen Aufbau
die Versuche, wenn er mit aller Sorgfalt in angemessenen Abmessungen und an einem geeigneten Ort ausgeführt wird,
eine Eleganz gewinnen, an die andere Aufbauten bei Weitem nicht
heranreichen können. Schon bei \textsc{Webers} grobem Aufbau mit einem in geringer
Entfernung nicht fest aufgestellten und oft durch fahrende Wagen gestörten Fernrohr betrug
die Amplitude der Bildbewegung schon nach \textls[120]{einer Minute} etwa
3 Skalenteile oder Millimeter. Es versteht sich: Wenn die ursprüngliche
Bewegung in einem etwas kleineren Azimut (SO nach NW) erfolgt,
tritt gleich zu Beginn eine Auf- und Abbewegung des Bildes auf, die nach
und nach schwächer wird, bis sie in die entgegengesetzte übergeht. Ich
zweifle nicht daran, dass es auf diese Weise möglich sein wird, die Erdrotation schon
nach wenigen Sekunden erkennbar zu machen.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{43b}\HistoricalHead{38}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[5.]\\[.7em]
\textsc{Gerling} an \textsc{Gauss}. Marburg, 6. October 1852.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{Mein Anliegen hinsichtlich des \textsc{Foucault}'schen Experiments besteht
aber noch fort. Ich stelle mir nämlich vor, dass am Erdpol die Pendelebene
im Raum ruht und sich scheinbar in der Horizontalebene innerhalb von \(24^{\mathrm{h}}\) um \(360^{0}\)
weiterdreht, weil sich die Erde darunter um die Vertikale wegdreht. —
Bei der Breite \(\varphi\) dreht sich die Ebene (Quasi-Ebene) der Pendelschwingung scheinbar
um \(360^{0}\mathbin{.}\sin\varphi\). — Zwischen beiden Fällen besteht aber der Unterschied,
dass ich mir im ersten Fall auf einleuchtende und \textls[120]{elementare} Weise erklären
kann, warum es so sein muss (weil die Schwingungsebene oder die gerade
Linie, die den Bogen im tiefsten Punkt tangiert, \textls[120]{konstant im Raum}
bleibt) und mir im zweiten dagegen, da die Schwingungsebene teilweise
mitdreht, die Frage nicht beantworten kann: Was bleibt hier konstant, damit das
scheinbare Zurückbleiben der betreffenden Tangente \(360^{0}\mathbin{.}\sin\varphi\) betragen
kann? — Ich weiß nicht, ob ich Ihnen erzählt oder schon einmal geschrieben
habe, dass die \textsc{Foucault}'schen Experimente mich schon im vorigen Jahr veranlassten,
zu fragen, ob nicht die in allen mir bekannten Fallversuchen vor-
\clearpage\SourceLeaf{44}\HistoricalHead{39}{R}{GERLING AN GAUSS.}
\noindent kommende Abweichung nach \textls[120]{Süden}, die die Theorie dieser Versuche
nicht erklärt, ihren Grund in der während des Falls
stattfindenden Drehung des in der Horizontalebene eingezeichneten Orientierungskreuzes
haben könnte? Ich berechnete für die Fallzeit den Winkel dieser Drehung
und multiplizierte die östliche Abweichung mit dessen Tangens, stellte
aber fest, dass die auf diese Weise berechnete südliche Abweichung viel kleiner war (wenn
ich mich recht erinnere, nur \(\tfrac{1}{5}\) bis \(\tfrac{1}{3}\) der beobachteten).\}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{44b}\HistoricalHead{39}{R}{GERLING AN GAUSS.}
\begin{center}
[6.]\\[.7em]
\textsc{Gauss} an \textsc{Gerling}. Göttingen, 30. December 1852.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Den Apparat für den \textsc{Foucauld}'schen Versuch, von dem ich Ihnen früher
geschrieben habe, will ich anfertigen lassen. Ich hoffe, dass dadurch
das Phänomen in jedem Raum stets schon nach sehr kurzer Zeit deutlich
sichtbar gemacht werden kann. Die Fallversuche nach \textsc{Guglielmini}\
u. a. sind eigentlich wenig geeignet, die Drehbewegungen der Erde erkennbar
zu machen, da sie selbst nach den kostspieligsten Vorbereitungen immer noch
nur äußerst grobe Ergebnisse liefern können. Die Versuche von \textsc{Hook}\ und
selbst die von \textsc{Guglielmini} beweisen eigentlich gar nichts, da bei Letzteren
das Lot erst \(\tfrac{1}{2}\) Jahr nach den Fallversuchen verwendet wurde. Wenn Sie
übrigens sagen, alle Versuche hätten eine Bewegung nach Süden ergeben,
für die die Theorie keine Erklärung habe, verstehe ich das nicht.
\textsc{Benzenbergs} Versuche in Hamburg ergaben zwar eine solche, aber \textit{so}, dass
dieses Ergebnis gar keinen Wert hatte, was er selbst \textit{nicht} verkannte, und
gerade deshalb unternahm er ja die neuen Versuche in einem Schacht im
Bergischen, und diese ergaben keine Abweichung nach Süden, sondern nur
nach \textls[120]{Norden} (s. sein Buch\ p. 425). Aus Anlass Ihrer obigen
\clearpage\SourceLeaf{45}\HistoricalHead{40}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent Äußerung habe ich mir übrigens die \textsc{Reich}'schen Versuche\ wieder angesehen.
Er erhält nach \textls[120]{seiner} Rechnung (p. 46) eine Abweichung nach Süden
von \(4{,}374\) Millimetern mit einem wahrscheinlichen Fehler von \(2^{\mathrm{mm}}{,}700\). Auch
wenn man dies als richtig annimmt, könnte ich doch seinen folgenden Zeilen »Was
die letztere betrifft .\ .\ .\ .\ .\ .\ .\ nach Süden« nicht zustimmen. Bei einem
Ergebnis, dessen absolute Größe nur \(1\tfrac{1}{2}\)mal so groß ist wie der wahrscheinliche
Fehler, darf man nicht sagen, dass sie »noch nicht außer allen Zweifel
gesetzt sei«, sondern nur 1) in dem Fall, in dem man gar nichts weiter darüber
weiß als das Ergebnis der Versuche, — dass sich daraus für die Existenz der Größe
zunächst nur eine mäßige Wahrscheinlichkeit ergibt; 2) in dem Fall hingegen,
in dem \textls[120]{andere} gewichtige Gründe gegen ihre Existenz sprechen, würde ich sagen,
dass man auf das Ergebnis nur wenig geben sollte, und 3) wenn wie hier seit 50
Jahren durch strenge Theorie \textls[120]{bewiesen} ist, dass eine Abweichung nach Süden
überhaupt nicht auftritt, müsste man sagen, dass man gar \textls[120]{nichts} darauf
geben sollte. Was den letzten Teil von \textsc{Reichs} Phrasen betrifft, so finde
ich die Sache ungefähr ebenso sonderbar wie den Umstand, dass alle 3 jetzigen
Kaiser am 2. December ihren Thron bestiegen haben, und zwar \textsc{Franz Josef}
4 Jahre, \textsc{Nicolaus} 27 Jahre früher als \textsc{Nap[oleon]} III (ein Mathematiker könnte
die Sonderbarkeit noch steigern, wenn er die Zahlen so schriebe: \(4=2^2\),
\(27=3^3\)). Mit solchen Fantasiespielen amüsiert man sich zwar, aber niemand
misst ihnen eine ernsthafte Bedeutung bei.

Nun kommt aber noch ein Hauptpunkt. Ich stelle fest, dass \textsc{Reichs} Rechnung
\textls[120]{falsch} ist. Wie er vorgegangen ist, um die obigen Zahlen zu erhalten, weiß ich
nicht. Eine richtige Rechnung ergibt aber statt der Zahlen auf p. 45
\begin{center}
\begin{tabular}{rr}
28,282 & 2,703\\
5,061 & 2,700
\end{tabular}
\end{center}
\noindent folgende:
\par\smallskip\noindent\hspace*{\parindent}Hauptergebnis für die \textls[120]{östliche} Abweichung
\begin{center}
\(28^{\mathrm{mm}}{,}527\),\quad wahrscheinlicher Fehler\quad \(3{,}481\),
\end{center}
\noindent\hspace*{\parindent}Hauptergebnis für die südliche Abweichung
\begin{center}
\(3^{\mathrm{mm}}{,}540\),\quad [wahrscheinlicher Fehler]\quad \(3{,}400\).
\end{center}
\clearpage\SourceLeaf{46}\HistoricalHead{41}{R}{GAUSS AN GERLING.}
\noindent Nach Korrektur der falschen Orientierung erhalte ich daraus:
\begin{center}
\begin{tabular}{@{}lr@{\,}r@{}l@{}l@{}}
Abweichung nach & Osten & 28 & \({}^{\mathrm{mm}}\) & ,605,\\
 & Süden & 2 & \(\phantom{{}^{\mathrm{mm}}}\) & ,874,
\end{tabular}
\end{center}
\noindent Die vermeintliche Abweichung nach Süden ist also noch kleiner als ihr wahrscheinlicher
Fehler.

Wenn Ihrem Brief zufolge Ihr »Wunsch in Bezug auf den \textsc{Foucauld}'schen
Versuch noch immer fortbesteht«, kann ich darauf nur erwidern, dass
meiner Überzeugung nach der Grund dafür, dass Ihnen die Sache unklar ist,
darin liegt, dass Sie die Aufgabe für leichter halten, als sie ist, und erwarten,
dass sie sich durch ein Aperçu (um ein Wort zu gebrauchen, das
\textsc{Göthe} so oft zu seinem Steckenpferd machte) lösen lasse. Zu
dieser Erwartung sind Sie überhaupt nicht berechtigt. Es gibt sehr viele Fälle, in denen
sich durch ein Aperçu ein helles Licht auf eine verwickelte Frage werfen lässt,
aber auch andere, in denen dieses Licht nur ein Irrlicht ist und höchstens die Wirkung
hat, dass sich mancher einbildet, die Sache nun zu verstehen, obwohl
er sich darin eigentlich nur täuscht. Dazu rechne ich den Versuch des
p. \textsc{Schaub} in den A. N. Nro. 838, der kein elementarer Beweis ist, sondern
gar kein Beweis. Der Vorgang im absoluten Raum lässt sich so
vorstellen: Ein materieller Punkt \(A\) wird zu einem festen Punkt \(C\) hin
angezogen, ist aber zugleich gezwungen, von einem dritten Punkt \(B\) immer
in unveränderlichem Abstand zu bleiben: Gesucht ist die Bewegung
des Punktes \(A\) im Raum. Ist nun \(B\) ebenfalls fest und nimmt [man] die
Stärke der Anziehung zu \(C\) hin als konstant und außerdem \(AB\)
als vernachlässigbar gegenüber \(AC\) an, so ist die Aufgabe sehr leicht und fällt
mit der Aufgabe der Pendelschw[ingungen] auf einer nicht rotierenden Erde zusammen.
Sobald man aber annimmt, dass sich \(B\) nach einem gegebenen Gesetz bewegt,
verhält es sich ganz anders: Die Aufgabe ist sozusagen von anderer Art
und sehr schwierig. Sie wird allerdings sehr viel leichter, wenn man
die Bewegung von \(B\) so ansetzt, dass sie gleichförmig auf einem
Kreis verläuft, dessen Ebene durch eine von \(C\) aus gezogene Normale
im Mittelpunkt des Kreises getroffen wird. Der erste Fall liegt vor, wenn der
\HistoricalFoot{XI1.}{6}
\clearpage\SourceLeaf{47}\HistoricalHead{42}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent \textsc{Foucauld}'sche Versuch am Pol durchgeführt wird, der andere bei jeder
anderen geografischen Breite. Wer sich dadurch, dass im ersten Fall die Lösung
so leicht ist, zu der Erwartung verleiten lässt, auch im zweiten
(ganz anders gearteten) Fall ebenso leicht oder fast ebenso leicht zum Ziel
kommen zu können, täuscht sich. Es gibt keinen anderen. Rat, als in der einen
oder anderen Form die strenge Behandlung durchzuarbeiten. \textsc{Planas} Abhandlung
habe ich leider trotz aller Suche noch immer nicht wieder
finden können. Eine andere, im Ganzen ähnliche Behandlung der Aufgabe,
gestützt auf meine Grundformeln in \textsc{Benzenbergs} Buch, hat \textsc{Clausen} in
den Bulletins der Petersburger Akademie vorgelegt, die ich aber auch im
Augenblick nicht genauer nachweisen kann.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{47b}\HistoricalHead{42}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[7.]\\[.7em]
\textsc{Gerling} an \textsc{Gauss}. Marburg, 28. Januar 1853.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{Es hat mich sehr gefreut, zu lesen, dass Sie einen Apparat für die \textsc{Foucault}'schen
Versuche anfertigen lassen wollen. Hoffentlich wird man dann auch
bei den Versuchen selbst mit mehr Ernst und Genauigkeit vorgehen, als es bisher,
wie mir scheint, der Fall war. Was ich früher zu diesem Zweck vorbereitet hatte, und zwar, wie
ich mir schmeichle, gut, ruht nun schon seit über einem Jahr,
da die beiden Voraussetzungen für die tatsächliche Anwendung, ein ständiger Gehilfe,
den ich jederzeit zur Unterstützung herbeirufen könnte, und meine eigene,
seit längerer Zeit mehr oder weniger gestörte, im letzten Jahr aber fast völlig
verlorene innere Ruhe, die für solide Arbeiten unbedingt nötig ist,
mir fehlten.

Ich danke Ihnen sehr für die ausführliche Darlegung,
weshalb sich die Theorie dieser Versuche nicht in einem kurzen Überblick darstellen lässt. —
Sie beantworten im Grunde meine Frage »Was ist dabei als konstant vorauszusetzen?«
so: »Als konstant anzusetzen sind nur die Anziehung in Richtung
\clearpage\SourceLeaf{48}\HistoricalHead{43}{R}{GERLING AN GAUSS.}
\noindent des Mittelpunkts der Erde und der Abstand vom gleichförmig im Kreis
umlaufenden Aufhängepunkt.« Meine Frage geht
eigentlich auf eine ganze Reihe von Darlegungen zurück, die
mehr oder weniger Ähnlichkeit mit der von Ihnen beanstandeten \textsc{Schaub}'schen in
No. 838 [der Astronomischen Nachrichten] haben. Diese Darlegungen zielen
nun darauf ab, Folgendes zu beweisen: Der Winkel, den die aufeinanderfolgenden Lagen
der Mittagslinien durchlaufen, verhält sich zu dem Winkel, den die entsprechenden
aufeinanderfolgenden Lagen der Meridianebene bilden, wie \(\sin\varphi:1\).
Da dies aber nur ein elementarer geometrischer Satz ist, fragte ich, wie
das mit dem \textls[120]{Pendel} zusammenhängt, und weil mir der spezifische Unterschied
zum Fall \(\varphi=90^0\) nicht klar war, drückte ich das so aus:
»Für \(\varphi=90^0\) sagt ihr, die Pendelebene sei konstant. Was ist aber nun als konstant
anzusetzen, wenn \(\varphi<90^0\)? Bevor ihr mir das erklärt, kann ich nicht
einsehen, dass jener geometrische Satz für die Aufgabe genügt.« — Auf \textsc{Hansens},
wie ich sehe, inzwischen in Danzig prämierte Abhandlung\ bin ich sehr
neugierig. Er hat im Herbst 1851 in Gotha mit meinem Kollegen \textsc{Stegmann},
wie ich höre, über das Thema gestritten, und dieser konnte mir damals,
als ich ihm die obige Frage stellte, auch keine Auskunft geben. H.
wird also wohl den von Ihnen aufgezeigten spezifischen Unterschied gebührend
hervorheben. — \textsc{Clausens} Abhandlung habe ich bis jetzt nicht gesehen, werde
aber, sobald ich wieder ausgehen kann, einmal in der Bibliothek danach
suchen.

Der andere Gegenstand, über den Sie mich unterrichten, verpflichtet mich
zu nicht minderem Dank, obwohl ich beschämt feststelle, dass ich bei größerer
Aufmerksamkeit (insbesondere für die Schlebuscher Versuche) doch vielleicht
noch selbst zu der Einsicht gelangt wäre, wie wenig Grund es gibt,
mich den besagten Bedenken anzuschließen. Das ist mir besonders
klar geworden, als ich infolge Ihres Briefes die betreffenden Stellen bei \textsc{Benzenberg}
und \textsc{Reich} wieder nachschlug. — Völlig überraschend war aber der Umstand,
dass \textsc{Reichs} Rechenergebnis sogar als falsch erkannt wurde. — Ich
stelle mir vor, dass es nützlich wäre, wenn Sie auch dies bei Gelegen-\HistoricalFoot{}{6\textsuperscript{*}}
\clearpage\SourceLeaf{49}\HistoricalHead{44}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent heit veröffentlichen ließen, denn es ist gut möglich, dass viele, die wie
ich auf denselben falschen Weg geraten sein könnten, dadurch gewarnt werden.
— Bei dieser Gelegenheit erlaube ich mir noch die Frage: Täuscht mich mein
Gedächtnis (das leider sehr nachgelassen hat), wenn
ich meine, vor ca. 8 Jahren gelesen zu haben, dass auch \textsc{Baily} diese Versuche
wiederholt oder ihre Wiederholung veranlasst habe? — Die Wiederholung der
anderen Versuche von \textsc{Reich} zur Dichte der Erde durch \textsc{Baily} ist mir
ganz deutlich in Erinnerung. — An das andere aber erinnere ich mich nur sehr
vage.\quad .\ .\ .\ .\ .\ .\ .\ \hspace{.6em}.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{49b}\HistoricalHead{44}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[8.]\\[.7em]
\textsc{Gauss} an \textsc{Gerling}. Göttingen, 21. April 1853.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Mein Apparat für die \textsc{Foucauld}'schen Pendelschwingungen ist in den
Hauptteilen fertig; damit wird man in jedem Raum die Wirkungen der
Drehung der Erde um ihre Achse schon in wenigen Sekunden erkennbar machen
können. Es müssen freilich noch mehrere andere Teile hinzukommen.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{49c}\HistoricalHead{44}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[9.]\\[.7em]
\textsc{Gauss} an \textsc{Alexander von Humboldt}. Göttingen, 10. Mai 1853.
\par\smallskip\rule{.72\textwidth}{.35pt}\\
{\small [Briefe zwischen A. v. \textsc{Humboldt} und \textsc{Gauss}, Leipzig 1877, S. 66.]}\\
\rule{.72\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ \hspace{.6em}.\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}In letzter Zeit habe ich mich mit dem Bau eines Apparats
beschäftigt, um die \textsc{Foucauld}'schen Versuche in anderer Form durchzuführen.
Bei diesen Versuchen, so wie sie \textsc{Foucauld} selbst, \textsc{Secchi} u. a. durchgeführt
haben, habe ich es als großen Mangel angesehen, dass dafür ein Raum erforderlich
ist, wie er nur an wenigen Orten zur Verfügung steht. \textsc{Secchi} hat, wenn ich nicht
irre, eine Höhe von mehr als 100 Fuß, \textsc{Foucauld} eines von mehr als 200,
\textsc{Garthe}\ 134 usw. Höhe. Mein Apparat ist in jedem Raum einsetzbar
\clearpage\SourceLeaf{50}\HistoricalHead{45}{R}{GAUSS AN ALEXANDER V. HUMBOLDT.}
\noindent und zeigt schon jetzt nach kurzer Zeit die Wirkung der Erdrotation auf
höchst überzeugende Weise. Ich hoffe aber (da er jetzt noch unvollständig ist), die noch
fehlenden Teile, vielleicht nach und nach, so auszuführen, dass sich das Ganze in höchster
Eleganz und Präzision zeigt.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{51}\NoSourceHead
\begin{center}
[D.]\\[.7em]
\textbf{[VERMISCHTES.]}\\[1.2em]
[1.]\\[.7em]
\textsc{Gauss} an \textsc{Bessel}. Göttingen, 27. Januar 1829.
\par\smallskip\rule{.72\textwidth}{.35pt}\\
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Berlin 1880, S. 488.]}\\
\rule{.72\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Erst seit ganz Kurzem habe ich endlich einmal wieder anfangen können,
an eine wissenschaftliche Arbeit zu denken. Ich habe verschiedene Ideen wieder aufgegriffen, die ich schon vor
langer Zeit hatte und die sich auf eine von der
\textsc{Laplace}schen ganz verschiedene Behandlung der Theorie der Kapillarwirkung
beziehen, und es ist mir bereits gelungen, das meiste von dem, was mir früher
nur als möglich vorschwebte, zu verwirklichen. Ich hoffe, auch mit dem noch
fehlenden Teil schon fertig zu werden und, wenn ich nur nicht zu früh
wieder anderweitig gestört werde, diesen Gegenstand schriftlich auszuarbeiten.
Ich darf wohl hoffen, dass Sie das Ergebnis demnächst nicht ohne Interesse
lesen werden.

Aus diesem Anlass habe ich nun aber auch die beiden Abhandlungen
von \textsc{Laplace} \textit{Th. de l’act. cap.}\ und \textit{Suppl. à la th. de l’act. cap.}\ 
sorgfältiger studiert, als ich es früher getan hatte. Dabei bin ich aber
zu meiner Verwunderung auf etwas gestoßen, worüber ich gern Ihre Ansicht
erfahren möchte, sofern Sie diesen Gegenstand selbst auch zu einem
Gegenstand Ihrer Studien gemacht haben.
\clearpage\SourceLeaf{52}\HistoricalHead{47}{R}{GAUSS AN BESSEL.}
\noindent\hspace*{\parindent}Im Grunde hat \textsc{Laplaces} Theorie zwei Kernpunkte:
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{0pt}\setlength{\topsep}{0pt}}
\item[1)] die Wirkung eines Meniskus auf eine unendlich enge Röhre, die
er auf sehr schöne Weise hergeleitet hat und aus der sich leicht die
Grundgleichung für die Oberfläche ergibt;
\end{list}
\noindent\begin{minipage}[t]{.80\textwidth}\setlength{\parindent}{1.2em}
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{0pt}\setlength{\topsep}{0pt}}
\item[2)] den Satz, dass der Winkel, den die Flüssigkeitsoberfläche
mit der Gefäßwand bildet, konstant ist (bei gleicher Flüssigkeit
und gleichem Gefäßmaterial).
\end{list}
\noindent\hspace*{\parindent}Dieser zweite Satz wird überall in der Abhandlung vorausgesetzt.
\end{minipage}\hfill
\begin{minipage}[t]{.17\textwidth}\vspace{0pt}\centering
\GaussFigure{g-006}{\begin{tikzpicture}[x=1cm,y=1cm,line width=.55pt]
\draw (0,2.1) .. controls (.4,1.99) and (.8,1.99) .. (1.2,2.1) -- (1.2,1.94) -- (0,1.94) -- cycle;
\draw (.60,1.94) -- (.60,0);
\end{tikzpicture}}
\end{minipage}
\par\smallskip
\begin{list}{}{\setlength{\leftmargin}{5.2em}\setlength{\labelwidth}{4em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{.3em}\setlength{\topsep}{0pt}}
\item[pag. 20] »Neigung, die, \textls[120]{wie man gesehen hat}, für
alle Ebenen gleich sein muss«
\item[pag. 23] »und \(\theta'\) ist, \textls[120]{wie man gesehen hat}, eine von diesem
Radius unabhängige Größe«
\item[pag. 14] in der zweiten Abh[andlung] »der Winkel \(\tilde\omega\) ist konstant, wie ich
in der zitierten Theorie \textls[120]{gezeigt habe}«.
\end{list}
\noindent Doch in der ganzen ersten Abhandlung \textls[120]{selbst} finde ich kein Wort, das
dazu dienen kann, dies \textls[120]{zu beweisen}. Es kann also wohl nichts anderes gemeint sein als
die Stelle auf pag. 5 der Einleitung, an der ich aber die Schlussfolgerung, dass die »Ebenen
(um die es geht) gegen ihre Wände gleich geneigt sind«, keineswegs auf befriedigende
Weise begründet finde. Ich gestehe, dass mir dieser \textls[120]{Hauptteil}
von \textsc{Laplaces} Theorie der präzisen mathematischen Begründung des Übrigen
keineswegs ebenbürtig zu sein, sondern eher den Charakter der vagen
Vorstellungen zu haben scheint, die man früher von dem ganzen Phänomen hatte.

Freilich könnte man sagen, dass \textsc{Laplace} diese Lücke in
der zweiten Abhandlung einigermaßen geschlossen hat. Der Vergleich der ersten Methode
zur Behandlung der Kapillarröhrchen mit der anderen, in der zweiten Abhandlung verwendeten Methode
(die doch wohl im Grunde nichts anderes ist als die \textsc{Lalande}sche)
führt auf pag. 18 zu einer Bestimmung des fraglichen Winkels. Aber erstens
ist das doch wohl ein unwürdiger Umweg, und zweitens folgt\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{*}) Auch ließe sich gegen diesen Beweis wohl noch allerlei einwenden.}\endgroup\ die Konstanz
des Winkels daraus nur für den ganz speziellen Fall, dass die Gefäßwände
einen \textls[120]{senkrechten} Zylinder bilden.

Ich wäre Ihnen sehr verbunden, wenn Sie mir Ihre Ansicht dazu
bitte bald mitteilen würden. Es geht aber nicht darum, in welchem
\HistoricalHead{47}{R}{GAUSS AN BESSEL.}\clearpage\SourceLeaf{53}\HistoricalHead{48}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent Maße man diese vage Argumentation auf pag. 5 der Einleitung durch eine eingehendere Untersuchung
in den Rang eines Beweises erheben kann (denn ich selbst bin sogar dieser
Meinung), sondern darum, ob sie Ihrem Eindruck nach \textls[120]{so, wie sie dasteht}, die
berechtigten Anforderungen erfüllt, die der Mathematiker stellt. Die Untersuchungen
auf pag. 44 sqq. liefern für den beabsichtigten Zweck eigentlich gar
kein Ergebnis.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{53b}\HistoricalHead{48}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[2.]\\[.7em]
\textsc{Gauss} an \textsc{Olbers}. Göttingen, 14. Juni 1830.
\par\smallskip\rule{.72\textwidth}{.35pt}\\
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II 2, 1909, S. 544.]}\\
\rule{.72\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Vom \textsc{Herzog von Sussex} hat die Sternwarte vor einiger Zeit ein von
\textsc{Hardy} gefertigtes inverses Pendel erhalten, mit etwa 4-mal so großen
Abmessungen wie das früher von ihm geschenkte (G.G.A., 1820, S. 1866).
Es hat eine beträchtliche Empfindlichkeit, auch wenn \textsc{Hardys} Hoffnung, dass
man damit die Anziehungskraft der Sonne, des Mondes und der Berge messen
oder sichtbar machen könne, teils viel zu optimistisch, teils sinnlos
ist. Bei einer mittleren Stellung der Kugel entspricht ein Ausschlag des
Zeigers von 1 Linie einer Neigung von 24 Bogensekunden, das heißt, die Empfindlichkeit
ist so groß wie die eines 34-mal so langen gewöhnlichen Pendels. Was mich
dabei am meisten interessiert, ist die Genauigkeit, mit der man die Dauer der
Schwingungen bestimmen kann, und die Regelmäßigkeit, mit der sich ihre Dauer
mit der Temperatur ändert. Ich werde weitere Versuche damit
durchführen. Hier sind einige, bei denen der Stand des Th[ermometer]s sorgfältig notiert wurde:
\begin{center}
\begin{tabular}{c|c}
\hline\hline
Therm. & Dauer einer\\
Celsius & Schwingung\\
\hline\hline
\(15^0{,}8\) & \(3^{\mathrm{s}}{,}352\)\\
\(16\phantom{^0}{,}8\) & \(3\phantom{^{\mathrm{s}}}{,}364\)\\
\(18\phantom{^0}{,}2\) & \(3\phantom{^{\mathrm{s}}}{,}378\)\\
\(19\phantom{^0}{,}4\) & \(3\phantom{^{\mathrm{s}}}{,}395\)
\end{tabular}
\end{center}
\clearpage\SourceLeaf{54}\HistoricalHead{49}{R}{ENCKE AN GAUSS.}
\noindent\hspace*{\parindent}Natürlich liegt es nicht daran, dass die Temperaturänderung die Länge der
Stange oder die Dichte der Luft beeinflusst (dieser Einfluss ist so gut wie
unmerklich). Ausschlaggebend ist vielmehr, dass sie die Elastizität der Feder verändert,
und ich glaube, dass man diesen meines Wissens bisher noch nie
quantitativ untersuchten Umstand zur Herstellung einer ganz neuen Art äußerst
empfindlicher Thermometer nutzen können müsste.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{54b}\HistoricalHead{49}{R}{ENCKE AN GAUSS.}
\begin{center}
[3.]\\[.7em]
\textsc{Encke} an \textsc{Gauss}. Berlin, 24. Mai 1842.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{Vor einigen Monaten erhielt ich vom Chef der Artillerie eine Aufforderung,
mich über die Art zu äußern, wie die Versuchsresultate der Artillerie
zu behandeln seien, um einerseits Schusstafeln zu erhalten, die
auch die möglichen Abweichungen angeben, andererseits bei künftigen Versuchen
eine Anleitung zu haben und die Theorie zu vervollkommnen. Es wurde
dabei ausdrücklich bemerkt, dass man wünsche, ich solle von der bisherigen
ballistischen Theorie möglichst keinen Gebrauch machen, da sie sich als ungenügend
erwiesen habe. Als Beispiel waren folgende Zahlen gegeben, die,
wie ich später erfuhr, zu einem 50-pfündigen Mörser, bei dem die Bombe etwa \(8\frac12\) Zoll
im Durchmesser hatte und das Geschoss etwa 6 Kaliber lang war, gehörte.
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c@{\quad}c@{}lrrrrr}
&&&\multicolumn{5}{c}{Elevation}\\
Ladung && \multicolumn{1}{c}{(in Schritten)} & \(1^0\) & \(5^0\) & \(10^0\) & \(15^0\) & \(20^0\)\\
&\smash{\raisebox{-\normalbaselineskip}{\(\left\{\rule{0pt}{3\normalbaselineskip}\right.\)}}& Mittl. Schussweite & \(91{,}2\)&\(290{,}9\)&\(510{,}2\)&\(707{,}6\)&\(864{,}0\)\\
2 {℔} && »\quad Längenabweichung & \(4{,}5\)&\(14{,}7\)&\(14{,}5\)&\(21{,}1\)&\(23{,}5\)\\
&& »\quad Seitenabweichung & \(0{,}5\)&\(1{,}0\)&\(1{,}9\)&\(3{,}7\)&\(3{,}9\)\\[.6em]
&\smash{\raisebox{-\normalbaselineskip}{\(\left\{\rule{0pt}{3\normalbaselineskip}\right.\)}}& Mittl. Schussweite & \(201{,}7\)&\(754{,}2\)&\(1303{,}1\)&\(1729{,}9\)&\(2212{,}0\)\\
5 {℔} && »\quad Längenabweichung & \(14{,}8\)&\(22{,}7\)&\(34{,}3\)&\(26{,}5\)&\(41{,}4\)\\
&& »\quad Seitenabweichung & \(0{,}8\)&\(2{,}9\)&\(12{,}1\)&\(12{,}2\)&\(17{,}2\)\\[.6em]
&\smash{\raisebox{-\normalbaselineskip}{\(\left\{\rule{0pt}{3\normalbaselineskip}\right.\)}}& Mittl. Schussweite & \(358{,}0\)&\(1026{,}8\)&\(1716{,}8\)&\(2319{,}7\)&\(2832{,}4\)\\
{} && »\quad Längenabweichung & \(22{,}1\)&\(19{,}7\)&\(30{,}9\)&\(45{,}9\)&\(38{,}1\)\\
&& »\quad Seitenabweichung & \(0{,}9\)&\(5{,}0\)&\(11{,}3\)&\(17{,}0\)&\(31{,}9\)
\end{tabular}
\end{center}
\HistoricalFoot{XI 1.}{7}
\clearpage\SourceLeaf{55}\HistoricalHead{50}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent Bei jeder Elevation und Ladung wurden 15 Schuss getan. Insgesamt 225
Schuss.

Die mittlere Längenabweichung ist so zu verstehen, dass die Differenz
eines einzelnen Schusses vom Mittel aus allen ohne Rücksicht auf das Vorzeichen
genommen ist und daraus das Mittel gebildet. Ebenso die mittlere Seitenabweichung,
bei der die wirkliche Richtung als mit der mittleren
Schusslinie gleichartiger Schüsse zusammenfallend angenommen ist.

Diese beobachteten Fehler schienen mir verhältnismäßig gering, und sie
sind es wahrscheinlich auch nur dadurch geworden, dass auf die Lage des
Schwerpunktes des Geschosses genau Rücksicht genommen ist. Man bestimmt
jetzt die Lage des Schwerpunktes, indem man die Kugeln auf Quecksilber
schwimmen lässt. Wahrscheinlich hat man bei diesen Versuchen den Schwerpunkt
so gelegt, dass die Linie Schwerpunkt der äußeren Figur und der
Masse mit der Achse des Rohrs zusammenfällt. Bei anderen Lagen ist die
Differenz der Schussweiten ungeheuer. Mir sind Versuche mitgeteilt worden, bei denen
unter ähnlichen Verhältnissen die Schussweite bei unten liegendem Schwerpunkt 838,0
Schritt betrug, bei oben liegendem Schwerpunkt aber 1362,1 Schritt.

Der Versuch, die bisher bekannten ballistischen Formeln mit diesen
Zahlen in Übereinstimmung zu bringen, ist mir nicht geglückt. Wenn man
die Konstante des Widerstandes und die Anfangsgeschwindigkeit aus irgendwelchen
zwei Werten bestimmt, so weichen die übrigen viel zu stark ab. Ich habe
auch eine andere Hypothese versucht, nämlich die Annahme, die mir in
der Natur der Sache zu liegen scheint, dass beim Austreten der
Kugel aus der Mündung der Widerstand geringer ist als in den entfernteren
Teilen der Bahn, insofern man annehmen kann, dass die Luft im gleichen
Sinne wie die Kugel in Bewegung gesetzt wird und somit nicht als ein
ruhendes Medium zu betrachten sei. Indessen hat auch dies nicht zu einem
erwünschten Ziel geführt.

Daher habe ich durch die gewöhnlichen Interpolationsformeln die Bahn
für die dazwischenliegenden Elevationsgrade ergänzt und, um von den Längenabweichungen
einigermaßen Rechenschaft zu geben, die Differentialquotienten
in Bezug auf geänderte Elevation und Ladung numerisch aus den Interpolationsformeln
bestimmt und die mittlere Änderung dieser beiden Elemente bestimmt,
die ausreichen würde, um die Längenabweichungen wiederzugeben. In der
\clearpage\SourceLeaf{56}\HistoricalHead{51}{R}{ENCKE AN GAUSS.}
\noindent Tat zeigt sich dabei, dass man die Längenabweichungen sehr nahe erhält,
wenn man eine mittlere Variation von etwa 3 Minuten bei der Elevation um
\(\frac1{50}\) der Ladung annimmt. Die Seitenabweichungen sind fast ganz der Schussweite
proportional. Außerdem habe ich empfohlen, sich möglichst an die
ballistischen Formeln anzuschließen, um aus ihnen eine Form zu erhalten,
die die Interpolation sicherer mache als die allgemeine Form der \textsc{Taylor}schen
Reihe.

Dieselbe Aufforderung war auch an \textsc{Bessel} ergangen, und sein Gutachten
ist mir jetzt mitgeteilt worden. \textsc{Bessel} verwirft jede Interpolation ganz,
solange man nicht aus der theoretischen Behandlung der Aufgabe eine bestimmte
Form erhalten hat, und äußert sich so, dass die größten Fehler durch
die Interpolation auf dem gewöhnlichen Weg entstehen würden, sodass man
bis zum Erhalt der theoretischen Form jeden Versuch nur als ein einzelnes
isoliertes Faktum betrachten müsse.

Obgleich ich nun glaube, dass dieser Ausspruch vielleicht etwas scharf
abgefasst ist, um die Notwendigkeit, die Theorie zu verstehen, eindringlich
zu machen, da \textsc{Bessel} doch auch als die möglicherweise anzuwendende Form,
wenn man sich diesen Fehlern aussetzen wolle, die gewöhnliche Interpolation
anführt und entwickelt, so hat mich der Ausspruch doch befremdet, weil ich
in der Tat nicht glaube, dass die Gefahr sehr großer Fehler vorhanden
ist, wenn man die Versuche gehörig ausdehnt, auf die Intervalle an den
Grenzen des Anfangs und Endes weniger Gewicht legt und nicht über
die Versuchswerte hinausgeht. Namentlich ist mir aufgefallen, dass er sagt,
die Form der \textsc{Taylor}schen Reihe sei streng nur bei unendlich kleinen Intervallen
anzuwenden.

Da der Gegenstand wahrscheinlich noch mehrfach mir gegenüber erwähnt
werden wird und da es mir in der Tat scheint, als ob die Praxis hier der
Theorie vorausgeeilt ist und die bisherigen Formeln nicht vermögen, innerhalb
der vorkommenden Fehlergrenzen die beobachteten Werte wiederzugeben,
so möchte ich Sie fast ersuchen, hochgeehrtester Herr Hofrat, diesem Gegenstand
einige Augenblicke zuzuwenden und mir freundlicherweise gelegentlich Ihre
Ansicht darüber mitzuteilen. Es werden große Summen auf die Versuche
verwendet, und es wäre nicht unmöglich, dass, wenn eine befriedigende Theorie
\HistoricalFoot{}{7\textsuperscript{*}}
\clearpage\SourceLeaf{57}\HistoricalHead{}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent aufgestellt würde, die Versuche so angeordnet werden könnten, dass das Gesetz
des Widerstandes dadurch ein neues Licht erhielte.\quad .\ .\ .\ .\ .\ .\ .\ .\}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{57b}\HistoricalHead{}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[4.]\\[.7em]
\textsc{Gauss} an \textsc{Encke}. Göttingen, 15. August 1842.
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Für Ihre Mitteilung der Artillerieversuche bin ich Ihnen sehr dankbar.
\textsc{Bessels} Aburteilung ist unstreitig zu schroff. Es gibt ohne Zweifel viele
Fälle, in denen man Beobachtungszahlen, auch ohne sie mit einer Theorie bewältigt
zu haben, mit Nutzen einer Interpolation unterwerfen kann, sofern
man von der wirklichen Zuverlässigkeit aller dieser Beobachtungszahlen eine
völlige Überzeugung hat. Andererseits ist nicht zu leugnen, dass
gerade dieser Überzeugung zumal bei etwas verwickelteren Gegenständen
die volle Lebendigkeit fehlen kann, wenn man nicht ihren Zusammenhang untereinander
mit einer Einsicht in ihre Theorie durchdringt. Ich bekenne, dass die
mir mitgeteilten Zahlen mir doch viele Zweifel an der Zuverlässigkeit, trotz
der Übereinstimmung untereinander, zurücklassen; namentlich scheint es mir gar
nicht denkbar, dass die Schussweite von \(15^0\) bis \(20^0\) Elevation stärker zunehmen
sollte als von \(10^0\) bis \(15^0\), wie es bei 5 Pfund Ladung die mir mitgeteilten
Zahlen ergeben: 1303,1 1729,9 2212,0.

Um sich darüber ein Urteil zu bilden, müsste man alle Details der Versuche
genau kennen. Übrigens gestehe ich, dass es mir scheint, aus Versuchen,
bie \textls[120]{dloss} auf diese Art angestellt werden, könne nicht viel herauskommen.
\par\noindent\begin{minipage}[t]{.42\textwidth}\vspace{0pt}\centering
\GaussFigure{g-007}{\begin{tikzpicture}[x=.008cm,y=-.008cm,line width=.55pt]
\draw (99,382) .. controls (215,237) and (327,85) .. (546,43);
\draw (159,330) -- (211,246);
\draw (250,184) -- (291,139);
\draw (50,426) -- (90,376) -- (105,388) -- (65,439) -- cycle;
\draw (33,451) -- (50,430) -- (59,438) -- (42,459) -- cycle;
\draw (27,465) -- (35,454) -- (41,459) -- (32,470);
\draw (24,465) -- (33,461) -- (37,470) -- (30,476) -- cycle;
\end{tikzpicture}}
\end{minipage}\hfill
\begin{minipage}[t]{.55\textwidth}\vspace{0pt}\setlength{\parindent}{1.2em}
\noindent Man sollte, meine ich, nach Mitteln suchen,
jedem Schuss \textls[120]{mehr} Resultate abzugewinnen
als bloß die Schussweite. Ich
dächte z. B., dass es wohl machbar wäre,
mehrere Tangenten der Trajektorie mit
großer Schärfe zu erhalten, wenn rückwärts
in geeigneter Entfernung Beobachter
mit Höhenmessinstrumenten aufgestellt
wären. Vielleicht ließen sich sogar von
der Seite her brauchbare Beobachtungen
\end{minipage}
\clearpage\SourceLeaf{58}\HistoricalHead{53}{R}{GAUSS AN ENCKE.}
\noindent machen, wenn die Aufstellung der Beobachter und Instrumente geeignet
arrangiert wäre. \textsc{Schumacher} schrieb mir vor 2 Jahren, dass sich in der Sammlung
des russischen Generalstabs in St. Petersburg 155 \textsc{Ertel}sche Theodolite
befinden. Ich weiß nicht, ob der preußische ebenso viele besitzt. Aber
mit einem oder ein \textls[120]{paar Dutzend} Theodoliten würde ich jeden Schuss
verfolgen lassen, und ich dächte, dass sich, wenn man es richtig anfinge, die Trajektorie
in vielen Punkten erfassen lassen müsste. Ich würde nur
stärkere Elevationen verwenden. Ist man einmal Herr der Kurven und
der Bewegungsgesetze, so kann man das Nötige für kleine Elevationen besser
durch Rechnung als durch Versuch finden.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{58b}\HistoricalHead{53}{R}{GAUSS AN ENCKE.}
\begin{center}
[5.]\\[.7em]
\textsc{Gauss} an \textsc{Schumacher}.
\par\smallskip\rule{.78\textwidth}{.35pt}\\
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, Altona 1860, S. 220.]}\\
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Vor einiger Zeit zeigten Sie in den A[stronomischen] N[achrichten]\ an, dass Sie aus England eine Linse erhalten hätten, um die \textsc{Brown}schen
Versuche über das Leben der Materie zu wiederholen. Was ist wohl das Ergebnis
dieser Wiederholung gewesen.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{58c}\HistoricalHead{53}{R}{GAUSS AN ENCKE.}
\begin{center}
[6.]\\[.7em]
\textsc{Schumacher} an \textsc{Gauss}. [Altona,] 30. Dezember 1829.
\par\smallskip\rule{.78\textwidth}{.35pt}\\
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, Altona 1860, S. 221.]}\\
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{Die \textls[120]{Bewegung} aller Materie, d. h. der feinstmöglich zerriebenen Materie,
habe ich \textls[120]{allerdings} gesehen, und ich will Ihnen das Mikroskop dazu
mit der nächsten Post senden, da ich mit dem Einpacken für diese nicht fertig
werden kann.\quad \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\}}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{59}\HistoricalHead{54}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[7.]\\[.7em]
\textsc{Schumacher} an \textsc{Gauss}. Altona, 1830, Januar 5.
\par\smallskip\rule{.78\textwidth}{.35pt}\\
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, Altona 1860, S. 221.]}\\
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent\hspace*{\parindent}\{Anbei erhalten Sie, mein teuerster Freund!
\begin{list}{}{\setlength{\leftmargin}{1.8em}\setlength{\labelwidth}{1.3em}\setlength{\labelsep}{.5em}\setlength{\listparindent}{1.2em}\setlength{\itemsep}{.3em}\setlength{\topsep}{0pt}}
\item[1)] \textsc{Pritshards} Saphirlinse. Sie ist durch einen aufgeschraubten Messingdeckel
verwahrt.
\item[2)] \textsc{Dollonds} Stativ dazu, dessen einfacher Mechanismus keiner Erklärung
bedarf, nebst einem Planglas, um darauf ein Tröpfchen irgendeiner feinstmöglich
zerriebenen, in Wasser aufgelösten Materie zu geben.
\item[3)] Ein Testobjekt, das zu den schwierigsten Proben der Mikroskope gehört.
Es ist eine Schuppe von den Flügeln des gelben Kohlschmetterlings zwischen
Glas und Marienglas. Die Seite mit Marienglas muss natürlich
dem Mikroskop zugewandt sein, weil man sonst wegen der Dicke
des Glases nicht nahe genug herankommen kann.

Sie erscheint \raisebox{-.6em}{
\GaussFigure{g-008}{
}
} aus Längsstreifen zusammengesetzt, die Punkte
haben.
\item[4)] In einer Blechbüchse eine Lösung von Gummigutt in Wasser
zwischen Glas und Marienglas, und durch Ölfirnis luftdicht verschlossen,
den \textsc{Nehus} vor etwa 3 Monaten in London gekauft hat (bei \textsc{Cary}). Es
soll dadurch bewiesen werden, dass durch das Verdunsten des Wassers die
Bewegung der Atome \textls[120]{nicht} hervorgebracht wird, und es hält auch den
Einfluss lokaler Bewegungen durch Temperaturveränderungen mehr ab, als
wenn der Tropfen offen wäre. Obwohl man in London glaubte, diese
Vorrichtung könne die Bewegung der Atome für 14 Tage sichern, so ist
sie noch jetzt an mehreren Stellen ebenso lebhaft darin wie am Anfang.
An anderen Stellen hingegen, die wahrscheinlich eingetrocknet sind, ist
alles tot. Sie werden leicht die lebendigen (oder besser beweglichen)
Atome herausfinden.\quad \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\}}
\end{list}
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\HistoricalHead{54}{L}{PHYSIK. BRIEFWECHSEL.}\clearpage\endgroup

\clearpage\begingroup\pdfbookmark[0]{[MAGNETISMUS UND GALVANISMUS.]}{de-div-60-0}\hypertarget{de-div-60-0}{}\zlabel{de-div-60-0}\SourceLeaf{60}\NoSourceHead
\begin{center}
{\Large [MAGNETISMUS UND GALVANISMUS.]}\\[1.5em]
{\large [AMTLICHER BERICHT.]}\par
\end{center}
\noindent\hspace*{3em}An
\begin{center}Königliches Universitätskuratorium.\end{center}
\begin{center}\textls[80]{Vortrag des Hofrats \textsc{Gauss} in Göttingen über den Bedarf an einem
eigenen Raum für magnetische Beobachtungen.}\end{center}
\noindent\hspace*{\parindent}Unter den Themen, denen die Naturforscher des gegenwärtigen
Jahrhunderts das lebhafteste Interesse widmen, nimmt die Lehre vom Magnetismus,
wenn nicht den ersten, so doch einen der ersten Plätze ein, und in den
letzten zwölf Jahren ist durch die großen Entdeckungen von \textsc{Oersted}, \textsc{Ampère},
\textsc{Arago} und \textsc{Faraday} in Bezug auf das wunderbare Band, das
diese Lehre mit der von der Elektrizität und dem Galvanismus verbindet,
dieses Interesse noch erheblich gestiegen. Fast noch wichtiger aber
als der beeindruckende Zuwachs an unerwarteten Tatsachen, die auf diesen Gebieten
entdeckt worden sind, ist der Umstand, dass auch hier die Versuche eine alles Bisherige
weit übertreffende Genauigkeit und ihre einfachen Grundgesetze eine wahrhaft
mathematische Präzision erreichen können, sodass die Trennwand zwischen
der Physik im eigentlichen Sinne und der angewandten Mathematik auch hier (wie
längst in der Mechanik und Optik) zu fallen beginnt und die tiefer gehende
Bearbeitung allmählich dem Mathematiker zufällt.

Letzteres gilt vor allem für die den Erdmagnetismus
betreffenden Beobachtungen, von denen die genauesten
\clearpage\SourceLeaf{61}\HistoricalHead{56}{L}{PHYSIK, AMTLICHER BERICHT.}
\noindent eigentlich nur von solchen Mathematikern, die mit den genauesten Beobachtungsmitteln
vertraut sind, also von den beobachtenden Astronomen, erwartet werden
können. Allerdings kann der Einzelne stets nur das beitragen, was sein Standort
zulässt, und eine erhebliche Erweiterung unserer Erkenntnisse auf diesem
höchst interessanten Gebiet lässt sich nur durch die gemeinsamen Bemühungen vieler
an \textls[120]{vielen Punkten} unserer Erde erreichen. Herr \textsc{von Humboldt}
hat dazu bereits einen bedeutenden Anstoß gegeben und begonnen, eine Vereinbarung
auf den Weg zu bringen, der zum Wohl der Wissenschaft die
weitestmögliche Verbreitung zu wünschen ist. Er hat auf eigene Kosten in
Berlin ein eigenes Gebäude für magnetische Beobachtungen errichtet, bei
dessen Bau überhaupt kein Eisen verwendet wurde, und es mit
kostbaren, von \textsc{Gambey} in Paris gefertigten Instrumenten ausgestattet: Hier
werden fortlaufend Beobachtungen, besonders zur magnetischen Deklination
und zu ihrer höchst bemerkenswerten (man kann sagen: rätselhaften) täglichen
und stündlichen Änderung, angestellt. Doch diese Beobachtungen gewinnen
erst dadurch ihre größte Bedeutung, dass Herr \textsc{von Humboldt} seine weitreichenden
Verbindungen genutzt hat und weiterhin nutzt, um ähnliche, aufeinander abgestimmte und
gleichzeitige Beobachtungen mit gleichartigen Hilfsmitteln an einer
Vielzahl anderer Orte an den entlegensten Punkten der Erde zu veranlassen.
Gegenwärtig finden solche Beobachtungen statt: in Freiberg in Sachsen, in Paris, an vielen
Orten des Russischen Reichs, z. B. in Petersburg, Moskwa und Nicolajew, und sogar
in Peking und Südamerika. Schon jetzt sind mehrere interessante Ergebnisse
aus dieser Vereinbarung hervorgegangen.

Vor ungefähr einem Jahr machte Herr \textsc{von Humboldt} in einem Schreiben
an unseren Professor \textsc{Weber} einige Mitteilungen darüber und forderte dazu auf,
auch Göttingen an diesem Plan zu beteiligen. Das hiesige Kuratorium
fördert stets gern, was den Wissenschaften zugutekommt. Diesem
Brief waren zugleich die Preise für die Instrumente beigefügt, die \textsc{Gambey} in Paris liefert
und die an den anderen genannten Orten eingesetzt werden:
Diese Preise beliefen sich auf etwa 4000 Francs. Als Professor \textsc{Weber} mir damals
diesen Brief zeigte, konnte ich zwar nicht verkennen, wie sehr es zu wünschen
war, dass sich auch Göttingen an diesen lobenswerten Bestrebungen beteiligt,
musste es jedoch für ratsam halten, einen entsprechenden Antrag vorerst
noch zurückzustellen, da ich selbst gerade damals mit Versuchen beschäftigt
\clearpage\SourceLeaf{62}\HistoricalHead{57}{R}{ÜBER EINEN RAUM FÜR MAGNETISCHE BEOBACHTUNGEN.}\HistoricalFoot{XI1.}{8}
\noindent war, die magnetischen Apparate in ihrem Grundaufbau wesentlich zu verbessern.

Meine Bemühungen darum, bei denen mich Professor \textsc{Weber} in vielerlei Hinsicht
unterstützt hat, habe ich im Laufe des Jahres 1832 zur Reife zu bringen
versucht. Meine Erwartungen sind nicht nur erfüllt, sondern weit übertroffen worden,
und ich habe die entwickelten Apparate bereits für eine Arbeit über die
Intensität des Erdmagnetismus eingesetzt. Diese Arbeit ist Gegenstand eines Vortrags, den ich
in der Königlichen Sozietät am 15. Dec. v. J. gehalten habe.
Einen Bericht über diesen Vortrag in den hiesigen gelehrten Anzeigen\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Wie ich soeben erfahre, hat Herr \textsc{von Humboldt} diesem Bericht die Ehre erwiesen, ihn zur schnelleren Verbreitung in Frankreich selbst ins Französische zu übersetzen.}\endgroup\ erlaube
ich mir beizulegen, da er sowohl ein allgemeines Bild von
den neuen Apparaten und ihrer Leistungsfähigkeit vermitteln kann als auch
auf die Umstände hinweist, die im jetzigen --- wie in \textls[120]{jedem anderen}
Raum, der nicht eigens für ähnliche Zwecke eingerichtet ist --- es unmöglich
machen, ganz unverfälschte und der Genauigkeit der Hilfsmittel angemessene Ergebnisse
zu erzielen.

Ich glaube nun, meine Arbeiten so weit vorangebracht zu
haben, dass ich beim Königlichen Universitätskuratorium die Errichtung eines eigenen
Gebäudes für die verschiedenen Beobachtungen zum Erdmagnetismus
beantragen kann. Ich würde eine Pflicht gegenüber
der hiesigen wissenschaftlichen Einrichtung vernachlässigen, wenn ich nicht jetzt auf die Gelegenheit
hinwiese, bei der sich Göttingen nicht nur auf lobenswerte Weise
in die Reihe anderer bereits bestehender und immer zahlreicher werdender
ähnlicher Einrichtungen einfügen, sondern durch ganz neue Methoden und Hilfsmittel
den anderen als Vorbild dienen kann.

In einem solchen Raum wären zunächst und vor allem diejenigen
Beobachtungen vorzunehmen, denen die von Herrn \textsc{von Humboldt} errichteten
und auf seine Initiative hin entstandenen Einrichtungen dienen, also

1. die laufenden, mehrmals täglich zu bestimmten Uhrzeiten anzustellenden
Beobachtungen der Variation der magnetischen Abweichung. Diese
würde in der Regel Professor \textsc{Harding} gern übernehmen.
\clearpage\SourceLeaf{63}\HistoricalHead{58}{L}{PHYSIK, AMTLICHER BERICHT.}\HistoricalFoot{}{}
\noindent\hspace*{\parindent}2. Ähnliche Beobachtungen an bestimmten, von allen Beobachtern in
den verschiedenen Erdteilen gemeinsam vereinbarten Tagen (acht im Jahr) im Viertelstundentakt
oder wenigstens stündlich. Da diese Beobachtungen
jedes Mal zwei Tage und eine Nacht ohne Unterbrechung umfassen, lassen sie sich nur durch
eine Aufteilung auf mehrere Personen durchführen; außer Professor \textsc{Harding}
und mir wird Professor \textsc{Weber} stets gern daran teilnehmen. Man wird dabei auch
immer auf die Unterstützung des einen oder anderen talentierten Studierenden zählen
können.

Außerdem würde ich selbst von Zeit zu Zeit die erst jetzt möglich
werdende, viel anspruchsvollere Bestimmung der absoluten magnetischen Intensität
vornehmen.

Schließlich würde diese Einrichtung für fast unzählige weitere magnetische,
galvanomagnetische und elektromagnetische Beobachtungen und Messungen
genutzt werden, und gewiss ließe sich dadurch manches, was auf diesen Gebieten bisher noch unklar ist,
besser verstehen.

Die von mir entwickelten Apparate haben übrigens auch den Vorzug,
dass sie vergleichsweise nur geringe Kosten verursachen. Der oben
angegebene Preis für die Instrumente, die Herr \textsc{von Humboldt} verwendet und die an den anderen Orten
zum Einsatz kommen, entfällt hier also ganz, und es geht
nur um das Gebäude. Zwar würde einem eigenen, ganz für diesen
Zweck eingerichteten Raum nur ein Apparat mit beträchtlich größeren Abmessungen
als die bisher von mir verwendeten wirklich gerecht; doch auch
Apparate mit so viel größeren Abmessungen würden nur geringe
Kosten verursachen, die hier gar nicht veranschlagt werden müssten, sondern
ohne Weiteres unter den laufenden kleineren Ausgaben für die Sternwarte verbucht
werden könnten. Von den beiden bereits vorhandenen Apparaten
könnte etwa der eine demnächst an das physikalische Kabinett abgegeben
werden, während der andere für allerlei erforderliche Vergleichsmessungen
nach wie vor eingesetzt würde.\quad .\ .\ .\ .\hspace{1.1em}.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

Göttingen, den 29. Januar 1833.
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{64}\NoSourceHead\HistoricalFoot{}{8\textsuperscript{*}}
\begin{center}
{\Large NACHLASS.}\\[1.3em]
{\large [BERECHNUNG MAGNETISCHER KRÄFTE.]}\par\medskip
\rule{.86\textwidth}{.35pt}\\
{\small [Aus Handbuch 15, Ba, Opuscula varii argumenti.\quad Erster Band.\quad Brunovici 1800.]}\\
\rule{.86\textwidth}{.35pt}\\[.8em]
[1.]
\end{center}
\noindent{\small [S. 174]}
\begin{center}\textbf{Elegante Konstruktion für die magnetische Ablenkung.}\end{center}
\begin{center}
\GaussFigure{g-009}{\begin{tikzpicture}[x=.022cm,y=.022cm,line width=.55pt]
\coordinate (B) at (0,0);\coordinate (C) at (67,126);
\coordinate (D) at (198,0);\coordinate (A) at (301,0);
\draw (B)--(C)--(A);\draw (C)--(D);\draw (B)--(339,0);
\draw (263,10)--(263,-7)--(339,-7)--(339,10);
\node[below left,inner sep=1pt] at (B) {$B$};
\node[above,inner sep=1pt] at (C) {$C$};
\node[below,inner sep=1pt] at (D) {$D$};
\node[below,inner sep=2pt] at (301,-7) {$A$};
\node[below,inner sep=1pt] at (263,-7) {$\scriptstyle N$};
\node[below right,inner sep=1pt] at (339,-7) {$\scriptstyle S$};
\end{tikzpicture}}
\end{center}
\noindent\hspace*{\parindent}\begin{tabular}{@{}ll@{}}
\(A\)&Mittelpunkt eines Magneten\\
\(SN\)&Richtung seiner Achse\\
\(AB\)&deren Verlängerung\\
\(C\)&ein Element des freien Magnetismus\\
\(CB\)&senkrecht auf \(AC\)\\
\multicolumn{2}{@{}l@{}}{\(AD=\frac{1}{3}AB\)}
\end{tabular}\par
Dann wird der Magnetismus in \(C\), wenn er von südlicher Art ist, in der
Richtung \(CD\) angezogen; ist er von nördlicher Art, so wird er in der entgegengesetzten Richtung abgestoßen,
mit einer Intensität
\[
=\frac{DC}{AD\mathpunct{.}AC^3}\times M,
\]
\noindent wobei \(M\) das statische Moment des freien Magnetismus des Magneten in \(A\) ist.
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{65}\HistoricalHead{60}{L}{PHYSIK. NACHLASS.}
\begin{center}[2.]\end{center}
\noindent{\small [S. 185]}
\begin{center}\textbf{Berechnung der Wirkung eines Magneten \(SN\) in großer Entfernung \(AP=r\).}\end{center}
\begin{center}
\GaussFigure{g-010}{
\par
\noindent \(u\) und \(v\) werden im gleichen Drehsinn (beide von links nach rechts
\begin{center}oder beide umgekehrt) gezählt\end{center}
\noindent%
\par
\indent Dann ist
\[\operatorname{tang}v=\tfrac12\operatorname{tang}u\]
\noindent Stärke der Kraft
\[
\begin{aligned}
&\frac{m}{r^3}\surd(4\cos u^2+\sin u^2)\\
={}&\frac{m}{r^3}\surd(3\cos u^2+1)\\
={}&\frac{m}{r^3}\surd(4-3\sin u^2)\\
={}&\frac{m}{r^3}\surd(\tfrac52+\tfrac32\cos2u).
\end{aligned}
\]
\noindent Man kann diese Kraft auf drei verschiedene Arten in zwei Kräfte zerlegen.
\par\medskip
\noindent%
\clearpage\SourceLeaf{66a}\HistoricalHead{61}{R}{BERECHNUNG MAGNETISCHER KRÄFTE.}
\noindent%
\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{66b}\HistoricalHead{61}{R}{BERECHNUNG MAGNETISCHER KRÄFTE.}
\begin{center}
[3.]\par\medskip\rule{.86\textwidth}{.35pt}\\
{\small [Aus Handbuch 19, Be, Kleine Aufsätze aus verschiedenen Theilen der Mathematik.\\
Angefangen im März 1809, S. 185.]}\\
\rule{.86\textwidth}{.35pt}
\end{center}
\noindent\hspace*{\parindent}Die eine Bedingung zwischen Deklinationen und Intensitäten lässt sich am
einfachsten analytisch wie folgt darstellen.

Die Koordinaten von drei Orten seien \(x,y;\ x',y';\ x'',y''\); die Komponenten
der horizontalen magnetischen Kraft an diesen Orten seien \(\xi,\eta;\ \xi',\eta';\ \xi'',\eta''\). Dann gilt
\[
\begin{aligned}
0={}&\xi x'+\xi'x''+\xi''x-\xi x''-\xi'x-\xi''x'\\
&{}+\eta y'+\eta'y''+\eta''y-\eta y''-\eta'y-\eta''y'.
\end{aligned}
\]
\noindent Geometrisch so:
\par\indent Beim Durchlaufen des Randes des Dreiecks, das die drei
Punkte 0, 1, 2 bilden, seien die drei Seiten \(r'',r,r'\), ihre Azimute \(A'',A,A'\); die
drei Deklinationen \(\delta,\delta',\delta''\); die drei horizontalen Intensitäten \(h,h',h''\). Dann gilt
\[
0=rh\cos(A-\delta)+r'h'\cos(A'-\delta')+r''h''\cos(A''-\delta'').
\]
\noindent Zu beachten: Die Deklinationen sind auf einen bestimmten Meridian zu beziehen.
\SourceLeaf{67a}\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{67b}\HistoricalHead{62}{L}{PHYSIK. NACHLASS.}
\begin{center}
\rule{.25\textwidth}{.35pt}\\
{\small [Aus Handbuch 15, Ba.]}\\
\rule{.25\textwidth}{.35pt}\\[.8em]
[4.]
\end{center}
\noindent{\small [S. 191]}
\begin{center}\textbf{Stärke eines Induktionsstoßes.}\end{center}
\noindent\hspace*{\parindent}Es sei \(a\) die Auslenkung, bis zu der die Nadel ausschlagen würde,
wenn keine Dämpfung vorhanden wäre. \(\varphi,\theta\) haben dieselbe Bedeutung wie in den Res. 1837.

Dann ergibt sich
\begin{center}
\GaussNewcommand{\arraystretch}{2.5}
\begin{tabular}{ll}
erste tatsächliche Auslenkung&\( +a\theta^{\frac12-\frac{\varphi}{\pi}}\),\\
zweite&\( -a\theta^{\frac32-\frac{\varphi}{\pi}}\),\\
dritte&\( +a\theta^{\frac52-\frac{\varphi}{\pi}}\)
\end{tabular}\\
u.s.w.\par\medskip
\begin{tabular}{ll}
also erster Schwingungsbogen&\(a(1+\theta)\theta^{\frac12-\frac{\varphi}{\pi}}\),\\
zweiter&\(a(1+\theta)\theta^{\frac32-\frac{\varphi}{\pi}}\).
\end{tabular}
\end{center}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{67c}\HistoricalHead{62}{L}{PHYSIK. NACHLASS.}
\begin{center}[5.]\end{center}
\noindent{\small [S. 187]}
\begin{center}\textbf{Ruhige Überführung in einen anderen Gleichgewichtszustand.}\end{center}
\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{}}
Zwei Zeitintervalle \(t,t'\)\\
Schwingungsdauer \(T\)\\
Logarithmisches Dekrement \(\lambda\)\\
\(R\) Quadrant
\end{tabular}
\clearpage\SourceLeaf{68a}\HistoricalHead{63}{R}{BERECHNUNG MAGNETISCHER KRÄFTE.}
\indent Es sei
\[
P=\frac{2Rt}{T},\quad Q=\frac{2Rt'}{T},
\]
\[
\log p=-\frac{\lambda}{[2R]}P,\quad\log q=+\frac{\lambda}{[2R]}Q,
\]
\noindent Gleichungen:
\[
\begin{aligned}
p\cos P+q\cos Q&=1,\\
p\sin P&=q\sin Q.
\end{aligned}
\]
\begin{center}
\GaussFigure{g-011}{\begin{tikzpicture}[x=.018cm,y=.018cm,line width=.55pt]
\draw (0,0)--(133,82)--(193,4)--cycle;
\node[above left,inner sep=1pt] at (67,45) {$q$};
\node[above right,inner sep=1pt] at (164,48) {$p$};
\node[below,inner sep=1pt] at (99,2) {$1$};
\node at (34,15) {$Q$};\node at (174,16) {$P$};
\end{tikzpicture}}
\end{center}
\noindent Daraus
\[
\frac{1+pp-qq}{2p}=\cos P,\quad
\frac{1+qq-pp}{2q}=\cos Q,
\]
\[
\cos(P+Q)=\frac{pp+qq-1}{2pq}.
\]
\noindent{\small [S. 186]}\par
\noindent Die auf der folgenden Seite [des Handbuchs, siehe das Vorhergehende] stehende
Aufgabe wird auf die folgende Gleichung mit \textls[120]{einer} unbekannten Größe \((P)\) zurückgeführt
(weil \(p=10^{-\lambda P}\))
\[
\frac{\log(1-2p\cos P+pp)}{\operatorname{Arc\,tg}\dfrac{p\sin P}{1-p\cos P}}=\frac{\lambda}{R}.
\]
\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{68b}\HistoricalHead{63}{R}{BERECHNUNG MAGNETISCHER KRÄFTE.}
\begin{center}
\rule{.25\textwidth}{.4pt}\\
\textbf{[Aus Handbuch 19, Be.]}\\[-.3ex]
\rule{.25\textwidth}{.4pt}
\end{center}
\begin{center}[6.]\end{center}
\noindent{\small [S. 199]}
\begin{center}\textbf{Aufgabe.}\end{center}
\indent Fünf Umpolungen des galvanischen Stroms so anzuordnen, dass zwei
im Stromkreis befindliche Nadeln danach ebenso große Schwingungen ausführen
wie vorher.

Es seien \(\dfrac{180^0}{n},\ \dfrac{180^0}{n'}\) die Schwingungsdauern der beiden Nadeln,
\[
T-t,\ T-u,\ T,\ T+u',\ T+t'
\]
\clearpage\SourceLeaf{69a}\HistoricalHead{64}{L}{PHYSIK. NACHLASS.}
\noindent die Zeitpunkte der fünf Umpolungen. Die vorgeschriebene Bedingung
erfordert, dass
\[
\begin{array}{r@{}c@{}l}
\cos nt-\cos nu&{}+1{}&-\cos nu'+\cos nt'=0,\\
\sin nt-\sin nu&&+\sin nu'-\sin nt'=0,\\
\cos n't-\cos n'u&{}+1{}&-\cos n'u'+\cos n't'=0,\\
\sin n't-\sin n'u&&+\sin n'u'-\sin n't'=0.
\end{array}
\]
\noindent Die zweite und die vierte Gleichung sind erfüllt, wenn man \(u'=u,\)
\(t'=t\) setzt. Wir haben demnach
\[
\begin{aligned}
\cos nu-\cos nt&=\tfrac12,\\
\cos n'u-\cos n't&=\tfrac12,
\end{aligned}
\]
\noindent woraus sich \(t\) und \(u\) leicht durch Probieren bestimmen lassen. So ergibt sich
für die Schwingungsdauern \(20^{\prime\prime}6\) und \(43^{\prime\prime}1\)
\[
t=21^{\prime\prime}00,\quad u\mathpunct{.}=13^{\prime\prime}72.
\]
\noindent Die Zeitpunkte der Umpolungen folgen also so aufeinander:
\[
0;\ 7^{\prime\prime}28;\ 21^{\prime\prime}00;\ 34^{\prime\prime}72;\ 42^{\prime\prime}00.
\]
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{69b}\HistoricalHead{64}{L}{PHYSIK. NACHLASS.}
\begin{center}[7.]\end{center}
\noindent{\small [S. 214]}
\begin{center}\textbf{Induzierte gemischte Bewegung.}\end{center}
\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{\quad}l@{}}
Schwingungsdauer des induzierenden Stabes&\(\dfrac{180^0}{n}=60^{\prime\prime}4\)\\[1ex]
Schwingungsdauer des passiven Stabes&\(\dfrac{180}{N}=20^{\prime\prime}6\)
\end{tabular}\par
\indent Dadurch wird die gemischte Bewegung induziert, wenn die Verbindung
zum Zeitpunkt \(\theta\) hergestellt wird und der induzierende Stab zum Zeitpunkt \(0\) in positiver
Richtung durch die Mitte geht:
\[
\begin{aligned}
&(N\cos n\theta\sin N\theta-n\sin n\theta\cos N\theta)\sin Nt\\
&+(N\cos n\theta\cos N\theta+n\sin n\theta\sin N\theta)\cos Nt\\
&-N\cos nt.
\end{aligned}
\]
\noindent Unterbricht man die Verbindung zum Zeitpunkt \(\theta'\) und schließt sie wieder zum Zeitpunkt
\(\theta''\), so ergibt sich danach für die gemischte Bewegung:
\clearpage\SourceLeaf{70}\HistoricalHead{65}{R}{BERECHNUNG MAGNETISCHER KRÄFTE.}\HistoricalFoot{XI1.}{9}
\[
\begin{aligned}
&\left\{\begin{aligned}
&N\cos n\theta\sin N\theta-n\sin n\theta\cos N\theta\\
&-N\cos n\theta'\sin N\theta'+n\sin n\theta'\cos N\theta'\\
&+N\cos n\theta''\sin N\theta''-n\sin n\theta''\cos N\theta''
\end{aligned}\right\}\sin Nt\\[1ex]
&+\left\{\begin{aligned}
&N\cos n\theta\cos N\theta+n\sin n\theta\sin N\theta\\
&-N\cos n\theta'\cos N\theta'-n\sin n\theta'\sin N\theta'\\
&+N\cos n\theta''\cos N\theta''+n\sin n\theta''\sin N\theta''
\end{aligned}\right\}\cos Nt\\[1ex]
&-N\cos nt.
\end{aligned}
\]
\noindent Um die Koeffizienten von \(\sin Nt\) und \(\cos Nt\) zum Verschwinden zu bringen, ist
es am einfachsten,
\[
\begin{aligned}
\theta&=-u,\\
\theta'&=0,\\
\theta''&=+u
\end{aligned}
\]
\noindent zu setzen. Dadurch ist die erste Bedingung von selbst erfüllt, und
für die zweite muss noch gelten:
\[
N(2\cos nu\mathpunct{.}\cos Nu-1)+n\mathpunct{.}2\sin nu\mathpunct{.}\sin Nu=0
\]
\noindent oder
\[
(N+n)\cos(N-n)u+(N-n)\cos(N+n)u=N.
\]
\noindent Für unsere Zahlen ergibt sich
\[
\begin{alignedat}{2}
(N+n)u&=0^{\mathrm R}{,}977766\qquad&Nu&=0^{\mathrm R}{,}729095\\
(N-n)u&=0^{\phantom{\mathrm R}}{,}480425&nu&=0^{\phantom{\mathrm R}}{,}248671\\
&&u&=7^{\prime\prime}5096.
\end{alignedat}
\]
\SourceLeaf{71a}\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}\endgroup

\clearpage\begingroup\SourceLeaf{71b}\HistoricalHead{66}{L}{PHYSIK. NACHLASS.}
\begin{center}[8.]\end{center}
\noindent{\small [S. 207]}
\begin{center}\textbf{[Zurückwerfungsmethode.]}\end{center}
\indent Die Abfolge der Elongationen bei abwechselnd ausgelösten Induktionsstößen
kann am übersichtlichsten so dargestellt werden:
\par\noindent\hspace*{\parindent}\(\log\dfrac1{\mu\mu}=\text{Decrem. Logarithm.}\)
\par\noindent\hspace*{\parindent}\(x\) Wirkung eines Elongationsstoßes
\par\noindent\hspace*{\parindent}Elongationen (zur natürlichen Ruhelage zu addieren):
\[
\begin{aligned}
&-\frac{\mu^3}{1+\mu^4}x+e\\[1ex]
&-\frac{\mu}{1+\mu^4}x-e\mu\mu\\[1ex]
&+\frac{\mu^3}{1+\mu^4}x+e\mu^4\\[1ex]
&+\frac{\mu}{1+\mu^4}x-e\mu^6\\[1ex]
&-\frac{\mu^3}{1+\mu^4}x+e\mu^8\\[1ex]
&-\frac{\mu}{1+\mu^4}x-e\mu^{10}
\end{aligned}
\]
\begin{center}usw.\end{center}
\clearpage\SourceLeaf{72a}\HistoricalHead{67}{R}{BERECHNUNG MAGNETISCHER KRÄFTE.}
\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}\endgroup

\clearpage\begingroup\SourceLeaf{72b}\HistoricalHead{67}{R}{BERECHNUNG MAGNETISCHER KRÄFTE.}\HistoricalFoot{}{9\textsuperscript{*}}
\begin{center}[9.]\end{center}
\noindent{\small [S. 217]}
\begin{center}\textbf{Berechnung gedämpfter Bewegungen der Magnetnadel.}\end{center}
\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{}}
\(T\) Schwingungsdauer (verlängert)\\
\(a:b\) Abnahmeverhältnis der Schwingungsbögen\\
\(t,t+T\) Beobachtungszeiten\\
\(A,A+\Delta\) Stellung\\
\(k\) Modul der Briggs'schen Logarithmen
\end{tabular}\par
\indent Dann entspricht die Stellung \(A+\dfrac{a}{a+b}\Delta\) dem Zeitpunkt
\[
t+\left(\frac{a}{a+b}-\frac{2\log\left(\dfrac ab\right)}{k\left(\pi^2+\left[\dfrac1{k^2}\right]\left(\log\dfrac ab\right)^2\right)}\right)
\]
\noindent oder, wenn man
\[
\frac{\log\dfrac ab}{k\pi}=\operatorname{tg}\varphi
\]
\clearpage\SourceLeaf{73a}\HistoricalHead{68}{L}{PHYSIK. NACHLASS.}
\noindent setzt, wobei \(T\cos\varphi\) dann die ungedämpfte Schwingungsdauer ist,
\[
t+\left(\frac{a}{a+b}-\frac{\sin2\varphi}{\pi}\right)T.
\]
\noindent[Hier folgen Zahlenbeispiele.]
\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{73b}\HistoricalHead{68}{L}{PHYSIK. NACHLASS.}
\begin{center}[10.]\end{center}
\noindent{\small [S. 207]}
\begin{center}\textbf{Rotationskommutatoren mit drei Leiterbahnen.}\end{center}
\begin{center}
\GaussFigure{g-012}{\begin{tikzpicture}[x=.011cm,y=.011cm,line width=.55pt]
\draw (0,140)--(1020,140);
\draw (0,70)--(1020,70);
\draw (68,3)--(938,3);
\draw (73,140)--(73,70) (377,140)--(377,70) (661,140)--(661,70);
\draw (241,70)--(241,3) (519,70)--(519,3) (804,70)--(804,3);
\foreach \x/\y in {158/140,91/70,268/70,158/3}{\draw[fill=white] (\x,\y) circle[radius=7];}
\node[above,inner sep=1pt] at (158,147) {$a$};
\node[below,inner sep=1pt] at (91,63) {$b$};
\node[below,inner sep=1pt] at (268,63) {$c$};
\node[below,inner sep=1pt] at (158,-4) {$d$};
\foreach \x/\y in {239/140,518/140,802/140,155/70,307/70,447/70,588/70,730/70,874/70,377/3,659/3}{
  \draw[white,line width=2pt] (\x,\y-7)--(\x,\y+7);
  \draw (\x-2.4,\y-8)--(\x-2.4,\y+8) (\x+2.4,\y-8)--(\x+2.4,\y+8);
}
\end{tikzpicture}}
\end{center}
\indent Die roten Linien stellen Leiterbahnen aus Metall dar, auf denen sich gleichzeitig
die Enden von vier Metalldrähten \(a,b,c,d\) bewegen; die schwarzen Einschnitte
sind Unterbrechungen der metallischen Verbindung.
\clearpage\endgroup

\let\[\GaussFitDisplay
\clearpage\begingroup\SourceLeaf{73c}\HistoricalHead{68}{L}{PHYSIK. NACHLASS.}
\begin{center}[11.]\end{center}
\noindent{\small [S. 209]}
\begin{center}\textbf{Induktionsversuche.}\end{center}
\noindent\begin{tabular}{@{}l@{\quad}l@{}}
\multicolumn{1}{c}{\textls[120]{Widerstand}}&\multicolumn{1}{c}{\textls[120]{Erregungskraft}}\\[1ex]
\(1\) im Multiplikator.&\(e\) durch den ersten Erreger.\\
\(r\) im ersten Erreger, Induktionsspule.&\(E\) durch den zweiten Erreger.\\
\(R\) im zweiten Erreger, Induktionsrad.&
\end{tabular}
\par\medskip\noindent\textls[120]{Wirkungen}
\[
\left.\begin{array}{l}a,\ b,\ c\\A,\ B,\ C\end{array}\right\}
\left.\begin{array}{l}\text{durch den ersten}\\\text{durch den zweiten}\end{array}\right\}
\text{Erreger}\left\{\begin{array}{l}\text{je nachdem, ob der andere ausgeschlossen oder}\\
\text{ohne oder mit Verzweigung in den Stromkreis geschaltet ist.}\end{array}\right.
\]
\clearpage\SourceLeaf{74}\HistoricalHead{69}{R}{BERECHNUNG MAGNETISCHER KRÄFTE.}
\indent Es ist dann
\[
\begin{alignedat}{2}
a&=\frac{e}{1+r}\qquad&A&=\frac{E}{1+R}\\[1ex]
b&=\frac{e}{1+r+R}&B&=\frac{E}{1+r+R}\\[1ex]
c&=\frac{eR}{r+R+rR}&C&=\frac{Er}{r+R+Rr}.
\end{alignedat}
\]
\noindent Ferner
\[
\begin{aligned}
aB+bA-aA=h\ \text{gesetzt, also}\ h&=\frac{eE}{(1+r)(1+R)(1+r+R)}\\
h&=bB-(a-b)(A-B)
\end{aligned}
\]
\[
\begin{alignedat}{2}
e&=\frac{abA}{h}\qquad&E&=\frac{ABa}{h}\\[1ex]
r&=\frac{a(A-B)}h&R&=\frac{A(a-b)}h\\[1ex]
1+r&=\frac{bA}h&1+R&=\frac{aB}h\\[1ex]
1+r+R&=\frac{aA}h.
\end{alignedat}
\]
\begin{center}Bedingungsgleichungen\end{center}
\[
\begin{aligned}
0&=abA+acA-abC-acB-bcA\\
0&=aAB+bAC-cAB-bAC-aBC
\end{aligned}
\]
\begin{center}oder\end{center}
\[
\begin{aligned}
ab(A-C)&=ch\\
AB(a-c)&=Ch
\end{aligned}
\]
\begin{center}oder einfacher\end{center}
\[
\begin{aligned}
0&=\frac Aa+\frac Bb+\frac Cc-\frac Ab-\frac Ac\\[1ex]
0&=\frac aA+\frac bB+\frac cC-\frac aB-\frac aC
\end{aligned}
\]
\begin{center}oder\end{center}
\[
\begin{aligned}
0&=\frac Aa-\frac{A-B}b-\frac{A-C}c\\[1ex]
0&=\frac aA-\frac{a-b}B-\frac{a-c}C.
\end{aligned}
\]
\noindent Am besten
\[
\frac Rr=\frac aA\frac{A-C}{a-c}=\frac Aa\frac{a-b}{A-B}=\frac{Bc}{Cb}.
\]
\begin{center}\rule{.23\textwidth}{.4pt}\end{center}
\noindent{\small [S. 210]}
\par\indent Die Beziehungen auf der anderen Seite lassen sich auch so darstellen.
\begin{center}(\(\mu\) Widerstand im Multiplikator)\end{center}
\[
\begin{aligned}
(1)&=\frac E{\mu+R}\\[1ex]
(2)&=\frac E{\mu+r+R}\\[1ex]
(3)&=\frac{Er}{\mu r+\mu R+rR}\\[1ex]
(4)&=(1)-(2)=\frac{Er}{(\mu+R)(\mu+r+R)}\\[1ex]
(5)&=(1)-(3)=\frac{E\mu R}{(\mu+R)(\mu r+\mu R+rR)}
\end{aligned}
\]
\[
\begin{aligned}
(6)&=\frac e{\mu+r}\\[1ex]
(7)&=\frac e{\mu+r+R}\\[1ex]
(8)&=\frac{eR}{\mu r+\mu R+rR}\\[1ex]
(9)&=(6)-(7)=\frac{eR}{(\mu+r)(\mu+r+R)}\\[1ex]
(10)&=(6)-(8)=\frac{e\mu r}{(\mu+r)(\mu r+\mu R+rR)}.
\end{aligned}
\]
\clearpage\SourceLeaf{75}\HistoricalHead{70}{L}{PHYSIK. NACHLASS.}
\begin{center}Bedingungsgleichungen.\end{center}
\[
\begin{aligned}
\frac{(1)\mathpunct{.}(1)}{(4)\mathpunct{.}(5)}&=\frac{(6)\mathpunct{.}(6)}{(9)\mathpunct{.}(10)}\\[1ex]
\frac{(1)\mathpunct{.}(2)}{(3)\mathpunct{.}(5)}&=\frac{(6)\mathpunct{.}(7)}{(8)\mathpunct{.}(10)}\\[1ex]
\frac{(1)\mathpunct{.}(3)}{(2)\mathpunct{.}(4)}&=\frac{(6)\mathpunct{.}(8)}{(7)\mathpunct{.}(9)}
\end{aligned}
\]
\noindent oder
\[
\begin{aligned}
(1)\mathpunct{.}(1)\mathpunct{.}(9)\mathpunct{.}(10)&=(4)\mathpunct{.}(5)\mathpunct{.}(6)\mathpunct{.}(6)\\
(1)\mathpunct{.}(2)\mathpunct{.}(8)\mathpunct{.}(10)&=(3)\mathpunct{.}(5)\mathpunct{.}(6)\mathpunct{.}(7)\\
(1)\mathpunct{.}(3)\mathpunct{.}(7)\mathpunct{.}(9)&=(2)\mathpunct{.}(4)\mathpunct{.}(6)\mathpunct{.}(8)
\end{aligned}
\]
\[
\begin{aligned}
\frac Rr&=\frac{(1)\mathpunct{.}(9)}{(6)\mathpunct{.}(4)}=\frac{(5)\mathpunct{.}(6)}{(10)\mathpunct{.}(1)}=\frac{(2)\mathpunct{.}(8)}{(7)\mathpunct{.}(3)}\\[1ex]
\frac r\mu&=\frac{(4)\mathpunct{.}(8)}{(5)\mathpunct{.}(7)}=\frac{(3)\mathpunct{.}(4)\mathpunct{.}(6)}{(1)\mathpunct{.}(2)\mathpunct{.}(10)}=\frac{(1)\mathpunct{.}(3)\mathpunct{.}(9)}{(2)\mathpunct{.}(5)\mathpunct{.}(6)}\\[1ex]
\frac R\mu&=\frac{(3)\mathpunct{.}(9)}{(2)\mathpunct{.}(10)}=\frac{(1)\mathpunct{.}(8)\mathpunct{.}(9)}{(5)\mathpunct{.}(6)\mathpunct{.}(7)}=\frac{(4)\mathpunct{.}(6)\mathpunct{.}(8)}{(1)\mathpunct{.}(7)\mathpunct{.}(10)}
\end{aligned}
\]
\[
\begin{alignedat}{2}
\frac Er&=\frac{(1)\mathpunct{.}(2)}{(4)}\qquad&\frac eR&=\frac{(6)\mathpunct{.}(7)}{(9)}\\[1ex]
\frac ER&=\frac{(2)\mathpunct{.}(6)}{(9)}&\frac er&=\frac{(1)\mathpunct{.}(7)}{(4)}\\[1ex]
\frac{Er}{\mu R}&=\frac{(1)\mathpunct{.}(3)}{(5)}&\frac{eR}{\mu r}&=\frac{(6)\mathpunct{.}(8)}{(10)}.
\end{alignedat}
\]
\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}\endgroup
\let\[\GaussOrigLBr
\clearpage\begingroup\SourceLeaf{76}\HistoricalHead{71}{R}{BERECHNUNG MAGNETISCHER KRÄFTE.}
\begin{center}[12.]\end{center}
\noindent\rule{\textwidth}{.4pt}\par
\begin{center}\small [Aus Handbuch 21, Bg. Aufsätze, Notizen und Rechnungen zur Mathematik und Astronomie gehörig.\\
Begonnen im September 1813, S. 19.]\end{center}
\noindent\rule{\textwidth}{.4pt}
\begin{center}\textbf{Theorem über die Anziehung.}\end{center}
\indent Ein Körper von irgendeiner beliebigen Gestalt und Zusammensetzung
übt in jedem Punkt des Raums eine bestimmte Anziehung aus. Sobald
man überall deren \textls[120]{Richtung} angeben kann, ist man auch imstande, ihre
Intensität anzugeben, ohne die Gestalt des Körpers selbst zu kennen. Denkt
man sich nämlich eine unendlich enge Röhre, deren Wände eine solche Gestalt
haben, dass die Richtung der Anziehung überall tangential zu ihnen verläuft,
so ist die Anziehung überall der Weite proportional.

Wohlgemerkt: Der Satz ist nicht allgemein zu verstehen; nur die Intensitäten
in \textls[120]{derselben} Röhre kann man so miteinander vergleichen, nicht aber in verschiedenen
Röhren.

Der Vergleich wird vollständig, wenn man zugleich die Systeme
der Flächen betrachtet, auf denen die Richtung senkrecht steht.
\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}
\bigskip\begin{center}\rule{.23\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{77a}\NoSourceHead
\begin{center}\Large\textls[160]{BRIEFWECHSEL.}\end{center}
\bigskip\begin{center}[1.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 14. Februar 1832.\end{center}
\noindent . . . . . . . . . . . . . . . . . . . .\par
\indent Ich habe mich in letzter Zeit ein wenig mit dem Magnetismus im Allgemeinen
beschäftigt und vor allem versucht, die Intensität des Erdmagnetismus auf eine absolute,
klar verständliche Einheit zurückzuführen. Ich stelle fest, dass sie
immer die Form \(\dfrac{\sqrt g}{r}\) hat, wobei \(g\) eine Gewicht und \(r\) eine Linie ist. Nach
einigen Versuchen beträgt in Göttingen, wenn \(r\) ein Zoll ist, \(g\) nur \textls[120]{wenige
Milligramm}. Heute reicht die Zeit nicht aus, um mich näher dazu zu
äußern, zumal meine Rechnungen noch nicht ausgereift sind. . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{77b}\NoSourceHead
\begin{center}[2.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 18. Februar 1832.\end{center}
\begin{center}
\rule{.70\textwidth}{.4pt}\\
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, 1909, S. 584.]}\\[-.3ex]
\rule{.70\textwidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Ich beschäftige mich jetzt mit dem Erdmagnetismus, insbesondere mit einer
\textls[120]{absoluten} Bestimmung seiner Intensität. Mein Freund \textsc{Weber} führt nach
meinen Vorgaben die Versuche durch. So wie man z. B. von einer Geschwindigkeit nur
durch die Angabe einer Zeit und einer Strecke eine klare Vorstellung vermitteln kann,
so muss man, wie ich finde, zur vollständigen Bestimmung der Intensität des Erdmagnetismus
1) ein Gewicht \(=p\), 2) eine Länge \(=r\) angeben, und dann
kann man den Erdmagnetismus durch \(\dfrac{\sqrt p}{r}\) ausdrücken, d. h., ein doppelt so star-
\clearpage\SourceLeaf{78a}\HistoricalHead{73}{R}{GAUSS AN OLBERS.}
\noindent ker Erdmagnetismus würde bei gleichem \(r\) ein viermal so großes Gewicht
oder bei gleichem Gewicht ein halb so großes \(r\) ergeben. Es
scheint, dass, wenn man für \(r\) einen Zoll nimmt, \(p\) wohl nur wenige Milligramm
beträgt. Die Versuche sind aber noch nicht abgeschlossen. Ich werde Ihnen,
wenn es Sie interessiert, demnächst gern etwas Näheres mitteilen und
merke nur an, dass man dabei \textls[120]{zwei} Nadeln \(A\) und \(B\) braucht (die eine ist
übrigens ein Stab), dass die Wirkung des Erdmagnetismus auf \(B\) mit der
Wirkung von \(A\) auf \(B\) vergleichbar ist, wenn man Letztere aus einer bestimmten,
nicht zu geringen Entfernung wirken lässt, zu deren dritter Potenz diese Wirkung
umgekehrt proportional ist; die Wirkung des Erdmagnetismus auf \(A\) hingegen
ist mit dem Moment eines Gewichts, dem Produkt aus diesem Gewicht und einer Länge,
vergleichbar, was sich dann entweder mit der Waage, indem man ein kleines
Gewicht diese Wirkung ausgleichen lässt, oder durch Beobachtung der Schwingungsdauern
bestimmen lässt.

Auch für Deklination und Inklination hoffe ich, mehrere neue Verbesserungen
mit \textsc{Webers} Hilfe angeben zu können. . . . . . . . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{78b}\HistoricalHead{73}{R}{GAUSS AN OLBERS.}\HistoricalFoot{XI1.}{10}
\begin{center}[3.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, den 3. März 1832.\end{center}
\begin{center}
\rule{.70\textwidth}{.4pt}\\
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, S. 295.]}\\[-.3ex]
\rule{.70\textwidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Ich war, wie Sie sich leicht denken können, lange Zeit wenig zu
wissenschaftlichen Arbeiten aufgelegt, habe aber doch in letzter Zeit ein ziemlich
lebhaftes Interesse an einem Gegenstand gewonnen oder vielmehr wiedergewonnen,
denn ich habe ihn schon immer für sehr ergiebig gehalten,
aber erst jetzt ist mir alles, was mir daran früher unklar war, ganz klar
geworden. Es handelt sich um den Erdmagnetismus, und ich möchte Sie gern um Ihre
Fürsprache bitten, damit ein Wunsch in Erfüllung geht. Der
vortreffliche \textsc{Hansteen}
\ hat uns vor einiger Zeit eine Karte der isodynamischen
Linien vorgelegt, und hoffentlich können wir von ihm auch bald neue
\clearpage\SourceLeaf{79}\HistoricalHead{74}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent Deklinations- und Inklinationskarten erwarten. Dadurch werden dann die
magnetischen Erscheinungen vollständig dargestellt, und für die meisten Personen
wird die Darstellung in dieser Form am angenehmsten sein. Doch
— was Ihnen vielleicht zunächst paradox vorkommen wird — für denjenigen, der
versuchen will, die \textls[120]{Gesamtheit der Erscheinungen} mit einer möglichst einfachen
Theorie zu erfassen, ist diese Darstellung nicht die zweckmäßigste,
sondern eine andere ließe sich für diesen Zweck viel unmittelbarer nutzen.
Nämlich durch drei Karten, die die drei Komponenten der Intensität vor
Augen führen würden. Es sei \(m\) die ganze magnetische Kraft, \(i\) die Neigung, \(\delta\) die
Abweichung; dann ergeben sich die drei Kraftkomponenten:
\[
\begin{array}{@{}l@{\qquad}lllll@{}}
\xi=m\sin i & \text{in}&\text{vertikaler}&\text{Richtung}&&\\
\eta=m\cos i\cos\delta &
\text{in}&\text{horizontaler}&\text{Richtung}&\text{nach}&\text{Norden}\\
\zeta=m\cos i\sin\delta &
\text{»}&\text{»}&\text{»}&\text{»}&\text{Westen.}
\end{array}
\]

\indent Wären die drei Karten für \(\xi,\eta,\zeta\) vorhanden, so wäre ich geneigt, einen
Versuch der oben angedeuteten Art zu unternehmen; vielleicht würde sich
Herr \textsc{Hansteen} dazu entschließen, solche Karten vorzulegen oder notfalls auch nur eine davon.
Meine theoretische Untersuchung zeigt sogar, dass eine vollständige
Darstellung einer einzigen Kraftkomponente an sich ausreicht, um die andere a priori
abzuleiten. Ich werde mich nicht dazu entschließen, solche Karten erst selbst zu entwerfen,
da man sich dazu längere Zeit gründlich und kritisch mit den Quellen auseinandersetzen
muss. Die Rückführung auf eine kleine Zahl von Polen, z. B. 4,
halte ich übrigens nicht für naturgemäß; solche Pole sind in
den Erscheinungen nur Anzeichen ohne klar umrissene Bedeutung, und sobald wir über die
allgemeine Formel verfügen, die alles auf einmal umfasst, ergeben
sich diese sogenannten Pole, wenn man sie kennen will, von selbst. Vielleicht
wird Ihnen an einem analogen Beispiel deutlicher, was ich sagen will.
Die Zeitgleichung weist im Laufe des Jahres mehrere Maxima und Minima auf, aber
es wäre falsch, ihnen eine ganz besondere Bedeutung beizumessen.

Mit einem anderen und wohl an sich nicht viel weniger wichtigen Aspekt
des Gegenstands habe ich mich in den letzten Wochen intensiv und, wie mir
scheint, nicht ohne Erfolg beschäftigt, nämlich mit einer Methode, die Intensität
\clearpage\SourceLeaf{80}\HistoricalHead{75}{R}{GAUSS AN SCHUMACHER.}\HistoricalFoot{}{10\textsuperscript{*}}
\noindent des Erdmagnetismus auf eine absolute Einheit zurückzuführen. Wenn ich mich
nicht irre, hat \textsc{Poisson}
\ als Erster ein Verfahren angegeben, und ich finde auch
in \textsc{Poggendorfs} Annalen
\ einen Versuch, dieses Verfahren anzuwenden.
Doch ich finde dabei einiges, was ich für völlig unzulässig halten
muss, und ich bin überzeugt, dass man mit einem solchen Vorgehen nicht
einmal ein grob angenähertes Ergebnis erzielen kann. Ich habe mehrere
Versuchsreihen, allerdings unter anderen Bedingungen, durchgeführt, die bei genauerer
Berechnung, wie ich schon jetzt erkenne, eine recht gute Näherung liefern
werden; ihr Ergebnis weicht aber stark von dem in \textsc{Poggendorfs} Annalen
ab (es ist etwa \(\frac{1}{20}\) so groß\textsuperscript{***})).\begingroup\GaussNewcommand{\thefootnote}{}
\footnotetext{\textsuperscript{***}) Der Unterschied tritt noch viel deutlicher hervor, wenn man bedenkt, dass die
Größe eigentlich aus ihrem Quadrat bestimmt wird, das dort also 400-mal zu
groß ermittelt wurde.}
\endgroup\ Doch ich bin auf ein anderes Verfahren gekommen,
das ein viel reineres Ergebnis liefern kann, und ich halte es für möglich,
sogar die Genauigkeit des Ergebnisses, wenn man alle nötigen Vorkehrungen
trifft, so weit zu steigern, dass sie derjenigen gleichkommt, die durch vergleichende Beobachtungen
mit einer einzigen Nadel [erzielt wird],
oder sie vielleicht noch übertrifft. Schon jetzt wird mit den Versuchen, die hauptsächlich
mein Freund \textsc{Weber} nach meinen Angaben durchgeführt hat, eine Genauigkeit erreicht,
bei der wohl kaum mehr als einige Prozent Unsicherheit verbleiben;
man wird die Genauigkeit aber noch erheblich steigern können. Es ist gewiss in zweifacher
Hinsicht sehr wichtig, dass wir hier Klarheit gewinnen. Sobald es möglich ist,
wenn auch mit einigen Vorkehrungen, die
absolute Größe des Erdmagnetismus zu bestimmen, sollte man sich darum an
einer Reihe von Orten auf der ganzen Erde bemühen; reisende
Beobachter führen unveränderliche Nadeln mit sich, mit denen sie die Verhältnisse zwischen den Werten an anderen
Orten bestimmen, und wenn sie von Zeit zu Zeit an solche Punkte gelangen,
an denen die absolute Intensität ermittelt worden ist, vergewissern sie sich, dass
ihre Nadeln unverändert geblieben sind, und beziehen ihre Ergebnisse auf ein absolutes
Maß. Aber noch wichtiger ist es für künftige Jahr-
\clearpage\SourceLeaf{81}\HistoricalHead{76}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent hunderte, in denen ebenso bedeutende Änderungen der absoluten Intensität
zu erwarten sind, wie wir sie bei der Deklination und der Neigung schon lange kennen.
Ich habe diese ungeheuren Änderungen immer als etwas höchst Bemerkenswertes
betrachtet. Ohne Zweifel ist die magnetische Kraft der Erde nicht das Ergebnis
von ein paar großen Magneten in der Nähe des Erdmittelpunkts,
die sich nach und nach viele Meilen weit von ihrem Platz entfernen, sondern
das Ergebnis aller in der Erde enthaltenen polarisierten Eisenteile, wobei
diejenigen, die näher an der Oberfläche liegen, mehr dazu beitragen als diejenigen, die näher am Mittelpunkt liegen.
Doch was soll man von den ungeheuren Änderungen denken, die in den letzten paar Jahrhunderten
stattgefunden haben? Diese Erscheinung schien in mir immer
eine besondere Sympathie für die von \textsc{Cordier}
\ besonders hervorgehobene Hypothese
zu wecken, wonach die feste Erdkruste vergleichsweise nur eine geringe
Dicke hat. Natürlich können die magnetischen Kräfte dann nur von ihr
ausgehen, und die allmähliche Verdickung dieser Kruste durch das Erstarren zuvor
flüssiger Schichten erklärt dann ganz zwanglos die eintretende große Veränderung
des Erdmagnetismus, die sonst ein großes Rätsel
bleibt. Auch der Umstand, dass die sogenannten magnetischen Hauptpole
der Erde in den kältesten Gegenden liegen, wo die Erdkruste vermutlich am
dicksten ist, scheint darauf hinzudeuten.

Doch ich breche hier ab und bitte Sie, recht bald wieder mit einigen
Zeilen zu erfreuen
\begin{flushright}
Ihren ganz eigenen\hspace{2em}\\[.5ex]
C. F. G[\textsc{auss}].
\end{flushright}
\noindent . . . . . . . . . . . . . . . . . . . . . . . . . . .\par
\indent Was in der nachträglich rot eingeklammerten Stelle
\ gesagt ist, bedarf
\textls[120]{vielleicht} einer Berichtigung; es ist in dem betreffenden Aufsatz nicht klar
angegeben, was die Einheit eigentlich bedeutet, mit der die magnetische
Intensität gemessen werden soll; ich vermute aber (ich habe jetzt keine Zeit,
dies gleich genauer zu untersuchen), dass, um die dortige Zahl mit meiner
\textls[120]{vergleichbar} zu machen, meine erst noch mit \(\surd\) (doppelte Fallzeit
\clearpage\SourceLeaf{82a}\HistoricalHead{77}{R}{GAUSS AN GERLING}
\noindent in einer Sekunde in der gewählten Einheit) multipliziert werden muss; dieser
Faktor ist nun annähernd \(=99\), sodass mein Ergebnis dann etwa 5-mal so groß
ist wie das dortige. Eine kleine Ungewissheit wird bei der Umrechnung immer
bleiben, da die Herren \textsc{Rieser} und \textsc{Moser}
\ ihre Nadeln nicht gewogen haben.
Eine allerdings auch nur flüchtige Reduktion meiner Messungen ergibt, wenn die Dichte
des Wassers \(=1\) gesetzt wird,
\begin{center}
\begin{tabular}{@{}l@{\quad}r@{\,}l@{}}
Intensität in horizontaler Richtung & 1,\textsuperscript{millim.}&72 aus den Schwingungsversuchen\\
&1,&59 aus den Versuchen nach der anderen\\
&&\quad Methode.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}\textsc{Rieser} und \textsc{Moser} geben \(0{,}13017\) an, was aber erst noch mit \(\surd\) Dichte
des Stahls multipliziert werden muss; setze ich diese \(=7{,}8163\), so ergibt sich
\[
0{,}364.
\]
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{82b}\HistoricalHead{77}{R}{GAUSS AN GERLING}
\begin{center}[4.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 2. April 1832.\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Ich habe mich seit etwa einem Monat recht viel mit dem Magnetismus
beschäftigt und angefangen, nicht nur die Ideen, die ich Ihnen zu Weihnachten
mitgeteilt habe, selbst (mit vielfacher Unterstützung von Freund \textsc{Weber}) umzusetzen,
sondern alles noch viel weiter auszudehnen. Ich komme fast täglich
noch auf eine neue Idee und muss nur bedauern, dass die Umsetzung, bei der
anfangs bald dies, bald jenes erst mit großem Aufwand beschafft werden muss, nicht
so schnell damit Schritt halten kann. Aber auch beim jetzigen Stand ist meine
Erwartung weit übertroffen. Die tägliche Variation kann ich schon fast von
Minute zu Minute verfolgen und wenige Bogensekunden (sagen wir z. B. 2 oder 3)
\textls[120]{sicher} sichtbar machen. Ich hoffe, in allen einzelnen Punkten, nämlich
bei der Intensität, der Deklination, der Inklination und der Variation dieser drei Elemente, die bisherige
Präzision weit übertreffen zu können. Die Schwingungsdauer bestimme
ich schon jetzt mit fast unglaublicher Präzision. . . . . . . . . . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{83a}\HistoricalHead{78}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[5.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 12. Mai 1832.\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Seit Anfang dieses Jahres habe ich mich sehr viel mit dem Erdmagnetismus
beschäftigt, sowohl theoretisch als auch praktisch. In letzterer
Hinsicht ist es mir schon jetzt gelungen, durch den Einsatz neuer Vorrichtungen,
die sich durch Einfachheit, Zuverlässigkeit und Präzision — und geringe Kosten
— empfehlen, meine Erwartungen nicht nur erfüllt, sondern weit übertroffen
zu sehen; die Messungen, die sich auf die absolute Deklination, deren Intensität
und die täglichen und stündlichen Variationen von beiden beziehen,
erreichen eine Genauigkeit, die derjenigen der astronomischen Beobachtungen fast
gleichkommt. Auch die Rückführung der Intensität auf eine absolute Einheit
will ich mit vergleichsweise hoher Präzision durchführen und
mich später auch mit der Inklination beschäftigen, wofür aber sehr gut
gefertigte Aufhängungsachsen (\textls[120]{aber sonst nichts}) erforderlich sein werden.
Ich hoffe, diese Dinge bald so weit zu bringen, dass ich öffentlich
etwas darüber bekannt machen kann. Einstweilen habe ich am 4. u. 5.
Mai viele Aufzeichnungen der täglichen Variation gemacht; in Zukunft soll
dies aber vollständiger geschehen.

Den Zeitungen entnehme ich, dass H[err] von \textsc{Humboldt} aus Paris zurückgerufen
worden sei; trifft das zu und ist er schon in Berlin angekommen? Ich
würde ihm dann mit Vergnügen einige vorläufige Mitteilungen über diese
Arbeiten machen. . . . . . . . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{83b}\HistoricalHead{78}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[6.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 20. Junius 1832.\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Meine Rückführung der Intensität auf eine absolute Einheit, wozu ich
schon mehrere Versuche durchgeführt habe, die allerdings noch als vorläufig anzusehen sind,
gelingen ganz unvergleichlich. Aber das von \textsc{Moser} und \textsc{Rieser}
\ aus der
Beobachtung in Berlin berechnete Ergebnis ist nur \(\frac{1}{5}\) meines eigenen, also völlig
\clearpage\SourceLeaf{84a}\HistoricalHead{79}{R}{GAUSS AN OLBERS.}
\noindent unbrauchbar (mein Ergebnis bestätigt sich auch durch Versuche an Nadeln
mit den verschiedensten Abmessungen, obwohl kleine Nadeln nur eine geringe Genauigkeit
zulassen). Dieser enorme Fehler beruht übrigens hauptsächlich
auf einer völlig unzulässigen Berechnungsweise: Nach richtigen Prinzipien
findet man, so gut es geht, Ergebnisse, die wenigstens Näherungen
sind und zwischen denen sogar mein Ergebnis liegt. . . . . . . . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{84b}\HistoricalHead{79}{R}{GAUSS AN OLBERS.}
\GaussNewcommand{\HistoricalCurrencyLSeven}{%
\GaussFigure{g-013}{
}%
}

\begin{center}[7.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 2. August 1832.\end{center}
\begin{center}
\rule{.74\textwidth}{.4pt}\\
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, 1910, S. 587 ff.]}\\[-.3ex]
\rule{.74\textwidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Schon immer schien es mir, dass die Apparate, die man für die magnetischen
Bestimmungen verwendet, sehr unvollkommen sind und in einem schreienden
Missverhältnis zur Genauigkeit unserer astronomischen und geodätischen
Messungen stehen. Seit etwa 5 Monaten bemühe ich mich,
diesem Missstand abzuhelfen. Dabei bin ich gleich zu Anfang von einigen Ideen
ausgegangen, die ich schon seit vielen Jahren hatte, bin aber freilich fast jede Woche noch
auf etwas Neues gekommen. Jetzt habe ich zwei Apparate fertiggestellt
(beide sind völlig gleich), mit denen die absolute Deklination und ihre Änderungen, die Schwingungsdauer
usw. mit einer Genauigkeit gemessen werden können, die gar nichts zu wünschen
übrig lässt, sofern mir ein geeigneterer Raum zur Verfügung steht, in dessen Nähe sich kein
Eisen befindet und der vor jedem Luftzug geschützt ist. Beides fehlt mir in
der Sternwarte und in meinem Haus, obwohl man den Einfluss dieser Umstände auch
nicht überschätzen darf. Auch unter den jetzigen Bedingungen übertreffen meine
Messungen, wie ich meine, alles Frühere \textls[120]{sehr} deutlich. Hier gibt es aber eine sehr reiche Ernte
einzubringen, und da ich, wenn der Himmel mir Leben und Kraft erhält, nicht
abgeneigt wäre, diesen Gegenständen ein eigenes Werk zu widmen, wird
es damit wohl nicht ganz so schnell gehen, da ich es immer gehasst habe, etwas zu überstürzen, solange es noch nicht ausgereift ist.
Inzwischen habe ich aber vor, gleich eine Anwendung,
und zwar die allerwichtigste, in einem Vortrag vor der Sozietät bekannt zu
machen, nämlich die Bestimmung der absoluten Intensität des Erdmagnetis-
\clearpage\SourceLeaf{85}\HistoricalHead{80}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent mus.
\ Ich habe schon, während ich meine Apparate nach und nach verbesserte,
eine beträchtliche Anzahl vorläufiger Versuche durchgeführt, und die
letzten dürften der Wahrheit, soweit das in meinem Raum möglich ist, schon
sehr nahekommen. Doch habe ich erst kürzlich wieder neue Verbesserungen
vorgenommen, nämlich Vorkehrungen, um alle Abstandsmessungen dabei
mit \textls[120]{mikroskopischer} Genauigkeit auszuführen. Auch hierbei war mir mein Freund
\textsc{Weber} äußerst behilflich, indem er mir seine Hilfsmittel zur Verfügung stellte.

Diesen Vortrag hoffe ich innerhalb einiger Monate ausarbeiten zu können,
und einen kleinen Anfang habe ich bereits damit gemacht, indem ich eine
Einleitung geschrieben habe, die das Wesentliche der Grundideen in einer
allgemeinverständlicheren Darstellung erläutert. Es scheint, dass nur wenige Personen
davon bisher eine klare Vorstellung haben. Da es Sie vielleicht interessiert,
diese Einleitung zu lesen, habe ich meinen Entwurf abschreiben lassen
(\textsc{Harding} hat mir den Gefallen getan), und ich lege diese Abschrift
\ hier
bei. Angesichts des Zwecks, den der Aufsatz, zu dem diese Einleitung gehört,
erfüllen soll, ist es unnötig zu erwähnen, dass ich diese Mitteilung als \textls[120]{nur}
\textls[120]{für Sie} bestimmt betrachten muss. Sollten Sie, mein lieber \textsc{Olbers}, geneigt
sein, diesem Aufsatz Ihre Aufmerksamkeit zu schenken, und sich
zu dem einen oder anderen darin weitere Erläuterungen wünschen, wird es mir die größte
Freude sein, jeden Hinweis zu befolgen. Diesmal noch ein paar Worte über
die Genauigkeit meines Apparats.

Die absolute Deklination lässt sich mit größter Leichtigkeit bestimmen. Zwei
Bogensekunden sind eine Größe, die sich eindeutig sichtbar machen lässt. Luftzug kann allerdings
erheblich größere Abweichungen verursachen. Die tägliche Variation
kann man besonders in den Vormittagsstunden, in denen sie am schnellsten verläuft,
schon nach einigen Minuten sicher erkennen.

Bei der Beobachtung der Schwingungsdauer einer Nadel lässt sich eine Genauigkeit
erreichen, die ich selbst früher für unglaublich gehalten hätte. Die
Zeitpunkte, an denen eine Schwingung abgeschlossen ist, werden nie mit einem Fehler von \(\frac{1}{10}\) Sekunde bestimmt,
sondern stets nur mit einem von einigen Hundertsteln. Ich beobachte nur kleine
Schwingungen, d. h. ich fange ungefähr da an, wo man sonst aufhörte, und
doch schwingt meine Nadel so, dass ich nach 6 oder 8 Stunden noch die
\clearpage\SourceLeaf{86}\HistoricalHead{81}{R}{GAUSS AN OLBERS.}\HistoricalFoot{XI1.}{11}
\noindent Zeitpunkte mit großer Sicherheit beobachten kann. Habe ich eine neue Nadel eingehängt,
deren Schwingungsdauer noch unbekannt ist, beobachte ich nur einige
wenige Schwingungen zu Beginn und kann dann getrost für einige Stunden
in die Stadt gehen. Nach meiner Rückkehr kann von Ungewissheit darüber,
wie \textls[120]{viele} Schwingungen inzwischen erfolgt sind, gar keine Rede sein.
Ich habe sogar schon gelegentlich nachts etwas größere Schwingungen angeregt,
aber nicht wie Herr \textsc{Quetelet} von \(60^{0}\), sondern z. B. von \(10^{0}\). Dabei habe
ich die Nadel nachts ihrem Schicksal überlassen und nach dem
Aufstehen am nächsten Morgen mit Sicherheit angeben können, wie viele
Schwingungen inzwischen erfolgt sind.

Dennoch ist das erste Verfahren (pag. 3) der Anlage dem
zweiten \textls[120]{bei weitem} unterlegen, und zwar deshalb, weil es viel
mehr Zeit erfordert, in der sich die \textls[120]{Veränderlichkeit} des Erdmagnetismus
auf das Entscheidenste bemerkbar macht. Ich habe zwar
auch mehrere Versuche nach dem ersten Verfahren durchgeführt (die nahezu dieselben
Ergebnisse liefern), werde mich aber bei denen, die \textls[120]{gelten} sollen, nur
auf das zweite Verfahren beschränken. Vielleicht interessiert es Sie, die Ergebnisse
meiner letzten Versuche, obwohl sie zunächst immer als vorläufig zu betrachten
sind, kennenzulernen.

Nimmt man als Einheiten an:
\begin{list}{}{\setlength{\leftmargin}{2.6em}\setlength{\labelwidth}{1.4em}\setlength{\labelsep}{.6em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{.2ex}}
\item[1)] das Gewicht (d. h. die \textls[120]{Masse}), die man ein Milligramm nennt,
\item[2)] den Millimeter,
\item[3)] diejenige beschleunigende Kraft, bei der in einer Sekunde das Doppelte
der Fallstrecke 1 Millimeter beträgt (wobei also die Schwere in
Göttingen \(=9812\) ist),
\end{list}
\noindent so beträgt die Intensität der horizontalen Komponente des Erdmagnetismus in Göttingen
\begin{center}
nach Versuchen vom 22.—26. Juli mit\\[.4ex]
\begin{tabular}{@{}r@{\quad}c@{\quad}l@{}}
Nadel 1 & . . . . . & \(=1{,}7762\)\\
mit Nadel A & . . . . . & \(=1.7780\)\\[-.5ex]
&\multicolumn{2}{r@{}}{\rule{8em}{.4pt}}\\[-.5ex]
&im Mittel&\(1{,}7771\)\textsuperscript{*}),\\
\end{tabular}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{}
\footnotetext{\textsuperscript{*}) Die Zahl bleibt dieselbe, wenn man das Gramm beziehungsweise den Meter als
Einheit verwendet.}\endgroup
\noindent von dem die beiden Einzelergebnisse also um nicht viel mehr als den \(2000^{\text{ten}}\) Teil
\clearpage\SourceLeaf{87}\HistoricalHead{82}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent abweichen. Die \textls[120]{Veränderung} der Intensität während eines Tages ist öfter
4-mal so groß.

Ein früherer Versuch, der mit fast derselben Sorgfalt durchgeführt wurde, ergab
\[
1{,}7650
\]
\noindent allerdings in einem anderen Raum, in dem gerade die örtlichen Gegebenheiten einen Unterschied von gut und gern \(\frac{1}{2}\) P[ro]z[ent]
leicht erklären, da sich Eisen nirgends vermeiden ließ. Ich werde
demnächst auch versuchen, das Verhältnis der Intensität im erstgenannten Raum zu derjenigen ganz
im Freien zu bestimmen.

Noch frühere Versuche, bei denen aber manche Vorsichtsmaßnahmen\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}
\footnotetext{\textsuperscript{*}) Z. B. auch wegen der Torsion der Fäden.}\endgroup\ noch nicht ausreichend
berücksichtigt worden waren, ergaben mit anderen Nadeln und in \textls[120]{anderen Räumen}
\begin{center}
\begin{tabular}{@{}r@{\quad}c@{\quad}l@{}}
am 21. Mai & . . . . . & \(1{,}788\)\\
24. Mai & . . . . . & \(1{,}777\)\\
4. Juni & . . . . . & \(1{,}779\).
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Ich habe mir noch eine Menge Untersuchungen vorgenommen, die aber
viel Zeit in Anspruch nehmen werden, z. B. über den Einfluss der
Temperatur auf die Nadeln, über die allmähliche Abnahme der magnetischen
Kraft in den Nadeln, wenn sie anfangs so stark wie möglich magnetisiert sind
und dann \textls[120]{teils mit, teils ohne} Anker aufbewahrt werden, über das
Verhalten anderer Körper, ganz besonders des Neusilbers usw. Bei all diesen
Arbeiten wird mir die Hilfe des hervorragenden \textsc{Weber} äußerst wertvoll sein. —
Vielleicht wird unsere Regierung, wenn die Geldklemme nicht zu groß ist,
demnächst nicht abgeneigt sein, ein eigenes magnetisches Häuschen, in dem es gar
kein Eisen gibt, zu errichten. Ich werde das aber erst beantragen, wenn
alle meine Vorarbeiten hinreichend \textls[120]{ausgereift} sind.

Für meine Vorrichtungen spricht noch ein weiterer Umstand. Meine
beiden völlig gleichen Apparate, die für \textls[120]{alle} Fragen, nur die Inklination
ausgenommen, ausreichen und die oben genannte Genauigkeit erreichen, kosten
einschließlich der 6 Stahlstäbe, von denen jeder fast 1 {℔} wiegt, zusammen nur 81 \HistoricalCurrencyLSeven;
Apparate von \textsc{Gambey} für die absolute Deklination, die tägliche Variation und die Schwingungsdauer
würden, obwohl sie das alles nur sehr unvollkommen leisten, vielleicht
zusammen, \textls[120]{jeweils nur einer}, fast 20-mal so viel kosten. Ich werde zunächst
\clearpage\SourceLeaf{88a}\HistoricalHead{83}{R}{GAUSS AN ENCKE}
\noindent noch eine Reihe von Stäben aus englischem Gussstahl anfertigen lassen, die, wie
meine Erfahrungen zeigen, nicht nur eine stärkere Magnetisierung annehmen, sondern
sie auch beständiger bewahren als Nadeln aus Zementstahl. . . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{88b}\HistoricalHead{83}{R}{GAUSS AN ENCKE}\HistoricalFoot{}{11\textsuperscript{*}}
\begin{center}[8.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 18. August 1832.\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Ich habe meine Arbeiten zum Magnetismus seit meinem letzten
Brief fortgesetzt; meine Apparate, die ich in doppelter Ausführung anfertigen zu lassen für
nötig gehalten habe, sind in sehr vielen Punkten weiter verbessert worden, und
es bleibt jetzt eigentlich gar nichts weiter zu wünschen übrig als ein vor
dem Einfluss von Eisen in der Nähe und vor Luftzug vollständig geschützter Raum. Mein Hauptaugenmerk ist
noch auf die absolute Intensität gerichtet, und ich habe vor, über
diesen Teil der Untersuchungen zuerst etwas öffentlich zu sagen, wahrscheinlich
in einem Vortrag vor der Sozietät. Innerhalb einiger Monate wird sich vielleicht
die Ausarbeitung, mit der ich bereits einen kleinen Anfang gemacht habe,
abschließen lassen. Etwas Bestimmtes kann ich darüber aber nicht sagen. Ich hasse
alles übereilte Publizieren und möchte immer nur Ausgereiftes vorlegen, und so
kommt es dann nicht selten vor, dass wegen dieses oder jenen Umstands, der,
\textls[120]{nachdem} er geklärt ist, wenige Zeilen füllt, eine wochen- oder monatelange
Verzögerung entsteht. In der bisherigen Darstellung der Lehre vom Magnetismus
findet sich aber so viel Vages, Nichtssagendes, Unlogisches (sogar bei
\textsc{Biot}),
\ dass hier zunächst ganz von vorn aufgebaut werden muss. Dazu gehört
der \textls[120]{Begriff} der Pole. Dann der schreiende Widerspruch, dass man
zunächst annimmt, \textls[120]{in jedem Teilchen} einer Nadel sei ebenso viel nördlicher
wie südlicher Magnetismus, und danach doch immer so spricht, als sei
an einem Ende der Nadel bloß der eine, am anderen der andere Magnetismus.
Diese Verworrenheit bei \textsc{Biot} hat mich im vergangenen Herbst, als ich anfing, mich
mit diesen Dingen zu beschäftigen, zunächst lange gequält. Ich konnte mit \textls[120]{seinem}
freien Magnetismus überhaupt keinen Sinn verbinden. Durch die Verknüpfung mit der
Elektrizität hat \textsc{Biot} die Sache nur noch verworrener gemacht. Ich bin nun freilich
\clearpage\SourceLeaf{89}\HistoricalHead{84}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent in diesen Dingen schon lange zu völliger Klarheit gelangt, doch es gehören
dazu mehrere neue, höchst interessante Lehrsätze, die \textls[120]{sehr tief} liegen, deren
\textls[120]{Entwicklung} die Grenzen der Abhandlung, die ich mir zunächst vorgenommen habe, weit,
sehr weit überschreiten würden und die ich daher \textls[120]{in dieser} nur mit wenigen
Zeilen werde andeuten müssen. Doch es ist von jeher mein gewissenhaft
befolgter Grundsatz gewesen, solche Andeutungen, die aufmerksame Leser in
jeder meiner Schriften in großer Zahl finden (siehe z. B. meine \textit{Disquis.
Arithmet.} pag. 593),
\ stets erst dann zu machen, wenn ich den Gegenstand
für mich selbst vollständig geklärt habe, und so werden Sie verstehen, dass der
oben erwähnte Fall öfter eintreten kann, dass man, um mit gutem Gewissen eine einzige
Zeile schreiben zu können, monatelang nachdenken muss.
Diese Art zu arbeiten kann mitunter die Folge haben und hat sie mitunter
gehabt, dass auf Dinge, die ich schon seit vielen Jahren besaß, später
auch andere ihrerseits kommen und mir bei der Veröffentlichung zuvorkommen;
sie kann vielleicht auch zur Folge haben, dass manches eines Tages mit mir
ganz untergeht, und ich weiß, dass einige meiner Freunde wünschen, dass ich
weniger in diesem Geist arbeite: Das wird aber nie geschehen; ich
kann nun einmal an Lückenhaftem keine rechte Freude haben, und eine Arbeit,
an der ich keine Freude habe, ist mir nur eine Qual. Möge auch jeder in
\textls[120]{dem} Geist arbeiten, der ihm am meisten zusagt. Was übrigens den vorliegenden
speziellen Fall betrifft, so hoffe ich, dass sich bei der Ausarbeitung
nicht allzu viel finden wird, was mich noch lange aufhält.

Nach Abschluss dieser ersten Arbeit bin ich nicht abgeneigt, ein
ausführlicheres Werk in deutscher Sprache über alle mit meinen Apparaten
durchzuführenden Beobachtungen ins Auge zu fassen, in dem dann auch diese Apparate
selbst vollständig beschrieben würden, was tatsächlich für sich genommen schon
ein kleines Werkchen erfordert und in jener Abhandlung ausgeklammert
bleiben muss, zumal das ohne Zeichnungen gar nicht möglich wäre.
Alle Beobachtungen dieser Art gehören übrigens zu den reizvollsten, die ich
kenne. Sie übertreffen in dieser Hinsicht auch die astronomischen, denen sie
an Präzision fast gleichkommen, ja die sie in gewisser Hinsicht sogar übertreffen. Bei
der Winkelmessung kann man \(2''\) deutlich sichtbar machen, und es ist
\clearpage\SourceLeaf{90a}\HistoricalHead{85}{R}{GAUSS AN ENCKE.}
\noindent hauptsächlich nur der schwer ganz zu vermeidende Luftzug, der dabei stört,
sodass man hinter dieser Genauigkeit zurückbleibt. Das lässt sich jedoch durch Wiederholung der Messungen
wieder ausgleichen. Bei allen Zeitbestimmungen im Zusammenhang
mit Schwingungen hingegen ist die Präzision eindeutig viel größer als bei
Beobachtungen am Pass[age]instr[ument]. Es geht immer nur um
Hundertstel einer Sekunde, mit etwas Übung nie um Zehntel. Ich
würde diese Präzision selbst für unglaublich halten, wenn ich sie nicht seit Monaten
täglich vor mir sähe. Ich glaube, Sie würden es nicht bereuen, nach
Göttingen gereist zu sein, um das selbst zu sehen. Die Reise ist
ja jetzt in 40 Stunden möglich. Wie sehr Sie mich durch einen solchen Besuch
erfreuen würden, brauche ich Ihnen nicht zu sagen. Mit dem Wunsch, bald
wieder durch einige Zeilen von Ihnen erfreut zu werden, stets
\begin{flushright}
\begin{tabular}{c}
Ihr in Freundschaft ganz ergebener\\[.8ex]
C. F. \textsc{Gauss}.
\end{tabular}
\end{flushright}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{90b}\HistoricalHead{85}{R}{GAUSS AN ENCKE.}
\begin{center}[9.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 20. August 1833.\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Unser großer galvanischer Stromkreis (6000—7000 Fuß Draht) ist schon lange
ungestört in Betrieb, und schon oft haben wir einander mit bestem Erfolg ganze kurze
Sätze telegrafisch übermittelt. Ganz besonders bemerkenswert und
anfangs für mich überraschend (obwohl man es nach der richtigen Theorie hätte vorhersehen
können) war der Umstand, dass es dabei gar keiner großen
Platten oder starken Säuren bedarf; je \textls[120]{eine} Kupfer- und Zinkplatte, etwa so
groß wie ein preußischer Taler, und eine mit \textls[120]{reinem Brunnenwasser}
benetzte Tuchscheibe, ja sogar mit \textls[120]{destilliertem} Wasser, reichen vollkommen aus, ja sind sogar
für die bisherigen Anordnungen (die ursprünglich nicht \textls[120]{diesen} Zweck hatten)
noch zu stark; die größte Platte (sofern man \textls[120]{nur ein Paar} nimmt) zusammen mit
starker Säure hätte nur etwa eine doppelt so große Wirkung. . . . . .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{91}\HistoricalHead{86}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[10.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 21. März 1834.\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Gestern und heute habe ich zum ersten Mal mit der Untersuchung der stündlichen
Variationen begonnen. Meistens wurde (während der 44 Stunden) von
10 zu 10 Minuten aufgezeichnet, jedoch so, dass jeder Eintrag ein Mittelwert aus den Beobachtungen zu
den 5 nächstliegenden vollen Minuten ist; z. B. wurde für \(8^{\mathrm{h}}\,50'\) um
\(8^{\mathrm{h}}\,48'\,0''\), \(49'\,0''\), \(50'\,0''\), \(51'\,0''\), \(52'\,0''\) nach einer Uhr beobachtet, die genau die mittlere Zeit anzeigt.
Der Verlauf am ersten Tag war ganz wie gewöhnlich, aber in der
vergangenen Nacht von \(3^{\mathrm{h}}\) bis \(8^{\mathrm{h}}\) sind große Anomalien aufgetreten, auf deren
Gleichlauf mit anderen Beobachtungen ich sehr gespannt bin. Wir 5 haben uns
die Wachen aufgeteilt und in diesem Augenblick, am 21. März um \(11^{\mathrm{h}}\) abends, ist noch
ein Beobachter bei der Arbeit. Reiste Herr \textsc{Höfer} einen Tag später ab, so würde
ich ihm gleich die Abschrift mitgeben, die nun später an H[errn] \textsc{Poggendorff}
eingeschickt wird.

Eine \textls[120]{vorläufige} Intensitätsbestimmung (einiges Zubehör dafür ist erst
vor kurzem fertig geworden) hat in diesen Tagen \(1{,}769\) ergeben und liegt damit
zwischen den älteren Bestimmungen.

Der Gebrauch großer Nadeln hat etwas überaus Angenehmes. Die Amplitude
der Schwingung nimmt so langsam ab, dass sie erst nach 2 oder \(2\frac{1}{4}\)
Stunden auf die Hälfte gesunken ist.

Die Skala umfasst einen (ganzen) Bogen von \(7\frac{1}{2}\) Grad; beginnt man also mit
so kleinen Schwingungen, dass sie noch innerhalb der Skala liegen, so sind
die Schwingungen selbst nach 12 Stunden noch groß genug, um sicher beobachtet
zu werden. Hänge ich eine neue Nadel mit noch unbekannter
Schwingungsdauer auf, so reicht die Beobachtung eines halben Dutzends Schwingungen
aus, um nach 4 oder 5 Stunden über die Zahl der inzwischen erfolgten
Schwingungen nicht im Ungewissen zu sein. Die derzeit aufgehängte Nadel
braucht \(21''\), sie gehört aber noch nicht zu den stärksten; die kräftigste würde etwa
\(19''\) brauchen.

Eine Hauptschwierigkeit besteht darin, sich gute Spiegel zu beschaffen. Ein von
\textsc{Repsold} angefertigter erwies sich als \textls[120]{ganz unbrauchbar}. Jetzt ist ein Spiegel,
50 mm hoch und 75 breit, eingesetzt, den wir durch Zerschneiden und Folieren
\clearpage\SourceLeaf{92a}\HistoricalHead{87}{R}{GAUSS AN ENCKE.}
\noindent eines \textsc{Troughton}'schen Glasdachs gewonnen haben. Dieser ist recht gut, es
ist aber außerordentlich schwer, \textls[120]{gute} Spiegel von solcher Größe herzustellen.
Ein Handwerker in Braunschweig beschäftigt sich jetzt mit dieser Aufgabe. Ein
paar kleinere, die er als Probe hierhergebracht hat, werde ich morgen ausprobieren.
Der, wie gesagt, ganz missratene von \textsc{Repsold} maß nur 40 mm bis
60 mm. Noch kleinere, aber für meinen Zweck \textls[120]{viel} zu kleine, haben wir
früher aus München erhalten; sie sind sehr gut, aber die Schwierigkeit
wächst mit der Größe. . . . . . . . . . . . . . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{92b}\HistoricalHead{87}{R}{GAUSS AN ENCKE.}
\begin{center}[11.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 14. Juni 1834.\end{center}
\noindent\hspace*{\parindent}Für die freundliche Mitteilung der Berliner magnetischen Beobachtungen
vom 21. und 22. März bin ich Ihnen, mein liebster Freund, noch
meinen herzlichsten Dank schuldig. Man erkennt darin, wie Sie auch
selbst schon bemerkt haben, die Spur der in den Frühstunden des zweiten
Tages hier wahrgenommenen Anomalien, aber zugleich auch die Notwendigkeit
\textls[120]{viel} kürzerer Zeitabstände, wenn man solche Anomalien und ihren
Gleichlauf an verschiedenen Orten vollständig überblicken will. Die Zahlen
der hiesigen Beobachtungen würde ich Ihnen gern zur Verfügung stellen; doch
ihre Veröffentlichung könnte wohl nur \textls[120]{in dem} Fall von Interesse
sein, wenn an irgendeinem dritten Ort viel detailliertere Beobachtungen
gemacht worden sind als in Berlin.

Am 4. und 5. Mai wurden die Beobachtungen hier noch viel detaillierter durchgeführt
als beim ersten Mal, nämlich durchweg von 10 zu 10 Minuten, ja wenigstens
zur Hälfte in noch kürzeren Abständen, nämlich von 5 zu 5 Minuten und bei besonderen
Vorkommnissen durchgehend von Minute zu Minute. Bei Beobachtungen von 10
zu \(10'\) sähen die Aufzeichnungen also so aus:
\clearpage\SourceLeaf{93}\HistoricalHead{88}{L}{PHYSIK. BRIEFWECHSEL.}
\GaussNewcommand{\LTimePair}[6]{\begin{array}{@{}r@{\;}r@{\;}r@{}}#1&#2&#3\\#4&#5&#6\end{array}}
\begin{center}\small
\(\text{Schema A.}\quad
\left.\begin{array}{@{}r@{\;}l@{\quad}l@{}}
\left.\LTimePair{8^{\mathrm{h}}}{57'}{49''}{}{58}{10}\right\}&\text{Mittel}&\text{. . .}\quad\text{gilt für }8^{\mathrm{h}}\,58'\\[.7ex]
\left.\LTimePair{}{58}{49}{}{59}{10}\right\}&\text{Mittel}&\text{. . . . . .}\quad8\;59\\[.7ex]
\left.\LTimePair{}{59}{49}{9}{0}{10}\right\}&\text{Mittel}&\text{. . . . . .}\quad9\;0\\[.7ex]
\left.\LTimePair{}{0}{49}{}{1}{10}\right\}&\text{Mittel}&\text{. . . . . .}\quad9\;1\\[.7ex]
\left.\LTimePair{}{1}{49}{}{2}{10}\right\}&\text{Mittel}&\text{. . . . . .}\quad9\;2\\[-.5ex]
\cline{1-1}
9\quad2\;49\quad&&\\
\text{etc. etc.}\quad&&
\end{array}\right\}\quad
\begin{gathered}\text{Mittel aus allen}\\\text{als für }9^{\mathrm{h}}\,0'\text{ gültig}\\\text{betrachtet.}\end{gathered}\)
\end{center}
\noindent\hspace*{\parindent}Bei Aufzeichnungen von 5 zu 5 Minuten wurde wohl im Halbminutentakt beobachtet,
insbesondere von Herrn \textsc{Listing} und Herrn Prof. \textsc{Weber}. Zum Beispiel:
\begin{center}\small
\(\text{Schema B.}\quad
\begin{array}{@{}r@{\quad}c@{\quad}r@{}}
\LTimePair{10^{\mathrm{h}}}{58'}{49''}{}{59}{10}&\text{. . . . . . . .}&10^{\mathrm{h}}\;59'\;0''\\[-.5ex]\cline{1-1}
\LTimePair{}{59}{19}{}{59}{40}&\text{. . . . . . . .}&10\;59\;30\\[-.5ex]\cline{1-1}
\LTimePair{}{59}{49}{11}{0}{10}&\text{. . . . . . . .}&11\;0\;0\\[-.5ex]\cline{1-1}
\LTimePair{}{0}{19}{}{0}{40}&\text{. . . . . . . .}&11\;0\;30\\[-.5ex]\cline{1-1}
\LTimePair{}{0}{49}{}{1}{10}&\text{. . . . . . . .}&11\;1\;0
\end{array}\)
\end{center}
\noindent Ich selbst habe gewöhnlich nur von 10 zu \(10'\) nach A, zuweilen von 5 zu \(5'\)
teils nach A, teils nach B beobachtet.

An diesen Tagen, besonders am zweiten (5. Mai), haben sich nun bemerkenswerte
Anomalien gezeigt, von denen man bei Aufzeichnungen von Stunde
zu Stunde kaum eine Vorstellung bekommen hätte. Ich muss es daher als
etwas sehr Interessantes ansehen, dass diesmal entsprechende Beobachtungen
fast ebenso detailliert vorliegen. Herr \textsc{Sartorius} hat nämlich
in Waltershausen mit Unterstützung von zwei Gehilfen an einem zwar kleineren,
\clearpage\SourceLeaf{94}\HistoricalHead{89}{R}{GAUSS AN ENCKE.}\HistoricalFoot{XI1.}{12}
\noindent aber dem hiesigen ähnlichen Apparat beobachtet und mir die Mittel von 10 zu
\(10'\), wie sie sich aus dem Schema A ergeben, mitgeteilt. Der Beobachtungsort
zwischen Meinungen und Münnerstadt liegt ein paar Zeitminuten
östlich von Göttingen.

Herr \textsc{Sartorius} hat in den ersten Stunden versäumt, erneut nach der
Marke zu sehen, die er dann um \(10^{\mathrm{h}}\,40'\) zu seinem Schrecken erheblich
verstellt vorfand. Von da an hat er jede Stunde mehrmals nachgesehen und
nötigenfalls nachjustiert. Die ersten Beobachtungen sind daher zu verwerfen;
ich habe sie jedoch punktiert mit eingezeichnet.

Sie werden nun gewiss mit freudiger Überraschung die grafische Darstellung
der Göttinger und Waltershauser Beobachtungen (jene schwarz, diese
rot), im gleichen Maßstab gezeichnet, auf dem beiliegenden Blatt,
\ in der unteren
Hälfte, betrachten. Die großen, schnell wechselnden Anomalien erkennt man
alle wieder, und selbst bei den meisten kleineren findet man eine deutliche Spur.
Ja, ich halte es für wahrscheinlich, dass die Übereinstimmung noch verblüffender ausfallen
würde, wenn die Waltershauser Beobachtungen in den kritischen Stunden
ebenfalls statt von 10 zu 10 Minuten (wobei kleinere Unregelmäßigkeiten verwischt werden)
von 5 zu 5 Minuten gemacht worden wären. Ich habe Herrn \textsc{Sartorius} aufgefordert,
mir noch die vorhandenen Ergebnisse für jede einzelne Minute statt
der daraus gewonnenen Mittel zu schicken, und hoffe, dass sich dann auch die Spur
der \textls[120]{hier mit größter Gewissheit} am 5. Mai morgens \(8^{\mathrm{h}}\text{—}8^{\mathrm{h}}\,20'\)
bemerkten Absenkung finden wird. Ich merke nur noch an, dass die Göttinger
Zahlen \textls[120]{nicht} anhand von Mitteln aus je 5 Werten, sondern direkt anhand der \textls[120]{einzelnen}
vorhandenen Minutenwerte zuerst in eine Zeichnung mit 5-mal größerem
Maßstab und anschließend nach Augenmaß verkleinert (in die entsprechenden
Quadrate) eingetragen wurden.

Zum Vergleich habe ich in der oberen Hälfte des Blattes nun auch
noch die hiesigen Beobachtungen vom 21. 22. März in \textls[120]{demselben} Maßstab
gezeichnet und darunter die mir von Ihnen mitgeteilten Berliner Zahlen,
ohne jedoch diese Punkte durch Linien zu verbinden, weil dabei zwangsläufig zu viel Willkür
eingeflossen wäre.

Ich glaube, dass sich aus den erwähnten Tatsachen ganz zweifelsfrei
\clearpage\SourceLeaf{95}\HistoricalHead{90}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent ergibt, dass nicht bloß die größeren Ausschläge, sondern selbst die
kleineren und in kurzen Abständen wechselnden Schwankungen \textls[120]{nicht} lokal, sondern
durch Kräfte, die über sehr große Entfernungen hinweg wirken,
hervorgerufen werden, und das Interesse an den gleichzeitig an vielen Orten
durchzuführenden Beobachtungen wächst damit umso mehr. Am 21. u.
22. Juni soll hier wieder fleißig beobachtet werden, obwohl ich dabei
Herrn Dr. \textsc{Weber} nach seinem Weggang schmerzlich vermissen werde. Herr \textsc{Listing}
wird wahrscheinlich diesmal noch teilnehmen können; auch ein anderer Zuhörer
von mir hat bisher versucht, sich darin zu üben. Herr Hofrat \textsc{Harding} hat
das aber noch zu sehr vernachlässigt, als dass man diesmal schon auf seine Unterstützung
zählen könnte.

Unser großer galvanischer Stromkreis ist seit 6 Wochen wieder ganz in Ordnung,
\textsc{Schumacher} hat ihn noch in Betrieb gesehen. Eine daneben aufgehängte Glasglocke
zum Klingen zu bringen, einen daneben aufgestellten, auf einer etwas schmalen Basis
stehenden Körper umzuwerfen, einen Wecker auszulösen und dergleichen, ist ganz
leicht.
\ Der Multiplikator hat 200 Windungen, und die gesamte Drahtlänge
des Stromkreises dürfte etwa 9000 Pariser Fuß betragen. Dennoch ist die Wirkung
noch zu stark für die alphabetische Telegrafie, selbst wenn man nur ein einziges Plattenpaar,
so groß wie 1 preußischer Taler, und \textls[120]{reines Brunnenwasser} nimmt,
was anfangs Erstaunen hervorruft, aber doch ganz in Ordnung ist.

Eine recht genaue Wiederholung der Intensitätsbestimmung hoffe ich
nun bald vornehmen zu können. Ich muss dann nur einmal 4—5 Tage am Stück
ganz dabei bleiben können, und leider ist meine Zeit durch allerlei
Verpflichtungen stark zersplittert.

Die in Uslar bestellten Stäbe sind nun alle fertig, wenn auch noch nicht
hier und noch nicht gehärtet. Die 8 großen (je 25 {℔}) sind aber hier
und schon gehärtet und durch Streichen magnetisiert. Zusammengesetzt werden sie einen guten
Streichmagneten bilden.

Bitte übermitteln Sie Herrn \textsc{von Humboldt} mit meinen ergebensten Grüßen
die grafische Darstellung, wobei ich nur um Entschuldigung dafür bitte,
dass sie nicht schön ist. Ich hatte sie zunächst bloß für meinen eigenen Gebrauch
gezeichnet, glaubte aber, dass es für Sie interessant sein würde, davon
\clearpage\SourceLeaf{96}\HistoricalHead{91}{R}{GAUSS AN ENCKE.}\HistoricalFoot{}{12\textsuperscript{*}}
\noindent Kenntnis zu nehmen, und mir fehlte die Zeit, eine saubere Zeichnung anzufertigen.
Wenn Sie es für angemessen halten, können Sie auch der Königlichen Akademie
vom Inhalt dieses Briefes mitteilen, was Sie möchten.

\textsc{Schumacher} teilt mir mit, dass \textsc{Oerstedt} beabsichtige, im Laufe des
Sommers, vielleicht zusammen mit \textsc{Hansteen}, auch hierherzukommen.
\textsc{Schumacher} hat hier für sich vorerst einen Apparat wie den kleineren
(mit einer 1 {℔} schweren Nadel) bestellt; ein anderer von \textls[120]{derselben} Größe wie
der hiesige große ist vor einigen Tagen für Leipzig fertig geworden und bereits
dorthin abgeschickt worden. Wenn ich Herrn \textsc{Weber} richtig verstanden habe, ist
auch einer für Dresden bestellt.

Ich muss in Bezug auf die Zeichnungen noch bemerken, dass sie
überall nur nach der nominellen Zeit (Uhrzeit) angefertigt wurden. In Göttingen
stimmte diese bis auf ein paar Sekunden mit der mittleren Ortszeit überein; in Waltershausen ging
die Uhr etwa 1—2 Minuten vor, was zusammen mit dem Längenunterschied
eine Verschiebung um etwa 3—4 Minuten nötig machen würde, um die
dortigen Beobachtungen mit den Göttinger zu synchronisieren. Mir scheint,
dass man das selbst in der Zeichnung an den markanten Stellen
wiedererkennt. Ich möchte behaupten, dass,
\begin{list}{}{\setlength{\leftmargin}{\parindent}\setlength{\rightmargin}{0pt}\setlength{\topsep}{0pt}\setlength{\partopsep}{0pt}}
\item[] wenn in Waltershausen mit einem ebenso empfindlichen Gerät beobachtet
worden wäre, wie es das hiesige ist (beim dortigen entspricht 1 Skalenteil oder
Millimeter \(52''\,5\), also \(\frac{5}{2}\)mal so viel wie hier) und die Aufzeichnungen in
den letzten 6 Stunden Minute für Minute gemacht worden wären, man daraus
den Längenunterschied bis auf einen \textls[120]{kleinen Bruchteil einer Minute}
genau ableiten könnte, vorausgesetzt, dass die dabei wirkenden
Kräfte den hier in Frage kommenden Raum in unmerklich kurzer Zeit
durchdringen.
\end{list}
\noindent\hspace*{\parindent}Ob diese Voraussetzung zutrifft oder nicht, ist allerdings noch unbekannt;
aber ich lebe in der Hoffnung, dass, wenn es vielleicht in naher Zukunft ähnliche
Einrichtungen wie die hiesige in Altona, Copenhagen, Christiania, Berlin
und Russland (vielleicht auch Nord-Amerika) gibt, wir über diese außerordentlich interessante
Frage bald Klarheit gewinnen werden.

Behalten Sie in freundschaftlicher Erinnerung
\begin{flushright}Ihren treu ergebenen\end{flushright}
\noindent\hspace*{\parindent}Göttingen, 14. Juni 1834.\hfill C. F. \textsc{Gauss}.\hspace*{3em}
\clearpage\SourceLeaf{97a}\HistoricalHead{92}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent\hspace*{\parindent}P. S. Damit Sie mich nicht missverstehen, muss ich noch eine Bemerkung
hinzufügen. Ich erwarte gar nicht, dass die Waltershauser Beobachtungen,
wären sie ebenso detailliert wie die hiesigen, eine genaue Kopie davon
liefern würden, sondern finde es vielmehr sehr natürlich, wenn die Wirkungen,
je weiter sie vom eigentlichen Herd entfernt sind (den wir doch der Wahrscheinlichkeit
nach weit nördlich von Göttingen zu suchen haben), desto stärker abflachen.
Die Zukunft wird uns darüber schon Aufschluss geben.
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{97b}\HistoricalHead{92}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[12.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 8. August 1834.\end{center}
\noindent\hspace*{\parindent}Anbei übersende ich Ihnen, mein liebster Freund, die am 6. und
7. d. hier gemachten magnetischen Beobachtungen, die für sich selbst sprechen
werden und von denen Sie nach Belieben Gebrauch machen können. Mir selbst
hat mein leider noch anhaltendes Unwohlsein eine unmittelbare Teilnahme
diesmal nicht erlaubt. Ich habe mich darauf beschränkt, gelegentlich eine kleine
Reihe genau gleichzeitiger korrespondierender Beobachtungen in der Sternwarte
mit der 25-pfündigen Nadel zu machen, die, ebenso wie ähnliche an früheren
Tagen, eine höchst bemerkenswerte Übereinstimmung zeigen und beweisen, dass auch
die kleinen Sprünge innerhalb weniger Minuten, die uns früher öfter beunruhigt
haben, durchaus real sind, obwohl erst ein künftiger Vergleich mit
präzisen Beobachtungen an weiter entfernten Orten zeigen wird, ob auch diese \textls[120]{sehr weit}
entfernte Ursachen haben. Jedenfalls sind die Intervalle von 5 zu 5 Minuten
keineswegs zu kurz, sondern in Zeiten starker oder rasch aufeinanderfolgender Anomalien
eher noch zu lang. Doch ohne sehr viel Personal wäre es kaum
machbar, 44 Stunden lang jede Minute Aufzeichnungen zu machen. Doch
wenn die präzisen Apparate erst noch weiter verbreitet sind, dürfte
es nützlich sein, gelegentlich solche korrespondierenden Beobachtungen in sehr
kurzen Intervallen für einige wenige Stunden zu vereinbaren. Wir
haben hier schon gelegentlich solche Aufzeichnungen gleichzeitig an beiden Apparaten
mit 5 bis 6 Ergebnissen pro Minute gemacht und versuchsweise sogar einmal
\textls[120]{dadurch} die Uhren verglichen, was sich nachträglich als bis auf 12 Sekunden genau
erwies. Ich neige zu der Annahme, dass sich anhand der Erscheinung am 7. August
\clearpage\SourceLeaf{98a}\HistoricalHead{93}{R}{GAUSS AN ENCKE.}
\noindent um \(7\frac{3}{4}\) Uhr abends der Längenunterschied zwischen Göttingen und anderen Orten
wohl viel genauer als durch Mond- oder Trabantenfinsternisse bestimmen
ließe. \textsc{Webers} Aufzeichnungen für \(7^{\mathrm{h}}\,40'\) ergaben stets für jede
Schwingungsdauer \((20'')\) eine Zunahme um zwei Skalenteile.

Alle hiesigen Teilnehmer erwarten nun mit Spannung die korrespondierenden
Beobachtungen, besonders die von Ihnen. Der Leipziger Apparat scheint
am 22. Junius noch nicht ausreichend gegen den Luftzug geschützt gewesen
zu sein; hoffentlich diesmal besser. \textsc{Sartorius} und \textsc{Listing} werden in München
beobachtet haben. \mbox{. . . . . . . . . . . . . . . . . . . . .}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{98b}\HistoricalHead{93}{R}{GAUSS AN ENCKE.}
\begin{center}[13.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 14. September 1834.\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Mein Sohn und Dr. \textsc{Goldschmidt} haben schon mehrmals
gleichzeitige Beobachtungen in der Sternwarte und im M[agnetischen] O[bservatorium]
gemacht, die eine bewundernswerte Übereinstimmung zeigen,
selbst in den Zehnteln der Skalenteile. Versuchsweise wurden dadurch einmal
die Uhren verglichen, und obwohl dabei keinerlei größere Anomalien
der magn[etischen] Dekl[ination] aufgetreten waren, erwies sich doch
das Ergebnis beim nachträglichen Vergleich mithilfe des Chronometers
als bis auf wenige Zeitsekunden genau. Also eine neue Methode der Längenbestimmung.

Hier wurden bereits einige Versuche mit den Beobachtungen gemacht,
bei denen ein 4 {℔} schwerer Stab durch ein kleines, an einem Ende aufgelegtes Gewicht
horizontal ausgerichtet wurde und anschließend, nach Umkehrung der Pole, am anderen
Ende. Also die \textsc{Coulombsche} Methode unter Anwendung des Prinzips, die
Horizontalstellung mithilfe von Spiegel, Skala und Fernrohr zu ermitteln.

Das Fernrohr in der oberen Etage, die Skala an der Decke. Eine vollständige
Beschreibung wäre für einen Brief zu umfangreich und würde die Darlegung
mehrerer dabei zu berücksichtigender Gesichtspunkte erfordern. Aber
die Abbildung auf der folgenden Seite wird eine ungefähre Vorstellung vermitteln. Dieser Versuch wurde gar nicht in
der Absicht gemacht, die Inklination selbst zu bestimmen (da der Raum im
physikalischen Kabinett dafür gar nicht geeignet ist, weil Eisen und andere Magnetstäbe in
\clearpage\SourceLeaf{99a}\HistoricalHead{94}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent der Nähe waren, weshalb ich auch das Ergebnis noch gar nicht berechnet habe),
\par\noindent\begin{minipage}[t]{.29\linewidth}\vspace{0pt}\centering
\GaussFigure{g-014}{\begin{tikzpicture}[x=.002in,y=-.002in,line width=.7pt,line cap=round,line join=round]
\draw (35,210)--(675,218);
\draw (213,213)--(365,215)--(365,228)--(212,227)--cycle;
\fill (212,227)--(366,228)--(365,239)--(362,243)--(359,246)
 --(354,244)--(349,241)--(340,241)--(336,243)--(329,242)
 --(324,244)--(319,242)--(313,243)--(308,241)--(302,242)
 --(296,240)--(291,242)--(286,241)--(280,240)--(275,242)
 --(269,239)--(265,241)--(260,240)--(255,239)--(249,240)
 --(244,238)--(239,239)--(233,238)--(228,239)--(223,237)
 --(217,239)--(214,236)--cycle;
\draw (475,195)--(536,79)--(564,92)--(501,209)--cycle;
\draw (543,82)--(575,24)--(587,29)--(555,88);
\draw (482,227)--(477,241);
\draw (470,249)--(466,263);
\draw (458,269)--(452,283);
\draw (447,290)--(442,303);
\draw (437,310)--(430,324);
\draw (427,331)--(421,346);
\draw (417,350)--(413,362);
\draw (406,369)--(401,377);
\draw (239,531)--(90,806)--(139,806)--(270,531);
\draw (340,532)--(336,805)--(384,808)--(390,532);
\draw (454,532)--(576,809)--(625,810)--(480,533);
\draw (165,474)--(559,475)--(557,532)--(165,530)--cycle;
\draw (270,473)--(358,310)--(450,473);
\draw (297,470)--(360,335)--(425,469);
\draw (360,337)--(360,466);
\draw[fill=white] (306,467)--(418,470)--(418,491)--(308,489)--cycle;
\end{tikzpicture}}

\end{minipage}\hfill\begin{minipage}[t]{.67\linewidth}\vspace{0pt}
\noindent sondern nur, um zunächst zu prüfen, wie genau auf
diese Weise die Einstellung beobachtet werden
kann. Dieser Versuch ist sehr befriedigend ausgefallen;
man wird gewiss den Abstand der
beiden Auflagestellen auf weniger als \(\frac{1}{1000}\) genau bestimmen
können. Ich bin daher überzeugt, dass
sich mit dieser Methode die Inklination genauer als
mit irgendeinem Inklinatorium bestimmen
lässt, und in Zukunft werden wir gewiss diese
Messung im M[agnetischen] O[bservatorium] durchführen.
Wenn H[err] v[on] \textsc{H[umboldt]} behauptet,
\textsc{Biot} habe die Methode unbrauchbar gefunden,
\end{minipage}\par\noindent
so vermute ich, dass Ersterer sie mit einer anderen Methode verwechselt
hat, denn \textsc{Biot} selbst urteilt schon in seiner Physik\ III, p. 35, dass sie
die genaueste von allen sei. Hätte aber \textsc{Biot} später ein anderes Urteil ausgesprochen,
so würde ich daraus vorerst nichts weiter schließen, als dass er
ein schlechter Beobachter sein müsse. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{99b}\HistoricalHead{94}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[14.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 13. Oktober 1834.\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Wenn Sie die 4 Messreihen auftragen, was auf dem karierten Papier sehr schnell
geht, werden Sie bemerken, dass der Verlauf an allen vier Orten derselbe ist,
ohne eine erhebliche Störung. Allerdings bemerkt man einige, wenn auch
sehr kleine Störungen, die umso interessanter sind, weil bei ihnen die
Übereinstimmung an allen vier Orten unter Berücksichtigung des Längenunterschieds
unverkennbar ist. Besonders die kleine Senke in der Nacht, die in
Göttingen etwa um \(2^{\mathrm h}\,50'\), in Braunschweig um \(2^{\mathrm h}\,52\frac{1}{2}'\), in Leipzig um \(3^{\mathrm h}\,0'\) und in Berlin
um \(3^{\mathrm h}\,5'\) auftrat; auch der gleichzeitige steile Abfall am ersten Vormittag
um \(11^{\mathrm h}\) ist verblüffend. Schließlich wurde ich aufmerksam auf den
\clearpage\SourceLeaf{100}\HistoricalHead{95}{R}{GAUSS AN ENCKE.}
\noindent Ausschlag an demselben Vormittag um \(8^{\mathrm h}\,40'\) im M[agnetischen] O[bservatorium],
wobei ich gerade korrespondierend beobachtete und bewundernswert
genau dieselbe Kurve erhielt; die Kurve in Berlin ist ziemlich ähnlich, während
sich in Leipzig nur eine schwache Andeutung zeigt.

Auf Einladung von \textsc{Weber} hat mein Sohn in mehreren vereinbarten
Stunden am 1. u. 2. Oktober beobachtet; hier hatten wir mehr Glück. Besonders
am 1. Oktober abends, \(8\text{---}10^{\mathrm h}\), traten überaus große Anomalien auf, die
ich in der Sternwarte in völliger Übereinstimmung beobachtete. \textsc{Weber} wird wahrscheinlich
in diesen Tagen zurückkommen und die Leipziger Beobachtungen mitbringen,
auf die ich sehr neugierig bin.

Die Beobachtungen vom 23. 24. September zeigen aufs Neue, wie notwendig
und wichtig es ist, in kurzen Zeitintervallen zu beobachten. Da es jedoch
besonders an den Orten, an denen es nicht viele Helfer gibt, viel zu ermüdend
ist, solche Beobachtungen 44 Stunden lang und 8-mal im Jahr zu machen,
ist es wohl am besten, künftig die Termine anders
festzulegen und die bisherigen ganz aufzugeben. Ohnehin können die mit
\textsc{Gambeyschen} Apparaten und in langen Zeitintervallen gemachten für unsere
Zwecke als ziemlich nutzlos betrachtet werden. Ich denke, 24 Stunden und
6-mal im Jahr würden genügen, und gewiss wären, wenn auch nicht jedes Mal,
doch oft genug interessante Erscheinungen zu erwarten. Nach allen bisherigen
Erfahrungen kommen große Anomalien häufiger nachts vor; um also
solche Anomalien nicht zu zerschneiden, wäre es am ratsamsten, von einem Mittag
bis zum folgenden zu beobachten; außerdem hat dies den Vorteil, dass die
aufwendigen Vorkehrungen für die Beleuchtung nur einmal getroffen werden
müssen. Sobald \textsc{Weber} zurück ist, werden wir deshalb das Nötige miteinander abstimmen
und Ihnen mitteilen. Auch Prof. \textsc{Rosenberger} möchte in Halle teilnehmen
und wird in Kürze hierherkommen, um die Beobachtungsmethode
zu erlernen.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Durch einen dicht schließenden Kasten hat meine 25-pfündige Nadel noch beträchtlich
gewonnen. Ich werde bald präzise Bestimmungen zur Ermittlung des Temperatureinflusses
vornehmen. Einen Multiplikator mit 250---300 Windungen für die große Nadel lasse ich jetzt anfertigen. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ \raisebox{.6ex}{.}}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{101}\HistoricalHead{96}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[15.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 4. December 1834.\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Einer der früheren Apparate von 1832 (einpfündige Nadel) ist jetzt im
Physikalischen Kabinett aufgestellt, samt dem Multiplikator mit 68 Windungen und 300
Fuß Drahtlänge. Der Apparat im M[agnetischen] O[bservatorium] hat einen
Multiplikator mit 200 Windungen und 1100 Fuß Drahtlänge. Seit Juli habe
ich in der Sternwarte eine \textls[120]{25 Pfund schwere} Nadel hängen, bei der die Beobachtungen
eine bewundernswerte Übereinstimmung zeigen; seit 6 Wochen hat auch diese Nadel
ihren Multiplikator mit 270 Windungen und 2700 Fuß Drahtlänge. Alle drei Apparate
sind in einem einzigen galvanischen Stromkreis verbunden; die gesamte Drahtlänge, die Multiplikatoren
mitgerechnet, beträgt 11000---12000 Fuß. Die Versuche damit eröffnen ein
ganz neues Feld für Ergebnisse in Form präziser quantitativer Verhältnisse. Die
Unmessbarkeit der Zeit, die der Strom zum Durchlaufen braucht, ist bereits oft
festgestellt worden; wir vergleichen die Uhren dadurch auf einen kleinen Bruchteil der
Sekunde genau. Die Stärke des Stroms ist an allen Stellen dieselbe, ein
höchst wichtiges Ergebnis, dessen Gültigkeit \textls[120]{bei Regen} jedoch erst
noch geprüft werden wird. Am allerinteressantesten sind für mich die Induktionsversuche,
für die eine Spule mit 1026 Drahtwindungen vorhanden ist (die ich Ihnen vielleicht
schon voriges Jahr gezeigt habe). Ein Wechsel von
\par\nopagebreak\begin{center}
\GaussFigure{g-015}{\begin{tikzpicture}[x=.0095in,y=-.0095in,line width=.65pt]
\draw (90,22)--(50,22)--(50,44)--(90,44) (110,22)--(158,22)--(158,44)--(110,44);
\draw (90,10) rectangle (110,58);
\draw (278,23) rectangle (386,45);
\draw (423,11) rectangle (443,60);
\draw (50,104) rectangle (158,126);
\draw (191,94) rectangle (210,142);
\draw (315,105)--(278,105)--(278,127)--(315,127) (335,105)--(386,105)--(386,127)--(335,127);
\draw (315,95) rectangle (335,143);
\foreach \a/\b in {90/10,423/11,191/94,315/95}{
  \begin{scope}[shift={(\a,\b)}]
  \clip (1,1) rectangle (19,47);
  \draw[line width=.3pt]
  (0,4)--(3,1) (6,4)--(9,1) (12,4)--(15,1) (18,4)--(21,1)
  (2,8)--(5,5) (8,8)--(11,5) (14,8)--(17,5)
  (0,12)--(3,9) (6,12)--(9,9) (12,12)--(15,9) (18,12)--(21,9)
  (2,16)--(5,13) (8,16)--(11,13) (14,16)--(17,13)
  (0,20)--(3,17) (6,20)--(9,17) (12,20)--(15,17) (18,20)--(21,17)
  (2,24)--(5,21) (8,24)--(11,21) (14,24)--(17,21)
  (0,28)--(3,25) (6,28)--(9,25) (12,28)--(15,25) (18,28)--(21,25)
  (2,32)--(5,29) (8,32)--(11,29) (14,32)--(17,29)
  (0,36)--(3,33) (6,36)--(9,33) (12,36)--(15,33) (18,36)--(21,33)
  (2,40)--(5,37) (8,40)--(11,37) (14,40)--(17,37)
  (0,44)--(3,41) (6,44)--(9,41) (12,44)--(15,41) (18,44)--(21,41)
  (2,48)--(5,45) (8,48)--(11,45) (14,48)--(17,45);
  \end{scope}}
\foreach \a/\b/\c in {86/5/A,115/5/B,49/51/S,160/51/N,421/5/A,447/5/B,278/51/S,390/51/N,49/133/S,161/133/N,190/149/B,213/149/A,277/134/S,389/134/N,313/150/B,339/150/A}
  \node[inner sep=0pt,font=\small\itshape] at (\a,\b) {\c};
\node[font=\small\itshape] at (220,36) {durch};
\node[anchor=west,inner sep=0pt] at (-31,77) {dann};
\node[font=\small\itshape] at (242,119) {bis zu};
\end{tikzpicture}}
\end{center}
\noindent den man in \(1''\) bis \(2''\) ausführen kann, erzeugt in dem mit
den Enden des Spulendrahts verbundenen Stromkreis einen galvanischen Strom, der, wenn er durch den \textls[120]{ganzen}
Stromkreis fließt, eine Bewegung um 11 Skalenteile hervorruft; und da sich mit
dem Kommutator (auch Gyrotrop genannt) die entgegengesetzte Bewegung der Spule \textls[120]{für}
\textls[120]{den gleichen} Strom nutzen lässt, bringt man in kurzer Zeit die
\clearpage\SourceLeaf{102a}\HistoricalHead{97}{R}{GAUSS AN GERLING UND OLBERS.}
\noindent ganze Skala aus dem Gesichtsfeld. Am Apparat mit der 4 Pfund schweren Nadel des\linebreak M[agnetischen]
O[bservatoriums] ist die Wirkung desselben Manövers \(2\frac{1}{2}\)-mal so groß.
Diese Versuche, mit denen ich jetzt beschäftigt bin, sind umso interessanter, da
sie sehr präzise Ergebnisse liefern können, was bei rein galvanischen
wegen der Veränderlichkeit der elektromotorischen Kraft und des Widerstands
nur bedingt der Fall ist. Doch habe ich auch in Bezug auf
letztere schon überaus interessante Ergebnisse gefunden. Ein Kommutator von
anderer Bauart ist jetzt bei \textsc{Meierstein} in Auftrag gegeben worden und
wird in Kürze fertig sein. Mit diesen und einigen anderen Änderungen
hoffe ich, innerhalb einer einzigen Sekunde \textls[120]{zwei vollständige} Wechsel ausführen und
dadurch die betreffenden Zahlen mit äußerster Präzision bestimmen zu können.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{102b}\HistoricalHead{97}{R}{GAUSS AN GERLING UND OLBERS.}\HistoricalFoot{XI1.}{13}
\begin{center}[16.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad [Göttingen, Februar 1835].\end{center}
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II, 2, S. 617.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\ .\ Über das, was seit Juli 1834 hier Neues hinzugekommen ist, werde
ich vielleicht bald eine Notiz in den G. A.\, veröffentlichen.
\ Die 25-pfündige Nadel in
der Sternwarte, mit ihrem Multiplikator aus 270 Windungen bei weniger als 2700 Fuß
Drahtlänge, im großen, bis zum phys. Kabinett reichenden Stromkreis, in dem der
Strom eine Drahtlänge von fast \(\frac{1}{2}\) Meile durchlaufen muss, bietet Gelegenheit zu vielen
interessanten Versuchen, die noch lange Zeit für Beschäftigung
sorgen und für noch umfassendere sorgen könnten, wenn die Geldmittel nicht so
beschränkt wären! Ein Versuch gehört aber zu den schönsten, die in diesem
Fach je durchgeführt worden sind, und wird wohl für die meisten Naturforscher sehr überraschend
sein, obwohl ich nicht durch Zufall, sondern durch vorherige Überlegung
darauf gekommen bin und mir des Erfolgs schon sicher war, noch bevor ich ihn
durchgeführt hatte. Es ist folgender:

Wenn die 25 {℔} schwere Nadel in beträchtliche Schwingungen versetzt wird, z. B.
so große, wie der Kasten zulässt, etwa \(27^0\), so können dabei die Nadeln im
\clearpage\SourceLeaf{103}\HistoricalHead{98}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent m[agnetischen] O[bservatorium] und im phys. K[abinett] vollkommen in Ruhe sein
und es bleiben, wenn der Stromkreis nicht geschlossen ist oder eine der Nadeln
davon getrennt ist. Ist oder wird aber der Stromkreis geschlossen, sodass die
Multiplikatoren im magn[etischen] Obs[ervatorium] und im ph[ysikalischen]
K[abinett] mit eingeschaltet sind, so fangen diese beiden Nadeln augenblicklich an
mitzuschwingen. Aber am bemerkenswertesten ist die Art der Schwingungen.
Die natürliche Schwingungsdauer der Nadeln beträgt
\begin{center}\begin{tabular}{r@{\ }l@{\ }r}
25 {℔}&in der Sternwarte\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .&\(42''{,}3\)\\
4 {℔}&im m[agnetischen] O[bservatorium]\ .\quad .\quad .&\(20{,}5\)\\
1 {℔}&im ph[ysikalischen] K[abinett]\quad .\quad .\quad .\quad .&\(13{,}8\)
\end{tabular}\end{center}
\noindent sodass z. B. für die Nadel im m[agnetischen] O[bservatorium] die Stellung auf
der Skala in jedem Augenblick \(t\) durch die Formel
\[
A+R\cos\left(\tfrac{t-T}{20''{,}5}\cdot180^0\right)
\]
\noindent ausgedrückt wird, wenn \(A\) die Stellung der Nadel in Ruhe, \(R\) die an sich
beliebige halbe Schwingungsgröße und \(T\) einen Zeitpunkt bezeichnet, zu dem die Nadelstellung
ihr Maximum hatte. Wenn jedoch die gekoppelten Schwingungen
auftreten, sind sie, allgemein gesprochen, immer zusammengesetzt, und zwar aus einer
natürlichen von beliebiger und einer induzierten von bestimmter Größe. So gilt z. B.
unter den obigen Voraussetzungen die Formel
\[
A+R\cos\left(\tfrac{t-T}{20''{,}5}\cdot180^0\right)+r\cos\left(\tfrac{t-T'}{42''{,}3}\cdot180^0\right).
\]
\par\noindent\hspace*{\parindent}Dieses \(r\) ist dem Schwingungsbogen der großen Nadel proportional und,
wenn dieser am größten ist, etwa \(=20\) Skalenteile. Fast noch bemerkenswerter
ist der theoretisch vorausgesehene und durch die Erfahrung aufs Vollkommenste
bestätigte Umstand, dass die induzierten Schwingungen, die mit
den induzierenden von gleicher Dauer sind, nicht zur gleichen Zeit wie diese
beginnen, sondern um eine halbe Schwingungsdauer (das Bogenargument \(90^0\)) gegenüber diesen
verschoben sind. Die gezeichneten Figuren sehen allerliebst aus, und ich habe es
in der Hand, das \(R\) oder die natürliche Schwingung unmerklich zu
machen, wobei die Nadel dann also gezwungen ist, ausschließlich eine für sie nicht natürliche Schwingung
auszuführen; sobald der Stromkreis geöffnet wird, nimmt die Nadel
sofort wieder allein ihre natürliche Schwingung an.
\clearpage\SourceLeaf{104}\HistoricalHead{99}{R}{GAUSS AN OLBERS.}\HistoricalFoot{}{13\textsuperscript{*}}
\noindent\hspace*{\parindent}Ganz ähnliche Erscheinungen im phys. K[abinett], nur dass aufgrund der dort
gegebenen Größenverhältnisse das \(r\) kleiner wird als im m[agnetischen] O[bservatorium].

Am bemerkenswertesten von allem ist aber der ebenfalls genau vorausgesehene
Fall, in dem sich im Stromkreis eine zweite Nadel befindet, deren natürliche Schwingungsdauer
mit der der großen übereinstimmt. Ich hatte das nicht sofort realisieren können,
aber jetzt ist das auch geschehen, genau mit dem erwarteten Erfolg. Im
phys. K[abinett] wurde die Nadel, wie man es nennt, astatisch gemacht,
d. h., es wurden zwei Nadeln mit entgegengesetzten Polen verbunden, von denen die eine
ein wenig stärker ist als die andere. Auf das Nadelpaar wirkt der
\par\noindent\begin{minipage}[t]{.78\linewidth}
Erdmagnetismus schwächer, daher ist die Schwingungsdauer länger,
während der Multiplikator nicht nur ebenso stark wie vorher,
sondern sogar um fast 50 P[ro]z[ent] stärker einwirkt. So wurde
die Schwingungsdauer dieser Doppelnadel auch genau auf \(42''{,}3\)
gebracht. Der Erfolg besteht darin, dass in dem Augenblick, in dem der
Stromkreis geschlossen wird, wobei die 25 {℔} schwere Nadel schon vorher
schwang, die im ph[ysikalischen] K[abinett] sofort ebenfalls anfängt
\end{minipage}\hfill\begin{minipage}[t]{.19\linewidth}\vspace{0pt}\centering
\GaussFigure{g-016}{\begin{tikzpicture}[x=.0065in,y=-.0065in,line width=.65pt]
\draw (69,0)--(69,65);
\draw (12,65) rectangle (125,85);
\draw (65,85)--(65,138) (69,85)--(69,138);
\draw (12,138) rectangle (125,158);
\node[font=\small\itshape,inner sep=0pt] at (16,45) {N};
\node[font=\small\itshape,inner sep=0pt] at (122,45) {S};
\node[font=\small\itshape,inner sep=0pt] at (12,175) {S};
\node[font=\small\itshape,inner sep=0pt] at (124,175) {N};
\end{tikzpicture}}\end{minipage}
\par\noindent zu schwingen, und diese Schwingungen, anfangs mäßig, nahmen beständig an
Größe zu, sodass sie nach \(\frac{1}{2}\) Stunde auf 300 angewachsen waren. Hier sind
nun aber die Auslenkungen mit denen der großen Nadel \textls[120]{gleichzeitig}, wenn auch
je nach den Umständen entweder gleichsinnig (d. h. Maximum mit
Maximum) oder gegensinnig (Maximum mit Minimum). Das ganze Phänomen
ist eine Art Spiegelbild dessen, was im Sonnensystem vor sich geht,
nämlich der periodischen Störungen im ersten Fall und der Säkularstörungen im
zweiten; nur haben sie den Vorzug, dass wir, während wir bei den Planetenstörungen
bloß untätige Zuschauer sind, hier die \textls[120]{ebenso genau} oder zum
Teil \textls[120]{noch viel genauer} zu messenden Wirkungen selbst nach Belieben
hervorbringen. Überhaupt ist die Genauigkeit bei all diesen Dingen bewundernswert.
Wir vergleichen z. B. mit derartigen Manövern die Uhren in der
Sternwarte, im m[agnetischen] O[bservatorium] und im ph[ysikalischen] K[abinett]
jederzeit auf \(0''{,}1\) genau, und ich bin vollkommen überzeugt, dass
wir auf dieselbe Weise die Uhren in Göttingen und Bremen ebenso sicher ohne
Zwischenstation direkt vergleichen könnten, wenn nur jemand das Geld dafür
hergeben wollte, einen Stromkreis aus \(\frac{1}{2}\) Finger dickem Kupferdraht von Göttingen
\clearpage\SourceLeaf{105a}\HistoricalHead{100}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent nach Bremen zu führen. Vielleicht kann ich in Zukunft die Gleise von
Eisenbahnen zu analogen Zwecken benutzen.

Ich muss noch bemerken, dass freilich bei genauer Betrachtung ebenso gut die
Schwingungen der zweiten oder dritten Nadel Schwingungen in den beiden
anderen erzeugen müssen; ich habe jedoch rechnerisch festgestellt, dass
solche \textls[120]{unmerklich} sind, was auch die Versuche bestätigen. Vorerst,
d. h. solange man sich nicht auch Nadeln von ähnlicher Stärke wie meine
25 {℔} schwere oder stärkere beschafft, wird also dieser interessante Versuch mit
gekoppelten Schwingungen über große Entfernungen anderswo nicht wiederholt
werden können. Ein paar solcher 25 {℔} schweren Nadeln kommen übrigens
nach Copenhagen. Hier bleiben vorerst noch 12 oder 14. Eine etwas größere
Zahl muss man unbedingt besitzen, um sie durch wiederholte
gegenseitige Verstärkung auf ihre volle Stärke zu bringen. \mbox{.\ .\ .\ .\ .\ .\ .\ .}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{105b}\HistoricalHead{100}{L}{PHYSIK. BRIEFWECHSEL.}
\GaussNewcommand{\HistoricalCurrencyLSeventeen}{%
\GaussFigure{g-017}{
}%
}

\begin{center}[17.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 6. August 1835.\end{center}
\begin{center}\begin{minipage}{.82\linewidth}\centering\hrule\vspace{3pt}
\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, S. 411.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Darf ich Ihnen aber vertraulich sagen, was mir selbst bei meinen Arbeiten
die größte Befriedigung verschafft, so sind es viel eher die \textls[120]{theoretischen}
Errungenschaften auf dem Gebiet des Elektromagnetismus als die auf dem des \textls[120]{reinen}
Magnetismus. Unter anderen äußeren Verhältnissen als den meinen ließen
sich wahrscheinlich auch für die Sozietät wichtige und in den Augen der breiten
Masse glänzende praktische Anwendungen daran knüpfen. Bei einem Budget
von 150 \HistoricalCurrencyLSeventeen\ jährlich für Sternwarte und magnetisches Observatorium zusammen
(das nur für Sie und im strengsten Vertrauen) lassen sich freilich wahrhaft
großartige Versuche nicht anstellen. Könnte man dafür aber Tausende von
Talern aufwenden, so glaube ich, dass z. B. die elektromagnetische Telegrafie
so weit vervollkommnet und in einem solchen Maßstab verwirklicht werden könnte,
dass die Fantasie fast davor erschrickt. Der Kaiser von Russland könnte seine
Befehle ohne Zwischenstation in derselben Minute von Petersburg nach Odessa,
ja vielleicht nach Kiachta übermitteln, wenn nur der Kupferdraht in der erforderlichen
\clearpage\SourceLeaf{106a}\HistoricalHead{101}{R}{GAUSS AN SCHUMACHER UND GERLING.}
\noindent (im Voraus \textls[120]{genau} zu bestimmenden) Stärke \textls[120]{gesichert} dorthin verlegt wäre und an
beiden Endpunkten leistungsstarke Apparate und gut geschulte Personen vorhanden wären.
Ich halte es nicht für unmöglich, einen Mechanismus anzugeben, mit dem ein
Telegramm fast so mechanisch abgespielt würde, wie ein Glockenspiel ein Musikstück
abspielt, das einmal auf eine Walze übertragen worden ist. Aber bis ein solcher
Mechanismus allmählich vervollkommnet wäre, müssten natürlich
erst viele kostspielige Versuche durchgeführt werden, die freilich z. B. für
das K[önigreich] Hannover keinen Nutzen hätten. Um einen solchen Stromkreis auf
\textls[120]{einen} Schlag bis zu den \textls[120]{Antipoden} einzurichten, würde Kupferdraht für 100 Millionen
Taler vollkommen ausreichen, für eine halb so große Entfernung
nur \(\frac{1}{4}\) so viel, und allgemein proportional zum \textls[120]{Quadrat} der Strecke. Vergleichen
Sie dazu eine Andeutung, die ich in meinem Aufsatz\, gemacht habe.

Dass wenigstens das erste ABC leicht zu lernen ist, können Sie daran
erkennen, dass meine Tochter neulich mehrere Buchstaben sofort ohne
jeden Unterricht sicher gelesen hat.

Auf ein ganz neues Verfahren, die Zeichen durch Induktion zu geben,
bin ich vor einigen Wochen gekommen. Es hat sich in der Praxis ganz
hervorragend bewährt, auch wenn sich die höchste Vollkommenheit erst mit ganz
anderen Apparaten und entsprechend geschulten Personen erreichen lässt. Erst
wenn unter \textls[120]{solchen} Umständen Versuche in großem Maßstab durchgeführt
worden sind, kann man beurteilen, wie schnell sich damit arbeiten lässt.
Ich glaube aber, dass es möglich sein wird, pro Minute 5—6 Buchstaben
zu senden, wobei also nur die Länge des Telegramms, aber gar nicht die
Entfernung in Betracht kommt. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{106b}\HistoricalHead{101}{R}{GAUSS AN SCHUMACHER UND GERLING.}
\begin{center}[18.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 26. August 1835.\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Was die magnetogalvanische Telegrafie angeht, habe ich vor einigen
Wochen eine ganz neue Art gefunden, die Induktion dafür zu verwenden.
\clearpage\SourceLeaf{107a}\HistoricalHead{102}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent Diese Art erweist sich in der Anwendung als ungemein elegant. Wie die
Erfahrung gezeigt hat, lassen sich pro Minute 6 bis 8 Buchstaben übertragen. Sollte
jedoch eine solche Telegrafie für zivile Zwecke ernsthaft und als feste
staatliche Einrichtung genutzt werden, so wäre es vorteilhafter,
statt \textls[120]{zweier} Leitungsdrähte (eines Stromkreises) mehrere, z. B. 7, zwischen den
beiden Orten zu verlegen. Freilich steigen dann die Kosten für Metall
im selben Verhältnis, dafür kann man dann aber die Anlagen
leicht so gestalten, dass erstens die Übertragung noch viel schneller vonstatten
geht und dass zweitens, was noch wichtiger sein dürfte, die routinemäßige
Bedienung von ganz gewöhnlichen Personen übernommen werden kann. Ich bin überzeugt,
dass auf diese Weise die elektromagnetische Telegrafie erstens genauso
schnell wie die optische, wenn nicht schneller, betrieben
werden kann, zweitens mit \textls[120]{viel} geringeren Kosten, da man bei der elektromagnetischen ohne Frage
Abstände von 20 und mehr Meilen wählen kann, und drittens mit
anderen Vorteilen, die man bei der optischen nicht hat, z. B. der Unabhängigkeit
von Wetter und Tageszeit, dem völlig unbemerkten
Austausch von Nachrichten usw. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}

Da die Wissenschaft übrigens an derartigen Umsetzungen eigentlich gar
nicht interessiert ist, scheint es mir richtig, dass sie zwar bereit ist, gute
Dienste zu leisten, diese aber nicht aufdrängt, sondern wartet, bis sie
erbeten werden. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{107b}\HistoricalHead{102}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[19.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Encke}.\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Ich bin nicht abgeneigt, künftig eine Schrift etwa \textit{Zum Gebrauch des
Magnetometers} zu verfassen, die, ohne tiefer auf die Theorie einzugehen, alle
für den Liebhaber und den genaueren Beobachter erforderlichen Anleitungen enthielte.
Vielleicht wäre die Briefform am besten geeignet. Leugnen kann
ich freilich nicht, dass das Schreiben solcher populären Texte nicht gerade meine
Lieblingsbeschäftigung ist, dass ich es vielmehr als ein Opfer ansehe, das zu bringen
mich nur der Nutzen bewegen kann, zumal mich so etwas nach dem
ersten Versuch dieser Art, den ich in \textsc{Schumachers} Jahrbuch unternommen
\clearpage\SourceLeaf{108}\HistoricalHead{103}{R}{GAUSS AN ENCKE.}
\noindent habe\,, viel mehr Zeit kostet, als Sie vielleicht vermuten. Ich werde
nun zunächst abwarten, ob unser Publikum solche Opfer zu erkennen weiß.

Mehr nach meinem Geschmack sind \textls[120]{zwei} andere, damit eng zusammenhängende
Arbeiten, von denen ich auch schon einiges niedergeschrieben habe. Die
eine behandelt allgemeine Lehrsätze über Kräfte, die umgekehrt proportional zum Quadrat
der Abstände wirken; darin würde unter anderem der Lehrsatz (\textit{Intensitas
etc.} p. [7]) bewiesen werden. Die zweite behandelt die Grundgesetze der
galvanischen Ströme und der Induktion und ihre Zurückführung auf absolute
Maße.
\ Beides sind aber keine Arbeiten, die man einfach aus dem Ärmel schütteln
könnte. Ich könnte noch eine vierte Arbeit nennen, nämlich die Allgemeine
Theorie des Erdmagnetismus, zu deren Ausarbeitung ich mich bereit erklären
würde, wenn die Tatsachen in ausreichender Zahl und in der \textls[120]{notwendigen
Form} vorlägen. Diese Form muss aber ganz anders sein als die übliche,
bei der die drei Elemente folgendermaßen angegeben werden: Deklination, Inklination
und \textls[120]{Gesamtintensität}. Diese Form ist für meinen Zweck ganz unbrauchbar.
Ich würde die Arbeit aber in Angriff nehmen, wenn wir nur noch eine Intensitätskarte
hätten, die allein die \textls[120]{horizontale Intensität} darstellte, obwohl auch
dann erst noch eine Umformung nötig wäre. \textsc{Hansteen} hatte mir in Aussicht
gestellt, mir die drei Karten in der gewünschten Form zu liefern,
scheint aber sein Versprechen vergessen zu haben.

Schon vor einigen Jahren hatte ich mir eine besondere Methode ausgedacht, um die
Inklination zu bestimmen. Dafür ist eine Nadel mit einer feinen Achse etwas außerhalb
des Schwerpunkts nötig, und man beobachtet nur die Schwingungsdauern.
Ein sehr grober Versuch, den ich damals machte, ließ bereits die Brauch-
\clearpage\SourceLeaf{109}\HistoricalHead{104}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent barkeit dieser Methode erkennen, aber die Herren \textsc{Sartorius} und \textsc{Listing}
haben sie mit einem besser gefertigten Gerät in Neapel sehr erfolgreich
angewendet\,, sodass ich diese Methode für die allergenaueste halten möchte.
\ Ihr Ergebnis ist aber noch nicht endgültig, da sie eine Kenngröße der Nadel noch
nicht genau bestimmt haben. Das wollen sie erst nach ihrer Rückkehr
tun. Auch die absolute Deklination und Intensität haben sie mit großer Sorgfalt
bestimmt; der erste Versuch nach Göttingen. Den dritten wird vermutlich
\textsc{Svanberg} machen, falls Sie ihm nicht zuvorkommen.

Auch hier in Göttingen ist im Laufe des vergangenen Jahres manches
Neue experimentell erprobt worden. Wir haben die Reibungselektrizität durch die ganze
Leitung vom physikalischen Kabinett zur Sternwarte geschickt, ihre magnetische
Wirkung gemessen und festgestellt, dass bei Beachtung bestimmter Vorsichtsmaßnahmen nur
wenig unterwegs verloren geht. Die magnetische Telegrafie mit Induktionsimpulsen
haben wir oft so betrieben, dass 7 und mehr Buchstaben in der Minute
übertragen werden. Dass statt des früheren Induktors mit 1050 Windungen
einer mit 3537 angeschafft wurde, haben Sie schon dem oben genannten
Aufsatz [Werke V, S. 340] entnommen. Im Sept[ember] erzielten wir damit erstmals
physiologische Wirkungen, von denen Ihnen vielleicht H[err] \textsc{Poggendorf} erzählt
hat, da er gerade bei den allerersten Versuchen anwesend war und selbst
daran teilnahm. Was ich aber erst später entdeckte, scheint mir sehr
bemerkenswert: Man kann nämlich, wenn man den Strom mit den Lippen
auffängt, d. h. ihn an einer Lippe einströmen und an der anderen ausströmen
lässt, die Richtung des Stroms jedes Mal eindeutig erkennen.
Man spürt den Strom nämlich immer an der Lippe, an der der negative einströmt,
und zwar \textls[120]{ausschließlich} dort, wenn der Strom nicht zu stark ist, andernfalls
doch ganz überwiegend. Dieser Versuch, den wir viele hundert Mal durchgeführt
und sogar scherzweise zum Telegrafieren eingesetzt haben, schlägt nie fehl.

Vor ein paar Monaten habe ich nun aber den Induktor nochmals fast
auf das Doppelte verstärken lassen, sodass er an die 7000 Windungen hat.
Damit sind die physiologischen Wirkungen weit stärker; man kann den Strom
selbst dann deutlich spürbar machen, wenn er durch die nur leicht angefeuchteten \textls[120]{Hände} fließt,
was mit dem schwächeren Induktor nicht möglich war. Das Bemerkenswerteste
\clearpage\SourceLeaf{110}\HistoricalHead{105}{R}{GAUSS AN ENCKE.}\HistoricalFoot{XI1.}{14}
\noindent aber scheint zu sein, dass es mir (seit etwa 8—10 Tagen) gelingt, Funken
zu erzeugen, und dass diese Funken je nach Richtung des Stroms eine
andere Farbe haben. Ich lasse die Funken von einer feinen Nadel
auf eine \textls[120]{feste} Metallfläche (kein Quecksilber) überspringen. Dabei erzeugt der positive
Strom einen hellgelben Funken mit einem Stich ins \textls[120]{Grüne}, der negative
einen \textls[120]{violetten} oder gelegentlich \textls[120]{rot}gelben Funken. Letzterer hat mehrmals
die Spitze der Nadel zum Schmelzen gebracht. Der Abstand muss dabei aber sehr
klein sein, vermutlich unter \(\frac{1}{1000}\) Zoll, und zum Einstellen verwende ich
eine sehr feine Schraube (etwa 80 Gewindegänge pro Zoll). Mit einer anderen,
viel gröberen Schraube ist der Versuch bisher noch nicht gelungen.
Die Funken entstehen selbst dann, wenn der Strom durch die \textls[120]{ganze} Leitung fließt,
die jetzt fast eine Meile lang ist. Daran werden sich noch viele höchst
interessante Versuche anschließen lassen, besonders wenn ich meine Vorrichtungen
erst etwas praktischer eingerichtet habe.

Ich gratuliere Ihnen herzlich zur Fertigstellung Ihrer Sternwarte. Der
Besitz einer solchen Fülle an Hilfsmitteln muss Ihnen große Freude bereiten.

Stets in unverbrüchlicher Freundschaft
\begin{flushright}Ihr\par\medskip C. F. \textsc{Gauss}.\end{flushright}
\par\indent Göttingen, den  Januar 1836.
\par
\indent Ich bitte Sie herzlich, Herrn von \textsc{Humboldt}, der inzwischen vermutlich nach Berlin zurückgekehrt
sein wird, meine besten Grüße auszurichten. In den letzten
Tagen haben wir auch angefangen, uns mit den thermoelektrischen Strömen
zu beschäftigen. Mithilfe einer einfachen Vorrichtung können wir solche Ströme
durch die ganze 1 Meile lange Leitung schicken, sodass z. B. von der Sternwarte
aus sämtliche 4 Magnetometer (darunter jetzt zwei mit 25-Pfund-Stäben, da
\textsc{Weber} sich auch einen solchen aufgehängt hat) in sehr starke Bewegungen
versetzt werden können. Diese Ströme unterscheiden sich in ihrer Natur überhaupt nicht
von den auf andere Weise erzeugten.
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{111}\HistoricalHead{106}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[20.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 17. Januar 1836.\end{center}
\begin{center}\begin{minipage}{.82\linewidth}\centering\hrule\vspace{3pt}
\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, S. 435.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Aus dem reichen Gebiet des Elektromagnetismus habe ich seit Anfang
dieses Jahres eine weitere schöne Provinz unseren Apparaten unterworfen, nämlich
die thermogalvanische Erregung. Mit einer besonderen, einfachen Vorrichtung
erzeuge ich auch \textls[120]{diese} Ströme in solcher Stärke, dass von
der Sternwarte aus eine 24 Pfund schwere Nadel im physikalischen Kabinett in starke
Bewegung versetzt wird. Ich denke, das wird ein höchst wichtiges Mittel sein,
um in der physikalischen Theorie der Wärme die interessantesten und feinsten
Experimente durchzuführen. — Einige andere damit verwandte Versuche habe
ich mir für die nächste Zeit vorgenommen. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}

\bigskip\Needspace{14\baselineskip}
\begin{center}[21.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 1. März 1836.\end{center}
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, S. 633.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Seit Jan[uar] habe ich auch einige Versuche zum sogenannten Thermomagnetismus,
richtiger gesagt zum Thermogalvanismus, begonnen; wir haben neue
Apparate aufgebaut, mit denen man die Wirkung ganz außerordentlich verstärken
kann. Vielleicht ergeben sich daraus für die Pyrometrie (Hochöfen,
Porzellanöfen, Schmelzöfen usw.) sehr wichtige Anwendungen. Meine
eigenen Versuche bleiben freilich bei den dürftigen, mir zur Verfügung stehenden
Mitteln immer nur auf einen kleinen Maßstab beschränkt. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{112}\HistoricalHead{107}{R}{GAUSS AN OLBERS.}\HistoricalFoot{}{14\textsuperscript{*}}
\begin{center}[22.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 18. März 1836.\end{center}
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, S. 635.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Herzlichen Dank für die Unterstützung, die Sie meinem Sohn für seine Reise
durch Empfehlungsschreiben gewährt haben. — Mit einiger Sorge
lausche ich dem Sturm, der hier diese ganze Woche ununterbrochen getobt hat.

Die große Ausdehnung solcher Stürme lässt sich anhand unserer
magnetischen Beobachtungen gelegentlich erkennen. Während des letzten Beobachtungstermins,
am 30/31. Januar, stürmte es hier sehr stark: Aus \textls[120]{allen} Orten, von denen
entsprechende Beobachtungen eingegangen sind (Haag, Leipzig, Marburg,
München, Mailand, Catanea), werden zugleich Klagen über den heftigen,
störenden Sturm laut.

Trotzdem war dieser Beobachtungstermin der bemerkenswerteste von allen bisher
wahrgenommenen. Mehrere große und schnelle Bewegungen sind vorgekommen;
aber nicht nur bei diesen, sondern auch bei den kleineren zeigt
sich an allen Orten eine äußerst frappierende Übereinstimmung; nur gilt auch hier wieder: Je weiter
nach Süden, desto kleiner sind die Bewegungen, und zwar nimmt die Größe
der Bewegungen in einem \textls[120]{viel} stärkeren Verhältnis ab, als die horizontale
Intensität zunimmt (vgl. A. N. No. 276, S. 186 ganz unten).
\ 
Wir haben also, wie es scheint, die Ursprungsorte der geomagnetischen Stürme fast immer vorzugsweise
im hohen Norden zu suchen. Aber um die Ursprungsorte in einzelnen Fällen
zu ermitteln, muss unser Verein erst \textls[120]{viel weiter} verbreitet sein, als
er es bisher ist, und auch dann wird die Arbeit keineswegs leicht sein,
aus einem Grund, den ich Ihnen, wie ich hoffe, leicht werde klarmachen
können. Schon jetzt weisen viele Erfahrungen darauf hin, dass innerhalb eines Tages
eine kaum zu zählende Menge solcher geomagnetischen Stürme oder Eruptionen
stattfinden, die an \textls[120]{sehr verschiedenen Orten} auftreten können. Nehmen Sie
z. B. an, es gebe nur eine einzige Eruption bei Island, die in Göttingen etwa eine
\clearpage\SourceLeaf{113}\HistoricalHead{108}{L}{PHYSIK. BRIEFWECHSEL.}\HistoricalFoot{}{}
\noindent solche Kurve für die Bewegung der Magnetnadel ergäbe und in Sicilien
\par\noindent\begin{minipage}[t]{.19\linewidth}\vspace{0pt}\centering
\GaussFigure{g-018}{\begin{tikzpicture}[x=.0075in,y=.0075in,line cap=round,line join=round]
\draw[line width=1pt] (0,0) .. controls (20,5) and (45,22) .. (59,47)
.. controls (70,65) and (78,102) .. (87,103)
.. controls (92,104) and (96,97) .. (96,92)
.. controls (96,64) and (94,33) .. (105,15)
.. controls (116,-3) and (126,-1) .. (143,1);
\end{tikzpicture}}
\end{minipage}\hfill\begin{minipage}[t]{.78\linewidth}\vspace{0pt}
eine ganz ähnliche, nur viel kleinere. Eine halbe Stunde
später ereigne sich eine ähnliche über (oder unter\textsuperscript{*)}) Arabien. Diese wird für
sich allein ebenfalls eine ähnliche Kurve hervorbringen, aber
für Sicilien die größere, für Göttingen die kleinere. Nach Maß-
\end{minipage}\par\noindent
gabe des Verhältnisses der Stärken der beiden Eruptionen können sich nun
daraus sehr unterschiedliche Formen der durch Überlagerung entstehenden Erscheinungen ergeben
und, wie bei einigem Nachdenken klar ist, die Zeitpunkte der Maxima und Minima
an verschiedenen Orten ebenfalls stark voneinander abweichen. Schon oft sind Fälle
vorgekommen, in denen man ganz von selbst dazu kommt, einen solchen Ablauf
anzunehmen. Betrachten Sie z. B. in den A[stronomischen] N[achrichten], Heft
276, im Diagramm die Stunde von 15\textsuperscript{h}—16\textsuperscript{h}.
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) Denn \textls[120]{darüber} wissen wir jetzt noch gar nichts, und wo jede Grundlage fehlt, hasse ich jede Hypothesenbildung.}
\endgroup\ 
Aber offenbar wird es \textls[120]{sehr vieler, sehr weit auseinanderliegender und sehr zuverlässiger und
präziser} Beobachtungen bedürfen, um solche überlagerten Wirkungen in ihre
einzelnen Bestandteile zu zerlegen, und aus diesen Gründen ist in der Tat eine
recht weite Verbreitung der Apparate und des Wissens um ihre Handhabung
sehr wünschenswert; vor allem aber auch ein wirklich gründliches Verständnis
dafür, was sich damit im Vergleich zu den früher verwendeten
Apparaten leisten lässt, bei denen, meine ich, gar nicht von \textls[120]{solchen} Problemen
die Rede hätte sein können.

Übrigens breitet sich der Verein bereits immer weiter aus. \textsc{Meierstein}
hat Apparate nach Halle, Freiberg, Wien und Bonn geliefert (wo sie freilich
noch nicht in Betrieb sind), nach Haag und München, wo ausgezeichnet beobachtet
wird, und nach Upsala, wo demnächst begonnen werden soll. In Arbeit
hat er Apparate für Greenwich und Dublin. Nach Breslau sind von hier
Stäbe geschickt worden. Nach Krakau liefert \textsc{Breithaupt} in Cassel einen Apparat usw.

Nur mit Berlin will es nicht vorangehen.

Die Beobachtungen des letzten Beobachtungstermins werden wohl auch noch lithografiert
werden. Es stellt sich jedoch die schwierige Frage, wie für das künftige regelmäßige
\clearpage\SourceLeaf{114}\HistoricalHead{109}{R}{GAUSS AN OLBERS UND SCHUMACHER.}
\noindent Lithografieren die \textls[120]{Kosten} gedeckt werden sollen. \textsc{Weber} meinte, dass
dies vielleicht durch einen Zusammenschluss der Teilnehmer und Freunde geschehen
könnte, wobei dann der Aufwand für den Einzelnen nicht allzu groß wäre
und er dafür ein halbes Dutzend Abzüge erhalten könnte. Ich bezweifle aber,
dass dies ausführbar ist, denn natürlich kann H[err] Prof. W[\textsc{eber}] sich nicht
auf das Versenden und Einkassieren einlassen; das müsste durch Vermittlung
etwa eines Kunst- oder Buchhändlers geschehen, was sich aber schwerlich
hier in Göttingen einrichten lässt, zumal das Geschäft bei seiner Zersplitterung
doch zu unbedeutend wäre.

Ich habe dagegen H[errn] Prof. \textsc{Weber} vorgeschlagen, in Göttingen eine
eigene allgemeine Zeitschrift für Physik zu gründen, die neben
vielem anderen Nutzen auch zur Archivierung der magnetischen Beobachtungen
eine bequeme Möglichkeit bieten würde. Ich weiß aber noch nicht, ob seine
große Bescheidenheit ihm erlauben wird, so etwas zu unternehmen. Ich selbst
kann dabei freilich nichts tun, außer gelegentlich einmal einen kleinen Beitrag
beizusteuern. Denn meine ganze Arbeitsweise geht in eine völlig entgegengesetzte
Richtung; meine Arbeiten dienen nicht dazu, \textls[120]{Platz zu füllen}, und ein paar Druckbogen
erfordern jahrelange Vorarbeit. Außerdem ist es für mich die größte Qual, zu einem bestimmten
Zeitpunkt eine Arbeit fertigstellen zu \textls[120]{müssen}.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{114b}\HistoricalHead{109}{R}{GAUSS AN OLBERS UND SCHUMACHER.}
\GaussNewcommand{\HistoricalCurrencyTwentyThreeA}{%
\GaussFigure{g-019}{
}

\begin{center}[23.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 24. Juni 1836.\end{center}
\begin{center}\begin{minipage}{.82\linewidth}\centering\hrule\vspace{3pt}
\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, S. 73.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent \textsc{Steinheil} verlegt jetzt (als Vorversuch für die künftige Ausweitung der
elektromagnetischen Telegrafie) eine Drahtleitung von München nach Bogenhausen,
wobei er schon eine interessante Beobachtung gemacht hat —
meiner Vermutung nach in der atmosphärischen Elektrizität begründet, die
sich also an den Magnetometern außerordentlich deutlich sichtbar machen lässt.
\clearpage\SourceLeaf{115}\HistoricalHead{110}{L}{PHYSIK. BRIEFWECHSEL.}
\indent Für die elektromagnetische Telegrafie zwischen Leipzig und Dresden sind dem
Vernehmen nach 8000 \HistoricalCurrencyTwentyThreeA\ bereitgestellt, und zwar zunächst 2000 \HistoricalCurrencyTwentyThreeB\ für die Bahnstrecke
von Leipzig nach Wurzen. Ich habe das von \textsc{Weber} gehört, bin mir aber nicht sicher,
ob die Nachricht schon bekannt werden darf.
\begin{flushright}Stets der Ihre\hspace*{.18\linewidth}\\[6pt]
C. F. G.\hspace*{.12\linewidth}\end{flushright}
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{115b}\HistoricalHead{110}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[24.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 23. Juli 1836.\end{center}
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, S. 642.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Unter meinen derzeitigen magnetischen Experimenten ist das bemerkenswerteste
eines, bei dem die Induktionswirkung des Erdmagnetismus auf einen 700fach gewickelten
Ring aus umsponnenem, insgesamt über 13000 Fuß langem Draht bestimmt wird.
Dieser Ring oder dieses Rad wird um eine Achse gedreht, die einen horizontalen
Durchmesser des Rades bildet. Diese Drehachse steht genau im rechten
Winkel zum magnetischen Meridian, und die beiden Enden des Drahtes
sind bis zum Multiplikator des großen Magnetometers der Sternwarte geführt,
der \textls[120]{jetzt} aus 610 Windungen umsponnenen
Drahtes besteht. Die Drehung erfolgt nach dem Takt der Uhr, alle 2 Sekunden
eine Umdrehung, und nach jeder halben Umdrehung wird durch einen
besonderen Mechanismus die Verbindung der Drahtenden des Rades mit
ihren Fortsetzungen umgeschaltet. Die Konstruktion ist nach den Vorgaben der Theorie so beschaffen, dass
diese Umschaltung genau dann erfolgt, wenn das Rad zum magnetischen Äquator
parallel ist oder, einfacher gesagt, senkrecht zur Richtung der erdmagnetischen
Kraft steht. So wirkt der durch die Induktion erzeugte Strom immer in
derselben Richtung auf das Magnetometer und bewirkt, obwohl die gesamte Drahtlänge
etwa 20000 Fuß beträgt, doch noch eine Ablenkung um mehrere
hundert Skalenteile an der 25 Pfund schweren Nadel. Bei einigen Versuchen
wird auch noch der Draht des Induktors (\textsc{Schumachers} J. B. 1836, S. 41),
\clearpage\SourceLeaf{116}\HistoricalHead{111}{R}{GAUSS AN GERLING UND OLBERS.}
\noindent der aber jetzt nicht mehr 3537, sondern 7000 Windungen hat, mit in den
Stromkreis aufgenommen, sodass der Strom etwa 27000 Pariser Fuß sehr dünnen
Drahtes durchlaufen muss und dann immer noch einen Ausschlag von 325 Skalenteilen
ergibt. Diese Versuche gehören zu denen, die zum
Ziel haben, alles, was sich auf die Wechselwirkung zwischen Magnetismus
und galvanischen Strömen bezieht, in absoluten Maßen auszudrücken. Näherungsweise
bestimmte Zahlenwerte liefern schon meine früheren Versuche. Die gegenwärtigen
werden aber die Genauigkeit noch erheblich steigern.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\bigskip\Needspace{13\baselineskip}
\begin{center}[25.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 19. December 1836.\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Mein Sohn ist jetzt wieder in Stade; er hat sich 3 Wochen in Paris
aufgehalten und hat von den dortigen Gelehrten viel Entgegenkommen erfahren,
besonders von \textsc{Poisson} und \textsc{Libri}. Auch \textsc{Arago} hat er kennengelernt,
der ihm erklärt hat, er ziehe doch die Apparate von \textsc{Gambey} meinen
vor, weil meine \textls[120]{zu viele} Anomalien zeigten. \textsc{Airy-Christis} Bedenken
bestanden dagegen, wie Sie sich erinnern, darin, dass sie
meinten, meine Apparate zeigten \textls[120]{zu wenige} Anomalien.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{116b}\HistoricalHead{111}{R}{GAUSS AN GERLING UND OLBERS.}
\GaussNewcommand{\HistoricalCurrencyTwentyThreeA}{%
}}

\begin{center}[26.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 2. September 1837.\end{center}
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, S. 649.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent In der Sitzung der Sozietät zum Jubiläum (19. September) werde ich eine
Vorlesung halten über ein neues Hilfsmittel für die magnetischen Beobachtungen.
Es geht dabei um einen neuen Apparat, der für die (horizontale) Intensität
\clearpage\SourceLeaf{117}\HistoricalHead{112}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent genau dasselbe leistet wie das Magnetometer für die Deklination, wodurch
also die Aufgabe (Resultate, S. 12), soweit es um den horizontalen Teil der
erdmagnetischen Kraft geht, gelöst ist. Einen Hinweis auf eine grobe Erprobung
der Grundidee finden Sie in \textsc{Schumachers} Jahrbuch 1836,
S. 19, woraus freilich nicht hervorgeht, \textls[120]{worin} das Hilfsmittel besteht,
sondern nur ein sekundärer Teil dessen, was \textls[120]{damit} geschieht. In diesem
Sommer habe ich den Apparat aber ordentlich ausführen lassen, und es wurde
sogar bei den beiden letzten Beobachtungsterminen (dem Haupttermin vom 29. Juli und dem
Extratermin vom 31. August) lückenlos damit beobachtet, während bei beiden ebenso
lückenlos auch im M[agnetischen] O[bservatorium] der Verlauf
der Deklination beobachtet wurde.

Der horizontale Teil des Erdmagnetismus kann also jetzt so genau beobachtet
werden wie die Sterne am Himmel. Aber beim vertikalen
Teil wird sich eine vergleichbare Genauigkeit \textls[120]{niemals} erreichen lassen;
wer die Stelle in \textit{Intensitas vis etc.} p. 15 »Daraus die Sache — erforderlich ist« gründlich
studiert und beherzigt hat, wird das leicht von selbst einsehen. Wenn
man aber auch nicht dieselbe Genauigkeit wie beim horizontalen Teil
erreichen kann, so bin ich doch überzeugt, dass man viel mehr erreichen
kann, als bisher erreicht wurde. Das ist aber etwas, worauf ich mich nicht
einlassen kann. Bei den instrumentellen Hilfsmitteln für die beiden Elemente
des horizontalen Teils konnte man mit gedanklichen Mitteln auskommen, d. h., durch eine
\textls[120]{geeignete Konstruktion} konnte man Apparate bauen, mit denen sich die höchste
Genauigkeit erreichen lässt und die eigentlich keine übermäßig feine mechanische Arbeit
erfordern und zu geringen Kosten angefertigt werden können. (Der
neue Apparat kostet keine 50 \HistoricalCurrencyTwentySix, wobei natürlich alles schon Vorhandene, was
dabei gebraucht wird, nicht mitgerechnet ist, insbesondere Uhr, Theodolit und Magnetstab.)
Dagegen sind in allen Fällen, in denen der vertikale Teil der magnetischen
Kraft auf irgendeine Weise mit ins Spiel kommt, sei es als Inklination oder
anders, sehr fein und sehr präzise gearbeitete, also letztlich auch kost-
\clearpage\SourceLeaf{118}\HistoricalHead{113}{R}{GAUSS AN OLBERS UND ENCKE.}
\noindent spielige Instrumente unentbehrlich und unerlässlich; sie können durch nichts anderes
ersetzt werden. Ein Inklinationsapparat der üblichen Konstruktion,
der nur so viel leisten soll, wie wir jetzt tatsächlich erreichen, und mit dem man also
noch weit, sehr weit hinter dem zurückbleibt, was man sich wünschen muss, kostet
schon mehr, als ich in einem oder zwei Jahren für die Sternwarte und die magnetischen
Anlagen \textls[120]{zusammen} ausgeben kann.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\bigskip\Needspace{19\baselineskip}
\begin{center}[27.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 20. November 1838.\end{center}
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, S. 697.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Ich habe jetzt vor, den Apparat, der in den »Resultaten für
1837« p. 7—8 erwähnt wird, auf besondere Weise ausführen zu lassen.
Die Abwandlung, die \textsc{Weber} unter dem Namen Induktions-Inklinatorium
vorgenommen hat, ist zwar \textls[120]{in höchstem Maße einfallsreich}; ich glaube aber
nicht, dass man auf diese Weise jemals sehr \textls[120]{genaue} Ergebnisse erhalten kann.
Ich kehre zu meinem früheren Verfahren zurück (bei dem ein von der Drehvorrichtung
völlig getrenntes Magnetometer verwendet wird), lasse aber an dieser zwei
Teilkreise und Vorrichtungen zum genauen Nivellieren anbringen. Ich
bin geneigt zu glauben, dass man damit ziemlich genaue Inklinationen, wenigstens
so genaue wie mit den gewöhnlichen Inklinatorien, erhalten kann, ja,
wenn man noch anderes damit verbinden will, auch die absolute Deklination.
Doch werde ich erst das Ergebnis abwarten, bevor ich mich weiter darüber äußere.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{118b}\HistoricalHead{113}{R}{GAUSS AN OLBERS UND ENCKE.}\HistoricalFoot{XI1.}{15}
\begin{center}[28.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 8. September 1839.\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Das freundliche Interesse, das Sie meiner allgemeinen Theorie des
Erdmagnetismus entgegenbringen, hat mich sehr gefreut. Wenn diese Ar-
\clearpage\SourceLeaf{119}\HistoricalHead{114}{L}{PHYSIK. BRIEFWECHSEL.}\HistoricalFoot{}{}
\noindent beit ein Verdienst hat, dann besteht es meiner Meinung nach darin, dass man
früher nicht wusste, wie man die Sache überhaupt angehen sollte, und dass
jetzt der Weg dazu offen ist. Ich habe eine numerische Anwendung insofern
ungern vorgenommen, als ich überzeugt war und bin, dass die groben
Daten jetzt so viel mechanische Arbeit, wie ich leisten musste,
kaum rechtfertigen und dass bei guten Daten eine \textls[120]{nicht längere} Arbeit sehr viel
befriedigendere Ergebnisse hätte liefern können und müssen. Allerdings
war ich ebenso sehr davon überzeugt, dass eine \textls[120]{bloße} Darlegung der
Theorie überhaupt keine Beachtung gefunden hätte.

In einem Punkt scheinen Sie übrigens nicht ganz
den eigentlichen Standpunkt eingenommen zu haben: Sie haben nämlich auf pag. 47 eine
\textls[120]{Schwierigkeit} entdeckt. Sie scheinen darin nur einen kleinen Nebenpunkt
zu sehen, bei dem es Ihnen nicht gleich gelungen ist, die Lücke zu schließen.
Ich wollte aber keineswegs, dass die Sache unter
\textls[120]{diesem} Gesichtspunkt betrachtet wird. Vielmehr ist dies nur ein
Hauptsatz aus einer größeren theoretischen Untersuchung, auf die ich selbst
nach meinem eigenen Maßstab viel größeren Wert lege als auf
die ganze Abhandlung, die jetzt gedruckt ist, weil in \textls[120]{jener} Arbeit 10-mal
mehr \textls[120]{geistige, voneinander unabhängige} Schritte nötig sind als
in dieser, in der sich, sobald die Grundidee einmal gefunden ist, eigentlich alles von
selbst ergibt.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{119b}\HistoricalHead{114}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[29.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Herger}.\end{center}
\noindent\hspace*{.18\linewidth}Sehr geehrter,\par
\noindent\hspace*{.25\linewidth}hochverehrter Herr,\par\medskip
\indent für das freundliche Geschenk, das Sie mir mit der ersten Lieferung Ihres
wertvollen und auch in seiner äußeren Ausstattung so eleganten Werks ge-
\clearpage\SourceLeaf{120}\HistoricalHead{115}{R}{GAUSS AN HERGER.}
\noindent macht haben, möchte ich es nicht versäumen, Ihnen auf das Herzlichste den gebührenden
Dank auszusprechen. Der ausdauernde Fleiß, den Sie dabei bewiesen haben, sowie
die Genauigkeit und Sauberkeit der Ausführung machen Ihnen Ehre und
verdienen volle Anerkennung. Ihre Kurven sind tatsächlich nichts anderes
als die orthogonalen Trajektorien (denn so ist zweifellos das unleserlich
geschriebene Wort in Herrn von \textsc{Humboldts} Brief zu lesen)
zu den Kurven, die nach meiner Theorie gleiche Potenziale darstellen.
Aber die Form des einen wie des anderen Kurvensystems in
\textls[120]{der Nähe} von künstlichen Magneten lässt sich theoretisch oder a priori nicht
bestimmen, ohne vorher die Verteilung des Magnetismus in ihrem Inneren
zu kennen. Daher bieten, wie Herr Pr[ofessor] \textsc{Ermann} richtig bemerkt, Ihre
Kurven ein sehr wertvolles Material, anhand dessen sich jede bereits aufgestellte oder noch aufzustellende
Hypothese über eine solche Verteilung prüfen lassen wird.
Wenn ich mir erlauben darf, noch einen Wunsch zu äußern, dann wäre es der,
dass in der Einleitung die Versuche selbst, auf denen die gezeichneten
Kurven beruhen, ausführlicher beschrieben werden, ein Wunsch,
den Sie vielleicht selbst schon im weiteren Verlauf der Einleitung zu erfüllen
vorhaben, da dies tatsächlich das am besten geeignete Mittel ist,
das Vertrauen in Ihre Ergebnisse zu festigen und zu stärken.

Bitte nehmen Sie die Versicherung meiner besonderen Hochachtung entgegen, mit der ich
Ihr
\begin{flushright}zutiefst ergebener Diener bleibe\hspace*{.12\linewidth}\\[6pt]
C. F. \textsc{Gauss}.\hspace*{.16\linewidth}\end{flushright}
\indent Göttingen, 11. Februar 1845.
\clearpage\endgroup

\clearpage\begingroup\SourceLeaf{121}\HistoricalHead{116}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[30.]\end{center}
\begin{center}\textsc{Gauss} an \textsc{Bessel}.\quad Göttingen, 31. December 1831.\end{center}
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Berlin 1880, S. 504.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Bei der Lektüre von \textsc{Poissons} älterer Abhandlung über die Elektrizität
(1812) bin ich neulich auf einen meines Wissens neuen und, wie mir scheint,
eleganten Satz gekommen. Er geht [a. a. O. S. 3] davon aus, dass sich die freie Elektrizität
unter der Oberfläche eines isolierten Leiters sammelt, und meint, es
reiche nicht aus, dass die Resultierende aller Abstoßungen in jedem Punkt
der inneren Oberfläche dieser Elektrizitätsschicht senkrecht auf ihr stehe, sondern
bei der physikalischen Aufgabe müsse zusätzlich die Bedingung erfüllt sein, dass die Resultierende
in jedem Punkt des eingeschlossenen Innenraums \(=0\) sei, weil sich
sonst weitere Elektrizität zersetzen würde. Diese Behauptung mag man für sich genommen
zugestehen, aber ich \textls[120]{beweise}, dass bei einer Abstoßung, die
umgekehrt proportional zum Quadrat des Abstands ist, die zweite Bedingung schon
von selbst in der ersten enthalten ist. Dann ist es offensichtlich ein Fehler, sich dort
erneut auf die physikalischen Gegebenheiten zu berufen, wo sich der
Sachverhalt schon aus der Mathematik allein ergibt. Mein Satz gilt ebenso für anziehende
Kräfte und lautet dann: Wenn ein beliebig geformter homogener
oder inhomogener Körper aus Teilen besteht, die eine Anziehungskraft
ausüben, die umgekehrt proportional zum Quadrat des Abstands ist, und dieser
Körper einen Hohlraum umschließt, an dessen Begrenzung in keinem
Punkt eine nicht senkrecht gerichtete Resultierende auftritt, dann ist die Resultierende an jedem Punkt
dieser Begrenzung ebenso wie in jedem Punkt des Hohlraums \(=0\). —
Sobald man den Satz einmal verstanden hat, ist der Beweis nicht besonders
schwer zu finden.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\bigskip\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\NoSourceHead\pdfbookmark[0]{[DIOPTRIK.]}{de-div-122-0}\hypertarget{de-div-122-0}{}\zlabel{de-div-122-0}\SourceLeaf{122}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}
{\Large [DIOPTRIK.]}\par\bigskip
{\large\textls[150]{NACHLASS.}}\par\bigskip
[I.]\par\medskip
NEUER ALGORITHMUS.\par\medskip
\rule{\linewidth}{.4pt}\par
{\small [Aus Handbuch 21, Bg, Aufsätze, Notizen und Rechnungen, die zur Mathematik und Astronomie gehören; begonnen im September 1813, S. 27, 28.]}\par
\rule{\linewidth}{.4pt}
\end{center}
\noindent\hspace*{\parindent}Die Größen $A, B, C, D$ usw. entstehen aus $a, b, c, d$ usw. so, dass
\[
A=a,\quad B=bA-1,\quad C=cB-A,\quad D=dC-B\quad\text{etc.}
\]
\noindent Wir bezeichnen dann
\[
A\text{ mit }(a,a),\quad B\text{ mit }(a,b),\quad
C\text{ mit }(a,c),\quad D\text{ mit }(a,d)\quad\text{etc.},
\]
\noindent wobei also die Reihenfolge von $a, b, c, d$ usw. als festgelegt gilt.

Dieser Algorithmus hat die interessante Eigenschaft, dass man\ \textls[120]{vier} oder mehr aufeinanderfolgende Elemente immer durch \textls[120]{drei} ersetzen kann.

Dann gelten folgende schöne Lehrsätze (Reihenfolge $a,b,c,\, .\, .\, .\ g,h,i,\, .\, .\, .\ p,q,r,\, .\, .\, .\ z$):
\begin{equation}
(a,p)\mathbin{.}(i,z)-(i,p)\mathbin{.}(a,z)=(a,g)\mathbin{.}(r,z),,
\tag*{I.}
\end{equation}
\begin{equation}
\begin{aligned}
\partial(a,z)={}&(b,z)\partial a+(a,a)(c,z)\partial b\mathbin{+}{}\\
& (a,b)(d,z)\partial c+(a,c)(e,z)\partial d+\text{etc.}
\end{aligned}
\tag*{II.}
\end{equation}

\clearpage\SourceLeaf{123}\HistoricalHead{118}{L}{PHYSIK.\quad NACHLASS.}
Diese Formeln werden noch eleganter, wenn man die Bezeichnung\ ändert und
\[
\begin{gathered}
(a,a)=0,\quad (a,b)=1,\quad (a,c)=b,\\
(a,d)=c(a,c)-(a,b),\quad (a,e)=d(a,d)-(a,c)\quad\text{etc.}
\end{gathered}
\]
\noindent setzt. Dann erhält man nämlich:
\begin{equation}
(a,p)\mathbin{.}(i,z)-(i,p)\mathbin{.}(a,z)=(a,i)\mathbin{.}(p,z),
\tag*{I[a].}
\end{equation}
\begin{equation}
\begin{aligned}
\partial(a,z)={}&(a,b)(b,z)\partial b+(a,c)(c,z)\partial c\mathbin{+}{}\\
& (a,d)(d,z)\partial d+\text{etc.}
\end{aligned}
\tag*{II[a].}
\end{equation}

Auf einer gemeinsamen Achse seien $\mu+1$ Linsen angeordnet, deren Brennweiten $\frac{1}{f},\frac{1}{f'},\frac{1}{f''},\frac{1}{f'''}$ usw. bis $\frac{1}{f^\mu}$ und deren Abstände voneinander $h,h',h'',\, .\, .\, .\ h^{\mu-1}$ sind. Man setze, wobei den obigen Elementen $a,b,c$ usw. jetzt die Größen $f,h,f',h',f'',h''$ usw. entsprechen:
\[

\]
\begin{center}usw.\end{center}
\noindent\hspace*{\parindent}Die folgende Abbildung veranschaulicht die Bedeutung dieser Größen:
\begin{center}
\GaussFigure{g-025}{%
}
\end{center}

\clearpage\SourceLeaf{124}\HistoricalHead{119}{R}{NEUER ALGORITHMUS.}
Hier gilt nun:
\par\smallskip\noindent
%
\par\medskip
Für weitsichtige Augen muss sich $\beta^\mu=0$ ergeben; für kurzsichtige, deren Sehweite $=k$ ist, muss $\beta^\mu\delta^\mu k=-1$ gelten.

Für die Breite des farbigen Saums um das Gesichtsfeld ergibt sich:
\begin{equation}
\tfrac{1}{2}\delta^\mu g(\alpha^\mu\partial\delta^\mu-\beta^\mu\partial\gamma^\mu)
\tag*{[VII]}
\end{equation}
\noindent Dabei ist der Saum blau, wenn diese Größe positiv ist, und rot, wenn sie negativ ist.
\begin{equation}
\begin{aligned}
={}&\frac{1}{2}\delta^\mu g\frac{\partial n}{n-1}\{\alpha'\gamma'f'+\alpha''\gamma''f''\mathbin{+}{}\\
&\alpha'''\gamma'''f'''+\alpha^{\mathrm{IV}}\gamma^{\mathrm{IV}}f^{\mathrm{IV}}+\text{etc.}+\alpha^\mu\gamma^\mu f^\mu\},
\end{aligned}
\tag*{[VIIa]}
\end{equation}
\begin{equation}
\begin{aligned}
={}&\frac{1}{2}\delta^\mu g\frac{\partial n}{n-1}\{\alpha'(\delta+\delta')+\alpha''(\delta'+\delta'')\mathbin{+}{}\\
&\alpha'''(\delta''+\delta''')+\text{etc.}+\alpha^\mu(\delta^{\mu-1}+\delta^\mu)\},
\end{aligned}
\tag*{[VIIb]}
\end{equation}
\begin{equation}
\begin{aligned}
={}&\frac{1}{2}\delta^\mu g\frac{\partial n}{n-1}\{\gamma'(\beta+\beta')+\gamma''(\beta'+\beta'')\mathbin{+}{}\\
&\gamma'''(\beta''+\beta''')+\text{etc.}+\gamma^\mu(\beta^{\mu-1}+\beta^\mu)\}.\!
\end{aligned}
\tag*{[VIIc]}
\end{equation}
\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\NoSourceHead\SourceLeaf{125}
\begin{center}
[II.]\par\medskip
{\large [ANALYSE VON FERNROHREN.]}\par\medskip
\rule{.55\linewidth}{.4pt}\par
{\small [Aus Handbuch 20, Bf, S. 306, 308, 309.]}\par
\rule{.55\linewidth}{.4pt}\par\bigskip
[A.]\par\medskip
\textbf{Abmessungen des Baumann'schen Kometensuchers.}
\end{center}
\begin{center}\small
\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.45}
\begin{tabular}{l|r|c|c|c}
\hline\hline
{}[Linsen]&Brennweite&Durchmesser&Dicke&Abstände\\
\hline\hline
Objektiv&$862$&$52$&$15$&$772{,}7[-x=h]$\\
{}[Okular] 1&$5576=181{,}8$&$60{,}8$&$6{,}5$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$94{,}2\ [=h']$}\\
\hfill 2&$2984=97{,}3$&$45{,}4$&$5{,}4$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$14{,}2\ [=h'']$}\\
\hfill 3&$2065=67{,}3$&$38$&$5{,}0$&
\end{tabular}
\end{center}
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
[f\ ={}]&\ 1:862\quad[=0{,}00116009]\\
{}[f'\ ={}]&\ 1:181{,}8\ [=0{,}00550055]\\
{}[f''\ ={}]&\ 1:\phantom{1}97{,}3\ [=0{,}01027749]\\
{}[f'''\ ={}]&\ 1:\phantom{1}67{,}3\ [=0{,}01485884]
\end{aligned}
\]
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\alpha&=+1\\
{}[(f,h)\ ={}]\ \alpha'&=-0{,}103596[-0{,}00116009x]\\
{}[(f,h')\ ={}]\ \alpha''&=-0{,}059363[+0{,}00055899x]\\
{}[(f,h'')\ ={}]\ \alpha'''&=+0{,}075266[-0{,}00038681x]
\end{aligned}
\]

\clearpage\SourceLeaf{126}\HistoricalHead{121}{R}{ANALYSE VON FERNROHREN.}\HistoricalFoot{XI$_1$.}{16}
\[
\begin{aligned}
[f={}]\ \beta&=+0{,}00116009\\
{}[(f,f')\ ={}]\ \beta'&=-0{,}00172993[-0{,}00000638x]\\
{}[(f,f'')\ ={}]\ \beta''&=+0{,}00111983[+0{,}0000121263x]\\
{}[(f,f''')\ ={}]\ \beta'''&=-0{,}00000146[-0{,}0000178676x]
\end{aligned}
\]
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\gamma&=0\\
\gamma'&=+772{,}7\ [-1{,}0000x]\\
\gamma''&=-466{,}52[+0{,}48185x]\\
\gamma'''&=+352{,}28[-0{,}333219x]
\end{aligned}
\]
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\delta&=+1\\
\delta'&=+3{,}2503\ [-0{,}0055x]\\
\delta''&=-8{,}0450\ [+0{,}010453x]\\
\delta'''&=+13{,}27952[-0{,}015404x]
\end{aligned}
\]
\noindent\rule{\linewidth}{.4pt}\par\medskip
Für ein kurzsichtiges Auge, dessen Sehweite $k=147\ \mathrm{mm}$ beträgt, gilt
\[
\beta'''\mathbin{.}\delta'''\mathbin{.}147=-1,
\]
\noindent also nach Einsetzen der obigen Werte
\[
x^2-864{,}18x=-24641,
\]
\noindent was für $x$ den Wert liefert:]
\[
x=29{,}6\ \mathrm{mm};
\]
\noindent [der zweite sich aus der Gleichung ergebende Wert von $x$ ist aus physikalischen Gründen zu verwerfen.]
\begin{center}Farbsaum\end{center}
\[
\begin{array}{r@{\;}r@{\;}r@{\;}r}
[\alpha'\gamma'f'\ ={}]&+4{,}2503-0{,}103596&=&-0{,}440\\
{}[\alpha''\gamma''f''\ ={}]&-4{,}7947-0{,}059363&=&+0{,}285\\
{}[\alpha'''\gamma'''f'''\ ={}]&+5{,}0859+0{,}075266&=&+0{,}382\\\cline{4-4}
&&&+0{,}227
\end{array}
\]

\clearpage\SourceLeaf{127}\HistoricalHead{122}{L}{PHYSIK.\quad NACHLASS.}
[Gesichtsfeld $g=2\mathbin{.}7500''$]
\[
\begin{aligned}
0{,}227\mathbin{.}7500''&=1702''{,}5\\
\partial n&=0{,}0108\\
n-1&=0{,}515\\
\frac{1702''{,}5\mathbin{.}0{,}0108}{0{,}515}&=]\ 35''{,}7.
\end{aligned}
\]
\begin{center}\rule{.2\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{127b}\HistoricalHead{122}{L}{PHYSIK.\quad NACHLASS.}
\begin{center}[B.]\end{center}
\noindent{\small [S. 308]}
\begin{center}\textbf{Analyse meines Fraunhofer'schen Zugfernrohrs.}\end{center}
\begin{center}\small
\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1.5}
\begin{tabular}{l|c|c|c|c}
\hline\hline
&Brennweite&Öffnung&Abstand von 4&\shortstack{[Abstände der Linsen\\voneinander]}\\
\hline\hline
Objektiv&$444\ \mathrm{mm}$&$35$&$629{,}09-x$&\raisebox{-.55\normalbaselineskip}[0pt][0pt]{$452{,}28-x\ [=h]$}\\
1 Okular&$30{,}7$&$17$&$176{,}8$&\raisebox{-.55\normalbaselineskip}[0pt][0pt]{$46{,}2\quad[=h']$}\\
2&$38{,}9$&$15$&$130{,}0$&\raisebox{-.55\normalbaselineskip}[0pt][0pt]{$78{,}0\quad[=h'']$}\\
3&$44{,}0$&$21$&$52{,}6$&\raisebox{-.55\normalbaselineskip}[0pt][0pt]{$52{,}6\quad[=h''']$}\\
4&$31{,}1$&$14$&$0$&
\end{tabular}
\end{center}
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\alpha&=+1{,}0000\\
\alpha'&=+0{,}01864-0{,}002252x\\
\alpha''&=-0{,}09462-0{,}001137x\\
\alpha'''&=+0{,}03330+0{,}004580x\\
\alpha^{\mathrm{IV}}&=+0{,}04797-0{,}001427x
\end{aligned}\qquad
\begin{aligned}
\beta&=+0{,}002252\\
\beta'&=-0{,}001644-0{,}00007335x\\
\beta''&=-0{,}000786+0{,}00004414x\\
\beta'''&=+0{,}001543+0{,}00005995x\\
\beta^{\mathrm{IV}}&=+0{,}000000-0{,}0001584x
\end{aligned}
\]
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\gamma&=0\\
\gamma'&=+452{,}28-1{,}0000x\\
\gamma''&=+182{,}14-0{,}5048x\\
\gamma'''&=-888{,}04+2{,}0335x\\
\gamma^{\mathrm{IV}}&=+302{,}44-0{,}6336x
\end{aligned}\qquad
\begin{aligned}
\delta&=+1\\
\delta'&=+13{,}732-0{,}03257x\\
\delta''&=-9{,}050+0{,}01960x\\
\delta'''&=-11{,}133+0{,}02662x\\
\delta^{\mathrm{IV}}&=+20{,}861-0{,}04699x
\end{aligned}
\]

\clearpage\SourceLeaf{128}\HistoricalHead{123}{R}{ANALYSE VON FERNROHREN.}
Sehweite eines kurzsichtigen Auges $=k$.\par
\noindent\hspace*{\parindent}Es muss gelten
\[
\beta^{\mathrm{IV}}\delta^{\mathrm{IV}}k+1=0.
\]
\noindent\hspace*{\parindent}Für $k=147\ \mathrm{mm}$ gilt
\[
x=2{,}05.
\]
\begin{center}Vergrößerung aus einem Versuch:\end{center}
\[
\frac{3^{0}\,40'\,25''}{10'\,35''}=20{,}83.
\]
\begin{center}Aperturen der Okulare\end{center}
\begin{center}
\GaussNewcommand{\arraystretch}{1.35}\setlength{\tabcolsep}{1em}
\begin{tabular}{c|c}
wegen des Gesichtsfelds&[wegen] der Helligkeit\\
$[g\gamma'\ ={}]\ 10{,}7$&$0{,}7\ [=\omega\alpha']$\\
$[g\gamma''\ ={}]\ 4{,}3$&$3{,}4\ [=\omega\alpha'']$\\
$[g\gamma'''\ ={}]\ 21{,}0$&$1{,}2\ [=\omega\alpha''']$\\
$[g\gamma^{\mathrm{IV}}\ ={}]\ 7{,}2$&$1{,}7\ [=\omega\alpha^{\mathrm{IV}}].$
\end{tabular}
\end{center}
\noindent\begin{minipage}[t]{.47\linewidth}
\begin{center}Farbsaum\end{center}
\[
\begin{array}{l}
+0{,}2746\ [=\alpha'\gamma'f']\\
-0{,}4430\ [=\alpha''\gamma''f'']\\
-0{,}6721\ [=\alpha'''\gamma'''f''']\\
+0{,}4675\ [=\alpha^{\mathrm{IV}}\gamma^{\mathrm{IV}}f^{\mathrm{IV}}]\\\hline
{}[-0{,}3748]
\end{array}
\]
\end{minipage}\hfill\begin{minipage}[t]{.51\linewidth}
\begin{center}Gesichtsfeld $[g]=1^{0}\,21'\,25''$\end{center}
\[ [\tfrac12 g=40'\,45''] \]
\end{minipage}
\[
-0{,}3748\times40'\,45''=-917''
\]
\[
\left[917''\mathbin{.}\frac{\partial n}{n-1}=\right]
917''\times\frac{0{,}0108}{0{,}515}=19''
\]
\[
[19''\mathbin{.}20{,}83=6'\,35''\,2].
\]
\begin{center}\rule{.2\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{129}\HistoricalHead{124}{L}{PHYSIK.\quad NACHLASS.}
\begin{center}[C.]\end{center}
\noindent{\small [S. 309]}
\begin{center}
\textbf{Analyse meines kleinen Ramsden'schen Fernrohrs.}\par\medskip
(Als Einheit dienen Zehntel eines Fußes.)
\end{center}
\begin{center}
\GaussNewcommand{\arraystretch}{1.4}\setlength{\tabcolsep}{9pt}
\begin{tabular}{r|c|c|c}
\hline\hline
&[Brennweite]&[Abstände]&Öffn[ung]\\
\hline\hline
Objektiv&$7{,}866$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$8{,}097$}&$0{,}96$\\
{}[Okular 1]&$0{,}702$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$0{,}857$}&$0{,}35$\\
{}[2]&$0{,}837$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$1{,}407$}&$0{,}31$\\
{}[3]&$0{,}842$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$1{,}104$}&$0{,}41$\\
{}[4]&$0{,}585$&&$0{,}29$
\end{tabular}\par\medskip
Blende $10\ \mathrm{mm}=0{,}306$ [Zehntelfuß]
\end{center}
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\alpha&=+1{,}0000\\
\alpha'&=+0{,}02937\\
\alpha''&=-0{,}10247\\
\alpha'''&=+0{,}05023\\
\alpha^{\mathrm{IV}}&=+0{,}05661
\end{aligned}\qquad\qquad
\begin{aligned}
\beta&=+0{,}12713\\
\beta'&=-0{,}08530\\
\beta''&=-0{,}03712\\
\beta'''&=+0{,}09678\\
\beta^{\mathrm{IV}}&=0
\end{aligned}
\]
\[
\begin{aligned}
\gamma&=0\\
\gamma'&=+8{,}097\\
\gamma''&=+0{,}931\\
\gamma'''&=-14{,}188\\
\gamma^{\mathrm{IV}}&=+5{,}725
\end{aligned}\qquad\qquad
\begin{aligned}
\delta&=+1\\
\delta'&=+10{,}534\\
\delta''&=-9{,}422\\
\delta'''&=-7{,}666\\
\delta^{\mathrm{IV}}&=+17{,}453.
\end{aligned}
\]
\begin{center}
[Aperturen der Okularlinsen]\par\medskip
\setlength{\tabcolsep}{1em}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{lc|c}
&wegen der Helligkeit&[wegen] des Gesichtsfelds\\
I.&$0{,}0282\ [=\omega\alpha']$&$0{,}2491\ [=g\gamma']$\\
II.&$0{,}0984\ [=\omega\alpha'']$&$0{,}0303\ [=g\gamma'']$\\
III.&$0{,}0482\ [=\omega\alpha''']$&$0{,}4366\ [=g\gamma''']$\\
IV.&$0{,}0543\ [=\omega\alpha^{\mathrm{IV}}]$&$0{,}1762\ [=g\gamma^{\mathrm{IV}}].$
\end{tabular}\par\medskip
[Gesichtsfeld $g={}]\ 1^{0}\,45'\,50''$\par\medskip
$[\tfrac12g=3175'']$.
\end{center}

\clearpage\SourceLeaf{130}\HistoricalHead{125}{R}{ANALYSE VON FERNROHREN.}
\begin{center}[Farbsaum]\end{center}
\[
\begin{array}{r@{\;}r@{\;}r@{\;}r}
[\alpha'\gamma'f'\ ={}]&+0{,}02937+11{,}534&=&+0{,}3385\\
{}[\alpha''\gamma''f''\ ={}]&-0{,}10247+1{,}112&=&-0{,}1140\\
{}[\alpha'''\gamma'''f'''\ ={}]&+0{,}05023-17{,}088&=&-0{,}8583\\
{}[\alpha^{\mathrm{IV}}\gamma^{\mathrm{IV}}f^{\mathrm{IV}}\ ={}]&+0{,}05661+9{,}787&=&+0{,}5540\\\cline{3-4}
&&=&[-0{,}0798]
\end{array}
\]
\[
\left[-0{,}0798\mathbin{.}\frac{g}{2}=\right]-0{,}0798\mathbin{.}3175''=254''
\]
\[
\left[254''\frac{\partial n}{n-1}=\right]254''\times\frac{0{,}0108}{0{,}515}=5''.
\]
\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{131}\NoSourceHead
\begin{center}
[III.]\par\medskip
\Large DIOPTRIK.\par\medskip
\rule{.25\linewidth}{.4pt}\par\medskip
{\normalsize [Aus Scheda An, Cereri, Palladi, Iunoni sacrum, Febr. 1805, S. 70, 71.}\par\medskip
\rule{.25\linewidth}{.4pt}
\end{center}
\noindent\hspace*{\parindent}Drei Linsen, deren Brennweiten [in Fuß]
\[
2{,}090\left[=\frac1f\right],\quad 0{,}353\left[=\frac1{f'}\right],\quad 0{,}152\left[=\frac1{f''}\right]
\]
\noindent [sind,] sollen für ein kurzsichtiges Auge, dessen Sehweite $=0{,}4$ ist, zu einem Fernrohr angeordnet werden, in dem der Farbsaum beseitigt ist.
\begin{center}[I\textsuperscript{te} Hypothese.]\end{center}
\[
h=1{,}937,\qquad h'=0{,}2079
\]
\[
\begin{aligned}
\alpha&=1\\
\beta&=0{,}47847\\
\alpha'&=-0{,}07321\\
\beta'&=-0{,}68584\\
\alpha''&=-0{,}06938\\
\beta''&=+0{,}22939
\end{aligned}\qquad\qquad
\begin{aligned}
\gamma&=0\\
\delta&=1\\
\gamma'&=1{,}937\\
\delta'&=4{,}4867\\
\gamma''&=-1{,}0042\\
\delta''&=-11{,}0933.
\end{aligned}
\]
\begin{center}[Berechnung des Farbsaums:]\end{center}
\[
\partial\delta'\left[=\gamma'f'\frac{\partial n}{n-1}\right]
=5{,}4867\mathbin{.}\left[\frac{\partial n}{n-1}\right],
\]
\[
\partial\gamma''\left[=h'\gamma'f'\frac{\partial n}{n-1}
=h'(\delta+\delta')\frac{\partial n}{n-1}\right]
=1{,}1407\mathbin{.}\left[\frac{\partial n}{n-1}\right],
\]
\[
\partial\delta''\left[=\{(f''h'-1)(\delta'+\delta)+(\delta''+\delta')\}\frac{\partial n}{n-1}\right]
=-4{,}5887\mathbin{.}\left[\frac{\partial n}{n-1}\right],
\]
\clearpage\SourceLeaf{132}\HistoricalHead{127}{R}{DIOPTRIK.}
\[
\begin{array}{r@{\quad}l}
[\alpha''\partial\delta''={}]&+0{,}31836\mathbin{.}\left[\frac{\partial n}{n-1}\right]\\[5pt]
{}[-\beta''\partial\gamma''={}]&\phantom{+}0{,}26166\mathbin{.}\left[\frac{\partial n}{n-1}\right]\\[5pt]\hline
{}[\alpha''\partial\delta''-\beta''\partial\gamma''={}]&+0{,}0567\mathbin{.}\left[\frac{\partial n}{n-1}\right].
\end{array}
\]
\begin{center}[II\textsuperscript{te} Hypothese.]\end{center}
\[
h=1{,}947,\qquad h'=0{,}2036
\]
\[
\begin{aligned}
\alpha&=1\\
\beta&=0{,}47847\\
\alpha'&=-0{,}06842\\
\beta'&=-0{,}67230\\
\alpha''&=-0{,}06846\\
\beta''&=+0{,}22190
\end{aligned}\qquad\qquad
\begin{aligned}
\gamma&=0\\
\delta&=1\\
\gamma'&=1{,}947\\
\delta'&=4{,}5156\\
\gamma''&=-1{,}0276\\
\delta''&=-11{,}2781.
\end{aligned}
\]
\begin{center}[Berechnung des Farbsaums:]\end{center}
\[
\begin{aligned}
\partial\delta'&=5{,}5156\mathbin{.}\left[\frac{\partial n}{n-1}\right],\\[4pt]
\partial\gamma''&=1{,}1230\mathbin{.}\left[\frac{\partial n}{n-1}\right],\\[4pt]
\partial\delta''&=-4{,}8899\mathbin{.}\left[\frac{\partial n}{n-1}\right],\\[4pt]
{}[\alpha''\partial\delta''={}]&\ +0{,}33476\mathbin{.}\left[\frac{\partial n}{n-1}\right],\\[4pt]
{}[-\beta''\partial\gamma''={}]&\ -0{,}24919\mathbin{.}\left[\frac{\partial n}{n-1}\right],\\[4pt]
{}[\alpha''\partial\delta''-\beta''\partial\gamma''={}]&\ +0{,}0856\mathbin{.}\left[\frac{\partial n}{n-1}\right].
\end{aligned}
\]
\begin{center}III\textsuperscript{te} Hypothese.\end{center}
\[
[h={}]\ 1{,}917,\qquad [h'={}]\ 0{,}2165
\]
\[
\begin{aligned}
[\alpha&=1\\
\beta&=0{,}47847\\
\alpha'&=-0{,}08277\\
\beta'&=-0{,}71295\\
\alpha''&=-0{,}07158\\
\beta''&=+0{,}24203
\end{aligned}\qquad\qquad
\begin{aligned}
\gamma&=0\\
\delta&=1\\
\gamma'&=1{,}917\\
\delta'&=4{,}43059\\
\gamma''&=-0{,}95778\\
\delta''&=-10{,}73177.
\end{aligned}
\]
\clearpage\SourceLeaf{133}\HistoricalHead{128}{L}{PHYSIK.\quad NACHLASS.}
\begin{center}Berechnung des Farbsaums:\end{center}
\[
\begin{aligned}
\partial\delta'&=5{,}4306\mathbin{.}\frac{\partial n}{n-1},\\[4pt]
\partial\gamma''&=1{,}1757\mathbin{.}\frac{\partial n}{n-1},\\[4pt]
\partial\delta''&=-3{,}99698\mathbin{.}\frac{\partial n}{n-1},\\[4pt]
\alpha''\partial\delta''&=0{,}2861\mathbin{.}\frac{\partial n}{n-1},\\[4pt]
-\beta''\partial\gamma''&=-0{,}2883\mathbin{.}\frac{\partial n}{n-1},\\[4pt]
\text{Farbsaum}\quad\alpha''\partial\delta''-\beta''\partial\gamma''&=-0{,}0024\mathbin{.}\frac{\partial n}{n-1}].
\end{aligned}
\]
\noindent\hspace*{\parindent}Ort des Auges $0{,}089$\par
\noindent\hspace*{\parindent}Blende v[om] Objektiv $0{,}116$\par
\noindent\hspace*{\parindent}Gesichtsfeld $4^{0}\,18'$.
\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\ifOmitOtherRights\par\noindent\OtherRightsOmittedText{Clemens Schaefer and Hans Boegehold}\par\else\input{parts/dioptrik_explanations_133b_135.tex}\fi
\clearpage\begingroup
\SourceLeaf{136}\NoSourceHead
\GaussNewcommand{\IVpoint}{\mathpunct{\vcenter{\hbox{.}}}}
\begin{center}
[IV.]\par\bigskip
\textbf{AUFGABE [AUS DER DIOPTRIK].}\par\medskip
\rule{.40\linewidth}{.4pt}\par
[Aus Handbuch 19, Be, S. 90.]\par
\rule{.40\linewidth}{.4pt}
\end{center}
\noindent\hspace*{\parindent}Ein Lichtstrahl fällt auf eine Kugelfläche, deren Radius $=r$ und deren Brechungsverhältnis $n:1$ ist. Die Abszissen $x$ werden vom Mittelpunkt aus gemessen. Vor der Brechung lauten die Gleichungen für den Strahlengang
\[
\begin{aligned}
y&=\alpha+\mu x\\
z&=\beta+\nu x,
\end{aligned}
\]
\noindent nach der Brechung hingegen
\[
\begin{aligned}
y&=\alpha'+\mu'x\\
z&=\beta'+\nu'x.
\end{aligned}
\]
\noindent Man soll $\alpha',\beta',\mu',\nu'$ aus $\alpha,\beta,\mu,\nu$ bestimmen.

Gilt $\mu=0$ und $\nu=0$, so trifft der gebrochene Strahl die Achse bei
\[
x=\frac{\surd(nnrr-\alpha\alpha-\beta\beta)+\surd(rr-\alpha\alpha-\beta\beta)}{nn-1}
\]
\noindent und es gilt
\[
\begin{aligned}
\alpha'&=\alpha\mathbin{.}\frac{\surd(nnrr-\alpha\alpha-\beta\beta)+\surd(rr-\alpha\alpha-\beta\beta)}{\surd(nnrr-\alpha\alpha-\beta\beta)+nn\surd(rr-\alpha\alpha-\beta\beta)}\\[6pt]
\mu'&=-\frac{\alpha(nn-1)}{\surd(nnrr-\alpha\alpha-\beta\beta)+nn\surd(rr-\alpha\alpha-\beta\beta)}\IVpoint
\end{aligned}
\]

Gilt $\beta=0$ und $\nu=0$, so erhält man, wenn man
\[
\begin{aligned}
\surd((1+\mu\mu)rr-\alpha\alpha)&=P\\
\surd((1+\mu\mu)nnrr-\alpha\alpha)&=Q\\
nnP+Q+\alpha\mu(nn-1)&=N
\end{aligned}
\]
\noindent setzt,
\par\HistoricalFoot{}{17\textsuperscript{*}}
\clearpage\SourceLeaf{137}\HistoricalHead{132}{L}{PHYSIK.\quad NACHLASS.}
\[
\begin{aligned}
\alpha'&=\frac{\alpha(P+Q)}N=\alpha-\frac{\alpha(nn-1)(P+\alpha\mu)}N\\[6pt]
\mu'&=\mu-\frac{\alpha(1+\mu\mu)(nn-1)}N\IVpoint
\end{aligned}
\]
\noindent\hspace*{\parindent}Setzt man
\[
\alpha=\lambda\surd(1+\mu\mu),\qquad \alpha'=\lambda'\surd(1+\mu'\mu'),
\]
\noindent so erhält man
\[
\begin{aligned}
\lambda'&=\frac\lambda n\\[6pt]
\mu'&=\mu-\frac{\lambda(1+\mu\mu)(nn-1)}{nn\surd(rr-\lambda\lambda)+\surd(nnrr-\lambda\lambda)+(nn-1)\lambda\mu}\IVpoint
\end{aligned}
\]
\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\ifOmitOtherRights\par\noindent\OtherRightsOmittedText{Clemens Schaefer}\par\else\input{parts/dioptrik_IV_explanations_137b_139.tex}\fi
\clearpage\begingroup
\SourceLeaf{140}\NoSourceHead
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\Vroot}{\mathord{\vcenter{\hbox{\Large$\surd$}}}}
\GaussNewcommand{\Vpoint}{\mathpunct{\vcenter{\hbox{.}}}}
\begin{center}
[V.]\par\bigskip
\textbf{ACHROMATISCHE DOPPELOBJEKTIVE, OHNE BERÜCKSICHTIGUNG\\
VON DICKE UND ABSTAND.}\par\medskip
\rule{.44\linewidth}{.4pt}\par
[Aus Handbuch 21, Bg, S. 29, 30.]\par
\rule{.44\linewidth}{.4pt}
\end{center}
\begin{center}
\begingroup\fontsize{9}{12}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{lcccccccl}
$(1+m):1$&Brechungsindex&der&roten&Strahlen&in&der&ersten&Linse;\\
$(1+m'):1$&»&»&»&»&»&»&zweiten&»\quad;\\
$(1+M):1$&»&»&violetten&»&»&»&ersten&»\quad;\\
$(1+M'):1$&»&»&»&»&»&»&zweiten&»\quad;
\end{tabular}\endgroup
\end{center}
\noindent $\frac1\rho,\frac1\sigma,\frac1{\rho'},\frac1{\sigma'}$ Krümmungsradien der Flächen, positiv, wenn diese konvex sind;\par
\noindent $p,P$ erste Schnittweite für rote und violette Strahlen;\par
\noindent\hspace*{.5em}$\omega$\quad Brennweite.

[Dann ist:]
\begin{align}
\rho+\sigma&=\frac1{mp}\tag*{[1]}\\[4pt]
\rho-\sigma&=\frac{2m+4}{m+3}\mathbin{.}\frac1p+\frac{(m+1)\surd(4m+3)}{m(m+3)}\mathbin{.}\frac1p\surd(l-1)\tag*{[2]}\\[4pt]
\rho'+\sigma'&=\frac1{m'}\left(\frac1\omega-\frac1p\right)\tag*{[3]}\\[4pt]
\rho'-\sigma'&=\frac{2m'+4}{m'+3}\left(\frac1\omega+\frac1p\right)+\frac{(m'+1)\surd(4m'+3)}{m'(m'+3)}\left(\frac1\omega-\frac1p\right)\surd(l'-1);\tag*{[4]}
\end{align}
\noindent [Bedingung, dass die sphärische Aberration, die durch beide Linsen des Doppelobjektivs erzeugt wird, verschwindet:]
\begin{equation}
\begin{aligned}
0={}&\frac{(m+1)(4m+3)}{mm(m+3)}\mathbin{.}\frac l{p^3}
+\frac{(m'+1)(4m'+3)}{m'm'(m'+3)}l'\left(\frac1\omega-\frac1p\right)^3\\
&-\frac{4(m'+1)}{m'+3}\mathbin{.}\frac1{\omega p}\left(\frac1\omega-\frac1p\right)\Vpoint
\end{aligned}\tag*{[5]}
\end{equation}

Man setzt
\begin{equation}
a=\frac{m(m+1)(4m+3)}{(m+3)(M-m)^3}\tag*{[6]}
\end{equation}
\clearpage\SourceLeaf{141}\HistoricalHead{136}{L}{PHYSIK.\quad NACHLASS.}
\begin{align}
b&=\frac{m'(m'+1)(4m'+3)}{(m'+3)(M'-m')^3}\tag*{[7]}\\[5pt]
c&=\frac{m'(m'+1)}{m'+3}\mathbin{.}\frac{4m(mM'-m'M)}{(M-m)^2(M'-m')^2}\tag*{[8]}\\[5pt]
e&=\frac{2m(m+2)}{m+3}\tag*{[9]}\\[5pt]
f&=\frac{(m+1)\surd(4m+3)}{m+3}\Vroot\frac{a-b+c}{a}\tag*{[10]}\\[5pt]
e'&=\frac{2(m'+2)}{m'+3}\mathbin{.}\frac{2mM'-m'M-mm}{m-M}\tag*{[11]}\\[5pt]
f'&=\frac{(m'+1)\surd(4m'+3)}{m'+3}\Vroot\frac{a-b+c}{b}\Vpoint\tag*{[12]}
\end{align}
\noindent Damit ergibt sich
\begin{align}
\frac{\rho-\sigma}{\rho+\sigma}&=e+f\operatorname{tang}\psi\tag*{[Ia]}\\[5pt]
\frac{\rho'-\sigma'}{\rho'+\sigma'}&=e'+f'\sec\psi,\tag*{[Ib]}
\end{align}
\noindent wobei $\psi$ beliebig gewählt werden kann, wenn nur die roten Strahlen genau fokussiert werden sollen.

Will man nur die violetten Strahlen fokussieren, so setzt man
\begin{align}
\frac{\rho-\sigma}{\rho+\sigma}&=E+F\operatorname{tang}\Psi,\tag*{[IIa]}\\[5pt]
\frac{\rho'-\sigma'}{\rho'+\sigma'}&=E'+F'\sec\Psi,\tag*{[IIb]}
\end{align}
\noindent wobei die Formeln für $E,F,E',F'$ aus denen für $e,f,e',f'$ entstehen, indem man lediglich alle Kleinbuchstaben mit den Großbuchstaben vertauscht. Bestimmt man $\psi$ und $\Psi$ so, dass alle vier Gleichungen zugleich erfüllt sind, so werden alle Strahlen fokussiert;
\[
\frac{\rho'+\sigma'}{\rho+\sigma}=-\frac{M-m}{M'-m'}\Vpoint
\]
\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\noindent\hspace*{\parindent}Noch einfacher wird das folgende Verfahren sein:
\[
\frac{M-m}{M'-m'}=\theta,\qquad p=\omega\left(1-\frac{m'}m\theta\right)
\]
\[
\begin{aligned}
a&=\frac{m(m+1)(4m+3)}{m+3}\\[5pt]
b&=\frac{m'(m'+1)(4m'+3)\theta^3}{m'+3}\\[5pt]
c&=\frac{m'(m'+1)}{m'+3}\mathbin{.}4mm\theta\left(1-\frac{m'\theta}m\right)
\end{aligned}
\]
\clearpage\SourceLeaf{142}\HistoricalHead{137}{R}{ACHROMATISCHE DOPPELOBJEKTIVE, OHNE BERÜCKSICHTIGUNG VON DICKE UND ABSTAND.}
\[
\begin{aligned}
e&=\frac{2m(m+2)}{m+3}\\[5pt]
f&=\frac{(m+1)\surd(4m+3)}{m+3}\Vroot\frac{a-b+c}{a}\\[5pt]
e'&=-\frac{2(m'+2)}{m'+3}\mathbin{.}\frac{2m-m'\theta}{\theta}\\[5pt]
f'&=\frac{(m'+1)\surd(4m'+3)}{m'+3}\Vroot\frac{a-b+c}{b}
\end{aligned}
\]
\[
\begin{aligned}
\frac{\rho-\sigma}{\rho+\sigma}&=\frac{2m(m+2)}{m+3}+\frac{(m+1)\surd(4m+3)}{m+3}\Vroot\frac{a-b+c}{a}\mathbin{.}\operatorname{tg}\psi\\[6pt]
\frac{\rho'+\sigma'}{\rho+\sigma}&=-\theta\\[6pt]
\frac{\rho'-\sigma'}{\rho+\sigma}&=+\frac{2(m'+2)}{m'+3}\mathbin{.}m\left(2-\frac{m'}m\theta\right)\\
&\qquad+\frac{(m'+1)\surd(4m'+3)}{m'+3}\mathbin{.}\Vroot\frac{a-b+c}{b}\mathbin{.}\theta\sec\psi
\end{aligned}
\]
\[
1-\frac{M'\theta}M=\frac mM\left(1-\frac{m'}m\theta\right)\Vpoint
\]
\begin{center}[Numerische Berechnung.]\end{center}
\[
\begin{array}{r@{\qquad}r@{\;}c@{\;}l}
m=0{,}504348&M-m&.\,.\,.\,.\,.&8{,}3350164\\
M=0{,}525976&M'-m'&.\,.\,.\,.\,.&8{,}6011905\\
m'=0{,}581810&\theta&.\,.\,.\,.\,.\,.\,.&9{,}7338259\\
M'=0{,}621730&m'&.\,.\,.\,.\,.\,.\,.&9{,}7647812
\end{array}
\]
\[
\begin{array}{r@{\;}l}
\theta m'=&0{,}31521514\\
m-\theta m'=&0{,}18913286\\
{}[\log(m-\theta m')=]&9{,}2767670
\end{array}
\]
\noindent\hspace*{\parindent}[Hier folgen Berechnungen der Konstanten $a,b,c,$ . . . $A,B,C,$ . . ., die schließlich zu folgendem Ergebnis führen:]

Also
\[
\begin{aligned}
\frac{\rho-\sigma}{\rho+\sigma}&=0{,}7208547+0{,}8859269\operatorname{tg}\psi\\
&=0{,}7536083+0{,}8974447\operatorname{tg}\Psi\\[5pt]
\frac{\rho'-\sigma'}{\rho+\sigma}&=0{,}9974386+1{,}1353112\sec\psi\\
&=1{,}0353119+1{,}1407444\sec\Psi.
\end{aligned}
\]
\noindent Diese Gleichung ist erfüllt, wenn man setzt
\par\HistoricalFoot{XI1.}{18}
\clearpage\SourceLeaf{143}\HistoricalHead{138}{L}{PHYSIK.\quad NACHLASS.}
\[
\begin{aligned}
\frac{\rho-\sigma}{\rho+\sigma}&=+1{,}8334367\\[4pt]
\psi&=321^{0}\,28'\,13''{,}40\\
\Psi&=320^{0}\,16'\,8''{,}79\\[4pt]
\frac{\rho'-\sigma'}{\rho+\sigma}&=+2{,}8200047.
\end{aligned}
\]
\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\ifOmitOtherRights\par\noindent\OtherRightsOmittedText{Clemens Schaefer and Hans Boegehold}\par\else\input{parts/dioptrik_V_explanations_143b_147.tex}\fi
\clearpage\begingroup
\SourceLeaf{148}\NoSourceHead
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}
[VI.]\par\bigskip
\textbf{REFLEXION AN DER HINTEREN FLÄCHE EINER LINSE.}\par\medskip
\rule{.44\linewidth}{.4pt}\par
[Aus Handbuch 19, Be, S. 230.]\par
\rule{.44\linewidth}{.4pt}
\end{center}
\begin{center}
\GaussFigure{g-027}{\begin{tikzpicture}[x=.011cm,y=.011cm,line width=.45pt]
\draw (48,0)--(1015,0);
\draw (187,172) .. controls (139,128) and (113,57) .. (113,0)
 .. controls (113,-65) and (144,-130) .. (188,-173);
\draw (187,172) .. controls (211,99) and (219,52) .. (219,0)
 .. controls (219,-65) and (210,-127) .. (188,-173);
\draw (142,6)--(142,-6);
\draw (434,10)--(434,-10);
\draw (962,10)--(962,-10);
\node[below,inner sep=2pt] at (142,-5) {$E$};
\node[below,inner sep=2pt] at (235,-5) {$N$};
\node[below,inner sep=2pt] at (434,-5) {$F$};
\node[below,inner sep=2pt] at (434,-44) {\itshape Brennpunkt};
\node[below,inner sep=2pt] at (962,-5) {$E'$};
\end{tikzpicture}}
\end{center}
\noindent\begin{tabular}{@{}l@{\quad}p{.91\linewidth}@{}}
$r$&Krümmungsradius der Vorderfläche, die die Achse in $N$ schneidet,\\
$r^{*}$&Krümmungsradius der Hinterfläche, an der die Reflexion stattfindet,
\end{tabular}
\[
\frac{r}{n-1}=f,\quad\frac{r^{*}}{n}=f^{*},
\]
\noindent Dicke $=ne$.

Für das System aus zwei Brechungen und einer Reflexion:
\begin{center}
$F$ Brennpunkt, $E$ erster, $E'$ zweiter Hauptpunkt,\\
$E'-E=2F=$ doppelte Brennweite.
\end{center}
\noindent Die Koordinaten werden so gewählt, dass sie in Bewegungsrichtung der zurückkehrenden Lichtstrahlen zunehmen.
\begin{center}\textbf{\textls[120]{Formeln.}}\end{center}
\begin{align}
E&=N-\frac{ef}{f-e}\tag*{I.}\\[5pt]
E'&=N+\frac{(f^{*}-e)f}{f^{*}+f-e}\tag*{II.}\\[5pt]
E'-E&=2F=\frac{fff^{*}}{(f-e)(f+f^{*}-e)}.\tag*{III.}
\end{align}
\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\clearpage\SourceLeaf{149}\HistoricalHead{144}{L}{PHYSIK.\quad NACHLASS.}
\begin{OtherRights}{Clemens Schaefer}
\end{OtherRights}
\begin{center}\rule{.30\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{150}\NoSourceHead
\begin{center}
\textbf{\Large\textls[120]{BRIEFWECHSEL.}}\par\bigskip
[1.]\par\medskip
\textbf{\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 10. Junius 1810.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, S. 43.]\par
\rule{.75\linewidth}{.4pt}
\end{center}
\noindent\hspace*{\parindent}\{Schon wieder, wertester Freund, werden Sie mit einem Brief heimgesucht! Und sogar mit einem Brief, der eine Bitte enthält. \textsc{Repsold} hat seine Schleifschalen schon grob vorgedreht und hat, was bei ihm selten vorkommt, gerade Zeit, mit der Arbeit zu beginnen. Er ist zu schüchtern, selbst zu bitten, glaubt aber, Sie würden ihm vielleicht zu Hilfe kommen, wenn Sie von seiner Not wüssten. Ich würde ihm gern nach der \textsc{Klügel}’schen Theorie in \textsc{Gilberts} Annal. Jahrg. 1810 Stück 3 sein 8-füßiges Objektiv berechnen, doch traue ich den Formeln K.s nicht: Er hat schon früher nach dem vollkommensten noch das \textls[120]{allervollkommenste} (\textit{so}) Objektiv angegeben. Ich habe keine Zeit, die Formeln zu prüfen und mich ganz der Dioptrik zu widmen. Sie sehen also, in welcher Not wir sind, wenn Sie uns nicht zu Hilfe kommen. Ich glaube, Ihnen schon in einem früheren Brief mitgeteilt zu haben, dass das Objektiv 8 Fuß Brennweite haben soll. Bei dem dafür vorgesehenen Glas ist
\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{cccc l r c r}
mittlerer&Brechungs-&index&des&Kronglases&$1{,}5157$,&Dispersion&$0{,}0051$\\
»&»&»&»&Flintglases&$1{,}6109$,&»&$0{,}0090$
\end{tabular}\endgroup
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\}
\HistoricalFoot{XI1.}{19}
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{151}\HistoricalHead{146}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\begin{center}
[2.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 25. Junius 1810.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, S. 45 f.]\par
\rule{.75\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}\textsc{Repsolds} Wunsch, dass zwei von den vier Flächen denselben Radius bekommen, lässt sich nicht erfüllen, wenn die Bedingung gelten soll, dass die dritte Fläche einen kleineren Radius hat als die zweite. Sie können sich davon leicht selbst überzeugen, wenn Sie die folgenden 4 Formeln näher prüfen, mit denen nach \textsc{Repsolds} Angaben über die Brechungs- und Dispersionsverhältnisse die 4 Radien $f,g,f',g'$ dargestellt werden, wenn die Brennweite 96 Zoll betragen und der durch die Form der Linsen und durch die Farben bedingte Abbildungsfehler behoben werden sollen. Diese Form stammt von mir und ist, wie ich glaube, die eleganteste, die man finden kann:
\[
\begin{aligned}
\frac1f&=+0{,}0556255-0{,}0276427\operatorname{tang}\varphi\\[5pt]
\frac1g&=+0{,}0083843+0{,}0276427\operatorname{tang}\varphi\\[5pt]
\frac1{f'}&=+0{,}0129083-0{,}0339803\operatorname{secans}\varphi\\[5pt]
\frac1{g'}&=-0{,}0498917+0{,}0339803\operatorname{secans}\varphi.
\end{aligned}
\]

Der Winkel $\varphi$ kann beliebig gewählt werden; negative Radien stehen für \textls[120]{konkave} Flächen.

Bei diesen Formeln ist die Dicke der Linsen nicht berücksichtigt. Wenn man sie berücksichtigt, sind einige Änderungen nötig; ich habe ein System von Werten so genau wie möglich berechnet, mit dem die äußeren Farben bei den sehr nahe an der Achse [verlaufenden Strahlen] und zugleich die mittleren [Strahlen], die in einem Abstand von 2 Zoll von der Achse [verlaufen,] genau in einem Punkt zusammengeführt werden. Dabei habe ich mir die Bedingung gesetzt, dass sich die 2\textsuperscript{te} und die 3\textsuperscript{te} Fläche nicht stark unterscheiden sollen; je ungleicher man sie wählt, desto kleiner wird der Radius der ersten Fläche, und man möchte kleine Radien so weit [wie] möglich vermeiden.
\clearpage\SourceLeaf{152}\HistoricalHead{147}{R}{GAUSS, SCHUMACHER.}
\begin{center}
Maße für ein Doppelobjektiv mit 96 Zoll Brennweite,\\
5 Zoll Öffnung:
\end{center}
\begingroup\small
\[
\begin{array}{r@{\;}c@{\quad}c}
&&\text{Dicke in der Achse}\\[-2pt]
\begin{array}{r}\text{Radien der Flächen der Konvexlinse}\\\vphantom{42}\end{array}
&\left.\begin{array}{r@{\,}l}26^{\mathrm{Zoll}}&{,}202\\42&{,}972\end{array}\right\}&0{,}21\\[7pt]
\begin{array}{r}\text{der Konkavlinse}\\\vphantom{100}\end{array}
&\left.\begin{array}{r@{\,}l}39&{,}985\\100&{,}845\end{array}\right\}&0{,}11
\end{array}
\]\endgroup

Ich bin überzeugt, dass dieses Objektiv eine sehr gute Wirkung haben muss, wenn die Brechungs- und Dispersionsverhältnisse genau so sind, wie \textsc{Repsold} sie ermittelt hat, und die Flächen genau kugelförmig werden. . . . . . . . .
\bigskip\begin{center}
[3.]\par\medskip
\textbf{\textsc{Schumacher} an \textsc{Gauss}.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, S. 52.]\par
\rule{.75\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}\{\textsc{Repsold} hat jetzt nach viel Mühe zwei Objektive nach Ihrer Formel gefertigt. Das eine ist schlecht, das andere besser. Darüber lässt sich noch nicht abschließend urteilen, da es noch nicht sicher genug gefasst ist. Der Hauptgrund für das Misslingen liegt wohl in der geringen Dicke der Linsen, die sich deshalb beim Polieren durchbiegen und ihre Form verlieren. Die Brennweite stimmt bis auf $0{,}005$ Fuß mit der berechneten überein. Er wird Ihnen noch die Mindestdicke der Linsen mitteilen, über die sie nicht hinausgehen dürfen, ohne sich durchzubiegen, und Sie dann um eine entsprechende Änderung Ihrer Formeln bitten.
\begin{flushright}d. 6\textsuperscript{ten} Sept. [1810].\end{flushright}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}\textsc{Repsold} hat jetzt die Fassung fertig. Mit $\frac12$ Zoll Abblendung leistet es jetzt ebenso viel wie das 6-füßige, das Sie auf der hiesigen Sternwarte gesehen haben, aber auch nicht mehr, obwohl es das doch wohl sollte. Es ist immerhin ein vortreffliches Fernrohr, würde aber gewiss, wenn sich die Linsen nicht
\par\HistoricalFoot{}{19\textsuperscript{*}}
\clearpage\SourceLeaf{153}\HistoricalHead{148}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\noindent durchgebogen hätten, noch mehr leisten. \textsc{Repsold} möchte die Formeln für die Dezimaleinteilung des Fußes und für die Öffnung, die er herstellen kann, $=0^{\mathrm F}{,}38$, so angepasst haben, dass die Konvexlinse in der Achse
\begin{center}$0^{\mathrm F}{,}025$ dick sein kann,\end{center}
\noindent und die Konkavlinse an derselben Stelle
\begin{center}$0^{\mathrm F}{,}018$ sein kann,\end{center}
\noindent während Sie z. B. für die letztgenannte Linse bei der Berechnung nur $0^{\mathrm F}{,}009$ angenommen haben.

Das jetzt fertiggestellte Fernrohr hat in der Achse
\begin{center}
bei der konvexen $0^{\mathrm F}{,}021$,\\
bei der konkaven $0^{\mathrm F}{,}012$,
\end{center}
\noindent die Brennweite $=8^{\mathrm F}{,}06$. Bei Fixsternen zeigt es noch eine leichte Färbung. . . . . . .\}
\bigskip\begin{center}
[4.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 6. Oktober 1810.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, S. 54.]\par
\rule{.75\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Dass das Objektiv, das \textsc{Repsold} geschliffen hat, nicht ganz so ausgefallen ist, wie er es erwartet hatte, tut mir leid. Ich will die Rechnung noch einmal für eine etwas größere Dicke der Linsen wiederholen, wozu ich bisher noch nicht kommen konnte, da ich die Unterlagen zu meiner ersten Rechnung verlegt habe und bisher keine Zeit hatte, mich wieder ganz von vorn in die Sache einzuarbeiten. Ich glaube aber, dass eine etwas größere Dicke die Abmessungen nur wenig verändern wird. . . . . . . . . . . . . . . .
\bigskip\begin{center}
[5.]\par\medskip
\textbf{\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 10. November 1810.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, S. 58.]\par
\rule{.75\linewidth}{.4pt}
\end{center}
\noindent\hspace*{\parindent}\{\textsc{Repsold} hat jetzt nach Ihren Formeln, lieber Freund, ein zweites Objektiv fertiggestellt, das, obwohl das Glas Schlieren aufweist, eine vortreffliche
\clearpage\SourceLeaf{154}\HistoricalHead{149}{R}{GAUSS, SCHUMACHER, OLBERS.}
\noindent Wirkung hat. Es sitzt schon im Passageinstrument und zeigt bei hellem Tageslicht Mizar als Doppelstern. Beide Sterne sind keine $20''$ voneinander entfernt. Alle Sterne der vierten Größenklasse kann man jetzt bei Tag beobachten. Er ist Ihnen sehr dankbar, muss sich aber bald, da er französisches Flintglas von \textsc{Cruynes} und \textsc{Lauçon} erhält, untertänigst an Sie wenden und um neue Maße nach dem neuen Brechungs- und Dispersionsverhältnis bitten? Wollen Sie nicht Ihre Formeln bekannt machen? . . . . . . .\}
\bigskip\begin{center}
[6.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 6. Januar 1811.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, S. 61.]\par
\rule{.75\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Dass \textsc{Repsolds} Objektiv so gut ausgefallen ist, freut mich sehr. Wenn er französisches Flintglas erhalten und dessen Dispersionsvermögen durch Versuche geprüft hat, will ich gern daraus die Krümmungen der Linsen berechnen. Ich muss dann aber darum bitten, mir zugleich die Abmessungen des nach meinen Zahlen geschliffenen Objektivs wieder mitzuteilen, da ich sie trotz allen Suchens nicht wiederfinden konnte und die Arbeit sonst, wenn ich ganz von vorn anfangen müsste, viel länger dauern würde. . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{149}{R}{GAUSS, SCHUMACHER, OLBERS.}
\begin{center}
[7.]\par\medskip
\textbf{\textsc{Olbers} an \textsc{Gauss}.\quad Bremen, 10. Juli 1813.}\par\medskip
\rule{.80\linewidth}{.4pt}\par
[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II\,1, S. 524.]\par
\rule{.80\linewidth}{.4pt}
\end{center}
\noindent\{. . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Bei dieser Gelegenheit bitte ich Sie um Auskunft. Es scheint mir, dass wir die Aperturen unserer nicht achromatischen Kometensucher viel zu groß machen, wodurch die Deutlichkeit und Schärfe des Bildes leiden, ohne dass wir an Licht gewinnen. Dass die Lichtstärke eines Fernrohrs bei gleicher Lichtdurchlässigkeit der Gläser dem Quadrat des Durchmessers der Objektivlinse proportional ist, gilt nur so lange, wie das Strahlenbündel, das aus
\clearpage\SourceLeaf{155}\HistoricalHead{150}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\noindent der letzten Okularlinse austritt, im Durchmesser kleiner ist als der Durchmesser der Pupille unseres Auges. Dieser Durchmesser unserer Pupille wird auch nachts nicht viel über $2\frac12$ Pariser Linien betragen. Vergrößert nun ein Kometensucher $m$-mal und ist der Durchmesser unserer Pupille $=d$, so ist $md$ die einzig nützliche Apertur des Kometensuchers. Bei 8-facher Vergrößerung und einem angenommenen Wert von $d=2\frac12$ Linien ergäbe sich also $md=20$ Linien. Ist die Apertur größer, so gewinnt man nichts an Licht; nur wird der Durchmesser des Strahlenbündels größer, als die Apertur unserer Pupille aufnehmen kann. Es scheint mir also, dass wir die Objektive unserer Kometensucher nie breiter als 2 Zoll oder, wenn wir 10-fach vergrößern wollen, höchstens $2\frac12$ Zoll breit machen sollten. Die von \textsc{Ramsden} sind viel breiter. . . . . . .\}
\bigskip\begin{center}
[8.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 13. September 1813.}\par\medskip
\rule{.80\linewidth}{.4pt}\par
[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II\,1, S. 530.]\par
\rule{.80\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Ihre Bemerkung zu den Objektiven schwach vergrößernder Fernrohre ist sehr gut begründet. Von zwei ansonsten gleichen Kometensuchern, bei denen das Objektiv des einen gerade dem Produkt aus der Vergrößerung und der größten Öffnung der Pupille entspricht, das des anderen aber größer ist, hat der erste den eindeutigen Vorteil, \textls[120]{leichter} und preisgünstiger zu sein, ohne dass der zweite mehr leistet, sofern \textls[120]{das Auge genau an seinem Platz ist.} Sobald diese Bedingung aber nicht mehr erfüllt ist, hat man beim zweiten zwar etwas weniger Schärfe, aber keinen Verlust an Helligkeit; beim ersten verhält es sich umgekehrt. Ich glaube daher, dass es doch wohl gut ist, die Öffnung des Objektivs \textls[120]{etwas} größer zu machen als jenes Produkt, aber doch nicht so groß wie bei den meisten Kometensuchern, die ich in der Hand hatte. . . . . . .
\clearpage\SourceLeaf{156}\HistoricalHead{151}{R}{GAUSS AN SCHUMACHER UND ENCKE.}
\begin{center}
[9.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 7. Juni 1836.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, S. 62.]\par
\rule{.75\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Ich habe mich in der letzten Woche viel mit optischen Versuchen beschäftigt, insbesondere mit den sehr interessanten Beugungsversuchen. \textsc{Schwerdt} hat auf diesem Gebiet recht viel geleistet, um diese höchst vielfältigen Erscheinungen, wozu \textsc{Fraunhofer} als Erster den Weg eröffnet hat, aus einem einzigen Prinzip abzuleiten. Es bleibt jedoch noch sehr viel zu tun, bis die Theorie als vollständig und erschöpfend angesehen werden kann.
\bigskip\begin{center}
[10.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 3. Juni 1836.}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}In den letzten Wochen habe ich angefangen, mich ein wenig mit einigen optischen Untersuchungen, insbesondere auch mit den Beugungsversuchen, zu beschäftigen; diese ergiebigen Themen beginnen mich fast ebenso sehr zu interessieren wie die magnetischen und elektromagnetischen. Die Beschäftigung mit den letzteren geht unterdessen weiter, und wir werden in Kürze die interessanten Versuche zur Induktion durch den bloßen Erdmagnetismus, die wir schon im März 1835 mit schwächeren und im März 1836 mit stärkeren [Apparaten] durchgeführt hatten, mit noch viel stärkeren zu wiederholen [haben,] um alles auf genaue zahlenmäßige Bestimmungen zurückführen zu können. Bei diesen Versuchen und den damit zusammenhängenden wird in meinem Induktor, meinem neuen Multiplikator und in einem großen Induktionsrad insgesamt \textls[120]{eine Meile} übersponnenen Drahts benötigt werden.\par
\noindent . . . . . . . . . . . . . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{157}\HistoricalHead{152}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\begin{center}
[11.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 19. Januar 1840.}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}In einem Punkt tun Sie meines Erachtens H[errn] \textsc{März} Unrecht: Ich meine die Sonnenfiltergläser. Bei voller Öffnung und hoch stehender Sonne springt jedes Glas; auch mir zersprang gleich am Anfang ein Sonnenfilterglas am P[assage-]I[nstrument; ich überzeugte mich aber bald davon, dass das gar nicht anders sein kann, und fertigte mir daher gleich selbst Blendenkappen aus feinem Papier für das Passageinstrument und den M[eridian]kr[eis] an. Ich finde die Theorie dieses Vorgangs nirgends erwähnt, und es scheint, dass manche Physiker davon ganz falsche Vorstellungen haben, denn wenn ich mich nicht irre, hielt \textsc{Munke} (oder war es \textsc{Littrow}?) [es] vor einigen Jahren für ein Wunder, dass die Spinnfäden im Brennpunkt eines Passageinstruments nicht verbrennen. Das ist aber ganz natürlich. In der Tat: Ist $m$ die Vergrößerung eines Fernrohrs, ist die Brennweite $k$-mal so groß wie der Durchmesser des Objektivs und setzt man den Sinus des $\odot$-Durchmessers $=\frac1{110}$, so beträgt, abgesehen vom Lichtverlust beim Durchgang durch die Gläser, die Intensität des Sonnenlichts auf einem Flächenelement:
\begin{center}
\begin{tabular}{@{}l@{\;}l@{\quad}p{.76\linewidth}@{}}
1)&$=mm$&vor dem Okular oder an der Stelle des Sonnenfilterglases,\\[4pt]
2)&$=\left(\dfrac{110}{k}\right)^2$&im Brennpunkt oder an der Stelle der Fäden,
\end{tabular}
\end{center}
\noindent (wobei die Intensität bei einfacher Beleuchtung durch die $\odot$ gleich 1 gesetzt ist).

Bei Ihrem Fernrohr beträgt die Brennweite 720 Linien, die volle Öffnung ist $=43$ Linien, also $k=16\frac34$ und $\frac{110}{k}=6{,}6$. Verwenden Sie also eine 180-fache Vergrößerung, so ist die erste Intensität etwa 740-mal so groß wie die zweite; bei einem gewöhnlichen Brennglas ist etwa $k=3$, und auch dann ist die Intensität 1) fast 25-mal so hoch. Wenn Sie kein Sonnenfilterglas vorschrauben und stattdessen ein Stück Zunder davorhalten, werden Sie sehen, wie es gleich in Brand gerät.

Übrigens gibt es gar kein Mittel, diese Intensität zu verändern, wenn man die Vergrößerung beibehält. Wenn Sie aber eine Blendenkappe vorn aufstecken, wird der Lichtzylinder vor dem Okular entsprechend enger, sodass auf dem Sonnenfilterglas nur \textls[120]{eine sehr kleine Stelle getroffen} wird, an der aber die Intensität des Lichts noch genauso groß ist wie vorher. . . . . .
\clearpage\endgroup

\clearpage\begingroup
\GaussNewcommand{\DioptrikCurrencyTwelve}{%
\GaussFigure{g-028}{
}}

\SourceLeaf{158}\HistoricalHead{153}{R}{GAUSS AN ENCKE.}
\begin{center}
[12.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 2. Januar 1840.}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Ebenso wäre ich Ihnen verbunden, wenn Sie mir etwas ausführlichere Auskunft über \textsc{Plössls} Arbeiten geben könnten, insbesondere über sogen[annte] dialytische F[ern-]Rohre. Wenn ich mich nicht irre, habe ich vor einigen Jahren irgendwo im Zusammenhang mit einer Prüfung dieser Fernrohre einen Verweis auf Sie gelesen. Ich würde mich also über Auskunft freuen (besonders wenn es um \textls[120]{größere} Fernrohre geht, als in seinem Preiskatalog aufgeführt sind), und zwar über die wichtigsten Punkte, die jemand kennen müsste, der etwas Ähnliches anschaffen möchte: 1) Leistung, etwa anhand einiger Einzelheiten erläutert, 2) Abmessungen, 3) Zubehör (Stativ, eventuell Mikrometer, Teilkreise), 4) Preis, 5) Zeit: Wie lange muss man warten? Wenn Sie mir solche Auskünfte geben können, sei es über \textsc{Plössl} oder auch über \textsc{März}, bin ich Ihnen dankbar; andernfalls betrachten Sie die Frage als gar nicht gestellt. Ich möchte gern ein ordentliches optisches Instrument anschaffen; bei den dürftigen oder ganz fehlenden Mitteln für die hiesige Sternwarte notfalls aus eigener Tasche. Natürlich kommt ein so großes Fernrohr wie Ihres gar nicht infrage. Auch eine parallaktische Aufstellung hat hier ohne einen Neubau keinen Wert, aber einen Azimutkreis und einen Höhenkreis würde ich mir dabei wünschen (eine sichere und bequeme Ablesung auf die Bogenminute genau genügt übrigens), da man dann (mithilfe einer von mir berechneten Hilfstafel)\ \textls[120]{fast ebenso schnell und bequem} wie mit einer parallaktischen Aufstellung jeden Gegenstand finden kann. Können Sie mich also dabei beraten, wenn als Richtwert gelten soll, dass die Kosten höchstens 1000\,\DioptrikCurrencyTwelve\ oder wenigstens nicht viel mehr betragen? Ich bin gegenüber öffentlichen Anpreisungen etwas misstrauisch geworden; \textsc{Sartorius} hat ein Fernrohr von \textsc{Plössl}
\par\HistoricalFoot{XI1.}{20}
\clearpage\SourceLeaf{159}\HistoricalHead{154}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\noindent erhalten, über das er nicht viel Lobendes sagen möchte; die näheren Umstände kenne ich aber nicht. Ebenso hatte \textsc{Meyerstein} ein Objektiv von \textsc{März} erhalten, das ich gern als Ablesefernrohr am Magnetometer verwendet hätte, da es größere Öffnungen und stärkere Vergrößerungen hat als die von mir derzeit verwendeten (die Vergrößerung war 60fach, an die übrigen Abmessungen erinnere ich mich nicht mehr genau). Mit der Leistung dieses Objektivs war ich jedoch überhaupt nicht zufrieden. Dagegen habe ich kürzlich einige (allerdings nur kleinere terrestrische Auszieh-)Fernrohre von einem gewissen \textsc{Vogtländer} in Wien in der Hand gehabt, die ich in ihrer Art ausgezeichnet und ganz entschieden besser fand als gleich große Fernrohre von \textsc{Frauenhofer}, die ich selbst besitze. . . . . . .
\bigskip\begin{center}
[13.]\par\medskip
\textbf{\textsc{Encke} an \textsc{Gauss}.\quad Berlin, 12. Januar 1840.}
\end{center}
\noindent\{. . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Von \textsc{Plössls} Arbeiten kenne ich nur ein kleines Fernrohr von zwei Fuß, das zu den ersten dialytischen gehört, die er angefertigt hat, und das er den Naturforschern in Wien als eines der besseren präsentierte. Es ist nämlich eines der vier, die mit einem Sternchen gekennzeichnet sind. Herr v. \textsc{Buch} kaufte es damals für 140 fl. und übergab es der hiesigen Sternwarte. Dieses Fernrohr ist in der Tat vorzüglich. Seine Vergrößerung reicht bis zum 80-Fachen und begeisterte auch \textsc{Hansen}, als er hier war, so sehr, dass er sofort beschloss, sich ebenfalls eines kommen zu lassen. Mit Fernrohren von \textsc{Frauenhofer} habe ich es nicht vergleichen können, aber bei gleicher Vergrößerung ziehe ich es den hiesigen guten englischen Fernrohren von drei Fuß bei weitem vor. --- Größere Fernrohre von \textsc{Plössl} habe ich nicht gesehen. Mehrere wurden für die Navigationsschulen angeschafft, aber direkt dorthin geschickt. . . . . . .\}
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{154}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\begin{center}
[14.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 17. September 1840.}\par\medskip
Hochgeschätzter Freund!
\end{center}
\noindent\hspace*{\parindent}Mein heutiges Schreiben bezieht sich zunächst noch einmal auf die sogenannten dialytischen Fernrohre von \textsc{Plssöl}. Ich würde mich scheuen,
\par\clearpage\SourceLeaf{160}\HistoricalHead{155}{R}{GAUSS AN ENCKE.}
\noindent Sie deshalb noch einmal zu behelligen, wenn mich nicht zum einen Ihre oft erprobte unermüdliche Hilfsbereitschaft und zum anderen der Umstand beruhigten, dass sich meine nachträglichen Fragen auf ganz \textls[120]{bestimmte Punkte} beziehen.

Der Hauptgrund, weshalb ich zuverlässige Auskünfte über diese Fernrohre haben wollte, ist, dass ich mit dem Gedanken spiele, ein bewegliches Fernrohr mit etwas größeren Abmessungen anzuschaffen, notfalls auf meine eigenen Kosten, und unsicher bin, ob ich ein herkömmliches Münchner oder ein dialytisches Fernrohr vorziehen soll, da die dialytischen so sehr gelobt werden. Leider haben meine Bemühungen, über diese etwas Zuverlässiges zu erfahren, noch zu keinem konkreten Ergebnis geführt. \textls[120]{Alles}, was ich darüber weiß, beruht auf vier Quellen:

1) Ihre freundliche Mitteilung über ein kleines dialytisches Fernrohr, über das Sie jedoch nichts \textls[120]{Näheres} berichten, sondern nur \textls[120]{im Allgemeinen} angeben, dass es ganz ausgezeichnet sei und \textsc{Hansen} davon so begeistert gewesen sei, dass er beschlossen habe, sich ein ähnliches anzuschaffen.

2) Eine ähnliche private Mitteilung von \textsc{Schumacher}, die insofern etwas konkreter ist, als er angibt, dass er sonst schwer zu erkennende Doppelsterne sehr deutlich als solche gesehen habe.

3) Ein Aufsatz von \textsc{Jaquin} in \textsc{Baumgartners} Zeitschrift, Bd. 3, S. 57,\ der im Grunde sehr oberflächlich ist und sich, was die Wirkungen betrifft, nur auf Ihr Zeugnis und das \textsc{Hansens} und \textsc{Schumachers} bezieht, insbesondere auf die \textls[120]{Wirkung bei Doppelsternen}. Das Einzige, was ich daraus erfahren habe, ist, dass \textsc{Plössl} nicht zwei, sondern \textls[120]{drei} Linsen zu verwenden scheint: eine große Kronglaslinse, eine halb so breite aus Flintglas und noch eine, wie es scheint, ebenso große Kronglaslinse. Vermutlich stehen die beiden letzten \textls[120]{dicht} beieinander, etwa in der Mitte des Fernrohrs; ich habe es aber bedauert, dass klare Angaben dazu in diesem Aufsatz fehlen.

4) Eine briefliche Mitteilung von \textsc{Sartorius}, der sich ein dialytisches Fernrohr für 340 Gulden (20 fl.-Fuß) aus Wien nach Sicilien hat kommen lassen, mit dem er sehr wenig zufrieden ist. Er sagt, dass es, wenn nicht schlechter, so doch gewiss nicht besser sei als ein Münchner Fernrohr zum selben Preis, und
\par\HistoricalFoot{}{20\textsuperscript{*}}
\clearpage\SourceLeaf{161}\HistoricalHead{156}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\noindent klagt insbesondere über das außerordentlich kleine Gesichtsfeld und darüber, dass z. B. die Planeten nicht farbfehlerfrei abgebildet würden.

Nun interessiert mich der Gegenstand in einer anderen, rein theoretischen Hinsicht noch mehr als in der oben genannten; ich arbeite nämlich an einer dioptrischen Untersuchung, die ich demnächst drucken lassen möchte\ und die mich zu dem Schluss geführt hat, dass die ganze Bauart der dialytischen Fernrohre wohl zu verwerfen ist. Ich selbst betrachte diesen Schluss mit einigem Misstrauen, zum einen, weil ich nie ein solches Fernrohr gesehen habe und sich meine Rechnungen nur auf unsichere hypothetische Voraussetzungen stützen können, zum anderen, weil Sie und \textsc{Schumacher} so lobend über Ihre Instrumente urteilen.

Das schließt jedoch die Möglichkeit noch nicht ganz aus, dass Sie das Instrument in \textls[120]{einer} Hinsicht so hervorragend fanden, hervorragender als jedes andere von ähnlicher Größe, dass Sie das vielleicht davon abgehalten hat, die Prüfung auf \textls[120]{andere} Anforderungen auszudehnen. Es wäre denkbar, dass es in dieser einen Hinsicht vielleicht nur zufällig, d. h. nicht \textls[120]{als} dialytisches Fernrohr, Ungewöhnliches leistet und doch gerade \textls[120]{als} dialytisches Fernrohr andere Mängel aufweisen müsste.

Ich glaube, ich kann Ihnen am klarsten folgendermaßen erklären, was ich meine.

Für einen vollkommenen \textls[120]{Achromatismus} müssen zwei Bedingungen erfüllt sein.

1) Das rote und das blaue Bild (so will ich es der Kürze halber ausdrücken) müssen in ein und dieselbe Ebene fallen, die senkrecht zur Fernrohrachse steht.

2) \textls[120]{Sie müssen gleich groß sein.}

\begingroup\raggedright
Ist die erste Bedingung \textls[120]{allein} erfüllt, können Doppelsterne in der Mitte des Gesichtsfelds äußerst scharf erscheinen, auch wenn die zweite Bedingung erheblich verfehlt wird, z. B. wenn die Größen des roten und des blauen Bildes im Verhältnis $\frac{51}{50}$ oder in einem ähnlichen Verhältnis stehen; in diesem Fall werden die Doppelsterne aber nicht mehr ganz sauber abgebildet, wenn man sie in beträchtlichem Abstand vom Zentrum des Gesichtsfelds betrachtet. Die Abbildung größerer Objekte wird nicht \textls[120]{vollauf} zufriedenstellend sein; das Gesichtsfeld wird stark eingeengt werden müssen, um diesen gravierenden Fehler zu kaschieren.\par\endgroup

\clearpage\SourceLeaf{162}\HistoricalHead{157}{R}{GAUSS AN ENCKE.}
\noindent\hspace*{\parindent}Das alles scheint bei \textsc{Sartorius}’ Fernrohr der Fall zu sein.

In keinem Buch über Optik finde ich die zweite Bedingung auch nur einmal erwähnt. Der Grund könnte sein, dass sie bei der herkömmlichen Bauart der achromatischen Objektive zusammen mit der ersten von selbst, wenn nicht genau, so doch in sehr guter Näherung erfüllt wird, sodass man die Abweichung nicht bemerkt. Meine theoretische Untersuchung ergibt aber, dass es bei großem Abstand zwischen der Kronglas- und der Flintglaslinse \textls[120]{unmöglich} wird, die zweite Bedingung zu erfüllen. Nur wenn man \textls[120]{drei} Linsen verwendet und auch die dritte wieder in einem geeigneten, beträchtlichen Abstand von der zweiten anordnet, ließe sich die Bedingung erfüllen; ich bezweifle aber, dass man bei den dialytischen Fernrohren in diesem Punkt nach festen Grundsätzen vorgegangen ist.

Meine Bitte ist also folgende:

1) Teilen Sie mir mit, ob Ihr Fernrohr ein angemessen großes Gesichtsfeld hat, wie es Münchner Fernrohre bei ähnlicher Vergrößerung bieten.

2) Werden Doppelsterne, deren beide Komponenten hell sind, also z. B. Castor, in beträchtlichem Abstand vom Zentrum noch ganz sauber abgebildet, und erscheinen auch Planeten \textls[120]{abseits des Zentrums} farbfehlerfrei?

Sollten Sie mir außer den erwähnten noch andere Literaturquellen zu den dialytischen Fernrohren nennen können, wäre ich Ihnen dafür sehr dankbar.

Ich kann in meinen theoretischen Schlüssen keinen Fehler finden; ich räume aber ein, dass man im Voraus, zumal wenn überhaupt keine numerischen Daten vorliegen, kaum beurteilen kann, in welchem Maß sich theoretische indizierte Fehler in der Praxis bemerkbar machen. Im Übrigen bitte ich Sie, das, was ich über diese theoretischen Untersuchungen angemerkt habe, vorerst nur als \textls[120]{vertrauliche} Mitteilung zu betrachten. Eine baldige Antwort, sofern Ihnen das Wetter eine Prüfung erlaubt, wäre mir sehr willkommen. . . .
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{163}\HistoricalHead{158}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\GaussNewcommand{\DioptrikLetterFifteenDiagram}{%
\GaussFigure{g-029}{\begin{tikzpicture}[x=.005in,y=-.005in,line width=.55pt,line cap=round,line join=round]
\draw (42,71) .. controls (315,53) and (620,47) .. (870,33);
\draw (37,178) .. controls (315,179) and (620,188) .. (870,193);
\draw (870,33) .. controls (903,85) and (906,146) .. (870,193)
  .. controls (833,146) and (835,85) .. (870,33);
\draw (565,67) .. controls (578,100) and (581,143) .. (565,174)
  .. controls (549,145) and (548,100) .. (565,67);
\draw (671,66) -- (714,67) .. controls (705,97) and (705,139) .. (715,171)
  -- (670,170) .. controls (680,139) and (680,97) .. (671,66);
\draw (73,122) circle[radius=17];
\draw (132,122) circle[radius=17];
\node[anchor=west,font=\footnotesize\bfseries] at (88,244) {Objektivlinsen};
\node[anchor=west,font=\footnotesize\bfseries] at (784,244) {Okular.};
\end{tikzpicture}}%
}

\begin{center}
[15.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 9. October 1840.}\par\medskip
\rule{.84\linewidth}{.4pt}\par\smallskip
{\footnotesize [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 406, 407.]}\par\smallskip
\rule{.84\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Ich habe Gelegenheit, ein dialytisches Fernrohr zu erwerben, weil der Besteller es jetzt nicht braucht, müsste es aber übernehmen, ohne es vorher gesehen zu haben (es ist noch in Wien); daher wäre es mir angenehm, wenn Sie mir vorher noch Näheres über Ihr Fernrohr mitteilen würden. Ich hatte bisher geglaubt, dass es nur zwei (voneinander getrennte Linsen) habe, und theoretische Überlegungen ergeben, dass dann das ganze Prinzip, nichts taugen würde, das heißt, dass dann gar kein reiner Achromatismus möglich ist. Doch nach Durchsicht eines übrigens höchst oberflächlichen Aufsatzes von \textsc{Jaquier} in \textsc{Baumgartners} Zeitschrift\ scheint es, dass immer 3 Objektivlinsen vorhanden sind. Dann ist allerdings Achromatismus möglich, wenn sie \textls[120]{alle drei} getrennt sind.
\begin{center}\DioptrikLetterFifteenDiagram\end{center}
\noindent\hspace*{\parindent}Nach der Beschreibung scheint es aber, dass die zweite und die dritte Linse nahe beieinanderstehen, und dann muss ich den vollkommenen Achromatismus wiederum bezweifeln. Ein fundiertes Urteil allein auf theoretischer Grundlage kann ich mir freilich ohne genaue quantitative Daten über die drei Brennweiten der drei Linsen und die beiden Abstände nicht bilden, und so erlaube ich mir kein Urteil darüber, inwiefern die Unvollkommenheit, auf die die Theorie hindeutet, in der Praxis noch spürbar ist. Trotz dieser Unvollkommenheit könnte ein solches Fernrohr Doppelsterne im \textls[120]{Zentrum des Gesichtsfeldes} ganz hervorragend zeigen und doch den \textls[120]{anderen} Anforderungen, die man an ein Fernrohr stellt, nicht genügen. Betrachten Sie also doch bitte einmal z. B. Castor \textls[120]{weit vom Zentrum} des Gesichtsfeldes und prüfen Sie, ob der Zwischenraum noch ganz rein erscheint?, oder ob ein Planet \textls[120]{weit vom Zentrum} ganz
\par\clearpage\SourceLeaf{164}\HistoricalHead{159}{R}{GAUSS, SCHUMACHER.}
\noindent farbenfrei erscheint. \textsc{Sartorius} hat ein dialytisches Fernrohr von \textsc{Plössl} erhalten, ich glaube für 570 Gulden, und ist damit \textls[120]{gar nicht zufrieden}. Die Venus zeigte kräftige Farben, und das Gesichtsfeld sei im Verhältnis zu den vorhandenen Vergrößerungen viel zu klein. Beides würde mit den Mängeln übereinstimmen, auf die die Theorie hindeutet (soweit das, wie gesagt, ohne genaue quantitative Daten möglich ist). . . . . . . .
\begin{center}
[16.]\par\medskip
\textbf{\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 12. October 1840.}\par\medskip
\rule{.80\linewidth}{.4pt}\par\smallskip
{\footnotesize \{Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 409.]}\par\smallskip
\rule{.80\linewidth}{.4pt}
\end{center}
\noindent \{. . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Mit den dialytischen Fernrohren ist es mir so gegangen. Ein kleines mit einer Öffnung von etwa 57 Millimetern, das ich von \textsc{Plössl} erhielt, ist hervorragend und leistet vielleicht etwas mehr als die von \textsc{Fraunhofer} mit $2\frac{1}{2}$ Fuß Brennweite\textsuperscript{*)}.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) Es zeigt $\varepsilon$ Bootis scharf getrennt.}\endgroup\ Danach bestellte ich mir ein größeres mit einer Öffnung von 34 oder 37 Linien (dem Preis nach wohl dasselbe, das \textsc{Sartorius} hat), das gar nicht gut ausfiel. 3 oder 4 kleinere, die ich für Freunde bestellte, waren sehr mittelmäßig, ebenso ein paar von derselben Größe (57 Millimeter), die ich in Petersburg gesehen habe. Jetzt habe ich wieder eines derselben Art bekommen, das seit ein paar Jahren bestellt ist (ich weiß aber nicht mehr, für wen) und das in optischer Hinsicht \textls[120]{besser} ist als mein Fernrohr, obwohl die Metallarbeit daran schlechter ist. Ich habe \textsc{Plössl} gleich gefragt, für wen es sei, da ich die Bestellung in der langen Zeit vergessen habe. Seit 4 oder 5 Monaten warte ich vergeblich auf eine Antwort und glaube daher, es an jeden abgeben zu können, der es haben möchte. Wenn Sie unbedingt ein dialytisches Fernrohr möchten, würde ich Ihnen sehr zu \textls[120]{diesem} raten. Der Preis beträgt 140 Gulden in Konventionsmünze (20-Gulden-Fuß) zuzüglich etwa 7 Mark für den Transport. Die beiden mittleren Linsen sind in allen Fernrohren von \textsc{Plössl} fest verbunden und sogar mit einer mastixähnlichen Substanz miteinander verkittet\textsuperscript{**)}.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{**) Nach \textsc{Jacquins} mündlicher Äußerung.}\endgroup\ \textsc{Steinheil}
\par\clearpage\SourceLeaf{165}\HistoricalHead{160}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\noindent hatte hier ein Fernrohr, bei dem sich sowohl der Abstand der mittleren Linsen voneinander als auch ihr Abstand von der Objektivlinse verändern ließen, und meinte, wenn ich mich richtig erinnere, durch Verschieben der einen mittleren Linse die sphärische Aberration und durch Verschieben der anderen mittleren Linse den Achromatismus korrigieren zu können. Die von Ihnen vorgeschlagene Prüfung habe ich wegen des ungünstigen Wetters noch nicht vornehmen können, werde aber sofort darüber berichten, wenn ich sie vorgenommen habe.

Ein sehr kleines Gesichtsfeld haben alle dialytischen Fernrohre, die ich gesehen habe, wahrscheinlich, damit die.\ Verzerrung des Bildes an den Rändern nicht so auffällt. Alle haben \textls[120]{eine} einfache Objektivlinse und in der Mitte \textls[120]{zwei} fest verbundene Linsen, deren Lage zueinander sich in keinem Fall verändern lässt. Bei einem einzigen Fernrohr ließ sich ihre Lage zur Objektivlinse mit 3 Schrauben verändern, natürlich nur in engen Grenzen. . . . . . . .\}
\begin{center}
[17.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 24. October 1840.}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Theoretische Untersuchungen zu den dialytischen Fernrohren scheinen mir zu ergeben, dass diese ganze Konstruktion nicht viel taugt. Es ist unmöglich, vollkommenen Achromatismus damit zu erreichen. \textls[120]{Nur im Zentrum des Gesichtsfeldes} können die Bilder farbenfrei sein, nicht aber in beträchtlicher Entfernung vom Zentrum. Daher scheint auch die Klage, dass diese Fernrohre ein viel zu kleines Gesichtsfeld haben, begründet zu sein. In der Tat würde dieser nach der Theorie unvermeidliche Fehler bei großen Gesichtsfeldern allzu deutlich hervortreten. Ich selbst habe noch nie eines gesehen; vielleicht erhalte ich aber bald ein solches. . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{160}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\GaussNewcommand{\DioptrikCurrencyTwentyOne}{%
\GaussFigure{g-030}{
}}

\begin{center}
[18.]\par\medskip
\textbf{\textsc{Encke} an \textsc{Gauss}.\quad Berlin, 30. October 1840.}
\end{center}
\noindent \{. . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Zum dialytischen Prinzip kenne ich nur eine Abhandlung von \textsc{Rogers} in den Memoirs der Astronomical Society of London, Vol. III, pag. 229: \textit{On}
\par\clearpage\SourceLeaf{166}\HistoricalHead{161}{R}{GAUSS AN ENCKE.}
\noindent\textit{the construction of large achromatic telescopes}, von \textsc{Alexander Rogers}; vorgetragen am Apr. 11. 1828. --- Diese Abhandlung hat eine Prioritätsfrage zwischen \textsc{Rogers} und \textsc{Plössl} aufgeworfen, die meines Erachtens zugunsten des Ersteren entschieden werden muss. Früher hatte ich versucht, mich ein wenig mit der Theorie vertraut zu machen, und finde beim Vorschlag von \textsc{Rogers} die beigefügte Notiz, dass entweder die Winkel, unter denen die verschiedenfarbigen Strahlen zusammentreffen, oder die Punkte, an denen sie die Achse schneiden, zu stark voneinander abweichen, als dass man ein gutes Ergebnis erwarten könnte. \textsc{Plössl} scheint mir diese Nachteile in der Praxis so weit wie möglich ausgeglichen zu haben, indem er mechanisch nachgeholfen und ausprobiert hat, in welchem Abstand von der zusammengesetzten Linse jedes Okular am besten angebracht werden sollte. Es hat mich ungemein gefreut, dass Ihre Untersuchung ebenfalls Nachteile der Konstruktion nachgewiesen hat. . . . . . . .\}
\begin{center}
[19.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 23. Dezember 1840.}
\end{center}
\noindent\hspace*{\parindent}Ich schicke Ihnen, hochgeschätzter Freund, anbei das dialytische Fernrohr mit meinem aufrichtigsten Dank zurück und muss Sie zugleich um Verzeihung bitten, dass ich es so lange behalten habe. Der Grund dafür ist, dass ich fast gleichzeitig mit dem Eintreffen Ihres Fernrohrs die Nachricht von \textsc{Schumacher} erhielt, er habe ein ganz ähnliches (ein neues, das schon vor 4 Jahren bestellt worden war, aber nun verfügbar geworden ist) an mich abgeschickt. Da sich dadurch die erfreuliche Gelegenheit bot, zwei Instrumente nebeneinander zu vergleichen, und ich täglich mit dem Eintreffen des Instruments rechnen konnte, verging ein Tag nach dem anderen in vergeblichem Warten. Im Nachhinein hat sich nun herausgestellt, dass es zunächst lange beim Spediteur in Hamburg liegen geblieben ist und dann als Fracht fast 3 Wochen unterwegs war; erst vor 8 Tagen ist es angekommen, und anfangs war es wegen mehrerer Mängel in der mechanischen Ausführung überhaupt nicht zu gebrauchen. Diese Mängel sind nun behoben, und so habe ich einige Vergleiche angestellt, allerdings nur an irdischen Objekten. Die Wirkung der terrestrischen Okulare ist bei beiden Instrumenten so ähnlich, dass ich keinen Unterschied angeben kann. Die
\par\HistoricalFoot{XI\textsubscript{1}.}{21}
\clearpage\SourceLeaf{167}\HistoricalHead{162}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\noindent stärksten astronomischen Okulare hingegen zeigen einen Unterschied zugunsten Ihres Instruments, wenn auch keinen großen. Allerdings sind die stärksten Vergrößerungen bei den beiden Instrumenten nicht gleich; an Ihrem hatte ich die stärkste früher mit $=99$ gemessen (die schwächere mit 62); am anderen habe ich die stärkste noch nicht bestimmt, doch ist sie offensichtlich geringer; vielleicht beträgt sie, wie in \textsc{Plössls} Katalog angegeben, 85. Da die Gewinde der Okulareinsätze bei beiden Instrumenten beinahe gleich sind, ließ sich das Okular Ihres Instruments bequem in das andere Instrument einschrauben, und dann war die Wirkung nach meiner Einschätzung genau dieselbe wie an Ihrem. Ich habe vor, das andere Instrument zu behalten, und denke daran, später noch ein neues Okular dafür anfertigen zu lassen, da, soweit ich das bisher anhand der Theorie beurteilen kann, die Okulare von \textsc{Plössl} nicht dementsprechend zusammengesetzt sind. Ich meine, dass sich wenigstens für die schwächere Vergrößerung durch eine andere Okularanordnung \textls[120]{ohne sonstigen Nachteil} ein größeres Gesichtsfeld erzielen lassen wird.

Was ich Ihnen früher geschrieben habe, nämlich dass das [durch] dialytisch angeordnete Objektivlinsen erzeugte Bild farbenrein \textls[120]{nicht sein kann}, bleibt unumstößlich wahr; doch eine tiefer gehende Theorie hat mich davon überzeugt, dass dies durch die Okularlinsen wieder ausgeglichen werden [kann] und dass, worauf es doch letztlich allein ankommt, \textls[120]{im Auge} ein vollkommen farbenreines Bild möglich ist, während dies bei einem Objektiv herkömmlicher Bauart theoretisch unmöglich ist; jedenfalls ist es für mehr als einen Okulareinsatz nicht möglich. Ich habe einige Bemerkungen darüber einer Abhandlung beigefügt, die der Sozietät vorgelegt wurde und jetzt bereits im Druck ist;\ schon 2 Bogen [sind] gedruckt. Der Inhalt dieser Abhandlung bezieht sich auf eine mir seit 40---45 Jahren eigene Art, die Grundlagen der Dioptrik zu behandeln; ich hatte bisher nur deshalb davon abgesehen, etwas darüber zu veröffentlichen, weil mir der Gegenstand allzu elementar schien. Allerdings dürfte sie wohl nicht überflüssig sein, denn der üblichen Art, dioptrische Berechnungen durchzuführen, haftet eine Ungenauigkeit, ich möchte sagen, eine Rohheit an, die das mathematische Empfinden sehr verletzt. \textsc{Bessel} ist, so scheint mir, der Erste, der sich bei dioptrischen Versuchen
\par\clearpage\SourceLeaf{168}\HistoricalHead{163}{R}{GAUSS, ENCKE, GERLING.}
\noindent an bereits fertigen Linsen um eine anständige Präzision bemüht hat;\ man muss sich allerdings wundern, wie er zu der irrigen Annahme gekommen ist, die Erscheinungen bei einem Objektiv von endlicher Dicke seien genau dieselben wie bei einer Linse von unendlich kleiner Dicke und derselben Brennweite, die im optischen Mittelpunkt des Objektivs läge. Infolge dieses Irrtums hat er eine ganz falsche Brennweite errechnet, und ich würde mich nicht wundern, wenn der Fehler statt (nach seiner Schätzung) $\frac{1}{75000}$ tatsächlich $\frac{1}{1500}$ betrüge. Ich muss Sie übrigens bitten, dies nur als eine Mitteilung zu betrachten, die ich \textls[120]{allein Ihnen vertraulich} gemacht habe.
\par\noindent . . . . . . . . . . . . . . . . . . . . .
\begin{center}
[20.]\par\medskip
\textbf{\textsc{Encke} an \textsc{Gauss}.\quad Berlin, 31. Dezember 1840.}
\end{center}
\noindent \{. . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Ihrer neuen Abhandlung über das dialytische Fernrohr sehe ich mit umso größerer Spannung entgegen, als Sie mir gegenüber schon 1812 Ihre Unzufriedenheit mit der Behandlung solcher Aufgaben geäußert haben und ich deshalb hoffen darf, dass auch auf diesem Gebiet, wie auf jedem, das Sie betreten, der neue und richtige Weg gezeigt werden wird. . . . . . . .\}
\begin{center}
[21.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 12. Mai 1841.}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Ich habe im vergangenen Winter ein kleines dialytisches Fernrohr angeschafft (Kosten ca. 100\,\DioptrikCurrencyTwentyOne), dessen leichte Handhabung und dessen für ein Fernrohr dieser Art bereits reines Bild mir bei \DioptrikMoonTwentyOne\ Beobachtungen viel Freude bereiten. . . . . . . .
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{169}\HistoricalHead{164}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\GaussNewcommand{\DioptrikLetterTwentyTwoDiagram}{%
\GaussFigure{g-032}{\begin{tikzpicture}[x=.0058in,y=-.0058in,line width=.55pt,line cap=round,line join=round]
\draw (39,63) .. controls (20,91) and (22,130) .. (42,155)
 .. controls (61,130) and (59,94) .. (39,63);
\draw (39,63) -- (636,118) -- (770,130) -- (870,51);
\draw (42,155) -- (636,118) -- (759,110);
\draw (779,106) -- (869,34);
\draw (765,38) .. controls (749,60) and (748,105) .. (770,130)
 .. controls (786,104) and (782,65) .. (765,38);
\draw (632,62) -- (636,118);
\draw (615,74) -- (650,72);
\node[anchor=south,font=\small] at (39,62) {$C$};
\node[anchor=north,font=\small] at (42,156) {$D$};
\node[anchor=south,font=\small] at (631,61) {$A$};
\node[anchor=north,font=\small] at (638,120) {$B$};
\node[anchor=south,font=\small] at (765,37) {$E$};
\node[font=\small] at (113,106) {$2$};
\node[font=\small] at (705,90) {$1$};
\node[font=\small] at (820,87) {$3$};
\end{tikzpicture}}%
}

\begin{center}
[22.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 27. Junius 1846.}\par\medskip
\rule{.82\linewidth}{.4pt}\par\smallskip
{\footnotesize [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} V, Altona 1863, S. 170.]}\par\smallskip
\rule{.82\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Ich will jedoch eine Bemerkung mitteilen, die mir bei meinem diesmaligen Vortrag in den Sinn gekommen ist; ich hatte zwar jetzt keine Zeit, im \textsc{Piper}’schen Manuskript\ die betreffende Stelle nachzuschlagen, erinnere mich aber, dass Sie in einem früheren Brief erwähnt haben, der Gegenstand komme im Manuskript vor.

Es geht um den Satz, dass der Kurzsichtige beim Gebrauch eines Fernrohrs gegenüber dem Weitsichtigen im Vorteil sei, weil sich für ihn eine stärkere Vergrößerung ergebe. Sie haben ganz richtig bemerkt, dass die \textsc{Galilei}’schen Fernrohre auszunehmen seien, weil bei ihnen das Gegenteil gelte; diese Fernrohre hatte ich auch von vornherein ganz aus meinem Vortrag ausgeschlossen. Aber die genauere Prüfung, die ich diesmal vorgenommen habe, zeigt, dass dieser Satz auch bei astronomischen Fernrohren nicht richtig ist oder, wenn Ihnen das lieber ist, dass er nur unter bestimmten Bedingungen richtig ist. Die Sache ist wirklich etwas tückisch, und deshalb interessiert es Sie vielleicht, wenn ich ein wenig darauf eingehe. Es ist ganz richtig, dass der Kurzsichtige beim Betrachten eines \textls[120]{Objekts} durch eine Lupe gegenüber dem Weitsichtigen im Vorteil ist, weil er mit der Lupe näher herankommen kann und sich dadurch eine stärkere Vergrößerung verschafft. Beim astronomischen Fernrohr ist das Okularglas eine Lupe, durch die man das vom Objektiv erzeugte Bild betrachtet, und der Kurzsichtige bringt die Lupe bekanntermaßen näher an das Objekt (dieses Bild) heran. Scheint es daher nicht so, als sei meine frühere Behauptung uneingeschränkt richtig?

Sie ist es dennoch nicht.
\begin{center}\DioptrikLetterTwentyTwoDiagram\end{center}
\noindent\hspace*{\parindent}Es sei $CD$ das Objektiv, $AB$ das Bild eines Gegenstands, $E$ das Okular.
\par\clearpage\SourceLeaf{170}\HistoricalHead{165}{R}{GAUSS AN SCHUMACHER UND OLBERS.}
\noindent Ich sage nun: Es ist nicht einerlei, ob $AB$ ein wirkliches Objekt ist oder ein durch $CD$ erzeugtes Bild. Im ersten Fall sendet jeder Punkt von $AB$ z. B. \textls[120]{in alle} Richtungen Strahlen aus, im zweiten \textls[120]{nur innerhalb} des kegelförmigen Raums 1, der denselben Öffnungswinkel hat wie der kegelförmige Raum $BCD=2$. Diese Strahlen füllen nach dem Durchgang durch $E$ einen begrenzten Raum 3 aus: zylindrisch für weitsichtige Augen, konisch (gegebenenfalls von einer Spitze ausgehend, die für mich z. B. 5 Zoll entfernt ist) [für kurzsichtige]. Dort, wo die Achse dieses Zylinders oder Kegels die Achse des Fernrohrs trifft, soll das Auge stehen, um alle Strahlen am besten aufzufangen. Man nennt das den Augenpunkt. Dieser Augenpunkt liegt nun (wie eine genauere Untersuchung zeigt) bei der Einstellung für ein kurzsichtiges Auge ein klein wenig weiter vom Okular entfernt als bei der für ein weitsichtiges. Dadurch wird der geringere Abstand des Okulars zu dem vom Objekt erzeugten Bild, den der Kurzsichtige wählt, \textls[120]{mehr} als ausgeglichen, sodass der Kurzsichtige, falls er sein Auge wirklich genau an den für sein Auge maßgeblichen Punkt bringt, tatsächlich eine~.etwas schwächere Vergrößerung hat als der Weitsichtige. . . . . . . .
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{165}{R}{GAUSS AN SCHUMACHER UND OLBERS.}
\begin{center}
[23.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 25. Januar 1832.}\par\medskip
\rule{.78\linewidth}{.4pt}\par\smallskip
{\footnotesize [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, 1900, S. 581.]}\par\smallskip
\rule{.78\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Sie haben vielleicht vor einiger Zeit in den G. G. A.\ gesehen, dass der Preis für verbesserte Photometer nicht zuerkannt werden konnte, obwohl zwei Abhandlungen eingegangen waren. Die zweite, deren Verfasser sich übrigens mit nahezu völliger Sicherheit erraten ließ, enthält manches Eigentümliche, darunter auch einen Vorschlag, der auf einer an sich sehr einfallsreichen Idee beruht, die ich aber bei näherer Prüfung nicht für stichhaltig befunden habe. Übrigens kann ich nicht leugnen, dass es mir so scheint, als könnten alle Methoden, die darauf beruhen, dass man das Licht so lange abschwächt, bis es für ein bestimmtes Auge nicht mehr sichtbar ist, nur sehr grobe Ergebnisse liefern; jedenfalls sollte
\par\clearpage\SourceLeaf{171}\HistoricalHead{166}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\noindent man zunächst prüfen, wie gut die Ergebnisse dieser Methoden untereinander übereinstimmen, und zwar nicht anhand von 3 oder 6 Messungen, sondern anhand einiger Hundert. Ich neige zu der Annahme, dass sich immer dann, wenn das schwächste noch sichtbare Licht als Einheit dienen soll, Unsicherheiten von 30 oder mehr Prozent nicht vermeiden lassen.

Ich habe mir eine Methode ausgedacht, die sich auf ein anderes Prinzip stützt, bei dem nämlich das Auge nur über die Gleichheit oder Ungleichheit zweier Gegenstände zu urteilen hat, die es immer nebeneinander im Gesichtsfeld des Fernrohrs sieht, und habe meinem Freund \textsc{Gerling} die Hauptideen mitgeteilt. Ich hoffe, er wird sein großes praktisches Talent nutzen, um diese Idee umzusetzen. Übrigens wissen Sie, dass die Aufgabe (auf meine Veranlassung hin) noch einmal gestellt worden ist. . . . . . . . . . . . . . . . . . . . .

Ich komme noch einmal auf die Photometrie zurück. Ich vermute, dass sich das Urteil über die Helligkeit (gleich? oder ungleich?) mit ziemlich großer Genauigkeit fällen lassen wird, zumindest mit größerer als bei irgendeinem anderen Verfahren, sofern die Gegenstände nicht sehr unterschiedlich gefärbt sind. Im entgegengesetzten Fall, z. B. wenn Rot mit Grün verglichen werden soll, gilt das freilich nicht. Ich habe jedoch eigentlich keinen recht klaren Begriff davon, \textls[120]{was} gleiche Helligkeit hier eigentlich bedeuten soll. Bei gleichen Farben sieht man das unmittelbar; aber unterschiedliche Farben lassen sich als Empfindungen im Grunde kaum daraufhin vergleichen, ob sie gleich hell sind. Letztlich bleibt da wohl gar nichts anderes übrig, als einen roten Stern und einen grünen Stern als gleich hell anzusehen, wenn bei demselben Bruchteil die Wahrnehmungsschwelle erreicht ist. Etwas Ähnliches gilt dann für die spezifische Helligkeit unterschiedlich gefärbter Flächen, wobei das Prinzip auch schon von \textsc{Newton} angewendet wurde. Bei der astronomischen Anwendung dürfte das allerdings nicht \textls[120]{so sehr viel} ausmachen, da doch Sterne mit stark abweichender Färbung nur vergleichsweise seltene Ausnahmen sind. Aber darin mag wohl viel Subjektives liegen. Vielleicht könnte es Augen geben, wenn auch keine menschlichen, für die das violette Licht (nach jenem Begriff) viel heller wäre als das gelbe. Doch verzeihen Sie, lieber \textsc{Olbers}, meine unreifen Zweifel, da Sie sich selbst mit diesen Themen viel eingehender beschäftigt\,\raisebox{.15ex}{.}\ haben als ich. . . . . . . .
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{172}\HistoricalHead{167}{R}{GAUSS AN OLBERS.}
\begin{center}
[24.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 18. Februar 1832.}\par\medskip
\rule{.78\linewidth}{.4pt}\par\smallskip
{\footnotesize [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, 1900, S. 584.]}\par\smallskip
\rule{.78\linewidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Vielleicht ist es für Sie eine kleine Zerstreuung, wenn ich Ihnen meine Grundidee für ein Photometer so mitteile, wie ich sie \textsc{Gerling} beschrieben habe. Stellen Sie sich einen Spiegelsextanten mit folgender Änderung vor: Der kleine Spiegel ist gar nicht beschichtet, sondern reflektiert nur an seinen Glasflächen; beide Spiegel sind aber \textls[120]{reichlich} so groß wie das Objektiv des Fernrohrs, und der große ist auch so breit, wie es in den Grenzfällen des Winkelabstands zwischen zwei zu vergleichenden Sternen nötig ist, damit \textls[120]{jeder} Punkt des Objektivs Licht erhält. Man stellt den Sextanten so ein, als wollte man diesen Abstand messen, sodass beide Bilder nahe beieinander erscheinen. Die ursprünglichen Lichtintensitäten der Sterne $A,B$ seien $a$ und $b$, die Lichtintensitäten der Bilder $\alpha a,\,\beta b$, wobei $\alpha$ und $\beta$ von der Öffnung des Objektivs und der unvollständigen Lichtdurchlässigkeit der Gläser abhängen, $\beta$ außerdem noch vom Winkelabstand der Sterne. Hinter dem kleinen Spiegel ist aber noch eine Vorrichtung angebracht, mit der man das direkt gesehene Licht auf einen beliebigen Bruchteil $=\mu$ reduzieren kann, indem man das Licht statt durch das ganze Objektiv nur durch einen Sektor $=\mu\times360^{0}$ hindurchlässt. Dieses $\mu$ bestimmt man so, dass beide Bilder gleich hell erscheinen; also gilt
\[
\mu\alpha a=\beta b.
\]
\noindent Jetzt macht man einen zweiten Versuch, indem man den Sextanten umkehrt und somit den zuvor direkt gesehenen Stern reflektiert sieht. Bei diesem zweiten Versuch trete $\mu'$ an die Stelle von $\mu$. Also gilt
\[
\mu'\alpha b=\beta a.
\]
\noindent Galt ursprünglich $a=b$, so erhält man zwangsläufig $\mu'=\mu$, und umgekehrt; sind aber $a,b$ ungleich, so gilt
\[
a:b=\beta:\mu\alpha=\mu'\alpha:\beta=\sqrt{\mu'}:\sqrt{\mu}.
\]
\noindent Zugleich wird stets $\mu\mu'=\frac{\beta\beta}{\alpha\alpha}$ eine nur vom Winkelabstand abhängige
\par\clearpage\SourceLeaf{173}\HistoricalHead{168}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\noindent Größe sein, für die man anhand vieler Versuche das Gesetz ermitteln kann; sobald es gefunden ist, werden auch einseitige Messungen ein Ergebnis liefern. Dies ist die eigentliche mathematische Grundidee; es versteht sich, dass hier an die Stelle eines großen Sextanten mit kleinem Fernrohr ein großes Fernrohr mit kleinem Sextanten (nur um die Sterne bequem gleichzeitig ins Gesichtsfeld bringen zu können) treten muss. . . . . . . . . . . . .
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{168}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\begin{center}
\textbf{Anhang zu [23.].}\par\medskip
\textbf{\textls[80]{[Preisaufgabe der Königlichen Gesellschaft der Wissenschaften.]}}\par\medskip
\rule{.76\linewidth}{.4pt}\par\smallskip
{\footnotesize Göttingische Gelehrte Anzeigen 1831, 196. Stück, S. 1947---1949.}\par\smallskip
\rule{.76\linewidth}{.4pt}
\end{center}
\noindent\hspace*{\parindent}Für November dieses Jahres [1831] hatte die \textls[120]{mathematische} Klasse den Hauptpreis für die Beantwortung der Aufgabe ausgesetzt:
\par\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}In der praktischen Astronomie fehlt es noch immer an einem Mittel zur sicheren Bestimmung der Lichtstärke der Himmelskörper, und die früher zu diesem Zweck vorgeschlagenen Vorrichtungen haben sich in der Anwendung als wenig brauchbar erwiesen.

Da es jedoch von vielfältigem und großem Nutzen wäre, die verschiedenen Helligkeitsstufen des Sternenlichts und die darin auftretenden Veränderungen sicher und leicht beurteilen zu können,
\par\begingroup\leftskip=\parindent\parindent=0pt
\noindent wünscht die Königliche Sozietät, neue, durch vollständige Beschreibungen erläuterte Vorschläge für solche auf photometrischen Grundsätzen beruhenden Vorrichtungen zu erhalten, mit denen die verschiedenen Helligkeitsgrade der Fixsterne sicher, einheitlich und leicht beurteilt und festgestellt werden können und deren Leistungsfähigkeit sich anhand einer ausführlichen Darlegung der Ergebnisse erkennen und beurteilen lässt, die bei ihrer Anwendung auf Sterne der verschiedensten Größenklassen erzielt wurden.\par\endgroup
\noindent Daraufhin waren zwei Wettbewerbsbeiträge mit den Mottos\par
\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{\quad}l@{}}
Nr. 1.&Irren ist menschlich;\\
Nr. 2.&Durch Mühsal zu den Sternen
\end{tabular}\par
\noindent als Kennzeichen eingegangen.
\clearpage\SourceLeaf{174}\HistoricalHead{169}{R}{PREISAUFGABE ÜBER PHOTOMETER.}
\noindent\hspace*{\parindent}Der Verfasser der ersten Abhandlung legt zuerst das Prinzip dar, nach dem allein, seiner Meinung zufolge, dass Verhältnis der Lichtstärke der Himmelskörper bestimmt werden könne, gibt dann eine ausführliche, durch Abbildungen erläuterte Beschreibung einer Vorrichtung, mit der sich dieses Verhältnis feststellen lassen soll, und zählt zuletzt die vielfältigen wichtigen Vorteile auf, die Astronomie und Physik von einer sicheren und wichtigen Photometrie zu erwarten haben. --- Die vorgeschlagene Vorrichtung stimmt in allen wesentlichen Punkten mit dem schon seit vielen Jahren bekannten \textsc{Köhler}'schen Photometer überein, dessen unmittelbare Anwendung für nicht sehr brauchbar befunden wurde, und unterscheidet sich von ihm nur durch einen aufwendigeren Mechanismus. Ob der Verfasser aber eine solche Vorrichtung tatsächlich gebaut und ihre Leistungsfähigkeit bei den verschiedenen Helligkeitsstufen der Sterne untersucht hat, geht aus der Abhandlung nicht hervor, da darin überhaupt keine Erfahrungen und Beobachtungen angeführt worden sind, aus denen sich diese Leistungsfähigkeit erkennen ließe. Da diese Abhandlung also die beiden Hauptbedingungen der Aufgabe unberücksichtigt gelassen hat, konnte ihr der Preis nicht zuerkannt werden.

Der Verfasser des zweiten Wettbewerbsbeitrags war dagegen bestrebt, beide Anforderungen zu erfüllen, indem er nicht nur vorschlägt, das Helligkeitsverhältnis auf eine neue, noch nicht erprobte, einfallsreiche Weise mithilfe einer ganz einfachen, als Modell beigefügten Vorrichtung zu bestimmen, sondern auch ihre Anwendbarkeit auf Sterne sehr unterschiedlicher Größenklassen anhand des Ergebnisses darzulegen sucht, das aus einer Reihe tatsächlich durchgeführter Beobachtungen gewonnen wurde. Da diese Versuche aber zum einen nicht zahlreich und vielfältig genug sind, um bereits Gewähr für die Richtigkeit der Ergebnisse zu bieten, und zum anderen eine eigentliche Theorie dieses Apparats, die hier wesentlich und notwendig ist, ganz fehlt, konnte die Königliche Sozietät dieser Abhandlung in ihrer gegenwärtigen Form den Preis nicht zuerkennen. In der Überzeugung jedoch, dass der Verfasser dieser Abhandlung, der Originalität, praktischen Sinn und großes mechanisches Geschick zeigt, seine Ideen weiter ausgearbeitet und die Anwendbarkeit des einfallsreich gewählten Apparats durch zahlreichere Versuche besser belegt hätte, wenn die von ihm genannten Hindernisse die ihm für diese Untersuchungen verfügbare Zeit weniger eingeschränkt hätten, sieht die Königliche Sozietät
\par\HistoricalFoot{XI\textsubscript{1}.}{22}
\clearpage\SourceLeaf{175}\HistoricalHead{170}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\noindent sich umso mehr veranlasst, die Gelegenheit zu deren weiterer Ausarbeitung durch eine erneute Ausschreibung dieser Preisfrage zu bieten, da sie hoffen darf, dass dadurch noch weitere Bewerber dazu bewegt werden könnten, ihre Untersuchungen dieser Aufgabe zu widmen, die der Wissenschaft so vielfältigen Nutzen verspricht. Sie schreibt daher diese Preisfrage »Über die Bestimmung der Lichtstärke der Himmelskörper« noch einmal für November 1834 aus.\ . . . . . . . .
\par\vspace{2\baselineskip}\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\pdfbookmark[0]{VERMISCHTES ZUR PHYSIK.}{de-div-176-0}\hypertarget{de-div-176-0}{}\zlabel{de-div-176-0}\SourceLeaf{176}\NoSourceHead
\begin{center}
\textbf{\Large VERMISCHTES ZUR PHYSIK.}\par\bigskip
\textbf{\large [ZUR AKUSTIK.]}\par\bigskip
\textbf{\large\textls[120]{BRIEFWECHSEL.}}\par\bigskip
\textbf{\textsc{Gauss} an \textsc{W. Weber}.}
\end{center}
\noindent\hspace*{2\parindent}Sehr geehrter Herr,\par
\noindent\hspace*{2\parindent}hochverehrter Herr Professor,

Ihr freundliches Schreiben samt Ihren wertvollen Abhandlungen zur Akustik erhielt ich zu einer Zeit, in der mich die Fülle meiner Verpflichtungen dazu zwang, diese vorerst beiseitezulegen und mir ihre Lektüre für eine Zeit mit etwas mehr Muße aufzusparen. Inzwischen haben wenigstens die Ferien — oder, in meinem Fall genauer gesagt, hat die Zeit der Ferien — begonnen. Ich habe Ihre Aufsätze zur Hand genommen; doch so sehr mich die Originalität Ihrer Arbeiten auch interessiert hat, habe ich bald erkannt, dass sie für eine gründliche Beurteilung ihres reichhaltigen Inhalts unbedingt eine eingehendere Beschäftigung erfordern und verdienen, als ich ihnen zurzeit widmen kann. Ich darf es aber nicht länger aufschieben, Ihnen für die freundliche Zusendung meinen verbindlichsten Dank auszusprechen und zugleich meine Freude darüber auszudrücken, dass Sie sich diesen interessanten Untersuchungen mit ebenso viel Eifer wie Erfolg widmen.

Ich bin immer der Meinung gewesen, dass die Akustik zu denjenigen Teilen der mathematischen Physik gehört, in denen noch die allerglänzendsten
\par\HistoricalFoot{}{22\textsuperscript{*}}
\clearpage\SourceLeaf{177}\HistoricalHead{172}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\noindent Fortschritte zu machen sind. In der Tat handelt es sich dabei bloß um räumliche und zeitliche Beziehungen, und der Gegenstand sollte sich also ganz der Mathematik unterwerfen lassen; und doch, wie wenig, wie äußerst wenig wissen wir noch! Bei den anscheinend gewöhnlichsten Dingen wissen wir noch nicht einmal, wie wir sie überhaupt angehen sollen. Alle unsere bisherigen Untersuchungen beschränken sich 1) auf die Geschwindigkeit der Fortpflanzung und 2) auf die Dicke der Schallwellen; vom Verhältnis dieser beiden Größen hängt die Höhe der Töne ab. Aber das Unterscheidende, Charakteristische der Töne, das in einigen Fällen mit dem Wort Klangfarbe bezeichnet wird, sich aber am erstaunlichsten in den sogenannten artikulierten Tönen äußert, ist, soweit man mathematisch klare Einsicht verlangt, bisher ein völlig unbekanntes Gebiet. Es scheint, dass dies nur von der Form der Schallwellen abhängen kann. Welch ein unermessliches Feld liegt hier noch vor uns. Ich bin überzeugt, dass der menschliche Geist es eines Tages erschließen und hier dieselbe Klarheit schaffen wird, die in den optischen Wissenschaften herrscht. Man sollte sogar meinen, dass es für jemanden, der lebhaften Eifer, mathematisches Können, Geschick beim Experimentieren und genügend Muße vereint, gar nicht so schwer sein könnte, das erste Licht in diese Dunkelheit zu bringen. Es geht nur darum, zu zeigen, worin die spezifischen Unterschiede zwischen verschiedenen Tönen bestehen, und zwar nicht im schallerzeugenden Körper und nicht im Ohr, sondern im elastischen Medium zwischen beiden. Was den schallerzeugenden Körper betrifft, ist zu diesem Thema durch \textsc{von Kempelens} geniales Werk\ schon so außerordentlich viel Vorarbeit geleistet worden, dass man sich darüber wundern muss, dass wir seitdem (seit 40 Jahren) noch gar nicht weitergekommen sind. Ich wünsche von Herzen, dass es Ihnen vorbehalten sein möge, hier einen neuen Weg zu bahnen.

Ich versichere Ihnen meine aufrichtigste Hochachtung und bitte Sie, mich in freundschaftlicher Erinnerung zu behalten.
\par\medskip
\noindent\hspace*{\parindent}Göttingen, den 2. April 1830.\hfill\begin{tabular}[t]{@{}c@{}}Ganz ergeben\\C. F. \textsc{Gauss}.\end{tabular}\hspace*{\parindent}
\par\vspace{2\baselineskip}\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{178}\NoSourceHead
\begin{center}
\textbf{\Large [ELEKTRIZITÄT UND MAGNETISMUS.]}\par\bigskip
\textbf{\large\textls[120]{BRIEFWECHSEL.}}\par\bigskip
[1.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{W. Weber}.}
\end{center}
\noindent\hspace*{\parindent}Wollen Sie, lieber \textsc{Weber}, einmal versuchen, ob Sie eine telegrafische Testsendung lesen können, die ich 5 Minuten nach dem Zeitzeichen beginnen will? Hier ist der Schlüssel:
\[
\GaussNewcommand{\arraystretch}{1.2}\setlength{\arraycolsep}{12pt}
\begin{array}{c||c|c|c|c|c|c}
\hline\hline
{}&-3&-2&-1&+1&+2&+3\\
\hline\hline
-3&y&=&w&f&=&=\\
-2&-&h&a&s&b&-\\
-1&k&d&e&i&g&p\\
+1&v&o&n&r&l&q\\
+2&-&c&t&u&m&-\\
+3&-&-&x&z&-&-
\end{array}
\]
\noindent Die freien Stellen können für die Ziffern und gegebenenfalls für den Schlusspunkt reserviert bleiben. Es gilt also z. B. $x=+3-1$, d. h. drei positive und nach einer kurzen Pause von etwa 4 Sekunden ein negativer Impuls. Bei der Unterscheidung zwischen positiv und negativ richte ich mich nach dem Magnetometer der Sternwarte; ob Ihres damit übereinstimmt oder ob Sie sämtliche Vorzeichen umkehren müssen, erkennen Sie am heutigen Zeitzeichen, das in der Sprache der Sternwarte $+$ sein soll.
\par\medskip
\noindent\hspace*{\parindent}[Göttingen] 16. Jul. 1835.\hfill\begin{tabular}[t]{@{}l@{}}Von Herzen\\\hspace*{4em}Ihr G[\textsc{auss}.]\end{tabular}\hspace*{\parindent}
\clearpage\SourceLeaf{179}\HistoricalHead{174}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\noindent\hspace*{\parindent}Wenn Sie den Satz nicht bis zum Ende gut lesen können, wird das, glaube ich, nur an der kurzen Schwingungsdauer Ihrer Nadel liegen, die deshalb bald stark ins Schwingen geraten muss, auch wenn ich die Impulse so kurz halte, wie es die Einrichtung hier bisher überhaupt zulässt. Wenn man erst sehr schwere Nadeln verwendet, deren Schwingungsdauer etwa 1 Minute beträgt, wird diese Methode, hoffe ich, nichts zu wünschen übrig lassen, und [es werden] in einer Minute ohne Weiteres 4 Buchstaben übermittelt werden können.
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{174}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\GaussNewcommand{\EMThreeFigOne}{%
\begin{center}
\GaussFigure{g-033}{\begin{tikzpicture}[x=1cm,y=1cm,line width=.55pt]
\draw (0,0) circle (.48);\draw (-.48,0)--(.48,0);
\node at (0,.80){1};\node at (0,.23){$-$};\node at (0,-.23){$+$};
\draw (.56,.36) .. controls (.67,.18) and (.68,.02) .. (.65,-.11);
\draw (.60,.00)--(.65,-.11)--(.71,-.02);
\draw (2.6,0) circle (.48);\node at (2.6,.80){2};\node at (2.6,0){$+$};
\draw (5.2,0) circle (.48);\draw (4.72,0)--(5.68,0);
\node at (5.2,.80){3};\draw (5.2,.26) circle (.085);\node at (5.2,-.23){$+$};
\draw (4.66,.36) .. controls (4.54,.18) and (4.53,.02) .. (4.57,-.11);
\draw (4.51,-.02)--(4.57,-.11)--(4.62,.00);
\end{tikzpicture}}\par\smallskip\textbf{Abbildung 1.}
\end{center}}
\GaussNewcommand{\EMThreeFigTwo}{%
\begin{center}
\GaussFigure{g-034}{\begin{tikzpicture}[x=1cm,y=1cm,line width=.55pt]
\draw (0,0) circle (.35);\draw (-.35,0)--(.35,0);
\node at (0,.17){$-$};\node at (0,-.17){$+$};
\draw (2.6,0) circle (.7);\draw (2.6,-.7)--(2.6,.7);
\node at (2.25,0){$+$};\node at (2.95,0){$-$};
\end{tikzpicture}}\par\smallskip\textbf{Abbildung 2.}
\end{center}}
\GaussNewcommand{\EMThreeFigThree}{%
\begin{center}
\GaussFigure{g-035}{\begin{tikzpicture}[x=1cm,y=1cm,line width=.55pt]
\draw (-.08,.28)--(-.08,.82)
 .. controls (-.43,.88) and (-.57,1.27) .. (-.34,1.55)
 .. controls (-.16,1.79) and (.19,1.79) .. (.36,1.54)
 .. controls (.56,1.25) and (.41,.88) .. (.08,.82)
 --(.08,.28)
 .. controls (.43,.21) and (.57,-.15) .. (.34,-.42)
 .. controls (.15,-.66) and (-.18,-.66) .. (-.35,-.42)
 .. controls (-.55,-.13) and (-.42,.21) .. cycle;
\node at (0,1.25){$-$};\node at (0,-.16){$+$};
\node[below] at (0,-.64){\textbf{Aufriss.}};
\draw (2.47,1.68)--(2.73,1.68)--(2.73,.82)--(2.66,.82)--(2.66,.28)--(2.73,.28)--(2.73,-.57)--(2.47,-.57)--(2.47,.28)--(2.54,.28)--(2.54,.82)--(2.47,.82)--cycle;
\node at (2.6,1.25){$-$};\node at (2.6,-.16){$+$};
\node[below] at (2.6,-.64){\textbf{Grundriss.}};
\draw (5.2,.55) circle (.68);\node at (5.2,.55){$+$};
\end{tikzpicture}}\par\smallskip\textbf{Abbildung 3.}
\end{center}}

\begin{center}
[2.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{W. Weber}.}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Vor einigen Tagen habe ich noch einmal versucht, Kohle in den galvanischen Stromkreis einzubringen. Meine alten (20 Jahre alten) Kohlen leiten gar nicht, während frisch ausgeglühte Kohlen im Vergleich zur 13000 Fuß langen Drahtleitung (Multiplikator und Indikator $6000+7000$) nur einen \textls[120]{kleinen} Widerstand aufwiesen. Was ich aber besonders bemerkenswert fand, ist, dass \textls[120]{pulverisierte} Kohlen (frische) in einer breiten und dünnen Schicht zwischen zwei Metallplatten \textls[120]{gar nicht} leiten wollten. Ich weiß nicht, ob das auch schon von anderen bemerkt worden ist.

Erfreuen Sie mich, lieber \textsc{Weber}, bald mit einem Brief, am liebsten mit der Nachricht von Ihrer baldigen Rückkehr.
\par\medskip
\noindent\hspace*{\parindent}G[öttingen] den 10. Julius 1838.\hfill Ihr treuer C. F. G.\hspace*{\parindent}
\begin{center}
[3.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{W. Weber}.}
\end{center}
\noindent\hspace*{\parindent}Die beiden für das Leipziger magnetische Observatorium und für Sie, mein liebster Freund, bestimmten Exemplare der \textit{Observations etc.} hat mir \textsc{Sabine} zusammen mit vielen anderen zur Verteilung bestimmten Exemplaren schon vor mehreren Wochen auf dem nicht ganz direkten Weg über Hamburg—Berlin—Leipzig zugesandt: Ich hatte bisher immer auf eine Gelegenheit gehofft, sie nach Leipzig zu befördern, doch es hat sich keine ergeben.
\clearpage\SourceLeaf{180}\HistoricalHead{175}{R}{GAUSS AN W. WEBER.}
\noindent\hspace*{\parindent}Ihr Versuch, mit dem Sie den elektrischen Unterschied zwischen Zink und Kupfer direkt erkennbar und messbar machen, hat mich sehr interessiert, und ich neige zu der Annahme, dass er der Ausgangspunkt für höchst wichtige Fortschritte in dieser Lehre werden könnte. Ich spüre dabei aufs Neue äußerst schmerzlich, wie schön es gewesen wäre, wenn ich mit Ihnen auf diesem Gebiet hätte zusammenarbeiten können.

Rechnungen zur Verteilung der Elektrizität auf Ihrer Kugel aus zwei Metallen lassen sich noch gar nicht anstellen, da es noch am Wichtigsten fehlt, nämlich an dem \textls[120]{präzisen} physikalischen Prinzip, von dem die Rechnungen ausgehen müssen. Vor allem müsste man versuchen, diesem Prinzip auf die Spur zu kommen; ist es erst einmal gefunden und gesichert, so wird es in der Lehre mit einem Mal Tag werden, und neue Entdeckungen werden uns von selbst in den Schoß fallen wie scheffelweise Äpfel von einem schwer beladenen Obstbaum.

Für die Verteilung der Elektrizität auf einem leitenden (elektrisch homogenen) Körper hat \textsc{Poisson} bekanntlich vor 30 Jahren die Grundgleichungen angegeben,\ und daraus hat er die Folgerungen für mehrere interessante, wenn auch durchweg höchst einfache Fälle abgeleitet. Nach \textsc{Voltas} Auffassung, an die ich \textls[120]{vor Ihrem Versuch} nie so recht glauben konnte, verteilt sich die Elektrizität auf einem zusammengesetzten Körper anders als auf einem homogenen, und zwar so, dass z. B. Zink mehr positive Elektrizität enthält, wenn es mit Kupfer verbunden ist, als es enthalten würde, wenn es mit ebenso geformtem Zink verbunden wäre. Damit wissen wir aber kaum mehr als nichts, solange wir nicht klar überblicken können, wie groß dieses Mehr im Ganzen wie im Einzelnen ist, und dazu fehlt es zurzeit noch an allem. Doch Versuche werden uns schon auf die Spur bringen können, wenn sie in größter Vielfalt und mit größtmöglicher Präzision durchgeführt werden. Ich will hier zunächst nur ein paar unreife Gedanken festhalten:

1) Wenn Sie statt Ihrer Kugel aus Zink und Kupfer eine andere aus Metall, z. B. Zink, und Glas nehmen, würde sich, wie mir scheint, jedenfalls ein ähnliches Ergebnis einstellen, allerdings mit dem wesentlichen Unterschied, dass sich diese Kugel stets in dieselbe Richtung drehen würde, ganz gleich, ob Sie eine positiv oder eine
\clearpage\SourceLeaf{181}\HistoricalHead{176}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\noindent negativ elektrisierte Kugel annähern, während nach Ihrer Mitteilung (wobei mir gerade das als der wichtigste Punkt erschienen ist) die Drehungen bei Ihrer Kugel je nach Art der angenäherten Elektrizität entgegengesetzt sind.

Wenn diese Ansicht zutrifft, kann, wie mir scheint, eine solche Kugel dazu dienen, die Stärke der Elektrisierung der wirkenden Kugel zu messen. Diese Stärke der Elektrisierung wird wohl ziemlich schnell abnehmen, und jederzeit ein Maß dafür zu haben, würde also einem wichtigen Bedürfnis gerecht werden. Das Ganze sähe dann z. B. so aus:
\EMThreeFigOne
\noindent 1 die Zink-Kupfer-Kugel, 2 die elektrisierte Kugel, 3 die Zink-Glas-Kugel. 1 und 3 sind zweckmäßigerweise bifilar aufgehängt und tragen Spiegel. Die Ablenkung von 3 wird dem Quadrat der Elektrizitätsmenge von 2 proportional sein; wie wird sich aber die Ablenkung von 1 verhalten? Genau das sollen vielfältige Versuche zeigen.

2) Mit sehr empfindlichen Beobachtungsmitteln würde sich vielleicht schon eine Ablenkung zeigen, wenn man statt der elektrisierten 2 eine \textls[120]{nicht} elektrisierte Zink-Kupfer-Kugel verwendet, und zwar so:
\EMThreeFigTwo
\noindent\hspace*{\parindent}Denn wenn es stimmt, dass Zink bei Kontakt mit Kupfer diesem gegenüber stets einen Überschuss an positiver Elektrizität hat, müssten sich doch zwei solcher Kugeln gewissermaßen wie polarisierte Magnete verhalten.

3) Sollte [sich] nicht statt einer aus Zink und Kupfer zusammengesetzten Kugel auch einfach ein metallisch verbundenes Plattenpaar verwenden lassen? So aufgehängt:
\clearpage\SourceLeaf{182}\HistoricalHead{177}{R}{GAUSS AN W. WEBER.}
\EMThreeFigThree
\noindent\hspace*{\parindent}Mit Ihrer elektrisierten Kugel müssten Sie, denke ich, bei diesem bifilar aufgehängten Scheibenpaar ebenso gut eine Ablenkung hervorrufen können wie bei Ihrer aus zwei Halbkugeln bestehenden Kugel, vermutlich sogar eine stärkere, und solche Scheibenpaare lassen sich mit erheblich geringeren Kosten herstellen.

Ich habe oben \textsc{Poissons} Arbeit von 1814\ erwähnt. Die mathematische Kunst darin verdient alle Anerkennung, aber ich habe noch einige Zweifel, ob die physikalische Grundlage ganz richtig ist. Ich meine die Frage, ob diejenige Wirkung der Elektrizitätselemente aufeinander, die dem Quadrat umgekehrt proportional ist, hier \textls[120]{allein} im Spiel ist oder ob nicht zugleich eine Art Molekularwirkung in Betracht gezogen werden muss, die dabei einen viel größeren Einfluss hat, etwa so, wie bei tropfbaren Flüssigkeiten die gegenseitige Gravitation der Teile $\left(\mathrel{::}\frac{1}{dd}\right)$ neben Kräften, die nur bei unmessbar kleinen Abständen wirken, nur eine zweitrangige Rolle spielt. Das ist im Augenblick nur ein flüchtiger Gedanke, da mir die Aussagekraft der von \textsc{Poisson} angeführten \textls[120]{Versuche} gerade nicht hinreichend gegenwärtig ist. Wenn nur eine Wirkung $\mathrel{::}\frac{1}{dd}$ vorliegt, kann ich mir die Ursache des Fundamentalsatzes von \textsc{Volta} gar nicht vorstellen; wirken Molekularkräfte mit, ließe sich schon eher etwas denken, das dem Kalkül zugänglich ist.

Doch es ist an der Zeit, es bei diesen unreifen Gedanken — die nur durch weitere \textls[120]{Erfahrungen} zur Reife kommen (oder sich als haltlos erweisen) können — bewenden zu lassen.

Mit den herzlichsten Grüßen an Ihre Brüder sowie an Herrn Professor \textsc{Möbius}
\par\medskip
\noindent\hspace*{\parindent}Göttingen 27. Januar 1844.\hfill\begin{tabular}[t]{@{}c@{}}Ihnen stets ganz verbunden\\C. F. \textsc{Gauss}.\end{tabular}\hspace*{\parindent}
\par\medskip\noindent\hspace*{\parindent}. . . . . . . . . . .
\par\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\HistoricalFoot{XI\textsubscript{1}.}{23}
\clearpage\endgroup

\clearpage\begingroup
\NoSourceHead\SourceLeaf{183}
\begin{center}
{\Large\textls[150]{NACHLASS.}}\par\bigskip
ZURÜCKFÜHRUNG\par
DER WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN\par
UND MAGNETISMUS AUF ABSOLUTE MAẞE.\par\bigskip
\textbf{[Erster Abschnitt.]}\par\medskip
1.
\end{center}
\noindent\hspace*{\parindent}Alle rein magnetischen Phänomene lassen sich durch die Annahme zweier magnetischer Fluida erklären, die nach einfachen Gesetzen aufeinander wirken, die denen der allgemeinen Gravitation ähneln. Auch die Wechselwirkungen zwischen Magnetismus und Galvanismus zwingen uns nicht, von dieser Vorstellungsweise abzugehen. Wir müssen jedoch den zuvor bekannten Naturgesetzen, mit denen allein wir jene Phänomene noch nicht erklären können, andere hinzufügen, die man zumindest vorerst als neue physikalische Tatsachen betrachten muss, ohne die Hoffnung aufzugeben, dass es in Zukunft gelingen wird, sie auf noch einfachere Grundgesetze zurückzuführen.

\begin{center}2.\end{center}
\noindent\hspace*{\parindent}Wie es bei jeder schwierigen und komplexen Naturwirkung notwendig ist, mit den einfacheren Fällen zu beginnen, so werden wir uns in der gegenwärtigen Untersuchung auf die Betrachtung galvanischer Ströme in solchen Leitern beschränken, deren Querschnitte sehr klein sind, sodass wir diese Querschnitte als physikalische Punkte ansehen oder die Unterschiede in den Abständen der einzelnen Punkte eines Querschnitts von einem außerhalb liegenden Punkt, auf den der Strom wirkt, vernachlässigen dürfen. Der stromführende Leiter kann
\clearpage\SourceLeaf{184}\HistoricalHead{179}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}
\noindent daher als mathematische Linie betrachtet werden, deren Länge wir, gemessen von einem beliebig gewählten Anfangspunkt bis zu jedem beliebigen Punkt in Richtung des positiven Stroms, mit $s$ bezeichnen. Die positive Richtung ist bei hydrogalvanischer Stromerzeugung diejenige, die vom Zink durch das Wasser zum Kupfer führt.

\begin{center}3.\end{center}
\noindent\hspace*{\parindent}Das Mittel zur Messung der Stärke eines galvanischen Stroms finden wir in seiner Wirkung auf die magnetischen Fluida. Das Grundgesetz dafür, das bald nach \textsc{Oersteds} Entdeckung durch zahlreiche Versuche gefunden und bestätigt wurde, lautet wie folgt: Das Stromelement im Leiterabschnitt $AB=ds$ übt auf ein magnetisches Element $\mu$ im Punkt $C$ eine bewegende Kraft in einer Richtung aus, die nicht entlang der Geraden $AC$ verläuft, sondern senkrecht auf der durch $ABC$ bestimmten Ebene steht. Diese bewegende Kraft ist direkt proportional zum Produkt aus der Länge $ds$, der Stromstärke in $A$, die wir mit $g$ bezeichnen wollen, der Menge des freien magnetischen Fluidums in $\mu$ und dem Sinus des Winkels $BAC=u$. Sie ist außerdem umgekehrt proportional zum Quadrat des Abstands $AC=r$ und lässt sich daher durch die Formel
\[
\frac{\mu g\sin u\mathbin{.}ds}{rr}
\]
\noindent ausdrücken. Dabei ist Folgendes zu bemerken:

I. Läge $C$ auf der durch $AB$ verlaufenden Geraden selbst, so bliebe zwar die Ebene $ABC$ unbestimmt, aber in diesem Fall wirkt wegen $\sin u=0$ gar keine Kraft.

II. In allen übrigen Fällen gehen von $C$ \textls[120]{zwei} Normalen zur Ebene $ABC$ aus, $CD$ und $CD'$, von denen die eine der Richtung der Kraft entspricht, die das Stromelement auf ein Element des positiven magnetischen Fluidums ausübt, während auf ein negatives magnetisches Molekül eine Kraft in entgegengesetzter Richtung wirkt. Die Unterscheidung ist völlig eindeutig, ebenso wie die Unterscheidung nach der Reihenfolge von jeweils drei Geraden, die von einem Punkt ausgehen und nicht in derselben Ebene liegen. Diese Reihenfolge kann jedoch nicht durch Begriffe a priori, sondern nur durch den Hinweis auf eine in der wirklichen Welt bestehende Reihenfolge in der Anschauung gegeben werden. Der Erfahrung
\HistoricalFoot{}{23\textsuperscript{*}}
\clearpage\SourceLeaf{185}\HistoricalHead{180}{L}{PHYSIK.\quad NACHLASS.}
\noindent zufolge verhalten sich in dieser Hinsicht die drei Richtungen von $A$ nach $B$, von $A$ nach $C$ und von $C$ nach $D$ (oder, was dasselbe ist, von $A$ aus parallel zu $CD$) wie diejenigen, die wir mit den Bezeichnungen Richtung nach vorn, Richtung nach rechts und Richtung nach unten unterscheiden, wenn sich $D$ auf positiven Magnetismus bezieht, während in derselben Reihenfolge die Richtung nach oben der Kraft entspricht, die auf den negativen Magnetismus wirkt.

III. Da die Formel $\frac{\mu g\sin u\mathbin{.}ds}{rr}$ ebenso wie $\frac{\mu\mu}{rr}$ eine bewegende Kraft ausdrückt, wobei der zweite Ausdruck die bewegende Kraft angibt, die ein $\mu$ gleiches magnetisches Element auf $\mu$ ausübt, folgt daraus, dass $gds$ mit $\mu$ dimensionsgleich ist oder dass die Stromstärke $g$ dimensionsgleich mit dem Quotienten aus einer beliebigen Menge magnetischen Fluidums und einer Länge ist.

Genau genommen sind alle diese Größen Zahlen, die ihr Verhältnis zu beliebigen, als Einheiten gewählten Größen derselben Art ausdrücken. Als Einheit der Stromstärke $g$ dient dann die Stromstärke eines Stroms, der einen Kreis mit der Längeneinheit als Radius bildet und von dem ein Bogen von der Länge des Radius im Kreismittelpunkt auf magnetische Fluida ebenso stark wirkt, wie die als Einheit angenommene Menge des magnetischen Fluidums in demselben Abstand wirken würde. Es wird nicht überflüssig sein, hier die Formeln zusammenzustellen, die die Dimensionsgleichheit der verschiedenen bei diesen und ähnlichen Untersuchungen vorkommenden Größen darstellen. Es sei $R$ eine Längengröße, $t$ eine Zeitgröße, $p$ eine Masse, $\mu$ eine Menge magnetischen Fluidums und $T$ die Kraft des Erdmagnetismus oder eine damit dimensionsgleiche Kraft. Demnach ist dimensionsgleich
\[
\begin{aligned}
\mu&\text{ mit }\surd\frac{pR^3}{tt}\\[5pt]
T&\text{ mit }\surd\frac{p}{Rtt}\\[5pt]
g&\text{ mit }\frac{\mu}{R}\text{ oder mit }\surd\frac{pR}{tt}\text{ oder mit }RT.
\end{aligned}
\]
\noindent Dimensionsgleiche Größen werden immer durch Zahlen ausgedrückt, deren Verhältnis von der Wahl der Basiseinheiten für Raum, Zeit und Masse unabhängig ist.

IV. Nach aller Erfahrung ist die Stromstärke eines galvanischen Stroms
\clearpage\SourceLeaf{186}\HistoricalHead{181}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}
\noindent an allen Stellen dieselbe, sofern sich der Strom nicht aufteilt. Bei einer Aufteilung in zwei oder mehr Zweige ist die Summe der Stromstärken in den einzelnen Zweigen gleich der Stromstärke vor der Aufteilung. Ähnliches gilt bei der Vereinigung mehrerer Zweige zu einem einzigen Strom, dessen Stromstärke gleich der Summe der Stromstärken in den einzelnen vereinigten Zweigen ist.

V. Zwei Ströme gleicher Stromstärke, die ein und dieselbe Linie in entgegengesetzten Richtungen durchlaufen, erzeugen in jedem Punkt des Raums gleich große, aber entgegengesetzt gerichtete bewegende Kräfte, also gar keine, wenn man sich beide Ströme als gleichzeitig vorhanden vorstellt.

VI. Gegenseitigkeit oder Rückwirkung auf das Element des stromführenden Leiters.

\begin{center}4.\end{center}
\noindent\hspace*{\parindent}Nach dem im vorigen Artikel aufgestellten Grundgesetz ist es nun eine rein mathematische Aufgabe, die Kraft zu bestimmen, die ein Strom in jedem Punkt des Raums auf die magnetischen Fluida ausübt. Bevor wir jedoch dafür allgemeine Formeln entwickeln, wollen wir einige der einfachsten Fälle gesondert betrachten. Wir werden dabei den Faktor $g\mu$ weglassen oder die Wirkung des Stroms, dessen Stromstärke $=1$ ist, auf die in einem einzigen Punkt konzentriert gedachte Einheit des positiven magnetischen Fluidums zugrunde legen.

Wir betrachten zuerst einen geradlinigen Strom, der auf einen Punkt $P$ wirkt. Es sei $PA=a$ senkrecht zur Geraden und $x$ eine veränderliche Strecke auf dieser Geraden, von $A$ aus in Stromrichtung gemessen. Der Winkel, den jedes Stromelement $dx$ mit der von seinem Anfangspunkt zu $P$ gezogenen Geraden $r$ bildet, sei $u$; dann ist
\[
\frac{\sin u\mathbin{.}dx}{rr}
\]
\noindent die Wirkung des Stromelements $dx$ auf $P$. Sie steht dem Vorhergehenden zufolge senkrecht auf der Ebene durch $P$ und die Gerade und ist nach unten gerichtet, wenn man sich diese Ebene horizontal vorstellt und $P$ rechts von der Geraden liegt, wobei man die Stromrichtung auf dieser Geraden als Richtung nach vorn ansieht.

\clearpage\SourceLeaf{187}\HistoricalHead{182}{L}{PHYSIK.\quad NACHLASS.}
Da
\[
x=-a\operatorname{cotg}u,\quad r=+\frac{a}{\sin u},
\]
\noindent ergibt sich
\[
\int\frac{\sin u\,dx}{rr}=\int\frac{\sin u\,du}{a}=\text{Const.}-\frac{\cos u}{a}.
\]
\noindent Sind also die Werte von $x,u,r$ am Anfangs- und Endpunkt des Stroms jeweils\ $x^0,u^0,r^0;\ x',u',r'$, so beträgt die gesamte in $P$ wirkende Kraft
\[
=\frac{\cos u^0-\cos u'}{a}=\frac{x'}{ar'}-\frac{x^0}{ar^0}.
\]
\noindent Erstreckt sich die Gerade auf einer oder auf beiden Seiten ins Unendliche, so bleibt die Kraft trotzdem endlich; sie beträgt nämlich
\[
\begin{aligned}
&=\frac{1-\cos u'}{a}=\frac{r'+x'}{ar'}\text{, wenn der Strom keinen Anfang hat,}\\[5pt]
&=\frac{1+\cos u^0}{a}=\frac{r^0-x^0}{ar^0}\text{, wenn er kein Ende hat,}\\[5pt]
&=\frac{2}{a},\text{ wenn er weder Anfang noch Ende hat,}
\end{aligned}
\]
\noindent und daraus geht hervor, dass alle Teile eines Stroms in einem Leitungsdraht, die jenseits eines gewissen Abstands liegen, keine merkliche Wirkung mehr ausüben.
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{182}{L}{PHYSIK.\quad NACHLASS.}
\GaussNewcommand{\AbsoluteMaasseFigureFour}{%
\GaussFigure{g-036}{\begin{tikzpicture}[x=.0095cm,y=-.0095cm,line cap=round,line join=round,every node/.style={font=\small,inner sep=1pt}]
\coordinate (E) at (34,219);
\coordinate (F) at (391,51);
\coordinate (G) at (628,184);
\coordinate (H) at (271,349);
\coordinate (A) at (110,183);
\coordinate (B) at (567,150);
\coordinate (C) at (339,318);
\coordinate (D) at (213,317);
\coordinate (J) at (283,285);
\coordinate (P) at (283,182);
\draw[line width=.55pt] (E)--(F)--(G);
\draw[line width=.8pt] (G)--(H)--(E);
\draw[line width=.45pt,dash pattern=on 3pt off 3pt] (A)--(C);
\draw[line width=.55pt,dash pattern=on 3pt off 3pt] (D)--(B);
\draw[line width=.5pt] (J)--(P);
\node[left] at (E) {E};
\node[above] at (F) {F};
\node[right] at (G) {G};
\node[below] at (H) {H};
\node[above left] at (A) {A};
\node[above right] at (B) {B};
\node[below right] at (C) {C};
\node[below left] at (D) {D};
\node[below] at (J) {J};
\node[above] at (P) {P};
\end{tikzpicture}}}

\begin{center}5.\end{center}
\noindent\hspace*{\parindent}Wir wollen jetzt die Wirkung eines Stromes, der die vier Seiten eines Rechtecks $EFGH$ durchläuft, auf einen Punkt $P$ bestimmen. Es sei $PJ=k$ das Lot von $P$ auf die Ebene des Rechtecks, und $AC$ und $DB$ seien parallel zu den Seitenpaaren des Rechtecks. Wir bezeichnen $AP,BP,CP,DP$ mit $a,b,c,d$; $AJ,BJ,CJ,DJ$ mit $\alpha,\beta,\gamma,\delta$, die für den in der Abbildung gezeigten Fall als positiv betrachtet werden; schließlich $EP,FP,GP,HP$ mit $e,f,g,h$, sodass
\begin{center}\AbsoluteMaasseFigureFour\par\small Abbildung 4.\end{center}
\[
\begin{gathered}
aa=\alpha\alpha+kk,\quad bb=\beta\beta+kk,\quad cc=\gamma\gamma+kk,\quad dd=\delta\delta+kk,\\
ee=\alpha\alpha+\delta\delta+kk=aa+\delta\delta=dd+\alpha\alpha\text{ u. s. w.}
\end{gathered}
\]

\clearpage\SourceLeaf{188}\HistoricalHead{183}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}
Läge $J$ außerhalb des Rechtecks, so müsste man nur eine oder einige der Größen $\alpha,\beta,\gamma,\delta$ negativ ansetzen.

Dem vorigen Abschnitt zufolge ist die Wirkung von $EF$ auf $P$
\[
=\frac{\beta}{af}+\frac{\delta}{ae}.
\]
\noindent Die Richtung dieser Kraft ist senkrecht zu $AP$ und, wenn der Strom in Richtung $EFGH$ fließt und man sich das Rechteck horizontal vorstellt, nach unten gerichtet; die Kraft zerfällt in eine Komponente senkrecht zur Ebene des Rechtecks
\[
=\frac{\alpha\beta}{aaf}+\frac{\delta\alpha}{aae}
\]
\noindent und eine parallel zu $AC$
\[
=\frac{k\beta}{aaf}+\frac{k\delta}{aae}.
\]
\noindent Behandelt man die drei anderen Seiten ebenso, so findet man, dass die gesamte auf $P$ wirkende Kraft in die folgenden drei Komponenten zerfällt:

I. Senkrecht zur Ebene, nach unten gerichtet
\par\medskip\noindent
\begin{minipage}[c]{.57\linewidth}
\[
\begin{aligned}
&\frac{\delta\alpha}{dde}+\frac{\delta\alpha}{aae}\\[4pt]
&+\frac{\alpha\beta}{aaf}+\frac{\alpha\beta}{bbf}\\[4pt]
&+\frac{\beta\gamma}{bbg}+\frac{\beta\gamma}{ccg}\\[4pt]
&+\frac{\gamma\delta}{cch}+\frac{\gamma\delta}{ddh}
\end{aligned}
\]
\end{minipage}\hfill
\begin{minipage}[c]{.39\linewidth}
Man erkennt leicht, dass diese acht Teile die Wirkung der acht Teilstücke des Stroms $DE,\allowbreak EA,\allowbreak AF,\allowbreak FB,\allowbreak BG,\allowbreak GC,\allowbreak CH,\allowbreak HD$ ausdrücken.
\end{minipage}\par\medskip

II. Parallel zu $AC$
\[
\frac{k\beta}{aaf}+\frac{k\delta}{aae}-\frac{k\delta}{cch}-\frac{k\beta}{ccg}.
\]

III. Parallel zu $BD$
\[
\frac{k\alpha}{bbf}+\frac{k\gamma}{bbg}-\frac{k\gamma}{ddh}-\frac{k\alpha}{dde}.
\]
\noindent Die Formeln werden einfacher, wenn $J$ in der Mitte von $AC$ oder $BD$ liegt. Im ersten Fall gilt
\[
\begin{aligned}
a&=c,\quad e=h\\
\alpha&=\gamma,\quad f=g,
\end{aligned}
\]
\clearpage\SourceLeaf{189}\HistoricalHead{184}{L}{PHYSIK.\quad NACHLASS.}
\noindent Damit ist die Kraft I
\[
=2\left(\frac{\alpha\delta}{aae}+\frac{\alpha\delta}{dde}+\frac{\alpha\beta}{aaf}+\frac{\alpha\beta}{bbf}\right),
\]
\noindent die Kraft $\mathrm{II}=0$,\par\noindent die Kraft III
\[
=2\left(\frac{k\alpha}{bbf}-\frac{k\alpha}{dde}\right).
\]
\noindent Liegt $J$ in der Mitte des Rechtecks, sodass zugleich $\alpha=\gamma$, $\beta=\delta$ und folglich $a=c$, $b=d$, $e=f=g=h$ gelten, so ist die Kraft I
\[
=4\left(\frac{\alpha\beta}{aae}+\frac{\alpha\beta}{bbe}\right)
\]
\noindent und es sind sowohl die Kraft II als auch die Kraft $\mathrm{III}=0$.
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{184}{L}{PHYSIK.\quad NACHLASS.}
\begin{center}6.\end{center}
\noindent\hspace*{\parindent}Haben wir statt eines Rechtecks eine große Anzahl gleicher Vierecke, die in gleichen Abständen auf der Oberfläche eines rechtwinkligen Prismas liegen und alle von gleichen Strömen in derselben Richtung durchlaufen werden, so lässt sich die Summe aller Kräfte durch Integration hinreichend genau bestimmen. Für alle diese Rechtecke haben nämlich $\alpha,\beta,\gamma,\delta$ dieselben Werte, während $k$ verschiedene Werte annimmt, die eine arithmetische Folge bilden. Ist $n$ die Anzahl der Rechtecke und $\lambda$ der Abstand zweier aufeinanderfolgender Rechtecke, und sind die äußersten Werte von $k$ durch $k^0+\frac12\lambda$ und $k'-\frac12\lambda$ gegeben, sodass $k'=k^0+n\lambda$ gilt, so erhält man die Summe aller Werte jeder der drei Kräfte hinreichend genau, wenn man in ihrem Ausdruck $k$ als Variable betrachtet, den Ausdruck mit $dk$ multipliziert, von $k=k^0$ bis $k=k'$ integriert und das gefundene Integral durch $\lambda$ dividiert.

Betrachten wir dieses Integral zunächst für die beiden ersten Teile der ersten Kraft, $\frac{\alpha\delta}{aae}+\frac{\alpha\delta}{dde}$. Dafür ergibt sich
\[
=\int\frac{\alpha\delta}{\surd(\alpha\alpha+\delta\delta+kk)}\left(\frac{1}{\alpha\alpha+kk}+\frac{1}{\delta\delta+kk}\right)dk.
\]
\noindent Für dieses Integral ergibt sich, wenn man bei $k=0$ beginnt,
\[
\begin{aligned}
&=\operatorname{Arc\,sin}\frac{\delta k}{\surd(\alpha\alpha+\delta\delta)(\alpha\alpha+kk)}+\operatorname{Arc\,sin}\frac{\alpha k}{\surd(\alpha\alpha+\delta\delta)(\delta\delta+kk)}\\[5pt]
&=\operatorname{Arc\,tg}\frac{\delta k}{\alpha\surd(\alpha\alpha+\delta\delta+kk)}+\operatorname{Arc\,tg}\frac{\alpha k}{\delta\surd(\alpha\alpha+\delta\delta+kk)}
\end{aligned}
\]
\clearpage\SourceLeaf{190}\HistoricalHead{185}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}
\[
\begin{aligned}
&=\operatorname{Arc\,tg}\frac{k\surd(\alpha\alpha+\delta\delta+kk)}{\alpha\delta}\\[5pt]
&=\operatorname{Arc\,cos}\frac{\alpha\delta}{\surd(kk+\alpha\alpha)(kk+\delta\delta)}.
\end{aligned}
\]
\noindent Zwischen den Integrationsgrenzen ergibt sich also
\[
=\operatorname{Arc\,tg}\frac{k'\surd(\alpha\alpha+\delta\delta+k'k')}{\alpha\delta}-\operatorname{Arc\,tg}\frac{k^0\surd(\alpha\alpha+\delta\delta+k^0k^0)}{\alpha\delta}.
\]
\noindent Setzt man entsprechend $\alpha\alpha+\delta\delta+k^0k^0=e^0e^0$ usw., so ist die gesamte Kraft I
\[
\begin{aligned}
={}&\frac{1}{\lambda}\biggl\{\operatorname{Arc\,tg}\frac{k'e'}{\alpha\delta}+\operatorname{Arc\,tg}\frac{k'f'}{\alpha\beta}+\operatorname{Arc\,tg}\frac{k'g'}{\beta\gamma}+\operatorname{Arc\,tg}\frac{k'h'}{\gamma\delta}\\[5pt]
&\phantom{\frac{1}{\lambda}}-\operatorname{Arc\,tg}\frac{k^0e^0}{\alpha\delta}-\operatorname{Arc\,tg}\frac{k^0f^0}{\alpha\beta}-\operatorname{Arc\,tg}\frac{k^0g^0}{\beta\gamma}-\operatorname{Arc\,tg}\frac{k^0h^0}{\gamma\delta}\biggr\}.
\end{aligned}
\]
\noindent Ebenso ergibt sich aus einem Teil der Kraft II das Integral
\[
\int\frac{\delta k\mathbin{.}dk}{(\alpha\alpha+kk)\surd(\alpha\alpha+\delta\delta+kk)}=-\log\left(\frac{\delta+\surd(\alpha\alpha+\delta\delta+kk)}{\surd(\alpha\alpha+kk)}\right)+\text{Const.},
\]
\noindent also zwischen den Integrationsgrenzen
\[
\log\frac{\delta+\surd(\alpha\alpha+\delta\delta+k'k')}{\delta+\surd(\alpha\alpha+\delta\delta+k^0k^0)}\left[=\log\frac{\delta+e'}{\delta+e^0}\right].
\]
\noindent Die anderen drei Teile und die vier Teile von III ergeben ähnliche Ausdrücke. Folglich ist die gesamte Kraft II
\[
=\frac{1}{\lambda}\log\left\{\frac{\delta+e'}{\delta+e^0}\mathbin{.}\frac{\beta+f'}{\beta+f^0}\mathbin{.}\frac{\beta+g^0}{\beta+g'}\mathbin{.}\frac{\delta+h^0}{\delta+h'}\right\}.
\]
\noindent Und auf die gleiche Weise ergibt sich die gesamte Kraft III
\[
=\frac{1}{\lambda}\log\left\{\frac{\alpha+e^0}{\alpha+e'}\mathbin{.}\frac{\alpha+f'}{\alpha+f^0}\mathbin{.}\frac{\gamma+g'}{\gamma+g^0}\mathbin{.}\frac{\gamma+h^0}{\gamma+h'}\right\}.
\]
\noindent Es ist überflüssig zu erwähnen, dass in diesen Formeln natürliche Logarithmen verwendet werden und dass die Bögen in Teilen des Radius auszudrücken sind.
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{185}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}
\begin{center}7.\end{center}
\noindent\hspace*{\parindent}Dieselben Formeln sind auch dann noch hinreichend genau, wenn wir statt der getrennten Ströme in $n$ Rechtecken einen zusammenhängenden Strom annehmen, der sich gleichsam schraubenförmig so um das Prisma windet, dass die erste Windung zwischen dem ersten und zweiten
\HistoricalFoot{XI$_1$.}{24}
\clearpage\SourceLeaf{191}\HistoricalHead{186}{L}{PHYSIK.\quad NACHLASS.}
\noindent Rechteck, die zweite zwischen dem zweiten und dritten Rechteck liegt usw. Die Anzahl dieser Windungen beträgt nun $n-1$, und die Integration ist einfach zwischen den äußersten Werten von $k$ auszuführen, deren Differenz $\lambda(n-1)$ beträgt. Diese Berechnung mit größerer Genauigkeit auszuführen wäre ohne Nutzen, auch wenn die einzige zusätzliche Schwierigkeit darin bestünde, dass die Rechnung umfangreicher würde.

Auf diese Weise lässt sich also die Kraft berechnen, mit der ein galvanischer Strom, der einen Multiplikator durchläuft, in jedem Punkt des Raums auf das magnetische Fluidum wirkt. Wir wollen diese Berechnung an einigen Beispielen erläutern.
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{186}{L}{PHYSIK.\quad NACHLASS.}
\begin{center}8.\end{center}
\noindent\hspace*{\parindent}Der Multiplikator, der die große Nadel im magnetischen Observatorium umgibt, besteht aus zwei ganz gleichen Hälften. Jede Hälfte enthält 135 Windungen, die in drei durch Seidenband voneinander getrennten Schichten einen rechtwinkligen hölzernen Rahmen umgeben. Jede Schicht enthält daher 45 Windungen, die schraubenförmig zwischen zwei Grenzrechtecken verlaufen, die 67 Millimeter voneinander entfernt sind. Daher gilt $k'-k^0=67^{\mathrm{mm}}$ und $\lambda=1^{\mathrm{mm}}{,}4889$. Es genügt, die Rechnung für die mittlere Schicht durchzuführen, für die gilt: Die Länge des Rechtecks $=1341^{\mathrm{mm}}$, die Breite oder vielmehr die Höhe, da die Rechtecke vertikal stehen, $=206^{\mathrm{mm}}$. Die beiden Rahmen sind symmetrisch zum magnetischen Meridian angeordnet und stehen auf der Nordseite dicht beieinander, während sie auf der Südseite etwas voneinander abstehen, um die Spiegel am Südpol der Nadel frei zu lassen; jeder Rahmen bildet mit dem magnetischen Meridian einen Winkel von $2^0\,9'\,19''=\theta$. Die Länge der Nadel beträgt $1222^{\mathrm{mm}}{,}4$; der\ Mittelpunkt und die Achsen des östlichen und westlichen Rahmens treffen im Mittelpunkt der Nadel zusammen; der Abstand dieses Mittelpunkts vom nächstgelegenen Rechteck auf jeder Seite beträgt $32^{\mathrm{mm}}{,}5$.

Für diesen Mittelpunkt gilt daher in Bezug auf die mittlere Schicht jeder Multiplikatorhälfte in Millimetern
\[
\alpha=\gamma=670{,}5;\quad\beta=\delta=103;\quad k^0=32{,}5;\quad k'=99{,}5.
\]
\clearpage\SourceLeaf{192}\HistoricalHead{187}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}
\noindent Die gesamte Kraft senkrecht zum Multiplikator, das heißt zur Ebene der Grenzrechtecke, ist
\[
=\frac{4}{\lambda}\left(\operatorname{Arc\,tg}\frac{k'e'}{\alpha\beta}-\operatorname{Arc\,tg}\frac{k^0e^0}{\alpha\beta}\right),
\]
\noindent während die zu den Seiten der Rechtecke parallelen Kräfte verschwinden. Diese Formel ergibt $\frac{4}{\lambda}(44^0\,38'\,55''-17^0\,43'\,25'')$ oder für alle drei Schichten $\frac{12}{\lambda}(26^0\,55'\,30'')$ oder, wenn man den Bogen in Teilen des Radius ausdrückt und für $\lambda$ seinen Wert einsetzt, $3{,}8731$. Dieser Wert gilt für jede Multiplikatorhälfte; bei der einen Hälfte ist die Kraft jedoch zum Rahmen hin, bei der anderen von ihm weg gerichtet, und zwar weisen, wenn der positive Strom oben von Süden nach Norden durch den Multiplikatordraht fließt, beide Kraftrichtungen (in Bezug auf das positive magnetische Fluidum) von Ost nach West, bei der westlichen Hälfte aber mit einer Abweichung von $2^0\,9'\,19''=\theta$ nach Süden, bei der östlichen Hälfte mit einer ebenso großen Abweichung nach Norden (alles selbstverständlich in Bezug auf den \textls[120]{magnetischen} Meridian). Die gesamte Kraft ist daher rein nach Westen gerichtet, und ihr Wert, den man erhält, wenn man die obige Zahl mit $2\cos\theta$ multipliziert, ist $=7{,}5697$.

Für den Punkt auf der durch das Zentrum der Nadel verlaufenden magnetischen Achse, der am nördlichen Ende der Nadel liegt, haben wir
\[
\alpha=59{,}75;\quad\gamma=1281{,}25;\quad\beta=\delta=103;\quad k^0=9{,}5;\quad k'=76{,}5,
\]
\noindent und aus der Wirkung der mittleren Schicht jeder Multiplikatorhälfte ergeben sich zwei Kräfte, eine senkrecht zum Rahmen, die andere parallel zu dessen horizontalen Seiten. Die erste Kraft
\[
\begin{aligned}
&=\frac{2}{\lambda}\left(\operatorname{Arc\,tg}\frac{k'e'}{\alpha\beta}+\operatorname{Arc\,tg}\frac{k'g'}{\beta\gamma}-\operatorname{Arc\,tg}\frac{k^0e^0}{\alpha\beta}-\operatorname{Arc\,tg}\frac{k^0g^0}{\beta\gamma}\right)\\[5pt]
&=\frac{2}{\lambda}(60^0\,23'\,8''+36^0\,44'\,20''-10^0\,26'\,51''-5^0\,17'\,12'')=\frac{2}{\lambda}\mathbin{.}81^0\,23'\,25''.
\end{aligned}
\]
\noindent Für die Richtung dieser Kraft gilt dasselbe, was zuvor für den Mittelpunkt festgestellt wurde, sodass sich aus allen drei Schichten beider Multiplikatorhälften die rein nach Westen wirkende Kraft $=\frac{12\mathbin{.}81^0\,23'\,25''}{\lambda}\cos\theta$ ergibt, also, nachdem der Bogen in Teilen des Radius ausgedrückt worden ist, $=11{,}4408$. Die Größe der zweiten Kraft wird für die mittlere Schicht jeder Multiplikatorhälfte [durch]
\[
\frac{2}{\lambda}\log\frac{\beta+e'}{\beta+e^0}\mathbin{.}\frac{\beta+g^0}{\beta+g'}
\]
\HistoricalFoot{}{24\textsuperscript{*}}
\clearpage\SourceLeaf{193}\HistoricalHead{188}{L}{PHYSIK.\quad NACHLASS.}
\noindent ausgedrückt. Die obigen Zahlen ergeben die dekadischen Logarithmen von
\[
\begin{array}{lr}
\beta+e^0&2{,}34724\\
\beta+e'&2{,}38834\\
\beta+g^0&3{,}14252\\
\beta+g'&3{,}14322.
\end{array}
\]
\noindent Der Wert der Formel ist also $=\frac{2}{\lambda}\mathbin{.}0{,}04040\mathbin{.}2{,}3025$ oder für alle drei Schichten
\[
=\frac{6}{\lambda}\mathbin{.}0{,}04040\mathbin{.}2{,}3025=0{,}3748.
\]
\noindent Diese Kraft ist jedoch (bei der oben angenommenen Stromrichtung) für den westlichen Teil des Multiplikators von Nord nach Süd, für den östlichen von Süd nach Nord gerichtet, in beiden Fällen mit der Abweichung nach Westen $=\theta$. Man sieht daraus leicht, dass sich, wenn man jede dieser Kräfte in zwei Komponenten zerlegt, die eine parallel zum magnetischen Meridian, die andere senkrecht dazu, die jeweils ersten Komponenten aufheben, sodass die Gesamtwirkung rein nach Westen gerichtet ist; ihre Größe, die man erhält, wenn man den vorigen Wert mit $2\sin\theta$ multipliziert, ist $=0{,}0282$.

Die gesamte Wirkung des Multiplikators am nördlichsten Punkt der Mittellinie der Nadel besteht also in einer nach Westen gerichteten Kraft $=11{,}4690$.

Wir haben eine ähnliche Rechnung noch für 19 andere Punkte auf derselben Linie bis hin zum südlichen Endpunkt durchgeführt. Hier ist die Übersicht der Ergebnisse, wobei mit 0 der nördliche und mit 20 der südliche Endpunkt bezeichnet sind und die Zwischenpunkte jeweils $61^{\mathrm{mm}}{,}12$ voneinander entfernt liegen.
\begin{center}
\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{|r|r||r|r||r|r|}\hline
0 & 11,4690 & 7 & 8,0232 & 14 & 7,0562\\
1 & 9,9611 & 8 & 7,8652 & 15 & 6,9561\\
2 & 9,2551 & 9 & 7,7143 & 16 & 6,8793\\
3 & 8,8605 & 10 & 7,5695 & 17 & 6,8388\\
4 & 8,5906 & 11 & 7,4305 & 18 & 6,8507\\
5 & 8,3763 & 12 & 7,2974 & 19 & 6,8771\\
6 & 8,1917 & 13 & 7,1723 & 20 & 6,3527\\\hline
\end{tabular}
\end{center}
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{188}{L}{PHYSIK.\quad NACHLASS.}
\begin{center}9.\end{center}
\noindent\hspace*{\parindent}Die Rechnungen des vorhergehenden Artikels sind hauptsächlich nur als Beispiele zur Erläuterung der Methode zu betrachten. Sie zeigen, dass der
\clearpage\SourceLeaf{194}\HistoricalHead{189}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}
\noindent Multiplikator auf die einzelnen Punkte in seinem Inneren ziemlich unterschiedlich wirkt, und daraus geht hervor, dass eine genaue Berechnung der gesamten auf die Nadel wirkenden Kraft die Kenntnis der Verteilung des Magnetismus in der Nadel voraussetzen würde. Ist $dm$ ein Element dieses Magnetismus, $x$ sein Abstand von einer vertikalen Ebene, die durch den Aufhängungspunkt der Nadel verläuft und senkrecht zu ihrer magnetischen Achse steht (wobei wir die Nordseite als positiv betrachten); $v$ die Multiplikatorkraft an diesem Punkt in Richtung von Ost nach West senkrecht zum magnetischen Meridian, wie sie in den Beispielen des vorigen Art[ikels] berechnet wurde; $g$ die Stärke des galvanischen Stroms, der durch den Multiplikator fließt, so ist
\[
g\int vxdm
\]
\noindent das Drehmoment um eine durch den Aufhängungspunkt verlaufende vertikale Gerade. Wäre $v$ im gesamten Raum, den die Nadel einnimmt, konstant, so wäre dieses Integral $gv\int xdm$, wobei $\int xdm$ offenbar das magnetische Moment der Nadel ausdrückt, das wir mit $M$ bezeichnen wollen. Setzen wir die horizontale Komponente der erdmagnetischen Kraft $=T$, so ist die aus ihr und der elektromagnetischen Kraft des Stroms im Multiplikator zusammengesetzte Kraft $=\surd(TT+ggvv)$, und $\frac{gv}{T}$ ist der Tangens ihrer Neigung zum magnetischen Meridian. In dieser Richtung ist die Nadel im Gleichgewicht, sofern $v$ auch in dem Raum, den die Nadel in dieser Lage einnimmt, denselben Wert hat. Alle diese Voraussetzungen gelten mit hinreichender Genauigkeit, wenn sich in der Mitte des Multiplikators eine sehr kleine Nadel befindet. Das ist jedoch bei der Nadel, von der hier die Rede ist, nicht mehr der Fall. Setzt man für diese
\[
\frac{\int vxdm}{\int xdm}\quad\text{oder}\quad\frac{\int vxdm}{M}=v^0,
\]
\noindent so lässt sich $v^0$ als eine Art Mittelwert von $v$ auffassen, der von der Verteilung des Magnetismus in der Nadel abhängt und ohne vollständige Kenntnis dieser Verteilung nicht von vornherein berechnet werden kann. Weiter unten werden wir aber eine Methode entwickeln, mit der durch Kombination von Versuchen für unsere Nadel der Wert $=8{,}7196$ ermittelt wurde.

Das Drehmoment der Kraft des galvanischen Stroms für die Drehung der Nadel um die vertikale Aufhängungsachse, das, wenn sich die Nadel im
\clearpage\SourceLeaf{195}\HistoricalHead{190}{L}{PHYSIK.\quad NACHLASS.}
\noindent magnetischen Meridian befindet, $=gv^0M$ ist, wird nun allerdings bei einer anderen Stellung der Nadel einen anderen Wert haben, dessen Bestimmung zu einer rein mathematischen Aufgabe wird, sobald die Verteilung des Magnetismus in der Nadel bekannt ist. Ohne diese Kenntnis können wir jedoch zumindest erkennen, dass sich dieser Wert bei einer mäßigen Neigung der magnetischen Achse der Nadel zum Meridian $=\varphi$ durch eine Reihe ausdrücken lässt, die folgende Form hat
\[
gM(v^0+v'\varphi\varphi+v''\varphi^4+\text{etc.}),
\]
\noindent wenn man, was zweifellos zulässig ist, voraussetzt, dass der Magnetismus in der Nadel in Bezug auf ihre Breite symmetrisch verteilt ist. Das durch den Erdmagnetismus auf die Nadel wirkende Drehmoment wird hingegen, wenn man $\varphi$ von rechts nach links zählt,
\[
=-MT\sin\varphi=-MT(\varphi-\tfrac16\varphi^3+\text{etc.})
\]
\noindent sein. Für die Gleichgewichtslage haben wir daher
\[
0=gv^0-T\varphi+gv'\varphi\varphi-\tfrac16T\varphi^3+\text{etc.}
\]
\noindent Der Wert von $\varphi$ für die Ruhelage der Nadel wird also durch die Reihe
\[
\varphi=\frac{gv^0}{T}-\frac{g^3v^0v^0v'}{T^3}\quad\text{etc.}
\]
\noindent ausgedrückt, wobei man sich jedoch, sofern es sich nur um elektromagnetische Kräfte handelt, die lediglich eine mäßige Ablenkung bewirken können, auf das erste Glied beschränken oder
\[
\varphi=\frac{gv^0}{T},
\]
\noindent oder, was ebenso genau ist,
\[
\operatorname{tang}\varphi=\frac{gv^0}{T}
\]
\noindent setzen kann. Es würde übrigens, wenn man es der Mühe wert hielte, nicht an Mitteln fehlen, auch die folgenden Koeffizienten zumindest näherungsweise durch Kombination solcher Beobachtungen zu bestimmen, bei denen man die Nadel unter dem Einfluss des galvanischen Stroms größere und kleinere Schwingungen ausführen lässt und den Mittelwert der Ausschläge vergleicht. Die Versuche [er]geben jedoch, dass man im Rahmen des Messvermögens unserer Apparate, die auf
\clearpage\SourceLeaf{196}\HistoricalHead{191}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}
\noindent Werte des Winkels $\varphi$ von wenigen Geraden beschränkt sind, die folgenden Glieder ohne Weiteres weglassen kann.
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{191}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}
\begin{center}10.\end{center}
\noindent\hspace*{\parindent}Daraus geht hervor, dass der Multiplikator, sobald man den Wert von $v^0$ kennt, der ihm in Bezug auf die darin befindliche Nadel entspricht, zu einem \textls[120]{Galvanometer} im eigentlichen Sinn wird und die Stärke des durch ihn fließenden Stroms auf das absolute Maß
\[
g=\frac{T\operatorname{tang}\varphi}{v^0}
\]
\noindent zurückführt. Dabei sei daran erinnert, dass $\frac{1}{v^0}$ die Dimension einer Länge hat, z. B. für den oben erwähnten Multiplikator
\[
\frac{1}{v^0}=\frac{1\text{ Millimeter}}{8{,}7196}=0^{\mathrm{mm}}\,1147.
\]
\noindent Das stimmt mit der Bemerkung in Art. 3, III [oben S. 180] überein, wonach $g$ dieselbe Dimension wie $RT$ haben muss.

Ein paar Versuche mit einem hydrogalvanisch erzeugten Strom mögen eine Vorstellung von der Stärke eines solchen Stroms geben.

I. Ein Paar quadratischer Platten aus Kupfer und Zink mit 5 Zoll Seitenlänge, getrennt durch eine mit Brunnenwasser getränkte Tuchscheibe, erzeugte einen Strom, wobei $\varphi=3^0\,27'\,3''$. Daraus ergibt sich
\[
g=0{,}006915\,T,
\]
\noindent oder, wenn wir $T=1{,}78$ setzen,
\[
g=0{,}012309.
\]
\noindent Dabei bestand der Leitungsdraht nur aus dem Multiplikatordraht und den kurzen und dicken Zuleitungsdrähten; dieser Leitungsdraht entspricht einem $6070{,}8$ Meter langen Kupferdraht von $1^{\mathrm{mm}}$ Dicke.

II. Als derselbe Strom zugleich noch die gesamte Drahtverbindung zwischen der Sternwarte, dem magnetischen Observatorium und dem physikalischen Kabinett sowie die an den beiden letztgenannten Orten befindlichen Multiplikatoren durchlief, wobei der gesamte Leitungsdraht einem Kupferdraht von $20216$ Meter Länge und $1^{\mathrm{mm}}$ Dicke entspricht, war $\varphi=1^0\,32'\,45''$, also
\[
g=0{,}003095\,T=0{,}005509.
\]
\clearpage\SourceLeaf{197}\HistoricalHead{192}{L}{PHYSIK.\quad NACHLASS.}
\noindent Nach dem, was weiter unten entwickelt wird, schließt man daraus, dass der Widerstand beim Übergang vom Zink durch die Flüssigkeit zum Kupfer so groß war wie der eines Kupferdrahts von $5389{,}2$ Meter Länge bei $1^{\mathrm{mm}}$ Dicke und dass die Stromstärke bei einem kurzen Leitungsdraht mit unmerklichem Widerstand
\[
=0{,}014705\,T=0{,}026175
\]
\noindent gewesen wäre.

Dem Wert $T=1{,}78$ liegen nach dem [in] der \textit{Intensitas etc.}\ entwickelten Verfahren der Millimeter als Längeneinheit, die Sekunde mittlerer Zeit als Zeiteinheit und das Milligramm als Masseneinheit zugrunde. Will man die drei Einheiten unbestimmt lassen und setzt man, jeweils in diesen Einheiten ausgedrückt,
\[
\begin{array}{lr}
\text{der Millimeter}&=r\\
\text{die Sekunde}&=t\\
\text{das Milligramm}&=p,
\end{array}
\]
\noindent so ist allgemein
\[
T=1{,}78\surd\frac{p}{rtt},
\]
\noindent sowie
\[
v^0=\frac{8{,}7198}{r}.
\]

III. Ein Versuch mit ebenso großen Platten und demselben Leitungsdraht wie in II, aber unter Verwendung von Tuchscheiben mit angesäuertem Wasser, ergab
\[
\varphi=1^0\,47'\,40'';\quad g=0{,}003593\,rT=0{,}0063951\surd\frac{pr}{tt}.
\]

IV. Zwei gleiche Plattenpaare, zu einer Säule verbunden, ergaben unter ähnlichen Bedingungen wie in III
\[
\varphi=3^0\,22'\,59'';\quad g=0{,}0067795\,rT=0{,}0120675\surd\frac{pr}{tt}.
\]
\noindent Aus der Kombination dieser beiden Beobachtungen folgt
\begin{flushleft}
der Übergangswiderstand\hfill $=1287{,}8$ Meter,\\[4pt]
die Stromstärke bei kurzem Leitungsdraht\\[2pt]
\hfill $=0{,}059993\,rT=0{,}106788\surd\dfrac{pr}{tt}.$
\end{flushleft}
\clearpage\SourceLeaf{198}\HistoricalHead{193}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}
\noindent\hspace*{\parindent}V. Während der Konduktor und das Reibzeug einer Elektrisiermaschine in den Stromkreis geschaltet waren, wurde die Maschine fortwährend gedreht, mit 1 Umdrehung in 1 Sekunde. Dabei ergab sich als Wirkung $\varphi=1'\,57''\,6$, und der Durchgang der Elektrizität entsprach einem Strom, für den
\[
g=0{,}0005701\,rT=0{,}001015\surd\frac{pr}{tt}.
\]
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\HistoricalHead{193}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}
\begin{center}
\textbf{Zweiter Abschnitt.}\\[8pt]
\textls[100]{Allgemeine Ausdrücke für die Kraft, mit der ein beliebig}\\
\textls[100]{geformter Leiter eines galvanischen Stroms auf ein magnetisches}\\
\textls[100]{Element in jedem Punkt des Raumes wirkt.}\\[10pt]
11.
\end{center}
\noindent\hspace*{\parindent}Wir bezeichnen die Länge des Stromleiters von einem beliebigen Anfangspunkt bis zu einem unbestimmten Punkt $Q$ auf diesem Leiter, in Richtung des positiven Stroms gemessen, mit $s$; die auf drei beliebige, sich rechtwinklig schneidende Achsen bezogenen Koordinaten von $Q$ mit $x,y,z$; die bewegende Kraft, die das Stromelement $QQ'=ds$ in einem Punkt $P$ des Raumes mit den Koordinaten $a,b,c$ ausübt, mit $\omega$, wobei wir die Stärke des Stroms und das magnetische Element, auf das die Kraft wirkt, $=1$ setzen; die drei zu den Koordinatenachsen parallelen Kraftkomponenten, in die sich $\omega$ zerlegen lässt, mit $\xi,\eta,\zeta$, sodass $\frac{\xi}{\omega},\frac{\eta}{\omega},\frac{\zeta}{\omega}$ die Kosinuswerte der Winkel sind, die die Richtung der Kraft $\omega$ mit den Koordinatenachsen bildet; schließlich $PQ$ mit $r$, und $PS$ gebe die Richtung der Kraft an.

Die hier erforderlichen Herleitungen werden sich am leichtesten überblicken lassen, wenn wir alle hier vorkommenden Richtungen durch Punkte auf einer beliebigen Kugelfläche bezeichnen (vgl. \textit{Disquiss. genn. circa superficies curvas}, art. 1). Es bezeichnen also (1), (2), (3) die Richtungen der drei Koordinatenachsen; (4) die Richtung der Geraden von $P$ nach $Q$; (5) die Richtung des Elements $QQ'$; (6) die Richtung der Kraft $\omega$, die auf das positive magnetische Fluidum 1 in $P$ vom Stromelement $QQ'$ ausgeübt wird.
\HistoricalFoot{XI\textsubscript{1}.}{25}
\clearpage\SourceLeaf{199}\HistoricalHead{194}{L}{PHYSIK.\quad NACHLASS.}
\noindent\hspace*{\parindent}Nach dem, was oben gesagt wurde, gilt also $\omega=\frac{\sin(4)(5)}{rr}ds$. Ferner ist (6) ein Pol des Großkreises durch (4) und (5), und zwar derjenige, der links von diesem Kreisbogen liegt, wenn man ihn in Richtung von (4) nach (5) durchläuft und dabei das Innere der Kugel als unten betrachtet. Wir nehmen an, dass die drei Achsen der Koordinaten $x,y,z$ so angeordnet sind wie die drei Richtungen nach vorne, nach rechts und nach oben. Unter dieser Voraussetzung sind also (1), (2), (3) diejenigen Pole der Großkreisbögen (3)(2), (1)(3), (2)(1), die zu diesen Bögen ebenso liegen wie (6) zu (4)(5).

Aus dem allgemeinen Lehrsatz V (\textit{Disqu. Gen.} art. 2) folgt nun, dass
\[
\begin{aligned}
&\cos(3)(4)\mathbin{.}\cos(2)(5)-\cos(2)(4)\mathbin{.}\cos(3)(5)\\
&\qquad=\sin(3)(2)\mathbin{.}\sin(4)(5)\mathbin{.}\cos(1)(6),
\end{aligned}
\]
\noindent oder, da $\sin(3)(2)=1$,
\[
\cos(3)(4)\mathbin{.}\cos(2)(5)-\cos(2)(4)\mathbin{.}\cos(3)(5)=\frac{rr\omega}{ds}\mathbin{.}\cos(1)(6),
\]
\noindent oder, da
\[
\begin{array}{ll}
\cos(3)(4)=\dfrac{z-c}{r},&\cos(2)(5)=\dfrac{dy}{ds}\\[5pt]
\cos(2)(4)=\dfrac{y-b}{r},&\cos(4)(5)=\dfrac{dz}{ds}
\end{array}
\]
\noindent [folgt weiter:]
\[
\omega\mathbin{.}\cos(1)(6)=\xi,
\]
\[
\begin{array}{@{}l@{\hspace{6em}}l}
\mathrm{I.}&\xi=\dfrac{(z-c)dy-(y-b)dz}{r^3}
\end{array}
\]
\noindent und ebenso erhält man
\[
\begin{array}{@{}l@{\hspace{6em}}l}
\mathrm{II.}&\eta=\dfrac{(x-a)dz-(z-c)dx}{r^3}\\[8pt]
\mathrm{III.}&\zeta=\dfrac{(y-b)dx-(x-a)dy}{r^3}.
\end{array}
\]
\noindent Man würde für $\xi,\eta,\zeta$ dieselben Ausdrücke mit entgegengesetzten Vorzeichen erhalten, wenn man für die drei Koordinatenachsen die entgegengesetzte Anordnung gewählt hätte.
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\ifOmitOtherRights\par\noindent\OtherRightsOmittedText{Clemens Schaefer}\par\else\input{parts/absolute_maasse_historical_remark_200.tex}\fi
\clearpage\begingroup\NoSourceHead\pdfbookmark[0]{CHRONOLOGIE. NACHTRÄGE ZU BAND VI.}{de-div-202-0}\hypertarget{de-div-202-0}{}\zlabel{de-div-202-0}\SourceLeaf{202}
\begin{center}
\vspace*{2.5in}
{\Large CHRONOLOGIE.}\\[.45in]
{\large NACHTRÄGE ZU BAND VI.}
\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\SourceLeaf{204}
\begin{center}
{\Large VERÖFFENTLICHUNGEN.}\\[1.8em]
{[I.]}\\[.8em]
\textbf{EINE LEICHTE METHODE, DEN OSTERSONNTAG ZU FINDEN.}\\[.7em]
\rule{.86\textwidth}{.35pt}\\[.2em]
{\small Astronomisches Jahrbuch für das Jahr 1814, Berlin 1811, S. 273.}\\[.2em]
\rule{.86\textwidth}{.35pt}
\end{center}
\noindent Im julianischen Kalender sei stets $m=15$ und $n=6$.
\begin{center}

\end{center}
\noindent So ist der \textls[120]{Ostersonntag} in beiden Kalendern der $22+d+e$ März*).
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) Wenn im gregor[ianischen] Kalender die Rechnung für Ostern den 26. April ergibt, setzt man stets den 19., und wenn sie den 25. ergibt, den 18.}\endgroup
\begin{center}Z. B. für 1812.\end{center}
\[
%
\]
\begin{center}Für den jul[ianischen] Kalender.\end{center}
\[
%
\]
\[
22+28+2\text{ März}=52\text{ März}=21\text{ April, der Ostersonntag.}
\]
\clearpage\SourceLeaf{205}\HistoricalHead{200}{L}{CHRONOLOGIE.\quad VERÖFFENTLICHUNGEN.}
\begin{center}Für den gregor[ianischen] Kalender.\end{center}
\[
%
\]
\[
22+6+1\text{ März}=29\text{ März, der Ostersonntag.}
\]
\begin{center}\textbf{BEMERKUNG.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Bei den Angaben dieser Notiz hat \textsc{Gauss} nicht berücksichtigt, dass in den Jahren 1700 bis 1899 Ostern im gregorianischen Kalender zweimal auf den 25. April fällt, nämlich 1734 und 1886. Für diese zwei Jahre ergibt die Rechnung den 25. April, und Ostern ist auch tatsächlich an diesem Tag zu begehen, da die Zahl $11m+11$ bei der Division durch 30 einen Rest liefert, der größer als 19 ist; nur sofern $11m+11$ bei der Division durch 30 einen Rest ergibt, der kleiner als 19 ist, wird Ostern, wenn aus der Rechnung der 25. April folgt, nicht an diesem Tag, sondern am 18. April begangen, wie \textsc{Gauss} in seiner ersten Veröffentlichung*) richtig angibt.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) \textsc{Gauss}, \textit{Berechnung des Osterfestes}, Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde, herausgeg. vom Freiherrn v. \textsc{Zach} 2, August 1800, S. 121, Werke VI, S. 73 ff., vgl. S. 79 unter II; die für die Jahre 1700 bis 1899 gültige Zahl $m=23$ gehört auch nicht zu den a. a. O. S. 79, Z. 8 v. u. verzeichneten acht Ausnahmewerten. Auch \textsc{Gauss}' Angabe in seiner zweiten Veröffentlichung, \textit{Noch etwas über die Bestimmung des Osterfestes}, Braunschweigisches Magazin 1807 September 12, Werke VI, S. 85, Z. 15 v. u., nach der es für die Verlegung des Osterfestes vom 25. auf den 18. April erforderlich ist, dass der Rest der Division der Jahreszahl durch 19 mindestens 11 beträgt, ist völlig korrekt; diese Bedingung trifft offenbar für die Jahre 1734 und 1886 nicht zu.}\endgroup\ In ihr führt er sogar 1734 und 1886 als Jahre mit dem absolut spätesten Osterdatum an (Werke VI, S. 74, vorletzte und letzte Zeile). Dass Ostern unter Umständen am 25. April zu feiern ist, hat übrigens auch der Freiherr v. \textsc{Zach}**) bei seiner ersten Wiedergabe der \textsc{Gauss}'schen Osterformel nicht beachtet.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{**) \textit{Tables abrégées et portatives de la lune} von Baron \textsc{de Zach}, Florence 1809. Die Osterformel findet man a. a. O. S. 67, auf S. XIII wird \textsc{Gauss} als ihr Urheber genannt.}\endgroup\ Obwohl er sich in dieser Hinsicht an \textsc{Gauss}' erste Publikation anschließt, ist Ostern nach seinen Angaben \textls[120]{stets} am 18. April zu begehen, wenn die Rechnung den 25. April ergibt. Auch \textsc{Delambre} macht in seinem \textit{Abrégé d'Astronomie}, Paris 1813, S. 647 sowie in seiner \textit{Astronomie théorique et pratique} III, Paris 1814, S. 712 die unrichtige Angabe, dass Ostern im gregorianischen Kalender nie auf den 25. April fallen kann. Seine irrigen Angaben hat \textsc{Delambre} später***) berichtigt.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{***) \textsc{Delambre}, \textit{Formules pour calculer la Lettre Dominicale, le Nombre d'Or, l'Epacte et la fête de Pâques, pour une année Grégorienne ou Julienne quelconque}, Connaissance des tems pour l'an 1817, Paris 1815, S. 307 ff., insbesondere S. 315; vgl. auch \textsc{Delambre}, \textit{Histoire de l'Astronomie moderne} I, Paris 1821, S. 24.}\endgroup\ Auch v. \textsc{Zach} hat$\dagger$) bei einer erneuten Wiedergabe der \textsc{Gauss}'schen Osterformel richtige Angaben über den 25. April als Osterdatum im gregorianischen Kalender gemacht.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{$\dagger$) Baron \textsc{de Zach}, \textit{Notes}, Correspondance astronomique I, Genua 1818, S. 568.}\endgroup
\begin{flushright}\textsc{Loewy.}\end{flushright}
\endgroup
\begin{center}\rule{.24\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\SourceLeaf{206}
\begin{center}
{[II.]}\\[.8em]
\textbf{BERICHTIGUNG ZUM AUFSATZ:}\\[.4em]
\textbf{BERECHNUNG DES OSTERFESTES MON. CORR. 1800 AUG. S. 121[*)].}\\[.7em]
\rule{\textwidth}{.35pt}\\[.2em]
{\small Zeitschrift für Astronomie und verwandte Wissenschaften, herausgeg. von v. \textsc{Lindenau} u. \textsc{Bohnenberger},\\
1, 1816 Jan. u. Febr., S. 158.}\\[.2em]
\rule{\textwidth}{.35pt}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[*) Werke VI, S. 73.]}\endgroup
\noindent\hspace*{\parindent}Die Hilfsgröße $M$ wird nach der auf S. 129 [Werke VI, S. 78] angegebenen Regel vom Jahr 4200 bis 4300, von 4500 bis 4600, von 4800 bis 4900 und so fort um eine Einheit zu klein berechnet, und in späteren Jahrhundert[en] kann der Unterschied zwischen dem Ergebnis dieser Regel und dem, was der Aufbau des gregorianischen Kalenders erfordert, immer größer werden. Ich verdanke diese Bemerkung Herrn Dr. \textsc{Tittel} aus Erlau, der sich zurzeit in Göttingen aufhält und sich mit außergewöhnlichem Eifer dem Studium der astronomischen Wissenschaften widmet.

Der Grund für diesen Unterschied liegt in einem Umstand, den ich bei der Aufstellung dieser Regel nicht berücksichtigt habe: Die Urheber des gregorianischen Kalenders verlegen die sogenannte Mondgleichung, die bis einschließlich 3900 alle 300 Jahre angewandt wird, von 4200 auf 4300, weil diese Gleichung ihrer Meinung nach eigentlich alle $312\frac12$ Jahre einmal angewandt werden muss. Ohne mich hier auf die Frage einzulassen, ob durch diese Anordnung der beabsichtigte Zweck erreicht wird, bemerke ich nur, dass sich meine Regel leicht mit dem Aufbau des gregorianischen Kalenders in seiner bestehenden Form in völlige Übereinstimmung bringen lässt; es genügt, für die Zahl $p$ statt des a. a. O. vorgeschriebenen Quotienten bei der Division der Zahl $k$ durch 3 den Quotienten bei der Division der Zahl $13+8k$ durch 25 zu verwenden.
\HistoricalFoot{XI\textsubscript{1}.}{26}
\clearpage\SourceLeaf{207}\HistoricalHead{202}{L}{CHRONOLOGIE.\quad VERÖFFENTLICHUNGEN.}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Dass \textsc{Gauss}' ursprüngliche Vorschrift (Monatliche Correspondenz der Erd- und Himmels-Kunde 2, August 1800, S. 128, Werke VI, S. 78) zur Bestimmung der Zahl $p$ vom Jahr 4200 an ihre Gültigkeit verliert, hat noch vor \textsc{Gauss} als Erster \textsc{Français}*) öffentlich festgestellt und zugleich die Zahl $p$ durch die Formel $p=Q\left(\dfrac{k-Q\left(\dfrac{k-17}{25}\right)}{3}\right)$ bestimmt, die uneingeschränkt gilt; dabei soll allgemein $Q\left(\dfrac{a}{b}\right)$ den ganzzahligen Quotienten bezeichnen, der sich bei der Division der ganzen Zahl $a$ durch die ganze Zahl $b$ ergibt.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) J. F. \textsc{Français}, \textit{Solution directe des principaux problèmes du calendrier}, Annales de Mathématiques pures et appliquées, 4, 1813, S. 273.}\endgroup\ Für die Rechnung ist \textsc{Français}' Formel etwas bequemer als die \textsc{Gauss}'sche Festlegung $p=Q\left(\dfrac{8k+13}{25}\right)$, die \textsc{Gauss} auch handschriftlich in sein Exemplar der Monatlichen Correspondenz 2, S. 128, eingetragen hat (Vgl. Werke VI, S. 79, Z. 5 v. u.). Noch vor \textsc{Gauss}' Veröffentlichung kam auch \textsc{Delambre} in der oben auf S. 200 in der dritten Fußnote genannten Abhandlung (vgl. besonders a. a. O. S. 316), anscheinend ohne \textsc{Français}' Aufsatz zu kennen, auf dieselbe Verbesserung wie dieser. Vgl. ferner \textsc{Delambre}, \textit{Histoire de l'Astronomie moderne}, t. I, Paris 1821, S. 25. Auch L. \textsc{Ciccolini}**) wusste nach eigenen Angaben seit 1813, dass die \textsc{Gauss}'sche Osterformel vom Jahr 4200 an eine Änderung erfordert; er hat daher die von $p$ abhängige \textsc{Gauss}'sche Zahl $M$ (Werke VI, S. 78) anders als \textsc{Gauss} bestimmt.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{**) L. \textsc{Ciccolini}, \textit{Formole analitiche pel calcolo della Pasqua e correzione di quelle di Gauss con critiche osservazioni su quanto ha scritto del calendario il Delambre}, Roma 1817, vgl. Vorrede S. VII sowie S. 76. Nachtrag hierzu: \textit{Al signor Francesco Carlini astronomo di Brera}, Biblioteca italiana 13, 1819, S. 350; vgl. auch auf S. 346 die vorangehende Besprechung des \textsc{Ciccolini}'schen Buches, als deren Verfasser \textsc{Carlini} anzusehen ist.}\endgroup\ Schließlich hat P. \textsc{Tittel}, der die vorstehende \textit{Berichtigung} veranlasst hat, in seiner Arbeit \textit{Methodus technica, brevis, perfacilis ac perpetua construendi calendarium ecclesiasticum stylo tam novo quam vetere}, Goettingae 1816, § 11, Lösung I, S. 10***) bei der sogenannten Mondgleichung den Wert $Q\left(\dfrac{8k+13}{25}\right)$.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{***) Diese Stelle gehört nicht zu denjenigen, die \textsc{Tittel} in der Einleitung seiner Schrift als von \textsc{Gauss} stammend bezeichnet; vgl. den folgenden Abschnitt [III.].}\endgroup

Wegen der Korrektur, die für die Zahl $p$ nötig wird, sind auch \textsc{Gauss}' Angaben in seinem Aufsatz \textit{Noch etwas über die Bestimmung des Osterfestes}, Braunschweigisches Magazin 1807 September 12 (Werke VI, S. 86), zu den Jahrhunderten, in denen Ostern im julianischen und im gregorianischen Kalender auf dasselbe Datum fällt, unzutreffend. Für den richtigen Wert $p=Q\left(\dfrac{8k+13}{25}\right)$ ergibt sich, dass Ostern bereits im 68. Jahrhundert, das heißt vom Jahr 6700 bis 6799, also weit früher, als \textsc{Gauss} errechnet hat, in beiden Kalendern auf dasselbe Datum fallen würde, wenn sie so lange unverändert in Gebrauch blieben. Die Tage mit demselben Datum lägen dann aber in den beiden Kalendern stets 7 volle Wochen auseinander. Mit dem Jahr 6800 endet diese Übereinstimmung wieder und tritt von 20700 bis 20799 erneut ein, doch würde der Unterschied dann 22 Wochen betragen. In diesem Sinne (vgl. \textsc{Franz Goldscheider}, \textit{Über die Gausssche Osterformel}, II. Teil, Wissenschaftliche Beilage zum Jahresbericht des Luisenstädtischen Realgymnasiums zu Berlin, Ostern 1899, S. 6 und 7) ist der Inhalt des vorletzten Abschnitts der angeführten \textsc{Gauss}'schen Arbeit zu berichtigen.
\begin{flushright}\textsc{Loewy.}\end{flushright}
\endgroup
\begin{center}\rule{.24\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\SourceLeaf{208}
\GaussNewcommand{\ChronMoon}{\mathord{\vcenter{\hbox{\begin{tikzpicture}[x=1ex,y=1ex]
\path[use as bounding box] (0,0) rectangle (.65,1.1);
\path[fill=black] (.6,1.1) .. controls (-.1,1.05) and (-.1,.05) .. (.6,0)
.. controls (.13,.2) and (.13,.9) .. (.6,1.1) -- cycle;
\end{tikzpicture}}}}}
\begin{center}
{[III.]}\\[.8em]
\textbf{[ÜBER DEN KIRCHLICHEN KALENDER.]}\\[.7em]
\rule{\textwidth}{.35pt}\\[.2em]
{\small P. \textsc{Tittel}, Methodus technica, brevis, perfacilis ac perpetua construendi Calendarium ecclesiasticum stylo\\
tam novo quam vetere, Goettingae 1816, pag. 7, 11, 13.}\\[.2em]
\rule{\textwidth}{.35pt}\\[1em]
\{§ 8.\\[.7em]
\textbf{Aufgabe.}\\[.7em]
\textls[100]{Die Festzahl nach dem alten Stil für ein beliebiges gegebenes Jahr zu bestimmen.}\\[.7em]
\textbf{Lösung III.}
\end{center}
\noindent\hspace*{\parindent}Wird die Jahreszahl des gegebenen Jahres nacheinander durch die Zahlen 19, 4, 7 geteilt, so ergebe sich aus der Division
\begin{center}
\begin{tabular}{@{}r l l r l l@{}}
1)&der gegebenen Jahreszahl . . .&durch&19,&der Rest&$a$\\
2)&der gegebenen Jahreszahl . . .&durch&4,&der Rest&$b$\\
3)&der gegebenen Jahreszahl . . .&durch&7,&der Rest&$c$\\
4)&der Zahl $19a+15$ . . .&durch&30,&der Rest&$d$\\
5)&der Zahl $2b+4c+6d+6$ . . .&durch&7,&der Rest&$e$.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Dann ist ohne jede Ausnahme die gesuchte Festzahl gleich der Summe: $d+e+1$.
\begin{center}
§ 12.\\[.7em]
\textbf{Aufgabe.}\\[.7em]
\textls[100]{Die lunisolare Gleichung für ein beliebiges vorgegebenes Jahr zu berechnen.}\\[.7em]
\textbf{Lösung.}
\end{center}
\noindent\hspace*{\parindent}Man ziehe die nach (§ 11.) berechnete Mondgleichung des vorgegebenen Jahres von der nach (§ 10.) bestimmten Sonnengleichung desselben Jahres ab; die Differenz teile man durch 30,
\HistoricalFoot{}{26\textsuperscript{*}}
\clearpage\SourceLeaf{209}\HistoricalHead{204}{L}{CHRONOLOGIE.\quad VERÖFFENTLICHUNGEN.}
\noindent und unter Vernachlässigung des Quotienten notiere man nur den Rest; eben dieser ist die gesuchte lunisolare Gleichung. Wenn wir also die Sonnengleichung des vorgegebenen Jahres $\odot$, die Mondgleichung $\ChronMoon$, die lunisolare Gleichung $\odot\ChronMoon$ nennen, so ist $\odot\ChronMoon={}$ dem Rest der Zahl $(\odot-\ChronMoon)$, geteilt durch 30.
\begin{center}\textbf{Beispiele.}\end{center}
\noindent\hspace*{\parindent}1) Die lunisolare Gleichung des Jahres 1815 ist: 6. Für dieses Jahr war nämlich in (§ 10.) $\odot=14$, in (§ 11.) $\ChronMoon=8$, und somit $\odot\ChronMoon=6$.

2) Die lunisolare Gleichung des Jahres 1783 war: ebenfalls 6. Für dieses Jahr war nämlich in (§ 10.) $\odot=13$, in (§ 11.) $\ChronMoon=7$, woraus $\odot\ChronMoon=6$ folgt.

3) Die lunisolare Gleichung des Jahres 28066 wird 28 sein. Denn für dieses Jahr erhielten wir in (§ 10.) $\odot=210$, in (§ 11.) $\ChronMoon=92$, daher $\odot-\ChronMoon=118$, und somit $\odot\ChronMoon=28$.
\begin{center}
§ 14.\\[.7em]
\textbf{Aufgabe.}\\[.7em]
\textls[100]{Die Festzahl eines beliebigen gegebenen Jahres nach dem neuen Stil zu bestimmen.}\\[.7em]
\textbf{Lösung II.}
\end{center}
\noindent\hspace*{\parindent}A. Aus der Division ergebe sich:
\begin{center}
\begin{tabular}{@{}r l l r l l@{}}
1)&der Jahreszahl des gegebenen Jahres&durch&19,&der Rest&$a$\\
2)&der Jahreszahl des gegebenen Jahres&durch&4,&der Rest&$b$\\
3)&der Jahreszahl des gegebenen Jahres&durch&7,&der Rest&$c$\\
4)&der Zahl $19a+17+\odot\ChronMoon$&durch&30,&der Rest&$d$\\
5)&der Zahl $2b+4c+6d+4+\odot$&durch&7,&der Rest&$e$.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}B. Die gesuchte Festzahl ist gleich der Zahl: $(d+e+1)$, mit Ausnahme zweier Fälle:

1) Wenn sich $d+e+1=36$ ergibt. Oder

2) Wenn $d+e+1=35$ ist und zugleich $d=28$, $e=6$, und die lunisolare Gleichung einen der folgenden Werte angenommen hat: 4, 7, 12, 15, 18, 23, 26, 29.

In diesen beiden Fällen ist nämlich die nach der gewöhnlichen Regel erhaltene Festzahl um 7 Einheiten zu vermindern, und somit wird die Festzahl im ersten Fall $36-7=29$; im zweiten Fall aber $28=35-7$.\}
\clearpage\SourceLeaf{210}\HistoricalHead{205}{R}{BEMERKUNGEN.}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Die vorstehend abgedruckten Stellen aus \textsc{Tittel}s Werk werden durch die Worte der Einleitung: »Die überaus eleganten Lösungen: im 8. § die dritte, im 12. § die erste, im 14. § die zweite, habe ich dem hochberühmten Manne \textsc{Carolo Friderico Gauss} zu verdanken« als von \textsc{Gauss} herrührend gekennzeichnet.

Da März $21+{}$ Festzahl das Osterdatum ergibt, so stimmt für den julianischen Kalender die Lösung III des § 8. mit der \textsc{Gauss}schen Vorschrift in den Werken VI, S. 78 völlig überein.

Nach \textsc{Tittel} (\textit{Methodus technica} § 11., S. 10) lautet die Mondgleichung
\[
\ChronMoon=Q\left(\frac{13+8k}{25}\right)+2
\]
\noindent und (ebenda § 10., S. 9) die Sonnengleichung
\[
\odot=k-Q\left(\frac{k}{4}\right)^{*)},
\]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) $k$ bedeute die Säkularzahl des Jahres $A$, also $k=Q\left(\frac{A}{100}\right)$; $Q$ und $R$ haben die Bedeutung von Quotient und Rest.}\endgroup
\noindent also ist (siehe oben § 12.)
\[
\odot\ChronMoon=R\left(\frac{k-Q\left(\dfrac{k}{4}\right)-Q\left(\dfrac{13+8k}{25}\right)-2}{30}\right);
\]
\noindent mithin ergibt sich für die von \textsc{Gauss} (Werke VI, S. 78) mit $M$ bezeichnete Größe, wenn man gemäß der \textit{Berichtigung} (oben S. 201) $p=Q\left(\frac{13+8k}{25}\right)$ nimmt, die Kongruenz $M\equiv\odot\ChronMoon+17$ (mod. 30), und weiter wird $N\equiv\odot+4$ (mod. 7). Infolgedessen tritt für \textsc{Tittel}s Größe 4) der Ausdruck $19a+M$ und für seine Größe 5) der Ausdruck $2b+4c+6d+N$. Dies stimmt mit der von \textsc{Gauss} für den gregorianischen Kalender gegebenen Vorschrift überein (Werke VI, S. 78), wenn man bedenkt, dass Ostern an dem durch März $21+{}$ Festzahl bestimmten Tage gefeiert wird.
\begin{flushright}\textsc{Loewy.}\end{flushright}
\endgroup
\begin{center}\rule{.24\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\SourceLeaf{211}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}
{\Large\textls[180]{NACHLASS.}}\\[1.5em]
{[I.]}\\[.8em]
\textbf{[DEN WOCHENTAG DES 1. JANUAR EINES JAHRES BESTIMMEN.\\
GOLDENE ZAHL. EPAKTE. OSTERGRENZE.]}\\[.8em]
\rule{\textwidth}{.35pt}\\[.2em]
{\small [Handschriftliche Eintragung in: Sammlung astronomischer Tafeln, unter Aufsicht der Kgl. Preußischen Akademie der Wissenschaften, I. Band, Berlin 1776. — 1798 von \textsc{Gauss} erworben.]}\\[.2em]
\rule{\textwidth}{.35pt}
\end{center}
\noindent\hspace*{\parindent}Bezeichnet man den kleinsten positiven Rest einer Größe $A$ nach dem Modul $m$ mit $R:A$ (mod. $m$), so lassen sich alle Vorschriften des gregori[ani]schen Kalenders in der folgenden handlichen Form darstellen:
\begin{center}1.\end{center}
\noindent\hspace*{\parindent}Wenn man die Tage vom 1\textsuperscript{ten} Januar 1701 an zählt, d. h. diesen mit 1, den 2\textsuperscript{ten} mit 2, den 31\textsuperscript{ten} Dec. 1700 mit 0, den 30\textsuperscript{ten} mit $-1$ usw. bezeichnet, so ist der 1\textsuperscript{te} Januar in einem beliebigen Jahr $A$
\[
\begin{aligned}
={}&1+(A-1701)365+\frac14\bigl((A-1701)-R:(A-1701)\ \mathrm{mod.}\,4\bigr)\\
&-\frac1{100}\bigl((A-1701)-R:(A-1701)\ \mathrm{mod.}\,100\bigr)\\
&+\frac1{400}\bigl((A-1601)-R:(A-1601)\ \mathrm{mod.}\,400\bigr).
\end{aligned}
\]
\begin{center}2.\end{center}
\noindent\hspace*{\parindent}Bezeichnet man die Wochentage Sonntag, Montag usw. mit 0, 1 usw., so gilt für den Wochentag, auf den der 1\textsuperscript{te} Januar eines beliebigen Jahres fällt:
\clearpage\SourceLeaf{212}\HistoricalHead{207}{R}{WOCHENTAG DES 1. JANUAR. GOLDENE ZAHL. EPAKTE. OSTERGRENZE.}
\[
\left.\begin{aligned}
\equiv{}&6+A+(2A+5R:(A-1)\ \mathrm{mod.}\,4)\\
&+(3A+4R:(A-1)\ \mathrm{mod.}\,100)\\
&+(A+2+6R:(A-1)\ \mathrm{mod.}\,400)
\end{aligned}\right\}\ \mathrm{mod.}\,7.
\]
\noindent Also von 1601 bis 2000
\[
\equiv6+6A+5R:(A-1)\ \mathrm{mod.}\,4+4R:(A-1)\ \mathrm{mod.}\,100.
\]
\noindent Allgemein
\[
\begin{aligned}
\equiv{}&1+5R:(A-1)\ \mathrm{mod.}\,4+4R:(A-1)\ \mathrm{mod.}\,100\\
&+6R:(A-1)\ \mathrm{mod.}\,400.
\end{aligned}
\]
\begin{center}3.\end{center}
\noindent\hspace*{\parindent}Goldene Zahl $=1+R:A$ (mod. 19).\par
\noindent\hspace*{\parindent}Epakte von 1700 bis $1900\equiv11(R:A\ \mathrm{mod.}\,19)\ \mathrm{mod.}\,30$.\par
\noindent\hspace*{\parindent}Ostergrenze
\[
\begin{aligned}
&18\ \text{April}-R:(5+11R:A\ \mathrm{mod.}\,19)\ \mathrm{mod.}\,30\\
={}&21\ \text{Merz}+R:(23+19\text{[*)]}R:A\ \mathrm{mod.}\,19)\ \mathrm{mod.}\,30.
\end{aligned}
\]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[*) In der Handschrift steht hier irrtümlich 11 statt 19.]}\endgroup
\begin{center}\textbf{BEMERKUNGEN ZU 1 UND 2.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Wählt man den 31. Dezember 1700 als Ausgangsdatum und zählt ihn, wie es \textsc{Gauss} verlangt, mit 0, den darauffolgenden 1. Januar 1701 mit 1 usw., so sind bis zum 1. Januar des Jahres $A$ ($A\geqq1701$), diesen Tag mitgerechnet, entsprechend den 365 regulären Tagen eines Jahres $1+(A-1701)\mathbin{.}365$ Tage vergangen. Hinzu käme, wenn jedes vierte Jahr ein Schaltjahr wäre, noch die folgende Anzahl von Schalttagen:
\[
Q\left(\frac{A-1701}{4}\right)^{**)}.
\]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{**) Sind $a$ und $b$ beliebige ganze Zahlen ($b>0$), so soll $R\left(\frac ab\right)$ den kleinsten nichtnegativen Rest der Division von $a$ durch $b$ und $Q\left(\frac ab\right)$ den zugehörigen Quotienten bezeichnen. (Für $R\left(\frac ab\right)$ schreibt \textsc{Gauss} $R:a$ (mod. $b$); die oben auf S. 206 in der ersten Textzeile von \textsc{Gauss} gegebene Definition des Symbols $R:a$ (mod. $b$) muss also noch um die Festlegung ergänzt werden, dass ihm der Wert null zuzuweisen ist, wenn $a$ durch $b$ teilbar ist.) Zum Beispiel gilt für $A=1696$:
\[
\begin{gathered}
Q\left(\frac{1696-1701}{4}\right)=-2,\quad R\left(-\frac54\right)=3,\\
Q\left(\frac{1696-1701}{100}\right)=-1,\quad R\left(-\frac5{100}\right)=95.
\end{gathered}
\]
Bei dieser Festlegung gibt (vgl. Artikel 1, oben auf S. 206) die für $A<1701$ negative Zahl
\[
\begin{aligned}
&1+(A-1701)\mathbin{.}365+Q\left(\frac{A-1701}{4}\right)\\
&\qquad-Q\left(\frac{A-1701}{100}\right)+Q\left(\frac{A-1601}{400}\right)
\end{aligned}
\]
an, wie viele Tage der 1. Januar des Jahres $A$ vor dem 31. Dezember 1700 liegt. Somit wird auch der Wochentag des 1. Januar eines Jahres $A<1701$ durch unsere Formel (2) (siehe oben im Text) bestimmt, sodass die von \textsc{Gauss} in Artikel 2 angegebene Regel seit der Einführung des gregorianischen Kalenders allgemein gilt, auch für $A<1701$.}\endgroup
\clearpage\SourceLeaf{213}\HistoricalHead{208}{L}{CHRONOLOGIE. NACHLASS.}
\noindent Nun sind aber die nicht durch 400 teilbaren Säkularjahre keine Schaltjahre; folglich ist dem Ausdruck
\[
1+(A-1701)\mathbin{.}365+Q\left(\frac{A-1701}{4}\right)
\]
\noindent noch die Zahl
\[
-Q\left(\frac{A-1701}{100}\right)+Q\left(\frac{A-1601}{400}\right)
\]
\noindent hinzuzufügen. Die zu subtrahierende Größe gibt nämlich die Anzahl der Schalttage an, die ausfallen würden, wenn \textls[120]{kein} Säkularjahr ein Schaltjahr wäre. Die zu addierende Größe bestimmt die Anzahl der Schalttage, die hinzukommen, da die durch 400 teilbaren Säkularjahre Schaltjahre sind.

Sind $\lambda$ und $a$ positive ganze Zahlen, so gilt
\[
A-a=\lambda Q\left(\frac{A-a}{\lambda}\right)+R\left(\frac{A-a}{\lambda}\right)
\]
\noindent oder
\begin{equation}
Q\left(\frac{A-a}{\lambda}\right)=\frac1\lambda\left\{A-a-R\left(\frac{A-a}{\lambda}\right)\right\}.\tag*{(1)}
\end{equation}
\noindent Wendet man die Gleichung (1) der Reihe nach erstens für $a=1701$ und $\lambda=4$, zweitens für $a=1701$ und $\lambda=100$ und drittens für $a=1601$ und $\lambda=400$ an, so ergibt sich
\[
\begin{aligned}
&1+(A-1701)\mathbin{.}365+Q\left(\frac{A-1701}{4}\right)-Q\left(\frac{A-1701}{100}\right)+Q\left(\frac{A-1601}{400}\right)\\
&\quad=1+(A-1701)\mathbin{.}365+\frac14\left[(A-1701)-R\left(\frac{A-1701}{4}\right)\right]\\
&\qquad\qquad-\frac1{100}\left[(A-1701)-R\left(\frac{A-1701}{100}\right)\right]\\
&\qquad\qquad+\frac1{400}\left[(A-1601)-R\left(\frac{A-1601}{400}\right)\right],
\end{aligned}
\]
\noindent wie \textsc{Gauss} in Artikel 1 angibt.

Der 1. Januar 1701 war ein Samstag; zählt man nach \textsc{Gauss} die Wochentage in der Reihenfolge Sonntag, Montag usw. mit 0, 1 usw., so erhält der Samstag die Nummer 6. Die Zahl, die dem Wochentag des 1. Januar des Jahres $A$ entspricht, ist daher kongruent zu
\begin{equation}
\begin{aligned}
&6+(A-1701)\mathbin{.}365+Q\left(\frac{A-1701}{4}\right)-Q\left(\frac{A-1701}{100}\right)+Q\left(\frac{A-1601}{400}\right)\\
&\quad\equiv6+A+\left[Q\left(\frac{A-1}{4}\right)-425\right]-\left[Q\left(\frac{A-1}{100}\right)-17\right]\\
&\qquad\qquad+\left[Q\left(\frac{A-1}{400}\right)-4\right]\quad(\mathrm{mod.}\,7).
\end{aligned}\tag*{(2)}
\end{equation}
\noindent Multipliziert man die Identität
\[
A-1=4Q\left(\frac{A-1}{4}\right)+R\left(\frac{A-1}{4}\right)
\]
\noindent mit 2, so ergibt sich
\[
2A-2=8Q\left(\frac{A-1}{4}\right)+2R\left(\frac{A-1}{4}\right)
\]
\noindent und folglich
\begin{equation}
Q\left(\frac{A-1}{4}\right)\equiv2A-2-2R\left(\frac{A-1}{4}\right)\quad(\mathrm{mod.}\,7).\tag*{(3)}
\end{equation}
\clearpage\SourceLeaf{214}\HistoricalHead{209}{R}{BEMERKUNGEN.}
\noindent Multipliziert man die Identität
\[
A-1=100Q\left(\frac{A-1}{100}\right)+R\left(\frac{A-1}{100}\right)
\]
\noindent mit 3, so ergibt sich
\[
3A-3=300Q\left(\frac{A-1}{100}\right)+3R\left(\frac{A-1}{100}\right)
\]
\noindent und folglich
\[
3A-3\equiv6Q\left(\frac{A-1}{100}\right)+3R\left(\frac{A-1}{100}\right)\quad(\mathrm{mod.}\,7)
\]
\noindent oder
\begin{equation}
-Q\left(\frac{A-1}{100}\right)\equiv3A-3+4R\left(\frac{A-1}{100}\right)\quad(\mathrm{mod.}\,7).\tag*{(4)}
\end{equation}
\noindent Weiter gilt
\[
A-1=400Q\left(\frac{A-1}{400}\right)+R\left(\frac{A-1}{400}\right)
\]
\noindent und folglich
\begin{equation}
Q\left(\frac{A-1}{400}\right)\equiv A-1+6R\left(\frac{A-1}{400}\right)\quad(\mathrm{mod.}\,7).\tag*{(5)}
\end{equation}
\noindent Setzt man für $Q\left(\frac{A-1}{4}\right)$, $-Q\left(\frac{A-1}{100}\right)$ und $Q\left(\frac{A-1}{400}\right)$ ihre Werte aus (3), (4) und (5) in (2) ein, so ergibt sich aus (2)
\[
\begin{aligned}
&6+A+\left[2A-2-2R\left(\frac{A-1}{4}\right)-425\right]\\
&\qquad+\left[3A-3+4R\left(\frac{A-1}{100}\right)+17\right]+\left[A-1+6R\left(\frac{A-1}{400}\right)-4\right]\\
&\quad\equiv6+A+\left[2A+5R\left(\frac{A-1}{4}\right)\right]+\left[3A+4R\left(\frac{A-1}{100}\right)\right]\\
&\qquad\qquad+\left[A+2+6R\left(\frac{A-1}{400}\right)\right]\quad(\mathrm{mod.}\,7)\\
&\quad\equiv1+5R\left(\frac{A-1}{4}\right)+4R\left(\frac{A-1}{100}\right)+6R\left(\frac{A-1}{400}\right)\quad(\mathrm{mod.}\,7).
\end{aligned}
\]

Dies ist das Ergebnis von \textsc{Gauss}. Seine Angaben zu den Jahren von 1601 bis 2000 ergeben sich aus der Tatsache, dass in diesem Zeitraum die Säkularjahre keine Schaltjahre sind und deshalb in der Formel (2) das Glied $Q\left(\frac{A-1601}{400}\right)$, also in der vorletzten Formel das Glied $A+2+6R\left(\frac{A-1}{400}\right)$ weggelassen werden kann.
\begin{center}\textbf{BEMERKUNGEN ZU 3.}\end{center}
\noindent\hspace*{\parindent}Die Goldene Zahl, die Ordnungszahl des Jahres $A$ im 19-jährigen Mondzyklus ist, wie \textsc{Gauss} angibt, $1+R\left(\frac A{19}\right)$ (vgl. auch Werke VI, S. 75).

Die gregorianische Epakte hat für das Jahr $A$ den Wert
\[
E=R\left(\frac{53+11R\left(\dfrac A{19}\right)-M}{30}\right),
\]
\clearpage\HistoricalFoot{XI\textsubscript{1}.}{27}
\noindent wobei
\[
M=R\left(\frac{15+k-Q\left(\dfrac{8k+13}{25}\right)-Q\left(\dfrac k4\right)}{30}\right),\quad k=Q\left(\frac A{100}\right)
\]
\noindent zu nehmen ist. Die gregorianische Ostergrenze (d. h. der Ostervollmond) fällt auf
\[
\text{März }21+R\left(\frac{M+19R\left(\dfrac A{19}\right)}{30}\right);
\]
\clearpage\SourceLeaf{215}\HistoricalHead{210}{L}{CHRONOLOGIE. NACHLASS.}
\noindent wenn sich jedoch der 19. April ergibt, ist stets der 18. zu nehmen, und wenn sich der 18. April ergibt und zugleich $R\left(\frac A{19}\right)>10$ gilt, der 17. April. Der erste Ausnahmefall
\[
R\left(\frac{M+19R\left(\dfrac A{19}\right)}{30}\right)=29
\]
\noindent ist nur möglich, wenn $M$ einen der von \textsc{Gauss} (Werke VI, S. 79) angegebenen 19 Werte
\[
0,\ 2,\ 3,\ 5,\ 6,\ 8,\ 10,\ 11,\ 13,\ 14,\ 16,\ 17,\ 19,\ 21,\ 22,\ 24,\ 25,\ 27,\ 29
\]
\noindent besitzt; der zweite Ausnahmefall
\[
R\left(\frac{M+19R\left(\dfrac A{19}\right)}{30}\right)=28,\quad R\left(\frac A{19}\right)>10
\]
\noindent kann nur eintreten, wenn $M$ einen der von \textsc{Gauss} ebenda angegebenen 8 Werte
\[
2,\ 5,\ 10,\ 13,\ 16,\ 21,\ 24,\ 29
\]
\noindent hat. Setzt man also
\[
R\left(\frac{M+19R\left(\dfrac A{19}\right)}{30}\right)=d,\quad R\left(\frac A{19}\right)=a,
\]
\noindent so ergibt sich die gregorianische Ostergrenze \textls[120]{ausnahmslos} aus der Formel
\[
\text{März }21+d-Q\left(\frac{d+Q\left(\dfrac a{11}\right)}{29}\right).
\]

Für die Jahre 1700 bis 1899 hat $M$ den Wert 23; für diesen Zeitraum ergibt sich also in Übereinstimmung mit der Angabe von \textsc{Gauss} (oben S. 207, Artikel 3)
\[
E=R\left(\frac{11R\left(\dfrac A{19}\right)}{30}\right).
\]
\noindent Da der Wert $M=23$ bei den beiden besprochenen Ausnahmefällen nicht auftritt, wird die Ostergrenze für die Jahre 1700 bis 1899, wie \textsc{Gauss} a. a. O. und auch in seiner ersten Veröffentlichung (Werke VI, S. 75) angibt, durch die Formel
\[
\text{März }21+R\left(\frac{23+19R\left(\dfrac A{19}\right)}{30}\right)=\text{April }18-R\left(\frac{5+11R\left(\dfrac A{19}\right)}{30}\right)
\]
\noindent bestimmt, ohne dass hier eine Korrektur erforderlich wäre.
\begin{flushright}\textsc{Loewy.}\end{flushright}
{\normalsize \begin{center}\rule{.24\textwidth}{.35pt}\end{center}}
\clearpage\endgroup\endgroup

\clearpage\begingroup
\SourceLeaf{216}\NoSourceHead
\begin{center}
[II.]\par\medskip
\large ALLGEMEINE VORSCHRIFTEN ZUR BERECHNUNG DES OSTERTAGES\par
EINES BELIEBIGEN GEGEBENEN JAHRES SOWOHL NACH DEM\par
GREGORIANISCHEN ALS AUCH NACH DEM JULIANISCHEN KALENDER.
\end{center}
\noindent\rule{\textwidth}{0.4pt}
\begin{center}\small
[Handschriftliche Eintragung in \textsc{Christian Wolf}, Elementa matheseos universae, tomus IV. --- Von \textsc{Gauss} 1800 erworben.]
\end{center}
\noindent\rule{\textwidth}{0.4pt}
\begin{center}
\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{|c|c|c|}\hline
Bei der Division & durch & ergebe sich der Rest (der kleinste positive)\\
der Jahreszahl & $19$ & $a$\\
der Jahreszahl & $4$ & $b$\\
der Jahreszahl & $7$ & $c$\\
$19a+M$ & $30$ & $d$\\
$2b+4c+6d+N$ & $7$ & $e$\\\hline
\multicolumn{3}{|c|}{Der Ostertag ist dann der $22+d+e$ März oder der $d+e-9$ April.}\\\hline
\end{tabular}
\end{center}
\begin{center}
Beisp[iel] für $1715$.
\[
\begin{array}{rc}
a&5\\
b&3\\
c&0\\
19a+M&118\\
d&28\\
2b+4c+6d+N&177\\
e&2
\end{array}
\]
Ostern $21$ Apr.
\end{center}
\noindent\hspace*{\parindent}Im julianischen Kalender ist stets $M=15$, $N=6$.
\begin{flushright}$27^{\ast}$\end{flushright}

\clearpage\SourceLeaf{217}\HistoricalHead{212}{L}{CHRONOLOGIE.\quad NACHLASS.}
Im gregorianischen dagegen haben diese Zahlen wenigstens jeweils für hundert Jahre unveränderliche Werte; und zwar ist
\begin{center}\small
\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{rcc|rcc}
Von Einf. d. G. K. bis $1699$ & $M=22$ & $N=2$ & $2300$---$2399$ & $M=26$ & $N=1$\\
$1700$---$1799$ & $23$ & $3$ & $2400$---$2499$ & $25$ & $1$\\
$1800$---$1899$ & $23$ & $4$ & $2500$---$2599$ & $26$ & $2$\\
$1900$---$1999$ & $24$ & $5$ & $2600$---$2699$ & $27$ & $3$\\
$2000$---$2099$ & $24$ & $5$ & $2700$---$2799$ & $27$ & $4$\\
$2100$---$2199$ & $24$ & $6$ & $2800$---$2899$ & $27$ & $4$\\
$2200$---$2299$ & $25$ & $0$ & $2900$---$2999$ & $28$ & $5$
\end{tabular}\par
usw.
\end{center}
\noindent Allgemein findet man im Greg[orianischen] Kalender die Werte von $M$, $N$ für die hundert Jahre von $100k$ bis $100k+99$ auf folgende Weise:
\begin{center}
Man dividiere $k$ durch $\left|\begin{smallmatrix}3\\4\end{smallmatrix}\right|$, und daraus gehe unter Weglassung des Restes der Quotient $\left|\begin{smallmatrix}p\\q\end{smallmatrix}\right|$ hervor; dann ist
\end{center}
\[
\begin{aligned}
M&\equiv15+k-p-q\quad(\text{M[od.]}\ 30)\\
N&\equiv4+k-q\quad(\text{M[od.]}\ 7).
\end{aligned}
\]

\textls[120]{Von diesen Regeln gibt es im Greg. Kal. zwei Ausnahmen.}

1) Sooft die Rechnung den $26^{\mathrm{tum}}$ April als Ostertag ergibt, muss stattdessen der $19^{\mathrm{mus}}$ Apr. genommen werden. ---

Dieser Fall kann nur in Jahrhunderten eintreten, in denen $11(M+1)$, durch $30$ dividiert, einen Rest kleiner als $19$ gibt, nämlich wo $M\equiv0,\allowbreak 2,\allowbreak 3,\allowbreak 5,\allowbreak 6,\allowbreak 8,\allowbreak 10,\allowbreak 11,\allowbreak 13,\allowbreak 14,\allowbreak 16,\allowbreak 17,\allowbreak 19,\allowbreak 21,\allowbreak 22,\allowbreak 24,\allowbreak 25,\allowbreak 27,\allowbreak 29$.

2) Sooft sich $d=28$, $e=6$ ergibt und außerdem $11(M+1)$, durch $30$ dividiert, einen Rest kleiner als $8$ liefert, wird Ostern nicht am $25^{\mathrm{to}}$ April, sondern am $18^{\mathrm{vo}}$ April gefeiert. Dazu muss $M=2,\allowbreak 5,\allowbreak 10,\allowbreak 13,\allowbreak 16,\allowbreak 21,\allowbreak 24,\allowbreak 29$ sein.

\begin{center}\small BEMERKUNGEN.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Die vorliegende Eintragung scheint \textsc{Gauss} erst nach seiner Veröffentlichung \textit{Berechnung des Osterfestes} in der Monatlichen Correspondenz zur Beförderung der Erd- und Himmels-Kunde 2, August 1800, S. 121, Werke VI, S. 73, gemacht zu haben. In der hier vorliegenden Aufzeichnung wird beim zweiten Ausnahmefall bemerkt, dass für die in Frage kommenden $8$ Werte von $M$ der Ausdruck $11(M+1)$, durch $30$ dividiert, einen Rest gibt, der sogar kleiner als $8$ ist, nicht nur, wie es in \textsc{Gauss}' Veröffentlichung heißt,
\clearpage\SourceLeaf{218}\HistoricalHead{213}{R}{BEMERKUNGEN.}
\noindent kleiner als $19$ (siehe Werke VI, S. 79, Z. 12 v. u.); ferner werden hier die Werte von $M$ und $N$ bis zum Jahr $2999$ statt wie dort bis $2499$ angegeben.

In \textsc{Kästners} \textit{Anfangsgründen der angewandten Mathematik} (Der mathematischen Anfangsgründe zweyter Theil), Zweyte Abtheilung, von \textsc{Gauss} 1791 erworben, hat \textsc{Gauss} ebenfalls eine Eintragung über die Bestimmung des Osterfestes gemacht, die aus der Zeit vor der ersten Veröffentlichung zu stammen scheint, wie aus der noch nicht ganz klaren Angabe über die zwei Ausnahmefälle im gregorianischen Kalender hervorgeht. Dagegen ist dort eine andere Bestimmung von $M$ und $N$ angegeben. In seiner ersten Veröffentlichung (Werke VI, S. 78) gibt \textsc{Gauss}, ebenso wie oben S. 212, zur Bestimmung von $M$ und $N$ folgende Vorschrift:
\begin{center}
$\left\{\begin{smallmatrix}M\\N\end{smallmatrix}\right\}$ der Rest, den man erhält, wenn man $\left\{\begin{smallmatrix}15+k-p-q\\4+k-q\end{smallmatrix}\right\}$ durch $\left\{\begin{smallmatrix}30\\7\end{smallmatrix}\right\}$ dividiert,
\end{center}
\noindent dabei ist
\[
p=Q\left(\frac{k}{3}\right),\quad q=Q\left(\frac{k}{4}\right)
\]
\noindent zu nehmen. In der erwähnten Eintragung bei \textsc{Kästner} heißt es:
\begin{quote}\normalsize
»Allgemein von $100k$ bis $100k+99$
\[
\begin{aligned}
k&\equiv p\quad(\text{Mod.}\ 3)\\
&\equiv q\quad(\text{Mod.}\ 4)\\
&\equiv r\quad(\text{Mod.}\ 7)\\
M&\equiv15+\tfrac{5}{12}k+\tfrac{1}{3}p+\tfrac{1}{4}q\quad(\text{Mod.}\ 30)\\
N&\equiv4+2q+6r\quad(\text{Mod.}\ 7)\text{«.}
\end{aligned}
\]
\end{quote}
\noindent\hspace*{\parindent}Bedeuten $Q$ und $R$ Quotient bzw. Rest und bedient man sich der Identitäten
\begingroup\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{align}
k&=3Q\left(\frac{k}{3}\right)+R\left(\frac{k}{3}\right),\tag*{(1)}\\
k&=4Q\left(\frac{k}{4}\right)+R\left(\frac{k}{4}\right),\tag*{(2)}\\
k&=7Q\left(\frac{k}{7}\right)+R\left(\frac{k}{7}\right),\tag*{(3)}
\end{align}
\endgroup
\noindent so ist erstens nach (1) und (2)
\[
\begin{aligned}
15+k-Q\left(\frac{k}{3}\right)-Q\left(\frac{k}{4}\right)
&=15+k-\frac{k-R\left(\frac{k}{3}\right)}{3}-\frac{k-R\left(\frac{k}{4}\right)}{4}\\
&=15+\frac{5}{12}k+\frac{1}{3}R\left(\frac{k}{3}\right)+\frac{1}{4}R\left(\frac{k}{4}\right);
\end{aligned}
\]
\noindent multipliziert man ferner (2) mit $2$ und (3) mit $6$ und addiert, so hat man
\[
8k=8Q\left(\frac{k}{4}\right)+2R\left(\frac{k}{4}\right)+42Q\left(\frac{k}{7}\right)+6R\left(\frac{k}{7}\right)
\]
\noindent oder
\[
k\equiv Q\left(\frac{k}{4}\right)+2R\left(\frac{k}{4}\right)+6R\left(\frac{k}{7}\right)\quad(\text{mod.}\ 7).
\]
\noindent Folglich ist zweitens
\[
4+k-Q\left(\frac{k}{4}\right)\equiv4+2R\left(\frac{k}{4}\right)+6R\left(\frac{k}{7}\right)\quad(\text{mod.}\ 7).
\]
\clearpage\SourceLeaf{219}\HistoricalHead{214}{L}{CHRONOLOGIE.\quad NACHLASS.}
\noindent Hiermit sind beide Aussagen von \textsc{Gauss} als gleichwertig erwiesen; beide gelten nur bis zum Jahr $4200$ (vgl. S. 201 oben).

Zu \textsc{Gauss}' erster Veröffentlichung über das Osterfest (Werke VI, S. 73) ist noch zu bemerken, dass er auf S. 128--129 seines Exemplars der Monatlichen Correspondenz zur Beförderung der Erd- und Himmels-Kunde 2 zwischen dem Text seinem Aufsatz handschriftliche Bemerkungen beigefügt hat. Von diesen hat \textsc{Schering} beim Abdruck des \textsc{Gauss}schen Aufsatzes in den Werken VI, S. 79, Z. 11 die folgende übernommen: »(Z. B. 1609, 1989)«. Bei der letzten Zahl hat sich \textsc{Gauss} verschrieben; die betreffende Jahreszahl ist 1981, wie man sie in Werke VI, S. 85, Z. 15 v. u. richtig angegeben findet. Auch in der erwähnten Eintragung in \textsc{Kästners} \textit{Anfangsgründen} heißt es bei den Ausnahmefällen korrekt:
\begin{center}\normalsize
Dies geschieht zum ersten Mal $\begin{array}{r}1954\\1981,\end{array}$ wo Ostern auf den $\begin{array}{c}18_{\mathrm{ten}}\\19\end{array}$ April fällt.
\end{center}
\noindent\hspace*{\parindent}Ferner hat \textsc{Gauss} in sein Exemplar der Monatlichen Correspondenz bei der Ausnahme II (Werke VI, S. 79, Z. 18) eingetragen:
\begin{center}\normalsize
oder ist $a>10$.
\end{center}
\noindent Dieses einfachere Kriterium anstelle des Restcharakters von $11M+11$ (vgl. oben S. 212) findet sich auch in der \textsc{Gauss}schen Veröffentlichung \textit{Noch etwas über die Bestimmung des Osterfestes} (Werke VI, S. 85, Z. 12 v. u.). Die weiteren \textsc{Gauss}schen Eintragungen an der besprochenen Stelle hat \textsc{Schering} unter der Überschrift »[Handschriftliche Bemerkung]« in die Werke VI, S. 79 unten übernommen; vgl. zu der dort gegebenen Bestimmung von $p$ die \textit{Berichtigung}, oben S. 201, und zu den auf die Zeiträume zwischen Ostern und Michaelis bezüglichen Zählungen \textsc{Franz Goldscheider}, \textit{Über die Gausssche Osterformel} II, Wissenschaftliche Beilage zum Jahresbericht des Luisenstädtischen Realgymnasiums zu Berlin, Ostern 1899, S. 29.
\begin{flushright}\textsc{Loewy.}\end{flushright}
{\normalsize \begin{center}\rule{0.25\textwidth}{0.4pt}\end{center}}
\clearpage\endgroup\endgroup

\clearpage\begingroup\NoSourceHead\SourceLeaf{220}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}
[III.]\par\medskip
\textbf{BERECHNUNG DES NEUMONDS TISRI FÜR JEDES JÜDISCHE JAHR $A$.}\par\medskip
\rule{\textwidth}{.35pt}\par
{\small [Handschriftliche Eintragung in \textsc{Christian Wolf}, Elementa matheseos universae, Band IV. --- Von \textsc{Gauss} 1800 erworben.]}\par
\rule{\textwidth}{.35pt}
\end{center}
\begin{center}[1.]\end{center}
\noindent\hspace*{\parindent}Den Tag des Molad Tohu, also den 7. Oct. des Jahres 953 der julianischen Periode, bezeichnen wir mit 2, den folgenden mit 3 und so weiter bis ins Unendliche. Gefragt ist, auf welchen Tag $x$ der Neumond Tisri des Jahres $A$ fällt.

Lös[ung]. Ergibt die Division der Zahl $7A+13$ durch $19$ den Rest $a$, so gilt
\[
\begin{aligned}
x&=\frac{5604}{25\,920}+\frac{1}{19}(235A-234-a)\times\left(29\frac{13753}{25\,920}\right)\\
&=A\times365\frac{24311}{98\,496}-1\frac{272\,953}{492\,480}a-363\frac{234\,606}{492\,480}.
\end{aligned}
\]
\begin{center}[2.]\end{center}
\noindent\hspace*{\parindent}Auf welchen Tag des julianischen Kalenders fällt der Neumond Tisri des Jahres $A$?

Jahr der christlichen Zeitrechnung $=A-3761$.

Ergibt die Division von $A-1$ durch $4$ den Rest $b$, so ist der gesuchte Tag
\[
A-3761\ \text{Jahr,}\qquad \frac{1}{4}b-\frac{313}{98\,496}A-1\frac{272\,953}{492\,480}a+8\frac{380\,994}{492\,480}\ \text{Octob.}
\]

\clearpage\SourceLeaf{221}\HistoricalHead{216}{L}{CHRONOLOGIE.\quad NACHLASS.}
\begin{center}\small BEMERKUNGEN.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Dieser Ansatz unterscheidet sich in zweierlei Hinsicht von \textsc{Gauss}' \textit{Bestimmung des jüdischen Osterfestes} (Werke VI, S. 80, vgl. auch X\textsubscript{1}, S. 560). Erstens wird statt des bei der Osterberechnung auftretenden Restes der Division von $12A+17$ durch $19$ der für die Rechnung bequemere Rest der Division von $7A+13$ durch $19$ verwendet; man kann dafür den gleichwertigen Rest der Division von $7A-6$ durch $19$ einsetzen. Zweitens bildet hier, was bedeutsamer ist, anstelle des jüdischen Osterfestes --- das \textsc{Gauss} in seiner erwähnten Veröffentlichung wohl nur in Analogie zu seiner früher angegebenen Formel für das christliche Osterfest behandelt hat --- der Neumond Tišri\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Tišri ist der siebte Monat des jüdischen Jahres; gemäß Leviticus Kap. 23, Vers 24 wird (abgesehen von gewissen genau festgelegten Ausnahmen) an seinem Neumond der »Feiertag des Blasens«, das jüdische Neujahrsfest, begangen, mit dessen Beginn die Zählung des neuen Jahres einsetzt.}\endgroup, der das eigentliche Fundament der jüdischen Chronologie ist, den Ausgangspunkt. Hier sollen die beiden von \textsc{Gauss} aufgestellten Ausdrücke bestätigt werden; im Jahresbericht der Deutschen Mathematiker-Vereinigung 26, 1917, S. 304 zeige ich, wie man vom \textsc{Gauss}'schen Ansatz aus zu einer formelmäßigen Bestimmung des jüdischen Neujahrsfestes und des jüdischen Osterfestes gelangen kann.

Der jüdische Kalender hat in jedem Zyklus von $19$ Jahren $7$ Schaltjahre mit je $13$ Monaten, nämlich die Jahre $3,6,8,11,14,17$ und $19$ des Zyklus, während die anderen Jahre aus $12$ Monaten bestehen. Geht man vom Beginn des 9. Jahres eines beliebigen Zyklus, also vom Beginn des Jahres $19Z+9$, wobei $Z$ eine beliebige positive ganze Zahl bezeichnet, jeweils um $8$ volle Jahre zurück, so enthält, wie man sich überzeugen kann, jedes solche achtjährige Intervall stets $3$ Schaltjahre. Nun lässt sich jede positive ganze Zahl $A$ auf eine und nur eine Weise in die Form
\begin{equation}
A=19Z+9-8a\tag*{(1)}
\end{equation}
\noindent bringen, wobei $a$ und $Z$ ganzzahlig sind und $a$ die Ungleichung $0\leqq a<19$ erfüllt. Schreibt man die mit $7$ multiplizierte Gleichung (1) in der Form
\begin{equation}
7A=19(7Z-3a+3)+a+6,\tag*{(1*)}
\end{equation}
\noindent so findet man sofort ihre Lösungen
\begin{equation}
a=R\left(\frac{7A-6}{19}\right)\tag*{(2)}
\end{equation}
\noindent und
\begin{equation}
Z=\frac{Q\left(\frac{7A-6}{19}\right)+3R\left(\frac{7A-6}{19}\right)-3}{7},\tag*{(3)}
\end{equation}
\noindent wobei $Q,R$ den ganzzahligen, nichtnegativen Quotienten beziehungsweise Rest bezeichnen. Aus der Darstellung der positiven ganzen Zahl $A$ in der Form (1) ergibt sich unmittelbar, wie viele Schaltjahre vom Beginn der jüdischen Zeitrechnung, dem Beginn des jüdischen Jahres 1, bis zum Anfang des jüdischen Jahres $A$ vergangen sind. Vom Beginn der jüdischen Zeitrechnung bis zum Beginn des Jahres $19Z+9$ sind $7Z+3$ Schaltjahre vergangen, nämlich $7Z$ Schaltjahre in den $Z$ vollständig abgelaufenen Zyklen und die Schaltjahre 3, 6, 8 aus den acht vergangenen Jahren des $(Z+1)^{\mathrm{ten}}$ Zyklus. Geht man vom Beginn des Jahres $19Z+9$ bis zum Anfang des Jahres $19Z+9-8a$ zurück, so liegen in diesen $a$ achtjährigen Intervallen, die man dabei zurücklegt, nach der obigen Bemerkung $3a$ Schaltjahre. Somit sind vom Beginn der jüdischen Zeitrechnung bis zum Anfang des jüdischen Jahres $A=19Z+9-8a$ insgesamt $7Z+3-3a$ Schaltjahre vergangen; diese Zahl ist nach (3) und (2) gleich $Q\left(\frac{7A-6}{19}\right)$. Die Anzahl der Schaltjahre, die bis zum Beginn des jüdischen Jahres
\clearpage\SourceLeaf{222}\HistoricalHead{217}{R}{BEMERKUNGEN.}\HistoricalFoot{XI\textsubscript{1}.}{28}
\noindent $A$ vergangen sind, ist daher gleich der größten in $\dfrac{7A-6}{19}$ enthaltenen ganzen Zahl $Q\left(\dfrac{7A-6}{19}\right)$.

Die bis zum Beginn des Jahres $A$ vergangenen $A-1$ Jahre enthalten $12(A-1)+Q\left(\frac{7A-6}{19}\right)$ Monate, nämlich erstens $12(A-1)$ reguläre Monate und zweitens $Q\left(\frac{7A-6}{19}\right)$ Schaltmonate.

Nach den Gleichungen (3) und (2) ist
\begin{equation}
12(A-1)+Q\left(\frac{7A-6}{19}\right)=12(A-1)+7Z+3-3a.\tag*{(4)}
\end{equation}
\noindent Nun ist nach der Gleichung (1*)
\[
7Z+3-3a=\frac{7A-a-6}{19};
\]
\noindent folglich ergibt sich für den Ausdruck (4)
\[
\begin{aligned}
12(A-1)+\frac{7A-a-6}{19}
&=\frac{1}{19}[12\mathbin{.}19(A-1)+7A-a-6]\\
&=\frac{1}{19}(235A-234-a).
\end{aligned}
\]

Nach jüdischer Annahme fiel der Neumond Tišri des Jahres 1, der Molad Tohu\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Im Hebräischen bedeutet \textls[120]{Molad} so viel wie Geburt, hier insbesondere das Erscheinen des Mondlichts, also \textls[120]{Neumond}, und \textls[120]{Tohu} so viel wie \textls[120]{wüst} in Bezug auf die Schöpfung, vgl. Genesis Kap. 1, Vers 2. Molad Tohu ist der Neumond der Schöpfung, der Ausgangspunkt der jüdischen Zeitrechnung.}\endgroup, auf einen Montag, und zwar trat er $5\frac{204}{1080}$ Stunden $=\frac{5604}{25920}$ Tage nach Beginn des betreffenden Montags ein; als Tagesanfang gilt hierbei nach jüdischer Zählung 6 Uhr abends, also ein um 6 Stunden früherer Zeitpunkt als nach christlicher Rechnung. Da der jüdische Monat $29\frac{13753}{25920}$ Tage hat, sind seit Beginn des Tages, an dem der Molad Tohu stattfand, wie \textsc{Gauss} angibt,
\begin{equation}
\begin{aligned}
&\frac{5604}{25920}+\frac{1}{19}(235A-234-a)\mathbin{.}\left(29\frac{13753}{25920}\right)\\
&\qquad=365\frac{24311}{98496}A-1\frac{272953}{492480}a-363\frac{234606}{492480}
\end{aligned}\tag*{(5)}
\end{equation}
\noindent Tage vergangen. Dabei gilt als Tagesbeginn für den Molad Tohu, der auf den 7. Oktober 3761 v. Chr.\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Das Jahr 1 der sogenannten julianischen Periode ist das 4713. v. Chr., sodass die von \textsc{Gauss} oben auf S. 215 gemachte Angabe »des Jahres 953 der julianischen Periode« auf das Jahr $4714-953=3761$ v. Chr. hinausläuft.}\endgroup\ fiel, nach jüdischer Rechnung der vorhergehende Sonntag um 6 Uhr abends.

\textls[120]{Man setze den Ausdruck (5) gleich $x+\xi$, wobei $x$ den ganzzahligen Teil bezeichnet und $\xi$ der positive echte Bruch ist.} Nummeriert man dann den Samstag, den 5. Oktober 3761 v. Chr., mit 0, den folgenden Sonntag mit 1, den Montag, den Tag des Molad Tohu, mit 2, den folgenden Dienstag mit 3 usw., so erhält der Neumond Tišri des Jahres $A$ die Nummer $x+2$. Die \textsc{Gauss}'sche Angabe zur Nummerierung ist also entsprechend zu ändern.

Um das Datum zu bestimmen, auf das der Neumond Tišri des jüdischen Jahres $A$ fällt, verfahren wir folgendermaßen: Wie wir gesehen haben, fällt dieser Neumond auf den $(x+2)^{\mathrm{ten}}$ Tag nach dem 5. Oktober 3761 v. Chr., d. h. auf den $(x+7)^{\mathrm{ten}}$ Tag nach dem 0. Oktober 3761 v. Chr. Er falle nun $A-1$ julianische Jahre und $t$ Tage nach dem 0. Oktober 3761 v. Chr., wobei $t$ eine negative Zahl ist, wenn der Neumond Tišri vor dem 0. Oktober eintritt. Die $A-1$ julianischen Jahre haben $Q\left(\frac{A-1}{4}\right)$ Schalttage; denn das julianische Jahr 3761 v. Chr., von dessen 0. Oktober an gezählt werden soll, ist als
\clearpage\SourceLeaf{223}\HistoricalHead{218}{L}{CHRONOLOGIE.\quad NACHLASS.}
\noindent Schaltjahr anzusehen, dessen Schalttag bereits vorüber ist. Auf dieses Jahr folgen die Schaltjahre immer in vierjährigen Abständen, sodass das erste von ihnen nach Ablauf von $A-1=4$ julianischen Jahren zu berücksichtigen ist. Die betreffenden $A-1$ julianischen Jahre enthalten daher
\[
365(A-1)+Q\left(\frac{A-1}{4}\right)=365\frac{1}{4}(A-1)-\frac{1}{4}R\left(\frac{A-1}{4}\right)
\]
\noindent Tage; denn es gilt
\[
A-1=4Q\left(\frac{A-1}{4}\right)+R\left(\frac{A-1}{4}\right).
\]
\noindent Somit fällt der Neumond Tišri des Jahres $A$ genau
\[
t+365\frac{1}{4}(A-1)-\frac{1}{4}R\left(\frac{A-1}{4}\right)
\]
\noindent Tage nach dem 0. Oktober 3761 v. Chr. Da er aber, wie oben gezeigt, $x+7$ Tage nach dem genannten Termin fällt, ergibt sich die Gleichung
\[
t+365\frac{1}{4}(A-1)-\frac{1}{4}R\left(\frac{A-1}{4}\right)=x+7
\]
\noindent oder
\begin{equation}
t=x+7-365\frac{1}{4}(A-1)+\frac{1}{4}R\left(\frac{A-1}{4}\right).\tag*{(6)}
\end{equation}
\noindent Addiert man in (6) auf beiden Seiten $\xi$ und ersetzt auf der rechten Seite $x+\xi$ durch seinen Wert aus (5), so ergibt sich
\begin{equation}
\begin{aligned}
t+\xi={}&365\frac{24311}{98496}A-1\frac{272953}{492480}a-363\frac{234606}{492480}\\
&+7-365\frac{1}{4}(A-1)+\frac{1}{4}R\left(\frac{A-1}{4}\right)
\end{aligned}\tag*{(7)}
\end{equation}
\noindent oder
\begin{equation}
t+\xi=\frac{1}{4}R\left(\frac{A-1}{4}\right)-\frac{313}{98496}A-1\frac{272953}{492480}a+8\frac{380994}{492480}\text{\textsuperscript{*)}}.\tag*{(7*)}
\end{equation}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) Multipliziert man rechts vom Gleichheitszeichen Zähler und Nenner des Koeffizienten von $A$ mit 5, so sieht man, dass $t+\xi$ auf den Nenner $492480=19\mathbin{.}24\mathbin{.}1080$ gebracht werden kann. Für die Durchführung und Überprüfung der Rechnung ist es aber wichtig, dass sich $\xi$ stets als echter Bruch mit dem Nenner $25920=24\mathbin{.}1080$ schreiben lässt. $\xi$ lässt sich nämlich auch als der echte Bruch des Ausdrucks definieren, der in (5) links vom Gleichheitszeichen steht und bei dem $\dfrac{235A-234-a}{19}$ als Anzahl der bis zum Beginn des Jahres $A$ verstrichenen Monate eine ganze Zahl ist.}\endgroup
\noindent Somit ist $t$ der ganzzahlige Teil und $\xi$ der positive echte Bruch des Ausdrucks, der auf der rechten Seite von (7*) steht. Dieses Resultat, wonach also der Neumond Tišri des jüdischen Jahres $A$ auf den $t^{\mathrm{ten}}$ julianischen Oktober des Jahres $A-3761$ n. Chr. fällt, stimmt mit der Angabe von \textsc{Gauss} überein. Ist $t$ gleich null oder negativ, so entspricht der $t^{\mathrm{te}}$ julianische Oktober dem $(30+t)^{\mathrm{ten}}$ julianischen September.
\begin{flushright}\textsc{Loewy.}\end{flushright}
{\normalsize \begin{center}\rule{.25\textwidth}{.35pt}\end{center}}
\clearpage\endgroup\endgroup

\clearpage\begingroup\NoSourceHead\pdfbookmark[0]{THEORETISCHE ASTRONOMIE. NACHTRÄGE ZU DEN BÄNDEN VI UND VII.}{de-div-224-0}\hypertarget{de-div-224-0}{}\zlabel{de-div-224-0}\SourceLeaf{224}
\vspace*{.22\textheight}
\begin{center}
{\Large THEORETISCHE ASTRONOMIE.}\par\vspace{1.6em}
NACHTRÄGE ZU DEN BÄNDEN VI UND VII.
\end{center}
\fancyfoot[R]{\small 28\textsuperscript{*}}
\clearpage\endgroup

\GaussNewcommand{\AstNode}{\mathord{\vcenter{\hbox{\begin{tikzpicture}[x=1ex,y=1ex,line width=.06ex]
\draw (-.27,.03) circle (.135);
\draw (.27,.03) circle (.135);
\draw (-.19,.14) .. controls (-.55,.78) and (.55,.78) .. (.19,.14);
\end{tikzpicture}}}}}
\clearpage\begingroup\NoSourceHead\SourceLeaf{226}
\begin{center}
{\Large ELLIPTISCHE BAHNBESTIMMUNG.}\par\vspace{1.2em}
{\large\textls[140]{NACHLASS.}}\par\vspace{1.2em}
[I.]
\end{center}
\noindent{\small [S. 1]}
\begin{center}
BESTIMMUNG DER BAHNEN DER HIMMELSKÖRPER.
\end{center}
\noindent\rule{\linewidth}{.35pt}\par
\noindent{\small [Aus Handbuch 16, Bb, Den astronomischen Wissenschaften gewidmet, November 1801, S. 1—8.]}
\par\noindent\rule{\linewidth}{.35pt}
\begin{center}
[1.]\par\medskip
\textls[100]{Bedeutung der hier vorkommenden Zeichen.}
\end{center}
\noindent\begin{minipage}[t]{.48\linewidth}
\small\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}l@{\quad}p{.77\linewidth}@{}}
$\alpha$ .\,.\,. & Geozentrische Länge des Himmelskörpers\\
$\delta$ .\,.\,. & Geozentrische Breite\\
$\Theta$ .\,.\,. & Tangens der Breite\\
$\Delta$ .\,.\,. & Projizierter Abstand von der Erde\\
$\lambda$ .\,.\,. & Heliozentrische Länge\\
$\beta$ .\,.\,. & Heliozentrische Breite\\
$\vartheta$ .\,.\,. & Tangens dieser Breite\\
$\rho$ .\,.\,. & Projizierter Abstand von der Sonne\\
$r$ .\,.\,. & Wahrer Abstand von der Sonne
\end{tabular}
\end{minipage}\hfill\vrule width .35pt\hfill
\begin{minipage}[t]{.48\linewidth}
\small\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}l@{\quad}p{.77\linewidth}@{}}
$t$ .\,.\,. & Zeit der Beobachtung\\
$v$ .\,.\,. & Länge in der Bahn\\
$M$ .\,.\,. & Wahre Anomalie [\textsuperscript{*})]\\
$E$ .\,.\,. & Exzentrische Anomalie [\textsuperscript{*})]\\
$N$ .\,.\,. & Mittlere Anomalie [\textsuperscript{*})]\\
$u$ .\,.\,. & Mittlere Länge\\
$R$ .\,.\,. & Abstand der Sonne von der Erde\\
$V$ .\,.\,. & Wahre Länge der Sonne\\
$U$ .\,.\,. & Mittlere Länge der Sonne.
\end{tabular}
\end{minipage}
\par\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*}) Vom Aphel aus gezählt.]}\endgroup
\clearpage
\HistoricalHead{222}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}\SourceLeaf{227}
Dieselben Zeichen mit Strichen haben für andere Beobachtungen ähnliche Bedeutungen.

\medskip\noindent\begin{minipage}[c]{.54\linewidth}
\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}l@{\quad}p{.78\linewidth}@{}}
$\AstNode$ .\,.\,. & Länge des aufsteigenden Knotens\\
$i$ .\,.\,. & Neigung der Bahn\\
$g$ .\,.\,. & Tangens dieser Neigung\\
$\omega$ .\,.\,. & Position des Aphels\\
$e$ .\,.\,. & Exzentrizität\\
$\varphi$ .\,.\,. & Winkel, dessen Sinus $=e$ ist\\
$a$ .\,.\,. & Große Halbachse\\
$b$ .\,.\,. & Kleine Halbachse\\
$p$ .\,.\,. & Halbparameter
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[c]{.42\linewidth}
\setlength{\parindent}{1.2em}
Anm. Die Längen sind sämtlich siderisch, das heißt, sie werden von einem festen, ansonsten beliebig gewählten Punkt am Himmel aus gezählt.
\end{minipage}
\clearpage\endgroup

\clearpage\begingroup\HistoricalHead{222}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent{\small [S. 2]}
\begin{center}
[2.]\par\medskip
\textls[100]{Formeln zur ersten Näherung aus drei Beobachtungen.}
\end{center}
\begin{equation}
\begin{aligned}
\frac{R'}{\Delta'}\left(1-\frac{R^{\prime3}}{r^{\prime3}}\right)&={}\\
&\frac{\Theta\sin(\alpha''-\alpha')-\Theta'\sin(\alpha''-\alpha)+\Theta''\sin(\alpha'-\alpha)}
{\frac12(U'-U)(U''-U')\{\Theta''\sin(V'-\alpha)-\Theta\sin(V'-\alpha'')\}}
\text{[\textsuperscript{*})]},
\end{aligned}\tag*{I.}
\end{equation}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*}) Vgl. Werke VI, S. 159.]}\endgroup
\begin{equation}
\begin{aligned}
\text{genau}\quad\left[\frac{1}{\Delta'R'R'}\left(1-\frac{R^{\prime3}}{r^{\prime3}}\right)\right]&={}\\
&\frac{d\alpha' dd\Theta'-d\Theta' dd\alpha'+\Theta'd\alpha^{\prime3}}
{dU^2\{\Theta'\cos(V'-\alpha')d\alpha'+\sin(V'-\alpha')d\Theta'\}}.
\end{aligned}\tag*{[a.]}
\end{equation}

Hat man nach dieser Formel $\dfrac{R'}{\Delta'}\left(1-\dfrac{R^{\prime3}}{r^{\prime3}}\right)$ bestimmt, so findet man daraus leicht durch Kombination mit der Gleichung
\[
\frac{r'}{\Delta'}=\surd\left(1+\Theta'\Theta'+\frac{R'R'}{\Delta'\Delta'}-2\frac{R'}{\Delta'}\cos(V'-\alpha')\right)
\]
\noindent mit wenigen Versuchen einen Näherungswert für $\Delta'$.
\begin{equation}
\begin{aligned}
\frac{\Delta''}{\Delta}
&=\frac{\Theta'\sin(V'-\alpha)-\Theta\sin(V'-\alpha')}
{\Theta''\sin(V'-\alpha')-\Theta'\sin(V'-\alpha'')}
\mathbin{.}\frac{t''-t'}{t'-t}\\
&=\frac{\dfrac{\sin(V'-\alpha)}{\sin(V'-\alpha')}-\dfrac{\Theta}{\Theta'}}
{\dfrac{\Theta''}{\Theta'}-\dfrac{\sin(V'-\alpha'')}{\sin(V'-\alpha')}}
\mathbin{.}\frac{t''-t'}{t'-t}\text{[\textsuperscript{**})]}.
\end{aligned}\tag*{II.}
\end{equation}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) Vgl. Werke VI, S. 157.]}\endgroup
\noindent Völlig genau ist
\begin{equation}
\begin{aligned}
\frac{2d\Delta'}{\Delta'}&={}\\
&-\frac{\Theta'dd\alpha'\cos(V'-\alpha')+(\Theta'd\alpha^{\prime2}+dd\Theta')\sin(V'-\alpha')}
{\Theta'd\alpha'\cos(V'-\alpha')+d\Theta'\mathbin{.}\sin(V'-\alpha')}.
\end{aligned}\tag*{[b.]}
\end{equation}

Zur ersten Formel ist noch zu bemerken, dass $U'-U$ und
\par\clearpage
\HistoricalHead{223}{R}{BESTIMMUNG DER BAHNEN DER HIMMELSKÖRPER.}\SourceLeaf{228}
\begingroup\raggedright\noindent $U''-U'$ im Bogenmaß ausgedrückt werden müssen; dann gilt $\log(\text{mot. med. }\odot\text{ diurn.})=8{,}2355820.792$\textup{[\textsuperscript{*})]}.\par\endgroup
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*})] Wenn man auch die Erdmasse berücksichtigt, muss man für den Logarithmus der täglichen Bewegung des Planeten bei mittlerer Entfernung ansetzen: $8{,}2355814.21\mathbin{.}[A^{\frac32}:a^{\frac32}$, wobei wie auch im Folgenden $A$ die große Halbachse der Erdbahn bezeichnet].}\endgroup

Nachdem man nun $\Delta'$ und $\dfrac{\Delta''}{\Delta}$ bestimmt hat, kann man mit hinreichender Genauigkeit für die erste Näherung
\[
\begin{aligned}
\log\Delta&=\log\Delta'-\frac{t'-t}{t''-t}\log\frac{\Delta''}{\Delta},\\
\log\Delta''&=\log\Delta'+\frac{t''-t'}{t''-t}\log\frac{\Delta''}{\Delta}
\end{aligned}
\]
\noindent setzen.

Ist die Neigung der Bahn sehr gering, so sind die obigen Gleichungen unbrauchbar; die beobachtete Länge, ihre Änderung und deren Zu- oder Abnahme ergeben dann nur die folgende Gleichung:
\begin{equation}
0=2\frac{d\Delta}{dU}\frac{d\alpha}{dU}+\Delta\frac{d^2\alpha}{dU^2}
+R\left(\frac{A^3}{R^3}-\frac{A^3}{r^3}\right)\sin(V-\alpha).
\tag*{[c.]}
\end{equation}
\noindent [Im Übrigen ist:]
\begin{equation}
\begin{aligned}
0={}&\Theta\mathbin{.}\Delta\mathbin{.}\frac{d\alpha^2}{dU^2}
+2\frac{d\Delta}{dU}\frac{d\Theta}{dU}+\Delta\frac{d^2\Theta}{dU^2}\\
&-R\Theta\left(\frac{A^3}{R^3}-\frac{A^3}{r^3}\right)\cos(V-\alpha).
\end{aligned}\tag*{[d.]}
\end{equation}
\clearpage\endgroup

\clearpage\begingroup\HistoricalHead{223}{R}{BESTIMMUNG DER BAHNEN DER HIMMELSKÖRPER.}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent{\small [S. 3]}
\begin{center}
[3.]\par\medskip
\textls[100]{Anweisungen zur Berechnung der Bahnelemente aus zwei geozentrischen Positionen, der dazwischenliegenden Zeitspanne und den zugehörigen Abständen}\textup{[\textsuperscript{**})]}.
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) Vgl. Theoria motus, art. 124, Werke VII, 1906, S. 165.]}\endgroup
\[
\rho=\surd\{RR+\Delta\Delta-2R\Delta\cos(V-\alpha)\}.
\]
\noindent Ganz allgemein
\[
\left\{\begin{aligned}
\Delta\sin\alpha-R\sin V&=\rho\sin\lambda\\
\Delta\cos\alpha-R\cos V&=\rho\cos\lambda
\end{aligned}\right\};
\]
\noindent folglich
\begin{equation}
\left\{\begin{aligned}
\Delta\sin(V-\alpha)&=\rho\sin(V-\lambda)\\
\Delta\cos(V-\alpha)-R&=\rho\cos(V-\lambda)
\end{aligned}\right\},\tag*{I.}
\end{equation}
\begin{equation}
\left\{\begin{aligned}
R\sin(V-\alpha)&=\rho\sin(\alpha-\lambda)\\
R\cos(V-\alpha)-\Delta&=-\rho\cos(\alpha-\lambda)
\end{aligned}\right\},\tag*{II.}
\end{equation}
\begin{equation}
\left\{\begin{aligned}
(\Delta+R)\sin\tfrac12(V-\alpha)&=\rho\sin\{\tfrac12(V+\alpha)-\lambda\}\\
(\Delta-R)\cos\tfrac12(V-\alpha)&=\rho\cos\{\tfrac12(V+\alpha)-\lambda\}
\end{aligned}\right\}\tag*{III.}
\end{equation}
\clearpage
\HistoricalHead{224}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}\SourceLeaf{229}
\[
r=\rho\sec\beta,\qquad
\vartheta=\operatorname{tang}\beta=\frac{\Delta}{\rho}\operatorname{tang}\delta=\frac{\Delta\Theta}{\rho}.
\]
\noindent Allgemein [$\vartheta=g\sin(\lambda-\AstNode)$, also]
\[
\left\{\begin{aligned}
\vartheta'\sin\lambda-\vartheta\sin\lambda'&=g\sin(\lambda'-\lambda)\sin\AstNode\\
\vartheta'\cos\lambda-\vartheta\cos\lambda'&=g\sin(\lambda'-\lambda)\cos\AstNode
\end{aligned}\right\}
\]
\[
g\sin(\lambda'-\lambda)=\surd\bigl(\vartheta\vartheta+\vartheta'\vartheta'-2\vartheta\vartheta'\cos(\lambda'-\lambda),
\]
\noindent folglich
\begin{equation}
\left\{\begin{aligned}
\vartheta\sin(\lambda'-\lambda)&=g\sin(\lambda'-\lambda)\sin(\lambda-\AstNode)\\
\vartheta'-\vartheta\cos(\lambda'-\lambda)&=g\sin(\lambda'-\lambda)\cos(\lambda-\AstNode)
\end{aligned}\right\},\tag*{I.}
\end{equation}
\begin{equation}
\left\{\begin{aligned}
\vartheta'\sin(\lambda'-\lambda)&=g\sin(\lambda'-\lambda)\sin(\lambda'-\AstNode)\\
\vartheta'\cos(\lambda'-\lambda)-\vartheta&=g\sin(\lambda'-\lambda)\cos(\lambda'-\AstNode)
\end{aligned}\right\},\tag*{II.}
\end{equation}
\begin{equation}
\begin{aligned}
(\vartheta'+\vartheta):2\cos\tfrac12(\lambda'-\lambda)&=g\sin\bigl(\tfrac12(\lambda+\lambda')-\AstNode\bigr),\\
(\vartheta'-\vartheta):2\sin\tfrac12(\lambda'-\lambda)&=g\cos\bigl(\tfrac12(\lambda+\lambda')-\AstNode\bigr),
\end{aligned}\tag*{III.}
\end{equation}
\[
\begin{aligned}
\operatorname{tang}(v-\AstNode)&=\frac{\operatorname{tang}(\lambda-\AstNode)}{\cos i},\\
\cos(v-\AstNode)&=\cos(\lambda-\AstNode)\cos\beta,\\
\sin(v-\AstNode)&=\frac{\sin\beta}{\sin i},
\end{aligned}
\]
\[
\operatorname{tang}(v'-v)=\sec i\mathbin{.}\frac{\sin(\lambda'-\lambda)}{\cos(\lambda'-\lambda)+\vartheta\vartheta'}.
\]

Dadurch erhält man also die beiden Positionen in der Bahn und zugleich die wahren Abstände von der Sonne [sowie die Länge des aufsteigenden Knotens und die Neigung der Bahn].
\clearpage\endgroup

\clearpage\begingroup\HistoricalHead{224}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\noindent{\small [S. 4]}
\begin{center}[4.]\end{center}
\noindent\hspace*{\parindent}Um aus diesen Daten die Bahn zu bestimmen, verwendet man das Verfahren des falschen Ansatzes, indem man für den h[alben] Parameter, die Exzentrizität oder das Aphel einen möglichst genauen Wert voraussetzt, daraus die [übrigen] Bahnelemente und dann die Zeit von der ersten bis zur zweiten Beobachtung ableitet und diese mit der gegebenen Zwischenzeit vergleicht. Um aber bei der ersten Annahme nicht zu weit vom wahren Wert abzuweichen, weisen wir darauf hin, dass $\surd p=\frac12(rr+r'r')\frac{v'-v}{U'-U}$ ziemlich genau gilt. Einen noch genaueren Wert für $p$ erhält man, wenn man aus dem ersten Näherungswert die Größe $\mathfrak{R}$ mithilfe der Formel
\[
\frac{1}{\mathfrak{R}}=
\frac{\frac12\left(\frac1r+\frac1{r'}\right)}{\cos\frac12(v'-v)}
-\frac{2\sin\frac14(v'-v)^2}{p\cos\frac12(v'-v)}
\]
\clearpage
\HistoricalHead{225}{R}{BESTIMMUNG DER BAHNEN DER HIMMELSKÖRPER.}\SourceLeaf{230}
\noindent oder
\[
\frac1{\mathfrak{R}}=\frac12\left(\frac1r+\frac1{r'}\right)
+\left(\frac12\left(\frac1r+\frac1{r'}\right)-\frac1p\right)
\frac{2\sin\frac14(v'-v)^2}{\cos\frac12(v'-v)}
\]
\noindent bestimmt u[nd] dann die Formel $\surd p=\frac16(rr+r'r'+4\mathfrak{R}\mathfrak{R})\frac{v'-v}{U'-U}$ verwendet\textup{[\textsuperscript{*})]}, was man auch leicht mehrmals wiederholen kann. Auf diese Weise erhält man gewöhnlich, wenn die Zwischenzeit nicht zu groß ist, einen so genauen Wert für $p$, dass die folgende Rechnung eher seiner Bestätigung als seiner Verbesserung dienen wird\textup{[\textsuperscript{**})]}.
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*}) Vgl. Werke VI, S. 161—162, ferner Theoria motus, art. 86, Werke VII, 1906, S. 109 und die Schlussworte des art. 84, a. a. O. S. 108.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) S. 8] Es sei $\dfrac{r'}r=\operatorname{tg}(45^{0}+\varphi)$, so dass
\[
\begin{gathered}
\frac1{rr}+\frac1{r'r'}=\frac2{rr'\cos2\varphi},\qquad
\frac1r+\frac1{r'}=\frac{2\cos\varphi}{\surd(rr'\cos2\varphi)};\\
\frac1r-\frac1{r'}=\frac{2\sin\varphi}{\surd(rr'\cos2\varphi)},\qquad v'-v=\delta,
\end{gathered}
\]
so ist
\[
\frac1{\mathfrak{R}}=
\frac{\cos\varphi\left(1-\dfrac{2\sin\frac14\delta^2}{p\cos\varphi}\surd(rr'\cos2\varphi)\right)}
{\cos\frac12\delta\surd(rr'\cos2\varphi)}
\]
und
\[
\begin{aligned}
\text{mot. m. }\odot\mathbin{.}\surd p&=\frac16\delta(rr+r'r'+4\mathfrak{R}\mathfrak{R})\\
&=\frac{\delta rr'}{\cos2\varphi}\left\{\frac13+\frac23
\left(\frac{\cos\frac12\delta\cos2\varphi}
{\cos\varphi\left(1-\dfrac{2\sin\frac14\delta^2}{p\cos\varphi}\surd(rr'\cos2\varphi)\right)}\right)^2\right\}
\end{aligned}
\]
oder näherungsweise [$m=\text{mot. m. }\odot$ gesetzt]
\[
p=\left(\frac{rr'\delta}{m}\right)^2\mathord{{}^{3}\!\surd}
\left\{\cos2\varphi^2\left(
\frac{\cos\frac12\delta}
{\cos\varphi\left(1-\dfrac{2\sin\frac14\delta^2}{p\cos\varphi}\surd(rr'\cos2\varphi)\right)}
\right)^8\right\}.
\]
}\endgroup
\begin{center}
\textls[100]{I. Bestimmung der Bahn, wenn $p$ als bekannt vorausgesetzt wird}\textup{[\textsuperscript{***})]}.
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{***}) Vgl. Werke VI, S. 161 und Theoria motus, art. 79, Werke VII, 1906, S. 102.]}\endgroup
\[
\left\{\begin{aligned}
\cos v\mathbin{.}\left(1-\frac p{r'}\right)-\cos v'\mathbin{.}\left(1-\frac pr\right)
&=e\sin(v'-v)\mathbin{.}\sin\omega\\
\sin v'\mathbin{.}\left(1-\frac pr\right)-\sin v\mathbin{.}\left(1-\frac p{r'}\right)
&=e\sin(v'-v)\mathbin{.}\cos\omega
\end{aligned}\right\},
\]
\[
\begin{aligned}
e\sin(v'-v)=\surd\Bigl\{&\left(1-\frac pr\right)^2+\left(1-\frac p{r'}\right)^2\\
&-2\left(1-\frac pr\right)\left(1-\frac p{r'}\right)\cos(v'-v)\Bigr\},
\end{aligned}
\]
\[
\left\{\begin{aligned}
\left(1-\frac pr\right)\cos(v'-v)-\left(1-\frac p{r'}\right)
&=e\sin(v'-v)\mathbin{.}\sin(v-\omega)\\
\left(1-\frac pr\right)\sin(v'-v)
&=e\sin(v'-v)\mathbin{.}\cos(v-\omega)
\end{aligned}\right\},
\]
\HistoricalFoot{XI\textsubscript{1}.}{29}
\clearpage
\HistoricalHead{226}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}\SourceLeaf{231}
\[
\left\{\begin{aligned}
\left(1-\frac pr\right)-\left(1-\frac p{r'}\right)\cos(v'-v)
&=e\sin(v'-v)\mathbin{.}\sin(v'-\omega)\\
\left(1-\frac p{r'}\right)\sin(v'-v)
&=e\sin(v'-v)\mathbin{.}\cos(v'-\omega)
\end{aligned}\right\},
\]
\[
\frac{\dfrac p{r'}-\dfrac pr}{2\sin\frac12(v'-v)}=e\sin\bigl(\tfrac12(v'+v)-\omega\bigr),
\]
\[
\frac{2-\dfrac pr-\dfrac p{r'}}{2\cos\frac12(v'-v)}=e\cos\bigl(\tfrac12(v'+v)-\omega\bigr).
\]
\begin{center}
\textls[100]{II. Bestimmung der Bahn, wenn man $e$ [oder $\omega$] als bekannt voraussetzt}\textup{[\textsuperscript{*})]}.
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*}) Vgl. Werke VI, S. 160—161 und Theoria motus, art. 80—81, Werke VII, 1906, S. 103.]}\endgroup
\noindent\hspace*{\parindent}Allgemein. Man setze
\[
\begin{aligned}
e(r'\sin v'-r\sin v)&=k\sin\zeta,\\
e(r'\cos v'-r\cos v)&=k\cos\zeta,
\end{aligned}
\]
\noindent so ist $r'-r=k\cos(\omega-\zeta)$\textup{[\textsuperscript{**})]}.
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) $\zeta$ hat hier eine andere Bedeutung als in den folgenden Zeilen.]}\endgroup
\par\noindent Setzt man daher
\[
\begin{aligned}
e(r'+r)\sin\tfrac12(v'-v)&=k\sin\zeta,\\
e(r'-r)\cos\tfrac12(v'-v)&=k\cos\zeta,
\end{aligned}
\]
\noindent so ergibt sich $r'-r=k\cos\bigl(\omega-\zeta-\tfrac12(v'+v)\bigr)$.
\par\noindent Also
\[
\operatorname{tang}\zeta=\frac{r'+r}{r'-r}\operatorname{tang}\tfrac12(v'-v),
\]
\[
\cos\bigl(\omega-\zeta-\tfrac12(v'+v)\bigr)=\frac{\cos\zeta}{e\cos\frac12(v'-v)}.
\]
\noindent{\small [S. 5]}\par
\noindent Genau diese Formel wendet man auch an, wenn man $\omega$ als bekannt voraussetzt. Ferner gilt dann
\[
p=-\frac{2e\operatorname{tang}\zeta\cos\frac12(v'-v)\sin\bigl(\frac12(v'+v)-\omega\bigr)}
{\dfrac1r+\dfrac1{r'}}\text{[\textsuperscript{***})]}.
\]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{***})] Nenner $=\dfrac{2\cos\psi}{\surd(rr'\cos2\psi)}$, wenn man $\dfrac r{r'}=\operatorname{tg}(45^{0}\pm\psi)$ setzt.}\endgroup
\clearpage
\HistoricalHead{227}{R}{BESTIMMUNG DER BAHNEN DER HIMMELSKÖRPER.}\SourceLeaf{232}
\begin{center}
\textls[100]{III. Bestimmung der mittleren Anomalie aus der wahren und Bestimmung der Zeit.}
\end{center}
\[
\operatorname{tang}\tfrac12E=\operatorname{tang}\tfrac12M\mathbin{.}\operatorname{tang}(\tfrac12\varphi+45^{0}),
\]
\[
\begin{aligned}
\sin E&=\frac rb\sin M,\\
\cos E&=\frac ra\cos M-e=\frac{\cos M-e}{1-e\cos M},
\end{aligned}
\]
\[
\operatorname{cotang}\tfrac12(E-M)=\frac{\operatorname{cotang}\frac12\varphi}{\sin M}-\operatorname{cotang}M,
\]
\[
\sin(E-M)=\frac{er}{p}\sin M\mathbin{.}(1-\cos M\mathbin{.}\operatorname{tang}\tfrac12\varphi),
\]
\[
\sin\tfrac12(E-M)=\sin M\mathbin{.}\sin\tfrac12\varphi\surd\frac rp=\sin E\sin\tfrac12\varphi\surd\frac ar,
\]
\[
\sin\tfrac12(E+M)=\sin M\mathbin{.}\cos\tfrac12\varphi\surd\frac rp.
\]
\begin{center}\rule{.18\linewidth}{.35pt}\end{center}
\[
\sin(E'-E)=\frac{rr'}{ab}\sin(M'-M)-e\sin E'+e\sin E,
\]
\[
\sin\tfrac12(E'-E)^2=\frac{rr'}{bb}\sin\tfrac12(M'-M)^2,
\]
\[
\begin{aligned}
&\cos\tfrac12(E'-E)\cos\tfrac12(M'-M)
+\frac{\sin\frac12(E'-E)\sin\frac12(M'-M)}{\surd(1-ee)}\\
&\hspace{5em}=\frac{\surd\dfrac{r'}r+\surd\dfrac r{r'}}2,
\end{aligned}
\]
\[
\frac{\sin\frac12(E'+E)}{\sin\frac12(E'-E)}=\frac{\sin\frac12(M'+M)}{\sin\frac12(M'-M)}.
\]
\begin{center}\rule{.18\linewidth}{.35pt}\end{center}
\[
N=E+e\sin E;\qquad
\]
\[
N-M=2\operatorname{Arc}\sin\left\{\sin M\sin\tfrac12\varphi\surd\frac rp\right\}+\sin\varphi\sin M\mathbin{.}\frac rb.
\]
\noindent Zeit von der ersten bis zur zweiten Beobachtung $=\dfrac{a^{\frac32}(N'-N)}{\text{mot. diurn. }\odot\text{ med.}}$, wobei die mittl[ere] tägliche siderische Bewegung der Sonne $=3548^{\prime\prime}{,}19223$ und der Logar[ithmus] $=3{,}5500071$. — Stimmt diese berechnete Zeit $=T$ nicht mit der beobachteten $t'-t$ überein, so wiederholt man die Rechnung, indem man als neuen Wert des h[alben] Parameters $\dfrac{TT}{(t'-t)^2}\mathbin{.}p$ zugrunde legt.
\clearpage\endgroup

\clearpage\begingroup\HistoricalHead{227}{R}{BESTIMMUNG DER BAHNEN DER HIMMELSKÖRPER.}
\begin{center}[5.]\end{center}
\noindent\hspace*{\parindent}Mit den auf diese Weise gefundenen Bahnelementen, die den beiden äußeren Beobachtungen genau genügen, berechnet man nun den geozentrischen Ort für den Zeitpunkt der mittleren Beobachtung. Stimmt er vollständig mit dem beobachteten Ort überein, so hat man die gesamte Bahn bereits richtig bestimmt; andernfalls muss man die Bahnelemente durch neue Hypothesen verbessern. — Übrigens [wird] man
\fancyfoot[R]{\small 29\textsuperscript{*}}
\par\clearpage
\HistoricalHead{228}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}\SourceLeaf{233}
\noindent zur Berechnung des geozentrischen Orts aus dem heliozentrischen Ort auf der Bahn die folgenden Formeln sehr brauchbar finden.
\[
\begin{aligned}
r\cos(v-\AstNode)+R\cos(V-\AstNode)&=\Delta\cos(\alpha-\AstNode),\\
r\sin(v-\AstNode)\mathbin{.}\cos i+R\sin(V-\AstNode)&=\Delta\sin(\alpha-\AstNode),\\
r\sin(v-\AstNode)\mathbin{.}\sin i&=\Delta\mathbin{.}\Theta,
\end{aligned}
\]
\[
\begin{aligned}
&\Delta\surd(1+\Theta\Theta)={}\\
&\surd\Bigl\{rr+RR+2rR\bigl(\cos(v-\AstNode)\cos(V-\AstNode)\\
&\hspace{3em}+\sin(v-\AstNode)\sin(V-\AstNode)\cos i\bigr)\Bigr\}={}\\
&\surd\Bigl\{(r+R)^2\bigl(\cos\tfrac12i^2\cos\tfrac12(V-v)^2\\
&\hspace{3em}+\sin\tfrac12i^2\cos\bigl(\tfrac12(V+v)-\AstNode\bigr)^2\bigr)\\
&\hspace{2em}+(r-R)^2\bigl(\cos\tfrac12i^2\mathbin{.}\sin\tfrac12(V-v)^2\\
&\hspace{3em}+\sin\tfrac12i^2\sin\bigl(\tfrac12(V+v)-\AstNode\bigr)^2\bigr)\Bigr\}.
\end{aligned}
\]
\begin{center}
[6.]\par\medskip
\textls[100]{Erste Verbesserungsmethode.}
\end{center}
\noindent{\small [S. 6]}\par
\noindent\hspace*{\parindent}Man stelle zwei neue Hypothesen auf, indem man die projizierten Abstände von der Erde für die äußeren Beobachtungen etwas verändert; daraus berechne man die Bahnelemente und aus diesen die mittlere Beobachtung. Durch den Vergleich der dafür nach den drei Hypothesen ermittelten Fehler wird man dann die Abstände viel genauer ableiten und daraus Bahnelemente finden, die der Wahrheit viel näherkommen. Da diese Rechnungen den zuvor beschriebenen ganz ähnlich sind, ist dazu nichts weiter hinzuzufügen.
\begin{center}
[7.]\par\medskip
\textls[100]{Zweite Verbesserungsmethode.}
\end{center}
\noindent\hspace*{\parindent}Man verändere die aus der ersten Hypothese abgeleitete Neigung der Bahn und den Ort des Knotens etwas und berechne damit die beiden heliozentrischen Orte auf der Bahn und die Abstände von der Sonne. Aus den beiden äußeren Beobachtungen und der dazwischenliegenden Zeit berechne man die Bahnelemente sowie den heliozentrischen Ort und den Abstand für die mittlere Beobachtung. Dasselbe berechne man nach den drei Hypothesen aus dem beobachteten geozentrischen Ort und leite aus dem Vergleich der Fehler genauere Werte für Neigung und Knoten ab. Hier benötigen wir also die Lösung der folgenden
\clearpage
\HistoricalHead{229}{R}{BESTIMMUNG DER BAHNEN DER HIMMELSKÖRPER.}\SourceLeaf{234}
\begin{center}\textls[100]{Aufgabe.}\end{center}
\noindent\hspace*{\parindent}Aus dem geozentrischen Ort, der Neigung der Bahn und der Länge des Knotens den heliozentrischen Ort auf der Bahn und die Abstände von der Sonne und der Erde zu bestimmen\textsuperscript{*})
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{*}) Letzterer ist eigentlich nur zur genauen Bestimmung der Aberration nötig.}\endgroup
\[
\frac R\Delta=\frac{\sin(\alpha-\AstNode)-\dfrac\Theta g}{\sin(V-\AstNode)},
\]
\[
\frac r\Delta=\surd\left(1+\Theta\Theta+\frac{RR}{\Delta\Delta}-2\frac R\Delta\cos(V-\alpha)\right),
\]
\[
\sin(v-\AstNode)=\frac\Theta{\dfrac r\Delta\sin i},
\]
\[
\begin{aligned}
\cos(v-\AstNode)&=\frac\Delta r\cos(\alpha-\AstNode)-\frac Rr\cos(V-\AstNode)\\
&=\frac\Delta r\left(\frac{\sin(V-\alpha)}{\sin(V-\AstNode)}+\frac\Theta g\operatorname{cotg}(V-\AstNode)\right),
\end{aligned}
\]
\[
\begin{aligned}
\operatorname{cotg}(v-\AstNode)&=\frac{\sin i}\Theta\frac{\sin(V-\alpha)}{\sin(V-\AstNode)}+\cos i\operatorname{cotg}(V-\AstNode)\\
&=\frac{\cos i\mathbin{.}g}{\Theta\sin(V-\AstNode)}\left(\sin(V-\alpha)+\frac\Theta g\cos(V-\AstNode)\right).
\end{aligned}
\]
\clearpage\endgroup

\clearpage\begingroup\HistoricalHead{229}{R}{BESTIMMUNG DER BAHNEN DER HIMMELSKÖRPER.}
\begin{center}
[8.]\par\medskip
\textls[100]{Dritte Verbesserungsmethode.}
\end{center}
\noindent{\small [S. 7]}\par
\noindent\hspace*{\parindent}Nach drei Hypothesen für Knoten und Neigung berechne man die heliozentrischen Orte für alle drei Beobachtungen und aus diesen den Kegelschnitt. Hierzu wird man die folgenden Rechenvorschriften besonders brauchbar finden[\textsuperscript{**})]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) Vgl. Theoria motus, art. 82—83, Werke VII, 1906, S. 105.]}\endgroup
{\small
\[
\operatorname{tang}\omega=
\frac{\dfrac{\sin\tfrac12(v''-v')\sin\tfrac12(v''+v')}{r}
+\dfrac{\sin\tfrac12(v'-v)\sin\tfrac12(v'+v)}{r''}
-\dfrac{\sin\tfrac12(v''-v)\sin\tfrac12(v''+v)}{r'}}
{\dfrac{\sin\tfrac12(v''-v')\cos\tfrac12(v''+v')}{r}
+\dfrac{\sin\tfrac12(v'-v)\cos\tfrac12(v'+v)}{r''}
-\dfrac{\sin\tfrac12(v''-v)\cos\tfrac12(v''+v)}{r'}}.
\]
}
\noindent Der Zähler in diesem Ausdruck ist
\[
=2\frac ep\sin\tfrac12(v''-v')\sin\tfrac12(v'-v)\sin\tfrac12(v''-v)\sin\omega,
\]
\noindent der Nenner
\[
=2\frac ep\sin\tfrac12(v''-v')\sin\tfrac12(v'-v)\sin\tfrac12(v''-v)\cos\omega.
\]
\clearpage
\HistoricalHead{230}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}\SourceLeaf{235}
\noindent\hspace*{\parindent}Man findet also auf diese Weise gleichzeitig $\omega$ und $\dfrac ep$. — Bequemer als die obige allgemeine Formel ist die folgende, die sich leicht aus ihr ableiten lässt:
\[
\frac ep\sin\bigl(\omega-\tfrac12(v+v'')\bigr)
=\frac{\dfrac1r-\dfrac1{r''}}{2\sin\tfrac12(v''-v)},
\]
\[
\frac ep\cos\bigl(\omega-\tfrac12(v+v'')\bigr)
=\frac{\begin{aligned}
&\left(\frac1r-\frac1{r'}\right)\operatorname{cotang}\frac12(v'-v)\\
&-\left(\frac1{r'}-\frac1{r''}\right)\operatorname{cotang}\frac12(v''-v')
\end{aligned}}{2\sin\tfrac12(v''-v)}.
\]

Vertauscht man den Winkel $v'$ mit $v$ oder $v''$, so erhält man aus dieser Formel noch zwei ganz ähnliche. Schließlich dient zur Berechnung von $p$ die folgende Formel:
\[
\frac1p=\frac{\dfrac1r\sin(v''-v')+\dfrac1{r''}\sin(v'-v)-\dfrac1{r'}\sin(v''-v)}
{4\sin\tfrac12(v''-v')\sin\tfrac12(v'-v)\sin\tfrac12(v''-v)},
\]
\noindent aus der $p$ unmittelbar folgt, oder eine der folgenden:
\[
\begin{aligned}
\frac1p&=\frac1r+\frac ep\cos(v-\omega)\\
&=\frac1{r'}+\frac ep\cos(v'-w)\\
&=\frac1{r''}+\frac ep\cos(v''-\omega).
\end{aligned}
\]
\begin{center}[9.]\end{center}
\noindent{\small [S. 8]}\par
\noindent\hspace*{\parindent}Wir fügen diesem Traktat noch einige andere Formeln bei, die bei diesen Rechnungen sehr brauchbar sind:
\[
\begin{aligned}
\sin(v-\lambda)&=\frac{\sin\tfrac12i^2\sin2(v-\AstNode)}{\cos\beta}
=\operatorname{tang}\tfrac12i\sin\beta\cos(\lambda-\AstNode)\\
&=2\sin\tfrac12i^2\sin(v-\AstNode)\cos(\lambda-\AstNode)\\
&=\operatorname{tg}\tfrac12i\operatorname{tg}\beta\cos(v-\AstNode)\\
&=\cos\beta\sin2(\lambda-\AstNode)\mathbin{.}\tfrac12\operatorname{tang}i\mathbin{.}\operatorname{tang}\tfrac12i.
\end{aligned}
\]
\noindent Für die größte Mittelpunktsgleichung ist $\cos E=-\dfrac{\operatorname{tg}\tfrac12\varphi}{1+\surd\cos\varphi}$ und die
\[
\mathrm{M.\ G.}=2\operatorname{Arc}[\sin]\frac{\sin\tfrac12\varphi\sin E}{\sqrt[4]{\cos\varphi}}+\sin\varphi\sin E.
\]
\noindent Als äußerst genaue Näherung ist die folgende Formel völlig ausreichend:
\[
\mathrm{Aequ.\ C.\ max.}=\varphi+e+\tfrac38(\varphi-e).
\]
\clearpage
\HistoricalHead{231}{R}{BESTIMMUNG DER BAHNEN DER HIMMELSKÖRPER.}\SourceLeaf{236}
\begin{center}\textls[100]{Differentialformeln:}\end{center}
\noindent\begin{tabular}{@{}l@{\quad}p{0.84\linewidth}@{}}
$m$ . . . . . & mittlere Anomalie zum Zeitpunkt der Epoche,\\
$U$ . . . . . & mittlere Bewegung der Sonne von der Epoche bis zur Beobachtung.
\end{tabular}
\[
\begin{aligned}
\mathrm{I.}\quad dv&=d\omega+\frac{aa\cos\varphi}{rr}dm-\frac{3U\cos\varphi}{2rr\surd a}da-\frac ar(2-e\cos M)\sin E\,d\varphi,\\[1ex]
\text{Letzter Teil}&=-\frac{aa}{rr}(1+\cos\varphi^2+e\cos E)\sin E\,d\varphi,
\end{aligned}
\]
\[
\mathrm{II.}\quad dr=\left(\frac ra+\frac32\frac{U\operatorname{tg}\varphi\sin M}{a^{\frac32}}\right)da-a\operatorname{tg}\varphi\sin M\,dm+a\cos\varphi\cos M\,d\varphi,
\]
\[
\mathrm{III.}\quad d\lambda=d\AstNode+\frac{\cos i}{\cos\beta^2}d(v-\AstNode)-\cos(\lambda-\AstNode)\operatorname{tg}\beta\,di,
\]
\[
\mathrm{IV.}\quad d\vartheta=\frac{\cos(\lambda-\AstNode)\sin i}{\cos\beta^2}d(v-\AstNode)+\frac{\sin(\lambda-\AstNode)}{\cos\beta^2}di,
\]
\[
\mathrm{V.}\quad d\rho=\cos\beta\,dr-\tfrac12\rho\sin2\beta\,d\vartheta.
\]
\begin{center}\rule{0.25\linewidth}{0.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\SourceLeaf{237}
\begin{center}
[II.]\par\medskip
[WEITERES ZUR BAHNBESTIMMUNG.]\par\medskip
\rule{0.92\linewidth}{0.35pt}\par
{\small [Aus Scheda Ag, Cereri Ferdinandeae Sacrum; November 1801, S. 5—17.]}\par
\rule{0.92\linewidth}{0.35pt}\par\medskip
[1.]\par\medskip
\textls[100]{Rechenvorschriften,}\\um aus
\end{center}
\noindent{\small [S. 5]}\par
\begin{center}
\begin{tabular}{@{}l@{\quad}l@{\quad}l@{}}
geozent[rischer] Länge eines Himmelskörpers & . . . . . . . . & $\alpha$\\
\hspace{3em}Breite & . . . . . . . . . . . . . . . . . . . & $\beta$\\
Neigung seiner Bahn & . . . . . . . . . . . . . . . . . . . . & $i$\\
Ort des aufsteigenden Knotens & . . . . . . . . . . . . . . . . & $\AstNode$\\
Länge der Sonne & . . . . . . . . . . . . . . . . . . & $V$\\
Abstand der Sonne von der Erde & . . . . . . . . . . . . . & $R$
\end{tabular}\par\medskip
\textls[100]{abzuleiten:}\par\medskip
\begin{tabular}{@{}l@{\quad}l@{\quad}l@{}}
heliozentrische Länge des Himmelskörpers & . . . . . . . . . . & $v$\\
dessen Abstand von der Sonne & . . . . . . . . . . . . . & $r$\\
Projizierter Abstand von der Erde & . . . . . . . . . . . . . . & $\Delta$.
\end{tabular}
\end{center}
\[
\mathrm{I.}\quad\operatorname{cotang}(v-\AstNode)=\frac{\cos i\cos(V-\AstNode)\operatorname{tang}\beta-\sin i\sin(\alpha-V)}{\sin(V-\AstNode)\operatorname{tang}\beta},
\]
\[
\mathrm{II.}\quad\Delta=R\frac{\operatorname{tg}i\sin(V-\AstNode)}{\operatorname{tg}i\sin(\alpha-\AstNode)-\operatorname{tg}\beta},
\]
\[
\mathrm{III.}\quad r=\Delta\frac{\operatorname{tang}\beta}{\sin(v-\AstNode)\sin i},
\]
\noindent [Zur Kontrolle:]
\[
\operatorname{tang}(v-\AstNode)=\frac1{\cos i}\mathbin{.}\frac{\Delta\sin(\alpha-\AstNode)-R\sin(V-\AstNode)}{\Delta\cos(\alpha-\AstNode)-R\cos(V-\AstNode)},
\]
\[
r=\surd\bigl(\Delta\Delta\sec\beta^2+RR-2R\Delta\cos(\alpha-V)\bigr).
\]
\clearpage
\HistoricalHead{233}{R}{WEITERES ZUR BAHNBESTIMMUNG.}\SourceLeaf{238}\HistoricalFoot{XI1.}{30}
\begin{center}
\textls[100]{Beispiele}[\textsuperscript{*})].\par\medskip
I. [erste Beobachtung.]
\end{center}
\noindent{\small [S. 6]}\par
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*}) Diese Beispiele beziehen sich auf \textsc{Piazzis} Beobachtungen der Ceres, vgl. S. 239.]}\endgroup
\[

\]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) Der richtige Wert ist bei Verwendung 7-stelliger Tafeln $7{,}239\,0883$.]}\endgroup
\[
%
\]
\endgroup
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{***}) Der genaue Wert ist bei Verwendung 7-stelliger Tafeln $0{,}290\,33873$.]}\endgroup
\clearpage
\HistoricalHead{234}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}\SourceLeaf{239}
\[
%
\]
\noindent [Die Rechnung ergab]
\[
%
\]
\noindent [Die Rechnung ergab]
\[
%
\]
\begingroup\GaussNewcommand{\thefootnote}{}
\footnotetext{[\textsuperscript{*}) Später korrigiert zu] $35''77$.}
\footnotetext{[\textsuperscript{**}) Die letzten drei Dezimalstellen später korrigiert zu] 177.}
\endgroup
\clearpage\endgroup

\clearpage
\begingroup
\HistoricalHead{235}{R}{WEITERES ZUR BAHNBESTIMMUNG.}
\HistoricalFoot{}{30\textsuperscript{*}}
\SourceLeaf{240}
\begin{center}
[2.]
\end{center}
\noindent{\small [S. 9]}
\begin{center}
\textls[100]{Vorschriften,}\\
um aus\\
drei Längen in der Bahn $v,v',v''$ und\\
den korrespondierenden Abständen $r,r',r''$\\
abzuleiten:\\
die Bestimmungsstücke des Kegelschnitts, nämlich\\
\begin{tabular}{ll}
h[alben] Parameter $p$,&Exzentrizität $e$,\\
halbe große Achse $a$,&Länge des Aphels $\omega$,\\
h[albe] kleine Achse $b$.&
\end{tabular}
\end{center}
{\small
\[
\operatorname{tg}\omega=
\frac{\dfrac{\sin\frac12(v''-v')\sin\frac12(v''+v')}{r}
+\dfrac{\sin\frac12(v'-v)\sin\frac12(v'+v)}{r''}
-\dfrac{\sin\frac12(v''-v)\sin\frac12(v''+v)}{r'}}
{\dfrac{\sin\frac12(v''-v')\cos\frac12(v''+v')}{r}
+\dfrac{\sin\frac12(v'-v)\cos\frac12(v'+v)}{r''}
-\dfrac{\sin\frac12(v''-v)\cos\frac12(v''+v)}{r'}}.
\]}
\noindent Der Zähler dieses Ausdrucks wird
\[
=2\frac ep\sin\tfrac12(v''-v')\sin\tfrac12(v'-v)\sin\tfrac12(v''-v)\mathbin{.}\sin\omega,
\]
\noindent der Nenner
\[
=2\frac ep\sin\tfrac12(v''-v')\sin\tfrac12(v'-v)\sin\tfrac12(v''-v)\mathbin{.}\cos\omega.
\]

Auch leitet man durch eine leichte Betrachtung hieraus folgende, für die Rechnung bequemere Formeln ab
\[
2\frac{er'}p\sin\{\omega-\tfrac12(v+v'')\}\sin\tfrac12(v''-v)
=\frac{r'}r-\frac{r'}{r''}=A,
\]
\[
\begin{aligned}
&2\frac{er'}p\cos\{\omega-\tfrac12(v+v'')\}\sin\tfrac12(v''-v)\\
&\qquad=\left(\frac{r'}r-1\right)\operatorname{cotg}\tfrac12(v'-v)
-\left(1-\frac{r'}{r''}\right)\operatorname{cotg}\tfrac12(v''-v')=B,
\end{aligned}
\]
\noindent woraus man also zugleich $\omega$ und $\frac ep$ ableitet. Man kann aus dieser Formel auch zwei andere ähnliche ableiten, indem man $v'$ und $r'$ mit $v''$ und $r''$ oder mit $v$ und $r$ vertauscht.
\clearpage
\HistoricalHead{236}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\SourceLeaf{241}
\noindent{\small [S. 10]}\par\noindent Endlich findet man $p$ entweder durch eine der folgenden Formeln
\[
\frac1p=\frac1r+\frac ep\cos(v-\omega)
=\frac1{r'}+\frac ep\cos(v'-\omega)
=\frac1{r''}+\frac ep\cos(v''-\omega)
\]
\noindent oder unmittelbar durch diese
\[
\frac1p=\frac{\frac1r\sin(v''-v')+\frac1{r''}\sin(v'-v)-\frac1{r'}\sin(v''-v)}
{4\sin\frac12(v'-v)\sin\frac12\sin(v''-v')\sin\frac12(v''-v)}.
\]
\noindent Setzt man $e=\sin\varphi$, so ist $b=\dfrac p{\cos\varphi}\quad a=\dfrac p{\cos\varphi^2}$\textsuperscript{[*)]}.\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In diesen Formeln wurde ein Schreibfehler verbessert.]}\endgroup
\begin{center}\textls[100]{Beispiel.}\end{center}
\[

\]
\[
\frac{r'}r=0{,}993\,144\,633\text{\textsuperscript{[**)]}}
\qquad
\frac{r'}{r''}=1{,}008\,237\,624\text{\textsuperscript{[**)]}}
\]
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Nach S. 234 ist $\log\frac1{r'}=9{,}577\,2759$; auch die Werte von $\frac{r'}r$ und $\frac{r'}{r''}$ zeigen Unstimmigkeiten.]}\endgroup
\[
%
\]
\clearpage
\HistoricalHead{237}{R}{WEITERES ZUR BAHNBESTIMMUNG.}
\SourceLeaf{242}
\noindent{\small [S. 11]}
{\footnotesize\setlength{\arraycolsep}{3pt}
\[
%
\]
\clearpage
\endgroup

\clearpage
\begingroup
\HistoricalHead{237}{R}{WEITERES ZUR BAHNBESTIMMUNG.}
\begin{center}
[3.]\par\medskip
\textls[100]{Vorschriften,}\\
um aus\\
der Exzentrizität $=e=\sin\varphi$ und der wahren Anomalie $=M$\\
\textls[100]{abzuleiten:}\\
die exzentrische Anomalie $=E$ und die mittlere Anomalie $=N$
\end{center}
\[
%
\]

Sind zugleich der Abstand $r$ und $a,b,p$ bekannt, so verwendet man oft mit Vorteil die folgenden Formeln:
\[
\sin E=\sin M\mathbin{.}\frac rb,
\]
\[
\cos E=\frac ra\cos M-e=\frac rp(\cos M-e)=\frac{\cos M-e}{1-e\cos M}.
\]
\noindent{\small [S. 12]}\par\noindent Auch folgende Formeln sind sehr brauchbar:
\[
%
\]
\clearpage
\HistoricalHead{238}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\SourceLeaf{243}
\[
%
\]
\[
15\,899''978=4^0\,24'\,59''978\text{\textsuperscript{[*)]}}
\]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Dieser Wert beruht auf einem Versehen; er sollte lauten: $15\,889''978=4^0\,24'\,49''978$. Er wurde nicht korrigiert, weil das Beispiel in der folgenden Nr. [4.] damit berechnet wurde.]}\endgroup
\begin{center}Kontrolle\end{center}
\[
%
\]
\begin{center}
[4.]\par\medskip
\textls[100]{Vorschrift}\\
zur Bestimmung der Zeit, in der eine gegebene mittlere Bewegung stattfindet.
\end{center}
\noindent\hspace*{\parindent}Diese erhält man in Tagen, wenn man die mittlere Bewegung mit $a^{3/2}$ multipliziert und das Produkt durch die tägl[iche] mittlere Bewegung der Sonne dividiert. Diese beträgt $3548''19223$, $\log=3{,}550\,0071$.
\clearpage
\HistoricalHead{239}{R}{WEITERES ZUR BAHNBESTIMMUNG.}
\SourceLeaf{244}
\begin{center}\textls[100]{Beispiele.}\end{center}
\[
%
\]
\begin{center}[5.]\end{center}
\noindent{\small [S. 14]}\par
\noindent\hspace*{\parindent}Hätte man in den obigen Beispielen $\log\operatorname{tg}i=9{,}267\,1790$. vorausgesetzt, so hätte man folgende Ergebnisse erhalten:
\[
%
\]
\noindent\hspace*{\parindent}[Hier bricht die Aufzeichnung ab.]
\begin{center}[6.]\end{center}
\noindent{\small [S. 16]}\par
\noindent\hspace*{\parindent}Sämtliche vorstehenden Beispiele beziehen sich auf den neuen, von \textsc{Piazzi} zu Beginn dieses Jahres in Palermo entdeckten Planeten, und zwar auf folgende drei Beobachtungen:
{\small\setlength{\arraycolsep}{3pt}
\[
%
\]}

Die kleinen Abweichungen in den obigen Annahmen [von den \textsc{Piazzi}'schen Zahlen] gehen auf die wegen der Aberration und der Präzession der Tagundnachtgleichen
\clearpage
\HistoricalHead{240}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\SourceLeaf{245}
\noindent vorgenommenen Korrekturen zurück. Zur Berechnung der Aberration wurden folgende scheinbare tägliche Bewegungen verwendet:
{\small\setlength{\arraycolsep}{3pt}
\[
%
\]}
\begin{center}[7.]\end{center}
\noindent\hspace*{\parindent}Durch Interpolation [aus den mit drei verschiedenen Hypothesen über $i$ und $\AstNode$ gewonnenen Ergebnissen] fand man dann folgende Bahnelemente, die die beiden äußeren Beob[achtungen] genau, die mittl[ere] mit einem Fehler von $+1''84$ in d[er] Länge u[nd] $-2''36$ in d[er] Breite wiedergeben\textsuperscript{[*)]}.\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. Werke VI, S. 200.]}\endgroup
\par\medskip\noindent{\small [S. 17]}
\[
%
\]
\[
\text{Mittlere Länge Jan.}\;2{,}360\,4699\;\text{. . .}\;78^0\,25'\,13''.
\]
\begin{center}\rule{.25\linewidth}{.3pt}\end{center}
\clearpage
\endgroup

\let\[\GaussFitDisplay
\clearpage
\begingroup
\NoSourceHead
\HistoricalFoot{XI1.}{31}
\SourceLeaf{246}
\begin{center}
[III.]\par\medskip
{\large [ZUR BAHNBESTIMMUNG DER CERES.]}\par\medskip
\rule{.44\linewidth}{.3pt}\\
{\small [Aus Scheda Ah, S. 1—8, 10—13.]}\\
\rule{.44\linewidth}{.3pt}
\end{center}
\noindent{\small [S. 1]}\par
\begingroup\raggedright\noindent\hspace*{\parindent}\textls[100]{Berechnung der Bahn des neuen, von \textsc{Piazzi} entdeckten Planeten aus den folgenden drei Beobachtungen, die bereits um die Auswirkungen der Aberration und der Präzession der Äquinoktien sowie um die wahrscheinlichsten Beobachtungsfehler bereinigt sind.}\par\endgroup
\begin{center}
\textls[100]{[Ableitung der III. Bahnelemente nach der zweiten Verbesserungsmethode.]}
\end{center}
{\footnotesize\setlength{\arraycolsep}{2.5pt}
\[
\begin{array}{rlllll}
&\left[\begin{gathered}\text{Mittlere}\\\text{Sonnenzeit}\end{gathered}\right]
&\left[\begin{gathered}\text{Geozentri-}\\\text{sche Länge}\end{gathered}\right]
&\left[\begin{gathered}\text{Geozentrische}\\\text{Breite, südlich}\end{gathered}\right]
&\left[\begin{gathered}\text{Länge der Sonne}\\+20''\text{ Aberration}\end{gathered}\right]
&\left[\begin{gathered}\text{Logarithmus des Abstands der}\\\text{Sonne von der Erde}\end{gathered}\right]\\[3pt]
\text{Januar}&1{,}363\,4005&53^0\,22'\,59''9&3^0\;6'\,40''8&281^0\;1'\,30''90&9{,}992\,6156\\
&21{,}308\,3647&53\;34\;21''9&1\;46\;7''0&301\;20\;37''55&9{,}993\,1434\\
&42{,}258\,3125&56\;26\;37''9&0\;35\;56''5&322\;35\;5''76&9{,}994\,5823.
\end{array}
\]}
\noindent\hspace*{\parindent}\textbf{Erste Hypothese.}\quad Lage des $\AstNode=81^0\,2'\,35''$; $i=10^0\,36'\,30''$\textsuperscript{[*)]}.\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Diese Werte entsprechen den II. Bahnelementen; vgl. Werke VI, S. 200.]}\endgroup
\par\medskip
\noindent\hspace*{\parindent}\textbf{Berechnung der ersten Beobachtung.}
\par\medskip\noindent [Formeln:
\[
\frac R\Delta=\frac{\sin(\alpha-\AstNode)-\frac\theta g}{\sin(V-\AstNode)},
\]
\[
\frac r\Delta=\surd\left(1+\theta\theta+\frac{RR}{\Delta\Delta}-2\frac R\Delta\cos(V-\alpha)\right),
\]
\[
\operatorname{tang}(v-\AstNode)=\frac{\frac\theta{\sin i}\operatorname{tang}(V-\AstNode)}
{\frac\theta g-\frac{\sin(\alpha-V)}{\cos(V-\AstNode)}},
\]
\begin{center}\textbf{Zur Probe:}\end{center}
\[
\sin(v-\AstNode)=\frac\Delta r\mathbin{.}\frac\theta{\sin i}],
\]
\clearpage
\HistoricalHead{242}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\SourceLeaf{247}
\[

\]
\clearpage
\HistoricalHead{243}{R}{ZUR BAHNBESTIMMUNG DER CERES.}
\SourceLeaf{248}
\noindent\hspace*{\parindent}\textbf{[Zur Probe:]}
\[
%
\quad\text{[Die Rechnung ergab:]}\quad
%
\quad\text{[Die Rechnung ergab:]}\quad
%
\]
\begin{center}\rule{.20\linewidth}{.3pt}\end{center}
\clearpage
\endgroup
\let\[\GaussOrigLBr
\clearpage
\begingroup
\HistoricalHead{243}{R}{ZUR BAHNBESTIMMUNG DER CERES.}
\HistoricalFoot{}{31\textsuperscript{*}}
\noindent{\small [S. 2 u. 10]}
\begin{center}\textls[100]{Berechnung der Bahn aus den beiden äußeren Beobachtungen.}\end{center}
{\footnotesize\setlength{\arraycolsep}{2pt}
\[
%
\]}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In der Handschrift steht infolge eines Schreibfehlers: $78^0\,5'\,19''16$; \textsc{Gauss} hat die Rechnung zunächst mit diesem irrtümlichen Wert durchgeführt; die richtige Rechnung steht auf S. 10 ff. der Scheda. Anhand dieser Rechnung wurden alle Zahlen verbessert.]}\endgroup
\[
%
\]
\noindent [Formeln:
\[
\surd p=\tfrac12(rr+r''r'')\frac{v''-v}{U''-U},
\]
\[
p\text{ genauer}=\left(\tfrac12(rr+r''r'')\frac{v''-v}{U''-U}\right)^2
\mathbin{.}\mathord{{}^{3}\!\surd}\left(\frac{2\mathfrak R\mathfrak R}{rr+r''r''}\right)^4,
\]
\[
\frac1{\mathfrak R}=\frac12\left(\frac1r+\frac1{r''}\right)
+\left(\frac12\left(\frac1r+\frac1{r''}\right)-\frac1p\right)
\frac{2\sin\frac14(v''-v)^2}{\cos\frac12(v''-v)},
\]
\clearpage
\HistoricalHead{244}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\SourceLeaf{249}
\[
\frac ep\sin\left(\tfrac12(v''+v)-\omega\right)
=\frac{\frac12\left(\frac1{r''}-\frac1r\right)}{\sin\frac12(v''-v)},
\]
\[
\frac ep\cos\left(\tfrac12(v''+v)-\omega\right)
=\frac{\frac1p-\frac12\left(\frac1{r''}-\frac1r\right)}{\cos\frac12(v''-v)},
\]
\[
b=\frac p{\cos\varphi},\qquad a=\frac p{\cos\varphi^2},
\]
\[
\text{mittlere tägliche Bewegung}=\frac{\text{mittlere Bewegung der }\odot\text{ pro Tag}}{a^{\frac32}},
\]
\[
M=v-\omega,\qquad M''=v''-\omega,
\]
\[
\begin{aligned}
\tfrac12(E-M)&=\operatorname{arc}\sin\left\{\sin M\sin\tfrac12\varphi\mathbin{.}\surd\frac rp\right\}\\[4pt]
\tfrac12(E''-M'')&=\operatorname{arc}\sin\left\{\sin M''\sin\tfrac12\varphi\mathbin{.}\surd\frac{r''}p\right\}
\end{aligned}
\]
\begin{center}zur Kontrolle\end{center}
\[
\begin{aligned}
\operatorname{tg}\tfrac12E&=\operatorname{tg}\tfrac12M\;\operatorname{tg}(\tfrac12\varphi+45^0),\\
\operatorname{tg}\tfrac12E''&=\operatorname{tg}\tfrac12M''\;\operatorname{tg}(\tfrac12\varphi+45^0),
\end{aligned}
\]
\[
N-E=\sin\varphi\sin M\mathbin{.}\frac rb,\qquad
N''-E''=\sin\varphi\sin M''\mathbin{.}\frac{r''}b,
\]
\[
t''-t=\frac{N''-N}{\text{mittlere tägliche Bewegung}}.]
\]
\[

\]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Dieser Wert ergibt sich aus der unten stehenden letzten Näherung zur Bestimmung von $p$; auch in der Handschrift ist nur diese aufgezeichnet, nicht die vorhergehenden Näherungen; der zuerst gefundene Näherungswert von $p$ ist mit $(p)$ bezeichnet.]}\endgroup
\noindent\rule{\linewidth}{.3pt}
\[
%
\]
\clearpage
\HistoricalHead{245}{R}{ZUR BAHNBESTIMMUNG DER CERES.}
\SourceLeaf{250}
\[
%
\]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Anscheinend nach der Formel $\sin\dfrac12\varphi=\dfrac12\dfrac{\sin\varphi}{\cos\frac12\varphi}$ gerechnet.]}\endgroup
\[
\varphi=4^0\,15'\,39''00\qquad\qquad\tfrac12\varphi=2\;7\;49''50
\]
\[
%
\]
\begin{center}[Zur Kontrolle von $E$ und $E''$]\end{center}
\[
%
\]
\clearpage
\HistoricalHead{246}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\SourceLeaf{251}
\[
%
\]
\noindent\hspace*{\parindent}[Das berechnete Zeitintervall $T$ stimmt mit dem beobachteten überein; die Rechnung braucht also nicht mit einem verbesserten Wert von $p$ wiederholt zu werden, und die gefundenen Bahnelemente genügen den beiden äußeren Beobachtungen genau.]
\begin{center}\rule{.20\linewidth}{.3pt}\end{center}
\clearpage
\endgroup

\clearpage
\begingroup
\HistoricalHead{246}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\begin{center}\textls[100]{Berechnung der mittleren Beobachtung.}\end{center}
\noindent{\small [S. 3 u. 11]}
\[

\]
\noindent\hspace*{\parindent}[Nach den Formeln:
\[
\begin{aligned}
E'&=N'-e\sin E',\\
r'&=a(1+e\cos E'),\\
\sin\tfrac12(E'-M')&=\sin E'\sin\tfrac12\varphi\surd\frac a{r'},\\
v'&=M'+\omega
\end{aligned}
\]
\clearpage
\HistoricalHead{247}{R}{ZUR BAHNBESTIMMUNG DER CERES.}
\SourceLeaf{252}
\noindent ergibt sich dann:]
\[
%
\]
\noindent\rule{\linewidth}{.3pt}
\clearpage
\endgroup

\clearpage
\begingroup
\HistoricalHead{247}{R}{ZUR BAHNBESTIMMUNG DER CERES.}
\noindent{\small [S. 4]}\par
\noindent\hspace*{\parindent}\textbf{Zweite Hypothese}\quad $\AstNode=80^0\,55'\,18''$\qquad $i=10^0\,39'\,26''$.
\begin{center}\textbf{Erste Beobachtung.}\end{center}
\[
%
\]
\noindent [Die Rechnung ergab:]
\[
%
\]
\noindent [Die Rechnung ergab:]
\[
%
\]
\noindent [Die Rechnung ergab:]
\[
%
\]
\begin{center}\textls[100]{Berechnung der Bahn aus den äußeren Beobachtungen.}\end{center}
\noindent{\small [S. 5]}
\[
%
\]
\noindent\hspace*{\parindent}[Die Zwischenzeit $T$ stimmt auch hier mit der beobachteten überein.]
\clearpage
\HistoricalHead{248}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\SourceLeaf{253}
\begin{center}\textls[100]{Berechnung der mittleren Beobachtung.}\end{center}
\noindent{\small [S. 6]}\par
\noindent\hspace*{\parindent}[Die Rechnung ergab]
\[
%
\]
\noindent\rule{\linewidth}{.3pt}
\clearpage
\endgroup

\clearpage
\begingroup
\HistoricalHead{248}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\noindent\hspace*{\parindent}\textbf{Dritte Hypothese}\quad $\AstNode=80^0\,55'\,18''$\qquad $i=10^0\,36'\,30''$.
\par\medskip\noindent\hspace*{\parindent}[Die Rechnung ergab:]
{\small\setlength{\arraycolsep}{4pt}
\[
%
\]}
\noindent{\small [S. 7]}\par
\noindent\hspace*{\parindent}[Die] \textls[100]{Berechnung der Bahn aus den äußeren Beobachtungen} [und die Berechnung der mittleren Beobachtung ergab
\[
\text{Fehler in }\log r'=+6639\qquad\text{Fehler in }v'=-99''45.]
\]
\begin{center}\textls[100]{Fehler der drei Hypothesen.}\end{center}
\noindent{\small [S. 8 u. 11]}
\[
%
\]
\noindent\hspace*{\parindent}[Aus den Fehlern der Hypothesen III und I schließt man:
\[
\frac{\partial\Delta r}{\partial\AstNode}=-\frac{7785}{437}\qquad\text{und}\qquad
\frac{\partial\Delta v}{\partial\AstNode}=\frac{11750}{437}
\]
\noindent und aus denen der Hypothesen III und II:
\[
\frac{\partial\Delta r}{\partial i}=-\frac{4598}{176}\qquad\text{und}\qquad
\frac{\partial\Delta v}{\partial i}=\frac{8407{,}5}{176}.
\]
\noindent\hspace*{\parindent}Bestimmt man anschließend die an der Hypothese III vorzunehmenden Korrekturen $\Delta i$ und $\Delta\AstNode$ aus der Gleichung
\[
\begin{aligned}
\Delta r&=-\frac{\partial\Delta r}{\partial\AstNode}\Delta\AstNode-\frac{\partial\Delta r}{\partial i}\Delta i,\\
\Delta v&=-\frac{\partial\Delta v}{\partial\AstNode}\Delta\AstNode-\frac{\partial\Delta v}{\partial i}\Delta i,
\end{aligned}
\]
\clearpage
\HistoricalHead{249}{R}{BEMERKUNGEN.}
\SourceLeaf{254}
\noindent so lautet diese Gleichung\textsuperscript{*)}]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. \textit{Theoria motus}, art. 120—122.]}\endgroup
\[
\begin{aligned}
6639&=7785x+4598y,\\
9945&=11750x+8407{,}5y,
\end{aligned}
\]
\noindent [wobei $x=\dfrac{\Delta\AstNode}{437''}$ und $y=\dfrac{\Delta i}{176''}$ gesetzt sind.

Die Auflösung ergibt]
\[
\log x=9{,}946\,0893\qquad[\log y=8{,}7125n],
\]
\noindent [also
\[
\Delta\AstNode=]385''99\qquad[\Delta i=-9''08].
\]
\noindent [Es ergibt sich]
\[
\begin{array}{rr}
&80^0\,55'\,18''\\
&6\;26\\\cline{2-2}
{}[\AstNode=]&81\;1\;44
\end{array}
\qquad
\begin{array}{rr}
&10^0\,36'\,30''\\
&-9''08\\\cline{2-2}
{}[i=]&10\;36\;20''92.
\end{array}
\]
\noindent{\small [S. 12 u. 13]}\par
\noindent\hspace*{\parindent}[Mit diesen Werten als] \textbf{Vierte Hypothese} [wurde die] \textls[100]{Berechnung der Bahn} [von neuem ausgeführt und die III. Elemente gefunden\textsuperscript{**)}.]
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Vgl. Werke VI, S. 201.]}\endgroup
\clearpage
\endgroup

\clearpage
\begingroup
\HistoricalHead{249}{R}{BEMERKUNGEN.}
\HistoricalFoot{XI1.}{32}
\makeatletter\tagsleft@true\let\veqno\leqno\makeatother
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\noindent\hspace*{\parindent}Die ältesten im Nachlass erhaltenen \textsc{Gauss}'schen Rechnungen und Notizen zur Bahnbestimmung, insbesondere für Ceres, finden sich in der Scheda Ag und der Scheda Ah sowie im Handbuch Bb, und zwar in den ersten beiden vor allem die numerischen Rechnungen, im Handbuch dagegen nur Formelentwicklungen; sie stammen aus dem November 1801, sodass also die allerersten Untersuchungen aus dem September und Oktober (vgl. das \textit{Tagebuch} No. 119 u. 121, Werke X1, S. 561, 563) verloren gegangen sind. Man wird aber in der Notiz [I.], oben S. 221ff., die auf den ersten Seiten des Handbuchs Bb unter der Überschrift »Erste Abhandlung« steht, einen Niederschlag der in der Tagebuchnotiz No. 121 erwähnten »sehr vielen Formeln« sehen dürfen.

Die Notiz [II.], oben S. 232ff., steht in der Scheda Ag. Die Zahlenbeispiele bilden die fortlaufende Rechnung zur Ableitung der I. Elemente von Ceres, die \textsc{Gauss} an v. \textsc{Zach} schickte (Werke VI, S. 200f.). Die vorausgesetzten Werte von $i$ und $\AstNode$ sind vielleicht einer noch früheren, verloren gegangenen Originalrechnung\textsuperscript{***)}\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotetext{\textsc{Gauss} sagt in der Einleitung zur \textit{Theoria motus} (Werke VII, 1906, S. 8), dass er die erste Bahnbestimmung für Ceres im Oktober 1801 vorgenommen habe.}\endgroup\ entnommen; bemerkenswert ist, dass \textsc{Gauss} von der hier angewandten »Dritten Verbesserungsmethode« (siehe S. 229) später in der \textit{Theoria motus}, art. 82 (vgl. auch art. 126) sagt, dass sie »bei der Ermittlung der Bahnabmessungen niemals eine hohe Genauigkeit zulassen wird, es sei denn, die drei heliozentrischen Orte liegen in beträchtlichen Abständen voneinander«.
\clearpage
\HistoricalHead{250}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\SourceLeaf{255}
Die Notiz [III.], oben S. 241ff., steht in der Scheda Ah; sie ist das Original der Berechnung der Ceres-Elemente III. durch Verbesserung der Elemente II. Die numerischen Rechnungen wurden beim Abdruck gekürzt; insbesondere wurden die bei drei Beobachtungen gleichlautenden Rechnungen nur bei der ersten Beobachtung ausführlich abgedruckt.

Wie \textsc{Gauss} in der Einleitung zur \textit{Theoria motus} und in einem Brief an \textsc{Olbers} vom 6. August 1802 sagt und wie auch aus der Anmerkung hervorgeht, mit der \textsc{von Lindenau} die Herausgabe des ihm von \textsc{Gauss} übergebenen Manuskripts \textit{Summarische Übersicht der zur Bestimmung der Bahnen der beiden neuen Hauptplaneten angewandten Methoden} (Monatl. Corresp., Sept. 1809 und Werke, Bd. VI, S. 148) begleitet hat, unterscheiden sich die Methoden der \textit{Theoria motus} ganz wesentlich von den ältesten \textsc{Gauss}'schen Rechenverfahren; die erstgenannten Methoden sind den Tagebuchnotizen No. 125—129 (Werke X1, S. 564, 565) zufolge auch erst in den Jahren 1805/06 entstanden. Doch erwähnt \textsc{Gauss} in der \textit{Theoria motus} gelegentlich auch einige der älteren Rechenverfahren; auf die betreffenden Parallelstellen wird oben in Fußnoten hingewiesen. Die erwähnte \textit{Summarische Übersicht} hatte \textsc{Gauss} schon im Jahr 1802 zusammengestellt und am 6. August an \textsc{Olbers} gesandt (siehe \textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 1, 1900, S. 65).

In den Artikeln 124—129 der \textit{Theoria motus} bespricht \textsc{Gauss} zehn verschiedene Methoden der Bahnbestimmung; man wird bemerken, dass sich die unter [I.] abgedruckten Notizen [3]—[6] an die erste dieser Methoden anschließen, die Notiz [7] an die siebte (\textit{Theoria motus}, art. 129, No. II) und die Notiz [8] an die achte (\textit{Theoria motus}, art. 129, No. III); doch fehlt bei der Notiz [8] der Hinweis, dass die Interpolation zur Bestimmung der verbesserten Werte durch Vergleich der berechneten Zeitintervalle mit den beobachteten erfolgen soll. Die Notiz [II.] schließt sich ebenfalls an die achte Methode an und die Notiz [III.] an die siebte.

Über die Ableitung der Formeln findet man das Nötige teils in der \textit{Summarischen Übersicht}, teils in der \textit{Theoria motus} an den in den Fußnoten angegebenen Stellen; nur für die Formeln a—d auf S. 222—223, die exakt gelten, scheint es nicht überflüssig, hier eine kurze Ableitung zu geben:

Sind $x,y,z$ die heliozentrischen Koordinaten des Planeten, $X,Y,Z$ die Koordinaten der Sonne in Bezug auf die Erde, $U$, wie bei \textsc{Gauss}, die mittlere Länge der Sonne und $A$ die halbe große Achse der Erdbahn, so hat man:
\begin{equation*}
\frac{d^2x}{dU^2}+\frac{A^3x}{r^3}=0,\qquad
\frac{d^2X}{dU^2}+\frac{A^3X}{R^3}=0;\tag*{(1)}
\end{equation*}
\noindent da aber
\begin{equation*}
x=\Delta\cos\alpha-R\cos V,\quad X=R\cos V,\quad x+X=\Delta\cos\alpha,\tag*{(2)}
\end{equation*}
\noindent so ergibt die Summe der Gleichungen (1)
\begin{equation*}
\begin{aligned}
\frac{d^2(\Delta\cos\alpha)}{dU^2}&=-A^3\left(\frac{x}{r^3}+\frac{X}{R^3}\right)\\
&=-\frac{A^3\Delta\cos\alpha}{r^3}-A^3R\cos V\left(\frac1{R^3}-\frac1{r^3}\right)
\end{aligned}\tag*{(3)}
\end{equation*}
\noindent und ebenso erhält man aus den den Gleichungen (1) entsprechenden Gleichungen in $y,Y$ und $z,Z$ sowie aus den den Gleichungen (2) entsprechenden:
\[
\begin{array}{lll}
y=\Delta\sin\alpha-R\sin V,&Y=R\sin V,&y+Y=\Delta\sin\alpha,\\
z=\Delta\mathbin{.}\theta,&Z=0,
\end{array}
\]
\noindent die folgenden zu (3) analogen Gleichungen:
\begin{equation*}
\frac{d^2(\Delta\sin\alpha)}{dU^2}=-\frac{A^3\Delta\sin\alpha}{r^3}-A^3R\sin V\left(\frac1{R^3}-\frac1{r^3}\right),\tag*{(4)}
\end{equation*}
\begin{equation*}
\frac{d^2(\Delta\mathbin{.}\theta)}{dU^2}=-\frac{A^3\Delta\mathbin{.}\theta}{r^3}.\tag*{(5)}
\end{equation*}
\clearpage
\HistoricalHead{251}{R}{BEMERKUNGEN.}
\SourceLeaf{256}
Führt man die Differentiation auf den linken Seiten der Gleichungen (3)—(5) aus, multipliziert sie zur Elimination von $\dfrac{d^2\Delta}{dU^2}$ und $\dfrac{d\Delta}{dU}$ der Reihe nach mit
\[
\theta\frac{d\alpha}{dU}\cos\alpha-\frac{d\theta}{dU}\sin\alpha,\quad
\theta\frac{d\alpha}{dU}\sin\alpha+\frac{d\theta}{dU}\cos\alpha,\quad
-\frac{d\alpha}{dU}
\]
\noindent und addiert, so ergibt sich
\begin{equation*}
\begin{aligned}
&\Delta\frac{d^2\alpha}{dU^2}\frac{d\theta}{dU}-\Delta\frac{d\alpha}{dU}\frac{d^2\theta}{dU^2}-\Delta\mathbin{.}\theta\left(\frac{d\alpha}{dU}\right)^3\\
&\qquad=-A^3R\left(\frac1{R^3}-\frac1{r^3}\right)\left(\theta\frac{d\alpha}{dU}\cos(V-\alpha)+\frac{d\theta}{dU}\sin(V-\alpha)\right)
\end{aligned}\tag*{(6)}
\end{equation*}
\noindent und dies ist die Gleichung (a) der Nachlassnotiz, in der nur $A=1$ gesetzt ist. Man vergleiche hierzu den Brief von \textsc{Olbers} an \textsc{Gauss} vom 11. September 1802 und \textsc{Laplace}, \textit{Mécanique céleste}, Erster Teil, Buch II, No. 31 (Band I, S. 207 der Originalausgabe von 1799).

Um die Gleichung (b) abzuleiten, multipliziert man in ähnlicher Weise die Gleichungen (3)—(5) zur Elimination von $\dfrac{d^2\Delta}{dU^2}$ und $R$ der Reihe nach mit $-\theta\sin V$, $\theta\cos V$, $\sin(V-\alpha)$ und addiert.

Die Gleichungen (a) und (b) lassen sich auch aus I und II durch den Grenzübergang $\lim\Delta U=0$ ableiten, wobei noch zu beweisen ist, dass die in I und II vernachlässigten Glieder beim Grenzübergang verschwinden.

Die Gleichung (c) erhält man durch Multiplikation der Gleichung (3) beziehungsweise (4) mit $-\sin\alpha$ beziehungsweise $\cos\alpha$ und Addition; schließlich erhält man die Gleichung (d) durch Multiplikation der Gleichungen (3)—(5) mit $-\theta\cos\alpha$, $-\theta\sin\alpha$, $+1$ und Addition.

Die Gleichungen für $\log\Delta$ und $\log\Delta''$, S. 223, beruhen auf der Voraussetzung, dass sich die Logarithmen der Abstände von der Erde proportional zu den Zeitintervallen ändern, dass also
\[
\frac{\log\Delta''-\log\Delta'}{t''-t'}=\frac{\log\Delta'-\log\Delta}{t'-t}.
\]
\noindent\hspace*{\parindent}Mit der auf S. 229 im Zusammenhang mit der »zweiten Verbesserungsmethode« erwähnten »Aufgabe« hat sich \textsc{Gauss} mehrfach beschäftigt; dazu finden sich Notizen im Handbuch Bb, S. 15, und in der Scheda Ah, S. 5 (mit Beispielen), und \textsc{Gauss} hat diesen Teil seiner Untersuchungen in der Monatl. Corresp. vom Juni 1802 (Bd. VI, S. 87) veröffentlicht; vgl. auch \textit{Theoria motus}, art. 74.

Vielleicht ist es wünschenswert, hier die Ableitung der Formel für $p$ in der Fußnote auf S. 225 aus der vorhergehenden Gleichung anzugeben, da sie nicht sofort zu überblicken ist. Die Größen $\delta$ und $\varphi$ sind klein, ihr Kosinus ist nahezu gleich eins; setzt man also
\[
\frac{\cos\frac12\delta}{\cos\varphi\left(1-\frac{2\sin\frac14\delta^2}{p\cos\varphi}\surd(rr'\cos2\varphi)\right)}=1+\xi,
\qquad\cos2\varphi=1+x,
\]
\noindent so hat man unter Vernachlässigung der Quadrate von $x$ und $\xi$ näherungsweise:
\[
\begin{aligned}
m\surd p&=\frac{\delta rr'}3(1-x+2(1+x)(1+2\xi))\\
&=\delta rr'(1+\tfrac13x+\tfrac43\xi)\\
&=\delta rr'\mathord{{}^{3}\!\surd}(1+x+4\xi)\\
&=\delta rr'\mathord{{}^{3}\!\surd}(\cos2\varphi\mathbin{.}(1+\xi)^4).
\end{aligned}
\]
\noindent\hspace*{\parindent}Der auf S. 230 (letzte Zeile) von \textsc{Gauss} angegebene Wert für die größte Mittelpunktsgleichung ist eine Näherungsformel ähnlicher Art wie die vorstehende; \textsc{Gauss} verwendete häufig solche Näherungsausdrücke: man vergleiche Werke VII, 1906, S. 330, 332 u. a., insbesondere S. 335. Entwickelt man nach Potenzen von $e$, so ergibt die Näherungsformel die Reihe:
\[
2e+\frac{11}{48}e^3+\frac{528}{5120}e^5+\mathinner{\cdotp\cdotp\cdotp},
\]
\begin{flushright}32\textsuperscript{*}\end{flushright}
\clearpage
\HistoricalHead{252}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\SourceLeaf{257}
\noindent während der genaue Wert lautet:
\[
2e+\frac{11}{48}e^3+\frac{599}{5120}e^5+\mathinner{\cdotp\cdotp\cdotp}.
\]
\noindent\hspace*{\parindent}Außer den oben beim Text angegebenen wurden beim Abdruck noch einige weitere kleinere Schreibfehler korrigiert.

Es schien angebracht, im Vorstehenden die ältesten Zeugnisse der Arbeiten von \textsc{Gauss} auf diesem Gebiet abzudrucken, auch wenn sich viele Einzelheiten der \textit{Summarischen Übersicht} und der \textit{Theoria motus} entnehmen lassen.
\begin{flushright}\textsc{Brendel}.\end{flushright}
\begin{center}\rule{.24\linewidth}{.3pt}\end{center}
\clearpage
\endgroup

\clearpage
\begingroup
\NoSourceHead
\makeatletter\tagsleft@true\let\veqno\leqno\makeatother
\SourceLeaf{258}
\begin{center}
{\large\bfseries DIE GAUSS’SCHE METHODE\\ZUR BERECHNUNG EINER KREISBAHN\textsuperscript{*)}.}\par\medskip
\rule{\linewidth}{.3pt}\\
{\small [Aus W. \textsc{Klinkerfues}, Theoretische Astronomie, 1. Aufl., Braunschweig 1871, S. 63,\\
3. Aufl., herausgegeben von H. \textsc{Buchholz}, Braunschweig 1912, S. 237.]}\\
\rule{\linewidth}{.3pt}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{Der Verfasser [\textsc{Klinkerfues}] verdankt diese Methode den mündlichen Mitteilungen von \textsc{Gauss} anlässlich eines Auftrags zur Untersuchung der Bahn der Eunomia.}\endgroup
\noindent\hspace*{\parindent}Das Verfahren von \textsc{Gauss}, eine Kreisbahn an zwei vollständige Beobachtungen eines Planeten anzupassen, ermöglicht für die Ekliptik eine sehr bequeme Rechnung.

Wir beginnen damit, uns die Lage der Bahnebene zur Ekliptik sowie die Bedingungen der Aufgabe . . . . . in [der beigefügten] Abbildung zu veranschaulichen.
\begin{center}
\GaussFigure{g-039}{\begin{tikzpicture}[x=.53in,y=.53in,line width=.55pt,line cap=round,line join=round]
\draw (0,0)--(9.8,0);
\draw (1.95,0) .. controls (3.05,.77) and (4.35,1.30) .. (5.5,1.55)
  .. controls (6.10,1.70) and (6.95,1.80) .. (7.6,1.80)
  .. controls (8.45,1.83) and (9.10,1.70) .. (9.8,1.55);
\draw (4.15,0) .. controls (4.55,.61) and (5.02,1.12) .. (5.5,1.55)
  .. controls (6.02,2.08) and (6.52,2.48) .. (7.1,2.85)
  .. controls (8.05,3.47) and (9.02,3.84) .. (9.8,4.10);
\draw (6.75,0) .. controls (6.95,.63) and (7.30,1.30) .. (7.6,1.80)
  .. controls (8.02,2.43) and (8.48,3.02) .. (8.9,3.48)
  .. controls (9.20,3.73) and (9.53,3.95) .. (9.8,4.10);
\draw (5.75,0) .. controls (6.00,1.20) and (6.53,2.12) .. (7.1,2.85);
\draw (7.92,0) .. controls (7.88,1.44) and (8.28,2.65) .. (8.9,3.48);
\draw (4.45,0) .. controls (4.45,.11) and (4.39,.19) .. (4.32,.26);
\draw (7.05,0) .. controls (7.06,.11) and (6.98,.21) .. (6.87,.28);
\draw (5.84,1.63) .. controls (5.82,1.71) and (5.76,1.78) .. (5.73,1.79);
\draw (7.94,1.81) .. controls (7.95,1.92) and (7.87,2.03) .. (7.78,2.06);
\draw (9.46,3.98) .. controls (9.47,3.94) and (9.49,3.92) .. (9.52,3.92);
\node[below] at (.45,0) {$E$};
\node[below] at (1.95,0) {$\AstNode$};
\node[below] at (4.15,0) {$T$};
\node[below] at (5.75,0) {$A$};
\node[below] at (6.75,0) {$T'$};
\node[below] at (7.92,0) {$A'$};
\node[below] at (9.8,0) {$C$};
\node[above left,inner sep=1pt] at (5.5,1.55) {$P$};
\node[above left,inner sep=1pt] at (7.6,1.80) {$P'$};
\node[above,inner sep=1pt] at (7.1,2.85) {$\Pi$};
\node[right,inner sep=2pt] at (8.9,3.48) {$\Pi'$};
\node[above right,inner sep=1pt] at (9.8,4.10) {$D$};
\node[right,inner sep=2pt] at (9.8,1.55) {$O$};
\node at (4.55,.13) {$\gamma$};
\node at (7.15,.13) {$\gamma'$};
\node at (5.89,1.66) {$\eta$};
\node at (7.96,1.94) {$\eta'$};
\node at (9.39,3.90) {$\varepsilon$};
\end{tikzpicture}}
\end{center}
\clearpage
\HistoricalHead{254}{L}{THEORETISCHE ASTRONOMIE.}
\SourceLeaf{259}
Es sei $EC$ der Großkreis der Himmelskugel, der die Ekliptik darstellt; $T$ und $T'$ seien die Positionen der Erde auf dieser Kugel, d. h. diejenigen Punkte der Sphäre, auf die die Radiusvektoren der Erde bei den beiden Beobachtungen gerichtet sind. Durch jede vollständige Beobachtung wird die Richtung oder eine Gerade, auf der sich der Planet zum Zeitpunkt der Beobachtung befinden muss, vollständig bestimmt und damit auch die Lage der Ebene, die sich durch diese Gerade und den Radiusvektor der Erde bei derselben Beobachtung legen lässt. Diese Ebenen für die erste und die zweite Beobachtung werden in der Abbildung durch die Großkreise $TD$ und $T'D$ dargestellt, die sich in $D$ schneiden. $\AstNode PP'O$ sei die Bahnebene des Planeten, wobei $\AstNode$ der aufsteigende Knoten in der Ekliptik ist und $P$ und $P'$ die heliozentrischen Positionen des Planeten bei den beiden Beobachtungen sind. Die geozentrischen Positionen, in der Abbildung mit $\Pi$ und $\Pi'$ bezeichnet, liegen offenbar ebenfalls auf den Großkreisen $TD$ und $T'D$. Man sieht auch leicht, dass der Bogen $TP$ nichts anderes ist als der Winkel, den der Radiusvektor des Planeten mit dem Radiusvektor der Erde bei der ersten Beobachtung bildet; für $T'P'$ gilt dasselbe bei der zweiten Beobachtung. Diese beiden Bögen sind nicht von vornherein gegeben, wohl aber die Bögen $T\Pi$ und $T'\Pi'$, d. h. die Winkel, die die Beobachtungsrichtungen an der Erde mit den Verlängerungen der Radiusvektoren der Erde bei den beiden Beobachtungen bilden; diese . . . wollen wir . . . mit $\chi$ und $\chi'$ bezeichnen . . . Stellen $z$ und $z'$ die Winkel am Planeten im Dreieck aus Sonne, Erde und dem Planeten zu den Beobachtungszeiten $t$ und $t'$ dar, so gilt nach dem Vorhergehenden:
\[
\begin{aligned}
TP&=\chi-z,\\
T'P'&=\chi'-z',\\
T\Pi&=\chi,\\
T'\Pi'&=\chi'.
\end{aligned}
\]
\noindent\hspace*{\parindent}Der Kürze halber bezeichnen wir außerdem die sphärischen Winkel $TDT'$ mit $\varepsilon$, $DTC$ mit $\gamma$ und $DT'C$ mit $\gamma'$. Ziehen wir noch durch $\Pi$ und $\Pi'$ die Bögen $\Pi A$ und $\Pi'A'$ senkrecht zur Ekliptik, so gilt, wenn
\[
\begin{array}{rlll}
\lambda,\lambda'&\text{die geozentrischen}&\text{Längen}&\text{des Planeten,}\\
\beta,\beta'&\text{»}\quad\text{»}&\text{Breiten}&\text{»}\quad\text{»}\\
L,L'&\multicolumn{3}{l}{\text{die Längen der Erde bedeuten,}}
\end{array}
\]
\clearpage
\HistoricalHead{255}{R}{DIE GAUSS’SCHE METHODE ZUR BERECHNUNG EINER KREISBAHN.}
\SourceLeaf{260}
\[
\begin{aligned}
TA&=\lambda-L,\\
T'A'&=\lambda'-L',\\
\Pi A&=\beta,\\
\Pi'A'&=\beta',
\end{aligned}
\]
\noindent also nach den Formeln rechtwinkliger sphärischer Dreiecke
\begin{equation*}\operatorname{tg}\gamma=\frac{\operatorname{tg}\beta}{\sin(\lambda-L)},\tag*{(1)}\end{equation*}
\begin{equation*}\sin\chi=\frac{\sin\beta}{\sin\gamma}.\tag*{(2)}\end{equation*}
\noindent\hspace*{\parindent}Die Formel für $\chi$
\[
\cos\chi=\cos\beta\cos(\lambda-L)
\]
\noindent kann zur Kontrolle der Rechnung dienen. Bei einem gerade entdeckten Planeten, der sich noch in der Nähe seiner Opposition befindet, ist der Winkel $\chi$ in der Regel nicht groß, weshalb seine Bestimmung durch (1) und (2) der anderen vorzuziehen ist.

Bei der zweiten Beobachtung hat man analog:
\begin{equation*}\operatorname{tg}\gamma'=\frac{\operatorname{tg}\beta'}{\sin(\lambda'-L')},\tag*{(3)}\end{equation*}
\begin{equation*}\sin\chi'=\frac{\sin\beta'}{\sin\gamma'}.\tag*{(4)}\end{equation*}
\noindent\hspace*{\parindent}Nach der Berechnung von $\gamma$ und $\gamma'$ kann man nun sofort zur Auflösung des Dreiecks $TDT'$ übergehen, d. h. zur Bestimmung der beiden Seiten $TD$ und $T'D$ sowie des Winkels $TDT'$ oder $\varepsilon$ aus den Winkeln $\gamma$, $(180^0-\gamma')$ und der dazwischenliegenden Seite $TT'$ oder $L'-L$. Die \textsc{Gauss}’schen Dreiecksformeln liefern hier die Gleichungen:
\begin{align*}
\sin\tfrac12\varepsilon\mathbin{.}\sin\tfrac12(TD+T'D)&=\sin\tfrac12(L'-L)\sin\tfrac12(\gamma'+\gamma),\tag*{(5)}\\
\sin\tfrac12\varepsilon\mathbin{.}\cos\tfrac12(TD+T'D)&=\cos\tfrac12(L'-L)\sin\tfrac12(\gamma'-\gamma),\tag*{(6)}\\
\cos\tfrac12\varepsilon\mathbin{.}\sin\tfrac12(TD-T'D)&=\sin\tfrac12(L'-L)\cos\tfrac12(\gamma'+\gamma),\tag*{(7)}\\
\cos\tfrac12\varepsilon\mathbin{.}\cos\tfrac12(TD-T'D)&=\cos\tfrac12(L'-L)\cos\tfrac12(\gamma'-\gamma).\tag*{(8)}
\end{align*}
\noindent\hspace*{\parindent}Hat man diese vorbereitenden Rechnungen abgeschlossen, so erhält man für jede Hypothese über den Wert von $r$, also den Abstand des Planeten von der Sonne, sofort die Bögen $DP$ und $DP'$, aus denen man dann in
\clearpage
\HistoricalHead{256}{L}{THEORETISCHE ASTRONOMIE.}
\SourceLeaf{261}
\noindent Verbindung mit dem von ihnen eingeschlossenen Winkel $\varepsilon$ die Seite $PP'$ des Dreiecks $PDP'$, d. h. den heliozentrischen Bogen $PP'$, der bei richtiger Hypothese gleich $\dfrac{k(t'-t)}{r^{\frac32}}$ sein soll, bestimmen kann. Denn ein Blick auf die Abbildung zeigt, dass
\begin{align*}
DP&=DT-PT=DT-(\chi-z),\tag*{(9)}\\
DP'&=DT'-P'T'=DT'-(\chi-z'),\tag*{(10)}
\end{align*}
\noindent während
\[
\sin z=\frac{R\sin\chi}{r},\qquad\sin z'=\frac{R'\sin\chi'}{r};
\]
\noindent dabei stellen $R$ und $R'$ die Radiusvektoren der Erde dar.

Setzen wir der Kürze halber
\[
\text{Winkel }DPO=\eta,\qquad\text{Winkel }DP'O=\eta',
\]
\noindent so erhalten wir wieder nach den \textsc{Gauss}’schen trigonometrischen Formeln:
\begin{align*}
\sin\tfrac12PP'\sin\tfrac12(\eta'+\eta)&=\sin\tfrac12\varepsilon\sin\tfrac12(DP+DP'),\tag*{(11)}\\
\cos\tfrac12PP'\sin\tfrac12(\eta'-\eta)&=\sin\tfrac12\varepsilon\cos\tfrac12(DP+DP'),\tag*{(12)}\\
\sin\tfrac12PP'\cos\tfrac12(\eta'+\eta)&=\cos\tfrac12\varepsilon\sin\tfrac12(DP-DP'),\tag*{(13)}\\
\cos\tfrac12PP'\cos\tfrac12(\eta'-\eta)&=\cos\tfrac12\varepsilon\cos\tfrac12(DP-DP'),\tag*{(14)}
\end{align*}
\noindent aus denen sich $PP'$, $\eta'$ und $\eta$ ergeben. Die beiden zuletzt genannten Größen $\eta$ und $\eta'$ sind erst von Interesse, wenn man den endgültigen Wert von $r$ gefunden hat. Deshalb ist es vorteilhaft, sie bei den Versuchen zu eliminieren. Dazu addiert man die Gleichungen (11) und (13), nachdem man jeweils beide Seiten quadriert hat. Daraus ergibt sich:
\begin{equation*}
\begin{aligned}
\sin\tfrac12PP'{}^2&=\sin\tfrac12\varepsilon^2\sin\tfrac12(DP+DP')^2\\
&\quad+\cos\tfrac12\varepsilon^2\sin\tfrac12(DP-DP')^2,
\end{aligned}\tag*{(15)}
\end{equation*}
\noindent (wobei es kaum nötig scheint, darauf hinzuweisen, dass sich der Exponent 2 nicht auf die in Klammern stehenden Bögen, sondern auf das Quadrieren des Sinus bezieht).

Hat man die endgültige Lösung gefunden, so rechnet man nach den Formeln (9) und (12), sodass auch $\eta$ und $\eta'$ bekannt werden. Ein weiterer Blick auf [die] Abbildung zeigt uns, wie die drei Bahnelemente $\AstNode$, $i$ und der Abstand vom Knoten bei der ersten Beobachtung, also das Argument der Breite $u$,
\clearpage
\HistoricalHead{257}{R}{DIE GAUSS’SCHE METHODE ZUR BERECHNUNG EINER KREISBAHN.}
\SourceLeaf{262}
\noindent durch Auflösung des Dreiecks $P\AstNode T$ zu finden sind. In diesem gilt offenbar:
\[
\begin{aligned}
\text{Winkel }P\AstNode T&=i=\text{Neigung der Bahnebene zur Ekliptik,}\\
\AstNode P&=u,\\
\AstNode T&=L-\AstNode,
\end{aligned}
\]
\noindent und da außerdem für die Winkel $\AstNode PT=\eta$ und $PT\AstNode=180^0-\gamma$ gilt und $PT=\chi-z$ ist, folgt aus den Dreiecksformeln:
\begin{align*}
\sin\tfrac12i\sin\tfrac12[u+(L-\AstNode)]&=\sin\tfrac12(\chi-z)\sin\tfrac12(\gamma+\eta),\tag*{(16)}\\
\sin\tfrac12i\cos\tfrac12[u+(L-\AstNode)]&=\cos\tfrac12(\chi-z)\sin\tfrac12(\gamma-\eta),\tag*{(17)}\\
\cos\tfrac12i\sin\tfrac12[u-(L-\AstNode)]&=\sin\tfrac12(\chi-z)\cos\tfrac12(\gamma+\eta),\tag*{(18)}\\
\cos\tfrac12i\cos\tfrac12[u-(L-\AstNode)]&=\cos\tfrac12(\chi-z)\cos\tfrac12(\gamma-\eta).\tag*{(19)}
\end{align*}
\noindent\hspace*{\parindent}Zur Kontrolle der Rechnung dient die Übereinstimmung der Werte für $i$, also für die Neigung, die sich einerseits aus (16) und (17) über $\sin\tfrac12i$ und andererseits aus (18) und (19) über $\cos\tfrac12i$ ergeben.

Zur weiteren Überprüfung der Richtigkeit kann man noch das Dreieck $\AstNode P'T'$ zur Bestimmung der Bahnelemente verwenden.

Daraus ergibt sich auch:
\begin{align*}
\sin\tfrac12i\sin\tfrac12[u'+(L'-\AstNode)]&=\sin\tfrac12(\chi'-z')\sin\tfrac12(\gamma'+\eta'),\tag*{(20)}\\
\sin\tfrac12i\cos\tfrac12[u'+(L'-\AstNode)]&=\cos\tfrac12(\chi'-z')\sin\tfrac12(\gamma'-\eta'),\tag*{(21)}\\
\cos\tfrac12i\sin\tfrac12[u'-(L'-\AstNode)]&=\sin\tfrac12(\chi'-z')\cos\tfrac12(\gamma'+\eta'),\tag*{(22)}\\
\cos\tfrac12i\cos\tfrac12[u'-(L'-\AstNode)]&=\cos\tfrac12(\chi'-z')\cos\tfrac12(\gamma'-\eta').\tag*{(23)}
\end{align*}
\noindent\hspace*{\parindent}Das Argument der Breite bei der zweiten Beobachtung, $u'$, muss noch die Bedingung erfüllen, dass $u'-u=PP'=\dfrac{k(t'-t)}{r^{\frac32}}$ gilt, was immer der Fall sein wird, wenn die Rechnung zuvor in allen Teilen genau durchgeführt worden ist.
\begin{center}\rule{.24\linewidth}{.3pt}\end{center}
\clearpage
\endgroup

\clearpage\begingroup\NoSourceHead\pdfbookmark[0]{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. NACHTRÄGE ZU BAND VI.}{de-div-264-0}\hypertarget{de-div-264-0}{}\zlabel{de-div-264-0}\SourceLeaf{264}
\HistoricalFoot{}{33\textsuperscript{*}}
\begin{center}
\vspace*{2.5in}
{\Large PRAKTISCHE UND SPHÄRISCHE\\[.15in]ASTRONOMIE.}\\[.45in]
{\large NACHTRÄGE ZU BAND VI.}
\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\SourceLeaf{266}
\def\Bsec#1#2{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\def\Barc#1#2{#1\mathord{\overset{\prime\prime}{,}}#2}
\begin{center}
{\Large\bfseries [ASTRONOMISCHE BEOBACHTUNGEN\\AUS DER BRAUNSCHWEIGER ZEIT.]}\par\medskip
{\large\bfseries VERÖFFENTLICHUNGEN UND BRIEFWECHSEL.}\par\medskip
\textbf{[I.]}\par\smallskip
\textbf{[LÄNGENBESTIMMUNG VON BRAUNSCHWEIG, HELMSTÄDT UND\\WOLFENBÜTTEL.]}
\end{center}
\noindent\rule{\linewidth}{.35pt}
\begin{center}\small
[Monatliche Correspondenz. Band X. S. 302--307. 1804 October.\\
Aus v. \textsc{Zach}s Bericht über die Kgl. preußische trigonometrische Vermessung von Thüringen usw.]
\end{center}
\noindent\rule{\linewidth}{.35pt}
\begin{center}\textls[100]{\{1. Braunschweig.\}}\end{center}
\noindent\hspace*{\parindent}\{Der Geheime Rat Freiherr von \textsc{Ende} und Dr. \textsc{Gauss} in Braunschweig waren so freundlich, unsere Brockensignale in Braunschweig, Helmstädt und Wolfenbüttel zu beobachten. Der Geheime Rat von Ende hatte seinen eigenen \textsc{Arnold}'schen Chronometer, und Dr. \textsc{Gauss} schickte ich zu diesem Zweck einen ebensolchen. Ersterer beobachtete in seiner Wohnung in der Steinstrasse, letzterer an der Südseite der Stadt im Garten des Kaufmanns \textsc{Köppe}, etwa 400 Pariser Fuß westlich und 3500 Fuß südlich vom Andreas-Thurm. Die Wohnung des Freiherrn von \textsc{Ende} liegt $\Bsec15$ östlich von \textsc{Köppe}s Garten. Da die Witterung nicht die günstigste war, musste man bisweilen auf einzelne Höhenmessungen zurückgreifen, um die Zeitbestimmung vornehmen zu können. Darin ist wahrscheinlich auch der Grund für die kleinen Unterschiede zu suchen, die sich bei der Bestimmung der Länge von Braunschweig zeigen. Diese Bestimmungen lauten also:
\clearpage\SourceLeaf{267}\HistoricalHead{262}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. VERÖFFENTLICHUNGEN UND BRIEFWECHSEL.}
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}

\end{center}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[Handschriftliche Bemerkung von \textsc{Gauss} in seinem Exemplar:]
\[
%
\]
}\endgroup
\clearpage\SourceLeaf{268}\HistoricalHead{263}{R}{LÄNGENBESTIMMUNG VON BRAUNSCHWEIG, HELMSTÄDT UND WOLFENBÜTTEL.}
\noindent\hspace*{\parindent}Nach diesen Beobachtungen liegt die Wohnung des Freiherrn von \textsc{Ende} in Braunschweig $32^{\mathrm m}\,\Bsec{47}{34}$ von Paris entfernt, was von Ferro aus gerechnet einer geografischen Länge von $28^0\,11'\,50''$ entspricht; für den Garten des Kaufmanns \textsc{Köppe} sind es $32^{\mathrm m}\,\Bsec{48}{84}$\textsuperscript{[*)]} oder, von Ferro aus gerechnet, $28^0\,12'\,\Barc{12}5$.
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Von \textsc{Gauss} in seinem Exemplar eigenhändig korrigiert zu] $32^{\mathrm m}\,45^{\mathrm s}\,86$.}\endgroup

Auch hier ist dieselbe Überprüfung möglich wie bei Magdeburg. Dr. \textsc{Gauss} beobachtete nämlich die Bedeckung desselben Sterns $\varepsilon$ im Widder durch den Mond\textsuperscript{[**)]}. Stellen wir die vom Kanoniker \textsc{David} berechneten wahren Konjunktionszeiten nochmals zusammen und leiten daraus die Längenunterschiede ab, so erhalten wir aus dieser Beobachtung für den Längenunterschied zwischen Braunschweig und Paris je nach der Beobachtung
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Im Brief an \textsc{Olbers} vom 12. August 1803 schreibt \textsc{Gauss}:] Am $9^{\mathrm{ten}}$ habe ich auch den Austritt von $\varepsilon$ Arietis um $10^{\mathrm h}\,38^{\mathrm m}\,\Bsec{39}5$ m[ittlere] Z[eit] beobachtet, wie ich glaube, \textls[120]{sehr} gut; von \textsc{Ende} sah ihn mit einem nur sehr notdürftig aufgestellten oder vielmehr aufgehängten, vielleicht auch an sich schwächeren Fernrohr $8^{\mathrm s}$ später. Sollten Sie den Austritt auch beobachtet [haben], bitte ich um Mitteilung. [Vgl. auch Monatl. Corresp., Band VIII, S. 468.]}\endgroup
\begin{center}
\begin{tabular}{lr}
von Magdeburg&$32^{\mathrm m}\,\Bsec{45}5$\\
\phantom{von }Wien&$32\quad50{,}0$\\
\phantom{von }Prag&$32\quad40{,}5$\\
\phantom{von }Leipzig&$32\quad39{,}3$\\
\phantom{von }Danzig&$32\quad50{,}0$\\\cline{1-2}
\phantom{von }Mittel&$32^{\mathrm m}\,\Bsec{45}1$
\end{tabular}
\end{center}
\noindent Diese astronomische Bestimmung weicht um $\Bsec2{99}$\textsuperscript{[***)]} von der terrestrischen ab. Bemerkenswert ist, dass die Braunschweiger und die Magdeburger Beobachtung dieser Sternbedeckung den Längenunterschied für beide Städte am genauesten ergeben. Dr. \textsc{Gauss} überprüfte diese Länge noch auf eine andere Weise: Er hatte in \textsc{Köppe}s Garten mit seinem Sextanten Azimute des Brockens gemessen. Aus diesen Messungen und der Polhöhe $52^0\,15'\,30''$ berechnete er den Längenunterschied von $\Bsec{22}9$. Da Seeberg $\Bsec{27}0$ östlich vom Brocken liegt, ergibt sich daraus für Seeberg und Braunschweig ein Längenunterschied von $\Bsec{49}9$. Die terrestrische Bestimmung weicht davon um $\Bsec23$ ab.
\begingroup\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Von \textsc{Gauss} in seinem Exemplar eigenhändig korrigiert zu] $\Bsec07$.}\endgroup

\begingroup\raggedright Die Breite seiner Wohnung bestimmte der Freiherr v. E. aus vielen Zirkummeridianhöhen der Sonne folgendermaßen:\par\endgroup
\clearpage\SourceLeaf{269}\HistoricalHead{264}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. VERÖFFENTLICHUNGEN UND BRIEFWECHSEL.}
\begin{center}
\begin{tabular}{rrrr}
1803&6.&Aug.&$52^0\,15'\,\Barc{47}6$\\
»&7.&»&$55{,}1$\\
»&16.&»&$55{,}2$\\\hline
\multicolumn{3}{l}{Mittel}&$52^0\,15'\,\Barc{52}6$.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Dr. \textsc{Gauss} hat im vorigen Sommer in \textsc{Köppe}s Garten eine Polhöhe von $52^0\,15'\,35''$ ermittelt; fast derselbe Wert ergibt sich aus der Reduktion der Polhöhe seiner früheren Wohnung, für die er $52^0\,16'\,5''$ bestimmt hatte und die $30''$ weiter nördlich liegt. Im Sept[ember] 1800 ergab meine Beobachtung im Hotel d'Angleterre für diese Breite $52^0\,15'\,43''$ (M. C., II. Bd., S. 562). Daraus ergäbe sich für die Breite von Dr. \textsc{Gauss} ein etwas kleinerer Wert, nach der obigen Bestimmung des Freiherrn v. \textsc{Ende} in seiner Wohnung hingegen ein etwas größerer.\}
\begin{center}\textls[100]{\{2. Helmstädt.\}}\end{center}
\noindent\hspace*{\parindent}\{Am 18. August [1803] begaben sich der Geheime Rat von \textsc{Ende} und Dr. \textsc{Gauss} nach Helmstädt. Nachdem sie dort im Garten des Hofrats \textsc{Pfaff} ein Dutzend korrespondierende Sonnenhöhen gemessen hatten, beobachteten sie anschließend am Abend des 19. Aug. folgende Signale vom Brocken:
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c|rrr|rrr|r}
\hline\hline
1803&\multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\auf dem Seeberg}}&\multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\in Helmstädt}}&\shortstack{Länge in Zeiteinheiten\\östlich vom Seeberg}\\\hline\hline
19. August&$6^{\mathrm h}$&$0^{\mathrm m}$&$\Bsec{16}5$&$6^{\mathrm h}$&$1^{\mathrm m}$&$\Bsec{24}7$&$1^{\mathrm m}\quad\Bsec82$\\
&&20&$16{,}2$&&21&$24{,}9$&$8{,}7$\\
&&30&$16{,}2$&&31&$24{,}6$&$8{,}4$\\
&&40&$16{,}0$&&41&$25{,}1$&$9{,}1$\\
&&50&$16{,}5$&&51&$25{,}1$&$8{,}6$\\
&7&0&$16{,}7$&7&1&$25{,}2$&$8{,}5$\\
&9&10&$16{,}6$&9&11&$26{,}9$&$10{,}3$\\
&&20&$16{,}2$&&21&$26{,}8$&$10{,}6$\\
&&30&$16{,}6$&&31&$26{,}7$&$10{,}1$\\
&&40&$16{,}7$&&41&$26{,}9$&$10{,}2$\\
&&50&$17{,}1$&&51&$26{,}7$&$9{,}6$\\\hline
\multicolumn{4}{l}{Anzahl der Signale 11}&\multicolumn{4}{r}{Mittel\quad$1^{\mathrm m}\quad\Bsec9{30}$}
\end{tabular}
\end{center}
\clearpage\SourceLeaf{270}\HistoricalHead{265}{R}{LÄNGENBESTIMMUNG VON BRAUNSCHWEIG, HELMSTÄDT UND WOLFENBÜTTEL.}
\noindent\hspace*{\parindent}Am 21. August wurden im Gasthof zum Erbprinzen korrespondierende Höhen und anschließend folgende Signale beobachtet:
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c|rrr|rrr|r}
\hline\hline
1803&\multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\auf dem Seeberg}}&\multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\in Helmstädt}}&\shortstack{Länge in Zeiteinheiten\\östlich vom Seeberg}\\\hline\hline
21. August&$9^{\mathrm h}$&$10^{\mathrm m}$&$\Bsec56$&$9^{\mathrm h}$&$11^{\mathrm m}$&$\Bsec{14}5$&$1^{\mathrm m}\quad\Bsec89$\\
&&20&$5{,}5$&&21&$14{,}2$&$8{,}7$\\
&&30&$5{,}6$&&31&$14{,}6$&$9{,}0$\\
&&40&$5{,}8$&&41&$14{,}3$&$8{,}5$\\
&&50&$6{,}0$&&51&$14{,}4$&$8{,}4$\\
&10&0&$5{,}5$&10&1&$14{,}5$&$9{,}0$\\\hline
\multicolumn{4}{l}{Anzahl der Signale 6}&\multicolumn{4}{r}{Mittel\quad$1^{\mathrm m}\Bsec8{75}$}
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Da der Garten des Hofrats \textsc{Pfaff} und der Gasthof zum Erbprinzen ungefähr auf demselben Meridian liegen, kann man für den Längenunterschied zwischen dem Seeberg und Helmstädt $1^{\mathrm m}\Bsec9{03}$ ansetzen. Das ergibt, auf Paris bezogen, $34^{\mathrm m}\Bsec{44}{03}$ oder eine auf Ferro bezogene Länge von $28^0\,41'\,\Barc0{45}$.

Am 19. August wurden im Garten des Hofrats \textsc{Pfaff} acht Zirkummeridianhöhen der Sonne beobachtet, die für die Polhöhe dieses Ortes $52^0\,13'\,\Barc{37}7$ ergaben. Acht solcher Höhen, die am 21. Aug. im Gasthof zum Erbprinzen gemessen wurden, ergaben eine Polhöhe von $52^0\,13'\,\Barc{51}5$. Auf meiner Harzreise im Jahr 1793 ermittelte ich anhand einiger Winkelbeobachtungen auf dem Brocken durch Interpolation für die Hauptkirche in Helmstädt eine Breite von $52^0\,12'\,58''$ und eine Länge von $28^0\,40'\,10''$. Das ist für die Methode, nach der ich diese Bestimmungen vorgenommen und berechnet hatte (Berl. Astr. Jahrb., 1799, S. 141), immerhin sehr genau.\}
\begin{center}\textls[100]{\{3. Wolfenbüttel.\}}\end{center}
\noindent\hspace*{\parindent}\{In Wolfenbüttel wurden am 25. August im Pavillon des Drosten von \textsc{Rodenberg}, nahe beim Schloss, sechzehn Paare korrespondierender Sonnenhöhen und anschließend folgende Feuersignale beobachtet:
\HistoricalFoot{XI\textsubscript{1}.}{34}
\clearpage\SourceLeaf{271}\HistoricalHead{266}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. VERÖFFENTLICHUNGEN UND BRIEFWECHSEL.}
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c|rrr|rrr|r}
\hline\hline
1803&\multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\auf dem Seeberg}}&\multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\in Wolfenbüttel}}&\shortstack{Länge in Zeiteinheiten\\westlich vom Seeberg}\\\hline\hline
25. August&$8^{\mathrm h}$&$59^{\mathrm m}$&$\Bsec{41}7$&$8^{\mathrm h}$&$58^{\mathrm m}$&$\Bsec{54}8$&$\Bsec{46}9$\\
&9&9&$41{,}6$&9&8&$53{,}9$&$47{,}6$\\
&&19&$41{,}5$&&18&$54{,}0$&$47{,}5$\\
&&29&$41{,}8$&&28&$54{,}1$&$47{,}7$\\
&&39&$41{,}9$&&38&$54{,}2$&$47{,}7$\\
&&49&$41{,}9$&&48&$54{,}6$&$47{,}3$\\
&&59&$42{,}1$&&58&$54{,}3$&$47{,}8$\\\hline
\multicolumn{4}{l}{Anzahl der Signale 7}&\multicolumn{4}{r}{Mittel\quad$\Bsec{47}{50}$}
\end{tabular}
\end{center}
\noindent Das ergibt eine auf Paris bezogene östliche Länge von $32^{\mathrm m}\Bsec{47}5$ und eine auf Ferro bezogene Länge von $28^0\,11'\,\Barc{52}5$. Zehn Meridianhöhen der Sonne in Wolfenbüttel ergaben eine Polhöhe von $52^0\,9'\,29''$. Meine Bestimmung für Wolfenbüttel vom Brocken aus, bei der ich anhand gemessener Winkel interpolierte, ergibt eine Breite von $52^0\,8'\,44''$ und eine Länge von $28^0\,11'\,39''$.\}
\clearpage\endgroup

\GaussFitTablestrue
\clearpage\begingroup
\hypertarget{de-native-271-II}{}
\HistoricalHead{266}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. VERÖFFENTLICHUNGEN UND BRIEFWECHSEL.}
\def\Bsec#1#2{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\def\BCeres{\mathord{\tikz[baseline=-.2ex,x=1em,y=1em,line width=.045em]{
  \draw (.40,.47) .. controls (.30,.66) and (.02,.58) .. (.04,.36) .. controls (.06,.20) and (.25,.18) .. (.35,.29);
  \draw (.32,.34)--(.32,-.02);
  \draw (.19,.10)--(.46,.10);}}}
\def\BJuno{\mathord{\tikz[baseline=-.2ex,x=1em,y=1em,line width=.045em]{
  \draw (.23,.72)--(.23,-.04);
  \draw (.05,.63)--(.41,.39) (.05,.39)--(.41,.63);
  \draw (.06,.13)--(.40,.13);}}}
\begin{center}
[II.]\\[.6em]
[BEOBACHTUNGEN VON PLANETEN.]\\[.7em]
\textsc{Gauss} an \textsc{Olbers}.
\end{center}
\begin{center}\small
\rule{.94\linewidth}{.35pt}\\
{}[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II\textsubscript{1}, 1900, S. 201—202, 234, 236, 251.]\\
\rule{.94\linewidth}{.35pt}
\end{center}
\begin{center}Braunschweig, 7. September 1804. — [Beobachtungen der Ceres.]\end{center}
\noindent . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Endlich hatte auch ich zum ersten Mal das Vergnügen, unsere $\BCeres$ hier in Braunschweig zu beobachten. Am 29. August ging sie 32 Ceti um $11^{\mathrm h}18^{\mathrm m}2^{\mathrm s}$ im Mittel aus 3 gut übereinstimmenden Beobachtungen um $\Bsec{23}5$ voraus und stand um $11^{\mathrm h}31^{\mathrm m}11^{\mathrm s}$ um $1'3''$ weiter nördlich. Daraus erhalte ich:
\begin{center}\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{rlrl}
&&&Differenz zur Ephemeride\\
$11^{\mathrm h}18^{\mathrm m}2^{\mathrm s}$ mittlere Zeit&Scheinbare Rektaszension&$15^0\;0'\,32''$&$-7'\,32''$\\
&Scheinbare Deklination&$9^0\,55'\,23''$ südlich&$+4'\;3''$.
\end{tabular}
\end{center}
\clearpage\SourceLeaf{272}\HistoricalHead{267}{R}{BEOBACHTUNGEN VON PLANETEN IN BRAUNSCHWEIG.}
\noindent\hspace*{\parindent}. . . . . . Vorgestern habe ich die $\BCeres$ wieder beob[achtet]; doch die Beobachtungen, die unterbrochen wurden, stimmten schlecht überein. Nach der einen folgte sie
\begin{center}um $11^{\mathrm h}1^{\mathrm m}$ 28 Ceti um $22^{\mathrm s}$ und ging 30 um $78^{\mathrm s}$ voraus,\end{center}
\noindent nach der $2^{\mathrm{ten}}$
\begin{center}um $11^{\mathrm h}16^{\mathrm m}$ 28 Ceti um $19^{\mathrm s}$ und lag vor $30:81^{\mathrm s}$.\end{center}
\noindent Die Deklination beträgt im Mittel aus beiden Beobachtungen $10^0\,36'\,52''$. Sie ist jedoch noch unsicherer, da der Deklinationsunterschied im Verhältnis zum Durchmesser des Gesichtsfeldes gerade sehr ungünstig war. . . . . . .
\begin{center}Braunschweig, 23. November 1804. — [Beobachtungen der Juno.]\end{center}
\noindent . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Ich selbst habe die Juno noch am 16., 18. und 19. beobachtet und mit dem $\ast$ 8. Größenklasse verglichen, der nördl[ich] folgte. Die Beobachtungen sind aber alle nicht sehr zuverlässig, besonders die Deklination
\begin{center}\small\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{r rrr rrr rrr l}
&\multicolumn{3}{c}{M[ittlere] Z[eit]}&&&&&&&\\
Nov. 16.&$6^{\mathrm h}$&$39^{\mathrm m}$&$56^{\mathrm s}$&$356^0$&$17'$&$58''$&$10^0$&$59'$&$25''$&\\
18.&6&21&6&356&33&56&10&58&41&\\
19.&6&4&43&356&42&47&10&58&34&wohl zu groß
\end{tabular}
\end{center}
\noindent u[nd] nur auf eine einzige Beobachtung gestützt. . . . . . .
\begin{center}Braunschweig, 7. December 1804. — [Beobachtung der Ceres.]\end{center}
\noindent . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Ceres habe ich am 4. Dec[ember] ebenfalls beobachtet:
\begin{center}$7^{\mathrm h}10^{\mathrm m}\qquad 2^0\,48'\,9''\qquad 10^0\,57'\,45''.$\end{center}
\noindent Die Ephemeride gibt also die Rektaszension um $6'$ zu klein und die Deklination um $3\tfrac34{}'$ zu groß an. . . . .
\begin{center}Braunschweig, 7. December 1804. — [Beobachtung der Juno.]\end{center}
\noindent\hspace*{\parindent}Seit meinem letzten Brief . . . habe ich noch gar keine weiteren Beobachtungen der Juno von auswärts erhalten; Ihre vom 18. Nov. und die Seeberger vom 6. Nov. waren also die letzten. Da ich jedoch wünschte, meinen astronomischen Freunden eine verbesserte Ephemeride mitteilen zu können, habe ich
\HistoricalFoot{}{34\textsuperscript{*}}
\clearpage\SourceLeaf{273}\HistoricalHead{268}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. VERÖFFENTLICHUNGEN UND BRIEFWECHSEL.}
\noindent am 4. Dec. die $\BJuno$ wieder einmal selbst beobachtet und wiederholt mit 17 Bode und dem darauf folgenden $\ast$ 7. 8. Größenklasse verglichen. Die Position dieser Sterne habe ich selbst aus der \textit{Hist. Cél.} abgeleitet und damit Folgendes gefunden:
\begin{center}\small
Dec. 4.\quad $6^{\mathrm h}43^{\mathrm m}$ mittlere Zeit\quad Rektaszension $359^0\,42'\,17''$\quad Deklination $10^0\,16'\,3''$.
\end{center}
\noindent Die Beobachtungen stimmten nicht schlecht überein, doch wirkt sich ein etwaiger Fehler in der Größe des Gesichtsfeldes ausschließlich auf die Deklination aus . . . . . .
\begin{center}Braunschweig, 12. Februar 1805. — [Beobachtungen der Juno.]\end{center}
\noindent . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Ich selbst habe die Juno nur noch zweimal beobachtet, am 26. Januar und am 1. Febr[uar]; am letztgenannten Tag habe ich sie eigentlich nur gesehen, da 240 Ceti Bode, mit dem ich sie ein paarmal verglich, zu weit nördlich stand, um daraus eine brauchbare Position abzuleiten.

Die Beobachtung vom 26. Januar lautet:
\begin{center}$1805\ \text{Jan.}\ 26.\qquad 7^{\mathrm h}1^{\mathrm m}47^{\mathrm s}\qquad 28^0\,43'\,5''\qquad 2^0\,50'\,53''.$\end{center}
\noindent Ich habe diese Beobachtung, die auf 5 Vergl[eichungen] mit einem $\ast$ 8. Gr[ößenklasse] bei $17^0\,58'$, $3^0\,1'$ beruht, noch nicht mit den Bahnelementen verglichen. . . . . . .
\begin{center}\small BEMERKUNGEN.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Zu I. — Der bekannte und einflussreiche Direktor der Seeberger Sternwarte v. \textsc{Zach} erhielt vom König von Preussen den Auftrag zu einer Gradmessung, die von der bayerischen Grenze über den Seeberg bei Gotha bis nach Westfalen reichen sollte und über die er in der Monatlichen Correspondenz, Jahrgang 1804, berichtet. Anfang August 1803 ging er auf den Brocken, von wo aus er fast täglich Pulversignale gab, die von anderen Punkten aus für Längenbestimmungen beobachtet wurden. Er hatte auch \textsc{Gauss} gebeten, an diesen Beobachtungen teilzunehmen.

Zu II sind Kreismikrometerbeobachtungen von Planeten zusammengestellt, die aus Braunschweig stammen und die \textsc{Gauss} selbst nicht veröffentlicht hat.
\begin{flushright}\textsc{Brendel}.\end{flushright}
\endgroup
\begin{center}\rule{.24\linewidth}{.5pt}\end{center}
\clearpage\endgroup
\GaussFitTablesfalse
\clearpage\begingroup\NoSourceHead\SourceLeaf{274}
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\begin{center}
{\large [VERSCHIEDENE BEOBACHTUNGEN\\IN GÖTTINGEN.]}\\[1em]
NACHLASS, VERÖFFENTLICHUNGEN UND\\BRIEFWECHSEL.
\end{center}
\begin{center}\small
\rule{.92\linewidth}{.35pt}\\
Tagebuch der astronomischen Beobachtungen an der königlichen Sternwarte in Göttingen.\\
{}[Erster Band; begonnen] November 1808.\\
\rule{.92\linewidth}{.35pt}
\end{center}
\noindent [1. Seite] 12, 1808 December 18.

\{Austritt des I. $\ObsJupiter$-Mondes, beobachtet von Herrn Prof[essor] \textsc{Gauss} mit einem Reflektor von 10 Fuß bei geringster Vergrößerung
\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{l lrrr}
\raisebox{-.5\normalbaselineskip}{um $22^{\mathrm h}29^{\mathrm m}58^{\mathrm s}$ nach Shelton\}\textsuperscript{[*)]} ist in}&Sternzeit&$22^{\mathrm h}$&$31^{\mathrm m}$&$\ObsSec80$\\
&Mittlere Zeit&4&42&$44{,}7$\textsuperscript{[**)]}.
\end{tabular}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Hardings} Handschrift.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Gauss}’ Handschrift.]}\endgroup
\noindent [2. Seite] 55, 1809 September 4.

Der Eintritt von $\lambda$ Geminorum erfolgte unter dem Horizont; der Austritt wurde am dunklen, aber sichtbaren Mondrand beobachtet
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{l r|l}
von Herrn Dr. \textsc{Schumacher} mit&&also in $\ast$-Zeit $(1^{\mathrm m}\ObsSec{47}{18}+\text{Uhrzeit})$\\
\quad Short&$0^{\mathrm h}28^{\mathrm m}\ObsSec{13}3$&$0^{\mathrm h}30^{\mathrm m}\ObsSec0{48}=13^{\mathrm h}35^{\mathrm m}\ObsSec86$ M. Z.\\
von mir mit Herschel&$28\;13{,}5$&$30\;0{,}68=13\;35\;8{,}8$\\
von Herrn Professor \textsc{Harding}&&\\
\quad mit großem Dollond&$28\;14{,}0$&$30\;1{,}18=13\;35\;9{,}3$.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Sehr gute Beobachtung\textsuperscript{[***)]}.
\begingroup\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Vgl. auch den Brief von \textsc{Gauss} an \textsc{Olbers} vom 12. September 1809 und den an \textsc{Bessel} vom selben Tag.]}\endgroup
\clearpage\SourceLeaf{275}\HistoricalHead{270}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. NACHLASS.}
\noindent [3. Seite] 58, 1809 October 3.

Bei zieml[ich] klarer Luft, obwohl sich später ein dichter Nebel ausbreitete, wurde Vesta viermal mit einem Stern aus der \textit{Histoire Céleste}, $a$, p. 253, 1797 Febr. 17
\begin{center}\begin{tabular}{c|c|c|c|c}
8&$6^{\mathrm h}56^{\mathrm m}\ObsSec{33}5$&$6^{\mathrm h}57^{\mathrm m}\ObsSec24$&—&$28^0\,57'\,20''$
\end{tabular}\end{center}
\noindent verglichen; ein anderer Stern ohne Bezeichnung, $b$, [der] etwa $15'$ weiter nördlich stehen dürfte, wurde dabei ebenfalls beobachtet. Vesta war von der 8. Größenklasse
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{r r l|r r|r r}
\multicolumn{3}{c}{$\ObsVesta$}&\multicolumn{2}{c}{$a$}&\multicolumn{2}{c}{$b$}\\\hline
$2^{\mathrm h}\;1^{\mathrm m}53^{\mathrm s}$&$4^{\mathrm m}37^{\mathrm s}$&S[üdlich]&$4^{\mathrm m}47^{\mathrm s}\mathord{:}\mathord{:}\mathord{:}$&$7^{\mathrm m}25^{\mathrm s}$&$6^{\mathrm m}\;\ObsSec55$&$8^{\mathrm m}\ObsSec{53}5$\\
$13\quad2$&$16\quad1$&&$15\quad50$&$18\quad50{,}5$&$17\quad51$&$19\quad38$\\
$29\quad19$&$30\quad36$&S&$32\quad16$&$33\quad17$&$32\quad41$&$35\quad38$\\
$40\quad25{,}5$&$43\quad23$&&$43\quad14$&$46\quad11$&$44\quad52$&$47\quad21$\\
$55\quad11$&$56\quad53{,}5$&N&$57\quad52$&$59\quad46$&—&—
\end{tabular}
\end{center}
\noindent Reduktion des Sterns $a$ aus der \textit{Histoire Céleste} . . . $[\alpha]$ appar. $104^0\,29'\,\ObsArc3{82}$ $[\delta\ \text{app.}]$ $19^0\,50'\,\ObsArc{17}{22}$.
\begin{center}\small
\begin{minipage}[t]{.49\linewidth}\centering
Also ging $\ObsVesta$ $a$ voraus:\\[.4em]
$\left.\begin{array}{lrrr}
\text{Uhrzeit}&2^{\mathrm h}&28^{\mathrm m}&\ObsSec{12}9\\
\ast\ \mathrm Z.&2&33&16{,}9\\
\mathrm{M.\ Z.}&13&44&3
\end{array}\right\}\ \text{um}\ 2^{\mathrm m}\ObsSec{48}5$\\[.5em]
$[\alpha=]\ 103^0\,46'\,\ObsArc{56}3$
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}\centering
und war nördlicher als $a$:\\[.4em]
Uhrzeit $2^{\mathrm h}42^{\mathrm m}\ObsSec{59}9:$ [um] $\ObsArc{54}1$\\[3.3em]
$[\delta=]\ 19^0\,51'\,\ObsArc{11}3$.
\end{minipage}
\end{center}
\noindent\hspace*{\parindent}Laut der ersten Beobachtung steht der Stern $b$ $16'12''$ N[ördlich] von $\ObsVesta$; laut der 2. und 4. [Beobachtung] folgt $b$ um $1^{\mathrm m}\ObsSec{24}1$ auf $a$.
\medskip\noindent [4. Seite] 60, 1809 October 4.

Vergleich von Vesta mit dem Stern $a$ vom Vortag
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{r r l|r r l}
\multicolumn{3}{c}{$\ObsVesta$}&\multicolumn{2}{c}{$a$}&\\\cline{1-5}
$1^{\mathrm h}55^{\mathrm m}23^{\mathrm s}$&$58^{\mathrm m}20^{\mathrm s}$&N[ördlich]&$57^{\mathrm m}13^{\mathrm s}$&$60^{\mathrm m}10^{\mathrm s}$&\\
$2\quad2\quad8$&$2\quad49$&&$3\quad55$&$4\quad43$&\\
$6\quad30$&$9\quad29$&&$8\quad20$&$11\quad18{,}5$&\\
$15\quad48$&$16\quad43$&S&$17\quad40$&$18\quad30$&\\
$30\quad16$&$32\quad19$&N&$32\quad4$&$34\quad11$&[Beobachter] Dr. \textsc{Schumacher}.
\end{tabular}
\end{center}
\clearpage\SourceLeaf{276}\HistoricalHead{271}{R}{VERSCHIEDENE BEOBACHTUNGEN IN GÖTTINGEN.}
\begin{center}\small
\begin{minipage}[t]{.49\linewidth}\centering
Also geht $\ObsVesta$ $a$ voraus\\[.4em]
\setlength{\tabcolsep}{2pt}\begin{tabular}{lrrrl}
Uhrzeit&$2^{\mathrm h}$&$2^{\mathrm m}$&$\ObsSec{25}5$&[um] $1^{\mathrm m}\ObsSec{49}9$\\
$\ast$ Zeit&2&7&$32{,}0$&\\
M. Z.&13&14&27&
\end{tabular}\\[.5em]
$[\alpha=]\ 104^0\,1'\,\ObsArc{35}6$
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}\centering
$\ObsVesta$ ist nördlicher als $a$:\\[.4em]
\setlength{\tabcolsep}{2pt}\begin{tabular}{lrrrl}
{}[Uhrzeit]&$2^{\mathrm h}$&$9^{\mathrm m}$&$\ObsSec{22}0$&[um] $\ObsArc{11}7$\\
{}[$\ast$ Zeit]&2&14&$28{,}5$&
\end{tabular}\\[1.7em]
$[\delta=]\ 19^0\,50'\,\ObsArc{28}9$
\end{minipage}
\end{center}
\noindent\hspace*{\parindent}Mira Ceti heute Abend 5. 6. Größenklasse.
\clearpage\endgroup

\clearpage\begingroup
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\hypertarget{de-native-276-5}{}
\HistoricalHead{271}{R}{VERSCHIEDENE BEOBACHTUNGEN IN GÖTTINGEN.}
\def\ObsMoon{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.04em]{
  \draw (.42,.69) .. controls (-.06,.68) and (-.06,.05) .. (.42,.04);
  \draw (.42,.69) .. controls (.10,.59) and (.10,.14) .. (.42,.04);}}}
\def\ObsCeresR{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.10,.52) .. controls (.22,.76) and (.47,.64) .. (.44,.43) .. controls (.42,.25) and (.23,.22) .. (.13,.33);
  \draw (.19,.34)--(.19,-.05);
  \draw (.05,.10)--(.33,.10);}}}
\noindent [5. Seite] 98, 1810 August 23.

\{Austritt von Nr. 130 Tauri Flamst. am dunklen $\ObsMoon$-Rand
\begin{center}\begin{tabular}{rrrll}
$23^{\mathrm h}$&$32^{\mathrm m}$&$\ObsSec{37}5$&\textsc{Gauss}&10-Fuß-Herschel\\
&32&$37{,}8$&\textsc{Harding}&5-Fuß-Geffken
\end{tabular}\end{center}
\noindent bei völlig heiterem Himmel. Sehr gute Beobachtung.

Beim Eintritt am hellen $\ObsMoon$-Rand zitterte der $\ObsMoon$ zu sehr in den Dünsten am Horizont, so dass der Stern kurz vor dem Eintritt unsichtbar wurde.
\begin{center}\begin{tabular}{rr rrr l}
Wahrer Austritt in $\ast$ Zeit&$=$&$23^{\mathrm h}$&$37^{\mathrm m}$&$\ObsSec{45}{36}$&[G]\\
Mittlere Zeit&$=$&13&31&$10{,}46$&G\\
&&&&$10{,}8$&H\}\textsuperscript{[*)]}.
\end{tabular}\end{center}
\medskip\noindent [6. Seite] 109, 1810 September 18.
\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{lrll}
\{Eintritt von $\alpha$ Tauri am hellen $\ObsMoon$-Rand&$22^{\mathrm h}19^{\mathrm m}\ObsSec{25}7$&H[\textsc{arding}]&5-Fuß-Reflektor\\
&$26{,}2$&G[\textsc{auss}]&10-Fuß-Reflektor
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Austritt von $\alpha$ Tauri am dunklen $\ObsMoon$-Rand $23^{\mathrm h}14^{\mathrm m}\ObsSec{49}0$ G. und H.\}\textsuperscript{[*)]}.
\begin{center}\small\setlength{\arraycolsep}{3pt}
$\begin{array}{lrrrl}
\text{Sternzeit beim Eintritt}&22^{\mathrm h}&25^{\mathrm m}&\ObsSec{41}{07}&\text{\textsc{Harding}}\\
&&25&41{,}37&\text{\textsc{Gerling}}\\
&&25&41{,}57&\text{\textsc{Gauss}}\\
\hfill\text{Austritt}&23&21&4{,}51&\mathrm{H.\ G.\ G.}
\end{array}\quad
\left.\begin{array}{rrr}
10^{\mathrm h}&37^{\mathrm m}&\ObsSec43\\
&&4{,}6\\
&&4{,}8\\
11&32&18{,}7
\end{array}\right\}\begin{array}{l}
\text{\textsuperscript{[**)]}}\\
\mathrm{M.\ Z.}\\
\phantom{\mathrm{M.\ Z.}}\\
\phantom{\mathrm{M.\ Z.}}
\end{array}$
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Harding}s Handschrift.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Gauss}’ Handschrift.]}\endgroup
\medskip\noindent [7. Seite] 126, 1811 Febr. 21.

Heute Abend wurde Ceres zweimal mit zwei Sternen der \textit{Hist. Cél.} verglichen, für die dort pag. 65 folgende Beobachtungen angegeben sind:
\clearpage\SourceLeaf{277}\HistoricalHead{272}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. NACHLASS UND BRIEFWECHSEL.}
\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{lr|c|c|rrr|c|rrr|}
1794 April 25&7&$a$&—&$10^{\mathrm h}$&$28^{\mathrm m}$&$\ObsSec{45}3$&$29'16''$&$22^0$&$3'$&$25''$\\
&9&$b$&&&29&$50{,}5$&&22&5&5
\end{tabular}.
\end{center}
\noindent Meine Beobachtungen waren folgende:
\begin{center}\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{rr|rr|rr|}
\multicolumn{2}{c}{$a$}&\multicolumn{2}{c}{$\ObsCeresR$}&\multicolumn{2}{c}{$b$}\\
$5^{\mathrm h}47^{\mathrm m}21^{\mathrm s}$&$50^{\mathrm m}7^{\mathrm s}$&$5^{\mathrm h}48^{\mathrm m}30^{\mathrm s}$&$56^{\mathrm m}56^{\mathrm s}$&$48^{\mathrm m}24^{\mathrm s}$&$51^{\mathrm m}\ObsSec{14}8$\\
$51\quad58$&$55\quad4$&$52\quad55$&$56\quad5$&$53\quad8$&$56\quad6$
\end{tabular}.
\end{center}
\medskip\noindent [8. Seite] 127, 1811 März 1\textsuperscript{[*)]}.

Der Austritt von $\alpha$ Tauri hinter dem hellen Mondrand
\begin{center}\begin{tabular}{l lrrr}
$8^{\mathrm h}17^{\mathrm m}15^{\mathrm s}$ Uhrzeit&Sternzeit&$8^{\mathrm h}$&$22^{\mathrm m}$&$\ObsSec{19}{89}$\\
&M. Z.&9&47&$16{,}4$.
\end{tabular}\end{center}
\medskip\noindent [9. Seite] 127, 1811 März 7.\textsuperscript{[*)]}.
\begin{center}\small\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{l|l|r|r|}
Eintritt von o Leonis am&&Sternzeit&Mittlere Zeit\\
\quad dunklen Rand&$10^{\mathrm h}36^{\mathrm m}41^{\mathrm s}$&$10^{\mathrm h}41^{\mathrm m}\ObsSec{45}{52}$&$11^{\mathrm h}42^{\mathrm m}\ObsSec{43}8$\\
Austritt&$11\quad47\quad7$ vielleicht $1^{\mathrm s}$ zu spät&$11\quad52\quad11{,}52$&$12\quad52\quad58{,}2$
\end{tabular}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. auch den Brief von \textsc{Gauss} an \textsc{Schumacher} vom 10. März 1811 und den an \textsc{Olbers} vom 12. März 1811; letzterer wurde erst 1921 in einem Buch der Kiewer Sternwartenbibliothek aufgefunden und von \textsc{Grawe} im Jahresbericht der Neurussischen Naturforschenden Gesellschaft 1921 veröffentlicht; er wird auch in diesem Band in der Abteilung Varia abgedruckt werden.]}\endgroup
\clearpage\endgroup

\clearpage\begingroup
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\def\ObsJuno{\mathord{\tikz[baseline=-.2ex,x=1em,y=1em,line width=.045em]{
  \draw (.23,.72)--(.23,-.04);
  \draw (.05,.63)--(.41,.39) (.05,.39)--(.41,.63);
  \draw (.06,.13)--(.40,.13);}}}
\hypertarget{de-native-277-10}{}
\HistoricalHead{272}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. NACHLASS UND BRIEFWECHSEL.}
\noindent [10. Seite] 134, 1811 Mai 11.

Heute Abend wurde bei sehr klarem Himmel nach Vesta gesucht: Ein Stern 7. Gr[öße] $1^0$ östlich von der Position, der von Herrn Prof[essor] \textsc{Harding} berechneten Ephemeride wurde für Vesta gehalten und mit vier Sternen der \textit{Hist. Cél.} verglichen, die pag. 346 so aufgeführt sind:
\begin{center}\begin{tabular}{c|rrr|rrr}
$a$&$16^{\mathrm h}$&$21^{\mathrm m}$&$\ObsSec{14}{21}$&$60^0$&$46'$&$38''$\\
$b$&16&22&$15\;60$&61&8&58\\
$c$&16&22&$35\;90$&60&54&48\\
$d$&16&26&$37\;89$&60&14&24
\end{tabular}\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{rr|rr|rr|rr|rr}
\multicolumn{2}{c}{$a$}&\multicolumn{2}{c}{$b$}&\multicolumn{2}{c}{$c$}&\multicolumn{2}{c}{$\ObsVesta$}&\multicolumn{2}{c}{$d$}\\
$1^{\mathrm h}16^{\mathrm m}26^{\mathrm s}$&—&$16^{\mathrm m}49^{\mathrm s}$&$19^{\mathrm m}24^{\mathrm s}$&$17^{\mathrm m}16^{\mathrm s}$&$19^{\mathrm m}39^{\mathrm s}$&$21^{\mathrm m}22^{\mathrm s}$&$23^{\mathrm m}41^{\mathrm s}$&&\\
&&$28\quad32$&$29\quad28$&&&$32\quad21{,}5$&$34\quad27$&&\\
&&&&&&$49\quad25$&$50\quad22$&$50^{\mathrm m}25^{\mathrm s}$&$52^{\mathrm m}30^{\mathrm s}$
\end{tabular}\end{center}
\clearpage\SourceLeaf{278}\HistoricalHead{273}{R}{VERSCHIEDENE BEOBACHTUNGEN IN GÖTTINGEN.}
\noindent Daraus näherungsweise:
\begin{center}\begin{tabular}{r lrrr}
$\ObsVesta\;10^{\mathrm h}13^{\mathrm m}$ M. Z.:&AR&$246^0$&$49'$&$21''$\\
&D&12&29&8.
\end{tabular}\end{center}
\medskip\noindent [11. Seite] 165, 1812 Febr. 8.

\{Von Mira Ceti hatte Herr Professor \textsc{Gauss} an diesem Abend mit seinem Kometensucher gar keine Spur finden können\}\textsuperscript{[*)]}.
\medskip\noindent [12. Seite] 176, 1812 Juni 3.

Heute Abend bestätigte sich, dass der am 1. Juni für Juno gehaltene Stern bloß ein Fixstern war, was schon am 2. Juni bemerkt worden war. Ich glaube jedoch, Juno heute Abend wirklich erkannt zu haben, da sich die Konfiguration der Sterne geändert hatte. Demnach nehme ich folgende geschätzte Positionen für Juno an:
\begin{center}\begin{tabular}{lr rrrr}
Jun.&1.&$283^0$&$17'$&$-4^0$&$54'$\\
&2.&283&8&$-4$&52\\
&3.&282&59&$-4$&50.
\end{tabular}\end{center}
\noindent\hspace*{\parindent}Die Ephemeride gibt also die Rektasz[ension] um $14'$ zu klein und die Deklination richtig oder ein wenig zu weit nördlich an.

Was aus dem am 5. Mai gesehenen und später vermissten Stern\textsuperscript{[**)]}, der $16'$ nördl[ich] stand und eine um ein paar Min. größere Rektaszension hatte, geworden ist, kann ich nicht erklären.
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Hardings} Handschrift.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Unter dem 5. Mai findet sich die Zeichnung einer] Karte zur Suche nach Juno[, auf der der später vermisste Stern mit grüner Farbe gekennzeichnet ist.]}\endgroup
\begin{center}\small
\rule{.81\textwidth}{.35pt}\\[.2em]
Monatliche Correspondenz, Band XXIII, S. 510—511, 1811 Mai.\\[-.2em]
\rule{.81\textwidth}{.35pt}
\end{center}
\begin{center}
[13.]\quad Auszug aus zwei Schreiben von Herrn Professor \textsc{Gauss}.\\[.4em]
Göttingen, am 25. Apr. und 12. Mai 1811.
\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} Am 22. April hatte ich das Glück, Juno wirklich zu finden und ein paar Mal zu beobachten; am 23. hatte ich gerade noch Gelegenheit, die Richtigkeit meiner Vermutung zu bestätigen; gestern aber sind wieder ein paar Beobachtungen gelungen. Juno hat kaum die zehnte Größe.
\HistoricalFoot{XI\textsubscript{1}.}{35}
\clearpage\SourceLeaf{279}\HistoricalHead{274}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\noindent Auch am 27. März hatte ich Juno mit Sicherheit gesehen. Hier meine Beobachtungen:
\begin{center}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{lr|rrr|rrr|rrr}
\hline\hline
\multicolumn{2}{c|}{1811}&\multicolumn{3}{c|}{Mittl. Z.}&\multicolumn{3}{c|}{AR. $\ObsJuno$}&\multicolumn{3}{c}{Südl. Dekl.}\\\hline\hline
April&22&$9^{\mathrm h}$&$51^{\mathrm m}$&$35^{\mathrm s}$&$216^0$&$41'$&$50''$&$0^0$&$58'$&$16''$\\
&24&10&32&55&216&17&59&0&46&50
\end{tabular}\end{center}
\noindent\hspace*{\parindent}\textsc{Bodens} Ephemeride gibt also die Rektaszension jetzt um 7 Minuten zu groß an, die Deklinationen aber richtig. Die von mir beobachteten Deklinationen sind nicht ganz genau, da die Sterne ungünstig standen. Heute Abend nähert sich Juno bis auf $1'$ einem Stern neunter Größe, der nicht in der \textit{Histoire céleste} verzeichnet ist und um dessen Bestimmung ich Sie bitte, da ich Juno heute Abend vielleicht mit ihm vergleiche. Seine scheinbare Position, so gut ich sie bestimmen konnte, ist:
\begin{center}
AR. $216^0\,6'\,59''$.\quad Südl. Dekl. $0^0\,38'\,39''$.
\end{center}
\noindent In der Nähe steht ein Stern aus der \textit{Histoire céleste}, dessen Bestimmung ich mir ebenfalls wünsche:
\begin{center}
AR. $216^0\,16'\,52''$.\quad Südl. Dekl. $0^0\,34'\,45''$.
\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} Seit meinem letzten Brief habe ich noch folgende Beobachtungen von Juno gemacht:
\begin{center}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{lr|rrr|rrr|rrr}
\hline\hline
\multicolumn{2}{c|}{1811}&\multicolumn{3}{c|}{Mittl. Z.}&\multicolumn{3}{c|}{Rektaszension}&\multicolumn{3}{c}{Südl. Dekl.}\\\hline\hline
April&25&$10^{\mathrm h}$&$19^{\mathrm m}$&$22^{\mathrm s}$&$216^0$&$6'$&$\ObsArc36$&$0^0$&$40'$&$\ObsArc36$\\
&26&10&17&30&215&54&$7{,}3$&0&33&$51{,}5$
\end{tabular}\end{center}
\noindent\hspace*{\parindent}Bisher hat mir die Zeit gefehlt, daraus Ergebnisse abzuleiten. Da die hiesigen Beobachtungen dieses Jahr vielleicht die einzigen sind, wäre es für mich äußerst wichtig, die Position der Vergleichssterne möglichst genau zu kennen, besonders die der beiden, die ich Ihnen schon beim letzten Mal genannt habe und auf denen die beiden letzten Deklinationen beruhen\textsuperscript{*)}.
\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{Aus Beobachtungen, die ich an vier Tagen am Passageinstrument und am Quadranten gemacht hatte, erhielt ich für den 19. Mai 1811 die scheinbare Position dieser Sterne:
\begin{center}\setlength{\tabcolsep}{3pt}
\begin{tabular}{llllll|lllll}
Nr.&I&AR.&$216^0$&$6'$&$\ObsArc{48}3$&Dekl.&südl.&$0^0$&$38'$&$\ObsArc{13}0$\\
»&II&»&216&16&$48{,}5$&»&»&0&34&$21{,}6$.
\end{tabular}\end{center}
\noindent\hspace*{\parindent}Wir sind neugierig zu erfahren, ob noch irgendein anderer Astronom Juno beobachtet hat. Am hiesigen lichtstarken Passageinstrument war sie kein einziges Mal sichtbar, auch wenn die Fäden ganz unbeleuchtet blieben.\quad v. \textsc{L[indenau]}.}\endgroup
\clearpage\SourceLeaf{280}\HistoricalHead{275}{R}{VERSCHIEDENE BEOBACHTUNGEN IN GÖTTINGEN.}
\noindent\hspace*{\parindent}Den Kometen habe ich wegen des Mondscheins und des schlechten Wetters gar nicht suchen können. Gestern dagegen habe ich Vesta beobachtet, die Beobachtung aber soeben nur flüchtig reduziert:
\begin{center}
1811 Mai 11.\quad $10^{\mathrm h}13^{\mathrm m}$ M. Z.\quad $246^0\,49'$ AR.\quad $12^0\,29'$ südl. Dekl.
\end{center}
\noindent\textsc{Hardings} Ephemeride weicht also in AR. um $1^0\,18'$ ab, die von \textsc{Bode} nur um $22'$. Der Planet ist übrigens leicht zu sehen, denn er ist von 6.—7. Größe.
\clearpage\endgroup

\clearpage\begingroup
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\hypertarget{de-native-280-14}{}
\HistoricalHead{275}{R}{VERSCHIEDENE BEOBACHTUNGEN IN GÖTTINGEN.}
\begin{center}[14.]\quad \textsc{Gauss} an \textsc{Encke}, Göttingen, 1. December 1816.\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} Auf Ihren Aufsatz\textsuperscript{[*)]} über den Kometen von 1812 freue ich mich schon jetzt. Ich habe im Tagebuch [der Sternwarte] nachgesehen; viel wird es nicht sein, was Sie gebrauchen können. Ich habe ihn nur in einer Nacht beobachtet, am 8. Sept. [1812] um $2^{\mathrm h}45^{\mathrm m}$ Sternzeit, wobei ich ihn mit zwei Sternen der \textit{Hist. céleste}
\begin{center}\begin{tabular}{llrrr}
A.&p. 52&$8^{\mathrm h}$&$31^{\mathrm m}$&$\ObsSec{52}5$\\
B.&p. 216&$8^{\mathrm h}$&$33^{\mathrm m}$&$\ObsSec8{5}$
\end{tabular}\end{center}
\noindent verglichen habe:
\begin{center}\begin{tabular}{llllrr}
auf A&folgte&der&Komet&$4^{\mathrm m}$&$\ObsSec4{375}$\\
» B&»&»&»&$3^{\mathrm m}$&$\ObsSec9{75}$;
\end{tabular}\end{center}
\noindent den Deklinationsunterschied habe ich noch nicht berechnet\textsuperscript{[**)]}. Wenn Sie so freundlich sind, die scheinbaren Positionen dieser Sterne zu reduzieren, werde ich danach für Sie die Kometenpositionen unter Berücksichtigung des Werts jedes Vergleichs genau bestimmen. Herr Professor \textsc{Harding} hat den Kometen am 13. und 14. September mit dem kleinen Dollond beobachtet. Leider habe ich das Heft meiner Beob[achtungen], in dem dessen Gesichtsfeld bestimmt ist und das
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Lindemann} und \textsc{Bohnenberger}, Zeitschrift für Astronomie, Bd. II, S. 377 (1816).]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Im \textit{Tagebuch der Sternwarte}, II. Bd., S. 1, ist das Beobachtungsergebnis wie folgt angegeben:]
\begin{center}\begin{tabular}{llrrr}
$2^{\mathrm h}44^{\mathrm m}\ObsSec{49}9$ Sternzeit&AR.&$129^0$&$12'$&$\ObsArc{30}5$\\
&Decl.&14&54&$42{,}1$.
\end{tabular}\end{center}}\endgroup
\HistoricalFoot{}{35\textsuperscript{*}}
\clearpage\SourceLeaf{281}\HistoricalHead{276}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\noindent bei meinem Umzug verlegt wurde, noch nicht wiederfinden können. Wenn Sie inzwischen schon einmal die Sterne reduzieren, werde ich demnächst auch jene Beobachtungen berechnen. Leider wimmeln sie nur so von Schreibfehlern, die zum Teil durch Vermutungen ermittelt werden müssen.\ \mbox{. . .}

\noindent [Es folgen Mitteilungen über \textsc{Hardings} Beobachtungen.]
\begin{center}[15.]\quad \textsc{Gauss} an \textsc{Encke}, Göttingen, 3. März 1817.\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} Die Reduktion der hiesigen Kometenbeobachtungen von 1812 werden Sie bereits vor längerer Zeit von Herrn von \textsc{Lindenau} erhalten haben\textsuperscript{[*)]}.\ \mbox{. . . . . .}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die betreffende anscheinend briefliche Mitteilung an v. \textsc{Lindenau} ist nicht vorhanden; die Beobachtungen (vgl. den vorigen Brief) sind nicht veröffentlicht.]}\endgroup
\begin{center}[16.]\quad \textsc{Gauss} an \textsc{Gerling}, Göttingen, 29. Mai 1818.\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} Künftig soll, hoffe ich, keine Planetenopposition von mir unbeobachtet bleiben. Für Vesta war es diesmal zu spät. Hoffentlich haben Sie bereits andere gute Beobachtungen. Nur einmal habe ich sie beobachtet. Mein Ergebnis, dem ich jedoch wenig Gewicht beimesse, da der Kreis damals noch justiert wurde, können Sie auch einmal zum Vergleich heranziehen. Es lautet wie folgt:
\begin{center}\begin{tabular}{llrrr}
1818 April 20.\quad $11^{\mathrm h}25^{\mathrm m}\ObsSec{38}4$ M. Z.&AR. $=$&$199^0$&$47'$&$\ObsArc{28}8$\\
&D. $=$&$+5$&20&$17{,}3$.
\end{tabular}\end{center}
\noindent\hspace*{\parindent}Da der Kreis etwas vom Meridian abwich, werden Sie feststellen, dass sich die Kulminationszeit geringfügig von der in Sternzeit umgerechneten AR. unterscheidet. Gegenwärtig ist der Kreis bis auf ein paar Zehntel einer Zeitsekunde auf den Meridian ausgerichtet. In den nächsten Tagen werde ich mit den Beobachtungen für die Uranusopposition beginnen.
\begin{center}[17.]\quad \textsc{Gauss} an \textsc{Encke}, Göttingen, 1819 Febr. 25.\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} Mit meinen Beobachtungen [von Pallas] bin ich eigentlich nicht zufrieden, weil ich meine zu feinen Fäden nicht gut beleuchten konnte, und nur die \textls[120]{drei vollständigen} verdienen Vertrauen\textsuperscript{[**)]}
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Die beiden Beobachtungen vom 31. August und 4. September hat \textsc{Gauss} veröffentlicht, Astronomisches Jahrbuch für 1821, Werke VI, S. 416.]}\endgroup
\clearpage\SourceLeaf{282}\HistoricalHead{277}{R}{VERSCHIEDENE BEOBACHTUNGEN IN GÖTTINGEN.}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{llr l rrr rrr l}
{}[1818]&Aug.&31.&$12^{\mathrm h}25^{\mathrm m}\ObsSec8{7}$&$345^0$&$49'$&$\ObsArc{45}1$&$+2^0$&$23'$&$\ObsArc2{4}$&\\
&Sept.&1.&—&\multicolumn{3}{c}{—}&$+2$&10&$22{,}9$&$\mathord{:}\,\mathord{:}\,\mathord{:}$\\
&&4.&$12\quad6\quad26{,}8$&345&5&$5{,}8$&$+1$&32&$43{,}4$&\\
&&10.&—&\multicolumn{3}{c}{—}&$+0$&14&$9{,}2$&$\mathord{:}$\\
&&12.&—&\multicolumn{3}{c}{—}&$-0$&12&$33{,}3$&$\mathord{:}\,\mathord{:}$\\
&&13.&—&\multicolumn{3}{c}{—}&$-0$&25&$43{,}0$&$\mathord{:}\,\mathord{:}$\\
&&17.&$11\quad5\quad37{,}5$&342&39&$4{,}8$&$-1$&19&$29{,}5$.&
\end{tabular}\end{center}
\begin{center}[18.]\quad \textsc{Gauss} an \textsc{Olbers}; Göttingen, 9. Oktober 1825.\end{center}
\begin{center}\small
\rule{.92\textwidth}{.35pt}\\[.2em]
\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II\textsubscript{2}, Berlin 1909, S. 428.\\[-.2em]
\rule{.92\textwidth}{.35pt}
\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} Ich habe ihn [den Kometen 1825 IV] zweimal im Meridian zu beobachten versucht, aber die Beobachtungen taugen nicht viel, denn so hübsch er jetzt dem bloßen Auge erscheint, so kümmerlich wirkt er schon bei der kleinsten, 80-f[achen] Vergrößerung des Mer[idian]kreises und der allergeringsten Beleuchtung, die ihn ganz auslöscht.

Hier die Beobachtungen
\begin{center}\begin{tabular}{lr rrr rrr}
1825 Okt.&4.&$38^0$&$0'$&$50''$&$-14^0$&$6'$&$18''$\\
&6.&34&3&$42$\textsuperscript{[*)]}&$-18$&16&57.
\end{tabular}\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Diese Zahl wurde anhand des darauffolgenden Briefs von \textsc{Olbers} an \textsc{Gauss} vom 12. Oktober korrigiert; vgl. auch den Brief von \textsc{Gauss} an \textsc{Schumacher} vom 21. November.]}\endgroup
\begin{center}[19.]\quad \textsc{Gauss} an \textsc{Schumacher}, Göttingen, 25. Juni 1831.\end{center}
\begin{center}\small
\rule{.92\textwidth}{.35pt}\\[.2em]
Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, Altona 1860—65, II, S. 264.\\[-.2em]
\rule{.92\textwidth}{.35pt}
\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} Bei der kürzlichen Sternbedeckung konnte ich wegen der Wolken den Austritt nicht sehen. Den Eintritt habe ich aber sehr gut beobachtet:

Eintritt von $\gamma$ Librae am dunklen Mondrand
\begin{center}1831 Juni 21.\quad $16^{\mathrm h}8^{\mathrm m}\ObsSec{23}4$\quad Sternzeit.\end{center}
\clearpage\SourceLeaf{283}\HistoricalHead{278}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}[20.]\quad \textsc{Gauss} an \textsc{Schumacher}, Göttingen, 27. September 1835.\end{center}
\begin{center}\small
\rule{.92\textwidth}{.35pt}\\[.2em]
Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, Altona 1860—65, II, S. 421.\\[-.2em]
\rule{.92\textwidth}{.35pt}
\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} Den Kometen [1835 III Halley] habe ich nach dem Mondschein zum ersten Mal wieder beobachtet:
\begin{center}\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{lrrr l lrrr}
1835 Sept. 21.&$11^{\mathrm h}$&$25^{\mathrm m}$&$26^{\mathrm s}$&M. Z.&Abw[eichung] $=$&$30^0$&$33'$&$\ObsArc5{6}$\\
&11&29&25&&G[erade] A[ufsteigung] $=$&93&33&$20{,}0$
\end{tabular}\end{center}
\noindent ohne bei der Reduktion schon die Refraktion zu berücksichtigen.
\clearpage\endgroup

\clearpage\begingroup
\hypertarget{de-native-283-21}{}
\HistoricalHead{278}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}[21.]\quad \textsc{Gauss} an \textsc{Olbers}, 11. November 1835.\end{center}
\begin{center}\small
\rule{.92\textwidth}{.35pt}\\[.2em]
\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II\textsubscript{2}, Berlin 1909, S. 628.\\[-.2em]
\rule{.92\textwidth}{.35pt}
\end{center}
\noindent\begin{minipage}[t]{.16\textwidth}
\vspace*{7\baselineskip}
\centering
\GaussFigure{g-040}{\begin{tikzpicture}[x=.167pt,y=-.167pt,line cap=round,line join=round]
\draw[line width=1.2pt] (0,560)
 .. controls (43,417) and (99,199) .. (161,63)
 .. controls (187,10) and (213,-6) .. (239,1)
 .. controls (295,10) and (329,68) .. (341,150)
 .. controls (353,249) and (345,359) .. (334,458);
\draw[line width=1.25pt] (237.7,132.3) ellipse[x radius=1.9pt,y radius=1.85pt];
\fill (235,89.3) ellipse[x radius=.80pt,y radius=.57pt];
\fill (251.3,88) ellipse[x radius=.66pt,y radius=.58pt];
\fill[rotate around={22:(268,91)}] (268,91) ellipse[x radius=1.03pt,y radius=.53pt];
\fill[rotate around={39:(218,93.3)}] (218,93.3) ellipse[x radius=.89pt,y radius=.66pt];
\fill[rotate around={28:(225.3,101.7)}] (225.3,101.7) ellipse[x radius=.87pt,y radius=.46pt];
\draw[line width=.28pt] (220,96)--(223.7,99.8);
\fill (201.3,102.3) ellipse[x radius=.83pt,y radius=.61pt];
\fill (211.7,105) ellipse[x radius=.43pt,y radius=.42pt];
\fill (244,99.7) ellipse[x radius=.76pt,y radius=.65pt];
\fill[rotate around={24:(259,102.7)}] (259,102.7) ellipse[x radius=1.00pt,y radius=.60pt];
\fill (221,111.7) ellipse[x radius=.59pt,y radius=.58pt];
\fill (236,110.7) ellipse[x radius=.55pt,y radius=.54pt];
\fill (252,114) ellipse[x radius=.82pt,y radius=.70pt];
\fill (190.7,114.3) ellipse[x radius=.80pt,y radius=.57pt];
\fill (205,116) ellipse[x radius=.75pt,y radius=.78pt];
\fill (185,127.7) ellipse[x radius=.91pt,y radius=.77pt];
\fill (200.3,129) ellipse[x radius=.81pt,y radius=.90pt];
\fill (214.7,129) ellipse[x radius=.67pt,y radius=.91pt];
\end{tikzpicture}}

\end{minipage}\hfill
\begin{minipage}[t]{.80\textwidth}
\setlength{\parindent}{1.2em}
\noindent\hspace*{\parindent}\mbox{. . . . . .} Den Kometen [1835 III Halley] habe ich nur wenige Male beobachten können; in der günstigen Zeit habe ich ihn auch nur einmal gesehen, wobei sein Anblick etwas sehr Auffälliges bot. Es zeigte sich (ich glaube, am 12. Oct., doch schreibe ich in diesem Augenblick nur aus dem Gedächtnis) ein sehr heller und \textls[120]{sehr} kleiner Kern, der aber zum Scheitelpunkt des parabolischen Schweifs hin, wenn auch nicht genau darauf zu, sondern etwas seitlich, einen fächerartigen Auswuchs hatte, etwa wie ein Kreissektor von $120^0$, viel heller als die Schweifmaterie, aber viel schwächer als der Kern und eher \textls[120]{rotgelb}, während der Kern weißgelb war. Leider habe ich das nur einige Minuten lang beobachtet, weil das stets ungünstige Wetter meinen Vorsatz vereitelte, an späteren Abenden ganz besonders darauf zu achten. Ich weiß also gar nicht, was ich daraus machen soll. Dr. \textsc{Goldschmidt} und meine Tochter sahen es ganz ebenso wie ich. Die große Helligkeit des Kerns ließ mich hoffen, den Kometen bei \textls[120]{Tag} sehen zu können; ich habe mehrmals im Meridian nach ihm Ausschau gehalten, aber immer vergeblich, wobei allerdings die Luft auch jedes Mal etwas dunstig war.
\end{minipage}
\clearpage\endgroup

\clearpage\begingroup
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\SourceLeaf{284}\HistoricalHead{279}{R}{VERSCHIEDENE BEOBACHTUNGEN IN GÖTTINGEN.}
\noindent [22.]
\begin{center}\small
\rule{.78\textwidth}{.35pt}\\[.2em]
Astronomische Nachrichten, Band XV, Nr. 345, S. 167.\\[-.2em]
\rule{.78\textwidth}{.35pt}
\end{center}
\noindent\hspace*{\parindent}\{Sternbedeckung in Göttingen\textsuperscript{[*)]}. — Herr Hofrat \textsc{Gauss} hat mir folgende von ihm beobachtete Bedeckung des Sterns $57\,\delta$ Arietis mitgeteilt:
\begin{center}\begin{tabular}{llrrrl}
1837 December 9.&Eintritt&$5^{\mathrm h}$&$2^{\mathrm m}$&$\ObsSec{57}0$&M. Z.\\
&Austritt&5&20&$13{,}0$.&
\end{tabular}\end{center}
\noindent\hspace*{\parindent}Den Eintritt hält er für sehr gut, den Austritt für unzuverlässig.\}
\begin{center}\small
\rule{.78\textwidth}{.35pt}\\[.2em]
Astronomische Nachrichten, Band XXI, Nr. 494, S. 221.\\[-.2em]
\rule{.78\textwidth}{.35pt}
\end{center}
\begin{center}[23.]\quad (\textsc{Gauss} an \textsc{Schumacher}) Göttingen 1844 Januar 2.\end{center}
\noindent\hspace*{\parindent}Den Kometen [1843 III] habe ich am 1sten December zum ersten Mal gesehen und an mehreren der folgenden Abende mit dem Kreismikrometer beobachtet; die Beobachtungen sind aber noch nicht reduziert, da ich die Durchmesser der Mikrometerringe noch nicht genau bestimmt habe. Nur die letzte vom 13ten December kann ich mitteilen, da die bei diesen Durchmessern verbleibende Unsicherheit einen geringeren Einfluss auf die Deklinationsbestimmung hat. Zum Vergleich diente ein Stern der 9. Größenklasse aus \textsc{Bessels} Zone 47, dessen scheinbare Position Herr Doktor \textsc{Goldschmidt} für diesen Abend zu
\begin{center}$78^0\,38'\,51''\,6\qquad+3^0\,40'\,12''\,2$\end{center}
\noindent berechnet hat. Der Komet folgt
\begin{center}um $9^{\mathrm h}43^{\mathrm m}13^{\mathrm s}\,7$ m. Z. um $\ObsSec{25}{86}$,\end{center}
\noindent also
\begin{center}AR $=78^0\,45'\,19''\,5$\end{center}
\noindent und war
\begin{center}um $9^{\mathrm h}35^{\mathrm m}50^{\mathrm s}\,9$ m. Z. $0'\,47''\,5$ weiter südlich,\end{center}
\noindent also
\begin{center}Decl. $=+3^0\,39'\,24''\,7$\textsuperscript{[**)]}.\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. den Brief an \textsc{Schumacher} vom 22. December 1837.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Die genauere Reduktion dieser Beobachtung findet sich in Astron. Nachr., Band XXI, S. 238 (Werke VI, S. 465); der Abdruck in Werke VI enthält jedoch einen Druckfehler (1842 statt 1843).]}\endgroup
\clearpage\SourceLeaf{285}\HistoricalHead{280}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}\small
\rule{.96\textwidth}{.35pt}\\[.2em]
Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, Altona 1860—65, IV. S. 208, V. S. 228, 247.\\[-.2em]
\rule{.96\textwidth}{.35pt}
\end{center}
\begin{center}[24.]\quad \textsc{Gauss} an \textsc{Schumacher}, Göttingen, 10. Januar 1844.\end{center}
\noindent\hspace*{\parindent}Erst gestern Abend \mbox{. . . . .} habe ich den Kometen [1843 III] wiedergesehen, nachdem es fast volle vier Wochen ununterbrochen trübe gewesen war. Aber auch gestern Abend war die betreffende Stelle nur gelegentlich zwischen den Wolken sichtbar. Ich konnte nur einen einzigen Vergleich mit einem Stern der 9. Größenklasse vornehmen, der dem Kometen etwa 8 Minuten südlich folgte. Für die Deklination war der Durchgang unbrauchbar; für die Rektaszension ergab sich:
\begin{center}1844 Jan. 9.\quad $8^{\mathrm h}57^{\mathrm m}19^{\mathrm s}$\quad AR. $=77^0\,5'\,\ObsArc{30}8$\end{center}
\noindent Das sind etwa $1\frac12$ Minuten mehr, als die Bahnelemente ergeben. Einen vollen Monat nach den letzten Beobachtungen, auf denen die Bahnelemente beruhen, ist das alles, was man erwarten kann. Auch bei der Deklination wird der Fehler der Bahnelemente höchstens ein paar Minuten betragen. Der Komet war \textls[120]{sehr} lichtschwach, vielleicht zum Teil wegen der ungünstigen Luftverhältnisse.\linebreak
\mbox{. . . . . .}
\begin{center}[25.]\quad \textsc{Gauss} an \textsc{Schumacher}, Göttingen, 4. November 1846.\end{center}
\noindent\hspace*{\parindent}Ich möchte nicht versäumen, Ihnen \mbox{. . . . .} erneut eine Meridianbeobachtung des Planeten jenseits von Uranus mitzuteilen:
\begin{center}\begin{tabular}{llrrr}
1846 Nov. 3.\quad $7^{\mathrm h}0^{\mathrm m}\ObsSec{50}7$ M. Z.&G. A. $=$&$327^0$&$50'$&$\ObsArc3{5}$\\
&Abweichung $=$&$-13$&34&$13{,}1$.
\end{tabular}\end{center}
\noindent\hspace*{\parindent}Die Beobachtungen stimmen noch immer gut mit einer Kreisbahn (Halbmesser $=29{,}932$) überein; daraus lässt sich jedoch noch nicht schließen, wie klein die Elliptizität ist.
\begin{center}[26.]\quad \textsc{Gauss} an \textsc{Schumacher}, Göttingen, 1. December 1846.\end{center}
\noindent\hspace*{\parindent}Ich schicke Ihnen \mbox{. . . . .} hier noch eine Meridianbeobachtung des neuen Planeten [Neptun], die jedoch nicht ganz so gut sein wird wie die früheren, da der Planet in der etwas dunstigen Luft nur schwer zu sehen war.
\begin{center}\begin{tabular}{llrrr}
1846 Nov. 30.\quad $5^{\mathrm h}15^{\mathrm m}\ObsSec{20}6$&G. A. $=$&$327^0$&$59'$&$\ObsArc8{7}$\\
&Abweichung $=$&$-13$&30&$52{,}4$.
\end{tabular}\end{center}
\clearpage\SourceLeaf{286}\HistoricalHead{281}{R}{VERSCHIEDENE BEOBACHTUNGEN IN GÖTTINGEN.}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}In dem im Nachlass befindlichen \textit{Tagebuch der Sternwarte}, das in zwei Bänden die Zeit vom 3. November 1808 bis zum 8. Oktober 1818 und vom 30. Oktober 1820 bis zum 15. April 1822, jedoch mit Unterbrechungen, umfasst, sind die an der Sternwarte in Göttingen durchgeführten Beobachtungen anfangs ziemlich regelmäßig, später eher vereinzelt eingetragen, häufig zusammen mit ihrer Reduktion. Die Beobachtungen der ersten Zeit wurden vorwiegend von \textsc{Harding} durchgeführt, insbesondere am Mauerquadranten; die späteren wurden vorwiegend von \textsc{Gauss} durchgeführt, teilweise auch von \textsc{Gauss}’ Schülern und Gästen. Reduziert und veröffentlicht ist davon nur ein Teil. In Nr. 1—12 sind aus dem \textit{Tagebuch} diejenigen noch unveröffentlichten Beobachtungen von \textsc{Gauss} wiedergegeben, deren Reduktion dem Buch entnommen werden konnte.

Beim Abdruck ist die ursprüngliche Form der Eintragung wiedergegeben worden, um einen Einblick in die Eigenart des \textit{Tagebuchs} zu gewähren. Unberücksichtigt blieben dabei wegen fehlender oder unvollständiger Reduktion: eine Beobachtung der Ceres von 1809 August 10., eine Finsternis des 1. Jupitermondes vom 5. Februar 1810, eine Beobachtung des Kometen 1811 I., eine Bedeckung eines Sterns im Taurus vom 16. Dezember 1812 sowie mehrere andere, besonders am Mauerquadranten. Man vergleiche den Aufsatz über \textsc{Gauss}’ astronomische Arbeiten, Werke XI\textsubscript{2}.

Die Notizen 13.—26. betreffen Beobachtungen, die in den Werken bisher nicht abgedruckt sind, insbesondere solche aus dem Briefwechsel, die \textsc{Gauss} selbst nicht veröffentlicht hat.
\begin{flushright}\textsc{Brendel}.\end{flushright}
\endgroup
\begin{center}\rule{.24\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\providecommand{\ReichenbachGreek}{}
\GaussNewcommand{\ReichenbachBeta}{\text{\ReichenbachGreek ϐ}}
\SourceLeaf{287}\NoSourceHead
\begin{center}\large
BEOBACHTUNGEN MIT\\
EINEM 12-ZÖLLIGEN REICHENBACHSCHEN\\
KREIS ZUR BESTIMMUNG DER POLHÖHE\\
DER [ALTEN] GÖTTINGER STERNWARTE.
\end{center}
\begin{center}\small
\rule{.78\textwidth}{.35pt}\\[.2em]
Monatliche Correspondenz, Band XXVII, S. 481—484, 1813 Mai.\\[-.2em]
\rule{.78\textwidth}{.35pt}
\end{center}
\begin{center}\textls[120]{Aus einem Schreiben von Herrn Professor \textsc{Gauss}.}\quad Göttingen, 18. Mai 1813.\end{center}
\noindent\hspace*{\parindent}Sie wissen, liebster Freund, welche zufälligen Hindernisse den Beginn der astronomischen Beobachtungen mit dem herrlichen \textsc{Reichenbach}schen Kreis, den unsere Sternwarte gegen Ende des vorigen Jahres erhielt, bis Mitte März verzögert haben. Ich habe jetzt das Vergnügen, Ihnen die ersten Ergebnisse meiner Beobachtungen mitzuteilen, die der Bestimmung der Polhöhe der Sternwarte dienen. Auf der Südseite des Meridians, wo ich den Kreis noch nicht so fest aufstellen konnte, wie er jetzt für die Nordseite aufgestellt ist, sind noch keine Beobachtungen angestellt worden.
\begin{center}
Zenitdistanzen des Polarsterns in der unteren Kulmination.
\medskip
\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{r|c|c|c|c|c}
\hline\hline
1813&\begin{tabular}{@{}c@{}}Scheinbare Zenitdistanz\\in der unteren Kulmination\end{tabular}&\begin{tabular}{@{}c@{}}Anzahl der\\Beobachtungen\end{tabular}&Barometer&\begin{tabular}{@{}c@{}}Thermo-\\meter\end{tabular}&\begin{tabular}{@{}c@{}}Re-\\fraktion\end{tabular}\\
\hline\hline
März 20.&$40^0\,8'\,\ObsArc{35}{64}$&10&$27\,\mathrm Z\quad8\mathord{\overset{\mathrm l}{,}}9$&$+2\mathord{\overset{0}{,}}5$&$\ObsArc{49}{84}$\\
22.&$35{,}14$&18&$27\qquad8{,}3$&$+1{,}25$&$50{,}05$\\
26.&$33{,}67$&18&$28\qquad1{,}2$&$+0{,}5$&$51{,}01$\\
31.&$38{,}60$&18&$27\qquad5{,}7$&$+5{,}5$&$48{,}70$\\
April 3.&$38{,}05$&18&$27\qquad7{,}8$&$+1{,}75$&$49{,}86$\\
7.&$41{,}05$&32&$27\qquad10{,}3$&$+5{,}5$&$49{,}39$\\
8.&$39{,}94$&22&$27\qquad9{,}9$&$+8{,}25$&$48{,}65$
\end{tabular}\endgroup
\end{center}
\clearpage\SourceLeaf{288}\HistoricalHead{283}{R}{BEOBACHTUNGEN MIT EINEM 12-ZÖLLIGEN REICHENBACHSCHEN KREIS.}
\noindent Hieraus also:
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{r|c|c|c}
\hline\hline
1813&\begin{tabular}{@{}c@{}}Wahre Zenitdistanz\\des Polarsterns\end{tabular}&\begin{tabular}{@{}c@{}}Scheinbare\textsuperscript{[*)]}\\Poldistanz\end{tabular}&Polhöhe\textsuperscript{[*)]}\\
\hline\hline
März 20.&$40^0\,9'\,\ObsArc{25}{48}$&$1^0\,41'\,\ObsArc{20}{34}\;(\ObsArc{19}{63})$&$51^0\,31'\,\ObsArc{54}{86}\;(\ObsArc{54}{15})$\\
22.&$25{,}19$&$20{,}92\;(20{,}24)$&$55{,}73\;(55{,}05)$\\
26.&$24{,}68$&$22{,}09\;(21{,}48)$&$57{,}41\;(56{,}80)$\\
31.&$27{,}33$&$23{,}58\;(23{,}02)$&$56{,}25\;(55{,}69)$\\
April 3.&$27{,}91$&$24{,}46\;(23{,}93)$&$56{,}55\;(56{,}02)$\\
7.&$30{,}44$&$25{,}64\;(25{,}16)$&$55{,}20\;(54{,}72)$\\
8.&$28{,}59$&$25{,}92\;(25{,}46)$&$57{,}33\;(56{,}87)$\\
\multicolumn{3}{l}{Mittel aus 136 Beobachtungen}&$51^0\,31'\,\ObsArc{56}{20}\;(\ObsArc{55}{64})$.
\end{tabular}\endgroup
\end{center}
\noindent\hspace*{\parindent}Der Berechnung dieser Beobachtungen liegt die Poldistanz von $\alpha$ im Kleinen Bären für den Beginn von 1812
\[=1^0\,41'\,\ObsArc{41}{74}\]
\noindent zugrunde\textsuperscript{**)}. Herr \textsc{Pond} hat sie mit dem neuen \textsc{Troughton}schen Kreis in Greenwich für dieselbe Epoche
\begin{center}\begin{tabular}{ll}
aus Sommerbeobachtungen&$=1^0\,41'\,\ObsArc{41}{60}$\\
aus Winterbeobachtungen&$=1\quad41\quad41{,}00$
\end{tabular}\end{center}
\noindent gefunden; die Pariser Astronomen haben mit dem drei Fuß messenden \textsc{Reichenbach}schen Kreis folgenden Wert erhalten:
\[1^0\,41'\,\ObsArc{41}{19}.\]
\noindent\hspace*{\parindent}Schließlich ergibt sich aus den Rechenergebnissen, die Herr von \textsc{Zach} aus \textsc{Orianis} Beobachtungen gewonnen und in Mon. Corresp. Bd. XXVII, S. 110 mitgeteilt hat, eine Verringerung der Poldistanz gegenüber von \textsc{Zachs} eigener Bestimmung um $\ObsArc{0}{77}$, also für $1812=1^0\,41'\,\ObsArc{40}{97}$. Das Mittel aus von \textsc{Zachs}, \textsc{Ponds} und \textsc{Orianis} Bestimmungen sowie denen der französischen Astronomen wäre also
\[1^0\,41'\,\ObsArc{41}{30}\]
\noindent was genau mit dem Mittel aus \textsc{Ponds} Ergebnis übereinstimmt, sodass die obige Polhöhe um $\ObsArc{0}{44}$ zu verringern wäre. Die Reduktion auf den Mittelpunkt der Sternwarte beträgt noch $-\ObsArc{0}{16}$; wir erhalten also die Polhöhe der Göttinger
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die eingeklammerten Zahlen hat \textsc{Gauss} in seinem Handexemplar handschriftlich eingetragen.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotetext{Wie ich sie aufgrund der Kombination von Herrn von \textsc{Zachs} neuester Angabe für 1810 mit den Bestimmungen von \textsc{Méchain} und \textsc{Delambre} angenommen hatte.}\endgroup
\HistoricalFoot{}{$36^{*}$}
\clearpage\SourceLeaf{289}\HistoricalHead{284}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. VERÖFFENTLICHUNGEN UND BRIEFWECHSEL.}
\noindent Sternwarte $=51^0\,31'\,\ObsArc{56}{04}$ oder $=51^0\,31'\,\ObsArc{55}{60}$ $(51^0\,31'\,\ObsArc{55}{48})$, je nachdem, ob wir für die Deklination des Polarsterns nur Herrn von \textsc{Zachs} Bestimmung oder das Mittel aus den Bestimmungen von vier Astronomen annehmen. \textsc{Mayers} Bestimmung dieser Polhöhe wäre demnach nur $2''$ oder $\ObsArc{1}{6}$ zu klein.

Ich habe die Beobachtungen von drei anderen Abenden nicht in diese Reihe aufgenommen, weil dies meine \textls[120]{allerersten} Versuche waren; doch auch diese stimmen ausgezeichnet überein. Es sind die folgenden:
\begin{center}\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{rrrlr}
1813&März&14.&Vier Zenitdistanzen des Polarsterns \textls[120]{außerhalb}&\\
&&&\quad der Kulmination ergeben die Polhöhe\quad\mbox{. . . . . .}&$51^0\,31'\,\ObsArc{56}{57}$\\[.3em]
»&»&15.&Zenitdistanz von $\ReichenbachBeta$ Cephei in der unteren&\\
&&&\quad Kulmination, 4 Beobachtungen.\,\mbox{. . . . . . .}&$56{,}14$\\[.3em]
»&»&17.&Zenitdistanz von $\ReichenbachBeta$ Cephei in der unteren&\\
&&&\quad Kulmination, 6 Beobachtungen.\,\mbox{. . . . . . .}&$54{,}77$\\[-.4em]
\multicolumn{5}{r}{\rule{1.35in}{.35pt}}\\[-.2em]
\multicolumn{4}{r}{Mittel aus 14 Beobachtungen}&$51^0\,31'\,\ObsArc{55}{68}$.
\end{tabular}\endgroup\end{center}
\noindent\hspace*{\parindent}Die Beobachtungen vom 14. wurden bei Stundenwinkeln angestellt, bei denen die Deklination wenig Einfluss auf die Rechnung hatte; auf die Art der Berechnung werde ich bei einer anderen Gelegenheit ausführlicher eingehen. Der Polarstern ist ein am Himmel so gut bestimmter Punkt, dass man ihn zu jeder Stunde mit gleicher Genauigkeit für Breitenbestimmungen verwenden kann; ja, ich glaube, dass es im Hinblick auf \textls[120]{das Beobachten} noch vorteilhafter wäre, ihn stets in beträchtlicher Entfernung vom Meridian zu beobachten. Bekanntlich stören sich der Beobachter und derjenige, der das Niveau einstellt, immer ein wenig, und zwar stärker, wenn ein Objekt mit ganz oder fast ganz konstanter Höhe beobachtet wird. Nimmt die Höhe dagegen zu oder ab, kann der Beobachter, sobald das Niveau richtig eingestellt ist, die \textls[120]{genaueste} Bisektion durch \textls[120]{Abwarten} erreichen. Die Beobachtungen in der Kulmination haben nur den Vorzug einer kürzeren, einfacheren Berechnung und der Unabhängigkeit von der Rektaszension des Sterns. Diese ist aber so gut bestimmt, dass der daraus entstehende Fehler als $0$ angesehen werden darf; man vermeidet ihn außerdem, wenn man zwei \textls[120]{Reihen} von Beobachtungen in ungefähr gleichen Abständen vor und nach der Kulmination anstellt. Doch dazu ein anderes Mal ausführlicher. Die Deklination von $\ReichenbachBeta$ Cephei wurde nach \textsc{Piazzi} angenommen.
\begin{center}\rule{.31\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{290}\NoSourceHead
\begin{center}\Large ÜBER DAS KREISMIKROMETER.\par\bigskip\large\textls[120]{BRIEFWECHSEL.}\end{center}
\begin{center}\small
\rule{\textwidth}{.35pt}\\[.2em]
[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II\textsubscript{1}, Berlin 1900, S. 402. 409 und II\textsubscript{2}, Berlin 1909, S. 69.]\\[-.2em]
\rule{\textwidth}{.35pt}
\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}, Göttingen, 5. Januar 1808.\end{center}
\noindent\mbox{. . . . . . . . . . . . . . .}\par
\noindent\hspace*{\parindent}Mein Verfahren zur Reduktion der Kreismikr[ometer-]Beobacht[ungen] unter Berücksichtigung der Refraktion beruht darauf, dass sich im kreisförmigen Gesichtsfeld ein Ausschnitt des Himmels zeigt, der als elliptisch angesehen werden kann: Die große Achse dieser Ellipse liegt im Vertikalkreis; diese Annahme weicht nur ganz unmerklich von der Wahrheit ab. Es sei
\begin{center}\begin{tabular}{rl}
$2r$&wahrer Radius des Gesichtsfeldes,\\
$2kr$&große (vertikale) Achse der Ellipse,\\
$2hr$&kleine (horizontale) Achse der Ellipse,
\end{tabular}\end{center}
\noindent so sind $h$, $k$ von der Höhe abhängige Faktoren, die geringfügig größer als $1$ sind. Setzt man für den Stern, der im Mittelpunkt des Fernrohrs erscheint, die wahre Zenitdistanz $=z$, die scheinbare $=z'=z-\rho$, so gilt (mit hinreichender Genauigkeit):
\[
k=\frac{dz}{dz'}=\frac{1}{1-\dfrac{d\rho}{dz}},\qquad h=\frac{\sin z}{\sin z'}\mathpunct{\cdot}
\]
\noindent\hspace*{\parindent}Setzt man nun $\surd\bigl(1-\frac{hh}{kk}\bigr)=\lambda$ (wobei $\lambda$ die Exzentrizität der Ellipse bezeichnet), so erhält man folgende Formeln:
\begin{center}\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lr@{}}
Zeit des Eintritts und Austritts (in Sekunden)\quad\mbox{. . . . . . . . . . . . .}&$t,t'$\\
\multicolumn{2}{@{}l@{}}{Zeit, zu der der $\ast$ und der Mittelpunkt des Fernrohrs denselben Stunden-}\\
\quad winkel haben\quad\mbox{. . . . . . . . . . . . . . . . . . . . . . . . . .}&$\Theta$\\
Deklination des Mittelp[un]kts\quad\mbox{. . . . . . . . . . . . . . . . . . . . . .}&$D$\\
\quad »\quad »\quad Sterns\,\mbox{. . . . . . . . . . . . . . . . . . . . . . . . .}&$\delta$\\
Positionswinkel (nach Westen positiv)\,\mbox{. . . . . . . . . . . . . . . . . . . . .}&$p$
\end{tabular}\endgroup\end{center}
\[\frac{2rh}{15}=R.\]
\clearpage\SourceLeaf{291}\HistoricalHead{286}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\noindent\hspace*{\parindent}Man setze
\[\mathrm{I.}\quad\frac{(t'-t)\cos\delta}{R}\surd(1-\lambda\lambda\sin p^2)=\cos\psi\]
\noindent so ist
\begingroup\small
\[\mathrm{II.}\quad\delta=D\pm kr\sin\psi\surd(1-\lambda\lambda\sin p^2)=D\pm\frac{k}{h}\cdot hr\sin\psi\surd(1-\lambda\lambda\sin p^2)\]
\[\mathrm{III.}\quad\Theta=\tfrac12(t+t')+\frac{\delta-D}{15\cos\delta}\cdot\frac{\lambda\lambda\sin p\cos p}{1-\lambda\lambda\sin p^2}\mathpunct{\cdot}\]
\endgroup
\noindent $h$ kann man für alle Höhen als konstant betrachten; ich finde
\[\begin{array}{rclll}
\log h&=&0{,}00012&\text{von }z=0^0&\text{bis }82^0\\
\log h&=&0{,}00011&\text{von }z=83^0&\text{bis }85^0\\
\log h&=&0{,}00010&\text{für }z=86^0&\\
\log h&=&0{,}00009&\text{für }z=87^0.&
\end{array}\]
\noindent Es ist also nur eine Tabelle für $\frac{k}{h}$ und $\lambda$ erforderlich; hier eine solche, überschlägig berechnet:
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.13}
\begin{tabular}{r|r|r||r|r|r||r|r|r||r|r|r}
\hline\hline
$z$&$\log\frac{k}{h}$&$\log\lambda$&$z$&$\log\frac{k}{h}$&$\log\lambda$&$z$&$\log\frac{k}{h}$&$\log\lambda$&$z$&$\log\frac{k}{h}$&$\log\lambda$\\[.2em]
\hline\hline
$0^0$&$0{,}00000$&$-\infty$&$22^0$&$0{,}00002$&$7{,}982$&$44^0$&$0{,}00011$&$8{,}360$&$66^0$&$0{,}00061$&$8{,}723$\\
1&&$6{,}618$&23&2&$8{,}003$&45&12&375&67&67&743\\
2&&$6{,}919$&24&2&024&46&13&390&68&73&764\\
3&&$7{,}095$&25&3&044&47&14&405&69&81&786\\
4&&220&26&3&064&48&15&420&70&$0{,}00090$&808\\
5&&317&27&3&083&49&16&435&71&$0{,}00100$&832\\
6&&397&28&3&101&50&17&451&72&112&856\\
7&&463&29&4&119&51&19&466&73&126&882\\
8&&523&30&4&137&52&20&481&74&143&908\\
9&&575&31&4&154&53&21&497&75&162&936\\
10&&622&32&5&171&54&23&513&76&186&966\\
11&$0{,}00000$&664&33&5&188&55&25&529&77&215&$8{,}997$\\
12&$0{,}00001$&703&34&6&204&56&27&545&78&251&$9{,}030$\\
13&&739&35&6&220&57&29&561&79&295&065\\
14&&772&36&6&236&58&31&578&80&353&104\\
15&&804&37&7&252&59&34&595&81&425&144\\
16&&833&38&7&268&60&36&612&82&519&187\\
17&&861&39&8&283&61&39&629&83&651&235\\
18&&887&40&9&299&62&43&647&84&$0{,}00836$&288\\
19&$0{,}00001$&912&41&$0{,}00009$&314&63&47&665&85&$0{,}01081$&$9{,}343$\\
20&$0{,}00002$&937&42&$0{,}00010$&329&64&51&684&&&\\
21&$0{,}00002$&$7{,}960$&43&$0{,}00011$&$8{,}345$&65&$0{,}00055$&$8{,}703$&&&
\end{tabular}\endgroup\end{center}
\clearpage\endgroup

\clearpage\begingroup
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\SourceLeaf{292}\HistoricalHead{287}{R}{ÜBER DAS KREISMIKROMETER.}
\begin{center}\textsc{Gauss} an \textsc{Olbers}, Göttingen, 11. Februar 1808.\end{center}
\noindent\mbox{. . . . . . . . . . . . . . .}\par
\noindent\hspace*{\parindent}\textsc{Bessels} Methode\textsuperscript{[*)]}, Kreismikrometerbeobachtungen unter Berücksichtigung der Refraktion zu reduzieren, kenne ich nicht und kann daher hinsichtlich der Genauigkeit [keinen Vergleich] zwischen ihr und meiner eigenen anstellen. Meiner Methode liegen zwei nur näherungsweise richtige Voraussetzungen zugrunde: [1.] dass das kreisförmige Gesichtsfeld durch die Refraktion elliptisch wird (wenn ich mir diese \textls[120]{Formulierung} erlauben darf), 2. dass das Verhältnis der Abmessungen der Ellipse zu denen des Kreises unabhängig von der Größe des Gesichtsfeldes ist. Auf die zweite Voraussetzung kann man verzichten, wenn man sich für sein Fernrohr eine eigene Tabelle nach dem Muster meiner Tabelle erstellt, die eigentlich für ein unendlich kleines Feld gilt; der Unterschied wird aber bei einem nicht zu großen Gesichtsfeld $=0$ sein. Die Unrichtigkeit der ersten Voraussetzung will ich demnächst einmal untersuchen; ich bezweifle aber, dass sie, vielleicht abgesehen von sehr geringen Höhen, auch nur so viel Einfluss haben kann wie die Behandlung der Kreismikrometerbeobachtungen im Allgemeinen, soweit man sich erlaubt, den Parallelkreis im Gesichtsfeld als geradlinig zu betrachten.\quad\mbox{. . . . . .}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Monatl. Corresp, Bd. XVII, März 1808 ]}\endgroup
\begin{center}\textsc{Gauss} an \textsc{Olbers}, Göttingen, 13. Februar 1821.\end{center}
\noindent\mbox{. . . . . . . . . . . . . . .}\par
\begingroup\raggedright \noindent\hspace*{\parindent}Erlauben Sie mir noch ein Wort über die Auswertung der Kreismikrom[eter]beobachtungen nach dem Prinzip der Wahrscheinlichkeitsrechnung. Gilt $\dfrac{15\,\mathrm{mora}.\cos\delta}{2\,\mathrm{rad.}}=\cos\varphi$ für den Stern u[nd] ist $\varphi'$ der entsprechende Winkel für den Kometen, so ist der Deklinationsunt[erschied] $=r\sin\varphi\mp r\sin\varphi'$. Das dem Rektaszensionsunterschied zuzuordnende Gewicht ist dann $\dfrac{2}{\dfrac{1}{\cos\varphi^2}+\dfrac{1}{\cos\varphi^{\prime 2}}}$ u[nd] das Gewicht der Deklinationsbest[immung] $=\dfrac{2}{\dfrac{1}{\sin\varphi^2}+\dfrac{1}{\sin\varphi^{\prime 2}}}$.\par\endgroup

Dabei wird allerdings nur der Fehler beim Sehen berücksichtigt und die Beobachtung des $\ast$ u[nd] des Kometen als gleich leicht angesehen. (Man könnte den Unterschied leicht berücksichtigen, wenn er zahlenmäßig bekannt wäre.)
\clearpage\SourceLeaf{293}\HistoricalHead{288}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\noindent Auch das Gesichtsfeld wird als genau bekannt vorausgesetzt. Aber auch wenn man diese Umstände nicht berücksichtigt, wird es doch viel genauer sein, die Beobachtungen mit diesen Gewichten auszuwerten, als wenn man alle Ergebnisse als gleich genau ansieht. Das habe ich bei den Kometenbeobachtungen getan. Die Rechnung ist höchst einfach, wenn man meine kleinen Logarithmentafeln benutzt; für die erste Formel suche ich die Differenz der Logarithmen von $\cos\varphi^2$ u[nd] $\cos\varphi^{\prime 2}$ in der Spalte $A$ auf und subtrahiere $B$ jeweils vom \textls[120]{kleineren} Logarithmus von $2\cos\varphi^2$ oder $2\cos\varphi^{\prime 2}$. Ebenso bei der anderen Formel. Am 10. Februar lauteten z. B. meine einzelnen Ergebnisse\textsuperscript{[*)]}
\begin{center}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{rlr|rlr}
\hline\hline
\multicolumn{3}{c|}{für den Deklinationsunterschied}&\multicolumn{3}{c}{für $AR$}\\
\hline\hline
$\ObsArc{135}{5}$&Gewicht&$0{,}666$&$\ObsArc{47}{25}$&Gewicht&$0{,}294$\\
$126{,}0$&»&$0{,}889$&$52{,}05$&»&$0{,}001$\\
$140{,}7$&»&$0{,}138$&$47{,}95$&»&$1{,}000$\\
$149{,}9$&»&$0{,}614$&$47{,}90$&»&$0{,}812$\\
$134{,}1$&»&$0{,}719$&$48{,}00$&»&$0{,}240$\\
&&&$48{,}25$&»&$1{,}000$\\
&&&$47{,}55$&»&$1{,}000$\\
&&&$48{,}25$&»&$0{,}116$
\end{tabular}\end{center}
\noindent\hspace*{\parindent}Die Gewichte sind also \textls[120]{sehr} ungleich. Bei der Deklination müssen die sehr nahe am Zentrum erfolgten Durchgänge ganz verworfen werden, aber von den $AR$ braucht man gar keine auszuschließen.

Das Gewicht einer $AR$, bei der $\ast$ u[nd] Komet durch das Zentrum ziehen, wird dabei als Einheit angesetzt, ebenso das einer Deklinationsbestimmung, bei der $\ast$ und Komet dicht am Rand entlangziehen.
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Beobachtungen des Kometen 1821, Berl. Astron. Jahrbuch für 1825, Werke VI, S. 439.]}\endgroup
\begin{center}BEMERKUNGEN.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Zum Brief vom 5. Januar 1808. — Setzt man voraus, dass das Kreismikrometer aus der Himmelskugel eine Ellipse ausschneidet, die als eben betrachtet werden kann, so ist eine Beziehung zwischen der Länge der vom Stern beschriebenen Sehne und ihrem Abstand von der Mitte der Ellipse herzustellen. Man bezeichne die Länge mit $\mu$ und den Abstand mit $d$, lege ein rechtwinkliges Koordinatensystem durch die beiden Achsen $a$ und $b$ der Ellipse und nenne $\alpha$ den Winkel, unter dem die Sehne die $x$-Achse schneidet.
\clearpage\SourceLeaf{294}\HistoricalHead{289}{R}{ÜBER DAS KREISMIKROMETER. BEMERKUNGEN.}
\noindent Dann sind die Gleichungen der Ellipse und der Sehne
\[x^2(1-\lambda^2)+y^2=b^2,\qquad y\cos\alpha=x\sin\alpha+d,\]
\noindent also ergeben sich die Schnittpunkte beider, die dem Ein- und Austritt des Sterns entsprechen, aus
\[x(1-\lambda^2\cos\alpha^2)=-d\sin\alpha\pm\surd\bigl\{(1-\lambda^2)(a^2(1-\lambda^2\cos\alpha^2)-d^2)\bigr\}\]
\noindent und hieraus folgt für die Länge der Sehne
\[\frac14\mu^2=\frac14\left(\frac{x_2-x_1}{\cos\alpha}\right)^2=\frac{(1-\lambda^2)(a^2(1-\lambda^2\cos\alpha^2)-d^2)}{(1-\lambda^2\cos\alpha^2)^2}.\]
\noindent\hspace*{\parindent}Führt man den Winkel $\psi$ ein, indem man setzt
\[d^2=a^2\sin\psi^2(1-\lambda^2\cos\alpha^2),\]
\noindent so ergibt sich
\[\frac14\mu^2=\frac{a^2(1-\lambda^2)\cos\psi^2}{1-\lambda^2\cos\alpha^2}.\]
\noindent\hspace*{\parindent}Da
\[d=\delta-D,\qquad\mu=(t'-t)\cos\delta,\qquad p=90^0-\alpha,\]
\noindent folgen die beiden \textsc{Gauss}schen Gleichungen I und II aus den beiden vorangehenden. Für die Abszisse der Sehnenmitte ergibt sich außerdem
\[\frac12(x_2+x_1)=-\frac{d\sin\alpha}{1-\lambda^2\cos\alpha^2}.\]
\noindent Die Abszisse des Fußpunkts des vom Mittelpunkt auf die Sehne gefällten Lots ist gleich
\[-d\sin\alpha.\]
\noindent Der Abstand beider ist also $=\dfrac{d\lambda^2\sin\alpha\cos\alpha}{1-\lambda^2\cos\alpha^2}$, entsprechend der \textsc{Gauss}schen Gleichung III.

Als Kreismikrometer diente seinerzeit der Rand des Gesichtsfeldes.

Zum Brief vom 13. Februar 1821. — Bezeichnet $\varphi$ den Winkel zwischen dem Parallelkreis und dem zum Eintrittsort gezogenen Radius des Gesichtsfeldes, so ist die Eintrittsdauer und damit der mittlere Fehler der Eintrittszeit $=\dfrac{1}{\cos\varphi}$, wenn dieser bei senkrechtem Eintritt $=1$ gesetzt wird. Damit ist das mittlere Fehlerquadrat der Rektaszensionsdifferenz zwischen Stern und Objekt $=\dfrac{1}{\cos\varphi^2}+\dfrac{1}{\cos\varphi^{\prime 2}}$; daraus ergibt sich das Gewicht wie im obigen Brief. In gleicher Weise folgt das Gewicht der Deklinationsbestimmung. Die Deklination — der Faktor $\cos\delta$ — wird dabei nicht berücksichtigt.

Mit dem Ausdruck »mora« bezeichnet \textsc{Gauss} die Durchgangsdauer $t'-t$.
\begin{flushright}\textsc{Brendel}.\end{flushright}
\begin{center}\rule{.31\textwidth}{.35pt}\end{center}
\clearpage\endgroup\endgroup

\clearpage\begingroup
\providecommand{\HeliometerGreek}{}
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\SourceLeaf{295}\NoSourceHead
\begin{center}{\Large [ÜBER DAS HELIOMETER.]}\par\bigskip
{\large\textls[140]{BRIEFWECHSEL.}}\par\medskip
\textsc{Gauss} an \textsc{Gerling}, Göttingen, 17. Junius 1814.\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .}\quad Die Art, wie die Repetition mit unserem Heliometer erfolgt, ist äußerst einfach. Die Hauptsache ist, dass beide Objektivhälften unabhängig voneinander beweglich sind; nur die eine Hälfte erlaubt jedoch eine Ablesung. Diese heiße $A$, die andere $B$. Jedes Halbobjektiv erzeugt von jedem Objekt ein Bild. Die Objekte seien 1, 2; dann habe ich vier Bilder $A_1$, $A_2$, $B_1$, $B_2$. Ich bringe zunächst (gleichgültig, auf welche Weise) $A_1$ mit $B_2$ in Berührung und lese ab; dann verschiebe ich $A$, bis $A_2$ mit $B_1$ in Berührung kommt, und lese wieder ab. Die Differenz ergibt den doppelten Winkel. Jetzt lasse ich $A$ ruhen und verschiebe $B$, bis $A_1$ wieder mit $B_2$ in Berührung kommt. Dann verschiebe ich wieder $A$, bis $A_2$ mit $B_1$ in Berührung kommt, und lese wieder ab. Auf diese Weise erhalte ich das Vierfache usw. Beide Objektivhälften bewegen sich dabei immer abwechselnd in dieselbe Richtung, und die Repetition lässt sich so weit fortsetzen, wie es der Messbereich der Skala (der von der Weite des Rohrs abhängt und etwa $1^0 30'$ bis $1^0 35'$ beträgt) erlaubt. Da der Mittelpunkt des Okulars dabei mit den Mittelpunkten von $A$ und $B$ immer ein gleichschenkliges Dreieck bilden muss, ist das Okular selbst beweglich und lässt sich mithilfe einer Skala immer schnell und genau einstellen. Übrigens werden die Beobachtungen aber erst dann ihren vollen Wert erhalten, wenn das Heliometer besser aufgestellt ist. Ich habe in München eine \textls[120]{parallaktische} Montierung bestellt. Damit werde ich in der Lage sein, helle und lichtschwache Objekte bei Nacht und bei Tag leicht aufzufinden und, wie ich hoffe, auch
\clearpage\SourceLeaf{296}\HistoricalHead{291}{R}{ÜBER DAS HELIOMETER.}
\noindent den Positionswinkel unmittelbar zu messen, ein Vorteil, der bei der gewöhnlichen Aufstellung entfällt. Die vier Vergrößerungen schätze ich auf das 50-, 70-, 100- und 150-Fache. Seit einigen Tagen beobachte ich einen sehr kleinen Sonnenfleck (nur ein paar Bogensekunden groß). Ich hoffe, dass \textsc{Nicolai} ihn gleichzeitig am Passageinstrument beobachten wird; dann wird das zu guten Ergebnissen führen. Ich hatte vor, ihn gleichzeitig am Quadranten zu beobachten, aber es war nur an einem einzigen Mittag heiter, und da war der Fleck durch dessen elendes Fernrohr fast gar nicht zu erkennen. Außerdem ist die Zeit für einen einzelnen Beobachter fast zu kurz, um beide Ränder und den Fleck zu erfassen und sechsfach abzulesen.\quad\mbox{. . . . . .}
\begin{center}\small\rule{.94\textwidth}{.35pt}\par
[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II 1, Berlin 1900, S. 555. 586. 592.]\par
\rule{.94\textwidth}{.35pt}\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}, Göttingen, 7. Juli 1814.\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .}\quad Mein Heliometer gibt die Drehung der Objektive nur in Grad an; ein geübtes Auge irrt sich beim Schätzen aber wohl nicht so leicht um mehr als $3'$, und das ergibt erst bei einem Abstand von $19'$ einen Fehler von $1''$\mbox{. . . . . .}\quad Im Übrigen habe ich vor, die Deklinationen künftig noch auf eine andere Weise zu bestimmen. Ich stelle die Objektive so ein, dass sie sich in Richtung eines Stundenkreises bewegen (wie es auch bei einem Faden nötig sein wird), rücke sie ungefähr um den Deklinationsunterschied auseinander und benutze dann das Gesichtsfeld als Kreismikrometer. Da ich dann die beiden Objekte sehr nahe am selben Rand durchgehen lassen kann, erhalte ich, wie Sie wissen, den Deklinationsunterschied oder vielmehr die Korrektur des Werts, den das Heliometer unmittelbar angibt, mit großer Genauigkeit. — Von Doppelsternen habe ich nur einen, {\HeliometerGreek β} Scorpii, beobachtet, und auch diesen bisher nur einmal. Ich fand den Abstand $\ObsArc{13}{6}$.\quad\mbox{. . . . . .}
\begin{center}\textsc{Gauss} an \textsc{Olbers}, Göttingen, 3. April 1815.\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .}\quad Die \textsc{Fraunhofer}schen Heliometer werden noch zu neuen theoretischen Untersuchungen in der Dioptrik Anlass geben, wobei sich noch ganz besondere Schwierigkeiten ergeben. Da diese Instrumente bis $1\frac23$ Grad \mbox{. . . .}\ messen und es sogar sehr wichtig sein wird, aus großen Winkeln den Wert der
\HistoricalFoot{}{$37^{\ast}$}
\clearpage\SourceLeaf{297}\HistoricalHead{292}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\noindent Skala abzuleiten, ist zu berücksichtigen, dass die Verschiebung des Objektivs streng genommen nicht proportional zum Winkel ist. Soll man nun die Tangente des halben Winkels, den Sinus des halben Winkels oder noch etwas anderes nehmen? Das sollte man vernünftigerweise theoretisch entscheiden, aber genau darin liegt nun die Schwierigkeit. Wo soll man eigentlich das Bild von Strahlen ansetzen, die nicht parallel zur Achse auf ein Objektiv fallen? Ich stelle mir einen Hauptstrahl vor, der auf den Mittelpunkt $C$ des Objektivs (schräg zur Achse) fällt. Die Ebene durch den Strahl und die Achse gehe durch $CD$, und $D$ sei $C$ unendlich nahe. Dann lässt sich durchaus der Punkt bestimmen, in dem sich die auf $C$ und $D$ fallenden Parallelstrahlen schneiden. Wenn das Objektiv nach den richtigen Prinzipien gefertigt ist, das heißt so, dass die sogenannte sphärische Aberration behoben ist, werden sich auch alle übrigen Parallelstrahlen, die in derselben Ebene durch $CD$ einfallen, nahezu in eben diesem Punkt vereinigen.
\begin{center}
\GaussFigure{g-041}{\begin{tikzpicture}[x=1.1cm,y=1.1cm,line width=.55pt]
\draw (0,0) circle[radius=1];
\draw (0,1)--(0,.96) (0,.88)--(0,.77) (0,.69)--(0,.59)
 (0,.52)--(0,.40) (0,.30)--(0,.22) (0,.14)--(0,-.02)
 (0,-.13)--(0,-.24) (0,-.32)--(0,-.40) (0,-.48)--(0,-.65)
 (0,-.72)--(0,-.82) (0,-.90)--(0,-1);
\draw (-.055,.195)--(.055,.305) (-.055,.305)--(.055,.195);
\draw (-.055,-.055)--(.055,.055) (-.055,.055)--(.055,-.055);
\draw (-.435,-.055)--(-.325,.055) (-.435,.055)--(-.325,-.055);
\node[anchor=west,inner sep=2pt] at (.10,.25) {$D$};
\node[anchor=west,inner sep=2pt] at (.10,0) {$C$};
\node[anchor=east,inner sep=2pt] at (-.46,0) {$E$};
\end{tikzpicture}}
\end{center}
\noindent Doch dasselbe kann man nicht von den Parallelstrahlen behaupten, die seitlich (bei $E$) einfallen. Kurz gesagt: Der aus $C$ und $D$ bestimmte Brennpunkt wird ein anderer sein als der aus $C$ und $E$ bestimmte. Der Unterschied wird zwar nicht beträchtlich sein, aber allgemein gesprochen von derselben Ordnung wie der Unterschied zwischen Bogen und Sinus. Vielleicht wird man auf 3 verschiedene Arten rechnen müssen, je nachdem, welche Objekte man zusammenbringt: anders, wenn zwei Punkte zur Deckung kommen sollen (wie Sterne und kleine Löcher usw.), anders, wenn sich zwei Linien der Länge nach berühren (wie die Sonnenränder), anders, wenn sich zwei Linien nur an den Endpunkten berühren. Andererseits scheint es mir doch, als müsse man den Brennpunkt immer aus $C$ und $D$ bestimmen, ohne $E$ zu berücksichtigen. Ich habe für diese Rechnung \textsc{Fraunhofer} um die vier Krümmungsradien der Glasflächen gebeten.\quad\mbox{. . . . . .}
\begin{center}\textsc{Gauss} an \textsc{Olbers}, Göttingen, 29. Mai 1815.\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .}\quad Meine parallaktische Montierung ist nun endlich angekommen. Sie ist ein ausgezeichnetes Stück Handwerkskunst, wenn auch etwas kompliziert. Es hat mir viel Vergnügen gemacht, Verfahren für die vielfältigen Justierungen an dieser Montierung zu entwickeln.
\clearpage\SourceLeaf{298}\HistoricalHead{293}{R}{ÜBER DAS HELIOMETER.}
\noindent Bisher habe ich sie aber erst grob vorgenommen, da in das neue Okular erst Spinnenfäden eingezogen werden müssen, die bisher gefehlt haben.\quad\mbox{. . . . .}\quad Doch auch mit der früheren groben Justierung fand ich die Venus am Tag sofort. Sehen Sie sich als Beispiel die Messung des Venusdurchmessers am 16. Mai nachmittags an:
\begin{center}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{clrrc}
Ausgangspunkt&Skalenteile&50&$56{,}4$&1fach\\
2fach&&50&$13{,}6$&$21{,}40=\ObsArc{12}{08}$\\
4fach&&49&$71{,}1$&$21{,}32=12{,}04$\\
6fach&&49&$30{,}0$&$21{,}07=11{,}90$\\
8fach&&48&$88{,}6$&$20{,}97=11{,}84$\\
10fach&&48&$47{,}6$&$20{,}88=11{,}79$.
\end{tabular}\end{center}
\noindent\hspace*{\parindent}Die theoretische Schwierigkeit, über die ich Ihnen in meinem letzten Brief schrieb, ist insofern praktisch wichtig, als ich den genauen Wert der Skala gern aus einem so großen Winkel bestimmen möchte, wie ihn das Instrument gerade noch erfasst. Ich habe vor, dabei künftig etwa das folgende Verfahren anzuwenden. Ich lasse etwa 6 Stangen $A$, $B$, $C$ usw. aufstellen,
\begin{center}
\GaussFigure{g-042}{\begin{tikzpicture}[x=.65cm,y=.65cm,line width=.35pt]
\draw (-.60,0)--(5.60,0);
\draw (0,.18)--(0,.30) (0,.36)--(0,.48);
\draw (2,.08)--(2,.22) (2,.53)--(2,.65) (2,.68)--(2,.76);
\draw (3,.10)--(3,.18) (3,.33)--(3,.48) (3,.60)--(3,.74);
\draw (4,.05)--(4,.74);
\draw (5,.07)--(5,.25) (5,.49)--(5,.73);
\node at (0,1.15) {$A$};\node at (1,1.15) {$B$};
\node at (2,1.15) {$C$};\node at (3,1.15) {$D$};
\node at (4,1.15) {$E$};\node at (5,1.15) {$F$};
\end{tikzpicture}}
\end{center}
\noindent sodass $AB$, $BC$, $CD$ usw. untereinander ungefähr gleich sind und jeweils etwa einem Winkel von $1\frac12$ Grad entsprechen. Ich messe die Abstände einzeln mit dem Heliometer und $AF$ als Ganzes mit dem Kreis durch Repetition. Es fehlt nur noch ein geeigneter Platz, der von der Sternwarte aus sichtbar ist.\quad\mbox{. . . . . .}
\begin{center}BEMERKUNGEN.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Im Juni 1814 erhielt die Göttinger Sternwarte ein \textsc{Fraunhofer}sches Heliometer, das \textsc{Gauss} jedoch nicht häufig benutzte. An der alten Sternwarte fehlte anfangs eine brauchbare Montierung, und an der neuen Sternwarte ergab sich zunächst keine günstige Gelegenheit, das Instrument aufzustellen. Weiterhin war \textsc{Gauss}' Zeit durch andere Arbeiten vollständig in Anspruch genommen. Näheres darüber findet man in dem Aufsatz über \textsc{Gauss}' astronomische Arbeiten, Werke XI 2.
\begin{flushright}\textsc{Brendel}.\end{flushright}
\endgroup
\begin{center}\rule{.31\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\providecommand{\InstrumentMoneyMark}{%
\begin{tikzpicture}[x=.024em,y=-.024em,baseline=-.72em,line width=.055em,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (37,43);
\draw (25,39) .. controls (25,28) and (26,12) .. (26,5)
 .. controls (26,-2) and (32,-1) .. (33,5)
 .. controls (35,12) and (33,17) .. (28,18);
\draw (26,8) .. controls (17,6) and (15,13) .. (20,18)
 .. controls (25,23) and (35,21) .. (36,15)
 .. controls (37,11) and (33,8) .. (29,8);
\draw (16,22) .. controls (21,31) and (31,32) .. (36,24);
\draw (26,38) .. controls (25,44) and (17,45) .. (16,38)
 .. controls (15,34) and (19,34) .. (19,38);
\draw (15,28) .. controls (12,23) and (8,19) .. (6,23)
 .. controls (3,28) and (7,33) .. (9,28)
 .. controls (10,22) and (5,21) .. (3,26)
 .. controls (0,29) and (1,32) .. (3,31);
\end{tikzpicture}}

\SourceLeaf{299}\NoSourceHead
\begin{center}{\Large [BERICHTE UND ANTRÄGE\par
ZUR ANSCHAFFUNG VON INSTRUMENTEN\par
FÜR DIE GÖTTINGER STERNWARTE.]}\par\medskip
\rule{.80\textwidth}{.35pt}\par
{\small [Aus den Akten des Kuratoriums der Universität Göttingen.]}\par
\rule{.80\textwidth}{.35pt}\par\medskip
[I.]\end{center}
\noindent\hspace*{\parindent}Untertänigste Denkschrift\\
die Anschaffung der Instrumente für die\\
neue Sternwarte in Göttingen betreffend.

Da der Bau des Hauptgebäudes der neuen Sternwarte jetzt im Wesentlichen so gut wie fertiggestellt ist und der Bau der Seitenflügel nach dem Beschluss des hohen königlichen Kuratoriums im nächsten Frühjahr mit Nachdruck vorangetrieben werden wird, rückt nun die vollständige Fertigstellung dieses für die Universität und für die Wissenschaft selbst gleichermaßen wichtigen Instituts immer näher. Schon zwölf Jahre sind seit seiner ersten Gründung vergangen. Es ist gewiss, dass sich die Erwartung des ganzen an der Astronomie interessierten Europas auf die künftige Tätigkeit des Instituts richtet. Es ist höchst wünschenswert, dass diese Tätigkeit sofort nach der Fertigstellung des Baus auf würdige Weise beginnen kann; dazu ist es jedoch unbedingt nötig, dass die Sternwarte wenigstens eines der erst noch zu beschaffenden Hauptinstrumente besitzt.

Der gesamten Anlage der neuen Sternwarte liegt hinsichtlich der Instrumente, für die sie eingerichtet ist, ein \textls[120]{ganz bestimmter Plan} zugrunde, bei dem sowohl die bereits vorhandenen als auch die demnächst aus
\clearpage\SourceLeaf{300}\HistoricalHead{295}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}
\noindent Lilienthal zu erwartenden und schließlich die neu anzuschaffenden [Instrumente] ganz gezielt berücksichtigt werden. Da die Hauptinstrumente, besonders die neu anzuschaffenden, eine äußerst stabile Aufstellung erfordern, wurde für jedes von ihnen gleich zu Beginn ein eigenes 12 Fuß tiefes Fundament aus festen Quadern gelegt. Freilich hat die astronomische Instrumententechnik in der beträchtlichen Zeit, die seitdem vergangen ist, in mehreren Punkten wichtige Verbesserungen und Änderungen erfahren, die auch an jenem Plan einige Anpassungen nötig machen werden; doch werden diese Fundamente im Wesentlichen ihre ursprüngliche Bestimmung behalten.

Um nun beurteilen zu können, welche der neu anzuschaffenden Instrumente zuerst und am dringendsten nötig sein werden, muss wenigstens eine allgemeine Übersicht über den Bedarf einer Sternwarte ersten Ranges, wie die hiesige es werden soll, vorausgehen; dabei will ich jedoch jede weitschweifige Darstellung von Einzelheiten vermeiden.

Die wichtigsten Bedürfnisse einer Sternwarte lassen sich nach dem heutigen Stand der praktischen Astronomie in drei Klassen einteilen: Uhren, optische Beobachtungsinstrumente und Messinstrumente; Letztere gliedern sich wiederum in bewegliche und feste. Was über diese Kategorien hinaus etwa noch erforderlich ist, wie z. B. Barometer, Thermometer und dergleichen, sind verhältnismäßig nur Kleinigkeiten, bei denen ich mich hier nicht aufhalten will.

\textls[120]{Uhren.} Die Anzahl der an einer Sternwarte notwendigen astronomischen Uhren hängt von der Größe der Räumlichkeiten ab. An einer Sternwarte wie der hiesigen alten, die nur aus einem einzigen Saal besteht, genügte eine einzige Hauptuhr; an der neuen Sternwarte werden drei erforderlich sein, nämlich eine in der westlichen Abteilung, die zweite in der östlichen, die dritte in der Rotunde. Zu diesen drei Pendeluhren muss noch eine tragbare Uhr (Chronometer) hinzukommen, um sie miteinander vergleichen zu können.

Ein zwar nur französischer, für diesen Zweck aber hinreichend guter Chronometer ist bereits vorhanden; auch die von \textsc{Shelton} gefertigte Hauptpendeluhr der alten Sternwarte ist, obwohl sie dort schon seit über 40 Jahren läuft, noch immer sehr gut und verdient es durchaus, an der neuen Sternwarte eine der drei Hauptuhren zu werden. Die alte Sternwarte hat außer dieser zwar noch ein paar andere Pendeluhren, die jedoch nur von geringem Wert sind und daher hier nicht in Betracht kommen. Zwei Pendeluhren von
\clearpage\SourceLeaf{301}\HistoricalHead{296}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}
\noindent höchster Qualität müssen demnach noch hinzukommen. Sie gehören jedoch nicht zum allerdringendsten Bedarf. In der Rotunde ist eine Uhr erst nötig, wenn auch das dort aufzustellende Äquatorialinstrument vorhanden ist; ebenso müssen in den beiden Abteilungen im unteren Teil der Sternwarte die Uhren gleichzeitig mit den dort aufzustellenden Instrumenten vorhanden sein. Außerdem kann die Sternwarte künftig aus Lilienthal auch eine Pendeluhr erwarten, die, wie ich glaube, als eine der Hauptuhren dienen können wird.

\textls[120]{Optische Beobachtungsinstrumente}, d. h. achromatische Fernrohre und Spiegelteleskope. Die alte Sternwarte besitzt mehrere recht gute Instrumente dieser Klasse; sie wird aber künftig noch weit mehr aus Lilienthal erhalten, wo es bekanntlich eine große Zahl von Spiegelteleskopen gibt, zum Teil mit großen Abmessungen. In dieser Hinsicht bleibt demnach wenig zu wünschen übrig.

\textls[120]{Bewegliche Messinstrumente.} Die alte Sternwarte besaß noch vor nicht langer Zeit nur wenige Instrumente dieser Klasse, die an der neuen einen Platz verdient hätten. Doch durch verschiedene Instrumente, die der berühmte Instrumentenbauer \textsc{Reichenbach} in den letzten drei Jahren aus München geliefert hat, nämlich\par
\noindent\hspace*{\parindent}einen 12-zölligen \textsc{Borda}-Kreis\\
\hspace*{\parindent}einen\enspace 8-zölligen Theodolit und\\
\hspace*{\parindent}ein $3\frac12$-Fuß-Heliometer, für das ich die im vergangenen Jahr bestellte parallaktische Montierung täglich erwarte, ist diese Lücke schon größtenteils geschlossen, sodass im Wesentlichen nur noch ein guter Spiegelkreis zu wünschen ist, wie ihn der englische Instrumentenbauer \textsc{Troughton} und andere fertigen. Dieses Instrument ist jedoch zum einen kein sehr großes Objekt, zum anderen gehört seine Anschaffung auch nicht zum dringendsten Bedarf, da die Sternwarte einen freilich nur sehr schlecht gearbeiteten Spiegelkreis eines französischen Instrumentenbauers besitzt, der zwar für tatsächliche Beobachtungen unbrauchbar ist, aber doch dazu dienen kann, im Unterricht den Aufbau dieses besonders für die Schifffahrt so wichtigen Instruments zu zeigen.

In allen bisher betrachteten Kategorien haben wir demnach keinen sehr dringenden Bedarf festgestellt; anders verhält es sich jedoch mit den\par
\noindent\hspace*{\parindent}\textls[120]{festen Messinstrumenten}, die fast alle erst noch neu angeschafft werden müssen. Auf sie wird daher etwas ausführlicher einzugehen sein.
\clearpage\SourceLeaf{302}\HistoricalHead{297}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}
Nach dem von Anfang an entworfenen Plan soll die neue Sternwarte die folgenden fünf festen Instrumente enthalten, für die schon im Voraus alle Einrichtungen berechnet und ausgeführt worden sind.\par
\noindent\hspace*{\parindent}A. Ein Äquatorial zur Aufstellung in der Rotunde, wofür das Drehdach eingerichtet ist.\par
\noindent\hspace*{\parindent}B. Ein großes Passageinstrument, unten in der westlichen Abteilung.\par
\noindent\hspace*{\parindent}C. Ein großer Meridiankreis, ebenfalls dort.\par
\noindent\hspace*{\parindent}D. Ein kleineres Passageinstrument, in der östlichen Abteilung.\par
\noindent\hspace*{\parindent}E. Der schon seit 60 Jahren an der alten Sternwarte vorhandene Mauerquadrant, ebenfalls dort.

Für die Instrumente B, C, D, E sind die oben erwähnten Fundamente gelegt und die beiden Meridianschlitze im Gebäude sowie die Dachklappen eingerichtet.

Es wird nötig sein, wenigstens in einigen Grundzügen zu beschreiben, wie diese Instrumente verwendet werden.

Als wissenschaftlicher Hauptzweck aller großen Sternwarten muss gelten, »die Bewegungen und Positionen der Himmelskörper auf der Himmelskugel mit der höchsten Präzision zu bestimmen«. Diese Positionen werden durch die sogenannten Rektaszensionen bestimmt, genau wie die Orte auf der Erde durch Breite und Länge bestimmt werden. Am zweckmäßigsten ist es, diese Bestimmungen jeweils dann vorzunehmen, wenn sich die Himmelskörper gerade in der Meridianebene befinden oder, wie man es nennt, kulminieren. Und gerade dafür sind die Instrumente B, C, D, E bestimmt: Die Passageinstrumente B, D dienen zur Bestimmung der Rektaszensionen; der Meridiankreis C dient zur Bestimmung der Polabstände. Zu diesem Zweck verwendete man früher den Mauerquadranten E, der aber bei der neueren Beobachtungsmethode dafür bei Weitem nicht so zweckmäßig ist wie der Meridiankreis.

Es gibt aber Fälle, in denen die Beobachtung eines Himmelskörpers im Augenblick der Kulmination unmöglich ist; dann ist man gezwungen, ihn außerhalb der Meridianebene zu beobachten. Dazu dient das Äquatorial A, und zwar zur Bestimmung von Rektaszension und Polabstand zugleich. Das Äquatorial ist also gewissermaßen ein Notbehelf, wenn die Meridianinstrumente nicht ausreichen.
\HistoricalFoot{XI 1.}{38}
\clearpage\SourceLeaf{303}\HistoricalHead{298}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}
Aus dieser kurzen Darstellung geht schon hervor, dass die Instrumente B, C als die wichtigsten der ganzen Sternwarte angesehen werden müssen. Wenn sie von höchster Qualität sind, verleihen gerade sie der Sternwarte den ersten Rang. Die Beobachtungsregister, die von den führenden Sternwarten, z. B. der Greenwicher, jährlich gedruckt werden, enthalten fast nichts anderes als die täglichen Beobachtungen mit den Meridianinstrumenten, und auf diesen seit 50 oder 60 Jahren gedruckten Greenwicher Beobachtungen beruht der größte Teil der heutigen Astronomie. Erst wenn die Göttinger Sternwarte mit leistungsfähigen Meridianinstrumenten ausgestattet ist, wird sie sich neben die Greenwicher, Pariser, Mayländer, Palermer und die gerade jetzt vor der Fertigstellung stehenden Ofner und Neapler Sternwarten stellen können.

Übrigens muss ich noch bemerken, dass die Instrumente D, E nach dem Plan hauptsächlich für den Unterricht bestimmt sein sollen oder für solche weniger wichtigen Beobachtungen, derentwegen man etwa Beobachtungen an den Hauptinstrumenten B, C nicht stören oder unterbrechen will. Soll aber der Mauerquadrant, der nur ein schlechtes, nicht achromatisches Fernrohr hat (er wurde noch vor der Erfindung der achromatischen Fernrohre gefertigt) und an dem mehrere Hauptteile durch den langen Gebrauch stark ausgeschliffen sind, diesen Dienst wirklich leisten können, so muss er ein ganz neues achromatisches Fernrohr, einen neuen Drehmechanismus am Zapfen usf. bekommen.

Daraus ergibt sich: Wenn die neue Sternwarte nach der vollständigen Fertigstellung des Baus nicht noch lange ungenutzt bleiben soll, müssen die beiden Hauptinstrumente B und C nun zumindest bald bestellt werden, zumal man bei solchen größeren Instrumenten immer mehrere Jahre warten muss. Dabei muss nun aber noch ein wichtiger Umstand berücksichtigt werden.

Der Bestellung des Passageinstruments B stünde an sich nichts im Wege, und am besten würde man es bei dem berühmten und einzigartigen Instrumentenbauer \textsc{Reichenbach} bestellen. Diese Instrumente haben heute im Wesentlichen eine sehr genau festgelegte Bauart, und nur die Vollkommenheit der Ausführung unterscheidet das eine vom anderen. Bei den Meridiankreisen verhält es sich jedoch anders. Die Instrumente, die diesen Namen tragen, sind zum Teil von ganz
\clearpage\SourceLeaf{304}\HistoricalHead{299}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}
\noindent unterschiedlicher Bauart, und es ist noch nicht ganz entschieden, welcher der Vorrang gebührt.

Der erste Meridiankreis, der in der praktischen Astronomie eine neue Epoche eingeleitet hat, war der, den die Palermer Sternwarte vor gut 20 Jahren von dem berühmten \textsc{Ramsden} erhielt. Bei der Planung unserer neuen Sternwarte hatte man zweifellos einen solchen Kreis im Sinn. Dieser Kreis kostete damals etwas über 3000 Taler; sein Durchmesser beträgt 5 Fuß.

Vor etwa 10 oder 12 Jahren vollendete ein ungemein geschickter Instrumentenbauer in Hamburg, \textsc{Repsold}, einen Meridiankreis von beinahe 4 Fuß Durchmesser und ganz anderer, sehr ausgeklügelter Bauart. Er hat zudem die Besonderheit, dass er zugleich als Passageinstrument dient. Dieses Instrument, von dem später noch ausführlicher die Rede sein wird, war mehrere Jahre lang in einer kleinen, auf dem Hamburger Wall erbauten Sternwarte (die jedoch erst vor Kurzem abgetragen wurde) aufgestellt. Sowohl der Instrumentenbauer selbst als auch Herr \textsc{Schumacher}, der jetzige Direktor der Mannheimer Sternwarte, haben damit manche ausgezeichnete Beobachtung gemacht.

Noch viel größeres Ansehen haben jedoch die seit wenigen Jahren von \textsc{Reichenbach} angefertigten Meridiankreise mit 3 Fuß Durchmesser erlangt, die wiederum eine völlig andere Bauart haben und an Genauigkeit alles übertreffen, was bis dahin erreicht worden war. An vielen der berühmtesten Sternwarten hat man sich beeilt, solche Kreise (deren Preis früher bei etwa 2000 \InstrumentMoneyMark\ lag, in letzter Zeit aber, wie ich höre, beträchtlich erhöht worden ist) anzuschaffen; der Instrumentenbauer hat solche Kreise für Mayland, Marseille, Ofen, Paris, Neapel, München angefertigt.

So hervorragend diese \textsc{Reichenbach}schen Kreise mit drei Fuß Durchmesser nun auch sind, so scheint es doch fast, als ob ein neuer Kreis mit sechs Fuß Durchmesser, den der englische Instrumentenbauer \textsc{Troughton} gebaut hat und der seit ein paar Jahren in Greenwich aufgestellt ist, sie noch überträfe. Dieser Kreis, den man zur Unterscheidung Mauerkreis nennt, hat wiederum eine ganz andere Bauart. Allerdings soll er einer privaten Mitteilung zufolge 1800 Guineen gekostet haben. Nach erst kürzlich eingegangenen Nachrichten soll auch \textsc{Reichenbach} wieder wichtige
\HistoricalFoot{}{$38^{\ast}$}
\clearpage\SourceLeaf{305}\HistoricalHead{300}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}
\noindent Änderungen und Verbesserungen an seinen Kreisen ins Auge gefasst haben, die ihnen vielleicht wieder den eindeutigen Vorrang verschaffen werden.

Da es angesichts des Verhältnisses zwischen dem Königreich Hannover und England wohl nicht auszuschließen ist, dass trotz des hohen Preises eines solchen Mauerkreises auch die Göttinger Sternwarte noch in den Genuss eines solchen Vorzugs kommen könnte, etwa durch eine außerordentlich großzügige Geste des Prinzregenten, und da derzeit jedenfalls noch immer umstritten ist, welche Bauart der Meridiankreise am vorteilhaftesten ist, wäre es \textls[120]{unter diesem Gesichtspunkt} am ratsamsten, die Entscheidung darüber und die Bestellung noch etwas aufzuschieben. Andererseits ist es doch äußerst wichtig, dass die neue Sternwarte gleich nach ihrer Fertigstellung den Betrieb in angemessener Weise aufnimmt. Man könnte zwar das Passageinstrument B sofort bestellen, doch mit ihm allein lassen sich nur unvollständige Beobachtungen machen, und der Sternwarte würde es weiterhin völlig an Selbstständigkeit fehlen.

Unter diesen Umständen muss ein Ausweg willkommen sein, mit dem sich alle Wünsche vereinbaren lassen und der außerdem die Möglichkeit bietet, die Kosten für die neu anzuschaffenden Instrumente günstiger auf mehrere Jahre zu verteilen. Dieser Ausweg besteht darin, sofort den oben erwähnten \textsc{Repsold}schen Kreis anzuschaffen. Wie ich jetzt sicher weiß, ist der Instrumentenbauer bereit, ihn für 1300—1400 Taler (hamburgisch) abzugeben, einschließlich mehrerer von mir gewünschter Änderungen, die noch am Instrument vorzunehmen sind.

Mein Plan sieht nicht vor, dass dieses Instrument zu den 5 oben aufgeführten Instrumenten noch hinzukommt; dafür wäre nicht einmal Platz. Stattdessen sollte das kleinere Passageinstrument D ganz wegfallen und der Kreis an genau dem Platz aufgestellt werden, der für dieses Instrument vorgesehen war. Nach den Zusicherungen des Baumeisters \textsc{Müller} ließe sich der Raum, in dem dieser Kreis also aufgestellt würde, mit geringem Aufwand vollständig ausbauen, sodass das Instrument schon zum kommenden Herbst aufgestellt und benutzt werden könnte.

Der Vorteil dabei wäre nun ganz offensichtlich. Der \textsc{Repsold}sche Kreis wird zwar den neuesten \textsc{Reichenbach}schen und \textsc{Troughton}schen Kreisen an Vollkommenheit nachstehen; doch meine eigene Besichtigung des Instruments, die
\clearpage\SourceLeaf{306}\HistoricalHead{301}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}
\noindent Berichte mehrerer mit mir befreundeter Astronomen\textsuperscript{*)} und schließlich die Prüfung vieler damit angestellter Beobachtungen haben mich davon überzeugt, dass dieses Instrument, das Kreis und Passageinstrument in sich vereint, ganz ausgezeichnet ist und sich gut dafür eignet, an der neuen Sternwarte so lange als Hauptinstrument zu dienen, bis die Instrumente B und C beschafft sind.
\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{Herr v. \textsc{Lindenau}, der das Instrument später als ich gesehen hat, nachdem daran ein neues Fernrohr von 8 Fuß Länge angebracht worden war, versicherte, dieses Fernrohr gehöre zu den vollkommensten, die er kenne, und stehe dem 8 Fuß langen Fernrohr am Passageinstrument der Seeberger Sternwarte (von \textsc{Ramsden}) nicht nach.}\endgroup

Die neue Sternwarte wird demnach schon 2 oder 3 Jahre früher, als es sonst möglich wäre, den Betrieb in angemessener Weise aufnehmen können und dadurch bereits einen sehr ehrenvollen Platz unter den führenden Sternwarten einnehmen. Es ist dann weniger dringend, die Instrumente B und C sofort zu bestellen, was besonders im Hinblick auf C ein großer Vorteil ist; auch B kann dann immerhin ein Jahr später bestellt werden, als es sonst nötig wäre, obwohl es doch ratsam wäre, damit nicht allzu lange zu warten.

Auf zwei Einwände muss ich noch antworten:\par
\noindent\hspace*{\parindent}I. Was die Mehrkosten betrifft, so gibt es bei näherer Betrachtung so gut wie keine. Das kleine Passageinstrument D, das nun wegfällt, würde wenigstens 700 Taler kosten, und die oben erwähnten Reparaturen am Mauerquadranten, \textls[120]{die dann auch wegfallen könnten}, würden noch etwa 600 \InstrumentMoneyMark\ kosten. Der Mauerquadrant sollte die beiden oben genannten Zwecke erfüllen; für den Unterricht ist er auch ohne die Reparaturen ebenso gut zu gebrauchen, doch für die eigentlichen Beobachtungen von wissenschaftlichem Wert wird er durch den \textsc{Repsold}schen Kreis ersetzt, der doch unvergleichlich mehr leistet, als der Mauerquadrant selbst nach allen Reparaturen leisten könnte. Sollten die Kosten auf diese Weise also doch noch ein wenig höher ausfallen, als es nach dem ursprünglichen Plan der Fall gewesen wäre, so wiegt der Vorteil, gerade die größten Ausgaben für Instrumente noch um ein Jahr beziehungsweise um mehrere Jahre hinausschieben zu können, das mehr als auf.\par
\noindent\hspace*{\parindent}II. Für den Unterricht ist der Wegfall des kleinen Passageinstruments, wenn an seine Stelle der \textsc{Repsold}sche Kreis tritt,
\clearpage\SourceLeaf{307}\HistoricalHead{302}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}
\noindent keineswegs ein Verlust, sondern ein echter Gewinn. Das kleinere Passageinstrument D zeigte ja nur im Kleinen, was B im Großen zeigt, und die Studierenden der praktischen Astronomie erhalten nun die Gelegenheit, noch ein weiteres Instrument von ganz origineller Bauart kennenzulernen. Der Direktor muss dafür sorgen, dass das wichtige Instrument B dabei keiner Gefahr ausgesetzt wird, und nach meiner Erfahrung kann er das auch; in ganz ungeschickte Hände hätte man auch das Instrument D nicht geben dürfen.

Das Fundament für D ist glücklicherweise so beschaffen, dass es mit geringfügigen Änderungen auch für den \textsc{Repsold}schen Kreis verwendet werden kann.

Ein weiterer wichtiger Umstand verdient es, erwähnt zu werden. Ich weiß, dass ein gewisser anderer Astronom von außerhalb ebenfalls die Absicht hat, dieses Instrument zu erwerben. Ich habe mich zuvor bei Herrn \textsc{Repsold} vergewissert, dass es uns jetzt noch zur Verfügung steht. Ob das aber in einigen Monaten noch der Fall sein wird, wage ich nicht zu garantieren.

Aus all den hier aufgeführten Gründen überlasse ich es nun dem höheren Ermessen des hohen königlichen Kuratoriums, zu entscheiden, ob mein hier unterbreiteter Vorschlag dessen Genehmigung verdient, und sehe den weiteren Verfügungen in tiefster Ehrfurcht entgegen.

Göttingen, den 9. Februar 1815.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}
\clearpage\endgroup

\clearpage\begingroup
\hypertarget{de-native-307-lower}{}\HistoricalHead{302}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}
\begin{center}[II.]\end{center}
\noindent\hspace*{\parindent}Untertänigste Denkschrift\\
Die Bestellung der astronomischen\\
Instrumente für die neue Sternwarte\\
in Göttingen betreffend.

Da jetzt die Zeit gekommen ist, in der die Arbeiten am Bau der hiesigen neuen Sternwarte wieder aufgenommen werden, und da zu hoffen ist, dass dieser Bau noch in diesem Jahr vollständig fertiggestellt wird, scheint es nun an der Zeit, Maßnahmen zu treffen, um die Sternwarte mit den Instrumenten auszustatten, durch die sie erst den ihr gebührenden Rang erlangen wird. Ich will hier nicht ausführlich auf die Einzelheiten dieser
\clearpage\SourceLeaf{308}\HistoricalHead{303}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}
\noindent Instrumente eingehen, da ich mich in dieser Hinsicht auf eine frühere untertänige Denkschrift beziehen kann. Ich will daher nur kurz bemerken: Nachdem der Kauf des Instruments von \textsc{Repsold} genehmigt worden ist (es soll im Laufe dieses Sommers geliefert werden) und die reichhaltige Sammlung optischer Instrumente aus Lilienthal größtenteils schon hier eingetroffen ist, wird unser \textls[120]{Hauptbedarf} bei den ortsfesten Instrumenten liegen, über die ich in der genannten Denkschrift ausführlicher gesprochen habe, nämlich
\begin{center}
\(\left.\begin{tabular}{@{}rl@{}}1)&einem Mittagsfernrohr\\2)&einem Meridiankreis\end{tabular}\right\}\) beide im westlichen Beobachtungsraum,\par\smallskip
\(\left.\begin{tabular}{@{}rp{.68\textwidth}@{}}3)&einem Äquatorial, oder\\&einem großen parallaktisch zu montierenden Refraktor\end{tabular}\right\}\) in der Rotunde.
\end{center}

Solange die Sternwarte diese Instrumente, insbesondere die ersten beiden, noch nicht besitzt, wird sie ihre Tätigkeit noch nicht auf ganz angemessene Weise und in vollem Umfang aufnehmen können. Deshalb scheint es umso notwendiger, diese Instrumente jetzt so bald wie möglich zu bestellen, da von der Bestellung bis zur Fertigstellung, Lieferung und Aufstellung ohnehin noch geraume Zeit vergehen wird.

Die erste Frage ist nun, von welchem Instrumentenbauer diese Instrumente in höchster Qualität zu erwarten sind. Es scheint allgemein anerkannt zu sein, dass kein anderer heute lebender Instrumentenbauer mit seinen Arbeiten die des großen Instrumentenbauers \textsc{Reichenbach} in München übertrifft. Ich glaube daher, dass unsere Sternwarte sich glücklich schätzen kann, wenn sie ihre Ausrüstung von diesem Instrumentenbauer erhält. Es reicht jedoch nicht aus, einem Instrumentenbauer den Auftrag zu geben, ein Instrument mit dieser oder jener Bezeichnung in einer vorgegebenen Größe anzufertigen. Bei Nr. 1, dem Mittagsfernrohr, das seiner Natur nach am einfachsten aufgebaut ist, wäre das allenfalls möglich. Die Instrumente, die den Namen Meridiankreis tragen, sind jedoch, obwohl sie letztlich ein und demselben Zweck dienen, in den letzten 25 Jahren in so vielen unterschiedlichen Bauarten gefertigt worden, und jede Bauart hat so viele spezifische Vorteile, dass unter den Astronomen noch nicht entschieden ist, welcher Typ von Kreisen den Vorrang verdient. Die Meridiankreise, mit denen \textsc{Piazzi} in Palermo, \textsc{Pond} in Greenwich, \textsc{Oriani} und \textsc{Bouvard} in Mayland und
\clearpage\SourceLeaf{309}\HistoricalHead{304}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}
\noindent Paris, \textsc{Bessel} in Königsberg beobachten (bzw. von \textsc{Ramsden}; \textsc{Troughton}; \textsc{Reichenbach}; \textsc{Carry}), sind gewissermaßen ganz verschiedene Instrumente, und gerade jetzt beschäftigt sich \textsc{Reichenbach} wieder mit einer ganz neuen Bauart, nach der er für Ofen, Turin, Warschau und München bestimmte Kreise konstruieren will. — Eine ähnliche, wenn auch nicht ganz so große Vielfalt gibt es auch bei Nr. 3, dem Äquatorial.

Unter dieser Umständen scheint tatsächlich nichts wünschenswerter und notwendiger als eine mündliche Rücksprache zwischen dem Astronomen und dem Instrumentenbauer, bei der beide ihre Ideen miteinander austauschen und Vorteile und Nachteile gegeneinander abwägen. Dabei können die Bedürfnisse der Wissenschaft, die Bedenken, die sich gegen diese oder jene Bauart ergeben könnten, und die Hilfsmittel, die der Instrumentenbauer dank seiner Erfindungsgabe zur Überwindung der Schwierigkeiten findet, angemessen erwogen und miteinander in Einklang gebracht werden. Hinzu kommt, dass der persönliche Austausch des Astronomen mit dem Künster auch ganz allgemein für die künftige Aufstellung, Handhabung und Schonung der Instrumente von allergrößtem Nutzen sein muss, wenn der Astronom ihren Bau in der Werkstatt des Instrumentenbauers selbst gesehen hat.

Auch in anderen ähnlichen Fällen hat man eine solche Maßnahme für zweckmäßig gehalten. So wurde \textsc{Piazzi} vor dem Bau der Sternwarte in Palermo von der neapolitanischen Regierung nach England geschickt, um bei \textsc{Ramsden} die Instrumente zu bestellen, und hielt sich dort selbst mehrere Jahre auf, um die Fertigstellung voranzutreiben (Letzteres wird bei \textsc{Reichenbach} glücklicherweise nicht nötig sein, wenn er die Anfertigung erst einmal übernommen hat). Ebenso wurden \textsc{Pasquich} aus Ofen und \textsc{Tralles} aus Berlin nach München geschickt, und noch mehrere ähnliche Beispiele ließen sich anführen, wenn es nötig wäre.

Sollte das königliche Kuratorium diesen Ansichten zustimmen und es für richtig halten, mich mit dem Auftrag zu beehren, nach München zu reisen und mich persönlich mit Herrn \textsc{Reichenbach} auszutauschen, so scheint mir die Zeit der bevorstehenden Osterferien dafür am günstigsten, da \textsc{Reichenbach} der eingeholten Auskunft zufolge dann in München sein wird. Ich würde dann versuchen, diesen großen Instrumentenbauer dafür zu gewinnen, die Anfertigung der von uns benötigten Instrumente zu übernehmen, alles Nötige mit ihm absprechen und nach meiner Rückkehr dem königlichen Kuratorium über die Ergebnisse der Absprache,
\clearpage\SourceLeaf{310}\HistoricalHead{305}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}
\noindent die Bedingungen, unter denen der Instrumentenbauer die Instrumente liefern will, usw. Bericht erstatten, damit das königliche Kuratorium dann die endgültige Bestellung veranlassen kann und die hiesige neue Sternwarte die sichere Aussicht hat, so bald wie möglich mit den anderen Sternwarten ersten Ranges ehrenvoll wetteifern zu können.
\begin{flushright}Untertänigst\end{flushright}
Göttingen, den 24. März 1816.
\begin{flushright}\textsc{Carl Friedrich Gauss}.\end{flushright}
\clearpage\endgroup

\clearpage\begingroup
\hypertarget{de-native-310-lower}{}\HistoricalHead{305}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}\HistoricalFoot{XI1.}{39}
\begin{center}Untertänigster Bericht\par\smallskip
Über meine Reise nach München und Benedictbeurn\par
wegen der astronomischen Instrumente.\end{center}

\noindent\hspace*{\parindent}Aufgrund des mir am 28. März dieses Jahres [1816] von höherer Stelle erteilten Auftrags habe ich die Reise nach München und Benedictbeurn am 18. April angetreten, mich gründlich mit den dortigen Instituten zur Herstellung astronomischer Instrumente vertraut gemacht und mich insbesondere mit dem Salinenrat \textsc{von Reichenbach} zwar nur vorläufig, aber ausführlich über die Instrumente beraten, die für die neue Sternwarte am dringendsten benötigt werden. Ich habe nun die Ehre, dem hohen Kuratorium hiermit über das Wesentliche untertänigen Bericht zu erstatten.

Vor etwa 10 oder 12 Jahren entstand in München das Institut zur Herstellung astronomischer Instrumente, das zu Recht so großes Ansehen erlangt und fast allen Sternwarten auf dem Festland Instrumente geliefert hat, die Fachleute den besten englischen gleichsetzen und in mehr als einer Hinsicht sogar vorziehen. Die Seele dieses Instituts war der damalige königlich bayerische Artilleriehauptmann und heutige Salinenrat \textsc{von Reichenbach}, der seine große Begabung für die Mechanik mit feinen theoretischen Einsichten verbindet und sich auch als Autor (über eiserne Brücken) einen Namen gemacht hat. Das von ihm erfundene neue, äußerst ausgeklügelte Teilungsverfahren würde schon für sich genommen allen seinen Instrumenten einen klaren Vorteil verschaffen, auch wenn sie sich nicht durch zahlreiche andere besondere Vorzüge auszeichneten. Mit ihm schloss sich der Geheime Rat \textsc{von Utzschneider} zusammen, der einen Teil seines
\clearpage\SourceLeaf{311}\HistoricalHead{306}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}
\noindent großen Vermögens zur Unterstützung des Instituts einsetzte und vor allem in der ihm gehörenden ehemaligen Abtei Benedictbeurn (16 Stunden hinter München) sehr umfangreiche Anlagen für den optischen Teil der Instrumente errichtete. In der dortigen Glasfabrik werden inzwischen nach langen Versuchen, bei denen keine Kosten gescheut wurden, sowohl Kronglas als auch Flintglas in einer bisher nie erreichten Qualität hergestellt; die optischen Gläser werden nach besonderen Verfahren bearbeitet, und die dort hergestellten achromatischen Fernrohre übertreffen inzwischen die englischen, wie ich weiter unten noch genauer darlegen werde. Schließlich trat der Vereinigung noch ein geschickter Mechaniker in München namens \textsc{Liebherr} bei, der sich vor allem um die Herstellung der astronomischen Uhren kümmerte. Alle diese Einrichtungen bildeten eine Einheit, und sämtliche daraus hervorgegangenen Instrumente tragen den Firmennamen: \textsc{Reichenbach, Utzschneider} und \textsc{Liebherr}.

Dieser Zusammenschluss ist nun zwar seit einigen Jahren wieder aufgelöst, doch die drei Werkstätten liefern, obwohl sie nicht mehr unter gemeinsamer Verwaltung stehen, weiterhin dieselben Erzeugnisse und unterstützen sich dabei gegenseitig. Der Salinenrat \textsc{von Reichenbach} hat aus allen Teilen Europas so viele Bestellungen für größere und feinere astronomische Messinstrumente, dass seine große, mit zahlreichen Arbeiten ausgelastete Werkstatt sie kaum bewältigen kann, zumal er dabei die heikelsten Arbeiten eigenhändig ausführt und dafür nur einen Teil seiner Zeit aufwenden kann, weil ihn der groß angelegte Maschinenbau bei den bayerischen Salinen ständig stark beansprucht. — Das optische Institut in Benedictbeurn arbeitet jetzt eigenständig unter der unmittelbaren Leitung eines sehr begabten und tatkräftigen Mannes, \textsc{Fraunhofer}, und liefert die Fernrohre sowie alle astronomischen Instrumente, bei denen das Fernrohr der wichtigste Bestandteil ist. — Das Hauptgeschäft von \textsc{Liebherr} ist die Herstellung astronomischer Uhren, an denen er vor Kurzem eine ausgeklügelte Verbesserung nach eigenem Entwurf vorgenommen hat.

Nach dieser allgemeinen Übersicht komme ich zum Bedarf unserer neuen Sternwarte. Ich darf mich dabei auf meine früheren untertänigen Darlegungen beziehen, in denen ich ausführlich erläutert habe, dass ganz dem ersten, ursprünglichen Plan von 1803 entsprechend, nachdem lediglich das Instrument von \textsc{Repsold} (über dessen baldige Lieferung ich mit jeder Post eine verlässliche Nachricht
\clearpage\SourceLeaf{312}\HistoricalHead{307}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}\HistoricalFoot{}{39\textsuperscript{*}}
\noindent erwarte) an die Stelle des kleineren Passageinstruments und der Instandsetzung des Mauerquadranten getreten ist, im Wesentlichen noch Folgendes benötigt wird:
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont
\(\text{Ortsfeste Instrumente}\left\{\begin{array}{@{}l@{\;}l@{}}
\begin{tabular}{@{}l@{}}im westlichen\\Beobachtungsraum\end{tabular}&\left\{\begin{tabular}{@{}rl@{}}I.&Der Meridiankreis.\\II.&Das Passageinstrument.\end{tabular}\right.\\[3pt]
\text{in der Rotunde}&\begin{tabular}{@{}rp{.39\textwidth}@{}}III.&\textls[120]{Entweder} ein Äquatorial \textls[120]{oder} ein großes parallatisch aufzustellendes achromatisches Fernrohr\end{tabular}
\end{array}\right.\)\par\smallskip
und dazu . . . . . . . . . . . . . . .\quad IV. Zwei astronomische Pendeluhren.
\par\endgroup\end{center}

Ich werde nun ausführlich auf diese vier Punkte eingehen.
\begin{center}\textls[120]{I. Der Meridiankreis.}\end{center}
\noindent\hspace*{\parindent}Beim gegenwärtigen Stand der praktischen Astronomie ist dieses Instrument gewissermaßen als das wichtigste an einer Sternwarte ersten Ranges anzusehen, und da solche Kreise seit 30 Jahren in den verschiedensten Ausführungen gebaut werden, war es eines der Hauptziele meiner Reise, mich mit \textsc{Reichenbach} über die vorteilhafteste Bauweise zu beraten. Ich wusste schon vorher aus Briefen von \textsc{Reichenbach}, dass er gerade eine ganz neue Bauweise für astronomische Kreise entwickelt. In München stellte ich fest, dass bereits vier solcher neuen Kreise in Arbeit waren: Drei davon sind für die Sternwarten in Ofen, Turin und Warschau bestellt; für eine andere Sternwarte wünscht man sich den vierten, ohne ihn jedoch schon verbindlich bestellt zu haben. Da ich während meines Aufenthalts in München täglich zusah, wie an diesen Kreisen gearbeitet wurde, die Zeichnungen dazu immer vor Augen hatte und mit dem Instrumentenbauer über die Besonderheiten der Kreise sprach, kann ich mit Überzeugung sagen, dass diese Bauart in der Ausführung eines Instrumentenbauers wie \textsc{Reichenbach} meiner Meinung nach keiner anderen nachsteht, sondern vielmehr wesentliche, ihr eigene Vorzüge hat. Der Preis eines solchen Meridiankreises beträgt 3500 bayerische Gulden (24 fl.-Fuß). Das Fundament für den Meridiankreis an der neuen Sternwarte, das schon seit 1803 besteht, deutet zwar darauf hin, dass man damals möglicherweise einen Kreis wie den von \textsc{Ramsden} haben wollte, mit dem \textsc{Piazzi} in Palermo beobachtet und der 450 Guineen gekostet hat und gegenwärtig in England wahrscheinlich noch beträchtlich
\clearpage\SourceLeaf{313}\HistoricalHead{308}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}
\noindent mehr kosten würde. Dieses Fundament eignet sich jedoch, wie ich jetzt durch genaues Nachmessen festgestellt habe, ebenso gut für einen Kreis in der neuen Bauweise von \textsc{Reichenbach}; und ich bin überzeugt, dass sich die neue Sternwarte, wenn sie einen solchen Kreis besitzt, nicht nur gegenüber der Sternwarte in Palermo, sondern auch gegenüber der in Greenwich \textls[120]{glänzend} wird behaupten können, obwohl der Meridiankreis von \textsc{Troughton}, den die Sternwarte in Greenwich besitzt, einer privaten Mitteilung zufolge 1800 Guineen gekostet hat.

Ich beantrage daher, sofort einen Meridiankreis der neuen Bauart bei Herrn \textsc{von Reichenbach} bestellen zu dürfen. Dort wird hoffentlich das vierte, noch nicht fest bestellte und in der Fertigung schon recht weit fortgeschrittene Exemplar noch zu bekommen sein. Aber auch in diesem günstigen Fall wird man bis zur Fertigstellung noch mindestens ein Jahr warten müssen, und noch viel länger, wenn über das vierte schon anderweitig verfügt worden ist und man mit dem Bau eines fünften erst von vorn beginnen müsste.
\begin{center}\textls[120]{II. Das Passageinstrument.}\end{center}
\noindent\hspace*{\parindent}Auf meiner Reise hatte ich Gelegenheit, zwei Passageinstrumente von \textsc{Reichenbach} zu sehen: ein 6-füßiges in München, das der dortigen Sternwarte gehört, und ein kleineres an der Sternwarte des Paters \textsc{Placidus Heinrich} in Regensburg. Beide sind in einer Weise gearbeitet, die des Meisters würdig ist. Der Preis eines sechsfüßigen Passageinstruments, wie \textsc{Reichenbach} es auch nach Ofen, Mayland, Neapel und Pisa geliefert hat, beträgt 2100 Gulden, und ich glaube behaupten zu können, dass man mit einem solchen Instrument ebenso viel leisten kann wie mit dem 8-füßigen von \textsc{Ramsden} an der Seeberger Sternwarte, das ich genau kenne und das viel mehr gekostet hat. Übrigens habe ich mit \textsc{Reichenbach} noch verschiedene nicht unwichtige Verbesserungen vereinbart, die am Passageinstrument vorgenommen werden sollen. \textsc{Reichenbach} erklärte sich auch bereit, auf Wunsch Passageinstrumente von mehr als sechs Fuß zu liefern; aus anderen wichtigen Gründen hält er es jedoch selbst nicht für ratsam, über diese Größe hinauszugehen. Da ein solches Passageinstrument ebenfalls frühestens ein Jahr nach der Bestellung geliefert werden kann, beantrage ich ergebenst, diese Bestellung jetzt aufgeben zu dürfen.
\clearpage\SourceLeaf{314}\HistoricalHead{309}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}
\begin{center}\textls[120]{III. Äquatorial — oder parallaktisch montiertes achromatisches}\par
\textls[120]{Fernrohr.}\end{center}
\noindent\hspace*{\parindent}Die neue Sternwarte ist so gebaut, dass nur das eine \textls[120]{oder} das andere dieser beiden Instrumente aufgestellt werden kann, und zwar in der Rotunde mit dem Drehdach. Bei der wahrhaft unvergleichlichen Qualität beider Instrumentenarten, nämlich der Äquatoriale von \textsc{Reichenbach} und der großen Achromaten von \textsc{Fraunhofer}, fällt es in der Tat schwer, eine Wahl zu treffen. Glücklicherweise dienen beide Instrumente in gewisser Weise ähnlichen Zwecken, nur steht beim Äquatorial eher das Messen im Vordergrund, beim parallaktisch montierten Achromaten eher das Sehen. Unserer Sternwarte würde eines ihrer wichtigsten Schmuckstücke fehlen, wenn sie nicht entweder das eine oder das andere hätte; welches von beiden man aber auch wählt, man wird das andere nicht allzu sehr vermissen. Beide Instrumente gehören übrigens zu den kostbarsten. Soll dagegen eine Rangfolge nach Dringlichkeit festgelegt werden und die Anschaffung der Instrumente nicht auf einmal erfolgen, so muss das Instrument unter Nr. III zweifellos hinter dem Meridiankreis und dem Passageinstrument zurückstehen. Das Äquatorial von \textsc{Reichenbach}, das der Münchner Sternwarte gehört, habe ich dort genau kennengelernt. Es ist ein Meisterstück der Handwerkskunst; ähnliche Instrumente hat Herr \textsc{von Reichenbach} nach Ofen, Neapel und Pisa geliefert. Der Preis beträgt, wenn ich mich nicht irre, 3500 Gulden. — Einen großen Achromaten mit 10 Fuß Brennweite und \(7\frac14\) Zoll Öffnung, der parallaktisch montiert ist und mithilfe eines Uhrwerks selbsttätig der täglichen Bewegung der Himmelskörper folgt, hat das optische Institut in Benedictbeurn nach Neapel geliefert. Das Instrument hat 4500 Gulden gekostet. Noch nie zuvor war ein Refraktor dieser Größe gebaut worden. Aber seitdem ist man noch weiter vorangekommen: In Benedictbeurn fand ich die Linsen für einen riesigen Achromaten mit 15 Fuß Brennweite und 9 Zoll Öffnung bereits fertig vor. Das Instrument war aber noch nicht aufgestellt, sodass sich seine Wirkung am Himmel noch nicht beobachten ließ. Der Geheime Rat \textsc{von Utzschneider} erklärte sich bereit, dieses ganz einzigartige Instrument nach seiner Fertigstellung für einige Zeit an die hiesige Sternwarte zu schicken, ohne dass diese eine Verpflichtung einginge,
\clearpage\SourceLeaf{315}\HistoricalHead{310}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}
\noindent sondern nur, damit man erproben könnte, was sich mit der optischen Technik erreichen lässt. Diese ohne Rücksicht auf Gewinn so weit wie möglich zu vervollkommnen, ist das Ziel des Instituts in Benedictbeurn.

Unter diesen Umständen möchte ich vorschlagen, die Bestellung des in der Rotunde aufzustellenden Instruments, ja selbst die Entscheidung zwischen einem Äquatorial und einem parallaktisch montierten Refraktor, noch eine Zeit lang zu verschieben, bis astronomische Erfahrungen es erlauben, den Wert der großen Verbesserungen an den optischen Instrumenten in Benedictbeurn noch besser einzuschätzen.
\begin{center}\textls[120]{IV. Astronomische Uhren.}\end{center}
\noindent\hspace*{\parindent}Die neue Sternwarte benötigt wegen der Größe des Gebäudes drei Pendeluhren. Eine wird im westlichen, eine im östlichen Beobachtungsraum und eine in der Rotunde gebraucht. Es müssen jedoch nur zwei neue Uhren angeschafft werden, denn die Uhr von \textsc{Shelton} ist, obwohl sie sich schon seit fast einem halben Jahrhundert in der alten Sternwarte befindet, noch immer sehr gut und reicht für den zweiten Platz in der neuen Sternwarte vollkommen aus. Mindestens eine der beiden neuen Uhren müsste von höchster Qualität sein, während an die andere nicht ganz so hohe Anforderungen gestellt werden müssen. Der Mechaniker \textsc{Liebherr}, der auch astronomische Uhren teils nach Neapel, teils nach Ofen und teils für die astronomischen Beobachtungen bei der großen Vermessung von Bayern geliefert hat\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Die zuletzt genannte Uhr hat der Astronom Herr \textsc{Soldner}, der stets mit dieser Uhr beobachtet hat, mir gegenüber sehr gelobt.}\endgroup, sagt zu, etwa 6 Monate nach der Bestellung eine astronomische Pendeluhr von höchster Qualität zu liefern. Das Einzige, was dabei Bedenken wecken könnte, ist der außerordentlich niedrige Preis, den er verlangt, nämlich 25 Karolin oder 275 Gulden, kaum ein Viertel dessen, was eine solche Uhr in England kosten würde — wenn man nicht schon daran gewöhnt wäre, dort alle Preise viel niedriger vorzufinden als anderswo. Da die dritte Uhr übrigens erst benötigt wird, wenn in der Rotunde ein Instrument steht, beantrage ich ergebenst, vorerst nur eine astronomische Uhr bei \textsc{Liebherr} bestellen zu dürfen. Selbst wenn diese noch etwas zu wünschen übrig
\clearpage\SourceLeaf{316}\HistoricalHead{311}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}
\noindent ließe (wofür ich übrigens keinerlei Anhaltspunkte habe), wäre doch nichts verloren; denn ich wüsste nicht, wo ich selbst die dritte Uhr sonst zu einem ebenso günstigen Preis bekommen könnte\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{In dem Anfang des Jahres 1815 eingereichten P. M. über die für die neue Sternwarte nötigen Instrumente [siehe oben S. 295] hatte ich als Möglichkeit genannt, dass vielleicht nur eine neue Uhr angeschafft werden müsste, falls nämlich unter den aus Lilienthal zu erwartenden Uhren eine wäre, die sich für den dritten Platz eignete. Ich habe aber seitdem erfahren, dass dies nicht der Fall ist, weil keine der noch aus Lilienthal zu liefernden Uhren mit einer Kompensation ausgestattet ist. Daher lassen sich diese Uhren nur für untergeordnete Zwecke einsetzen.}\endgroup.

Fasse ich also die Ergebnisse dieses Berichts zusammen, so lauten mein ergebenster Antrag und meine ergebenste Bitte:\par
\hspace*{\parindent}dass ich ermächtigt werde, sofort zu bestellen
\begin{center}\begin{tabular}{@{}rp{.85\textwidth}@{}}
I.&den Meridiankreis beim Salinenrat \textsc{von Reichenbach}.\\
II.&ein sechsfüßiges Passageinstrument bei ihm.\\
IV.&eine der beiden noch nötigen Uhren bei \textsc{Liebherr}.
\end{tabular}\end{center}

Dass dagegen die Auswahl und Bestellung von Nr. III, dem Instrument für die Rotunde, ebenso wie die Bestellung der zweiten noch nötigen Uhr noch etwas verschoben werden.

Bei größeren Bestellungen von Instrumenten verlangen die Instrumentenbauer sonst in der Regel die Vorauszahlung eines Teils des Preises. Eine solche Forderung ist an sich nicht unangemessen, da nur wenige Instrumentenbauer so hohe Beträge aus eigenen Mitteln vorstrecken können. Der Salinenrat \textsc{von Reichenbach} scheint dies aber nicht zu verlangen, sondern die Zahlung erst bei der Lieferung der Instrumente zu erwarten.
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\noindent\hspace*{\parindent}Ich habe die Ehre, die Aufstellung der unmittelbaren Reisekosten hier beizufügen. Die Reise hat zwar 36 Tage gedauert. Davon entfielen 8 Tage auf die Hinreise nach München über Mühlhausen, Gotha, Meiningen, Würzburg, Anspach, Nördlingen und Augsburg, 12 Tage auf den Aufenthalt in München, die Reise nach Benedictbeurn, den dortigen Aufenthalt und die Rückreise nach München und 16 Tage auf die Rückreise von München über Reichenhall, Landshut, Regensburg und Nürnberg. Da dieser Umweg auf der Rückreise und der Aufenthalt von einigen Tagen an der Seeberger Sternwarte aber für den unmittelbaren Zweck der Reise nicht notwendig waren,
\clearpage\SourceLeaf{317}\HistoricalHead{312}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}
\noindent habe ich für die Berechnung der Rückreise denselben Weg wie für die Hinreise angesetzt. Die gesamte Reise hätte dann nur 28 Tage gedauert.
\begin{flushright}Ergebenst\end{flushright}
Göttingen, den 5. Junius 1816.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}
\bigskip
\begin{center}\textbf{BEMERKUNGEN.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Da sich der Bau der neuen Göttinger Sternwarte infolge der politischen Verhältnisse über viele Jahre hingezogen hatte, verzögerte sich auch die Herstellung der neuen Instrumente, die dort aufgestellt werden sollten. Auch mussten die zur Anschaffung erforderlichen Mittel auf mehrere Jahre verteilt werden, sodass \textsc{Gauss} erst verhältnismäßig spät in den Besitz der Instrumente gelangte. Die Originale der hier abgedruckten Berichte befinden sich im Kuratorium der Göttinger Universität.
\begin{flushright}\textsc{Brendel}.\end{flushright}\par\endgroup
\begin{center}\rule{.24\textwidth}{.35pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{318}\NoSourceHead\HistoricalFoot{XI1.}{40}
\begin{center}
{\large [BESTIMMUNGEN DES SONNEN-\\DURCHMESSERS AM MITTAGSFERNROHR.]}\par\medskip
\textls[150]{BRIEFWECHSEL.}\par\medskip
\rule{.64\textwidth}{.3pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Leipzig 1880.]}\par
\rule{.64\textwidth}{.3pt}\par\medskip
\textsc{Gauss} an \textsc{Bessel}, Göttingen, 5. März 1820.
\end{center}

\noindent\hspace*{\parindent}Da man am \textsc{Reichenbach}’schen Meridiankreis, wenn man nichts übereilen will, jeden Mittag kaum mehr als einen Sonnenrand, d. h. den oberen oder den unteren, beobachten kann, war mir daran gelegen, zu sehen, welchen Sonnendurchmesser ein ähnliches Fernrohr ergibt und wie gut die Ergebnisse dabei übereinstimmen; ich habe daher neulich alle meine mit dem [\textsc{Reichenbach}’schen] Mittagsfernrohr beobachteten Sonnendurchmesser genau berechnet und Folgendes gefunden:
\begin{center}
\begin{tabular}{@{}rlrrcc@{}}
&&&Fäden&Durchgangszeit&Reduziertes Ergebnis\\
1819&Aug.&29.&3&\(129\overset{\mathrm{s}}{,}17\)&\(128\overset{\mathrm{s}}{,}23\)\\
&Dec.&26.&5&\(142{,}52\)&\(128{,}21\)\\
1820&Jan.&1.&2&\(142{,}30\)&\(128{,}31\)\\
&&4.&7&\(141{,}91\)&\(128{,}22\)\\
&&12.&7&\(140{,}71\)&\(128{,}13\)\\
&&13.&7&\(140{,}46\)&\(128{,}06\)\\
&&14.&7&\(140{,}60\)&\(128{,}35\)\\
&&15.&7&\(140{,}59\)&\(128{,}49\)\\
&&24.&7&\(138{,}39\)&\(128{,}15\)\\
&Febr.&1.&7&\(136{,}44\)&\(128{,}01\)\\
&&9.&7&\(134{,}60\)&\(128{,}02\)\\
&&15.&7&\(133{,}56\)&\(128{,}28\)\\
&&16.&7&\(133{,}16\)&\(128{,}09\)\\
&&20.&7&\(132{,}53\)&\(128{,}27\)\\
&&22.&7&\(131{,}86\)&\(127{,}98\)\\
&&27.&7&\(131{,}17\)&\(128{,}16\)\\
&&28.&7&\(130{,}95\)&\(128{,}11\)\\
&&29.&7&\(130{,}71\)&\(128{,}02\)\\
&März&5.&7&\(130{,}10\)&\(128{,}11\)\\\cline{2-6}
&\multicolumn{4}{l}{Mittel aus 122 Fäden}&\(128{,}160.\)
\end{tabular}
\end{center}
\clearpage\SourceLeaf{319}\HistoricalHead{314}{L}{PRAKT. UND SPHÄR. ASTRONOMIE. REICHENBACHSCHES PASSAGEINSTRUMENT.}
\noindent Dies kommt der Angabe in \textsc{Carlini}s Tafeln sehr nahe. Ausgeschlossen sind dabei die Beobachtungen im Herbst, weil das Sonnenfilterglas Anfang September einen Sprung bekommen hatte und ich so lange ein anderes verwenden musste, bis ich von \textsc{Reichenbach} ein neues erhielt. Dadurch erschien die Sonne rot und nicht so klar begrenzt wie durch die \textsc{Reichenbach}’sch[en]. Die Beobachtungen sind aus eben diesem Grund, weil ich ihnen weniger vertraute, auch nicht zahlreich:
\begin{center}21 Fäden geben im Mittel \(128\overset{\mathrm{s}}{,}213\).\end{center}
\noindent An den Tagen, an denen die Abweichung vom Mittel besonders groß ist, wie am 14. und 15. Januar, flimmerte die Sonne sehr stark.

\begin{center}\textsc{Bessel} an \textsc{Gauss}, Königsberg, 20. November 1820.\end{center}
\noindent\hspace*{\parindent}. . . . . . \{Aus den oben angeführten 65 Sonnenbeobachtungen erhalte ich den mittleren Radius der Sonne in Richtung der Rektaszension \(=16'1\overset{\prime\prime}{,}245\) und in Richtung der Dekl[ination \(=\)] \(16'1\overset{\prime\prime}{,}11\); die erste Zahl unterscheidet sich kaum von der, die Sie mir einmal mitgeteilt haben.\}

\begin{center}\textsc{Gauss} an \textsc{Bessel}, Göttingen, 11. März 1821.\end{center}
\noindent\hspace*{\parindent}. . . . . . Von meinen eigenen Beobachtungen am M[ittags-]F[ernrohr] ergeben 271 Fadenkontakte von Januar—Julius 1820 den mittleren Radius [der Sonne] \(16'1\overset{\prime\prime}{,}01\).

\begin{center}BEMERKUNGEN.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Das \textsc{Reichenbach}’sche Passageinstrument erhielt \textsc{Gauss} im November 1818. Die im Nachlass erhaltenen dürftigen und zum Abdruck nicht geeigneten Notizen umfassen Beobachtungen von etwa 60 Hauptsternen, deren Deklinationen \textsc{Harding} gleichzeitig am \textsc{Repsold}’schen Meridiankreis bestimmte (vgl. Werke IV, S. 426). Diese Notizen weisen im Wesentlichen auf eine Beobachtungsreihe vom 27. Juli bis 29. August 1819 hin, obwohl die Beobachtungen wenigstens bis März 1820 fortgesetzt wurden, wie aus dem vorstehenden Brief hervorgeht. Veröffentlicht sind jedoch nur die gelegentlichen Anschlussbeobachtungen von Planeten (Werke VI, S. 423—424).

Außerdem diente das Passageinstrument in den Jahren 1819—1822 zur Beobachtung von Mondsternen, an die der Mond nach der bekannten, von \textsc{Nicolai} angegebenen Methode auf \textsc{Gauss}’ Vorschlag hin von ihm selbst, von \textsc{Nicolai} in Mannheim, \textsc{Soldner} in Bogenhausen, \textsc{Encke} auf dem Seeberg, \textsc{Schumacher} in Altona, F. G. W. \textsc{Struve} in Dorpat und \textsc{Bessel} in Königsberg angeschlossen wurde (vgl. Werke VI, S. 441 und weitere Stellen).

Siehe auch den Aufsatz über \textsc{Gauss}’ astronomische Arbeiten, Werke XI2.
\begin{flushright}\textsc{Brendel}.\end{flushright}
\begin{center}\rule{.24\textwidth}{.3pt}\end{center}
\par\endgroup
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{320}\NoSourceHead\HistoricalFoot{}{40\textsuperscript{*}}
\begin{center}
{\large [ÜBER DEN\\REPSOLDSCHEN MERIDIANKREIS.]}\par\medskip
\textls[150]{BRIEFWECHSEL.}\par\medskip
\textsc{Gauss} an \textsc{Gerling}, Göttingen, 25. August 1818.
\end{center}

\noindent\hspace*{\parindent}. . . . . . Über den \textsc{Repsold}’schen Kreis habe ich vor einigen Wochen einen kleinen Aufsatz in den hiesigen G[elehrten] A[nzeigen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{1818 S. 1257, Werke VI, S. 410.]}\endgroup] veröffentlicht; Sie werden ihn vermutlich gelesen und daraus genauer ersehen haben, wie vorzüglich dieses Instrument ist. Die Mikroskope sind nicht unmittelbar am Stein, sondern am (verschiebbaren Teil der) Lager befestigt, und zwar durch Arme, die sich auf zwei konischen Spitzen drehen, sodass sich die Mikroskope senkrecht zur Fläche des Instruments ein wenig bewegen können. Dies ist deswegen nötig, weil der Kreis keine vollkommen ebene Fläche bildet; mithilfe eines Röllchens an den Mikroskopen, das auf der Kreisfläche läuft, behalten die Mikroskope immer genau denselben Abstand von ihr. Die Mikroskope werden nicht nach der Libelle eingestellt, sondern bleiben, wo sie einmal sind; täglich mehrmals oder vielmehr bei nahezu jeder wichtigen Beobachtung wird aber nivelliert, und dabei werden die Mikroskope \textls[120]{abgelesen} (jedes 2mal, weil) die Libelle jedes Mal auch umgehängt wird). Meine Erfahrung hat mich von der Notwendigkeit dieses Verfahrens überzeugt; anfangs hatte ich seltener nivelliert und eher auf die \textsc{Pond}’sche Art beobachtet, indem ich die Sterne auf die nächsten Kulminationen des Nordsterns bezog; doch innerhalb von 12 Stunden ändern sich die Mikroskope oft um 3 bis 4 Sekunden, und zwar immer gemeinsam, was auf ein Wanken des Steins in Form einer Drehung um eine horizontale Achse von Ost nach West hinzudeuten scheint. Ich halte es für einen Fehler des \textsc{Pond}’schen Kreises, dass ihm ein solches Kontrollmittel, wie es meine herrliche Libelle ist, fehlt.

Ein endgültiges Ergebnis für die Polhöhe werde ich erst nach Jahr und Tag angeben können, wenn mehrere Zirkumpolarsterne in beiden Kulminationen
\clearpage\SourceLeaf{321}\HistoricalHead{316}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. REPSOLDSCHER MERIDIANKREIS.}
\noindent oft genug beobachtet worden sind. Vermutlich liegt sie zwischen \(51^\circ31'49''\) und \(50''\). Ich teile Ihnen einige der bisher auf den Anfang von 1818 reduzierten Zenitdistanzen mit, denen ich \textsc{Pond}s Polardistanzen und die daraus folgende Polhöhe hinzufüge. Natürlich ist dieses Verfahren des \textsc{Repsold}’schen Kreises unwürdig, und umgekehrt wird man, wenn die Polhöhe erst einmal aus Z[irkum]p[olar]sternen abgeleitet ist, daraus die Deklinationen erschließen müssen. Allerdings lässt sich daraus vorläufig entnehmen, dass meine Deklinationen von den \textsc{Pond}’schen wohl nur sehr wenig abweichen werden. Bei \(\alpha\) Librae wäre die Übereinstimmung mit den übrigen noch größer, wenn ich dieselbe Refraktion wie \textsc{Pond} verwendet hätte (ich habe \textsc{Bessel}s Tafel angewandt). Die Beob[achtungen] von mehreren anderen Sternen habe ich noch nicht reduziert. Die Zahl der Beob[achtungen] ist nach der Formel \(\frac{4ab}{a+b}\) berechnet, wobei \(a\) die Zahl der Beob[achtungen] bezeichnet, bei denen der Kreis im Osten war, und \(b\) die Zahl derer, bei denen er im Westen war (gemäß meiner Wahrscheinlichkeitstheorie).

Lauter Tagbeobachtungen
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{@{}l|r|rrr|rrr|rrr@{}}\hline\hline
&Beobachtungen&\multicolumn{3}{c|}{Z[enit-]D[istanz]}&\multicolumn{3}{c|}{\shortstack{\textsc{Pond}s Pol[ar-]\\Dist[anz]}}&\multicolumn{3}{c}{Polhöhe}\\\hline\hline
Nordstern, untere Kulmination&\(16{,}5\)&\(-40^\circ\)&\(7'\)&\(53\overset{\prime\prime}{,}60\)&\(1^\circ\)&\(39'\)&\(44\overset{\prime\prime}{,}35\)&\(51^\circ\)&\(31'\)&\(50\overset{\prime\prime}{,}75\)\\
\(\beta\) Ursae min., obere Kulmination&\(13{,}7\)&\(-23\)&22&\(7{,}18\)&15&6&\(2{,}50\)&&&\(50{,}32\)\\
Capella, obere Kulmination&\(8{,}9\)&\(+5\)&43&\(46{,}87\)&44&11&\(57{,}65\)&&&\(49{,}22\)\\
Arcturus&\(18{,}5\)&\(+31\)&23&\(43{,}25\)&69&51&\(53{,}95\)&&&\(49{,}30\)\\
\(\beta\) Leonis&14&\(+35\)&56&\(26{,}01\)&74&24&\(37{,}50\)&&&\(48{,}51\)\\
\(\alpha\) Orionis&\(8{,}9\)&\(+44\)&9&\(57{,}13\)&82&38&\(8{,}85\)&&&\(48{,}28\)\\
\(\alpha^2\) Librae&\(13{,}7\)&\(+66\)&48&\(30{,}11\)&105&16&\(38{,}70\)&&&\(51{,}41\)
\end{tabular}\par\endgroup\end{center}
\noindent . . . . . . . . . . . .

\begin{center}BEMERKUNGEN.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Die im Nachlass vorhandenen Unterlagen zu \textsc{Gauss}’ Untersuchungen am \textsc{Repsold}’schen Meridiankreis sind äußerst spärlich und zum Abdruck nicht geeignet. \textsc{Gauss} erhielt den Kreis im April 1818 und führte neben der sorgfältigen Untersuchung des Instruments im Wesentlichen eine längere Reihe von Deklinationsbestimmungen an Zirkumpolarsternen und einige Rektaszensionsbestimmungen, insbesondere am Polarstern, durch. Die Beobachtungen mit dem Instrument traten jedoch bald in den Hintergrund, als \textsc{Gauss} im August 1819 in den Besitz des \textsc{Reichenbach}’schen Meridiankreises gelangte, dem er nun seine Aufmerksamkeit zuwandte. Vgl. den Aufsatz über \textsc{Gauss}’ astronomische Arbeiten, Werke XI2.
\begin{flushright}\textsc{Brendel}.\end{flushright}
\begin{center}\rule{.24\textwidth}{.3pt}\end{center}
\par\endgroup
\clearpage\endgroup

\clearpage\begingroup
\providecommand{\ReichenbachSymbolFont}{}
\SourceLeaf{322}\NoSourceHead
\begin{center}
{\large [BEOBACHTUNGEN AM\\REICHENBACHSCHEN MERIDIANKREIS.]}\par\medskip
BRIEFWECHSEL.\par\medskip
\rule{\textwidth}{.3pt}\par
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II1, Berlin 1900 und II2, Berlin 1909. Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Leipzig 1880. Briefwechsel zwischen \textsc{Olbers} und \textsc{Bessel}, 2 Bände, Leipzig 1852.]}\par
\rule{\textwidth}{.3pt}\par\medskip
\textsc{Gauss} an \textsc{Olbers}[, Göttingen, Mai 1819].
\end{center}

\noindent\hspace*{\parindent}. . . . . . Über die systematischen Fehler der Höhenmessinstrumente hat noch niemand Untersuchungen angestellt, auch \textsc{Bessel} nicht. Ich bin der Meinung, dass jedes Instrument hierbei ein Individuum ist und dass wir noch gar nicht wissen, wie es sich tatsächlich verhält. Jedes Instrument wird aufgrund seiner Bauart sowie wegen der \textls[120]{Durchbiegungen} seiner Teile in den gemessenen Zenitdistanzen Fehler der Form \(\alpha\sin z+\beta\cos z\) aufweisen; der zweite Teil entfällt bei Instrumenten, die umgelegt werden können, also nicht bei \textsc{Pond}s Kreis, aber aller Wahrscheinlichkeit nach ist er nicht wahrnehmbar. Den ersten Teil kann man meiner Meinung nach aber auch durch noch so viel Ausbalancieren nicht mit Sicherheit beseitigen, und ich sehe überhaupt kein anderes Mittel, ihn zu untersuchen, als den {\ReichenbachSymbolFont ☿}-Horizont[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{{\ReichenbachSymbolFont ☿} \(=\) Quecksilber.]}\endgroup]. Leider sind diese Beobachtungen sehr mühsam, und ich habe bisher erst ein paar gemacht, die zeigen, dass \(\alpha\) bei \textsc{Repsold}s Kreis nur sehr klein sein kann. Wäre \textsc{Bessel}s [\textsc{Cary}’scher] Kreis fehlerfrei, so müsste, nach den Ergebnissen zu schließen, \(\alpha\) bei \textsc{Pond}s Kreis
\clearpage\SourceLeaf{323}\HistoricalHead{318}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\noindent etwa \(=-3\overset{\prime\prime}{,}3\) u[nd] bei \textsc{Repsold}s Kreis \(=-4\overset{\prime\prime}{,}8\) sein, was ich nur schwer annehmen kann; eher würde ich zugestehen, dass \textsc{Pond}s Kreis fehlerfrei ist und \(\alpha=-1\overset{\prime\prime}{,}5\) bei mir und \(=+3\overset{\prime\prime}{,}3\) bei \textsc{Bessel} gilt. . . . . . .

\begin{center}\textsc{Bessel} an \textsc{Gauss}, 20. März 1820.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . Was das neue Instr[ument, den Königsberger \textsc{Reichenbach}’schen Meridiankreis,] betrifft, so wird seine Güte hauptsächlich von der Unveränderlichkeit seiner Kollimationslinie abhängen; dazu fehlen mir wegen des Wetters und einiger Veränderungen am Fadennetz bisher die Erfahrungen. Anfangs werde ich das Instr[ument] sehr häufig umlegen, um diesen Punkt zu klären; später, wenn die Durchbiegung des Fernrohrs erst einmal untersucht ist, wird es zweckmäßiger sein, die Kreise lange unberührt zu lassen. — Inzwischen zweifle ich nicht daran, dass fortgesetzte Beob[achtungen] manche Hinweise darauf geben werden, wie sich das Instrument recht zweckmäßig einsetzen lässt. — Sie haben gewiss recht, wenn Sie zu starken Vergrößerungen raten; aber Übung und Gewohnheit machen auch hier sehr viel aus, und wenn sich zeigen sollte, dass die Beob[achtung] mit dem zweiten Okular (dem nächstschwächsten) ebenso genau durchgeführt werden kann, hätte dieses den Vorteil, dass man das Fernrohr dann gar nicht berühren müsste, weil man mit diesem Okular alle Fäden gut genug überblicken kann. — Wenn ich früher mit 44-f[acher] Vergr[ößerung] und 3 dicken Metallfäden einen ziemlich kleinen Beobachtungsfehler erhielt (\(0\overset{\prime\prime}{,}1022\)), ist zu erwarten, dass die Vergrößerung, von der ich spreche, 5 feine Fäden und ein lichtstärkeres Fernrohr ihn auf die Hälfte reduzieren werden. In diesem Fall würde ich die Annehmlichkeit, die das erwähnte Okular bietet, doch \textls[120]{ebenso} hoch einschätzen wie den Vorteil, der von der stärkeren Vergr[ößerung] vielleicht zu erwarten ist. Sobald sich anhaltend heiteres Wetter einstellt, will ich mit den verschiedenen Okularen Versuche machen. . . . . . .

. . . . . . Aus vier Beob[achtungen] des Polarsterns, von denen die ersten 2 und die letzten 2 in entgegengesetzter Lage gemacht wurden, erhalte ich die Polhöhe \(54^\circ42'50''\,79\). Später habe ich erfolglos versucht, die Z[enit]d[istanz] dieses Sterns mithilfe von \textls[120]{Öl} zu bestimmen; das Gefäß war etwa 8 Zoll breit und 16 Zoll lang, aber die Oberfl[äche] war trotzdem nicht eben,
\clearpage\SourceLeaf{324}\HistoricalHead{319}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREIS.}
\noindent wie das undeutliche Bild des Sterns zeigte. Ich werde es nun mit Wasser versuchen, was wohl besser gelingen wird. . . . . . .\} [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vermutlich war die Krümmung des Quecksilberhorizonts infolge der Kapillarität der Grund, warum ihn weder \textsc{Gauss} noch \textsc{Bessel} sofort regelmäßig benutzten. Vgl. die auf Seite 342 abgedruckte Briefstelle.]}\endgroup]

\begin{center}\textsc{Olbers} an \textsc{Bessel}, 20. April 1820.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . Weder über \textsc{Pond}s noch über \textsc{Gauss}’ Erfolg bei den Versuchen, mithilfe eines Quecksilberhorizonts zu beobachten, ist mir bisher etwas Näheres bekannt geworden. . . . . . .\}

\begin{center}\textsc{Bessel} an \textsc{Gauss}, 30. April 1820.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . Über die Polhöhe habe ich [mit dem neuen \textsc{Reichenbach}’schen Meridiankreis] nur wenige Ergebnisse, weil das Wetter nur selten ruhig genug ist; diese wenigen stimmen aber gut überein, und ich teile sie Ihnen mit, da Sie selbst am besten wissen, welcher Wert solchen einseitigen Bestimmungen zukommt. Es sind Beobachtungen der doppelten Höhe des Polarsterns mithilfe eines \textls[120]{Wasser}horizonts, die mit der Deklination aus meinen Tafeln berechnet wurden. . . . . . .

. . . . . . Danach wird die Polhöhe nahe bei \([54^\circ42']50''\) liegen, auch wenn noch viel fehlt, bevor man das mit einer Genauigkeit von \(0\overset{\prime\prime}{,}1\) oder \(0\overset{\prime\prime}{,}2\) sagen kann. Direkte Beobachtungen würden etwa \(51\overset{\prime\prime}{,}6\) ergeben, die Durchbiegung am Horizont wäre also etwa \(=3''\). — Hätte man bei den Repetitionskreisen nach meinem früheren Vorschlag die strenge Prüfung durch Beob[achtungen] mithilfe eines Horizonts durchgeführt, so hätte man vielleicht auch hier stets dieselben absoluten Höhen gefunden; denn diese Instrumente scheinen mir noch \textls[120]{weit} gefährlicher zu sein als unsere einfacheren Meridiankreise, zumal die Durchbiegung der Kreise und der von \textsc{Bohnenberger} entdeckte Fehler[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Wirkung der Schwerkraft auf die Achse: \textsc{Bohnenberger}, \textit{Zusatz zu dem} — (Werke VI, S. 393 abgedruckten) — \textit{Schreiben des Herrn Hofrath Gauss}, Zeitschrift für Astronomie, Bd. 4, S. 141, Juli-August 1817.]}\endgroup] hinzukommen. Mein \textsc{Cary}’scher Kreis ist aber so gebaut, dass an eine Durchbiegung gar nicht zu denken ist; — wenn der neue [\textsc{Reichenbach}’sche] Kr[eis] dieselbe Polhöhe ergibt und damit der Grund für die Zweifel entweder an Gewicht verliert oder sogar entfällt, wird es nicht nötig sein, die seit Langem geplante Beobachtungsreihe zum Polarstern mithilfe eines Horizonts tatsächlich durchzuführen. . . . . . . .\}
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{325}\HistoricalHead{320}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}\textsc{Bessel} an \textsc{Olbers}, 11. Mai 1820\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die Briefe von \textsc{Bessel} an \textsc{Olbers} konnten beim Abdruck nicht mit den Originalen verglichen werden, weil weder ihr Verbleib noch der des gesamten \textsc{Olbers}schen Nachlasses zu ermitteln war.]}\endgroup.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . Ich habe mehrere Prüfungen [mit dem \textsc{Reichenbach}schen Meridiankreis] in Arbeit, von denen die mit dem Wasserhorizont die langwierigste sein wird, weil dafür sehr windstilles Wetter nötig ist und Sterne, die in dafür geeigneten Höhen kulminieren, nicht sehr häufig sind. Inzwischen habe ich etwa 20 Kulminationen beobachtet, teils nach Süden, teils nach Norden. Damit vergrößere ich den Einfluss der Biegung, indem ich einen Abstand auf verschiedenen Seiten des Zenits sowohl direkt als auch über den Wasserhorizont beobachte. Sobald die Anzahl der Beobachtungen ausreicht, werde ich versuchen, die Biegung zu bestimmen, und sie dann mit der auf andere Weise ermittelten vergleichen. Ich habe nämlich eine Beobachtungsreihe zum Polarstern begonnen, die mir seine Höhen ganz unabhängig nicht nur von der Biegung, sondern auch von mehreren anderen, zumindest möglichen Fehlern liefert, über die ich Ihnen ein anderes Mal schreiben werde: Ich messe nämlich seine doppelte Höhe oder den Abstand des reflektierten Bildes vom Stern selbst. Dadurch erhalte ich die Polhöhe, und der Vergleich mit der durch Umlegen des Instruments erhaltenen ergibt die Biegung. . . . . . .\}

\begin{center}\textsc{Gauss} an \textsc{Bessel}, 12. Mai 1820.\end{center}
\noindent\hspace*{\parindent}. . . . . . Ganz unveränderlich scheint der Kollimationsfehler[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Indexfehler des Kreises.]}\endgroup\ am \textsc{Reichenbach}schen Meridiankreis] doch nicht zu sein. Ich habe seit dem 21. Febr[uar] bis jetzt erst zweimal umgelegt. In der ersten Periode war der Ort des Pols fast völlig konstant, in der dritten aber anfangs merklich kleiner, und jetzt scheint er eher größer zu sein (in der ersten Periode im Mittel \(321^\circ29'31''\,87\)), wie die folgende Tabelle zeigt. Darin sind alle Beob[achtungen] ein und desselben Sterns aufgeführt, die 12 Stunden auseinanderliegen (und zwar, vorbehaltlich einer genaueren Reduktion, ohne Berücksichtigung der 6-stündigen Deklinationsänderung). (Sie sehen daraus zugleich, dass ich zuweilen Sterne der \(5^{\mathrm{ten}}\) Größe zur Mittagszeit beobachte.)
\clearpage\SourceLeaf{326}\HistoricalHead{321}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREIS.}\HistoricalFoot{XI1.}{41}
\begin{center}\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2.3pt}
\begin{tabular}{@{}rlr|rlr@{}}
April 13.&\(\zeta\) Cephei&\(321^\circ29'29\overset{\prime\prime}{,}36\)&April 18.&\(\delta\) Cephei&\(321^\circ29'30\overset{\prime\prime}{,}23\)\\
&\(\gamma\) Cassiopeiae&\(30{,}42\)&&\(\iota\) Cephei&\(29{,}99\)\\
&Nordst[ern]&\(30{,}40\)&&\(\kappa\) Cassiopeiae&\(29{,}83\)\\
&\(\delta\) Cassiop[eiae]&\(29{,}53\)&&Nordstern&\(29{,}49\)\\
&\(\varepsilon\) Cassiop[eiae]&\(29{,}43\)&» 19.&\(\beta\) Cassiop[eiae]&\(31{,}25\)\\
&\(\beta\) Ursae min.&\(30{,}42\)&» 21.&Nordstern&\(30{,}21\)\\
&\(\zeta\) Cephei&\(28{,}74\)&» 22.&\(\gamma\) Cephei&\(30{,}40\)\\
&\(\iota\) Cephei&\(30{,}46\)&» 24.&\(\varepsilon\) Cephei&\(31{,}57\)\\
&\(\alpha\) Ursae mai.&\(29{,}67\)&» 25.&\(\alpha\) Ursae&\(31{,}23\)\\
» 15.&\(\kappa\) Draconis&\(30{,}27\)&» 26.&\(\iota\) Cephei&\(31{,}81\)\\
&\(\omega\) Cephei (5. Größe)&\(29{,}53\)&&\(\lambda\) Draconis&\(30{,}54\)\\
&Nordstern&\(31{,}17\)::&Mai 10.&\(\lambda\) Draconis\begingroup\GaussNewcommand{\thefootnote}{*)}\raisebox{.65ex}{\footnotemark}\endgroup&\(31{,}70\)\\
» 17.&\(\alpha\) Ursae mai.&\(30{,}53\)&&\(\gamma\) Cephei&\(31{,}79\)\\
&Nordstern&\(29{,}58\)&» 11.&\(\gamma^2\) Ursae min.&\(32{,}54\)\\
» 18.&Nordstern&\(30{,}82\)&&\(\beta\) Ursae min.&\(32{,}84\)
\end{tabular}\par\endgroup\end{center}
\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{Dazwischen in den Vorm[ittags]st[unden] fast immer ungünstig; außerdem war ich durch meine leidigen Vorlesungen verhindert.}\endgroup

\noindent\hspace*{\parindent}Ich würde gern wissen, wie Sie bei der endgültigen Reduktion der Beobachtungen vorgehen wollen, wenn Sie eine ähnliche Erfahrung machen. Wenn man recht oft umlegt, also mit sehr kurzen Perioden arbeitet, dürfte es am zweckmäßigsten sein, für den Ort des Pols das (geeignete) Mittel aus allen Bestimmungen der jeweiligen Periode zugrunde zu legen; aber das lässt sich nicht immer tun. Wenn der Ort des Pols in einer längeren Periode etwas veränderlich erscheint, ohne dass man jedoch nachweisen kann, \textls[120]{wann} eine Veränderung eingetreten ist oder inwieweit sie allmählich entstanden ist, scheint sich \textls[120]{eine gewisse Willkür} bei der Reduktion kaum vermeiden zu lassen. . . . . . .

Um die Ergebnisse unserer Kreise zu vergleichen, würde ich mir wünschen, dass Sie mir einige Beob[achtungen] \textsc{Maskelyne}scher Sterne[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Maskelyne} hatte 1805 seinen Katalog von 36 Fundamentalsternen herausgegeben. Die Felder in der folgenden Tabelle enthalten die Anzahl der Beobachtungen dieser 36 Sterne.]}\endgroup] mitteilen. Ich würde Ihnen gleich mehrere schicken, wenn ich wüsste, welche Sie hauptsächlich beobachtet haben. Damit Sie Ihrerseits nicht in derselben Lage sind, schreibe ich das Register[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Englische Bezeichnung für »Register«.]}\endgroup] hier so auf, wie es heute vorliegt
\clearpage\SourceLeaf{327}\HistoricalHead{322}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}\begingroup\setlength{\tabcolsep}{5pt}
\begin{tabular}{r|r|r|r|r|r|r|r|r@{\qquad}lr}
4&12&18&6&4&—&—&—&5&d. h. \(\gamma\) Pegasi&4 Mal\\
3&4&11&6&2&1&—&—&—&\(\alpha\) Arietis&3 »\\
4&11&12&4&2&—&—&—&3&\(\alpha\) Ceti&4 »\\
10&9&11&2&1&—&2&2&4&\(\alpha\) Tauri&10 » usw.\\\cline{1-9}
\multicolumn{9}{l}{Insgesamt 153 Beob[achtungen].}&&
\end{tabular}\par\endgroup\end{center}

\noindent\hspace*{\parindent}Auf gut Glück wähle ich Procyon aus; scheinbare Z[enit]d[istanz], nach Ihren Tafeln nur um die Refraktion korrigiert
\begin{center}\begingroup\setlength{\tabcolsep}{4pt}
\begin{tabular}{rlr}
\multicolumn{3}{c}{Erste Periode, Ort des Pols \(321^\circ29'31\overset{\prime\prime}{,}87\)}\\
52&d. h. Februar 22.&\(45^\circ48'49\overset{\prime\prime}{,}68\)\\
58&&\(\phantom{45^\circ48'}49{,}23\)\\[.7ex]
\multicolumn{3}{c}{Zweite Periode, Ort des Pols \(38^\circ25'53\overset{\prime\prime}{,}54\)}\\
85&&\(314^\circ\ 6'37\overset{\prime\prime}{,}10\)\\
88&&\(\phantom{314^\circ\ 6'}36{,}06\)\\
89&&\(\phantom{314^\circ\ 6'}37{,}29\)\\
90&&\(\phantom{314^\circ\ 6'}36{,}42\)\\[.7ex]
\multicolumn{3}{c}{Dritte Periode (Daten zur Best[immung] des Pols: oben)}\\
106&&\(45^\circ48'46\overset{\prime\prime}{,}61\)\\
107&&\(\phantom{45^\circ48'}46{,}32\)\\
108&&\(\phantom{45^\circ48'}47{,}42\)\\
109&&\(\phantom{45^\circ48'}47{,}93\)\\
117&&\(\phantom{45^\circ48'}47{,}19\)\\
130&&\(\phantom{45^\circ48'}46{,}59.\)
\end{tabular}\par\endgroup\end{center}

\noindent\hspace*{\parindent}Zu meiner Polhöhe wage ich noch keine Angabe zu machen; dürfte man den Ort des Pols aus der 1. mit dem aus der 2. Periode kombinieren, so läge sie bei \(51^\circ31'49\overset{\prime\prime}{,}16\); ich habe aber Grund zu der Annahme, dass sich der Kollimationsfehler in den ersten Tagen nach dem ersten Umlegen etwas geändert hat. Das Wetter erlaubte es damals nicht, sofort Zirkumpolarsterne zu beobachten. Beim zweiten Umlegen war es günstiger, und bei 13 Sternen, die ich vorher beobachtet hatte, erfasste ich die unmittelbar folgende entgegengesetzte Kulmination (dies scheint mir im Allgemeinen das sicherste Verfahren zu sein). Leider war es aber damals zwischen den Beobachtungen zu einer kleinen Störung am Fadennetz gekommen (vielleicht durch ein Insekt oder etwas anderes, das darauf gefallen war); im Übrigen ergaben diese 13 Sterne
\clearpage\SourceLeaf{328}\HistoricalHead{323}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREIS.}
\noindent im Mittel fast genau \(51^\circ31'48\overset{\prime\prime}{,}00\). Es versteht sich, dass dies noch eine etwaige Flexion \textls[120]{oder alle sonstigen} Einwirkungen der Schwerkraft einschließt. In dieser Hinsicht muss man \textls[120]{jedes} Instrument für sich betrachten und den Einfluss unbedingt durch direkte Beobachtung bestimmen (was übrigens keine Eile hat). Ich habe erst neulich, und zwar gerade am Abend vor Erhalt Ihres Briefs, die erste Beobachtung des Nordsterns mit einem Wasserhorizont gemacht, die in Zukunft öfter wiederholt werden soll. Sie ergab
\begin{center}\begingroup\fontsize{8.5}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}l@{\quad}l@{}}
Mai 10. oder \(130^{\mathrm{d}}12^{\mathrm{h}}56^{\mathrm{m}}\)&\\
\raisebox{.5\normalbaselineskip}{\(\left.\begin{array}{@{}rrrr@{}}\text{direkt}&319^\circ&50'&20\overset{\prime\prime}{,}51\\\text{reflekt[iert]}&220&5&3{,}99\end{array}\right\}\)}&\begin{tabular}{@{}rrrrl@{}}W[ahre] Z[enit]—D[istanz]&\(40^\circ\)&\(7'\)&\(21\overset{\prime\prime}{,}74\)&(flüchtig\\Dekl[ination]&88&20&\(51{,}05\)&berechnet)\\\cline{1-4}Polhöhe&51&31&\(47{,}21\)&\(-d\delta.\)\end{tabular}
\end{tabular}\par\endgroup\end{center}

\begin{center}\textsc{Bessel} an \textsc{Olbers}, 5. Juni 1820.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . Meine Untersuchungen zur Polhöhe ergeben jetzt unter Zugrundelegung der Deklination des Polarsterns im Mittel \(50\overset{\prime\prime}{,}18\); ohne Wasserhorizont \(51\overset{\prime\prime}{,}9\) Polhöhe. . . . . . .\}

\begin{center}\textsc{Bessel} an \textsc{Gauss}, 1. Juni 1820.\end{center}
\noindent\hspace*{\parindent}\{Mit dem herzlichsten Dank für die vielen lehrreichen Mitteilungen Ihres Briefes vom 12. Mai schicke ich Ihnen hier einige Beobachtungsreihen von \textsc{Maskelyne}schen Sternen, die nun zeigen werden, wie sich unsere Kreise zueinander verhalten: . . . . . .\}

[folgen Beobachtungen von \(\alpha\) Aurigae, \(\beta\) Tauri, \(\alpha\) Canis mai., \(\alpha\) Geminorum, \(\alpha\) Canis min., \(\beta\) Geminorum, von März 6. bis Mai 25.]
\clearpage\endgroup

\clearpage\begingroup
\hypertarget{de-native-328b}{}\HistoricalHead{323}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREIS.}\HistoricalFoot{}{41\textsuperscript{*}}
\begin{center}\textsc{Gauss} an \textsc{Bessel}, 28. Juni 1820.\end{center}
\noindent\hspace*{\parindent}. . . . . . Ihre Beobachtungen von 6 Sternen waren für mich sehr interessant. Ich schicke Ihnen hier meine Beobachtungen derselben Sterne. Es scheint, dass die meisten weitgehend mit Ihren übereinstimmen und dass meine Beobachtungen um nur etwa \(1''\) größere Polardistanzen ergeben, mit Ausnahme des Sirius, bei dem meine Beobachtungen eine um wohl \(7''\) größere Polardistanz ergeben.
\clearpage\SourceLeaf{329}\HistoricalHead{324}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\noindent Hier meine Beobachtungen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Scheinbare Örter.]}\endgroup]. Das Datum ist durch die gezählten Sterntage angegeben, so dass z. B. 53 die Kulmination am 23. Februar bezeichnet.
\begin{center}\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}

\end{tabular}\par\endgroup\end{center}

\noindent\hspace*{\parindent}Ich habe auch die bisherigen Beobachtungen von \(\alpha\) Virginis beigefügt, in der Hoffnung, dass dies etwas zur Klärung des großen Unterschieds bei Sirius beitragen wird. Die Refraktionen sind alle nach Ihrer Tafel (die ich für mich in eine etwas andere Form gebracht habe) berechnet.

In den geraden Perioden habe ich gleich die Ergänzungen zu \(360^\circ\) für die vom Instrument angezeigten Werte angesetzt. Die scheinbare Zenitdistanz des Pols ist
\begin{center}\begingroup\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}l@{\quad}p{.57\textwidth}@{}}
\(\begin{array}{rrrr}\mathrm{I}&51^\circ&29'&31\overset{\prime\prime}{,}92\end{array}\)&\\
\(\left.\begin{array}{rrrr}\mathrm{II}&&34&6{,}46\\\mathrm{III}&&29&30{,}78\\\mathrm{IV}&&34&6{,}65\end{array}\right\}\)&sind noch keine endgültigen Ergebnisse, werden aber wohl kaum um mehr als ein paar Zehntel anders ausfallen\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup.
\end{tabular}\par\endgroup\end{center}
\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotetext{Außer der letzten (IV), die sich nur auf sehr wenige Beobachtungen von Zirkumpolarsternen stützt und vielleicht etwa \(1''\) zu klein ist.}\endgroup
\clearpage\SourceLeaf{330}\HistoricalHead{325}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREIS.}
\noindent\hspace*{\parindent}Alle obigen Beobachtungen, mit Ausnahme derer von Capella, sind nach \textsc{Harding}s Hilfstafel berechnet. Ich gebe nur die Mittel an\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\footnotetext{\textls[120]{Ohne Eigenbewegung} auf Anfang 1820 reduziert.}\endgroup:
\begin{center}\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}c|c|c|}\hline\hline
\(\beta\) Tauri&Sirius\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup&Castor (vorangehend)\\\hline\hline
\begin{tabular}[t]{@{}lrr@{}}
I.&3&\(28^\circ26'41\overset{\prime\prime}{,}24\)\\
II.&4&\(41{,}75\)\\
III.&4&\(40{,}97\)\\[.8ex]
G[\textsc{auss}]&11&\(28^\circ26'41\overset{\prime\prime}{,}33\)\\
B[\textsc{essel}]&&\(42{,}55\)\\
Diff[erenz]&&\(+1{,}22\)
\end{tabular}&
\begin{tabular}[t]{@{}lrr@{}}
I.&5&\(-16^\circ28'35\overset{\prime\prime}{,}91\)\\
II.&10&\(36{,}01\)\\
III.&4&\(35{,}93\)\\
IV.&1&\(34{,}71\)\\[.8ex]
G.&20&\(-16^\circ28'35\overset{\prime\prime}{,}90\)\\
B.&&\(28{,}90\)\\
Diff.&&\(+7{,}00\)
\end{tabular}&
\begin{tabular}[t]{@{}lrr@{}}
I.&1&\(32^\circ16'20\overset{\prime\prime}{,}50\)\\
II.&5&\(21{,}67\)\\
III.&6&\(22{,}28\)\\[.8ex]
G.&12&\(32^\circ16'21\overset{\prime\prime}{,}88\)\\
B.&&\(23{,}20\)\\
Diff.&&\(+1{,}32\)
\end{tabular}
\end{tabular}\par\endgroup\end{center}
\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotetext{Aus meinen Beobachtungen des Sirius habe ich den wahrscheinlichen Fehler einer einzelnen Beobachtung \(=0\overset{\prime\prime}{,}61\) ermittelt.}\endgroup
\begin{center}\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}c|c|c@{}}\hline\hline
Procyon&Pollux&Spica\\\hline\hline
\begin{tabular}[t]{@{}lrr@{}}
I.&2&\(5^\circ40'41\overset{\prime\prime}{,}07\)\\
II.&4&\(42{,}45\)\\
III.&8&\(42{,}39\)\\
IV.&2&\(43{,}39\)\\[.8ex]
G.&16&\(5^\circ40'42\overset{\prime\prime}{,}36\)\\
B.&&\(43{,}00\)\\
Diff.&&\(+0{,}64\)
\end{tabular}&
\begin{tabular}[t]{@{}lrr@{}}
II.&4&\(28^\circ27'5\overset{\prime\prime}{,}80\)\\
III.&10&\(6{,}41\)\\[.8ex]
G.&14&\(28^\circ27'6\overset{\prime\prime}{,}24\)\\
B.&&\(7{,}10\)\\
Diff.&&\(+0{,}86\)
\end{tabular}&
\begin{tabular}[t]{@{}lrr@{}}
III.&6&\(-10^\circ13'6\overset{\prime\prime}{,}67\)\\
IV.&4&\(4{,}22\)\\[.8ex]
G.&10&\(-10^\circ13'5\overset{\prime\prime}{,}69\)
\end{tabular}
\end{tabular}\par\endgroup\end{center}

\noindent\hspace*{\parindent}Den ganzen Juni über war das Wetter äußerst schlecht; nur ein paar Beobachtungen von Zirkumpolarsternen habe ich erhalten. Überhaupt muss Ihr Klima \textls[120]{viel} besser sein als das hiesige. Wenn ich den Ort des Pols allein anhand des Polarsterns bestimmen wollte, hätte ich innerhalb eines Monats nicht eine einzige Bestimmung erhalten (kaum einmal eine \textls[120]{einseitige}). Für mich ist eine Reihe von Normalsternen ein echtes Bedürfnis. Bei günstigem Wetter habe ich übrigens festgestellt, dass sich der Polarstern auch tagsüber recht gut im Spiegelbild einer Wasseroberfläche beobachten lässt; eine vollständige Beobachtung dieser Art, die ich am 13. Mai gemacht habe, werden Sie in den hiesigen G[elehrten] A[nzeigen, Werke VI, S. 429] gefunden haben. — Seit Beginn des Tagebuchs habe ich am Kreis erst 29 Sonnenbeobachtungen erhalten. Die gleichzeitigen Beobachtungen am Mittagsfernrohr sind größtenteils noch nicht reduziert (weil so häufig bei der Sonne oder den Vergleichssternen der eine oder andere Faden ausfällt, habe ich die Reduktion aufgeschoben, bis mir die Fadenintervalle des neuen Netzes aus 25 vollständigen Beobachtungen des Polarsterns vorliegen würden – diese Anzahl habe ich erst gestern erreicht; eben deswegen sind auch die meisten Rektaszensionen am Kreis noch nicht reduziert). Im Vergleich zu den Mayländer Ephemeriden ergeben meine Beobachtungen bis zur Sonnenwende mit wenigen Ausnahmen einen etwas nördlicheren Sonnenort; drei Beobachtungen in der Nähe der Sonnenwende ergeben dagegen:
\clearpage\SourceLeaf{331}\HistoricalHead{326}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL UND NACHLASS.}
\[
\left.\begin{array}{rr}\text{Juni }20&-1\overset{\prime\prime}{,}54\\25&+0{,}64\\27&+0{,}23\end{array}\right\}\quad\text{Mittel }-0\overset{\prime\prime}{,}22.
\]

\noindent\hspace*{\parindent}Demnach scheint also jetzt eine Vergrößerung der Epoche der Sonnentafeln nötig zu sein; über den Betrag kann ich aber erst urteilen, wenn die Beobachtungen lange genug über die Sonnenwende hinaus fortgesetzt und genauer ausgewertet worden sind. Doch vermute ich, dass sie mindestens so groß ausfällt wie diejenige, die Ihre Erhöhung der Rektaszensionen der Fundamentalsterne mit sich bringt – wenn nicht größer. . . . . . .
\clearpage\endgroup

\clearpage\begingroup
\hypertarget{de-native-331b}{}\HistoricalHead{326}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL UND NACHLASS.}
\begin{center}\textsc{Bessel} an \textsc{Gauss}, 10. Juli 1820.\end{center}
\noindent\hspace*{\parindent}\{Ihr lieber Brief vom 28. Juni hat mich auf einen Fehler beim Sirius aufmerksam gemacht. . . . . . . Wenn man diesen Fehler korrigiert, ergeben 23 genau reduzierte Beobachtungen \(106^\circ28'33\overset{\prime\prime}{,}57\), und wenn man zwei davon ausschließt, die am 7. und 11. März gemacht wurden, als ich das Instrument noch nicht ausreichend in Ordnung gebracht hatte, erhält man \(33\overset{\prime\prime}{,}15\). Für \(\alpha\) Virginis finde ich aus 16 Beobachtungen \(100^\circ13'5\overset{\prime\prime}{,}50\); für \(\alpha\) Leonis aus 13 Beobachtungen \(77^\circ9'24\overset{\prime\prime}{,}01\); für \(\beta\) Leonis aus 14 Beobachtungen \(74^\circ25'18\overset{\prime\prime}{,}21\). — Ich bin gerade dabei, mehrere Sterne zu reduzieren, sodass Sie also noch mehrere Vergleichspunkte erhalten können und werden.

Inzwischen geht aus allem hervor, dass Ihre Polardistanzen etwas größer ausfallen werden als meine. Es wird sich wohl zeigen, was der Grund dafür ist; ich merke aber an, dass es außer der Biegung noch eine kleine Ursache für den Unterschied geben kann, deren vollständige Beseitigung sich vielleicht lohnen würde, damit wir schon vor dem endgültigen Ergebnis \textls[120]{vollkommen} übereinstimmen. Es ist wohl nicht ganz gleichgültig, wo man das Außenthermometer aufhängt. . . . . . .

Ich habe das ununterbrochen trübe Wetter genutzt, um einige Beobachtungen zu reduzieren, und habe insbesondere versucht, die Biegung zu ermitteln. Zwei Beobachtungsreihen stimmen aber nicht gut überein, denn aus der einen erhalte ich für diese Biegung bei horizontaler Stellung \(=2''\) und aus der anderen \(=1''\); ich kann noch nicht genau angeben, wie weit das außerhalb des Wahrscheinlichen liegt, aber ich setze diese Untersuchung fort und
\clearpage\SourceLeaf{332}\HistoricalHead{327}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREIS.}
\noindent hoffe, wenn sich nur endlich das Wetter ändert, der Wahrheit bald ziemlich nahezukommen, wobei die Möglichkeit von Tagbeobachtungen mit Wasserspiegelung hilfreich ist. Seit dem 23. Juni habe ich den Polarstern nicht auf diese Weise beobachten können, da es nur 3 Kulminationen bei heiterem, aber unruhigem Wetter gegeben hat. Übrigens glaube ich, meine Polhöhe auf \(50\overset{\prime\prime}{,}7\) erhöhen und die Deklination in meinen Tafeln um \(0\overset{\prime\prime}{,}30\) verringern zu müssen. Ob diese letzte Änderung richtig ist, kann ich noch nicht behaupten, da einige Reihen ebenso bestimmt auf eine größere Verringerung hinweisen wie andere auf die Richtigkeit der Tafeln oder gar auf eine geringe Erhöhung. Dabei scheint es mir fast, als ob beide dadurch voneinander getrennt wären, dass die Nachtkulmination in eine Tagkulmination überging. Es wird überhaupt sehr problematisch sein, vor Ablauf eines Jahres endgültige Ergebnisse abzuleiten. . . .
Nach meinen bisherigen Untersuchungen müssen Sie, wenn nicht die Refraktion einen kleinen Unterschied verursacht, bei Ihrem Instrument für die Biegung einen Wert finden, der nahezu \(=0\) ist. Ich bin sehr gespannt zu erfahren, was Ihre Untersuchungen tatsächlich ergeben werden; doch vielleicht finde ich schon ein vorläufiges Ergebnis in dem Aufsatz in den G[elehrten] Anz[eigen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Gottingische Gelehrte Anzeigen, Stück 91, 1820 Juni 5; Werke VI, S. 429.]}\endgroup], den Sie erwähnen, der aber noch nicht hier vorliegt. . . . . . .\}

\begin{center}\textsc{Bessel} an \textsc{Olbers}, 3. August 1820.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . Sobald ich die Biegung meines Instruments vorläufig als \(=1\overset{\prime\prime}{,}5\) bestimmt hatte und die dadurch korrigierten Polardistanzen mit denen verglich, die man mir aus Göttingen mitgeteilt hatte, erkannte ich, dass das Göttinger Instrument eine weit geringere Biegung haben muss; dass sie aber überhaupt nicht feststellbar sein sollte, glaube ich kaum. . . . . . .\}

\begin{center}\textsc{Gauss} an \textsc{Bessel}, 17. August 1820.\end{center}
\noindent\hspace*{\parindent}. . . . . . Ich habe seit einiger Zeit die Zenitsterne beobachtet, die \textsc{Schumacher} in Lauenburg im vorigen Jahr beobachtet hatte. Jeder Stern wurde in beiden Lagen des Instruments 3-mal oder öfter beobachtet. Bei 13 Sternen sind die Beobachtungen jetzt abgeschlossen, und ich hoffe, mit den übrigen 5 oder 6 ebenfalls bald fertig zu sein. Ich habe jetzt die Reduktion auf den Anfang von 1820 vorgenommen (ausschließlich mit
\clearpage\SourceLeaf{333}\HistoricalHead{328}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\noindent Ihren Elementen). Ich meine, \textsc{Schumacher} habe mir gesagt, dass er auch Sie zu Beobachtungen dieser Sterne aufgefordert habe. Vielleicht haben Sie also auch schon die Daten zum Vergleich. Hier sind meine Ergebnisse:
\begin{center}\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}lrrrllr@{}}
47 Draconis&\(7^\circ\)&\(38'\)&\(26\overset{\prime\prime}{,}35\)&N.&Indexfehler&\(2'17\overset{\prime\prime}{,}19\)\\
Cephei 2 Hev.&6&50&\(16{,}06\)&&&\(16{,}96\)\\
48 Draconis&6&2&\(55{,}95\)&&&\(17{,}36\)\\
53 Draconis&5&1&\(32{,}34\)&&&\(17{,}06\)\\
33 Cygni&4&29&\(25{,}71\)&&&\(18{,}35\)\\
49 Draconis&3&52&\(25{,}79\)&&&\(17{,}18\)\\
46 Draconis&3&49&\(49{,}51\)&&&\(16{,}62\)\\
51 Draconis&1&35&\(38{,}56\)&&&\(16{,}96\)\\
\(\kappa\) Cygni&1&30&\(37{,}18\)&&&\(17{,}20\)\\
20 Cygni&1&0&\(18{,}21\)&&&\(17{,}54\)\\
\(\iota\) Cygni&0&10&\(46{,}28\)&S.&&\(17{,}06\)\\
\(\iota'\) Cygni vorausgehend&1&25&\(6{,}27\)&&&\(18{,}03\)\\
\(\theta\) Cygni&1&43&\(15{,}97\)&&&\(17{,}79\)\\\cline{2-7}
&\multicolumn{5}{r}{Mittel des Kollimationsfehlers}&\(2'17\overset{\prime\prime}{,}33\)
\end{tabular}\par\endgroup\end{center}
\noindent bei der üblichen, d. h. 220-fachen Vergrößerung des Meridianfernrohrs.

\noindent\hspace*{\parindent}Meine gleichzeitigen Beobachtungen von Zirkumpolarsternen ergaben den Ort des Pols (soweit sie bisher berechnet sind):
\begin{center}\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}lllrrrlrrr@{}}
Kreis&in&Ost&\(321^\circ\)&\(29'\)&\(31\overset{\prime\prime}{,}46\)&also Polhöhe&\(51^\circ\)&\(31'\)&\(48\overset{\prime\prime}{,}79\)\\
»&»&West&38&25&\(54{,}03\)&&&&\(48{,}64\)\\\cline{7-10}
\multicolumn{7}{r}{Mittel}&\(51^\circ\)&\(31'\)&\(48\overset{\prime\prime}{,}71\)
\end{tabular}\par\endgroup\end{center}
\noindent Darin ist die Flexion noch enthalten. Allerdings weicht diese Polhöhe nur um \(0\overset{\prime\prime}{,}31\) von derjenigen ab, die ich aus den Beobachtungen am Wasserhorizont zusammen mit den direkten abgeleitet habe, und das ist eine so kleine Größe, dass sich darüber bei einem nicht repetierenden Instrument mit Noniusteilung wohl \textls[120]{nie} etwas entscheiden lässt.
\clearpage\endgroup

\clearpage\begingroup
\hypertarget{de-native-333b}{}\HistoricalHead{328}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}\textsc{Gauss} an \textsc{Bessel}, 7. December 1820.\end{center}
\noindent\hspace*{\parindent}. . . . . . Bei der Reduktion der Beobachtungen auf Polardistanzen hingegen nehme ich den Ort des Pols nur von einer Umlegung zur nächsten als
\clearpage\SourceLeaf{334}\HistoricalHead{329}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREIS.}\HistoricalFoot{XI1.}{42}
\noindent konstant an und bestimme ihn aus der Gesamtheit \textls[120]{aller} Zirkumpolarsterne (etwa vom Zenit bis zum Pol), die in dieser Zeit in beiden Kulminationen beobachtet wurden. Wenn dieses Verfahren immer streng befolgt wird, ist zumindest am Ende kein konstanter Fehler zu befürchten. Meine Beobachtungen von Febr[uar] bis Sept[ember] gliedern sich so in 7 Perioden, und ich hatte bis dahin erst für die ersten 4 Perioden den Ort des Pols endgültig bestimmt. Für die Reduktion der übrigen 3 konnte ich nach meiner Rückkehr lange keine Zeit finden, da eine Menge zum Teil verdrießlicher Angelegenheiten auf mich wartet. Ich habe daher, um zu erledigen, was davon noch ausstand, auch noch die beiden letzten Nächte zu Hilfe genommen und werde Ihnen gleich meine Endergebnisse mitteilen. . . . . . .
\begin{center}\begingroup\setlength{\tabcolsep}{5pt}
\par\endgroup\end{center}

\noindent\hspace*{\parindent}Die einzelnen Bestimmungen stimmen immer sehr gut überein und zeigen nicht die geringste Spur eines von den Deklinationen abhängigen Unterschieds, was die Vortrefflichkeit Ihrer Refraktionstafel beweist; ja selbst bei noch südlicheren Sternen wie \(\alpha\) Cygni und \(\alpha\) Aurigae stimmen die Bestimmungen immer gut genug überein, doch habe ich diese Sterne nie herangezogen. Als Beispiel die fünfte Periode:
\begin{center}\begingroup\setlength{\tabcolsep}{5pt}
%
\par\endgroup\end{center}

\noindent\hspace*{\parindent}Die Reduktionen der Sterne habe ich nun so vorgenommen, dass ich, wenn der
\clearpage\SourceLeaf{335}\HistoricalHead{330}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\noindent Stern in einer Periode \(a\)-mal beob[achtet] wurde und das Gewicht der Best[immung] des Pols \(=b\) war, für das Gewicht der Deklination \(\dfrac{ab}{a+b}\) ansetze. Z. B. wurde [Piazzi] XX, 222 in der fünften Periode einmal, in der sechsten dreimal und in der siebten dreimal beobachtet; daraus ergibt sich:
\begin{center}%
\end{center}

\noindent\hspace*{\parindent}Meistens stimmen die Ergebnisse[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Für die von \textsc{Schumacher} in Lauenburg beobachteten Sterne; vgl. den Brief an \textsc{Bessel} vom 17. August 1820, S. 327.]}\endgroup] aus verschiedenen Perioden recht gut überein; nur bei ein paar Sternen (bei deren Beobachtung auch die Luft etwas stärker flimmerte) sind sie [die Unterschiede] größer, nämlich:
\begin{center}\begingroup\setlength{\tabcolsep}{4pt}
\par\endgroup\end{center}

\noindent\hspace*{\parindent}Hier nun meine Endergebnisse[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark[\value{footnote}]\endgroup], bei denen ich noch das Datum angegeben habe, für das das Mittel gilt, da die Eigenbewegung noch nicht abgezogen ist. Ich habe noch \(\alpha\) Lyrae und \(\alpha\) Cygni beigefügt:
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{2pt}
%
\par\endgroup\end{center}
\clearpage\SourceLeaf{336}\HistoricalHead{331}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREIS.}\HistoricalFoot{}{42\textsuperscript{*}}
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{2pt}
%
\par\endgroup\end{center}

\noindent\hspace*{\parindent}Für \(\alpha\) Cygni liegen noch zwei ältere Bestimmungen vor, die Folgendes ergeben:
\begin{center}\(44^\circ38'30\overset{\prime\prime}{,}37\)\quad [Gewicht] \(2{,}0\)\quad Apr[il] 9.\end{center}
\noindent Auch wurde \(\eta\) Cephei früher, in der ersten Periode, als Zirkumpolarstern beobachtet:
\begin{center}Dekl[ination] \(61^\circ8'31\overset{\prime\prime}{,}92\)\quad Gewicht \(=4{,}8\)\quad Febr[uar] 29.\end{center}
\noindent Ebenso mehrere Ihrer anderen Sterne, \(\delta\), \(\varepsilon\), \(\zeta\) Cephei und \(c\) Lacertae, deren Ergebnisse ich aber heute aus Zeitmangel nicht ebenso zusammenstellen kann. Daher werde ich auch die Ergebnisse für die \textsc{Maskelyne}'schen Sterne erst später vollständig nachreichen. . . . . . .

Über die Unterschiede unserer Deklinationen wage ich noch kein Urteil zu äußern; wir müssen erst viel mehr Erfahrungen vergleichen. Wie glücklich hätte man sich vor wenigen Jahren schon bei einer \textls[120]{solchen} Übereinstimmung geschätzt, zumal bei einem Instrument mit so kleinen Abmessungen, das nicht repetiert und bei dem die Ablesung im Grunde noch der Schwachpunkt ist. . . . . . .

. . . . . . Damit Sie umso leichter prüfen können, ob vielleicht einer von uns bei Piazzi XXI. 32, für den die Abweichung am größten ist, einen Reduktionsfehler gemacht hat, führe ich die Beob[achtungen] dazu noch einzeln auf. . . . . . .
\clearpage\endgroup

\clearpage\begingroup
\SourceLeaf{337}\HistoricalHead{332}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}\textsc{Bessel} an \textsc{Olbers}, 8. Februar 1821.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . Ich glaube, es wird Sie freuen, genau zu erfahren, wie sich die Polardistanzen von \textsc{Pond} zu denen verhalten, die mein Instrument liefert. . . . . . .

. . . . . . Dass \textsc{Ponds} Polardistanzen also sämtlich zu klein sind, daran besteht nicht der geringste Zweifel, da auch meine noch um etwa \(1''\times(\cos\varphi+\sin\mathrm{ZD})\) vergrößert werden müssen. . . . . . .\}

\begin{center}\textsc{Gauss} an \textsc{Bessel}, 11. März 1821.\end{center}
\noindent\hspace*{\parindent}Ihren . . . . . . Brief vom 28. Dec[ember] hätte ich schon früher beantwortet, wenn ich nicht die Ergebnisse meiner Beobachtungen der Fundamentalsterne von 1820 hätte beifügen wollen. Erst jetzt hat \textsc{Harding} die vor einem Jahr begonnene Hilfstafel fertiggestellt, und ich beeile mich daher, Ihnen jetzt diese Ergebnisse mitzuteilen, allerdings nur für Sie, da ich mir deren baldige Veröffentlichung vorbehalte. Bei der Bestimmung der Gewichte wurde die Anzahl der Beob[achtungen] berücksichtigt, aus denen in jeder Periode der Ort des Pols bestimmt worden war, und somit als Einheit das Gewicht einer einzelnen Zenitdistanz als solcher angenommen. Die Differenzen zu den Zahlen, die Sie mir aus Ihren Beob[achtungen] mitgeteilt haben, sind so klein, und etwas Konstantes zeichnet sich so undeutlich ab, dass man unsere Instrumente beinahe als übereinstimmend ansehen kann. . . . . . .

[Es folgt eine Tabelle, deren Angaben unten in der Zusammenstellung auf Seite 346 verwendet worden sind.]

\begin{center}\textsc{Bessel} an \textsc{Olbers}, 9. April 1821.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . Die konstante Differenz zwischen den hier und in Göttingen beobachteten Deklinationen südlicher Sterne scheint nun gänzlich verschwunden zu sein; wenigstens stimmen die mir von \textsc{Gauss} jetzt mitgeteilten Angaben für die Fundamentalsterne fast vollkommen überein und weichen nur um einige Zehntelsekunden \(+\) und \(-\) voneinander ab. Man wird die Übereinstimmung durch Wiederholung der Beobachtungen noch weiter verbessern können; doch das Hauptaugenmerk muss immer auf die konstanten Fehler gerichtet sein, da
\clearpage\SourceLeaf{338}\HistoricalHead{333}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREIS.}
\noindent erst die Kenntnis dieser Fehler der Bestimmung Interesse und Wert verleihen muss. . . . . . .\}

\begin{center}\textsc{Bessel} an \textsc{Gauss}, 19. April 1821.\end{center}
\noindent\hspace*{\parindent}\{Es hat mich überrascht, aus Ihrem geschätzten Brief vom 11. März zu erfahren, dass unsere Deklinationen der Fundamentalsterne jetzt übereinstimmen, da dies doch früher nicht der Fall zu sein schien. Das zeigt aber, dass es immer problematisch ist, ein Ergebnis auf wenige, stets in \textls[120]{einer} Jahreszeit gemachte Beob[achtungen] zu stützen, selbst wenn die zufälligen Beobachtungsfehler sehr klein sind. Wie sich unsere gemeinsamen Beob[achtungen] dieser Sterne nun mit der Durchbiegung, die doch bei unseren Instrumenten unterschiedlich zu sein scheint, vereinbaren lassen, muss sich im weiteren Verlauf zeigen. Ich teile Ihnen hier noch die Differenzen für die Sterne mit, die ich Ihnen früher nicht angegeben habe: (Beobachtungen von 1820)[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Diese sind auf Seite 346 verwendet worden.]}\endgroup]. . . . . . .\}

\begin{center}\textsc{Olbers} an \textsc{Gauss}, 22. Januar 1824.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . Angesichts des geringen Unterschieds bei der Münchener Polhöhe, im Mittel \(1\overset{\prime\prime}{,}89\), fiel mir ein, [ein]mal gehört zu haben (von wem weiß ich nicht mehr, von \textsc{Bessel} selbst war es nicht), dass \textsc{Bessel} Ihre Polhöhe von Göttingen für um \(1\tfrac{1}{2}''\) zu groß halte. Wenn B[\textsc{essel}] dies wirklich glaubt oder geäußert hat, kann das doch wohl nur daran liegen, dass Sie aus hinreichenden Gründen \textsc{Bessels} Refraktion nicht verwendet haben. . . . .\}
\clearpage\endgroup

\clearpage\begingroup
\hypertarget{de-native-338b}{}\HistoricalHead{333}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREIS.}
\begin{center}\textsc{Gauss} an \textsc{Olbers}, 1. Februar 1824.\end{center}
\noindent\hspace*{\parindent}. . . . . . Sehr befremdet hat mich die Stelle in Ihrem vorletzten Brief, nach der \textsc{Bessel} geäußert haben soll, er halte meine Polhöhe für \(1\overset{\prime\prime}{,}5\) zu groß. Sie drücken sich so aus, als hielten Sie es für zweifelhaft, ob er das tatsächlich geäußert habe, und nehmen es nur unter der Voraussetzung an, dass ich seine Refraktion aus bestimmten Gründen nicht verwendet hätte. Doch diese Voraussetzung trifft \textls[120]{nicht} zu, und \textsc{Bessel} \textls[120]{weiß}, dass ich seine Refraktion
\clearpage\SourceLeaf{339}\HistoricalHead{334}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\noindent verwendet habe, obwohl seine Gründe mich keineswegs davon überzeugt haben, dass es notwendig sei, die \textls[120]{äußere} Temperatur zugrunde zu legen. Letzteres habe ich jedoch bisher der Einheitlichkeit halber tatsächlich getan.

Was übrigens meine Polhöhe betrifft, so ist sie allerdings insofern hypothetisch, als ich die Flexion des Fernrohrs noch nicht hinreichend untersucht habe. Wenn diese Flexion vernachlässigt wird, kann ich aufgrund der Beobachtungen von 1820 von meiner Polhöhe \textls[120]{nichts} abziehen. Die eigene Untersuchung der Flexion halte ich keineswegs für unnötig; sie ist nur verschoben, bis \textls[120]{Zeit} dafür ist. Dass ich sie aber bisher \(=0\) gesetzt habe, geschah
\par\noindent\hspace*{\parindent}1) weil die wenigen Beobachtungen mit dem Wasserhorizont gar keine merkliche Flexion anzeigen,
\par\noindent\hspace*{\parindent}2) weil \textsc{Bessels} Deklinationen der südlichen Sterne (Fundamentalsterne) sehr gut mit meinen übereinstimmen.

Es ist an \textls[120]{sich} nicht unmöglich, dass zahlreiche Beobachtungen eine nicht ganz unmerkliche Flexion ergeben und für meine Polhöhe vielleicht einen um \(1''\) kleineren Wert liefern können. Doch \textls[120]{dann} würden \textls[120]{alle meine} Bestimmungen der Fundamentalsterne weiter südlich ausfallen als die von \textsc{Bessel}, und ich habe durchaus keinen Grund, meine Bestimmungen für weniger genau zu halten als die von \textsc{Bessel}.

Auf keinen Fall kann ich darin auch nur den geringsten Grund für eine Verringerung meiner Polhöhe finden, dass ihre Übertragung auf München mithilfe der geodätischen Messungen \(1\overset{\prime\prime}{,}7\) mehr ergibt als die dortigen Messungen. . . . . . .

Wenn man übrigens bedenkt, was für eine ungeheure Arbeit nötig ist, um eine Unsicherheit von \(1''\) auf eine Unsicherheit von \(\tfrac{1}{2}''\) zu reduzieren, und zwar eine an sich völlig geistlose Arbeit, dann kommen einem Zweifel, ob der Zweck so viel wert ist wie die Mittel und ob man es verantworten kann, einen großen Teil der Kräfte eines Menschenlebens darauf zu verwenden. . . .

\begin{center}\textsc{Gauss} an \textsc{Olbers}, 2. Februar 1824.\end{center}
\noindent\hspace*{\parindent}Unbedingt . . . . . muss ich heute noch einmal auf die Polhöhe meiner Sternwarte zurückkommen.
\clearpage\SourceLeaf{340}\HistoricalHead{335}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREIS.}
Ich habe Ihnen gestern geschrieben, 1) dass ich, \textls[120]{wenn mein Instrument keine Flexion hat}, von meiner Polhöhe \(51^0\,31'\,48\overset{\prime\prime}{,}7\) nichts abziehen kann; 2) dass ich das Vorliegen einer merklichen Biegung an sich gar nicht für unmöglich halte, da die sehr wenigen bisherigen Beobachtungen mit dem Wasserhorizont (die genau genommen tatsächlich eine \textls[120]{kleine} Biegung andeuteten, und zwar in dem Sinn, dass das Instrument die Zenitdistanzen zu klein angibt) bei Weitem nicht ausreichen, um das zu entscheiden; 3) dass aber, wenn eine Biegung (in dem von mir genannten Sinn, also eine \textls[120]{negative} Biegung) vorläge, diese die Übereinstimmung meiner Deklinationen der Fundamentalsterne mit denen von \textsc{Bessel} aufheben und für meine Deklinationen südlichere Werte ergeben würde und dass ich aus \textls[120]{diesem} Grund bisher immer geglaubt habe, die Biegung könne nicht merklich sein, da ich mir bewusst bin, dass ich meine eigenen Beobachtungen sorgfältig durchgeführt habe und dass sie gut miteinander übereinstimmen.

Sie sehen: Die eine Hälfte meines Arguments beruht gerade auf dem Vertrauen selbst, das ich in \textsc{Bessels} Bestimmungen setze.

Doch heute gestaltet sich die Sache ganz anders.

Meine Deklinationen der Fundamentalsterne stimmten sehr gut mit denen von \textsc{Bessel} überein, ohne eine einseitige Abweichung zu zeigen, wenn ich das Verzeichnis der Deklinationen zugrunde legte, das \textsc{Bessel} mir vor etwa 3 Jahren in einem Brief[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In dem Brief vom 19. April 1821, S. 333.]}\endgroup]\ schickte. \textls[120]{Dies} habe ich immer im Gedächtnis gehabt und gar nicht daran gedacht, es mit dem später gedruckten zu vergleichen. Der 7. Band von \textsc{Bessels} Beob[achtungen] war bisher sogar noch nicht gebunden, da ich mich damit begnügt hatte, die Einleitung grob durchzusehen, ohne die Zahlen mit den Briefen zu vergleichen.

Doch heute bekomme ich diesen Band vom Buchbinder zurück und sehe, dass diese Deklinationen alle \textls[120]{ganz anders} sind als die im Brief. Jetzt liegen von 35 Fundamentalsternen (\(\alpha^2\) Capricorni habe ich gar nicht beobachtet) 34 bei mir weiter nördlich und nur einer, \(\alpha'\) Capricorni, den ich aber nur einmal beobachtet habe, \(0\overset{\prime\prime}{,}16\) weiter südlich.

Mein Argument fällt damit also ganz weg, und ich halte es nun \textls[120]{wieder im Vertrauen auf \textsc{Bessels} Bestimmungen}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Denn meine nicht um die Flexion korrigierten Deklinationen weichen in derselben Richtung von denen von \textsc{Bessel} ab, wenn auch nicht so stark wie die \textls[120]{aller anderen} Astronomen \textsc{Piazzi}, \textsc{Brinkley}, \textsc{Oriani} und \textsc{Pond}.}\endgroup\ für \textls[120]{höchst}
\clearpage\SourceLeaf{341}\HistoricalHead{336}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\noindent\textls[120]{wahrscheinlich}, dass alle meine Zenitdistanzen zu klein sind und die Polhöhe zu groß.

Auch meine Zirkumpolarsterne, die alle ganz unabhängig von der Polhöhe durch obere und untere Kulmination bestimmt sind, stimmen damit überein. Ich habe 1820 37 solcher Polabstände bestimmt; darunter sind 17, die auch \textsc{Bessel} bestimmt hat, und bei 14 davon ist meine Poldistanz kleiner als bei \textsc{Bessel}, wie es eine negative Flexion meines Instruments bewirken müsste; die drei, bei denen meine Poldistanz \textls[120]{größer} ist, sind
\begin{center}\begin{tabular}{@{}lr@{}}
Polarstern & \(+0\overset{\prime\prime}{,}16\)\\
\(\zeta\) Ursae min. & \(+0{,}95\)\\
\(\beta\) Ursae min. & \(+0{,}64\)
\end{tabular}\end{center}
\noindent alle dem Pol noch näher, sodass die Flexion dort diese Wirkung noch nicht so deutlich zeigen kann. Beim Polarstern ist der Unterschied ohnehin fast 0, und von \(\zeta\) Ursae min. habe ich nur 2 Beobachtungen (bei \(\beta\) das Gewicht von \(12{,}6\) Beobachtungen).

Ich werde vorerst versuchen, die Flexion aus dem Vergleich mit \textsc{Bessels} Bestimmung abzuleiten[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. Notiz 5 und den Brief an \textsc{Bessel} vom 14. März 1824, S. 338.]}\endgroup], bis ich Zeit und Gelegenheit finde, sie selbst direkt zu bestimmen.

Wenn ich die Deklinationen der von mir im August 1820 beobachteten Zenitsterne von \textsc{Bessel} übernehmen wollte, so würden diese Sterne für meine Polhöhe folgendes Ergebnis liefern:
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lr@{\hspace{15pt}}lr@{}}
\(\eta\) Cephei & \(51^0\,31'\,46\overset{\prime\prime}{,}82\) & P[\textsc{iazzi}] XX. 391 & \(51^0\,31'\,46\overset{\prime\prime}{,}73\)\\
P[\textsc{iazzi}] XX. 222 & \(47{,}56\) & 51 Drac[onis] & \(46{,}76\)\\
47 Drac[onis] & \(47{,}52\) & \(\kappa\) Cygni & \(46{,}82\)\\
Ceph[ei] 2 Hev. & \(47{,}65\) & P[\textsc{iazzi}] XXI. 32 & \(46{,}54\)\\
48 Drac[onis] & \(46{,}72\) & 20 Cygni & \(46{,}32\)\\
53 Dracon[is] & \(46{,}94\) & \(\iota\) Cygni & \(46{,}36\)\\
33 Cygni & \(46{,}60\) & \(c'\) Cygni vorangehend & \(47{,}01\)\\
49 Dracon[is] & \(46{,}77\) & \(\prime\prime\)\quad folgend & \(46{,}70\)\\
46 Dracon[is] & \(47{,}46\) & \(\theta\) Cygni & \(46{,}17\)\\
 & & \(\omega'\) Cygni & \(47{,}53\)\\\hline
\multicolumn{3}{@{}l}{Mittelwert ohne Berücksichtigung der Anzahl der Beobachtungen} & \(51^0\,31'\,46\overset{\prime\prime}{,}84\)
\end{tabular}\endgroup\end{center}
\clearpage\SourceLeaf{342}\HistoricalHead{337}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREIS.}\HistoricalFoot{XI1.}{43}
Wären \textsc{Bessels} Deklinationen absolut genau, wofür diese gute Übereinstimmung an sich natürlich \textls[120]{gar nichts} beweisen kann, so würde der »\textls[120]{mittlere}« Fehler, der bei diesem Endergebnis zu befürchten ist, \(=0\overset{\prime\prime}{,}104\) oder der sogenannte wahrscheinliche Fehler \(=0\overset{\prime\prime}{,}07\) sein.

Die Münchener Polhöhe würde also ganz übereinstimmen. Ich wiederhole aber, dass ich \textls[120]{darin} durchaus \textls[120]{gar keinen} Grund für die absolute Richtigkeit finden kann. . . . . . .

\begin{center}\textsc{Gauss} an \textsc{Olbers}, 28. Februar 1824[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. Notiz 5, S. 348.]}\endgroup].\end{center}
\noindent\hspace*{\parindent}. . . . . . Wenn ich annehme, dass \textsc{Bessels} Bestimmung der Flexion des Fernrohrs seines Meridiankreises richtig ist, so ist die Flexion des Fernrohrs an meinem Meridiankreis dem Vergleich von 34 im Jahr 1820 beobachteten Fundamentalsternen zufolge
\[
=1\overset{\prime\prime}{,}51\sin z,
\]
\noindent wobei diese Größe zur beobachteten Zenitdistanz addiert werden muss. Für die Polhöhe erhalte ich dann aus sämtlichen Zirkumpolarsternbeobachtungen von 1820
\[
51^0\,31'\,47\overset{\prime\prime}{,}92\quad\text{oder}\quad51^0\,31'\,48\overset{\prime\prime}{,}03,
\]
\noindent je nachdem, ob die Zahl der Beobachtungen in jeder Periode berücksichtigt oder nicht berücksichtigt wird. Ich nehme daher vorläufig \(51^0\,31'\,48\overset{\prime\prime}{,}0\) an, bis ich die Flexion ganz unabhängig bestimmen kann. Man darf an diesem Ergebnis nichts Erhebliches ändern, ohne die Übereinstimmung der \textsc{Bessel}schen Beobachtungen mit meinen eigenen von 1820 zu zerstören. Da der \textsc{Repsold}sche Kreis jetzt doch nicht aufgestellt ist und wohl auch so bald nicht wieder aufgestellt werden kann, weil der Zenitsektor an diesem Platz steht, lasse ich jetzt eine Vorrichtung anfertigen, um die zu diesem Kreis gehörenden schönen Mikroskope zur Prüfung der Teilung des \textsc{Reichenbach}schen Kreises zu verwenden. Allerdings wird nun wohl vor dem kommenden Winter nicht an den Einsatz zu denken sein. . . . . . .
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{343}\HistoricalHead{338}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}\textsc{Gauss} an \textsc{Bessel}, 14. März 1824.\end{center}
\noindent\hspace*{\parindent}. . . . . . Die Polhöhe der hiesigen Sternwarte hatte ich bisher \(=51^0\,31'\,48\overset{\prime\prime}{,}7\) gesetzt. Diese Zahl gründet sich auf die Gesamtheit aller sehr zahlreichen, schön harmonierenden Beobachtungen der Zirkumpolarsterne von 1820, wobei ich die Flexion des Fernrohrs \(=0\) setzte. Zu dieser Voraussetzung, die übrigens nur provisorisch gelten sollte, wurde ich veranlasst

1) durch die wenigen Reflexionsbeobachtungen, die nur eine ganz unbedeutende Flexion anzeigten, noch mehr aber

2) durch die schöne Übereinstimmung meiner Deklinationen der Fundamentalsterne mit den Ihren, \textls[120]{so wie Sie sie mir früher in einem Brief}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vom 19. April 1821, S. 333.]}\endgroup] \textls[120]{mitgeteilt hatten}.

Ich hatte später gar nicht beachtet, dass Ihre gedruckten Deklinationen davon bedeutend differieren und alle südlicher sind als meine.

Kürzlich habe ich nun mangels hinreichender direkter Bestimmungen der Flexion versucht, diese aus der Vergleichung meiner Deklinationen mit den Ihren abzuleiten[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Vgl. Notiz 5, S. 348.]}\endgroup]. Meine Polhöhe aus allen Zirkumpolarsternbeobachtungen ist
\[
51^0\,31'\,48\overset{\prime\prime}{,}78-0\overset{\prime\prime}{,}570f
\]
\noindent oder
\[
51\quad31\quad48{,}89-0{,}569f
\]
\noindent je nachdem, ob ich die Anzahl der Messungen in jeder Umlegungsperiode berücksichtige oder nicht. \(f\) bedeutet den Flexionskoeffizienten, sodass die wahre Z[enit]d[istanz]
\[
=z\,\text{obs.}+f\sin z
\]
\noindent [ist.] Der Teil, der von \(\cos z\) abhängt, falls er überhaupt vorhanden ist, verschwindet so gut wie ganz durch die Verbindung der Beob[achtungen] in beiden Lagen des Kreises.

Aus der Vergleichung von 33 Fundamentalsternen nach Ihrer und meiner Bestimmung folgt
\[
f=+1\overset{\prime\prime}{,}51
\]
\noindent und damit die Polhöhe
\[
51^0\,31'\,47\overset{\prime\prime}{,}92\quad\text{oder}\quad51^0\,31'\,48\overset{\prime\prime}{,}03.
\]
\clearpage\SourceLeaf{344}\HistoricalHead{339}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}\HistoricalFoot{}{43*}
Die Deklinationen von Ihnen u[nd] mir stimmen dann vortrefflich überein. Auch die Deklinationen der Zirkumpolarsterne harmonieren dann sehr gut.

\textsc{Schumacher} schreibt mir, dass Sie aus Ihren Beobachtungen der Z[enital-]sterne vom Jan[uar]---Febr[uar] dieses Jahres, verbunden mit der Polhöhe von Königsberg und mit meinen Beob[achtungen] derselben Sterne verglichen, die Polhöhe von Göttingen noch um mehr als \(2''\) kleiner gefunden hätten. Das ist mir unbegreiflich. Es ist entschieden, dass die Polhöhe \(51^0\,31'\,46''\) mit den Beobachtungen von 1820 durchaus unvereinbar ist, wenn sich nicht ganz enorme Unterschiede zwischen den Deklinationen der Fundamentalsterne ergeben sollen. Ich möchte Sie übrigens bitten, \textls[120]{für den Zweck der Bestimmung der Amplitude} zwischen Göttingen u[nd] Königsberg auch Ihre dazu gemachten Beobachtungen bloß auf den Zenit zu beziehen und jede Einmischung des Ortes des Pols dabei auszuschließen.

In Bezug auf die Flexion ist mir noch manches begegnet, was eine gründliche Beachtung zu erfordern scheint, wozu ich aber, wenn überhaupt, schwerlich vor dem nächsten Winter kommen können werde. Ich werde dann vor allen Dingen die Teilung sorgfältig durchprüfen.

\begin{center}\textsc{Bessel} an \textsc{Olbers}, 25. März 1824.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . Dass der Zweifel über \textsc{Schumachers} Polhöhe jetzt gänzlich behoben ist, werden Sie wissen. Meine Beobachtungen im Januar geben
\[
\begin{array}{llll}
\text{Göttingen} & 54^0\,42'\,50\overset{\prime\prime}{,}4 & -3^0\,11'\,4\overset{\prime\prime}{,}19 & =51^0\,31'\,46\overset{\prime\prime}{,}21\\
\text{Altona} & \qquad\text{»} & -1\ \ 10\ \ 5,48 & =53\ \ 32\ \ 44,92.
\end{array}
\]
Die früheren gemeinsamen Beobachtungen mit \textsc{Gauss} ergaben für Göttingen \(46\overset{\prime\prime}{,}88\). Wenn dagegen \textsc{Gauss} seine Beobachtungen von 1820 mit derjenigen Biegung reduziert, die er aus der Vergleichung meiner Deklinationen gefunden hat, so findet er etwa \(48''\), sodass noch ein Unterschied übrig bleibt, der bis jetzt unerklärlich ist und vermutlich daher rührt, dass die Biegung nicht ganz regelmäßig dem Gesetz folgt, dem sie folgen müsste, wenn sie von der Beschaffenheit wäre, dass sie überall durch unveränderliche Gegengewichte aufgehoben werden könnte. . . . . . .\}
\clearpage\SourceLeaf{345}\HistoricalHead{340}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}\textsc{Gauss} an \textsc{Olbers}, 3. Mai 1824.\end{center}
\noindent\hspace*{\parindent}. . . . . . Das eine Zeit lang anhaltende schöne Wetter hat mich zu Beobachtungen des Nordsterns in beiden Kulminationen, und zwar sowohl direkt als auch im \(\nabla\)-Horizont[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\(\nabla=\) Wasser.]}\endgroup], angeregt. Diese Beobachtungen sind schon ziemlich zahlreich. Gestern stand das Resultat so
\begin{center}
\begin{tabular}{@{}cccccrcrc@{}}
Polhöhe & aus & der & oberen & Kulmination & \(51^0\,31'\,47\overset{\prime\prime}{,}812\), & Gewicht & 30,1 & Beob.\\
» & » & » & unteren & » & \(51\phantom{^0}\,31\phantom{'}\,47{,}465\), & » & 27,4 & »\\
\hline
\multicolumn{5}{r}{Polhöhe} & \(51^0\,31'\,47\overset{\prime\prime}{,}638\), & Gewicht & 57,4 & Beob.
\end{tabular}
\end{center}
Korrektur der Dekl. in \textsc{Sch[umachers]} H[ilfs-]T[afeln] \(=-0\overset{\prime\prime}{,}173\), Gewicht dito.

Diese Messungen sind aber alle in einer Lage des Kreises gemacht und enthalten daher (außer den Teilungsfehlern) noch den Einfluss von \(y\), wenn man annimmt, dass die Korrektur der Zenitd[istanz] \(z\) wegen der Flexion die Form hat
\[
x\sin z+y\cos z.
\]
Allerdings kann der Natur der Sache nach dieses \(y\), wenn überhaupt etwas, doch nur eine sehr kleine Größe sein. Um sie zu eliminieren, habe ich den Kreis gestern umgelegt; nun ist aber schlechtes Wetter eingetreten. --- Wie die Resultate im Einzelnen harmonieren, zeigt folgende Übersicht:

Polhöhe aus der oberen Kulmination:
\begin{center}
\(\left.\begin{array}{@{}lrrlr@{}}
\text{April} & 20. & 51^0\,31'\,47\overset{\prime\prime}{,}265, & \quad\text{Gewicht} & 2{,}66\\
 & 21. & 47{,}925\phantom{,} & & 6{,}86\\
 & 27. & 47{,}765\phantom{,} & & 6{,}86\\
 & 28. & 47{,}688\phantom{,} & & 6{,}86\\
\text{Mai} & 1. & 48{,}173\phantom{,} & & 6{,}86
\end{array}\right\}\)\ \begin{tabular}{@{}l@{}}Korrektur wegen des\\ Standes des Wasser-\\ gefäßes \(-0\overset{\prime\prime}{,}021\).\end{tabular}
\end{center}
Aus der unteren Kulmination:
\begin{center}
\(\left.\begin{array}{@{}lrrlr@{}}
\text{April} & 21. & 51^0\,31'\,47\overset{\prime\prime}{,}185, & \quad\text{Gewicht} & 6{,}86\\
 & 25. & 47{,}335\phantom{,} & & 6{,}86\\
 & 29. & 47{,}942\phantom{,} & & 6{,}86\\
\text{Mai} & 1. & 47{,}494\phantom{,} & & 6{,}86
\end{array}\right\}\)\ \begin{tabular}{@{}l@{}}Korrektur wegen des\\ Standes des Wasser-\\ gefäßes \(-0\overset{\prime\prime}{,}024\).\end{tabular}
\end{center}
\clearpage\SourceLeaf{346}\HistoricalHead{341}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}
Nach den Prinzipien meiner \textit{Theor}[\textit{ia}] \textit{C}[\textit{ombinationis}] \textit{E}[\textit{rrorum}] ergäbe sich hieraus der m[ittlere] F[ehler] einer Beobachtung \(=0\overset{\prime\prime}{,}764\), und der m[ittlere] Fehler der Polhöhe (die Teilungsfehler und das \(y\) noch beiseitegelassen)
\[
=0\overset{\prime\prime}{,}101,
\]
\noindent oder wahrscheinl[icher] F[ehler]
\[
=0\overset{\prime\prime}{,}068.
\]
Allerdings sind diese Beobachtungen zur Ermittlung des m[ittleren] Fehlers einer Beobachtung noch nicht zahlreich genug. Zur Prüfung der Teilung habe ich einen Apparat anfertigen lassen, den ich nun aber vor dem nächsten Herbst nicht werde benutzen können.

\begin{center}\textsc{Bessel} an \textsc{Gauss}, 14. Juni 1824.\end{center}
\{. . . . . . Gleich nachdem ich meine erste Mitteilung an \textsc{Schumacher} gesandt hatte, ist mir selbst aufgefallen, dass es besser wäre, die Zenitalsterne unabhängig vom Ort des Pols zu reduzieren; was ich auf diese Weise gefunden habe, schickte ich mit der nächsten Post nach, und Sie werden es längst kennen. Woher die Differenz von \(1\overset{\prime\prime}{,}8\) kommt, mag der Himmel wissen. Ihre älteren Beobachtungen (der Lauenburger Sterne) geben zwar nur \(1\overset{\prime\prime}{,}1\), aber auch das ist zu viel. Sollte das Gesetz, dass sich die Flexion nach dem Sinus der Z[enit]d[istanz] richtet, wohl unrichtig sein? --- möglich ist das gewiss, aber welche neue Schwierigkeit tut sich dann auf! --- Wenn Sie wieder in Göttingen sind, bin ich gern zu neuen korresp[ondierenden] Beob[achtungen] bereit. . . . . . .\}

\begin{center}\textsc{Gauss} an \textsc{Bessel}, 2. Juli 1828.\end{center}
Für die Bestimmung der absoluten Polhöhe habe ich in diesem Frühjahr eine neue Reihe von Polarsternbeobachtungen gemacht, zahlreicher als die früheren, mit Ablesungen an den Mikroskopen, u[nd] alle 136 Beobachtungen beziehen sich nur auf 4 verschiedene Teilstrichpaare. Die Übereinstimmung der Beobachtungen untereinander ist ungemein befriedigend; das Endergebnis wird, ohne Berücksichtigung der Teilungsfehler, \textls[120]{etwas} (einige Zehntel der Sekunde)
\clearpage\SourceLeaf{347}\HistoricalHead{342}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\quad BRIEFWECHSEL UND NACHLASS.}
\tolerance=9999\emergencystretch=6em
\noindent kleiner als das in der \textls[120]{angezeigten} \penalty0 \textls[120]{Abhandlung}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Bestimmung des Breitenunterschiedes zwischen den Sternwarten von Göttingen und Altona}, Werke IX, S. 1.]}\endgroup] sein, u[nd] wenn man die Teilungsfehler nach der dort mitgeteilten Formel berechnet, einige Zehntel größer. Im Augenblick ist der Kreis wegen einer Reparatur im Saal abgenommen; wenn er wieder aufgestellt ist, werde ich die individuellen Fehler jener 4 Durchmesser aufs Sorgfältigste prüfen, ebenso wie die Werte der Gewinde der Mikroskopschrauben, um so die hiesige Polhöhe als endgültig festzusetzen und diese Arbeit ganz zum Abschluss zu bringen.

Die Biegung des Fernrohrs in der Vertikalstellung ergibt sich wieder mit demselben Zeichen wie in der Schrift[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup] und auch der Größe nach wenig davon verschieden; der wahrscheinliche Fehler, der darin noch steckt, ist viel kleiner als der gefundene Fehler selbst, und da diese Bestimmung von den Teilungsfehlern unabhängig ist, sehe ich dieses Resultat als reell an. . . . .

\bigskip
\begin{center}\rule{0.8\linewidth}{0.4pt}\\[2pt]{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, zweiter Band, Altona 1830.]}\\[-4pt]\rule{0.8\linewidth}{0.4pt}\end{center}

\begin{center}\textsc{Gauss} an \textsc{Schumacher} [Göttingen, im Juli 1827].\end{center}
\noindent\rlap{\raisebox{-2.0cm}[0pt][0pt]{\GaussFigure{g-044}{\begin{tikzpicture}[x=0.65cm,y=0.65cm,line width=0.6pt]
\begin{scope}
\clip (2.10,1.63) -- (5.60,1.60) -- (6.25,1.32) -- (6.25,0.88) -- (1.43,0.92) -- (1.43,1.35) -- cycle;
\foreach \i in {0,0.09,...,6.5} {\draw[line width=0.3pt] (1.0+\i,0.6) -- ++(1.3,1.3);}
\end{scope}
\draw (2.10,1.63) -- (5.60,1.60);
\draw (2.35,2.35) -- (0.57,2.35) -- (0.57,0.38) -- (7.12,0.38) -- (7.12,2.32) -- (5.32,2.32) -- (5.32,1.85) -- (6.25,1.32) -- (6.25,0.88) -- (1.43,0.92) -- (1.43,1.35) -- (2.35,1.85) -- cycle;
\draw (2.63,0.38) -- (2.85,0.05) -- (4.80,0.03) -- (5.00,0.38);
\end{tikzpicture}}}}\parshape 7 0pt \linewidth 0.34\linewidth 0.66\linewidth 0.34\linewidth 0.66\linewidth 0.34\linewidth 0.66\linewidth 0.34\linewidth 0.66\linewidth 0.34\linewidth 0.66\linewidth 0pt \linewidth\hspace*{\parindent}. . . . . habe ich mir ein neues Gefäß für das Quecksilber zu den Nadirbeobachtungen drehen lassen, von dieser Form, worin die ganze Quecksilberoberfläche bewundernswert plan bleibt; das Bild des Fadennetzes ist darin bedeutend heller und schöner als im vorigen. . . . . . . .

\bigskip
\begin{center}\rule{0.25\linewidth}{0.4pt}\end{center}
\tolerance=1000\emergencystretch=3em
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{348}\NoSourceHead
\begin{center}
{\LARGE\bfseries\textls[200]{NACHLASS.}}

\medskip
{\large [I.]}

\smallskip
{\large\bfseries RESULTATE DER BEOBACHTUNGEN AM REICHENBACHSCHEN\\ KREIS FÜR DIE EINZELNEN STERNE.}

\medskip
\rule{.7\textwidth}{.4pt}\\[2pt]
{\small [Zusammengestellt aus dem Beobachtungsbuch Pe (27) und einem einzelnen Zettel.]}\\[-2pt]
\rule{.7\textwidth}{.4pt}

\bigskip
{\large [1.]}

\smallskip
{\large [Deklinationen von Zirkumpolarsternen für das mittlere Äquinoktium 1820,0; \SourceUncertain{Gesamtresulta}{the end of the line lies beyond the right edge of the scan}}
\end{center}

\noindent\resizebox{\textwidth}{!}{%
}

\noindent\rule{.25\textwidth}{.4pt}

\hspace*{3em}[*) Beobachtet mit dem \textsc{Repsold}schen Meridiankreis.]\hfill[**) 1817.]\hfill[***) 1820 ?]\hfill[\dag) 1813.]

\hspace*{3em}[\(p=\) Gewicht, \(E=\) Epoche.]
\clearpage\SourceLeaf{349}\HistoricalHead{344}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. NACHLASS.}
\begin{center}[2.]\end{center}
\begin{center}{\large[Beobachtungen der Zirkumpolarsterne in beiden Kulminationen;}\end{center}
\begin{center}\resizebox{\textwidth}{!}{%
}\end{center}
\vfill
\noindent\rule{0.25\textwidth}{0.4pt}\par\smallskip
{\small\hspace*{\parindent}[$P$ = Ort des Pols, entsprechend dem Indexfehler.]}
\clearpage\SourceLeaf{350}\HistoricalHead{345}{R}{RESULTATE DER BEOBACHTUNGEN AM REICHENBACHSCHEN KREISE.}\HistoricalFoot{XI1.}{44}
\begin{center}{\large [2.]}\\[4pt]{\Large Deklinationen und Ort des Pols in den einzelnen Perioden\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die schräg gedruckten Zahlen sind wegen kleinerer Rechenfehler verbessert.]}\endgroup.]}\end{center}
\begingroup\scriptsize\def\TV{\hspace{\tabcolsep}\vrule width 1pt\hspace{\tabcolsep}}
\noindent\resizebox{\textwidth}{!}{%
}
\endgroup
\clearpage\SourceLeaf{351}\HistoricalHead{346}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. NACHLASS.}
\begin{center}[3.]\end{center}

\begin{center}{\large [Deklinationen der Hauptsterne für das mittlere Äquinoktium 1820,0; Gesamtresultat.]}\end{center}

\begin{center}
\resizebox{\textwidth}{!}{%
%
}
\end{center}

\vspace{2ex}\noindent\rule{.25\textwidth}{.4pt}

[\(p=\) Gewicht, \(E=\) Epoche.]
\clearpage\SourceLeaf{352}\NoSourceHead
\begin{center}[4.]\end{center}
\begin{center}\large [Deklinationen der Hauptsterne, nach den einzelnen Perioden geordnet.]\end{center}
\begin{center}
\resizebox{\linewidth}{!}{%
\setlength{\tabcolsep}{3pt}%
%
}
\end{center}

\hspace*{3em}[$A$ = Anzahl der Beobachtungstage.]
\clearpage\SourceLeaf{353}\HistoricalHead{348}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. NACHLASS.}
\begin{center}[5.]\\[.3ex]
{\large Korrektur wegen der Biegung.}\end{center}

Die Korrektur der abgelesenen Zenitdistanz \(z\) sei
\[
=x\sin\,(z+c)+y\cos\,(z+c).
\]
\noindent Die folgende Tafel gilt für östliche Lage des Kreises; bei westlicher ändert \(x\) in (1) und \(y\) in (2) das Zeichen.

\begin{center}[Tafel 1.]\end{center}
\begin{center}\small
%
\end{center}
\clearpage\SourceLeaf{354}\HistoricalHead{349}{R}{RESULTATE DER BEOBACHTUNGEN AM REICHENBACHSCHEN KREISE.}
\noindent Also der Ort des Pols in den 7 Perioden[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Hier wurden kleinere Rechenfehler nicht verbessert; man vergleiche die Zahlen der Notiz 2., wo die verbesserten Zahlen angegeben sind.]}\endgroup]:

\begin{center}[Tafel 2.]\end{center}
\begin{center}\small
%
\end{tabular*}
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Die Bestimmung dieses Wertes geschieht im Folgenden; man sehe auch die Bemerkungen zur Berichtigung kleinerer Rechenfehler S.~356.]}\endgroup

\begin{center}Bedingungsgleichungen zur Bestimmung von \(x\) [ohne Berücksichtigung von \(y\),]\\ aus 33 Sternen[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Hier wurden kleinere Rechenfehler nicht verbessert; man sehe darüber die Bemerkungen S.~356].}\endgroup].\end{center}

\begin{center}[Tafel 3.]\end{center}
\begin{center}\small

\end{center}
\clearpage\SourceLeaf{355}\HistoricalHead{350}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. NACHLASS.}
\begin{center}[Tafel 3. (Fortsetzung.)]\end{center}
\begin{center}
\small
%
\end{center}
Hieraus die Normalgleichung
\[
0=611{,}770-405{,}509\,x
\]
\[
x=+1\overset{\prime\prime}{,}51
\]
\[
\Sigma pee=138{,}84
\]
\[
\sqrt{\tfrac{\Sigma pee}{32}}=2\overset{\prime\prime}{,}083\quad\text{Mittlerer Fehler einer einzelnen Beobachtung.}
\]
\begin{center}\rule{4cm}{0.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{356}\NoSourceHead
\begin{center}
{\large [II.]}\par\medskip
{\large [ÜBER DIE KONSTANTEN\\
DES REICHENBACHSCHEN MERIDIANKREISES.]}\par\medskip
\rule{.8\textwidth}{.4pt}\par\smallskip
{\small [Aus dem Beobachtungsbuch Pe (24), betitelt:]\\
Beobachtungen am \textsc{Reichenbach}schen Meridiankreise [1846---1851].}\par\smallskip
\rule{.8\textwidth}{.4pt}
\end{center}

Für die Abstände der Fäden vom mittleren wurden aus 19 Durchgängen des Nordsterns 1846 März 7.---Jun. 18. folgende Werte gefunden (in Zeitsekunden):

\noindent\begin{minipage}[t]{.44\textwidth}
\begin{tabular}[t]{@{}l@{\ }c@{\quad}l@{\quad}r@{}}
17 & [Durchgänge] & I & \(41\overset{\prime\prime}{,}41023\)\\
19 & » & II & \(28{,}28178\)\\
19 & » & III & \(13{,}91125\)\\
17 & » & V & \(14{,}30670\)\\
17 & » & VI & \(29{,}05091\)\\
17 & » & VII & \(41{,}65672\)
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.54\textwidth}
\setlength{\parindent}{1.2em}\indent Die Fäden sind hier in der Reihenfolge gezählt, in der die Antritte in der oberen Kulmination erfolgen, wenn der Kreis im Westen ist (gegenwärtige Lage des Instruments). Eintrittspunkt und Austrittspunkt haben so die Entfernung; \ \(58\overset{\prime\prime}{,}761\); \ \(58\overset{\prime\prime}{,}325\).
\end{minipage}

Die einzelnen Resultate stehen in dem Notizbuch in 4\textsuperscript{to} »N«, Resultate der Beobachtungen am \textsc{Reichenbach}schen Kreise S. 38\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Im Nachlass als Beobachtungsbuch Pe (27) bezeichnet, aus dem die Notizen unter I. entnommen sind.]}\endgroup].

Der Abstand der horizontalen Fäden voneinander am Platz des Fadens IV wurde durch Operationen von 1846 Jun. 5., die im kleinen blauen Buch[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Im Nachlass als Handbuch Ba (15) bezeichnet.]}\endgroup{} Seite 229] stehen, und durch andere mittels einer Latte, auf der horizontale Linien im Lichten \(11^{\mathrm{mm}}\) voneinander entfernt und \(1^{\mathrm{mm}}65\) dick, am 15. Juni 1846 im Mittel gefunden

\noindent\begin{minipage}[t]{.56\textwidth}
\begin{center}\(=10\overset{\prime\prime}{,}3\) im Lichten.\end{center}
\noindent Die Dicke der Fäden wird angenommen zu
\begin{center}\(1\overset{\prime\prime}{,}8\).\end{center}
\end{minipage}\hfill
\begin{minipage}[t]{.40\textwidth}
\vspace{\abovedisplayskip}
\setlength{\parindent}{1.2em}\indent Aus den Nadirbestimmungen (bis 1848 Mai 11.) folgt Distanz der Fäden von Mitte zu Mitte \(11\overset{\prime\prime}{,}56\).
\end{minipage}
\clearpage\SourceLeaf{357}\HistoricalHead{352}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\quad NACHLASS.}
An der Achsenlibelle entspricht einem Skalenteil die Neigung \(1\overset{\prime\prime}{,}84843 = 2''\times\frac{12}{13}\cdot\frac{812}{811}\). Hierbei ist das Fortrücken der \textls[120]{ganzen} Blase gemeint. Einer Änderung der \textls[120]{Summe} der Skalenteile, die die beiden Enden der Blase bezeichnen, entspricht also die Neigungsänderung \(0\overset{\prime\prime}{,}924215\). Unter \(i\) wird die Neigung der Achse verstanden, positiv, wenn das östliche Ende höher ist. Aus 12 Umlegungen des Kreises von 1819 Dec. 26. bis 1826 Mai 15., bei denen jedes Mal unmittelbar vorher und nachher nivelliert worden ist, war im Mittel gefunden worden, dass \(i\) um \(4\overset{\prime\prime}{,}12\) größer erscheint, wenn der Kreis im Westen ist, als wenn er im Osten [ist]. Es folgt hieraus, dass der unmittelbar aus dem Nivellement hervorgehende Wert von \(i\) bei der Lage \textsc{Kreis West} um \(1\overset{\prime\prime}{,}03\) vermindert werden muss, um die Neigung der Drehachse zu erhalten. Die einzelnen Resultate stehen im Oktavnotizbuch[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Im Nachlass als Pg (31 b) bezeichnet]}\endgroup\ Seite 48].

Die Nivellierungen von 1829---1830 haben auch den Unterschied des Wertes von \(i\) ergeben, je nachdem das Objektiv nach Norden oder nach Süden gerichtet ist. Es findet sich nämlich im ersteren Fall, Objektiv Nord,

\noindent\hspace*{\parindent}
\quad im Mittel \(0\overset{\prime\prime}{,}45\).

Neuere Resultate der Nivellements sind im Buch [N\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Siehe die erste Fußnote auf der vorigen Seite.]}\endgroup] S. 39 zusammengestellt.

\noindent\hspace*{\parindent}%
\begingroup\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Das nördliche Meridianzeichen bestand aus zwei Pfeilern (vgl. die Abbildungen im Brief an \textsc{Bessel} vom 10. Mai 1818 und an \textsc{Olbers} vom 3. Dezember 1820); das südliche besaß vier Pfeiler. Das nördliche Zeichen ist vor einigen Jahren bei der Feldbestellung beseitigt worden, das südliche ist (1923) noch vorhanden, aber stark von Wald zugewachsen.]}\endgroup

Es stehen demnach von der Mitte aus
\[
%
\]
\clearpage\SourceLeaf{358}\HistoricalHead{353}{R}{ÜBER DIE KONSTANTEN DES REICHENBACHSCHEN MERIDIANKREISES.}\HistoricalFoot{XI1.}{45}
Nach den Messungen von 1821 und 1823 ist das Azimut der Mitte \(+2\overset{\prime\prime}{,}614\).

Die Libelle von \textsc{Repsold} ist seit 1827 Sept. 1 angebracht. Der Wert eines halben Skalenteils, Verrückung der Blase, wurde gefunden:

\noindent\begin{minipage}[c]{.3\textwidth}%
\end{minipage}\hfill\begin{minipage}[c]{.68\textwidth}
Was so zu verstehen ist: Ablesungen der Libelle \(a\) und \(b\). Korrektur der Ablesung des Kreises
\[
=+(a+b-110).0\overset{\prime\prime}{,}5841=+(a+b-110).0\overset{\prime\prime}{,}6\times\frac{38}{39}.
\]
\end{minipage}

Die Länge der Blase steht mit der Temperatur im Innern in genauem Zusammenhang; ist diese in Zentesimalgraden \(=t\), so findet sich \(k(b-a)+t=C\) konstant.

Für \(k=\frac{1}{2}\) geben 11 Bestimmungen aus 1844 \(C=31\overset{0}{,}764\), 10 aus 1844 \(C=31\overset{0}{,}650\).

[Für] \(k=\frac{1}{2}\cdot\frac{44}{43}\) [geben 11 Bestimmungen aus 1844 \(C=\)] \(32\overset{0}{,}327\), [10 aus 1844 \(C=\)] \(32\overset{0}{,}020\).

Für die zweite Libelle ist, für \(k=\frac{1}{2}\cdot\frac{7}{6}\), \(C=44^0\,00\) aus 5 [Bestimmungen von 1848 (zwischen \(14\overset{0}{,}4\) und \(21\overset{0}{,}8\)).

Am 5. Juni 1846 wurden zwei \textsc{Meierstein}sche Ablesemikroskope angebracht. Am nördlichen werden die Zähne von unten nach oben, am südlichen von oben nach unten gezählt, und zwar die drei durchbohrten mit 5, 10, 15.

Steht das Fadenkreuz auf 10, so sind die Visierpunkte auf \(A+42^0\,54'\,19''\) und \(A+222^0\,54'\,23''\), wenn der Hauptindex (Nord unten) auf \(A\) steht. Ein Hundertstel eines Gewindes wird vorläufig gesetzt
\begin{align*}
&=\frac{180''}{725{,}38}=\frac{1}{4}\cdot\frac{134}{135}\ \text{Sekunde am nördlichen}\\
&=\frac{180''}{708{,}97}=\frac{1}{4}\cdot\frac{65}{64}\ \ \text{Sekunde am südlichen Mikroskop.}
\end{align*}

Eines der Mikroskope wog mit der Fassung \(1\,\frac{26}{175}=1{,}15\) Pfund.

Das Gegengewicht der Alhidade wog 11,875 Pfund, wurde aber durch eingelegte Schrotkörner auf 12,38 Pfund gebracht.

Um Passageinstrument und Meridiankreis einander entgegenzurichten, muss letzteres auf \(87^0\,31'\) Z[enit]-D[istanz] gestellt sein; also grobe Ablesung (August 1848) \(95^0\,8'\,44''\).
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{359}\HistoricalHead{354}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\quad BEMERKUNGEN.}
\begin{center}BEMERKUNGEN.\end{center}

\textsc{Gauss}' erste Beobachtungsreihe am \textsc{Reichenbach}schen Meridiankreis umfasst die Zeit vom 21. Februar bis zum 9. September 1820. Er beobachtete in dieser Zeit 37 Zirkumpolarsterne in beiden Kulminationen und 35 südlichere Sterne. Aus den Beobachtungen der ersteren leitete er außer den Deklinationen den Indexfehler oder, wie er es nennt, den Ort des Pols ab, auf den er die Bestimmung der Deklinationen der südlicheren Sterne gründete. Die Polhöhe, die sich aus der Verbindung beider Kreislagen ergibt, ist hierbei also ausgeschaltet (vgl. jedoch hierzu die Briefe von \textsc{Gauss} an \textsc{Bessel} vom 14. März 1824, oben Seite 338, und von \textsc{Bessel} an \textsc{Gauss} vom 14. Juni 1824, oben Seite 341, sowie andere Briefstellen). Nadirbeobachtungen wurden erst seit 1826 auf \textsc{Bohnenbergers} Vorschlag üblich und auch später von \textsc{Gauss} angestellt; Näheres darüber findet man in dem Aufsatz über \textsc{Gauss}' praktisch-astronomische Arbeiten, Werke XI\,2.

Im Sommer 1820 beobachtete \textsc{Gauss} außerdem eine Reihe von Zenitsternen, die \textsc{Schumacher} im Vorjahr 1819 in Lauenburg im Anschluss an die dänische Gradmessung beobachtet hatte (vgl. Werke VI, S. 434).

Die gesamte Beobachtungsperiode wird durch sechsmaliges Umlegen des Kreises in sieben einzelne Perioden geteilt, nämlich
\begin{center}\begin{tabular}{r@{\quad}c@{\quad}l}
I. & Periode & Februar 21 bis März 19,\\
II. & » & März 20 bis April 12,\\
III. & » & April 13 bis Mai 27,\\
IV. & » & Mai 28 bis Juli 16,\\
V. & » & Juli 21 bis August 10,\\
VI. & » & August 11 bis August 17,\\
VII. & » & August 20 bis September 9.
\end{tabular}\end{center}

Die ungeraden Perioden entsprechen der östlichen, die geraden der westlichen Kreislage. Die Epoche der Beobachtungen ist in Tagen vom 1. Januar 1820 an gezählt, sodass dieses Datum als 0 angesetzt wird (vgl. Brief an \textsc{Bessel} vom 12. Mai, S. 322).

\textit{Zu Abschnitt} [I.] »Resultate der Beobachtungen am \textsc{Reichenbach}schen Kreise für die einzelnen Sterne«:

Im Nachlass ist außer dem in den Notizen [1] bis [5] verwendeten Material und den Untersuchungen über die Teilungsfehler aus dem Jahr 1826 (vgl. Werke IX, S. 46) so gut wie nichts erhalten. Die eigentlichen Beobachtungsprotokolle fehlen gänzlich. Die Notizen [1.]---[4.] sind im Wesentlichen aus dem Beobachtungsbuch Pe (27) mit dem Titel »Resultate der Beobachtungen am \textsc{Reichenbach}schen Kreise für die einzelnen Sterne« frei zusammengestellt und dabei nach einem später im Nachlass aufgefundenen Zettel ergänzt, da die Urschrift ihrer Form nach einen unmittelbaren Abdruck nicht zuließ und unverständlich gewesen wäre. In dem Buch stehen bei jedem einzelnen Stern die bereits nach den Nonien gemittelten und von Refraktion befreiten Kreisablesungen, die Reduktion auf den Jahresanfang und die weitere Bearbeitung, zuletzt eine Vergleichung mit anderen Beobachtern und die hieraus abgeleitete Eigenbewegung.

Die Notizen [1] und [2] geben die Resultate der Beobachtungen der Zirkumpolarsterne. Diese stehen im Buch Pe nicht vollständig, insbesondere fehlen solche aus der IV. bis VII. Periode, die VI. gänzlich. So ergibt eine Vergleichung mit dem Brief an \textsc{Bessel} vom 7. Dezember 1820, dass die Angaben aus der V. Periode für \(\delta\) Urs.\ min~, \(\varepsilon\) Urs.\ min., 10 Camelop., \(o'\) Urs.\ mai und \(\theta\) Urs.\ mai.\ dem Buch entsprechen, die für die drei anderen Sterne aber dort fehlen; die Beobachtungen des Polarsterns sind im Buch nicht verzeichnet, und auch an anderen Stellen des Nachlasses werden solche nur in dürftigen Notizen erwähnt. Jedoch gelang es durch die Auffindung des erwähnten Zettels im Nachlass, auf dem \textsc{Gauss} den »Ort des Pols« in
\clearpage\SourceLeaf{360}\HistoricalHead{355}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}\HistoricalFoot{}{45*}
\noindent den sieben Perioden ausgerechnet hat, die fehlenden Beobachtungen zu ergänzen. Beim Polarstern gibt \textsc{Gauss} auf diesem Zettel nicht die Deklination selbst, sondern vermutlich ihre Differenz gegen \textsc{Bessels} Tafeln an; wenigstens kann die Abkürzung »B« kaum anders gedeutet werden. Auf kleinere Rechenfehler wurde die Reduktion der Beobachtungen nicht geprüft, weil eine solche Arbeit nur bei einer Neureduktion zweckmäßig wäre, die wegen des Fehlens der Originalbeobachtungen nur teilweise durchgeführt werden könnte; man sehe auch das weiter unten über die Notiz [5] Gesagte. Es wurden nur die am Schluss der Notiz \SourceUncertain{[2]}{[2,} aus dem Mittel der Beobachtungen abgeleiteten Werte für den »Ort des Pols«, wo nötig, verbessert; es sind dies die kursiv gesetzten Zahlen.

Die Eigenbewegung hat \textsc{Gauss} aus der Vergleichung seiner Beobachtungen mit \textsc{Bradley}, für \textit{b} Camelop. mit \textsc{Piazzi}, abgeleitet, wie die Nachrechnung ergibt. Die in den Notizen [1] und [2] angegebenen Deklinationen verstehen sich ohne Berücksichtigung dieser; die Notizen wurden daher durch Hinzufügung der Epoche ergänzt. Die Art der Bestimmung des Gewichts ergibt sich aus dem Brief von \textsc{Gauss} an \textsc{Bessel} vom 7. Dezember 1820, S. 329, 330.

In den Göttingischen Gelehrten Anzeigen vom 5. Juni 1820 (Werke VI, S. 431), wo \textsc{Gauss} den \textsc{Reichenbach}schen Kreis beschreibt, gibt er auch eine Zusammenstellung des Ortes des Pols aus der I. Periode; dort stellt er jedoch die Beobachtungen je eines einzelnen Tages, an dem der betreffende Stern in beiden Kulminationen beobachtet wurde, zusammen, übrigens ganz übereinstimmend mit den Aufzeichnungen im Beobachtungsbuch Pe, während in der Notiz [2] das Gesamtresultat für den Ort des Pols in jeder Periode für jeden Stern aufgeführt ist.

Die Notizen [3] und [4] geben die beobachteten Deklinationen der südlicheren Hauptsterne. Diese \SourceUncertain{fanden}{fänden} sich vollständig im Beobachtungsbuch Pe vor. Die zur Bestimmung der Deklinationen der südlicheren Sterne von \textsc{Gauss} benutzten Werte für den Ort des Pols sind: in der II. Periode \(38^0\,25'\,53\overset{\prime\prime}{,}58\), in der III. Periode \(321^0\,29'\,30\overset{\prime\prime}{,}78\), in der IV. Periode \(38^0\,25'\,53\overset{\prime\prime}{,}68\), in den übrigen Perioden wie in der Notiz [2] angegeben. Die Deklinationen in der Notiz [3] wären also um sehr kleine Größen zu verbessern. Die Eigenbewegung hat \textsc{Gauss} auch hier durch Vergleichung mit \textsc{Bradley} berechnet, und im Gegensatz zu den Notizen [1] und [2] sind in Notiz [3] die \textsc{Gauss}schen Deklinationen mit Rücksicht auf diese auf den Jahresanfang reduziert, gelten also nicht für die daneben gesetzte Epoche. Dies geschah, weil \textsc{Gauss} diese Werte in dem Brief an \textsc{Bessel} vom 11. März 1821, oben S. 332, so angibt; dort finden sich Schreibfehler bei Capella, \(\alpha^1\) und \(\alpha^2\) Librae sowie in den Vorzeichen der Eigenbewegung bei \(\alpha\) Cygni, \(\alpha\) Pegasi und \(\alpha\) Aquarii, die hier verbessert wurden. Die \textsc{Bessel}schen Örter von 1820 stehen nicht in der Nachlassnotiz, sondern sind aus den Angaben in dem Brief von \textsc{Bessel} an \textsc{Gauss} vom 19. April 1821, oben S. 333, und aus denen im vorgenannten Brief von \textsc{Gauss} an \textsc{Bessel} abgeleitet worden.

Zur Notiz [5], die ebenfalls aus dem Beobachtungsbuch Pe abgedruckt ist, vergleiche man die im Vorigen auf S. 333---338 abgedruckten Briefstellen. Als \textsc{Gauss} bemerkte, dass \textsc{Bessel} seine Deklinationen im Berliner Astronomischen Jahrbuch für 1825 südlicher als in seinem Brief vom 19. April 1821 angesetzt hatte, versuchte er, seine eigenen Deklinationen durch Bestimmung des Biegungsgliedes mit jenen in Übereinstimmung zu bringen und damit auch seine Polhöhe zu verbessern. Er berechnete den Ausdruck für das Biegungsglied für die Zirkumpolarsterne (Tafel 1, S. 348), hieraus die Verbesserung für den Ort des Pols in den sieben Perioden (Tafel 2, S. 349) und damit die Verbesserung der Deklinationen der südlicheren Sterne (Tafel 3, S. 349). Die letzteren bringt er zur Übereinstimmung mit den neuen \textsc{Bessel}schen Deklinationen im Berliner Astronomischen Jahrbuch für 1825, indem er die Biegung \(x\) durch Ausgleichung entsprechend bestimmt.

Die Formel \(x\sin(z+c)+y\cos(z+c)\) in der Tafel 1 gilt für südliche Kulmination bei östlicher Kreislage (ungerade Perioden) und für nördliche Kulmination bei westlicher Kreislage (gerade Perioden). In der entgegengesetzten Kreislage ist das zweite Glied negativ zu nehmen. Das Glied in \(x\) entspricht un-
\clearpage\SourceLeaf{361}\HistoricalHead{356}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\quad BEMERKUNGEN.}
\noindent gleicher Massenverteilung zwischen Objektiv- und Okularende, das in \(y\) einer solchen in der Richtung senkrecht dazu; das letztere wirkt stets in konstantem Sinn zur Kreisablesung. Für die Tafel 1 gelten die Ausdrücke
\[
\begin{aligned}
\text{Korrektion des Ortes des Pols} &= -\tfrac{1}{2}\,x(\sin z_1+\sin z_2)+\tfrac{1}{2}\,y(\cos z_1+\cos z_2),\\
\text{»}\qquad\quad\text{der Deklination}\qquad\; &= \phantom{-}\tfrac{1}{2}\,x(\sin z_1-\sin z_2)-\tfrac{1}{2}\,y(\cos z_1-\cos z_2),
\end{aligned}
\]
\noindent wobei \(z_1\) die Zenitdistanz in oberer und \(z_2\) in unterer Kulmination bedeutet. \textsc{Gauss} berechnet hieraus das Biegungsglied für den »Ort des Pols in den sieben Perioden« unter Vernachlässigung von \(y\), das »nur eine sehr kleine Größe sein kann« (vgl. den Brief an \textsc{Olbers} vom 3. Mai 1824, S. 340), und hieraus das für die Polhöhe. Die Koeffizienten der Größen \(x\) und \(y\) wurden nicht nachgeprüft.

In den Bedingungsgleichungen zur Bestimmung von \(x\) (Tafel 3) stehen die Differenzen »\textsc{Gauss} minus \textsc{Bessel}«, entsprechend den Zahlen von \textsc{Gauss} in der Notiz [3] und denen von \textsc{Bessel} im Berliner Jahrbuch für 1825; das Glied in \(x\) ist gleich
\[
-x\sin z\pm\text{Korrektion des Ortes des Pols.}
\]

Die Nachprüfung der Differenz »\textsc{Gauss} minus \textsc{Bessel}« ergab, dass vier Werte kleinere Schreibfehler enthalten, zum Teil entsprechend den Schreibfehlern in dem Brief an \textsc{Bessel} vom 11. März 1821; man findet nämlich für Capella \(0\overset{\prime\prime}{,}36\), für \(\alpha\) Lyrae \(1\overset{\prime\prime}{,}75\), für Pollux \(0\overset{\prime\prime}{,}71\) und für \(\alpha^2\) Librae \(2\overset{\prime\prime}{,}74\).

Auch führt die Auflösung der Bedingungsgleichungen, so wie sie in der Urschrift und im obigen Abdruck stehen, zur Normalgleichung
\[
0=636{,}251-407{,}489\,x
\]
\noindent und hiermit zu dem von dem \textsc{Gauss}schen wenig abweichenden Wert
\[
x=+1\overset{\prime\prime}{,}56.
\]

Außer kleineren Ungenauigkeiten ist der Wert von \(e\) bei \(\alpha\) Coronae mit umgekehrten Vorzeichen angesetzt.

Weitere Einzelheiten ergeben sich aus den abgedruckten Briefstellen, die zeigen, wie lebhaft der Meinungsaustausch zwischen \textsc{Gauss} und \textsc{Bessel} war. Der zuerst abgedruckte Brief vom Mai 1819 fällt noch in die Zeit vor der Aufstellung des \textsc{Reichenbach}schen Kreises, als \textsc{Gauss} noch am \textsc{Repsold}schen Kreis beobachtete. Die Werte des Indexfehlers in den sieben Perioden finden sich auch in dem Brief an \textsc{Bessel} vom 7. Dezember 1820 (S. 329), so, wie \textsc{Gauss} sie ohne Berücksichtigung der Biegung als definitiv angenommen haben dürfte, und übereinstimmend mit den Aufzeichnungen im Beobachtungsbuch Pe. Vorläufige Werte für die drei ersten Perioden, die sehr wenig abweichen, stehen in dem Brief an \textsc{Bessel} vom 12. Mai 1820 (S. 322).

Aus allem scheint hervorzugehen, dass die Angaben im Briefwechsel bis etwa zum Juni 1820 als vorläufige anzusehen sind; in dem Brief an \textsc{Bessel} vom 28. Juni entspricht der angegebene Indexfehler der I. und III. Periode dem endgültigen Wert, der der II. und IV. Periode weicht davon noch um einige Hundertstel Sekunden ab. Die Zahlen der folgenden Briefe und die in den abgedruckten Notizen dürften als die endgültigen anzusehen sein, immer abgesehen von der Biegung und abgesehen von kleineren Rechenfehlern.

Ein zweites Beobachtungsbuch Pf (28) ist zwar mit dem Titel »Resultate aus den Beobachtungen am \textsc{Reichenbach}schen Meridiankreise und Mittagsfernrohr« versehen, enthält jedoch außer ganz vereinzelten Aufzeichnungen über verschiedene Instrumente und einem Register der \textsc{Repsold}schen Uhr von 1820 Februar 21 bis März 19 nur noch eine Zusammenstellung der Indexfehler aus den einzelnen Sternen und den einzelnen Beobachtungstagen. Die hier angegebenen Werte weichen von den endgültigen (vgl. auch Werke VI, S. 431) um einige Hundertstel Sekunden ab und sind also, wie die im Briefwechsel vor dem Juni enthaltenen, als vorläufige anzusehen. Deutlich zeigt sich, dass der erste Teil der Zusammenstellung in diesem Buch,
\clearpage\SourceLeaf{362}\HistoricalHead{357}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREIS.}
\noindent der die drei ersten Perioden enthält, früher, etwa im Mai oder Anfang Juni 1820, der zweite, vielleicht mit Ausnahme der vierten Periode, viel später angefertigt worden ist; dies entspricht auch dem Brief an \textsc{Bessel} vom 7. Dezember 1820, in dem \textsc{Gauss} sagt, dass er längere Zeit nicht zur Reduktion der drei letzten Perioden kommen konnte. Die lange Unterbrechung ist eine Folge von \textsc{Gauss}' nun beginnenden Arbeiten zur Hannoverschen Gradmessung, die ihn auch nicht zur Fortsetzung und Veröffentlichung seiner Beobachtungen kommen ließen.

Außer in den beiden besprochenen Beobachtungsbüchern Pe und Pf und in dem sogleich zu besprechenden Buch Pc sind im Nachlass nur einzelne verstreute Notizen über \textsc{Gauss}' Beobachtungen mit den Fundamentalinstrumenten vorhanden. Über seine Beobachtungen mit dem \textsc{Repsold}schen Meridiankreis, aufgestellt im April 1818, und dem \textsc{Reichenbach}schen Passageinstrument, aufgestellt im September 1818, sind die Aufzeichnungen im Nachlass so lückenhaft und unzusammenhängend, dass davon nichts bearbeitet werden konnte. Es konnten darüber nur einige Stellen aus dem Briefwechsel abgedruckt werden. Näheres darüber ist aus dem Aufsatz über \textsc{Gauss}' astronomische Arbeiten Werke XI 2 zu ersehen.

\textit{Zu Abschnitt} [II.] »Über die Konstanten des \textsc{Reichenbach}schen Meridiankreises«.

Das Buch Pc (24), im Nachlassverzeichnis ursprünglich als »Tagebuch der Sternwarte III« bezeichnet, trägt den Titel »Beobachtungen am \textsc{Reichenbach}schen Kreise« und enthält Aufzeichnungen und Beobachtungen aus den Jahren 1846 bis 1851. Im hohen Alter machte \textsc{Gauss} nochmals eine lange, sich über 5 Jahre erstreckende Beobachtungsreihe mit dem Kreis. Die einleitenden Worte auf den ersten Seiten des Buches (Seite 351) zeigen, dass er nach 20-jähriger Unterbrechung seine wichtigsten Aufzeichnungen über den Kreis von neuem zusammenstellte und die Instrumentalkonstanten neu bestimmte. Die im Buch darauf folgenden Beobachtungen füllen über 20 Seiten. \textsc{Gauss} beobachtete jetzt nochmals fast alle früher beobachteten Hauptsterne --- mehrere davon 10- bis 20-mal und öfter --- und einige wenige andere Sterne. Auch schloss er den Neptun und einige neu entdeckte kleine Planeten an. Die Bestimmungen umfassen Rektaszension und Deklination; sie sind nicht vollständig reduziert und daher nicht abgedruckt. Die Planetenbeobachtungen hat \textsc{Gauss} jedoch veröffentlicht (Werke VI, S. 471---478). Eine Neureduktion aller dieser Beobachtungen dürfte durchführbar sein.

\begin{flushright}\textsc{Brendel}.\end{flushright}

\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{363}\NoSourceHead
\begin{center}
{\LARGE VERSCHIEDENES ZUR SPHÄRISCHEN UND\\ PRAKTISCHEN ASTRONOMIE.\par}
\vspace{1.5ex}
{\Large VERÖFFENTLICHUNGEN, NACHLASS UND\\ BRIEFWECHSEL.\par}
\vspace{1ex}
\rule{0.85\linewidth}{0.4pt}\\[0.3ex]
{\small [Sammlung von Hülfstafeln, herausgegeben im Jahr 1822 von H. C. \textsc{Schumacher};\\ neu herausgegeben und \textit{vermehrt} von G. H. L. \textsc{Warnstorff}, Altona 1845, S. 135 u. 127.]\par}
\vspace{-0.5ex}
\rule{0.85\linewidth}{0.4pt}
\end{center}

\begin{center}[1.]\end{center}

\begin{center}\{Tafel, um für eine bestimmte Polhöhe aus dem Stundenwinkel und der Deklination Azimut, Höhe und parallaktischen Winkel zu berechnen.\}\end{center}

\{Diese Tafel, deren Einrichtung auf einer freundlichen Mitteilung des Herrn Hofrat \textsc{Gauss} beruht, macht wegen der kurzen Rechnung das Einstellen eines Sterns mit \textit{einem} Fernrohr, das einen Azimutalkreis und einen Höhenquadranten hat, \textit{fast} ebenso leicht wie ihre Einstellung mit einem parallaktisch aufgestellten Fernrohr. Sie ist hier als Beispiel für die Polhöhe von Altona gegeben.

Das Argument ist der Stundenwinkel in Zeit, und sie ist von Minute zu Minute von \(0^{\mathrm{h}}\) bis \(6^{\mathrm{h}}\) berechnet, was, wie nachher gezeigt wird, jedem Bedürfnis genügt. Sie enthält 5 Spalten, die mit \(A\), \(B\), \(\log C\), \(\log D\) und \(\log E\) bezeichnet werden, von denen die 5\,te übrigens von selbst (abgesehen von der möglichen Abweichung der letzten Ziffer um eine Einheit) aus der 3\,ten und 4\,ten folgt, da \(C=DE\). Die Absicht ist eigentlich nicht, dass man interpolieren solle, sondern zunächst nur, dass man jeden Stern, da man
\clearpage\SourceLeaf{364}\HistoricalHead{359}{R}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. HILFSTAFELN.}
\noindent erfährt, wo der Stern für jede volle Minute steht, leicht finden könne, und so hätte man sich auch damit begnügen können, die Tafel von 5 zu 5 Minuten zu berechnen. Ist sie indessen, wie hier, für jede Minute berechnet, so kann man sie auch für besondere Zwecke, z. B. wenn der Refraktionseinfluss auf Kreismikrometerbeobachtungen berechnet werden soll, mit Interpolation gebrauchen, was immer noch bequem genug geht.

Bei ihrer Berechnung sind folgende Formeln zugrunde gelegt, in denen \(t\) den Stundenwinkel, \(\varphi\) die Polhöhe bezeichnet.
\begin{flalign*}
&\text{1)} & \sin\varphi\,.\,\mathrm{tg}\,t &= \mathrm{tg}\,A &&\\
&\text{2)} & \mathrm{cotg}\,\varphi\,.\cos t &= \mathrm{tg}\,B &&\\
&\text{3)} & \sin B\,.\,\mathrm{tg}\,t &= \mathrm{cotg}\,\varphi\,.\sin A=E. &&
\end{flalign*}
Man berechnet durch die Formeln (1) und (2) die Winkel \(A\) und \(B\), dann aus \textls[120]{einer} der beiden Formeln (3) \(E\), wobei dann, indem man
\[
E=\mathrm{tg}\,\theta
\]
\noindent setzt,
\[
\begin{gathered}
C=\sin\theta\\
D=\cos\theta
\end{gathered}
\]
\noindent wird.

Der Gebrauch dieser Tafel ist folgender: Man rechnet Azimut und Stundenwinkel vom Südpunkt aus nach der Seite hin, wo der Stern steht. Beide können also nicht über \(180^0\) wachsen. Bezeichnet man dann die Deklination mit \(\delta\), die Höhe mit \(h\), so ist
\begin{flalign*}
&\text{1)} & C\,.\,\mathrm{tg}\,(B+\delta) &= \mathrm{tg}\,u\qquad\qquad\text{Azimut}\;=A+u &&\\
&\text{2)} & D\,.\sin(B+\delta) &= \sin h. &&
\end{flalign*}
Auf einem so kurzen und bequemen Weg lässt sich das, was man gewöhnlich sucht, aus dieser Tafel finden. Ist die Höhe sehr groß, was aber beim Gebrauch selten vorkommt, so erhält man sie genauer aus
\begin{flalign*}
&\text{3)} & \frac{\sin u}{E} &= \mathrm{tg}\,h. &&
\end{flalign*}
\noindent Für den parallaktischen Winkel \((=p)\) hat man
\begin{flalign*}
&\text{4)} & \frac{E}{\cos(B+\delta)} &= \mathrm{tg}\,p. &&
\end{flalign*}
\noindent Wenn man (wie bei Refraktionsrechnungen) das Azimut \textls[120]{nicht} nötig hat, wohl aber \(p\), also die Formel (1) entfällt, so kann man zur genaueren Be-
\clearpage\SourceLeaf{365}\HistoricalHead{360}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE.\ \ VERÖFFENTLICHUNGEN.}
\noindent rechnung von \(h\) auch

\noindent\hspace*{2em}5)\hfill\(\cos p\,.\,\mathrm{tg}\,(B+\delta)=\mathrm{tg}\,h\)\hfill\null

\noindent anwenden.

Für die Werte von \(t\) über 6 Stunden hinaus hat man nur zu beachten, dass, wie zu
\begin{center}
\begin{tabular}{r@{\quad}l@{\ }l@{\ }l@{\ }l@{\ }l}
\(t<6^{\mathrm{h}}\) gehören: & \(A\), & \(B\), & \(C\), & \(D\), & \(E\)\\
zu \(12^{\mathrm{h}}-t\) gehören wird: & \(180^0-A\), & \(-B\), & \(C\), & \(D\), & \(E\),
\end{tabular}
\end{center}
\noindent d.\ h. statt \(A\) nimmt man das Komplement zu \(180^0\), \(B\) setzt man nur negativ, und \(C\), \(D\), \(E\) bleiben unverändert.

Ebenso leicht kann man mithilfe dieser Tafel die umgekehrte Aufgabe lösen, wenn Azimut und Höhe gegeben sind und Stundenwinkel und Deklination gesucht werden. Das Argument ist dann nicht wie vorher der Stundenwinkel, sondern das in \textls[120]{Zeit verwandelte Azimut}. Mit diesem Argument nimmt man, wie vorher, \(A\), \(B\), \(\log C\), \(\log D\), \(\log E\). Dann ist
\begin{alignat*}{2}
C\,.\,\mathrm{tg}\,(h-B)&=\mathrm{tg}\,u &\qquad\qquad\qquad t&=A-u\\
D\,.\,\sin\,(h-B)&=\sin\delta &&
\end{alignat*}
\noindent oder für sehr große Deklinationen
\[
\frac{\sin u}{E}=\mathrm{tg}\,\delta.
\]
\noindent [Es folgt die Tafel für die Polhöhe von Altona\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Im Nachlass (Lb 1) befindet sich eine ebensolche Tafel für die Polhöhe von Göttingen.]}\endgroup.]\}

\bigskip
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{de-native-365b}{}\HistoricalHead{360}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE.\ \ VERÖFFENTLICHUNGEN.}
\begin{center}
[2.]

\textls[120]{Methode, die Breite aus dem Mittel mehrerer von der Kulmination entfernter Zenitdistanzen eines Sterns zu finden.}

(Mitteilung des Herrn Hofrats \textsc{Gauss}.)
\end{center}

1) Man nimmt das Mittel der Uhrzeiten der Reihe und zieht (ohne Rücksicht auf das Vorzeichen) jede einzelne Uhrzeit davon ab. So erhält man die Differenzen
\[
{}^{1}\tau,\ {}^{2}\tau,\ {}^{3}\tau,\ \ldots\ {}^{n}\tau
\]
\noindent wobei \(n\) die Anzahl der Beobachtungen ist.
\clearpage\SourceLeaf{366}\HistoricalHead{361}{R}{HILFSTAFELN.}\HistoricalFoot{XI1.}{46}
\noindent 2) Mit diesen \(\tau\) nimmt man die Zahlen \(m\left[=\frac{2\sin\frac12\tau^2}{\sin1^{\prime\prime}}\right]\) aus der Tafel pag. 39 [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Auf dieser und den folgenden Seiten der \textsc{Warnstorff}schen Hilfstafeln sind die Größen \(\frac{2\sin\frac12t^2}{\sin1^{\prime\prime}}\) und \(\frac{2\sin\frac12t^4}{\sin1^{\prime\prime}}\) gegeben.]}\endgroup]
\begin{center}mit \({}^1\tau,\ {}^2\tau,\ {}^3\tau,\ \ldots\ {}^n\tau\)\\
die Zahl \({}^1m,\ {}^2m,\ {}^3m,\ \ldots\ {}^nm.\)\end{center}
\noindent Dann ist
\[
\frac{1}{n}\,({}^1m+{}^2m+{}^3m+\cdots+{}^nm)=M.
\]
3) Wird ein Stern beobachtet und bedeutet \(v\) die tägliche Voreilung der Uhr gegenüber der Sternzeit (geht die Uhr nach, so nimmt man \(v\) negativ), so sucht man mit
\[
\left(1-\frac{2v}{86\,400+v}\right)M
\]
\noindent aus den Zahlen \(m\) der Tafel pag. 39 das zugehörige Argument \(=T\).

4) Man rechnet das Mittel der Uhrzeiten der Reihe in Sternzeit \((=S)\) um; dann ist, wenn \(A\) die Rektaszension des Sterns bedeutet,
\[
\begin{gathered}
S-(A+T)=t\\
S-(A-T)=t'.
\end{gathered}
\]
5) Man berechne darauf mit \(t,\ t'\) und der angenommenen Breite \((=\varphi)\) die Zenitdistanzen \(z,\ z'\) aus den Formeln
\[
\begin{aligned}
\mathrm{tg}\,\theta&=\cos t\,.\,\mathrm{cotg}\,\delta, &\qquad \mathrm{tg}\,\theta'&=\cos t'\,.\,\mathrm{cotg}\,\delta,\\
\cos z&=\frac{\sin\delta}{\cos\theta}\cdot\sin\,(\varphi+\theta), &\qquad \cos z'&=\frac{\sin\delta}{\cos\theta'}\cdot\sin\,(\varphi+\theta').
\end{aligned}
\]
Bedeutet nun \(Z\) das Mittel der beobachteten Zenitdistanzen (\(+\) Refraktion), so ist bei Beobachtungen des Nordsterns, wenn die angenommene Breite bis auf ein paar Sekunden richtig war, die Verbesserung der angenommenen Breite, die die beobachteten Zenitdistanzen ergeben, unmittelbar
\[
d\varphi=\tfrac12\,(z+z')-Z.
\]
6) Entfernt sich die angenommene Breite bei Beobachtungen des Nordsterns weiter von der aus den Beobachtungen abgeleiteten, so muss man, wie überhaupt bei Sternen, die weiter vom Pol abstehen, mit Logarithmen von 5 Dezimalstellen die Größen \(A,\ B\) berechnen:
\clearpage\SourceLeaf{367}\HistoricalHead{362}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. VERÖFFENTLICHUNGEN.}
\[
A=\frac{\sin\delta}{\cos\theta}\,\frac{\cos(\varphi+\theta)}{\sin z},\qquad B=\frac{\sin\delta}{\cos\theta'}\,\frac{\cos(\varphi+\theta')}{\sin z'},
\]
\noindent wobei man \(\frac{\sin\delta}{\cos\theta}\), \(\frac{\sin\delta}{\cos\theta'}\) bereits aus den vorigen Rechnungen hat, oder
\[
A=\mathrm{cotg}\,z\,.\,\mathrm{cotg}\,(\varphi+\theta),\qquad B=\mathrm{cotg}\,z'\,.\,\mathrm{cotg}\,(\varphi+\theta')
\]
\noindent oder schließlich
\[
\tfrac{1}{2}\,(A+B)=\frac{\cos\varphi\,.\,\sin\delta}{\sin Z}-\frac{\sin\varphi\cos\delta}{\sin Z}\cos\tfrac{1}{2}\,(t+t').
\]
\noindent Dann ist
\[
d\varphi=\frac{\tfrac{1}{2}\,(z+z')-Z}{\tfrac{1}{2}\,(A+B)}.
\]
\noindent Bei der Sonne wäre
\begin{center}
\(v\) . . . Voreilung der Uhr gegenüber der wahren Sonnenzeit.\\
\begin{tabular}{@{}l@{\quad}l@{}}
(Mittel der Uhrzeiten \(+\,T\)) & in wahre Zeit umgerechnet \(=t\)\\
(Mittel der Uhrzeiten \(-\,T\)) & in wahre Zeit umgerechnet \(=t'\).
\end{tabular}
\end{center}

\bigskip
\begin{center}BEMERKUNGEN ZU DEN NOTIZEN [1] UND [2].\end{center}
\begingroup\small
\textsc{Schumacher} hat eine größere Reihe von »\textit{Hülfstafeln}« herausgegeben, nämlich

1) \textit{Hülfstafeln zu Zeit- und Breitenbestimmungen,} 1820, in denen die weiter unten abgedruckten »\textit{Tafeln zur Berechnung der Aberration, Präcession, Lunar- und Solarnutation}« von \textsc{Gauss} enthalten sind.

2) \textit{Sammlung von Hülfstafeln,} Heft I (1822), Heft II (1825). Das erste Heft enthält die Refraktionstafeln von \textsc{Gauss} (Werke VI, S. 185).

3) \textit{Astronomische Hülfstafeln für 1821 bis 1829} (9 Bände).

Die von \textsc{Warnstorff} im Jahre 1845 veranstaltete Tafelsammlung wird von ihm als eine neue Ausgabe der »\textit{Sammlung von Hülfstafeln, herausgegeben im Jahre 1822 von H. C. Schumacher}« bezeichnet. Der Verfasser sagt in der Vorrede: »Bei dieser Arbeit hat Herr Konferenzrat \textsc{Schumacher} mich mit Rat und Tat unterstützt. Nicht weniger verdankt die Sammlung der bereitwilligen Güte des \SourceUncertain{Herrn}{Herm} Hofrats \textsc{Gauss}, von dem mehrere Mitteilungen herrühren und der mir erlaubte, ihm das ganze Werk vor dem Druck zur Durchsicht vorzulegen . . . . . . Diese zweite Ausgabe unterscheidet sich nach. Inhalt und Form wesentlich von der früheren.«

In der Tat enthält die neue Ausgabe nicht die Refraktionstafeln von \textsc{Gauss}; dagegen findet man darin das vorstehend Abgedruckte sowie die in Werke VI, S. 166 abgedruckte »\textit{Tafel für die Mittagsverbesserung}« aus der Monatlichen Korrespondenz (\SourceUncertain{April}{Apnl} 1811), die \textit{Tafeln zur Höhenbestimmung aus Barometerbeobachtungen} (Werke IX, S. 456) aus dem Berliner Astronomischen Jahrbuch für 1818 und schließlich die weiter unten unter »Varia« abgedruckte »\textit{Interpolationsmethode}«.

Im Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} ist in der Zeit von September 1844 bis Februar 1845 sehr häufig von der \textsc{Warnstorff}schen Ausgabe die Rede, da \textsc{Schumacher} hierzu sehr weitgehend \textsc{Gauss}' Rat in Anspruch nahm.

\hfill\textsc{Brendel}.\par
\endgroup
\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{368}\HistoricalHead{363}{R}{REDUKTION VON ZIRKUMMERIDIANHÖHEN.}\HistoricalFoot{}{46*}
\vspace*{8\baselineskip}
\begin{center}[3.]\\[.3\baselineskip]{\large [ÜBER DIE REDUKTION VON ZIRKUMMERIDIANHÖHEN.]}\end{center}
\noindent\rule{\textwidth}{.4pt}
\begin{center}\small [Handschriftliche Eintragung in \textsc{Gauss} Exemplar von \textsc{Bode}, \textit{Astronomisches Jahrbuch} für 1817.]\end{center}
\noindent\rule{\textwidth}{.4pt}
\begin{center}{\large [I.] \textls[120]{Einfachste Methode, die Reduktion der Zirkummeridianhöhen in Reihen aufzulösen.}}\end{center}
\noindent\hspace*{\parindent}[\(\zeta=\) Zenitdistanz im Meridian,\\
\(\zeta+x=\)\hspace{4em}»\hspace{4em}, zugehörig zum Stundenwinkel \(h\),]
\[
\cos(\zeta+x)=\cos\zeta-2\sin\tfrac{1}{2}h^2\,.\cos\varphi\,.\cos\delta=\cos\zeta-B.
\]
Es sei
\[
x=Bu'+BBu''+B^3u'''+\text{etc.},
\]
\noindent so wird, insofern man bloß \(B\) als veränderlich betrachtet,
\[
\frac{dx}{dB}=u'+2Bu''+3BBu'''+4B^3u^{\mathrm{IV}}+\text{etc.}
\]
\noindent Nun ist
\[
\frac{d\cos(\zeta+x)}{dB}=-\sin(\zeta+x)\cdot\frac{dx}{dB}=-1.
\]
\noindent Also
\[
\frac{dx}{dB}=\frac{1}{{\surd}(1-(\cos\zeta-B)^2)}=\frac{1}{\sin\zeta}\left(1+\frac{2\cos\zeta}{\sin\zeta^2}B-\frac{BB}{\sin\zeta^2}\right)^{-\frac{1}{2}}.
\]
\noindent [Die Entwicklung nach Potenzen von \(B\) ergibt]
\[
\left[\frac{dx}{dB}\right]=\frac{1}{\sin\zeta}-\frac{\cos\zeta}{\sin\zeta^3}B+\left(\frac{1}{2\sin\zeta^3}+\frac{3\cos\zeta^2}{2\sin\zeta^5}\right)BB-\left(\frac{3\cos\zeta}{2\sin\zeta^5}+\frac{5\cos\zeta^3}{2\sin\zeta^7}\right)B^3
\]
\[
+\left(\frac{3}{8\sin\zeta^5}+\frac{15\cos\zeta^2}{4\sin\zeta^7}+\frac{35\cos\zeta^4}{8\sin\zeta^9}\right)B^4+\text{etc.}
\]
\[
\Bigg[+(-1)^n\,\frac{1.3.5\ldots(2n-1)}{1.2.3\ldots n}\Bigg\{\frac{\cos\zeta^n}{\sin\zeta^{n+1}}+\frac{n(n-1)}{2(2n-1)}\,\frac{\cos\zeta^{n-2}}{\sin\zeta^{n-1}}
\]
\[
\hspace*{10em}+\frac{n(n-1)(n-2)(n-3)}{2.4(2n-1)(2n-3)}\,\frac{\cos\zeta^{n-4}}{\sin\zeta^{n-3}}+\cdots\Bigg\}B^n+\cdots\Bigg].
\]
\clearpage\SourceLeaf{369}\HistoricalHead{364}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. NACHLASS.}
Folglich [, wenn man] \(\frac{B}{\sin\zeta}=C\) [setzt,]
{\small \begin{align*}
x={}&C-\tfrac{1}{2}\,\mathrm{cotg}\,\zeta\,.\,CC+(\tfrac{1}{2}\,\mathrm{cotg}\,\zeta^2+\tfrac{1}{6})\,C^3-(\tfrac{5}{8}\,\mathrm{cotg}\,\zeta^3+\tfrac{3}{8}\,\mathrm{cotg}\,\zeta)\,C^4\\
&+(\tfrac{7}{8}\,\mathrm{cotg}\,\zeta^4+\tfrac{3}{4}\,\mathrm{cotg}\,\zeta^2+\tfrac{3}{40})\,C^5-(\tfrac{21}{16}\,\mathrm{cotg}\,\zeta^5+\tfrac{35}{24}\,\mathrm{cotg}\,\zeta^3+\tfrac{5}{12}\,\mathrm{cotg}\,\zeta)\,C^6\\
&+(\tfrac{33}{16}\,\mathrm{cotg}\,\zeta^6+\tfrac{45}{16}\,\mathrm{cotg}\,\zeta^4+\tfrac{15}{16}\,\mathrm{cotg}\,\zeta^2+\tfrac{5}{112})\,C^7+\cdots\\
&-(-1)^n\,\frac{1.3.5\ldots(2n-3)}{1.2.3\ldots n}\Bigl(\mathrm{cotg}\,\zeta^{n-1}+\frac{(n-1)\,(n-2)}{2\,(2n-3)}\,\mathrm{cotg}\,\zeta^{n-3}\\
&\hspace{14em}+\frac{(n-1)\,(n-2)\,(n-3)\,(n-4)}{2\,.\,4\,(2n-3)\,(2n-5)}\,\mathrm{cotg}\,\zeta^{n-5}+\cdots\Bigr)\,C^n\pm\cdots
\end{align*}}
\begin{center}\rule{8em}{0.4pt}\end{center}

[II.] Allgemein [folgt aus der Gleichung
\[
\cos z=\sin\varphi\,\sin\delta+\cos\varphi\,\cos\delta\,\cos h
\]
\noindent wenn] \(\sin\tfrac{1}{2}\,\delta h=\eta\) und \(\Bigl[\frac{dz}{dh}=\Bigr]\,\frac{\cos\varphi\,\cos\delta\,\sin h}{\sin z}=M\) gesetzt [wird, durch Entwicklung nach Potenzen von \(\eta\):]
\begin{align*}
\delta z={}&M\delta h+(2M\,\mathrm{cotg}\,h-2MM\,\mathrm{cotg}\,z)\,\eta\eta\\
&+(-\tfrac{4}{3}M-4MM\,\mathrm{cotg}\,h\,\mathrm{cotg}\,z+\tfrac{4}{3}M^3(1+3\,\mathrm{cotg}\,z^2))\,\eta^3\\
&+(2MM\,\mathrm{cotg}\,z\,(1-\mathrm{cotg}\,h^2)+4\,M^3\,\mathrm{cotg}\,h\,(1+3\,\mathrm{cotg}\,z^2)\\
&\hspace{16em}-M^4\,\mathrm{cotg}\,z\,(6+10\,\mathrm{cotg}\,z^2))\,\eta^4+\cdots
\end{align*}
\begin{center}\rule{8em}{0.4pt}\end{center}

\begin{center}\rule{\linewidth}{0.4pt}\\[2pt]{\small [Handschriftliche Eintragung in \textsc{Gauss}' Exemplar von \textsc{Lalande}, \textit{Tables de Logarithmes}.]}\\[-4pt]\rule{\linewidth}{0.4pt}\end{center}

\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{\qquad}r@{\enspace}l@{}}
[III.] & \(a\) & Höhe nahe der Kulmination\\
 & \(a+x\) & Höhe in der Kulmination\\
 & \(\delta\) & Deklination\\
 & \(\varphi\) & Polhöhe \(=90^0+\delta-a-x\)\\
 & [\(h\) & Stundenwinkel.
\end{tabular}

Bildet man die Differenz der beiden Gleichungen
\begin{align*}
\sin a&=\sin\varphi\,\sin\delta+\cos\varphi\,\cos\delta\,\cos h,\\
\sin(a+x)&=\sin\varphi\,\sin\delta+\cos\varphi\,\cos\delta,
\end{align*}
\noindent so wird]
\clearpage\SourceLeaf{370}\HistoricalHead{365}{R}{ZIRKUMMERIDIANHÖHEN.\quad DAUER DER DÄMMERUNG.}
\[
\sin\tfrac{1}{2}x=\frac{\cos\delta\cos\varphi\sin\frac{1}{2}h^2}{\cos(a+\frac{1}{2}x)},
\]
\noindent[und setzt man] \(h\) in Sek[unden] Zeit \(=n\),

\noindent[so folgt sehr angenähert:]
\[
x=\frac{112{,}5\,n^2\cos\delta\cos\varphi}{206\,265^2\sin(\varphi-\delta)}\cdot\frac{\sqrt[3]{\sec\frac{1}{2}x}}{\sqrt[3]{\sec\frac{1}{2}h^2}}\cdot\frac{\sin(\varphi-\delta)}{\sin(\varphi-\delta+\frac{1}{2}x)}.
\]

\vspace{4\baselineskip}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\hypertarget{de-native-370b}{}\HistoricalHead{365}{R}{ZIRKUMMERIDIANHÖHEN.\quad DAUER DER DÄMMERUNG.}
\begin{center}
[4.]

\rule{.25\textwidth}{.4pt}\\
{\small [Einzelne Zettel, Lc 1.]}\\
\rule{.25\textwidth}{.4pt}
\end{center}

\begin{center}\textls[120]{Kleinste Zwischenzeit zwischen den Durchgängen durch zwei gegebene Almukantarate, rein analytisch.}\end{center}

Höhen \(a=A+\alpha\), \(a'=A-\alpha\)

Stundenwinkel \(h=H-\varepsilon\), \(h'=H+\varepsilon\)

Polhöhe \(\varphi\)

Deklination \(\delta\).

[Es wird für eine gegebene Polhöhe \(\varphi\) die Deklination \(\delta\) gesucht, für die die genannte Zwischenzeit \(h'-h=2\varepsilon\) möglichst klein ist.]
\begin{flalign*}
\text{1)}&& \sin a&=\sin\varphi\sin\delta+\cos\varphi\cos\delta\cos h&&\\
\text{2)}&& \sin a'&=\sin\varphi\sin\delta+\cos\varphi\cos\delta\cos h'&&
\end{flalign*}
\noindent Bedingung des Minimums \(\frac{d(h'-h)}{d\delta}=0\), oder \(\frac{dh}{d\delta}=\frac{dh'}{d\delta}\), also
\begin{flalign*}
\text{3)}&& \frac{\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h}{\sin h}&=\frac{\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h'}{\sin h'}.&&
\end{flalign*}

Es werde noch gesetzt
\begin{flalign*}
\text{4)}&& F\cos a&=\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h&&\\
\text{5)}&& G\cos a&=\hphantom{\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h}\llap{$\cos\varphi\sin h$}&&\\
\text{6)}&& F'\cos a'&=\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h'&&\\
\text{7)}&& G'\cos a'&=\hphantom{\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h'}\llap{$\cos\varphi\sin h'$}.&&
\end{flalign*}
\noindent Durch Quadrieren der Gleichungen 1), 4), 5) und Addieren folgt
\[
FF+GG=1,
\]
\clearpage\SourceLeaf{371}\HistoricalHead{366}{L}{SHÄRISCHE UND PRAKTISCHE ASTRONOMIE. NACHLASS.}
\noindent und ebenso erhält man aus 2), 6), 7)
\[
F'F'+G'G'=1.
\]
\noindent Die Gleichung 3) ergibt \(\frac{F}{G}=\frac{F'}{G'}\). Hieraus folgt, dass entweder \(F'=F\), \(G'=G\) oder \(F'=-F\), \(G'=-G\) sein muss, was somit zwei verschiedene Arten ergibt, den Gleichungen 1), 2), 3) zu genügen.

\begin{center}\textls[120]{Erste Lösung}: \(F'=F\), \(G'=G\).\end{center}

Man bemerke zuerst, dass nach 5) und 7) die Größen \(\sin h\), \(\sin h'\) gleiche Vorzeichen haben, oder dass die Durchgänge durch die beiden Almukantarate auf ein und derselben Seite des Meridians stattfinden müssen, sofern \(a\) und \(a'\) immer zwischen den Grenzen \(-90^0\) und \(+90^0\) liegen. Führt man jetzt in den Gleichungen 1), 2); 4), 6); 5), 7) anstelle von \(a\), \(a'\), \(h\), \(h'\) die Größen \(A\), \(\alpha\), \(H\), \(\varepsilon\) ein, so ergibt die jeweilige Addition und Subtraktion je zweier
\[
\begin{array}{@{}r@{\qquad}r@{\;=\;}l@{}}
\text{8)} & \sin A\cos\alpha & \sin\varphi\sin\delta+\cos\varphi\cos\delta\cos H\cos\varepsilon\\
\text{9)} & \cos A\sin\alpha & \phantom{\sin\varphi\sin\delta+{}}\cos\varphi\cos\delta\sin H\sin\varepsilon\\
\text{10)} & F\cos A\cos\alpha & \sin\varphi\cos\delta-\cos\varphi\sin\delta\cos H\cos\varepsilon\\
\text{11)} & F\sin A\sin\alpha & \phantom{\sin\varphi\cos\delta-{}}\cos\varphi\sin\delta\sin H\sin\varepsilon\\
\text{12)} & G\cos A\cos\alpha & \cos\varphi\sin H\cos\varepsilon\\
\text{13)} & G\sin A\sin\alpha & \cos\varphi\cos H\sin\varepsilon.
\end{array}
\]

Hieraus folgt mittels \(10)\times13)-11)\times12)\)
\[
\cos\varphi\sin\varphi\cos\delta\cos H\sin\varepsilon-\cos\varphi^2\sin\delta\cos\varepsilon\sin\varepsilon=0
\]
\noindent oder
\[
\begin{array}{@{}r@{\qquad}r@{\;=\;}l@{}}
\text{14)} & \tan\!\mathrm{g}\,\varphi\cos H & \tan\!\mathrm{g}\,\delta\cos\varepsilon.
\end{array}
\]
\noindent Aus \(9)^2+11)^2+13)^2\) folgt \(\sin\alpha^2=\cos\varphi^2\sin\varepsilon^2\) oder
\[
\begin{array}{@{}r@{\qquad}r@{\;=\;}l@{}}
\text{15)} & \sin\alpha & \pm\cos\varphi\sin\varepsilon,
\end{array}
\]
\noindent hiermit aus 9), 11), 12), 13)
\[
\begin{array}{@{}r@{\qquad}r@{\;=\;}l@{}}
\text{16)} & \cos\;A & \pm\cos\delta\sin H\\
\text{17)} & F\sin A & \pm\sin\delta\sin H\qquad\text{unnötig}\\[1ex]
\text{18)} & G\cos\alpha & \pm\dfrac{\cos\varphi\cos\varepsilon}{\cos\delta}\\[2ex]
\text{19)} & G\sin A & \pm\cos H
\end{array}
\]
\clearpage\SourceLeaf{372}\HistoricalHead{367}{R}{\SourceUncertain{DAUER}{DAÜER} DER DÄMMERUNG.}
\noindent und aus 18), 19)
\begin{flalign*}
&\text{20)}&\cos a\cos H\cos\delta&=\sin A\cos\varphi\cos\varepsilon&&
\end{flalign*}
\noindent und mit 14) verbunden
\begin{flalign*}
&\text{21)}&\cos a\sin\delta&=\sin A\sin\varphi.&&
\end{flalign*}
\noindent Die Gleichungen 15), 16), 21) enthalten die Lösung der Aufgabe [, indem \(\varepsilon\) aus 15), \(\delta\) aus 21) und sodann \(H\) aus 16) folgt, Letzteres schärfer und eindeutig aus 14)].

\begin{center}\textls[120]{Zweite Lösung}: \(F'=-F\), \(G'=-G\).\end{center}
Hier werden gemäß Gl[eichungen] 5) u[nd] 7) die Durchgänge auf entgegengesetzten Seiten des Meridians liegen. Die Gleichungen 1), 2), 4)—7) erhalten hier folgende Gestalt
\begin{flalign*}
&\text{22)}&\sin A\cos a&=\phantom{-}\sin\varphi\sin\delta+\cos\varphi\cos\delta\cos H\cos\varepsilon&&\\
&\text{23)}&\cos A\sin a&=\hphantom{-\sin\varphi\sin\delta+{}}\cos\varphi\cos\delta\sin H\sin\varepsilon&&\\
&\text{24)}&F\sin A\sin a&=-\sin\varphi\cos\delta+\cos\varphi\sin\delta\cos H\cos\varepsilon&&\\
&\text{25)}&F\cos A\cos a&=\hphantom{-\sin\varphi\cos\delta}-\cos\varphi\sin\delta\sin H\sin\varepsilon&&\\
&\text{26)}&G\sin A\sin a&=\hphantom{-\sin\varphi\cos\delta}-\cos\varphi\sin H\cos\varepsilon&&\\
&\text{27)}&G\cos A\cos a&=\hphantom{-\sin\varphi\cos\delta}-\cos\varphi\cos H\sin\varepsilon.&&
\end{flalign*}
Hiernach mittels 24)~\(\times\)~27)~\(-\)~25)~\(\times\)~26)
\[
0=\cos\varphi\sin\varphi\cos\delta\cos H\sin\varepsilon-\cos\varphi^2\sin\delta\cos\varepsilon\sin\varepsilon
\]
\noindent oder
\begin{flalign*}
&\text{27[a])}&\operatorname{tang}\varphi\cos H&=\operatorname{tang}\delta\cos\varepsilon.&&
\end{flalign*}
Ferner aus 23)\(^2+{}\)25)\(^2+{}\)27)\(^2\): \(\cos A^2=\cos\varphi^2\sin\varepsilon^2\) oder
\begin{flalign*}
&\text{28)}&\cos A&=\pm\cos\varphi\sin\varepsilon&&
\end{flalign*}
\noindent und durch Verbindung mit 23), 25), 27):
\begin{flalign*}
&\text{29)}&\sin a&=\pm\cos\delta\sin H&&\\
&\text{30)}&F\cos a&=\pm\sin\delta\sin H&&\\
&\text{31)}&G\cos a&=\pm\cos H&&\\
&\text{32)}&G\sin A&=\pm\tfrac{\cos\varphi\cos\varepsilon}{\cos\delta}.&&
\end{flalign*}
\noindent Dann aus 31) u[nd] 32)
\clearpage\SourceLeaf{373}\HistoricalHead{368}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. NACHLASS.}
\noindent\hspace*{\parindent}33)\hfill\(\cos a\cos\varphi\cos\varepsilon=\sin A\cos H\cos\delta\)\hfill\mbox{}

\noindent und mit 27[a]) verbunden:

\noindent\hspace*{\parindent}34)\hfill\(\cos a\sin\varphi=\sin A\sin\delta\)\hfill\mbox{}

\noindent wobei 28), 29) u[nd] 34) alles zur Lösung Gehörige enthalten.

Übrigens müssen für die erste Lösung in 15)—19) entweder nur die oberen oder nur die unteren [Vorzeichen] gewählt werden, und ebenso für die zweite Lösung in den Gleichungen 28)—32).

\begin{center}\rule{4.5em}{0.4pt}\end{center}

Durch geometrische Betrachtungen erhält man die Lösung am elegantesten, wenn man die Konstruktion auf einer Himmelskugel vornimmt, auf der die Sterne fest sind und das Zenit beweglich ist. Anstelle der vorgeschriebenen Höhen \(a\), \(a'\) verwendet man lieber die Zenitdistanzen \(90^0-a=t\), \(90^0-a'=t'\). Man betrachte auf jener Kugelfläche das Viereck, in dem \(PZ=PZ'=90^0-\varphi\), \(SZ=t\), \(SZ'=t'\) ist. Bei diesen vorgeschriebenen Größen der Seiten kann das

\begin{center}
\GaussFigure{g-045}{\begin{tikzpicture}[scale=0.8,line width=1.1pt]
\coordinate (P1) at (3.78,3.25);
\coordinate (Z1) at (2.0,0.6);
\coordinate (Za) at (6.5,1.6);
\coordinate (S1) at (4.9,2.25);
\draw (Z1) to[bend left=15] (P1);
\draw (P1) to[bend left=18] (Za);
\draw (Z1) to[bend left=15] (S1);
\draw (S1) to[bend left=10] (Za);
\node[above] at (P1) {\(P\)};
\node[below] at (Z1) {\(Z\)};
\node[below right] at (Za) {\(Z'\)};
\node[below] at (S1) {\(S\)};
\coordinate (P2) at (11.5,3.25);
\coordinate (Z2) at (10.15,0.45);
\coordinate (Zb) at (12.4,0.4);
\coordinate (S2) at (13.6,1.05);
\draw (Z2) to[bend left=15] (P2);
\draw (P2) to[bend left=18] (Zb);
\draw (Z2) to[bend left=15] (S2);
\draw (S2) to[bend right=5] (Zb);
\node[above] at (P2) {\(P\)};
\node[below] at (Z2) {\(Z\)};
\node[below] at (Zb) {\(Z'\)};
\node[right] at (S2) {\(S\)};
\end{tikzpicture}}
\end{center}

\noindent Viereck durch Verschiebung unendlich viele verschiedene Gestalten annehmen, jedoch so, dass \(ZZ'\) nicht größer als \(t+t'\) und nicht kleiner als \(t-t'\) werden kann. Zugleich kann aber \(ZZ'\) nicht größer als \(2\,(90^0-\varphi)\) werden. Ist \(t+t'<2\,(90^0-\varphi)\), so sind beide Formen (\(ZZ'=t-t'\) und \(ZZ'=t+t'\)) möglich, und die dabei auftretenden Werte des Winkels \(P\) geben die kleinste und die größte Dauer des Übergangs von \(t\) zu \(t'\); im entgegengesetzten Fall findet nur ein Minimum, kein Maximum statt; \(P\) kann dann nämlich den Wert \(180^0\) erreichen und bei weiterer Formänderung des Vierecks in überstumpfe Werte übergehen.
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{374}\HistoricalHead{369}{R}{DAUER DER DÄMMERUNG.}\HistoricalFoot{XI1.}{47}
\begin{center}
[5.]\\[8pt]
\rule{.27\textwidth}{.4pt}\\[2pt]
{\small [Einzelne Zettel, Lc 1.]}\\[-4pt]
\rule{.27\textwidth}{.4pt}
\end{center}
\begin{center}\textls[120]{Dämmerung [bei] südl[icher] Dekl[ination]} \(=\delta\), \textls[120]{[deren] Dauer der Äquinoktialdämmerung} [\(\lambda\)] \textls[120]{gleich [ist].}\quad \(D\) [\(=\)] \textls[120]{Tiefe unter dem Horiz[ont beim Aufhören der Dämmerung,} \(t=\) \textls[120]{Stundenwinkel beim Untergang.}]\end{center}

\noindent\hspace*{2em}\makebox[3em][l]{1)}\hfill\(\sin D=\sin\varphi\sin\delta-\cos\varphi\cos\delta\cos(t+\lambda),\)\hfill\null

\noindent\hspace*{2em}\makebox[3em][l]{2)}\hfill\(\sin D=\cos\varphi\sin\lambda\)\hfill\null

\noindent[für das Äquinoktium, wo \(\delta=0\), \(t=90^0\)]

\noindent\hspace*{2em}\makebox[3em][l]{3)}\hfill\(0=\sin\varphi\sin\delta-\cos\varphi\cos\delta\cos t.\)\hfill\null

\noindent\hspace*{4em}Aus 1) u[nd] 2):

\noindent\hspace*{2em}\makebox[3em][l]{[3 a]}\hfill\(\sin\lambda=\operatorname{tang}\varphi\sin\delta-\cos\delta\cos t\cos\lambda+\cos\delta\sin t\sin\lambda.\)\hfill\null

\noindent\hspace*{4em}[Aus] 1), 2), 3):

\noindent\hspace*{2em}\makebox[3em][l]{[3 b]}\hfill\(\sin\lambda=\cos\delta\cos t\,.\,(1-\cos\lambda)+\cos\delta\sin t\sin\lambda.\)\hfill\null

\noindent[Aus den beiden letzten Gleichungen folgt
\[
0=\operatorname{tang}\varphi\sin\delta-\cos\delta\cos t
\]
\noindent und aus 3 b)
\[
1=\cos\delta\cos t\operatorname{tang}\tfrac{1}{2}\lambda+\cos\delta\sin t.]
\]
\noindent Also

\noindent\hspace*{2em}\makebox[3em][l]{4)}\hfill\(1=\operatorname{tang}\varphi\sin\delta\operatorname{tang}\tfrac{1}{2}\lambda+\cos\delta\sin t\)\hfill\null

\noindent oder quadriert
\[
1-2\operatorname{tang}\varphi\sin\delta\operatorname{tang}\tfrac{1}{2}\lambda+\operatorname{tang}\varphi^2\sin\delta^2\operatorname{tang}\tfrac{1}{2}\lambda^2=\cos\delta^2-\operatorname{tang}\varphi^2\sin\delta^2
\]
\noindent und
\[
\sin\delta=\frac{2\operatorname{tang}\varphi\operatorname{tang}\tfrac{1}{2}\lambda}{1+\operatorname{tang}\varphi^2+\operatorname{tang}\varphi^2\operatorname{tang}\tfrac{1}{2}\lambda^2}=\frac{2\cos\varphi\sin\varphi\operatorname{tang}\tfrac{1}{2}\lambda}{1+\sin\varphi^2\operatorname{tang}\tfrac{1}{2}\lambda^2}
\]
\noindent oder, wenn man
\[
\sin\varphi\operatorname{tang}\tfrac{1}{2}\lambda=\operatorname{tang}w
\]
\noindent setzt [wobei \(\lambda\) aus 2) bestimmt werden kann]:
\[
\sin\delta=\frac{2\cos\varphi\operatorname{tang}w}{1+\operatorname{tang}w^2}=\cos\varphi\sin2w.
\]
\begin{center}Q. E. D.\end{center}
\clearpage\SourceLeaf{375}\HistoricalHead{370}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}BEMERKUNGEN.\end{center}
Die Zettel, denen die beiden vorstehenden Notizen entnommen sind, fanden sich in \textsc{Gauss}' Exemplar von \textsc{Fontana}, \textit{Disquisitiones physico-mathematicae}; sie sind jetzt im Nachlass unter Lc 1 eingeordnet. \textsc{Fontana} löst in einem Kapitel das Problem der kürzesten Dämmerung, das \textsc{Gauss} in der Notiz [4] behandelt. Mit diesem wie auch mit dem in der Notiz [5] gelösten Problem hatten sich damals außer \textsc{Nonius}, dessen Namen und Formeln \textsc{Gauss} auf einem der Zettel angibt, auch andere beschäftigt; vgl. Berliner astronomisches Jahrbuch für 1783, Seite 94 und Connaissance des Temps pour l'an 1818, Seite 382.

Die Dauer der kürzesten Dämmerung ergibt sich aus der ersten Notiz, wenn man diese auf die Sonne bezieht. Für kleine südliche Deklinationen der Sonne ist die Dämmerung kürzer als die des Äquinoktiums und erreicht ein Minimum; bei weiterer Abnahme der Deklination nimmt sie wieder zu, wird der Äquinoktialdämmerung gleich und übersteigt sie.

Für Göttingen (\(\varphi=51^0{,}530\)) findet man für die kürzeste Dämmerung, wenn man \(\mathrm{A}-\alpha=-18^0\) annimmt, \(2\varepsilon=1^{\mathrm{h}}56^{\mathrm{m}}{,}5\), \(H=6^{\mathrm{h}}22^{\mathrm{m}}{,}1\) und \(\delta=-7^0{,}12\), und für die Deklination, bei der die Dämmerungsdauer derjenigen der Äquinoktien (nämlich \(1^{\mathrm{h}}59^{\mathrm{m}}{,}1\)) gleich ist, \(\delta=-14^0{,}38\).
\begin{flushright}\textsc{Brendel}.\end{flushright}
\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{376}\HistoricalHead{371}{R}{MONDFINSTERNISSE.}\HistoricalFoot{}{47*}
\vspace*{8\baselineskip}
\begin{center}[6.]\\[2pt]{\large [ÜBER DIE BERECHNUNG VON MONDFINSTERNISSEN.]}\\[6pt]\textsc{Gauss} an \textsc{Gerling} [ohne Datum.]\end{center}

Die Lösung der Aufgabe, den Anfang und das Ende der [Mond-]Finsternis auf der Erde unter Berücksichtigung der sphäroidischen Gestalt der letzteren zu bestimmen, ist nicht ganz richtig[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Der Zweck des Briefes ergibt sich aus dessen Schlussworten, die lauten:] »Sonst habe ich bei Ihrem Vortrag nichts Erhebliches anzumerken gefunden. Ihr M[anuskri]pt will ich morgen Hrn. \textsc{Enke} mitgeben.«}\endgroup]. Offenbar müssen beim ersten Anfang der Finsternis der Kreis, der die Projektion des Mondes ist, und die Ellipse, die die Projektion der Erde ist, einander berühren; aber dieser Berührungspunkt und die Mittelpunkte des Kreises und der Ellipse liegen nun nicht mehr auf einer einzigen geraden Linie, wie Sie es doch auch bei der sphäroidischen Erde angenommen haben. Die einfachste vollkommen strenge Lösung für diesen Fall muss, wie mir scheint, etwa auf folgende Art geführt werden:

Es sei

\noindent\hangindent=4.5em\hangafter=1\makebox[4.5em][r]{\(\delta\) \dots\ }Halbmesser des Mondes,

\noindent\hangindent=4.5em\hangafter=1\makebox[4.5em][r]{\(\xi\), \(\eta\) \dots\ }Koordinaten des Mittelpunktes des Mondes beim Anfang oder Ende der Finsternis,

\noindent\hangindent=4.5em\hangafter=1\makebox[4.5em][r]{\(x, y\) \dots\ }die Koordinaten desjenigen Punktes der Projektion des Erdumfangs, in dem die Berührung stattfindet,

\noindent\hangindent=4.5em\hangafter=1\makebox[4.5em][r]{\(a\), \(b\) \dots\ }die halben Achsen der Projektion des Erdsphäroids,

\noindent so hat man

\noindent\hspace*{2em}1)\hfill\(\frac{xx}{aa}+\frac{yy}{bb}=1\)\hfill\hbox{}

\noindent\hspace*{2em}2)\hfill\((\xi-x)^2+(\eta-y)^2=\delta\delta\)\hfill\hbox{}

\noindent\hspace*{2em}3)\hfill\((\xi-x)\,dx+(\eta-y)\,dy=0.\)\hfill\hbox{}
\clearpage\SourceLeaf{377}\HistoricalHead{372}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. BRIEFWECHSEL.}
\noindent Diese dritte Gleichung folgt aus der Bedingung der Berührung, aufgrund derer unter allen Punkten des Umfangs der Erdellipse derjenige, dessen Koordinaten \(x, y\) sind, das kleinste \(\delta\) in Bezug auf den als bestimmt anzusehenden Punkt, dessen Koordinaten \(\xi, \eta\) sind, ergeben muss; 3) ist also aus der Differentiation von 2) gefunden, indem bloß \(x\) u[nd] \(y\) als veränderlich betrachtet werden. --- Die Differentiation von 1) ergibt
\begin{flalign*}
&\text{4)} && \frac{x\,dx}{aa}+\frac{y\,dy}{bb}=0, &&
\end{flalign*}
\noindent und aus der Verbindung von 3) u[nd] 4)
\begin{flalign*}
&\text{5)} && aay\,(\xi-x)=bbx(\eta-y). &&
\end{flalign*}
\noindent Man setze, um 2) Genüge zu tun,
\begin{flalign*}
&\text{6)} && \xi-x=\delta\cos\psi &&\\
&\text{7)} && \eta-y=\delta\sin\psi, &&
\end{flalign*}
\noindent so wird 5):
\begin{flalign*}
&\text{8)} && \frac{aay}{bbx}=\mathrm{tg}\,\psi &&
\end{flalign*}
\noindent und folglich, wenn man \(x\) u[nd] \(y\) aus 1) u[nd] 8) bestimmt, aus 6) u[nd] 7):
\begin{flalign*}
&\text{9)} && \xi=\left\{\frac{aa}{\sqrt{(aa\cos\psi^2+bb\sin\psi^2)}}+\delta\right\}\cos\psi &&\\
&\text{10)} && \eta=\left\{\frac{bb}{\sqrt{(aa\cos\psi^2+bb\sin\psi^2)}}+\delta\right\}\sin\psi. &&
\end{flalign*}
Da nun \(\xi\) u[nd] \(\eta\) Funktionen der Zeit \(t\) sind, so hat man zwei Gleichungen zwischen \(t\) und \(\psi\), aus denen beide Größen bestimmt werden müssen. Die indirekte Methode wird dazu am bequemsten sein. Um also zunächst genäherte Werte zu erhalten, darf man \(b=a\) setzen und den Weg des Mondes als geradlinig und der Zeit proportional durchlaufen ansehen. \(\xi\) u[nd] \(\eta\) haben also die Form

\noindent\(\left.\begin{array}{@{}l@{}}\xi\;=A+Bt\\ \eta=C+Dt\end{array}\right\}\)\ \parbox[c]{0.76\linewidth}{wobei man der Bequemlichkeit halber auch \(A=0\) setzen kann,\\ wenn man die Zeit vom Augenblick der \Conjunction{} in AR an zählt,}

\noindent also \(D\xi-B\eta=DA-BC\) oder
\[
D(a+\delta)\cos\psi-B(a+\delta)\sin\psi=DA-BC,
\]
\noindent woraus \(\psi\) leicht folgt und damit auch \(t\). Nachdem die genäherten Werte gefunden sind, darf man, wenigstens innerhalb der kleinen Zwischenzeit zwischen
\clearpage\SourceLeaf{378}\HistoricalHead{373}{R}{MONDFINSTERNISSE.}
\noindent diesen genäherten Zeitpunkten u[nd] den wahren, \(\xi\) u[nd] \(\eta\) als linear durch \(t\) bestimmt oder als in der Form \(\xi=A'+B't\), \(\eta=C'+D't\) enthalten ansehen. Hier tut man nun besser, \(t\) vom Zeitpunkt der genäherten Zeitmomente des Anfangs u[nd] Endes an zu zählen (wobei sich versteht, dass \textls[120]{für jedes} eine eigene Rechnung geführt werden muss), wo also \(A'\) u[nd] \(C'\) den ersten genäherten Werten von \(\xi\) u[nd] \(\eta\) gleich sind und \(B'\), \(D'\) durch Interpolation oder auf andere Weise leicht mit äußerster Schärfe gefunden werden.

Wenn man dann für \(\xi\) u[nd] \(\eta\) ihre Werte aus 9) u[nd] 10) in die Gleichung \(D'\xi-B'\eta=D'A'-B'C'\) einsetzt, so erhält man eine Gleichung, in der bloß \(\psi\) unbekannt ist und aus der es also durch leichte Rechnung gefunden werden kann. Aus \(\psi\) folgen dann leicht Polhöhe, Stundenwinkel, \(\xi\) und \(t\), und aus \(t\) u[nd] Stundenwinkel die Länge des Ortes\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Offenbar bezeichnet \(\psi\) die Richtung der geraden Linie vom Berührungsp[un]kt zum M[ittelpun]kt des \MoonSign; und die Richtung der geraden Linie vom M[ittelpun]kt der Erde zum Berührungsp[un]kte hat als Tangente \(\frac{y}{x}\), jener Winkel aber \(\frac{aay}{bbx}\).}\endgroup. . . .

\begin{center}\rule{1.6in}{0.4pt}\end{center}
\clearpage\endgroup

\GaussFitTablestrue
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{379}\HistoricalHead{374}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. NACHLASS.}
\vspace*{8\baselineskip}
\begin{center}
{[}7.{]}\\[2pt]
{\large {[}LÄNGENBESTIMMUNG AUS STERNBEDECKUNGEN.{]}}\\[6pt]
\rule{.32\textwidth}{.4pt}\\[-2pt]
{\small {[}Aus Handbuch Be ({\scriptsize 19}), Seite {\scriptsize 71}.{]}}\\[-6pt]
\rule{.32\textwidth}{.4pt}
\end{center}

\begin{center}
Bedeckung des Aldebaran 1812 Oct. 22.\\[4pt]
Aus der Connaissance des tems.
\end{center}

\begin{center}\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{r@{\,}r@{\;}r|l@{\,}r@{\;}r|l@{\,}r@{\;}r|l@{\,}r@{\;}r|l@{\,}r@{\;}r|c|c}
\multicolumn{3}{c|}{W[ahre] Z.} & \multicolumn{3}{c|}{St[ern]. Z.} & \multicolumn{3}{c|}{Stund. W.} & \multicolumn{3}{c|}{Länge des\,\MoonSign} & \multicolumn{3}{c|}{Breite des \MoonSign} & Äq.\,H.\,Par[allaxe] & Halbm[esser]\\
\(10^{\mathrm{h}}\) & \(40^{\mathrm{m}}\) & \(0^{\mathrm{s}}\) & \(0^{\mathrm{h}}\) & \(29^{\mathrm{m}}\) & \(15\overset{\mathrm{s}}{,}1\) & \(20^{\mathrm{h}}\) & \(4^{\mathrm{m}}\) & \(3\overset{\mathrm{s}}{,}3\) & \(65^0\) & \(47'\) & \(27\overset{\prime\prime}{,}9\) & \(-\,5^0\) & \(0'\) & \(17\overset{\prime\prime}{,}3\) & \(3622\overset{\prime\prime}{,}56\) & \\
12 & 40 & 0 & 2 & 29 & 34,1 & 22 & 4 & 22,3 & 67 & 1 & 23,3 & \(-\,4\) & 59 & 12,5 & 3618,72 & \(993\overset{\prime\prime}{,}7\)\\
14 & 40 & 0 & 4 & 29 & 53,1 & 24 & 4 & 41,3 & 68 & 15 & 8,3 & \(-\,4\) & 57 & 59,6 & 3614,89 & \\
\end{tabular}
\end{center}

\begin{center}
\begin{tabular}{r@{\ }l@{\qquad}l@{\ \ }l@{\qquad}l@{\ \ }l}
Aldebaran :\ \ AR & \(=66^0\,17'\,56\overset{\prime\prime}{,}7\) & Länge & \(67^0\,10'\,28\overset{\prime\prime}{,}2\) & Schiefe d. Ekl. & \(23^0\,27'\,42\overset{\prime\prime}{,}4\)\\
D & \(=16\quad\ 7\ \,20,7\) & Breite & \(-\,5\ \,28\ \,\SourceUncertain{45,5}{45.5}\) & {[}\(p=\){]} & \(\phantom{0}9\ \,15\quad 5,9\)
\end{tabular}
\end{center}

\noindent\hspace*{3em}Zur Berechnung der Koordinaten des Mondes

\begin{center}
\begin{tabular}{l@{\qquad\quad}l}
Länge des Mondes \(\lambda\) & Länge des Sterns \(l\)\\[2pt]
Breite des Mondes \(\beta\) & Breite des Sterns \(b\)\\[2pt]
 & Positionswinkel \(p\)
\end{tabular}
\end{center}

\noindent\makebox[3em][l]{[1]}\hfill\(\displaystyle\frac{\mathrm{tang}\,\beta}{\cos(\lambda-l)}=\mathrm{tang}\,\beta^*\qquad\beta^*=\beta+\frac{\sin2\beta\,.\,(\lambda-l)^2}{4\times206265}\)\hfill\null

\noindent\makebox[3em][l]{[2]}\hfill\(\displaystyle\frac{\mathrm{tang}(\lambda-l)\cos\beta^*}{\sin(\beta^*-b)}=\mathrm{tang}\,u\qquad\mathrm{tang}\,u=\frac{\lambda-l}{\beta^*-b}\cos\beta^*\sqrt[3]{\sec(\lambda-l)^2.\sec(\beta^*-b)}\)\hfill\null

\noindent\makebox[3em][l]{[3]}\hfill\(\displaystyle\frac{206265\sin(\lambda-l)\,.\cos\beta}{\sin u}\,\frac{\sin(\mathrm{par.\ hor.\ const.})}{\sin(\mathrm{par.\ hor.})}=A=\frac{(\lambda-l)\cos\beta\,.\sin(\mathrm{par.\ c.})}{\sqrt[3]{\sec(\lambda-l)}\,.\sin u\sin(\mathrm{par.})}\)\hfill\null

\noindent\makebox[3em][l]{[4]}\hfill\(\displaystyle\left.\begin{aligned}x&=A\sin(u-p)\\y&=A\cos(u-p)\end{aligned}\right\}\) in Bezug auf den Äquator.\hfill\null
\clearpage\SourceLeaf{380}\HistoricalHead{375}{R}{STERNBEDECKUNGEN.}
[Im Beispiel ergibt sich für die beiden äußeren Orte:]
\begin{center}
\begin{tabular}{r@{\qquad\qquad}r@{\qquad\qquad}r}
$\beta^*$ & $-\quad5^0\;\;0'\,22''$ & $-\quad4^0\,58'\;\;3''$\\[2pt]
$u$ & $108\;\;56\;\;30$ & $64\;\;\;30\;\;\mathit{58}$\\[2pt]
[log] $A$ & $3{,}71927\,n$ & $3{,}6321\mathit{0}$\\[2pt]
$x$ & $-\,5164\overset{\prime\prime}{,}5$ & $+\,3522\overset{\prime\prime}{,}6$\\[2pt]
$y$ & $+\;\;\;881{,}9$ & $+\,244\mathit{2}{,}\mathit{4}$
\end{tabular}
\end{center}
[Es seien für den]
\begin{center}
\begin{tabular}{c@{\qquad\qquad}c@{\qquad\qquad\qquad}c}
St[unden-]W[inkel] & \multicolumn{2}{c}{[die] Koord[inaten des Mondes]}\\[2pt]
$T$ & $x$ & $y$\\[2pt]
$T+t$ & $x'$ & $y'$
\end{tabular}
\end{center}
\noindent\hspace*{2\parindent}$\theta$ Zeit der Zusammenkunft, wo Absz[isse] $=0$, Ord[inate] $=\eta$

\noindent\hspace*{2\parindent}$\zeta$ Neigung der Bahn, $n$ Bewegung in $1^{\mathrm{s}}$ St[ern-]Z[eit].

\noindent[5]\hfill$\frac{y'-y}{x'-x}=\operatorname{tang}\zeta\qquad\frac{x'-x}{t\cos\zeta}=\frac{y'-y}{t\sin\zeta}=n$\hfill\mbox{}

\noindent[6]\hfill$y-x\operatorname{tang}\zeta=\eta$\hfill\mbox{}

\noindent[7]\hfill$\theta=T-\frac{xt}{x'-x}$\hfill\mbox{}

\noindent[8]\hfill Zeit der Zusammenkunft in Länge $=\theta-\frac{\eta\sin p}{n\cos(\zeta-p)}$.\hfill\mbox{}

[Die Rechnung ergibt]
\begin{center}
$\zeta=10^0\,11'\,\mathit{0}''\qquad\log n=9{,}7862\mathit{7}\qquad\eta=+\,18\mathit{09}{,}\mathit{6}$\\[2pt]
[$\theta=$] \Conjunction{} in AR $22^{\mathrm{h}}\,27^{\mathrm{m}}\,6\overset{\mathrm{s}}{,}\mathit{7}$\qquad \Conjunction{} in Länge $22^{\mathrm{h}}\,19^{\mathrm{m}}\,10\overset{\mathrm{s}}{,}\mathit{7}$
\end{center}
\noindent Koordinaten eines Punkts der Erde, wo Stundenwinkel des Sterns $h$, verbesserte Polhöhe [$\varphi$], verbesserte Horizontalparallaxe $P$
\[
\text{I.}\qquad\left\{\begin{array}{l@{\qquad\qquad}l}
a=P\cos\varphi\sin h & =P\sin z\sin M\\
b=P\sin\varphi\cos\delta-P\cos\varphi\sin\delta\cos h & =P\sin z\cos M
\end{array}\right.
\]
\[
\text{II.}\qquad\left\{\begin{array}{r@{\;}l}
\text{Es sei}\;\;b-\eta & =q\sin\mu\\
a\qquad & =q\cos\mu
\end{array}\right.\qquad\text{Halbmesser [des] }\Moon=\rho.
\]
Bei der Berührung Richtung der Linie vom proj[izierten] Ort des P[un]kts der Erde zum projiz[ierten] Ort des Mondmittelp[unkts] $=\zeta+90^0+\nu$; Zeit $=\theta+\vartheta$, also

\noindent[9]\hfill$\begin{array}{r@{}l}
n\vartheta\cos\zeta-q\cos\mu & {}=-\rho\sin(\nu+\zeta)\\
n\vartheta\sin\zeta-q\sin\mu & {}=\phantom{-}\;\rho\cos(\nu+\zeta).\ \ .
\end{array}$\hfill\mbox{}
\clearpage\SourceLeaf{381}\HistoricalHead{376}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. NACHLASS.}
\noindent Hieraus
\[
\begin{array}{@{}l@{\qquad}c@{}}
\text{III.} & \cos\nu=\dfrac{q\sin(\zeta-\mu)}{\rho}\\[2ex]
\text{IV.} & \vartheta=\dfrac{q}{\cos\nu}\cdot\dfrac{\cos(\zeta-\mu+\nu)}{n}=\dfrac{q}{n}\cos(\zeta-\mu)-\dfrac{\rho}{n}\sin\nu.
\end{array}
\]
\noindent Da aus II. zwei Werte für \(\nu\) folgen, so gilt im Allgemeinen derjenige, für den \(\sin\nu\) positiv ist, für einen Eintritt, der andere für einen Austritt.

Die Bedeutung von \(\mu\), \(\nu\), \(\zeta\) ist am leichtesten so zu überblicken:

In der Projektion sind drei Punkte
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[1.] Ort des Mondmittelpunkts zur Zeit \(\theta\),
\item[2.] Ort des Mondmittelpunkts zur Zeit \(\theta+\vartheta\),
\item[3.] Ort des Beobachtungsorts oder des Punkts am Mondrand, wo die Berührung geschieht,
\end{list}
\noindent\hspace*{1.5em}

Ferner ist \(90^0-M\) die Richtung der Linie von der Projektion des Mittelp[un]kts der Erde zum Punkt 3.

Die Richtungen von größten Kreisen durch den Stern werden also folgendermaßen dargestellt

\noindent\hspace*{3em}%

Man kann also ohne Bedenken die Richtungen von größten Kreisen durch den Mittelp[un]kt des scheinb[aren] Mondorts setzen

\noindent\hspace*{3em}\(\left.%
\right\}\)\ wie oben\\
\hspace*{3em}\(\zeta-90^0+\nu\) . . zum Stern [Punkt 3],\\
immer von Osten nach Norden hin gezählt.
\clearpage\SourceLeaf{382}\HistoricalHead{377}{R}{STERNBEDECKUNGEN.}\HistoricalFoot{XI1.}{48}
Der Stern erscheint also vom südl[ichen] Mondrand
\begin{center}%
\begin{center}[im Mittel\qquad\(30^{\mathrm{m}}\,23\overset{\mathrm{s}}{,}1\)].\end{center}

\begin{center}\small BEMERKUNGEN.\end{center}
{\small
\textsc{Gauss} entnimmt der Mondephemeride drei Orte, aus deren Daten er die Bewegung des Mondes gegenüber dem Stern ableitet. Jedoch benutzt er in der vorstehenden Notiz nur die beiden äußeren Orte; vermutlich sollte der dritte dazu dienen, die zweiten Differenzen der Mondbewegung, wenn nötig, zu berücksichtigen. Man denke sich um den Erdmittelpunkt eine Kugel gelegt und projiziere den Vorgang auf die an den Ort des Sterns gelegte Tangentialebene; den Radius der Kugel, d.~h. die Längeneinheit, setzt \textsc{Gauss} gleich der Entfernung des Mondes vom Erdmittelpunkt im mittleren Ort, und die Zeit zählt er durch den Stundenwinkel des Sterns.

Den Bogen zwischen dem Stern und dem Mondmittelpunkt berechnet \textsc{Gauss} aus dem Dreieck »Pol der Ekliptik — Mond — Stern« durch Einführung der Hilfsgrößen

\hspace*{2em}\(\beta^*\) . . . Breite des Fußpunkts des vom Mondort auf den Breitenkreis des Sterns gefällten Lotes,

\hspace*{2em}\(u\)\enspace . . . Winkel am Stern,

\noindent wodurch man die Gleichungen [{\footnotesize 1}] und [{\footnotesize 2}] sowie für den Sinus dieses Bogens
\[
\sin\alpha=\frac{\sin(\lambda-l)\cos\beta}{\sin u}
\]
\noindent erhält. Die Projektion \(A\) des Abstandes \(\Delta\) des Mondes vom Erdmittelpunkt auf die Tangentialebene ist \(=\Delta\sin\alpha\), also in der gewählten Längeneinheit und in Sekunden umgerechnet
\[
A=206\,265\,\frac{\sin\pi_0}{\sin\pi}\sin\alpha
\]
\par}
\clearpage\SourceLeaf{383}\HistoricalHead{378}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. VERÖFFENTLICHUNG.}
\noindent entsprechend der Gleichung [3], wenn \(\pi\) die dem Zeitpunkt entsprechende Parallaxe des Mondes und \(\pi_0\) seine Parallaxe für den mittleren Ort ist. Legt man nun in der Tangentialebene ein rechtwinkliges Koordinatensystem durch den Sternort, die \(y\)-Achse zum Nordpol des Äquators, die \(x\)-Achse nach Osten, so sind die Polarkoordinaten des Mondmittelpunkts in dieser Ebene \(A\) und \(u-p\), wenn \(p\) den »Positionswinkel«, d.\,h. den Winkel am Stern im Dreieck »Pol der Ekliptik — Pol des Äquators — Stern« bedeutet; hieraus folgen seine rechtwinkligen Koordinaten wie in Gleichung [4].

Die Ausdrücke [5] bis [6] für die Neigung \(\zeta\) der Mondbahn und die Ordinaten \(\eta\) zur Zeit der Konjunktion in AR ergeben sich leicht. Die allgemein in der Zeit \(t_2-t_1\) vom Mond durchlaufene Strecke ist \(n(t_2-t_1)\) und ihre Komponenten
\[
\begin{aligned}
x_2-x_1&=n\,(\SourceUncertain{l}{t}_2-t_1)\cos\zeta\\
y_2-y_1&=n\,(t_2-t_1)\sin\zeta.
\end{aligned}
\]
\noindent Für \(x_2=0\), \(x_1=x\), \(y_2=\eta\), \(y_1=y\) erhält man den Wert [7] von
\[
\theta=T-\frac{x}{n\cos\zeta}=T-\frac{y-\eta}{n\sin\zeta}=T-\frac{x}{x'-x}\,t.
\]
\noindent Zählt man die Zeit von der Konjunktion an, so hat man allgemein für die Koordinaten \(X\), \(Y\) des Mondes zur Zeit \(\tau\):
\[
\begin{aligned}
X&=n\,(\tau-\theta)\cos\zeta\\
Y-\eta&=n\,(\tau-\theta)\sin\zeta.
\end{aligned}
\]
Die Abszisse des Mondmittelpunkts, bei der die Konjunktion in Länge stattfindet, ist gleich
\[
-\frac{\eta\cos\zeta\sin p}{\cos(\zeta-p)},
\]
\noindent und hieraus folgt der Ausdruck [8] in der Notiz.

Die »verbesserte« Horizontalparallaxe des Mondes, d.\,h. der Radius des Beobachtungsortes, ausgedrückt in der gewählten Längeneinheit und in Sekunden, ist
\[
P=\frac{206\,265\sin\pi_0}{R},
\]
\noindent wenn \(R\) der Radius des Beobachtungsortes ist. Damit ergeben sich für die rechtwinkligen Koordinaten \(a\) und \(b\) der Projektion des Beobachtungsortes die Ausdrücke I.

Bezeichnet man mit \(\zeta+\nu\) den Positionswinkel für den Ein- und Austritt, gezählt vom Südpunkt des Mondes nach Osten, so sind die Koordinaten für den entsprechenden Zeitpunkt \((\theta+\vartheta)\) einerseits
\[
\begin{aligned}
X&=a-\rho\sin(\zeta+\nu)\\
Y&=b+\rho\cos(\zeta+\nu)
\end{aligned}
\]
\noindent und andererseits
\[
\begin{aligned}
X&=n\vartheta\cos\zeta\\
Y-\eta&=n\vartheta\sin\zeta,
\end{aligned}
\]
\noindent woraus unmittelbar die Gleichungen [9] folgen.

Aus der beobachteten Zeit, d.\,h. dem Stundenwinkel \(h\) des Ein- oder Austritts, ergeben sich durch die Gleichungen I. bis IV. die Größen \(\zeta+\nu\) und \(\vartheta\). \(\theta+\vartheta\) ist die Zeit der Berührung für den Nullmeridian (im Beispiel Paris) und \(\theta+\vartheta-h\) demnach die Längendifferenz.

Aus dem Zahlenbeispiel in der Handschrift sind nur die wichtigsten Zahlen abgedruckt und ein Rechenfehler in den letzten Dezimalstellen verbessert worden; die geänderten Ziffern sind kursiv gesetzt. Das Beispiel scheint fingiert zu sein, da diese Bedeckung des Aldebaran in Göttingen anscheinend nicht beobachtet worden ist. Das Original der Rechnung ergibt für Ein- und Austritt genau dasselbe Ergebnis für die Länge, nämlich \(30^{\mathrm{m}}\,23\overset{\mathrm{s}}{,}0\), was die eben geäußerte Vermutung bestätigen dürfte. Nach den neuesten Bestimmungen beträgt die Längendifferenz \(30^{\mathrm{m}}\,35\overset{\mathrm{s}}{,}4\).

\begin{flushright}\textsc{Brendel}.\end{flushright}

\begin{center}\rule{4cm}{0.4pt}\end{center}
\clearpage\endgroup
\GaussFitTablesfalse
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{384}\HistoricalHead{379}{R}{TAFELN FÜR ABERRATION, PRÄZESSION, NUTATION.}\HistoricalFoot{}{48*}
\vspace*{6\baselineskip}
\begin{center}
[8.]\\[2pt]
{\large TAFELN ZUR BERECHNUNG DER ABERRATION, PRÄZESSION,\\
LUNAR- UND SOLARNUTATION FÜR STERNZEIT EINGERICHTET.}
\end{center}

\noindent\rule{\textwidth}{0.4pt}\\
\noindent{\small\centering\textit{Hülfstafeln zu Zeit- und Breitbestimmungen}, herausgegeben von H. C. \textsc{Schumacher}, Kopenhagen 1820.\par}
\noindent\rule{\textwidth}{0.4pt}

\{Die . . . . . folgenden Tafeln zur Berechnung der Aberration, Präzession, Lunar- und Solarnutation stammen von \textsc{Gauss}, dessen freundlicher Mitteilung ich sie verdanke. Sie setzen keine Ephemeride voraus, und ihr eigentlicher Zweck ist, \textls[120]{Gruppen von Beobachtungen}, d.\,h. mehrere in einem Jahr gemachte Meridianbeobachtungen, gemeinsam zu reduzieren, wenn man nur das Mittelresultat, ohne die einzelnen gesondert, verlangt. Bei einzelnen Beobachtungen wird ihr Vorteil gegenüber den bisher bekannten nicht entschieden sein.

Die Argumente der Tafeln ergeben sich auf folgende Art. Es sei

\noindent\begin{tabular}{@{\hspace{3em}}l@{\ \ }p{0.78\textwidth}@{}}
\(f\) . . . & das Datum,\\
\(g\) . . . & die Sternzeit in Dezimalen des Tages,\\
\(h\) . . . & die Länge des Orts westlich von Göttingen, wobei der ganze Umfang als Einheit angesehen wird;
\end{tabular}

\noindent schließlich ist
\[
\left.\begin{array}{@{}l@{\ \ }l@{}}
i=0 & \text{vom Anfang des Jahres bis zu}\\
 & \text{dem Tag, an dem AR}\;\odot=g\\
i=1 & \text{von da bis zum Ende des Jahres}
\end{array}\right\}\ \text{wenn }g<18^{\mathrm{h}}\,40^{\mathrm{m}}
\]
\[
\begin{array}{@{}l@{\ \ }l@{}}
 & \text{und entsprechend}\\
\multicolumn{2}{@{}l@{}}{i=-1\ \text{ oder }\ 0\ \text{ wenn }g>18^{\mathrm{h}}\,40^{\mathrm{m}}}
\end{array}
\]
\noindent und
\begin{center}
\begin{tabular}{r|l}
1817 & \(k=+\,0{,}75847\)\\[2pt]
1818 & \(\phantom{k=+\,}0{,}51621\)\\[2pt]
1819 & \(\phantom{k=+\,}0{,}27395\)\\[2pt]
1820 & \(\phantom{k=+\,}0{,}03168\) (\(+\,1{,}03168\) nach dem Februar)\\[2pt]
1821 & \(\phantom{k=+\,}0{,}78942\)
\end{tabular}
\end{center}
\clearpage\SourceLeaf{385}\HistoricalHead{380}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. VERÖFFENTLICHUNG.}
\noindent dann ist das Argument für Tafel I
\[
=f+g+h+i+k.
\]
Es sei ferner \(f'\) das Datum, vom Anfang des Jahres an gezählt (d.~h. den 1\textsuperscript{sten} Januar als 1 in Gemeinjahren, als 0 in Schaltjahren) und
\begin{center}
\begin{tabular}{r|l}
1817 & \(k'=2189{,}25024\)\\
1818 & \(\phantom{k'={}}2555{,}25024\)\\
1819 & \(\phantom{k'={}}2921{,}25024\)\\
1820 & \(\phantom{k'={}}3288{,}25024\)\\
1821 & \(\phantom{k'={}}3654{,}25024\)\\
1822 & \(\phantom{k'={}}4020{,}25024\)\\
1823 & \(\phantom{k'={}}4386{,}25024\)
\end{tabular}

\&c.
\end{center}
\noindent dann ist das Argument für Tafel II
\[
=f'+g+h+i+k'.
\]
Mit diesen Argumenten entnimmt man aus den Tafeln \(A\), \(B\), \(C\), \(D\), \(E\), \(F\).

Es sei nun
\[
\begin{aligned}
\alpha &= \text{Rektaszension}\\
\varepsilon &= \text{Schiefe der Ekliptik}\\
a &= \tfrac{\cos\alpha}{\cos\delta}\\
b &= \tfrac{\sin\alpha}{\cos\delta}\\
c &= 46\overset{\prime\prime}{,}0175+20\overset{\prime\prime}{,}044\,.\,\sin\alpha\operatorname{tang}\delta\\
d &= \operatorname{tang}\delta\,.\,\cos\alpha\\
a' &= \cos\delta\,.\,\operatorname{tang}\varepsilon-\sin\delta\,.\,\sin\alpha\\
b' &= \sin\delta\cos\alpha\\
c' &= 20\overset{\prime\prime}{,}044\,.\,\cos\alpha\\
d' &= -\sin\alpha.
\end{aligned}
\]
Dann ist
\begin{center}
Gesamtbetrag der Aberration, Präzession, Lunar- und Solarnunation
\end{center}
\[
\begin{aligned}
\text{für }\mathrm{AR} &= aA+bB+c(C+E)+d(D+F)\\
\text{für }\quad\delta\quad &= a'A+b'B+c'(C+E)+d'(D+F).
\end{aligned}
\]
\noindent Die zweite Tafel ist noch nicht vollständig, aber in bei Weitem größerer Aus-
\clearpage\SourceLeaf{386}\HistoricalHead{381}{R}{TAFELN FÜR ABERRATION, PRÄZESSION, NUTATION.}
\noindent dehnung, als der Gebrauch für dieses Jahr erfordert. Sie soll vollständig im nächsten Jahrgang erscheinen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Ein weiterer Jahrgang der Hilfstafeln ist nicht erschienen; vgl. die Bemerkungen Seite 362.]}\endgroup].

Die beiden ersten Teile geben die Aberration, wobei \textsc{Lindenaus} Konstante zugrunde liegt (\(20\overset{\prime\prime}{,}61\)). Wer \textsc{Delambres}\SourceUncertain{'}{˙} Konstante vorzieht, muss bei den Logarithmen dieser Teile nur 0,00755 abziehen.

Die Koeffizienten \(c\), \(c'\) sind die jährliche Präzession; es kann also jeder nach Belieben die darin vorkommenden Konstanten wählen. Südliche Deklinationen werden beim Gebrauch dieser Tafel als negative angesehen.\}

[Es folgen die Tafeln, die 8 Druckseiten umfassen.]

\bigskip
\begin{center}BEMERKUNGEN.\end{center}
\begingroup\small
In seinem Exemplar der \textsc{Schumacher}schen Hilfstafeln, in denen die vorstehenden Tafeln veröffentlicht sind, hat \textsc{Gauss} eine längere »Notiz für den Gebrauch meiner Spezialtafeln« handschriftlich eingetragen, was darauf hindeutet, dass er diese Tafeln zur Reduktion seiner Beobachtungen benutzt hat. Die früher (1808) in der Monatlichen Correspondenz erschienenen »\textit{Allgemeinen Tafeln für Aberration und Nutation}« sind bereits Werke VI, S. 123 f. abgedruckt.

\hfill\textsc{Brendel}.
\endgroup

\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{387}\HistoricalHead{382}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. NACHLASS.}
\vspace*{8\baselineskip}
\begin{center}
[9.]\\[2pt]
{\large [ZUR PRÄZESSION DER NACHTGLEICHEN.]}
\end{center}
\noindent\rule{\textwidth}{.4pt}
\begin{center}\small
[Handschriftliche Eintragung in \textsc{Gauss}' Exemplar von \textsc{Bessels} Preisschrift\\
»\textit{Untersuchung der Grösse und des Einflusses des Vorrückens der Nachtgleichen}«, Berlin 1815.]
\end{center}
\noindent\rule{\textwidth}{.4pt}
\begin{center}[I.]\end{center}
Die bequemste Art, Rektaszension und Deklination von einer Epoche auf eine andere zu übertragen, scheint die folgende zu sein:
\[
\text{[A]}\qquad\begin{alignedat}{2}
\sin\tfrac{1}{2}q\sin\tfrac{1}{2}(\lambda'+\lambda+r-p)&=\cos\tfrac{1}{2}(\Psi'-\Psi)\sin\tfrac{1}{2}(V'-V)&&=\sin x\sin y\\
\sin\tfrac{1}{2}q\cos\tfrac{1}{2}(\lambda'+\lambda+r-p)&=\sin\tfrac{1}{2}(\Psi'-\Psi)\sin\tfrac{1}{2}(V'+V)&&=\sin x\cos y\\
\cos\tfrac{1}{2}q\sin\tfrac{1}{2}(\lambda'-\lambda+r+p)&=\sin\tfrac{1}{2}(\Psi'-\Psi)\cos\tfrac{1}{2}(V'+V)&&=\cos x\sin z\\
\cos\tfrac{1}{2}q\cos\tfrac{1}{2}(\lambda'-\lambda+r+p)&=\cos\tfrac{1}{2}(\Psi'-\Psi)\cos\tfrac{1}{2}(V'-V)&&=\cos x\cos z.
\end{alignedat}
\]
\noindent Nachdem hieraus \(p\), \(q\), \(r\) bestimmt sind, hat man
\begin{center}
\begin{tabular}{@{}c@{\quad}l@{\qquad}c@{}}
 & & Zur Kontrolle:\\[2pt]
 & 1)\qquad\(\frac{\mathrm{tg}\,\delta}{\cos(\alpha+p)}=\mathrm{tg}\,u\) & 4)\quad\(\sin(\alpha+p)\cos\delta=\sin(\alpha'-r)\cos\delta'\)\\[6pt]
[B] & 2)\quad\(\frac{\cos u}{\cos(u+q)}\,\mathrm{tg}\,(\alpha+p)=\mathrm{tg}\,(\alpha'-r)\) & oder\\[6pt]
 & 3)\quad\(\cos(\alpha'-r)\,\mathrm{tg}\,(u+q)=\mathrm{tg}\,\delta'\) & \(\frac{\cos u}{\cos(u+q)}=\frac{\cos(\alpha+p)}{\cos(\alpha'-r)}\,\frac{\cos\delta}{\cos\delta'}\)
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}l@{\qquad}c@{\quad}r@{\;}l@{}}
 & & \multicolumn{2}{c}{Nach \textsc{Bessels} Zahlen}\\[4pt]
\(p=\lambda+z-y\) & & \(y\)&\(=0\overset{\prime\prime}{,}101251\,(t+t')\)\\
\(q=2x\) & [C] & \(z\)&\(=\{23\overset{\prime\prime}{,}08759-0\overset{\prime\prime}{,}00005585844\,(t+t')\}(t'-t)\)\\
\(r=-\lambda'+z+y\) & & \(q\)&\(=\{20\overset{\prime\prime}{,}05039-0\overset{\prime\prime}{,}0000485102\,(t+t')\}(t'-t)\)\\
 & & \(\lambda\)&\(=0\overset{\prime\prime}{,}17926\,(t'-t)-0\overset{\prime\prime}{,}0002660394\,(t'-t)^2.\)
\end{tabular}
\end{center}
\clearpage\SourceLeaf{388}\HistoricalHead{383}{R}{PRÄZESSION.}
\begin{center}\rule{.62\textwidth}{.4pt}\\[2pt]{\small [Eintragungen in Handbuch Bf (21), Seite 15 und 24.]}\\[-4pt]\rule{.62\textwidth}{.4pt}\end{center}

\begin{center}{\large [II.]}\end{center}

\begin{center}\textbf{Präzession.}\end{center}

\begin{center}{\large [Methode zur Bestimmung der Konstanten der Präzession.]}\end{center}

Es sei \(\alpha\) Rektaszension, \(\delta\) Deklination und
\[
\begin{aligned}
\frac{d\alpha}{dt}&=m+n\,\mathrm{tang}\,\delta\sin\alpha\\
\frac{d\delta}{dt}&=n\cos\alpha.
\end{aligned}
\]
\noindent Das Integral dieser Gleichungen wird, wenn man der Kürze halber \(m=\theta\cos\varepsilon\), \(n=\theta\sin\varepsilon\) [setzt und diese Größen als konstant ansieht],
\[
\begin{aligned}
\sin\delta&=\cos A\sin\varepsilon\sin(B+\theta t)+\sin A\cos\varepsilon\\
\cos\delta\sin\alpha&=\cos A\cos\varepsilon\sin(B+\theta t)-\sin A\sin\varepsilon\\
\cos\delta\cos\alpha&=\cos A\cos(B+\theta t).
\end{aligned}
\]

Die Werte der vier Konstanten \(A\), \(B\), \(\varepsilon\), \(\theta\) sind aus zwei Örtern bestimmbar. Man hat nämlich
\[
\cos\tfrac{1}{2}(\delta'+\delta)\,.\,\sin\tfrac{1}{2}(\delta'-\delta)=\cos A\,.\,\cos(B+\tfrac{1}{2}\theta(t+t'))\,.\,\sin\tfrac{1}{2}\theta(t'-t)\,.\,\sin\varepsilon
\]
\begin{multline*}
\left.\begin{aligned}
&\cos\tfrac{1}{2}(\delta'+\delta)\,.\,\cos\tfrac{1}{2}(\delta'-\delta)\,.\,\cos\tfrac{1}{2}(\alpha'+\alpha)\,.\,\sin\tfrac{1}{2}(\alpha'-\alpha)\\
-&\sin\tfrac{1}{2}(\delta'+\delta)\,.\,\sin\tfrac{1}{2}(\delta'-\delta)\,.\,\sin\tfrac{1}{2}(\alpha'+\alpha)\,.\,\cos\tfrac{1}{2}(\alpha'-\alpha)
\end{aligned}\right\}=\\
\cos A\,.\,\cos(B+\tfrac{1}{2}\theta(t+t'))\,.\,\sin\tfrac{1}{2}\theta(t'-t)\,.\,\cos\varepsilon
\end{multline*}
\begin{multline*}
\left.\begin{aligned}
&\cos\tfrac{1}{2}(\delta'+\delta)\,.\,\cos\tfrac{1}{2}(\delta'-\delta)\,.\,\sin\tfrac{1}{2}(\alpha'+\alpha)\,.\,\sin\tfrac{1}{2}(\alpha'-\alpha)\\
+&\sin\tfrac{1}{2}(\delta'+\delta)\,.\,\sin\tfrac{1}{2}(\delta'-\delta)\,.\,\cos\tfrac{1}{2}(\alpha'+\alpha)\,.\,\cos\tfrac{1}{2}(\alpha'-\alpha)
\end{aligned}\right\}=\\
\cos A\,.\,\sin(B+\tfrac{1}{2}\theta(t+t'))\,.\,\sin\tfrac{1}{2}\theta(t'-t)
\end{multline*}
\begin{multline*}
\left.\begin{aligned}
&\cos\tfrac{1}{2}(\delta'+\delta)\,.\,\cos\tfrac{1}{2}(\delta'-\delta)\,.\,\cos\tfrac{1}{2}(\alpha'+\alpha)\,.\,\cos\tfrac{1}{2}(\alpha'-\alpha)\\
+&\sin\tfrac{1}{2}(\delta'+\delta)\,.\,\sin\tfrac{1}{2}(\delta'-\delta)\,.\,\sin\tfrac{1}{2}(\alpha'+\alpha)\,.\,\sin\tfrac{1}{2}(\alpha'-\alpha)
\end{aligned}\right\}=\\
\cos A\,.\,\cos(B+\tfrac{1}{2}\theta(t+t'))\,.\,\cos\tfrac{1}{2}\theta(t'-t).
\end{multline*}
\noindent Man setze demnach
\[
\begin{aligned}
\mathrm{cotg}\,\tfrac{1}{2}(\delta'-\delta)\,.\,\cos\tfrac{1}{2}(\alpha'+\alpha)&=M\cos\psi\\
\mathrm{tang}\,\tfrac{1}{2}(\delta'+\delta)\,.\,\sin\tfrac{1}{2}(\alpha'+\alpha)&=M\sin\psi,
\end{aligned}
\]
\noindent so wird
\[
\begin{aligned}
\mathrm{cotg}\,\varepsilon&=M\sin(\tfrac{1}{2}(\alpha'-\alpha)-\psi)\\
\mathrm{tang}\,(\tfrac{1}{2}\theta(t'-t))&=\tfrac{\mathrm{tang}\,(\frac{1}{2}(\alpha'-\alpha)-\psi)}{\cos\varepsilon}
\end{aligned}
\]
\clearpage\SourceLeaf{389}\HistoricalHead{384}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. NACHLASS.}
\noindent und [setze] sodann
\[
\frac{\mathrm{tang}\,\delta}{\sin\alpha}=\mathrm{tang}\,\omega,
\]
\noindent [so wird]
\[
\frac{\cos(\omega-\varepsilon)}{\cos\omega}\,\mathrm{tang}\,\alpha=\mathrm{tang}\,(B+\theta t)
\]
\[
\mathrm{tang}\,(\omega-\varepsilon).\sin(B+\theta t)=\mathrm{tang}\,A.
\]
\noindent Für den Polarstern setzen wir für \(1750\colon\ \delta=87^0\,58'\,\phantom{0}2\overset{\prime\prime}{,}40\qquad\alpha=10^0\,41'\,\phantom{0}0\overset{\prime\prime}{,}10\)\\
\hspace*{\fill}\(1812\colon\ \delta'=88\phantom{^0}\,18\phantom{'}\,18,81\qquad\alpha'=13\phantom{^0}\,46\phantom{'}\,22,50.\)

\noindent Hieraus
\[
\varepsilon=22^0\,22'\,56''\qquad31\,\theta=27'\,14\overset{\prime\prime}{,}0\qquad\theta=52\overset{\prime\prime}{,}71\qquad m=48\overset{\prime\prime}{,}738\qquad n=20\overset{\prime\prime}{,}071
\]
\noindent \(A=67^0\,9'\,28''\qquad B\) für \(1781\ \ldots\ 85^0\,18'\,9''.\)

\begin{center}[III.]\end{center}
\begin{center}[Methode zur Reduktion des Ortes polnaher Sterne.]\end{center}
Setzt man \(87^0\,39'\,4\overset{\prime\prime}{,}67+26\overset{\prime\prime}{,}355\ (t-1781)=\Delta\) und
\[
\begin{array}{l@{\qquad}c@{\qquad}l}
(7,6034309)\sin\Delta=\sin\zeta\sin P & & \delta=90^0-2\zeta\\[-1ex]
 & \text{und} & \\[-1ex]
(9,5848893)\cos\Delta=\sin\zeta\cos P & & \alpha=P-Q\\
(9,9652617)\cos\Delta=\cos\zeta\sin Q & &
\end{array}
\]
\noindent so wird von selbst
\[
(9,9999965)\sin\Delta=\cos\zeta\cos Q.
\]
\noindent So findet sich [für den Polarstern]
\begin{center}
\begin{tabular}{r@{\qquad\quad}r@{\qquad\qquad\quad}r}
 & \(\alpha\)\hspace*{2.5em} & \(\delta\)\hspace*{2.5em}\\
1690 & \(8^0\,25'\,27\overset{\prime\prime}{,}67\) & \(87^0\,38'\,14\overset{\prime\prime}{,}74\)\\
1790 & \(12\phantom{^0}\,33\phantom{'}\,47,08\) & \(88\phantom{^0}\,11\phantom{'}\,\phantom{0}8,84\)\\
1800 & \(13\phantom{^0}\,\phantom{0}5\phantom{'}\,42,84\) & \(88\phantom{^0}\,14\phantom{'}\,24,54\)\\
1801 & \(13\phantom{^0}\,\phantom{0}9\phantom{'}\,57,91\) & \(88\phantom{^0}\,14\phantom{'}\,48,80\)\\
1804 & \(13\phantom{^0}\,18\phantom{'}\,58,42\) & \(88\phantom{^0}\,15\phantom{'}\,42,69\)\\
1754 & \(10\phantom{^0}\,51\phantom{'}\,20,75\) & \(87\phantom{^0}\,59\phantom{'}\,21,44.\)
\end{tabular}
\end{center}
\begin{center}[IV.]\end{center}
\begin{center}Zusatz zu der Methode [Notiz I], die Präzession zu berechnen.\end{center}
Man setze
\[
\frac{\mathrm{tang}\,\frac{1}{2}(\alpha'-\alpha).\cos\frac{1}{2}(\delta'+\delta)}{\sin\frac{1}{2}(\delta'-\delta)}=\mathrm{tang}\,p,\quad\frac{\mathrm{tang}\,\frac{1}{2}(\alpha'+\alpha).\sin\frac{1}{2}(\delta'-\delta)}{\cos\frac{1}{2}(\delta'+\delta)}=\mathrm{tang}\,q
\]
\clearpage\SourceLeaf{390}\HistoricalHead{385}{R}{PRÄZESSION.}\HistoricalFoot{XI1.}{49}
\noindent[und
\[
\begin{array}{r@{\;=\;}l@{\qquad\qquad}r@{\;=\;}l}
2M & 90^0-(A+\varepsilon) & 2u & 90^0+B+\theta t\\
2N & 90^0-(A-\varepsilon) & 2u' & 90^0+B+\theta t'.]
\end{array}
\]

Man kann dann \(M\), \(N\), \(u\), \(u'\) aus den folgenden Gleichungen bestimmen, wobei \(\delta+\pi=\delta'+\pi'=90^0\):
\[
\begin{array}{r@{\;=\;}l@{\qquad}r@{\;=\;}l}
\sin M\sin u & \sin\tfrac12\pi\sin\tfrac12(p-q+\alpha) & \sin M\sin u' & \sin\tfrac12\pi'\sin\tfrac12(p+q+\alpha')\\
\sin N\cos u & \sin\tfrac12\pi\cos\tfrac12(p-q+\alpha) & \sin N\cos u' & \sin\tfrac12\pi'\cos\tfrac12(p+q+\alpha')\\
\cos N\cos u & \cos\tfrac12\pi\sin\tfrac12(p-q-\alpha) & \cos N\cos u' & \cos\tfrac12\pi'\sin\tfrac12(p+q-\alpha')\\
\cos M\sin u & \cos\tfrac12\pi\cos\tfrac12(p-q-\alpha) & \cos M\sin u' & \cos\tfrac12\pi'\cos\tfrac12(p+q-\alpha')
\end{array}
\]
\noindent Für den Polarstern setzen wir mit verbesserten Daten
\[
\begin{array}{r@{\;=\;}l@{\qquad}r@{\;=\;}l@{\qquad}l}
\alpha & 10^0\,55'\,34\overset{\prime\prime}{,}380 & \delta & 87^0\,59'\,41\overset{\prime\prime}{,}12 & (1755)\\
\alpha' & 13\phantom{^0}\,57\phantom{'}\,\phantom{3}7{,}656 & \delta' & 88\phantom{^0}\,19\phantom{'}\,17{,}21 & (1815),
\end{array}
\]
\noindent[woraus man findet]
\[
\begin{array}{r@{\;=\;}l@{\qquad}l@{\;}l@{\qquad}l@{\;}l}
p & 16^0\,34'\,55\overset{\prime\prime}{,}92 & [M=] & \phantom{2}0^0\,13'\,44\overset{\prime\prime}{,}56 & [u\phantom{'}=] & 87^0\,31'\,52\overset{\prime\prime}{,}93\\
q & \phantom{1}1\phantom{^0}\,\phantom{3}7\phantom{'}\,15{,}10 & [N=] & 23\phantom{^0}\,17\phantom{'}\,55{,}78 & [u'=] & 87\phantom{^0}\,57\phantom{'}\,29{,}41
\end{array}
\]
\noindent Bewegung in 60 Jahren [: \(60\theta=\)] \(25'\,36\overset{\prime\prime}{,}48\).

\begin{center}BEMERKUNGEN.\end{center}

Die vorstehenden Notizen dürften durch \textsc{Bessels} Preisschrift (1815) veranlasst sein; insbesondere ist die Notiz I. in das Deckblatt von \textsc{Gauss}' Exemplar dieser Schrift eingetragen.

\textit{Zu Notiz} I: Die Bedeutung der von \textsc{Gauss} gewählten Bezeichnungen ergibt sich aus der nebenstehenden Figur, die die Ansicht vom Zentrum der Himmelskugel aus darstellt. Es seien \(E_0\) die Fundamentalebene der festen Ekliptik zur Zeit \(t_0\), \(E\) und \(E'\) die Lage der Ekliptik und \(A\) und \(A'\) die des Äquators zu den Zeiten \(t\) und \(t'\) und \(S\) der Ort eines Sterns, so ist nach \textsc{Bessels} Bezeichnung

\begin{center}
\GaussFigure{g-046}{
}
\end{center}
\clearpage\SourceLeaf{391}\HistoricalHead{386}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. BEMERKUNGEN.}
\[
%
\]
\noindent Des Weiteren bezeichnet \textsc{Gauss}
\[
%
\]
Es ergeben sich dann im Dreieck \(GQG'\) die Formeln A) und in den rechtwinkligen Dreiecken \(SQN\) und \(SQN'\) die Formeln B). Der Kürze halber bezeichnet \textsc{Gauss} noch
\[
\begin{gathered}
\tfrac{1}{2}q\ \text{mit}\ x\\
\tfrac{1}{2}(\lambda'+\lambda+r-p)\ \text{mit}\ y\\
\tfrac{1}{2}(\lambda'-\lambda+r+p\ \text{mit}\ z.
\end{gathered}
\]
Die Zahlenwerte C) folgen aus den von \textsc{Bessel} auf Seite 46 seiner Preisschrift angegebenen Zahlen, was durch Nachrechnen bestätigt wurde. Bei der Anwendung der Formeln kann die Präzession allein, wie auch zugleich die Nutation berücksichtigt werden.

\textit{Zu Notiz} III: Die Art und Weise, wie \textsc{Gauss} die Größen \(\zeta\), \(P\), \(Q\) einführt, ist nicht leicht zu überblicken: Setzt man \(B+\theta t=2\Delta-90^0\) und schreibt man
\[
\begin{aligned}
\cos\delta\sin\alpha&=-\cos A\cos\varepsilon\cos2\Delta-\sin A\sin\varepsilon=\cos(A+\varepsilon)\sin^2\Delta-\cos(A-\varepsilon)\cos^2\Delta\\
\cos\delta\cos\alpha&=\cos A\sin2\Delta=\left(\frac{\cos(A+\varepsilon)\cos(A-\varepsilon)}{\cos A+\sin\varepsilon}+\cos A+\sin\varepsilon\right)\sin\Delta\cos\Delta,
\end{aligned}
\]
\noindent setzt man weiter
\[
\begin{array}{@{}l@{}}
\tfrac{1}{2}\cos(A+\varepsilon)\sin\Delta=\sin\zeta\sin P\\[2pt]
\tfrac{1}{2}(\cos A+\sin\varepsilon)\cos\Delta=\sin\zeta\cos P\\[2pt]
\dfrac{\cos(A-\varepsilon)}{\cos A+\sin\varepsilon}\cos\Delta=\cos\zeta\sin Q\\[8pt]
\sin\Delta=\cos\zeta\cos Q
\end{array}
\]
\noindent so wird:
\[
\begin{aligned}
\cos\delta\sin\alpha&=\sin2\zeta\sin(P-Q)\\
\cos\delta\cos\alpha&=\sin2\zeta\cos(P-Q)
\end{aligned}
\qquad\text{also}\qquad
\begin{aligned}
\delta&=90^0-2\zeta\\
\alpha&=P-Q.
\end{aligned}
\]
\noindent Die numerische Rechnung ergibt
\[
\begin{aligned}
\sin\zeta\sin P&=(7{,}6034274)\sin\Delta\\
\sin\zeta\cos P&=(9{,}5848857)\cos\Delta\\
\cos\zeta\sin Q&=(9{,}9652653)\cos\Delta\\
\cos\zeta\cos Q&=\sin\Delta,
\end{aligned}
\]
\noindent wobei die eingeklammerten Zahlen Logarithmen sind.

Die etwas abweichenden Werte von \textsc{Gauss} erhält man, wenn man bemerkt, dass die Größen \(\cos\zeta\sin Q\) und \(\cos\zeta\cos Q\) mit einem konstanten Faktor versehen werden konnen. Der Logarithmus dieses Faktors
\clearpage\SourceLeaf{392}\HistoricalHead{387}{R}{PRÄZESSION.}
\noindent bei \textsc{Gauss}' Werten ergibt sich aus dem Vergleich mit den obigen zu 9,9999965; möglicherweise ist dies die Größe \(\cos\frac{31}{2}\,\theta\), die bei der Reduktion des Arguments \(\Delta\) von 1781 auf 1750 aufgetreten sein könnte. Es ist nämlich:
\[
2\Delta-90^0=B_{1781}+\theta\,(t-1781)=B_{1750}+31\,\theta+\theta\,(t-1781)=B_{1781}-31\,\theta+\theta\,(t-1750).
\]

\textit{Zu Notiz} IV: Zur Erleichterung der Übersicht über die Formeln mögen noch die folgenden angeführt werden:
\[\adjustbox{max width=\linewidth}{$\displaystyle 
\mathrm{tg}\,(p-q)=\frac{\sin\alpha'\cos\delta\cos\delta'+\sin\alpha\sin\delta\sin\delta'-\sin\alpha}{(\sin\delta'-\sin\delta)\cos\alpha}=\frac{\sin\alpha\cos\delta\cos\delta'+\sin\alpha'\sin\delta\sin\delta'-\sin\alpha'}{(\sin\delta-\sin\delta')\cos\alpha'}
$}\]
\[
\sin\,(N+M)\sin 2u=\cos\delta\cos\alpha\qquad\qquad\qquad\sin\,(N+M)\sin 2u'=\cos\delta'\cos\alpha'
\]
\[
\begin{aligned}
\frac{\cos\,(N+M)}{\sin\,(N-M)}&=\frac{\sin A}{\sin\varepsilon}=\frac{\sin\alpha'\sin\delta\cos\delta'-\sin\alpha\cos\delta\sin\delta'}{\sin\delta'-\sin\delta}\\
\frac{\cos\,(N+M)}{\cos\,(N-M)}&=\frac{\sin A}{\cos\varepsilon}=\frac{\sin\alpha'\sin\delta\cos\delta'-\sin\alpha\cos\delta\sin\delta'}{\cos\delta'\sin\alpha'-\cos\delta\sin\alpha}.
\end{aligned}
\]
\hfill\textsc{Brendel}.

\begin{center}\rule{4.5cm}{0.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{393}\HistoricalHead{388}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. BRIEFWECHSEL.}
\vspace*{9\baselineskip}
\begin{center}[10.]\end{center}
\begin{center}{\large [ÜBER DIE GRÖSSENORDNUNGEN DER FIXSTERNE.]}\end{center}
\begin{center}\rule{.72\linewidth}{.4pt}\\[2pt]{\small [\textsc{Wilhelm Olbers}, \textit{Sein Leben und seine Werke}, II\,2, Berlin 1909.}\\[-2pt]\rule{.72\linewidth}{.4pt}\end{center}
\begin{center}\textsc{Gauss} an \textsc{Olbers}, Göttingen, 18. März 1821.\end{center}
\noindent. . . . . . . . . . . .

Was die Größenordnungen der Fixsterne betrifft, so kann ich nicht leugnen, dass es mir immer am \textls[120]{zweckmäßigsten} erschienen ist, das Normallicht der einzelnen Ordnungen in geometrischer Progression abnehmen zu lassen. Denn die Natur schneidet keine Ordnungen ab, sondern lediglich unsere Willkür. \textsc{Lalande} hat dieses \textls[120]{Prinzip} auch ausdrücklich ausgesprochen, indem er den Exponenten \(=\tfrac{1}{4}\) setzt, was aber wohl etwas zu viel, d. h. der Nenner zu groß ist, Conn[aissance] des tems XV. p. 383. Es scheint mir auch natürlich, dass diejenigen, die zuerst Ordnungen für die mit bloßen Augen sichtbaren [Sterne] festgesetzt haben, wohl eigentlich ein solches \textls[120]{Prinzip} befolgt haben, wenngleich ohne sich dessen klar bewusst zu sein. Übrigens gebe ich Ihnen gern und umso lieber zu, dass der Lichtabfall von den Sternen 6. bis 7. Größe geringer sei als von der 1. zur 2., da ich hierin Ihrem geübteren Auge mehr traue als meinem eigenen, so wie auch mein eigenes Auge ebenso urteilen würde, wenn auch die helleren Sterne, die man zur ersten Größe zählt, mit hinzugezogen werden. Dagegen würde ich wirklich das \textls[120]{Durchschnitts}verhältnis der Sterne 2. zur 3., das der 3. zur 4. usw. ungefähr für dasselbe gehalten haben wie das der 7. zur 8., indem ich nämlich die Vorstellung der Sterne 7. u[nd] 8. Größe aus der Bezeichnung der \textit{hist}[\textit{oire}] \textit{cél}[\textit{este}], die hierin gleichsam die Gesetzgeberin war, annehme. Gewiss wäre es recht wünschenswert, wenn man durch wirkliche pho-
\clearpage\SourceLeaf{394}\HistoricalHead{389}{R}{GRÖSSENORDNUNGEN DER FIXSTERNE.}
\noindent tometrische Messungen über das Lichtverhältnis der Sterne mehr ins Klare käme, u[nd] dann wäre ich der Meinung, dass es am vorteilhaftesten wäre,
\[
\sqrt[4]{\frac{\text{Licht der Sterne, die unbestritten zur 2. Klasse gehören}}{\text{Licht der Sterne, die zur 6. Klasse gezählt \textls[120]{sind}}}}=\omega
\]
\noindent gesetzt, die nächste ganze Zahl zu
\[
2+\frac{\log\dfrac{\text{Normallicht der 2. Klasse}}{\text{Licht eines Sterns}}}{\log\omega}
\]
\noindent als die Ordnungszahl zu betrachten, wobei alle zur ersten Klasse zählen, bei denen der Wert dieser Formel \(<1\frac{1}{2}\) wäre. Vorbehaltlich besserer Einsicht . . . . . . . . . . . . . .

\begin{center}\rule{1.5in}{0.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{395}\HistoricalHead{390}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE.\quad NACHLASS.}
\vspace*{8\baselineskip}
\begin{center}[11.]\end{center}
\begin{center}\large [ÜBER DIE FREQUENZ VON OPTISCHEN DOPPELSTERNEN.]\end{center}
\begin{center}\rule{.6\textwidth}{.4pt}\\[2pt]{\small [Handschriftliche Eintragung in Handbuch Be (19), Seite 260.]}\\[-2pt]\rule{.6\textwidth}{.4pt}\end{center}
\begin{center}Doppelsterne, bei denen die Distanz nicht über \(\lambda\) Sekunden liegt.\end{center}
Auf einem Teil der Himmelskugel, dessen Fläche \(=4\,\pi k\) ist, befinden sich \(k M\) Sterne regellos verstreut.

Die Wahrscheinlichkeit, dass sich darunter befinden
\[
\begin{array}{@{}l@{\qquad\qquad}c@{\qquad\quad}l@{}}
\text{Doppelsterne} & \text{ist:} & \\[4pt]
\phantom{Dopp}0 & e^{-\omega} & \\[4pt]
\phantom{Dopp}1 & \omega e^{-\omega} & \\[4pt]
\phantom{Dopp}2 & {}^{1}\!/_{2}\,\omega\omega e^{-\omega} & \text{wo}\quad \omega=\dfrac{\lambda\lambda MMk}{8.206\,265^{2}} \\[4pt]
\phantom{Dopp}3 & {}^{1}\!/_{6}\,\omega^{3}e^{-\omega} & \\[4pt]
\phantom{Dopp}4 & {}^{1}\!/_{24}\,\omega^{4}e^{-\omega} & \\[4pt]
\multicolumn{2}{@{}l}{\hspace{5em}\text{u. s. w.}} &
\end{array}
\]
\noindent\hspace*{\parindent}Mittlere zu erwartende Anzahl \(=\omega\).

\vspace{\baselineskip}
\begin{center}BEMERKUNGEN.\end{center}
{\small Wenn zunächst ein Stern auf der gegebenen Himmelsfläche vorhanden ist, so ist die Wahrscheinlichkeit, dass ein zweiter innerhalb eines mit dem Radius \(\lambda\) um den ersten beschriebenen Kreises fällt, gleich \(\alpha=\frac{\lambda^{2}}{4k}\). Zur Vereinfachung der Aufgabe werde weiterhin angenommen, dass Sterne, deren Abstand kleiner als \(\lambda\) ist, zusammenfallen und dass jeder neu hinzukommende Stern, der kein Doppelstern ist, eine Fläche vom Inhalt \(\lambda^{2}\pi\) besetzt. Unter dieser Annahme wird beim Hinzukommen eines weiteren Sterns die besetzte Fläche zu klein angenommen, wenn dieser ein Doppelstern ist, dagegen zu groß, wenn er keiner ist. Doch fällt dieser Fehler nicht ins Gewicht, wenn die gegebene Himmelsfläche nicht äußerst dicht mit Sternen besetzt ist, Doppelsterne also nicht übermäßig häufig sind. Für diesen Fall beanspruchen die \textsc{Gauss}schen Formeln keine Gültigkeit. Die Wahrscheinlichkeit, dass sich unter \(i\) Sternen kein Doppel-\par}
\clearpage\SourceLeaf{396}\HistoricalHead{391}{R}{FREQUENZ VON DOPPELSTERNEN.}
\noindent stern befindet, ist daher
\[
W_0=(1-\alpha)(1-2\,\alpha)(1-3\,\alpha)\dots\Big\{1-(i-1)\,\alpha\Big\}.
\]
\noindent Die Wahrscheinlichkeit dagegen, dass alle Sterne zusammenfallen, dass also ein \(i\)-facher Stern vorhanden ist, der als gleichbedeutend mit \(i-1\) Doppelsternen gezählt wird, wäre
\[
W_{i-1}=\alpha^{i-1},
\]
\noindent welche Formel jedoch aus dem angegebenen Grund nicht stichhält.

Um den allgemeinen Ausdruck abzuleiten, denke man sich der Reihe nach jeweils einen Stern hinzutretend; dann wird die Wahrscheinlichkeit, dass

\noindent\hspace*{6em}a) ein dritter Stern zum Doppelstern wird,\par
\noindent\hspace*{10em}1) und die beiden ersten zusammenfallen . . . . . . . \(\alpha^2\)\par
\noindent\hspace*{10em}2) und die beiden ersten nicht zusammenfallen . . . \((1-\alpha)\,2\,\alpha\)\par
\noindent\hspace*{6em}b) der dritte Stern kein Doppelstern ist,\par
\noindent\hspace*{10em}1) und die beiden ersten zusammenfallen . . . . . . . \(\alpha\,(1-\alpha)\)\par
\noindent\hspace*{10em}2) und die beiden ersten nicht zusammenfallen . . . \((1-\alpha)(1-2\,\alpha)\).

Beim Hinzukommen eines vierten Sterns wird die Wahrscheinlichkeit, dass dieser ein Doppelstern:
\begin{center}

\end{center}
\noindent und die Wahrscheinlichkeit, dass der vierte kein Doppelstern
\begin{center}
%
\end{center}

Dehnt man die Betrachtung auf \(i\) Sterne aus, so findet man die Wahrscheinlichkeit, dass sich darunter ein Doppelstern befindet, gleich
\[\adjustbox{max width=\linewidth}{$\displaystyle 
%
$}\]

Die weitere Entwicklung ergibt für das Vorhandensein von 2, 3, 4, . . . \(n\) Doppelsternen die Wahrscheinlichkeiten
\[
%
\]
\noindent wobei die \(k_n^\nu\) die Kombinationen der Elemente 1, 2, 3, . . . \((\nu-1)\) zur \(n\). Klasse mit Wiederholung bedeuten, und zwar aufgefasst als Produktsummen, also
\clearpage\SourceLeaf{397}\HistoricalHead{392}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE.\quad BEMERKUNGEN.}
\[
\begin{aligned}
k_1^\nu&=1+2+3+\cdots+(\nu-1)\\
k_2^\nu&=1\,.\,1+1\,.\,2+1\,.\,3+\cdots+1\,.\,(\nu-1)\\
&\hphantom{{}=1\,.\,1}+2\,.\,2+2\,.\,3+\cdots+2\,(\nu-1)\\
&\hphantom{{}=1\,.\,1+1\,.\,2}+3\,.\,3+\cdots+3\,(\nu-1)\\
&\hphantom{{}=1\,.\,1+1\,.\,2+1\,.\,3}+\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\\
&\hphantom{{}=1\,.\,1+1\,.\,2+1\,.\,3+\cdots}+(\nu-1)^2\\
\text{u. s. w.}&
\end{aligned}
\]

Die vorstehenden Ausdrücke sind unter den gemachten Voraussetzungen streng. Da aber \(i\) eine große Zahl bedeuten soll, sind sie für die Rechnung ungeeignet und können näherungsweise wie folgt umgeformt werden, wobei sich die von \textsc{Gauss} aufgezeichneten Formeln ergeben.

Wenn \(s\alpha<1\) ist, hat man:
\[
(1-\alpha)\,(1-2\,\alpha)\;\ldots\;(1-s\alpha)=e^{-\alpha R_1^{(s)}-\frac{1}{2}\alpha^2R_2^{(s)}-\frac{1}{3}\alpha^3R_3^{(s)}-\cdots}
\]
\noindent wobei \(R_i^{(s)}=\sum\limits_1^s n^i\) die \textsc{Bernoulli}schen Polynome sind, also
\[
R_1^{(s)}=\frac{s\,(s+1)}{2},\quad R_2^{(s)}=\frac{s}{6}\,(2\,s^2+3\,s+1)\quad\text{u. s. w.}
\]
\noindent Die Reihe im Exponenten konvergiert für \(s\alpha<1\), wird aber divergent (asymptotisch), wenn man nach Potenzen von \(s\) ordnet.

Ist \(s\alpha\) klein, so gilt näherungsweise:
\[
(1-\alpha)(1-2\,\alpha)\;\ldots\;(1-s\,\alpha)=e^{-\frac{1}{2}s^2\alpha}.
\]

Ist ferner, wie vorausgesetzt, \(\alpha\) sehr klein, \(i\) groß, aber \(i\alpha\) klein (\(i^2\alpha\) von endlicher Größenordnung) und \(n\) klein im Vergleich zu \(i\), so kann man setzen:
\[
(1-\alpha)\,(1-2\,\alpha)\;\ldots\;\bigl\{1-(i-n-1)\,\alpha\bigr\}=e^{-\frac{1}{2}i^2\alpha}.
\]

Mit der Bezeichnung von \textsc{Gauss} ist \(\frac{1}{2}i^2\alpha=\omega\), also
\[
W_0=e^{-\omega}
\]
\noindent und zunächst
\[
W_n=\alpha^n e^{-\omega}k_n^{i-n}.
\]

Zur Entwicklung der Produktsummen \(k_n^{i-n}\) kann man die Funktionen betrachten:
\[
\begin{aligned}
f_1\,(m,\nu)&=m+(m+1)+(m+2)+\cdots+(\nu-1)\\
f_2\,(m,\nu)&=mf_1\,(m,\nu)+(m+1)\,f_1\,(m+1,\nu)+\cdots+(\nu-1)^2\\
f_3\,(m,\nu)&=mf_2\,(m,\nu)+(m+1)\,f_2\,(m+1,\nu)+\cdots+(\nu-1)^3\\
\text{u. s. w.,}&
\end{aligned}
\]
\noindent wonach
\[
f_1\,(m,\nu)=\frac{\nu\,(\nu-1)-m\,(m-1)}{2},
\]
\noindent und mithilfe der \textsc{Euler}schen Summenformel
\[
f_n\,(m,\nu)=\sum_m^{\nu-1}xf_{n-1}\,(x,\nu)=\int_m^\nu xf_{n-1}\,(x,\nu)\,dx-\Bigl|\tfrac{1}{2}\,y-\frac{B_1}{2\,!}\,y'+\frac{B_2}{4\,!}\,y'''-+\cdots\Bigr|_m^\nu,
\]
\noindent wobei \(y=xf_{n-1}\,(x,\nu)\) gesetzt ist.

Die strenge Entwicklung dieser Ausdrücke ergibt nacheinander
\[\adjustbox{max width=\linewidth}{$\displaystyle 
\begin{aligned}
f_2\,(m,\nu)&=\tfrac{1}{24}\bigl\{3\,(\nu^2-m^2)^2-2\,(\nu-m)\,(\nu^2-2\,\nu m-5\,m^2)-3\,(\nu-m)\,(\nu+3\,m)+2\,(\nu-m)\bigr\}\\
f_3\,(m,\nu)&=\tfrac{1}{48}\bigl\{(\nu^2-m^2)^3+(\nu-m)\,(\nu^2-m^2)\,(\nu^2+4\,\nu m+7\,m^2)-(\nu-m)\,(3\,\nu^3+5\,\nu^2m-7\,\nu m^2-17\,m^3)\\
&\hphantom{{}=\tfrac{1}{48}\bigl\{(\nu^2-m^2)^3+(\nu-m)\,(\nu^2-m^2)}-(\nu-m)\,(\nu^2+6\,\nu m-17\,\nu^2)+2\,(\nu-m)\,(\nu+3\,m)\bigr\}\\
\text{u. s. w.}&
\end{aligned}
$}\]
\clearpage\SourceLeaf{398}\HistoricalHead{393}{R}{FREQUENZ VON DOPPELSTERNEN.}
Wird \(\nu\) als sehr groß vorausgesetzt, sodass nur die höchste Potenz in diesen Ausdrücken berücksichtigt werden muss, so kann, weil \(m<\nu\) ist, gesetzt werden:
\[
f_n(m,\nu)=\int\limits_m^\nu xf_{n-1}(x,\nu)\,dx,
\]
\noindent womit man die Näherungswerte erhält:
\[
\begin{aligned}
f_1(m,\nu)&=\tfrac{1}{2}(\nu^2-m^2)\\
f_2(m,\nu)&=\frac{1}{2\,.\,4}(\nu^2-m^2)^2\\
&\phantom{=}\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\\
f_n(m,\nu)&=\frac{1}{n!}\left(\frac{\nu^2-m^2}{2}\right)^n,
\end{aligned}
\]
\noindent also
\[
f_n(0,\nu)=\frac{1}{n!}\left(\frac{\nu^2}{2}\right)^n.
\]
\noindent Da nun \(k_n^{i-n}=f_n\SourceUncertain{(}{,}0,i-n-1)\), so wird, wenn wieder \(n\) klein im Vergleich zu \(i\) angenommen wird,
\[
k_n^{i-n}=\frac{1}{n!}\left(\frac{i^2}{2}\right)^n
\]
\noindent also
\[
W_n=\frac{1}{n!}\,\omega^n e^{-\omega}
\]
\noindent und dies ist die \textsc{Gauss}sche Formel.

Für die »mittlere zu erwartende«, d.\,h. die wahrscheinlichste Anzahl von Doppelsternen, entsprechend dem Maximum von \(W_n\), ergibt sich \(n=\omega\); die Rechnung führt bei Annahme von \(kM=100\,000\) Sternen in den \textsc{Herschel}schen Klassen zu den Werten:
\begin{center}
\begin{tabular}{r@{\qquad\qquad}r}
\(\lambda\) & \(n\)\\[2pt]
\(1''\) & \(0{,}03\)\\
\(2''\) & \(0{,}12\)\\
\(4''\) & \(0{,}47\)\\
\(8''\) & \(1{,}88\)\\
\(12''\) & \(4{,}23\)\\
\(16''\) & \(7{,}52\)\\
\(24''\) & \(16{,}92\)\\
\(32''\) & \(30{,}09.\)
\end{tabular}
\end{center}
\begin{flushright}\textsc{Brendel}.\end{flushright}
\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{399}\HistoricalHead{394}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. BRIEFWECHSEL.}
\vspace*{8\baselineskip}
\begin{center}[12.]\\[.6ex]
{\large [ÜBER EIN MIKROMETER\\
ZUR BEOBACHTUNG VON KOMETEN AM MERIDIANKREIS.]}\\[1ex]
\rule{.8\textwidth}{.4pt}\\[-.2ex]
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, Band IV. V., Altona 1862/63.]}\\[-1.2ex]
\rule{.8\textwidth}{.4pt}\end{center}

\begin{center}\textsc{Schumacher} an \textsc{Gauss}, Altona, 8. Oktober 1844.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . Ich muss in meinem Brief vergessen haben zu bemerken, dass sie [eine Beobachtung des Kometen 1844 I am Altonaer Meridiankreis] an den beiden letzten Fäden gemacht wurde, weil der Komet erst dort sichtbar wurde. Bei den anderen Beob[achtungen] ist er nicht an den Fäden beobachtet worden, weil er wegen des Mondscheins überhaupt keine Beleuchtung vertrug, sondern an einem sehr kleinen Kreismikrometer, das der selige \textsc{Repsold} in das Feld des Meridiankreises gesetzt hat und das auch im dunklen Feld sichtbar ist und in dessen Mitte man zur Deklinationsbestimmung den Kometen scharf einstellen kann. Die AR wird aus An- und Austritten am äußeren und inneren Rand beobachtet und beruht also im Allgemeinen auf 4 Zeitmomenten. Ich glaube, diese Beob[achtungen] sind bedeutend sicherer als die \textsc{Rümker}schen, der in seinem Meridiankreis ebenso wenig den Kometen \textls[120]{mit} Beleuchtung und die Fäden \textls[120]{ohne} Beleuchtung sehen kann. Er hilft sich damit, dass er abwechselnd beleuchtet und verdunkelt und das Bild des Kometen ohne Beleuchtung auf die Fäden mit Beleuchtung bezieht . . . . . .\}

\bigskip
\begin{center}\textsc{Gauss} an \textsc{Schumacher}, Göttingen, 14. Oktober 1844.\end{center}
Ich danke Ihnen . . . . . für die Erläuterung der Art, wie die Kometenbeobachtungen in Altona angestellt werden. Hoffentlich geben Sie in dem zugesagten Artikel in den nächsten A[stronomischen] N[achrichten] eine
\clearpage\SourceLeaf{400}\HistoricalHead{395}{R}{KOMETENOKULAR.}\HistoricalFoot{}{50*}
\noindent detaillierte Nachricht über die Art, \textls[120]{wie} Ihr Kreismikrometer angebracht ist, und über die Dimensionen, oder, wenn dies nicht an jener Stelle geschehen wird, teilen Sie mir eine solche Nachricht gelegentlich mit. Wenn dieses Mikrometer nicht ganz unabhängig vom Fadensystem sein soll, so würde es bei meinem Meridiankreis einige Schwierigkeiten bereiten, es \textls[120]{in derselben Ebene}, in der die Fäden liegen, anzubringen, und um Platz zu gewinnen, müsste wohl der äußerste Faden weggenommen werden. Für angemessene Dimensionen würde ich es halten, die Metallbreite des Ringes etwa 1 Millimeter groß zu nehmen und ebenso groß den inneren Durchmesser. Bei meinem Instrument werden 2 Bogenminuten etwa durch \textsuperscript{7}/\textsubscript{8} Millimeter repräsentiert. Übrigens ist mir noch nicht klar, wie es möglich ist, auf diese Art gute Rektaszensionen zu erhalten. Dass man mit großer Schärfe beurteilen kann, ob der Komet in der Mitte eines sehr kleinen Kreises ist, begreife ich wohl, aber da man, um dies möglichst scharf zu haben, doch wenigstens etwas nachhelfen muss, wenn der Komet schon im inneren Raum ist, so passen die beiden ersten Appulse nicht zum 3. und 4. Ich habe gedacht, ich wollte in meinem Instrument anstelle eines kleinen Kreises lieber zwei vertikale Streifen, jeden 1 Mill[imeter] breit, anbringen, den einen vor dem ersten, den anderen nach dem letzten Faden; dies gäbe auch 4 Appulse für die Rektaszension, und es wäre dabei gleichgültig, ob schon genau auf die Höhe eingestellt ist oder nicht. Die Deklination, dächte ich, müsste sich bei einem lichtstarken Kometen auch ohne Lampenbeleuchtung beobachten lassen, indem der Komet selbst die beiden horizontalen Fäden (zumal wenn sie \textls[120]{nicht gar zu fein} sind), \textls[120]{während er auf ihnen bleibt}, notdürftig sichtbar machen sollte. Ich werde demnächst versuchen, ob dies bei dem jetzigen Kometen der Fall ist. Jedenfalls hätte dies dann das Angenehme, dass zwischen den einzelnen Operationen, aus denen eine vollständige Beobachtung besteht, hinlänglich Zeit bleibt, sodass nichts übereilt zu werden braucht . . . . .

\begin{center}\textsc{Gauss} an \textsc{Schumacher}, Göttingen, 18. Juni 1845.\end{center}
\noindent . . . . . . . Wenn Sie meinen Brief zufällig aufgehoben haben, werden Sie die Stelle, an der ich meine Idee für das Kometenokular angegeben habe, leicht finden. Er muss um oder nach Mitte Oktober 1844 geschrieben worden sein.
\clearpage\SourceLeaf{401}\HistoricalHead{396}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. VERÖFFENTLICHUNG.}
\noindent Denn Ihr Brief vom 25. Oktober bezieht sich darauf, indem Sie sagen, Sie wollten sie selbst bald ausführen lassen. Meine Vorrichtung ist nichts als ein Gitterwerk. Die Metallstreifen haben eine Breite von \(1\,{}^{3}\!/_{4}\) Minute, die vertikalen Zwischenräume betragen \(2'\,50''\), und ebenso groß ist der horizontale, sodass 3\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Gauss} schreibt 4.]}\endgroup] quadratische Öffnungen erscheinen. Außerdem geht durch das Zentrum ein vertikaler und ein horizontaler Spinnenfaden; bei Tag oder bei Nacht, wenn das Feld beleuchtet ist, hat man für die Rektaszension 9 Phasen. Für Kometen, wenn sich die Fäden nicht erkennen lassen, 8. In einem solchen Fall wird man den Kometen doch mit aller hinreichenden Schärfe auf die horizontale Mitte bringen können, da sich auch ohne Beleuchtung doch die Fensterchen erkennen lassen. Bei unserem Kometen konnte ich, obgleich ich keine Beleuchtung gebrauchte, doch notdürftig auch die Fäden erkennen. Ich habe schon bemerkt, dass ich eine besondere, mit allem Zubehör versehene Röhre für diese Vorrichtung habe machen lassen; sie hat aber dieselben \textls[120]{Gewinde} wie das Originalrohr, sodass ich außer dem neu von \textsc{Meyerstein} angefertigten Okular auch die 4 ursprünglichen nach Belieben einschrauben kann. Es beobachtet sich recht angenehm damit. Wollen Sie sich selbst einen ähnlichen Apparat machen lassen, so können Sie ohne Nachteil die zwei horizontalen Metallstreifen etwas schmaler machen lassen als die vertikalen. Sonst halte ich die von mir gewählten Dimensionen für recht angemessen. . . . . . .
\begin{center}
\GaussFigure{g-047}{\begin{tikzpicture}[scale=1.5]
\draw[line width=.5pt] (0,0) circle (1);
\begin{scope}
\clip (-1.01,-1.02) rectangle (1.01,1.02);
\draw[line width=1.6pt] (-0.19,-1.0) -- (-0.19,1.0);
\draw[line width=1.6pt] (0.19,-1.0) -- (0.19,1.0);
\draw[line width=.5pt] (-0.07,-1.0) -- (-0.07,1.0);
\draw[line width=.5pt] (0.07,-1.0) -- (0.07,1.0);
\draw[line width=.4pt,dash pattern=on 3pt off 1.5pt] (0,-1.0) -- (0,1.0);
\draw[line width=1.6pt] (-1.0,0.09) -- (1.0,0.09);
\draw[line width=1.6pt] (-1.0,-0.09) -- (1.0,-0.09);
\draw[line width=.5pt] (-1.0,0.03) -- (1.0,0.03);
\draw[line width=.5pt] (-1.0,-0.03) -- (1.0,-0.03);
\end{scope}
\end{tikzpicture}}
\end{center}
\begin{center}\rule{8em}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{402}\HistoricalHead{397}{R}{ANZEIGE.}
\vspace*{6\baselineskip}
\begin{center}\rule{.6\textwidth}{.4pt}\\[2pt]{\small Göttingische gelehrte Anzeigen, 45. Stück, 17. März 1828.}\\[-2pt]\rule{.6\textwidth}{.4pt}\end{center}

Bei Vandenhoek \& Ruprecht: \textit{Theorie der astronomischen Strahlenbrechung} von Dr. J. C. \textsc{Eduard Schmidt}, Privatdozenten an der Universität zu Göttingen. VI und 102 Seiten in 4. 1828.

Die Bestimmung der wahren Größe der Refraktion, die ein von einem Gestirn zur Erde gelangender Lichtstrahl bei seinem Durchgang durch die Luft erfährt, ist bei der Reduktion der astronomischen Beobachtungen ein so wichtiges Element, dass ein Beitrag zu den Untersuchungen, die die berühmtesten Mathematiker über diesen Gegenstand angestellt haben, den Astronomen immer willkommen sein wird. Der Verf. der vorliegenden Schrift hat bei seinen Untersuchungen vor allem darauf abgezielt, die Refraktionen bloß aus solchen Bestimmungen herzuleiten, die sich ohne vorhergegangene astronomische Beobachtungen darstellen ließen; denn die Refraktionskonstante, die \textsc{Delambre} aus astronomischen Beobachtungen berechnet hat, lässt sich ebenso, wie es \textsc{Biot} und \textsc{Arago} getan haben, aus dioptrischen Versuchen herleiten.

Indem der Verf. den Satz zugrunde legt, dass die Brechung der Lichtstrahlen durch eine Anziehung der brechenden Materie auf das Licht hervorgebracht wird, die nur in unmerklichen Entfernungen wirkt, beweist er zuerst, dass die Summe aller einzelnen Anziehungen der einzelnen Teile der brechenden Materie stets nach der Linie gerichtet sein wird, die durch das angezogene Lichtteilchen gelegt ist und senkrecht auf der brechenden Oberfläche steht. Aus dieser Eigenschaft werden dann die Differentialgleichung der Bahn des Lichtteilchens in Polarkoordinaten und der Differentialausdruck der Refraktion abgeleitet, dessen Integration sogleich für den Fall bewerkstelligt werden kann, dass die Erde als eben angenommen wird, weil dann die Abnahme der Dichte der Atmosphäre nicht weiter in Betracht kommt.

Um nun aber die Differentialformel der Refraktion in demjenigen Fall,
\clearpage\SourceLeaf{403}\HistoricalHead{398}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE.\quad VERÖFFENTLICHUNG.}
\noindent der in der Natur stattfindet, integrieren zu können, muss man notwendigerweise das Gesetz bestimmen, dem die Abnahme der Dichte in den verschiedenen Höhen über der Erdoberfläche folgt. Diese Dichte hängt von der Temperatur und dem Druck ab, die in den verschiedenen Luftschichten herrschen, und der Verf. nimmt für den Ausdruck der Temperatur die Formel
\[
\frac{1+0{,}00375\,t}{1+0{,}00375\,t'}=1-\frac{z}{b}
\]
\noindent an, wobei \(t\) die Temperatur nach dem Zentesimalthermometer in der Entfernung \(z\) von der Oberfläche der Erde, \(t'\) die Temperatur an der Oberfläche selbst und \(b\) die Höhe der Atmosphäre bedeutet. Diese Formel genügt im Allgemeinen allen Beobachtungen, die man über die Abnahme der Temperatur in höheren Luftschichten angestellt hat, indem die Abnahme der Temperatur gleichförmig gefunden wird und sie außerdem bei größerer Kälte am Erdboden langsamer vonstattengeht als bei höheren Temperaturen. Indem dieses Gesetz mit den allgemeinen Gesetzen des Gleichgewichts flüssig-elastischer Körper verbunden wird, findet der Verf. das mit \(\omega\) bezeichnete Verhältnis der Dichte der Luft in der Entfernung \(z\) von der Erdoberfläche zur Dichte an der Oberfläche selbst mittels der Formel
\[
\log.\,\omega=m\log\cdot\frac{a(b-z)}{b(a+2z)}-\log\cdot\frac{b-z}{b},
\]
\noindent wobei \(a\) den Halbmesser der Erde \(=6\,366\,198\) Meter bedeutet und
\[
m=\frac{6{,}063976}{1+0{,}00375\,t'}
\]
\noindent genommen wird. Die noch übrig bleibende unbekannte Größe \(b\) findet der Verf. aus den Beobachtungen an Barometer und Thermometer, die \textsc{Gay Lussac} bei seiner Luftschifffahrt angestellt hat,
\[
=49\,100\ \text{Meter},
\]
\noindent eine Zahl, die die Höhe der Atmosphäre ausdrückt. Hierauf folgen einige Vergleiche der nach dieser Formel berechneten Dichten mit denjenigen, die man auf den Gipfeln verschiedener Berge beobachtet hat, und beide Resultate stimmen im Allgemeinen bis auf den 400\,sten Teil miteinander überein. Nur die Beobachtung auf dem Chimborasso macht eine Ausnahme, bei der sich der Unterschied auf \(\frac{1}{64}\) beläuft. Dieser in der heißen Zone liegende
\clearpage\SourceLeaf{404}\HistoricalHead{399}{R}{ANZEIGE.}
\noindent Berg musste aber, wie man leicht voraussehen konnte, eine andere Höhe der Atmosphäre ergeben als in der gemäßigten Zone, und man findet für die heißen Gegenden eine Höhe der Atmosphäre von \(57\,500\) Meter, sodass also die Höhe zum Äquator hin zunimmt.

Die in den folgenden Paragraphen angestellten Untersuchungen über die Ableitung der Höhe der Atmosphäre aus der Dämmerung ergeben, je nachdem man die verschiedenen Bestimmungen der Astronomen über die Dauer der Dämmerung zugrunde legt, sehr voneinander abweichende Resultate, indem aus diesen für die Höhe der Atmosphäre Werte zwischen \(31\,900\) und \(67\,800\) Meter folgen, die aber im Mittel doch wieder auf die frühere Höhe zurückweisen.

Nachdem der Verf. die terrestrische Refraktion betrachtet hat, geht er zur eigentlichen Entwicklung der Differentialformel für die astronomische Refraktion über, deren Darlegung von \S\,\(13\) bis \S\,\(22\) ausgeführt ist. Die dabei angewandten analytischen Transformationen und Integrationen, die in völliger Allgemeinheit durchgeführt sind, sodass sich die gefundenen Formeln für jede beliebige Höhe der Atmosphäre anwenden lassen, übergehen wir und bemerken nur, dass sich im Fall der Horizontalrefraktion die Reihe, welche die Refraktion ausdrückt, durch die vom Herrn Hofrat \textsc{Gauss} in der Abhandlung \textit{Disquisitiones gen. circa Seriem inf.} Commentt. recent. Soc. Gott. Vol. II[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke III, S. 123 ff.]}\endgroup] eingeführte merkwürdige Funktion \(\Pi z\) angeben lässt. Der Verf. findet ihren Wert bei einem Barometerstand von \(76\) Zentimeter und \(+\,2^0\,8\) nach dem Zentesimalthermometer \(=36'\,4''\,8\).

Hierauf stellt der Verf. die gefundenen allgemeinen Formeln mithilfe der angegebenen Höhe der Atmosphäre von \(49\,100\) Meter numerisch dar und berechnet daraus eine Tafel, die bis zu \(70^0\) Zenitdistanz von Grad zu Grad, bis \(80^0\) in halben Graden und von da bis \(90^0\) von zehn zu zehn Minuten durchgeführt ist. Dazu sind noch zwei Tabellen hinzugefügt, die zur Korrektur der Refraktion wegen Barometer und Thermometer dienen, und ein darauf folgendes Beispiel erläutert den Gebrauch der Tafeln. Die hierbei verwendete Beobachtung ist bei einer scheinbaren Zenitdistanz von \(85^0\,59'\,41''\), bei einer Temperatur von \(-\,45^0\) Fahrenheit und einem Barometerstand von \(29''\,32\) englischem Maß gemacht worden, und die beobachtete Refraktion beträgt
\clearpage\SourceLeaf{405}\HistoricalHead{400}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. VERÖFFENTLICHUNG.}
\noindent \(14'\,56''\), während die aufgestellte Theorie \(14'\,54''34\), also nur einen unmerklichen Unterschied ergibt. Zur besseren Übersicht über die Übereinstimmung der Theorie mit den Beobachtungen hat der Verf. eine Reihe beobachteter Refraktionen in großen Zenitabständen von \textsc{Bradley} und \textsc{Groombridge} zusammengestellt, und es ergibt sich daraus, dass die Unterschiede mit wechselnden Vorzeichen stets nur gering sind.

Die in den folgenden Paragraphen angestellten Untersuchungen enthalten eine Formel, die den Logarithmus der Refraktion mittels des Logarithmus der Tangente der scheinbaren Zenitdistanz und einer hinzuzufügenden Korrektur angibt, nebst einer zweiten Formel, welche die Refraktion ohne Rücksicht auf das Gesetz der Abnahme der Dichte bis zu einer ziemlich großen Zenitdistanz darstellt. Daran schließen sich allgemeine Untersuchungen über die durch die Veränderung der Höhe der Atmosphäre hervorgebrachten Änderungen der Refraktion an, wobei der Verf. die Notwendigkeit ausspricht, für jeden Beobachtungsort eine andere Tafel zu berechnen, wenigstens für die nahe am Horizont auftretenden Refraktionen.

Das Ganze schließt mit einer analytischen Untersuchung über die Änderungen der Strahlenbrechung, wenn die Luftschichten das von \textsc{Pictet} und \textsc{Six} gefundene Gesetz der Temperatur befolgen, wonach nach Sonnenuntergang die Temperatur in geringen Höhen über der Erdoberfläche anfangs zunimmt und dann so abnimmt, dass in einer Höhe von 73 Meter die Wärme der an der Erde wieder gleichkommt. Das vom Verf. gewählte Zahlenbeispiel zeigt, dass, wenn man an der Oberfläche und in der Höhe von 73 Meter die Temperatur \(=0\), in einer Höhe von 36,5 Meter die Temperatur \(=+2^0\) annimmt, die Horizontalrefraktion um \(7'\,8''\,1\) größer ausfällt als im gewöhnlichen Zustand der Atmosphäre, sodass in dem Teil der Luft von der Erdoberfläche bis zu einer Höhe von 73 Meter eine positive Refraktion von \(753''\,1\) und eine negative von \(102''2\) stattfindet. In größeren Höhen wird der Unterschied unmerklich.

\vspace{2\baselineskip}
\begin{center}BEMERKUNGEN.\end{center}
{\small Die in den Göttingischen Gelehrten Anzeigen erschienenen Besprechungen wissenschaftlicher Veröffentlichungen tragen nicht den Namen des Referenten; bei der Herausgabe der ersten sechs Bände dieser Werke hat \textsc{Schering} daher die Urheberschaft der von \textsc{Gauss} verfassten Rezensionen anhand der Rechnungs-}
\clearpage\SourceLeaf{406}\HistoricalHead{401}{R}{ANZEIGE.}
\noindent bücher der K. Gesellschaft der Wissenschaften feststellen müssen (Werke VI, S. 654). Seitdem ist in den Nachrichten der Gesellschaft aus dem Jahr 1887 als Ergänzungsheft ein Aufsatz von F. \textsc{Wüstenfeld}, „\textit{Die Mitarbeiter an den G. G. A. in den Jahren 1801 bis 1830}“ erschienen, in dem ein Verzeichnis der Verfasser aller Aufsätze und Besprechungen bis 1830 zusammengestellt ist. In diesem Verzeichnis ist auch die im Vorstehenden abgedruckte, im VI. Band der Werke nicht aufgenommene Besprechuug \textsc{Gauss} zugeschrieben, während andererseits als Verfasser der Werke VI, S. 489 abgedruckten Anzeige von \textsc{Zach}, \textit{Tabulae speciales aberrationis et nutationis}, nicht \textsc{Gauss}, sondern \textsc{Harding} angegeben ist.

Indessen scheint in dem Register von \textsc{Wüstenfeld} das Vorkommen von Irrtümern nicht ganz ausgeschlossen, da darin die Anzeigen von \textsc{Oltmans}, \textit{Conspectus longitudinum et latitudinum geographicarum} (G. G. A. 1808, S. 1928, Werke VI, S. 509) und die von \textsc{Mollweide}, \textit{De methodo ab Archimede adhibita etc.} (G. G. A. 1808, S. 49, Werke IV, S. 357), die anscheinend auch von \textsc{Gauss} herrühren, ganz fehlen.
\begin{flushright}\textsc{Brendel}.\end{flushright}
\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\pdfbookmark[0]{BEWEGUNG DES SONNENSYSTEMS.}{de-div-410-0}\hypertarget{de-div-410-0}{}\zlabel{de-div-410-0}\SourceLeaf{410}\HistoricalHead{405}{R}{GÖTTINGER PREISFRAGE VOM JAHR 1819.}
\vspace*{8\baselineskip}
\begin{center}{\LARGE\bfseries A) VERÖFFENTLICHUNGEN UND BRIEFWECHSEL.}\end{center}
\begin{center}{\large\bfseries [I) HAUPTPREISFRAGE\textsuperscript{1}) DER GÖTTINGER SOZIETÄT. DER WISSENSCHAFTEN VOM JAHR 1819 FÜR DEN NOVEMBER 1822, BETREFFEND DIE BEWEGUNG DES SONNENSYSTEMS\textsuperscript{*}).]}\end{center}
\noindent\begin{minipage}[t]{.475\textwidth}\setlength{\parindent}{1.2em}\begin{otherlanguage}{latin}
Bekanntlich haben einige Astronomen aus den beobachteten Eigenbewegungen der Fixsterne eine Eigenbewegung unseres Sonnensystems in Richtung auf das Sternbild des Hercules vermutet.

Neuere Untersuchungen anderer haben diese Bewegung zwar keineswegs bestätigt, die Sache jedoch noch nicht ins Reine gebracht; und obwohl sie zeigen, dass in den bisher beobachteten Eigenbewegungen die Wirkung der Eigenbewegung unseres Sonnensystems keineswegs überwiegt, nehmen sie doch nicht die Hoffnung, dass es durch eine genauere, auf die Wahrscheinlichkeitsrechnung gestützte Untersuchung gelingen werde, in jenen Bewegungen der Fixsterne jedenfalls auch Spuren dieser Bewegung der Sonne zu erkennen.

Daher wünscht die K[önigliche] G[esellschaft] d[er] W[issenschaften]

eine neue und genaue Untersuchung der an den Fixsternen beobachteten Eigenbewegungen, um, wenn möglich, die wahrscheinlichste Richtung der Bewegung unseres Sonnensystems zu ermitteln.
\end{otherlanguage}\end{minipage}\hfill\vrule\hfill\begin{minipage}[t]{.475\textwidth}\setlength{\parindent}{1.2em}
Bekanntlich haben einige Astronomen in den beobachteten eigenen Bewegungen der Fixsterne eine Bewegung unseres Sonnensystems in Richtung auf das Sternbild des Hercules zu erkennen[**)] geglaubt.

Neuere Untersuchungen anderer Astronomen haben dies zwar nicht bestätigt, erschöpfen jedoch den Gegenstand nicht, und obgleich sie zeigen, dass in den beobachteten eigenen Bewegungen die Wirkung der eigenen Bewegung unseres Sonnensystems nicht überwiegend vorherrscht, schließen sie die Hoffnung nicht aus, dass eine strengere Untersuchung, gestützt auf die Wahrscheinlichkeitsrechnung, in jenen noch die Spuren von dieser[***)] erkennen könne.

Die Kön. Sozietät wünscht demnach\,:

Eine neue sorgfältige Diskussion der beobachteten eigenen Bewegungen der Fixsterne, um wenn möglich die wahrscheinlichste Richtung der Bewegung unseres Sonnensystems zu ermitteln.
\end{minipage}

\vspace{1ex}\noindent\rule{.25\textwidth}{.4pt}

{\footnotesize
[1) Bemerkungen und fortlaufend nummerierte Anmerkungen siehe in Teil C am Schluss dieser Abteilung.]

[*) Diese Hauptpreisfrage wurde in den \textit{Göttingischen Gelehrten Anzeigen} dreimal veröffentlicht (1819, S. 1935; 1820, S. 1933; 1821, S. 1897); laut Gött. Gel. Anz. 1822, S. 1939, hat sich jedoch bis zum letzten Einlieferungstermin, dem 30. Sept. 1822, niemand um den ausgesetzten Hauptpreis von fünfzig Dukaten beworben.]

[**) Abweichende Lesart: Statt »\textls[120]{des Hercules zu, zu erkennen}« steht im Jahrgang 1821, S. 1898 nur »\textls[120]{des Hercules zu erkennen}«.]

[***) Im Originaltext steht hier in allen drei Jahrgängen »\textls[120]{die Spuren von diesen}«; es sollte aber, wie der lateinische Text zeigt, »\textls[120]{die Spuren von dieser}« heißen.]

}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{411}\HistoricalHead{406}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\begin{center}\large\bfseries [II) STÜCKE AUS DEM BRIEFWECHSEL ZWISCHEN BESSEL, GAUSS UND OLBERS IN DEN JAHREN 1821 BIS 1826 (S. 406---432)].\end{center}
\noindent\rule{\textwidth}{.4pt}
\begin{center}\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II 2, Berlin 1909.\enspace Briefwechsel zwischen \textsc{Olbers} und \textsc{Bessel}, 2. Band, Leipzig 1852.\enspace Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Leipzig 1880.]\end{center}
\noindent\rule{\textwidth}{.4pt}
\begin{center}\textsc{Olbers} an \textsc{Gauss}.\enspace Bremen, 25. November 1821.\end{center}
[. . . . . Ich hoffe, Sie haben sich nun von den Beschwerden Ihres mühsamen Messungsgeschäfts erholt und die Unruhen des kurzen königlichen Besuchs überstanden, und so darf ich es wohl wagen, Sie um Ihren Rat und Ihre Belehrung bei einer kleinen Untersuchung zu bitten, der ich in diesen Tagen mehrere Stunden gewidmet habe.

Bekanntlich hatten \textsc{Prevost} und \textsc{Herschel} aus den ihnen bekannten eigenen Bewegungen der Fixsterne ungefähr die Richtung zu bestimmen versucht, in der sich unsere Sonne bewegt, und ein ziemlich übereinstimmendes Resultat bloß aus allgemeinen geometrischen Betrachtungen gefunden. \textsc{Wurm}, \textsc{Burckhardt} und \textsc{Biot} fanden indessen, als sie die Analyse auf diese Frage anwandten, die \textsc{Herschel}sche Angabe keineswegs bestätigt. Durch \textsc{Bessel} sind uns die eigenen Bewegungen der Fixsterne viel genauer bekannt geworden; allein auch er glaubt aus den eigenen Bewegungen von 71 Sternen, die über \(22''\) in 45 Jahren betragen, schließen zu müssen, dass sich daraus noch nichts über die Richtung der eigenen Bewegung unserer Sonne schließen lasse (Fund. Astron. Sect. XII)[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Zitat siehe Seite 411, Fußnote; die Liste der 71 Sterne S. 452---453.]}\endgroup]. Als ich diese 71 Sterne und noch 6 andere, also 77 Sterne, deren eigene Bewegung am größten und also am zuverlässigsten bekannt ist, näher untersuchte, war doch in den Bewegungen in Rektaszension wenigstens eine Beziehung auf gewisse Punkte unverkennbar. Es waren nämlich von diesen 77 Sternen \hfill{\small [vgl. [6], S. 412]}
\begin{center}
[1]\quad$\left\{\begin{tabular}{@{}l r c r c c r c c r c@{}}
im & 1. & Quadr. & 20, & davon & gehen & 12 & vorwärts & und & 8 & rückwärts\\
» & 2. & » & 16, & » & » & 1 & » & » & 15 & »\\
» & 3. & » & 21, & » & » & 4 & » & » & 17 & »\\
» & 4. & » & 20, & » & » & 15 & » & » & 5 & »
\end{tabular}\right.$
\end{center}
Es besteht also doch wohl kein Zweifel, dass sich unsere Sonne ungefähr gegen den \(270^0\) des Äquators bewegt. Es kam nun darauf an, dies näher zu bestimmen.
\clearpage\SourceLeaf{412}\HistoricalHead{407}{R}{OLBERS' ENTWURF.}
Wenn man die Rektaszension des Punkts, gegen den sich unsere Sonne bewegt, \(=A\), dessen Deklination \(=D\) und dann[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Genauere Angaben über \textsc{Olbers}' Apexberechnung siehe S. 414.]}\endgroup]
\par\noindent\hspace*{2em}[2]\hfill\(\mathrm{cotang}\,D\,.\cos A=P\)\ \ und\ \ \(\mathrm{cotang}\,D\,.\sin A=Q\)\hfill\hbox{}\par
\noindent setzt, so erhält man für jeden Stern leicht eine Gleichung von der Form
\par\noindent\hspace*{2em}[3]\hfill\(a\,.\,P+b\,.\,Q-c=\varepsilon.\)\hfill\hbox{}\par
Hier sind \(a\), \(b\), \(c\) bekannte Größen; \(\varepsilon\) aber hängt von der eigentümlichen Bewegung des Sterns ab. Wäre der Stern selbst unbeweglich und seine beobachtete Bewegung bloß scheinbar durch das Fortrücken unseres Sonnensystems hervorgebracht, so würde freilich
\par\noindent\hspace*{2em}[4]\hfill\(\varepsilon=0\)\hfill\hbox{}\par
\noindent sein, und man könnte aus zwei Sternen \(P\) und \(Q\) bestimmen. So oder auf eine ähnliche Art ist man bisher verfahren: Man hat \(P\) und \(Q\) aus 2 oder höchstens aus dem Mittel von ein paar Sternen bestimmt und dann freilich gefunden, dass andere Sterne mit diesen Werten von \(P\) und \(Q\) nicht übereinstimmen wollten. Es kann schlechterdings nicht erlaubt sein, \(\varepsilon=0\) zu setzen. Aber da \(\varepsilon\) innerhalb gewisser Grenzen, soviel wir bisher wissen, alle möglichen positiven und negativen Werte mit gleicher Wahrscheinlichkeit haben kann, so wird die Summe aller \(\varepsilon\) bei einer großen Anzahl von Sternen nahezu \(=0\) oder doch sehr klein sein. Ich habe also für alle 77 Sterne die Koeffizienten \(a\), \(b\) und \(c\) der Gleichung \(a\,.\,P+b\,.\,Q-c=\varepsilon\) berechnet. Nun scheint es mir, und darüber möchte ich gern Ihre Belehrung haben, dass man hier \textls[120]{nicht} die Methode der kleinsten Quadrate anwenden müsse, um \(P\) und \(Q\) zu bestimmen. Denn nicht die Summe aller Quadrate von \(\varepsilon\) soll ein Minimum werden, sondern die Summe der \(\varepsilon\) selbst, nach ihren algebraischen Vorzeichen genommen, \(=0\). Gebraucht man die Methode der kleinsten Quadrate nicht, so wird sich das Willkürliche, das dann in der Bestimmung von \(P\) und \(Q\) bleibt, dadurch aufheben, dass man die 77 Gleichungen in zwei Gruppen teilt, von denen die eine alle die enthält, bei denen \(c\) positiv, die andere alle die, bei denen \(c\) negativ ist. So erhält man zwei Gleichungen, in denen \(\Sigma c\) sehr groß ist, und da der positive oder negative Wert von \(\varepsilon\) von dem von \(c\) ganz unabhängig ist, so wird doch \(\Sigma\varepsilon\) für jede Gruppe sehr klein sein. --- Sagen
\clearpage\SourceLeaf{413}\HistoricalHead{408}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\noindent Sie mir doch mit ein paar Worten, lieber \textsc{Gauss}, ob ich hier auf dem rechten Weg bin. . . . . . .\}

\begin{center}\textsc{Olbers} an \textsc{Gauss}. Bremen, 11. Dezember 1821.\end{center}
\{. . . . . Sie werden einen Brief von mir[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Olbers} meint seinen auf S. 406—408 abgedruckten Brief vom 25. November 1821.]}\endgroup] vorgefunden haben, in dem ich von einigen Untersuchungen sprach, die ich über die Richtung der eigenen Bewegung unserer Sonne angestellt habe. Sehr bald darauf sah ich aus den G.\,G.\,A., dass die Sozietät eine Preisfrage[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Die Preisfrage ist oben S. 405 abgedruckt.]}\endgroup] über diese Richtung gestellt hat. Damit werden nun meine Rechnungen ganz unnütz: Denn Sie können sich leicht denken, dass ich mich nicht um einen solchen Preis bewerben werde und dass ich weder Lust noch Geschick habe, die feinen Untersuchungen anzustellen, die wir hoffentlich dieser Preisfrage[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup] zu verdanken haben werden. — Aber doch möchte ich die Bitte wiederholen, ob Sie nicht die Güte haben wollen, mich mit ein paar Worten zu belehren, wie man hier die Wahrscheinlichkeitsrechnung am besten anwendet, umso mehr, als mir die Methode der kleinsten Quadrate ein von der anderen, die ich vorzuziehen geneigt wäre, ziemlich abweichendes Resultat gibt. . . . .\}

\begin{center}\textsc{Gauss} an \textsc{Olbers}. Göttingen, den 18. Dezember 1821[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Gauss}' Brief vom 18. Dezember 1821 ist sein erster Brief über den Gegenstand, wird daher im Folgenden als sein »erster Apexbrief« bezeichnet und hat sich, wie aus der Erwähnung der Preisfrage hervorgeht, mit \textsc{Olbers}' Brief vom 11. Dezember 1821 gekreuzt; vgl. die Bemerkungen und fortlaufend nummerierten Anmerkungen in Teil C am Schluss dieser Abteilung.]}\endgroup].\end{center}
\noindent\hspace*{\parindent}. . . . . Sehr interessant sind mir Ihre Rechnungen über die eigene Bewegung der Sonne. Die Aufgabe ist übrigens, auf meine Veranlassung, schon vor 2 Jahren gestellt worden {\small[S.~405]}, und das Wenige, was ich damals selbst erst in Beziehung auf sie gearbeitet hatte, ist nicht aufbewahrt und mir aus dem Gedächtnis gekommen. Es wird nicht ganz leicht sein, die echte Lösung bloß aus den Prinzipien der Wahrscheinlichkeitsrechnung abzuleiten; und ich bin in diesen Tagen viel zu sehr mit ganz heterogenen, zum Teil sehr unangenehmen Dingen beschäftigt gewesen, als dass ich \textls[120]{daran} nur hätte denken können. Darf ich aber auf einen gewissen vorgreifenden Takt einiges Gewicht legen,
\clearpage\SourceLeaf{414}\HistoricalHead{409}{R}{ERSTER VERSUCH.}\HistoricalFoot{XI1.}{52}
\noindent so wird eine solche Lösung am Ende mit der zusammenfallen müssen, bei der man mit der angenommenen Richtung der \(\odot\) Bewegung \textls[120]{so viel wie möglich} von den eigenen \textls[120]{beobachteten} Bewegungen der Sterne wegerklären kann {\small[[30\,a], S.~421]}, oder die Summe der Quadrate der eigenen Bewegungen, von denen man nichts mehr wegerklären kann, muss ein Minimum werden[\textsuperscript{2})]. In dieser Beziehung sind dann 2 Fälle zu unterscheiden. Wenn die eigene beobachtete Bew[egung] auf der Himmelskugel \(PP'\) mit der Richtung \(PS\) einen spitzen Winkel macht [Fig. 1], so lässt sich gar nichts wegerklären, u[nd] solche Sterne müssen daher ganz aus der Rechnung wegfallen[\textsuperscript{3})].

Ist hingegen jener Winkel stumpf [Fig. 2], so \textls[120]{kann} \(PQ\) Folge der eigenen
\begin{center}
\begin{minipage}[b]{.47\textwidth}\centering
\GaussFigure{g-048}{\begin{tikzpicture}[scale=.8,font=\sffamily\scriptsize]
\draw[thick] (0,0)--(4.6,2.15);
\draw[thick,-stealth] (0,0)--(1.92,2.3);
\draw[densely dotted] (1.95,2.35)--(2.5,1.17);
\foreach \p in {(0,0),(1.95,2.35),(2.5,1.17),(4.6,2.15)} \draw[fill=white] \p circle (.07);
\path (0,0)--(1.95,2.35) node[midway,sloped,above] {m pr. obs.};
\node[left] at (-.02,.05) {P};
\node[below] at (.35,-.08) {[Stern]};
\node[above] at (1.95,2.4) {P'};
\node[above right] at (2.4,1.17) {Q};
\node[above] at (4.6,2.25) {S};
\node[right] at (4.62,2.0) {[Apex]};
\node[font=\sffamily\tiny,align=left] at (4.0,1.55) {wohin die\\Sonne geht};
\end{tikzpicture}}\\[1ex]
{\footnotesize[Figur 1\,*):\\ Auszuschließender, ungünstiger, rückläufiger oder retrograder Stern \(P\), der sich dem Apex \(S\) nähert.]}
\end{minipage}\hfill\vrule\hfill
\begin{minipage}[b]{.47\textwidth}\centering
\GaussFigure{g-049}{\begin{tikzpicture}[scale=.8,font=\sffamily\scriptsize]
\draw[thick] (0,0)--(0,1.65);
\draw[densely dashed] (0,1.65)--(-.05,4.5);
\draw[densely dashed] (-.05,4.5)--(1.1,4.5);
\draw[thick,-stealth] (0,1.65)--(1.07,4.42);
\foreach \p in {(0,0),(0,1.65),(-.05,4.5),(1.1,4.5)} \draw[fill=white] \p circle (.07);
\path (0,1.65)--(1.1,4.5) node[midway,sloped,below] {m.pr.obs.};
\node[left] at (-.1,4.5) {Q};
\node[right] at (1.12,4.55) {P'};
\node[left] at (-.05,1.6) {P};
\node[right,rotate=15] at (.05,1.72) {[Stern]};
\node[right] at (.03,.08) {S};
\node[below,rotate=20] at (.1,-.12) {[Apex]};
\end{tikzpicture}}\\[1ex]
{\footnotesize[Figur 2\,*):\\ Günstiger, d.\,h. sich vom Apex \(S\) entfernender Stern \(P\).]}
\end{minipage}
\end{center}
\noindent\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In beiden Figuren: \(PP'=\) beobachtete Eigenbewegung an der Sphäre nach Größe und Richtung; \(PS=\) Großkreisbogen vom Stern \(P\) zum Apex \(S\); \(P'\,Q\) senkrecht zu \(PS\).]}\endgroup Bew[egung] der \(\odot\) sein, und \(QP'\) ist die kleinste wirkliche eigene Bewegung, die nicht wegerklärt werden kann. In der Fig[ur] 1 war dies nicht der Fall, u[nd] eigentlich ist dort die wirkliche eigene Bew[egung] größer als \(PP'\), obwohl man wegen des unbekannten Verhältnisses der Entfernung zu der Geschwindigkeit der \(\odot\) nicht weiß, um wie viel; je größer jene gedacht wird, desto geringer wird die Vergrößerung. Ich meine also, man soll den Punkt \(S\) da auf die Himmelskugel setzen[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textls[120]{Erste Apexdefinition}: Quadratsumme der Lote \(P'\,Q\) aller günstigen Sterne gleich Minimum. Vgl. \textsc{Bessels} Apexdefinition S. 427 unten.]}\endgroup], wo die Summe aller \((P'Q)^2\), die im Fall der Fig[ur] 2 sind, ein Minimum wird[\textsuperscript{4})] \(=s\). Für ein anderes \(S\), dem vorigen
\clearpage\SourceLeaf{415}\HistoricalHead{410}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\noindent unendlich nahe, wird dann jene Summe der Quadrate die Form bekommen

\noindent\hspace*{2\parindent}[5]\hfill\(s+a(dA)^2+2b(dD)(dA)+c(dD)^2\)\hfill\null

\noindent und die Koeffizienten \(a\) und \(c\) werden dann mit den Gewichten der Bestimmung von \(A\) u[nd] \(D\) in einen einfachen Zusammenhang treten. So \textls[120]{ahne} ich die Auflösung. Die Rechnungsformeln habe ich nicht entwickelt[\textsuperscript{5})], sie können aber wohl nicht sehr schwierig sein. Die eigentliche Schwierigkeit liegt dann aber darin, dass man, solange \(S\) noch unbekannt ist, noch nicht weiß, welche Sterne auszuschließen sind. Man wird also wohl die Rechnung mehr als einmal machen müssen. Einmal vielleicht, indem man gar keine Sterne ausschließt. Nachdem man die auszuschließenden Sterne jetzt erkannt hat, macht man die 2. Rechnung, die ein etwas verändertes Resultat geben u[nd] vielleicht zu einer 3. nötigen wird, indem einige der beim 2. Mal ausgeschlossenen Sterne wieder aufgenommen u[nd] andere ausgeschlossen werden. Eine 4. Rechnung wird schwerlich nötig sein[\textsuperscript{6})]. Diese Methode hat wenigstens die Vermutung für sich, dass alle Willkürlichkeit wegfällt, u[nd] dass, welche Fundamentalebene auch gewählt wird, bei denselben Daten auch dasselbe Resultat herauskommen muss.

Übrigens glaube ich, dass das Endresultat wohl nicht viel von dem verschieden sein wird, was Ihre 2. Methode ergibt. Genau kann ich über diese nicht urteilen, da Sie die Festlegung der Größen \(a\), \(b\), \(c\), \(\varepsilon\) nicht angegeben haben[\textsuperscript{7})]; denn völlig bestimmt scheinen sie nicht, da ein beliebiger Faktor hinzugedacht werden kann. Ich vermute[\textsuperscript{7a})], dass Ihr \(\varepsilon=\frac{\sin\Delta}{\sin D}\cdot P'Q\) ist, wo \(\Delta=PS\). Ihre erste Methode scheint \textls[120]{aus dem Grund} der zweiten nachzustehen, weil sie ein größeres \(D\) ungerechterweise begünstigt[\textsuperscript{7b})]. Ich bin neugierig, ob dies im Ergebnis so ist. Beide Methoden involvieren insofern eine Willkürlichkeit, als sie von der Wahl des Äquators als Fundamentalebene abhängen, ebenso wie die Einteilung in 2 Gruppen bei der 2. Methode auch etwas Willkürliches impliziert. In praktischer Hinsicht wird dies jedoch wohl nicht viel bedeuten.

Doch ich muss Ihre gewohnte Nachsicht in Anspruch nehmen, dass ich mein \textls[120]{unreifes} Geschwätz neben Ihre Untersuchung zu stellen wage, und nur Ihr ausdrückliches Verlangen, Ihnen meine Vorstellung über diese Aufgabe
\clearpage\SourceLeaf{416}\HistoricalHead{411}{R}{KRITIK AN OLBERS’ ENTWURF.}\HistoricalFoot{}{52*}
\noindent mitzuteilen, hat mich dazu bewogen, da ich etwas Reifes jetzt nicht schreiben \textls[120]{kann}.

Übrigens bemerke ich noch, dass die obige Auflösungsart, wenn sie überhaupt die richtige ist, dies doch nur beim gegenwärtigen Zustand unserer Kenntnisse ist, wo wir nur von einer kleineren Anzahl eigener \textls[120]{beobachteter} Bewegungen auf der Himmelskugel die \textls[120]{Richtung} einigermaßen genau kennen. Nach 100 oder mehr Jahren, wenn dies erst von viel mehr Sternen gilt (indem die absolute beob[achtete] Bew[egung] viel größer geworden ist), wird man die Sache anders angreifen u[nd] \textls[120]{bloß} die beobachteten Richtungen benutzen müssen. Jetzt \textls[120]{scheint} es mir dafür aber noch zu früh, und so wird freilich jetzt auf die Sterne, die große eigene Bew[egung] zeigen u[nd] die uns näher stehen mögen, verhältnismäßig zu viel Gewicht gelegt[\textsuperscript{8})]. Wollte man das andere Verfahren \textls[120]{jetzt} anwenden, so würden die Beobachtungsfehler bei Sternen, deren ganze Bewegung mäßig ist, noch zu viel an den Richtungen verderben. Doch noch einmal Ihre Verzeihung. . . . . . . . . . .

\begin{center}\rule{6em}{0.4pt}\end{center}

\begin{center}\textsc{Olbers} an \textsc{Bessel}. Bremen, 24. Dezember 1821[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Zu diesem Brief von \textsc{Olbers} vgl. die Bemerkungen in Teil C am Schluss dieser Abteilung.]}\endgroup].\end{center}
\noindent\hspace*{\parindent}\{. . . . . Ich hatte ganz vergessen, dass die Gött[inger] Sozietät für das künftige Jahr einen Preis auf die Bestimmung der Richtung der eigenen Bewegung der \(\odot\) ausgesetzt hat {\small[S.~405]}: Sonst hätte ich das Resultat ruhig abgewartet und mich selbst nicht verleiten lassen, ein paar Tage darüber zu rechnen. Als ich neulich zufällig \textsc{Herschels} erste Abhandlung über diesen Gegenstand wieder durchlas, war es mir sehr auffällig, dass durch allgemeine Betrachtungen die \textls[120]{ungefähre} Richtung der Bewegung unserer Sonne so gut erwiesen schien und dass doch alle, die sie auf analytischem Wege näher bestimmen und verifizieren wollten, nichts als Widerspruch und Ungewissheit gefunden haben. Zu den 71 Sternen, die Sie in den \textit{Fund}[\textit{amentis}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Fr. W. Bessel}, \textit{Fundamenta Astronomiae pro anno 1755 deducta ex obs. viri incompar. J. Bradley,} Regiomonti 1818, p. 310. Ein Verzeichnis dieser 71 \textsc{Bessel}schen Sterne siehe S. 452---453.]}\endgroup] angeben, fügte ich noch 6 Fundamentalsterne, deren Bewegung zwar kleiner als \(20''\) in
\clearpage\SourceLeaf{417}\HistoricalHead{412}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\noindent 45 Jahren, aber doch sehr sicher bestimmt ist, und von den Sternen, die \textsc{Cacciatore} nach \textsc{Piazzis} Astronomie, 1.\,Band [\textsuperscript{9})], in ähnlicher Absicht gebraucht hat, noch diejenigen 5, die \textsc{Bradley} entweder gar nicht oder nicht vollständig beobachtet hat. Als ich diese 82 Sterne ordnete, war doch eine Beziehung auf die Bewegung unserer \(\odot\) sehr auffällig. Es fanden sich nämlich nach den Fortrückungen in AR: \hfill{\footnotesize[vgl. [1], S. 406]}

\noindent\hspace*{2em}[6]\hfill\(\left\{\begin{array}{@{\,}l@{\quad}l@{\quad}c@{\quad}r@{\quad}c@{\quad}r@{\quad}l}
\text{im} & \text{1.} & \text{Quadranten} & 16 & \text{rechtläufig,} & 8 & \text{rückläufig}\\[2pt]
\text{»} & \text{2.} & \text{»} & 1 & \text{»} & 15 & \text{»}\\[2pt]
\text{»} & \text{3.} & \text{»} & 4 & \text{»} & 18 & \text{»}\\[2pt]
\text{»} & \text{4.} & \text{»} & 15 & \text{»} & 5 & \text{»}
\end{array}\right.\)\hfill\null

Es scheint also ganz offenbar, dass sich unsere Sonne nahezu gegen den Kolur der Wintersonnenwende bewegt.

Dies suchte ich nun durch Rechnung näher zu bestimmen. Wenn \(A\) die Rektaszension und \(D\) die Deklination des Punktes ist, gegen den sich unsere \(\odot\) bewegt, und man \hfill{\footnotesize[vgl. die Parallelstelle S. 414--415]}

\noindent\hspace*{2em}[7]\hfill\(\left\{\begin{array}{@{\,}l}
\text{cotang}\,D\,.\cos A=P,\\[2pt]
\text{cotang}\,D\,.\sin A=Q
\end{array}\right.\)\hfill\null

\noindent setzt, so erhält man für jeden Stern leicht eine Gleichung von der Form [\textsuperscript{9a})]

\noindent\hspace*{2em}[8]\hfill\(a\,.\,P+b\,.\,Q+c=\varepsilon.\)\hfill\null

Hier ist \(\varepsilon\) eine unbekannte, von der eigentümlichen Bewegung jedes Sterns abhängende Größe. Entstünde die sogenannte Eigenbewegung der Fixsterne bloß scheinbar aus der Fortrückung unserer Sonne, so wäre \(\varepsilon=0\). Allein dies lässt sich schlechterdings nicht annehmen: Vielmehr ist \(\varepsilon\) eine Größe von eben derselben Ordnung wie \(c\). Da aber alle positiven und negativen Werte von \(\varepsilon\) innerhalb gewisser Grenzen gleich möglich sind, so wird für eine große Anzahl von Sternen die Summe aller \(\varepsilon\) sehr klein sein. Mir schien hier die Methode der kleinsten Quadrate nicht ganz passend, da nicht die Summe aller Quadrate von \(\varepsilon\) ein Minimum, sondern die Summe aller \(\varepsilon\) selbst \(=0\) werden soll. Ich entwickelte also die Koeffizienten \(a\), \(b\), \(c\) obiger Gleichung für alle 82 Sterne und teilte sie in zwei Gruppen, von denen die erste alle diejenigen, in denen \(c\) positiv, die andere diejenigen umfasste, in denen \(c\) negativ war. So wurde die Summe aller \(c\) in jeder Gruppe sehr groß, und da das Vorzeichen von \(\varepsilon\) von dem von \(c\) ganz unabhängig ist, die Summe aller \(\varepsilon\) wahrscheinlich sehr
\clearpage\SourceLeaf{418}\HistoricalHead{413}{R}{OLBERS' BERECHNUNG.}
\noindent klein. Den sich so außergewöhnlich stark bewegenden Sternen \(d\) [40 \(o^2\)] Eridani, \(\mu\) Cassiopejae und 61 Cygni legte ich nur \(\SourceUncertain{\frac{1}{5}}{\frac{1}{8}}\), und \(e\) Eridani den halben Wert bei. So erhielt ich die beiden Gleichungen
\[
\text{[9]}\qquad\left\{\begin{array}{@{}l@{}}
208{,}152\,.\,P-177{,}950\,.\,Q-\phantom{0}738{,}667=\Sigma\varepsilon\ \ \text{aus 36 Sternen,}\\
174{,}633\,.\,P+294{,}203\,.\,Q+1008{,}068=\Sigma\varepsilon'\ \text{aus 46 Sternen,}
\end{array}\right.
\]
\noindent und damit
\[
\text{[10]}\qquad A=276^0\,23',\quad D=15^0\,9'. \tag*{\small[vgl.\ [21], S.\ 415]}
\]
\noindent Der mittlere Wert eines \(\varepsilon\) ist \(=\pm21\overset{\prime\prime}{,}3\). Nun ist es nicht wahrscheinlich, dass in \(\Sigma\varepsilon\) und \(\Sigma\varepsilon'\) die Menge der positiven und negativen \(\varepsilon\) die der entgegengesetzten um 6 übertreffen wird. Ich setzte also:
\[
\text{[11]}\qquad \Sigma\varepsilon=\Sigma\varepsilon'=\pm127\overset{\prime\prime}{,}8
\]
\noindent und erhielt daraus die Grenzen für die Werte von \(P\) und \(Q\), und
\[
\text{[12]}\qquad\left\{\begin{array}{@{}l@{\ }r@{\ }r@{\qquad}r@{\ }r@{}}
A= & 274^0 & 33' & 277^0 & 45'\\
D= & 17 & 37 & 13 & 26\,.
\end{array}\right.
\]

Ich bin indessen weit davon entfernt, die Grenzen von \(A\) und \(D\) für so sicher zu halten, und wage noch nichts weiter zu behaupten, als dass sich unsere \(\odot\) ungefähr gegen den Kolur der Wintersonnenwende in nördlicher Richtung bewegt. Ich sehe wohl, dass das Problem noch eine viel feinere Anwendung der Wahrscheinlichkeitsrechnung erfordert: wie denn auch die Methode der kl[einsten] Quadr[ate] ein in der Dekl[ination] ganz abweichendes Resultat gibt. Nach dieser erhält man nämlich die beiden Gleichungen:
\[
\text{[13]}\qquad\left\{\begin{array}{@{}r@{}l@{}}
42371{,}104\,.\,P- & \phantom{0}2611{,}727\,.\,Q-\phantom{13}842{,}546=0\\
-\ \ 2611{,}727\,.\,P+ & 35168{,}085\,.\,Q+13724{,}126=0
\end{array}\right.
\]
\noindent und damit
\[
\text{[14]}\qquad A=269^0\,23',\quad D=68^0\,40'\quad .\ .\ .\ .\ .\ .\ .\} \tag*{\small[vgl.\ [26], S.\ 415]}
\]

\begin{center}\textsc{Olbers} an \textsc{Gauss}. Bremen, 29. Dezember 1821[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Zu diesem Brief von \textsc{Olbers} vgl. die Bemerkungen in Teil C am Schluss dieser Abteilung.]}\endgroup].\end{center}
\noindent\hspace*{\parindent}\{. . . . . Sehr danke ich für die Belehrung über die Methode, die wahrscheinlichste Richtung der Eigenbewegung unserer Sonne aus den beobachteten
\clearpage\SourceLeaf{419}\HistoricalHead{414}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\noindent Veränderungen der Fixsterne zu finden. Ich sehe nun wohl, dass hier eine viel feinere Anwendung der Wahrscheinlichkeitsrechnung erforderlich ist, als ich sie angewandt habe. Indessen will ich Ihnen doch mitteilen, was mir meine Rechnung ergeben hat. Zuerst die Formeln:

Wenn der Punkt, auf den die Bewegung unserer \(\odot\) gerichtet ist, die Rektasz[ension] \(A\) und die Deklination \(D\) hat, die scheinbaren beobachteten Veränderungen eines Fixsterns \(d\alpha\) und \(d\delta\) sind, dessen Rektaszension \(\alpha\) und Dekl[ination] \(\delta\) ist, und die eigentümliche Bewegung des Fixsterns nach den bekannten 3 Koordinaten \(dx\), \(dy\), \(dz\) ist, so erhält man, wenn man der Kürze halber
\[
\begin{array}{l@{\qquad\qquad}l}
{[15]} & \left\{\begin{array}{l}\text{cotang}\,D\,.\cos A=P\\ \text{cotang}\,D\,.\sin A=Q\end{array}\right.\\[8pt]
{[16]} & R=\text{Abstand des Fixsterns von unserer }\odot\\[8pt]
{[17]} & \dfrac{\cos\alpha\,.\,dy-\sin\alpha\,.\,dx}{R}=m\\[8pt]
{[18]} & \dfrac{\cos\delta\,.\,dz-\cos\alpha\,.\sin\delta\,.\,dx-\sin\alpha\,.\sin\delta\,.\,dy}{R}=n
\end{array}
\]
\noindent setzt, die Gleichung [19]:
\[
\begin{array}{l}
\quad(\cos\delta\,.\sin\delta\,.\cos\alpha\,.\,d\alpha-d\delta\,.\sin\alpha)\,.\,P+(\sin\delta\,.\cos\delta\,.\sin\alpha\,.\,d\alpha+d\delta\,.\cos\alpha)\,.\,Q-\\
\cos\delta^2.\,d\alpha=(m\,.\cos\alpha\,.\sin\delta-n\,.\sin\alpha)\,.\,P+(m\,.\sin\delta\,.\sin\alpha+n\,.\cos\alpha)\,.\,Q-m\,.\cos\delta.
\end{array}
\]
\noindent Das, was auf das Gleichheitszeichen folgt, ist das, was·ich \(\varepsilon\) nenne, und wäre nur dann \(=0\), wenn \(m\) und \(n=0\) wären oder der Stern gar keine eigene Bewegung hätte. Aber \(m\) und \(n\) sind höchstwahrscheinlich im Mittel ebenso groß wie \(d\alpha\) und \(d\delta\).

Zu den 77 Sternen, die ich in meinem vorigen Schreiben erwähnte, habe ich noch aus den Sternen, die \textsc{Piazzi} im ersten Band seiner Astronomie[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{G. \textsc{Piazzi}, \textit{Lezioni elementari di astronomia etc.}, 2 vol., Palermo 1817; deutsch von J. H. \textsc{Westphal}, Berlin 1822 u.\,d. Titel: \textsc{Joseph Piazzi}, Lehrbuch der Astronomie, mit einer Vorrede von \textsc{Gauss}.]}\endgroup] zu dieser Untersuchung anführt[\textsuperscript{9})], die 5 genommen, die \textsc{Bessel} nicht hat, weil \textsc{Bradley} sie entweder gar nicht oder nicht vollständig beobachtet hatte. Alle übrigen sind unter den 77 Sternen enthalten, oder ihre von \textsc{Piazzi} angegebene scheinbare Bewegung wird durch den \textsc{Bradley}-\textsc{Bessel}schen Katalog widerlegt. Von diesen 82 Sternen habe ich die Koeffizienten von \(P\) und \(Q\) entwickelt, aber den sich so anomal stark bewegenden Sternen \(\mu\) Cassiop[eiae], \(d\) [40 o\textsuperscript{2}]
\clearpage\SourceLeaf{420}\HistoricalHead{415}{R}{OLBERS' BERECHNUNG.}
\noindent Erid[ani] und 61 Cygni nur \(\tfrac{1}{5}\) und \textit{e} Eridani nur \(\tfrac{1}{2}\) des Werts der übrigen Sterne beigelegt und dann die Gleichungen zusammengezählt, in denen \(-\cos\delta^2.\,da\) positiv, und diejenigen, in denen es negativ wurde. So erhielt ich die beiden Gleichungen
\[
\text{[20]}\quad\left\{\begin{array}{l@{}l}
208{,}152\,.\,P-177{,}950\,.\,Q-\phantom{0}738\overset{\prime\prime}{,}667=\Sigma\varepsilon & \quad\text{aus 36 Sternen}\\
174{,}653\,.\,P+294{,}203\,.\,Q+1008{,}068=\Sigma\varepsilon' & \quad\text{aus 46 Sternen}
\end{array}\right.
\]
\noindent und hieraus
\[
\text{[21]}\qquad\qquad A=276^0\,23\tfrac{1}{2}'\ \text{und}\ D=15^0\,9',\qquad\qquad\text{\small[\textsc{Olbers}' 1. Ergebnis]}
\]
\noindent wenn ich
\[
\text{[22]}\qquad\qquad\qquad\Sigma\varepsilon,\ \Sigma\varepsilon'=0
\]
\noindent setzte. Der mittlere Wert von \(\varepsilon\) ist \(=\pm21\overset{\prime\prime}{,}3\).

Nun ist es schon nicht mehr wahrscheinlich, dass \(\Sigma\varepsilon\), \(\Sigma\varepsilon'\) größer als \(6\varepsilon\) sein sollten. Setzt man also
\[
\text{[23]}\qquad\qquad\qquad\Sigma\varepsilon=\Sigma\varepsilon'=\pm127\overset{\prime\prime}{,}8,
\]
\noindent so erhält man die wahrscheinlichen Grenzen für \(A\) und \(D\)
\[
\text{[24]}\qquad\qquad\left\{\begin{array}{l@{\qquad}l}
A=274^0\,33' & D=17^0\,36\tfrac{1}{2}'\\
A=277^0\,45' & D=13^0\,26\tfrac{1}{2}'
\end{array}\right.
\]
Ich bin weit davon entfernt, die Grenzen der Unsicherheit von \(A\) und \(D\) für so eng zu halten, weil ich ganz wohl weiß, dass dies nur eine sehr rohe, unsichere Art ist, sie zu bestimmen.

Behandle ich hingegen die 82 Gleichungen unter denselben Voraussetzungen für die 4 oben bezeichneten Sterne nach der Methode der kleinsten Quadrate, so ergeben sich die beiden Gleichungen:
\[
\text{[25]}\quad\left\{\begin{array}{l}
+42371{,}104\,.\,P-2611{,}727\,.\,Q-\phantom{1372}842{,}546=0\\
-2611{,}727\,.\,P+35168{,}085\,.\,Q+13724{,}126=0.
\end{array}\right.
\]
\noindent Diese beiden Gleichungen geben
\[
\text{[26]}\qquad\qquad A=269^0\,23'\,8'',\qquad D=68^0\,39'\,56''.\qquad\qquad\text{\small[\textsc{Olbers}' 2. Ergebnis]}
\]
Dieses so große \(D\), aufgrund dessen sich die Sonne fast senkrecht von der Ebene der Ekliptik nach Norden bewegen würde, kommt mir deshalb etwas unwahrscheinlich vor, weil so die Bewegung der \(\odot\) in der Ebene des Äquators gegen den Kolur der Wintersonnenwende, die doch so deutlich in den
\clearpage\SourceLeaf{421}\HistoricalHead{416}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\noindent \(d\alpha\) erscheint, sehr unbedeutend sein müsste. In der Ebene der Ekliptik bewegte sich nach dieser Bestimmung von \(D\) unsere Sonne sogar gegen den Kolur der Sommersonnenwende.

Das endgültige Resultat aller meiner Rechnungen wird also wohl nichts weiter lehren als das, was sich schon ohne jede Rechnung aus der bloßen Betrachtung der \(+\) und \(-\) Werte von \(d\alpha\) und \(d\delta\) in den verschiedenen Quadranten von selbst ergibt: dass nämlich unsere Sonne ungefähr gegen den Kolur des Steinbocks in nördlicher Richtung fortrückt.

Verzeihen Sie, lieber \textsc{Gauss}, dass ich Ihnen so lang und breit über diese zu nichts Gewissem führenden Rechnungen vorgeplaudert habe. --- Wir müssen nun wohl abwarten, ob Ihre Preisfrage nicht einem geschickteren Astronomen Veranlassung gegeben hat, durch Anwendung der von Ihnen angedeuteten Methode und mehrerer Sterne zu einem sichereren Resultat zu gelangen. . . . .\}

\begin{center}\textsc{Gauss} an \textsc{Olbers}. Göttingen, 15. Januar 1822[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Gauss}' zweiter Apexbrief (Hauptträgheitsachsenmethode); vgl. die Bemerkungen.]}\endgroup].\end{center}
Herzlichen Dank . . . . . . . . . . . für Ihren letzten gütigen Brief und für die freundliche Mitteilung Ihrer interessanten Rechnungen über die eigene Bewegung unseres Sonnensystems. Ich konnte es mir nicht versagen, auch wieder einige Tage auf diesen Gegenstand zu verwenden. Ich habe die zweite Methode, die ich in meinem letzten Brief erwähnte, etwas weiter ausgeführt, wobei nicht die Größe, sondern bloß die Richtung der beobachteten eigenen Bewegung der Sterne auf der Himmelskugel zur Anwendung kommt. Ich habe sie zwar nicht streng an die Wahrscheinlichkeitsrechnung geknüpft, was auch nicht ganz so leicht sein dürfte; doch halte ich es nicht für unwahrscheinlich, dass diese Verknüpfung gerade dahin führen wird. Ist \(PT\) auf der H[immels]kugel[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Den Fußpunkt des vom Antiapex auf den Großkreis der E.-B. gefällten Lotes nennt \textsc{Gauss} am 15. Januar \(Q\), am 23. Januar \(T\), am 29. Januar wieder \(Q\); stattdessen ist hier überall \(T\) gesetzt.]}\endgroup] auf der Richtung der beob[achteten] eigenen Bewegung senkrecht, so soll \(\Sigma\sin PT^2\) ein Minimum werden[\textsuperscript{10})], wobei aber eigentlich diejenigen Sterne ausgeschlossen werden müssen, für die \(PST\) stumpf ist, wenn nämlich \(P\) den P[un]kt bedeutet, von dem unsere Sonne
\clearpage\SourceLeaf{422}\HistoricalHead{417}{R}{HAUPTTRÄGHEITSACHSEN-METHODE.}\HistoricalFoot{XI1.}{53}
\begin{center}
\GaussFigure{g-050}{\begin{tikzpicture}[scale=0.9,font=\sffamily\small]
\draw[thick,->] (0.05,0.06) -- (2.10,2.53);
\draw[thick,->] (2.24,2.70) -- (2.68,3.17);
\draw[thick] (2.25,2.56) -- (4.02,1.12);
\draw[thick] (0.07,0.02) -- (1.80,0.47);
\draw[thick] (2.60,0.68) -- (4.01,1.04);
\draw[fill=white] (0,0) circle (0.08);
\draw[fill=white] (2.17,2.62) circle (0.08);
\draw[fill=white] (4.08,1.06) circle (0.08);
\node[left] at (-0.05,0.05) {S};
\node[below right] at (-0.05,-0.02) {[Stern]};
\node[below] at (2.20,2.55) {T};
\node[above] at (4.08,1.12) {P};
\node[below right] at (3.55,1.02) {[Antiapex]};
\node[rotate=50.4,above] at (1.00,1.21) {[beob.\ Eigenbew.]};
\node[rotate=30] at (0.68,0.42) {[$\Delta\psi'$]};
\node at (2.20,0.57) {[$\chi_0$]};
\end{tikzpicture}}

[Figur 3\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Der Großkreisbogen \(ST\) stellt in Figur 3 die \textls[120]{Richtung} (nicht aber die Größe) der beobachteten Eigenbewegung des Sterns \(S\) auf der Himmelskugel dar.\par
\noindent\hspace*{3em}Statt \(T\) schreibt \textsc{Gauss} hier \(Q\), vgl. die zweite Fußnote S. 416.\par
\noindent\(PT=\) sphärisches Lot vom Antiapex \(P\) auf den Bogen \(ST\);\par
\noindent\hangindent=3em\hangafter=1 \(PST=\Delta\psi'\) ist bei den »günstigen« Sternen \(S\) (S. 409) ein spitzer Winkel, bei den »ungünstigen« (retrograden) Sternen \(S\) dagegen ein stumpfer Winkel.\par
\noindent Figur 3 veranschaulicht folgende Apexdefinitionen, in denen\par
\noindent\hspace*{3em}\(n\) die Anzahl der ungünstigen (retrograden) Sterne,\par
\noindent\hspace*{3em}\(\sum\) die Summation über sämtliche Sterne,\par
\noindent\hspace*{3em}\(\sum(g)\) die Summation über alle günstigen Sterne,\par
\noindent\hspace*{3em}\(\sum(u)\) die Summation über alle ungünstigen Sterne bedeuten soll:\par
\noindent\textsc{Gauss}' 2. Apexdefinition (S. 416, 15. Januar 1822):
\[
\sum(g)\sin^2(PT)=\text{Minimum}
\]
\noindent\hspace*{3em}führt auf die \textsc{Gauss-Kobold-Harzer}sche Hauptträgheitsachsen-Methode (S. 417---418);\par
\noindent\textsc{Gauss}' 3. Apexdefinition (1. Fußnote S. 420, 22. Januar 1822):
\[
n=\text{Minimum}
\]
\noindent\hspace*{3em}führt (S. 422, 22. Januar 1822) auf \textsc{Gauss}' graphisch-abzählende Methode (S. 451);\par
\noindent\textsc{Gauss}' 5., bald wieder verworfene Apexdefinition (S. 421, Formel [31]):
\[
\sum(g)\sin^2(PT)+n=\text{Minimum};
\]
\noindent\textsc{Gauss}' 6. Apexdefinition (S. 423, Formel [32], 29. Januar 1822; wiederholt im Jahre 1838, S. 438):
\[
\sum(g)\sin^2(PT)+\sum(u)\sin^2(SP)=\text{Minimum};
\]
\noindent\textsc{Gauss}' 8., erst 1838 von ihm erwähnte Apexdefinition (S. 436, Formel [44]):
\[
\sum(u)\sin^2\chi_0=\text{Minimum};
\]
\noindent\textsc{Argelander}s Apexdefinition von 1837 (Astr. Nachr. Bd. 16 (1839), p. 45; vgl. S. 433):
\[
\sum(\Delta\psi'.\,\sin\chi_0)^2=\text{Minimum};
\]
\noindent\textsc{Kobold}s Apexdefinition (Astr. Nachr. Bd. 132 (1893), p. 314; vgl. Teil C, Anm. 10)):
\[
\sum\sin^2(PT)=\text{Minimum}.
\]
\noindent Über \textsc{Gauss}' 1., 4. und 7. Apexdefinition vgl. die Fußnoten S. 409, S. 420 und S. 424.]}\endgroup]
\end{center}
\noindent sich wegbewegt. Das lässt sich nicht ohne wiederholte Rechnung erreichen; bei der ersten ignoriert man die Bedingung ganz. Die Auflösung ist dann von mathematischer Seite großer Eleganz fähig und eigentlich, mathematisch gesprochen, dasselbe wie die Bestimmung der 3 freien Achsen eines Körpers oder der
\clearpage\SourceLeaf{423}\HistoricalHead{418}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\noindent 3 Hauptachsen eines Ellipsoids. Die von anderen gegebene Aufl[ösung] dieser Aufgabe ist noch beträchtlicher Vervollkommnung fähig, und von der meinigen sehen Sie eine Probe, die einen etwas spezielleren Fall betrifft, in meiner Abhandl[ung] über die Anziehung elliptischer Ringe[\textsuperscript{11})]. Die Natur der Sache bringt es hier aber mit sich, dass der P[un]kt, von dem die Sonne kommt, von dem, wohin sie geht, in der Auflösung noch nicht unterschieden wird (wie es auch bei der Ihrigen der Fall ist, die die beiden entgegengesetzten Punkte nicht unterscheidet). Man muss hinterher die einzelnen Sterne vergleichen und als den P[un]kt \(P\), wohin die Sonne geht, denjenigen wählen, von dem sich die Mehrzahl der Sterne entfernt.

Ich habe die Auflösung auf 70 Sterne aus \textsc{Bessels} Tafel angewandt (die ich zu je zehn nach der abnehmenden Größe von \(\Delta s\) gruppiert hatte[\textsuperscript{12})] und so den 71\textsuperscript{sten} wegließ) und für die beiden P[un]kte gefunden

\medskip
\noindent\hspace*{2em}[27]\hfill\(\left\{\begin{array}{l}\alpha=\phantom{+3}79^0\,40'\\[2pt]\delta=+3^0\,49'\end{array}\right.\;\left\|\;\begin{array}{r}259^0\,40'\\[2pt]-3^0\,49'.\end{array}\right.\)\hfill\parbox{4.4cm}{\footnotesize\centering [Ergebnis der zweiten Apexdefinition (Hauptträgheitsachsen-Methode)]}
\medskip

\noindent Die P[un]kte treten sehr bestimmt hervor, da für sie jenes

\medskip
\noindent\hspace*{2em}[28]\hfill\(\Sigma\sin PT^2=14{,}2\)\hfill\hspace*{6em}
\medskip

\noindent wird, während seine Maxima, \(90^0\) davon (u[nd] voneinander) entfernt, beinahe gleich sind u[nd] 28,4 bzw. 27,4 betragen.

Mit der Sonderung der Sterne habe ich heute angefangen, u[nd] nach einem Überschlag finde ich, dass unter den 30 Sternen, die die größten scheinbaren Bewegungen haben, 19 sind, die sich dem ersten, und 11, die sich dem zweiten P[un]kt nähern, sodass der letztere als derjenige angesehen werden muss, auf den die \(\odot\) zugeht. Ich bin gespannt, wie die Scheidung aller 71 ausfallen wird, u[nd] dann werde ich auch die Wiederholung noch vornehmen[\textsuperscript{13})]. Sollte das Verhältnis bei der Gesamtzahl nicht viel ungleicher ausfallen, so darf man schon schließen, dass die wirkliche Bewegung der Sonne im Raum bedeutend langsamer ist als die mittlere wirkliche Geschwindigkeit der Sterne. Ich finde nach einer etwas flüchtigen Rechnung, dass, wenn alle Sterne u[nd] die Sonne gleiche wirkliche Geschwindigkeit, aber ganz unabhängige Richtungen hätten, bei einer sehr großen Anzahl von Sternen nur etwa \(\frac{1}{9}\) aller sich auf der Himmelskugel dem Punkt nähern dürften, auf den die Sonne
\clearpage\SourceLeaf{424}\HistoricalHead{419}{R}{ERGEBNIS DER HAUPTTRÄGHEITSACHSEN-METHODE.}\HistoricalFoot{}{53*}
\noindent zugeht \(\Big(\)genau: \(\frac{1}{2}-\frac{\pi}{8}\Big)\); hätten die Sterne aber alle gleiche Geschwindigkeit \(=a\), \textls[120]{größer} als die der \(\odot=1\), so wäre statt jenes Bruches \(\frac{1}{2}-\frac{\pi}{8a}\) zu setzen (für \(a<1\) muss eine ganz andere Formel[\(^{14}\)) {\small Formel [39], S.~431}] genommen werden), sodass, wenn jener Bruch \(=\mu\) ist, man \(\frac{\pi}{4-8\mu}\) als eine Art mittlere Geschwindigkeit der Sterne annehmen könnte[\(^{15}\))].

Es scheint mir bemerkenswert, dass jenes \(\Sigma\sin PT^2\) zugleich die Summe der Quadrate der kleinsten \textls[120]{wirklichen} Bewegungen der Sterne ist, mit denen man die beobachteten erklären \textls[120]{kann}, wenn man die der \(\odot=1\) setzt; es würde aber für meinen heutigen Brief viel zu weitläufig werden, dies ausführlicher zu entwickeln[\(^{16}\))]. . . . . . .

\begin{center}\textsc{Gauss} an \textsc{Olbers}. Göttingen, 22. Januar 1822[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Gauss}' dritter Apexbrief (S. 419--422); vgl. die Bemerkungen in Teil C am Schluss dieser Abteilung.]}\endgroup].\end{center}
Ich kann es nicht unterlassen, Ihnen . . . . . noch einiges von meinen weiteren, seit Absendung meines letzten Briefes über die eigene Bewegung der Sterne angestellten Rechnungen mitzuteilen. Die tabellarische Zusammenstellung der beobachteten e[igenen] B[ewegungen] ließ es mir doch als sehr auffallend erscheinen, dass sich unter 71 Sternen 48 nach Süden und nur 23 nach Norden bewegen[\(^{17}\))]. Mein gefundenes Resultat, wonach der Punkt, wohin die Sonne geht, sogar noch etwas südlich vom Äqu[ator] liegen sollte, wurde mir dadurch doch etwas verdächtig, und ich beschloss daher, die Sache zuerst noch auf eine ganz andere Art anzugehen[\(^{18}\))]:

Es sei \(Q\) der in dem größten Kreis auf der Himmelskugel, in dem die Bewegung eines Sterns erscheint, \(90^0\) von dem Stern \textls[120]{im Sinn der Bewegung} entfernte Punkt[\(^{19}\))]; \(P\) der Punkt, von dem sich unsere Sonne wegbewegt. Man sieht leicht, dass, wenn der Stern sich dem \(P\) nähern soll, die Bedingung darin bestehen wird, dass \(PQ<90^0\), oder, wenn man sich einen größten Kreis denkt, der \(P\) zum Pol hat u[nd] also die Kugelfläche in zwei Hälften teilt, so soll \(Q\) in derjenigen Halbkugel liegen, in der sich \(P\) befindet. Es kommt demnach darauf an, {\small [dritte Apexdefinition:]} alle 71 auf der Kugelfläche verstreut liegenden Punkte \(Q\) durch einen größten Kreis so ungleich wie mög-
\clearpage\SourceLeaf{425}\HistoricalHead{420}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\noindent lich zu scheiden[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Aus dieser dritten Apexdefinition (Anzahl der ungünstigen Sterne \(=\) Minimum) entwickelt \textsc{Gauss} später (S. 422, S. 423, S. 434 und S. 445) sein graphisch-abzählendes Verfahren.]}\endgroup][\textsuperscript{20})]. Ich habe mich damit begnügt, {\footnotesize [vierte Apexdefinition:]} nur den gemeinsamen Schwerpunkt aller \(Q\)'s (im Innern der Kugel) zu suchen[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Diese vierte, vektorielle Apexdefinition (Schwerpunkt aller \(Q\)) ersetzt \textsc{Gauss} später (S. 424) durch seine siebente Apexdefinition [34], die ihn auf die \textsc{Bravais-Airy}sche Methode führt.]}\endgroup][\textsuperscript{21})]; der dadurch gezogene Radius wird, verlängert, wenn nicht genau, so doch sehr nahe das \textls[120]{vorteilhafteste} \(P\) auf der Kugel ergeben. Ich finde auf diese Weise[\textsuperscript{22})]
\[
[29]\qquad\left\{\begin{array}{@{}l@{\quad}r@{}}
\text{AR von diesem } P\ .\ .\ .\ . & 84^0\,31'\\
\text{Deklination} & -\,33^0\,50'\\
\text{Abstand jenes Schwer-} & \\
\text{p[un]kts vom Zentrum} & 0{,}38768
\end{array}\right\}\qquad
\left[\begin{array}{@{}c@{}}
\text{\footnotesize Siehe die Berichtigung [30] in der Nach-}\\
\text{\footnotesize schrift vom 23. Januar 1822, S. 421}
\end{array}\right]
\]
\noindent Der dem Punkt \(P\) gegenüberliegende Punkt, \textls[120]{wohin} sich unsere Sonne bewegt, läge also in \(264^0\,31'\) AR u[nd] \(33^0\,50'\) nördl. Deklination, und ich finde (freilich meistens nur überschlägig), dass sich unter den 71 Sternen 59 dem \(P\) nähern und nur 12 sich davon entfernen[\textsuperscript{23})].

Dass die {\footnotesize [Hauptträgheitsachsen-]}Methode, nach der ich, wie in meinem letzten Brief erzählt, früher gerechnet habe, \textls[120]{richtig} angewandt, so sehr von diesem Verfahren abweichen soll, ist mir ziemlich unwahrscheinlich, u[nd] es lassen sich mehrere Ursachen denken:

1. habe ich dabei die Positionen {\footnotesize [\(a\), \(d\)]} der Punkte {\footnotesize [\textsc{Bessel}schen Pole, S. 452]}, die jeweils von jedem Stern u[nd] seinem \(Q\) um \(90^0\) entfernt sind, nach \textsc{Bessels} Tafel, \textsc{Bradley} p. 310, ohne Weiteres zugrunde gelegt, und es wäre doch möglich, dass darin hin und wieder einige Rechen- oder Druckfehler wären.

2. In meiner oder vielmehr größtenteils Herrn \textsc{Schnürleins} Rechnung der 6 Größen[\textsuperscript{24})]
\[
[29\mathrm{a}]\qquad\qquad xx,\ yy,\ zz,\ yz,\ xz,\ xy,\ \text{wobei}\ \left\{\begin{array}{@{}l@{}}
x=\cos a\cos d\\
y=\sin a\cos d\\
z=\sin d,
\end{array}\right.
\]
\noindent die sich auf \textsc{Bessels} erwähntes Tableau gründen, könnte sich wohl hier und da ein Rechenfehler eingeschlichen haben, besonders wo ein \(+\) mit \(-\) verwechselt oder eine Logarithmen-Charakteristik um eine Einheit unrichtig angesetzt worden wäre.

3. Sollten aber auch beide Voraussetzungen unbegründet sein, so wäre es doch möglich, dass die \textls[120]{erste} Rechnung nach jener früheren {\footnotesize [Hauptträgheits-}
\clearpage\SourceLeaf{426}\HistoricalHead{421}{R}{PROVISORISCHE SCHWERPUNKTS-METHODE.}
\noindent{\small achsen-]}Methode, bei der noch gar kein Stern ausgeschlossen ist, ein von der Wahrheit zu stark abweichendes Resultat ergeben hätte, wodurch dann die auszuschließenden Sterne selbst großenteils unrichtig gewählt werden. In der Tat werden dadurch 23 Sterne als auszuschließen bezeichnet, u[nd] nachdem diese ausgeschlossen waren, ergab die neue Rechnung\,[\textsuperscript{25})] ein nicht mehr ganz so markant hervortretendes Resultat für das bewusste Minimum, als ich es vor dem Ausschluss gehabt hatte. Ich bin daher im Begriff, die Rechnung nach der ersten {\small [Hauptträgheitsachsen-]}Methode zu wiederholen, indem ich diejenigen 12 Sterne ausschließe\,[\textsuperscript{25})], die die andere {\small [, den Schwerpunkt der \(Q\) ermittelnde]} Methode bezeichnet hat.

Den 23. Januar. Ich habe die erwähnte Rechnung so weit geführt, dass ich sicher bin, dass nach Ausschluss jener Sterne ein Resultat herauskommt, das sich dem obigen [[29]] wenig nähert. In \textls[120]{diesem} habe ich dabei einen kleinen Rechenfehler bemerkt, nach dessen Verbesserung ich statt der obigen Zahlen
\[
\text{[30]}\qquad\qquad\left\{\begin{array}{r}86^0\,18'-34^0\,48'\\266^0\,18'+34^0\,48'\end{array}\right\}\;0{,}37814\qquad\parbox[c]{.3\textwidth}{\centering\small [Ergebnis der vierten Apexdefinition (Schwerpunktsmethode) von S. 419---420]}
\]
\noindent finde.

Jenes Paradoxon ist indessen doch nur scheinbar. Das bei der {\small [Hauptträgheitsachsen-]}Methode des vorigen Briefes zugrunde gelegte Prinzip ist an sich nicht zu verwerfen, nämlich
\[
\text{[30a]}\;\left\{\parbox[c]{.82\textwidth}{den P[un]kt \(P\) {\small [Antiapex]} auf der Himmelskugel so zu wählen, dass sich die beobachteten Eigenbewegungen mit dem geringsten Aufwand an wahren Eigenbewegungen der Sterne erklären lassen {\small [vgl. S. 409]},}\right.
\]
\noindent allein die Summe, die ein Minimum werden soll, ist eigentlich\,[\textsuperscript{26})]\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Später, S. 423, verwirft \textsc{Gauss} diese fünfte Apexdefinition [31] zugunsten seiner 6. Definition [32].]}\endgroup]
\[
\text{[31]}\qquad\qquad\Sigma\,(\sin PT)^2+n,\qquad\text{\small [fünfte Apexdefinition, berichtigt durch [32], S. 423]}
\]
\noindent wobei \(n\) die Anzahl der Sterne, die sich von {\small [dem Antiapex]} \(P\) entfernen, bedeutet und \(T\) den dem \(P\) nächsten P[un]kt in der beobachteten Richtung (ich glaube, in meinem vorigen Brief mit \(Q\) bezeichnet\,[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Figur 3, S. 417. Über die Benennung \(Q\) oder \(T\) vgl. die zweite Fußnote S. 416.]}\endgroup]) \textls[120]{derjenigen} Sterne, die sich dem \(P\) nähern. Es enthält nun gar keinen Widerspruch, dass an einer \textls[120]{ganz}
\clearpage\SourceLeaf{427}\HistoricalHead{422}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\noindent\textls[120]{anderen} Stelle als bei dem \(P\), wo diese Summe {\small[nämlich \(\textstyle\sum(\sin PT)^2\)]} nach ihrem wahren Sinn ein Minimum ist, das Aggregat

\noindent\hspace*{2em}[31]\hfill\(\Sigma\,(\sin PT)^2+n\)\hfill\hspace*{4em}

\noindent ein Minimum wird, sofern man hier dieselbe Scheidung der Sterne gelten lässt, die bei jenem \(P\) galt, was aber nicht erlaubt ist. Die Summe nach ihrem wahren Sinn ist eigentlich auf der Kugelfläche eine unstetige Funktion und ändert sich sprunghaft von einer Figur zur anderen; man denkt sich nämlich die ganze Kugelfläche durch die 71 größten Kreise, die durch die einzelnen Sterne senkrecht zu deren beobachteter Bewegung [gezogen werden], in eine ungeheuer große Anzahl von Dreiecken und anderen Polygonen zerlegt. Es wird aber nicht schwer sein, das wahre \(P\) aufzufinden, wenn man sich die Mühe machen will, die Lage von etwa 6 oder 10 derjenigen dieser 71 größten Kreise zu bestimmen, die am nächsten an dem oben gefundenen P[un]kt vorbeigehen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Das Ergebnis dieser graphisch-abzählenden Methode siehe in der 1. Fußnote S. 424. Vgl. Anmerkung 34) in Teil C am Schluss dieser Abteilung.]}\endgroup]. Ich habe einen kleinen Anfang damit gemacht (\textit{w} Herculis[\textsuperscript{27})] u[nd] \textit{b} Aquilae gehören dazu), zweifle aber, dass ich Zeit haben werde, diese Rechnung jetzt selbst zu vollenden. Vermutlich lässt sich von den oben erwähnten 12 Sternen, die sich von \(P\) entfernen, noch einer oder ein paar abhandeln[\textsuperscript{28})]. Denn ich bin jetzt mit der Aufstellung des Zenitsektors beschäftigt, der demnächst beobachtungsbereit sein u[nd] einen großen Teil meiner Zeit in Anspruch nehmen wird. Übrigens ist auch anzunehmen, dass ein so berechnetes \(P\) wenig von dem obigen abweichen wird u[nd] weniger, als ohnehin schon bei der Unzuverlässigkeit der beobachteten Eigenbewegung an Unsicherheit zurückbleiben muss.

Sollte die hiesige Sozietät keine oder keine angemessene Preisschrift[\textsuperscript{29})] erhalten, so werde ich künftig diese Untersuchung einmal selbst ausführen u[nd], wenn ich hier wieder zu anhaltenden Beobachtungen am Meridiankreis komme, die Eigenbewegung dieser u[nd] anderer Sterne zu einem besonderen Gegenstand machen[\textsuperscript{30})] (wie ich es im Jahr 1820 schon bei vielen getan habe).

\noindent. . . . . .
\clearpage\SourceLeaf{428}\HistoricalHead{423}{R}{GRAPHISCH-ABZÄHLENDE METHODE.}
\begin{center}\textsc{Gauss} an \textsc{Olbers}. Göttingen, den 29. Januar 1822[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Gauss}' vierter Apexbrief (S. 423—425); vgl. die Bemerkungen in Teil C am Schluss dieser Abteilung.]}\endgroup].\end{center}

\noindent{\small[a) Sechste Apexdefinition [32] von \textsc{Gauss}.]}

Fast muss ich mich schämen, Sie . . . . . so oft mit meinem Geplauder über die Eigenbewegung der Fixsterne zu ermüden; aber noch einmal muss ich Ihre Nachsicht in Anspruch nehmen und eine Unrichtigkeit in meinem letzten Brief [{\small 22.—23. Januar 1822, S. 421, Formel [31]}] berichtigen.

Bei dem Prinzip nämlich, die beobachteten eigenen Bewegungen mit dem absolut geringsten Aufwand an wahrer eigener Bewegung der Sterne selbst zu erklären, muss, wenn \(S\) einen Stern, \(P\) den P[un]kt, von dem die \(\odot\) wegrückt, \(ST\) die beobachtete Richtung der eigenen Bewegung, \(PT\) ein Lot auf \(ST\) bedeuten, nicht \(\Sigma\sin TP^2+n\) ein Minimum werden, sondern[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Diese sechste Apexdefinition [32] kehrt bei \textsc{Gauss} auffallenderweise unter dem Namen »Beste Methode« in einer handschriftlichen Notiz aus dem Februar 1838 (S. 438) wieder, ohne dass jedoch \textsc{Gauss} je nach dieser Definition den Apex berechnet zu haben scheint. In der Praxis gibt \textsc{Gauss} später (S. 465) stets der bequemeren 7. Apexdefinition [34], S. 424, den Vorzug. — Vgl. ferner die zweite Fußnote S. 416.]}\endgroup]

\medskip
\noindent\hspace*{\parindent}[32]\hfill\(\Sigma\sin TP^2+\Sigma\sin SP^2,\)\hfill{\small[sechste Apexdefinition, vgl. Figur 3, S. 417]}
\medskip

\noindent wo der erste Teil für die Sterne gilt, bei denen \(S\) spitz ist, der zweite, wo \(S\) stumpf ist[\textsuperscript{31})].

\medskip
\noindent{\small[b) Ergebnis der auf der dritten Apexdefinition von S. 419 beruhenden graphisch-abzählenden Methode.]}

Die genauere Prüfung des berechneten \(P\) meines letzten Briefes hat ergeben, dass sich nicht 12, sondern 13 Sterne von diesem P[un]kt entfernen[\textsuperscript{32})], dass man aber \textls[120]{zwei} abhandeln kann, wenn man \(P\) in das Viereck[\textsuperscript{33})] setzt, bei dem Rektaszensionen und Deklinationen der vier Ecken auf der äußeren H[immels]-K[ugel] diese sind: (für Aeq[uinox] 1777\textonehalf)[\textsuperscript{34})]

\begingroup\GaussNewcommand{\thefootnote}{***)}
\begin{center}
\begin{tabular}{@{}c@{\hspace{1.2em}}c@{\hspace{.6em}}c@{\hspace{1.5em}}c@{}}
[33] & \(\left\{\begin{array}{@{}l@{\;\;}r@{\;}r@{\;}c@{\;}r@{\;}r@{}}
[A] & 78^0 & 40' & \text{—} & 30^0 & 40'\\
{}[B] & 78 & 42 & \text{—} & 30 & 57\\
{}[C] & 79 & 13 & \text{—} & 31 & 9\\
{}[D] & 80 & 4 & \text{—} & 30 & 32.
\end{array}\right\}\) & \parbox{6.5em}{\centering[Ergebnis der graphisch-abzählenden Methode]} &
\GaussFigure{g-051}{\begin{tikzpicture}[scale=.8,font=\scriptsize,baseline=(current bounding box.center)]
\coordinate (A) at (0,0);
\coordinate (D) at (5,0.35);
\coordinate (B) at (0.12,-1.15);
\coordinate (C) at (1.6,-1.95);
\coordinate (E) at (0.4,-3.3);
\draw[thick] (A)--(D)--(C)--(B)--cycle;
\draw[dotted,thick] (B)--(E);
\foreach \p in {A,B,C,D} \draw[fill=white] (\p) circle (2.5pt);
\node[above left] at (A) {[A]};
\node[above right] at (D) {[D]};
\node[left] at (B) {[B]};
\node[below] at (C) {[C]};
\path (A)--(D) node[midway,above,sloped] {[\SourceUncertain{\(\delta\)}{3} Cygni]};
\path (D)--(C) node[midway,above,sloped] {[\SourceUncertain{\(\chi\)}{x} Herculis]};
\path (B)--(C) node[midway,above,sloped] {[\(\tau\) Cygni]};
\path (B)--(E) node[midway,above,sloped] {[\SourceUncertain{m}{\(\mu\)} Tauri]};
\node at (1.8,-3.85) {\small[Figur 4\,\footnotemark]};
\end{tikzpicture}}
\end{tabular}
\end{center}
\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Man muss in Fig. 4 den Antiapex \(P\) in das Innere des Vierecks \(ABCD\) auf der Himmelskugel legen, wenn sich möglichst wenige Sterne (11 von 71) von ihm entfernen sollen. Vgl. \textsc{Gauss}' Zeichnung, S. 451.]}\endgroup
\clearpage\SourceLeaf{429}\HistoricalHead{424}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\noindent Weniger als 11 Sterne scheinen sich von \textls[120]{keinem} Punkt der Himmelskugel zu entfernen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Das Endergebnis der auf der 3. Apexdefinition (S. 420, erste Fußnote) aufgebauten, in Anmerkung 34) zu erläuternden, graphisch-abzählenden Methode besteht darin, dass der Antiapex \(P\) innerhalb des (S. 423) durch [33] definierten, in Figur 4 veranschaulichten Vierecks auf der Himmelskugel liegt. Vgl. die Parallelstelle S. 435, \textsc{Encke}s Glosse S. 445, \textsc{Gauss}' Erwiderung S. 446 und \textsc{Gauss}' Zeichnung S. 451.]}\endgroup]. Jene sind:
\[
\text{[33\,a]}\quad\left\{\begin{array}{c}
\text{\(w\) Herculis, 33 Virginis, \(\chi\) Draconis, \(z\) Sagittae, \(b^1\) Cygni,}\\
\text{54 Piscium, \(\sigma\) Draconis, \(\beta\) Virginis, \(\varepsilon\) Eridani, \(\delta\) Eridani, \(\tau\) Ceti[\textsuperscript{35})].}
\end{array}\right.
\]
\noindent{\small [c) Siebente Apexdefinition, Methode von \textsc{Gauss-Bravais-Airy}.]}

Übrigens ist die Methode meines \textls[120]{letzten} Briefes[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Als »Methode meines letzten Briefes« bezeichnet \textsc{Gauss} in diesem Brief seine erste vektorielle oder Schwerpunkts-Methode von S. 420, nämlich die dort als vierte Apexdefinition bezeichnete Aufsuchung des »Schwerpunkts aller \(Q\)'s«. Vgl. Anm. 21) in Teil C am Schluss dieser Abteilung.]}\endgroup] noch großer Vervollkommnung fähig, wodurch sie wohl am Ende die \textls[120]{echte} und am ungezwungensten mit der Wahrscheinlichkeitsrechnung zu verknüpfende[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Über das seiner 7. Apexdefinition [34] zugrnndeliegende Minimalprinzip äußert sich \textsc{Gauss} weder hier noch später; auch der Nachlass enthält darüber keinerlei Andeutungen. Vgl. hierzu Anm. 36) in Teil C am Schluss dieser Abteilung. --- Über die praktische Durchführung vgl. S. 465.]}\endgroup] sein wird. Zugleich empfiehlt sie sich dann durch ihre große Einfachheit. Das Wesentliche wäre Folgendes[\textsuperscript{36})]:

Es seien \(x\), \(y\), \(z\) die drei Koordinaten des P[un]ktes \(P\) auf der Kugelfläche (also \(xx+yy+zz=1\)); ferner seien \(a\), \(b\), \(c\) die Koordinaten eines Sterns und \(A\), \(B\), \(C\) die Koordinaten des in der Richtung der beobachteten eigenen Bewegung \(90^0\) vom Stern entfernten P[un]ktes (alle 6 auf der Kugelfläche). Man bestimme \(\xi\), \(\eta\), \(\zeta\) aus den Gleichungen[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\endgroup]
\[
\text{[34]}\qquad\left\{\begin{array}{r@{\;}c@{\;}l}
\Sigma A&=&\phantom{-}\xi.\Sigma(bb+cc)-\eta\Sigma ab-\zeta\Sigma ac\\
\Sigma B&=&-\xi\Sigma ab+\eta\Sigma(aa+cc)-\zeta\Sigma bc\\
\Sigma C&=&-\xi\Sigma ac-\eta\Sigma bc+\zeta\Sigma(aa+bb).
\end{array}\right\}\qquad\text{\small\begin{tabular}{c}[\textsc{Gauss}' siebente\\Apexdefinition]\end{tabular}}
\]
\indent Sodann hat man
\[
\text{[35]}\qquad x=\frac{\xi}{\surd(\xi\xi+\eta\eta+\zeta\zeta)},\quad y=\frac{\eta}{\surd(\xi\xi+\eta\eta+\zeta\zeta)},\quad z=\frac{\zeta}{\surd(\xi\xi+\eta\eta+\zeta\zeta)}.
\]
\noindent Wären alle Sterne, deren Anzahl \(=m\), gleichförmig auf der H[immels]kugel verteilt, so würde
\[
\text{[36]}\qquad\qquad\Sigma ab=\Sigma ac=\Sigma bc=0
\]
\clearpage\SourceLeaf{430}\HistoricalHead{425}{R}{METHODE VON GAUSS --- BRAVAIS --- AIRY.}\HistoricalFoot{XI1.}{54}
\noindent und
\[
\mbox{[37]}\hspace{6em}\Sigma(bb+cc)=\Sigma(aa+cc)=\Sigma(aa+bb)=\tfrac{2}{3}m
\]
\noindent werden und dann der P[un]kt \(P\) so herauskommen, wie ihn die Methode meines letzten Briefes[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Siehe die zweite Fußnote S. 424.]}\endgroup] liefert, welche schlechthin \(\Sigma A\), \(\Sigma B\), \(\Sigma C\) den \(x\), \(y\), \(z\) proportional setzt[\textsuperscript{37})]; allein diese Voraussetzung ist schon deswegen nicht erlaubt, weil unser Katalog die südlichen, in Europa unsichtbaren Sterne nicht mit enthält und auch bei denjenigen, die nur \textls[120]{wenig} über unseren Horizont kommen, verhältnismäßig zu dürftig sein mag. Mein Sohn soll nach und nach zu seiner Übung die sechs Summen \(\Sigma(bb+cc)\) usw. berechnen, u[nd] dann werde ich, da ich \(\Sigma A\), \(\Sigma B\), \(\Sigma C\) schon habe, das Resultat nochmals verbessern. Der Quotient
\[
\mbox{[38]}\hspace{8em}\frac{\surd(\xi\xi+\eta\eta+\zeta\zeta)}{m}\hspace{8em}\mbox{[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup]}
\]
\noindent\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Mit \(m\) hat \textsc{Gauss} auf S. 424 und in Formel [37] die Anzahl der Sterne bezeichnet. Dagegen soll in Formel [38] der Nenner \(m\) dem Zusammenhang nach wohl eine andere Bedeutung haben, die \textsc{Gauss} hier nicht angibt. Auch in der von \textsc{Gauss} veranlassten und von ihm selbst vermutlich auch weiter benutzten, in der nächsten Fußnote erwähnten Abschrift seines obigen Briefs lässt \textsc{Gauss} den Nenner \(m\) in Formel [38] unverändert stehen.]}\endgroup wird dann zugleich dazu dienen, die mittlere Geschwindigkeit der Fixsterne mit der unserer Sonne zu vergleichen[\textsuperscript{38}) \begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Gauss} hat einer im Juli 1826 von ihm selbst veranlassten, S. 431, 3. Zeile v. o. erwähnten Abschrift seiner vorstehend (S. 408---425) abgedruckten vier ersten »Apexbriefe« an \textsc{Olbers} aus dem Winter 1821---22 später, und zwar frühestens im Juli 1826 bzw. im Februar 1838, noch zwei Notizen angefügt, die weiter unten (S. 431 und S. 440) an den den beiden letzteren Daten entsprechenden Stellen abgedruckt werden.]}\endgroup]. . . . . . . .

\begin{center}\textsc{Olbers} an \textsc{Gauss}. Bremen, 2. Februar 1822[\begingroup\GaussNewcommand{\thefootnote}{\textdagger)}\footnotemark\GaussNewcommand{\thefootnote}{[\textdagger)}\footnotetext{Mit diesem Brief beantwortet \textsc{Olbers} \textsc{Gauss}' 2., 3. und 4. Apexbrief, S. 416---425, vgl. die Bemerkungen in Teil C am Schluss dieser Abteilung.]}\endgroup].\end{center}
\{Sie haben mir . . . . . durch Ihre 3 letzten Briefe eine sehr große Freude gemacht. Ich habe sie mit ebenso viel Interesse wie Belehrung gelesen, und es ist mir äußerst angenehm, Sie gewissermaßen zur Untersuchung dieser so wichtigen Materie veranlasst zu haben. Nach der letzten Modifikation Ihrer Methode scheint mir nichts mehr zu wünschen übrig zu bleiben, sowohl was die Leichtigkeit der Rechnung als auch was die zu erreichende Sicherheit des Resultats betrifft.
\clearpage\SourceLeaf{431}\HistoricalHead{426}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\noindent Ich hoffe, Sie werden uns \textls[120]{auf alle Fälle} diese Untersuchungen gedruckt geben, auch wenn, was ich jetzt allerdings kaum glaube, auf die Preisfrage der Sozietät {\footnotesize[S.~405]} eine nicht unwürdige Abhandlung eingehen sollte. Sie werden diese Untersuchungen vielleicht als ein Beispiel mit Ihrer so sehnlich erwarteten neuen Darstellung der Wahrscheinlichkeitsrechnung in Verbindung bringen können.

\textsc{Herschel} scheint doch in seiner \textls[120]{zweiten} Abhandlung über die eigene Bewegung unserer Sonne {\footnotesize[S.~449, Fußnote]} eine ähnliche Idee wie die, auf die Ihre erste Methode[\textsuperscript{39})] gegründet war, vorgeschwebt zu haben: nur misslang freilich die Ausführung. Überhaupt halte ich den alten H[\textsc{erschel}] für einen guten mathematischen Kopf, dem es aber allzu sehr an jeder wissenschaftlichen Ausbildung fehlte. Seine sozusagen natürliche Mathematik leitete ihn meistenteils richtig.

Gern würde ich Ihrem H[err]n Sohn meine Hilfe anbieten und einen Teil der zur Bildung der 6 Summen \(\Sigma(bb+cc)\) usw. nötigen Rechnungen übernehmen, wenn ich nicht gerade jetzt anderweitig beschäftigt wäre. . . . . . .\}

\begin{center}\textsc{Gauss} an \textsc{Bessel}. Göttingen, 15. November 1822[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Zu diesem Brief von \textsc{Gauss} vgl. die Bemerkungen in Teil C am Schluss dieser Abteilung.]}\endgroup].\end{center}
Unsere Sozietät hatte vor drei Jahren die Bestimmung der Richtung der Bewegung unseres Sonnensystems als Preisfrage[\textsuperscript{40})] {\footnotesize[S.~405]} gestellt; die Frist ist abgelaufen, und es ist nichts eingegangen. Ich habe im vorigen Winter selbst Untersuchungen darüber angestellt[\textsuperscript{41})], aber Ihnen gegenüber nichts davon erwähnt[\textsuperscript{42})], weil ich es für möglich hielt, dass Sie uns mit einer Abhandlung beehren würden[\textsuperscript{43})], und Ihnen nicht vorgreifen wollte. Künftig werde ich daher diese Arbeit wieder vornehmen[\textsuperscript{44})], allerdings erst, wenn ich mehr Zeit habe, und dann möchte ich auch alle beobachteten eigenen Bewegungen erst neu bestimmen[\textsuperscript{45})], wozu ich erst wieder zu anhaltendem Beobachten kommen muss, was vor 1824 schwerlich geschehen kann. Sehr vieles findet sich freilich schon in meinen Beobachtungen von 1820, was aber größtenteils noch nicht berechnet ist. Vielleicht unterstützen Sie mich dabei demnächst mit Ihren Beobachtungsresultaten. Bei der Behandlung habe ich einen besonderen
\clearpage\SourceLeaf{432}\HistoricalHead{427}{R}{BESSELS STANDPUNKT.}\HistoricalFoot{}{54*}
\noindent Weg[\textsuperscript{46})] eingeschlagen, und die eigene Bewegung der Sonne scheint sich doch ziemlich prononciert zu zeigen. Für den Augenblick sind mir jedoch meine eigenen Untersuchungen und ihre, soviel ich mich erinnere, nicht ganz uninteressanten Resultate ganz fremd geworden.

\begin{center}\textsc{Bessel} an \textsc{Gauss}. Königsberg, [ohne Datum, Winter 1822/1823\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Zu diesem Brief von \textsc{Bessel} vgl. die Bemerkungen in Teil C am Schluss dieser Abteilung.]}\endgroup].\end{center}
\noindent\hspace*{\parindent}\SourceUncertain{[}{\{}. . . . . . Dass keine Antwort auf Ihre{\textbullet}Preisfrage {\small[S. 405]} eingegangen ist, wird sich verschmerzen lassen, wenn Sie dadurch veranlasst werden, selbst diesen Gegenstand zu untersuchen. Ich hatte bei der Bearbeitung der \textit{Fund}[\textit{amenta}] \textit{Astr}[\textit{onomiae}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Zitat von \textsc{Bessels} \textit{Fundamenta Astronomiae} siehe S. 411, zweite Fußnote.]}\endgroup] die Absicht, eine erschöpfendere Abhandlung über die eigenen Bewegungen auszuarbeiten oder vielmehr eine solche zu versuchen; doch bei näherer Betrachtung schien es mir, dass die \textls[120]{kleinen} Bewegungen erst dann in die Rechnung einbezogen werden dürften, wenn alle Zweifel über konstante Unterschiede der verglichenen Kataloge ausgeräumt wären; --- solche Zweifel aber hatte ich in der Tat und fand sie dadurch bestätigt, dass die Rektaszensionen eine andere Präzession ergaben als die Deklinationen, wofür später ein Grund bekannt geworden ist, den ich damals nicht für möglich hielt, da ich zu fest auf die Übereinstimmung der Fundamentalkataloge von Greenwich und Palermo baute. --- Ich glaubte daher \textls[120]{nur} die größeren eigenen Bewegungen zu Rate ziehen zu dürfen, da eine Verschiedenheit von einigen Sekunden bei diesen wenigstens keine \textls[120]{totale} Veränderung hervorbringt; diese aber ließen mich keine Gegend des Himmels erkennen, die dem Zusammentreffen viel günstiger wäre als die übrigen, und daher begnügte ich mich, dieses Resultat mitzuteilen. --- Es ist zwar nicht schwer, denjenigen Punkt zu finden, der das Maximum der Projektionen der Bewegungen auf die nach den Sternen gezogenen größten Kreise ergibt[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Bessel} schwebt anscheinend \textsc{Gauss}' 1. Apexdefinition von S. 409 vor.]}\endgroup]; --- aber ohne ihn näher aufgesucht zu haben, glaube ich nach dem Auftragen der in den \textit{Fundamentis}[\textsuperscript{**})] gegebenen Bestimmung der Pole auf einen Globus doch nicht, dass das Maximum vom Minimum so sehr verschieden sein würde, dass die Bewegung nach \textls[120]{einer} Richtung mit großer Wahrscheinlichkeit daraus folgte. --- Umso erfreulicher
\clearpage\SourceLeaf{433}\HistoricalHead{428}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\noindent wird es mir aber sein, wenn Ihre genaueren und wahrscheinlich von ganz anderen Gesichtspunkten ausgehenden Untersuchungen mich eines Besseren belehren. . . . . . . .\}

\begin{center}\textsc{Olbers} an \textsc{Gauss}. Bremen, 30. Mai 1823[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Zu diesen Briefen von \textsc{Olbers} vgl. die Bemerkungen in Teil C am Schluss dieser Abteilung.]}\endgroup].\end{center}
\noindent\hspace*{\parindent}\{. . . . . Ihre Briefe {\small[S. 408---425]} . . . . über die eigene Bewegung unserer Sonne habe ich wieder hervorgesucht und noch einmal mit viel Interesse und viel Belehrung gelesen. Es sind insgesamt 4. Sie haben nur zu befehlen, \textls[120]{wann} und \textls[120]{wohin} ich sie schicken soll[\textsuperscript{47})].

Bei meinen damaligen Untersuchungen über diesen Gegenstand {\small[S. 406---416]} wurde ich veranlasst, das von \textsc{Bessel} in den \textit{Fund}[\textit{amenta Astronomiae}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Zitat von \textsc{Bessels} \textit{Fundamenta Astronomiae} siehe S. 411, zweite Fußnote.]}\endgroup] gegebene \textsc{Bradley}sche Sternverzeichnis und besonders den Vergleich mit dem \textsc{Piazzi}schen genauer durchzugehen, und da fiel mir auf, dass die \textls[120]{negativen} Differenzen beider Verzeichnisse in allen Punkten der Rektaszension so sehr vorherrschen[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{In \textsc{Bessels} auf S. 453---454 abgedrucktem Katalogvergleich (\textsc{Piazzi-Bradley}) von 71 Sternen findet man in Spalte 4 bei \(\Delta\alpha\) bzw. \(\Delta\delta\) 43 bzw. 47 Minuszeichen und nur 28 bzw. 24 Pluszeichen. Wegen der systematischen Katalogfehler vgl. die Parallelstellen S. 427 (\textsc{Bessel}), S. 430 (\textsc{Olbers}) und S. 444 (\textsc{Gauss}).]}\endgroup]. Dies deutet doch wohl darauf hin, dass die von \textsc{Bessel} aus einer bestimmten Anzahl der beiden Verzeichnissen gemeinsamen Sterne abgeleitete Präzession doch wohl noch etwas zu klein sei. Wenn der daraus entstehende konstante Fehler aller eigenen Bewegungen der Fixsterne auch keinen sehr merklichen Einfluss auf die daraus zu findende Richtung der Bewegung unserer Sonne hat, so glaube ich doch, dass sich alles am Ende noch besser in Einklang bringen ließe, wenn dieser Umstand beseitigt werden könnte. . . . .\}

\begin{center}\textsc{Olbers} an \textsc{Gauss}. Bremen, 11. Oktober 1823[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup].\end{center}
\noindent\hspace*{\parindent}\{Ich nutze die Gelegenheit, . . . . . . . . . . . Ihnen beiliegend Ihre trefflichen 4 Briefe, die eigene Bewegung unserer Sonne betreffend, Ihrem Wunsch gemäß zurückzuschicken: jedoch unter \textls[120]{der ausdrücklichen Bedingung}, dass Sie mir alle 4 nach erfolgtem Gebrauch unfehlbar wieder aushändigen. Ich habe meine Rechnungen über diesen Gegenstand
\clearpage\SourceLeaf{434}\HistoricalHead{429}{R}{ANWENDUNG AUF KOMETENBAHNEN.}
\noindent nicht weiter fortgesetzt, da sie, wenn das Ganze von Ihnen nach Ihrer vollkommeneren Methode behandelt wird, keinen Wert behalten können. Gern möchte ich einmal durch einen wirklichen Versuch praktisch sehen, \textls[120]{wie genau} sich wohl die Richtung der Bewegung unserer Sonne aus den eigenen Bewegungen der Fixsterne durch irgendeine Methode bestimmen ließe, wenn dieser Versuch nicht allzu ausgedehnte und langwierige Rechnungen erforderte.

Wenn man nämlich voraussetzte, dass alle 125 Kometen, deren Bahnen jetzt berechnet sind, im selben Augenblick, z. B. am 1. Jan. 1824, \(0^{\mathrm{h}}\), durch ihre Sonnennähe gingen, und man nun für ein und denselben Zeitpunkt 60 oder 80 Tage nach diesem Perihel den geozentrischen Ort und die geozentrische scheinbare stündliche Bewegung eines jeden dieser Kometen berechnete, so würde man dann sehen können, wie genau sich wieder die Richtung der Bewegung unserer Erde, die man während einer Stunde ohne Bedenken als geradlinig ansehen kann, aus einer bestimmten Anzahl oder allen 125 dieser stündlichen Bewegungen wieder herausbringen ließe. Der Fall wäre wenigstens, wie mir scheint, demjenigen, in dem wir uns hinsichtlich unserer Sonne in Bezug auf die Fixsterne befinden, völlig analog, nur dass bei Letzteren auch die gewiss sehr häufigen Fehler und Unzuverlässigkeiten in den angegebenen eigenen Bewegungen in Betracht kommen. . . . . . .\}

\begin{center}\textsc{Gauss} an \textsc{Olbers}. Göttingen, 2. November 1823.\end{center}
\noindent\hspace*{\parindent}. . . . . . . . Ferner habe ich Ihnen für die freundliche Mitteilung der Briefe über die eigene Bewegung der Fixsterne zu danken: Ich werde sie Ihnen, wenn Sie Wert darauf legen, demnächst[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Erst im Juli 1826 kam \textsc{Gauss}, durch ein Erinnerungsschreiben von \textsc{Olbers} (S. 430) gemahnt, dazu, seine vier ersten Apexbriefe (S. 408—425) abschreiben zü lassen und die Originalbriefe wieder an \textsc{Olbers} zurückzuschicken, vgl. S. 431, 1. Fußnote.]}\endgroup] wieder zustellen. Sinnreich und treffend ist Ihre Parallele mit den geozentrischen Kometenbewegungen, und es wäre in jedem Fall interessant, das, was die Wahrscheinlichkeitsrechnung a priori lehrt, an ihnen tatsächlich nachzuweisen. . . . . . . .
\clearpage\SourceLeaf{435}\HistoricalHead{430}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\begin{center}\textsc{Gauss} an \textsc{Bessel}. Göttingen, 5. November 1823[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Zu dem Briefwechsel von 1823 und 1826 vgl. die Bemerkungen in Teil C am Schluss dieser Abteilung.]}\endgroup].\end{center}
\noindent\hspace*{\parindent}. . . . . . . . . . . Ich habe die Absicht, sobald Muße und geistige Heiterkeit es erlauben, meine Untersuchungen über die eigene Bewegung unseres Sonnensystems weiter auszubauen. Bei der Anwendung möchte ich aber \textsc{Piazzis} Katalog lieber ausschließen[\textsuperscript{48}]), teils weil der Vergleich neuer Beobachtungen mit \textsc{Bradley} schon an sich mehr Schärfe ergibt, teils weil \textsc{Piazzis} Beobachtungen schon deshalb nicht ganz befriedigend sind, weil das Jahr der einzelnen Bestimmungen unbekannt ist {\small[Parallelstelle S. 435, Z. 6 v. u.]}. Ich möchte, soweit es die Umstände erlauben, alle Sterne, deren jährliche eigene Bewegung über \(0\overset{\prime\prime}{,}5\) beträgt, (etwa 71 Stück) selbst neu beobachten[\textsuperscript{49})], werde es aber dankbar anerkennen, wenn Sie mir gelegentlich das, was Sie selbst in dieser Hinsicht bestimmt haben, in den Ergebnissen mitteilen wollten. . . . . . .

\begin{center}\textsc{Olbers} an \textsc{Gauss}. Bremen, 12. Juni 1826[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup].\end{center}
\{. . . . . . . . Darf ich Sie wohl daran erinnern, lieber \textsc{Gauss}, mir gelegentlich, \textls[120]{wenn Sie sie nämlich nicht mehr brauchen}, Ihre beiden Briefe über die eigene Bewegung unserer Sonne zurückzuschicken[\textsuperscript{47})]? Da jetzt nach \textsc{Bessels} Untersuchungen die Präzession größer angenommen werden muss, hat dies auf die Ergebnisse unserer[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Olbers}' Rechenergebnisse sind auf Seite 413 und Seite 415 unter [10], [14], [21] und [26] angegeben.]}\endgroup] Rechnungen keinen unbedeutenden Einfluss, da sich nun Größe und Richtung der eigenen Bewegung der Fixsterne sehr merklich ändern. . . . . . . . . .\}

\begin{center}\textsc{Gauss} an \textsc{Olbers}. Göttingen, 14. Juli 1826[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup].\end{center}
Lange . . . . habe ich vergeblich nach den Briefen gesucht, denen Ihre freundschaftliche Güte einen solchen Wert beimisst, dass Sie sie zurückverlangen[\textsuperscript{47})]. Ich wusste, dass ich sie gut aufbewahrt hatte, ja ich erinnerte mich, sie noch vor gar nicht langer Zeit gesehen zu haben, aber nirgends konnte ich sie finden. Endlich habe ich sie zusammen mit einigen anderen auf die eigenen
\clearpage\SourceLeaf{436}\HistoricalHead{431}{R}{FORMEL FÜR DIE ANZAHL DER »UNGÜNSTIGEN« STERNE.}
\noindent Bewegungen der Sterne bezogenen Papieren vor ein paar Tagen in \textsc{Bessels} \textit{Bradley} gefunden; ich habe mich beeilt, das Wichtigste abschreiben zu lassen, da mir die Sachen selbst wieder fremd geworden waren[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Wie G. in seinem Brief an \textsc{Olbers} vom 14. Juli 1826 erwähnt (S. 431 Z. 3 v. o.), hat er aus seinen vier ersten »Apexbriefen« an \textsc{Olbers} vom 18. Dezember 1821 und 15., 22. und 29. Januar 1822, die er sich im Jahr 1823 zurückerbeten hatte, alle die Apexberechnung betreffenden, S. 408 bis S. 425 abgedruckten Stellen im Juli 1826 vor der Rückgabe dieser Briefe an \textsc{Olbers} abschreiben lassen. Diese Abschrift hat sich in \textsc{Gauss}' Nachlass gefunden und trägt von \textsc{Gauss}' Hand zwei nachträgliche, in den Originalbriefen nicht vorkommende Notizen. Diese Notizen, die nicht datiert sind, werden, weil sie frühestens im Juli 1826 bzw. im Februar 1838 geschrieben sein können, erst hier bzw. auf S. 440 abgedruckt.]\par [Die erste, oben (S. 431—432) abgedruckte Notiz ist eine Fußnote, die \textsc{Gauss} zu den Worten »eine ganz andere Formel genommen werden« seines Briefes vom 15. Januar 1822 (S. 419, Zeile 3 v. o.) unter dessen Abschrift gesetzt hat.]}\endgroup] und war schon im Begriff, sie mit der Post an Sie abzuschicken, als Hr.~\textsc{Kraut} zu mir kam und sich anbot mitzunehmen, was ich etwa an Sie schicken wollte. So übergebe ich ihm also diese Briefe und zugleich Ihre mir freundlichst geliehenen Exemplare von \textsc{Krayenhof}[\textsc{f}]\textsc{s} \textit{Précis}[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{C. R. T. v. \textsc{Krayenhoff}, \textit{Précis historique des opérations géodésiques et astronomiques faites en Hollande,} la Haye 1815.]}\endgroup] u[nd] \textsc{Müllers} Karte mit verbindlichstem Dank. . . . . . . . .

\bigskip
\begin{center}\rule{.85\textwidth}{.4pt}\end{center}
\begin{center}\begin{minipage}{.82\textwidth}\small\noindent [Eine nachträgliche, vielleicht 1826 verfasste handschriftliche Notiz ohne Datum zu dem am 15. Januar 1822 an \textsc{Olbers} gesandten Brief, betreffend eine Formel [39] bzw. [47] für die \textit{Anzahl der »ungünstigen«} (d. h. sich dem Apex nähernden) \textit{Sterne} im Fall \textit{überwiegender} Pekuliargeschwindigkeit der Sonne\,\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup.]\end{minipage}\end{center}
\begin{center}\rule{.85\textwidth}{.4pt}\end{center}

Diese Formel ist

\medskip
\noindent\hspace*{1.5em}[39]\hfill$\dfrac{1}{2}-\dfrac{1}{4}\cdot\cos\varphi-\dfrac{\varphi}{\mathbf{2}.\sin\varphi}$,\hfill\begin{tabular}[c]{@{}l@{}}\small[berichtigt durch\\\small[47], S. 437\,\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\endgroup]\end{tabular}\begingroup\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Eine Parallelstelle in \textsc{Gauss}' Brief an \textsc{Argelander} vom 16. Februar 1838 (S. 437, Formel [47]) gibt folgende Aufschlüsse: In [39] ist der Nenner des letzten Gliedes in \(\mathbf{4}\sin\varphi\) zu berichtigen; durch Formel [39] bzw. [47] stellt \textsc{Gauss} die prozentuale \textit{Anzahl der »ungünstigen«} (d. h. sich dem Apex nähernden) \textit{Sterne} (Fig. 1, S. 409), also die \textit{Wahrscheinlichkeit retrograder Bewegungen} dar, und zwar für den \SourceUncertain{I}{1}dealfall, dass alle Sterne \textit{gleichförmig} über die Himmelskugel verteilt sind und eine Pekuliargeschwindigkeit von \textit{gleichem} linearen Betrag \(a=\sin\varphi\) und zufälliger Richtung im Raum haben, wobei die Pekuliargeschwindigkeit der Sonne gleich Eins gesetzt ist. \textit{Voraussetzung:} \(a\leqq 1\). Eine \textit{Herleitung} der \textsc{Gauss}schen Formel [39] bzw. [47] siehe in der zu S. 419 gehörigen Anm. 15) in Teil C am Schluss dieser Abteilung; bei ihr tritt als Zwischenergebnis auch \textsc{Gauss}' umstehende Formel [41] auf.]}\endgroup
\clearpage\SourceLeaf{437}\HistoricalHead{432}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\noindent wenn

\noindent\hspace*{2em}[40]\hfill\(a=\sin\varphi.\)\hfill\hspace*{4em}\null

Ist \(A\) der Abstand des Punkts {\small [Apex]} vom Stern, so ist

\noindent\hspace*{2em}[41]\hfill\(\left\{\begin{array}{ll}n\cdot\left(\dfrac{1}{2}-\dfrac{\sin A}{2a}\right) & \text{die Anzahl solcher sich {\small [dem Apex]} nähernder,}\\[2ex] n\cdot\left(\dfrac{1}{2}+\dfrac{\sin A}{2a}\right) & \text{sich entfernender Sterne.}\end{array}\right.\)\hfill\null

{\small [Es folgt dann in \textsc{Gauss}' Handschrift unter Formel [41] noch in roter Tinte der Vermerk:]\par}
\begin{center}S. die Anmerkung am Schluss.\end{center}
{\small [Die Anmerkung, auf die \textsc{Gauss} hier verweist, hat er an den Schluss der Abschrift des Briefes vom 29. Januar 1822 gesetzt, da vorher kein Platz mehr in der Abschrift war; sie ist --- wie aus der Erwähnung der \textsc{Argelander}schen Schrift vom Jahr 1837 hervorgeht --- erst nach deren Erscheinen und Empfang (Februar 1838, laut S. 433) verfasst worden und wird dementsprechend erst an späterer Stelle --- S. 440 --- abgedruckt.]\par}
\begin{center}\rule{4.5cm}{0.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{438}\HistoricalHead{433}{R}{BERICHT AN ARGELANDER.}\HistoricalFoot{XI1.}{55}
\begin{center}\large [III) STÜCKE AUS VERÖFFENTLICHUNGEN, BRIEFEN UND NOTIZEN AUS DEN JAHREN 1838 BIS 1850 (S. 433—450).]\end{center}

\begin{center}\textsc{Gauss} an \textsc{Argelander}. \quad Göttingen, 16. Februar 1838[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Da das Original dieses Briefes nicht mehr vorhanden ist, ist hier der in den \textit{Astronomischen Nachrichten}, Bd. 183, No. 4380, Dezember 1909, Seite 185—188 veröffentlichte Brieftext \textls[120]{ohne Vergleich mit dem Originalbrief} abgedruckt. Vgl. die Bemerkungen in Teil C am Schluss dieser Abteilung.]}\endgroup].\end{center}

Für das Geschenk, das Sie mir mit Ihrer Schrift über die Bewegung des Sonnensystems[\textsuperscript{50})\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Fr. Argelander}, \textit{Über die eigene Bewegung des Sonnensystems, hergeleitet aus den eigenen Bewegungen der Sterne} (vorgelesen am 3. Februar 1837), Mémoires présentés à l'Académie des Sciences de St. Pétersbourg par divers savants, Petersburg 1837, S. 561—605. Berichtigungen zu dieser Arbeit siehe Anm. 50) in Teil C am Schluss dieser Abteilung; \textsc{Argelanders} Apexdefinition siehe S. 417 unten; sein Resultat S. 450; seinen Nachtrag in den \textit{Astr. Nachr.}, S. 437, 3. Fußnote; \textsc{Gauss}' abfällige Kritik S. 441.]}\endgroup] gemacht haben, und für Ihren gütigen Brief habe ich Ihnen meinen verbindlichsten Dank auszusprechen. Jene habe ich mit großem Vergnügen gelesen: Ich glaube nicht, dass Sie einen einzigen Leser haben, der an dem Gegenstand ein lebhafteres Interesse nimmt als ich. Ich glaube Ihnen mein Interesse nicht besser beweisen zu können, als wenn ich einiges von meinen eigenen früheren Versuchen über dieselbe Frage beifüge.

Sie wissen, dass 1819 (auf meine Veranlassung) dieselbe Untersuchung von der hiesigen Sozietät d[er] W[issenschaften] als Preisfrage {\footnotesize [S. 405]} gestellt worden war[\textsuperscript{51})]. Der Termin war Michaelis 1822. Zum Teil in der Absicht, mich im Voraus auf diesem Gebiet zu orientieren, um etwa eingehende Konkurrenzschriften gründlich beurteilen zu können, zum Teil aus einem anderen äußeren Anlass[\textsuperscript{52})], beschäftigte ich mich zu Anfang dieses Jahres 1822 selbst mit Rechnungen darüber, nach den Daten, die damals zur Verfügung standen; ich kam auf eine nicht unbeträchtliche Anzahl \textls[120]{verschiedener} Methoden, nach denen sich das Problem behandeln ließ, und habe in Bezug auf mehrere die Rechnung wenigstens provisorisch ausgeführt[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Von \textsc{Gauss}' Ergebnissen für den Apex sind aus dem Januar 1822 die folgenden bekannt; sie be-}\endgroup]. Vieles von [den] meinigen damaligen
\clearpage\SourceLeaf{439}\HistoricalHead{434}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\noindent ruhen alle auf den 71 \textsc{Bessel}schen Sternen (S. 453---454) und gelten im Äquinox 1777,5:\par\smallskip\noindent{\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{c|c|c|c|c|c}\hline\hline
Methode & Sterne & Rekt. & Dekl. & Belegstelle & Ungünstig\\\hline\hline
\(\left.\begin{tabular}{@{}c@{}}Hauptträgheitsachsen-Methode\\(\textsc{Kobold-Harzer})\end{tabular}\right\}\) & \(\left\{\begin{tabular}{@{}c@{}}70\\49\end{tabular}\right.\) & \begin{tabular}{@{}c@{}}\(259^0\,40'\)\\\(261^0\,22'\)\end{tabular} & \begin{tabular}{@{}c@{}}\(-\,3^0\,49'\)\\\(-\,1^0\,24'\)\end{tabular} & \begin{tabular}{@{}c@{}}[27], S. 418\\Anm. 13), in Teil C\end{tabular} & \begin{tabular}{@{}l@{}}23 von 71\\?\end{tabular}\\
Schwerpunkt der \(Q\) & 71 & \(266^0\,18'\) & \(+\,34^0\,48'\) & [30], S. 421 & 13 von 71\\
Hauptträgheitsachsen-Methode & 59 & ? & ? & Anm. 13), in Teil C & ?\\
Zeichnung S. 451 & 71 & \multicolumn{2}{c|}{\(\left\{\begin{tabular}{@{}c|c@{}}\multicolumn{2}{c}{Viereck bei}\\\(259^0\,10'\) & \(+\,30^0\,50'\)\end{tabular}\right\}\)} & \(\left\{\begin{tabular}{@{}c@{}}[33], S. 423\\und [42], S. 435\end{tabular}\right\}\) & \textit{11} von 71\\
\multicolumn{6}{c}{Hierzu tritt im April 1838 als Endergebnis aus \textsc{Argelanders} 390 Åboer Sternen (Äquinox 1792,5)}\\
\textsc{Bravais-Airy} & 390 & \(\mathit{261}^0\,\mathit{51}'\) & \(+\,\mathit{27}^0\;\;\mathit{6}'\) & [63], S. 444 & 77 von 390]
\end{tabular}}}\endgroup
\noindent Untersuchungen habe ich, gewissermaßen unmittelbar so, wie sie entstanden, Dr. \textsc{Olbers} in Briefen {\small[S. 408---425]} mitgeteilt; leider sind jedoch die meisten meiner Papiere darüber entweder nicht aufbewahrt oder wenigstens jetzt nicht aufzufinden. Ich wurde bald durch andere Geschäfte gezwungen, diese Untersuchungen abzubrechen, die ich ohnehin damals nur als provisorische[\textsuperscript{53})] betrachtete, und mein Vorsatz blieb, später erst selbst alle Sterne mit stärkeren eigenen Bewegungen neu zu beobachten, also eine ähnliche Arbeit auszuführen, wie Sie sie in Helsingfors ausgeführt haben. Aber freilich habe ich im Drang anderer Arbeiten keine Muße finden können, u[nd] Ihre Beobachtungen machen sie jetzt auch überflüssig. Aber gewiss hätte ich diese Ihre Beob[achtungen] sobald wie möglich selbst für den in Rede stehenden Zweck bearbeitet, wenn Sie nicht zuvorgekommen wären.

Aus den wenigen Notizen, die mir von meinen früheren Rechnungen jetzt zur Hand sind, will ich wenigstens eine anführen, der die kunstloseste Methode[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Gauss} schildert nun \textsc{Argelander} seine aus dem 3. und 4. Apexbrief (S. 422 und S. 423) bekannte graphisch-abzählende Methode.]}\endgroup] von allen zugrunde liegt und die zugleich die höchste Anschaulichkeit hat.

Wenn die Sonne auf den Punkt \(Q\) der Himmelskugel zurückt, so müssen (obgleich bei jedem einzelnen Stern das zusammengesetzte Resultat dieser Bewegung und seiner wirklichen Bewegung stets eine scheinbare Bewegung in jeder Richtung zulässt) doch bei einer großen Anzahl die Sterne überwiegen, die sich von dem Punkt \(Q\) (scheinbar) entfernen, und derjenige Punkt hat den größten Anspruch, als \(Q\) zu gelten, von dem sich die größte Zahl entfernt[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Hier sowie S. 435, Zeile 14 v. o., fasst \textsc{Gauss} seine dritte Definition des Antiapex (Mindestzahl ungünstiger Sterne) noch schärfer als in seinem 3. Apexbrief an \textsc{Olbers} (S. 420, erste Fußnote).]}\endgroup].
\clearpage\SourceLeaf{440}\HistoricalHead{435}{R}{RÜCKSCHAU AUF DIE ERGEBNISSE DES JAHRES 1822.}\HistoricalFoot{}{55*}
Ist \(S\) der Ort eines Sterns und \(SS'\) ein Element seiner scheinbaren Bewegung, so schneidet offenbar derjenige Großkreis durch \(S\), der zu \(SS'\) normal ist, die Kugelfläche in zwei Hälften, von denen die eine die Punkte enthält, von denen sich \(S\) entfernt, die andere diejenigen, denen sich \(S\) nähert. Zieht man diese Großkreise für alle in Frage kommenden (71[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die kleine Rangliste dieser 71 \textsc{Bessel}schen Sterne siehe Seite 453—454.]}\endgroup] bei meiner Arbeit) Sterne, so wird dadurch die ganze Kugelfläche in eine ungeheuer große Anzahl von Figuren (Dreiecke und andere Polygone) geteilt; innerhalb jeder Figur sind alle Punkte insofern gleichwertig, als die Anzahl der Sterne, die sich von ihnen entfernen (ich nenne sie \textls[120]{günstige} Sterne), dieselbe ist. Es ist nun freilich unmöglich, diese Figurierung für die \textls[120]{ganze} Kugelfläche auszuführen, aber für ein mäßiges Stück ist es sehr leicht möglich. Ich habe damals eine solche Zeichnung {\small[S. 451—452]} für die Gegend gemacht, wohin das Resultat[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Nämlich das Resultat der Schwerpunktsmethode [30], S. 421: Rekt. \(266^0\,18'\), Dekl. \(+\,34^0\,48'\).]}\endgroup] einer meiner anderen Methoden den Punkt \(Q\) {\small[Apex]} versetzt hatte, und hier ließ sich nun leicht diejenige Figur herausfinden, für die die kleinste Zahl ungünstiger Sterne[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Siehe die letzte Fußnote S. 434.]}\endgroup] gilt. Es ist dies das Viereck, dessen Ecken durch folgende Zahlen bestimmt werden[\textsuperscript{54})\begingroup\GaussNewcommand{\thefootnote}{\textdagger)}\footnotemark\GaussNewcommand{\thefootnote}{[\textdagger)}\footnotetext{Das in [42] angegebene Viereck gilt für den Apex und liegt daher dem in Figur 4, S. 423 dargestellten, für den Antiapex gültigen Viereck auf der Himmelskugel diametral gegenüber.]}\endgroup]
\[
[42]\quad\left\{\begin{array}{l@{\quad}r@{\,}r@{\;}r@{\qquad}r@{\,}r@{\;}r@{\qquad}l}
{[}\mathrm{A}'{]} & \alpha= & 258^0 & 40' & \delta= & 30^0 & 40' & \text{eigentlich Position}\\
{[}\mathrm{B}'{]} & & 258\phantom{^0} & 42\phantom{'} & & 30\phantom{^0} & 57\phantom{'} & \text{für }1777\tfrac{1}{2}\\
{[}\mathrm{C}'{]} & & 259\phantom{^0} & 13\phantom{'} & & 31\phantom{^0} & 9\phantom{'} & \text{also für 1800 die Rektaszension}\\
{[}\mathrm{D}'{]} & & 260\phantom{^0} & 4\phantom{'} & & 30\phantom{^0} & 32\phantom{'} & \text{etwa \(13'\) größer.}
\end{array}\right.
\]
Sie werden mit Vergnügen bemerken, wie nahe diese Bestimmung aus 71 Sternen (und eigentlich unsicheren Daten, weil man nicht weiß, für welches Jahr \textsc{Piazzis} Positionen gelten {\small[Parallelstelle S. 430, Z. 8 v. o.]}) der Ihren {\small[\(260^0\,50\overset{\prime}{,}8+31^0\,17\overset{\prime}{,}3\) (1800,0), S. 450]} aus 390 kommt und dass der Unterschied weit unterhalb der von Ihnen angesetzten Grenzen der Unsicherheit fällt; für jenes Polygon sind 11 Sterne ungünstig und 60 günstig, erstere sind[\textsuperscript{55})\begingroup\GaussNewcommand{\thefootnote}{\textdagger\textdagger)}\footnotemark\GaussNewcommand{\thefootnote}{[\textdagger\textdagger)}\footnotetext{In der kleinen Rangliste der von \textsc{Gauss} im Jahre 1822 benutzten 71 \textsc{Bessel}schen Sterne (S. 453—454)}\endgroup]
\[
[43]\qquad\left\{\begin{array}{l}
\phantom{54\ }\text{\(w\) Herculis, 33 Virginis, \(\chi\) Draconis, \(z\) Sagittae, \(b^1\) Cygni,}\\
\text{54 Piscium, \(\sigma\) Draconis, \(\beta\) Virginis, \(\varepsilon\) Eridani, \(\delta\) Eridani, \(\tau\) Ceti.}
\end{array}\right.
\]
\clearpage\SourceLeaf{441}\HistoricalHead{436}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{treten die in [43] angeführten elf ungünstigen Sterne unter den Rangnummern 20, 52, 51, 53, 67 sowie 59, 6, 30, 19, 25 und 5 auf und sind in der 7. Spalte durch ein U gekennzeichnet. Vgl. die Parallelstelle [33 a], S. 424 sowie die letzte Fußnote S. 454.]}\endgroup In der Umgebung finden sich Polygone mit 12, 13, 14, 15 bis 16 ungünstigen Sternen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. \textsc{Gauss}' Zeichnung, S. 451---452.]}\endgroup], u[nd] ich glaube nicht, dass irgendwo ein zweites mit 11, noch weniger mit 10 usw. existiert.

Dieses Resultat ist eines von denen, die ich damals {\footnotesize[S. 423---424]} \textsc{Olbers} mitgeteilt hatte[\textsuperscript{56})].

Diese 71 Sterne sind übrigens nicht ganz identisch mit den 71 Ihrer 1. und 2. Klasse, denn \(b^1\) Cygni gehört bei Ihnen zur dritten; welcher andere, unter jenen nicht enthaltene, dafür unter Ihre 71 gekommen ist oder ob vielleicht noch mehrere sich austauschen, habe ich noch nicht ermittelt, da das Zusammensuchen ziemlich zeitraubend ist. Unter \textls[120]{Ihren} 71 Sternen sind übrigens 12 mit Winkeln über 90 Grad angesetzt (für \(\psi'-\psi\)), was dasselbe bedeutet, wie wenn ich sie ungünstig gegen den Ort Ihres \(Q\) nenne. Es wären 13, wenn ich \(b^1\) Cygni mitzähle. Die 2, die ich da weniger habe, sind \(\chi\) Herculis und \(\eta\) Serpentis. Bei \(\chi\) Herculis liegt die Ursache in der kleinen Verschiedenheit der Daten und unserer beiderseitigen Resultate für {\footnotesize[den Apex]} \(Q\). Bei \(\eta\) Serpentis hingegen liegt sie, wie ich beim Nachrechnen gefunden habe, in einem Rechenfehler Ihres Tableaus. Sie setzen (Ihre No. 424) {\footnotesize[den Positionswinkel der Eigenbewegung]} \(\psi=317^0\,52'\), während der richtige Wert \(222^0\,8'\) ist {\footnotesize[S. 460]}, also \(\psi'-\psi\) nicht \(-155^0\,14'\), sondern \(-59^0\,30'\).

Ich will noch bemerken, dass es naturgemäßer wäre, nicht die Anzahl der ungünstigen Sterne, sondern
\begingroup\GaussNewcommand{\thefootnote}{**)}
\begin{center}\makebox[\linewidth]{\hspace*{2em}[44]\hfill\(\Sigma\sin^2\chi\)\hfill{\footnotesize[s. Apexdefinition \footnotemark]}}\end{center}
\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Formel [44] ist \textsc{Gauss}' achte (letzte) Apexdefinition; vgl. die auf S. 417 gegebene Zusammenstellung.]}\endgroup
\noindent für die ungünstigen Sterne zu einem Minimum zu machen[\textsuperscript{57})], wodurch deren ungleichem Gewicht nach Maßgabe der Entfernung {\footnotesize[Apexdistanz\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Gauss} bezeichnet oben mit \(\chi\) (und S. 432 mit \(\varDelta\)) die Apexdistanz, S. 417 dagegen mit \(\chi_0\) (und S. 438 mit \(\vartheta\)) die Antiapexdistanz eines Sterns \(S\). In allen späteren Zahlenrechnungen von \textsc{Gauss}, z. B. auch S. 462---465, bedeutet \(\vartheta\) dagegen laut [67 a], S. 456 die Apexdistanz des Sterns.]}\endgroup]}
\begin{center}\makebox[\linewidth]{\hspace*{2em}[45]\hfill\(\chi=QS\)\hfill\hspace*{6em}}\end{center}
\clearpage\SourceLeaf{442}\HistoricalHead{437}{R}{FORMEL FÜR DIE ANZAHL DER »UNGÜNSTIGEN« STERNE.}
\noindent sein Recht widerführe. Ich hatte diese Rechnung[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die von \textsc{Gauss} hier erwähnte, sich auf seine 8. Apexdefinition [44] stützende, als unvollendet abgebrochen bezeichnete Rechnung konnte im Nachlass nicht aufgefunden werden.]}\endgroup] damals angefangen, aber noch nicht vollendet, als ich die Arbeit abbrechen musste. Es könnte so durchaus sein, dass der Punkt {\small[Apex]} \(Q\) nach diesem Prinzip in ein anderes Polygon fiele, wenn z. B. zwei vorher günstige Sterne mit kleinem \(\chi\) ungünstig und dagegen ein vorher ungünstiger mit großem \(\chi\) (richtiger: mit großem \(\sin\chi\)) günstig würde.

Unter Ihrer Gesamtzahl 390 finde ich übrigens, wenn ich richtig gezählt habe und unter Berichtigung des Rechenfehlers bei \(\eta\) Serpentis, 70 ungünstige und 320 günstige Sterne[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Nach einer (vermutlich) späteren Rechnung von \textsc{Gauss} (S. 439 links) sind von den 390 Sternen 72 für \textsc{Argelanders} Antiapex (\(80^0\,50\overset{\prime}{,}8\)—\(31^0\,17\overset{\prime}{,}3\) (1800,0)) ungünstig und 318 günstig.]}\endgroup\ \textsuperscript{58})].

Hätten übrigens alle Sterne die gleiche absolute Geschwindigkeit im Raum \(=a\), wobei die der \(\odot=1\) gesetzt ist, und wären alle beob[achteten] Sterne gleichmäßig über die Himmelskugel verteilt, so würden nach einer theoretischen, damals schon von mir ausgeführten Untersuchung[\textsuperscript{59})] unter einer großen Zahl (\(n\)) von Sternen

\medskip
\noindent\hspace*{\parindent}[46]\hfill\(\displaystyle\frac{1}{2}\cdot n-\frac{\pi}{8.a}\cdot n\)\hfill{\small[Parallelstelle S. 419, Zeile 2 v. o.]}
\medskip

\noindent ungünstige sein, sofern \(a>1\); für \(a<1\) gilt aber eine ganz andere Formel, nämlich, wenn \(a=\sin\varphi\) gesetzt wird, {\small[vgl. die Parallelstelle [39], S. 431]}

\medskip
\noindent\hspace*{\parindent}[47]\hfill\(\displaystyle\left(\frac{1}{2}-\frac{1}{4}\cdot\cos\varphi-\frac{\varphi}{4.\sin\varphi}\right)\cdot n.\)\hfill\hspace*{8em}
\medskip

Sowohl aus Ihrem als auch aus meinem Resultat darf man daher schließen, dass die Geschwindigkeit unserer Sonne nicht zu den größeren gehört, sondern noch etwas unter den Mittelwert fällt. {\small[Parallelstellen S. 418, Zeile 6 v. u. und S. 442, Zeile 8 v. o.]}[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Gauss} fügt dann noch hinzu, wie H. \textsc{Kobold} in den \textit{Astronomischen Nachrichten} Bd. 183, No. 4380, Dez. 1909, Seite 188 erwähnt, dass er die Kürze der Angaben über die zugrunde liegenden Daten der \textsc{Argelander}schen Arbeit (S. 433, 2. Fußnote) bedaure, und äußert den Wunsch nach ihrer Vervollständigung, der durch \textsc{Argelander} in seinem in den \textit{Astronomischen Nachrichten} Bd. 16 (1838—1839), No. 363—364, Seite 43—56 veröffentlichten Nachtrag erfüllt wurde.]}\endgroup]
\clearpage\SourceLeaf{443}\HistoricalHead{438}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\noindent\rule{\textwidth}{0.4pt}
\begin{center}\small [Erste handschriftliche Notiz\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup, vermutlich aus dem Februar 1838; sie betrifft \textsc{Gauss}' »\textls[120]{Sechste Apexdefinition}« vom 29. Januar 1822. Vgl. S. 423, Formel [32], sowie die Fußnote auf S. 417, Z. 9 v. u.**).]\end{center}
\noindent\rule{\textwidth}{0.4pt}

\medskip
\noindent\begin{minipage}[c]{0.3\textwidth}
\centering
\GaussFigure{g-052}{

\end{array}
\]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Zu dieser ersten Notiz von \textsc{Gauss} vgl. Anmerkung 60) in Teil C am Schluss dieser Abteilung.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Zur Abfassungszeit seiner vier ersten Apexbriefe hatte \textsc{Gauss}, wie aus S. 409 und S. 417 ersichtlich ist, \textit{andere Bezeichnungen} verwendet als hier in Figur 5, und zwar hatte er damals\par\hangindent=4em\noindent\hspace*{2em}den Apex mit $S$ (S. 447 hingegen mit $P$),\par\hangindent=4em\noindent\hspace*{2em}den Antiapex mit $\boldsymbol{P}$ statt $\boldsymbol{R}$,\par\hangindent=4em\noindent\hspace*{2em}die Antiapexdistanz eines Sterns $S$ mit $\chi_0$ statt $\vartheta$ (S. 436, 3. Fußnote),\par\hangindent=4em\noindent\hspace*{2em}den Positionswinkelunterschied der parallaktischen und der beobachteten Bewegung eines Sterns mit $\Delta\psi'$ statt $\psi$ (in allen späteren Rechenmanuskripten \{[67\,a], S. 456\} aber mit $\omega$ oder $\psi-\psi^0$),\par\hangindent=4em\noindent\hspace*{2em}und die Anzahl der (im Sinne der Figur 1, S. 409) »ungünstigen« Sterne mit $n$ statt $\beta$ bezeichnet.\par\hangindent=4em\noindent\hspace*{2em}Der Punkt $\boldsymbol{P}$ der Figur 5 hieß früher, bei der Aufstellung der »Schwerpunktmethode« (S. 419--420), $Q$, während der Punkt $Q$ der Figur 5 den auf S. 420 und S. 453--454 erwähnten »\textsc{Bessel}schen Pol« des Sterns $S$ bedeutet. Laut [67\,a], S. 456 haben $\vartheta$ und $\psi$ im späteren Nachlass eine andere Bedeutung.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[***)}\footnotetext{In [51] und [52] hat man sich zum 2. und 3. Glied der rechten Seite Summenzeichen hinzuzudenken.]}\endgroup
\clearpage\SourceLeaf{444}\HistoricalHead{439}{R}{ANDEUTUNG NEUER PLÄNE?}
\begin{center}\rule{.88\linewidth}{.4pt}\end{center}
{\leftskip=2.5em\rightskip=2.5em\noindent [Zweite handschriftliche Notiz\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup, vermutlich aus dem Februar 1838; sie betrifft die \textls[120]{Abweichungen} ($\omega=\psi-\psi'$) \textls[120]{der beobachteten Eigenbewegungen} Positionswinkel $\psi'$) der 390 von \textsc{Argelander} zur Apexberechnung verwendeten Sterne \textls[120]{von deren parallaktischen}, d.\,h. auf den \textsc{Argelander}schen Antiapex\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup{} gerichteten \textls[120]{Bewegungen} (Positionswinkel $\psi$).]\par}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Zu dieser zweiten Notiz von \textsc{Gauss} vgl. Anmerkung 61) in Teil C am Schluss dieser Abteilung.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Argelanders} Antiapex liegt bei $80^0\,50\overset{\prime}{,}8$ Rekt., $-31^0\,17\overset{\prime}{,}3$ Dekl. (1800,0); vgl. die 1. Fußnote S.~450; Zitat siehe S.~433, zweite Fußnote. Von den 390 Åboer Sternen sind nach \textsc{Gauss} nur obige 71 bzw. 72 Sterne für \textsc{Argelanders} Antiapex ($80^0\,50\overset{\prime}{,}8-31^0\,17\overset{\prime}{,}3$ (1800,0)) ungünstig, aber 77 oder 78 Sterne für \textsc{Gauss}' Antiapex ($81^0\,51'-27^0\,6'$ (1792,5), S.~471) ungünstig. Die letzteren 77 Sterne sind in Spalte 9 der Großen Rangliste, S.~462—465 durch ein u gekennzeichnet.]}\endgroup
\begin{center}\rule{.88\linewidth}{.4pt}\end{center}

\noindent\rule{\linewidth}{.4pt}

\noindent\begin{minipage}[t]{.47\linewidth}
\begin{center}
{\large\textsc{Argelanders} Endresultat}\\
{\small[ist]} {\large ungünstig} {\small[d.\,h. $|\omega|>90^0$]} {\large bei}\\
{\small[folgenden]} {\large 71} {\small[72\,***)]} {\large Sternen [:]}\\\relax
[Nummern im Åboer Katalog, S.~458—461:]
\end{center}
\begin{center}
}
\end{center}
\end{minipage}
\begingroup\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Den Stern Åbo 459 ($=$ \textit{b}$^1$ Cygni $=$ \textit{No. 83}, S.~462, vgl. S.~436, Z.~13 v.~o.) hat \textsc{Gauss} hier anscheinend zunächst übersehen und nicht mitgezählt, später aber nachgetragen.]}\endgroup
\clearpage\SourceLeaf{445}\HistoricalHead{440}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\begin{center}\small\rule{.72\textwidth}{.4pt}\\[2pt]
{[}Dritte handschriftliche Notiz\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Obige Notiz nebst den \textls[120]{beistehenden Figuren} 6 und 7 hat \textsc{Gauss}, wie auf S. 431 u. S. 432 erwähnt, ohne Datum an den Schluss der von ihm im Juli 1826 veranlassten Abschrift seines »vierten Apexbriefes« vom 29. Januar 1822 gesetzt. Diese Notiz kann --- wie aus der Erwähnung von \textsc{Argelanders} Arbeit aus dem Jahr 1837 gefolgert werden kann --- erst nach deren Erscheinen und Empfang, also frühestens im Februar 1838, abgefasst worden sein. Vgl. Anm. 39) in Teil C am Schluss dieser Abteilung.]}\endgroup, frühestens aus dem Februar 1838;\\
sie betrifft eine \textls[120]{stellarstatische Wahrscheinlichkeitsformel} [55].]\\[-2pt]
\rule{.72\textwidth}{.4pt}\end{center}

\noindent\begin{minipage}[t]{.48\textwidth}\vspace{0pt}
\GaussFigure{g-053}{\begin{tikzpicture}[x=0.0062cm,y=0.0062cm,font=\scriptsize]
\draw (0,0) circle (228);
\draw (-228,0) -- (228,0);
\draw (-217,78) -- (118,-190);
\draw[dotted] (-117,190) -- (-10,10);
\fill (-117,88) circle (1.2);
\fill (-117,74) circle (1.2);
\draw plot[domain=24:133,samples=400,smooth] ({(258+6*sin(66*\x))*cos(\x)},{(258+6*sin(66*\x))*sin(\x)});
\node at (-42,22) {$u$};
\node at (-67,-22) {$\vartheta$};
\node at (-247,40) {1};
\node at (-129,-215) {2};
\node at (215,-125) {3};
\node at (68,275) {4};
\node at (0,-290) {\small[Figur 6\textsuperscript{**)}]};
\end{tikzpicture}}\hspace{.5em}%
\GaussFigure{g-054}{\begin{tikzpicture}[x=0.0062cm,y=0.0062cm,font=\scriptsize]
\draw (0,0) circle (220);
\draw (0,220) -- (0,0);
\draw (-200,90) -- (200,90);
\draw (-200,90) -- (0,0);
\node at (-80,112) {$u$};
\node at (-98,26) {$r$};
\node[anchor=west] at (2,50) {$90-\vartheta$};
\node at (-10,-290) {\small[Figur 7\textsuperscript{**)}]};
\end{tikzpicture}}
\end{minipage}\hfill
\begin{minipage}[t]{.5\textwidth}\vspace{0pt}
\hspace*{\parindent}Für den ersten Fall, in dem \(a>1\), lautet die allgemeine Formel wie folgt: Es sei
\[
[53]\qquad\qquad\frac{\sin\chi}{a}=\cos u.
\]
\noindent Dann ist die Anzahl der Sterne, bei denen die Differenz \(\psi-\psi'\) in \textsc{Argelanders} Sinn {\small[S. 439]} zwischen
\end{minipage}
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Figur 6 stellt eine Kugel dar und Figur 7 denjenigen Querschnitt (Kleinkreis) dieser Kugel, der sich in Figur 6 als die unter dem Winkel \(\vartheta\) nach links ansteigende Sehne des Umrisskreises der Kugel darstellt. Der Mittelpunkt der Figur 7 steht daher (auch bei \textsc{Gauss}) auf gleicher Höhe mit dem Mittelpunkt der Sehne der Figur 6, und der Kreisdurchmesser der Figur 7 ist gleich der Länge der Sehne der Figur 6 gemacht. Vgl. die Erläuterungen in Anm. 62) in Teil C am Schluss dieser Abteilung.]}\endgroup
\[
[54]\qquad\left\{\begin{array}{@{}l@{\quad}c@{\quad}c@{\quad}c@{\quad}c@{\quad}c@{\quad}c@{\quad}r@{}}
0\text{ und }\vartheta & \text{liegt,} & \text{proportional} & \text{dem} & \text{Teil} & \text{der} & \text{Kugelfläche} & 3\\
0\text{ und }180-\vartheta\;[ & \text{»\,,} & \text{»} & \text{»} & \text{»} & \text{»} & \text{»} & ]\;\;4\\
\multicolumn{8}{@{}l@{}}{1\text{ und }4\text{ bilden eine Halbkugel, }2\text{ und }3\text{ gleichfalls, also }2\pi.}
\end{array}\right.
\]
\noindent Die Formel für {\small[den Flächeninhalt des Kugeloberflächenstücks]} 1 ist\,[\textsuperscript{62})]
\[
[55]\qquad 2\;\mathrm{Arc.\,tang}\,\sin u\;\mathrm{tang}\,\vartheta-2\cos u\sin\vartheta\;\mathrm{Arc.\,tang}\,\frac{\mathrm{tang}\,u}{\cos\vartheta}.
\]

\begin{center}\small\rule{.55\textwidth}{.4pt}\\[2pt]
{[}\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II, 2.]\\[-2pt]
\rule{.55\textwidth}{.4pt}\end{center}

\begin{center}\textsc{Gauss} an \textsc{Olbers}. Göttingen, 4. März 1838.\end{center}
\noindent\hspace*{\parindent}. . . . . . . Vor 16 Jahren habe ich einmal mit Ihnen über die eigene Bewegung der Fixsterne korrespondiert[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Siehe den Briefwechsel \textsc{Gauss-Olbers} von November 1821 bis Februar 1822, S. 406---426.]}\endgroup]. Ich bin jetzt durch \textsc{Argelanders}
\clearpage\SourceLeaf{446}\HistoricalHead{441}{R}{NEUE WAHRSCHEINLICHKEITSFORMEL. --- ÜBER ARGELANDER.}\HistoricalFoot{XI1.}{56}
\noindent Schrift[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Über \textsc{Argelanders} Apexberechnung vgl. die 2. Fußnote Seite 433.]}\endgroup] veranlasst, wieder etwas auf diese Sachen zurückzukommen, und nicht abgeneigt, unter Benutzung der neueren Daten die Untersuchung selbst vorzunehmen.

Unter uns: Die Nachrechnungen, die ich bisher gemacht habe, zeigen, dass \textsc{Argelanders} Arbeit eine höchst liederliche[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Gauss}' scharfe Ausdrücke (»höchst liederlich« und »wahrer Augiasstall«) beziehen sich wohl nur auf \textsc{Argelanders} Flüchtigkeitsfehler; an \textsc{Argelanders} \textit{Methode} setzt \textsc{Gauss} nichts aus.]}\endgroup] ist. Auf sein Tableau pag. 33 bis 38 {\small [593---598 in der Originalpaginierung]} ist gar nichts zu rechnen, da es von Rechenfehlern wimmelt. . . . . . . .

\begin{center}\textsc{Olbers} an \textsc{Gauss}. Bremen, 10. März 1838.\end{center}
\noindent\hspace*{\parindent}\{. . . . . . . Ihre Belehrung über \textsc{Argelanders} Arbeit war mir ebenso neu wie unerwartet. Führen Sie doch ja Ihren Entschluss aus, die neueren, wie es mir scheint, jetzt sehr reichhaltigen und zuverlässigen Daten zu benutzen, um uns die wahrscheinlichste Richtung der Bewegung unserer Sonne kennen zu lehren. Gewiss eines der interessantesten Probleme der neueren Astronomie. . . . . . . .\}

\begin{center}\textsc{Gauss} an \textsc{Olbers}. Göttingen, den 5. April 1838[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Zu diesem Brief vgl. die Bemerkungen in Teil C am Schluss dieser Abteilung.]}\endgroup].\end{center}
\noindent\hspace*{\parindent}. . . . . . Ich habe eine \textls[120]{erste} Rechnung über die eigene Bewegung der Sonne jetzt beendet. Ich habe dieselben 390 Sterne, die \textsc{Argelander} verwendet hatte, zugrunde gelegt. Alle Vorarbeiten habe ich aber erst neu machen müssen[\begingroup\GaussNewcommand{\thefootnote}{\dag)}\footnotemark\GaussNewcommand{\thefootnote}{[\dag)}\footnotetext{\textsc{Gauss} hat die Eigenbewegungen aller 390 \textsc{Argelander}schen Sterne neu berechnet (S. 456---457), insbesondere auch den Positionswinkel \(\psi^0\) jeder Eigenbewegung und den dekadischen Logarithmus ihres Betrags (in Bogensekunden pro Jahr); die letzteren beiden Werte sind S. 458---461 abgedruckt.]}\endgroup], teils weil sein Tableau allzu dürftig und unzureichend, teils weil es, wie ich Ihnen schon gemeldet habe, ein wahrer Augiasstall[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup] ist.

Ich habe zuerst sämtliche Sterne ganz genau nach der Größe der beobachteten eigenen Bewegung rangiert[\begingroup\GaussNewcommand{\thefootnote}{\dag\dag)}\footnotemark\GaussNewcommand{\thefootnote}{[\dag\dag)}\footnotetext{\textsc{Gauss}' große »Rangliste« der 390 Åboer Sterne ist S. 462---465 aus \textsc{Gauss}' nachgelassenen Pa-}\endgroup]. Es finden sich (seinem eigenen
\clearpage\SourceLeaf{447}\HistoricalHead{442}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{pieren zusammengestellt; \textit{die \textsc{Gauss}schen Rangnummern 1 bis 390 sind dort} (und auch schon S. 458---461) \textit{kursiv gedruckt.}]}\endgroup
\noindent Prinzip zuwider) 8 darunter[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die acht oben von \textsc{Gauss} erwähnten Åboer Sterne, deren jährliche E.\,B. \(<0\overset{\prime\prime}{,}1\), bilden naturgemäß den Schluss (\textit{Nr. 383---390}) der großen \textsc{Gauss}schen Rangliste, S. 465; vgl. S. 458, Fußnote.]}\endgroup], deren eigene Bewegung unter \(0\overset{\prime\prime}{,}1\) in einem Jahr ist, die kleinste bei \(\eta\) Herculis \(=0\overset{\prime\prime}{,}08573\).

Ich habe sie hiernach in 39 Dekaden geteilt. Ich habe jede Dekade zuerst einzeln behandelt, nach einer Methode {\small[\textsc{Gauss}-\textsc{Bravais}-\textsc{Airy}sche Methode \begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Die \textsc{Gauss}-\textsc{Bravais}-\textsc{Airy}sche \SourceUncertain{Apexmethode}{Apexmetbode}, für die sich \textsc{Gauss} nun endgültig entscheidet, besteht in der Anwendung der Formeln [34] und [35] von S. 424 bzw. [73] bis [75] von S. 467; vgl. deren Herleitung in Anm. 36) in Teil C am Schluss dieser Abteilung und ihre Resultate S. 469 und S. 471.]}\endgroup]}, die von der \textsc{Argelander}schen ganz verschieden ist und bei der ein willkürfreies Prinzip eine ganz \textls[120]{direkte} Bestimmung des Endresultats liefert.

Da die wirkliche eigene Bewegung der Sterne im Raum von derselben Ordnung wie die unserer Sonne und im Ganzen (nach meinen Resultaten) eher \textls[120]{größer}[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Vgl. die Parallelstellen S. 418, Zeile 6 v.\,u. und S. 437, Zeile 2 v.\,u.]}\endgroup] ist, so war es natürlich, dass bei einer so kleinen Zahl von Sternen wie 10 die letztere oft fast gar nicht hervortritt, sondern fast ganz verdunkelt wird, und ich war darauf gefasst, unter diesen 39 partiellen Resultaten viele zu finden, die einen fast ganz entgegengesetzten Punkt ergeben würden. So schlimm ist es aber doch bei Weitem nicht geworden. Sämtliche 39 Punkte[\begingroup\GaussNewcommand{\thefootnote}{\dag)}\footnotemark\GaussNewcommand{\thefootnote}{[\dag)}\footnotetext{Die Liste dieser 39 einzelnen partiellen Resultate (Dekaden-Apices) ist S. 469 in Spalte 16---17 aus dem Nachlass abgedruckt; desgleichen die Liste der Apices aus je 30 Sternen usw., Seite 471.]}\endgroup] liegen in einer Halbkugel oder vielmehr in einem Stück der Kugelfläche, das noch merklich kleiner als die Halbkugel ist. Ich setze auf jeder Seite die Extreme hierher
\begin{center}
\begin{tabular}{@{}c@{\quad}l@{}}
{[56]} & $\left\{\begin{tabular}{@{}l@{\quad}r@{\ \ }r@{\qquad}l@{}}
Kleinste Rektaszension & $175^0$ & $43\rlap{$'$}$ & 13\textsuperscript{te} Dekade\\
 & $213$ & $0$ & 14\textsuperscript{te} Dekade\\ \cline{2-4}
Größte Rektaszension & $312$ & $35$\rlap{[\begingroup\GaussNewcommand{\thefootnote}{\dag\dag)}\footnotemark\endgroup]} & 36\textsuperscript{te} Dekade\\
 & $302$ & $6$ & 25\textsuperscript{te} Dekade
\end{tabular}\right.$\\[1ex] \cline{2-2}
\rule{0pt}{3ex}{[57]} & $\left\{\begin{tabular}{@{}l@{\quad}r@{\ \ }r@{\qquad}l@{}}
Nördlichste Deklination & $+73$ & $22$ & 23\textsuperscript{te} Dekade\\
 & $+59$ & $30$ & 13\textsuperscript{te} Dekade\\ \cline{2-4}
Südlichste Deklination & $-58$ & $39$ & 24\textsuperscript{te} Dekade\\
 & $-20$ & $1$ & 35\textsuperscript{te} Dekade.
\end{tabular}\right.$
\end{tabular}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[\dag\dag)}\footnotetext{Den Wert \(312^0\,35'\) bei der 36. Dekade berichtigt \textsc{Gauss} später (S. 469, Spalte 16) zu \(313^0\,14'\).]}\endgroup
\clearpage\SourceLeaf{448}\HistoricalHead{443}{R}{ERGEBNISSE VOM FRÜHJAHR 1838.}\HistoricalFoot{}{56*}
Ich habe sodann 13 Gruppen von je 30 Sternen (immer genau nach der Größenrangierung) gebildet. Natürlich darf man hier nicht das Mittel aus den vorigen Bestimmungen nehmen, sondern muss die Rechnungen ganz von Neuem machen.

Hier liegen die Resultate[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Äquinox 1792,5. Ausführlichere Angaben über die Resultate [60] bis [63] siehe S. 471 unten Spalte 16---17.]}\endgroup] schon weit enger zusammen. Die Extreme für
\[

\]

Danach habe ich auf ähnliche Weise 6 Gruppen gebildet, die 5 ersten zu je 60, die letzte zu 90 Sternen. Die Resultate sind[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup]
\[
\text{[60]}\qquad\qquad\left\{%
\right.
\]

Nochmalige Zusammenfassung in 3 Gruppen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup]
\[
\text{[61]}\quad\left\{%
\right.
\]

Alle schlechthin in ein System zusammengefasst ergeben[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup]
\[
\text{[62]}\qquad\qquad\text{\textit{1---390}}\qquad\Big|\qquad 261^0\,44'\,6''+29^0\,39'\,23''\text{[\begingroup\GaussNewcommand{\thefootnote}{**}\footnotemark\endgroup].}
\]
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{G. berichtigt das obige Gesamtresultat [62] im nächsten Brief, S. 444 unten, zu\par\noindent [63]\hfill\textit{1---390}\quad \(261^0\,51'\,7''+27^0\,5'\,52''\) (1792,5).]\hfill\mbox{}}\endgroup

Dies ist freilich wenig von \textsc{Argelanders} Endresultat[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Argelanders} Endresultat aus denselben 390 Sternen war (vgl. S. 450, 1. Fußnote)\par\noindent [62 a]\hfill\(260^0\,50\overset{\prime}{,}8+31^0\,17\overset{\prime}{,}3\) (1800,0).]\hfill\mbox{}}\endgroup] verschieden. Indessen ist die Vereinigung der drei letzten Gruppen zu einer nicht recht zu-
\clearpage\SourceLeaf{449}\HistoricalHead{444}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\noindent lässig, erstens weil an sich die kleinen Bewegungen geringere Zuverlässigkeit bieten und daher den folgenden Gruppen ungleiches Gewicht beigelegt werden müsste, dessen richtige Taxierung aber eigentümliche Schwierigkeiten hat. Zweitens aber, was unendlich wichtiger ist, weil (vgl. die obigen 6 Gruppen) die letzteren Gruppen so unverkennbar einen südlicheren Punkt indizieren, was den begründeten Verdacht erregt, dass eine \textls[120]{konstante} Ursache im Spiel ist. Eine solche konstante Ursache wäre es, wenn \textls[120]{durchschnittlich} \textsc{Bradleys} Deklinationen zu südlich oder \textsc{Argelanders} zu nördlich wären oder beides zugleich stattfände. Offenbar werden dadurch die Resultate verfälscht (im Sinn der Deklination) u[nd] desto mehr, je kleiner die beobachtete eigene Bewegung ist. Nach einem freilich sehr rohen und sehr prekären Überschlag schätze ich, dass man, [um] diese Diskordanz wegzuschaffen, annehmen müsste, die beobachtete 75-jährige Deklinationsbewegung sei eben durchschnittlich \(4''\) zu groß (zu nördlich). Ich möchte die Möglichkeit von \(-2\overset{\prime\prime}{,}5\) bei \textsc{Bradley} und \(+1\overset{\prime\prime}{,}5\) konstantem Durchschnittsfehler bei \textsc{Argelander} nicht unbedingt leugnen. Auch könnte \textls[120]{vielleicht} eine strengere Rechnung, die aber fast unüberwindliche Arbeit erfordern würde, etwas weniger als \(4''\) ergeben. Wäre die Erklärung die richtige, so dürfte die wahre Deklination wohl \(40^0\) erreichen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Hierauf bezieht sich vielleicht die folgende handschriftliche Notiz in \textsc{Gauss}' Nachlass (S. 471 unten):]\par\noindent\hspace*{1.5em}{\scriptsize[62 b]}\hfill{\normalsize Dekl.\ \(40^0\,25'\)\qquad 8,67263}\hfill\null\par\noindent[im Übrigen hat sich über diese Überschlagsrechnung von \textsc{Gauss} nichts ermitteln lassen.]}\endgroup]. . . . . . .

\begin{center}\textsc{Gauss} an \textsc{Olbers}. Göttingen, 11. April 1838.\end{center}
\noindent\hspace*{\parindent}. . . . . . In der allerletzten Rechnung, deren Resultat [[62]] ich Ihnen in meinem vorigen Brief mitteilte, habe ich einen Rechenfehler gefunden. Das Resultat, wenn man schlechthin \textls[120]{alle} 390 Sterne zusammennimmt, ist
\par\noindent\hspace*{1.5em}[63]\,[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Auf den in [63] angegebenen Apex bezieht \textsc{Gauss} fortan die Berechnung der Apexdistanzen und der parallaktischen Bewegungen der Sterne (vgl. [67 a], S. 456). Bei einer späteren Neuberechnung aus denselben Sternen nach der gleichen Methode erhielt er (Teil B III S. 4) den nur wenig verschiedenen Wert\par\noindent\hspace*{1.5em}[63 a]\hfill{\bfseries\boldmath\(261^0\,31'\,15''\)}\hfill{\bfseries\boldmath\(+27^0\,20'\,16''\)}\hfill(1792,5).]\hspace*{3em}\par}\endgroup]\hfill{\bfseries\boldmath\(261^0\,51'\,7''\)\quad und\quad\(+27^0\,5'\,52''\)},\hfill{\small[Äquinox 1792,5]}\hspace*{2em}\par
\noindent also doch etwas mehr vom \textsc{Argelander}schen[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{\textsc{Argelander} hatte \(260^0\,50\overset{\prime}{,}8+31^0\,17\overset{\prime}{,}3\) (1800,0); vgl. S. 450, 1. Fußnote.]}\endgroup] abweichend. . . .
\clearpage\SourceLeaf{450}\HistoricalHead{445}{R}{ENCKES KRITIK.}
\begin{center}\textsc{Olbers} an \textsc{Gauss}. Bremen, 17. April 1838.\end{center}
\noindent\hspace*{\parindent}\{Den herzlichsten, innigsten Dank . . . . für Ihre beiden lieben Briefe vom 5. und 11. April {\small [S. 441---444]}. Sehr interessant war mir das Resultat Ihrer Rechnung über die eigene Bewegung unserer Sonne, mit welchem Problem ich mich, wie Sie wissen, auch früher {\small [S. 406---416]} beschäftigt habe. Ich hoffe, Sie werden das Ausführlichere darüber in den \textit{Astr}[\textit{onomischen}] \textit{Nachrichten} bekanntmachen . . . .\}

\bigskip
\begin{center}{\large [ÜBER EINEN VERSCHOLLENEN BRIEF VON GAUSS AN\\ A. V. HUMBOLDT\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Über diesen Brief von \textsc{Gauss} an A. v. \textsc{Humboldt} ist weiter nichts bekannt, als was hier \textsc{Encke} und später (S. 450 bei [66]) A. v. \textsc{Humboldt} im »\textit{Kosmos}« darüber berichten.]}\endgroup].}

\medskip
{\large [a) ENCKE IN DEN ASTRONOMISCHEN NACHRICHTEN, {\normalsize 1848.}]}

\smallskip
\rule{.8\textwidth}{.4pt}\\[2pt]
{\small [\textsc{Encke}, \textit{Über die Études d'astronomie stellaire} (von F. G. W. \textsc{Struve}),\\ Astronomische Nachrichten, Band 26 (1848), No. 622, Seite 348.]}\\[-2pt]
\rule{.8\textwidth}{.4pt}\end{center}
\noindent\hfill 1847.\hspace*{3em}

\{. . . . . Überhaupt möchte ich mir hier erlauben, eine Darstellung von \textsc{Gauss} anzuführen, die er gelegentlich in einem Brief an H[errn] v. \textsc{Humboldt}[*)] im Jahr 1828 gab und welche die Unbestimmtheit, die in der Bestimmung der Richtung der Sonnenbewegung derzeit noch liegt und wahrscheinlich noch lange liegen wird, mir klarer hervorhebt als die sogenannten wahrscheinlichen Fehler. \textsc{Gauss} hat die 71 Sterne in \textsc{Bessels} \textit{Fundamentis}[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Zitat von \textsc{Bessels} \textit{Fundamenta Astronomiae} siehe S. 411, 2. Fußnote; Sternliste S. 453---454.]}\endgroup], die starke eigene Bewegungen haben, untersucht und bestimmt dadurch ein Viereck[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Uber das \textsc{Gauss}sche Viereck für den Apex oder Antiapex sowie die 11 ungünstigen Sterne vgl. die Figuren auf S. 451---452 sowie die auf S. 452 unten aufgeführten Parallelstellen und Erläuterungen.]}\endgroup] am Himmel von kleinen Dimensionen, das sehr nahe mit \textsc{Argelanders} Bestimmung {\small [S. 450, 1. Fußnote]} zusammentrifft. Er fügt nun hinzu:\}

\begingroup\leftskip=1.5em
»Wählt man innerhalb desselben irgendeinen Punkt als den aus, auf den die Richtung der Sonnenbewegung zugeht, so entfernen sich den Beobachtungen zufolge von den 71 Sternen 60 von ihm, während sich nur 11 infolge der wirklichen eigenen Bewegung nähern. Jedem anderen Punkt außerhalb des Vierecks werden sich mehr als 11 nähern.«\par\endgroup
\clearpage\SourceLeaf{451}\HistoricalHead{446}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\{Diese Darstellung, bei der man nicht vergessen darf, dass \textit{das Nähern und Entfernen im weitesten Sinne zu nehmen ist}\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Zu dieser Bemerkung \textsc{Enckes} über die Bedeutung der Worte »Nähern« und »Entfernen« in \textsc{Gauss}' Sprachgebrauch vgl. die nachfolgende scharfe Entgegnung von \textsc{Gauss} (S. 446---447) in seinem Brief an den Herausgeber der \textit{Astronomischen Nachrichten,} H. C. \textsc{Schumacher}, der ihm \textsc{Enckes} Manuskript für die A. N. vor dem Abdruck zugesandt hatte.]}\endgroup], \textit{keineswegs als ein Durchkreuzen oder Vorübergehen an dem Viereck zu verstehen}, zeigt sehr klar, wie eine auf eine größere Anzahl von Sternen gegründete Bestimmung auf diesem Weg doch eigentlich nur die Überzeugung vom Vorhandensein der Sonnenbewegung verstärken kann, nicht aber in demselben Maße scharf den Punkt angeben, wohin sich die Sonne bewegt. Läge ein fehlerzeigendes Dreieck vor, um einen Ausdruck der Feldmesser zu gebrauchen, schnitten sich also alle eigenen Bewegungen, gehörig verlängert, ganz in der Nähe des Punktes, so wäre der Fall anders. Da man aber immer, soweit bis jetzt wenigstens ermittelt ist, nur auf ein Nähern und Entfernen einer gewissen Anzahl der eigenen Bewegungen hinauskommt, so bleibt ein Spielraum, der nicht zu einer ganz scharfen Bestimmung führen kann. . . . . . . . . . . .\}

\begin{center}\textsc{Gauss} an \textsc{Schumacher}. \quad 27. Oktober 1847\,[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Gauss}' Entgegnung auf \textsc{Enckes} vorstehende Kritik (S. 445---446); vgl. die vorige Fußnote.]}\endgroup].\end{center}
\begin{center}\rule{.4\textwidth}{.4pt}\\[2pt]{\small [Briefwechsel \textsc{Gauss}-\textsc{Schumacher}, 5. Band\,\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Briefwechsel zwischen C. F. \textsc{Gauss} und H. C. \textsc{Schumacher}, herausgegeben von C. A. F. \textsc{Peters}, fünfter Band, Altona 1863, S. 384---386, im Brief No. 1201.]}\endgroup.]}\\[-2pt]\rule{.4\textwidth}{.4pt}\end{center}
\noindent\hspace*{\parindent}. . . . . . Dass ich das, was er [\textsc{Encke}] aus einem Brief von mir an \textsc{Humboldt} anführt, jemals an diesen geschrieben hatte, war meinem Gedächtnis ganz entfallen. Ich habe gar nichts dagegen, dass diese Mitteilung, so wie es hier geschieht, veröffentlicht wird. Was aber \textsc{Encke} von sich aus hinzufügt, ist für mich etwas \textls[120]{dunkel} gehalten (wie manches in dem Aufsatz). So scheint mir z. B. der Zusatz, \textit{dass das Nähern »keineswegs als ein Kreuzen oder Vorübergehen an dem Viereck zu verstehen sei«}, die Sache, anstatt sie weiter aufzuklären (was sie auch nicht nötig hat), nur zu verwirren; warum soll man vor etwas warnen, was hineinzumischen (da es, soweit ich sehe, gar keinen Sinn hat) niemandem einfällt?
\clearpage\SourceLeaf{452}\HistoricalHead{447}{R}{ENTGEGNUNG AUF ENCKES KRITIK.}
Ich wurde hier unterbrochen und fahre nach einer Zwischenzeit von mehreren Stunden fort. Nochmaliges Betrachten des \textsc{Encke}schen Passus hat mich bald erkennen lassen, was er gemeint hat. Er bemerkt ganz richtig, dass das »Annähern« im weitesten Sinne zu nehmen sei (eigentlich nur im \textls[120]{wahren} Sinne, nämlich man soll nichts \SourceUncertain{hinein\textls[120]{legen}}{\textls[120]{hineinlegen}}, was nicht schon darin liegt). Es bedeutet nämlich \textls[120]{weiter nichts}, als dass, wenn \(P\) irgendeinen Punkt innerhalb jenes Vierecks, \(S\) den Ort eines Sterns (jetzt) auf der Himmelskugel, \(T\) den Ort in einem (nahen) künftigen Augenblick bedeutet, der sphärische Winkel zwischen den Großkreisbögen \(SP\) und \(ST\)[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Winkel \(SPP'\) in Figur 1, S. 409.]}\endgroup] ein spitzer ist. Der Ausdruck »\textls[120]{naher} künftiger Augenblick« ist so zu verstehen, wie es in Bezug auf Fixsternbewegungen sein muss, also meinetwegen nach einem Jahr oder nach hundert, ja tausend Jahren. Es versteht sich aber von selbst, dass, wenn man sich vorstellt, der Stern ginge immer auf dem Großkreisbogen \(ST\) weiter, durch das »der Stern nähert (sic, im Präsens) sich dem Punkt \(P\)« nicht ausgeschlossen wird, dass nach 20\,000 oder 100\,000 Jahren eine Zeit kommen kann, in der er sich wieder entfernt. Ich setzte natürlich voraus, dass in jeder Sache stillschweigend ein passender Maßstab für Zeiträume verstanden wird. Ein ganz anderer Maßstab gilt z. B. für die Bewegung eines Schiffs, wenn man sagt, es nähere sich einer Insel, während es kreuzt, also solange es denselben Kurs beibehält, wobei jener Winkel vielleicht 85 Grad betragen könnte und das Schiff sich dann bei gleichem Kurs bald entfernen würde. Das ungefähr hat \textsc{Encke} im Sinn gehabt, wenn er seine Erläuterung hinzufügt, dass mit dem Annähern gar nicht gesagt sei, die Richtung der Bewegung gehe wirklich direkt auf die Insel zu, sodass sie, fortgesetzt, die Insel kreuzen würde. Für Leser, die halb im Schlaf lesen, mag jene Warnung immerhin gut sein (falls sie sie überhaupt verstehen); für einen aufmerksamen Leser hingegen ist sie natürlich ganz überflüssig. Dies alles geht mich übrigens nichts an, und Sie lassen \textsc{Enckes} Aufsatz ganz unverändert drucken.
\clearpage\SourceLeaf{453}\HistoricalHead{448}{L}{BEWEGUNG DES SONNENSYSTEMS.}
\tolerance=9999\emergencystretch=6em
\begin{center}\large [b) A. V. HUMBOLDT IM »KOSMOS« 1850.]\end{center}
\noindent\rule{\textwidth}{.4pt}
{\small\centering [\textsc{Alexander von Humboldt}, \textit{Kosmos, Entwurf einer physischen Weltbeschreibung,} dritter Band. Stuttgart und Tübingen 1850. (Theil A. Ergebnisse der Beobachtung aus dem uranologischen Theile der physischen Weltbeschreibung. \SourceUncertain{\(\alpha\)}{\textit{a}}. Astrognosie (Fixsternhimmel), 5. Abschnitt: Eigene Bewegung der Fixsterne etc.), p. 279—280 und p. 287.]\par}
\noindent\rule{\textwidth}{.4pt}

\{. . . . . Wenn sorgfältig abgezogen wird, was dem Vorrücken der Tagundnachtgleichen, der Nutation der Erdachse, der Abirrung des Lichts und einer durch den Umlauf um die Sonne erzeugten parallaktischen Veränderung angehört, so ist in der übrig bleibenden jährlichen Bewegung der Fixsterne noch immer zugleich das enthalten, was die Folge der \textls[120]{Translation} \penalty0 \textls[120]{des} \penalty0 \textls[120]{ganzen} \penalty0 \textls[120]{Sonnensystems} \penalty0 \textls[120]{im} \penalty0 \textls[120]{Weltraum} und die Folge der wirklichen Eigenbewegung der Fixsterne ist. In der herrlichen Arbeit \textsc{Bradley}s über die Nutation[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{James Bradley}, \textit{a letter . . . . concerning an apparent Motion observed in some of the fixed Stars}; London Phil. Trans. 1748, S. 1 = Phil. Trans Abridged vol. 10, London 1756, S. 32—53. Da A. v. \textsc{Humboldt} die Äußerung \textsc{Bradleys} etwas frei übersetzt, ist hier der englische Originaltext zum Vergleich beigefügt.]}\endgroup], in seiner großen Abhandlung vom Jahr 1748, findet sich die erste Ahnung der Translation des Sonnensystems und gewissermaßen auch die Angabe der vorzüglichsten Beobachtungsmethode.

\noindent\begin{minipage}[t]{.47\textwidth}\setlength{\parindent}{1.2em}\indent [Denn wenn man sich vorstellt, dass unser eigenes Sonnensystem seinen Ort in Bezug auf den absoluten Raum verändert, so könnte dies im Laufe der Zeit eine scheinbare Veränderung der Winkelabstände der Fixsterne verursachen; und in einem solchen Fall könnten, da die Örter der nächsten Sterne stärker betroffen sind als die der sehr weit entfernten, ihre relativen Stellungen sich scheinbar ändern, obwohl die Sterne\end{minipage}\hfill\vrule\hfill\begin{minipage}[t]{.47\textwidth}\setlength{\parindent}{1.2em}\indent »»Wenn man erkennt««, heißt es dort\textsuperscript{**)}, »»\textls[120]{dass} \penalty0 \textls[120]{unser} \penalty0 \textls[120]{Planetensystem} \penalty0 \textls[120]{seinen} \penalty0 \textls[120]{Ort} \penalty0 \textls[120]{verändert} \penalty0 \textls[120]{im} \penalty0 \textls[120]{absoluten} \penalty0 \textls[120]{Raum}, so kann sich daraus im Laufe der Zeit eine scheinbare Variation in der Winkeldistanz der Fixsterne ergeben. Da nun in diesem Fall die Position der uns näheren Gestirne stärker als die der entfernteren beteiligt ist, so werden die relativen Stel-\end{minipage}
\begingroup\GaussNewcommand{\thefootnote}{\{**)}\footnotetext{\textsc{Arago} hat (\textit{Annuaire pour 1842,} p. 383) zuerst auf diese bemerkenswerte Stelle \textsc{Bradleys} aufmerksam gemacht. Vgl. in demselben \textit{Annuaire} den Abschnitt über die Translation des ganzen Sonnensystems p. 389—399.\} [Anmerkung A. v. \textsc{Humboldts}.] [Das erste Zitat muss lauten: \textit{Annuaire pour l'an 1842, présenté au roi par le Bureau des Longitudes,} 2. éd., Paris 1842, p. 388, nicht 383; im zweiten Zitat muss es heißen p. 385—399.]}\endgroup
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{454}\HistoricalHead{449}{R}{AUS HUMBOLDTS KOSMOS.}\HistoricalFoot{XI1.}{57}
\noindent\begin{tabular}{@{}p{.475\textwidth}|p{.475\textwidth}@{}}
\noindent selbst in Wirklichkeit unbeweglich wären. Und wenn andererseits unser eigenes System in Ruhe ist und irgendwelche der Sterne sich wirklich bewegen, so könnte dies ebenfalls ihre scheinbaren Stellungen verändern, und zwar umso mehr, je näher sie uns sind oder je schneller ihre Bewegungen sind oder je geeigneter die Richtung der Bewegung ist, um von uns wahrgenommen zu werden. Da sich also die relativen Örter der Sterne aus einer solchen Vielfalt von Ursachen verändern können, so mag es in Anbetracht der erstaunlichen Entfernung, in der einige von ihnen gewiss stehen, die Beobachtungen vieler Zeitalter erfordern, um die Gesetze der scheinbaren Veränderungen auch nur eines einzigen Sterns zu bestimmen: umso schwieriger muss es daher sein, die Gesetze festzustellen, die sich auf alle bemerkenswertesten Sterne beziehen.]
&
\noindent lungen beider Klassen von Gestirnen zueinander verändert erscheinen, obgleich eigentlich alle unbewegt geblieben sind, Wenn dagegen unser Sonnensystem in Ruhe ist und einige Sterne sich wirklich bewegen, so werden sich auch ihre scheinbaren Positionen verändern, und zwar umso mehr, je schneller die Bewegungen sind und je mehr sich die Sterne in einer günstigen Lage und in kleinerer Entfernung von der Erde befinden. Die Veränderung der relativen Position kann von einer so großen Zahl von Ursachen abhängen, dass vielleicht viele Jahrhunderte vergehen werden, ehe man das Gesetzmäßige erkennen wird.«««
\end{tabular}

Nachdem seit \textsc{Bradley} bald die bloße Möglichkeit, bald die größere oder geringere Wahrscheinlichkeit der Bewegung des Sonnensystems in den Schriften von \textsc{Tobias Mayer}, \textsc{Lambert} und \textsc{Lalande} erörtert worden war, hatte \textsc{William Herschel}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Über die Bewegung des Sonnensystems hat \textsc{William Herschel} in den Jahren 1783, 1805 und 1806 in den Philosophical Transactions of the Royal Society folgende drei Abhandlungen veröffentlicht:\par 1) \textit{On the proper Motion of the Sun and Solar System}, Phil. Trans. 73, London 1783, pp. 247 bis 283 \(=\) \textit{Scientific papers}, vol 1, p. 108;\par 2) \textit{On the Direction and Velocity of the Motion of the Sun and Solar System}, Phil. Trans. 1805, pp. 233---256 \(=\) \textit{Scientific papers}, vol. 2, p. 317;\par 3) \textit{On the Quantity and Velocity of the Solar Motion}, Phil. Trans. 1806, pp. 205---237 \(=\) \textit{Scientific papers}, vol. 2, p. 338.]}\endgroup] das Verdienst, die Meinung zuerst durch wirkliche Beobachtung (1783, 1805 und 1806) zu festigen. Er fand, was durch viele spätere und genauere Arbeiten bestätigt und näher eingegrenzt worden ist: dass sich unser Sonnensystem auf einen Punkt zubewegt, der nahe dem
\clearpage\SourceLeaf{455}\HistoricalHead{450}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL B: TABELLEN.}
\noindent Sternbild des Herkules liegt, in RA. \(260^0\,44'\) und nördlicher Decl. \(26^0\,16'\) (auf 1800 reduziert).

\textsc{Argelander} fand[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Argelander}s Apexberechnung aus dem Jahr 1837 aus 390 (nicht 319) Sternen hatte das Ergebnis
\[
\text{[64 a]}\qquad 260^0\,50\overset{\prime}{,}8\qquad +31^0\,17\overset{\prime}{,}3\quad(1800{,}0)\quad\text{(a. a. O. S. 433, 2. Fußnote),}
\]
an das \textsc{Gauss} in seinem Brief vom 16. Februar 1838 (S. 435 unten bei [42]) und wohl auch \textsc{Encke} in seiner Kritik (S. 445, Zeile 6 v. u.) anknüpft; \textsc{Humboldt}s Zitat [64] hingegen bezieht sich auf die Apexberechnung von G. \textsc{Lundahl}, deren Ergebnis
\[
\text{[64 b]}\qquad\begin{array}{lll}
257^0\,49\overset{\prime}{,}7 & +28^0\,49\overset{\prime}{,}7 & (1792{,}5),\quad\text{oder}\\
257^0\,54' & +28^0\,49' & (1800{,}0)
\end{array}
\]
\textsc{Argelander} in den Astr. Nachr. Bd. 17 (1840), No. 398, p. 209 veröffentlichte.]}\endgroup] (aus dem Vergleich von 319 Sternen und unter Berücksichtigung von \textsc{Lundahls} Untersuchungen)
\[
\text{[64]}\qquad\left\{\begin{array}{lll}
\text{für 1800:} & \text{RA.}\ 257^0\,54\overset{\prime}{,}1, & \text{Decl.}\ +28^0\,49\overset{\prime}{,}2;\\
\text{für 1850:} & \text{RA.}\ 258^0\,23\overset{\prime}{,}5, & \text{Decl.}\ +28^0\,45\overset{\prime}{,}6.
\end{array}\right.
\]
\noindent\textsc{Otto Struve}[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Othon Struve}, \textit{Mémoire sur l'évaluation numérique de la constante de la précession des équinoxes, eu égard au mouvement propre du centre de gravité du système solaire dans l'espace}, Astr. Nachr. Bd. 21 (1843), No. 485, gibt p. 73 als Apex an: \(261^0\,23'\) \(+37^0\,36'\) (1792,5).]}\endgroup] (aus 392 Sternen)
\[
\text{[65]}\qquad\left\{\begin{array}{lll}
\text{für 1800:} & \text{RA.}\ 261^0\,26{,}9, & \text{Decl.}\ +37^0\,35\overset{\prime}{,}5,\\
\text{für 1850:} & \phantom{\text{RA.}\ }261^0\,52\overset{\prime}{,}6, & \text{Decl.}\ +37^0\,33\overset{\prime}{,}0.
\end{array}\right.
\]
\noindent Nach \textsc{Gauss}\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{\{***)}\footnotetext{Nach einem Brief an mich, s. \textsc{Schum}. Astr. Nachr. No. 622, S. 348.\} [Anmerkung von A. \textsc{von Humboldt}.]\par\hspace*{\parindent}[Dieses Zitat A. v. \textsc{Humboldt}s bezieht sich auf den weiter oben, S. 445---446 auszugsweise wieder abgedruckten Aufsatz \textsc{Encke}s.]}\endgroup{} fällt die gesuchte Stelle in ein Viereck, dessen Endpunkte sind:

\medskip
\noindent\hspace*{2em}[66]\hfill\(\displaystyle\left\{\begin{array}{llll}
\text{RA.} & 258^0\,40' & \quad\text{Decl.} & +30^0\,40'\\
 & 258^0\,42' & & +30^0\,57'\\
 & 259^0\,13' & & +31^0\,\phantom{0}9'\\
 & 260^0\,\phantom{0}4' & & +30^0\,32'.
\end{array}\right\}\)\,[\begingroup\GaussNewcommand{\thefootnote}{\dag)}\footnotemark\GaussNewcommand{\thefootnote}{[\dag)}\footnotetext{Zu dem in [66] im Äquinox 1777,5 angegebenen \textsc{Gauss}schen Viereck für den Apex vgl. \textsc{Gauss}' Zeichnung für den Antiapex S. 452, sowie die dort angeführten Parallelstellen und Erläuterungen.]}\endgroup]\hspace*{6em}
\medskip

\noindent\hfill. . . . . . . . . . . .\}.

\begin{center}\rule{8em}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{456}\HistoricalHead{451}{R}{ZEICHNUNG VOM \SourceUncertain{JAHRE}{JAHBE} 1822.}\HistoricalFoot{}{57*}
\begin{center}
{\LARGE B) (S. 451---480:) \textbf{ZEICHNUNGEN UND TABELLEN}\\
\textbf{AUS DEM NACHLASS.}}

\medskip
{\large {[}I) S. 451---452: GAUSS' ZEICHNUNG VOM JANUAR 1822 ZUR GRAPHISCH-ABZÄHLENDEN APEX-ERMITTLUNG AUS 71 STERNEN\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Das \textit{schwarze Viereck} \(ABCD\) auf der äußeren Himmelskugel bei \(79^0\,10'\)---\(30^0\,50'\) (vgl. [33], S. 423) ist nach \textsc{Gauss}' 3. Apexdefinition (letzte Fußnote S. 434) \textit{der wahrscheinlichste Bereich für den Antiapex,} weil von den 71 \textsc{Bessel}schen Sternen (S. 453---454) sich \textit{nur elf Sterne} auf der Himmelskugel von diesem Viereck entfernen und die übrigen 60 Sterne sich dem Viereck nähern, wohingegen sich von jedem \textit{außerhalb} des Vierecks \(ABCD\) gelegenen Punkt \(N\) der Himmelskugelfläche \textit{mehr als elf Sterne} entfernen. \textsc{Gauss} hat in jedes Teilpolygon seiner Figuren S. 451---452 die Anzahl (11 bis 16) der sich von ihm entfernenden \textsc{Bessel}schen Sterne eingeschrieben.]\par [\textsc{Gauss}' vollständige Zeichnung ist S. 452 wiedergegeben, und zwar auf den halben Maßstab ver-}\endgroup].}
\end{center}

\begin{center}
\GaussFigure{g-055}{
}

\smallskip
Figur 8.
\end{center}
\clearpage\SourceLeaf{457}\HistoricalHead{452}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL B: TABELLEN.}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\hspace*{-1.8em}kleinert und mit einigen erläuternden Zutaten des Bearbeiters versehen; das in Fig. 8, S. 451 vergrößert dargestellte quadratförmige Teilstück der \textsc{Gauss}schen Zeichnung ist in Fig. 9, S. 452 in deren linkem oberen Quadranten vom Bearbeiter durch Umrahmung kenntlich gemacht.]}\endgroup
\begin{center}
\GaussFigure{g-056}{%
}

Figur 9 [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Zu dieser \textit{graphisch-abzählenden Methode der Ermittlung des Antiapex} vgl. folgende \textit{Briefstellen}:\\
\hspace*{1.5em}%
\\
ferner die \textit{Erläuterungen} S. 451 und in Anm. 34) in Teil C am Schluss dieser Abteilung.]}\endgroup].
\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{458}\HistoricalHead{453}{R}{KLEINE RANGLISTE DER 71 BESSELSCHEN STERNE.}
\begin{center}\large [II) S. 453—454: KLEINE RANGLISTE DER 71 VON GAUSS\\ IM JANUAR 1822 ZUR APEXBERECHNUNG STETS BENUTZTEN\\ »BESSELSCHEN STERNE« MIT GROSSER EIGENBEWEGUNG\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup.]\end{center}

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}

\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Nur die Spalten 1 und 2 dieser Rangliste sind im Nachlass noch vorhanden. Vgl. zu dieser Rangliste die \textit{Briefstellen} auf S. 418—420 sowie S. 435 (mit der letzten Fußnote) und bezüglich der »\textsc{Bessel}schen Pole« die \textit{Erläuterungen} in Anm. 10) in Teil C am Schluss dieser Abteilung.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[1)}\footnotetext{40 Eridani, Nr. 2 der obigen Liste, wird von \textsc{Flamsteed}, \textsc{Bessel}, \textsc{Gauss}, \textsc{Argelander} mit \textit{d} Eridani, von \textsc{Airy} und \textsc{Boss} mit o\textsuperscript{2} Eridani bezeichnet.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[2)}\footnotetext{Bei \(\gamma\) Serpentis, No. 11 der obigen Liste, schreibt \textsc{Gauss}, statt \(d=+15^0\,44'\), versehentlich \(d=+54^0\,44'\) aus \textsc{Bessels} Tabelle (\textit{Fund. Astr.} p. 310) ab und rechnet mit diesem fehlerhaften Wert von \(d\) weiter.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[3)}\footnotetext{Nr. 20 der obigen Liste \(=\) 72 Herculis ist bei \textsc{Bessel}, \textit{Fund. Astr.} p. 234 fälschlich als 74 Herculis bezeichnet.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[4)}\footnotetext{Nr. 25 der obigen Liste \(=\) 12 Eridani heißt auch \(\alpha\) Fornacis.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[5)}\footnotetext{Zu Spalte 7 vgl. die letzte Fußnote auf S. 454.]}\endgroup
\clearpage\SourceLeaf{459}\HistoricalHead{454}{L}{BEWEGUNG DES SONNENSYSTEMS.\quad TEIL B: TABELLEN.}
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}
\begin{adjustbox}{max width=\linewidth}
\end{adjustbox}
\end{center}
\noindent\rule{.25\linewidth}{0.4pt}

{\small
[1) 2 Arietis, Nr. 41 der obigen Liste, synonym mit 107 Piscium, vgl. \textsc{Flamsteed-Baily}, British Catalogue of stars, London 1835, p. 645.]

[2) 15 Sagittae, Nr. 53 der obigen Liste, wird von \textsc{Bessel}, \textsc{Gauss}, \textsc{Argelander} als \textit{z} Sagittae bezeichnet, vgl. \textsc{Flamsteed-Baily}, British Catalogue of stars, London 1835, p. 628.]

[3) Nr. 57 der obigen Liste \(=\) \(\iota\) (Jota) Ursae Maj. ist bei \textsc{Bessel}, \textit{Fund. Astr.} p. 310 fälschlich als lateinisches i Ursae Maj. bezeichnet.]

[4) Statt \(\alpha\) Crateris, Nr. 61 der obigen Liste, schreibt \textsc{Gauss} \(\alpha\) Hydrae.]

[5) \textit{R}, \textit{U} in Spalte 7: Die 23 mit \textit{R} bezeichneten Sterne sind nach \textsc{Gauss} in Bezug auf den nach der Hauptträgheitsachsen-Methode bei der ersten Näherungsrechnung gefundenen Antiapex \(79^0\,40'\) AR. \(+\,3^0\,49'\) Dekl. (S. 434 1. Fußnote), die 11 mit \textit{U} bezeichneten in Bezug auf den bei \(79^0\,10'\) AR. \(-\,30^0\,50'\) Dekl. gelegenen, graphisch-abzählend ermittelten Antiapex (S. 451—452) ungünstig (»retrograd«, S. 409).]
}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{460}\HistoricalHead{455}{R}{APEXBERECHNUNGEN VOM JAHRE 1838.}
\begin{center}\large [III) S.~455---480: TABELLARISCHE ÜBERSICHT\\ ZUR APEX-BERECHNUNG AUS 390 STERNEN NACH DER\\ GAUSS-BRAVAIS-AIRYSCHEN METHODE (FRÜHJAHR 1838\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup).]\end{center}

\begin{center}[\textls[120]{Äquinox 1792,5}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup.]\end{center}

\begin{center}\textsf{\textbf{[a) \textsc{Gauss}' Bezeichnungen in seinen Berechnungen und Tabellen vom Frühjahr 1838\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup.]}}\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Im Gegensatz zu den vorläufigen Apexberechnungen im Jahre 1822 legt \textsc{Gauss} im Jahre 1838 allen Apexberechnungen das Äquinox 1792,5 zugrunde, vgl. die Bemerkungen zu [68], S.~456.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{In seinem \textit{4. Apex-Brief}, S.~424, benutzt \textsc{Gauss} \textit{andere} Bezeichnungen.]}\endgroup

\begin{center}[\textit{1}) \textit{Allgemeine Bezeichnungen für beide Apexberechnungen.}]\end{center}

\[
\text{[67]}\;\left\{\begin{minipage}[c]{0.88\linewidth}\setlength{\parindent}{0pt}
\par\noindent\hangindent=5em\hangafter=1 [Sternort \(=\alpha,\delta\) (Äquinox 1792,5, siehe Beispiel S.~456 bei [68])\\ bzw. \(x, y, z\) auf der heliozentrischen Einheitskugel (aus \(\alpha\) und \(\delta\) berechnet nach den Formeln [72], S.~467);
\par\noindent\hangindent=5em\hangafter=1 Eigenbewegung eines Sterns in einem Jahr (vgl. die Beispiele [69] und [69\,a], S.~457) \(=\varepsilon_{\alpha}, \varepsilon_{\delta}\)\\ bzw. ihr Betrag \(=\Delta s\) (S.~471 \(r\) genannt), ihr Positionswinkel \(=\psi^0\);
\par\noindent\hangindent=5em\hangafter=1 Hilfsgrößen \(u\) und \(h\) definiert durch [71], S.~467;
\par\noindent\hangindent=5em\hangafter=1 Richtungskosinusse der Eigenbewegung eines Sterns \(=\xi, \eta, \zeta\) (berechnet nach den Formeln [71], S.~467);
\par\noindent\begin{minipage}[c]{0.36\linewidth}lineare Geschwindigkeit\\ \hspace*{\fill}der Sonne \(=\boldsymbol{R}\),\\ ihre Komponenten\\ \hspace*{\fill}\(=-\boldsymbol{X}, -\boldsymbol{Y}, -\boldsymbol{Z}\),\end{minipage}$\left\{\begin{minipage}[c]{0.6\linewidth}in Teilen der mittleren zum Visionsradius senkrechten linearen Eigenbewegungskomponente der benutzten Sterne. \(\boldsymbol{X}\), \(\boldsymbol{Y}\), \(\boldsymbol{Z}\) werden durch Elimination aus den \textsc{Gauss-Bravais-Airy}schen Apexformeln [73], S.~467 erhalten.\end{minipage}\right.$
\par\noindent$\left.\begin{array}{@{}l@{}}\text{Antiapex }=\boldsymbol{A},\ \boldsymbol{D}\\ \text{Apex }=180^0+\boldsymbol{A},\ -\boldsymbol{D}\end{array}\right\}$ (1792,5) berechnet nach [74], S.~467.
\par\noindent\hangindent=8em\hangafter=1 1. bis 39. »Dekade« der nach abnehmendem Betrag \(\Delta s\) ihrer Eigenbewegung geordneten 390 Sterne laut deren Rangliste, S.~462---465;
\par\noindent\hangindent=5em\hangafter=1 \(m=\) Anzahl der jeweils benutzten Sterne (S.~471 unten, Spalte 18\,a);
\par\noindent\hangindent=8em\hangafter=1 \(\Omega=\) Quadratsumme der übrigbleibenden (als Pekuliarbewegungen der Sterne gedeuteten) Fehler (vgl. [75], S.~467, u. S.~480).]
\end{minipage}\right.
\]
\clearpage\SourceLeaf{461}\HistoricalHead{456}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL B: TABELLEN.}
\textit{[2) Sonderbezeichnungen für die zweite Apexberechnung (S. 475—480), bei der \textsc{Gauss} die 390 Sterne je nach ihrem Abstand \(\vartheta\) von dem bei der ersten Berechnung (S. 444 und 471) erhaltenen Apex \(261^0\,51'\,7''+27^0\,5'\,52''\) (Äquinox 1792,5) in fünf parallaktische Zonen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Nach modernem Sprachgebrauch.]}\endgroup, sog. »Klassen«\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Nähere Angaben über \textsc{Gauss}' »Klassen« siehe in der Fußnote auf den Seiten 478—479]}\endgroup, gruppiert:]}
\[
\text{[67\,a]}\qquad\left\{\parbox[c]{.6\textwidth}{\raggedright\setlength{\parindent}{0pt}%
\hangindent=5em\hangafter=1 [\(\vartheta=\) Apexdistanz eines Sterns\textsuperscript{*)};\par
\hangindent=5em\hangafter=1 \(\psi^0=\) Positionswinkel seiner \textit{beobachteten} Eigenbewegung;\par
\hangindent=5em\hangafter=1 \(\psi=\) Positionswinkel seiner zum Antiapex gerichteten »\textit{parallaktischen} Bewegung«\textsuperscript{*)};\par
\hangindent=5em\hangafter=1 \(\omega=\psi-\psi^0\);\par
\hangindent=5em\hangafter=1 »Klasse 1—5« eines Sterns\textsuperscript{**)} je nach dem absoluten Betrag \(|90^0-\vartheta|\) seiner »parallaktischen Breite«\textsuperscript{*)}.]}\right\}\quad\parbox[c]{7em}{\centering [bezogen auf\\den Apex\\\(261^0\,51'\,7''\)\\\(+27^0\,5'\,52''\)\\(1792,5).]}
\]
\begin{center}\textsf{\textbf{[b) \textsc{Gauss}' Berechnung der Eigenbewegungsgrößen \(\Delta s\) und \(\psi^0\) für jeden Stern.}}]\end{center}
\begin{center}[Rechnungsbeispiel: \(\delta\) \textls[120]{Cassiopeae}.]\end{center}
\[
\text{[68]}\qquad\left\{\begin{tabular}{c|c|c}
\hline\hline
\begin{tabular}{@{}c@{}}{}[Epoche und Äquinox\\(Katalog-No.)]\end{tabular} & {}[Rektaszension] & {}[Deklination]\\
\hline\hline
\begin{tabular}{@{}c@{}}{}[1830,0]\\{}[(Åbo No. 36)]\end{tabular} & \(\left\{\begin{array}{r}1^{\mathrm{h}}\,14^{\mathrm{m}}\,45\overset{\mathrm{s}}{,}91\\=18^0\,41'\,28\overset{\prime\prime}{,}7\end{array}\right\}\) & \(+59^0\,20'\,54\overset{\prime\prime}{,}1\)\\
\begin{tabular}{@{}c@{}}{}[1755,0]\\{}[(Bradley No. 180)]\end{tabular} & \(17^0\,30'\;\;6\overset{\prime\prime}{,}0\) & \(+58^0\,57'\;\;8\overset{\prime\prime}{,}1\)\\
\hline
\begin{tabular}{@{}c@{}}{}[1792,5 (Mittelwert)]\\{}[jährliche E.-B. (Åbo)]\end{tabular} & \begin{tabular}{@{}l@{}}\(\alpha=18^0\;\;5'\,47''\)\\\(\varepsilon_\alpha=+0\overset{\prime\prime}{,}6345\)\end{tabular} & \begin{tabular}{@{}l@{}}\(\delta=+59^0\;\;9'\;\;1''\)\\\(\varepsilon_\delta=-0\overset{\prime\prime}{,}044\)\end{tabular}
\end{tabular}\right.
\]
\hspace*{4em}[Bemerkungen zu [68]:

Als Äquinox benutzt \textsc{Gauss} bei seinen Apexberechnungen jeweils das arithmetische Mittel aus den Äquinoktien der beiden Sternkataloge, aus deren Vergleichung die Eigenbewegungen der Sterne erhalten worden sind. Im Jahre 1822 benutzt \textsc{Gauss} die Kataloge von \textsc{Bradley-Bessel} (Äquinox 1755,0) und \textsc{Piazzi} (Äqu. 1800,0), berechnet also den Apex im Äquinox 1777,5, wie er in seinen Briefen S. 423 und S. 435 selbst erwähnt. Im Jahre 1838 hingegen vergleicht er \textsc{Bradley-Bessel} mit \textsc{Argelanders} Åboer Katalog (Äquinox 1830,0) und bezieht dementsprechend den Apex auf das Äquinox 1792,5.

Rektaszension und Deklination der Sterne reduziert \textsc{Gauss} auf Epoche und Äquinox 1792,5, indem er zwischen beiden Katalogörtern des Sterns das arithmetische Mittel nimmt. Die Komponenten der Eigenbewegung \(\varepsilon_\alpha\) und \(\varepsilon_\delta\) entnimmt \textsc{Gauss} in der Regel unverändert dem Åboer Sternkatalog; bei einigen wenigen Sternen nimmt er jedoch kleine Abänderungen an den Åboer Eigenbewegungen vor, vielleicht durch
\clearpage\SourceLeaf{462}\HistoricalHead{457}{R}{BERECHNUNG DER EIGENBEWEGUNGEN.}\HistoricalFoot{XI1.}{58}
\noindent\textsc{Argelanders} dem Åboer Katalog beigegebene »Annotationes« veranlasst. \textsc{Gauss}' ausführlicher Katalog der \(\alpha\), \(\delta\), \(\varepsilon_\alpha\), \(\varepsilon_\delta\) der 390 Åboer Sterne befindet sich in seinem handschriftlichen Nachlass im Oktavheft No.~35.\,b, betitelt »Beobachtungen und Rechnungen XI. b\('' \), S. 4---10, und kann hier nicht zum Abdruck kommen.]

[Aus \(\delta\), \(\varepsilon_\alpha\) und \(\varepsilon_\delta\) berechnet \textsc{Gauss} nach bekannten Formeln \(\psi^0\) und \(\Delta s\) beispielsweise für \(\delta\) Cassiopeae wie folgt\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Nur das in [69] und [69\,a] mit einer Doppellinie Umrahmte steht in \textsc{Gauss}' Papieren; was außerhalb der umrahmten Täfelchen steht, ist also lediglich erläuternder Zusatz des Bearbeiters.]}\endgroup:]
\[
[69]\qquad\left\{\begin{array}{@{}l@{}}
{[}\log\cos\delta\ \ (1792{,}5)\\
\log\varepsilon_\alpha\ \text{in Bog.-Sek. pro Jahr}\\
\log\,(\varepsilon_\alpha\,.\cos\delta=\Delta s\,.\sin\psi^0)\\
\hfill\log\,(\varepsilon_\delta=\Delta s\,.\cos\psi^0)\hspace*{2.2em}\\
\hfill\log\sin\psi^0\hspace*{2.6em}\\
\hfill\psi^0\hspace*{4.6em}\\
\log\Delta s\ \ \text{(Bogen-Sek. pro Jahr)]}
\end{array}\right.\qquad
\begin{tabular}{||c||}
\hline\hline
9.70994\\
9.80243\\
9.51237\\
8.64345\,\(n\)\\
9.99607\\
97.42.\ \ 6\\
9.51630\\
\hline\hline
\end{tabular}
\]

[In dieser Weise verfährt \textsc{Gauss} bei jedem der 390 schon von \textsc{Argelander} zur Apexbestimmung ausgewählten, am stärksten bewegten Åboer Sterne. Nachstehend ein Ausschnitt aus \textsc{Gauss}' Originalzetteln\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup, der zugleich einen Rechenfehler\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Beim Stern Åbo No.~551 irrt sich \textsc{Gauss} beim Niederschreiben des Positionswinkels \(\psi^0\) um \(90^0\) (vgl. S. 461, 3. Fußnote) und rechnet (S. 461 links) mit dem falschen Wert \(67^0\,13'\,51''\) (statt \(157^0\,13'\,51''\)) weiter.]}\endgroup{} veranschaulicht:
\[\adjustbox{max width=\linewidth}{$\displaystyle 
[69\mathrm{a}]\;\left\{
\right\}\)} & \multicolumn{1}{c}{\(i\)} & \multicolumn{1}{c|}{\textit{175}} & \multicolumn{1}{c|}{\textit{85}} & \multicolumn{1}{c|}{\textit{47}} & \multicolumn{1}{c}{\textit{299}}\\
\end{tabular}\right.
$}\]

Die wahlweise Beschriftung der Zeile \(f\) im obigen Schema ist natürlich so zu verstehen, dass \textsc{Gauss} hier von Fall zu Fall den \textit{größeren} der beiden Absolutwerte \(|\sin\psi^0|\) oder \(|\cos\psi^0|\) der Logarithmentafel entnimmt, damit ein Fehler im Wert von \(\psi^0\) möglichst wenig Einfluss auf den errechneten Wert von \(\Delta s\) gewinnt. Die von \textsc{Gauss} nach dem Rechenschema [69\,a] neu errechneten Eigenbewegungsgrößen \(\psi^0\) und \(\log\Delta s\) sind im nachstehenden Eigenbewegungskatalog (S. 458---461) zusammengestellt, und in der mit \textit{\textsc{Gauss}} überschriebenen Spalte ist die dem Betrag von \(\log\Delta s\) entsprechende \textit{\textsc{Gauss}sche Rangnummer} jedes Sterns für die Rangliste (S. 462---465) in \textit{Kursivdruck} beigefügt.]
\clearpage\SourceLeaf{463}\HistoricalHead{458}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL B: TABELLEN.}
\begin{center}{\large\bfseries\sffamily [c) \textsc{Gauss}' Katalog der jährlichen Eigenbewegungen von 390 Åboer Sternen (S. 458--461)\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Äquinox 1792,5.} Eigenbewegungen über \(1\overset{\prime\prime}{.}0\) jährlich sind durch Fettdruck des Logarithmus, Eigenbewegungen unter \(0\overset{\prime\prime}{.}1\) durch Fettdruck der Kennziffer (8) des Logarithmus hervorgehoben. Über die letzteren Sterne, die nach dem Programm eigentlich auszuschließen waren, vgl. \textsc{Gauss}' Brief vom 5. April 1838, S. 442, Zeile 1 von oben. Die von \textsc{Gauss} auf volle Bogensekunden und fünf Dezimalstellen berechneten Werte von \(\psi^0\) und log E.-B. sind hier zur Raumersparnis auf Zehntelbogenminuten und drei Dezimalstellen gerundet. \textit{Die Rangummern der Sterne für die \textsc{Gauss}sche Rangliste (S. 462--465) sind stets kursiv gedruckt.}]}\endgroup.]}\end{center}

\begin{center}\scriptsize
\adjustbox{max width=.32\linewidth}{
}
\end{center}
\clearpage\SourceLeaf{464}\HistoricalHead{459}{R}{KATALOG DER EIGENBEWEGUNGEN.}\HistoricalFoot{}{58*}
\begin{center}\textsf{\textbf{[c)\ \ \textsc{Gauss}' Katalog der jährlichen Eigenbewegungen von 390 Åboer Sternen (Fortsetzung).]}}\end{center}
\begingroup\scriptsize\setlength{\tabcolsep}{3pt}
\begin{center}
%
\end{center}
\endgroup
\noindent\rule{.3\textwidth}{.4pt}

{\small [*) Beim Stern Åbo No. 320 (\(\iota\) Virginis) unterläuft \textsc{Gauss} ein Rechenfehler, der, obwohl in seiner Wirkung geringfügig, wegen seiner Besonderheit hier angemerkt werden soll:
\begin{center}
%
\end{center}
\noindent Anscheinend ist \textsc{Gauss} bei diesem Stern, als er zum \(\log\operatorname{tang}\psi^0\) (\(9.01953\,n\)) den zugehörigen Winkel \(\psi^0\) auf-\par}
\clearpage\SourceLeaf{465}\HistoricalHead{460}{L}{BEWEGUNG DES SONNENSYSTEMS.\quad TEIL B: TABELLEN.}
\begin{center}\textbf{\textsf{[c) \textsc{Gauss}' Katalog der jährlichen Eigenbewegungen von 390 Åboer Sternen (Fortsetzung)\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup).]}}\end{center}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{schlug, aus der Tangens-Spalte seiner Logarithmentafel in die Kotangens-Spalte abgeirrt, weil in beiden Spalten zufällig auf derselben Seite dieselbe Mantisse (.01953), nur mit verschiedenen Kennziffern, vorkommt. \textsc{Argelander} hat für \(\psi^0\) nahezu den richtigen Wert. Wenn \textsc{Gauss} den Widerspruch seines Wertes für \(\psi^0\) zu demjenigen \textsc{Argelanders} überhaupt bemerkt hat, hat er den Fehler wahrscheinlich \textsc{Argelander} zur Last gelegt; jedenfalls rechnet \textsc{Gauss} mit dem falschen Wert (\(174^0\,32'\,20''\)) für \(\psi^0\) weiter (\textit{Rangnummer 101,} S. 463).]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Schluss des E.-B.-Katalogs siehe S. 461. Über die Bedeutung fettgedruckter Werte der Eigenbewegung siehe S. 458, Fußnote. Weitere Erläuterungen siehe in Teil C am Schluss dieser Abteilung.]}\endgroup
\begin{center}{\footnotesize\setlength{\tabcolsep}{3pt}
\adjustbox{max width=\linewidth}{
}}\end{center}
\clearpage\SourceLeaf{466}\HistoricalHead{461}{R}{AUFSTELLUNG DER GROSSEN RANGLISTE.}
\noindent\begin{minipage}[t]{.37\textwidth}
\begin{center}{\large\bfseries [c) \textsc{Gauss}' Katalog der Eigenbewegungen (Schluss).]}\end{center}
\begin{center}\small [\(339^0.09<\alpha<359^0.5\)]\end{center}
\vspace{-1ex}
\begin{center}\footnotesize
\adjustbox{max width=\linewidth}{%
}
\end{center}
\end{minipage}\hfill
\begin{minipage}[t]{.6\textwidth}
\begin{center}{\large\bfseries [d) Einer der Vorordnungszettel, mittels derer \textsc{Gauss} die Aufstellung seiner nachfolgenden Großen Rangliste (S. 462—465) vorbereitet.]}\end{center}
[\textsc{Gauss} teilt seinen vorstehenden Katalog der Eigenbewegungen (S. 458—461) in Abschnitte von je 35 (zuletzt 40) Sternen und ordnet \textit{zunächst in jedem Abschnitt für sich} die Sterne nach ihrem »Rang« um, d.\,h. nach abnehmendem Betrag ihrer Eigenbewegung. Nachstehend als Stichprobe und zugleich als Beispiel zweier Flüchtigkeitsfehler\,*)\,**) der Vorordnungszettel mit den letzten 40 Sternen (Åbo No. 506—560) des Eigenbewegungskatalogs in ihrer Rangordnung (nur das Umrahmte steht bei \textsc{Gauss}):]

\smallskip
\noindent[70]\enspace\(\left\{\footnotesize
\begin{tabular}{!{\vrule width 1.5pt}c|r||c|r!{\vrule width 1.5pt}l}
\multicolumn{4}{c}{}&\\[-2.5ex]
\cline{1-4}\cline{1-4}
\multicolumn{1}{c|}{\shortstack{[Åbo\\No.]}} & \multicolumn{1}{c||}{[log E.-B.]} & \shortstack{[Åbo\\No.]} & \multicolumn{1}{c}{[log E.-B.]} & \\
\noalign{\global\arrayrulewidth=1.5pt}\cline{1-4}\noalign{\global\arrayrulewidth=0.4pt}
&&&&\\
540 & \textbf{0.31634} & 532 & 9.44183 & \\
558 & 0.12125 & 547 & 41019 & \\
542 & 9.87039 & 520 & 40007 & \\
552 & 78545 & 534 & 39894 & \\
530 & 74924 & 526 & 36577 & \\
524 & 71034 & 548 & 35036 & \\
533 & 69273 & 537 & 34353 & \\
508 & 67435 & 539 & 33853 & \\
551 & 65014 & 556 & 33664 & \\
559 & 63482 & 545 & 31781 & \\
&&&&\\
541 & 9.58780 & 515 & 9.31730 & \\
509 & 55887 & \textbf{540} & \textbf{9.31634} & [F\quad *)]\\
527 & 55323 & 514 & 31395 & \\
506 & 51923 & \underline{560} & 30707 & [**)]\\
513 & 50962 & 553 & 24219 & \\
517 & 49527 & 512 & 21987 & \\
531 & 48459 & 529 & 21965 & \\
544 & 46816 & 536 & 21764 & \\
550 & 45862 & 549 & 10705 & \\
538 & 44951 & 554 & 01149 & \\
&&&&\\
\noalign{\global\arrayrulewidth=1.5pt}\cline{1-4}\noalign{\global\arrayrulewidth=0.4pt}
\end{tabular}\right.\)
\end{minipage}

\bigskip
\noindent\rule{.3\textwidth}{.4pt}

{\small
[*) Den Stern Åbo No. 540 (= Bradley 3077, von \textsc{Gauss} »\textit{Anonyma}« genannt), dessen log E.-B. = \textbf{0}.31634 ist, nimmt \textsc{Gauss} in den obigen Vorordnungszettel außer an der ihm zukommenden Stelle an der Spitze der Liste versehentlich noch einmal mit falscher Kennziffer (\textbf{9}.31634) an der am Rand mit F bezeichneten Stelle auf. Infolgedessen erscheint dieser Stern auch \textit{fälschlich zweimal} in \textsc{Gauss}' großer Rangliste, nämlich unter den Rangnummern \textit{5} (richtig) und \textit{261} (falsch) (S. 462 und 464).]

[**) Der Stern
\begin{center}Åbo No. 546, dessen log E.-B. = 9.26095 ist,\end{center}
\noindent müsste auf dem obigen Vorordnungszettel [70] seinem Rang nach an der mit einem kurzen Strich gekennzeichneten Stelle zwischen den Sternen Åbo No. 560 und 553 stehen. \textsc{Gauss} übersieht ihn hier jedoch, sodass dieser Stern auch in \textsc{Gauss}' Rangliste fehlt und für \textsc{Gauss}' Apexberechnung \textit{verloren geht}. Seinem Rang nach müsste er in \textsc{Gauss}' großer Rangliste (S. 464) zwischen den Sternen mit den Rangnummern \textit{289} und \textit{290} stehen; der Bearbeiter bezeichnet ihn deshalb im obigen Eigenbewegungskatalog mit \textit{289\,A}.]

[***) Bei dem Stern Åbo No. 551 (= \(\lambda\) Andromedae) setzt \textsc{Gauss} (wie aus [69\,a], S. 457 ersichtlich ist) den Positionswinkel \(\psi^0\) der E.-B. \textit{um einen rechten Winkel falsch} an und rechnet mit dem falschen Wert (\(67^0\,13'\,51''\)) weiter. Der richtige Wert ist gleich \(\psi^0=157^0\,13'\,51''\).]
}
\clearpage\SourceLeaf{467}\HistoricalHead{462}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL B: TABELLEN.}
\begin{center}\textbf{\textsf{[e) \textsc{Gauss}' große „Rangliste“\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Erläutert in der Fußnote S.~465.]}\endgroup{} der 390 stark bewegten Sterne (Frühjahr 1838) (Äquinox 1792,5) (S.~462-}}\end{center}

\begin{center}\textbf{\textsf{1.—5. Dekade}}\qquad \(5\overset{\prime\prime}{,}14>\text{\textbf{\textsf{E.-B.}}}>0\overset{\prime\prime}{,}59\)\end{center}
\begin{center}\scriptsize\setlength{\tabcolsep}{2pt}

\end{center}
\clearpage\SourceLeaf{468}\HistoricalHead{463}{R}{GROSSE RANGLISTE DER 390 ÅBOER STERNE.}

\begin{center}\textbf{\textsf{[e) \textsc{Gauss}' große „Rangliste“ der 390 stark bewegten Sterne (Fortsetzung).]}}\end{center}

\begin{center}\textbf{\textsf{11.---15. Dekade}}\hspace{4em}\textbf{\textsf{$0\overset{\mathrm{s}}{,}405>{}$\SourceUncertain{E -B.}{E.-B.}$\;>0\overset{\mathrm{s}}{,}322$}}\end{center}

\begin{center}\scriptsize\setlength{\tabcolsep}{2pt}
%
\end{center}
\clearpage\SourceLeaf{469}\HistoricalHead{464}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL B: TABELLEN.}
\begin{center}\textbf{[e) \textsc{Gauss}' große „Rangliste“ der 390 stark bewegten Sterne (Fortsetzung).]}\end{center}

\begin{center}\textbf{21.---25. Dekade}\qquad\qquad \(\mathbf{0\overset{\prime\prime}{,}255>}\) \textbf{E.-B.} \(\mathbf{>0\overset{\prime\prime}{,}214}\)\end{center}
\begin{center}\footnotesize
%
\end{center}
\clearpage\SourceLeaf{470}\HistoricalHead{465}{R}{GROSSE RANGLISTE (FORTSETZUNG).}\HistoricalFoot{XI1.}{59}
\begin{center}\textsf{\textbf{[e) \textsc{Gauss}' große „Rangliste“ der 390 stark bewegten Sterne (Schluss)\textsuperscript{*}).]}}\end{center}

\begin{center}\textsf{\textbf{31.---35. Dekade \(0\overset{\prime\prime}{,}174>\) E.-B. \(>0\overset{\prime\prime}{,}13\)}}\end{center}

\noindent\adjustbox{width=\textwidth,max totalheight=.86\textheight}{\setlength{\tabcolsep}{3pt}%
%
}

\medskip\noindent\rule{0.3\textwidth}{0.4pt}

{\small [*) Die Spalten 1, 2, 4, 6---9 sind aus verschiedenen \SourceUncertain{Na}{Nach-, the rest of the line cut off by the edge of the scan}lassstücken zusammengestellt, Spalte 3 und 5 sowie das \SourceUncertain{alpha}{alphabe-, the rest of the line cut off by the edge of the scan}tische Sternregister S. 466 sind Zutat des Bearbeiters. \SourceUncertain{Für}{Für die, the rest of the line cut off by the edge of the scan} in Spalte 5 mit \textsf{\textbf{H}}, \textsf{\textbf{M}}, \textsf{\textbf{N}}, \textsf{\textbf{P}}, --- oder \textsf{\textbf{V}} gekennzeichneten \SourceUncertain{St}{Sterne, the rest of the line cut off by the edge of the scan} wählt \textsc{Gauss} eine \textsf{\textbf{andere}}, auf S. 473 angegebene \textsf{\textbf{\SourceUncertain{Benenn}{Benennung, the rest of the line cut off by the edge of the scan}}} \textsf{\textbf{Rechenfehler}} und \textsf{\textbf{Versehen}} sind durch \textit{Kursivdruck} und \SourceUncertain{}{a further word (die?), cut off by the edge of the scan} Signatur \textsf{\textbf{F}} bzw. \(\ast\) gekennzeichnet und S .474 berichtigt. \SourceUncertain{Ü}{Über, the rest of the line cut off by the edge of the scan} \(\boldsymbol{\vartheta}\) (Apexdistanz), \(\boldsymbol{\psi}\) und \(\boldsymbol{\omega}\) vgl. S. 475, über die »\textsf{\textbf{Klasse}}« \SourceUncertain{(Spal}{(Spalte 7), the rest of the line cut off by the edge of the scan} S. 478---479 unten. »\textsf{\textbf{u}}« (= ungünstig) bedeutet, das \(|\omega|\) \SourceUncertain{\(>\)}{\(>\) and the rest of the line, cut off by the edge of the scan}\par}
\clearpage\SourceLeaf{471}\HistoricalHead{466}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL B: TABELLEN.}
\begin{center}[\textbf{\textit{f}}) \textbf{Sternbild-Register zu vorstehender Rangliste (S. 462--465)}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die nach Stern\textit{katalogen} benannten Sterne No. \textit{5. 9. 24. 26. 34. 73. 79. 88. 89. 97. 100. 121. 124. 167. 170. 176. 199. 214. 221. 261. 298. 301. 307. 318. 341. 351} der Rangliste sind hier nicht aufgeführt.]}\endgroup.]\end{center}
\begingroup\footnotesize\setlength{\tabcolsep}{1.5pt}
\noindent\rule{\textwidth}{0.8pt}\\
\noindent\makebox[0.6\textwidth][c]{\textit{Die Nummern in der Rangliste sind kursiv gedruckt}}\\[-2pt]
\noindent\rule{0.6\textwidth}{0.4pt}\par\smallskip
\noindent\begin{minipage}[t]{0.195\textwidth}
\noindent\textbf{Andromedae}\hfill And\\
\adjustbox{max width=\linewidth}{
}\\
siehe auch Crateris\par\smallskip
\noindent\textbf{Lacertae}\hfill Lac\\
\adjustbox{max width=\linewidth}{%
}
\end{minipage}
\par\endgroup
\clearpage\SourceLeaf{472}\HistoricalHead{467}{R}{AUFSTELLUNG DER NORMALGLEICHUNGEN.}\HistoricalFoot{}{59*}
\begingroup
\GaussNewcommand{\Bd}[1]{\multicolumn{1}{c@{\hspace{\tabcolsep}\vrule width 1.5pt\hspace{\tabcolsep}}}{#1}}
\GaussNewcommand{\Nd}[1]{\multicolumn{1}{c}{#1}}
\GaussNewcommand{\ThickRule}[1]{\noalign{\global\arrayrulewidth=1.5pt}\cline{#1}\noalign{\global\arrayrulewidth=.4pt}}
\begin{center}\textbf{[g) Aufstellung der Normalgleichungen zur rangweisen Apexberechnung.]}\\
{[}Bezeichnungen siehe Seite 455. Äquinox 1792,5.]\end{center}
\begin{center}[Rechnungsbeispiel: \(\delta\) \textls[120]{Cassiopeae}\textsuperscript{**}).\end{center}
Dieser Stern steht infolge eines Versehens (S. 474) \textit{zweimal} in der Rangliste (S. 462---465), nämlich unter \textit{No. 303} und \textit{Nr. 141}. Aus der Gegenüberstellung beider Berechnungen erkennt man die hier durch \textit{Kursivdruck} hervorgehobenen Flüchtigkeitsfehler: in der 31. Dekade bei \(\log\eta\), in der 15. Dekade bei \(\alpha-u\), wo G. bei den Bogenminuten \(u\) versehentlich von \(\delta\) statt von \(\alpha\) abzieht.
\begin{center}
\adjustbox{max width=\linewidth}{
}
\end{center}
\begin{center}\textls[120]{\SourceUncertain{Ubersicht}{Übersicht}.}\end{center}
\textsc{Gauss} berechnet für jeden einzelnen Stern (\(\alpha\), \(\delta\)) \SourceUncertain{dessen}{d…, the rest lost at the right edge of the scan} Koordinaten \(x\), \(y\), \(z\) sowie die Richtungskosinusse \SourceUncertain{\(\xi\), \(\eta\), \(\zeta\)}{a fragment of \(\xi\), the rest lost} seiner Eigenbewegung nach den untenstehenden \SourceUncertain{Formeln [72]}{Formel…, the rest lost} und [71], und dann aus den zehn Sternen jeder \SourceUncertain{Rangdekade}{Rang…, the rest lost} (S. 462---465) einen Antiapex (A, D) nach den \SourceUncertain{untenstehenden}{untensteh…, the rest lost} Formeln [73] und [74]. Die Koeffizienten und die \SourceUncertain{Resultate}{Re…, the rest lost} aus allen Rangdekaden sind S. 468---469 abgedruckt\SourceUncertain{. Ent}{lost}sprechend behandelt \textsc{Gauss} Gruppen von je 30, 60, \SourceUncertain{90,}{9…, the rest lost} 150, 180 und allen 390 Sternen (S. 470---471).
\[
[71]\;\left\{\begin{array}{r@{\;}c@{\;}r|r@{\;}c@{\;}l}
\multicolumn{3}{c|}{\textit{Hilfsgrößen u und h:}} & \multicolumn{3}{c}{\textit{Richtungskosinu\SourceUncertain{sse}{lost}}}\\
h\,.\cos u & = & \sin\delta\,.\cos\psi^0 & \xi & = & -h\,.\cos\,(\alpha-u\text{\SourceUncertain{)}{lost}}\\
h\,.\sin u & = & \sin\psi^0 & \eta & = & -h\,.\sin\,(\alpha-u\text{\SourceUncertain{)}{lost}}\\
\multicolumn{3}{c|}{h\text{ positiv}} & \zeta & = & \cos\delta\,.\cos\psi^0
\end{array}\right.
\]
\begin{center}\rule{.8\linewidth}{.4pt}\end{center}
\[
[72]\qquad\left\{\begin{array}{r@{\;}c@{\;}l}
x & = & \cos\delta\,.\cos\alpha\\
y & = & \cos\delta\,.\sin\alpha\\
z & = & \sin\delta
\end{array}\right.
\]
\begin{center}\rule{.8\linewidth}{.4pt}\end{center}
\begin{center}\textit{Normalgleichungen}\textsuperscript{*}):\end{center}
\[
[73]\;\left\{\begin{array}{l@{\;}c@{\;}lll}
\Sigma\xi & = & X.\Sigma(y^2+z^2) & -Y.\Sigma xy & -Z.\Sigma x\text{\SourceUncertain{\(z\)}{z, half cut off}}\\
\Sigma\eta & = & -X.\Sigma xy & +Y.\Sigma(x^2+z^2) & -Z.\Sigma y\text{\SourceUncertain{\(z\)}{z, half cut off}}\\
\Sigma\zeta & = & -X.\Sigma xz & -Y.\Sigma yz & +Z.\Sigma(x^2\text{\SourceUncertain{\(+y^2)\)}{lost}}
\end{array}\right.
\]
\begin{center}\rule{.8\linewidth}{.4pt}\end{center}
\[
[74]\qquad\left\{\begin{array}{r@{\;}c@{\;}l}
X & = & R\,.\cos D\,.\cos A\\
Y & = & R\,.\cos D\,.\sin A\\
Z & = & R\,.\sin D
\end{array}\right.
\]
Zur Theorie vgl. Anmerkung 36) in Teil C am \SourceUncertain{Schluss}{Sc…, the rest lost} dieser Abteilung.]

\noindent\rule{.4\linewidth}{.4pt}

[\textsuperscript{*}) Die Normalgleichungen [73] treten bereits S. \SourceUncertain{}{page number lost at the right edge} bei [34] in anderer Bezeichnung auf und entsprechen \SourceUncertain{denen}{de…, the rest lost} von \textsc{Bravais} und \textsc{Airy}. Über die tatsächliche \SourceUncertain{Berechnung}{Berech…, the rest lost} der Summe der Fehlerquadrate
\[
[75]\quad\Omega=\text{Minimum}=m-X\Sigma\xi-Y\Sigma\eta-Z\Sigma\zeta
\]
\noindent vgl. das Eliminationsbeispiel S. 480.]

[\textsuperscript{**}) Nach dem in der linken Spalte \SourceUncertain{abgedruckten}{abgedruck…, the rest lost} Rechenschema behandelt \textsc{Gauss} alle Sterne der 7.---\SourceUncertain{12.,}{lost} 19.---27., 31.---36. und der 38. Rangdekade (S. 462---465), während er für die Sterne der 1.---6., 13.---18., 28.---30. \SourceUncertain{und}{a fragment, the rest lost} 37.---39. Dekade ein anderes, weniger gedrängtes Rechenschema verwendet. Die 38. Dekade hat \textsc{Gauss}, wohl nur \SourceUncertain{ver}{v…, the rest lost}sehentlich, zweimal gerechnet. Die errechneten Dekadensummen \(\Sigma\xi\) bis \(\Sigma xy\) siehe S. 468, die Eliminations-\SourceUncertain{Ergebnisse}{Ergebn…, the rest lost} S. 469, ein Eliminationsbeispiel S. 480. Nur das \textit{mit fetten Linien Umrahmte} steht in \textsc{Gauss}' Papieren; das Übrige \SourceUncertain{auf}{a fragment, the rest lost} dieser Seite ist Zutat oder Rekonstruktion des Bearbeiters.]
\clearpage\endgroup
\clearpage\SourceLeaf{473}\HistoricalHead{468}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL B: TABELLEN.}
\begin{center}{\large\textsf{\textbf{[$\boldsymbol{\mathfrak{h}}$) (S. 468---472) Rangweise Apexberechnung *).]}}}\end{center}
\begin{center}\textsf{\textbf{[$\boldsymbol{\mathfrak{h}}$\,1) Gleichungskoeffizienten aus je 10 Sternen der Rangliste (S. 462---465)\,*):]}}\end{center}
\begin{center}\scriptsize\setlength{\tabcolsep}{2.5pt}

\end{center}
\noindent\rule{.3\textwidth}{.4pt}

{\small\hfill[*) Einige \textbf{\textit{Fehlergebnisse}} sind S. 468---471 \textbf{\textit{kursiv gedruckt}}; Näheres S. 470 (Fußnote) u. S. 472 links.]}
\clearpage\SourceLeaf{474}\HistoricalHead{469}{R}{RANGWEISE APEXBERECHNUNG AUS ZEHN STERNEN.}
\begin{center}[\textsf{\textbf{h\,2)}} \textsf{\textbf{Apices}} ({\footnotesize 1792,5}) \textsf{\textbf{aus je 10 Sternen der Rangliste}} (Briefstelle S.~{\footnotesize 442})\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Erläuterungen S.~{\footnotesize 467} rechts und S.~{\footnotesize 472} rechts.]}\endgroup:]\end{center}
\begin{center}\resizebox{\textwidth}{!}{\setlength{\tabcolsep}{3pt}%
\begin{tabular}{r||l|l|l||l|l|c||c||c|l}
\hline\hline
\multicolumn{4}{c||}{\begin{tabular}{@{}c@{}}$-X$, $-Y$, $-Z$\\$=$ Geschwindigkeit der Sonne\end{tabular}} & \multicolumn{2}{c|}{{\boldmath$180^0+A$}, {\boldmath$-D$} $=$ \textsf{\textbf{Apex}}} & \multicolumn{1}{c||}{\begin{tabular}{@{}c@{}}Geschwindig-\\keit der Sonne\end{tabular}} & \multicolumn{3}{c}{\begin{tabular}{@{}c@{}}$\Omega$ $=$ kleinste Summe\\der zehn Fehlerquadrate\end{tabular}}\\
\hline
\multicolumn{1}{c||}{12} & \multicolumn{1}{c|}{13} & \multicolumn{1}{c|}{14} & \multicolumn{1}{c||}{15} & \multicolumn{1}{c|}{16} & \multicolumn{1}{c|}{17} & 18 & 19 & 20 & \multicolumn{1}{c}{21}\\
\hline
\rotatebox{90}{\textsf{\textbf{Dekade}}} & \multicolumn{1}{c|}{\textsf{\textbf{log}} {\boldmath$X$}} & \multicolumn{1}{c|}{\textsf{\textbf{log}} {\boldmath$Y$}} & \multicolumn{1}{c||}{\textsf{\textbf{log}} {\boldmath$Z$}} & \multicolumn{1}{c|}{{\boldmath$180^0+A$}} & \multicolumn{1}{c|}{{\boldmath$-D$}} & \textsf{\textbf{log}} {\boldmath$R$} & \begin{tabular}{@{}c@{}}{\boldmath${\varOmega}$}\\\textsf{\textbf{Minimum}}\end{tabular} & \rotatebox{90}{\textsf{\textbf{Dekade}}} & \multicolumn{1}{c}{{\boldmath${\varSigma\varOmega}$}}\\
\hline\hline
\noalign{\vskip 1ex}
\textbf{1} & 9.54581 & 9.64140 & 9.67654$\boldsymbol{n}$ & \textbf{231}$^{\mathbf{0}}$\textbf{15}$'$\textbf{18}$''$ & {\boldmath$+40^0\,13'\,12''$} & 9.86649 & 6.86170 & \textbf{1} & \\
\textbf{2} & 9.12552 & 9.81174 & 9\,75760$\boldsymbol{n}$ & \textbf{258 21 44} & {\boldmath$+40\ 50\ 53$} & 9.94198 & 4.88507 & \textbf{2} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,20.23529\\
\textbf{3} & 9.32445$\boldsymbol{n}$ & 9.63587 & 9.26483$\boldsymbol{n}$ & \textbf{296 \phantom{0}1 15} & {\boldmath$+20\ 55\ 40$} & 9.71192 & 8.48852 & \textbf{3} & \\
\textbf{4} & 9.61254 & 9.82115 & 9.41874$\boldsymbol{n}$ & \textbf{238 15 36} & {\boldmath$+18\ 36\ 30$} & 9.91482 & 6.24580 & \textbf{4} & \\
\textbf{5} & 9.48737 & 9.65034 & 9.62737$\boldsymbol{n}$ & \textbf{235 30 22} & {\boldmath$+38\ \ \ 0\ 51$} & 9.83790 & 7.31201 & \textbf{5} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,21.01774\\
\textbf{6} & 9.14654 & 9.46161 & 9.70202$\boldsymbol{n}$ & \textbf{244 10 \phantom{0}7} & {\boldmath$+57\ 25\ 58$} & 9.77631 & 7.45993 & \textbf{6} & \\
\noalign{\vskip 1.5ex}
\textbf{7} & 9.23549 & 9.76878 & 9.69588$\boldsymbol{n}$ & \textbf{253 40 30} & {\boldmath$+39\ \ \ 3\ 20$} & 9.89649 & 5.64192 & \textbf{7} & \\
\textbf{8} & 8.76766 & 9.79842 & 9.82370$\boldsymbol{n}$ & \textbf{264 40 39} & {\boldmath$+46\ 32\ 34$} & 9.96283 & 4.99370 & \textbf{8} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,15.92304\\
\textbf{9} & 8.89439 & 9.81559 & 9.63084$\boldsymbol{n}$ & \textbf{263 \phantom{0}9 48} & {\boldmath$+32\ 58\ 38$} & 9.89498 & 5.28742 & \textbf{9} & \\
\textbf{10} & 8.34729 & 9\,74519 & 9.87219$\boldsymbol{n}$ & \textbf{267 42 33} & {\boldmath$+53\ 14\ 18$} & 9.96849 & 3.46899 & \textbf{10} & \\
\textbf{11} & 9.62950 & 9.88977 & 9.59461$\boldsymbol{n}$ & \textbf{241 13 28} & {\boldmath$+23\ 57\ \ \ 0$} & 9.98615 & 3.92025 & \textbf{11} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,\phantom{1}9.71266\\
\textbf{12} & 9.15872 & 0.02333 & 8.78547$\boldsymbol{n}$ & \textbf{262 13 22} & {\boldmath$+\ \ 3\ 16\ 45$} & 0.02805 & 2.32342 & \textbf{12} & \\
\noalign{\vskip 1.5ex}
\textbf{13} & 9.61121 & 8.48536$\boldsymbol{n}$ & 9.84230$\boldsymbol{n}$ & \textbf{175 43 11}$\ast$ & {\boldmath$+59\ 30\ \ \ 6$}$\ast$ & 9.90697 & 5.40983 & \textbf{13} & \\
\textbf{14} & 9.74958 & 9.53223 & 9.82480$\boldsymbol{n}$ & \textbf{212 59 45}$\ast$ & {\boldmath$+44\ 54\ 35$} & 9.97600 & 5.11408 & \textbf{14} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,15.38057\\
\textbf{15} & 9.55341 & 9.83951 & 9.55484$\boldsymbol{n}$ & \textbf{242 38 21} & {\boldmath$+24\ 45\ 18$} & 9.93289 & 4.85666 & \textbf{15} & \\
\textbf{16} & 8.95762$\boldsymbol{n}$ & 9.46407 & 9.69339$\boldsymbol{n}$ & \textbf{287 18 19} & {\boldmath$+58\ 17\ 43$} & 9.76358 & 7.58189 & \textbf{16} & \\
\textbf{17} & 9.29693$\boldsymbol{n}$ & 9.98623 & 9.56833$\boldsymbol{n}$ & \textbf{281 33 28} & {\boldmath$+20\ 31\ 14$} & 0.02359 & 2.81100 & \textbf{17} & \smash{\raisebox{-1.2ex}{$\left.\rule[-4.6ex]{0pt}{9.6ex}\right\}$}}\,(\textit{14.97449})\\
(\textit{18} & \textit{9.16450} & \textit{9.90132} & \textit{8.97764}$\boldsymbol{n}$ & \textit{259 36 46} & $+$ \textit{6 41 16} & \textit{9.91146} & \textit{4.58160} & \textit{18}) & \phantom{$\}$}\,\phantom{(}16.79630\\
\textbf{18} & 9.44800 & 9.76406 & 9.38661$\boldsymbol{n}$ & \textbf{244 13 11} & {\boldmath$+20\ 41\ \ \ 9$} & 9.83853 & 6.40341 & \textbf{18} & \\
\noalign{\vskip 1.5ex}
\textbf{19} & 8.94108 & 9.92250 & 9.36600$\boldsymbol{n}$ & \textbf{264 \phantom{0}2 30} & {\boldmath$+15\ 26\ 14$} & 9.94081 & 4.84876 & \textbf{19} & \\
\textbf{20} & 8\,88017 & 9.82395 & 8.04197 & \textbf{263 30 24} & {\boldmath$-\ \ 0\ 56\ 25$} & 9.82680 & 6.61249 & \textbf{20} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,13.92\textit{3}10\\
\textbf{21} & 8.46928 & 0.02610 & 9.15931$\boldsymbol{n}$ & \textbf{268 24 39} & {\boldmath$+\ \ 7\ 44\ 10$} & 0.03023 & 2.46085 & \textbf{21} & \\
\textbf{22} & 9.50883$\boldsymbol{n}$ & 9.75538 & 9.64692$\boldsymbol{n}$ & \textbf{299 32 44} & {\boldmath$+34\ \ \ 7\ 32$} & 9.89795 & 4.60957 & \textbf{22} & \\
\textbf{23} & 9.03960 & 9.268\textit{7}1 & 9.85806$\boldsymbol{n}$ & \textbf{239 26 44} & {\boldmath$+73\ 21\ 51$}$\ast$ & 9.87663 & 5.19073 & \textbf{23} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,17.47310\\
\textbf{24} & 8.85853$\boldsymbol{n}$ & 9.43915 & 9.66880 & \textbf{284 42 59} & {\boldmath$-58\ 38\ 44$}$\ast$ & 9.7373\textit{7} & 7.67280 & \textbf{24} & \\
\noalign{\vskip 1.5ex}
\textbf{25} & 9.32041$\boldsymbol{n}$ & 9.52301 & 9.31658$\boldsymbol{n}$ & \textbf{302 \phantom{0}5 45}$\ast$ & {\boldmath$+27\ 4\mathit{7}\ 28$} & 9.64820 & 8.59147 & \textbf{25} & \\
\textbf{26} & 9.72473 & 9.50279 & 9.51723$\boldsymbol{n}$ & \textbf{210 57 31} & {\boldmath$+28\ \ \ 0\ 15$} & 9.84557 & 7.41233 & \textbf{26} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,21.49965\\
\textbf{27} & 9.28962 & 9.71186 & 9.70234$\boldsymbol{n}$ & \textbf{249 16 54} & {\boldmath$+42\ 27\ 37$} & 9.87298 & 5.49585 & \textbf{27} & \\
\textbf{28} & 8.78582$\boldsymbol{n}$ & 9.85648 & 8.92124 & \textbf{274 51 27} & {\boldmath$-\ \ 6\ 35\ 52$} & 9.86093 & 5.98303 & \textbf{28} & \\
\textbf{29} & 9.38592 & 9.66403 & 8.736\textit{89}$\boldsymbol{n}$ & \textbf{242 12 23} & {\boldmath$+\ \ 5\ 58\ 26$} & 9.71963 & 8.38830 & \textbf{29} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,20.21027\\
\textbf{30} & 9.31012 & 9\,85847 & 7.05974$\boldsymbol{n}$ & \textbf{254 12 11} & {\boldmath$+\ \ 0\ \ \ 5\ 15$} & 9.87519 & 5.83894 & \textbf{30} & \\
\noalign{\vskip 1.5ex}
\textbf{31} & 9\,25660 & 9\,64560 & 9.26782$\boldsymbol{n}$ & \textbf{247 47 20} & {\boldmath$+21\ 12\ \ \ 8$} & 9.70952 & 7.83684 & \textbf{31} & \\
\textbf{32} & 8.45373 & 9.73679 & 8.72785$\boldsymbol{n}$ & \textbf{267 \phantom{0}1 \phantom{0}1} & {\boldmath$+\ \ 5\ 35\ 15$} & 9.73945 & 8.20400 & \textbf{32} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,23.5600\textit{1}\\
\textbf{33} & 8.73630 & 9.79504 & 9.29192$\boldsymbol{n}$ & \textbf{265 \phantom{0}0 28} & {\boldmath$+17\ 22\ \ \ 5$} & 9.81695 & 7.51917 & \textbf{33} & \\
\textbf{34} & 9.30162 & 9.89277 & 9.77640$\boldsymbol{n}$ & \textbf{255 37 17} & {\boldmath$+36\ 32\ 16$} & 0.00162 & 3.27678 & \textbf{34} & \\
\textbf{35} & 8.76844$\boldsymbol{n}$ & 9.79493 & 9.35823 & \textbf{275 22} \textit{\textbf{09}} & {\boldmath$-20\ \ \ 0\ 49$}$\ast$ & 9.82389 & 7.10009 & \textbf{35} & \smash{\raisebox{-1.2ex}{$\left.\rule[-4.6ex]{0pt}{9.6ex}\right\}$}}\,(\textit{19.19144})\\
(\textit{36} & \textit{9.44821}$\boldsymbol{n}$ & \textit{9.48489} & \textit{8.37745}$\boldsymbol{n}$ & \textit{312 35 \phantom{0}0} & $+$ \textit{3 17 26} & \textit{9.61856} & \textit{8.81457} & \textit{36}) & \phantom{$\}$}\,\phantom{(}18.95830\\
\textbf{36} & 9.48367$\boldsymbol{n}$ & 9.51059 & 8.78378$\boldsymbol{n}$ & \textbf{313 13 31}$\ast$ & {\boldmath$+\ \ 7\ 47\ \ \ 0$} & 9.65228 & 8.58143 & \textbf{36} & \\
\noalign{\vskip 1.5ex}
\textbf{37} & 9.04086$\boldsymbol{n}$ & 9.33881 & 9.44779$\boldsymbol{n}$ & \textbf{296 43 41} & {\boldmath$+48\ 56\ 19$} & 9.57042 & 9.18072 & \textbf{37} & \\
\textbf{38} & 8.78610 & 9.82256 & 8.30835 & \textbf{264 44 47} & {\boldmath$-\ \ 1\ 44\ 44$} & 9.82459 & 7.53411 & \textbf{38} & \smash{$\left.\rule[-3.4ex]{0pt}{7.6ex}\right\}$}\,20.92334\\
\textbf{39} & 8.90600 & 9.96868 & 9.02682$\boldsymbol{n}$ & \textbf{265 \phantom{0}3 10} & {\boldmath$+\ \ 6\ 29\ 53$} & 9.97310 & 4.20851 & \textbf{39} & \\
\noalign{\vskip 1ex}
\end{tabular}}\end{center}
\clearpage\SourceLeaf{475}\HistoricalHead{470}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL B: TABELLEN.}
\begin{center}\textsf{\textbf{[b 3) Gleichungs-Koeffizienten aus je 30 Sternen der Rangliste\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup:]}}\end{center}

\begin{center}\resizebox{\textwidth}{!}{%
}\end{center}

\bigskip
\begin{center}\textsf{\textbf{[b 5) Gleichungs-Koeffizienten aus je 60 oder mehr (m) Sternen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup:]}}\end{center}

\begin{center}\resizebox{\textwidth}{!}{%
%
}\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Bei der 18. und 36. Dekade (S. 468) hat \textsc{Gauss} seine anfänglich errechneten \textit{(kursiven)} Zahlenwerte der Gleichungskoeffizienten nachträglich berichtigt (aufrechte Ziffern). Diese Berichtigung führt ihn sinngemäß auch zu einer Neuberechnung der Koeffizienten beim \textit{6. und 12. Dreißig} (S. 470 oben). Hingegen lässt er den durch Einbeziehen der 18. und 36. Dekade mit ihren falschen Koeffizientenwerten begangenen Fehler bei den großen Gruppen \textit{121—180} und \textit{301—390} (S. 470 unten) unberichtigt. Weitere Bemerkungen siehe S. 472.]}\endgroup
\clearpage\SourceLeaf{476}\HistoricalHead{471}{R}{RANGWEISE APEXBERECHNUNG AUS 30 ODER MEHR STERNEN.}
\begin{center}[\textbf{h 4)} \textbf{Apices} (1792,5) \textbf{aus je 30 Sternen der Rangliste} (Briefstelle S. 443 oben):]\end{center}

\begin{center}\resizebox{\textwidth}{!}{\footnotesize
\begin{tabular}{r||l|l|l||l|l|c||c|c||l}
\hline\hline
\multicolumn{4}{c||}{\begin{tabular}{@{}c@{}}$-X,\ -Y,\ -Z$\\ $=$ Geschwindigkeit der Sonne\end{tabular}} & \multicolumn{2}{c|}{{\boldmath$180^0+A,\ -D=$} \textbf{Apex}} & \multicolumn{1}{c||}{\begin{tabular}{@{}c@{}}Geschwindig-\\ keit der Sonne\end{tabular}} & \multicolumn{3}{c}{\begin{tabular}{@{}c@{}}$\Omega=$ \textbf{kleinste Summe}\\ \textbf{der 30 Fehlerquadrate}\end{tabular}}\\
\hline
12 & \multicolumn{1}{c|}{13} & \multicolumn{1}{c|}{14} & \multicolumn{1}{c||}{15} & \multicolumn{1}{c|}{16} & \multicolumn{1}{c|}{17} & 18 & 19 & 20 & \multicolumn{1}{c}{21}\\
\hline
 & \multicolumn{1}{c|}{\textbf{log} {\boldmath$X$}} & \multicolumn{1}{c|}{\textbf{log} {\boldmath$Y$}} & \multicolumn{1}{c||}{\textbf{log} {\boldmath$Z$}} & \multicolumn{1}{c|}{{\boldmath$180^0+A$}} & \multicolumn{1}{c|}{{\boldmath$-D$}} & \textbf{log} {\boldmath$R$} & {\boldmath${\varOmega}$} & \rotatebox{90}{\textbf{\textit{Dreißig}}} & \multicolumn{1}{c}{\begin{tabular}{@{}c@{}}\textbf{\textit{Nos. der}}\\ \textbf{\textit{Rangliste}}\end{tabular}}\\
\hline
 & & & & & & & & & \\
\textbf{1} & 8.93143 & 9.71254 & 9.61223\,\textbf{\textit{n}} & {\boldmath$260^0\,36'\ \phantom{0}3''$} & {\boldmath$+38^0\ 3'53''$} & 9.82226 & 21.92680 & \textbf{1} & \hfill\textbf{\textit{1---\phantom{0}30}}\\
\textbf{2} & 9.39188 & 9.67504 & 9.64159\,\textbf{\textit{n}} & {\boldmath$242\ 28\ 50$} & {\boldmath$+39\ 23\ 23$} & 9.83910 & 22 25705 & \textbf{2} & \hfill\textbf{\textit{31---\phantom{0}60}}\\
\textbf{3} & 8.96795 & 9.78934 & 9.72619\,\textbf{\textit{n}} & {\boldmath$261\ 25\ 14$} & {\boldmath$+40\ 31\ 48$} & 9.91338 & 16.21273 & \textbf{3} & \hfill\textbf{\textit{61---\phantom{0}90}}\\
\textbf{4} & 9.17521 & 9.89024 & 9.59857\,\textbf{\textit{n}} & {\boldmath$259\ \mathit{35}\ 26$} & {\boldmath$+26\ 38\ 28$} & 9.94690 & 12.88976 & \textbf{4} & \hfill\textbf{\textit{91---120}}\\
 & & & & & & & & & \\
\textbf{5} & 9.60164 & 9.50886 & 9.76652\,\textbf{\textit{n}} & {\boldmath$218\ 55\ 28{\ast}$} & {\boldmath$+48\ 40\ 24{\ast}$} & 9.89091 & 17.70518 & \textbf{5} & \hfill\textbf{\textit{121---150}}\\
\textit{6} & \textit{9.14527}\,\textbf{\textit{n}} & \textit{9.82569} & \textit{9.53636}\,\textbf{\textit{n}} & \textit{281 47 24} & \textit{+26 41 39} & \textit{9.88390} & \textit{17.34103} & \textit{6} & \smash{\raisebox{-.55\baselineskip}{$\left.\rule[-.9\baselineskip]{0pt}{1.9\baselineskip}\right\}$\,\textbf{\textit{151---180}}}}\\
\textbf{6} & 9.03468\,\textbf{\textit{n}} & 9.76987 & 9.58518\,\textbf{\textit{n}} & {\boldmath$280\ 25\ 32$} & {\boldmath$+32\ 44\ \phantom{0}0$} & 9.85220 & 18.92633 & \textbf{6} & \\
\textbf{7} & 8.91504 & 9.92940 & 9.16560\,\textbf{\textit{n}} & {\boldmath$264\ 28\ 27$} & {\boldmath$+\phantom{0}9\ 43\ 47$} & 9.93772 & 14.65823 & \textbf{7} & \hfill\textbf{\textit{181---210}}\\
\textbf{8} & 9.18285\,\textbf{\textit{n}} & 9.68743 & 9.42226\,\textbf{\textit{n}} & {\boldmath$287\ 22\ 31{\ast}$} & {\boldmath$+27\ 23\ 46$} & 9.75937 & 22.78534 & \textbf{8} & \hfill\textbf{\textit{211---240}}\\
 & & & & & & & & & \\
\textbf{9} & 9.30217 & 9.56496 & 9.49946\,\textbf{\textit{n}} & {\boldmath$241\ 21\ 52$} & {\boldmath$+37\ \phantom{0}2\ 46$} & 9.71954 & 23.44684 & \textbf{9} & \hfill\textbf{\textit{241---270}}\\
\textbf{10} & 9.19956 & 9.81358 & 8.35223 & {\boldmath$256\ 19\ 50$} & {\boldmath$-\phantom{0}1\ 55\,\mathit{30}{\ast}$} & 9.82630 & 20.87349 & \textbf{10} & \hfill\textbf{\textit{271---300}}\\
\textbf{11} & 8.94385 & 9.73340 & 9.13690\,\textbf{\textit{n}} & {\boldmath$260\ 46\ 43$} & {\boldmath$+14\ \phantom{0}2\ \phantom{0}0$} & 9.75221 & 23.78987 & \textbf{11} & \hfill\textbf{\textit{301---330}}\\
\textit{12} & \textit{8.76947}\,\textbf{\textit{n}} & \textit{9.76160} & \textit{8.93117}\,\textbf{\textit{n}} & \textit{275 48 51} & \textit{+\phantom{0}8 21 46} & \textit{9.76849} & \textit{22.56917} & \textit{12} & \smash{\raisebox{-.55\baselineskip}{$\left.\rule[-.9\baselineskip]{0pt}{1.9\baselineskip}\right\}$\,\textbf{\textit{331---360}}}}\\
\textbf{12} & 8.77953\,\textbf{\textit{n}} & 9.76717 & 9.00049\,\textbf{\textit{n}} & {\boldmath$275\ 52\ 28$} & {\boldmath$+\phantom{0}9\ 34\ 39$} & 9.77566 & 22.27315 & \textbf{12} & \\
\textbf{13} & 8.71864\,\textbf{\textit{n}} & 9.79411 & 9.12630\,\textbf{\textit{n}} & {\boldmath$274\ 48\ 16$} & {\boldmath$+12\ \phantom{0}5\ \phantom{0}9$} & 9.80537 & 23.17777 & \textbf{13} & \hfill\textbf{\textit{361---390}}\\
\end{tabular}}\end{center}

\vspace{2\baselineskip}
\begin{center}[\textbf{h 6)} \textbf{Apices aus je 60 oder mehr (\textit{m}) Sternen}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. zu Tabelle h 6) den auf S. 472 rechts unten gegebenen Nachtrag $\gamma$).]}\endgroup{} (Briefstelle [60] ffg., S. 443):]\end{center}

\begin{center}\resizebox{\textwidth}{!}{\footnotesize
}\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Zu dieser noch der Aufklärung bedürfenden Fußnote von \textsc{Gauss} vgl. die erste Fußnote S. 444.]}\endgroup
\clearpage\SourceLeaf{477}\HistoricalHead{472}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL B: TABELLEN.}
\begin{center}\large[\textit{Bemerkungen zu den Tabellen h\,1 bis h\,6, S. 468---471:}]\end{center}
\noindent\begin{minipage}[t]{.485\textwidth}\setlength{\parindent}{1.2em}
\begin{center}[\(\alpha\)) \textsf{\textbf{Berichtigungen.}}]\end{center}
[\(\alpha\)\,1) Beim Übertragen der Zahlenwerte aus den einzelnen Rechnungsblättern in die Tabellen h\,1 bis h\,6, S. 468---471, sind \textsc{Gauss} die folgenden Versehen unterlaufen:

\begin{center}\footnotesize
\adjustbox{max width=\linewidth}{
}
\end{center}

\textit{Mit den falschen Werten rechnet \textsc{Gauss} weiter; die falschen Ziffern sind in den Tabellen h\,1 bis h\,6 (S. 468---471) kursiv gedruckt.}]

[\(\alpha\)\,2) Über die \textit{18. und 36. Dekade} sowie das \textit{6. und 12. Dreißig} vgl. die Fußnote S. 470.]
\end{minipage}\hfill
\begin{minipage}[t]{.485\textwidth}\setlength{\parindent}{1.2em}
\begin{center}[\(\beta\)) \textsf{\textbf{Erläuterungen.}}]\end{center}
[\(\beta\)\,1) \textit{In den Spalten 16---17} der Tabellen h\,2) und h\,4) sind diejenigen Rektaszensions- und Deklinationswerte \textit{durch ein Sternchen gekennzeichnet,} die \textsc{Gauss} selbst in seinem Brief an \textsc{Olbers} (S. 442---443 bei [56] bis [59]) als \textit{Extremwerte} besonders hervorhebt.]

[\(\beta\)\,2) \textit{Die Anzahl m der} für Tabelle h\,5) und h\,6), S. 470---471, \textit{benutzten Sterne} (60 bis 390) ist jeweils aus Spalte 18\,a, S. 471, zu ersehen.]

[\(\beta\)\,3) Bei der \textit{Eliminationsrechnung für die} 19. bis 21. Dekade sowie für das aus ihrer Vereinigung entstehende »\textit{7. Dreißig}« wendet \textsc{Gauss} ausnahmsweise \textit{sechsstellige} (sonst 5-stellige) Logarithmen an; bei der 19. bis 21. Dekade berechnet er den Antiapex aus nur 10 Sternen sogar auf \textit{Zehntelbogensekunden}

\begin{center}\footnotesize
\begin{tabular}{l|c|c}
& A & D \\
\hline
&& \\
19. Dekade & \(84^0\,\phantom{0}2'\,29\overset{\prime\prime}{,}7\) & \(-15^0\,26'\,14\overset{\prime\prime}{,}4\) \\
20.\quad\ » & 83\ \ 30\ \ 23,6 & \(+\)\ \ 0\ \ 56\ \ 25,4 \\
21.\quad\ » & 88\ \ 24\ \ 38,6 & \(-\)\ \ 7\ \ 44\ \ \ \ 9,6 \\
\end{tabular}
\end{center}

\noindent sonst nur auf \textit{volle} Bogensekunden.]

\begin{center}[\(\gamma\)) \textsf{\textbf{Nachtrag zu Tabelle h\,6), S. 471 unten:}}]\end{center}

\begin{center}\footnotesize
\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|lll}
\hline\hline
\begin{tabular}{@{}c@{}}[\textit{Nos. der}\\\textit{Rangliste:}]\end{tabular} & [\(\log X\)] & [\(\log Y\)] & [\(\log Z\)] \\
\hline\hline
&&& \\
\textit{1--- 60}*) & 9,20789 & 9,69539 & 9,60756\,\textbf{\textit{n}} \\
\textit{61---120}*) & 9,07893 & 9,84011 & 9,67139\,\textbf{\textit{n}} \\
\textit{121---180}*) & 9,06830 & 9,70110 & 9,66346\,\textbf{\textit{n}} \\
\textit{181---240}*) & 8,64281\,\textbf{\textit{n}} & 9,82146 & 9,30609\,\textbf{\textit{n}} \\
\textit{241---300}*) & 9,28161 & 9,69512 & 9,19067\,\textbf{\textit{n}} \\
\textit{301---390}\phantom{*)} & \multicolumn{3}{c}{fehlt im Nachlass} \\
&&& \\
\textit{1---120}**) & 9,16313 & 9,77847 & 9,64267\,\textbf{\textit{n}} \\
\textit{121---240}*) & 8,44693 & 9,76528 & 9,52481\,\textbf{\textit{n}} \\
\textit{241--390}*) & 8,82177 & 9,73848 & 9,15510\,\textbf{\textit{n}} \\
&&& \\
\textit{1---180}\(\dagger\)) & 8,98450 & 9,74942 & 9,66370\,\textbf{\textit{n}} \\
\textit{1---390}\(\dagger\dagger\)) & [8,91406 & 9,75819 & 9,47160\,\textbf{\textit{n}}] \\
\end{tabular}\end{adjustbox}
\end{center}
\end{minipage}

\medskip
\noindent\rule{.25\textwidth}{.4pt}\par
{\footnotesize
[*) Aus den Eliminationszetteln zusammengestellt.]

[**) Rechenfehler bei der Elimination.]

[\(\dagger\)) Auf das Titelblatt der von Dr. med. L. F. \textsc{Gazert} am 10. März 1838 in Göttingen verteidigten Doktoratsthesen geschrieben.]

[\(\dagger\dagger\)) Im Nachlass stehen nur die Richtungskosinusse
\[

\]
}
\clearpage\SourceLeaf{478}\HistoricalHead{473}{R}{ZUSÄTZE ZUR RANGWEISEN APEXBERECHNUNG.}\HistoricalFoot{XI1.}{60}
\begin{center}{\large\textsf{\textbf{[i) (S. 473--474) Zusätze zur großen Rangliste auf S. 462--465.]}}}\end{center}
\begin{center}\textsf{\textbf{[i1) Abweichende Benennung einzelner Sterne durch G\textsc{auss}.]}}\end{center}
\noindent{\footnotesize
\begin{minipage}[t]{0.485\textwidth}\centering
\adjustbox{max width=\linewidth}{%
\end{minipage}}

\noindent\rule{0.25\textwidth}{.4pt}

{\small
[\textsuperscript{*}) Dieselben Signaturen H, M, N, P, --, V sind den betreffenden Sternen in Spalte 5 der großen Rangliste auf Seite 462---465 beigesetzt.]

[\textsuperscript{**}) \textsc{Gauss} benutzt das \textit{alte} Sternverzeichnis von \textsc{Tobias Mayer}: »\textit{Fixarum Zodiacalium Catalogus novus ex observationibus Gottingensibus ad initium anni 1756 constructus. Auctore \textsc{Tobia Mayer}}«, erschienen in: »\textsc{Tobiae Mayeri} \textit{Opera inedita}, vol. 1, Gottingae 1775«. Neben die alten Sternnummern sind hier in eckigen Klammern die durchweg etwas höheren Sternnummern aus folgender \textit{Neubearbeitung} gesetzt: »\textit{\textsc{Tobias Mayer's} Sternverzeichniss, nach den Beobachtungen auf der Göttinger Sternwarte in den Jahren 1756---1760 neu bearbeitet von \textsc{Arthur Auwers}}, Leipzig 1894«.]

[\textsuperscript{***}) Der Stern Åbo No. 10 wird später versehentlich ausgelassen, vgl. S. 474, letzte Fußnote.]

[\dag) \textsc{Joseph Piazzi}, \textit{Praecipuarum stellarum inerrantium positiones mediae ineunte saeculo XIX ex observationibus habitis in specula Panormitana ab anno 1792 ad annum 1813.} Panormi 1814.]

[\dag\dag) Åbo No. 540 (Anonyma) \(=\) \textsc{Boss} 5976 wird versehentlich zweimal von \textsc{Gauss} in die Rangliste eingereiht, vgl. S. 461, erste Fußnote.]

[\dag\dag\dag) »\textit{d} Eridani« bedeutet bei \textsc{Gauss} \(\mathrm{o}^2\) Eridani, vgl. S. 453, Fußnote 1).]

[\textsuperscript{*}\dag) \textit{b} Vulpeculae wird bei der zonenweisen Apexberechnung (S. 475---480), wohl versehentlich, »6 Vulpeculae« genannt.]
}
\clearpage\SourceLeaf{479}\HistoricalHead{474}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL B: TABELLEN.}

\begin{center}{\sffamily\bfseries [12) Rechenfehler.]}\end{center}

\begin{center}\small
\adjustbox{max width=\linewidth}{
}
\end{center}

\begin{center}{\sffamily\bfseries [13) Sonstige Versehen beim Aufstellen der großen Rangliste (S. 462---465):]}\\[2pt]
{[}\textit{Drei versehentlich doppelt}***) \textit{aufgenommene Sterne}:]\end{center}

\begin{center}\small
\adjustbox{max width=\linewidth}{%
}
\end{center}

\begin{center}{[}\textit{Drei versehentlich ausgelassene Sterne}:]\end{center}

\begin{center}\small
\adjustbox{max width=\linewidth}{%
\\
\end{tabular}}
\end{center}

\noindent\rule{.3\textwidth}{.4pt}

{\small
[*) Dieselben Signaturen F und $\ast$ sind in Spalte 5 der großen Rangliste (S. 462---465) angewandt.]

[**) Über die Abkürzung der Namen der Sternbilder vgl. S. 466.]

[***) \textsc{Gauss} übersieht die Doppelaufnahme der drei genannten Sterne und führt daher für sie alle Rechnungen \textls[120]{zweimal}, unabhängig voneinander, durch. Aus diesem Grund ist einer von ihnen, $\delta$ Cassiopeae, auf S. 467 als Beispiel gewählt.]

[\textdagger)\,\textdagger\textdagger) In seinen Vorordnungszetteln (vgl. [70], S. 461) schreibt \textsc{Gauss} beim Ordnen:]
}

\begin{center}\small
\adjustbox{max width=\linewidth}{\begin{tabular}{l|c|c}
\hline\hline
[der 35 Sterne Åbo No. 1---46:] & [der 35 Sterne Åbo No. 47---92:] & [der 140 Sterne Åbo No. 1---198:]\\
\hline\hline
[79]$\left\{\begin{tabular}{@{}r@{\quad}l@{}}{[}Åbo No.] & {[}log E.-B.]\\
.. & .......\\
7 & 9,59645\\
9 & 9,57414\\
37 & 9,56359\\
39 & 9,54825\\
26 & 9,54226\\
21 & 9,52019\\
{[}richtig] 36 & 9,51630\,[\textdagger)]\\
13 & 9,49074\\
32 & 9,46505\\
2 & 9,43206 [usw.]\end{tabular}\right.$ & \begin{tabular}{@{}r@{\quad}l@{}}{[}Åbo No.] & {[}log E.-B.]\\
.. & .......\\
73 & 9,32231\\
76 & 9,30089\\
84 & 9,29541\\
51 & 9,29062\\
62 & 9,25826\\
91 & 9,24249\\
{[}falsch] \textbf{36} & 9,23545\,[\textdagger)]\\
63 & 9,10388\\
52 & 9,08577\\
80 & 9,03044 [usw.]\end{tabular} & \begin{tabular}{@{}r@{\ }l@{}}{[}Åbo No.] & {[}log E.-B.]\\
... & ......\\
10\textbf{9}, & 18260\,[\textdagger\textdagger)]\\
11 & 9,15959\\
63 & 9,10388\\
104 & 9,09646\\
186 & 9,09574\\
52 & 9,08577\\
5 & 9,04020\\
80 & 9,03044\\
189 & 9,02743\\
106 & 9,01588\end{tabular}\\
\end{tabular}}
\end{center}

[Hier entspringen also folgende beide Fehler:]

[\textdagger) In der mittleren Spalte müsste bei 9,23545 Åbo No. 56 (statt No. 36) stehen. Dieses Versehen zieht die Doppelaufnahme von Åbo No. 36 und zugleich die Auslassung des Sterns Åbo No. 56 nach sich.]

[\textdagger\textdagger) In der letzten Spalte hat \textsc{Gauss}, wie oben angedeutet, die Kennziffer 9 des ersten Logarithmus so dicht neben die richtige Sternnummer Åbo No. 10 geschrieben, dass er diese Nummer später fälschlich als Åbo No. 109 liest. Dieses Versehen zieht also die Doppelaufnahme des Sterns Åbo No. 109 und zugleich die Auslassung des Sterns Åbo No. 10 nach sich.]
\clearpage\SourceLeaf{480}\HistoricalHead{475}{R}{APEXDISTANZ UND PEKULIARGESCHWINDIGKEIT.}\HistoricalFoot{}{60*}
\begin{center}\textbf{\sffamily [k) (S. 475---476) Vorbereitungen zur zweiten („zonenweisen”) Apexberechnung.]}\end{center}

[Bezeichnungen:

Die Bezeichnungen \(R\) (lineare Geschwindigkeit der Sonne), \(x\), \(y\), \(z\) (Sternort), \(\xi\), \(\eta\), \(\zeta\) (Richtungskosinusse der E.-B.), \(\psi^0\) und \(\psi\) (Positionswinkel der beobachteten bzw. der parallaktischen \SourceUncertain{Bewegung),}{Bewegun[clipped]} \(\omega=\psi-\psi^0\) (Richtungsabweichung der parallaktischen gegen die beobachtete Bewegung), behalten \SourceUncertain{ihre}{i[clipped]} auf S. 455---456 angegebene Bedeutung; dagegen bezeichnet \textsc{Gauss} hier mit \(A\) und \(D\) Rektaszension \SourceUncertain{und}{un[clipped]} Deklination des \textls[200]{Apex} (nicht mehr des Antiapex) und mit \(\mu\) den Kosinus der Antiapexdistanz des \SourceUncertain{Punktes}{Punkt[clipped]} \(Q\) (Figur 10), wenn \(Q\) wieder, wie auf S. 419, den Punkt mit den Koordinaten \(\xi\), \(\eta\), \(\zeta\) bedeutet, der \SourceUncertain{auf}{a[clipped]} der heliozentrischen Einheitskugel \(90^0\) vom Stern in Richtung seiner E.-B. entfernt liegt; ferner mit \(X\), \SourceUncertain{\(Y\),}{[clipped],} \(Z\) die \textls[200]{Richtungskosinusse} (statt der Komponenten) der mit umgekehrtem Vorzeichen \SourceUncertain{genommenen}{genommen[clipped]} Geschwindigkeit der Sonne, also die Koordinaten des Antiapex auf der heliozentrischen \SourceUncertain{Einheitskugel.}{Einheitskug[clipped]} Ferner bedeutet \(\vartheta\) einmal die Antiapexdistanz, ein anderes Mal die Apexdistanz eines Sterns. \(\Delta\) \SourceUncertain{bedeutet}{bedeut[clipped]} (Fig. 11) die Deklination des Fußpunkts des vom Apex auf den Meridian des Sterns (\(\alpha\), \(\delta\)) an der \SourceUncertain{Sphäre}{Sph[clipped]} gefällten Lotes. Äquinox \(=1792{,}5\).]

\begin{center}\textbf{\sffamily [\SourceUncertain{k1}{kl}): Berechnung von \(\boldsymbol{\vartheta}\), \(\boldsymbol{\psi}\) und \(\boldsymbol{\omega=\psi-\psi^0}\).]}\end{center}

\noindent\begin{minipage}[t]{0.48\textwidth}
\centering [\textls[200]{Methode der Richtungskosinusse}\textsuperscript{*)}.]

\medskip
\GaussFigure{g-057}{\begin{tikzpicture}[scale=0.78,font=\sffamily\small]
\coordinate (S) at (0,0);
\coordinate (Q) at (5,3.6);
\coordinate (A) at (5.4,1.0);
\draw[thick] (S) to[out=50,in=203] (Q);
\draw[thick,->] (3.6,3.15) -- (4.3,3.38);
\draw[thick] (Q) -- (A);
\draw[thick] (S) to[out=20,in=180] (A);
\draw (S) ++(20:0.9) arc (20:50:0.9);
\node[rotate=40] at (0.6,0.45) {$\omega$};
\node[rotate=45] at (1.7,2.45) {90$^0$};
\node[rotate=28] at (3.15,3.55) {E-B.};
\node at (4.55,2.35) {($\mu$)};
\node at (2.7,1.15) {(m)};
\node at (2.7,0.3) {$\vartheta$};
\node[above] at (Q) {Q($\xi$,$\eta$,$\xi$)};
\node[right,align=left] at (A) {Antiapex\\(X,Y,Z)};
\node[left,align=center] at (-0.05,-0.25) {Stern\\(x,y,z)};
\foreach \p in {S,Q,A} \draw[fill=white] (\p) circle (2.5pt);
\end{tikzpicture}}

[Figur 10.]

\medskip
\adjustbox{max width=\linewidth}{\begin{tabular}{@{}l@{\quad}l@{}}
[80] & $\left\{\begin{array}{l}[\log X=9{,}10096,\\ \phantom{[}\log Y=9{,}94509,\\ \phantom{[}\log Z=9{,}65850\,n\end{array}\right.$\\
 & (S. 472, letzte Fußnote).]\\[1ex]
[81] & $\left\{\begin{array}{l}\xi.X+\eta.Y+\zeta.Z=\mu,\\ x.X+y.Y+z.Z=m=\SourceUncertain{\cos}{ccs}\vartheta,\\ \text{[wo $\vartheta$ die Antiapexdistanz des Sterns,}\\ \cos\omega=\mu:\sin\vartheta.\text{]}\end{array}\right.$
\end{tabular}}

\medskip
\raggedright\noindent\rule{0.5\linewidth}{0.4pt}

\justifying\footnotesize\hspace*{\parindent}[*) Die Methode der Richtungskosinusse hat \textsc{Gauss} nur \textls[200]{einmal} (bei 61 Cygni) durchgeprobt, sonst aber verworfen, vermutlich, weil es ihm zu ungenau war, \(\vartheta\) und \(\omega\) durch ihren Kosinus zu bestimmen. Auch für den Stern 61 Cygni hat \textsc{Gauss}, wie es scheint, die Winkel \(\vartheta\) und \(\omega\) \textls[200]{zunächst} nach der trigonometrischen Methode und erst \textls[200]{hinterher}, als bloße Rechnungskontrolle, noch einmal mittels der Richtungskosinusse berechnet.]
\end{minipage}\hfill\vrule\hfill
\begin{minipage}[t]{0.48\textwidth}
\centering [\textls[200]{Trigonometrische Methode}.]

\medskip
\GaussFigure{g-058}{
}

\raggedright[und als Rechnungskontrolle:]

\centering
%

[\(\sin(\alpha-A)\) und \(\sin\psi\) haben gleiches Vorzeichen.]

[\(\omega=\psi-\psi^0\)].
\end{minipage}
\clearpage\SourceLeaf{481}\HistoricalHead{476}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL B: TABELLEN.}
\begin{center}[\textsf{\textbf{k2) Vergleich beider Komponenten des Restfehlers (Pekuliargeschwindigkeit)}} \textsuperscript{*})]\end{center}

\begin{center}\small
%
\\
\hline\hline
[\(\rightarrow\)] 1 & 3,10858 & 4,42048\\
2 & 3,17948 & 2,28855\\
3 & 6,02059 & 3,25384\\
4 & 3,66262 & 2,60888\\
5 & 5,42921 & 2,49761\\
6 & 5,90887 & 2,53734\\
7 & 4,50233 & 1,49769\\
8 & 4,00791 & 1,74460\\
9 & 3,84649 & 1,59931\\
10 & 2,84821 & 1,39166\\
11 & 3,64267 & 1,02489\\
12 & 2,34721 & 1,33984\\
13 & 5,13564 & 4,23279\\
14 & 5,65299 & 1,61739\\
{}[\(\rightarrow\)]15 & 2,30647 & 3,12695\\
{}[\(\rightarrow\)]16 & 3,84712 & 5,00749\\
17 & 3,21786 & 2,79499\\
{}[\(\rightarrow\)]18 & 3,03955 & 4,75296\\
19 & 4,11297 & 1,20081\\
{}[\(\rightarrow\)]20 & 2,38177 & 4,46782\\
\hline
\begin{tabular}[b]{@{}l@{}}[Über-\\trag]\end{tabular} & [78,19854] & [53,40589]
\end{tabular}\hfil\vrule width 1pt\hfil
\begin{tabular}[t]{r|r|r}
\hline\hline
\begin{tabular}[c]{@{}c@{}}[De-\\kade]\end{tabular} & \([\Sigma\{(\sin\omega)^2\}]\) & \begin{tabular}[c]{@{}c@{}}\([\Sigma\{(\cos\omega\)\\\(-\boldsymbol{R}.\sin\vartheta)^2\}]\)\end{tabular}\\
\hline\hline
\begin{tabular}[b]{@{}l@{}}[Über-\\trag]\end{tabular} & [78,19854] & [53,40589]\\
21 & 3,12608 & 0,87619\\
22 & 2,91396 & 2,48310\\
23 & 5,80212 & 1,03326\\
{}[\(\rightarrow\)]24 & 4,94597 & 6,81324\\
{}[\(\rightarrow\)]25 & 2,75839 & 6,90767\\
{}[\(\rightarrow\)]26 & 3,91602 & 5,06601\\
27 & 3,01254 & 2,95640\\
28 & 3,95770 & 3,33246\\
{}[\(\rightarrow\)]29 & 2,31081 & 5,99653\\
30 & 3,68402 & 2,55750\\
{}[\(\rightarrow\)]31 & 2,50003 & 5,36039\\
32 & 5,54717 & 2,03607\\
{}[\(\rightarrow\)]33 & 1,96341 & 5,18868\\
{}[\(\rightarrow\)]34 & 1,33958 & 2,78036\\
{}[\(\rightarrow\)]35 & 2,29995 & 6,73026\\
{}[\(\rightarrow\)]36 & 4,92083 & 5,84199\\
{}[\(\rightarrow\)]37 & 3,57546 & 6,15206\\
38 & 5,28332 & 3,16071\\
39 & 3,58575 & 2,63143\\
\hline
 & [145,64165] & [131,31020]
\end{tabular}\hfil
\begin{tabular}[t]{c|r|r}
\hline\hline
[Dreißig] & \([\Sigma\{(\sin\omega)^2\}]\) & \begin{tabular}[c]{@{}c@{}}\([\Sigma\{(\cos\omega\)\\\(-\boldsymbol{R}.\sin\vartheta)^2\}]\)\end{tabular}\\
\hline\hline
1 & 12,30865 & 9,96287\\
2 & 15,00070 & 7,64383\\
3 & 12,35673 & 4,84160\\
4 & 8,83809 & 3,75639\\
5 & 13,09510 & 8,97713\\
6 & 10,10453 & 12,55544\\
7 & 9,62082 & 6,54482\\
8 & 13,66205 & 10,32960\\
9 & 9,68695 & 14,93008\\
10 & 9,95253 & 11,88649\\
11 & 10,01061 & 12,58514\\
12 & 8,56036 & 15,35261\\
13 & 12,44453 & 11,94420\\
\hline
390 & 145,64165 & 131,31020 [\textsuperscript{**})]\\
30 & 11,203204 & 10,100785\\
10 & \textsf{\textbf{3,734401}} & \textsf{\textbf{3,366928}}\\
\multicolumn{1}{l}{\(\Sigma\) Quadr.} & \multicolumn{1}{r}{57,2899} & \multicolumn{1}{r}{124,4257}\\
\multicolumn{1}{l}{\(\left.\begin{tabular}{@{}c@{}}E. m.\\für 10\end{tabular}\right\}\)} & \multicolumn{1}{l}{\(\pm\)1,228} & \multicolumn{1}{l}{\(\pm\)1,809}\\
\multicolumn{1}{l}{für Endr.} & \multicolumn{1}{l}{\(\pm\)0,1966} & \multicolumn{1}{l}{\(\pm\)0,2898}\\
\multicolumn{1}{l}{\textsf{\textbf{Differenz}}} & \multicolumn{2}{l}{\textsf{\textbf{+0,367473=1,0494.e}}[\textsuperscript{***})].}\\
\multicolumn{1}{l}{\textsf{\textbf{m. E.}}} & \multicolumn{1}{l}{\textsf{\textbf{\(\pm\)0,34936}}} & \multicolumn{1}{l}{}
\end{tabular}
\end{center}

Die Wahrscheinlichkeit, dass der Fehler zwischen \(-\infty\) und \(-\)1,0494.\(e\) liegt, ist nahezu 0,147[\textdagger)].
\noindent\textsf{\textbf{Man kann also fast 6 gegen 1 wetten, dass}}

\noindent\hspace*{\parindent}\textsf{\textbf{[(86)]}}\hfill\textsf{\textbf{\(\boldsymbol{\varSigma}\) sin \((\boldsymbol{\psi}-\boldsymbol{\psi}^0)^2\) größer ist als \(\boldsymbol{\varSigma}\,\{\)cos \((\boldsymbol{\psi}-\boldsymbol{\psi}^0)-\boldsymbol{R}\) . sin \(\boldsymbol{\vartheta}\}^2\)}} [\textdagger\textdagger)].\hfill\null

\noindent\rule{.3\textwidth}{.4pt}

\noindent\hspace*{\parindent}[\textsuperscript{*}) \(\left.\begin{array}{@{}ll@{}}\cos\omega-\boldsymbol{R}.\sin\vartheta & \text{in Richtung zum Antiapex,}\\ \sin\omega & \text{in Richtung senkrecht dazu,}\end{array}\right\}\ (\omega=\psi-\psi^0)\)

\noindent beide linear und transversal, in Einheiten der mittleren linearen Eigenbewegung aller 390 Sterne.]

[\textsuperscript{**}) Es sei der Restfehler für die \(i\)te Dekade mit \(w_i\) bezeichnet; dann ergibt sich

\begin{center}\small
\adjustbox{max width=\linewidth}{\begin{tabular}{l|r|r|c|c|r|c|c}
\hline\hline
 & & & & & & \multicolumn{2}{c}{mittl.\ Fehler}\\
 & & & & & & \multicolumn{2}{c}{\(\overbrace{\hspace{11em}}\)}\\
{}[87] & \multicolumn{1}{c|}{\begin{tabular}[c]{@{}c@{}}\(w_1\)\\1.\,Dekade\end{tabular}} & \multicolumn{1}{c|}{\begin{tabular}[c]{@{}c@{}}Summe\\\([w]\)\end{tabular}} & \begin{tabular}[c]{@{}c@{}}Mittelwert\\\(W=\)\\\([w]:39\)\end{tabular} & \begin{tabular}[c]{@{}c@{}}Ab-\\weichung\\\(v_1=w_1-W\)\end{tabular} & \multicolumn{1}{c|}{\begin{tabular}[c]{@{}c@{}}\(\Sigma\) Quadr.\\\([vv]\)\end{tabular}} & \begin{tabular}[c]{@{}c@{}}\(m(w)\)\\\(=\sqrt{[vv]:38}\)\end{tabular} & \begin{tabular}[c]{@{}c@{}}\(M(W)\)\\\(=m(w):\sqrt{39}\)\end{tabular}\\
\hline\hline
\(p_1=\Sigma\sin^2\omega\) & 3,10858 & 145,64165 & 3,734401 & \(-\)0,62582 & 57,2899 & \(\pm\)1,228 & \(\pm\)0,1966\\
\(p_2=\Sigma(\cos\omega-\boldsymbol{R}.\sin\vartheta)^2\) & 4,42048 & 131,31020 & 3,366928 & \(+\)1,05355 & 124,4257 & \(\pm\)1,809 & \(\pm\)0,2898\\
\hline
\multicolumn{1}{c|}{\(p_1-p_2\)} & \(-\)1,31190 & \(+\)14,33145 & \textsf{\textbf{+0,367473}} & \(-\)1,67937 & \(-\)67,1358 & \(\pm\)2,187 & \textsf{\textbf{\(\pm\)0,34936}}\\
 & & & \textsf{\textbf{=1,0494.e}} & & & & \textsf{\textbf{\(=\pm\) e.]}}\\
 & & & \textsuperscript{***}) & & & & \\
\end{tabular}}
\end{center}

[\textsuperscript{***}) Unbedeutender Rechenfehler; Richtig wäre hier: Differenz \(=+\) 0,367473 \(=\) 1,0\textbf{5185}.e.]

\noindent\hspace*{\parindent}[\textdagger) \(1{,}0494:\sqrt{2}=0{,}74203;\quad\dfrac{1-\Phi(0{,}74203)}{2}=0{,}1470;\quad\Phi(x)=\dfrac{2}{\sqrt{\pi}}\cdot\displaystyle\int_0^x e^{-t^2}\cdot dt.\)

Die vorerwähnte Berichtigung hätte hier ergeben:
\[
1{,}0\mathbf{5185}:\sqrt{2}=0{,}74\mathbf{377};\quad\frac{1-\Phi(0{,}74377)}{2}=0{,}14\mathbf{64}\ \text{statt}\ 0{,}1470.]
\]

[\textdagger\textdagger) In Wirklichkeit ist allerdings bei 15 von 39 Dekaden das Gegenteil der Fall; sie sind oben mit einem Pfeil gekennzeichnet. Umso auffälliger ist es, dass \textsc{Gauss} das Ergebnis [(86)] so stark betont.]
\clearpage\SourceLeaf{482}\HistoricalHead{477}{R}{ZONENWEISE APEXBERECHNUNG AUS JE ZEHN STERNEN.}

\begin{center}
\textsf{\textbf{[I) (S.~477---480) Zonenweise}}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup\textsf{\textbf{ Apexberechnung aus den 390 Åboer Sternen.]}}\\[1ex]
\textsf{\textbf{[\SourceUncertain{I1}{11}) Apices aus den einzelnen Zonendekaden}} \begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Über die Abgrenzung der fünf »Klassen« (parallaktischen Zonen) vgl. die letzte Fußnote auf S.~478.]}\endgroup\textsf{\textbf{.]}}
\end{center}
\begin{center}
\resizebox{\textwidth}{!}{%
}
\end{center}
\clearpage\SourceLeaf{483}\HistoricalHead{478}{L}{BEWEGUNG DES SONNENSYSTEMS.\quad TEIL B: TABELLEN.}

\begin{center}\textbf{[12) Gleichungskoeffizienten *) aus je drei oder mehr Zonendekaden.]}\end{center}

\begin{center}\resizebox{\textwidth}{!}{%
\right.
$}\]

\noindent[**) Die Schlusszeile liefert für S. 480 aus allen 390 Sternen folgende Koeffizienten:
\[\adjustbox{max width=\linewidth}{$\displaystyle 
[89]\left\{%
}\end{center}

\noindent S. 462—465 ist jedem Stern seine »Klasse« in Spalte 7 als arabische Ziffer beigeschrieben.]
\clearpage\SourceLeaf{484}\HistoricalHead{479}{R}{ZONENWEISE APEXBERECHNUNG AUS JE 30 ODER MEHR STERNEN.}
\begin{center}{\sffamily\bfseries [13) Apizes\,*) aus je drei oder mehr Zonendekaden\,**).]}\end{center}
\noindent\resizebox{\textwidth}{!}{%
%
} & & & [$\dagger$)] & & & \\
\textbf{I} & \textbf{1---3} & & \textit{[10---390]} & {\boldmath$272^0\,36'\,26''$} & {\boldmath$+33^0\,10'\,34''$} & 9.96556 & [30] & 26.22765 & [$1\overset{\prime\prime}{.}33$---$0\overset{\prime\prime}{.}08$\SourceUncertain{6}{6 (the digit is cut off at the edge of the scan)}\\
\cline{1-2}\cline{4-10}
 & \textbf{1---3} & {\boldmath$66^0\,15'$} & \textit{[1---104} & {\boldmath$228^0\,19'\,12''$} & {\boldmath$+61^0\,43'\,17''$} & 9.69462 & [30 & 25.36840 & [$5\overset{\prime\prime}{.}13$---$0\overset{\prime\prime}{.}39$\SourceUncertain{3}{3, 5 or 8 (the digit is cut off at the edge of the scan)}\\
\textbf{II} & \textbf{4---6} & & \textit{111---264} & {\boldmath$271\;\;35\;\;47$} & {\boldmath$+50\;\;36\;\;\phantom{0}8$} & 9.66745 & 30 & 26.79923 & 0.375---0.20\SourceUncertain{3}{3, 5 or 8 (the digit is cut off at the edge of the scan)}\\
 & \textbf{7---9} & & \textit{268---388]} & {\boldmath$269\;\;\phantom{0}0\;\;51$} & {\boldmath$+\phantom{0}3\;\;31\;\;52$} & 9.79449 & 30] & 24.95689 & 0.201---0.09\SourceUncertain{6}{6 or 0 (the digit is cut off at the edge of the scan)}\\
\cline{1-2}\cline{4-10}
 & \textbf{1---3} & {\boldmath$43^0\,50'$} & \textit{[4---140} & {\boldmath$246^0\,32'\,38''$} & {\boldmath$+27^0\,49'\,44''$} & 9.84099 & [30 & 21.51334 & [$2\overset{\prime\prime}{.}25$---$0\overset{\prime\prime}{.}331$\\
\textbf{III} & \textbf{4---6} & & \textit{146---256} & {\boldmath$264\;\;\phantom{0}8\;\;35$} & {\boldmath$+11\;\;39\;\;17$} & 9.90770 & 30 & 16.91397 & 0.326---0.21\SourceUncertain{0}{0 or 6 (the digit is cut off at the edge of the scan)}\\
 & \textbf{7---9} & & \textit{258---389]} & {\boldmath$220\;\;42\;\;14$} & {\boldmath$+15\;\;55\;\;46$} & 9.61638 & 30] & 26.63454 & 0.208---0.087\\
\cline{1-2}\cline{4-10}
 & \textbf{1---3} & {\boldmath$23^0\,32'$} & \textit{[8---127} & {\boldmath$270^0\,\phantom{0}2'\,43''$} & {\boldmath$+25^0\,55'\,30''$} & 9\ 92727 & [30 & 11.06636 & [$1\overset{\prime\prime}{.}46$---$0\overset{\prime\prime}{.}35$\SourceUncertain{3}{3, 5 or 8 (the digit is cut off at the edge of the scan)}\\
\textbf{IV} & \textbf{4---6} & & \textit{129---244} & {\boldmath$235\;\;\phantom{0}3\;\;12$} & {\boldmath$+30\;\;\phantom{0}2\;\;\phantom{0}0$} & 9.83009 & 30 & 18.68435 & 0.349---0.21\SourceUncertain{5}{5, 3 or 8 (the digit is cut off at the edge of the scan)}\\
 & \textbf{7---9} & & \textit{245---378]} & {\boldmath$266\;\;35\;\;41$} & {\boldmath$+12\;\;29\;\;55$} & 9.83049 & 30] & 18.03830 & 0.218---0.106\\
\cline{1-2}\cline{4-10}
 & \textbf{1---3} & {\boldmath$11^0\,10'$} & \textit{[3---124} & {\boldmath$262^0\,16'\,24''$} & {\boldmath$+28^0\,29'\,34''$} & 9.87975 & [30 & 12.91385 & [$3\overset{\prime\prime}{.}75$---$0\overset{\prime\prime}{.}357$\\
\textbf{V} & \textbf{4---6} & & \textit{134---260} & {\boldmath$283\;\;29\;\;\phantom{0}1$} & {\boldmath$+21\;\;49\;\;35$} & 9.82548 & 30 & 17.83976 & 0.344---0.206\\
 & \textbf{7---9} & & \textit{262---385]} & {\boldmath$274\;\;39\;\;54$} & {\boldmath$+16\;\;38\;\;20$} & 9.85519 & 30] & 15.62881 & 0.206---0.095\\
 & & {\bfseries{\boldmath$0^0\;\,0'$}]} & \multicolumn{1}{l||}{\begin{tabular}{@{}l@{}}[parallakt.\\Äquator]\end{tabular}} & & & & & & \\
\hline\hline
\multicolumn{2}{c|}{\small [13]} & \small [14] & \multicolumn{1}{c||}{\small [15]} & \small [16] & \small [17] & \small [18] & \small [18a] & \small [19] & \multicolumn{1}{c}{\small [20]}\\
\hline\hline
\multicolumn{2}{c|}{} & \multicolumn{2}{c||}{[Apex oder Antiapex]} & & & & & & \\
\multicolumn{2}{c|}{\textbf{I}} & {\bfseries [{\boldmath$90^0\;\,0'$}---{\boldmath$66^0\,15'$}} & \textit{[10---390} & {\boldmath$272^0\,36'\,26''$} & {\boldmath$+33^0\,10'\,34''$} & 9.96556 & [30 & 26.22765 & [$1\overset{\prime\prime}{.}33$---$0\overset{\prime\prime}{.}086$\\
\multicolumn{2}{c|}{\textbf{II}} & {\bfseries{\boldmath$66^0\,15'$}---{\boldmath$43^0\,50'$}} & \textit{1---388} & {\boldmath$261\;\;16\;\;52$} & {\boldmath$+36\;\;26\;\;15$} & 9.68240 & 90 & 82.09454 & \phantom{[}5.13---0.096\\
\multicolumn{2}{c|}{\textbf{III}} & {\bfseries{\boldmath$43^0\,50'$}---{\boldmath$23^0\,32'$}} & \textit{4---389} & {\boldmath$249\;\;18\;\;46$} & {\boldmath$+21\;\;17\;\;43$} & 9.77736 & 90 & 69.96712 & \phantom{[}2.25---0.087\\
\multicolumn{2}{c|}{\textbf{IV}} & {\bfseries{\boldmath$23^0\,32'$}---{\boldmath$11^0\,10'$}} & \textit{8---378} & {\boldmath$258\;\;\phantom{0}2\;\;\phantom{0}3$} & {\boldmath$+24\;\;16\;\;54$} & 9.84801 & 90 & 49.94771 & \phantom{[}1.46---0.106\\
\multicolumn{2}{c|}{\textbf{V}} & {\bfseries{\boldmath$11^0\,10'$}--- {\boldmath$0^0\;\,0'$}} & \textit{3---385]} & {\boldmath$272\;\;38\;\;\phantom{0}8$} & {\boldmath$+23\;\;10\;\;42$}$\cdot$ & 9.84748 & 90] & 47.11967 & \phantom{[}3.75---0.095\\
\multicolumn{2}{c|}{} & \multicolumn{2}{c||}{[parallakt. Äquator]} & & & & & & \\
\hline
\multicolumn{2}{c|}{\textbf{I---V}} & [ganzer Himmel] & \textit{[1---390]} & {\boldmath$261^0\,31'\,15''$} & {\boldmath$+27^0\,20'\,16''$} & 9.80921 & [390] & 279.39482 & [$5\overset{\prime\prime}{.}13$---$0\overset{\prime\prime}{.}086$]\\
\multicolumn{2}{c|}{} & & & \multicolumn{2}{c|}{$\underbrace{\hspace{14em}}$} & & & & \\
\multicolumn{2}{c|}{} & & & \multicolumn{2}{c|}{[Endergebnis\,***)]} & & & & \\
\end{tabular}}

\noindent\rule{.25\textwidth}{.4pt}

{\footnotesize
[*) Berechnet mittels der Normalgleichungen (S. 478 unten) der \textsc{Gauss-Bravais-Airy}'schen Apexmethode aus den auf S. 478 zusammengestellten Gleichungskoeffizienten. Beispiel einer Eliminationsrechnung siehe S. 480.]

[**) Zoneneinteilung nach parallaktischen Zonen (»Klassen«) siehe S. 478, letzte Fußnote.]

[***) Dies das Endergebnis [63\,a] aus allen 390 Åboer Sternen auf Grund der auf Seite 480 abgedruckten Eliminationsrechnung nach der »\textsc{Gauss-Bravais-Airy}schen Methode« (S. 424 bzw. S. 478 u. 480). Über das \textit{frühere} Endergebnis [63] aus \textit{denselben} 390 Sternen nach \textit{derselben} Methode vgl. S. 444 unten bzw. S. 471 unten.]

[$\dagger$) Bezeichnet man den Mittelwert der \textit{linearen} »transversalen« (d. h. zum Visionsradius senkrechten), von der Sonne aus beobachteten Eigenbewegungen der jeweils zur Apexberechnung benutzten Fixsterne mit \(t\), so beträgt die errechnete \textit{lineare} Geschwindigkeit der \textit{Sonne} im Raum (Spalte [18] der Tabellen auf S. 469, 471, 477 und 479) \(=R\cdot t\).]
}
\clearpage\SourceLeaf{485}\HistoricalHead{480}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL C: BEMERKUNGEN.}
\begin{center}\textsf{\textbf{[14) Eliminationsrechnung zu \textsc{Gauss}' letzter Apexberechnung (390 Sterne).]}}\end{center}
\begin{center}[$\alpha$) \textit{Die Originalrechnung von \textsc{Gauss}*)\,**) nach der \textsc{Gauss}-\textsc{Bravais}-\textsc{Airy}schen Methode (S. 424):}]\end{center}
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}
\begin{adjustbox}{max width=\linewidth}
\end{adjustbox}
\end{center}
\begin{center}[$\beta$) \textit{Schlüssel zu obigem Rechenschema von \textsc{Gauss}:}]\end{center}
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}
\adjustbox{max width=\linewidth}{%
}
\end{center}
\begin{center}[$\gamma$) \textit{Formeln} [91] \textit{zu obigem Rechenschema von \textsc{Gauss}:}]\end{center}
\begin{center}\small
[91]\,$\left\{\adjustbox{max width=.9\linewidth}{%
\end{tabular}}\right.$
\end{center}
\noindent\rule{.3\textwidth}{.4pt}

\noindent\hspace*{\parindent}[*) Aufstellen der Normalgleichungen siehe S. 478.]

\noindent\hspace*{\parindent}[**) $(ac:b)$ berechnet \textsc{Gauss} als Produkt von $(a:\sqrt{b})$ und $(c:\sqrt{b})$,\\\hspace*{4em}$(cc:b)$ als Quadrat von $(c:\sqrt{b})$ usw. Die Bezeichnungen $a$, $b$, $c$, \ldots, $e_1$, $f_1$, $g_1$, $h_1$, $i_1$, $h_2$, $i_2$ stehen nicht bei \textsc{Gauss}. $m=$ Anzahl der Sterne (im Beispiel $m=390$).]

\noindent\hspace*{\parindent}[***) In $X$ geringfügige, durch Fettdruck hervorgehobene Rechenfehler.]
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{486}\HistoricalHead{481}{R}{BEMERKUNGEN.}\HistoricalFoot{XI1.}{61}
\vspace*{4\baselineskip}
\begin{center}\LARGE C) BEMERKUNGEN DES BEARBEITERS.\end{center}

Nach heutigem Sprachgebrauch versteht man unter »\textls[120]{Eigenbewegung}« (E.-B.) eines Sterns seine Relativbewegung gegen die Sonne; unter »\textls[120]{Pekuliarbewegung}« seine Relativbewegung gegen das zugrunde gelegte Koordinatensystem; unter »\textls[120]{Sonnenbewegung}« oder »\textls[120]{Bewegung des Sonnensystems}« die Relativbewegung der Sonne gegen dasselbe Koordinatensystem; und unter »\textls[120]{parallaktischer Bewegung}« eines Sterns diejenige Eigenbewegung, die er allein infolge der Sonnenbewegung, bei verschwindender Pekuliarbewegung, hätte. Dabei ist noch zu unterscheiden, ob man die »\textls[120]{lineare Bewegung im Raume}« meint oder deren Projektion auf die Sphäre, d.~h. auf eine zum Visionsradius senkrechte Projektionsebene (diese Projektion sei im Folgenden immer als die »\textls[120]{lineare transversale Bewegung}« bezeichnet), oder schließlich die »\textls[120]{anguläre Bewegung}« oder »\textls[120]{Winkelbewegung}«, d.~h. den Winkelbetrag der linearen transversalen Bewegung, gemessen von der Sonne aus.

»\textls[120]{Apexachse}« heißt derjenige Durchmesser der Himmelskugel, längs dessen sich die Sonne und das Sonnensystem bewegt; »\textls[120]{Apex}« und »\textls[120]{Antiapex}« heißen die Durchstoßpunkte der Apexachse mit der heliozentrischen Himmelskugel, und zwar ist die \textls[120]{Bewegung des Sonnensystems vom Antiapex zum Apex gerichtet}.

»\textls[120]{Apexdistanz}« und »\textls[120]{Antiapexdistanz}« eines Sterns ist der von der Sonne aus gemessene Winkelabstand des Sterns vom Apex bzw. vom Antiapex.

»\textls[120]{Parallaktischer Äquator}« heißt derjenige Großkreis am Himmel, dessen Ebene auf der Apexachse senkrecht steht, dessen Pole also der Antiapex und der Apex sind.

»\textls[120]{Parallaktische Breite}« eines Sterns ist der Winkelabstand des Sterns vom parallaktischen Äquator; sie ist der Komplementwinkel der Apexdistanz und wird zum Apex hin positiv oder nördlich, zum Antiapex hin negativ oder südlich gezählt.

»\textls[120]{\textsc{Bessel}scher Pol}«\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Eine \textls[120]{Liste} \textls[120]{\textsc{Bessel}scher Pole} siehe Seite 453, Spalte 6.}\endgroup{} eines Sterns ist einer der beiden Pole desjenigen Großkreises auf der heliozentrischen Himmelskugel, auf dem, von der Sonne aus beobachtet, die Eigenbewegung des Sterns vor sich geht; er wird im Einklang mit \textsc{Bessel} am deutlichsten durch folgende Schwimmerregel von H.~\textsc{Kobold}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{F. W. \textsc{Bessel} in seinen auf Seite 411 zitierten \textit{Fundamenta Astronomiae}; H. \textsc{Kobold}, \textit{Untersuchung der Eigenbewegungen des Auwers-Bradley-Katalogs nach der Besselschen Methode,} Nova Acta der kais. Leop.-Carol. deutschen Akademie der Naturforscher, Bd. 64, Nr. 5, S. 221. (Halle 1895.)}\endgroup{} definiert:

\noindent\makebox[3.5em][c]{(1)}\hspace{1.5em}$\left\{\parbox[c]{.82\textwidth}{\hspace*{\parindent}»Eine in der Richtung der Eigenbewegung mit dem Gesichte dem Mittelpunkte der Sphäre zugewandte schwimmende Figur zeigt mit ausgestreckter \textit{Linken} auf den \textsc{Bessel}schen Pol.«}\right.$

Als »\textls[120]{günstig}« oder »\textls[120]{ungünstig}« bezeichnet \textsc{Gauss} einen Fixstern, je nachdem ob sich der Fixstern, von der Sonne aus beobachtet, dem Antiapex oder dem Apex nähert. (Vgl. etwa S. 409, S. 417, S. 435, S. 437, S. 439, S. 451, S. 454 (letzte Fußnote), S. 465 (Fußnote). Statt »ungünstig« sagt man heute vielfach »\textls[120]{rückläufig}« oder »\textls[120]{retrograd}«.

Der »\textls[120]{Rang}« eines Sterns ist bei \textsc{Gauss} ein Maß für den Winkelbetrag seiner jährlichen Eigenbewegung im größten Kreis; in den beiden »\textls[120]{Ranglisten}« (S. 453—454 für 71 Sterne, S. 462—465 für
\clearpage\SourceLeaf{487}\HistoricalHead{482}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL C.}
\noindent 390 Sterne) nimmt daher der Fixstern 61 Cygni die erste Stelle ein. Die Rangliste der 390 Sterne zerlegt \textsc{Gauss} in 39 »\textls[120]{Dekaden}« (S.~442; S.~462---465), die im Weiteren als »\textls[120]{Rangdekaden}« bezeichnet werden sollen, zur Unterscheidung von den sogleich zu nennenden Zonendekaden. Je drei Rangdekaden bilden ein »\textls[120]{Dreißig}«.

Ein drittes Einteilungsprinzip für die Sterne ist bei \textsc{Gauss} die Apexdistanz oder deren Komplement, die »\textls[120]{parallaktische Breite}« der Sterne; durch acht Parallelkreise zum parallaktischen Äquator der heliozentrischen Himmelskugel, die \textsc{Gauss} sich in \(11^0\,10'\), \(23^0\,32'\), \(43^0\,50'\) und \(66^0\,15'\) nördlicher und \SourceUncertain{südlicher}{südlichcr} parallaktischer Breite gezogen denkt, und durch Zusammenfassung je zweier zum parallaktischen Äquator symmetrisch gelegener Himmelsstreifen zu \textit{einer} Zone erhält \textsc{Gauss} im Ganzen \textls[120]{fünf parallaktische Zonen} und nennt die in einer Zone liegenden Sterne eine »\textls[120]{Klasse}«. Längs des parallaktischen Äquators liegen die Sterne der Klasse V, in der Nähe des Apex oder des Antiapex die Sterne der Klasse I. Als Apex gilt dabei der Ort \(261^0\,51'\,7''+27^0\,5'\,52''\) im Äquinox 1792,5 (vgl. etwa S.~456 und S.~478, letzte Fußnote). Bei dieser Einteilung enthält dann Klasse I 30 Sterne, jede der übrigen vier Klassen aber je 90 der 390 Åboer Sterne. Innerhalb jeder Klasse ordnet \textsc{Gauss} die Sterne wieder nach ihrem aus der Rangliste, S.~462---465, ersichtlichen Rang und fasst sie wiederum in Dekaden zusammen, die im Weiteren »\textls[120]{Zonendekaden}« genannt werden sollen. Je drei Zonendekaden bilden wieder ein »\textls[120]{Dreißig}«.

Es erwies sich als nötig, in ausgedehntem Maße \textls[120]{auf nachgaußsche Arbeiten Bezug} zu nehmen, weil \textsc{Gauss} die beiden Methoden, die wir heute als Methoden von \textsc{Bravais} und \textsc{Airy} bzw. von (»\textsc{Bessel}«,) \textsc{Kobold} und \textsc{Harzer} zubezeichnen pflegen, schon im Januar 1822 besessen (vgl. Gleichung [34], S.~424 u. S.~416---418) und die letztere 1822 (vgl. Gleichung [27], S.~418), die erstere 1838 (S.~442---443) zu umfangreichen Apexberechnungen benutzt hat, ohne etwas darüber zu veröffentlichen. Es erscheint demnach berechtigt, in der Benennung der Methoden zum Ausdruck zu bringen, dass, historisch betrachtet, \textsc{Bravais} und \textsc{Airy}, \textsc{Kobold} und \textsc{Harzer} selbständige Wiedererfinder dieser beiden schon von \textsc{Gauss} angewandten Methoden zur Apexberechnung gewesen sind. Dementsprechend werden hier für diese beiden modernen Methoden der Apexberechnung die Benennungen »\textls[120]{\textsc{Gauss}-\textsc{Bravais}-\textsc{Airy}sche Apexmethode}« und »\textls[120]{\textsc{Gauss}-\textsc{Kobold}-\textsc{Harzer}sche Hauptträgheitsachsenmethode}« benutzt.

\begin{center}\rule{7em}{0.4pt}\end{center}

\begin{center}\textls[120]{Bemerkungen zu \textsc{Gauss}' Brief an \textsc{Olbers} vom 18. Dezember 1821} (S.~408).\end{center}

\textsc{Gauss} erwähnt zunächst seine (leider verloren gegangenen) Vorarbeiten über den Apex aus dem Jahr 1819.

An die Spitze stellt er als Leitmotiv das \textls[120]{\textsc{Airy}sche Postulat} (Variationsprinzip): »Der Apex (richtiger gesagt: das Koordinatensystem) soll so gewählt werden, dass von den beobachteten E.-B. möglichst viel durch die Sonnenbewegung wegerklärt wird, oder: »Die Quadratsumme der Pekuliarbewegungen der Sterne soll ein Minimum werden«. In dieser Fassung genügt das \textsc{Airy}sche Postulat freilich noch nicht; es müssen vielmehr noch Festsetzungen hinzutreten:

a) darüber, ob das Prinzip auf die \textls[120]{linearen} Bewegungen im Raum angewandt werden soll oder auf die \textls[120]{linearen transversalen} Bewegungen oder auf die \textls[120]{angulären} Bewegungen oder schließlich auf gewisse trigonometrische \textls[120]{Funktionen} der letzteren;

b) über die \textls[120]{Abstände der Gestirne} von der Sonne. Denn die Pekuliarbewegung ist gleich der E.-B. abzüglich der parallaktischen Bewegung. Die beiden letzteren sind aber an sich nicht kommensurabel; die E.-B. ist von vornherein nur als Winkelgröße, die parallaktische Bewegung aber als Streckengröße gegeben. Man braucht also den Abstand der Sterne, um entweder die E.-B. in lineares Maß oder die parallaktische Bewegung in Winkelmaß umzurechnen.
\clearpage\SourceLeaf{488}\HistoricalHead{483}{R}{BEMERKUNGEN.}\HistoricalFoot{}{61*}
In seinen nächsten Briefen an \textsc{Olbers} sucht \textsc{Gauss} auf diese Fragestellungen a) und b) diejenige Antwort zu finden, zu der sein logisches Gewissen Ja sagen kann. Erst am 29. Januar 1822 erreicht er dieses Ziel; im ersten Brief sehen wir nur einen ersten Vorstoß, eine erste Apexdefinition (unten Anm. 4): Sie betrifft die angulären Bewegungen; über die Abstände der Sterne wird so verfügt, dass die transversale Pekuliarbewegung auf der transversalen parallaktischen Bewegung senkrecht steht, also möglichst klein ausfällt. Der Richtungs\textls[120]{sinn} der E.-B. wird bei dieser Definition gar nicht verwendet: \textsc{Gauss} schließt darum die »\textls[120]{retrograden Sterne}« aus, d.\,h. diejenigen, die sich dem Apex anstatt dem Antiapex nähern. Es ist eine Sackgasse, die er selbst als »unreifes Geschwätz« bezeichnet und für die er die entsprechenden Rechenformeln daher gar nicht erst aufstellt.

\begin{center}\textls[120]{Einzelanmerkungen.}\end{center}

1) \textls[120]{Diese Preisfrage der Göttinger Sozietät} der Wissenschaften, S. 405, Gött. Gel. Anz. 194. Stück, 4. Dezember 1819, wurde im nächsten Jahr wiederholt, hat aber keinen Bearbeiter gefunden. Vgl. \textsc{Gauss}' Briefe an \textsc{Olbers} und \textsc{Argelander} vom 22. Januar 1822, 16. Februar 1838.

2) \textsc{Airy}sches Postulat, s. oben.

3) \textsc{Gauss} stellt hier also von vornherein die Schwierigkeiten in den Vordergrund, die gerade die retrograden Sterne bei der Herausarbeitung einer grundsätzlich befriedigenden Definition des Apex der Sonnenbewegung bereiten.

4) \textsc{Gauss}' \textls[120]{erste Apexdefinition} lässt sich also etwa so formulieren: Die über sämtliche nichtretrograden Sterne erstreckte Quadratsumme ihrer zum Großkreis (Stern-Antiapex) senkrechten E.-B.-Komponenten an der Sphäre soll ein Minimum sein. Die am stärksten bewegten Sterne, wie 61 Cygni, erhalten hier also das größte Gewicht (vgl. jedoch Anm. 8). Über sechs weitere Apexdefinitionen von \textsc{Gauss} vgl. die Anm. 10, 20, 21, 26 und 31.

5) Zu seinen \textls[120]{endgültigen Formeln für die Apexberechnung} gelangt \textsc{Gauss} in seinen Briefen an \textsc{Olbers} vom 15. Januar 1822 (Formeln von \textsc{Kobold-Harzer}) und vom 29. Januar 1822 (Formeln von \textsc{Airy}). Später, als er nach langer Pause 1837 seine Untersuchungen wieder aufnimmt, rechnet er nur noch nach den \textsc{Airy}schen Formeln, nachdem eine graphisch-abzählende Kontrollmethode (Anm. 34) zugunsten der \textsc{Airy}schen Methode entschieden hatte.

6) Diesem Grundsatz, man müsse die \textls[120]{retrograden Sterne erst durch sukzessive Näherung heraussuchen}, um sie dann bei der endgültigen Apexberechnung auszuschließen, bleibt \textsc{Gauss} auch später bei allen Anwendungen der »\textsc{Kobold-Harzer}schen Formeln« treu, während er umgekehrt in die »\textsc{Airy}schen Formeln« \textls[120]{alle} beobachteten Eigenbewegungssterne ausnahmslos eingehen lässt.

7) \textsc{Olbers} holt in seinem Brief an \textsc{Gauss} vom 29. Dezember 1821 die von \textsc{Gauss} vermissten näheren Angaben über seine (\textsc{Olbers}') Apexmethode nach.

7 a) Siehe die Ableitung in der Anmerkung 9 a).

7 b) Siehe die Bestätigung in der Anmerkung 9 a).

8) Man beachte \textsc{Gauss}' Standpunktwechsel um die Jahreswende 1821/22. Am 18. Dezember 1821 hält er es für ein noch nicht vermeidbares Übel, zur Apexdefinition außer den Richtungen auch die Größenbeträge der an der Sphäre beobachteten E.-B. mit heranzuziehen; vom 15. Januar 1822 an nimmt er hingegen \textls[120]{als Bestimmungsstücke für alle seine Apexdefinitionen} ausnahmslos \textls[120]{nur noch die Richtungen} (Positionswinkel) der beobachteten Eigenbewegungen, nicht mehr Größenbeträge. Auf die Gefahr, dass beim \textls[120]{Vorhandensein systematischer Katalogfehler} der benutzten Sternkataloge die beobachteten Eigenbewegungen den aus ihnen errechneten Apex der Sonne umso stärker verfälschen müssen, je kleiner ihr Betrag ist, kommt \textsc{Gauss} in seinem Brief an \textsc{Olbers} vom 5. April 1838 zu sprechen, wo er die
\clearpage\SourceLeaf{489}\HistoricalHead{484}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL C.}
\noindent Sterne nach abnehmendem Betrag ihrer E.-B. in Gruppen (Dekaden usw.) ordnet und auf jede Gruppe für sich die \textsc{Airy}sche Methode anwendet.

\begin{center}\rule{.18\textwidth}{.4pt}\end{center}

\begin{center}\textls[120]{Bemerkungen zu \textsc{Olbers}' Brief an \textsc{Bessel} vom 24. Dezember 1821 und zu \textsc{Olbers}' Brief an \textsc{Gauss} vom 29. Dezember 1821.}\end{center}

\textsc{Olbers}' Briefe an \textsc{Bessel} und an \textsc{Gauss} vom 24. und 29. Dezember 1821 (Brieftexte siehe Seite 411 und 413) decken sich inhaltlich zum großen Teil; in den Einzelangaben zeigen sich geringfügige Abweichungen, zum Beispiel:

\begin{center}
\adjustbox{max width=\linewidth}{\begin{tabular}{l|c|c}
\hline\hline
 & im Brief an \textsc{Bessel} & im Brief an \textsc{Gauss}\\
\hline\hline
der Koeffizient von \(P\) in der Gleichung für \(\Sigma\varepsilon'\) . . . . & 174,6\textbf{3}3 & 174,6\textbf{5}3\\
\hline
\(\left.\begin{tabular}{@{}l@{}}der Apex nach der Formel\\ \(\Sigma\varepsilon=\Sigma\varepsilon'=0\) berechnet\end{tabular}\right\}\) . . . . . . . . . . . . \(A\) & \(276^0\,23'\) & \(276^0\,23{}^{1}\!/{}_{2}\)\\
die Grenzwerte für \(D\) . . . . . . . . . . . . . . \(\left\{\vphantom{\begin{tabular}{@{}c@{}}1\\1\end{tabular}}\right.\) & \begin{tabular}{@{}c@{}}\(17^0\,3\)\textbf{7}\('\)\\ \(13^0\,26'\)\end{tabular} & \begin{tabular}{@{}c@{}}\(17^0\,3\)\textbf{6}\({}^{1}\!/{}_{2}\)\\ \(13^0\,26{}^{1}\!/{}_{2}\)\end{tabular}\\
\hline
\(\left.\begin{tabular}{@{}l@{}}der Apex nach der Methode der\\ kleinsten Quadrate berechnet\end{tabular}\right\}\) . . . . . . . \(\left\{\begin{tabular}{@{}l@{}}\(A\)\\ \(D\)\end{tabular}\right.\) & \begin{tabular}{@{}c@{}}\(269^0\,23'\)\\ \(68^0\,\)\textbf{40}\(\boldsymbol{'}\)\end{tabular} & \begin{tabular}{@{}c@{}}\(269^0\,23'\,\)\,\textbf{8}\(\boldsymbol{''}\)\\ \(68^0\,\)\textbf{39}\(\boldsymbol{'}\)\,\textbf{56}\(\boldsymbol{''}\)\end{tabular}\\
\end{tabular}}
\end{center}

\begin{center}\textls[120]{Einzelanmerkungen.}\end{center}

9) \textsc{Olbers} zitiert \textsc{Nicol. Cacciatore}, den Gehilfen und späteren Nachfolger \textsc{Piazzis} in Palermo. Das Zitat bezieht sich wohl auf eine Stelle auf der 5. Vorwortseite von J. \textsc{Piazzis} Sternkatalog: \textit{Praecipuarum stellarum inerrantium positiones mediae ineunte saeculo XIX ex observationibus habitis in specula Panormitana 1792---1813,} Panormi 1814.

Unter d Eridani, S. 413, ist hier wohl der Stern »KEID« \(=\) \SourceUncertain{o}{0}\textsuperscript{2} Eridani \(=\) Piazzi IV\textsuperscript{h} 29 zu verstehen.

Der Stern mit halbem Gewicht, S. 413, soll vermutlich nicht c Eridani sein, wie in der Urschrift des Briefes steht, sondern e Eridani \(=\) Piazzi III\textsuperscript{h} 47, den \textsc{Cacciatore} a. a. O. ebenfalls benutzt.

9 a) \textls[120]{Herleitung der \textsc{Olbers}schen Apexformel:}

Es sei etwa mit \(V\) die lineare Eigengeschwindigkeit der Sonne, mit \(-X\), \(-Y\), \(-Z\) die kartesischen Komponenten von \(V\) bezeichnet. Dann ist
\[
\left.\begin{aligned}
-X&=V.\cos.D.\cos A\\
-Y&=V.\cos.D.\sin A\\
-Z&=V.\sin D
\end{aligned}\quad\right\}
\begin{tabular}{c}wenn \(A\) und \(D\)\\ Rektaszension und Deklination\\ des Apex bedeuten.\end{tabular}
\]
\noindent\textsc{Olbers} setzt
\[
\frac{X}{Z}=P=\operatorname{cotang}D.\cos A\quad\text{und}\quad\frac{Y}{Z}=Q=\operatorname{cotang}D.\sin A.
\]

Die lineare parallaktische Bewegung eines Sterns \((\alpha,\delta)\) beträgt im Parallel
\[
-\sin\alpha.X+\cos\alpha.Y,
\]
\noindent in Deklination
\[
-\sin\delta.\cos\alpha.X-\sin\delta.\sin\alpha.Y+\cos\delta.Z.
\]
\clearpage\SourceLeaf{490}\HistoricalHead{485}{R}{BEMERKUNGEN.}
\noindent\textsc{Olbers} bezeichnet ferner die anguläre Pekuliarbewegung des Sterns \((\alpha,\delta)\) im Parallel mit \(m\), in Deklination mit \(n\), und die anguläre beobachtete E. B. des Sterns \((\alpha,\delta)\) im Parallel mit \(d\alpha\,.\,\cos\delta\), in Deklination mit \(d\delta\), folglich die anguläre parallaktische Bewegung des Sterns \((\alpha,\delta)\) im Parallel mit \(d\alpha\,.\,\cos\delta-m\), in Deklination mit \(d\delta-n\). Bezeichnet man etwa mit \(\pi\) den Positionswinkel der parallaktischen Bewegung des Sterns \((\alpha,\delta)\) an der Sphäre, in üblicher Weise gezählt von Nord über Ost usw., so ergibt sich das eine Mal
\[
\mathrm{tang}\,\pi=\frac{d\alpha\,.\,\cos\delta-m}{d\delta-n},
\]
\noindent das andere Mal
\[
\mathrm{tang}\,\pi=\frac{-\sin\alpha\,.\,P+\cos\alpha\,.\,Q}{-\sin\delta\,.\,\cos\alpha\,.\,P-\sin\delta\,.\,\sin\alpha\,.\,Q+\cos\delta};
\]
\noindent durch Gleichsetzen dieser beiden Quotienten erhält man die von \textsc{Olbers} angegebene Gleichung.

Es ist nun auch leicht, die von \textsc{Gauss} in seinem Brief an \textsc{Olbers} vom 18. Dezember 1821 (siehe oben S. 410) geäußerte Vermutung, dass die von \textsc{Olbers} mit \(\varepsilon\) bezeichnete rechte Seite der \textsc{Olbers}schen Apexgleichung die folgende anschauliche Bedeutung habe:
\[
\varepsilon=\frac{\sin\Delta}{\sin D}\cdot P'Q,
\]
\noindent als richtig zu bestätigen. Hier soll \(P'Q\) diejenige Komponente der beobachteten Eigenbewegung (also auch der angulären Pekuliarbewegung) bedeuten, die zu der durch Sonne, Antiapex und Stern gelegten Ebene senkrecht steht; ferner soll \(\Delta\) die Antiapexdistanz des Sterns und \(D\) die Deklination des Apex sein.

Schreibt man nämlich die oben angegebenen Ausdrücke für die lineare parallaktische Bewegung und die anguläre Pekuliarbewegung in Gestalt des folgenden Schemas
\begin{center}\small
\adjustbox{max width=\linewidth}{\begin{tabular}{@{}p{3.6cm}||c|c||c@{}}
\multicolumn{1}{@{}l}{} & \multicolumn{1}{c}{im Parallel} & \multicolumn{1}{c}{in Deklination} & \multicolumn{1}{c@{}}{Gesamt}\\ \cline{2-3}\noalign{\vskip\doublerulesep}\cline{2-3}
\raggedright\hangindent=1.5em\hangafter=1 lineare transversale parallaktische Bewegung & \(-\sin\alpha\,.\,X+\cos\alpha\,.\,Y\) & \(-\sin\delta\,.\,\cos\alpha\,.\,X-\sin\delta\,.\,\sin\alpha\,.\,Y+\cos\delta\,.\,Z\) & \(V.\,\sin\Delta\)\\ \hline
\raggedright\hangindent=1.5em\hangafter=1 anguläre transversale Pekuliarbewegung & \(m\) & \(n\) & \\ \cline{2-3}\noalign{\vskip\doublerulesep}\cline{2-3}
\end{tabular}}
\end{center}
\noindent so ergibt sich durch Vergleich mit \textsc{Olbers}' Ausdruck für \(\varepsilon\) unmittelbar, dass die Determinante dieses umrahmten Schemas den Wert \(Z\,.\,\varepsilon\) hat. Die Determinante ihrerseits ist — bis auf das Vorzeichen — gleich dem Flächeninhalt des auf der Himmelskugel von der linearen parallaktischen Transversalbewegung und der angulären transversalen Pekuliarbewegung gebildeten Parallelogramms. In diesem Parallelogramm ist die zum Antiapex gerichtete Grundlinie gleich \(V.\,\sin\Delta\), die Höhe gleich \(P'Q\). Es ist daher — immer abgesehen vom Vorzeichen —
\[
\varepsilon=\frac{\text{Determinante}}{Z}=\pm\frac{V.\,\sin\Delta\,.\,P'Q}{-V.\,\sin D}=\mp\frac{\sin\Delta}{\sin D}\cdot P'Q,
\]
\noindent was zu beweisen war.

Das Vorzeichen von \(\varepsilon\) richtet sich danach, ob der Positionswinkel der beobachteten E. B., vermindert um den Positionswinkel der parallaktischen Bewegung des Sterns, im einzelnen Fall zwischen 0 und 180 oder zwischen 180 und 360 Grad liegt.

\textsc{Gauss} hatte ferner in seinem Brief an \textsc{Olbers} vom 18. Dezember 1821 die Vermutung geäußert, dass die Anwendung der Methode der kleinsten Quadrate auf die \textsc{Olbers}sche Gleichung »»ein größeres \(D\) ungerechterweise begünstige«« (weil nämlich \(\sin D\) im Nenner von \(\varepsilon\) auftritt); auch diese Vermutung wird nun durch \textsc{Olbers}' Ergebnis
\[
D=+\,68^0\,39'\,56''
\]
\noindent für die Deklination des Apex in überraschendem Maße bestätigt.
\begin{center}\rule{4cm}{0.4pt}\end{center}
\clearpage\SourceLeaf{491}\HistoricalHead{486}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL C.}
\begin{center}\textls[120]{Bemerkungen zu \textsc{Gauss}' Brief an \textsc{Olbers} vom 15. Januar 1822} (S. 416).\end{center}
\textsc{Gauss} stellt in diesem zweiten Brief ein neues \textls[120]{Variationsprinzip} für den Apex, nämlich dasjenige \textls[120]{von Herrn \textsc{Kobold}} (siehe das Zitat auf S. 417 sowie die folgende Anm. 10) und gelangt sogleich zu den \textsc{Kobold}schen Apexformeln in der \textls[120]{\textsc{Harzer}schen Fassung}. Er befindet sich hier also auf dem Niveau von 1893. Rechnerisch läuft die Methode darauf hinaus, die Hauptträgheitsachsen des Systems der \textsc{Bessel}schen Pole (Anm. 10---11) zu berechnen. \textsc{Gauss} selbst nennt diese \textls[120]{Hauptträgheitsachsenmethode} später seine »\textls[120]{erste Methode}«. Er erhält mit ihr bemerkenswerterweise, genau wie \textsc{Kobold}, einen dicht am Äquator gelegenen Apex. Aber auch das \textsc{Kobold}sche Variationsprinzip ignoriert den Richtungs\textls[120]{sinn} der einzelnen Eigenbewegungen (\textsc{Kobold} 1893); auch diesmal greift \textsc{Gauss} daher wieder zu dem Gewaltmittel, die widerspenstigen retrograden Sterne einfach auszuschließen. Aber im nächsten Brief bereut er es schon.

Dann folgt ein theoretischer Abstecher: \textsc{Gauss} gibt eine Formel an (ohne Beweis), die es gestatten soll, aus der Häufigkeit retrograder Eigenbewegungen bereits einen Rückschluss auf den Betrag der Sonnenbewegung, gemessen an der durchschnittlichen Pekuliargeschwindigkeit der Sterne, zu ziehen. Der Beweis wird in Anm. 15 gegeben.

Der Schlusssatz, der das \textsc{Kobold}sche Prinzip anscheinend in Beziehung zum \textsc{Airy}schen Prinzip setzen soll, bedarf noch der Aufklärung.

\begin{center}\textls[120]{Einzelanmerkungen.}\end{center}
10) \textls[120]{\textsc{Gauss} zweite Definition des Antiapex} \(P\) lautet demnach (Figur 3, S. 417):

\par\noindent\makebox[0pt][l]{\hspace*{2em}(2)}\hfill\(\Sigma(\sin PT)^2=\text{Minimum},\)\hfill\null\par
\noindent wobei die Summe wieder nur über alle nichtretrograden Sterne erstreckt werden soll. Sie bedeutet, dass eine der drei \textls[120]{Hauptträgheitsachsen des Systems der \textsc{Bessel}schen Pole aller nichtretrograden Sterne} auf den Apex zeigt. Unter dem »\textsc{Bessel}schen Pol« \((a,\ d)\) eines Sterns wird dabei im Anschluss an F. W. \textsc{Bessel} (\textit{Fundamenta Astronomiae} pro anno 1755 deducta ex observationibus . . . \textsc{James Bradley} . . 1750---1762 institutis, Regiomonti 1818, Seite 310) derjenige Pol des Großkreises der beobachteten Eigenbewegung eines Sterns an der Sphäre verstanden, von dem aus gesehen die beobachtete E.-B. des Sterns von rechts nach links verläuft. \textsc{Bessel} hat a. a. O. für 71 Sterne \((\alpha,\ \delta)\) aus deren beobachteten E.-B. \(\Delta\alpha,\ \Delta\delta\) deren \textsc{Bessel}sche Pole \((a,\ d)\) nach folgenden Formeln berechnet:

\par\noindent\begin{tabular*}{\linewidth}{@{\hspace*{2em}}l@{\extracolsep{\fill}}c@{\extracolsep{\fill}}r@{}}
(3) & $\left\{\begin{array}{r@{\;=\;}l}\Delta\delta & \Delta s\,.\cos\psi\\ \cos\delta\,.\,\Delta\alpha & \Delta s\,.\sin\psi\end{array}\right.$ & \\
\cline{2-2}
(4) & $\left\{\begin{array}{r@{\;=\;}l}\sin d & \cos\delta\,.\sin\psi\\ \mathit{cos}\,(\alpha-a) & -\mathrm{tang}\,\delta\,.\,\mathrm{tang}\,d.\end{array}\right.$ & \\
\end{tabular*}\par
\noindent Vgl. hierzu die Tabelle der \textsc{Bessel}schen Sterne und ihrer Pole S. 453---454 und Anm. 12.

Sieht man davon ab, dass \textsc{Gauss} die Summe (2) grundsätzlich nur über die (erst durch wiederholte Näherung zu ermittelnden) nichtretrograden Sterne erstreckt wissen will, so erkennt man seine zweite Apexdefinition als gleichbedeutend mit der \textls[120]{Apexdefinition von \textsc{Kobold} und \textsc{Harzer}}, vgl. besonders E. \textsc{Anding}, \textit{Kritische Untersuchung über die Bewegung der Sonne durch den Weltraum}, I, München 1901, Seite 44. \textsc{Anding}, a. a. O. S. 45, macht auch auf die Verwandtschaft dieser (\textsc{Gauss}-)\textsc{Kobold}-\textsc{Harzer}schen Definition des Apex,

\par\noindent\makebox[0pt][l]{\hspace*{2em}(5)}\hfill\(\Sigma(\sin PT)^2=\text{Minimum},\)\hfill\null\par
\noindent mit der \textls[120]{Definition \textsc{Argelander}s} von 1837, nämlich

\par\noindent\makebox[0pt][l]{\hspace*{2em}6)}\hfill\(\Sigma(\Delta\psi'\,.\sin\chi_0)^2=\text{Minimum}\)\hfill\null
\clearpage\SourceLeaf{492}\HistoricalHead{487}{R}{BEMERKUNGEN.}
\noindent aufmerksam (\(\chi_0=SP=\) Distanz des Sterns \(S\) vom Antiapex \(P\), Figur 3, S. 417), aus der man die \textsc{Gauss}-\textsc{Kobold}sche Definition erhält, wenn man den Positionswinkel \(\Delta\psi'=\sphericalangle\, TSP\) der beobachteten E.-B. eines Sterns an der Sphäre, bezogen auf die Richtung seiner parallaktischen Bewegung, durch seinen Sinus ersetzt.

In seinen Briefen an \textsc{Olbers} vom 22. und \SourceUncertain{29}{2?}. Januar 1822 sucht \textsc{Gauss} seine zweite Definition des Apex durch \textls[120]{Mitberücksichtigung der retrograden} Sterne zu verfeinern, ohne diesen jedoch Gleichberechtigung mit den nichtretrograden Sternen zuzugestehen.

Über \textls[120]{\textsc{Argelanders} Arbeit} urteilt \textsc{Gauss} in seinem Brief vom 16. Februar 1838 an \textsc{Argelander} höflich, in dem vom 5. April 1838 an \textsc{Olbers} jedoch recht abfällig. Diese Kritik betrifft allerdings wohl nicht \textsc{Argelanders} Methode, sondern nur die mangelnde Sorgfalt ihrer Durchführung.

11) \textsc{Gauss} Werke, Bd. III, S. 331--355 (Determinatio attractionis).

Für seine \textls[120]{Hauptträgheitsachsenmethode} (»\textls[120]{erste Methode}«) zur Ermittlung des Apex benutzt \textsc{Gauss} --- wie sich aus seinen nachgelassenen Papieren, insbesondere aus einer Belegstelle in Handbuch Bf (Nr. 21), S. 41--42, vgl. Anm. 13) rekonstruieren ließ, genau \textls[120]{dasselbe Formelschema wie} P. \textls[120]{\textsc{Harzer}} i.~J. 1893, vgl. zu Letzterem Astron. Nachr. Bd. 133 (1893), Nr. 3173, S. 81, oder E. \textsc{Anding} \textit{Kritische Untersuchungen} . . . (vgl. Anm. 10) (1901), Seite 41. \textsc{Gauss} wie \textsc{Harzer} berechnet eine der drei reellen Wurzeln \(\lambda\) der kubischen Gleichung
\begin{flalign*}
\text{(7)}\qquad && \left|\begin{array}{lll}
\Sigma xx-\lambda & \Sigma xy & \Sigma xz\\
\Sigma xy & \Sigma yy-\lambda & \Sigma yz\\
\Sigma xz & \Sigma yz & \Sigma zz-\lambda
\end{array}\right|=0 &&
\end{flalign*}
\noindent und löst dann die linearen homogenen Gleichungen
\begin{flalign*}
\text{(8)}\qquad && \left\{\begin{aligned}
X.\Sigma xx+Y.\Sigma xy+Z.\Sigma xz &= X.\lambda\\
X.\Sigma xy+Y.\Sigma yy+Z.\Sigma yz &= Y.\lambda\\
X.\Sigma xz+Y.\Sigma yz+Z.\Sigma zz &= Z.\lambda
\end{aligned}\right. &&
\end{flalign*}
\noindent nach \(X\), \(Y\), \(Z\) auf. Hier bedeuten auf der zum Beobachter (zur Sonne) konzentrischen Einheitskugel
\begin{flalign*}
\text{(9)}\qquad && X=\cos D\,.\cos A,\quad Y=\cos D\,.\sin A,\quad Z=\sin D &&
\end{flalign*}
\noindent die rechtwinkligen kartesischen Koordinaten des gesuchten Antiapex (\(A\), \(D\)) und
\begin{flalign*}
\text{(10)}\qquad && x=\cos d\,.\cos a,\quad y=\sin d\,.\sin a,\quad z=\sin d &&
\end{flalign*}
\noindent die rechtwinkligen kartesischen Koordinaten des in Anm. 10 definierten »\textsc{Bessel}schen Pols« (\(a\), \(d\)) eines Sterns.

Das grundsätzlich Besondere ist hier wieder, dass \textsc{Gauss} die Summe nur über die nichtretrograden Sterne erstreckt haben will. Wir sehen ihn daher das angegebene Rechenschema in \textls[120]{wiederholten Näherungen} anwenden (vgl. Anm. 13), jeweils unter Ausschluss der in Bezug auf den zuletzt errechneten Antiapex retrograden Sterne.

12) \textsc{Gauss} ordnet die 71 \textsc{Bessel}schen E.-B.-Sterne, d.~h. diejenigen Sterne, die \textsc{Bessel} in seinen \textit{Fundamenta Astronomiae} (a.~a.~O. Anm. 10) S. 310 zusammengestellt hat, nach abnehmendem Betrag der beobachteten Eigenbewegung um. Über den Zweck dieser Umgruppierung äußerst er sich hier nicht; vermutlich geschieht sie hier aus denselben Erwägungen, denen er in seinem Brief an \textsc{Olbers} vom 5. April 1838 Ausdruck gibt. Die im Nachlass vorhandene Liste ist auf S. 453--454 abgedruckt, wobei die Spalten 3--9 vom Bearbeiter hinzugefügt sind. Spalte 1 gibt die laufende Nummer an, unter der \textsc{Gauss} selbst den in Spalte 2 genannten Stern führt; die Spalten 3 bis 6 sind \textsc{Bessels} \textit{Fund. Astr.} entnommen, und zwar: die Spalten 3 und 4, die die laufende Nr. bei \textsc{Bradley} sowie die Koordinatendifferenzen (\textsc{Piazzi} minus \textsc{Bradley} nach
\clearpage\SourceLeaf{493}\HistoricalHead{488}{L}{BEWEGUNG DES SONNENSYSTEMS.\quad TEIL C.}
\noindent \textsc{Bessels} Berechnung) angeben, den Seiten 138 bis 281 des genannten Werks; die Spalten 5 und 6 dagegen (45-facher Betrag der jährlichen E.-B. sowie Rektaszension \(a\) und Deklination \(d\) des in Anmerkung 10 definierten »\textsc{Bessel}schen Pols« des Sterns im Äquinoktium 1777,5) ebenfalls nach \textsc{Bessels} Rechnung aus Seite 310 der \textit{Fund. Astronomiae.} Als 8. und 9. Spalte ist außerdem jedem Stern seine Nummer in den Katalogen von \textsc{Argelander} und \textsc{Boss} beigefügt (560 \textit{stellarum fixarum positiones mediae ineunte anno} 1830 ex observationibus \textls[120]{Aboae} habitis deduxit . . . \textsc{Fredr. Guil. Aug. Argelander}, Helsingforsiae 1835 und \textit{Preliminary General Catalogue of 6166 stars for the epoch} 1900 . . ., prepared . . . by \textsc{Lewis Boss}, Washington 1910).

13) Wie sich aus \textsc{Gauss}' Briefen vom 15. und 22.—23. Januar 1822 ergibt, rechnet er nach seiner »Ersten Methode« (\textsc{Kobold-Harzers} \textls[120]{Hauptträgheitsachsen-Methode}) drei sukzessive \textls[120]{Näherungen}, über deren Ergebnisse sich nur noch Folgendes aus dem Nachlass feststellen lässt:

\begin{center}
\adjustbox{max width=\linewidth}{\begin{tabular}{l|c|c|c}
\hline\hline
Näherung & \begin{tabular}[c]{@{}c@{}}Anzahl der\\benutzten Sterne\end{tabular} & Apex & \begin{tabular}[c]{@{}c@{}}Anzahl der in Bezug auf den nebenstehenden\\Apex retrograden Sterne\end{tabular}\\
\hline\hline
Erste & 70 & \(259^0\,40'\quad -3^0\,49'\) & 23 von 71 Sternen\\
\hline
Zweite & 49 \begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup & \(261^0\,21'\,51''\quad -1^0\,24'\,30''\) & ?\\
\hline
Dritte & 59 \begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup & ?\qquad\qquad\quad ? & ?\\
\end{tabular}}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{*)}\addtocounter{footnote}{-1}\footnotetext{\(71-23+1=49\) Sterne, da \textsc{Gauss} den Stern No. 64 (5 Serpentis) erst nachträglich als retrograd erkannt hat; die 23 retrograden Sterne sind in der Tabelle S. 453, 454 mit \(R\) gekennzeichnet.}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{**)}\addtocounter{footnote}{1}\footnotetext{\(71-12=59\) Sterne. Ausgeschlossen sind zwölf in Bezug auf den Apex \(266^0\,18'+34^0\,48'\) retrograde Sterne, ein dreizehnter wurde übersehen, vgl. Anm. 23.}\endgroup

Die Originalrechnungen zu den beiden ersten Näherungen, die sich auf je einem losen Folioblatt im Nachlass befinden, enthalten für jeden Stern die sechs Produkte \(xx\) bis \(yz\) auf \textls[120]{sieben} (!) \textls[120]{Dezimalen}; die in Anm. 11 erwähnte Belegstelle in \textsc{Gauss}' Handbuch No. 21, S. 41—42 ist eine auf fünf Dezimalstellen gekürzte Reinschrift der zweiten Näherung. Ein Begleitzettel zum Manuskript der ersten Näherung trägt auch Notizen zur dritten Näherung, jedoch ohne deren Ergebnisse.

14) Über diese andere Formel siehe S. 431—432. Dass im Nenner der Formel auf S. 431 \(4\sin\varphi\) anstatt \(2\sin\varphi\) stehen muss, geht aus der folgenden Anmerkung 15 (Gleichung 16) hervor; die Formel ist auch im Brief an \textsc{Argelander}, S. 437, richtig angegeben; die Formeln auf Seite 432 entsprechen der Gleichung (11) der Anm. 15, in der die Apexdistanz mit \(\chi\) statt \(A\) bezeichnet ist.

15) \textls[120]{Gauss' Formel für die Wahrscheinlichkeit retrograder Sterne.}

Da sich im Nachlass außer der in Anm. 14 erwähnten Notiz nichts über die Herleitung der \textsc{Gauss}schen Formel für die Wahrscheinlichkeit retrograder Sterne findet, soll im Folgenden versucht werden, eine Rekonstruktion des \textsc{Gauss}schen Gedankengangs zu geben:

\textls[120]{Annahmen}: \textsc{Gauss} setzt die Pekuliargeschwindigkeit der Sonne gleich eins; für die Sterne bekannter Eigenbewegung macht er die vereinfachende Annahme, dass ihre \textls[120]{Pekuliargeschwindigkeiten alle denselben Betrag} \(a\) haben und sich nur durch ihre räumliche Richtung unterscheiden, und zwar nimmt er weiterhin an, dass — an jeder Stelle des Kosmos für sich betrachtet — die Pekuliargeschwindigkeiten der dort befindlichen Sterne \textls[120]{nach allen Richtungen des Raums gleichförmig gestreut} seien.
\clearpage\SourceLeaf{494}\HistoricalHead{489}{R}{BEMERKUNGEN.}\HistoricalFoot{XI1.}{62}
\textls[120]{Fragestellung}: Wie groß ist unter den genannten Annahmen die Wahrscheinlichkeit, dass ein Stern, von der bewegten Sonne aus beurteilt, an der Himmelskugel »retrograd« (Figur 1, S. 4\SourceUncertain{6}{6 or 0}9), d.\,h. unter spitzem Winkel mit dem vom Stern zum Apex der Sonne führenden Großkreisbogen, zu laufen scheint?

Die Antwort, die \textsc{Gauss} auf diese Fragen gibt, ist in den nachstehenden Formeln (11), (15) und (16\SourceUncertain{)}{) or none} enthalten, und zwar gilt (11) speziell für einen Stern mit der Apexdistanz \(\chi\), (15) und (16) aber im Durchschnitt über die ganze Himmelskugel, wobei die Sterne, auf die sich der Durchschnittswert beziehen soll, als \textls[120]{gleichförmig über die ganze Himmelskugel verstreut} vorgestellt werden.

a) Die Formel (11) erhält man durch folgende Betrachtung, die sich auf einen bestimmten Stern mit der Apexdistanz \(\chi\) bezieht:

Die Pekuliargeschwindigkeit der Sonne zerlegt man in die beiden Komponenten \(\cos\chi\) und \(\sin\chi\) parallel und senkrecht zum Visionsradius des Sterns; die letztere Komponente wird in der Zeichenebene, die auf dem Visionsradius senkrecht stehen soll, durch einen Pfeil \(SE\) der Länge \(\sin\chi\) dargestellt.

\noindent\begin{minipage}[t]{.44\textwidth}\vspace{0pt}
\GaussFigure{g-059}{\begin{tikzpicture}[scale=.62,every node/.style={font=\sffamily\scriptsize}]
\draw[thick] (0,0) circle (2.25);
\draw[dotted,thick] (1.28,3.1) -- (1.28,-3.3);
\node[rotate=-90] at (1.55,2.6) {Basis};
\node[rotate=-90] at (1.55,-1.0) {der};
\node[rotate=-90] at (1.55,-2.65) {Kalotte};
\draw[thick] (0,0) -- (1.65,1.55);
\draw[thick] (1.28,0) -- (1.65,1.55);
\draw[thick,->] (0,0) -- (1.2,0);
\draw[dashed] (1.28,0) -- (2.25,0);
\draw[dashed] (2.6,0) -- (2.85,0);
\draw[fill=white] (0,0) circle (.09);
\draw[fill=white] (1.28,0) circle (.09);
\draw[fill=white] (2.25,0) circle (.09);
\draw[fill=white] (1.65,1.55) circle (.09);
\node at (-.3,0) {\normalsize S};
\node at (.55,-.28) {\tiny Sonne};
\node at (.6,.85) {\(a\)};
\node at (1.92,1.7) {\normalsize U};
\node at (1.5,-.32) {\normalsize E};
\node at (2.45,0) {\normalsize V};
\draw[thick] (2.95,-.8) -- (5.63,-.8);
\draw[thick,->] (5.55,-.8) -- (3.05,-.8);
\draw[thick,->] (2.95,-.8) -- (6.27,2.25);
\draw[thick,->] (5.63,-.8) -- (6.3,2.2);
\draw[fill=white] (2.95,-.8) circle (.09);
\draw[fill=white] (5.63,-.8) circle (.09);
\draw[fill=white] (6.32,2.3) circle (.09);
\node at (2.92,-.42) {\normalsize S};
\node at (5.75,-1.18) {\normalsize E};
\node at (6.32,2.65) {\normalsize U};
\node at (4.4,-.55) {parall. Bew.};
\node at (4.25,-1.1) {sin x};
\node[rotate=48] at (4.35,1.05) {Pekuliarbew.};
\node[rotate=48] at (4.75,.55) {\(a\)};
\node[rotate=77] at (6.2,.5) {beob. Eigenbew.};
\node at (4.6,-1.75) {\tiny (im doppelten Maßstab)};
\end{tikzpicture}}
\end{minipage}\hfill
\begin{minipage}[t]{.54\textwidth}\vspace{0pt}
\noindent Dann ist \(ES\) die parallaktische Verschiebung des Sterns an der Sphäre, siehe die nebenstehenden Figuren. Die Pekuliargeschwindigkeit des Sterns, die nach Voraussetzung die Länge \(a\) hat, ist durch irgendeinen Radius \(SU\) der um \(S\) als Mittelpunkt geschlagenen Kugel vom Durchmesser \(2a\) gegeben. Offensichtlich ist der Stern \(S\) genau dann retrograd, wenn \(SEU\) ein \textls[120]{stumpfer} Winkel ist, da ja der Vektor \(EU\) die beobachtbare Eigenbewegung des Sterns \(S\) darstellt.

Entweder ist nun
\end{minipage}
\[
a\leqq\sin\chi;
\]
\noindent dann liegt \(E\) keinesfalls innerhalb der Kugel um \(S\), der Stern \(S\) ist in diesem Fall also sicher nicht retrograd; oder aber es ist
\[
a>\sin\chi;
\]
\noindent dann liegt \(E\) im Inneren der Kugel um \(S\), und \(SEU\) ist immer dann ein stumpfer Winkel, wenn der Punkt \(U\) auf der Oberfläche der Kugelkalotte liegt, deren Höhe \(EV=a-\sin\chi\).

Der Flächeninhalt dieser Kugelkalotte, in Teilen der vollen Kugeloberfläche, ist durch die Formel

\noindent(11)\hfill\(\displaystyle\frac{a-\sin\chi}{2a},\quad\text{sofern }a\geqq\sin\chi,\)\hfill\null

\noindent gegeben. Dies ist der Ausdruck für die Wahrscheinlichkeit, dass ein bestimmter Stern unter der Bedingung \(a\geqq\sin\chi\) eine retrograde Bewegung zeigt; im Fall \(a<\sin\chi\) ist diese Wahrscheinlichkeit gleich null.

\noindent\begin{minipage}[t]{.24\textwidth}\vspace{0pt}
\GaussFigure{g-060}{\begin{tikzpicture}[scale=.62,every node/.style={font=\sffamily\scriptsize}]
\draw[thick] (0,0) circle (1.63);
\draw[thick] (0,0) -- (0,2.1);
\draw[thick] (0,0) -- (2.25,0);
\draw[thick] (0,0) -- (2.0,1.25);
\draw[thick] (1.35,-1.15) -- (1.35,1.25);
\draw[thick] (1.45,-1.15) -- (1.45,1.25);
\draw (.65,0) arc (0:32:.65);
\draw[fill=white] (0,0) circle (.08);
\node at (0,2.55) {\normalsize\(\varphi\)};
\node at (2.25,1.4) {\normalsize\(\chi\)};
\node at (2.5,0) {\normalsize 0};
\node at (.6,.58) {1};
\node at (.82,.2) {x};
\end{tikzpicture}}
\end{minipage}\hfill
\begin{minipage}[t]{.74\textwidth}\vspace{0pt}
\hspace*{\parindent}b) Für die ganze Himmelskugel ist daher die Wahrscheinlichkeit einer retrograden Bewegung durch das bestimmte Integral

\noindent(12)\hfill\(\displaystyle\varkappa=\int_0^{\phi}\frac{a-\sin\chi}{2a}\sin\chi\cdot d\chi\)\hfill\null

\noindent gegeben; im Fall \(a\geqq1\) ist als obere Grenze \(\varphi=\dfrac{\pi}{2}\) zu setzen,\newline
im Fall \(a\leqq1\) dagegen ist sie aus der Gleichung
\end{minipage}

\noindent(13)\hfill\(\sin\varphi-a=0\)\hfill\(\left(0\leqq\phi\leqq\dfrac{\pi}{2}\right)\)
\clearpage\SourceLeaf{495}\HistoricalHead{490}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL C.}
\noindent\begin{minipage}[t]{0.63\textwidth}
\noindent zu berechnen, da im letzteren Fall (siehe die nebenstehende Figur) ein
\[
\text{zwischen }\chi=\varphi\quad\text{und}\quad\chi=180^0-\varphi
\]
\noindent gelegener »parallaktischer Äquatorgürtel« keine retrograden Sterne enthalten kann. Die Auswertung des Integrals (12) ergibt in jedem Fall

\noindent(14)\hfill\(\displaystyle\frac{1}{2}-\frac{\varphi}{4a}-\frac{1}{2}\cos\varphi+\frac{\sin 2\varphi}{8a},\)\hfill\hbox{}

\noindent also im Fall \(a\geqq 1\)

\noindent(15)\hfill\(\displaystyle\varkappa=\frac{1}{2}-\frac{\pi}{8a}\quad\text{oder}\quad a=\frac{\pi}{4-8\varkappa},\)\hfill\hbox{}
\end{minipage}\hfill\begin{minipage}[t]{0.35\textwidth}
\centering
\adjustbox{max width=\linewidth}{\GaussFigure{g-061}{\begin{tikzpicture}[scale=1.05,>=stealth]
\draw[thick] (0,0) circle (1.6);
\draw[dashed] (-2.0,0) node[left]{\small $180^0$} -- (2.0,0) node[right]{\small $0^0$};
\draw[->] (-0.494,1.522) -- (-0.494,0);
\draw (-0.494,0) -- (-0.494,-1.522);
\draw[->] (0.494,1.522) -- (0.494,0);
\draw (0.494,0) -- (0.494,-1.522);
\draw[->] (0,0) -- (-0.494,1.522);
\draw (0,0) -- (0.494,-1.522);
\draw[->] (0,0) -- (0.494,1.522);
\draw (0,0) -- (-0.494,-1.522);
\draw[dotted] (0,0) -- (1.294,0.941);
\draw[dotted] (1.294,0.941) -- (1.6,1.1) node[right]{\small $\chi$};
\draw[double,thick] (1.294,0.941) -- (1.294,-0.941);
\draw (-0.494,1.522) -- (-0.62,1.9) node[above left]{\small $180^0-\varphi$};
\draw (0.494,1.522) -- (0.62,1.9) node[above right]{\small $\varphi$};
\node at (-0.64,0.8) {\scriptsize a};
\node at (0.28,0.85) {\scriptsize 1};
\node at (0.64,0.8) {\scriptsize a};
\foreach \p in {(-0.494,1.522),(0.494,1.522),(-0.494,-1.522),(0.494,-1.522),(0,0)} \draw[fill=white] \p circle (0.06);
\node at (0,-1.72) {$\underbrace{\hspace{1.04cm}}$};
\node[align=center,below] at (0,-1.85) {\scriptsize parallakt\\[-2pt]\scriptsize Äquatorgürtel};
\end{tikzpicture}}}
\end{minipage}

\noindent im Fall \(a=\sin\varphi\leqq 1\) hingegen, die Formel S. 431 berichtigend,

\noindent(16)\hfill\(\displaystyle\varkappa=\frac{1}{2}-\frac{\varphi}{4\sin\varphi}-\frac{1}{4}\cos\varphi.\)\hfill\hbox{}

Diese beiden Endformeln für die Wahrscheinlichkeit retrograder Sterne führt \textsc{Gauss} explizit und richtig in seinem Brief vom 16. Februar 1838 an \textsc{Argelander}, S. 437, an; er hat \SourceUncertain{ihnen}{ibnen} also noch 16 Jahre nach ihrer Aufstellung Interesse beigemessen. Aus ihnen ergibt sich folgende \textls[120]{Tabelle für den zu erwartenden Prozentsatz \(\varkappa\) retrograder Sterne}:

\medskip
\noindent(17)\hfill\begin{tabular}{|c|c|}
\hline
\(a\) & \(\varkappa\) in \({}^0\!/_0\)\\
\hline
0.0 & 0.0\\
0.1 & 0.1\\
0.2 & 0.4\\
0.3 & 0.7\\
0.4 & 1.3\\
0.5 & 2.2\\
0.6 & 3.2\\
\hline
\end{tabular}\hfill\begin{tabular}{|c|r|}
\hline
\(a\) & \(\varkappa\) in \({}^0\!/_0\)\\
\hline
0.7 & 4.5\\
0.8 & 6.0\\
0.9 & 8.0\\
1.0 & 10.7\\
1.1 & 14.3\\
1.2 & 17.3\\
1.3 & 19.8\\
\hline
\end{tabular}\hfill\begin{tabular}{|c|c|}
\hline
\(a\) & \(\varkappa\) in \({}^0\!/_0\)\\
\hline
1.4 & 22.0\\
1.5 & 23.8\\
1.6 & 25.5\\
1.7 & 26.9\\
1.8 & 28.2\\
1.9 & 29.3\\
2.0 & 30.4\\
\hline
\end{tabular}\hfill\hbox{}
\medskip

16) Woran hat \textsc{Gauss} bei dieser auffälligen Schlussbemerkung wohl gedacht? Er kommt später nicht mehr darauf zurück.

\begin{center}\rule{1.6in}{0.4pt}\end{center}

\begin{center}\textls[120]{Bemerkungen zu} \textsc{Gauss}' \textls[120]{Brief an} \textsc{\textls[120]{Olbers}} \textls[120]{vom 22. Januar 1822}, S. 419:\end{center}
Im dritten Brief stellt \textsc{Gauss} eine dritte, eine vierte und eine fünfte Apexdefinition auf. Die dritte \textls[120]{Definition} (Anm. 20) enthält ein diskontinuierliches Definitionsprinzip, nämlich die \textls[120]{Mindestanzahl retrograder Sterne}; ihre Durchführung verschiebt \textsc{Gauss} jedoch auf den nächsten Brief (vgl. Anm. 34).

Mit der vierten \textls[120]{Definition} (Anm. 21) kehrt er endlich zum \textsc{Airy}schen Variationsprinzip zurück. Über die Abstände der Sterne verfügt er dabei (ohne es auszusprechen) so, dass alle Sterne gleiche lineare transversale E.-B. haben: Man erkennt das daran, dass er die Richtungskosinus \(A\), \(B\), \(C\) dieser linearen transversalen E.-B. einführt und über sie summiert. Die Richtung zum Antiapex erhält er durch Superposition dieser Richtungskosinus (Formel (23)). Dies läuft allerdings darauf hinaus, die Pekuliarbewegung gleich der linearen \textls[120]{transversalen} Eigenbewegung abzüglich der linearen \textls[120]{räumlichen} parallaktischen Bewegung zu setzen. Im nächsten Brief bereut \textsc{Gauss} bereits diese Inkonsequenz, und er ersetzt dort seine vierte Definition durch die \textsc{Airy}sche Methode.
\clearpage\SourceLeaf{496}\HistoricalHead{491}{R}{BEMERKUNGEN.}\HistoricalFoot{}{62*}
Dann geht es für \textsc{Gauss} noch darum, das Paradoxon aufzuklären, dass der nach \textsc{Kobold}s Methode berechnete Apex so dicht beim Äquator liegt. Er vermutet den Grund dafür in seiner Ausschließung der retrograden Sterne und hofft auf ein besseres Ergebnis, wenn er das \textls[120]{\textsc{Kobold}sche Variationsprinzip durch Zusatzglieder veredelt}, die sich speziell auf die retrograden Sterne beziehen. So gelangt er zu einer fünften \textls[120]{Definition} (Anm. 26) und im nächsten Brief zu einer sechsten; aber es ist wohl eine Sackgasse: \textsc{Gauss} verzichtet darauf, Rechenformeln für die fünfte und sechste Definition aufzustellen, und die dritte Definition, durch die Mindestanzahl retrograder Sterne, tritt wieder in den Vordergrund.

\begin{center}\textls[120]{Einzelanmerkungen}:\end{center}

17) Das von \textsc{Gauss} angegebene Zählergebnis, wonach sich von 71 Sternen 48 nach Süden und nur 23 nach Norden bewegen, lässt sich nicht ohne Weiteres nachprüfen, da die vom Bearbeiter hinzugefügte Spalte 7 der Tabelle auf S. 453/454 ein etwas abweichendes Ergebnis liefert: 47 Sterne laufen nach Süden, 24 nach Norden.

18) Aus Misstrauen gegen seine erste (\textsc{Kobold-Harzer}sche) Methode tut \textsc{Gauss} nun die ersten tastenden Schritte in Richtung auf seine zweite (\textsc{Airy}sche) Methode, die er dann eine Woche später (29. Januar 1822) in fertiger Formulierung besitzt.

19) Der Punkt \(Q\), den \textsc{Gauss} hier jedem E.-B.-Stern an der Sphäre zuordnet, ist von ihm dadurch definiert, dass er auf dem Großkreis der E.-B. des Sterns 90 Grad vor dem Stern voraus liegen soll. Mit anderen Worten: \textls[120]{Der von der Sonne zum Punkt \(Q\) gerichtete Vektor soll parallel und gleichgerichtet sein zu der beobachteten} (zum Visionsradius senkrechten Komponente der E.-B. \textls[120]{des Sterns}. Um die Punkte \(Q\) für die 71 Besselschen Sterne zu berechnen, geht \textsc{Gauss} nicht auf deren E.-B. selbst zurück, sondern auf die bereits von \textsc{Bessel} berechneten »\textsc{Bessel}schen Pole« dieser Sterne (vgl. Anm. 10), indem er sich den Umstand zunutze macht, dass die Vektoren von der Sonne zum Stern selbst, zu seinem \textsc{Bessel}schen Pol und zu seinem Punkt \(Q\) aufeinander senkrecht stehen. Die von \textsc{Gauss} hierbei benutzten Rechenformeln sind nicht ersichtlich. Sechzehn Jahre später, als er dieselbe \textsc{Airy}sche Methode auf die 390 \textsc{Argelander}schen Sterne anwendet (vgl. Brief an \textsc{Olbers} vom 5. April 1838, S. 441), bedient er sich zur Berechnung der Punkte \(Q\) der nachfolgenden (vom Bearbeiter aus den im Nachlass vorhandenen Zwischenrechnungen rekonstruierten) Formeln (18) bis (21), in denen \(\alpha\), \(\delta\) die Koordinaten eines Sterns, \(\varepsilon_\alpha\), \(\varepsilon_\delta\) bzw.\(\Delta\varsigma\), \(\psi\) seine beobachtete E.-B., \(180^0+\alpha-u\) und \(\rho\) die gesuchte Rektaszension und Deklination des Punktes \(Q\) bezeichnen:
\[
\begin{array}{@{}l@{\hspace{8em}}r@{\;=\;}l@{}}
(18) & \varepsilon_\alpha\,.\,\cos\delta & \Delta\varsigma\,.\,\sin\psi\\
(19) & \varepsilon_\delta & \Delta\varsigma\,.\,\cos\psi
\end{array}\left.\vphantom{\begin{array}{l}x\\x\end{array}}\right\}\text{ hieraus }\Delta\varsigma\text{ und }\psi,
\]
\[\adjustbox{max width=\linewidth}{$\displaystyle 
\begin{array}{@{}l@{\hspace{8em}}r@{\;=\;}l@{}}
(20) & \mathrm{tang}\,u & \dfrac{\sin\psi}{\sin\delta\,.\,\cos\psi}\\[3ex]
(21) & \cos\rho & \dfrac{\sin\psi}{\sin u}
\end{array}\left.\vphantom{\begin{array}{l}\dfrac{x}{x}\\[3ex]\dfrac{x}{x}\end{array}}\right\}\text{ hieraus }u\text{ und }\rho.\qquad
\begin{array}[t]{r}(\psi\;=\;\text{Winkel am Stern}\\ \text{in der Figur.)}\end{array}
$}\]
\begin{center}
\GaussFigure{g-062}{\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\coordinate (Q) at (0,0);
\coordinate (P) at (2.35,1.40);
\coordinate (S) at (5.55,0);
\draw (Q)--(P)--(S)--cycle;
\draw[dashed] (P)--(1.15,1.95);
\draw[->] (1.8,0)--(1.25,0);
\draw (P)++(155.4:0.5) arc[start angle=155.4,end angle=210.8,radius=0.5];
\node at ($(P)+(183:0.32)$) {\(u\)};
\draw (S)++(156.4:0.45) arc[start angle=156.4,end angle=180,radius=0.45];
\filldraw[fill=white] (Q) circle (0.07);
\filldraw[fill=white] (P) circle (0.07);
\filldraw[fill=white] (S) circle (0.07);
\node[above right] at (P) {Pol};
\node[left] at (Q) {Q};
\node[below right] at (S) {Stern};
\node[rotate=30.8,above left] at (1.17,0.70) {\(90^0-\rho\)};
\node[rotate=-23.6,above right] at (3.95,0.70) {\(90^0-\delta\)};
\node[below] at (2.55,0) {\(90^0\)};
\node[above] at (3.75,0) {Richtung der E B.};
\end{tikzpicture}}
\end{center}

Die Formeln (20) und (21) sind die Fundamentalformeln für das Quadrantendreieck mit den Ecken Punkt \(Q\), Himmelspol, Stern. \(u\) ist in diesem Dreieck der Außenwinkel am Pol (siehe nebenstehende Figur).

Um Anschluss an die \textsc{Airy}sche Darstellungsform zu erhalten, seien noch die kartesischen Koordinaten \(A\), \(B\), \(C\) des Punktes \(Q\) mittels der Formeln (18) bis (21) durch die Koordinaten \(\alpha\), \(\delta\) des Sterns und seine E.-B.-
\clearpage\SourceLeaf{497}\HistoricalHead{492}{L}{BEWEGUNG DES SONNENSYSTEMS.\quad TEIL C.}
\noindent Größen \(\varepsilon_{\alpha}\), \(\varepsilon_{\delta}\), \(\Delta\varsigma\) ausgedrückt:
\[
\text{(22)}\qquad\left\{\begin{aligned}
A &= -\cos(u-\alpha)\cos\rho &&= -\sin\alpha\,.\,\sin\psi-\cos\alpha\,.\,\sin\delta\,.\,\cos\psi\\
&&&= -\frac{1}{\Delta\varsigma}(\varepsilon_{\alpha}\sin\alpha\,.\,\cos\delta+\varepsilon_{\delta}\cos\alpha\,.\,\sin\delta)\\
B &= +\sin(u-\alpha)\cos\rho &&= +\frac{1}{\Delta\varsigma}(\varepsilon_{\alpha}\cos\alpha\,.\,\cos\delta-\varepsilon_{\delta}\sin\alpha\,.\,\sin\delta)\\
C &= \sin\rho=+\frac{1}{\Delta\varsigma}\SourceUncertain{\varepsilon_{\delta}}{\varepsilon\delta}\cos\delta.
\end{aligned}\right.
\]
\noindent Hier ist \(A^2+B^2+C^2=1\), weil \(Q\) auf der Einheitskugel liegen soll. \(A\), \(B\), \(C\) sind die Richtungskosinus der beobachteten, auf dem Visionsradius senkrechten E.-B.-Komponente des Sterns \(\alpha\), \(\delta\).

20) Hier deutet \textsc{Gauss} zum ersten Mal seine \textls[120]{neue} (\textls[120]{dritte}) \textls[120]{Definition} des Apex, nämlich durch die Mindestzahl retrograder Sterne, an: »Der Apex soll so ermittelt werden, dass in Bezug auf ihn möglichst wenige Sterne eine retrograde E.-B. haben«.

Er springt hier zwar sofort wieder von dieser Apexdefinition ab, kommt aber am 29. Januar 1822 und nochmals am 16. Februar 1838 auf sie zurück und entwickelt aus ihr eine graphische, abzählende Methode der Apexermittlung, vgl. Anm. 34.

21) Die am 22. Januar 1822 von \textsc{Gauss} erreichte \textls[120]{Vorstufe zur} \textsc{Airy}\textls[120]{schen Methode} (siehe das Literaturverzeichnis S. 506) besteht also darin, dass er die von der Sonne zu den Punkten \(Q\) der einzelnen E.-B.-Sterne gezogenen Einheitsvektoren zu einer Resultierenden vereinigt und die Richtung dieses resultierenden Vektors als Richtung zum Antiapex der Sonnenbewegung ansieht.
\[
\text{(23)}\qquad\left\{\begin{tabular}{c|c|c|c}
 & \begin{tabular}{@{}c@{}}Kartesische\\Koordinaten\end{tabular} & Rektaszension & Deklination\\
\hline\hline
Punkt \(Q\) & \(A,\ B,\ C\) & \(180+\alpha-u\) & \(\rho\)\\
\hline
Antiapex & \(x,\ y,\ z\) & & \\
\hline\hline
\end{tabular}\right.
\]
\[
\text{(24)}\qquad x:y:z=\Sigma A:\Sigma B:\Sigma C.
\]
\noindent In diesen Formeln drückt sich \textsc{Gauss}' \textls[120]{vierte Apexdefinition} aus. Die Summation erstreckt sich hierbe. über sämtliche E.-B.-Sterne, auch über die retrograden. Zur Berechnung der Komponenten \(A\), \(B\), \(C\) vgl. Anm. 19.

22) In seiner Nachschrift berichtigt \textsc{Gauss} die Werte für den Apex
\[
\begin{array}{rl}
 & 264^0\,31'+33^0\,50'\qquad 0{,}38768\\
\text{in}\ & 266^0\,18'+34^0\,48'\qquad 0{,}37814.
\end{array}
\]

23) \textsc{Gauss} schreibt am 29. Januar 1822 berichtigend, dass von den 71 \textsc{Bessel}schen Sternen nicht 12, sondern 13 in Bezug auf den Apex \(266^0\,18'+34^0\,48'\) retrograd seien. Es sind dies, wie sich mithilfe der (in Figur 9) auf S. 452 wiedergegebenen Zeichnung feststellen ließ, die folgenden Sterne:

33 Virginis, \(\tau\) Cygni, \(\chi\) Herculis, \textit{b} Aquilae, \(\chi\) Draconis, 15 \textit{z} Sagittae, \textit{b} Cygni, 54 Piscium, \(\sigma\) Draconis, \(\beta\) Virginis, \(\varepsilon\) Eridani, \(\delta\) Eridani und \(\tau\) Ceti.

24) Vgl. Anm. 11 zum Brief vom 15. Januar 1822, Formel (10).

25) Diese Neuberechnungen des Apex nach den \textsc{Kobold-Harzer}schen Hauptträgheitsachsenformeln sind in Anm. 13 bereits als »zweite und dritte Näherung« erwähnt.

26) Verdrossen darüber, dass die \textsc{Kobold-Harzer}sche Apexmethode — auch bei Ausschluss der retrograden Sterne — immer wieder einen Apex dicht am Himmelsäquator ergibt, anstatt bei 34 oder 35
\clearpage\SourceLeaf{498}\HistoricalHead{493}{R}{BEMERKUNGEN.}
\tolerance=9999\emergencystretch=6em
\noindent Grad nördlicher Deklination, gibt \textsc{Gauss} jene »zweite« Apexdefinition \(\Sigma\,(\sin PT)^2 = \) Minimum (die Summation unter Ausschluss der retrograden Sterne, vgl. Anm. 10). die den Unterbau seiner \textls[120]{Hauptträgheitsachsenmethode} bildete, nicht sogleich auf, sondern denkt darüber nach, wie sich diese Definition wohl durch \textls[120]{Mitberücksichtigung} \penalty0 \textls[120]{der} \penalty0 \textls[120]{retrograden} \penalty0 \textls[120]{Sterne} veredeln ließe. In Verfolgung dieses Gedankens stellt er am 22. und 29. Januar 1822 zwei neue eigenartige Apexdefinitionen (seine fünfte und sechste Definition) auf, indem er die eben genannte zweite Definition zunächst mit der dritten Definition (Anm. 20) (Mindestzahl retrograder Sterne) verschmilzt und dann an der dritten Definition noch eine weitere Veredelung vornimmt, um eine sonst auftretende Diskontinuität wieder zu beseitigen:

\noindent\textls[120]{Fünfte} \penalty0 \textls[120]{Apexdefinition} (unstetige Funktion):

\noindent\hspace*{\parindent}(25)\hfill\(\Sigma\,(\sin PT)^2+n = \) Minimum;\hfill\mbox{}

\noindent\textls[120]{Sechste} \penalty0 \textls[120]{Apexdefinition} (stetige Funktion):

\noindent\hspace*{\parindent}(26)\hfill\(\Sigma\,(\sin PT)^2+\Sigma\,(\sin SP)^2 = \) Minimum.\hfill\mbox{}

\noindent Auf der linken Seite bezieht sich jedes Mal der erste (\textsc{Kobold}sche) Term nur auf die nichtretrograden Sterne, der zweite Term dagegen nur auf die retrograden Sterne, deren Anzahl \textsc{Gauss} mit \(n\) bezeichnet. \(T\) ist gemäß Figur 3, S. 417, der dem Antiapex \(P\) nächstgelegene Punkt des Großkreises der Eigenbewegung des Sterns \(S\), wie im Brief vom 15. Januar 1822 näher ausgeführt ist. Angewandt hat \textsc{Gauss}, soweit bekannt, weder seine fünfte noch seine sechste Apexdefinition; vielleicht erschien ihm die rechnerische Durchführung zu umständlich. Stattdessen gibt er vielmehr den \textsc{Kobold}schen Term \(\Sigma\,(\sin PT)^2\) ganz auf und kehrt zur dritten Definition des Antiapex durch die Mindestanzahl retrograder Sterne zurück.

27) Der Abdruck dieses Briefs in dem Werk »\textsc{Wilhelm Olbers}, sein Leben und seine Werke«, Band II.\,2, Seite 160 hat die falsche Lesart \(\omega\) Herculis; es muss aber \(w\) Herculis heißen. Über die Durchführung des graphischen Verfahrens vgl. Anm. 33---34.

28) Mit den Worten »Vermutlich lässt sich von den oben erwähnten 12 Sternen, die sich von \(P\) (dem Antiapex) entfernen, noch einer oder ein paar abdingen« kehrt \textsc{Gauss} ausdrücklich zu seiner dritten Apexdefinition (durch die Mindestzahl retrograder Sterne) zurück. In den unmittelbar vorangehenden Sätzen entwickelt er seinen Plan, auf der Himmelskugel ein Polygonnetz zu zeichnen, an dem er die erforderlichen Abzählungen der retrograden Sterne vorzunehmen gedenkt. Über die Durchführung dieses Plans und das erzielte Ergebnis berichtet \textsc{Gauss} erst im nächsten Brief.

29) Über die Preisfrage der Göttinger Sozietät, den Apex betreffend, vgl. Anm. 1.

30) Die Absicht, im Interesse einer sichereren Apexbestimmung selbst neue E.-B.-Beobachtungen am Meridiankreis anzustellen, äußert \textsc{Gauss} auch wieder in seinen Briefen an \textsc{Bessel} vom 15. November 1822 und 5. November 1823, vgl. Anm. 49. Danach hat \textsc{Gauss} jedoch (im Jahre 1838) seinen weiteren Apexstudien den Åboer Sternkatalog \textsc{Argelanders} zugrunde gelegt, vgl. den Brief an \textsc{Olbers} vom 5. April 1838, S. 441.

\begin{center}\rule{4.5em}{.4pt}\end{center}

\begin{center}\textls[120]{Bemerkungen} \penalty0 \textls[120]{zu} \penalty0 \textls[120]{\textsc{Gauss}'} \penalty0 \textls[120]{Brief} \penalty0 \textls[120]{an} \penalty0 \textls[120]{\textsc{Olbers}} \penalty0 \textls[120]{vom} \penalty0 \textls[120]{29.} \penalty0 \textls[120]{Januar} \penalty0 \textls[120]{1822,} \penalty0 \textls[120]{S.} \penalty0 \textls[120]{423:}\end{center}

Diesen vierten Brief kann man wohl als den wichtigsten und reichhaltigsten Brief von \textsc{Gauss} über den Apex bezeichnen. Gelangt er hier doch endlich zu einer Verwirklichung des \textsc{Airy}schen Variationsprinzips, die sein eigenes logisches Gewissen zufriedenstellt. Im Einzelnen kann man im Brief drei Themen erkennen:

\textls[120]{Zunächst} macht \textsc{Gauss} einen letzten Versuch, das \textls[120]{\textsc{Kobold}sche} \penalty0 \textls[120]{Variationsprinzip} \penalty0 \textls[120]{durch} \penalty0 \textls[120]{ein} \penalty0 \textls[120]{auf} \penalty0 \textls[120]{die} \penalty0 \textls[120]{retrograden} \penalty0 \textls[120]{Sterne} \penalty0 \textls[120]{bezügliches} \penalty0 \textls[120]{Zusatzglied} \penalty0 \textls[120]{zu} \penalty0 \textls[120]{retten}; aber auch diese sechste Apexdefinition (Anm. 31) empfindet er wohl als eine Sackgasse; jedenfalls macht er von ihr keinen weiteren Gebrauch.
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{499}\HistoricalHead{494}{L}{BEWEGUNG DES SONNENSYSTEMS.\quad TEIL C.}
\tolerance=9999\emergencystretch=6em
An \textls[120]{zweiter} Stelle arbeitet \textsc{Gauss} aus seiner dritten Apexdefinition (Mindestzahl retrograder Sterne) jetzt ein hübsches und einleuchtendes, in der praktischen Durchführung freilich schwerfälliges \textls[120]{graphisch-statistisches} \penalty0 \textls[120]{Verfahren} heraus: Durch Abzählungen im Netz der durch jeden Stern senkrecht zu seiner E.-B. gelegten Großkreise (Anm. 34) gewinnt er nämlich ein bestimmtes sphärisches Viereck am Himmel als wahrscheinlichsten Bereich für den Antiapex. Dieses Ergebnis erachtet er als prinzipiell so wichtig, dass er es nicht nur \textsc{Olbers}, sondern auch A. v. \textsc{Humboldt} und \textsc{Argelander} mitteilt (Anm. 33).

\textls[120]{Drittens} erfindet \textsc{Gauss} nun die \textsc{Airy}sche Methode. Sie ergibt sich ihm vermutlich durch Anwendung des \textsc{Airy}schen Variationsprinzips auf die linearen transversalen Bewegungen der Sterne. Über die Abstände der Sterne von der Sonne verfügt er allerdings etwas abweichend von \textsc{Airy}. Er setzt nämlich --- wie man annehmen muss; er äußert sich selbst leider nicht darüber --- genau so wie früher bei seiner vierten Apexdefinition die linearen transversalen E.-B. aller Sterne ihrem Betrag nach gleich einer Konstanten (die in Anm. 36, Formel (38) mit \(t\) bezeichnet ist) und operiert dementsprechend auch hier wieder mit der Summe der Richtungskosinus \(A\), \(B\) und \(C\) der linearen transversalen Eigenbewegungen der Sterne.

Die Normalgleichungen erscheinen bei \textsc{Gauss} weit durchsichtiger als bei \textsc{Airy} (Anm. 36), nämlich in kartesischen statt in Polarkoordinaten. Man sieht sofort, dass in den Normalgleichungen als Koeffizienten der Unbekannten die Trägheits- und Deviationsmomente des Sternsystems auftreten, und begreift, warum das so sein muss.

An \textls[120]{vierter} Stelle sei hier noch auf eine von \textsc{Gauss} hergeleitete Formel für die \textls[120]{Häufigkeitsfunktion} \penalty0 \textls[120]{der} \penalty0 \textls[120]{Positionswinkel} \penalty0 \textls[120]{der} \penalty0 \textls[120]{Eigenbewegungen} \penalty0 \textls[120]{der} \penalty0 \textls[120]{Sterne} (Anm. 39) hingewiesen, die auf Seite 438 abgedruckt und bewiesen ist. Sie findet sich zwar nicht im Originalbrief, wohl aber in einer im Nachlass vorhandenen Abschrift desselben, und zwar ohne Beweis und ohne Anwendung. Vielleicht hat \textsc{Gauss} sie erst um 1838 dort nachgetragen.

\begin{center}\textls[120]{Einzelanmerkungen:}\end{center}

31) \textsc{Gauss} wiederholt hier seine Figur von S. 417 und wählt für den Fußpunkt des vom Antiapex \(P\) auf den Großkreis der Eigenbewegung eines Sterns gefällten Lotes die Bezeichnung \(Q\), die hier aus den in der Fußnote S. 416 erörterten Gründen in \(T\) abgeändert wurde.

Über diese \textls[120]{sechste} \penalty0 \textls[120]{Apexdefinition}, nämlich das Variationsprinzip
\[
\Sigma\,(\sin TP)^2+\Sigma\sin\,(SP)^2=\text{Minimum},
\]
\noindent in dem sich die zweite Summation nur über die retrograden Sterne, die erste Summation nur über die übrigen Sterne erstrecken soll, vergleiche man das in Anm. 26 Gesagte. Indem \textsc{Gauss} hier aus der fünften Apexdefinition die Anzahl \(n\) der retrograden Sterne herausnimmt und durch die Quadratsumme der Sinus der Antiapexdistanzen \(SP\) der retrograden Sterne ersetzt, gibt er nicht nur dem einzelnen retrograden Stern das seiner Antiapexdistanz entsprechende Gewicht, sondern beseitigt auch die Diskontinuität, die der fünften Apexdefinition anhaftete.

32) Die Namen dieser in Bezug auf den Apex \(266^0\,18'+34^0\,48'\) retrograden Sterne siehe in Anm. 23.

33) Dasselbe \textls[120]{sphärische} \penalty0 \textls[120]{Viereck} \penalty0 \textls[120]{als} \penalty0 \textls[120]{wahrscheinlichsten} \penalty0 \textls[120]{Bereich} \penalty0 \textls[120]{für} \penalty0 \textls[120]{den} \penalty0 \textls[120]{Antiapex}, das \textsc{Gauss} hier am 29. Januar 1822 \textsc{Olbers} mitteilt, hat er, wenn \textsc{Encke} richtig berichtet (vgl. S. 445), im Jahre 1828 auch in seinem Brief an A. v. \textsc{Humboldt} und am 16. Februar 1838 in seinem Brief an \textsc{Argelander} (vgl. S. 435) genau angeführt; er kommt auch noch am 27. Oktober 1847 in seinem Brief an H. C. \textsc{Schumacher} (vgl. S. 446) auf das genannte Viereck zurück; ferner ist eine Andeutung in \textsc{Gauss}' Brief vom 15. November 1822 an \textsc{Bessel} anscheinend auf das genannte Viereck zu beziehen (Anm. 46). Aus alledem geht die große Wichtigkeit hervor, die \textsc{Gauss} gerade dieser graphisch-abzählenden Methode der Apex-
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{500}\HistoricalHead{495}{R}{BEMERKUNGEN.}
\noindent bestimmung beigelegt hat; umso bedauerlicher ist es, dass sich im Nachlass darüber weiter nichts vorfand als die Originalzeichnung (vgl. die folgende Anmerkung) ohne erläuternden Text.

34) \textls[120]{Abzählende graphische Methode der Apexbestimmung von \textsc{Gauss}}.

Man vergleiche hierzu das Zeichnungsblatt von \textsc{Gauss} (Figur 9, S. 452).

\textsc{Gauss} benutzt die freie Rückseite eines Sonderabdrucks der in \textsc{Gauss}' Werken, Bd. VI, S. 246 erwähnten, im 9. Bande von \textsc{v. Zachs} »Monatlicher Correspondenz zur Beförderung der Erd- und Himmelskunde«, Gotha, März 1804 von \textsc{Harding} nach einer Ephemeride von \textsc{Gauss} veröffentlichten Karte vom »Lauf der Ceres vom 30. April 1804 bis 19. Januar 1805«. In diese Cereskarte ist handschriftlich mit roter Tinte auch noch der Lauf der Juno vom 5. September 1804 bis 19. Januar 1805 eingezeichnet. Diese Ceres-Juno-Karte trägt dazu den Randvermerk »Betreffend die eigene Bewegung der Fixsterne. Januar 1822«. Auf der Rückseite dieses Kartenblatts befindet sich die Zeichnung, mittels der \textsc{Gauss} das angegebene Viereck als wahrscheinlichsten Ort für den Antiapex ermittelt hat.

Besonders zu beachten ist:

A) Das von \textsc{Gauss} in der genannten Figur angewandte Projektionsverfahren.

Das Verfahren von \textsc{Gauss} stützt sich darauf, dass er zuvor schon einen genäherten Ort für den Antiapex \(P\) nach anderen Methoden gefunden hatte, nämlich \(86^0{,}3\) Rektaszension, \(-34^0{,}8\) Deklination (Anm. 22). Es kommt mithin nur noch darauf an, die nähere Umgebung dieser Stelle nach einem besseren Antiapex abzusuchen. Diese nähere Umgebung ist in der Zeichnung dargestellt, und zwar ist der Mittelpunkt \(P\) der Zeichnung der genäherte Ort des Antiapex, in dem die Zeichnungsebene die Himmelskugel berührt. Die Umgebung von \(P\) ist vom Kugelmittelpunkt aus auf die Zeichnungsebene projiziert. Die Himmelskugel hat einen Radius von 25 englischen Zoll \(=\) 635 mm. Dies gilt nur für die Originalzeichnung; in der Reproduktion, S. 452, ist ihr Maßstab verkleinert.

B) Die zwölf geradlinigen Transversalen in Figur 9.

Jede Transversale entspricht einem bestimmten Stern, nämlich demjenigen, dessen Name ihr beigeschrieben ist, und trägt auf \textls[120]{einer} Seite eine Schraffierung durch einige dem Namen gegenüber angebrachte kurze Striche. Die Transversale ist das Abbild desjenigen Großkreises der Himmelskugel, der durch den Stern selbst geht und auf seiner beobachteten E.-B.-Richtung senkrecht steht. Der Stern durchsetzt demnach infolge seiner Eigenbewegung seine Transversale rechtwinklig, und zwar ist die Schraffierung so gewählt, dass er dabei von der nichtschraffierten Seite auf die schraffierte Seite seiner Transversalen übertritt. Für einen irgendwo in der Figur, beispielsweise im Punkte \(N\) willkürlich angenommenen hypothetischen Antiapex \(N\) sind dann alle diejenigen Sterne »günstig«, deren Transversalen dem Punkte \(N\) ihre schraffierte Seite zukehren; denn sie alle nähern sich ihm; umgekehrt sind alle diejenigen Sterne ungünstig für den Antiapex \(N\), auf deren nichtschraffierter Transversalenseite \(N\) liegt; denn sie alle entfernen sich von ihm. Die Figur fasst nur die Transversalen von zwölf Sternen; die der übrigen 59 Sterne bleiben nämlich ganz außerhalb des Bereichs der Zeichnung, und \textsc{Gauss} hat sich irgendwie davon Rechenschaft gegeben, dass unter diesen 59 nicht eingezeichneten Sternen genau neun sind, die sich zufolge ihrer beobachteten E.-B vom Bereich seiner Figur entfernen, also als ungünstig in die Waagschale fallen gegen jeden im Bereich der Zeichnung angenommenen hypothetischen Antiapex.

C) Die Abzählung der retrograden Sterne in Figur 9.

Dem in der Zeichnung angegebenen Punkt \(N\) kehren zum Beispiel fünf Transversalen ihre nichtschraffierte Seite zu, nämlich diejenigen von \(\chi\) Herculis, \(b\) Aquilae, \(\tau\) Cygni, \(\pi\) Cancri, \(\alpha\) Aquilae; dazu kommen die vorerwähnten neun immer ungünstigen Sterne \(\chi\) Draconis, \(z\) Sagittae, \(b'\) Cygni, 54 Piscium, \(\sigma\) Draconis, \(\beta\) Virginis, \(\varepsilon\) Eridani, \(\delta\) Eridani, \(\tau\) Ceti. Im Ganzen sind demnach in Bezug auf den Punkt \(N\) als Antiapex \(9+5=14\) Sterne retrograd. \textsc{Gauss} setzt dementsprechend in dasjenige Teilpolygon seiner Figur, das
\clearpage\SourceLeaf{501}\HistoricalHead{496}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL C.}
\noindent den Punkt \(N\) in sich enthält, die Zahl 14 ein. In entsprechender Weise zählt er für alle Teilpolygone seiner Figur die Anzahl der retrograden Sterne ab, schraffiert die Polygone mit nur zwölf retrograden Sternen und entdeckt schließlich das von ihm doppelt schraffierte Viereck mit nur elf retrograden Sternen. Den Umstand, dass am Rande seiner Figur schon allenthalben Polygone mit 13 bis 17 retrograden Sternen auftreten, hat er vielleicht im Auge gehabt, als er am 15. November 1822, S. 427, an \textsc{Bessel} schrieb, die eigene Bewegung der Sonne scheine sich doch »ziemlich prononciert« zu zeigen. Wie die Figur lehrt, treten für das ausgezeichnete Viereck zu dem schon genannten festen Stamm von neun ungünstigen Sternen nur die folgenden beiden Sterne als ungünstig neu \SourceUncertain{hinzu}{binzu}: \(w\) Herculis und 33 Virginis. Am Rande seiner Zeichnung hat \textsc{Gauss} angemerkt:

Hier bleiben ungünstig
\[
\text{(27)}\qquad\qquad\left\{\begin{array}{r|ll}
20&w&\text{Herculis}\\
52&\phantom{[}33&\text{Virginis}\\
51&\chi&\text{Draconis}\\
53&[15\;z&\text{Sagittae]}\\
67&[b'&\text{Cygni]}\\
59&[54&\text{Piscium]}\\
6&[\sigma&\text{Draconis}\\
30&[\beta&\text{Virginis]}\\
19&[\varepsilon&\text{Eridani]}\\
28&[\delta&\text{Eridani]}\\
5&[\tau&\text{Ceti]}
\end{array}\right.
\]

Die laufenden Nummern, mit deren Angabe sich \textsc{Gauss} in der vorstehenden Tabelle bei den letzten acht Sternen begnügt, entsprechen ihrer laufenden Nummer in der S. 453---454 gegebenen Tabelle der \textsc{Bessel}schen Sterne.

35) Unter \(z\) Sagittae ist bei \textsc{Gauss} 15 Sagittae zu verstehen, vgl. die Fußnote S. 454.

36) \textls[120]{Die \textsc{Airy}sche Methode bei \textsc{Gauss}.}

a) \textls[120]{Variationsprinzip der \textsc{Airy}schen Apexmethode. Fehlergleichungen von \textsc{Airy}.}

Das \textsc{Airy}sche Prinzip lautet:
\begin{center}Die Quadratsumme aller linearen transversalen (d. h. zum Visionsradius senkrechten) Pekuliargeschwindigkeiten der Sterne soll ein Minimum sein.\end{center}

Dieses Prinzip übersetzt \textsc{Airy} (in seiner S. 506 zitierten Abhandlung, S. 149) in die folgenden Fehlergleichungen
\[\adjustbox{max width=\linewidth}{$\displaystyle 
\text{(28)}\;\left\{\begin{array}{@{}r@{}l@{}l@{}l@{\;}l}
\sin\alpha\,.\,X-{}&\cos\alpha\,.\,Y&&+r\,.\,\varepsilon_{\alpha}\,.\cos\delta&=\text{lineare Pekuliarbewegung im Parallel}\\
\sin\delta\,.\cos\alpha\,.\,X+{}&\sin\delta\,.\sin\alpha\,.\,Y-{}&\cos\delta\,.\,Z&+r\,.\,\varepsilon_{\delta}&=\text{lineare Pekuliarbewegung in Deklination.}
\end{array}\right.
$}\]

Hier sind diejenigen Terme weggelassen, die von \textsc{Airy} zur Mitberücksichtigung etwaiger systematischer Katalogfehler eingeführt werden. Ferner bedeutet \(-X\), \(-Y\), \(-Z\) die gesuchte lineare Eigengeschwindigkeit der Sonne in kartesischen Koordinaten, \(\alpha\), \(\delta\), \(\varepsilon_{\alpha}\), \(\varepsilon_{\delta}\) Ort und E.-B. eines Sterns an der Sphäre, \(r\) den Abstand des Sterns von der Sonne, also die Länge des Visionsradius.

\begin{center}b) \textls[120]{Normalgleichungen in Polarkoordinaten} \(\alpha\), \(\delta\) \textls[120]{der Sterne (nach \textsc{Airy}).}\end{center}

Indem \textsc{Airy} in bekannter Weise die partiellen Ableitungen der Quadratsumme der Fehlergleichungen (28) nach \(X\), \(Y\), \(Z\) gleich null setzt, erhält er (a. a. O. S. 151) folgende Normalgleichungen:
\clearpage\SourceLeaf{502}\HistoricalHead{497}{R}{BEMERKUNGEN.}\HistoricalFoot{XI1.}{63}
\tolerance=9999\emergencystretch=6em
\noindent\makebox[0pt][l]{(29)}\hfill$\displaystyle\left\{\begin{array}{@{}l@{}}
+X.\Sigma(\sin^2\alpha+\sin^2\delta.\cos^2\alpha)-Y.\Sigma\cos^2\delta.\sin\alpha.\cos\alpha-Z.\Sigma\sin\delta.\cos\delta.\cos\alpha\\
\hfill+\Sigma r.\sin\alpha(\varepsilon_\alpha.\cos\delta)+\Sigma r.\sin\delta.\cos\alpha.\varepsilon_\delta=0\\
-X.\Sigma\cos^2\delta.\sin\alpha.\cos\alpha+Y.\Sigma(\cos^2\alpha+\sin^2\delta.\sin^2\alpha)-Z.\Sigma\sin\delta.\cos\delta.\sin\alpha\\
\hfill-\Sigma r.\cos\alpha(\varepsilon_\alpha.\cos\delta)+\Sigma r.\sin\delta.\sin\alpha.\varepsilon_\delta=0\\
-X.\Sigma\sin\delta.\cos\delta.\cos\alpha-Y.\Sigma\sin\delta.\cos\delta.\sin\alpha+Z.\Sigma\cos^2\delta-\Sigma r.\cos\delta.\varepsilon_\delta=0.
\end{array}\right.$\hfill\null

\noindent c) \textls[120]{Normalgleichungen} \penalty0 \textls[120]{der} \penalty0 \textls[120]{\textsc{Airy}schen} \penalty0 \textls[120]{Methode} \penalty0 \textls[120]{in} \penalty0 \textls[120]{kartesischen} \penalty0 \textls[120]{Koordinaten} \(a\), \(b\), \(c\)
\begin{center}\textls[120]{der} \penalty0 \textls[120]{Sterne} (\textls[120]{nach} \penalty0 \textls[120]{\textsc{Gauss}}).\end{center}

\textsc{Gauss} benutzt statt der Polarkoordinaten (\(\alpha\), \(\delta\)) der Sterne deren kartesische Koordinaten \(a\), \(b\), \(c\), also

\noindent\makebox[0pt][l]{(30)}\hfill$\displaystyle\left\{\begin{array}{@{}l@{}}
a=\cos\delta.\cos\alpha\\
b=\cos\delta.\sin\alpha\\
c=\sin\delta
\end{array}\right.$\hfill\null

\noindent und erhält demzufolge die Normalgleichungen in folgender, mit den \textsc{Airy}schen Formeln (29) völlig gleichbedeutender Gestalt:

\noindent\makebox[0pt][l]{(31)}\hfill$\displaystyle\left\{\begin{array}{@{}l@{}}
+X.\Sigma(b^2+c^2)-Y.\Sigma ab-Z.\Sigma ac=\Sigma A.(r.\Delta s)\\
-X.\Sigma ab+Y.\Sigma(c^2+a^2)-Z.\Sigma bc=\Sigma B.(r.\Delta s)\\
-X.\Sigma ac-Y.\Sigma bc+Z.\Sigma(a^2+b^2)=\Sigma C.(r.\Delta s),
\end{array}\right.$\hfill\null

\noindent wobei \(A\), \(B\), \(C\) die in Anm. 19, Formel (22) angegebenen Richtungskosinus der transversalen Eigenbewegung des Sterns (\(a\), \(b\), \(c\)) bedeuten sollen.

\noindent\hspace*{\parindent}d) \textls[120]{Geometrische} \penalty0 \textls[120]{Deutung} \penalty0 \textls[120]{der} \penalty0 \textls[120]{\textsc{Gauss}-\textsc{Airy}schen} \penalty0 \textls[120]{Normalgleichungen} (29) \textls[120]{oder} (31).

Die \textsc{Gauss}-\textsc{Airy}schen Normalgleichungen (29) oder (31) lassen folgende einfache geometrische Deutung zu:

Die Vektorsumme der transversalen Pekuliargeschwindigkeiten aller Sterne soll verschwinden. (»transversal« bedeutet wiederum »senkrecht zum Visionsradius«.)

Man verifiziert diese Behauptung am einfachsten an der \textsc{Gauss}schen Fassung (31) durch folgende Betrachtung:

Die transversale Pekuliargeschwindigkeit eines Sterns ist, als Vektor aufgefasst, gleich dem E.-B.-Vektor, vermindert um den Vektor der parallaktischen Verschiebung. Auf der rechten Seite der Gleichungen (31) steht nun \SourceUncertain{schon}{Schon} die lineare E.-B. des Sterns fertig unter dem Summenzeichen. Man braucht sich also nur noch davon zu überzeugen, dass auf der linken Seite dieser Gleichungen unter dem Summenzeichen wirklich die parallaktische Verschiebung steht. Um dies einzusehen, führt man einen Hilfsvektor \(\mathfrak{h}\) ein, der auf dem Visionsradius und auch auf dem parallaktischen Verschiebungsvektor senkrecht steht, nämlich das Vektorprodukt aus den Vektoren \(\mathfrak{r}\) und \(\mathfrak{v}\), wobei

\noindent\(\mathfrak{r}\) die umgekehrte Sonnengeschwindigkeit (\(X\), \(Y\), \(Z\)) (Länge \(R\)),

\noindent\(\mathfrak{v}\) den Visionsradius (\(a\), \(b\), \(c\)) (Länge 1),

\noindent\(X\) die Antiapexdistanz des Sterns, also den Winkel zwischen \(\mathfrak{r}\) und \(\mathfrak{v}\) bedeuten soll.

Der Vektor

\noindent\makebox[0pt][l]{(32)}\hfill$\displaystyle\mathfrak{h}=[\mathfrak{r}\mathfrak{v}]=(h_1,h_2,h_3)\quad\text{(Länge }R\sin X\text{)}$\hfill\null

\noindent hat dann die Komponenten

\noindent\makebox[0pt][l]{(33)}\hfill$\displaystyle h_1=Yc-Zb,\quad h_2=Za-Xc,\quad h_3=Xb-Ya$\hfill\null
\tolerance=1000\emergencystretch=3em
\clearpage\SourceLeaf{503}\HistoricalHead{498}{L}{BEWEGUNG DES SONNENSYSTEMS.\ \ TEIL C.}
\noindent und der Vektor \(\mathfrak{p}\) der parallaktischen Verschiebung ist durch das Vektorprodukt \(\mathfrak{p}\) von \(\mathfrak{v}\) und \(\mathfrak{h}\) gegeben;

\noindent\makebox[4em][l]{(34)}\hfill\(\mathfrak{p}=[\mathfrak{v}\mathfrak{h}]=(p_1,\,p_2,\,p_3)\quad\text{(Länge }R\sin X\text{)}.\)\hfill\mbox{}

Für die Komponenten des Vektors findet man:

\noindent\makebox[4em][l]{(35)}\hfill\(p_1=bh_3-ch_2,\quad p_2=ch_1-ah_3,\quad p_3=ah_2-bh_1\)\hfill\mbox{}

\noindent oder durch Einsetzen der Formeln (33):

\noindent\makebox[4em][l]{(36)}\hfill\(\left\{\begin{array}{l@{\;}l@{\;}l@{\;}l}
p_1= & +X(c^2+b^2) & -Yba & -Zca\\
p_2= & -Xab & +Y(a^2+c^2) & -Zcb\\
p_3= & -Xac & -Ybc & +Z(b^2+a^2).
\end{array}\right.\)\hfill\mbox{}

\noindent Auf der linken Seite der Normalgleichungen (31) steht also unter dem Summenzeichen wirklich der parallaktische Verschiebungsvektor \(\mathfrak{p}=(p_1,p_2,p_3)\) des Sterns mit den kartesischen Koordinaten \(a\), \(b\), \(c\), und die Normalgleichungen (31) nehmen jetzt die folgende einfache Gestalt an:

\noindent\makebox[4em][l]{(37)}\hfill\(\left\{\begin{array}{l}
\Sigma\,[A\,(r\,\Delta s)-p_1]=0\\
\Sigma\,[B\,(r\,\Delta s)-p_2]=0\\
\Sigma\,[C\,(r\,\Delta s)-p_3]=0.
\end{array}\right.\)\hfill\mbox{}

\noindent Damit ist die folgende eingangs aufgestellte Behauptung bewiesen:

Die Normalgleichungen der \textsc{Gauss-Airy}schen Methode verlangen, dass die Vektorsumme der transversalen Pekuliargeschwindigkeiten aller Sterne verschwinden soll.

\begin{center}e) \textls[120]{Mechanische Deutung der Koeffizienten der Normalgleichungen.}\end{center}
Die Formeln (36) besagen, dass die parallaktische Verschiebung eines Sterns gleich dem Drehimpuls ist, den er erführe, wenn er auf der Einheitskugel mit einer der Sonnengeschwindigkeit entsprechenden Winkelgeschwindigkeit um den Antiapex als ruhenden Pol rotieren würde.

Die Koeffizienten von \(X\), \(Y\), \(Z\) in den Normalgleichungen (31) sind die Trägheits- und Deviationsmomente des Sternsystems oder, anders ausgedrückt, die Koeffizienten der Gleichung des Trägheitsellipsoids der Sterngesamtheit, sofern man voraussetzt, dass alle Sterne mit derselben Masse (1) ausgestattet sind und sich im gleichen Abstand (1) von der Sonne befinden. Bei der \textsc{Airy}schen Methode tritt demnach das Trägheitsellipsoid der Sterne selbst auf, während bei der \textsc{Kobold-Harzer}schen Methode das Trägheitsellipsoid ihrer \textsc{Bessel}schen Pole eine Rolle spielte. Während es bei der \textsc{Kobold-Harzer}schen Methode darauf ankam, die Lage der Hauptachsen zu finden, genügt es bei der \textsc{Airy}schen Methode, die Gleichungskoeffizienten des Trägheitsellipsoids zu berechnen, nämlich die Trägheits- und Deviationsmomente, die als Koeffizienten der Unbekannten \(X\), \(Y\), \(Z\) in den linearen Bestimmungsgleichungen (31) auftreten.

\begin{center}f) \textls[120]{Unterschied in der Weiterbehandlung der Normalgleichungen bei} \textls[120]{\textsc{Gauss}} \textls[120]{und} \textls[120]{\textsc{Airy}}.\end{center}
Bis zur Aufstellung der Normalgleichungen (29) bzw. (31) gehen \textsc{Gauss} und \textsc{Airy} völlig zusammen. Sie gehen aber auseinander in der Weiterbehandlung der rechten Seite dieser Gleichungen. \textsc{Airy} setzt für \(r\,.\,\Delta s\) wirklich die lineare E.-B. des einzelnen Sterns ein, so gut es geht, d.\,h. er entnimmt den Betrag der E.-B., \(\Delta s\), den Beobachtungen und setzt (a.\,a.\,O. S.~156) für den Radiusvektor \(r\) den seiner Größenklasse entsprechenden hypothetischen (von F.\,G.\,W. \textsc{Struve} statistisch gewonnenen) Zahlenwert ein. \textsc{Gauss} hingegen geht summarischer vor: Er ersetzt in den Gleichungen (31) die einzelnen linearen Eigenbewegungen \((r\,.\,\Delta s)\) durch ihren Mittelwert \(t\):

\noindent\makebox[4em][l]{(38)}\(t=\) durchschnittliche lineare transversale E.-B. der zur Apexermittlung benutzten Sterne,
\clearpage\SourceLeaf{504}\HistoricalHead{499}{R}{BEMERKUNGEN.}
\noindent und führt anstelle der Geschwindigkeitskomponenten \(X\), \(Y\), \(Z\) dimensionslose Verhältniszahlen \(\xi\), \(\eta\), \(\zeta\) ein, indem er
\par\noindent(39)\hfill\(\displaystyle X=\xi t,\quad Y=\eta t,\quad Z=\zeta t\)\hfill\hphantom{(39)}
\par\noindent setzt. Die Eigengeschwindigkeit der Sonne wird in dieser neuen Bezeichnung ihrem Betrag nach gleich
\par\noindent(40)\hfill\(\displaystyle R=\sqrt{X^2+Y^2+Z^2}\;=\;t\sqrt{\xi^2+\eta^2+\zeta^2}\,.\)\hfill\hphantom{(40)}
\par\noindent Indem \textsc{Gauss} jetzt die Normalgleichungen (31) durch \(t\) kürzt, erhält er sie in der folgenden endgültigen Gestalt:
\par\noindent(41)\hfill\(\displaystyle \left\{\begin{array}{@{}l@{\;}l@{\;}l@{\;}l@{}} {}+\xi\,\Sigma(b^2+c^2) & {}-\eta\,\Sigma ab & {}-\zeta\,\Sigma ac & {}=\Sigma A\\ {}-\xi\,\Sigma ab & {}+\eta\,\Sigma(c^2+a^2) & {}-\zeta\,\Sigma bc & {}=\Sigma B\\ {}-\xi\,\Sigma ac & {}-\eta\,\Sigma bc & {}+\zeta\,\Sigma(a^2+b^2) & {}=\Sigma C,\end{array}\right.\)\hfill\hphantom{(41)}
\par\noindent in der nur noch Verhältniszahlen ohne physikalische Dimension auftreten. Die drei Unbekannten \(\xi\), \(\eta\), \(\zeta\) sind die durch \(-t\) dividierten Geschwindigkeitskomponenten der Sonne. Ferner bezeichnet \textsc{Gauss} auf seinen Rechenblättern aus dem Jahr 1838, S. 469---471, (vgl. den Brief an \textsc{Olbers} vom 5. April 1838, S. 441) mit \(\Omega\) die Quadratsumme der übrig bleibenden »Fehler«, das heißt also die Quadratsumme der durch die Maßeinheit \(t\) (vgl. Formel (38)) dividierten linearen transversalen Pekuliargeschwindigkeiten der \(n\) benutzten Sterne, und berechnet \(\Omega\) nach einer der bekannten Regeln der Ausgleichsrechnung; beispielsweise gibt er folgende Formel an:
\par\noindent(42)\hfill\(\displaystyle \Omega=\Sigma\left\{\left(\frac{\text{lin. transvers. Pek.-Geschw.}}{t}\right)^{2}\right\}=n-\xi\,\Sigma A-\eta\,\Sigma B-\zeta\,\Sigma C.\)\hfill\hphantom{(42)}
\par\noindent\(\Omega\) ist, im Vergleich zur Anzahl \(n\) der benutzten Sterne, \textls[120]{der durch die Sonnenbewegung nicht mehr wegerklärbare Rest} der beobachteten Eigenbewegungen der Sterne.

Die vorstehende Entwicklung hat den Zweck, \textls[120]{die Wesensgleichheit dieser endgültigen \textsc{Gauss}schen Apexmethode mit der \textsc{Airy}schen Methode} ins Licht zu rücken; es wird jedoch nicht behauptet, \textsc{Gauss} habe seine Methode gerade auf dem angegebenen Weg gewonnen. Insbesondere findet sich für die vermutete Einführung der in (38) definierten Maßeinheit \(t\) keine Belegstelle in \textsc{Gauss}' Papieren. Es bleibt vielmehr ungewiss, welcher Gedankengang \textsc{Gauss} auf seine Apexformeln (41) geführt haben mag. Er spricht sich auffälligerweise nirgends darüber aus, dass er sie hier als »die echte und am ungezwungensten mit der Wahrscheinlichkeitsrechnung zu verknüpfende Methode« (S. 424) bezeichnet und dass er sie in seinem Brief an \textsc{Olbers} vom 5. April 1838 (S. 442) »ein willkürfreies Prinzip« nennt, »das eine ganz direkte Bestimmung des Endresultats gibt«; dies sind die einzigen Anhaltspunkte, die er uns über die Erfindung der \textsc{Airy}schen Methode überliefert hat.

37) Vgl. die Anmerkung 21, Formel (24).

38) Der Nenner \(m\) ist hier zu streichen. Der Sachverhalt, den \textsc{Gauss} hier im Auge hat, ist durch Formel (40) der Anm. 36 klargestellt.

39) Gemeint ist die im Brief an \textsc{Olbers} vom 18. Dezember 1821, S. 409---410, aufgestellte Bedingung \(\Sigma(P'Q)^2=\) Minimum; die im selben Brief, S. 411, angedeutete Methode, bei der nur die Richtungen der E.-B. berücksichtigt werden, bezeichnet \textsc{Gauss} in seinem Brief an \textsc{Olbers} vom 15. Januar 1822, S. 416, (vorübergehend) als seine zweite Methode.

\begin{center}\rule{.18\textwidth}{.4pt}\end{center}
\clearpage\SourceLeaf{505}\HistoricalHead{500}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL C.}
\begin{center}\textls[120]{Bemerkungen zu \textsc{Gauss}' Briefwechsel mit \textsc{Bessel} vom Winter 1822---1823,}\\ \textls[120]{Seite 426---427.}\end{center}
Dieser Briefwechsel ergibt auf \textsc{Gauss}' Seite nichts Neues, da \textsc{Gauss} seine eigenen Apexresultate selbst »ganz fremd« geworden sind; er gibt aber \textsc{Bessel} Anlass, seine abwartende Haltung in der Apexfrage näher zu begründen.

40) Über die Göttinger Preisfrage vom Jahr 1819 vgl. die Anm. 1, S. 483.

41) Vgl. die auf Seite 408 und 416---425 abgedruckten vier ersten Apexbriefe von \textsc{Gauss} an \textsc{Olbers}.

42) \textsc{Bessel} war demnach zwar über \textsc{Olbers}' Apexberechnung durch \textsc{Olbers}' Brief vom 24. Dezember 1821, S. 411, unterrichtet, nicht aber über die Apexuntersuchungen von \textsc{Gauss}.

43) \textsc{Gauss} spielt hier auf die das Apexproblem betreffende Stelle in \textsc{Bessels} \textit{Fund. Astron.}, S. 308---310 an. \textsc{Bessel} äußert sich über die Gründe, die ihm eine weitere Beschäftigung mit Apexberechnungen nicht ratsam erscheinen ließen, in seinem Antwortbrief, S. 427.

44) \textsc{Gauss} spricht seinen Vorsatz, seine alten Apexuntersuchungen vom Winter 1821---22 wieder aufzunehmen, am 15. November 1822 und am 5. November 1823 in seinen Briefen an \textsc{Bessel} sowie anscheinend auch im Mai 1823 mündlich gegenüber \textsc{Olbers} (Anm. 47) aus, scheint ihn aber erst 1838 verwirklicht zu haben.

45) Über \textsc{Gauss}' unausgeführt gebliebenen Plan, selbst Eigenbewegungsbeobachtungen am Meridiankreis anzustellen, vgl. Anm. 30 und 49.

46) Mit dem »besonderen Weg« meint \textsc{Gauss} vermutlich seine graphisch-abzählende Apexermittlung, Anm. 34; darauf scheint wenigstens der Ausdruck »ziemlich prononciert« hinzudeuten.

\begin{center}\rule{0.18\textwidth}{0.4pt}\end{center}

\begin{center}\textls[120]{Bemerkungen zu \textsc{Olbers}' Briefwechsel mit \textsc{Gauss} in den Jahren 1823 und 1826,}\\ \textls[120]{die Apexberechnung betreffend.}\end{center}
Die S. 429---430 abgedruckten Briefstellen betreffen die Hin- und Hersendung von \textsc{Gauss}' vier ersten Apexbriefen (S. 408, 416---425) und zeigen die besondere Wichtigkeit, die \textsc{Gauss} und \textsc{Olbers} diesen Briefen beimessen. \textsc{Olbers} erörtert den Einfluss der fehlerhaften Präzessionskonstante auf die Apexberechnung und eine interessante Parallele mit dem Apexproblem der geozentrischen Kometenbewegungen.

\begin{center}\textls[120]{Einzelanmerkung:}\end{center}
47) Augenscheinlich hat \textsc{Gauss}, als er in der zweiten Maihälfte 1823 \textsc{Olbers} in Bremen besuchte, diesen um Rückgabe seiner (\textsc{Gauss}') vier Apexbriefe aus dem Winter 1821---1822 gebeten; \textsc{Olbers} hat sie im Oktober 1823 an \textsc{Gauss} übersandt, und \textsc{Gauss} hat sie sich im Juni-Juli 1826 abschreiben lassen, ehe er sie an \textsc{Olbers} zurücksandte. Diese Abschrift der vier ersten Apexbriefe ist noch im Nachlass vorhanden und besonders wichtig durch den von \textsc{Gauss} an ihrem Schluss angebrachten, im Originalbrief fehlenden, auf Seite 440 abgedruckten Zusatz über die zu erwartende Streuung in den Positionswinkeln der Eigenbewegungen der Sterne.

\begin{center}\rule{0.18\textwidth}{0.4pt}\end{center}

\begin{center}\textls[120]{Bemerkungen zu \textsc{Gauss}' Brief an \textsc{Bessel} vom 5. November 1823, S. 430.}\end{center}
Diese Briefstelle gibt Aufschluss über \textsc{Gauss}' Bemühungen, besseres Eigenbewegungsmaterial als Grundlage für eine neue Apexberechnung zu erlangen.

\begin{center}\textls[120]{Einzelanmerkungen:}\end{center}
48) \textsc{Gauss}' Apexberechnungen lag im Winter 1821---22 die von \textsc{Bessel} in den \textit{Fund. Astron.} gegebene Katalogvergleichung zwischen \textsc{Bradley} und \textsc{Piazzi} zugrunde; nun aber verwirft \textsc{Gauss} \textsc{Piazzis} Katalog.
\clearpage\SourceLeaf{506}\HistoricalHead{501}{R}{BEMERKUNGEN.}
49) Wie \textsc{Gauss} in seinem Brief vom 16. Februar 1838 an \textsc{Argelander} erwähnt, blieb sein Plan, selbst Eigenbewegungsbeobachtungen am Meridiankreis anzustellen, aus Zeitmangel unausgeführt. Über \textsc{Gauss}' frühere Bestimmungen von Eigenbewegungen aus eigenen Beobachtungen im Jahre 1820, die er in seinem Brief an \textsc{Olbers} vom 22. Januar 1822 (S. 422) erwähnt, siehe S. 343, 346, 354, 355 dieses Bandes.

\begin{center}\rule{.18\textwidth}{.4pt}\end{center}

\begin{center}\textls[120]{Bemerkungen zu} \textsc{Gauss}' \textls[120]{Brief an} \textsc{Argelander} \textls[120]{vom 16. Februar 1838}, S. 433.\end{center}

Das Erscheinen von \textsc{Argelanders} Apexarbeit vom Jahre 1837 gibt \textsc{Gauss} Veranlassung, \textsc{Argelander} in seine Apexuntersuchungen vom Winter 1821---22 einzuweihen. Dass sich \textsc{Gauss} hierbei auf seine graphisch-abzählende Methode und seine Formel für die Häufigkeit retrograder Sterne beschränkt, dagegen seine »\textsc{Airy}sche Methode« gar nicht erwähnt, braucht nicht als Zurücksetzung oder Zurückhaltung gegenüber der letzteren gedeutet zu werden, sondern kann daran liegen, dass \textsc{Gauss} die \textsc{Airy}sche Methode im Februar 1838 als noch nicht erprobt ansah oder seine Notizen über sie gerade nicht zur Hand hatte.

\begin{center}\textls[120]{Einzelanmerkungen}:\end{center}

50) \textsc{Argelanders} Apexuntersuchungen befinden sich an folgenden beiden Stellen:

a) \textsc{Fr. Argelander}, \textit{Über die eigene Bewegung des Sonnensystems, hergeleitet aus den eigenen Bewegungen der Sterne} (vorgelesen am 3. Februar 1837), Mémoires présentés à l'Académie des Sciences de St. Pétersbourg par divers savants, Petersburg 1837, pag. 561---605. \textsc{Gauss} benutzt offenbar einen Sonderdruck, der die Seitenzahlen 1 bis 45 trägt. Zu diesem Sonderdruck war ein Druckfehlerverzeichnis auf einem besonderen losen Blatt ausgegeben worden. Ein Exemplar dieses Druckfehlerverzeichnisses befindet sich in \textsc{Gauss}' handschriftlichem Nachlass. Es ist von besonderer Wichtigkeit wegen der handschriftlichen Notizen, für die \textsc{Gauss} die freie Rückseite des Blatts benutzt hat. Einen Abdruck dieser Notizen siehe S. 438---439.

Das Druckfehlerverzeichnis selbst sei hier, da es wohl nicht allgemein zugänglich ist, nachstehend abgedruckt:

\begin{center}\adjustbox{max width=\linewidth}{\begin{tabular}{@{}l r@{\;${=}$\;}l|l r l|l|l@{}}
\multicolumn{6}{l}{} & \multicolumn{1}{|c|}{statt} & \multicolumn{1}{c}{lies}\\
\hline
pag. & 4 & 564 & Zeile & 17 & (nicht 27) & seine & jene\\
» & 11 & 571 & Zeile & 21 & & Reibungen & Richtungen\\
» & 13 & 573 & Zeile & 19 & & auf den & auf dem\\
» & 14 & 574 & Zeile & 20 & & $-\,$Cotg $d$ & $-\,$Cotg $d_1$\\
» & 20 & 580 & Zeile & 20 & & gewiss & gering\\
» & 21 & 581 & Zeile & 16 & & eines & einer\\
» & 27 & 587 & Zeile & 6 & & $d\psi'$ Sin $\delta$ & $d\psi'$ Sin $\chi$\\
» & 27 & 587 & Zeile & 6 & & Cos Tg$D$ Cotg $(\alpha-A)$ & Cos $\delta$ Tg$D$ Cotg $(\alpha-A)$\\
» & 27 & 587 & Zeile & 20 & & erweitert & erleichtert\\
» & 27 & 587 & Zeile & 26 & & Richtungsgleichungen & Bedingungsgleichungen\\
» & 28 & 588 & Zeile & 1 & \multicolumn{1}{|l|}{} & Zeiten & Zeichen\\
» & 30 & 590 & Zeile & 9 & \multicolumn{1}{|l|}{} & drittehalb & achtehalb\\
» & 34 & 594 & No. & 14 & \multicolumn{1}{|l|}{Col. $\psi'$} & $124^0\,\SourceUncertain{55}{35}'$ & $124^0\,45'$\\
» & 35 & 595 & No. & 419 & \multicolumn{1}{|l|}{Col. $\psi$} & $346^0\,47'$ & $346^0\,37'$\\
» & 36 & 596 & No. & 41 & \multicolumn{1}{|l|}{Col. $\psi'-\psi$} & \phantom{0}$37^0\,22'$ & \phantom{0}$33^0\,22'$\\
» & 38 & 598 & No. & 246 & \multicolumn{1}{|l|}{Col. $\psi$} & $223^0\,46'$ & $123^0\,46'$\\
» & 38 & 598 & No. & 217 & \multicolumn{1}{|l|}{} & No. 217 & No. 277\\
» & 41 & 601 & Zeile & 18 & \multicolumn{1}{|l|}{} & nah & nahe\\
» & 41 & 601 & Zeile & 19 & \multicolumn{1}{|l|}{} & undedeutende & unbedeutende\\
» & 42 & 602 & Zeile & 23 & \multicolumn{1}{|l|}{} & im Raume & im Perseus\\
\end{tabular}}\end{center}
\clearpage\SourceLeaf{507}\HistoricalHead{502}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL C.}
\noindent b) \textsc{Fr. Argelander}, \textit{Über die eigene Bewegung des Sonnensystems}, Astronomische Nachrichten Band 16, Altona 1839, Seite 43---56 (nebst Berichtigung Seite 284) und Band 17 (1840), Seite 209---216.

51) Über die Göttinger Preisfrage vgl. Anm. 1.

52) Der äußere Anlass war wohl \textsc{Olbers}' Apexberechnung S. 406.

53) \textsc{Gauss}' vier erste Apexbriefe an \textsc{Olbers} siehe Seite 408, 416---425.

54) Siehe die Figur auf Seite 451.

55) Im Erstabdruck dieses Briefs, Astron. Nachr. Bd. 183, Seite 187, Zeile 30---32 von oben ist zu berichtigen
\begin{center}\begin{tabular}{@{}l@{\qquad}l@{\quad}l@{}}
\(\omega\) Herculis & in & \(w\) Herculis\\
\(z\) (\(\zeta\)?) Sagittae & in & \(z\) Sagittae\\
\(\gamma\) Ceti & in & \(\tau\) Ceti.
\end{tabular}\end{center}
\noindent Über die Bezeichnung »\(z\) Sagittae« vgl. die Fußnote 2, Seite 454.

56) In \textsc{Gauss}' viertem Apexbrief an \textsc{Olbers}, Seite 423---424.

57) \textsc{Gauss}' sechste Apexdefinition vom 29. Januar 1822, die hier wieder anklingt, begründet er ausführlicher in der auf S. 438 abgedruckten Notiz. Hingegen ist von den hier von \textsc{Gauss} als »angefangen, aber nicht vollendet« bezeichneten Rechnungen im Nachlass nichts vorhanden.

58) \textsc{Gauss}' Verzeichnis dieser 72 (nicht 70) für \textsc{Argelander}s Apex ungünstigen Sterne siehe S. 439.

59) Über \textsc{Gauss}' Formel für die Wahrscheinlichkeit retrograder Sterne vgl. Anm. 15, Seite 488.

\begin{center}\rule{.25\textwidth}{.4pt}\end{center}

\begin{center}\textls[120]{Bemerkungen zu der auf Seite} 438---439 \textls[120]{abgedruckten Notiz von} \textls[120]{\textsc{Gauss}}.\end{center}

60) Diese Notiz befindet sich auf der freien Rückseite des bereits in Anm. 50 erwähnten gedruckten Druckfehlerverzeichnisses. Sie ist als gleichzeitig mit \textsc{Gauss}' Brief vom 16. Februar 1838 an \textsc{Argelander} entstanden anzusehen und deswegen wichtig, weil sie einen klaren Einblick in den Gedankengang gewährt, der \textsc{Gauss} bereits am 22. Januar 1822 zu seiner merkwürdigen sechsten Apexdefinition geführt hatte (vgl. Anm. 26). Die Gedankenentwicklung ist wohl ohne Weiteres verständlich: \(P\) ist der im Großkreis der beobachteten Eigenbewegung \(90^0\) vor dem Stern gelegene Punkt der Himmelskugel, \(Q\) der »\textsc{Bessel}sche Pol« der beobachteten Eigenbewegung, \(R\) der Antiapex, \(SR=\vartheta\) die Antiapexdistanz des Sterns, \(\psi\) die Positionswinkeldifferenz der beobachteten gegenüber der parallaktischen Bewegung des Sterns \(S\). \(\alpha\) ist die Anzahl der günstigen, \(\beta\) die Anzahl der ungünstigen (»retrograden«) Sterne. Für die günstigen ist \(\psi<90^0\), für die retrograden \(\psi>90^0\). In der Figur 5, S. 438, muss man sich von \(R\) aus die Großkreise nach \(S\), \(P\) und \(Q\) gezogen denken.

61) Es folgt dann, S. 439, ein Nummernverzeichnis der 72 für \textsc{Argelander}s Apex ungünstigen (retrograden) Sterne (\textsc{Gauss} schreibt »71 Sterne«, weil er No. 459 anfänglich übersehen hatte), und schließlich --- und das verdient besondere Beachtung --- eine Zusammenstellung derjenigen \textsc{Argelander}schen Sterne, deren beobachtete Eigenbewegung auf ihrer parallaktischen Bewegung ungefähr senkrecht steht (Winkel \(\psi\) zwischen \(\pm 80^0\) und \(\pm 100^0\)). (Z. B. findet \textsc{Argelander} für Stern No. 495 den Winkel \(\psi-\psi'=-80^0\,13'\), wie man durch Nachschlagen bei \textsc{Argelander}, in der oben, Anm. 50, unter a) genannten Abhandlung, S. 595, 2. Zeile von unten, leicht bestätigt. Was \textsc{Gauss} hier \(\psi\) nennt, heißt bei \textsc{Argelander} \(\psi-\psi'\).) \textsc{Gauss} erhält das Ergebnis, dass von den 390 \textsc{Argelander}schen Sternen 23 einen Positionswinkel \(\psi\) zwischen \(\pm 80^0\) und \(\pm 100^0\) haben. Von hier führt offenbar eine Gedankenbrücke zu jener \textsc{Gauss}schen Formel [55] für die Wahrscheinlichkeitsfunktion des Positionswinkels der Eigenbewegungen der Sterne,- die auf S. 440 abgedruckt und in der folgenden Anmerkung begründet ist. Von einer zahlenmäßigen Auswertung jener Formel findet sich allerdings auch hier nichts. Man kann sich aber wohl denken, dass \textsc{Gauss} sie als Kriterium
\clearpage\SourceLeaf{508}\HistoricalHead{503}{R}{BEMERKUNGEN.}
\noindent benutzen wollte, um die Hypothese von der zufälligen Verteilung der Pekuliarbewegungen, auf der diese Formel beruht, an der Erfahrung statistisch zu prüfen.

62) \textls[120]{Ableitung der \textsc{Gauss}schen Formel für die Häufigkeitsfunktion des Positionswinkels der Eigenbewegung der Sterne.}

Es ist nicht bekannt, auf welchem Weg \textsc{Gauss} seine oben (S. 440) aus dem Nachlass mitgeteilte Formel [55] gefunden hat. Dass diese Formel unter der Voraussetzung

\smallskip\par\noindent\makebox[\linewidth]{\rlap{\hspace*{2.2em}(43)}\hfill\(0^0\leqq\vartheta\leqq90^0\)\hfill}\par\smallskip
\noindent richtig ist, lässt sich folgendermaßen zeigen:

\begin{center}
\GaussFigure{g-063}{
}
\end{center}

Es sei in der Figur, in der die Zeichenebene links senkrecht zum Visionsradius gedacht ist,

\smallskip\par\noindent\makebox[\linewidth]{\rlap{\hspace*{2.2em}(44)}\hfill\(\displaystyle\overline{ES}=\cos u=\frac{\sin\chi}{a}\)\hfill}\par\smallskip
\noindent diejenige parallaktische Verschiebung au der um die Sonne \(S\) geschlagenen Einheitskugel, die ein Stern in der Apexdistanz \(\chi\) erfährt, wenn die Eigengeschwindigkeit der Sonne gleich

\smallskip\par\noindent\makebox[\linewidth]{\rlap{\hspace*{2.2em}(45)}\hfill\(\displaystyle R=\frac{1}{a}\)\hfill}\par\smallskip
\noindent gesetzt wird. Die Pekuliargeschwindigkeit des Sterns sei durch den Vektor \(\overline{SZ}\) nach Größe und Richtung dargestellt. Dann ist \(\overline{EZ}\) die beobachtbare Eigenbewegung des Sterns in der zum Visionsradius senkrecht gedachten Zeichenebene. Parallel zum Visionsradius denken wir uns durch den Punkt \(E\) zwei Ebenen gelegt; die eine, \(\overline{ES}\), soll durch den Mittelpunkt \(S\) der Einheitskugel gehen, die andere, \(\overline{EM}\), mit der ersteren einen vorgegebenen spitzen Winkel \(\vartheta\) bilden, sodass sie die Oberfläche der Einheitskugel in einem Kleinkreis (Figur rechts) \(VE_1\,WE_2\) schneidet. Die Spur der letzteren Ebene in der Zeichenebene sei mit \(\overline{VW}\) bezeichnet, sodass Winkel \(SEW=\vartheta\) ist. Durch diese beiden Ebenen \(\overline{ES}\) und \(\overline{VEW}\) zerfällt die Einheitskugel in vier jeweils von einem Großkreisbogen und einem Kleinkreisbogen begrenzte Zwickel, die \textsc{Gauss} mit \(F_1\), \(E_2\), \(F_3\) und \(F_4\) bezeichnet (vgl. auch die Figur Seite 440). \(F_1\) und \(F_3\) sind spitze, \(F_2\) und \(F_4\) stumpfe Zwickel, da ja \(\vartheta\) als spitzer Winkel vorausgesetzt wurde. Die notwendige und hinreichende Bedingung dafür, dass der Positions-
\clearpage\SourceLeaf{509}\HistoricalHead{504}{L}{BEWEGUNG DES SONNENSYSTEMS.\ \ TEIL C.}
\noindent winkel der beobachteten E.-B. relativ zur Richtung der parallaktischen Bewegung, also die Größe \(\omega=\psi'-\psi\) in \textsc{Argelanders} Sinn, zwischen \(\pi-\vartheta\) und \(\pi\) liegt, ist dann die, dass der Punkt \(Z\) im Zwickel \(F_1\) liegt. Sieht man nun jede Raumrichtung als gleich wahrscheinlich für die Pekuliarbewegung an, so ist \textls[120]{die Wahrscheinlichkeit} dafür, dass \(\omega=\psi'-\psi\) zwischen \(\pi-\vartheta\) und \(\pi\) liegt, \textls[120]{durch den Flächeninhalt des Zwickels \(F_1\) in Teilen der gesamten Oberfläche der Einheitskugel gegeben}, und es ist also nur noch nötig, den Flächeninhalt des Zwickels \(F_1\) zu berechnen.

Zum Zweck dieser Berechnung lege man unendlich nahe bei \(\overline{VW}\) eine Parallelebene zur Schnittebene \(\overline{VW}\) und berechne zunächst denjenigen infinitesimalen Streifen \(\Delta F_1\) des Zwickels \(F_1\), der zwischen die beiden unendlich nahe benachbarten Ebenen \(\overline{VW}\) fällt. Man kann sich die Parallelebene zu \(\overline{VW}\) etwa dadurch entstanden denken, dass der Punkt \(E\) um ein infinitesimales Stück \(d(\cos u)\) von \(S\) wegrückt und die Ebene \(\overline{VW}\) dabei mitnimmt. Die infinitesimale Höhe des gesuchten Zwickelstreifens \(\Delta F_1\) lässt sich dann leicht zu \(\sin\vartheta\,.\,d(\cos u):r\) berechnen, wenn \(r\) die Hälfte der Sehne \(VW\), also \(r={}^1\!/_2\,VW=MW\) bedeutet. Die Grundlinie des trapezförmigen Zwickelstreifens \(\Delta F_1\) erscheint in ihrer wahren Größe in Gestalt des Kreisbogens \(E_1VE_2\) der Figur rechts, die die Kugelschnittfläche \(VEW\) in die Zeichenebene umgelegt zeigt. \(E_1EE_2\) ist eine zum Visionsradius parallele Kugelsehne, und wegen der Rotationssymmetrie der Kugel um den Durchmesser \(SE\) sind die Strecken \(EE_1\) und \(EE_2\) der Figur rechts ebenso lang wie die zu \(SE\) senkrechte Strecke \(EE_3\) der Figur links, also gleich \(\sin u\). \(EM\) ist in beiden Figuren mit \(p\) bezeichnet, der halbe Öffnungswinkel \(E_1MV\) des Bogens \(E_1VE_2\) heiße \(s\). Dann hat der Bogen \(E_1VE_2\) die Bogenlänge \(2rs\), und der gesuchte Flächeninhalt des Zwickelstreifens \(\Delta F_1\) von \(F_1\) beträgt

\medskip\noindent\hspace*{2em}(46)\hfill\(\Delta F_1=2rs\sin\vartheta\,.\,d(\cos u):r.\)\hfill\hphantom{\hspace*{2em}(46)}\medskip

\noindent Man hat also

\medskip\noindent\hspace*{2em}(47)\hfill\(\displaystyle\frac{1}{2}F_1=\int\limits_{\cos u}^{1}s\sin\vartheta\,.\,d\,(\cos u)\)\hfill\hphantom{\hspace*{2em}(47)}\medskip

\noindent als Funktion von \(u\) und \(\vartheta\) zu berechnen, wobei gemäß den Figuren

\medskip\noindent\hspace*{2em}(48)\hfill\(\displaystyle\mathrm{tang}\,s=\frac{\sin u}{p}=\frac{\mathrm{tang}\,u}{\cos\vartheta}\)\hfill\hphantom{\hspace*{2em}(48)}\medskip

\noindent zu setzen ist. Die in (47) verlangte Integration gestaltet sich besonders einfach durch folgenden Kunstgriff:

\noindent\begin{minipage}[t]{.42\textwidth}\vspace{0pt}\centering
\GaussFigure{g-064}{\begin{tikzpicture}[scale=0.78,font=\sffamily\small]
\coordinate (U) at (6.35,0);
\coordinate (B) at (1.35,-1.8);
\coordinate (C) at (1.35,-3.3);
\coordinate (D) at (1.35,-4.2);
\coordinate (A) at (4.52,-2.05);
\coordinate (P) at (5.35,-2.02);
\coordinate (Q) at (4.93,-2.52);
\draw (B) -- (C);
\draw[densely dotted] (C) -- (D);
\draw (B) .. controls (3.0,-2.1) .. (A);
\draw (C) .. controls (3.3,-3.05) .. (A);
\draw (A) .. controls (5.4,-1.35) .. (U);
\draw (A) -- (P);
\draw (A) -- (Q);
\draw[dashed] (P) .. controls (5.85,-1.3) .. (U);
\draw[dashed] (P) -- (Q);
\draw[dashed] (Q) .. controls (3.6,-3.9) .. (D);
\draw (1.35,-2.3) arc[start angle=-90,end angle=-12,radius=0.5];
\draw (1.85,-3.38) arc[start angle=-5,end angle=90,radius=0.5];
\draw (1.88,-4.38) arc[start angle=-30,end angle=90,radius=0.55];
\draw (3.85,-2.38) arc[start angle=210,end angle=180,radius=0.7];
\foreach \p in {U,B,C,D,A,P,Q} \draw[fill=white] (\p) circle (0.08);
\node[above] at (6.35,0.25) {U};
\node[above] at (1.35,-1.55) {B};
\node[above] at (4.35,-1.75) {A};
\node[left] at (1.25,-3.2) {C};
\node at (2.95,-1.7) {s};
\node[left] at (1.3,-2.55) {u};
\node at (2.85,-2.95) {t};
\node at (1.6,-2.05) {\(\vartheta\)};
\node at (1.55,-3.0) {90};
\node at (1.6,-3.95) {90};
\node at (1.5,-4.2) {\(\vartheta\)};
\node at (4.1,-2.15) {\(\alpha\)};
\node at (4.95,-1.82) {ds};
\node[rotate=-60] at (5.15,-2.5) {dt};
\node[rotate=52] at (5.45,-1.1) {90\(^0\) - t};
\draw (0.95,-3.35) .. controls (0.75,-3.4) and (0.85,-3.7) .. (0.7,-3.75) .. controls (0.85,-3.8) and (0.75,-4.1) .. (0.95,-4.15);
\node[left] at (0.7,-3.75) {du};
\end{tikzpicture}}
\end{minipage}\hfill
\begin{minipage}[t]{.56\textwidth}\vspace{0pt}
\hspace*{\parindent}Laut Formel (48) stehen die Größen \(s\), \(u\) und \(\vartheta\) in derselben Abhängigkeit voneinander wie Hypotenuse, Kathete und eingeschlossener Winkel eines rechtwinkligen sphärischen Dreiecks. Man konstruiert also auf einer Hilfskugel ein rechtwinkliges sphärisches Dreieck \(BCA\), in dem an der Ecke \(C\) ein rechter Winkel, an der Ecke \(B\) der spitze Winkel \(\vartheta\) liegen und die Seite \(BC\) gleich \(u\) sein soll (vgl. nebenstehende Figur). Die Hypotenuse \(BA\) wird dann gleich \(s\) sein. Der Winkel an der Ecke \(A\) heiße \(\alpha\), die Kathete \(CA\) heiße \(t\). Im sphärischen Dreieck \(BCA\) ist dann der Winkel \(\alpha\) gegeben durch die Formel
\end{minipage}

\medskip\noindent\hspace*{2em}(49)\hfill\(\cos\alpha=\sin\vartheta\,.\,\cos u.\)\hfill\hphantom{\hspace*{2em}(49)}\medskip

\noindent Daraus folgt, dass der Winkel \(\alpha\) auch in der vorigen Figur auftritt, dass dort nämlich die Strecke \(MS\) gleich \(\cos\alpha\) ist.
\clearpage\SourceLeaf{510}\HistoricalHead{505}{R}{BEMERKUNGEN.}\HistoricalFoot{XI1.}{64}
Indem man in Formel (47) \(\cos\alpha\) durch die Formel (49) einführt und partiell integriert, erhält man zunächst
\begin{flalign*}
\text{(50)}&& \int s\,.\,\sin\vartheta\,.\,d\,(\cos u)=\int s\,.\,d\,(\cos\alpha)\;=\;s\,.\,\cos\alpha-\int\cos\alpha\,.\,ds. &&
\end{flalign*}
Um das Integral \(\int\cos\alpha\,.\,ds\) zu berechnen, variiert man das Hilfsdreieck \(BCA\) in der Weise, dass man die Seite \(BC\) über \(C\) hinaus um ein infinitesimales Stück \(du\) verlängert, ohne die Winkel bei \(B\) und \(C\) zu ändern. Die Ecke \(A\) wandert dabei in der Verlängerung von \(BA\) um ein Stück \(ds\) weiter, die Kathete \(CA=t\) wächst um ein Stück \(dt\). Eine leichte Zwischenrechnung ergibt das ohnehin plausible Resultat:
\begin{flalign*}
\text{(51)}&& \cos\alpha\,.\,ds\;=\;dt. &&
\end{flalign*}
\noindent Hiermit ist die in Formel (47) geforderte Integration bereits ausgeführt: Man hat
\begin{flalign*}
\text{(52)}&& \int s\,.\,\sin\vartheta\,.\,d\,(\cos u)\;=\;s\,.\,\cos\alpha-t. &&
\end{flalign*}
\noindent Die obere Integrationsgrenze \((\cos u=1)\) liefert keinen Beitrag, weil das Hilfsdreieck \(BCA\) für \(u=0\) auf einen Punkt zusammenschrumpft; es ergibt sich also als Endformel für \(F_1\)
\begin{flalign*}
\text{(53)}&& \tfrac{1}{2}F_1\;=\;t-s\,.\,\cos\alpha. &&
\end{flalign*}
\noindent Das ist bereits die von \textsc{Gauss} S. 440 angegebene Formel, da ja im Dreieck \(BCA\)
\begin{flalign*}
\text{(54)}&& \operatorname{tang}t &= \sin u\,.\,\operatorname{tang}\vartheta &&\\
\text{(55)}&& t &= \operatorname{arc}\operatorname{tang}(\sin u\,.\,\operatorname{tang}\vartheta) &&
\end{flalign*}
\noindent und zufolge (48)
\begin{flalign*}
\text{(56)}&& s &= \operatorname{arc}\operatorname{tang}(\operatorname{tang}u:\cos\vartheta) &&
\end{flalign*}
\noindent ist. Der Flächeninhalt des Zwickels \(F_2\) ergibt sich unmittelbar aus der Formel (53), weil ja \(F_1\) und \(F_2\) zusammen eine Kugelhaube von der Höhe \(MY=1-\cos\alpha\) bilden. Entsprechend bilden \(F_3\) und \(F_4\) zusammen eine Kugelhaube von der Höhe \(1+\cos\alpha\), und \(F_1\) und \(F_4\) zusammen eine Halbkugel. Die Formeln
\begin{flalign*}
\text{(57)}&& F_1+F_2 &= 2\pi(1-\cos\alpha) &&\\
\text{(58)}&& F_1+F_4 &= 2\pi &&\\
\text{(59)}&& F_3+F_4 &= 2\pi(1+\cos\alpha) &&
\end{flalign*}
\noindent liefern also unmittelbar \(F_2\), \(F_4\) und \(F_3\), wenn man durch Formel (53) \(F_1\) berechnet hat.

Anstatt die Formeln (57) bis (59) zu benutzen, hätte man den Flächeninhalt der Zwickel \(F_2\), \(F_3\), \(F_4\) auch unmittelbar durch ein analoges Integrationsverfahren auswerten können und gefunden:
\begin{flalign*}
\text{(60)}&& \frac{1}{2}F_2=\int\limits_{\cos u}^{1}(\pi-s)\sin\vartheta\,.\,d\,(\cos u)+\pi(1-\sin\vartheta) &= \pi-t-(\pi-s)\cos\alpha, &&\\[2ex]
\text{(61)}&& \frac{1}{2}F_3=\int\limits_{-1}^{\cos u}(\pi-s)\sin\vartheta\,.\,d\,(\cos u)-\pi\sin\vartheta\qquad\qquad &= t+(\pi-s)\cos\alpha, &&\\[2ex]
\text{(62)}&& \frac{1}{2}F_4=\int\limits_{-1}^{\cos u}s\sin\vartheta\,.\,d\,(\cos u)+\pi\qquad\qquad\qquad\qquad &= \pi-t+s\cos\alpha. &&
\end{flalign*}
\begin{center}\rule{4cm}{0.4pt}\end{center}
\clearpage\SourceLeaf{511}\HistoricalHead{506}{L}{BEWEGUNG DES SONNENSYSTEMS. TEIL C. BEMERKUNGEN.}
\begin{center}\textls[120]{Verzeichnis der vor- und nachgaussischen Literatur über die Bewegung des Sonnensystems, auf die im Vorigen Bezug genommen ist.}\end{center}
\begin{enumerate}
\item[1.] \textsc{James Bradley}, \textit{London Phil. Trans. 1748.} Die betreffende Stelle ist weiter oben, S. 448---449, wieder abgedruckt.
\item[2.] \textsc{Wilhelm Herschel}, drei Abhandlungen in den \textit{London Phil. Trans. 1783, 1805 und 1806} = \textit{Scientific papers}, vol. \textbf{1}, p. 108; vol. \textbf{2}, p. 317; vol. \textbf{2}, p. 338; vgl. die Fußnote S. 449.
\item[3.] F. W. \textsc{Bessel}, \textit{Fundamenta Astronomiae pro anno 1755 deducta ex observationibus viri incomparabilis James Bradley}, Regiomonti 1818, p. 308---310 (Einführung und Tabelle der »\textsc{Bessel}schen Pole«). Hierzu als Ergänzung eine auf Seite 427 abgedruckte Briefstelle, die auch eine Definition des Apex enthält.
\item[4.] \textsc{Fr. Argelander}, drei Abhandlungen, vgl. Anm. 50.
\item[5.] A. \textsc{Bravais}, \textit{Mémoire sur le mouvement propre du système solaire dans l'espace}, Journal de mathématiques pures et appliquées, première série, tome \textbf{8}, année 1843, Paris 1843, p. 435---488.

\noindent Einen Auszug aus der vorstehenden Arbeit, unter Weglassung aller Formeln, veröffentlichte \textsc{Bravais} in den \textit{Comptes Rendus hebdomadaires} tome \textbf{16}, Paris 1843, p. 494 und tome \textbf{17}, Paris 1843, p. 888.
\item[6.] \textsc{Encke}, \textit{Besprechung von F. G. W. Struve's Études d'astronomie stellaire}, Astronomische Nachrichten Band \textbf{26} (1848), No. 622, S. 348. Die sich auf \textsc{Gauss} beziehende Stelle ist weiter oben, Seite 445---446, wieder abgedruckt.
\item[7.] A. \textsc{v. Humboldt}, \textit{Kosmos}, dritter Band, Stuttgart und Tübingen 1850, S. 279---280 und S. 287. Die sich auf die Bewegung des Sonnensystems, insbesondere auf \textsc{Gauss} beziehende Stelle ist weiter oben, Seite 448---450 abgedruckt.
\item[8.] G. B. \textsc{Airy}, \textit{On the Movement of the Solar System in Space}, Memoirs of the R. Astronomical Society, vol. 28, London 1860, p. 143---171 (verlesen am 11. März 1859).
\item[9.] H. \textsc{Kobold}, \textit{Über die Bewegungen im Fixsternsysteme}, Astronomische Nachrichten, Bd. 125, No. 2981, S. 65---72 (Mai 1890).
\item[10.] H. \textsc{Kobold}, \textit{Über die Bestimmung der eigenen Bewegung des Sonnensystems}, Astronom. Nachr., Bd. 132, No. 3163---3164, S. 305---326 (Febr. 1893).
\item[11.] P. \textsc{Harzer}, \textit{Bemerkung zu Herrn Kobolds Aufsatz »Über die Bestimmung der eigenen Bewegung des Sonnensystems«}, Astronom. Nachr., Bd. 133, No. 3173, S. 79---82 (Mai 1893).
\item[12.] H. \textsc{Kobold}, \textit{Untersuchung der Eigenbewegungen des Auwers-Bradley-Katalogs nach der Besselschen Methode}, Nova Acta der kaiserl. Leop.-Carol. deutschen Akademie der Naturforscher, Bd. 64, No. 5, Halle a. S. 1895.
\item[13.] E. \textsc{Anding}, \textit{Kritische Untersuchungen über die Bewegung der Sonne durch den Weltraum}, München 1901.
\end{enumerate}
\begin{flushright}O. \textsc{Birck}.\hspace*{2em}\end{flushright}
\begin{center}\rule{12em}{0.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\pdfbookmark[0]{BERICHTIGUNGEN UND ERGÄNZUNGEN.}{de-div-512-0}\hypertarget{de-div-512-0}{}\zlabel{de-div-512-0}\SourceLeaf{512}\NoSourceHead\HistoricalFoot{}{64*}
\begin{center}{\large\textbf{BERICHTIGUNGEN UND ERGÄNZUNGEN.}}\end{center}

\noindent\hspace*{5em}\makebox[2.6em][l]{Seite}\makebox[2em][r]{33,} letzte Zeile anstatt Rendes lies Rendus.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{52,} Zeile 11 von unten anstatt dloss lies bloss.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{77,} Zeile 7 anstatt millim. lies milligr.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{154,} letzte Zeile anstatt \textsc{Plssöl}schen lies \SourceUncertain{\textsc{Plössl}}{\textsc{Plòssl}}schen.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{272} Fußnote, letzte Zeile ist zu lesen: im Bande XII der Werke unter den Nachträgen\\
\hspace*{5em}\makebox[4.6em]{}\hfill zu den gedruckten Briefwechseln abgedruckt werden.\hfill\hspace*{0pt}\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{314,} Zeile 10 von unten anstatt IV., S. 426 lies VI., S. 426.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{406,} letzte Zeile anstatt S. 452---453 lies S. 453---454.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{411,} \quad»\quad\ »\quad\ \ »\quad\ »\ \ »\quad\ \ »\quad\ »\ \ »\quad\ »\quad\ \ ».\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{423,} Zeile 4 von unten anstatt S. 465 lies S. 467.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{424,} letzte Zeile anstatt S. 465 lies S. 467.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{440,} Zeile 7 von unten ist der Hinweis auf Anmerkung 39) zu streichen.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{444,} Zeile 3 von unten anstatt (Teil B III S. 4) lies S. 479.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{456,} letzte Zeile anstatt 478---479 lies 478.

\begin{center}\rule{8em}{0.4pt}\end{center}

\bigskip
Nachdem der Druck des vorliegenden Bandes bereits fertiggestellt war und der Band abgeschlossen werden sollte, wurden unter den alten Beobachtungsbüchern der Göttinger Sternwarte die bisher vermissten \textsc{Gauss}schen »\textit{Tagebücher}« über seine Beobachtungen am \textsc{Reichenbach}schen Passageinstrument und an den beiden Meridiankreisen von \textsc{Repsold} und \textsc{Reichenbach} aufgefunden. Es sind vier Bände mit den von \textsc{Gauss} eigenhändig eingetragenen Titeln:

1) Rechnungen und Notizen, die Beobachtungen an den Meridianinstrumenten betreffend.

2) Tagebuch der Beobachtungen am \textsc{Repsold}schen Meridiankreis.

3) Tagebuch der Beobachtungen am \textsc{Reichenbach}schen Mittagsfernrohr.

4) Tagebuch der Beobachtungen am \textsc{Reichenbach}schen Meridiankreis.

Die Bemerkungen in diesem Band auf den Seiten 314, 316, 354 bis 357 bedürfen daher einer Ergänzung, auf die in dem in Band XI\,2 erscheinenden Aufsatz \textit{Über Gauss' astronomische Arbeiten} Rücksicht genommen werden wird. Wesentlich Neues, zur Veröffentlichung geeignetes Material ergeben die aufgefundenen Bände nicht. Die Ergebnisse von \textsc{Gauss}' Deklinationsbestimmungen konnten im Wesentlichen nach den im \textsc{Gauss}archiv vorhandenen Notizen bereits im vorliegenden Band berücksichtigt werden. Die Rektaszensionsbestimmungen eignen sich kaum zur Veröffentlichung wegen des meist äußerst unzuverlässigen Ganges der Uhren, die \textsc{Gauss} zur Verfügung standen.

Im Übrigen enthalten die aufgefundenen Bände auch nicht die bei der Beobachtung an den Instrumenten unmittelbar aufgezeichneten Protokolle, sondern eine saubere Reinschrift dieser, und zwar im All-
\clearpage\SourceLeaf{513}\HistoricalHead{508}{L}{BERICHTIGUNGEN UND ERGÄNZUNGEN.}
\noindent gemeinen: auf dem linken Blatt die Uhrzeiten der Fadendurchgänge, Ablesung der Mikroskope oder Nonien, Barometerstand und Stand zweier Thermometer; auf dem rechten Blatt Mittel der auf dem Mittelfaden reduzierten Durchgänge und andere Reduktionen.

Die Bemerkungen auf Seite 314 des vorliegenden Bandes zum Passageinstrument sind dahin zu ergänzen, dass \textsc{Gauss} auch noch \textls[120]{nach} dem \textit{Juli} 1820 (S. 314 Zeile 9 von unten steht versehentlich \textit{März} 1820) mit dem \textsc{Reichenbach}schen Passageinstrument bis Mitte Dezember 1822 beobachtet hat.

Die Bemerkungen auf Seite 316 zum \textsc{Repsold}schen Kreis sind dahin zu berichtigen, dass \textsc{Gauss} vom 1. Mai 1818 bis Januar 1820 an rund 280 Tagen mit dem Instrument beobachtet hat.

Die Bemerkungen zum \textsc{Reichenbach}schen Kreis auf Seite 354/57 sind dahin zu ergänzen, dass sich nach dem aufgefundenen Tagebuch noch von November 1820 bis Mai 1821 rund 60 Beobachtungstage, von Januar 1822 bis Januar 1823 sowie aus den Jahren 1835, 1843, 1844 und 1846 noch vereinzelte Beobachtungen an im Ganzen etwa 410 Tagen nachweisen lassen.

Wenn auch \textsc{Gauss} mit ganz wenigen Ausnahmen die Eintragungen in die aufgefundenen Bücher mit eigener Hand gemacht hat, so ist es doch nicht sicher, ob es sich auch um von \textsc{Gauss} selbst angestellte Beobachtungen handelt; insbesondere findet sich eine Stelle, an der der Name \textsc{Encke} erwähnt ist. Auch stammen einige wenige Eintragungen nicht von \textsc{Gauss}' Hand, sondern wahrscheinlich von der \textsc{Goldschmidts}.

\begin{flushright}\textsc{Brendel}.\end{flushright}

\vspace{4\baselineskip}
\begin{center}\rule{.23\textwidth}{.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\pdfbookmark[0]{BEMERKUNGEN ZUR ERSTEN ABTEILUNG DES ELFTEN BANDES.}{de-div-514-0}\hypertarget{de-div-514-0}{}\zlabel{de-div-514-0}\SourceLeaf{514}\NoSourceHead
\begin{center}{\Large BEMERKUNGEN ZUR ERSTEN ABTEILUNG\\DES ELFTEN BANDES.}\end{center}
\bigskip
Die vorliegende erste Abteilung des elften Bandes von \textsc{Gauss}' Werken enthält Nachlassstücke, Briefstellen und kleinere Veroffentlichungen aus den Gebieten der Physik, der Chronologie, der theoretischen und der praktischen Astronomie, die in den früheren Bänden noch nicht abgedruckt sind. Für die redaktionelle Arbeit sind die in der ersten Abteilung des zehnten Bandes befolgten Grundsätze (siehe Bemerkung zu dieser Abteilung, Werke X, 1, S. 576, 577) maßgebend geblieben.

Die Nachträge zur Physik hat \textsc{Cl. Schaefer} bearbeitet, die Chronologie A. \textsc{Loewy}, die theoretische und die praktische Astronomie M. \textsc{Brendel}, bis auf den Teil, der die \textit{Bewegung des Sonnensystems} betrifft, dessen Bearbeitung von O. \textsc{Birck} stammt. Die Redaktion des Bandes lag in den Händen der beiden Unterzeichneten. Bei der Bearbeitung einzelner Teile haben außerdem H. \textsc{Boegehold}, G. \textsc{Eberhard}, G. \textsc{Goldscheider}, P. \textsc{Kahle}, F. \textsc{Klein} (\textdagger), H. \textsc{Kobold}, M. \textsc{von Rohr}, P. \textsc{Staeckel} (\textdagger) mit Rat und Hilfe mitgewirkt.

Die Aufsätze über \textsc{Gauss}' wissenschaftliche Tätigkeit auf den genannten Gebieten bilden die zweite Abteilung des elften Bandes. Kleinere Notizen vermischten Inhalts, die sich der in den Werken eingehaltenen Gruppeneinteilung nicht anpassen ließen, sowie Nachträge zu den gedruckten Briefwechseln sollen im zwölften Band abgedruckt werden.

\begin{flushright}M. \textsc{Brendel}.\qquad L. \textsc{Schlesinger}.\hspace*{2em}\end{flushright}
\vspace{6\baselineskip}
\begin{center}\rule{12em}{0.4pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\pdfbookmark[0]{INHALT.}{de-div-515-0}\hypertarget{de-div-515-0}{}\zlabel{de-div-515-0}\SourceLeaf{515}\NoSourceHead
\begin{center}
{\LARGE\textls[300]{INHALT.}}\\[1.2ex]
{\large GAUSS WERKE BAND XI1.}\\[.6ex]
{\large NACHTRÄGE ZUR PHYSIK, CHRONOLOGIE UND ASTRONOMIE.}\\[1.5ex]
\rule{6em}{.4pt}\\[2ex]
PHYSIK.\\[.3ex]
Nachträge zu Band V.
\end{center}
\noindent\textbf{\textls[120]{Mechanik, Maß und Messen.}}

\noindent\hspace*{1.5em}\textit{Amtliche Berichte.}

\noindent\hspace*{3em}I. Bericht über die Darstellung der Hannoverschen Normalfüße \dotfill\makebox[3em][c]{Seite}\makebox[1.5em][r]{3}

\noindent\hspace*{3em}II. Bericht über die Art, wie die Hannoverschen Normalpfunde dargestellt sind \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{7}

\noindent\hspace*{4.5em}Bemerkung \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{15}

\noindent\hspace*{1.5em}\textit{Briefwechsel.}

\noindent\hspace*{3em}A. Prinzipien der Mechanik.

\noindent\hspace*{4.5em}1. \textsc{Gauss} an \textsc{Gerling}, 1834 Januar 27 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{16}

\noindent\hspace*{4.5em}2. \textsc{Gauss} an \textsc{Möbius}, 1837 September 29 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{17}

\noindent\hspace*{4.5em}3. \textsc{Gauss} an \textsc{Olbers}, 1829 Januar 31 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{20}

\noindent\hspace*{3em}B. Maß und Messen.

\noindent\hspace*{4.5em}1. \textsc{Gauss} an \textsc{Olbers}, 1817 Dezember 8 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{23}

\noindent\hspace*{4.5em}2. \textsc{Gauss} an \textsc{Bessel}, 1827 April 1 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{24}

\noindent\hspace*{4.5em}3. \textsc{Gauss} an \textsc{Schumacher}, 1836 April 23 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{24}

\noindent\hspace*{4.5em}4. \textsc{Gauss} an \textsc{Schumacher}, 1836 Mai 14 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{26}

\noindent\hspace*{4.5em}5. \textsc{Gauss} an \textsc{Schumacher}, 1836 Juli 1 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{27}

\noindent\hspace*{4.5em}6. \textsc{Gauss} an \textsc{Schumacher}, 1836 Juli 12 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{29}

\noindent\hspace*{4.5em}7. \textsc{Gauss} an \textsc{Schumacher}, 1836 Juli 24 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{30}

\noindent\hspace*{4.5em}8. \textsc{Gauss} an \textsc{Schumacher}, 1837 Februar 4 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{30}

\noindent\hspace*{3em}C. Nachweis der Erdrotation.

\noindent\hspace*{4.5em}1. \textsc{Gerling} an \textsc{Gauss}, 1851 Dezember 31 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{33}

\noindent\hspace*{4.5em}2. \textsc{Gauss} an \textsc{Gerling}, 1852 Januar 17 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{35}

\noindent\hspace*{4.5em}3. \textsc{Gerling} an \textsc{Gauss}, 1852 Februar 15 . , \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{36}

\noindent\hspace*{4.5em}4. \textsc{Gauss} an \textsc{Gerling}, 1852 Februar 28 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{36}

\noindent\hspace*{4.5em}5. \textsc{Gerling} an \textsc{Gauss}, 1852 Oktober 6 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{38}

\noindent\hspace*{4.5em}6. \textsc{Gauss} an \textsc{Gerling}, 1852 Dezember 30 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{39}

\noindent\hspace*{4.5em}7. \textsc{Gerling} an \textsc{Gauss}, 1853 Januar 28 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{42}
\clearpage\SourceLeaf{516}\HistoricalHead{511}{R}{INHALT.}
\noindent\hspace*{2.5em}\makebox[1.5em][r]{8.}\ \textsc{Gauss} an \textsc{Gerling}, 1853 April 21 \dotfill\makebox[4.5em][r]{Seite\ 44}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{9.}\ \textsc{Gauss} an \textsc{Alexander von Humboldt}, 1853 Mai 10 \dotfill\makebox[4.5em][r]{---\quad 44}

\noindent\hspace*{4.4em}Bemerkung \dotfill\makebox[4.5em][r]{---\quad 45}

\noindent\hspace*{1.5em}D. Vermischtes.

\noindent\hspace*{2.5em}\makebox[1.5em][r]{1.}\ \textsc{Gauss} an \textsc{Bessel}, 1829 Januar 27 \dotfill\makebox[4.5em][r]{---\quad 46}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{2.}\ \textsc{Gauss} an \textsc{Olbers}, 1830 Juni 14 \dotfill\makebox[4.5em][r]{---\quad 48}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{3.}\ \textsc{Encke} an \textsc{Gauss}, 1842 Mai 24 \dotfill\makebox[4.5em][r]{---\quad 49}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{4.}\ \textsc{Gauss} an \textsc{Encke}, 1842 August 15 \dotfill\makebox[4.5em][r]{---\quad 52}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{5.}\ \textsc{Gauss} an \textsc{Schumacher}, 1829 Dezember \dotfill\makebox[4.5em][r]{---\quad 53}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{6.}\ \textsc{Schumacher} an \textsc{Gauss}, 1829 Dezember 30 \dotfill\makebox[4.5em][r]{---\quad 53}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{7.}\ \textsc{Schumacher} an \textsc{Gauss}, 1830 Januar 5 \dotfill\makebox[4.5em][r]{---\quad 54}

\begin{center}\rule{6em}{.4pt}\end{center}

\noindent\textls[120]{Magnetismus und Galvanismus.}

\noindent\hspace*{1em}\textit{Amtlicher Bericht.}

\noindent\hspace*{2em}Vortrag von \textsc{Gauss} über ein Lokal für magnetische Beobachtungen \dotfill\makebox[4.5em][r]{---\quad 55}

\noindent\hspace*{2em}Berechnung magnetischer Kräfte.

\noindent\hspace*{1em}\textit{Nachlass.}

\noindent\hspace*{1em}\makebox[1.5em][r]{1.}\ Zierliche Konstruktion für die magnetische Ablenkung \dotfill\makebox[4.5em][r]{---\quad 59}

\noindent\hspace*{1em}\makebox[1.5em][r]{2.}\ Rechnung für die Wirkung eines Magnets in großer Ferne \dotfill\makebox[4.5em][r]{---\quad 60}

\noindent\hspace*{2.9em}Bemerkung \dotfill\makebox[4.5em][r]{---\quad 61}

\noindent\hspace*{1em}\makebox[1.5em][r]{3.}\ Bedingung zwischen Deklinationen und Intensitäten \dotfill\makebox[4.5em][r]{---\quad 61}

\noindent\hspace*{2.9em}Bemerkung \dotfill\makebox[4.5em][r]{---\quad 61}

\noindent\hspace*{1em}\makebox[1.5em][r]{4.}\ Stärke eines Induktionsstoßes \dotfill\makebox[4.5em][r]{---\quad 62}

\noindent\hspace*{1em}\makebox[1.5em][r]{5.}\ Ruhige Hinüberführung zu einem anderen Gleichgewichtszustand \dotfill\makebox[4.5em][r]{---\quad 62}

\noindent\hspace*{2.9em}Bemerkung \dotfill\makebox[4.5em][r]{---\quad 63}

\noindent\hspace*{1em}\makebox[1.5em][r]{6.}\ Aufgabe \dotfill\makebox[4.5em][r]{---\quad 63}

\noindent\hspace*{1em}\makebox[1.5em][r]{7.}\ Induzierte gemischte Bewegung \dotfill\makebox[4.5em][r]{---\quad 64}

\noindent\hspace*{2.9em}Bemerkungen zu 6. und 7. \dotfill\makebox[4.5em][r]{---\quad 65}

\noindent\hspace*{1em}\makebox[1.5em][r]{8.}\ Zurückwerfungsmethode \dotfill\makebox[4.5em][r]{---\quad 66}

\noindent\hspace*{2.9em}Bemerkungen \dotfill\makebox[4.5em][r]{---\quad 67}

\noindent\hspace*{1em}\makebox[1.5em][r]{9.}\ Berechnung gedämpfter Bewegungen der Magnetnadel \dotfill\makebox[4.5em][r]{---\quad 67}

\noindent\hspace*{2.9em}Bemerkung \dotfill\makebox[4.5em][r]{---\quad 68}

\noindent\hspace*{1em}\makebox[1.5em][r]{10.}\ Rotationskommutatoren mit drei Gleisen \dotfill\makebox[4.5em][r]{---\quad 68}

\noindent\hspace*{1em}\makebox[1.5em][r]{11.}\ Induktionsversuche \dotfill\makebox[4.5em][r]{---\quad 68}

\noindent\hspace*{2.9em}Bemerkungen \dotfill\makebox[4.5em][r]{---\quad 70}

\noindent\hspace*{1em}\makebox[1.5em][r]{12.}\ Theorem über die Anziehung \dotfill\makebox[4.5em][r]{---\quad 71}

\noindent\hspace*{2.9em}Bemerkung \dotfill\makebox[4.5em][r]{---\quad 71}

\noindent\hspace*{1em}\textit{Briefwechsel.}

\noindent\hspace*{1em}\makebox[1.5em][r]{1.}\ \textsc{Gauss} an \textsc{Gerling}, 1832 Februar 14 \dotfill\makebox[4.5em][r]{---\quad 72}

\noindent\hspace*{1em}\makebox[1.5em][r]{2.}\ \textsc{Gauss} an \textsc{Olbers}, 1832 Februar 18 \dotfill\makebox[4.5em][r]{---\quad 72}

\noindent\hspace*{1em}\makebox[1.5em][r]{3.}\ \textsc{Gauss} an \textsc{Schumacher}, 1832 März 3 \dotfill\makebox[4.5em][r]{---\quad 73}

\noindent\hspace*{1em}\makebox[1.5em][r]{4.}\ \textsc{Gauss} an \textsc{Gerling}, 1832 April 2 \dotfill\makebox[4.5em][r]{---\quad 77}

\noindent\hspace*{1em}\makebox[1.5em][r]{5.}\ \textsc{Gauss} an \textsc{Encke}, 1832 Mai 12 \dotfill\makebox[4.5em][r]{---\quad 78}

\noindent\hspace*{1em}\makebox[1.5em][r]{6.}\ \textsc{Gauss} an \textsc{Gerling}, 1832 Juni 20 \dotfill\makebox[4.5em][r]{---\quad 78}

\noindent\hspace*{1em}\makebox[1.5em][r]{7.}\ \textsc{Gauss} an \textsc{Olbers}, 1832 August 2 \dotfill\makebox[4.5em][r]{---\quad 79}
\clearpage\SourceLeaf{517}\HistoricalHead{512}{L}{INHALT.}
\noindent\hspace*{3em}\makebox[1.5em][r]{8.}\ \textsc{Gauss} an \textsc{Encke}, 1832 August 18\dotfill\makebox[3em][c]{Seite}\makebox[2em][r]{83}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{9.}\ \textsc{Gauss} an \textsc{Encke}, 1833 August 20\dotfill\makebox[3em][c]{---}\makebox[2em][r]{85}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{10.}\ \textsc{Gauss} an \textsc{Encke}, 1834 März 21\dotfill\makebox[3em][c]{---}\makebox[2em][r]{86}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{11.}\ \textsc{Gauss} an \textsc{Encke}, 1834 Juni 14\dotfill\makebox[3em][c]{---}\makebox[2em][r]{87}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{12.}\ \textsc{Gauss} an \textsc{Encke}, 1834 August 8\dotfill\makebox[3em][c]{---}\makebox[2em][r]{92}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{13.}\ \textsc{Gauss} an \textsc{Encke}, 1834 September 14\dotfill\makebox[3em][c]{---}\makebox[2em][r]{93}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{14.}\ \textsc{Gauss} an \textsc{Encke}, 1834 Oktober 13\dotfill\makebox[3em][c]{---}\makebox[2em][r]{94}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{15.}\ \textsc{Gauss} an \textsc{Gerling}, 1834 Dezember 4\dotfill\makebox[3em][c]{---}\makebox[2em][r]{96}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{16.}\ \textsc{Gauss} an \textsc{Olbers}, 1835 Februar\dotfill\makebox[3em][c]{---}\makebox[2em][r]{97}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{17.}\ \textsc{Gauss} an \textsc{Schumacher}, 1835 August 6\dotfill\makebox[3em][c]{---}\makebox[2em][r]{100}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{18.}\ \textsc{Gauss} an \textsc{Gerling}, 1835 August 26\dotfill\makebox[3em][c]{---}\makebox[2em][r]{101}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{19.}\ \textsc{Gauss} an \textsc{Encke}, 1836 Januar\dotfill\makebox[3em][c]{---}\makebox[2em][r]{102}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{20.}\ \textsc{Gauss} an \textsc{Schumacher}, 1836 Januar 17\dotfill\makebox[3em][c]{---}\makebox[2em][r]{106}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{21.}\ \textsc{Gauss} an \textsc{Olbers}, 1836 März 1\dotfill\makebox[3em][c]{---}\makebox[2em][r]{106}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{22.}\ \textsc{Gauss} an \textsc{Olbers}, 1836 März 18\dotfill\makebox[3em][c]{---}\makebox[2em][r]{107}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{23.}\ \textsc{Gauss} an \textsc{Schumacher}, 1836 Juni 24\dotfill\makebox[3em][c]{---}\makebox[2em][r]{109}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{24.}\ \textsc{Gauss} an \textsc{Olbers}, 1836 Juli 23\dotfill\makebox[3em][c]{---}\makebox[2em][r]{110}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{25.}\ \textsc{Gauss} an \textsc{Gerling}, 1836 Dezember 19\dotfill\makebox[3em][c]{---}\makebox[2em][r]{111}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{26.}\ \textsc{Gauss} an \textsc{Olbers}, 1837 September 2\dotfill\makebox[3em][c]{---}\makebox[2em][r]{111}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{27.}\ \textsc{Gauss} an \textsc{Olbers}, 1838 November 20\dotfill\makebox[3em][c]{---}\makebox[2em][r]{113}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{28.}\ \textsc{Gauss} an \textsc{Encke}, 1839 September 8\dotfill\makebox[3em][c]{---}\makebox[2em][r]{113}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{29.}\ \textsc{Gauss} an \textsc{Herger}, 1845 Februar 11\dotfill\makebox[3em][c]{---}\makebox[2em][r]{114}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{30.}\ \textsc{Gauss} an \textsc{Bessel}, 1831 Dezember 31\dotfill\makebox[3em][c]{---}\makebox[2em][r]{116}\par
\noindent\textls[120]{Dioptrik.}\par
\noindent\hspace*{1.5em}\textit{Nachlass.}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{I.}\ Neuer Algorithmus\dotfill\makebox[3em][c]{---}\makebox[2em][r]{117}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{II.}\ Analyse von Fernrohren\dotfill\makebox[3em][c]{---}\makebox[2em][r]{120}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{III.}\ Dioptrik\dotfill\makebox[3em][c]{---}\makebox[2em][r]{126}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{}\ Erläuterungen zu den Abschnitten I. und III.\dotfill\makebox[3em][c]{---}\makebox[2em][r]{128}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{IV.}\ Aufgabe aus der Dioptrik\dotfill\makebox[3em][c]{---}\makebox[2em][r]{131}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{}\ Erläuterungen\dotfill\makebox[3em][c]{---}\makebox[2em][r]{132}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{V.}\ Achromatische Doppelobjektive, ohne Rücksicht auf Dicke und Abstand\dotfill\makebox[3em][c]{---}\makebox[2em][r]{135}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{}\ Erläuterungen\dotfill\makebox[3em][c]{---}\makebox[2em][r]{138}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{VI.}\ Reflexion von der hinteren Fläche einer Linse\dotfill\makebox[3em][c]{---}\makebox[2em][r]{142}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{}\ Erläuterungen\dotfill\makebox[3em][c]{---}\makebox[2em][r]{144}\par
\noindent\hspace*{1.5em}\textit{Briefwechsel.}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{1.}\ \textsc{Schumacher} an \textsc{Gauss}, 1810 Juni 10\dotfill\makebox[3em][c]{---}\makebox[2em][r]{145}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{2.}\ \textsc{Gauss} an \textsc{Schumacher}, 1810 Juni 25\dotfill\makebox[3em][c]{---}\makebox[2em][r]{146}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{3.}\ \textsc{Schumacher} an \textsc{Gauss}, 1810 September\dotfill\makebox[3em][c]{---}\makebox[2em][r]{147}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{4.}\ \textsc{Gauss} an \textsc{Schumacher}, 1810 Oktober 6\dotfill\makebox[3em][c]{---}\makebox[2em][r]{148}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{5.}\ \textsc{Schumacher} an \textsc{Gauss}, 1810 November 10\dotfill\makebox[3em][c]{---}\makebox[2em][r]{148}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{6.}\ \textsc{Gauss} an \textsc{Schumacher}, 1811 Januar 6\dotfill\makebox[3em][c]{---}\makebox[2em][r]{149}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{7.}\ \textsc{Olbers} an \textsc{Gauss}, 1813 Juli 10\dotfill\makebox[3em][c]{---}\makebox[2em][r]{149}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{8.}\ \textsc{Gauss} an \textsc{Olbers}, 1813 September 13\dotfill\makebox[3em][c]{---}\makebox[2em][r]{150}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{9.}\ \textsc{Gauss} an \textsc{Schumacher}, 1836 Juni 7\dotfill\makebox[3em][c]{---}\makebox[2em][r]{151}
\clearpage\SourceLeaf{518}\HistoricalHead{513}{R}{INHALT.}\HistoricalFoot{XI1.}{65}
\noindent\hspace*{2.5em}10. \textsc{Gauss} an \textsc{Encke}, 1836 Juni 3 \dotfill\ Seite\ \makebox[1.6em][r]{151}\par
\noindent\hspace*{2.5em}11. \textsc{Gauss} an \textsc{Gerling}, 1840 Januar 19 \dotfill\quad ---\quad\makebox[1.6em][r]{152}\par
\noindent\hspace*{2.5em}12. \textsc{Gauss} an \textsc{Encke}, 1840 Januar 2 \dotfill\quad ---\quad\makebox[1.6em][r]{153}\par
\noindent\hspace*{2.5em}13. \textsc{Encke} an \textsc{Gauss}, 1840 Januar 12 \dotfill\quad ---\quad\makebox[1.6em][r]{154}\par
\noindent\hspace*{2.5em}14. \textsc{Gauss} an \textsc{Encke}, 1840 September 17 \dotfill\quad ---\quad\makebox[1.6em][r]{154}\par
\noindent\hspace*{2.5em}15. \textsc{Gauss} an \textsc{Schumacher}, 1840 Oktober 9 \dotfill\quad ---\quad\makebox[1.6em][r]{158}\par
\noindent\hspace*{2.5em}16. \textsc{Schumacher} an \textsc{Gauss}, 1840 Oktober 12 \dotfill\quad ---\quad\makebox[1.6em][r]{159}\par
\noindent\hspace*{2.5em}17. \textsc{Gauss} an \textsc{Gerling}, 1840 Oktober 24 \dotfill\quad ---\quad\makebox[1.6em][r]{160}\par
\noindent\hspace*{2.5em}18. \textsc{Encke} an \textsc{Gauss}, 1840 Oktober 30 \dotfill\quad ---\quad\makebox[1.6em][r]{160}\par
\noindent\hspace*{2.5em}19. \textsc{Gauss} an \textsc{Encke}, 1840 Dezember 23 \dotfill\quad ---\quad\makebox[1.6em][r]{161}\par
\noindent\hspace*{2.5em}20. \textsc{Encke} an \textsc{Gauss}, 1840 Dezember 31 \dotfill\quad ---\quad\makebox[1.6em][r]{163}\par
\noindent\hspace*{2.5em}21. \textsc{Gauss} an \textsc{Gerling}, 1841 Mai 12 \dotfill\quad ---\quad\makebox[1.6em][r]{163}\par
\noindent\hspace*{2.5em}22. \textsc{Gauss} an \textsc{Schumacher}, 1846 Juni 27 \dotfill\,:\,\dotfill\quad ---\quad\makebox[1.6em][r]{164}\par
\noindent\hspace*{2.5em}23. \textsc{Gauss} an \textsc{Olbers}, 1832 Januar 25 \dotfill\quad ---\quad\makebox[1.6em][r]{165}\par
\noindent\hspace*{2.5em}24. \textsc{Gauss} an \textsc{Olbers}, 1832 Februar 18 \dotfill\quad ---\quad\makebox[1.6em][r]{167}\par
\noindent\hspace*{4.2em}Anhang zu 23: Preisaufgabe der Königl. Gesellschaft der Wissenschaften \dotfill\quad ---\quad\makebox[1.6em][r]{168}\par
\begin{center}\rule{6em}{0.4pt}\end{center}
\noindent\textls[120]{Vermischtes zur Physik.}\par
\noindent Zur Akustik.\par
\noindent\hspace*{1.5em}\textit{Briefwechsel.}\par
\noindent\hspace*{4.2em}\textsc{Gauss} an W. \textsc{Weber}, 1830 April 2 \dotfill\quad ---\quad\makebox[1.6em][r]{171}\par
\noindent Elektrizität und Magnetismus.\par
\noindent\hspace*{1.5em}\textit{Briefwechsel.}\par
\noindent\hspace*{3em}1. \textsc{Gauss} an W. \SourceUncertain{\textsc{Weber}}{\textsc{Webfr}}, 1835 Juli 16 \dotfill\quad ---\quad\makebox[1.6em][r]{173}\par
\noindent\hspace*{3em}2. \textsc{Gauss} an W. \textsc{Weber}, 1838 Juli 10 \dotfill\quad ---\quad\makebox[1.6em][r]{174}\par
\noindent\hspace*{3em}3. \textsc{Gauss} an W. \textsc{Weber}, 1844 Januar 27 \dotfill\quad ---\quad\makebox[1.6em][r]{174}\par
\noindent\hspace*{1.5em}\textit{Nachlass.}\par
\noindent\hspace*{3em}Zurückführung der Wechselwirkungen zwischen galvanischen Strömen und Magnetismus\par
\noindent\hspace*{10em}auf absolute Maße \dotfill\quad ---\quad\makebox[1.6em][r]{178}\par
\noindent\hspace*{4.2em}Bemerkung \dotfill\quad ---\quad\makebox[1.6em][r]{195}\par
\begin{center}\rule{6em}{0.4pt}\end{center}
\begin{center}CHRONOLOGIE.\\ Nachräge zu Band VI.\end{center}
\noindent\hspace*{1.5em}\textit{Veröffentlichungen.}\par
\noindent\hspace*{3em}I. Eine leichte Methode, den Ostersonntag zu finden \dotfill\quad ---\quad\makebox[1.6em][r]{199}\par
\noindent\hspace*{4em}Bemerkung \dotfill\quad ---\quad\makebox[1.6em][r]{200}\par
\noindent\hspace*{2.6em}II. Berichtigung zu dem Aufsatz: Berechnung des Osterfestes \dotfill\quad ---\quad\makebox[1.6em][r]{201}\par
\noindent\hspace*{4em}Bemerkungen \dotfill\quad ---\quad\makebox[1.6em][r]{202}\par
\noindent\hspace*{2.2em}III. Über den Kirchenkalender \dotfill\quad ---\quad\makebox[1.6em][r]{203}\par
\noindent\hspace*{4em}Bemerkungen \dotfill\quad ---\quad\makebox[1.6em][r]{205}\par
\noindent\hspace*{1.5em}\textit{Nachlass.}\par
\noindent\hspace*{3em}I. Den Wochentag des 1. Januar eines Jahres zu finden. Goldene Zahl. Epakte. Ostergrenze \hfill\quad ---\quad\makebox[1.6em][r]{206}\par
\noindent\hspace*{4em}Bemerkungen \dotfill\quad ---\quad\makebox[1.6em][r]{207}\par
\noindent\hspace*{2.6em}II. Allgemeine Vorschriften zur Berechnung des Ostertages eines beliebigen gegebenen Jahres nach\par
\noindent\hspace*{10em}sowohl den gregorianischen als auch den julianischen Kalender \dotfill\quad ---\quad\makebox[1.6em][r]{211}
\clearpage\SourceLeaf{519}\HistoricalHead{514}{L}{INHALT.}
\noindent\hspace*{4em}Bemerkungen\dotfill\makebox[3em][r]{Seite}\makebox[2.5em][r]{212}\par
\noindent\makebox[4em][r]{III.\ }Berechnung des Neumonds Tišri für jedes jüdische Jahr\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{215}\par
\noindent\hspace*{4em}Bemerkungen\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{216}\par
\begin{center}\rule{6em}{0.4pt}\end{center}
\begin{center}THEORETISCHE ASTRONOMIE.\\
Nachträge zu den Bänden VI und VII.\end{center}
\noindent\textls[120]{Elliptische Bahnbestimmung.}\par
\noindent\hspace*{1.5em}\textit{Nachlass.}\par
\noindent\makebox[4em][r]{I.\ }Bestimmung der Bahnen der Himmelskörper\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{221}\par
\noindent\makebox[4em][r]{II.\ }Weiteres zur Bahnbestimmung\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{232}\par
\noindent\makebox[4em][r]{III.\ }Zur Bahnbestimmung der Ceres\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{241}\par
\noindent\hspace*{4em}Bemerkungen\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{249}\par
\noindent\hspace*{3em}Die \textsc{Gauss}sche Methode zur Berechnung einer Kreisbahn\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{253}\par
\begin{center}\rule{6em}{0.4pt}\end{center}
\begin{center}PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\\
Nachträge zu Band VI.\end{center}
\noindent\textls[120]{Astronomische Beobachtungen} aus der Braunschweiger Zeit.\par
\noindent\hspace*{1.5em}\textit{Veröffentlichungen und Briefwechsel.}\par
\noindent\makebox[4em][r]{I.\ }Längenbestimmung von Braunschweig, Helmstädt und Wolfenbüttel\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{261}\par
\noindent\makebox[4em][r]{II.\ }Beobachtungen von Planeten\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{266}\par
\noindent\hspace*{4em}Beobachtungen der Ceres (\textsc{Gauss} an \textsc{Olbers} 1804 September 7)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{266}\par
\noindent\hspace*{4em}Beobachtungen der Juno (\textsc{Gauss} an \textsc{Olbers} 1804 November 23)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{267}\par
\noindent\hspace*{4em}Beobachtungen der Ceres und der Juno (\textsc{Gauss} an \textsc{Olbers} 1804 Dezember 7)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{267}\par
\noindent\hspace*{4em}Beobachtungen der Juno (\textsc{Gauss} an \textsc{Olbers}, 1805 Februar 12)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{268}\par
\noindent\hspace*{4em}Bemerkungen\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{268}\par
\noindent\textls[120]{Verschiedene Beobachtungen} in Göttingen.\par
\noindent\hspace*{1.5em}\textit{Nachlass, Veröffentlichungen und Briefwechsel.}\par
\noindent\hspace*{3em}Verfinsterung des I. Jupitermondes 1808, Dezember 18\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{269}\par
\noindent\hspace*{3em}Bedeckung von \(\lambda\) Geminorum 1809 September 4\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{269}\par
\noindent\hspace*{3em}Beobachtungen der Vesta 1809 Oktober 3---4\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{270}\par
\noindent\hspace*{3em}Helligkeitsschätzung von Mira Ceti\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{271}\par
\noindent\hspace*{3em}Bedeckung von 130 Tauri 1810 August 23\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{271}\par
\noindent\hspace*{3em}Bedeckung von \(\alpha\) Tauri 1810 September 18\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{271}\par
\noindent\hspace*{3em}Beobachtungen der Ceres 1811 Februar 21\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{271}\par
\noindent\hspace*{3em}Bedeckung von \(\alpha\) Tauri 1811 März 1\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{272}\par
\noindent\hspace*{3em}Bedeckung von \SourceUncertain{\(o\)}{0} Leonis 1811 März 7\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{272}\par
\noindent\hspace*{3em}Beobachtung der Vesta 1811 Mai 11\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{272}\par
\noindent\hspace*{3em}Helligkeit von Mira Ceti\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{273}\par
\noindent\hspace*{3em}Beobachtung eines unbekannten bewegten Objekts 1812 Mai\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{273}\par
\noindent\hspace*{3em}Beobachtungen der Juno 1812 Juni 3\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{273}\par
\noindent\hspace*{3em}Beobachtungen der Juno und des Kometen 1811 April 22---26, Mai 5\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{274}\par
\noindent\hspace*{3em}Beobachtungen des Kometen 1811 (\textsc{Gauss} an \textsc{Encke}, 1816 Dezember 1 und 1817 März 3)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{275}\par
\noindent\hspace*{3em}Beobachtungen der Vesta (\textsc{Gauss} an \textsc{Gerling} 1818 Mai 29)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{276}\par
\noindent\hspace*{3em}Beobachtungen der Pallas (\textsc{Gauss} an \textsc{Encke} 1819 Februar 25)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{276}
\clearpage\SourceLeaf{520}\HistoricalHead{515}{R}{INHALT.}\HistoricalFoot{}{65\textsuperscript{*}}
\noindent\hspace*{1.2em}Beobachtungen des Kometen 1825 IV (\textsc{Gauss} an \textsc{Olbers} 1825 Oktober 9)\dotfill\makebox[3.2em][c]{Seite}\makebox[2em][r]{277}\par
\noindent\hspace*{1.2em}Bedeckung von \(\gamma\) Librae (\textsc{Gauss} an \textsc{Schumacher}\SourceUncertain{,}{.} 1831 Juni 25)\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{277}\par
\noindent\hspace*{1.2em}Beobachtungen des Kometen 1835 III Halley (\textsc{Gauss} an \textsc{Schumacher} 1835 September 27)\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{278}{27x: the last digit is cut off by the edge of the scan; the letter stands on page 278 of this volume}}\par
\noindent\hspace*{1.2em}Beobachtungen des Kometen 1835 III Halley (\textsc{Gauss} an \textsc{Olbers}, 1835 November 11)\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{278}{27x: the last digit is cut off by the edge of the scan; the letter stands on page 278 of this volume}}\par
\noindent\hspace*{1.2em}Bedeckung von 57 \(\delta\) Arietis 1837 Dezember 9\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{279}{27x: the last digit is cut off by the edge of the scan; the occultation stands on page 279 of this volume}}\par
\noindent\hspace*{1.2em}Beobachtungen des Kometen 1843 III, 1843 Dezember 13\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{279}{27x: the last digit is cut off by the edge of the scan; the observation stands on page 279 of this volume}}\par
\noindent\hspace*{1.2em}Beobachtungen des Kometen 1843 III (\textsc{Gauss} an \textsc{Schumacher} 1844 Januar 10)\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{280}{28x: the last digit is cut off by the edge of the scan; the letter stands on page 280 of this volume}}\par
\noindent\hspace*{1.2em}Beobachtungen des Neptun (\textsc{Gauss} an \textsc{Schumacher} 1846 November 4 und Dezember 1)\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{280}{2xx: the last digits are cut off by the edge of the scan; the letters stand on page 280 of this volume}}\par
\noindent\hspace*{1.2em}Bemerkungen\dotfill,\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{281}{2xx: the last digits are cut off by the edge of the scan; the remarks stand on page 281 of this volume}}\par
\noindent\hangindent=10em\hspace*{1.2em}Beobachtungen mit einem 12\,zölligen \textsc{Reichenbach}schen Kreis zur Bestimmung der \SourceUncertain{Polhohe}{Polhöhe} der alten Göttinger Sternwarte\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{282}{2xx: the last digits are cut off by the edge of the scan; the section begins on page 282 of this volume}}\par
\noindent\textls[120]{Über das Kreismikrometer.}\par
\noindent\hspace*{1.2em}\textit{Briefwechsel.}\par
\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Olbers}, 1808 Januar 5 und Februar 11\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{285}{2x5}}\par
\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Olbers}, 1821 Februar 13\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{287}{2xx}}\par
\noindent\hspace*{1.2em}Bemerkungen\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{289}{28x: the last digit is cut off by the edge of the scan; the remarks stand on page 289 of this volume}}\par
\noindent\textls[120]{Über das Heliometer.}\par
\noindent\hspace*{1.2em}\textit{Briefwechsel.}\par
\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Gerling}, 1814 Juni 17\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{290}{29x: the last digit is cut off by the edge of the scan; the letter stands on page 290 of this volume}}\par
\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Olbers}, 1814 Juli 7 und 1815 April 3 Mai 29\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{291}{29x: the last digit is cut off by the edge of the scan; the letters begin on page 291 of this volume}}\par
\noindent\hspace*{1.2em}Bemerkungen\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{293}{29x: the last digit is cut off by the edge of the scan; the remarks stand on page 293 of this volume}}\par
\noindent\textls[120]{Berichte und Anträge} zur Anschaffung von Instrumenten für die Göttinger Sternwarte.\par
\noindent\hspace*{1.2em}\textit{Amtliche Berichte.}\par
\noindent\hangindent=10em\hspace*{1.2em}Pro Memoria, die Anschaffung der Instrumente für die neue Sternwarte in Göttingen betreffend\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{294}\par
\noindent\hangindent=10em\hspace*{1.2em}Pro Memoria, die Bestellung der astronomischen Instrumente für die neue Sternwarte in Göttingen betreffend\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{303}\par
\noindent\hangindent=10em\hspace*{1.2em}Bericht über meine Reise nach München und Benedictbeuren wegen der astronomischen Instrumente\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{\SourceUncertain{305}{805}}\par
\noindent\hspace*{1.2em}Bemerkungen\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{312}\par
\noindent\textls[120]{Bestimmungen des Sonnendurchmessers} am Mittagsfernrohr.\par
\noindent\hspace*{1.2em}\textit{Briefwechsel.}\par
\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Bessel}, 1820 März 5\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{313}\par
\noindent\hspace*{1.2em}\textsc{Bessel} an \textsc{Gauss}, 1820 November 20 \SourceUncertain{und}{u.d} \textsc{Gauss} an \textsc{Bessel}, 1821 März 11\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{314}\par
\noindent\hspace*{1.2em}Bemerkungen\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{314}\par
\noindent\textls[120]{\SourceUncertain{Uber}{Über} den Repsoldschen Meridiankreis.}\par
\noindent\hspace*{1.2em}\textit{Briefwechsel.}\par
\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Gerling}, 1818 August 25\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{315}\par
\noindent\hspace*{1.2em}Bemerkungen\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{316}\par
\noindent\textls[120]{Beobachtungen am \textsc{Reichenbach}schen Meridiankreis.}\par
\noindent\hspace*{1.2em}\textit{Briefwechsel.}\par
\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Olbers}, 1819 Mai\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{317}\par
\noindent\hspace*{1.2em}\textsc{Bessel} an \textsc{Gauss}, 1820 März 20\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{318}\par
\noindent\hspace*{1.2em}\textsc{Olbers} an \textsc{Bessel}, 1820 April 20\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{319}\par
\noindent\hspace*{1.2em}\textsc{Bessel} an \textsc{Gauss}, 1820 April 30\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{319}\par
\noindent\hspace*{1.2em}\textsc{Bessel} an \textsc{Olbers}, 1820 Mai 11\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{320}
\clearpage\SourceLeaf{521}\HistoricalHead{516}{L}{INHALT.}
\begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}\setlength{\rightskip}{4.5em}\setlength{\parfillskip}{-4.5em}

\hspace*{3em}\textsc{Gauss} an \textsc{Bessel}, 1820 Mai 12 \dotfill\makebox[4.5em][r]{Seite 320}

\hspace*{3em}\textsc{Bessel} an \textsc{Olbers}, 1820 Juni 5 \dotfill,\dotfill\makebox[4.5em][r]{--- \ 323}

\hspace*{3em}\textsc{Bessel} an \textsc{Gauss}, 1820 Juni 1 \dotfill\makebox[4.5em][r]{--- \ 323}

\hspace*{3em}\textsc{Gauss} an \textsc{Bessel}, 1820 Juni 28 \dotfill\makebox[4.5em][r]{--- \ 323}

\hspace*{3em}\textsc{Bessel} an \textsc{Gauss}, 1820 Juli 10 \dotfill\makebox[4.5em][r]{--- \ 326}

\hspace*{3em}\textsc{Bessel} an \textsc{Olbers}, 1820 August 3 \dotfill\makebox[4.5em][r]{--- \ 327}

\hspace*{3em}\textsc{Gauss} an \textsc{Bessel}, 1820 August 17 \dotfill\makebox[4.5em][r]{--- \ 327}

\hspace*{3em}\textsc{Gauss} an \textsc{Bessel}, 1820 Dezember 7 \dotfill\makebox[4.5em][r]{--- \ 328}

\hspace*{3em}\textsc{Bessel} an \textsc{Olbers}, 1821 Februar 8 \dotfill\makebox[4.5em][r]{--- \ 332}

\hspace*{3em}\textsc{Gauss} an \textsc{Bessel}, 1821 März 11 \dotfill\makebox[4.5em][r]{--- \ 332}

\hspace*{3em}\textsc{Bessel} an \textsc{Olbers}, 1821 April 9 \dotfill\makebox[4.5em][r]{--- \ 332}

\hspace*{3em}\textsc{Bessel} an \textsc{Gauss}, 1821 April 19 \dotfill\makebox[4.5em][r]{--- \ 333}

\hspace*{3em}\textsc{Olbers} an \textsc{Gauss}, 1824 Januar 22 \dotfill,\dotfill\makebox[4.5em][r]{--- \ 333}

\hspace*{3em}\textsc{Gauss} an \textsc{Olbers}, 1824 Februar 1 \dotfill\makebox[4.5em][r]{--- \ 333}

\hspace*{3em}\textsc{Gauss} an \textsc{Olbers}, 1824 Februar 2 \dotfill\makebox[4.5em][r]{--- \ 334}

\hspace*{3em}\textsc{Gauss} an \textsc{Olbers}, 1824 Februar 28 \dotfill\makebox[4.5em][r]{--- \ 337}

\hspace*{3em}\textsc{Gauss} an \textsc{Bessel}, 1824 März 14 \dotfill\makebox[4.5em][r]{--- \ 338}

\hspace*{3em}\textsc{Bessel} an \textsc{Olbers}, 1824 März 25 \dotfill\makebox[4.5em][r]{--- \ 339}

\hspace*{3em}\textsc{Gauss} an \textsc{Olbers}, 1824 Mai 3 \dotfill\makebox[4.5em][r]{--- \ 340}

\hspace*{3em}\textsc{Bessel} an \textsc{Gauss}, 1824 Juni 14 \dotfill\makebox[4.5em][r]{--- \ 341}

\hspace*{3em}\textsc{Gauss} an \textsc{Bessel}, 1828 Juli 2 \dotfill\makebox[4.5em][r]{--- \ 341}

\hspace*{3em}\textsc{Gauss} an \textsc{Schumacher}, 1827 Juli \dotfill\makebox[4.5em][r]{--- \ 342}

\hspace*{3em}\textit{Nachlass.}\hfill\null

\hspace*{3em}I. Resultate der Beobachtungen am \textsc{Reichenbach}schen Kreis für die einzelnen Sterne \dotfill\makebox[4.5em][r]{--- \ 343}

\hspace*{2.4em}II. Über die Konstanten des \textsc{Reichenbach}schen Meridiankreises \dotfill\makebox[4.5em][r]{--- \ 351}

\hspace*{4.6em}Bemerkungen \dotfill\makebox[4.5em][r]{--- \ 354}

\textls[120]{Verschiedenes} zur sphärischen und praktischen Astronomie.\hfill\null

\hspace*{3em}\textit{Veröffentlichungen, Nachlass und Briefwechsel.}\hfill\null

\hangindent=12em\hangafter=1\hspace*{5.5em}1. Tafel, um für eine bestimmte Polhöhe aus dem Stundenwinkel und der Deklination Azimut, Höhe und parallaktischen Winkel zu berechnen \dotfill\makebox[4.5em][r]{--- \ 358}

\hangindent=12em\hangafter=1\hspace*{5.5em}2. Methode, die Breite aus dem Mittel mehrerer von der Kulmination entfernter Zenitdistanzen eines Sterns zu finden \dotfill\makebox[4.5em][r]{--- \ 360}

\hspace*{7em}Bemerkungen \dotfill\makebox[4.5em][r]{--- \ 362}

\hspace*{5.5em}3. Über die Reduktion von Zirkummeridianhöhen \dotfill\makebox[4.5em][r]{--- \ 363}

\hangindent=12em\hangafter=1\hspace*{5.5em}4. Kleinste Zwischenzeit zwischen den Durchgängen durch zwei gegebene Almukantarate, rein analytisch \dotfill\makebox[4.5em][r]{--- \ 365}

\hspace*{5.5em}5. Berechnung der Dämmerung, deren Dauer der Äquinoktialdämmerung gleich ist \dotfill\makebox[4.5em][r]{--- \ 369}

\hspace*{7em}Bemerkungen \dotfill\makebox[4.5em][r]{--- \ 370}

\hspace*{5.5em}6 Über die Berechnung von Mondfinsternissen \dotfill\makebox[4.5em][r]{--- \ 371}

\hspace*{7em}\textsc{Gauss} an \textsc{Gerling} ohne Datum \dotfill\makebox[4.5em][r]{--- \ 371}

\hspace*{5.5em}7. Längenbestimmungen aus Sternbedeckungen \dotfill\makebox[4.5em][r]{--- \ 374}

\hspace*{7em}Bemerkungen \dotfill\makebox[4.5em][r]{--- \ 377}

\hangindent=7em\hangafter=1\hspace*{5.5em}8. Tafeln zur Berechnung der Aberration, Präzession, Lunar- und Solarnutation, für Sternzeit eingerichtet \dotfill\makebox[4.5em][r]{--- \ 379}

\hspace*{7em}Bemerkungen \dotfill\makebox[4.5em][r]{--- \ 381}

\endgroup
\clearpage\SourceLeaf{522}\HistoricalHead{517}{R}{INHALT.}
\noindent\hspace*{2em}\makebox[1.5em][r]{9.} Zur Präzession der Nachtgleichen \dotfill\ \makebox[2.8em][c]{Seite}\ \makebox[1.8em][r]{382}\par
\noindent\hspace*{3.8em}Bemerkungen \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{385}\par
\noindent\hspace*{2em}\makebox[1.5em][r]{10.} Uber die Größenordnungen der Fixsterne \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{388}\par
\noindent\hspace*{3.8em}\textsc{Gauss} an \textsc{Olbers}, 1821 März 18 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{388}\par
\noindent\hspace*{2em}\makebox[1.5em][r]{11.} Über die Frequenz von optischen Doppelsternen \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{390}\par
\noindent\hspace*{3.8em}Bemerkungen \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{390}\par
\noindent\hspace*{2em}\makebox[1.5em][r]{12.} Über ein Mikrometer zur Beobachtung von Kometen am Meridiankreis \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{394}\par
\noindent\hspace*{3.8em}\textsc{Schumacher} an \textsc{Gauss}, 1844 Oktober 8 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{394}\par
\noindent\hspace*{3.8em}\textsc{Gauss} an \textsc{Schumacher}, 1844 Oktober 14 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{394}\par
\noindent\hspace*{3.8em}\textsc{Gauss} an \textsc{Schumacher}, 1845 Juni 18 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{395}\par
\noindent\hspace*{1em}\textit{Anzeige:}\par
\noindent\hspace*{3.8em}E. \textsc{Schmidt}, Theorie der astronomischen Strahlenbrechung \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{397}\par
\noindent\hspace*{3.8em}Bemerkungen \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{400}\par
\begin{center}\rule{6em}{.4pt}\end{center}
\begin{center}BEWEGUNG DES SONNENSYSTEMS.\end{center}
\noindent A) \textls[120]{Veröffentlichungen und Briefwechsel}.\par
\noindent\hangindent=12em\hspace*{1.5em}I. \textit{Hauptpreisfrage} der Göttinger Sozietät der Wissenschaften, betreffend die Bewegung des Sonnensystems \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{405}\par
\noindent\hspace*{1em}II. \textit{Briefwechsel.}\par
\noindent\hspace*{2.5em}\textsc{Olbers} an \textsc{Gauss}, 1821 November 25 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{406}\par
\noindent\hspace*{2.5em}\textsc{Olbers} an \textsc{Gauss}, 1821 Dezember 11 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{408}\par
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Olbers}, 1821 Dezember 18 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{408}\par
\noindent\hspace*{2.5em}\textsc{Olbers} an \textsc{Bessel}, 1821 Dezember 24 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{411}\par
\noindent\hspace*{2.5em}\textsc{Olbers} an \textsc{Gauss}, 1821 Dezember 29 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{413}\par
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Olbers}, 1822 Januar 15 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{416}\par
\noindent\hspace*{3.5em}»\hspace{2em}»\hspace{2.5em}»\hspace{1.5em}, 1822 Januar 22---23 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{419}\par
\noindent\hspace*{3.5em}»\hspace{2em}»\hspace{2.5em}»\hspace{1.5em}, 1822 Januar 29 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{423}\par
\noindent\hspace*{2.5em}\textsc{Olbers} an \textsc{Gauss}, 1822 Februar 2 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{425}\par
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Bessel}, 1822 November 15 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{426}\par
\noindent\hspace*{2.5em}\textsc{Bessel} an \textsc{Gauss}, Winter 1822/23 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{427}\par
\noindent\hspace*{2.5em}\textsc{Olbers} an \textsc{Gauss}, 1823 Mai 30 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{428}\par
\noindent\hspace*{3.5em}»\hspace{2em}»\hspace{2.5em}»\hspace{1.5em}, 1823 Oktober 11 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{428}\par
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Olbers}, 1823 November 2 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{429}\par
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Bessel}, 1823 November 5 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{430}\par
\noindent\hspace*{2.5em}\textsc{Olbers} an \textsc{Gauss}, 1826 Juni 12 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{430}\par
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Olbers}, 1826 Juli 14 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{430}\par
\noindent\hspace*{1em}III. \textit{Veröffentlichungen, Briefwechsel und Nachlass;}\par
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Argelander}, 1838 Februar 16 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{433}\par
\noindent\hspace*{2.5em}Drei handschriftliche Notizen \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{438}\par
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Olbers}, 1838 März 4 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{440}\par
\noindent\hspace*{2.5em}\textsc{Olbers} an \textsc{Gauss}, 1838 März 10 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{441}\par
\noindent\hspace*{2.5em}\textsc{Gauss} an \textsc{Olbers}, 1838 April 5 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{441}\par
\noindent\hspace*{3.5em}»\hspace{2em}»\hspace{2.5em}»\hspace{1.5em}, 1838 April 11 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{444}\par
\noindent\hspace*{2.5em}\textsc{Olbers} an \textsc{Gauss}, 1838 April 17 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{445}\par
\noindent\hspace*{2.5em}Über einen verschollenen Brief von \textsc{Gauss} an A. v. \textsc{Humboldt} \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{445}
\clearpage\SourceLeaf{523}\HistoricalHead{518}{L}{\SourceUncertain{INHALT.}{INHALT:}}
\begingroup\setlength{\parindent}{0pt}

\hspace*{6em}\textsc{Gauss} an \textsc{Schumacher}, 1847 Oktober 27\dotfill\makebox[2.8em][c]{Seite}\makebox[2.2em][r]{446}

\hspace*{6em}Aus \textsc{Humboldt}s Kosmos 1850\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{448}

B) \textls[120]{Zeichnungen und Tabellen.}

\hspace*{2.5em}\textit{Nachlass.}

\hspace*{5em}I. Zeichnung zur graphisch-abzählenden Apex-Ermittlung aus 71 Sternen\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{451}

\hspace*{4.5em}II. Kleine Rangliste der 71 »\textsc{Bessel}schen« Sterne mit großer Eigenbewegung\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{453}

\hspace*{4em}III. Tabellarische Übersicht zur Apex-Berechnung aus 390 Sternen nach der \textsc{Gauss}-\textsc{Bravais}-\textsc{Airy}schen Methode\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{455}

C) \textls[120]{Bemerkungen des Bearbeiters}\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{481}

\hspace*{4em}Bemerkungen zu \textsc{Gauss}' Brief an \textsc{Olbers} vom 18. Dezember 1821\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{482}

\hspace*{4em}Bemerkungen zu \textsc{Olbers}' Brief an \textsc{Bessel} vom 24. Dezember 1821 und zu \textsc{Olbers}' Brief an \textsc{Gauss} vom 29. Dezember 1821\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{484}

\hspace*{4em}Bemerkungen zu \textsc{Gauss}' Brief an \textsc{Olbers} vom 15. Januar 1822\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{486}

\hspace*{7em}»\hspace*{3em}»\hspace*{2.5em}»\hspace*{2.5em}»\hspace*{2em}»\hspace*{2em}»\hspace*{2.5em}vom 22.—23. Januar 1822\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{490}

\hspace*{7em}»\hspace*{3em}»\hspace*{2.5em}»\hspace*{2.5em}»\hspace*{2em}»\hspace*{2em}»\hspace*{2.5em}vom 29. Januar 1822\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{493}

\hspace*{7em}»\hspace*{3em}»\hspace*{2.5em}»\hspace*{2.5em}Briefwechsel mit \textsc{Bessel} vom Winter 1822/23\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{500}

\hspace*{7em}»\hspace*{3em}»\hspace*{1em}\textsc{Olbers}' Briefwechsel mit \textsc{Gauss} in den Jahren 1823 und 1826\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{500}

\hspace*{7em}»\hspace*{3em}»\hspace*{1em}\textsc{Gauss}' Brief an \textsc{Bessel} vom 5. November 1823\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{500}

\hspace*{7em}»\hspace*{3em}»\hspace*{2.5em}»\hspace*{2.5em}»\hspace*{2em}»\hspace*{1em}\textsc{Argelander} vom 16. Februar 1838\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{501}

\hspace*{7em}»\hspace*{2.5em}zu der auf Seite 438—439 abgedruckten Notiz von \textsc{Gauss}\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{502}

\hspace*{4em}Verzeichnis der vor- und nachgaussischen Literatur über die Bewegung des Sonnensystems\hfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{506}

\begin{center}\rule{6em}{0.4pt}\end{center}

Berichtigungen und Ergänzungen zu Band XI~1\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{507}

Bemerkungen zu Band XI~1\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{509}

\vspace{6\baselineskip}
\begin{center}\rule{12em}{0.4pt}\end{center}
\vfill
\begin{center}Göttingen, Druck der Dieterichschen Universitäts-Buchdruckerei (W. Fr. \textls[120]{Kaestner}).\end{center}
\endgroup
\clearpage\endgroup

\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{524}\NoSourceHead
\begin{center}
{\LARGE\bfseries C. F. GAUSS WERKE}\\[6pt]
{\bfseries HERAUSGEGEBEN VON DER GESELLSCHAFT DER WISSENSCHAFTEN\\ZU GÖTTINGEN.}\\[6pt]
{\small\bfseries IN KOMMISSION BEI JULIUS SPRINGER IN BERLIN.}\\[8pt]
\rule{6em}{0.4pt}\\[8pt]
{\large\bfseries A. AUSGABE AUF DRUCKPAPIER.}
\end{center}
\noindent

\begin{center}
{\large\bfseries B. AUSGABE AUF SCHREIBPAPIER.}\\[3pt]
Band I---VI (nur vollständig abzugeben).
\end{center}
\vspace{6pt}
\noindent\rule{\textwidth}{0.8pt}\\[-8pt]
\noindent\rule{\textwidth}{0.4pt}
\begin{center}
GÖTTINGEN, {\small\textsc{Gedruckt in der Dieterichschen Univ.-Buchdruckerei (W. Fr. Kaestner).}}
\end{center}
\clearpage\endgroup

\clearpage\NoSourceHead\begingroup\sloppy
\pdfbookmark[0]{Zu dieser Übersetzung}{de-translation-notice}\hypertarget{de-translation-notice}{}\zlabel{de-translation-notice}
\begin{center}\large Zu dieser Übersetzung\end{center}
\noindent Dies ist eine Übersetzung von Carl Friedrich Gauss, \textit{Werke}, Band XI, Abteilung 1 (Göttingen, 1927), in heutiges Deutsch. Sie übersetzt unsere originalsprachliche Ausgabe vom 9. Dezember 2026 (\nolinkurl{original-language/volume-XI1/edition-20261209} im Repository gauss-collected-works) Zeile für Zeile: Jede Zeile jeder Teildatei jener Ausgabe hat hier ihre Zeile, und jede Formel, Tabelle, Figur und Seitenmarke der Vorlage steht wie dort. Der Hinweis jener Ausgabe, der in seiner eigenen Sprache auf diesen folgt, nennt die Digitalisate und die menschlichen Bearbeiter des historischen Bandes und sagt, wie die Transkription entstand.
\par\medskip\noindent \textbf{Von KI übersetzt; Übersetzungsentwurf.} Kein Mensch hat diesen Text übersetzt: Er wurde von KI übersetzt, und sein Satz ist der von KI erstellte Satz der originalsprachlichen Ausgabe. Er ist ein Übersetzungsentwurf, weil die Transkription, der er folgt, noch nicht ein zweites Mal an den Digitalisaten gelesen worden ist. Die Übersetzung wurde maschinell geprüft: Jede übersetzte Zeile hat die LaTeX-Befehle, Dollarzeichen, Klammern, Fußnotenzeichen und Zahlen ihrer Vorlagenzeile (ein Wort, eine Zahl oder eine Formel darf in die Nachbarzeile desselben Satzes wandern), keine Zeile ist leer, die in der Vorlage Wörter hat, und kein Text ist durch eine Anmerkung in Klammern ersetzt.
\par\medskip\noindent \textbf{Übersetzung.} OpenAI GPT-6.2 Sol mit der Einstellung reasoning effort max übersetzte 168 der 205 Teildateien über die OpenAI Batch API am 8. Dezember 2026. Anthropic Claude Opus 5.5 übersetzte die übrigen 37 Teildateien über die Anthropic Message Batches API am 15. Dezember 2026 (37 mit der Einstellung effort high). In 14 Zeilen der Übersetzungen vom 8. Dezember wurde am 15. Dezember ein Zeilenende-Befehl, eine Punktreihe oder ein Absatzbeginn, den die Übersetzung verloren hatte, aus der Vorlagenzeile wiederhergestellt (\nolinkurl{DRAFT_REPAIRS.tsv}). \nolinkurl{TRANSLATED_BY.tsv} neben dieser Datei nennt für jede Teildatei das Modell und seine Einstellung.
\par\medskip\noindent \textbf{Rechte.} Die Texte von Gauss und die der historischen Bearbeiter und Verfasser, die 1955 oder früher gestorben sind und deren Texte 1930 oder früher zuerst erschienen, sind in der Europäischen Union und in den Vereinigten Staaten gemeinfrei. Unsere Übersetzung und unser Satz wurden von KI erstellt; soweit daran ein Recht von uns besteht, ist es unter CC0 1.0 der Gemeinfreiheit gewidmet.
\par\medskip\noindent \textbf{Texte, deren Rechte nicht bei uns liegen.} Dieser Hinweis betrifft die Bemerkungen und Erläuterungen von Clemens Schaefer, mit den Beiträgen von Hans Boegehold zu den Erläuterungen der Dioptrik (\nolinkurl{OTHER_RIGHTS.tsv} neben dieser Datei nennt jede Stelle und Teildatei). Die Rechte am Originalwerk liegen bei seinem Verfasser oder dessen Vertretern oder Erben. Unsere Transkription, Übersetzung, Korrekturen und unser Satz wurden von KI erstellt. Sie haben keinen menschlichen Urheber und sind nach unserem Verständnis nicht urheberrechtlich geschützt; soweit dennoch ein Recht von uns besteht, ist es unter CC0 1.0 der Gemeinfreiheit gewidmet. Diese gesamte Arbeit gibt das Originalwerk wieder oder übersetzt es; nichts hier lizenziert oder gestattet daher eine Vervielfältigung, Übersetzung oder sonstige Nutzung dieses Werkes. Diese Ausgabe wird zu Bildungszwecken und ohne Gewinnabsicht veröffentlicht, und wir beanspruchen keine Rechte, die wir nicht haben. Wenn Sie Rechte an diesem Werk haben und seiner Veröffentlichung hier widersprechen, eröffnen Sie bitte ein Issue auf GitHub; wir nehmen es dann herunter. Ein Satz, der vor \texttt{\textbackslash begin\{document\}} \texttt{\textbackslash OmitOtherRightstrue} setzt, lässt diese Texte aus. In dieser Fassung sind sie ausgelassen, ebenso Schaefers Fußnoten in eckigen Klammern in der Abteilung Physik mit ihren Zeichen.
\par\endgroup

\clearpage\NoSourceHead
\begin{center}\large Zur digitalen Ausgabe\end{center}
Diese Ausgabe enthält den Umschlag, das Vorblatt und den Titel der Abteilung Physik sowie die beiden vollständigen amtlichen Berichte über die Hannoverschen Normalfusse und Normalpfunde sowie den ersten gedruckten Briefauszug zur Mechanik, Gauss an Gerling vom 27. Januar 1834, und den vollständigen abgedruckten Brief an Möbius vom 29. September 1837 und den vollständigen abgedruckten Briefauszug an Olbers vom 31. Januar 1829 sowie die acht abgedruckten Briefe der Abteilung „Maass und Messen“ an Olbers, Bessel und Schumacher sowie die neun abgedruckten Briefe zwischen Gerling und Gauss sowie an Alexander von Humboldt der Abteilung „Nachweis der Erdrotation“ sowie die sieben Briefauszüge der Abteilung „Vermischtes“, Gauss an Bessel und Olbers sowie die Briefe zwischen Encke und Gauss und zwischen Gauss und Schumacher, sowie den vollständigen amtlichen Bericht über ein Lokal für magnetische Beobachtungen vom 29. Januar 1833 und die ersten zwölf Stücke des Nachlasses zur Berechnung magnetischer Kräfte sowie die dreissig gedruckten Briefe und Briefauszüge der magnetischen Korrespondenz an Gerling, Olbers, Schumacher, Encke, Herger und Bessel aus den Jahren 1831 bis 1845 sowie das erste Stück des Dioptrik-Nachlasses „Neuer Algorithmus“ mit seinen beiden Strahlengangfiguren und die vollständige „Analyse von Fernrohren“ mit den Analysen des Baumannschen Kometensuchers, des Fraunhoferschen Zugfernrohres und des kleinen Ramsdenschen Fernrohrs sowie das vollständige dritte Stück „Dioptrik“ mit seinen drei Hypothesen sowie das vollständige vierte Stück „Aufgabe [aus der Dioptrik]“ mit zwei Strahlengangfiguren sowie das vollständige fünfte Stück „Achromatische Doppelobjective, ohne Rücksicht auf Dicke und Abstand“ sowie das sechste Stück «Reflexion von der hintern Fläche einer Linse» und die vierundzwanzig gedruckten Briefe der Dioptrik-Korrespondenz zwischen Schumacher, Olbers und Gauss sowie zwischen Gauss und Encke und von Gauss an Gerling aus den Jahren 1810 bis 1846 mit dem Anhang zur photometrischen Preisaufgabe der Königlichen Gesellschaft der Wissenschaften sowie den vollständigen Brief zur Akustik an W. Weber vom 2. April 1830 und die drei Briefe der Abteilung „Elektrizität und Magnetismus“ an W. Weber aus den Jahren 1835 bis 1844 mit dem telegraphischen Schlüssel und den drei elektrostatischen Figuren sowie die elf Artikel beider Abschnitte der „Zurückführung der Wechselwirkungen zwischen galvanischen Strömen und Magnetismus auf absolute Maasse“ mit Figur 4 sowie den Titel der Abteilung Chronologie und die vollständige erste Veröffentlichung „Eine leichte Methode, den Ostersonntag zu finden“ mit Loewys historischer Bemerkung und die vollständige zweite Veröffentlichung „Berichtigung zu dem Aufsatze: Berechnung des Osterfestes“ mit Loewys historischen Bemerkungen sowie die vollständige dritte Veröffentlichung „De Calendario ecclesiastico“ mit den gedruckten Auszügen aus P. Tittels Werk und Loewys historischen Bemerkungen sowie das vollständige erste Stück des chronologischen Nachlasses über Wochentag, güldene Zahl, Epakte und Ostergrenze mit Loewys historischen Bemerkungen sowie das vollständige zweite chronologische Nachlassstück „Praecepta universalia ad computandum diem Paschatis“ mit Loewys historischen Bemerkungen sowie das vollständige dritte chronologische Nachlassstück „Berechnung des Neumonds Tisri für jedes jüdische Jahr“ mit Loewys historischen Bemerkungen sowie den Titel der theoretischen Astronomie und das vollständige Zeichenverzeichnis [1.] und die vollständigen Formeln zur ersten Annäherung [2.] sowie die Vorschriften zur Berechnung der Elemente [3.] und die Bestimmung der Bahn und der Zeit [4.] sowie die geocentrischen Formeln und drei Verbesserungsmethoden [5.] bis [8.] und die weiteren Formeln mit den Differentialformeln [9.] des vollständigen ersten Nachlassstücks zur elliptischen Bahnbestimmung sowie die Vorschriften [1.] des zweiten Nachlassstücks „Weiteres zur Bahnbestimmung“ mit den drei Beobachtungsbeispielen und den historischen Fussnoten sowie die vollständigen Abschnitte [2.]–[7.] mit den Vorschriften zur Bestimmung des Kegelschnitts, der Anomalien und Zeiten, den Beobachtungen und den abschliessenden Bahnelementen sowie das vollständige abgedruckte dritte Nachlassstück „Zur Bahnbestimmung der Ceres“ mit den vier Hypothesen und Brendels historischen Bemerkungen sowie die vollständige Darstellung „Die Gauss’sche Methode zur Berechnung einer Kreisbahn“ nach W. Klinkerfues mit der geometrischen Figur und den Gleichungen (1)–(23) sowie den Titel der praktischen und sphärischen Astronomie und den vollständigen ersten Abschnitt der Braunschweiger Beobachtungen „Längenbestimmung von Braunschweig, Helmstädt und Wolfenbüttel“ aus v. Zachs Bericht mit den Beobachtungstabellen und den historischen Anmerkungen sowie den vollständigen zweiten Abschnitt „Beobachtungen von Planeten“ mit fünf Briefauszügen an Olbers und Brendels Bemerkungen zu beiden Abschnitten sowie „Verschiedene Beobachtungen in Göttingen“, Tagebuch [1]–[12] und die Auszüge [13]–[26] aus den Jahren 1808 bis 1846 mit Brendels historischen Bemerkungen sowie die vollständigen „Beobachtungen mit einem 12-zölligen Reichenbachschen Kreise zur Bestimmung der Polhöhe der [alten] Göttinger Sternwarte“ vom 18. Mai 1813 sowie die vollständige Abteilung „Über das Kreismikrometer“, drei Briefe von Gauss an Olbers vom 5. Januar und 11. Februar 1808 sowie vom 13. Februar 1821, mit der vollständigen logarithmischen Tafel und Brendels historischen Bemerkungen sowie die vollständige Abteilung „Über das Heliometer“, vier Briefe an Gerling und Olbers aus 1814 und 1815 mit beiden Figuren, der Messtafel und Brendels historischer Bemerkung sowie den vollständigen ersten Bericht über die Anschaffung von Instrumenten für die Göttinger Sternwarte vom 9. Februar 1815 und das vollständige unterthänigste P. M. über die Bestellung der astronomischen Instrumente vom 24. März 1816 und den vollständigen Reisebericht über München und Benedictbeurn vom 5. Junius 1816 mit Brendels historischen Bemerkungen sowie die vollständige Abteilung über die Bestimmungen des Sonnendurchmessers am Mittagsfernrohr mit drei Briefen zwischen Gauss und Bessel aus den Jahren 1820 und 1821, der Beobachtungstabelle und Brendels historischen Bemerkungen sowie die vollständige Abteilung „Über den Repsoldschen Meridiankreis“, den Brief an Gerling vom 25. August 1818 mit der siebenzeiligen Tabelle, der historischen Fussnote und Brendels Bemerkungen sowie die ersten einundzwanzig Briefauszüge der Abteilung „Beobachtungen am Reichenbachschen Meridiankreise“, aus Mai 1819 bis Februar 1824, mit ihren historischen Tabellen und neunzehn Fussnoten, aus \textit{Carl Friedrich Gauss, Werke}, Band XI, erste Abteilung, herausgegeben von der Gesellschaft der Wissenschaften zu Göttingen, 1927. Erfasst sind die Digitalisatblätter \SourceScope. Beide Berichte vom 27. Januar 1841 enthalten die historische Beglaubigung der Abschriften durch Bening vom 13. April 1841. Das allgemeine Titelblatt mit dem Bildnis und die übrigen Texte des Bandes sind nicht enthalten.

Text, Formeln und die Abbildungen wurden von einer KI in bearbeitbares LaTeX transkribiert und gesetzt. Grundlage ist das \href{https://gdz.sub.uni-goettingen.de/id/PPN236020595}{Göttinger Digitalisat PPN236020595}; hinzugezogen wurde das \href{https://lbezone.hkust.edu.hk/obj/4/o/b761099/v11,1/pg00011.jpg}{Digitalisat der HKUST Library}. Die historische Autorschaft, die Beglaubigungen und die Bemerkungen von Loewy und Brendel bleiben erhalten. Die Bemerkungen und Erläuterungen von C. Schaefer, mit den Beiträgen von H. Boegehold, sind in dieser Fassung ausgelassen; an ihrer Stelle steht jeweils ein Hinweis. Seine Fussnoten in eckigen Klammern in der Abteilung Physik sind mit ihren Zeichen ausgelassen. Die moderne Schrift und der neue Seitenumbruch bilden keine historische Typenidentität ab. Die Druckseitenzahlen stehen im Kopf, die fortlaufende Seitenzählung dieser Ausgabe unten in der Mitte.

Historische Schreibweise, Zahlen und Angaben sind beibehalten. Eine mathematische oder sachliche Berichtigung des historischen Textes ist nicht Gegenstand dieser Ausgabe.

Die klammerförmige Kontur nach „nemlich“ auf Druckseite 12 wird nach der Hauptvorlage als ] wiedergegeben; ihre ursprüngliche Bedeutung ist ungesichert. Im HKUST-Digitalisat fehlt sie. Nach „beigelegt“ auf Druckseite 14 bleibt die fehlende Schlusspunktion der Hauptvorlage erhalten; die Vergleichsvorlage zeigt dort einen Punkt.

Die Abbildungen sind als bearbeitbare Vektorzeichnungen wiedergegeben. Linien, Schraffuren und moderne Schrift stellen den Inhalt dar, ohne historische Typenidentität zu beanspruchen. In der zweiten Formel auf Druckseite 22 berührt der Strich nach dem mittleren R die folgende Klammer in der Hauptvorlage; die Vergleichsvorlage zeigt dort ein getrenntes Primezeichen.

In der Schlussreihe der Auslassungspunkte nach dem Brief an Bessel vom 1. April 1827 bleibt die Lücke nach dem fünften Punkt der Hauptvorlage erhalten; die Vergleichsvorlage zeigt an dieser Stelle einen schwachen weiteren Punkt. Das historische Pfundzeichen wird mit dem entsprechenden Schriftzeichen {℔} wiedergegeben.

Vor der öffnenden Klammer des Literaturhinweises zu Brief B[6] ist in beiden Vorlagen eine schwache, unterbrochene senkrechte Kontur sichtbar. Sie wird nicht als zusätzliches sprachliches Zeichen gedeutet.

Nach „zu“ vor „weitläuftig“ in Brief B[7] zeigt die Hauptvorlage einen kleinen tiefstehenden Punkt, der hier erhalten ist. In der Vergleichsvorlage fehlt er; ob er als Satzzeichen beabsichtigt war oder aus Druck beziehungsweise Abbildung stammt, bleibt ungesichert.

Der tiefstehende Punkt nach „andern“ vor „Rath“ auf Druckseite 42 wird nach der Hauptvorlage wiedergegeben; in der Vergleichsvorlage fehlt er. Seine sprachliche beziehungsweise drucktechnische Bedeutung ist ungesichert. Die kleine Kontur zwischen „specifisch“ und „ganz“ im vorhergehenden Satz wird nicht als zusätzliches sprachliches Zeichen angesetzt. Die unterschiedlichen Namensformen „Foucault“ und „Foucauld“ bleiben erhalten.

Die Auslassungsreihe am Ende des Briefes C[7] enthält in beiden Vorlagen eine Lücke nach dem siebenten Punkt; sie bleibt erhalten. Die kleine erhöhte Spur nach „seyn“ sowie die tiefstehende Spur am Anfang von „gelesen“ auf Druckseite 44 werden nicht als eigenständige sprachliche Zeichen gedeutet.

Die einleitende Auslassungsreihe in Brief C[9] enthält zwanzig Punkte mit einer Lücke nach dem zwölften Punkt; beide Vorlagen zeigen diese Lücke.

Die kleine tiefstehende Spur zwischen den letzten Punkten der Auslassungsreihe am Ende des Briefes D[2] ist nur in der Hauptvorlage sichtbar; sie wird nicht als weiterer Auslassungspunkt oder sprachliches Zeichen angesetzt.

In der dritten Gruppe der Versuchstabelle in Brief D[3] bleibt die fehlende Ladungsangabe offen. Auf dem folgenden Digitalisatblatt 57 ist keine lesbare gedruckte Seitenzahl vorhanden; eine erschlossene Zahl wird nicht hinzugefügt.

Die in beiden Vorlagen gedruckte Wendung „bie dloss“ in Brief D[4] bleibt unverändert. Die Trajectorie und das Beobachtungsinstrument sind mit bearbeitbaren Linien dargestellt; die Zeichnung enthält keine ergänzten Beschriftungen und keine berechnete Flugbahn.

Die Schmetterlingsschuppe in Brief D[7] ist durch bearbeitbare Umrisse der sichtbaren Struktur dargestellt. Daraus werden weder verdeckte Musterteile noch biologische Masse erschlossen.

Die Schlussreihe im amtlichen Bericht über ein Lokal für magnetische Beobachtungen enthält nach der Hauptvorlage neunzehn Auslassungspunkte mit einer Lücke nach dem vierten Punkt. In der Vergleichsvorlage ist dort ein schwacher weiterer Punkt sichtbar. Die erhöhten kleinen Spuren auf Druckseite 57 nach „vervollkommnen“ und bei „von dem“ werden nicht als zusätzliche sprachliche Zeichen gedeutet.

Der kleine Exponent nach AC im Nenner der Kraftformel des Nachlassstücks [1] ist als 3 gelesen. Die Hauptvorlage zeigt eine stark gefüllte Kontur, die Vergleichsvorlage eine geschlossene, 8-ähnliche Form; die genaue ursprüngliche Druckgestalt bleibt unsicher. Die Diagramme erhalten ihre Beschriftungen, Linienarten und Pfeilrichtungen in moderner bearbeitbarer Geometrie. Die kleine erhöhte Spur nach „gezählt“ in Stück [2] wird nicht als zusätzliches Satzzeichen angesetzt.

In Stück [6] bleibt der kleine tiefstehende Punkt nach u vor dem Gleichheitszeichen in der Zahlenangabe nach der Hauptvorlage erhalten; in der Vergleichsvorlage fehlt er. Ihm wird keine Multiplikationsbedeutung zugewiesen; seine drucktechnische beziehungsweise sprachliche Absicht bleibt ungesichert.

Der Exponent im Zähler der dritten Elongationsformel in Stück [8] ist als 3 gelesen. Beide Vorlagen zeigen dort eine geschlossene, 8-ähnliche Kontur; die erste und fünfte Formel zeigen deutlichere 3-Formen. Der Vergleich begründet keine sichere Aussage zur ursprünglichen Druckgestalt der dritten Formel. Die historischen Bemerkungen über fortgelassene Faktoren beziehungsweise höhere Glieder ändern den wiedergegebenen Text nicht.

Die erste Zeitformel in Stück [9] besitzt keinen abschließenden Faktor T; die folgende Formel besitzt ihn. Beide Gestalten bleiben erhalten. Die drei Gleise des Rotationscommutators in Stück [10] enthalten elf doppelte Unterbrechungszeichen und vier beschriftete Drahtenden. Das untere d besitzt in beiden Vorlagen eine schmale, hakenförmige Kontur. Die Rundungen der handgezeichneten Beschriftung M(1) werden nicht als zusätzliche Unterstreichung oder eigenes Zeichen gedeutet.

Die nebeneinanderstehenden Formelgruppen in Stück [11] sind in der Reihenfolge der linken und dann der rechten Spalte angeordnet. Wiederholte Produkte, die unterschiedliche Reihenfolge rR und Rr sowie alle Klammern um die Relationszahlen bleiben erhalten. Die tief- und hochstehenden einfachen und doppelten Sterne in Stück [12] gehören zum historischen Text; die zugehörige Fussnote erläutert die unterschiedlichen Schreibmaterialien.

Die beiden ersten magnetischen Briefauszüge erhalten ihre vier Reihen von Auslassungspunkten mit zwanzig, neun, einundzwanzig und fünfzehn Punkten. Der einzelne tieferstehende Fleck unter der ersten Schlussreihe wird nicht als weiterer Auslassungspunkt angesetzt. Die beiden Wurzelzeichen besitzen in beiden Vorlagen einen Balken über dem jeweiligen Buchstaben. Auf Digitalisatblatt 77 steht keine gedruckte Seitenzahl; eine erschlossene Zahl wird nicht ergänzt.

Im dritten magnetischen Brief sind die beiden Wurzelzeichen ohne Balken wiedergegeben. Die Namensform Rieser bleibt erhalten. Einzelne abgesetzte Spuren über den Auslassungslinien, unter der Unterschrift und bei „wo“ auf Druckseite 76 werden nicht als zusätzliche sprachliche Zeichen gedeutet.

Bei der Nadel A in Brief [7] steht in der Hauptvorlage 1.7780 mit einem tiefstehenden Punkt, in der Vergleichsvorlage 1,7780 mit einem Komma. Die Hauptlesart bleibt erhalten; daraus wird keine sichere Aussage über die ursprüngliche Druckabsicht abgeleitet. Das Zeichen nach der Preisangabe 81 ist als bearbeitbare Kontur wiedergegeben, ohne eine nicht belegte Auflösung seiner Bestandteile. Die beiden erhöhten Nullen, die fünf ausdrücklichen Punktreihen der Tabellen und die ursprünglichen Einheiten bleiben erhalten. Die kleine Spur am Monatsnamen August, der unterbrochene Klammerzug nach Masse und die tiefstehende Spur auf Druckseite 83 werden nicht als zusätzliche sprachliche Zeichen angesetzt.

In Brief [13] ist die Skalenunterseite im Hauptzeugen ein zusammengeflossener Streifen. Der Vergleichszeuge zeigt einzelne Striche ohne sicher bestimmbare Anzahl; die editierbare Kontur enthält keine erfundene Teilungszahl. Der letzte Auslassungspunkt in Brief [14] steht erhöht, ohne mathematische Bedeutung. Die editierbaren Schraffuren in Brief [15] beanspruchen keine Identität mit einzelnen historischen Druckspuren. Der abgelöste Strich nach „Allein“ in Brief [16] erscheint nur im Hauptzeugen und ist nicht sicher als sprachliches Zeichen bestimmt.

Das Währungszeichen nach 150 auf Druckseite 100 ist als bearbeitbarer Vektorumriss nach der Hauptvorlage wiedergegeben. Eine bestimmte Währungsbezeichnung wird ihm hier nicht zugewiesen; der Umriss beansprucht keine historische Typenidentität.

Die unbeschriftete Kurve in Brief [22] wird als bearbeitbarer Linienzug wiedergegeben. Der einzelne abgelöste Fleck innerhalb ihrer Spitze in der Hauptvorlage wird nicht als eigener Diagrammpunkt gedeutet. Die drei Währungszeichen in den Briefen [23] und [26] sind als bearbeitbare Umrisse ihrer jeweiligen Druckgestalt wiedergegeben; eine Währungsbezeichnung wird nicht ergänzt.

Auf Druckseite 115 enthält nur die Vergleichsvorlage die Druckersignatur 15\textsuperscript{*}; sie wird nicht in den Text der Hauptvorlage übernommen. Die Namensform Ermann im Brief [29] bleibt erhalten.

Im „Neuen Algorithmus“ bleiben die verschiedenen rechten Seiten der Identitäten I und I[a] und das doppelte Komma nach I erhalten. Die Figuren A und B sind mit sämtlichen Beschriftungen als bearbeitbare Linien und Formeln wiedergegeben. Kleine abgelöste Spuren unter der Elementfolge und bei einzelnen Figurenbeschriftungen werden nicht als zusätzliche Zeichen gedeutet.

Die Angaben zum Baumannschen Kometensucher werden ohne Neuberechnung wiedergegeben. Die schliessende Klammer nach „liefert:“ sowie nach dem letzten Gleichheitszeichen bleibt erhalten; ergänzende Klammern werden nicht eingesetzt.

In der Fraunhofer-Analyse bleibt am Ende die Schreibweise $6'\,35''\,2$ ohne ergänztes Dezimalzeichen erhalten. Der Vergleichszeuge zeigt auf Druckseite 123 die Druckersignatur 16\textsuperscript{*}; sie fehlt in der Hauptvorlage und wird dort nicht ergänzt. Kleine abgelöste Spuren neben 0,41 und unter einem Primezeichen in der Ramsden-Analyse werden nicht als zusätzliche Satz- oder Rechenzeichen angesetzt.

Im dritten Dioptrik-Stück bleibt die fehlende Schlussklammer des Quellenvermerks erhalten. Die zweite Zahlenzeile der ersten Farbrandrechnung besitzt vor 0,26166 kein Vorzeichen; keines wird ergänzt. Die eckige Klammer der dritten Hypothese reicht von der ersten Koeffizientenzeile bis zum Ende der Farbrandrechnung. Einzelne abgelöste Spuren neben „kurzsichtiges“ und bei der Koeffizientenangabe für Delta werden nicht als zusätzliche sprachliche Zeichen angesetzt.

Im vierten Dioptrik-Stück bleiben die Wurzelzeichen ohne Balken erhalten. Die drei erhöhten Schlusszeichen der Formeln besitzen keine Multiplikationsbedeutung. Einfache und doppelte Überstriche der Koordinaten sowie die unterschiedliche Reihenfolge der Quadrate in Text und Figur bleiben erhalten. Kleine abgelöste Spuren an der senkrechten Achse der ersten Figur und vor AB werden nicht als zusätzliche mathematische oder sprachliche Zeichen gedeutet.

Im fünften Dioptrik-Stück bleiben die Wurzeln ohne Balken, die wiederholten Produkte und die unterschiedlichen Schreibweisen tang und tg erhalten. Die kleinen kubischen Exponenten sind als 3 gelesen; besonders der Exponent in Gleichung [7] besitzt in beiden Vorlagen eine stark geschlossene Kontur. Die übrigen 3-Formen stützen diese Lesart, ohne die ursprüngliche Druckgestalt dieser Stelle sicher festzulegen. Die Punktreihen der Zahlentafel enthalten fünf, fünf, sieben und sieben Punkte. Ein kleiner tieferstehender Fleck neben der dritten Punktreihe wird nicht als weiteres Zeichen angesetzt. Erhöhte Formel-Schlusspunkte haben keine Multiplikationsbedeutung.

Die Linsenfigur ist mit sämtlichen Beschriftungen als bearbeitbare Geometrie wiedergegeben. In den Briefen bleiben die ausdrücklich gesetzten Auslassungspunkte, die beiden Tabellenklammern und die hochgestellten Einheiten erhalten. Die abgelöste Spur unter „letzten“ auf Druckseite 148 wird nicht als zusätzliches sprachliches Zeichen gedeutet.

Im neunten Dioptrik-Brief bleibt die Namensform Schwerdt erhalten. Im elften Brief besitzt die Erweiterung P[assage-]I[nstrument keine schliessende eckige Klammer; sie wird nicht ergänzt. Die beiden Sonnensymbole, das wiederholte Produkt $mm$ und die ursprünglichen Zahlen bleiben erhalten.

Das Währungszeichen nach 1000 im zwölften Dioptrik-Brief ist als bearbeitbarer Vektorumriss nach der Hauptvorlage wiedergegeben. Ihm wird keine ungesicherte Währungsbezeichnung zugewiesen. Die linke Schleife ist in der Hauptvorlage gefüllt, während die Vergleichsvorlage dort eine Öffnung erkennen lässt; die ursprüngliche Druckgestalt bleibt ungesichert. Die Schreibungen „Hülfstafel“ im Text und „Hilfstafel“ am Beginn der historischen Fussnote bleiben unterschieden.

Im fünfzehnten Dioptrik-Brief stehen die gezeichneten Linsen in der Hauptvorlage gegenüber der Vergleichsvorlage in umgekehrter horizontaler Anordnung; die Beschriftungen behalten dabei ihre Seiten. Hier ist die Anordnung der Hauptvorlage als bearbeitbare Zeichnung wiedergegeben. Jaquier im Text und Jacquin in der historischen Fussnote bleiben unterschieden.

Die öffnende Klammer des Quellenvermerks zum sechzehnten Dioptrik-Brief besitzt in der Hauptvorlage eine geschweifte Kontur, in der Vergleichsvorlage eine eckige. Die geschweifte Kontur bleibt erhalten, ohne eine sichere Aussage über ihre ursprüngliche Druckabsicht. Der kleine tiefstehende Punkt nach „die“ vor „Verzerrung“ bleibt nach der Hauptvorlage erhalten; in der Vergleichsvorlage fehlt er. Eine gesicherte Satzzeichenabsicht wird ihm nicht zugewiesen.

Das Währungszeichen nach 100 und die Mondsichel im einundzwanzigsten Dioptrik-Brief sind als bearbeitbare Umrisse der Hauptvorlage dargestellt. Eine ungesicherte Währungsbezeichnung wird nicht ergänzt. Die Vergleichsvorlage trägt auf Druckseite 163 die Druckersignatur 21\textsuperscript{*}; sie fehlt in der Hauptvorlage und wird nicht in deren Text übernommen. Die kleine abgelöste Spur neben dem zwanzigsten Auslassungspunkt am Ende des neunzehnten Briefes wird nicht als weiterer Punkt oder eigenständiges Zeichen angesetzt.

Die Strahlengangfigur im zweiundzwanzigsten Dioptrik-Brief erhält ihre fünf Buchstaben und die drei Raumzahlen in bearbeitbarer Geometrie. Der kleine tiefstehende Punkt zwischen „eine“ und „etwas“ auf Druckseite 165 wird nach der Hauptvorlage wiedergegeben; die Vergleichsvorlage zeigt ihn nicht. Seine ursprüngliche Satzzeichen- oder Druckabsicht bleibt ungesichert.

Der abgesetzte, etwas erhöhte Punkt nach „gemacht“ am Ende des dreiundzwanzigsten Dioptrik-Briefes ist in der Hauptvorlage sichtbar und wird wiedergegeben. In der Vergleichsvorlage fehlt er; eine sichere Satzzeichenabsicht wird nicht behauptet. Die Fragen „gleiche?“ und „ungleiche?“ sowie die Erweiterung p[ro] c[ent] bleiben unverändert.

Im elektrischen Briefwechsel bleiben die drei Doppelstriche und acht Einzelstriche der freien Tabellenstellen sowie die wiederholten Nenner $dd$ und die beiden Doppelpunktpaare erhalten. Der runde offene Umriss in Figur 1 ist als bearbeitbare Kreislinie wiedergegeben; ihm wird keine darüber hinausgehende Zeichenidentität zugewiesen. Die Jahreszahlen 1814 im Brief und 1812, 1811 und 1813 im historischen Literaturvermerk bleiben unverändert.

Die drei Wurzelzeichen der Homogeneitätsformeln im ersten Abschnitt der „Absoluten Maasse“ besitzen keinen Überstrich. Die wiederholten Produkte und die unterschiedliche Reihenfolge der griechischen Faktoren bleiben erhalten. Die historische Anmerkung zur fehlenden Ausführung der sechsten Bemerkung und die Hinweise auf Schreibfehler in der Handschrift gehören zum überlieferten Text; sie begründen hier keine weitere Ergänzung oder Berichtigung. Der einzelne Fleck über der Artikelzahl 1 und die kleinen abgesetzten Spuren bei Formeln auf Druckseite 182 und 184 werden nicht als zusätzliche mathematische Zeichen gedeutet. Figur 4 ist mit ihren zehn Beschriftungen, durchgezogenen und unterbrochenen Linien als bearbeitbare Geometrie wiedergegeben.

In Artikel 6 bleiben die vierzehn unüberstrichenen Wurzelzeichen, die wiederholten Produkte und die wechselnde Stellung der gestrichenen beziehungsweise mit erhöhter Null versehenen Endpunktgrössen erhalten. Die eckige Klammer beginnt erst vor der zweiten Form des logarithmischen Ausdrucks. Die sieben tiefstehenden Produktpunkte bleiben von der Schlussinterpunktion unterschieden.

In Artikel 8 bleiben die Zahl 7,5697 im laufenden Text und der Tabellenwert 7,5695 sowie die Schlusswerte 6,8771 und 6,3527 unverändert. Die hochgestellten Millimetereinheiten stehen vor dem Dezimalkomma. Die historische Ergänzung [durch] und die Anmerkung zum Wort „der“ gehören zum überlieferten Text. Einzelne abgesetzte Spuren bei den Formeln und Tabellen werden nicht als zusätzliche Zeichen angesetzt.

In Artikel 9 bleiben das Minuszeichen vor dem kubischen Glied der Gleichgewichtsformel und das Minuszeichen vor dem zweiten Bruch der anschliessenden Reihe erhalten. Vor dem letzten „etc.“ dieser Reihe steht kein zusätzliches Vorzeichen. Die unüberstrichene Wurzel, die wiederholten Produkte und die Schreibungen „Art[ikels]“, „[er]geben“ und „Geraden“ bleiben unverändert. Einzelne abgesetzte Spuren neben den Formeln werden nicht als zusätzliche Zeichen gedeutet.

Artikel 10 enthält die fünf Versuche I bis V. Die Zahlen 8,7196 und 8,7198 bleiben an ihren jeweiligen Stellen unterschieden; bei der Einheitendarstellung 0 mit erhöhtem mm vor 1147 wird kein Dezimalkomma ergänzt. Ebenso bleibt die Winkelangabe des fünften Versuchs ohne ergänztes Dezimalzeichen erhalten. Die fünf Wurzelzeichen besitzen keinen Überstrich.

In Artikel 11 bleibt der gedruckte Ausdruck cos (4)(5) bei dz/ds unverändert. Die drei kubischen Nenner und sämtliche Faktoren und Richtungsnummern bleiben erhalten. Nur die Vergleichsvorlage trägt auf Druckseite 195 die Druckersignatur 25\textsuperscript{*}; sie wird nicht in den Text der Hauptvorlage übernommen. Abgesetzte Spuren unter den letzten Formeln sind nicht sicher als zusätzliche sprachliche oder mathematische Zeichen bestimmt.

In der ersten chronologischen Veröffentlichung bleiben die beiden Kalenderrechnungen für 1812 mit ihren sieben Divisionsstrichen, sämtlichen Resten und den einunddreissig Dittozeichen erhalten. Die ursprüngliche Ausnahmeregel wird nicht nach Loewys anschliessender historischer Bemerkung geändert. Deren vier vollständige Fussnoten und die Schreibweise „tems“ bleiben erhalten. Der abgesetzte Fleck über einem Dittozeichen der Hauptvorlage und die kleinen Spuren neben der dritten Division und unter dem Schluss der Literaturangaben werden nicht als zusätzliche Zeichen gedeutet.

In der zweiten chronologischen Veröffentlichung bleiben die Jahresgrenzen, die Zahl 312 mit einem Halb und die Reihenfolge 13+8k im Gauss-Text erhalten. Loewys anschliessende historische Bemerkungen enthalten die verschachtelte Quotientenformel und die dort gedruckte Reihenfolge 8k+13. Der kleine abgesetzte Strich neben der Schlussklammer der Formel im zweiten Absatz der Bemerkungen erscheint nur in der Hauptvorlage; er ist nicht sicher als sprachliches oder mathematisches Zeichen bestimmt. Sämtliche Literaturangaben und die drei vollständigen Fussnoten bleiben erhalten.

Die dritte chronologische Veröffentlichung erhält die Auszüge aus Tittels Werk mit ihren drei Aufgaben und den beiden fünfzeiligen Divisionstafeln. Die fünf Reihen zu je drei Punkten sowie die öffnende und schliessende geschweifte Klammer bleiben erhalten. Sonnen- und Mondsymbole sind als bearbeitbare Zeichen beziehungsweise Geometrie dargestellt; ihre Verbindung erhält kein ergänztes Rechenzeichen. Die Jahre 1815, 1783 und 28066, die acht Ausnahmezahlen sowie die beiden Kongruenzzeichen bleiben ohne Neuberechnung. Kleine abgesetzte Spuren bei „obtinuimus“, bei „Exempla“ und zwischen „referendas“ und „habeo“ werden nicht als zusätzliche sprachliche Zeichen angesetzt. Loewys drei historische Absätze, die lateinische Zuschreibung an Gauss und die vollständige Fussnote bleiben erhalten.

Im ersten chronologischen Nachlassstück bleiben die ursprüngliche Bezeichnung „kleinsten positiven Rest“ und die davon unterschiedene historische Erläuterung zum Wert Null erhalten. Ebenso bleiben die Jahresgrenzen 1700 bis 1900 im Gauss-Text und 1700 bis 1899 in Loewys Bemerkung, die Schreibweise „Merz“, die beiden unterschiedlichen Anfangsjahre 1701 und 1601 und die fünf nummerierten Gleichungen unverändert. Die historische Anmerkung über 11 statt 19 wird nicht nachträglich auf den Text angewandt. Beide vollständigen Fussnoten, die Listen von neunzehn und acht Ausnahmezahlen und der Schluss mit Loewys Namen gehören zum historischen Text. Abgesetzte Spuren unter der ersten Tagesformel, beim Nenner 100 in Gleichung (2), bei „von“ und neben den Ausnahmeformeln sind nicht sicher als zusätzliche Zeichen bestimmt.

Im zweiten chronologischen Nachlassstück bleiben die beiden Ausnahmelisten, die Kalenderwerte bis 2999 und die unterschiedlichen Bezeichnungen der Reste erhalten. Die zitierte Angabe „(Z. B. 1609, 1989)“ steht neben Loewys historischer Erläuterung zu 1981; sie ist nicht rückwirkend berichtigt. Die beiden Jahres- und Tagespaare bleiben als übereinanderstehende Werte gesetzt. Einzelne abgesetzte Spuren neben 118, vor dem Tabellenbuchstaben e und bei den Kalenderwerten sind nicht sicher als zusätzliche Zeichen bestimmt.

Im dritten chronologischen Nachlassstück bleiben Gauss’ zwei Ansätze und Loewys anschliessende historische Erläuterungen getrennt erhalten. Die verschiedenen Schreibungen Tisri und Tišri, die gemischten Brüche, die Zählung ab dem 0. Oktober und sämtliche vier historischen Fussnoten sind beibehalten. Loewys Erläuterung zur Tageszählung ändert den zuvor abgedruckten Gauss-Text nicht rückwirkend. Die handschriftlichen Randzusätze des Vergleichsexemplars gehören nicht zum gedruckten Text. Einzelne abgesetzte Spuren bei „Auflös[ung]“, der Verbindung von $x$ und $\xi$ und unter einem Nenner der Gleichung (7) sind nicht sicher als zusätzliche Zeichen bestimmt.

Im Zeichenverzeichnis der elliptischen Bahnbestimmung sind die beiden Listen auf dem ersten Blatt eigenständige Spalten; ihre Zeilen sind nicht als paarweise Beziehungen zu lesen. Das geschlungene obere Ende des Zeichens für die geocentrische Breite wird als $\delta$ wiedergegeben; $\Theta$ und $\vartheta$ bleiben verschieden. Das Zeichen des aufsteigenden Knotens ist als bearbeitbare Kurve mit den beiden unteren Schleifen dargestellt. Diese moderne Zeichnung und die Schriftformen beanspruchen keine Identität mit dem historischen Drucktyp. Am rechten Rand des ersten Blattes ergänzt das vollständigere Vergleichsexemplar die dort abgeschnittenen Wörter und die Schlussklammer der Herkunftsangabe. Einzelne abgesetzte Druckspuren werden nicht als zusätzliche Zeichen behandelt.

In der ersten Annäherung bleiben die gedruckten Ableitungsformen, wiederholten Faktoren, Primstriche, die unüberstrichene Wurzel und die drei historischen Fussnoten erhalten. Insbesondere wird der Zähler $d\alpha^2$ in [d.] nicht in $d^2\alpha$ umgeschrieben. Das Vergleichsexemplar liefert am abgeschnittenen rechten Rand die vollständigen Wörter, darunter „unbrauchbar“ und „Zu- oder Abnahme“. Einige kleine Kubikexponenten erscheinen dort geschlossen; die offenere Kontur des Hauptzeugen stützt die Lesung 3. Die beiden Exponenten $3/2$ der Fussnote bleiben erhalten. Abgesetzte Spuren vor [a.] und über dem Wurzelargument sowie zusätzliche Punkte des Vergleichsexemplars sind nicht als weitere Zeichen bestimmt. Die modernen Zeilenumbrüche verändern die Folge der Gleichungen nicht.

In den Vorschriften zur Berechnung der Elemente bleiben beide unüberstrichenen Wurzeln, die beiden Folgen I—III, die Klammergruppen, die Divisionsdoppelpunkte und das Knotenzeichen erhalten. Bei der zweiten Wurzel ist die eröffnete äussere runde Klammer in beiden Druckzeugen nicht geschlossen; eine Schlussklammer wird nicht ergänzt. Die wiederholten Produkte bleiben ausgeschrieben. Die am rechten Rand des Hauptzeugen abgeschnittenen Überschriftswörter und das Ende der zweiten Formelgruppe auf Blatt 228 werden vom vollständigen Vergleichsexemplar geliefert. Abgesetzte Spuren erhalten keine zusätzliche mathematische Bedeutung.

Im vierten Abschnitt der elliptischen Bahnbestimmung bleiben die drei Fälle, alle sechs historischen Fussnoten, die Frakturbezeichnung $\mathfrak{R}$ und sämtliche unüberstrichenen Wurzeln erhalten. In der langen zweiten Fussnote steht der quadratische Vorfaktor ausserhalb der Kubikwurzel; die letzte Potenz innerhalb der Klammer besitzt in beiden Zeugen eine geschlossene, achtförmige Kontur und wird als 8 wiedergegeben. Die kleine Wurzelziffer wird als 3 gelesen. Diese beobachteten Formen werden nicht aus einer nachgerechneten Formel ersetzt; die ursprüngliche Druckabsicht ist damit nicht entschieden. Ebenso bleiben die Stellung des Quadrats in $\cos2\varphi^2$, die wechselnde Bedeutung von $\zeta$, die drei erhöhten Nullen bei 45 und die Werte $3548^{\prime\prime}{,}19223$ und $3{,}5500071$ erhalten. Das Vergleichsexemplar ergänzt die abgeschnittenen rechten Enden des Hauptzeugen; abgesetzte Druckspuren werden nicht als zusätzliche Zeichen bestimmt. Moderne Wurzel-, Klammer- und Zeilenformen beanspruchen keine historische Typenidentität.

Die geocentrischen Formeln und die ersten beiden Verbesserungsmethoden behalten die mehrfachen Wurzelausdrücke, alle Knotenzeichen, die grossen $\Theta$, die Stellungen der Quadrate und die ausgeschriebenen Produkte bei. Die tiefen Produktpunkte werden nur an ihren gedruckten Stellen gesetzt. Der Absatz von Blatt 232 setzt sich nach der Signatur 29* auf Blatt 233 fort; die historische Aufgabe und ihre ungerahmte Fussnote über die Aberration bleiben vollständig erhalten. Der einzelne abgesetzte Punkt über $\Theta$ im Hauptzeugen auf Blatt 234 ist nicht als Akzent oder weiteres Zeichen bestimmt. Moderne Zeilenumbrüche dienen der Lesbarkeit und beanspruchen keine Identität mit dem historischen Satz.

In der dritten Verbesserungsmethode ist der Buchstabe im mittleren Ausdruck der letzten Gleichung in beiden Zeugen von den benachbarten Omegaformen verschieden und wird als lateinisches $w$ wiedergegeben; die Druckabsicht wird daraus nicht erschlossen. In den weiteren Formeln bleibt der Faktor $1/2$ zwischen den beiden Produktpunkten erhalten. Die vierte Wurzel der Mittelpunktsgleichung besitzt eine eigene obere Linie; die beiden anderen Quadratwurzelzeichen dieses Abschnitts bleiben unüberstrichen. Die Stellung der Quadrate, die unterschiedlichen Zeichen $\beta$ und $\vartheta$, die ausgeschriebenen Produkte $aa$ und $rr$, die fünf nummerierten Differentialformeln mit „Pars ultima“ und die beiden Reihen von je fünf Punkten werden beibehalten. Der kleine Exponent $3/2$ in der zweiten Differentialformel bleibt eine Lesung unter Vorbehalt des engen und teilweise geschlossenen Druckbildes. Abgesetzte Spuren unter „Zähler“, unter einem Minuszeichen und neben den Formeln sowie zusätzliche Punkte des Vergleichsexemplars sind nicht als weitere sprachliche oder mathematische Zeichen bestimmt. Moderne Schrift, Wurzelgeometrie und Zeilenumbrüche geben den Inhalt wieder, ohne historische Typenidentität zu beanspruchen.

Die Vorschriften des zweiten Nachlassstücks behalten die neun Bezeichnungszeilen mit ihren 132 einzeln gesetzten Punkten, die römischen Nummern und die unüberstrichene Kontrollwurzel bei. Die drei Beobachtungsbeispiele enthalten die gedruckten Rechnungswerte und fünf historische Fussnoten. Insbesondere bleiben $7{,}239\,0833$ und $0{,}290\,33867$ im Rechnungsgang neben den in den Fussnoten genannten $7{,}239\,0883$ und $0{,}290\,33873$ stehen; ebenso werden $36^{\prime\prime}17$ und $0{,}422\,7241$ nicht nach den späteren Angaben $35^{\prime\prime}77$ und 177 umgeschrieben. Die drei weiteren Punktfolgen bestehen aus 15, 3 und 13 Punkten. Ungeschriebene Winkelzeichen, leere Beschriftungen, die erhöhten Nullen, die verschiedenen Formen der Ergänzungslogarithmen, alle Klammergrenzen und die Signatur XI1./30 bleiben erhalten. Die nebeneinander stehenden ersten Rechenblöcke werden zur Lesbarkeit nacheinander gesetzt; die Werte werden nicht neu berechnet. Gebrochene Gleichheitsstriche und abgesetzte Druckspuren erhalten keine zusätzliche Bedeutung. Die verglichenen Konturen und Stellen sind deutlich; ihre historische Druckabsicht und Typenidentität werden nicht aus den modernen Zeichenformen abgeleitet.

Die Vorschriften [2.] behalten das zusätzlich gedruckte $\sin$ im Nenner der unmittelbaren Formel für $1/p$ und das $v' + v''$ der eingeklammerten Kotangenslogarithmus-Zeile neben dem sonstigen $v+v''$ bei. Die beiden gedruckten Vorkommen von $9{,}577\,2579$ werden nicht nach der historischen Fussnote mit $9{,}577\,2759$ geändert. Alle drei Rechnungsspalten, unbeschrifteten Zwischenwerte, leeren Stellen und zwölf Rechenstriche sowie die drei Folgen aus je fünf Punkten bleiben erhalten. Die nebeneinander stehenden Rechnungsblöcke werden teilweise nacheinander gesetzt; kein Wert ist neu berechnet. Die zusätzliche kleine abgesetzte Spur neben dem Ende der Formel für $1/p$ im Hauptscan wird nicht als weiteres Zeichen gedeutet. Die modernen Schriftformen und Abstände beanspruchen keine historische Typenidentität.

Im zweiten Nachlassstück bleiben $15\,899^{\prime\prime}978$ und $4^0\,24^{\prime}59^{\prime\prime}978$ neben den abweichenden Zahlen der historischen Fussnote erhalten. Der historische Herausgeber erklärt dort ausdrücklich, weshalb der Fehler im Beispiel stehen blieb. Die vollständige Vergleichsausgabe liefert am beschädigten rechten Rand des Hauptscans die letzte Ziffer und die schliessende Klammer von $0{,}538\,3173]$. Die kleine mittelhohe Druckspur zwischen 9 und 0 in $9{,}549\,0749$ ist nur im Hauptscan vorhanden und wird nicht als zusätzlicher mathematischer Operator gedeutet. Der tiefe Punkt nach $9{,}267\,1790$ wird als qualifizierte Lesung des Hauptscans bewahrt; er fehlt in der Vergleichsausgabe und hat keine Multiplikationsbedeutung. Kleine abgesetzte Spuren neben der dritten Sinusformel sind nicht sicher zusätzliche Schriftzeichen. Alle Zahlen, Klammern, leeren Stellen und historischen Anmerkungen bleiben ohne Nachrechnung erhalten; die modernen Schriftformen und die geänderte Anordnung der Rechenblöcke behaupten keine historische Typenidentität.

Im Anfang der Ceres-Rechnung bleiben die fünf Beobachtungsspalten, sämtliche leeren Einheitenstellen, das kleine $\theta$, die ausgeschriebenen Produkte und die unüberstrichene Wurzel erhalten. Das vollständige Vergleichsexemplar liefert die beiden am rechten Rand des Hauptscans abgeschnittenen eingeklammerten $n$-Zeichen. Die elf Punktfolgen bestehen jeweils aus vier einzeln gesetzten Punkten. Im dritten Beobachtungsblock bleibt die gegenüber den ersten beiden Blöcken umgekehrte Reihenfolge von Knotenzeichen und $\alpha$ erhalten. Die parallelen Rechenblöcke sind teilweise nacheinander gesetzt; kein Zahlenwert wird neu berechnet. Die kleine abgesetzte Spur links vom Wurzelzeichen ist nicht als weiteres Schriftzeichen bestimmt.

Die allgemeine Kosinusformel der Ceres-Rechnung enthält in beiden Druckzeugen die Differenz der beiden reziproken Radien, während im späteren Zahlenansatz ihre Summe steht. Beide Formen bleiben erhalten. Ebenso bleiben die fehlende runde Schlussklammer bei der ersten mittleren Quadratsumme, die zusätzliche runde Schlussklammer nach Omega in der ersten Winkelzeile und die fehlende eckige Schlussklammer beim ersten Wert von $\tfrac12(E-M)$ erhalten. Mehrere historische Klammern enden innerhalb der Dezimalwerte; ihre Stellen werden nicht vereinheitlicht. Die vollständige Vergleichsvorlage liefert die abgeschnittenen rechten Zahlenkolonnen. Die elf unüberstrichenen Wurzelzeichen, die vier kleinen Kubikwurzelziffern, die drei historischen Fussnoten und die ursprünglichen Zahlen einschliesslich der unterschiedlichen letzten Stellen bleiben ohne Nachrechnung erhalten. Die kleinen Wurzelziffern und Dreihalbe-Exponenten werden unter Vorbehalt der engen Druckformen gelesen; abgesetzte Spuren werden nicht zu zusätzlichen Zeichen.

Die mittlere Beobachtung behält die drei Folgen aus je drei Punkten, die unüberstrichene Wurzel, alle Primstriche und die beiden vorzeichenbehafteten Fehlerwerte bei. Der historische Erklärungssatz setzt sich über den Blattwechsel fort und schliesst seine eckige Klammer erst nach „ergibt sich sodann:“. Bei $-1146$ werden weder Einheit noch Dezimalzeichen ergänzt.

Die zweite Ceres-Hypothese behält das unprimierte $v$ neben $r'$ und die innerhalb der Zahlen stehenden eckigen Klammern bei. Der erste Fehlerwert $+18''05$ und der spätere Tabellenwert $-18''05$ stehen unverändert an ihren jeweiligen Stellen. Die kleinen Kubikwurzelindizes und einzelne kubische Exponenten bleiben bei geschlossenen Druckkonturen qualifizierte Lesungen. In Brendels Bemerkungen bleiben die verschiedenen Reihenkoeffizienten $528/5120$ und $599/5120$, die unüberstrichenen Wurzeln und beide Folgen von drei mittelhohen Punkten mit ihrer jeweiligen Schlusspunktion erhalten. Brendels historische Erläuterungen sind nicht von der KI verfasst.

In der Kreisbahnmethode bleibt das unprimierte $\chi$ in Gleichung (10) erhalten. Die Quadrate in Gleichung (15) stehen nach den Argumenten; der anschliessende historische Satz erläutert diese Schreibweise. Die kleinen Exponenten $3/2$ sind in der Hauptvorlage stark mit Druckfarbe gefüllt und in der Vergleichsvorlage deutlicher. Die geometrische Figur ist als bearbeitbare Vektorzeichnung mit sämtlichen Beschriftungen und Winkelbögen wiedergegeben; ihre modernen Kurven und Schriftformen beanspruchen keine historische Typenidentität. Die Darstellung stammt von W. Klinkerfues, der die mündlichen Mitteilungen von Gauss ausdrücklich nennt; die Angaben zu beiden Auflagen und H. Buchholz bleiben erhalten. Die nur in der Vergleichsvorlage sichtbare Signatur „XI1. / 33“ auf Druckseite 257 gehört nicht zum Körper der Hauptvorlage.

Der Bericht über die Längenbestimmung von Braunschweig, Helmstädt und Wolfenbüttel stammt von v. Zach; seine Quellenangabe und die historischen Mitteilungen beziehungsweise handschriftlichen Bemerkungen von Gauss bleiben erhalten. Die Zahlenreihen, freien Tabellenstellen, Wiederholungszeichen und Zeit- beziehungsweise Winkelzeichen sind ohne Nachrechnung wiedergegeben. In der handschriftlichen Bemerkung endet die Tabelle mit $49\mathord{\overset{\prime\prime}{,}}14$, während die erste Zeile ein hochgestelltes Zeitsekundenzeichen trägt. Die erste Anmerkung auf Druckseite 263 gibt $32^{\mathrm m}\,45^{\mathrm s}\,86$ ohne Komma an. Die im Text und in den historischen Korrekturangaben unterschiedlichen Werte bleiben an ihren jeweiligen Stellen. Abgesetzte Druckspuren werden nicht als zusätzliche Satzzeichen gedeutet. Moderne Tabellenteilung und Schriftformen beanspruchen keine historische Typenidentität. Die Braunschweiger Beobachtungen sind einschließlich des Abschnitts [II.] und Brendels Bemerkungen auf Digitalisatblatt 273 enthalten.

Die fünf Briefauszüge an Olbers bewahren ihre Datierungen, die Tabellen und sämtliche gedruckten Auslassungspunkte. Die Ceres- und Junozeichen werden durch editierbare Vektorzeichen wiedergegeben; ihre modernen Strichformen beanspruchen keine historische Typenidentität. Die Angabe $3\tfrac34{}'$ bleibt als gemischte Zahl erhalten. Die auf dem Hauptdigitalisat abgesetzten Flecken neben der zweiten Zeitangabe und oberhalb von „nicht“ sind nicht als zusätzliche sprachliche Zeichen etabliert. Brendels historische Bemerkungen und seine Signatur bleiben von der AI-transkribierten Wiedergabe unterschieden.

Die Göttinger Tagebucheinträge [1]–[4] enthalten die Beobachternamen, Instrumente und die historischen Angaben zur Handschrift. Die Jupiter- und Vestazeichen sind als editierbare Vektorzeichen wiedergegeben. Die sechs Punkte in drei senkrechten Paaren nach der ersten Zeitangabe für den Stern $a$ am 3. Oktober bleiben an ihrer Stelle, ohne ihnen eine zusätzliche mathematische Bedeutung zuzuschreiben. Die drei Auslassungspunkte nach dem Titel der Histoire Céleste und die leeren beziehungsweise mit Strichen besetzten Tabellenfelder bleiben erhalten. Die moderne Anordnung der Tabellen ersetzt weder Werte noch Einheiten durch berechnete Größen. Die Verschiedenen Beobachtungen in Göttingen sind mit den Einträgen [1]–[26] und Brendels Bemerkungen auf Digitalisatblatt 286 vollständig enthalten.

Die Einträge [5]–[9] bewahren die fünf Mondszeichen, das umgekehrt gerichtete Cereszeichen, sämtliche Zeiten und freien Tabellenstellen sowie die historischen Angaben zur Handschrift von Harding und Gauss. Das Bild des Hauptdigitalisats auf Blatt 276 ist am unteren Rand abgeschnitten; den Anfang von Eintrag [7] und die beiden Handschriftnoten liefert das vollständige Vergleichsexemplar. Der abgesetzte tiefe Strich unter der ersten Angabe $48^{\mathrm m}$ ist in beiden vergrösserten Vorlagen sichtbar, aber nicht sicher als sprachliches oder mathematisches Zeichen bestimmt. Die historische Anmerkung über den 1921 aufgefundenen Brief bleibt mit beiden Jahresangaben und der Nennung Grawes erhalten. Die bearbeitbaren Zeichen und die moderne Anordnung der Tabellen beanspruchen keine historische Typenidentität.

Die Einträge [10]–[13] behalten die ungleichen Einheitenangaben und freien Zellen der Beobachtungstabellen bei. Die Gruppen $15\;60$, $35\;90$ und $37\;89$ in der ersten Sterntabelle erhalten keine ergänzten Dezimalzeichen. Die beiden Folgen aus je sechs Auslassungspunkten, die gedruckten Klammergrenzen der Anmerkung zur Juno-Karte und die vier Wiederholungszeichen in v. Lindenaus Anmerkung bleiben erhalten. Diese Anmerkung beginnt auf Digitalisatblatt 279 und setzt sich auf Blatt 280 fort; sie wird hier zusammenhängend wiedergegeben. Die kleinen abgesetzten Spuren links vom Vestazeichen, innerhalb der ersten Punktfolge und vor der Jahreszahl 1811 auf Blatt 280 sind in der Hauptvorlage sichtbar, aber nicht sicher als zusätzliche Schriftzeichen bestimmt. Die Zahlen werden nicht nachgerechnet; moderne Tabellen- und Zeichenformen beanspruchen keine historische Typenidentität.

Die Briefauszüge [14]–[20] enthalten die fünf historischen Anmerkungen, die siebenzeilige Pallastabelle mit acht Strichen und acht senkrechten Punktpaaren sowie alle neun Auslassungsfolgen aus insgesamt 51 Punkten. Die Punktpaare erhalten keine ergänzte mathematische Bedeutung. Die wiederholten Einheiten in beiden Sternpositionen des Briefs [14], die ungleichen Einheiten der weiteren Tabellen und die Klammergrenze vor der Beobachtungstabelle seiner zweiten Anmerkung bleiben erhalten. Abgesetzte kleine Druck- oder Bildspuren vor der ersten Vergleichungszeile, neben einzelnen Buchstaben und Zahlen sowie unter der letzten Beobachtungstabelle sind nicht sicher als zusätzliche Schriftzeichen bestimmt und werden nicht ergänzt.

Die Kometenzeichnung im Briefauszug [21] ist als editierbare Vektorzeichnung wiedergegeben: offener äußerer Umriss, kleiner Ring und siebzehn sichtbare Fleckenkörper, darunter ein verbundenes Paar. Diese Zählung beschreibt sichtbare Konturen, keine im Original erklärte Anzahl selbständiger Objekte. Lage, Verbindung und ungleiche Enden folgen den Vorlagen; moderne Strichformen und Abmessungen beanspruchen keine Identität mit dem historischen Druck. Der eine historische Absatz, die sechs Auslassungspunkte sowie die hervorgehobenen Wörter „sehr“, „rothgelb“ und „Tage“ bleiben erhalten.

In [23] stehen sieben Nachstellen unmittelbar hinter Sekundenzeichen ohne ein zusätzliches Komma; die gesonderte Angabe $25^{\mathrm s}{,}86$ behält ihr gedrucktes Komma. Die fünf, sechs, fünf und fünf Auslassungspunkte in [24]–[26], die geschweifte Klammer um [22] und die beiden historischen Anmerkungen bleiben erhalten. Brendels drei Absätze und seine Signatur sind historischer Herausgebertext. Das nur im Vergleichsdruck sichtbare Signaturpaar „XI\textsubscript{1}.“ und „36“ gehört nicht zum sichtbaren Text der Hauptvorlage. Abgesetzte Flecken beim Titel der Bemerkungen und zwischen Beobachtungszeilen sind nicht sicher als zusätzliche Schriftzeichen bestimmt.

Die Beobachtungen mit dem Reichenbachschen Kreise behalten beide siebentägigen Tabellen, alle eingeklammerten handschriftlichen Werte und die drei später genannten Beobachtungstage mit ihren beiden Mittelwerten bei. Fehlende Wiederholungen von Einheiten werden nicht ergänzt. Die beiden historischen Anmerkungen und der vollständige letzte Absatz zur Beobachtung ausserhalb der Culmination bleiben erhalten. Das Zeichen vor „Cephei“ zeigt in beiden vergrösserten Vorlagen eine kleine obere und eine grössere untere Schleife; es wird dreimal als Beta-Variante wiedergegeben. Die hierfür verwendete Schrift STIX Two Math beansprucht keine historische Typenidentität. Die hochgestellte Einheit der ersten Barometerangabe hat eine aufrechte, mit Serifen versehene l-artige Kontur; die Wiedergabe als aufrechtes l bleibt hinsichtlich der ursprünglichen Zeichenabsicht qualifiziert. Die drei Folgen mit sechs, sieben und sieben Punkten sind wörtlich gesetzt; die beiden zusätzlichen Satzpunkte nach „Beobachtungen“ bleiben gesondert erhalten. Abgesetzte Druckspuren erhalten keine ergänzte sprachliche Bedeutung. Die Zahlen werden nicht nachgerechnet.

{\raggedright
Der erste Kreismikrometerbrief behält die wörtlichen Ergänzungsklammern in „Kreismikr[ometer-]Beobacht[ungen]“ und „Mittelp[un]kts“, die drei Achsenangaben mit ihren Faktoren 2 und die vier unüberstrichenen Wurzeln bei. Die Quadrate stehen hinter den Sinusargumenten; wiederholte Buchstabenprodukte werden nicht zusammengezogen. Die Tafel enthält alle 86 Zeilen in vier gedruckten Spaltengruppen, mit den sechzehn freien logarithmischen Stellen, den sechs unbesetzten Schlusszellen der vierten Gruppe und dem negativen Unendlichkeitswert. Verkürzte Zahleneinträge werden nicht ergänzt oder nachgerechnet. Die Auslassungsfolge enthält fünfzehn Punkte; die fünf Begriffszeilen enthalten dreizehn, sechsundzwanzig, zweiundzwanzig, dreissig und einundzwanzig Punkte. Die beiden hochstehenden Schlusspunkte nach dem Verhältnis der Sinuswerte und nach Gleichung III haben keine Multiplikationsbedeutung. Die kleine abgesetzte Spur am zehnten Auslassungspunkt und vereinzelte Spuren der Vergleichsvorlage werden nicht als weitere Zeichen angesetzt.\par}

Die beiden weiteren Kreismikrometerbriefe enthalten die wörtlichen Ergänzungsklammern, die beiden fünfzehnteiligen Auslassungsfolgen und die sechs Punkte am Ende des Briefs vom 11. Februar 1808. Die erste Fussnote hat in der Hauptvorlage ein Komma unmittelbar nach „Corresp“ und keinen Punkt nach „1808“; die Vergleichsvorlage zeigt an der letzteren Stelle einen Punkt. Die dreizehn Beobachtungswerte mit ihren Gewichten bleiben mit elf Wiederholungszeichen, den beiden Sekundenzeichen über den Kommata und den freien Stellen der linken Gruppe erhalten. Die Formeln bewahren das Minus-plus-Zeichen, die Quadrate hinter den trigonometrischen Argumenten und die unüberstrichene Wurzel. Brendels vollständige Bemerkungen und seine Namenszeichnung sind historische Bestandteile. Die nur in der Vergleichsvorlage sichtbare Signatur „XI. 1. / 37“ unter Blatt 294 wird nicht in den Haupttext übertragen. Die kleinen abgesetzten Druck- und Abbildungsspuren werden nicht als zusätzliche Zeichen gedeutet.

Die Heliometerbriefe bewahren die Reihenfolge und Indizes der vier Bilder, die beiden unterschiedlichen Angaben von ein und zwei Drittel Grad sowie ein und einem halben Grad, die fünf einzelnen Messresultate und die Ausgangsstellung. Die beiden Sekundenzeichen stehen über den Kommata; weitere Einheiten werden nicht ergänzt. Die elf sichtbaren Punktfolgen enthalten insgesamt dreiundsechzig Punkte; nach der Angabe eines Fehlers von einer Sekunde stehen insgesamt sechs Punkte ohne zusätzlich eingesetzten Satzpunkt. In der Stangenfigur sind die sechs Buchstaben A bis F enthalten; unter B ist in der Hauptvorlage kein Strich erkennbar, während die Vergleichsvorlage dort einen durchgehenden Strich zeigt. Die übrigen unterbrochenen Striche der Hauptvorlage bleiben als solche wiedergegeben, ohne dass daraus eine Aussage über die ursprüngliche Zeichenabsicht folgt. Der Kreis enthält die drei Kreuzmarken C, D und E mit dem unterbrochenen Durchmesser. Die editierbaren Figuren bewahren diese Anordnung; ihre modernen Strichmasse und der umbrochene Text beanspruchen keine geometrische oder typographische Faksimileidentität. Die zusätzliche schwache Spur vor „Aber auch“ in der Vergleichsvorlage nach den fünf Auslassungspunkten wird nicht als Zeichen in den Haupttext übernommen.

Der erste Instrumentenbericht bewahrt die fünf bezeichneten Instrumente A bis E, die beiden mit I und II bezeichneten Einwürfe, die historische Fussnote über von Lindenaus Beobachtung und die vollständige Datierung und Unterschrift. Die beiden historischen Geldzeichen nach 2000 und 600 werden durch editierbare Linienzüge nach ihren sichtbaren Schleifen und Verbindungen dargestellt; eine ausgeschriebene Währungsbezeichnung wird nicht in den Text eingeführt. Ihre moderne Linienführung beansprucht keine historische Typenidentität. Die Angabe von dreieinhalb Fuss, alle Beträge, die Spanne 1300—1400 und die Bezeichnung „Thaler (Hamburgisch)“ bleiben unverändert. Das kleine Zeichen nach „Am zweckmässigsten ist es“ ist in der Hauptvorlage dreieckig und verkürzt; die Vergleichsvorlage zeigt einen absteigenden Kommastrich. Die Wiedergabe als Komma ist insoweit qualifiziert. Vereinzelte Flecken ausserhalb des Satzes werden nicht als zusätzliche Satzzeichen eingefügt. Das folgende P. M. vom 24. März 1816, der anschliessende Reisebericht vom 5. Junius 1816 und Brendels Bemerkungen sind vollständig enthalten.

Das P. M. vom 24. März 1816 bewahrt die drei nummerierten Instrumentenangaben mit ihren beiden geschweiften Gruppenklammern und den zugehörigen Ortsangaben. Die Formen „Unter dieser Umständen“ und „Künster“ sowie die verschiedenen Abkürzungen „Nr.“ und „No.“ bleiben als gedruckt stehen. Die kleine abgesetzte obere Spur nach „des“ auf Druckseite 304 fehlt in der Vergleichsvorlage und wird nicht als weiteres sprachliches Zeichen angesetzt. Die moderne Anordnung und die Schriftformen beanspruchen keine historische Typenidentität.

Der Reisebericht bewahrt die vier Instrumentenabschnitte, die beiden geschweiften Klammern der Eingangsliste und ihre fünfzehn einzeln gesetzten Punkte. Die astronomischen Pendeluhren stehen ausserhalb der Klammer der fixen Instrumente; die abschliessende Bestellung nennt unverändert I, II und IV. Die beiden historischen Fussnoten, sämtliche Beträge, die gemischte Zahl 7¼ sowie die Reiseangaben von 36 und 28 Tagen bleiben ohne Nachrechnung erhalten. In der zweiten Fussnote zeigt die Hauptvorlage „nothigen“ ohne erkennbare Umlautpunkte; das Vergleichsexemplar zeigt „nöthigen“. Die Hauptlesung bleibt stehen, ohne damit die ursprüngliche Druckabsicht festzulegen. Kleine abgesetzte Druckspuren werden nicht als zusätzliche sprachliche Zeichen ergänzt. Brendels abschliessende Bemerkungen und seine Namenszeichnung sind historischer Herausgebertext. Moderne Schrift, Klammern und Tabellenanordnung beanspruchen keine historische Typenidentität.

Die Tabelle zu den Sonnendurchmessern enthält sämtliche neunzehn Beobachtungszeilen, die leeren Datumsfelder und das gedruckte Mittel ohne Nachrechnung. Die hochgestellten Zeiteinheiten und die Sekundenzeichen über den Dezimalkommas bleiben ebenso erhalten wie die beiden Reihen von je sechs Auslassungspunkten, die geschweiften Klammern und die Ergänzungen in eckigen Klammern. Brendels drei Absätze und seine Namenszeichnung sind historischer Herausgebertext. Kleine abgesetzte Druckspuren werden nicht als zusätzliche Zeichen ergänzt; moderne Schrift und Tabellenanordnung beanspruchen keine historische Typenidentität.

Der Brief über den Repsoldschen Meridiankreis bewahrt die Klammerstellung „(jedes 2mal, weil) allemal die Libelle auch umgehängt wird)“, die ausgeschriebenen Beobachtungszahlen und die Formel für ihre Gewichtung. Die sieben Tabellenzeilen, die leeren Winkelstellen, sämtliche Vorzeichen und die drei Sekundenzeichen über den Dezimalkommas bleiben ohne Nachrechnung erhalten. Die sechs einleitenden und zwölf abschliessenden Auslassungspunkte sind einzeln gesetzt. Die eckigen Klammern der historischen Ergänzungen und der Fussnote sowie Brendels Bemerkungen und Namenszeichnung bleiben erhalten. Kleine abgesetzte Druckspuren erhalten keine zusätzliche sprachliche oder mathematische Bedeutung.

Die Abteilung über den Reichenbachschen Meridiankreis enthält die ersten einundzwanzig vollständigen gedruckten Briefauszüge bis Gauss an Olbers vom 28. Februar 1824. Die beiden vorausgehenden Briefe Bessels vom 5. Juni und 1. Juni 1820 stehen in dieser gedruckten Reihenfolge. Die folgende Korrespondenz ist noch nicht enthalten. Die historische Quellenangabe nennt die drei Briefausgaben mit ihren gedruckten Band-, Orts- und Jahresangaben. Das Quecksilberzeichen ist als bearbeitbares Schriftzeichen gesetzt. Der gedruckte Polhöhenwert bewahrt den Abstand nach dem Sekundenzeichen vor 79, ohne ein Dezimalkomma hinzuzufügen. Die acht übrigen Sekundenzeichen über Dezimalkommas, die Vorzeichen, sämtliche eckigen und geschweiften Klammern und die Auslassungsreihen bleiben erhalten; die letzte Reihe enthält sieben einzeln gesetzte Punkte nach dem Satzpunkt. Die Fussnoten einschliesslich des Hinweises auf Seite 342 und des vollständigen Bohnenberger-Titels gehören zum historischen Text. Abgesetzte Druckspuren werden nicht als zusätzliche Zeichen ergänzt.

Die Beobachtungstabellen des Briefes vom 12. Mai 1820 enthalten sämtliche dreissig Sternzeilen, die vier Zeilen mit je neun Beobachtungszahlen oder Strichen, die drei Perioden und die direkte und reflektierte Beobachtung vom 10. Mai. Leere Datums- und Einheitenstellen bleiben leer. Der einleitende Winkelwert enthält kein Dezimalkomma vor 87; der spätere Tabellenkopf enthält es. Die beiden Doppelpunkte nach 31,17, das Quadrat bei Gamma, die fünf zu diesen Briefen gehörenden Fussnoten, die sieben Reihen mit je sechs Auslassungspunkten und die abschliessende eckig geklammerte Liste von sechs Sternen sind erhalten. Der Fussnotenverweis neben den beiden Lambda-Draconis-Zeilen bleibt erhöht zwischen den Zeilen; daraus wird keine mathematische Bedeutung abgeleitet. Isolierte Druckspuren neben den Zahlen werden nicht als zusätzliche Zeichen ergänzt.

Der Brief vom 28. Juni 1820 enthält die sieben Sternspalten mit 95 Beobachtungszeilen, die sechs Vergleichsspalten mit 34 Zeilen, die vier Polswerte und die drei Sonnenbeobachtungen mit ihrem gedruckten Mittel. Die Sternspalten sind in zwei Gruppen von vier und drei, die Vergleichsspalten in zwei Gruppen von drei Spalten gesetzt; Zahlen und Reihenfolge bleiben erhalten. Fehlende Einheiten und Vergleichswerte sind nicht ergänzt. Die Klammer bei den Polswerten umfasst nur die Perioden II–IV. Vier historische Fussnoten, das Druckersignaturzeichen 41 mit erhöhtem Stern und die beiden Reihen mit je sechs Auslassungspunkten gehören zum enthaltenen Text. Kleine teilweise geschlossene Ziffernkonturen, insbesondere beim Fehlerwert 0,61 und den Ziffern 3 und 6, bleiben in ihrer Druckabsicht qualifiziert. Abgesetzte Spuren zwischen „ich“ und „den“ in der Sirius-Fussnote sowie neben den Tabellen werden nicht als zusätzliche sprachliche oder mathematische Zeichen gedeutet.

Die Briefe vom 10. Juli, 3. August und 17. August 1820 bewahren ihre sechs historischen Absätze, die beiden geschweiften Klammerpaare, sechs Reihen mit je sechs und eine Reihe mit drei Auslassungspunkten sowie die historische Fussnote. Deren Hauptvorlage zeigt „Gottingische“, das Vergleichsexemplar „Göttingische“; die Hauptlesung bleibt stehen, ohne damit die ursprüngliche Druckabsicht festzulegen. Die dreizehn Sternzeilen mit ihren Indizes und den beiden Richtungsangaben, die zwei Polbeobachtungen und beide gedruckten Mittel bleiben ohne Nachrechnung erhalten. Leere Einheiten und Bezeichnungen sind nicht ergänzt. Das Komma im letzten Polhöhenmittel ist in der vergrösserten Hauptvorlage sichtbar. Die Wörter „vollkommen“ und „nie“ bleiben gesperrt. Abgesetzte Flecken, darunter der Fleck im freien Tabellenraum des Vergleichsexemplars, werden nicht als zusätzliche Zeichen gedeutet. Moderne Schriften und Tabellenanordnung beanspruchen keine historische Typenidentität.

Der Brief vom 7. December 1820 bewahrt die sieben Perioden, die acht Sterne der fünften Periode, das dreizeilige Gewichtsbeispiel mit seinem Ergebnis, beide dreizeiligen Vergleichsspalten und sämtliche zweiundzwanzig Endresultate mit Datum, Gewicht und Vergleichswert. Die drei Striche anstelle von Vergleichswerten, alle Dittozeichen, die beiden verschiedenen Klammerstellungen bei Bessel und das gedruckte Mittel bleiben ohne Nachrechnung erhalten. Die Fussnote hat zwei Verweise. Die Schlussabsätze, die beiden zusätzlichen Bestimmungen und die sechs Reihen mit je sechs Auslassungspunkten gehören zum Text. Das Komma im ersten Polwert ist in der Hauptvorlage sichtbar, im Vergleichsexemplar nicht deutlich ausgeprägt. Ein runder abgesetzter Punkt rechts oben neben dem ersten c der Tabelle ist in der Hauptvorlage sichtbar, im Vergleichsexemplar nicht; eine gesonderte Prime oder sprachliche Zeichenfunktion ist daraus nicht sicher festzustellen. Die beiden c-Zeilen werden nicht nach früheren Sternbezeichnungen vereinheitlicht. Der runde Buchstabe vor dem Strich in der Ursa-major-Zeile ist durch ein aufrechtes o wiedergegeben; aus dieser Kontur wird keine sichere Unterscheidung zwischen lateinischem und griechischem Alphabet abgeleitet. Weitere abgesetzte Druckspuren werden nicht als zusätzliche Zeichen ergänzt.

Die folgenden fünf Briefauszüge vom Februar 1821 bis Januar 1824 bewahren die vollständige Refractionsformel mit dem Multiplikationskreuz, die gemischte Zahl mit einem halben Bogensekundenanteil, die vier geschweiften Klammerpaare, die historische Fussnote und den gesonderten Herausgeberhinweis zur Tabelle auf Seite 346. Zehn Auslassungsreihen enthalten je sechs Punkte; die letzte enthält vier. Die sechs historischen Absätze und die unterschiedlichen Schreibungen bleiben erhalten. Eine unregelmässige Spur an der schliessenden Klammer nach „nicht“ im Olbers-Brief wird nicht als zusätzlicher Satzpunkt gedeutet. Moderne Schrift und Reflow beanspruchen keine historische Typenidentität.

Die drei Briefe vom Februar 1824 behalten Gauss’ wechselnde Beurteilungen der Polhöhe, die drei positiven Unterschiede der Circumpolarsterne, sämtliche neunzehn Sternwerte und das gedruckte Mittel bei. Die Zahl mit dem halben Bogensekundenanteil, die verschiedenen Bezeichnungen $\alpha^2$ und $\alpha'$, das ausdrücklich mit einem Prime versehene $c'$, die Dittozeichen, die leeren Tabellenstellen, die beiden Fehlerangaben und die vier historischen Fussnoten bleiben erhalten. Die Auslassungsreihe nach „wenden.“ enthält drei Punkte, die nach „Nothwendig“ fünf. Eine einzelne tiefe Druckspur vor „sein“ nach der zweiten Fehlerangabe auf Blatt 342 ist in der Vergleichsausgabe nicht vorhanden und wird nicht als zusätzliches Satzzeichen gedeutet. Ebenso erhalten abgesetzte Spuren neben dem Text und über einem Sternnamen keine zusätzliche sprachliche Bedeutung. Moderne Schrift und Reflow beanspruchen keine historische Typenidentität.

Hinzugekommen sind am 9. Dezember 2026 das Digitalisatblatt 4 (der allgemeine Titel mit dem Bildnis, dieses als Bild aus dem Digitalisat in voller Auflösung) und die Blätter 343 bis 406 und 410 bis 524 (die Blätter 407 bis 409 sind leer): die übrigen Briefauszüge zum Reichenbachschen Meridiankreise vom März 1824 bis 1828 mit dem Nachlass [I] und [II] und Brendels Bemerkungen; Verschiedenes zur sphärischen und praktischen Astronomie, [1] bis [12], und die Anzeige von J.~C.~E.~Schmidts \textit{Theorie der astronomischen Strahlenbrechung} aus den Göttingischen gelehrten Anzeigen vom 17. März 1828; die Bewegung des Sonnensystems mit der Hauptpreisfrage der Göttinger Sozietät, dem Briefwechsel, den Veröffentlichungen, Zeichnungen und Tabellen aus dem Nachlass und den Bemerkungen des Bearbeiters O.~Birck; die Berichtigungen und Ergänzungen zum Bande, die Bemerkungen von M.~Brendel und L.~Schlesinger zur ersten Abteilung des elften Bandes, das Inhaltsverzeichnis und die Verlagsanzeige. Diese Blätter wurden von Claude Opus 5.5 (Anthropic) mit der Einstellung effort high, über die Message Batches API, mit einer Anfrage je Digitalisatblatt, am 8. Dezember 2026 transkribiert; zusammengesetzt, gesetzt und an einzelnen Blättern am Digitalisat geprüft (CHECKED\_PAGES.tsv) wurden sie von Claude Opus 5.5 mit der Einstellung effort max am 9. Dezember 2026. Unsichere Lesungen dieser Blätter sind im Quelltext mit dem Befehl \texttt{\textbackslash SourceUncertain} ausgezeichnet; der Satz zeigt die wahrscheinlichere Lesung, und jede solche Stelle steht mit den anderen Lesungen, die das Digitalisat zulässt, in DOUBTS.tsv neben dieser Datei. Historische Schreibweise, Zahlen und offensichtliche Druckfehler der Vorlage sind auch hier beibehalten.